\documentclass[11pt,a4paper,leqno]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[german,english,shorthands=off]{babel}
\usepackage{amsmath,amssymb}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{tikz,adjustbox}
\usepackage[a4paper,left=20.5mm,right=20.5mm,top=17.5mm,bottom=17.5mm]{geometry}
\usepackage{xcolor,booktabs,longtable,array,multicol,xurl}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\definecolor{Reading}{HTML}{A04119}
\colorlet{FlowBlue}{Sea}\colorlet{FlowInk}{Ink}\colorlet{FlowRule}{Hairline}
\usepackage[unicode,bookmarksopen=true,bookmarksopenlevel=0,hidelinks,plainpages=false,pdfpagelabels,hypertexnames=false,hyperfootnotes=false,pdfpagemode=UseOutlines]{hyperref}
\usepackage{bookmark}

\pdftrailerid{}
\input{glyphtounicode}
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Book}[3]{\hypertarget{#1}{}\RecordPage{#1}\bookmark[dest=Lie-III-bilingual-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .45pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[100]{#1}}}
\newcommand{\Banner}[2]{\noindent\Series{#1}\par\vspace{7pt}\noindent{\huge\color{Ink}#2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\ReadingChoice}[4]{%
  \par\vskip 12pt\noindent
  \Go{#1}{\hbox to\linewidth{%
    \vbox{\hbox{\fontsize{21}{25}\selectfont #2}%
          \kern 5pt\hbox{\large\color{Ink}#3}}%
    \hfil\raisebox{10pt}{\large\sffamily PDF p.~#4\enspace{\Large\(\longrightarrow\)}}}}%
  \par\vskip 12pt\Rule}
\input{flow.tex}
\newcommand{\gesperrt}[1]{\emph{#1}}
\newcommand{\emphasis}[1]{\emph{#1}}
\newcommand{\terminology}[1]{\textsl{#1}}
\newcommand{\deutsch}[1]{ [\textsc{#1}]}

\newcommand{\name}[1]{\textsc{#1}}

\newcommand{\linestop}{\nopagebreak\medskip\begin{center}\rule{8em}{0.5pt}\end{center}\medskip}
\NewDocumentCommand{\satz}{s m}{\IfBooleanTF{#1}{\textsc{#2}\ }{\textsc{\PropWord\ #2.}\ }}
\NewDocumentCommand{\theorem}{s m}{\IfBooleanTF{#1}{\textsc{#2}\ }{\textsc{Theorem #2.}\ }}
\NewDocumentCommand{\proposition}{s m}{\IfBooleanTF{#1}{\textsc{#2}\ }{\textsc{Proposition #2.}\ }}
\newcommand{\range}[1]{\qquad{\scriptstyle(#1)}}

\newcommand{\unclear}[1]{{\color{Reading}#1}}

\newenvironment{kleindruck}{\par\small}{\par}

\newcommand{\plainstatement}[1]{\par\smallskip\noindent\textit{#1}\par\medskip}
\newcommand{\LieAbtheilung}[4]{%
  \par\addvspace{15pt}\Book{#1-Abth-#2}{1}{#4}\nobreak
  {\centering\large\sffamily\bfseries\color{Ochre}\PartWord\ #2.\par}\nobreak
  \if\relax\detokenize{#3}\relax\else
   \vskip5pt{\centering\Large\color{Ink}#3\par}\nobreak\fi
  \smallskip\nopagebreak}
\newcommand{\LieKapitel}[4]{%
  \par\addvspace{13pt}\Book{#1-Kap-#2}{2}{#4}\nobreak
  {\centering\sffamily\bfseries\color{Ochre}\ChapterWord\ #2.\par}\nobreak
  \vskip4pt{\centering\large\bfseries\color{Ink}#3\par}\nobreak
  \medskip\nopagebreak}

\newcommand{\ParHead}[3]{\par\addvspace{9pt}\Book{#1-Par-#2}{3}{\S\ #2}\nobreak
  {\centering\bfseries\color{Ink}\S~#2#3.\par}\nobreak\smallskip\nopagebreak}
\newcommand{\LiePar}[2]{\ParHead{#1}{#2}{}}
\newcommand{\LieTheorem}[2]{\par\medskip\noindent
  \hypertarget{#1-Thm-#2}{}\textsc{Theorem #2.}\nobreakspace}
\newcommand{\LieSatz}[3]{\par\medskip\noindent
  \hypertarget{#1-Kap-#2-Satz-#3}{}\textsc{\PropWord\ #3.}\nobreakspace}
\newcommand{\EDMark}[2]{\hyperlink{note-\ThisPrefix#1}{\textsuperscript{#2}}}
\newcommand{\EDNote}[4]{\EDMark{#1}{#3}\PrintNote{#1}{#2\,#3}{#4}}
\newcommand{\GuideRow}[4]{%
 \noindent\makebox[.083\linewidth][l]{\color{Ochre}\sffamily\small #1}%
 \parbox[t]{.678\linewidth}{\raggedright #2}\hfill
 \makebox[.10\linewidth][r]{#3}\makebox[.109\linewidth][r]{#4}\par\vspace{4.4pt}}

\newcommand{\GP}[1]{\Go{#1}{\PageFor{#1}}}
\newcommand{\IndexBottom}{\par\vfill\Rule\medskip\noindent{\small\sffamily\Go{\FrontKey}{Title}\quad\Go{\GuideOne}{Contents}\quad\Go{\GuideTwo}{Later chapters}\quad\Go{\NotesKey}{Notation}\quad\Go{\GlossKey}{Glossary}\hfill\thepage\par}}
\newcommand{\SetBookLanguage}[7]{%
 \def\ThisPrefix{#1-S-}\def\Twin{#2}\def\LangName{#3}\def\TwinName{#4}%
 \def\ChapterWord{#5}\def\PartWord{#6}\def\PropWord{#7}}

\newcommand{\TermLine}[5]{\par\addvspace{6pt}\Needspace{3\baselineskip}\noindent
 \hypertarget{#1}{}\RecordPage{#1}\textbf{\color{Ink}#2}\quad #3\hfill\mbox{#4}\par\nobreak
 {\raggedright\small\noindent#5\par}}
\newcommand{\EDOpening}[1]{\par\bigskip\Needspace{5\baselineskip}\noindent{\Large\color{Ink}#1}\par\nobreak\medskip}

\hypersetup{pdftitle={Sophus Lie, Theory of Transformation Groups, volume III. AI-transcribed German original and English AI translation},
 pdfauthor={Sophus Lie, with the collaboration of Friedrich Engel},
 pdfsubject={B. G. Teubner, Leipzig, 1893. AI-transcribed German original and English AI translation. Generated under the coordination of Floris Alderliefste.},
 pdfcreator={pdfLaTeX},pdfdisplaydoctitle=true,pdfstartview=FitH}
\def\BookName{LIE \& ENGEL\enspace III}
\def\FrontKey{lie-III-title}\def\GuideOne{lie-III-contents}\def\GuideTwo{lie-III-later}
\def\NotesKey{lie-III-notation}\def\GlossKey{lie-III-terms}
\begin{document}
\pdflinkmargin=0.25pt\relax
\Book{lie-III-title}{0}{Sophus Lie with Friedrich Engel}
\noindent\Series{BILINGUAL READING COPY}\hfill{\small\sffamily\color{Sea}LEIPZIG\enspace 1893}\par
\vspace*{16mm}
\noindent{\LARGE\color{Ink}Sophus Lie}\par\smallskip
\noindent{\large With the collaboration of Friedrich Engel}\par
\vspace{8mm}
\noindent{\fontsize{30}{35}\selectfont\color{Ink}Theory of Transformation Groups\par}
\vspace{4mm}
\noindent\Series{VOLUME III}\par\medskip
\noindent{\Large\raggedright Finite continuous groups and the foundations of geometry\par}
\vspace{10mm}\Rule
\ReadingChoice{lie-tg-III-de-S-I}{AI-transcribed original}{German. B.\ G.\ Teubner, 1893.}{\PageFor{lie-tg-III-de-S-I}}
\ReadingChoice{lie-tg-III-en-S-I}{English translation}{AI translation of the German text}{\PageFor{lie-tg-III-en-S-I}}
\vspace{9pt}\noindent Select a printed number in the margin to switch languages at that passage.\par\vspace{11mm}
\noindent\begin{minipage}[t]{.53\linewidth}\Series{CONTENTS}\par\medskip
\large\raggedright
\Go{\GuideOne}{Preface and chapters 1--13}\par\smallskip
\Go{\GuideTwo}{Chapters 14--29 and indexes}
\end{minipage}\hfill\begin{minipage}[t]{.41\linewidth}
\Series{EDITORIAL APPENDIX}\par\medskip
\large\raggedright\Go{\NotesKey}{Notation and conventions}\par\smallskip
\Go{\GlossKey}{German--English glossary}\par\smallskip
\Go{lie-III-sources}{Sources and readings}\end{minipage}\par
\vfill\Rule\medskip
\begingroup\small\noindent
This edition keeps the numbering and notation of the print. \textcolor{Reading}{Russet type} indicates an uncertain reading. For a doubtful formula, consult the printed page.\par\medskip
\noindent Generated under the coordination of Floris Alderliefste.\par\endgroup
\clearpage\Book{lie-III-contents}{0}{Chapters 1--13}\Banner{VOLUME III \enspace / \enspace CONTENTS}{Chapters 1--13}
\noindent{\small\sffamily\color{Ink}The numbers give PDF pages.\hfill\bfseries ORIGINAL\hspace{14pt} ENGLISH}\par\smallskip\Rule\medskip
\GuideRow{}{\Go{lie-tg-III-en-S-I}{Title page}}{\GP{lie-tg-III-de-S-I}}{\GP{lie-tg-III-en-S-I}}
\GuideRow{}{\Go{lie-tg-III-en-S-III}{Dedication}}{\GP{lie-tg-III-de-S-III}}{\GP{lie-tg-III-en-S-III}}
\GuideRow{}{\Go{lie-tg-III-en-S-V}{Preface}}{\GP{lie-tg-III-de-S-V}}{\GP{lie-tg-III-en-S-V}}
\GuideRow{}{\Go{lie-tg-III-en-S-XXVI}{Printed table of contents}}{\GP{lie-tg-III-de-S-XXVI}}{\GP{lie-tg-III-en-S-XXVI}}

\vskip3pt \GuideRow{I}{{\bfseries \Go{lie-tg-III-en-Abth-I}{The Finite Continuous Groups of the Straight Line and the Plane}}}{\GP{lie-tg-III-de-Abth-I}}{\GP{lie-tg-III-en-Abth-I}}\nopagebreak
\GuideRow{1}{\Go{lie-tg-III-en-Kap-1}{Determination of All Finite Continuous Transformation Groups of the Simply Extended Manifold}}{\GP{lie-tg-III-de-Kap-1}}{\GP{lie-tg-III-en-Kap-1}}
\GuideRow{2}{\Go{lie-tg-III-en-Kap-2}{Determination of All Subgroups of the General Projective Group on the Straight Line and of the General Linear Homogeneous Group in the Plane}}{\GP{lie-tg-III-de-Kap-2}}{\GP{lie-tg-III-en-Kap-2}}
\GuideRow{3}{\Go{lie-tg-III-en-Kap-3}{Determination of All Finite Continuous Groups of Point Transformations of the Plane}}{\GP{lie-tg-III-de-Kap-3}}{\GP{lie-tg-III-en-Kap-3}}
\GuideRow{4}{\Go{lie-tg-III-en-Kap-4}{Classification of the Finite Continuous Groups of Point Transformations of the Plane}}{\GP{lie-tg-III-de-Kap-4}}{\GP{lie-tg-III-en-Kap-4}}
\GuideRow{5}{\Go{lie-tg-III-en-Kap-5}{Determination and Classification of All Projective Groups of the Plane}}{\GP{lie-tg-III-de-Kap-5}}{\GP{lie-tg-III-en-Kap-5}}
\GuideRow{6}{\Go{lie-tg-III-en-Kap-6}{Determination of All Linear Homogeneous Groups in Three Variables}}{\GP{lie-tg-III-de-Kap-6}}{\GP{lie-tg-III-en-Kap-6}}

\vskip3pt \GuideRow{II}{{\bfseries \Go{lie-tg-III-en-Abth-II}{The Finite Continuous Groups of Ordinary Space}}}{\GP{lie-tg-III-de-Abth-II}}{\GP{lie-tg-III-en-Abth-II}}\nopagebreak
\GuideRow{7}{\Go{lie-tg-III-en-Kap-7}{Determination of All Primitive Groups of Triply Extended Space}}{\GP{lie-tg-III-de-Kap-7}}{\GP{lie-tg-III-en-Kap-7}}
\GuideRow{8}{\Go{lie-tg-III-en-Kap-8}{Determination of Certain Imprimitive Groups of Triply Extended Space}}{\GP{lie-tg-III-de-Kap-8}}{\GP{lie-tg-III-en-Kap-8}}

\vskip3pt \GuideRow{III}{{\bfseries \Go{lie-tg-III-en-Abth-III}{The Projective Groups of Ordinary Space}}}{\GP{lie-tg-III-de-Abth-III}}{\GP{lie-tg-III-en-Abth-III}}\nopagebreak
\GuideRow{9}{\Go{lie-tg-III-en-Kap-9}{Curves and Surfaces of Ordinary Space Which Admit Projective Groups}}{\GP{lie-tg-III-de-Kap-9}}{\GP{lie-tg-III-en-Kap-9}}
\GuideRow{10}{\Go{lie-tg-III-en-Kap-10}{The Projective Group of a Surface of Second Degree in Ordinary Space}}{\GP{lie-tg-III-de-Kap-10}}{\GP{lie-tg-III-en-Kap-10}}
\GuideRow{11}{\Go{lie-tg-III-en-Kap-11}{The Group of Euclidean Movements and Similitudes}}{\GP{lie-tg-III-de-Kap-11}}{\GP{lie-tg-III-en-Kap-11}}
\GuideRow{12}{\Go{lie-tg-III-en-Kap-12}{The Primitive Projective Groups of Ordinary Space}}{\GP{lie-tg-III-de-Kap-12}}{\GP{lie-tg-III-en-Kap-12}}
\GuideRow{13}{\Go{lie-tg-III-en-Kap-13}{The Imprimitive Projective Groups of Ordinary Space}}{\GP{lie-tg-III-de-Kap-13}}{\GP{lie-tg-III-en-Kap-13}}
\IndexBottom
\clearpage\Book{lie-III-later}{0}{Chapters 14--29}\Banner{VOLUME III \enspace / \enspace CONTENTS}{Chapters 14--29}
\noindent{\small\sffamily\color{Ink}The numbers give PDF pages.\hfill\bfseries ORIGINAL\hspace{14pt} ENGLISH}\par\smallskip\Rule\medskip

\vskip3pt \GuideRow{IV}{{\bfseries \Go{lie-tg-III-en-Abth-IV}{Investigations on Various Kinds of Groups of $n$-Times Extended Space}}}{\GP{lie-tg-III-de-Abth-IV}}{\GP{lie-tg-III-en-Abth-IV}}\nopagebreak
\GuideRow{14}{\Go{lie-tg-III-en-Kap-14}{Groups Equally Composed with Certain Projective Groups}}{\GP{lie-tg-III-de-Kap-14}}{\GP{lie-tg-III-en-Kap-14}}
\GuideRow{15}{\Go{lie-tg-III-en-Kap-15}{General Observations on Certain Primitive Projective Groups of $n$-Times Extended Space}}{\GP{lie-tg-III-de-Kap-15}}{\GP{lie-tg-III-en-Kap-15}}
\GuideRow{16}{\Go{lie-tg-III-en-Kap-16}{Determination of All Finite Continuous Groups of the $R_n$ Which Are as Transitive as Possible}}{\GP{lie-tg-III-de-Kap-16}}{\GP{lie-tg-III-en-Kap-16}}
\GuideRow{17}{\Go{lie-tg-III-en-Kap-17}{Groups of the $R_n$ with an Invariant Equation of the Form:}}{\GP{lie-tg-III-de-Kap-17}}{\GP{lie-tg-III-en-Kap-17}}
\GuideRow{18}{\Go{lie-tg-III-en-Kap-18}{Some Properties of the Groups Found in the Preceding Chapter}}{\GP{lie-tg-III-de-Kap-18}}{\GP{lie-tg-III-en-Kap-18}}
\GuideRow{19}{\Go{lie-tg-III-en-Kap-19}{The Real Groups}}{\GP{lie-tg-III-de-Kap-19}}{\GP{lie-tg-III-en-Kap-19}}

\vskip3pt \GuideRow{V}{{\bfseries \Go{lie-tg-III-en-Abth-V}{Investigations on the Foundations of Geometry}}}{\GP{lie-tg-III-de-Abth-V}}{\GP{lie-tg-III-en-Abth-V}}\nopagebreak
\GuideRow{20}{\Go{lie-tg-III-en-Kap-20}{Determination of All Groups of $R_3$ for Which Two Points Have One and Only One Invariant, Whereas More Than Two Points Have No Essential Invariant}}{\GP{lie-tg-III-de-Kap-20}}{\GP{lie-tg-III-en-Kap-20}}
\GuideRow{21}{\Go{lie-tg-III-en-Kap-21}{Critique of Helmholtz's Investigations}}{\GP{lie-tg-III-de-Kap-21}}{\GP{lie-tg-III-en-Kap-21}}
\GuideRow{22}{\Go{lie-tg-III-en-Kap-22}{First Solution of the Riemann-Helmholtz Problem}}{\GP{lie-tg-III-de-Kap-22}}{\GP{lie-tg-III-en-Kap-22}}
\GuideRow{23}{\Go{lie-tg-III-en-Kap-23}{Second Solution of the Riemann-Helmholtz Problem}}{\GP{lie-tg-III-de-Kap-23}}{\GP{lie-tg-III-en-Kap-23}}
\GuideRow{24}{\Go{lie-tg-III-en-Kap-24}{Critique of Some Recent Investigations on the Foundations of Geometry}}{\GP{lie-tg-III-de-Kap-24}}{\GP{lie-tg-III-en-Kap-24}}

\vskip3pt \GuideRow{VI}{{\bfseries \Go{lie-tg-III-en-Abth-VI}{General Considerations on Finite Continuous Groups}}}{\GP{lie-tg-III-de-Abth-VI}}{\GP{lie-tg-III-en-Abth-VI}}\nopagebreak
\GuideRow{25}{\Go{lie-tg-III-en-Kap-25}{The Fundamental Theorems of Group Theory}}{\GP{lie-tg-III-de-Kap-25}}{\GP{lie-tg-III-en-Kap-25}}
\GuideRow{26}{\Go{lie-tg-III-en-Kap-26}{The Transformation of the Finite Equations of an $r$-Term Group into Their Canonical Form}}{\GP{lie-tg-III-de-Kap-26}}{\GP{lie-tg-III-en-Kap-26}}
\GuideRow{27}{\Go{lie-tg-III-en-Kap-27}{The Determination of All Transitive $r$-Term Groups of Given Composition}}{\GP{lie-tg-III-de-Kap-27}}{\GP{lie-tg-III-en-Kap-27}}
\GuideRow{28}{\Go{lie-tg-III-en-Kap-28}{General Considerations on the Composition of $r$-Term Groups}}{\GP{lie-tg-III-de-Kap-28}}{\GP{lie-tg-III-en-Kap-28}}
\GuideRow{29}{\Go{lie-tg-III-en-Kap-29}{The Group-Theoretic Work of Others}}{\GP{lie-tg-III-de-Kap-29}}{\GP{lie-tg-III-en-Kap-29}}
\medskip\Rule\smallskip
\GuideRow{}{\Go{lie-tg-III-en-S-816}{Subject index}}{\GP{lie-tg-III-de-S-816}}{\GP{lie-tg-III-en-S-816}}
\GuideRow{}{\Go{lie-tg-III-en-S-829}{Index of names}}{\GP{lie-tg-III-de-S-829}}{\GP{lie-tg-III-en-S-829}}
\GuideRow{}{\Go{lie-tg-III-en-S-[831]}{Printed corrections}}{\GP{lie-tg-III-de-S-[831]}}{\GP{lie-tg-III-en-S-[831]}}
\IndexBottom
\ReadBegin{24}
\selectlanguage{german}
\SetBookLanguage{lie-tg-III-de}{lie-tg-III-en-S-}{German}{English}{Kapitel}{Abtheilung}{Satz}
\bookmark[level=0,dest=Lie-III-bilingual-lie-tg-III-de-S-I]{AI-transcribed German original}

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-de-S-I}]{Title}

\Folio{I}{Title}{lie-III-contents}{\PrintNumber{I}{I}}
\begin{center}
{\LARGE THEORIE}\\[1.2\baselineskip]
{\small DER}\\[1.2\baselineskip]
{\LARGE TRANSFORMATIONSGRUPPEN}\\[1.5\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.2\baselineskip]
{\large DRITTER UND LETZTER ABSCHNITT}\\[1.2\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.5\baselineskip]
{\normalsize UNTER MITWIRKUNG}\\[0.8\baselineskip]
{\footnotesize VON}\\[0.8\baselineskip]
{\normalsize \textsc{Prof.\ Dr.} FRIEDRICH ENGEL}\\[2\baselineskip]
{\small BEARBEITET}\\[0.8\baselineskip]
{\footnotesize VON}\\[0.8\baselineskip]
{\large\textbf{SOPHUS LIE,}}\\[0.4\baselineskip]
{\scriptsize PROFESSOR DER GEOMETRIE AN DER UNIVERSITÄT LEIPZIG.}\\[3\baselineskip]
{\normalsize LEIPZIG}\\[0.6\baselineskip]
{\footnotesize DRUCK UND VERLAG VON B. G. TEUBNER}\\[0.4\baselineskip]
{\small 1893}
\end{center}

\Folio{II}{Title}{lie-III-contents}{\PrintNumber{II}{II}}
\begin{center}
\rule{3cm}{0.4pt}\\[0.8\baselineskip]
{\footnotesize ALLE RECHTE,}\\[0.4\baselineskip]
{\footnotesize EINSCHLIESSLICH DES ÜBERSETZUNGSRECHTS, VORBEHALTEN.}\\[0.8\baselineskip]
\rule{3cm}{0.4pt}
\end{center}

\par\Needspace{20\baselineskip}
\Folio{III}{Dedication}{lie-III-contents}{\PrintNumber{III}{III}\,\PrintNumber{[IV]}{[IV]}}
\begin{center}
{\Large Widmung.}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

Die neuen Theorien, die in diesem Werke dargestellt sind, habe ich in den Jahren von 1869 bis 1884 entwickelt, wo mir die Liberalität meines
\begin{center}
\textbf{Geburtslandes Norwegen}
\end{center}
\noindent gestattete, ungestört meine volle Arbeitskraft der Wissenschaft zu widmen, die durch Abels Werke in \textit{Norwegens} wissenschaftlicher Literatur den ersten Platz erhalten hat.

Bei der Durchführung meiner Ideen im Einzelnen und bei ihrer systematischen Darstellung genoss ich seit 1884 in der grössten Ausdehnung die unermüdliche Unterstützung des \textsc{Professors}
\begin{center}
\textbf{Friedrich Engel}
\end{center}
\noindent meines ausgezeichneten Kollegen an der Universität \textit{Leipzig}.

Das in dieser Weise entstandene Werk widme ich \textit{Frankreichs}
\begin{center}
\textbf{École Normale Supérieure,}
\end{center}
\noindent deren unsterblicher Schüler Galois zuerst die Bedeutung des Begriffs \textit{discontinuirliche Gruppe} erkannte. Den hervorragenden Lehrern dieses Instituts, besonders den Herren G.~Darboux, E.~Picard und J.~Tannery verdanke ich es, dass die tüchtigsten jungen Mathematiker Frankreichs wetteifernd mit einer Reihe junger \textit{deutscher} Mathematiker meine Untersuchungen über \textit{continuirliche Gruppen}, über \textit{Geometrie} und über \textit{Differentialgleichungen} studiren und mit glänzendem Erfolge verwerthen.

\begin{flushright}
\textbf{Sophus Lie.}
\end{flushright}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-de-S-V}]{Preface}

\Folio{V}{Preface}{lie-III-contents}{\PrintNumber{V}{V}}
\begin{center}
{\large\textbf{Vorrede.}}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

Der vorliegende dritte Abschnitt bildet den Schluss des ganzen Werkes. Er zerfällt in sechs Abtheilungen, über deren Inhalt zunächst kurz berichtet werden möge.

In der \textit{ersten} Abtheilung werden alle endlichen continuirlichen Gruppen auf der Geraden und in der Ebene bestimmt und klassificirt, desgleichen alle projectiven Gruppen auf der Geraden und in der Ebene und endlich alle linearen homogenen Gruppen in drei Veränderlichen.

In der \textit{zweiten} Abtheilung werden die endlichen continuirlichen primitiven Gruppen des $R_3$ vollständig bestimmt. Unter den imprimitiven werden alle die aufgestellt, bei denen eine Schaar von $\infty^1$ Flächen invariant bleibt, die sich nicht in eine invariante Schaar von $\infty^2$ Curven zerlegen lässt, und alle die, bei denen eine Schaar von $\infty^2$ Curven invariant bleibt, die sich nicht in eine invariante Schaar von $\infty^1$ Flächen zusammenfassen lässt. Endlich wird die Bestimmung der übrigen imprimitiven Gruppen des $R_3$ skizzirt. Ich habe zwar schon 1878 alle Rechnungen, die zur Bestimmung dieser Gruppen erforderlich sind, durchgeführt, bis jetzt ist es mir aber noch nicht gelungen, diese Rechnungen so übersichtlich anzuordnen, dass mir ihre vollständige Veröffentlichung zweckmässig erschiene.

Die \textit{dritte} Abtheilung enthält die Bestimmung \textbf{aller} primitiven projectiven Gruppen des $R_3$, ausserdem wird in ihr die Bestimmung aller imprimitiven projectiven Gruppen des $R_3$ in der Hauptsache zum Abschlusse gebracht, wenn auch einzelne Rechnungen nicht ganz bis zu Ende durchgeführt werden. Von den speciellen Untersuchungen, die in dieser Abtheilung angestellt werden, nenne ich namentlich: die Bestimmung aller Curven und Flächen des $R_3$, die projective Gruppen mit mehr als zwei Parametern gestatten, und die Aufstellung aller Typen von Untergruppen der projectiven Gruppe eines Kegelschnitts und der projectiven Gruppe einer Fläche zweiten Grades.

Durch die Aufstellung aller Untergruppen der beiden zuletzt genannten Gruppen ist offenbar das Problem erledigt, alle Untergruppen der Gruppe der Euklidischen und der Gruppe der Nichteuklidischen
\Folio{VI}{Preface}{lie-III-contents}{\PrintNumber{VI}{VI}}Bewegungen im $R_3$ zu bestimmen. Bekanntlich hat Herr Camille Jordan bereits 1868 (s.~Ann.~di~mat. Ser.~2, Bd.~2, S.~167~ff.) alle \textit{reellen} continuirlichen und discontinuirlichen Untergruppen der Gruppe der Euklidischen Bewegungen des $R_3$ bestimmt. Er benutzt aber dabei eine ganz andre Methode und jedenfalls kommen bei ihm weder das Symbol $Xf$ noch die Gleichungen: $(X_i X_k) = \sum c_{iks} X_s f$ vor. Die Bestimmung \textit{aller} continuirlichen Gruppen von Euklidischen und Nichteuklidischen Bewegungen des $R_3$ ist erst von mir ausgeführt worden.

Ferner wird durch die Bestimmung aller projectiven Gruppen des $R_3$ auch die Aufgabe erledigt, alle Typen von Untergruppen der conformen Gruppe des $R_4$ zu bestimmen. Dieser Zusammenhang wird sogar bei der Bestimmung aller projectiven Gruppen des $R_3$, die eine Gerade invariant lassen, ausdrücklich verwerthet, es wird nämlich von dem Umstande Gebrauch gemacht, dass die projective Gruppe einer Geraden des $R_3$ mit der Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen des $R_4$ gleichzusammengesetzt ist. Derartige Sätze finden sich bei mir bereits 1871 (Ges.~d.~Wiss. zu Christiania u.~Math.~Ann. Bd.~5).

Endlich sind hiermit zugleich alle Untergruppen der grössten Berührungstransformationsgruppe des $R_3$ bestimmt, bei der Krümmungslinien in Krümmungslinien übergehen. Ich sehe mich veranlasst, ausdrücklich hervorzuheben, dass auch diese wichtigen gruppentheoretischen Untersuchungen schon in den Jahren 1870---71 anfangen. Von meiner Invariantentheorie der Berührungstransformationen ist ebenfalls bereits 1872 eine kurzgefasste Darstellung erschienen, in der alle Hauptresultate angegeben sind (Ges.~d.~Wiss. zu Christiania 1872).

\medskip
Derartige Bestimmungen von Gruppen, wie sie in den besprochenen ersten drei Abtheilungen durchgeführt sind, haben an und für sich schon einen hohen Werth; denn wie oft braucht man nicht alle Gruppen oder alle projectiven Gruppen eines Raumes, die gewisse Eigenschaften besitzen, und wie bequem ist es dann, die Gruppen, die man braucht, ohne Weiteres angeben zu können. Hier dienen diese Untersuchungen aber auch noch dazu, die allgemeinen Theorien des Abschnitts I anzuwenden und durch zahlreiche Beispiele zu erläutern. Allerdings wird bei der hier gewählten Art der Darstellung häufig darauf verzichtet, die einzelnen Ergebnisse mit möglichst elementaren Hülfsmitteln abzuleiten; es liegt aber einmal in dem ganzen Plane dieses Werkes, nicht vom Besondern zum Allgemeinen aufzusteigen, sondern umgekehrt so viel wie möglich das Besondre aus dem Allgemeinen abzuleiten.

\Folio{VII}{Preface}{lie-III-contents}{\PrintNumber{VII}{VII}}
Ferner haben hier wie auch sonst vielfach in diesem Werke die rein analytischen Entwicklungen im Allgemeinen ein hervorragendes \textit{geometrisches} Interesse. Ueberhaupt hoffe ich, dass meine Gruppentheorie sich für viele Zweige der Mathematik in immer wachsendem Masse fruchtbar erweisen und ihnen eine mehr oder weniger veränderte Gestalt geben wird. Ich denke dabei namentlich an die Geometrie, an die Theorie der Differentialgleichungen, an die Mechanik und endlich auch an die gewöhnliche \gesperrt{Cayley}sche Invariantentheorie.

Die Principien der Mechanik haben einen gruppentheoretischen Ursprung, die Integrationstheorien der Mechanik liefern eines der schönsten Beispiele zu meinen Theorien. Die Kinematik und ihre Sätze ordnen sich zum Theil als ganz specielle Fälle unter meine allgemeinen Sätze. Meine Untersuchungen über die geodätischen Curven und über das allgemeine Aequivalenzproblem in der Theorie der Differentialgleichungen zeigen, nach welchen Principien man die Mechanik erfolgreich behandeln kann. Die Mathematiker, die hieran angeknüpft haben, es sind die Herren \gesperrt{Painlevé}, \gesperrt{Staude} und \gesperrt{Stäckel}, werden zweifellos zu den schönsten Resultaten gelangen, sobald sie tiefer in meine allgemeinen Theorien eingedrungen sein werden. Selbst für die Optik und überhaupt die mathematische Physik erscheinen meine Ideen fruchtbar.

Die gewöhnliche \gesperrt{Cayley}sche Invariantentheorie wird, wie ich glaube, durch meine Theorien auf einfachere und allgemeinere Principien zurückgeführt und zugleich auf beliebige Gruppen ausgedehnt. Ich nenne hier nur meine oben erwähnten Untersuchungen über Curven und Flächen des $R_3$, die infinitesimale projective Transformationen gestatten. Diese Untersuchungen, die überhaupt \textit{zahlreiche Anwendungen} gestatten, haben besonders für die gewöhnliche Invariantentheorie ein hervorragendes Interesse.

Man unterscheidet da zwischen \textit{allgemeinen} und speciellen --- sagen wir \textit{singulären} Formen. Eine Form $n$-ten Grades $a_x^n$ in $m$ Veränderlichen ist dann und nur dann singulär, wenn die Mannigfaltigkeit des $R_{m-1}$, die durch die Gleichung: $a_x^n = 0$ dargestellt wird, eine infinitesimale projective Transformation des $R_{m-1}$ gestattet oder, was auf dasselbe hinauskommt, wenn die Form $a_x^n$ selbst eine lineare homogene infinitesimale Transformation gestattet. Es ist nun schwer zu verstehen, warum die Invariantentheoretiker nicht schon längst auch nur alle singulären quaternären Formen bestimmt haben, denn die Invariantentheorie dieser Formen ist doch eine andre als die der allgemeinen quaternären Formen. Vielleicht liegt das aber daran, dass die \Folio{VIII}{Preface}{lie-III-contents}{\PrintNumber{VIII}{VIII}}Invariantentheoretiker als reine Algebraiker eine gewisse Scheu vor dem Transcendenten gehabt haben.

Dieser Lücke in der Formentheorie\EDNote{fn1}{VIII}{*)}{Merkwürdigerweise wird diese Lücke vielfach gar nicht empfunden. Wenn übrigens Herr \gesperrt{Maurer} behauptet (Münchn. Ber. 1888, S. 104), Herr \gesperrt{Christoffel} habe streng bewiesen, dass für die Aequivalenz zweier algebraischer Formen durch lineare Substitution die Gleichheit ihrer absoluten Invarianten sowohl erforderlich als hinreichend sei, so ist zu bemerken, dass sich Herr \gesperrt{Christoffel} bei seinem Beweis ausdrücklich auf \textit{allgemeine} Formen beschränkt.} entspricht in der Krümmungstheorie eine ganz ähnliche Lücke. In der Krümmungstheorie ist bisher die Frage nach den Bedingungen für die Congruenz \textit{imaginärer} Flächen und Curven überhaupt noch gar nicht behandelt worden, zum Beispiel hat man.
für die Curven von der Länge Null im gewöhnlichen Raume noch nicht einmal die Begriffe entwickelt, die an Stelle der illusorisch werdenden Krümmungen eingeführt werden müssen. Alles das zeigt auf das Schlagendste, wie unvollständig die bisherige Invariantentheorie und die bisherige Krümmungstheorie vom gruppentheoretischen Standpunkte aus sind.

\medskip
Nach dieser Abschweifung wende ich mich wieder zur Fortsetzung der Inhaltsangabe.

Die \textit{vierte} Abtheilung behandelt eine Reihe ganz besonders wichtiger Kategorien von Gruppen. In dem ersten Kapitel der Abtheilung werden zum Beispiel alle Gruppen in möglichst wenig Veränderlichen aufgestellt, die entweder mit der allgemeinen projectiven oder mit der allgemeinen linearen oder mit der speciellen linearen Gruppe des $R_n$ gleichzusammengesetzt sind. In dem zweiten Kapitel werden die primitiven projectiven Gruppen des $R_n$ untersucht, die Verallgemeinerungen der primitiven projectiven Gruppen des $R_3$ sind, und es wird gezeigt, dass keine dieser Gruppen durch eine nichtprojective Punkttransformation des $R_n$ wieder in eine projective Gruppe übergeführt werden kann.

Schon im ersten Abschnitt sind alle endlichen continuirlichen Gruppen des $R_n$ bestimmt, die möglichst grosse Transitivität im Infinitesimalen besitzen, und es wird darauf auch eine Bestimmung aller endlichen continuirlichen Gruppen des $R_n$ gegründet, die möglichste Transitivität im Endlichen besitzen. Das damals über diese letzteren Gruppen angegebene Resultat ist richtig, aber es wird aus dem über die ersteren Gruppen bewiesenen Satze durch einen Gränzübergang abgeleitet, dessen Berechtigung keineswegs von vornherein klar ist. Theils die Wichtigkeit dieser Resultate, theils systematische Gründe
\Folio{IX}{Preface}{lie-III-contents}{\PrintNumber{IX}{IX}}liessen es daher richtig erscheinen, eine neue Begründung der betreffenden Sätze zu liefern, wobei gleichzeitig noch andre wichtige Sätze abgeleitet werden konnten. Diesem Zwecke ist das dritte Kapitel der Abtheilung gewidmet.

Das vierte und das fünfte Kapitel der Abtheilung handeln von den continuirlichen Gruppen des $R_n$ ($n > 2$), bei denen eine Differentialgleichung zweiten Grades von der Form:
\[
\sum_{i\nu}^{1 \ldots n} f_{i\nu}(x_1 \ldots x_n) dx_i dx_\nu = 0
\]
invariant bleibt und bei denen ausserdem in einem gewissen Sinne möglichst grosse freie Beweglichkeit im Infinitesimalen stattfindet. Ein \textit{specieller} Fall dieser Aufgabe ist schon von \gesperrt{Riemann} behandelt worden, denn \gesperrt{Riemann} sucht im Grunde alle derartigen Gruppen, bei denen nicht blos eine solche Gleichung sondern auch die quadratische Form: $\Sigma f_{i\nu} dx_i dx_\nu$ selbst invariant bleibt. \gesperrt{Riemann} findet die Gruppe der Euklidischen und die Gruppe der Nichteuklidischen Bewegungen im $R_n$, ich finde ausserdem die Gruppe der Aehnlichkeitstransformationen und die Gruppe der reciproken Radien. Diese meine Untersuchungen, die zuerst 1885 veröffentlicht sind, gehen also wesentlich weiter als die \gesperrt{Riemanns}, sie liefern aber zugleich eine neue Begründung der von \gesperrt{Riemann} ohne Beweis angegebenen Resultate, deren Richtigkeit zuerst von den Herren \gesperrt{Christoffel} und \gesperrt{Lipschitz} bestätigt worden ist. Herr \gesperrt{Killing}, der meine betreffende Arbeit von 1885 kennt, hat es passend gefunden, meine Behandlung des Problems ohne wesentliche Aenderung wiederzugeben.

Das letzte Kapitel dieser Abtheilung bespricht kurz, wie sich die Begriffe der Gruppentheorie für \textit{reelle analytische} Gruppen gestalten und inwieweit sich die allgemeinen Sätze der Theorie auf \textit{reelle nichtanalytische} Gruppen ausdehnen lassen. Die Theorie der reellen nichtanalytischen Gruppen wird durch den Satz beherrscht, dass jede \textit{transitive} reelle nichtanalytische Gruppe, bei der gewisse Differentialquotienten existiren, durch eine reelle Transformation in eine reelle analytische Gruppe überführbar ist. Ich habe diesen Satz bereits 1888 veröffentlicht (Leipz. Ber. 1888, S. 17) und habe später (ebd. 1890, S. 360 ff.) auch die Hülfsmittel, die zum Beweise dieses Satzes genügen, angedeutet. Erwähnen will ich noch, dass in dem in Rede stehenden Kapitel gezeigt wird, wie sich die oben besprochene Theorie der Gruppen, die eine Differentialgleichung zweiten Grades invariant lassen, gestaltet, wenn man sich auf reelle Gruppen beschränkt.

\Folio{X}{Preface}{lie-III-contents}{\PrintNumber{X}{X}}
Die \textit{fünfte} Abtheilung beschäftigt sich mit den Grundlagen der Geometrie.

In den Untersuchungen über die Grundlagen der Geometrie spielen neben \gesperrt{Euklid}, der immer die erste Stelle behaupten wird, besonders die Namen \gesperrt{Lobatschewski} und \gesperrt{Riemann} eine grosse Rolle, vor allen Dingen aber der Name \gesperrt{Riemann}. Zwischen \gesperrt{Lobatschewski} und \gesperrt{Riemann} besteht jedoch ein wesentlicher Unterschied. Während \gesperrt{Lobatschewski} nur das Werk \gesperrt{Euklids} fortsetzen und gewissermassen ein zweiter \gesperrt{Euklid} sein wollte, schlug \gesperrt{Riemann} einen ganz andern Weg ein, indem er den Raum als Zahlenmannigfaltigkeit auffasste und auf diese Zahlenmannigfaltigkeit die ganze Analysis anwendete.

Für \gesperrt{Euklid} existirt der allgemeine Zahlbegriff, also namentlich die irrationale Zahl nicht von vornherein. Bei ihm hat die Geometrie mehrere Stufen, deren erste jedenfalls vom Parallelenaxiom und von dem allgemeinen Grössenbegriff unabhängig ist.

Auf dieser ersten Stufe setzt \gesperrt{Euklid} gewisse Begriffe wie Raum, Fläche, Curve, Punkt, Gerade, Ebene und gewisse Eigenschaften dieser Begriffe voraus. Ferner postulirt er u. A. den Begriff Bewegung und die Begriffe: Entfernung und Winkel, also gewisse Invarianten der Bewegungen. Diese Begriffe und ihre Eigenschaften, die er postulirt, reichen zum Aufbau der ersten Stufe seiner Geometrie aus. Nunmehr erst führt er das Parallelenaxiom ein und zieht die Folgerungen, die sich daraus ergeben. Endlich führt er den allgemeinen Grössenbegriff ein und zwar ist zu bemerken, dass seine Einführung der Grössenbegriffe: Flächenraum und Bogenlänge im Grunde auf gewissen Axiomen beruht.

\gesperrt{Euklids} Nachfolger versuchten während einer langen Reihe von Jahrhunderten das System \gesperrt{Euklids} zu verbessern, namentlich das Parallelenaxiom zu vermeiden. Nicht ohne Interesse sind insbesondere gewisse Untersuchungen, die im vorigen Jahrhundert angestellt worden sind und die man erst in neuester Zeit wieder entdeckt hat. Mehrere Mathematiker, so der von Herrn \gesperrt{Beltrami} entdeckte \gesperrt{Saccheri} (1733) und andrerseits \gesperrt{Lambert} in einer von Herrn \gesperrt{Stäckel} entdeckten Arbeit\EDNote{fn2}{X}{*)}{Leipziger Magazin für reine und angewandte Mathematik Bd. I, 1786. Die \gesperrt{Lambert}sche Arbeit, die nach \gesperrt{Lamberts} Tode von \gesperrt{Bernoulli} herausgegeben worden ist, ist schon im September 1766 aufgesetzt.} hatten erkannt, dass von vornherein drei Möglichkeiten denkbar sind. Errichtet man auf einer Geraden in den beiden Punkten
\Folio{XI}{Preface}{lie-III-contents}{\PrintNumber{XI}{XI}}$A$ und $B$ zwei gleich lange Lothe $AC$ und $BD$ nach derselben Seite hin, so hat man zwischen den drei Hypothesen:
\[
CD \gtreqless AB
\]
die Wahl. Man versuchte nun aus jeder dieser drei Hypothesen die Consequenzen zu ziehen. Insbesondere folgert \gesperrt{Lambert} aus der ersten und der dritten Hypothese, dass der Unterschied zwischen der Winkelsumme eines Dreiecks und zwischen zwei Rechten proportional dem Flächeninhalte des Dreiecks sei, und er hebt ausdrücklich hervor, dass man, sobald die erste Hypothese angenommen werde, für jede Strecke ein absolutes Mass habe und dass es dann keine ähnlichen Figuren mehr gebe. \gesperrt{Lambert} fügt noch hinzu, dass die dritte Hypothese auf der Kugel verwirklicht sei, und spricht sogar die Vermuthung aus, dass die erste Hypothese bei einer imaginären Kugelfläche vorkomme.

Obgleich nun hiernach \gesperrt{Lambert} im Grunde bereits die \gesperrt{Riemann}sche Geometrie auf der Ebene besass\EDNote{fn3}{XI}{*)}{Hierdurch erledigt sich die auf S. 394 gemachte Bemerkung, die geschrieben ist, bevor wir mit der \gesperrt{Lambert}schen Arbeit bekannt waren.}, so kommt er schliesslich durch Ueberlegungen, deren Unzulänglichkeit schon \gesperrt{Hindenburg} erkannt hat, zu dem Ergebnisse, dass nur die Hypothese: $CD = AB$ zulässig sei.

\gesperrt{Lobatschewski} war, wie es scheint, der erste, der kühn \textit{behauptete}, dass die Hypothese: $CD > AB$ zu einer vernünftigen, in sich abgeschlossenen Geometrie führe und zwar nicht blos in der Ebene sondern auch im gewöhnlichen Raume. Ob jedoch \gesperrt{Lobatschewski} einen fehlerfreien Beweis für diese Behauptung geliefert hat, das wage ich nicht zu entscheiden, dazu kenne ich die \gesperrt{Lobatschewski}schen Untersuchungen nicht genau genug, zumal diese Untersuchungen nur zum Theil in deutscher oder französischer Sprache veröffentlicht sind. Jedenfalls ist aber seine Nichteuklidische Geometrie richtig, das haben die späteren Untersuchungen von \gesperrt{Riemann} und von Herrn \gesperrt{Beltrami} gezeigt, aus denen z. B. hervorgeht, dass die \gesperrt{Lobatschewski}sche Geometrie der Ebene auf gewissen Mannigfaltigkeiten des Euklidischen Raumes verwirklicht ist.

\gesperrt{Riemann} fasst den Raum als eine Zahlenmannigfaltigkeit auf, was übrigens \gesperrt{Grassmann} im Grunde schon 1844 gethan hatte, er setzt aber ausserdem noch die ganze Analysis als bekannt voraus. Er betrachtet, wenn auch nur implicite, Transformationen dieser Mannigfaltigkeit und fordert, dass bei diesen Transformationen eine beständig positive quadratische Form der Differentiale invariant bleibe. \Folio{XII}{Preface}{lie-III-contents}{\PrintNumber{XII}{XII}}Ausgehend von derartigen, allerdings nicht scharf formulirten Axiomen gelangt er zum Begriff der geodätischen Linie und wird durch eine äusserst geniale Anwendung der \gesperrt{Gauss}schen Theorie des Krümmungsmasses auf drei verschiedene Geometrien geführt, nämlich auf die Euklidische, auf die, die man gewöhnlich als die \gesperrt{Lobatschewski}sche bezeichnet und auf eine dritte, der man den Namen \gesperrt{Riemann}sche Geometrie gegeben hat.

\gesperrt{Riemanns} geniales Gebände
liegt nur in einer ziemlich knappen Skizze vor und enthält in dieser Form nicht blos Lücken sondern auch andre Mängel. Er hat aber jedenfalls gezeigt, dass es für $n > 1$ immer $n$-fach ausgedehnte Mannigfaltigkeiten giebt, die im \gesperrt{Riemann}schen Sinne constantes Krümmungsmass besitzen und deren Krümmungsmass einen beliebigen positiven oder negativen Werth hat. Er hat auch bemerkt, dass die Existenz von $n$-fach ausgedehnten Mannigfaltigkeiten mit constantem positivem \gesperrt{Riemann}schem Krümmungsmasse durch die Kugel des $(n + 1)$-fach ausgedehnten Euklidischen Raumes von vornherein sicher gestellt ist.

Ein einfaches Bild einer Mannigfaltigkeit mit constantem negativem \gesperrt{Riemann}schem Krümmungsmasse hat Herr \gesperrt{Beltrami} gegeben, indem er zeigte, dass für $n = 3$ eine solche Mannigfaltigkeit auf das Innere einer reellen nichtgeradlinigen Fläche zweiten Grades im $R_3$ abgebildet werden kann. In dieser Verbindung erinnere ich überdies noch an die \gesperrt{Cayley}sche projective Massbestimmung. Soweit ich es übersehe, liegt das Verdienst der damit zusammenhängenden Untersuchungen des Herrn \gesperrt{F. Klein}
über Nichteuklidische Geometrie wesentlich darin, dass in ihnen die Resultate seiner Vorgänger \textit{popularisirt} werden. \gesperrt{Klein} verwerthet dabei die von mir herrührenden Begriffe infinitesimale Transformation und eingliedrige Gruppe.

\gesperrt{Riemann} fasst, wenn auch nur \textit{implicite}, die Bewegungen des Raumes als Transformationen auf, die eine Gruppe bilden, und versucht, so können wir es ausdrücken, diese Gruppe durch einfache Eigenschaften zu charakterisiren. Herr v. \gesperrt{Helmholtz} hat versucht, in dieser Richtung weiter zu gehen, man kann aber leider nicht sagen, dass dieser sein Versuch, der allerdings viel Interesse hat, gelungen sei, denn seine mathematischen Betrachtungen beruhen auf falschen Voraussetzungen. Wenn ich nicht irre, ist es mir gelungen, das von \gesperrt{Riemann} implicite gestellte und von Herrn v. \gesperrt{Helmholtz} behandelte, aber nicht erledigte Problem vollständig zu erledigen. Das Nähere wird man in den Kapiteln 21, 22 und 23 finden.

In den Untersuchungen über die Grundlagen der Geometrie, die von den Herren v. \gesperrt{Helmholtz}, de \gesperrt{Tilly}, \gesperrt{F. Klein}, \gesperrt{Lindemann}
\Folio{XIII}{Preface}{lie-III-contents}{\PrintNumber{XIII}{XIII}}und Killing angestellt worden sind, finden sich eine Reihe von groben Fehlern, die im letzten Grunde darauf beruhen, dass die Verfasser dieser Untersuchungen entweder gar keine oder nur sehr mangelhafte gruppentheoretische Kenntnisse besassen. Da diese Fehler zum Theile recht lehrreich sind, wird in der Abtheilung über die Grundlagen der Geometrie ausführlich auf sie eingegangen. Was insbesondre Herrn Lindemann anbetrifft, so vergleiche man noch den Schluss von \S~146. Allerdings wird die Beurtheilung aller dieser Arbeiten durch den Mangel an Präcision des Ausdrucks, der sich in ihnen bemerklich macht, sehr erschwert.

\medskip
Die \textit{sechste} und letzte Abtheilung enthält eine Anzahl äusserst wichtiger allgemeiner Untersuchungen über endliche continuirliche Gruppen.

Kapitel 25 beschäftigt sich mit den Fundamentalsätzen der Gruppentheorie. Es handelt sich dabei darum, die diesen Sätzen und ihren Beweisen zu Grunde liegenden Gedanken schärfer hervortreten zu lassen; ausserdem werden noch ähnliche allgemeine Sätze aufgestellt, die geeignet sind, auf die Grundbegriffe und die grundlegenden Sätze neues Licht zu werfen. Dabei wird auch der Versuch berührt, der von andrer Seite gemacht worden ist, eine neue und einfachere Begründung meiner Fundamentalsätze zu liefern.

Ich kann nicht anerkennen, dass Herr Schur eine wirklich einfachere Begründung meiner Fundamentalsätze geliefert hat. Abgesehen davon, dass Herr Schur sich von vornherein auf einen viel specielleren Standpunkt stellt als ich, beruhen auch die Vereinfachungen, die er an einigen Stellen anscheinend erreicht, darauf, dass er nur gewisse Theile meiner betreffenden Sätze beweist; auf diese Weise lassen sich natürlich fast immer Abkürzungen der Beweise erzielen. Hiermit beabsichtige ich aber keineswegs zu leugnen, dass auch diese Untersuchungen des Herrn Schur ihren Werth haben, ganz abgesehen von den wirklich neuen Resultaten, die Herr Schur sonst gefunden hat und die hierbei gar nicht in Frage kommen. In allen Schurschen Arbeiten über Gruppentheorie findet man Gewissenhaftigkeit und Ernst, Eigenschaften, die man leider in zu vielen Arbeiten vermisst, die doch mit grossen Ansprüchen hervortreten.

\medskip
Das 26. Kapitel zeigt, wie man eine $r$-gliedrige Gruppe mit bekannten endlichen Gleichungen auf die kanonische Form bringen kann, die durch die infinitesimalen Transformationen der Gruppe bestimmt
\Folio{XIV}{Preface}{lie-III-contents}{\PrintNumber{XIV}{XIV}}ist; es stellt sich heraus, dass dazu an Integrationen höchstens Quadraturen erforderlich sind.

In Kapitel 27 wird das Problem, alle $r$-gliedrigen transitiven Gruppen von gegebener Zusammensetzung zu bestimmen, von Neuem aufgenommen und die in Abschn.~I gegebene Erledigung dieses Problems wird vervollständigt. Es wird gezeigt, dass die Integrationen, die nach Abschn.~I zur Erledigung des Problems erforderlich waren, im ungünstigsten Falle auf Quadraturen hinauskommen.

Kapitel 28 handelt über die Theorie der Zusammensetzung. Diese äusserst wichtige Theorie bildet eigentlich den Ausgangspunkt meiner allgemeinen Untersuchungen über endliche continuirliche Gruppen und ich habe auch eine grosse Anzahl wichtiger Ergebnisse über die Theorie der Zusammensetzung erhalten. Diese Ergebnisse, die namentlich für die Anwendung der Gruppentheorie von der grössten Bedeutung sind, werden in Kapitel 28 ziemlich vollständig dargestellt. Ueber die wesentlich weitergehenden Resultate, die in neuerer Zeit von andrer Seite erreicht worden sind, wird im Schlusskapitel ziemlich ausführlich berichtet.

\medskip
Meine Untersuchungen über Transformationsgruppen waren schon 1884 zum Abschluss gebracht und sind später nur noch in Einzelheiten vervollständigt worden.

Seit 1884 sind nun eine Reihe gruppentheoretischer Untersuchungen auch von andrer Seite ausgeführt worden. Verschiedene von diesen Arbeiten haben einen \textit{rein gruppentheoretischen} Charakter und zwar sind diese, soweit sie sich auf \textit{endliche} continuirliche Gruppen beziehen, meistens von deutschen Forschern ausgeführt worden. Ich nenne hier: Engel, Killing, Study, Schur, Scheffers, Maurer, ferner Page (Amerikaner), Werner, Umlauf und Knothe und von Franzosen: de Tannenberg, Tresse und Cartan. Diese Arbeiten werden in Kapitel 29 kurz besprochen. Andre Arbeiten von Engel und Żorawski einerseits und von Picard und Tresse andrerseits beschäftigen sich mit unendlichen continuirlichen Gruppen, sie können deshalb in diesem Werke nicht näher besprochen werden.

Noch andre, zum Theil ausserordentlich wichtige Arbeiten wenden die Theorie der \textit{endlichen} continuirlichen Gruppen auf Differentialgleichungen an. Hier stehen die Herren Picard und Vessiot in erster Linie, ihnen folgen Appell, Painlevé und viele andre Franzosen. Alle diese Arbeiten ebenso wie die eben erwähnten über unendliche Gruppen können aber erst in dem besondern Werke berücksichtigt werden, das ich, wieder mit Engels Unterstützung, über \Folio{XV}{Preface}{lie-III-contents}{\PrintNumber{XV}{XV}}Differentialinvarianten, unendliche Gruppen und Integrationstheorie abzufassen gedenke.

Noch weniger kann natürlich auf die zahlreichen aber meistens trivialen Arbeiten eingegangen werden, in denen seit 1885 nach Sylvesters Vorgang Differentialinvarianten für eine Anzahl specieller Gruppen aufgestellt worden sind.

Den Schluss des Werkes bildet ein Sachregister zu allen drei Abschnitten, das Herr Prof.~Engel bearbeitet hat.

\medskip
Bei dem Abschlusse eines so umfangreichen Werkes, wie es das vorliegende ist, fühle ich das Bedürfniss noch einmal in grossen Zügen die Gesichtspunkte zu kennzeichnen, die bei meinem ganzen wissenschaftlichen Wirken massgebend gewesen sind, und einige Perspectiven für die Zukunft zu eröffnen.

Der Begriff der \textit{Transformation} ist aus der Geometrie hervorgegangen. Die \textit{Projection} ist die älteste Transformation, sie tritt schon bei den alten Griechen auf, wurde aber systematisch zuerst von dem grossen Geometer Poncelet verwerthet; erst später bemächtigte sich ihrer die Analysis und schuf die Theorie der \textit{projectiven} und der \textit{linearen homogenen Transformationen}. Auch die \textit{Transformation durch reciproke Radien} tritt zuerst bei den Geometern auf, obwohl allerdings ein Physiker, W.~Thomson der erste war, der ihre grosse Wichtigkeit erkannt hat. Die Geometrie hat ferner das Princip der Dualität und die Lehre von der Transformation durch reciproke Polaren entwickelt; schon Legendre benutzte diese Transformation in der Theorie der \textit{Minimalflächen}, Poncelet und Gergonne zeigten ihre ausserordentliche Tragweite, während Plücker die dieser Transformation zu Grunde liegende Idee in ihrer wahren Allgemeinheit entwickelte und folgerichtig durchführte.

Auch mir ist die Bedeutung des Begriffs der \textit{Transformation} zuerst in der \textit{Geometrie} klar geworden. Indem ich Plückers Ideen über Wechsel des Raumelements weiter verfolgte, gelangte ich schon 1868 zu dem allgemeinen Begriffe der Berührungstransformation\EDNote{fn4}{XV}{*)}{Ampères und Jacobis schöne Vorarbeiten waren mir damals noch unbekannt; aber Ampère betrachtet nur eine specielle Klasse von Berührungstransformationen und Jacobis allgemeine Definition ist unrichtig.}. Dieser Begriff führte mich unter Anderm zu einem merkwürdigen Zusammenhang zwischen projectiver und metrischer Geometrie; es zeigte sich, dass die Untersuchung solcher Beziehungen, \textit{die bei projectiven Transformationen ungeändert bleiben}, gleichbedeutend ist mit der \Folio{XVI}{Preface}{lie-III-contents}{\PrintNumber{XVI}{XVI}}Untersuchung der Beziehungen, \textit{die bei einer gewissen Kategorie von Berührungstransformationen invariant bleiben}, einer Kategorie, die die metrische Geometrie beherrscht\EDNote{fn5}{XVI}{*)}{Diese Ideen habe ich bereits 1871 deutlich ausgesprochen (Ges.\ d.\ Wiss.\ zu Christiania).}.

Sehr bald erkannte ich auch die hohe Bedeutung, \textit{die der Begriff der Transformation für die Analysis hat}. Ich bemerkte (1870---71), dass die bisherigen klassischen Integrationstheorien sich immer auf solche Differentialgleichungen beziehen, die gewisse bekannte Gruppen von Transformationen gestatten. Im Frühling 1872 fand ich, dass sich die Theorie der partiellen Differentialgleichungen erster Ordnung als eine Transformationstheorie auffassen lässt, mein Ausgangspunkt dabei war die Einführung des Begriffs der \textit{infinitesimalen Berührungstransformation}. In demselben Jahre 1872 entwickelte ich eine vollständige Invariantentheorie der unendlichen Gruppe aller Berührungstransformationen und löste das Aequivalenzproblem für Ausdrücke \textit{erster} Ordnung gegenüber dieser Gruppe vollständig. Ich beschränkte mich aber nicht auf diese Gruppe sondern behandelte schon 1872---73 gewisse von ihren unendlichen Untergruppen --- meine Functionengruppen --- und entwickelte für jede derartige Gruppe eine vollständige Invariantentheorie.

Andrerseits entwickelte ich in den Jahren 1870---74 den Begriff der \textit{endlichen continuirlichen Gruppe} und erkannte seine weitreichende Bedeutung für die Geometrie und für die Theorie der Differentialgleichungen. Schon 1870---72 verwerthete ich die endlichen continuirlichen Gruppen für die Integrationstheorie und bereits 1872 deutete ich eine Invariantentheorie \textit{der unendlichen Gruppe aller Punkttransformationen} an.

So traten für mich die Begriffe \textit{Transformation} und \textit{Transformationsgruppe} immer mehr in den Vordergrund und ich entwickelte nach und nach eine allgemeine \textit{Transformationstheorie}\EDNote{fn6}{XVI}{**)}{Cartesius deutete zuerst die \textit{Gleichung:} $y = f(x)$ als eine Curve (und die Gleichung: $z = f(x, y)$ als eine Fläche). Die neuere Mathematik deutet ein \textit{Gleichungensystem} wie zum Beispiel dieses: $x_1 = f(x,\allowbreak{} y),\ y_1 = \varphi(x,\allowbreak{} y)$ als eine Transformation. Die Functionentheorie betrachtet die Gleichung: $x_1 + iy_1 = f(x + iy)$ als Bestimmungsgleichung einer conformen Transformation. Die Untersuchung \textit{der Transformationen an sich} ist daher ein Schritt analog dem Schritte, den Cartesius that, als er den Coordinatenbegriff einführte.}.

F.~Klein, dem ich im Laufe dieser Jahre alle diese meine Ideen mittheilte, wurde dadurch veranlasst, ähnliche Gesichtspunkte für die \textit{discontinuirlichen} Gruppen zu entwickeln. In seinem Erlanger Programm, wo er über seine und über meine Ideen berichtet, spricht er überdies
\Folio{XVII}{Preface}{lie-III-contents}{\PrintNumber{XVII}{XVII}}noch von Gruppen, die nach meiner Terminologie weder continuirlich noch discontinuirlich sind, zum Beispiel spricht er von der Gruppe aller Cremonaschen Transformationen und von der Gruppe der Verzerrungen. Dass ein Wesensunterschied zwischen diesen Arten von Gruppen und den von mir sogenannten continuirlichen Gruppen besteht, \textit{dass sich nämlich meine continuirlichen Gruppen durch Differentialgleichungen definiren lassen, während das bei jenen Gruppen nicht der Fall ist}, das war ihm offenbar vollständig entgangen. Auch von dem so wichtigen Begriffe der Differentialinvariante findet sich in dem Kleinschen Programme fast keine Spur. Klein hat an diesem Begriffe, auf den sich erst eine \textit{allgemeine} Invariantentheorie begründen lässt, keinen Antheil, und er hat erst von mir gelernt, dass jede durch Differentialgleichungen definirte Gruppe Differentialinvarianten bestimmt, die durch Integration von vollständigen Systemen gefunden werden können.

Ich sehe mich hier zu diesen Auseinandersetzungen veranlasst, weil Kleins Schüler und Freunde wiederholt das gegenseitige Verhältniss zwischen Kleins und meinen Arbeiten falsch dargestellt haben und weil andrerseits einige Bemerkungen, mit denen Klein die Neudrucke seines interessanten Programms in bis jetzt vier verschiedenen Zeitschriften\EDNote{fn7}{XVII}{*)}{Annali di matem.; Annales de l'École Normale; Math.\ Ann.; Bulletin of the New York math.\ society.} begleitet hat, unrichtig aufgefasst werden könnten. Ich bin kein Schüler von Klein, das Umgekehrte ist auch nicht der Fall, wenn es auch vielleicht der Wahrheit näher käme.

Indem ich alles das hier zur Sprache bringe, denke ich selbstverständlich nicht daran, an Kleins originaler Production innerhalb der Theorie der algebraischen Gleichungen und der Functionentheorie Kritik zu üben. Ich schätze Kleins Talente hoch, und werde nie die Theilnahme vergessen, mit der er von jeher meine wissenschaftlichen Bestrebungen begleitet hat, aber ich glaube, dass er z.~B. nicht genug zwischen Induction und Beweis, zwischen der Einführung eines Begriffs und seiner Verwerthung unterscheidet.

\medskip
Das vorliegende Werk liefert eine rein abstracte Theorie der endlichen continuirlichen Gruppen. Später sollen zwei andre Werke folgen, in denen mehr die Anwendungen der Gruppentheorie in den Vordergrund treten werden. Das eine dieser Werke, das ich wieder mit der Unterstützung von Prof.~Engel zu bearbeiten gedenke, wird eine selbständige Theorie der Differentialinvarianten geben und darauf
\Folio{XVIII}{Preface}{lie-III-contents}{\PrintNumber{XVIII}{XVIII}}die Theorie der unendlichen continuirlichen Gruppen begründen. Auf diesem Wege wird sich zu gleicher Zeit eine \textit{neue} Begründung der Theorie der endlichen continuirlichen Gruppen ergeben. Ausserdem soll dieses Werk aber noch die Anwendung der Gruppentheorie auf die Integration der Differentialgleichungen enthalten. Das zweite Werk, bei dessen Abfassung mich Herr Dr.~Scheffers unterstützen wird, soll der Geometrie gewidmet sein. Ich gedenke darin eine ausführliche Darstellung meiner sämmtlichen geometrischen Untersuchungen zu geben, die sich ebenfalls vielfach auf Gruppentheorie, auf die Theorie der Berührungstransformationen und auf Differentialgleichungen beziehen.

Hier will ich nur kurz die Gesichtspunkte angeben, die bei der Abfassung des ersten der beiden geplanten Werke massgebend sein werden.

Zuerst soll in diesem Werke die Theorie der Differentialinvarianten vollständig entwickelt werden, das heisst also die allgemeine Invariantentheorie beliebiger continuirlicher Gruppen.

Derartige Invariantentheorien sind im Laufe der Zeit schon eine ganze Reihe entwickelt worden.

Die Euler-Mongesche Krümmungstheorie ist nichts andres als eine Theorie der Differentialinvarianten bei der Gruppe aller \textit{Bewegungen}. Diese Auffassung, die von mir herrührt, tritt wohl erst in meinen Arbeiten aus dem Jahre 1883 hervor. Bald darauf, 1884 zeigte ich auch, dass die Gauss-Mindingsche Deformationstheorie die Invariantentheorie einer gewissen unendlichen continuirlichen Gruppe ist. Es sind das wohl die beiden ersten Invariantentheorien continuirlicher Gruppen\EDNote{fn8}{XVIII}{*)}{Für discontinuirliche Gruppen sind zwei Invariantentheorien entwickelt worden, die eine in der Theorie der algebraischen Gleichungen von Lagrange und Galois, die andre in der Zahlentheorie von Gauss und seinen Nachfolgern.}.

Die dritte Invariantentheorie ist die der linearen Gruppe, die von Cayley begründet worden ist, nachdem sie durch Arbeiten von Cauchy, Jacobi, Eisenstein, Hesse und Boole vorbereitet war. Auch in ihr spielen Differentialinvarianten ein Rolle, denn alle die Differentiationsoperationen, durch die man zum Beispiel aus Invarianten neue Invarianten erhält, sind nichts andres als Differentialinvarianten gegenüber gewissen Gruppen, die in sehr einfacher Weise aus der linearen homogenen Gruppe gebildet werden können.

Die Untersuchungen von Riemann und die daran anknüpfenden von Christoffel und Lipschitz (1870) sind eine Ausdehnung der Gauss-Mindingschen Invariantentheorie auf $n$ Dimensionen.

Die vierte Invariantentheorie ist meine 1870---1874 veröffentlichte
\Folio{XIX}{Preface}{lie-III-contents}{\PrintNumber{XIX}{XIX}}Invariantentheorie der unendlichen Gruppe aller Berührungstransformationen und gewisser in ihr enthaltener unendlicher Untergruppen.

Die fünfte ist die Invariantentheorie der unendlichen Gruppen aller Punkttransformationen, die ich in den Jahren 1872---1878 skizzirte. Ich denke dabei hauptsächlich an meine Theorie der Aehnlichkeit endlicher continuirlicher Gruppen und an meine Integrationstheorie eines vollständigen Systems mit bekannten infinitesimalen Transformationen.

In den Jahren 1879---83 entwickelten \gesperrt{Laguerre} und \gesperrt{Halphen}\EDNote{fn9}{XIX}{*)}{\gesperrt{Halphen} hat den Versuch gemacht, einen Gruppenbegriff aufzustellen, der von dem meinigen verschieden ist, sein Gruppenbegriff ist aber trivial und hat auch noch nirgends Anwendung gefunden. --- Schon in den Jahren 1870---74 lenkte ich wiederholt die Aufmerksamkeit auf Differentialgleichungen, die Gruppen gestatten, und entwickelte unter Anderm eine Reihe von fundamentalen Sätzen über \textit{die Differentialgleichungen, die bei einer endlichen continuirlichen Gruppe der Ebene invariant bleiben.} Hieran schliessen sich als \textit{Ausführungen} für specielle Gruppen die Untersuchungen \gesperrt{Halphens} über die Differentialinvarianten der projectiven Gruppe.} eine äusserst wichtige Theorie der gewöhnlichen linearen Differentialgleichungen, die sich als die Invariantentheorie einer gewissen unendlichen Gruppe auffassen lässt, die sechste in der Reihe.

Endlich habe ich in den Jahren 1883---84 eine allgemeine Invariantentheorie für alle Gruppen entwickelt, die sich durch Differentialgleichungen definiren lassen. Ich habe bei dieser Gelegenheit auch gezeigt, dass der Begriff \textit{Differentialparameter}, den \gesperrt{Lamé} und \gesperrt{Beltrami} in speciellen Fällen eingeführt hatten, \textit{auf alle continuirlichen Gruppen ausgedehnt werden kann} und dass jeder Differentialparameter eine Differentialinvariante einer gewissen erweiterten Gruppe ist.

Es ist klar, dass diese meine Invariantentheorie aller continuirlichen Gruppen alle vorher besprochenen Invariantentheorien umfasst. Es wird sich daher in dem geplanten Werke darum handeln, diese Theorie vollständig und in grösster Allgemeinheit zu entwickeln. In Verbindung damit wird zugleich eine umfassende Theorie aller continuirlichen Gruppen gegeben werden, die sich durch Differentialgleichungen definiren lassen, eine Theorie, bei der die endlichen und die unendlichen continuirlichen Gruppen als wesentlich gleichberechtigt erscheinen. Daran wird sich anschliessen eine vollständige Erledigung des Aequivalenzproblems für alle diese continuirlichen Gruppen.

\medskip
Es bleibt mir jetzt noch zu zeigen, in welchem Sinne die Theorie der Differentialgleichungen in dem geplanten Werke behandelt werden soll.

\Folio{XX}{Preface}{lie-III-contents}{\PrintNumber{XX}{XX}}
Hauptaufgabe der Mathematik ist, unbekannte Dinge aus bekannten Eigenschaften zu bestimmen. Diese Eigenschaften sind \textit{meistens} durch Gleichungen ausdrückbar, in denen entweder nur die unbekannten Grössen selbst oder auch ihre Differentialquotienten vorkommen.

Im ersten Falle hat man das Problem der Auflösung der Gleichungen, unter Anderm der Auflösung einer \textit{algebraischen} Gleichung mit einer Unbekannten. Im zweiten Falle hat man das Problem der Integration von Differentialgleichungen.

\gesperrt{Galois} war der erste, der vollkommen klar erkannte, wie ausserordentlich wichtig die Begriffe \textit{Substitutionengruppe} und \textit{Invariante einer discontinuirlichen Gruppe} für die Behandlung von Problemen jener ersten Art sind. Die Bedeutung des Begriffs \textit{continuirliche Gruppe} für die Lehre von den Differentialgleichungen und den Zusammenhang dieses Begriffs mit den Begriffen: \textit{Invariante}, \textit{Differentialinvariante} und \textit{Differentialparameter} habe ich entdeckt.

Die Lehre von den Differentialgleichungen stützt sich in erster Linie auf die Functionentheorie. Diese liefert die Beweise für die Existenz der Lösungen und untersucht die einfachsten Abhängigkeiten, die durch Differentialgleichungen definirt sind, zum Beispiel untersucht sie die Functionen, die durch Integrale über algebraische Functionen und durch die Umkehrung dieser Integrale entstehen.

Auf diese Weise gelangt man zu Functionenklassen. Will man nun etwa eine gewöhnliche Differentialgleichung $n$-ter Ordnung zwischen $x$ und $y$ integriren, so kann man fragen, ob $y$ als Function von $x$ einer der so gewonnenen Functionenklassen angehört. Das ist die rein functionentheoretische Behandlungsweise. Man kann aber auch fragen, ob es möglich ist, an Stelle von $x$ und $y$ solche neue Veränderliche $x$ und $y$ einzuführen, dass die vorgelegte Differentialgleichung eine Form erhält, die man mit Hülfe bekannter Functionenklassen integriren kann. Diese Frage ist es, die bei meinen Untersuchungen über Differentialgleichungen bestimmend gewesen ist.

Zum Beispiel beruht für mich die Integrationstheorie einer partiellen Differentialgleichung erster Ordnung:
\[
f(z, x_1 \ldots x_n, p_1 \ldots p_n) = 0
\]
einfach auf dem Satze, dass jede solche Gleichung durch eine Berührungstransformation die Gestalt: $p_1 = 0$ erhalten kann.

Ferner bemerkte ich, dass \gesperrt{Monges} ursprüngliche Integrationstheorie der partiellen Differentialgleichungen zweiter Ordnung nur bei solchen Gleichungen zum Ziele führt, die sich durch eine Berührungstransformation entweder auf die Form: $r = 0$ oder auf die Form: $s = 0$ bringen lassen. Auf diese Bemerkung gründete ich neue schöne
\Folio{XXI}{Preface}{lie-III-contents}{\PrintNumber{XXI}{XXI}}Integrationstheorien, indem ich zuerst fragte, ob die vorgelegte Gleichung etwa die Form: $s = 0$ erhalten konnte; war das möglich, so war es vortheilhaft, die betreffende Transformation aufzusuchen.

So muss man nun überhaupt zum Beispiel in der Lehre von den partiellen Differentialgleichungen zweiter Ordnung erstens nach integrabeln Formen suchen und zweitens die Kriterien bestimmen, an denen man erkennen kann, ob vorgelegte Differentialgleichungen auf integrable Formen zurückführbar sind, und endlich drittens, wenn sie es sind, allgemeine Methoden für diese Zurückführung entwickeln.

Bei der \textit{Aufsuchung der besprochenen Kriterien}, die nebenbei bemerkt durch die Theorie der Differentialinvarianten geliefert werden, handelt es sich in erster Linie darum, ob die betreffende integrable Form eine continuirliche Gruppe gestattet oder nicht. Daher muss man überhaupt alle Differentialgleichungen bestimmen, die continuirliche Gruppen gestatten, und sie auf kanonische Formen bringen. Das ist ein höchst interessantes Problem, das ich zum Beispiel für die gewöhnlichen Differentialgleichungen zwischen zwei Veränderlichen vollständig erledigt habe. Auch mit der Erledigung des Problems für die partiellen Differentialgleichungen zweiter Ordnung habe ich mich vielfach beschäftigt, wenn ich auch verhältnissmässig wenig darüber veröffentlicht habe.

Auch \textit{bei der Zurückführung einer Differentialgleichung auf eine kanonische Form} kommt es wesentlich darauf an, ob die Gleichung eine continuirliche Gruppe gestattet oder nicht. Gestattet sie keine, so ist die Zurückführung gar kein Integrationsproblem.

Eine grosse Anzahl der Integrationsprobleme, zu denen man auf dem angegebenen Wege gelangt, lässt sich auf das Problem zurückführen, ein vollständiges System zu integriren, das bekannte infinitesimale Transformationen gestattet. Das neue Werk wird daher eine erschöpfende Darstellung der von mir herrührenden rationellen Integrationstheorie dieses letzteren Problems bringen und es wird ausserdem zeigen, dass sich viele fundamentale Probleme gerade auf dieses Problem zurückführen lassen.

Die eben angedeutete Betrachtungsweise der Theorie der Differentialgleichungen fällt ganz unter die Gruppentheorie. Neuere Untersuchungen von \gesperrt{Picard} und \gesperrt{Vessiot} haben gezeigt, dass auch die andre, rein functionentheoretische Behandlungsweise der Differentialgleichungen mit der Gruppentheorie in Zusammenhang gebracht werden kann, vorläufig wenigstens soweit es sich um die Theorie der linearen gewöhnlichen Differentialgleichungen handelt. Selbstverständlich werden auch diese Untersuchungen eingehende Berücksichtigung finden.

\Folio{XXII}{Preface}{lie-III-contents}{\PrintNumber{XXII}{XXII}}
Ich habe schon hervorgehoben, welche Bedeutung meine Gruppentheorie für Geometrie, Differentialgleichungen und Invariantentheorie besitzt. Jetzt möchte ich noch kurz andeuten, welche Bedeutung sie für die Elemente der Mathematik hat.

Wenn man, mit Recht oder mit Unrecht, die Geometrie als eine Erfahrungswissenschaft auffasst, die Mathematik und überhaupt die \textit{Analysis} dagegen als eine rein abstracte Wissenschaft, so ist es naturgemäss, die Analysis \textit{in ihrer ganzen Ausdehnung} zum Aufbau der Geometrie zu verwerthen. Sodann liegt es nahe mit \gesperrt{Riemann} an die Spitze der Geometrie das Axiom zu stellen: der Raum ist eine Zahlenmannigfaltigkeit, und überhaupt den Weg einzuschlagen, der in der 5.~Abtheilung des gegenwärtigen Abschnitts befolgt wird. Ohne mich auf eine Wiederholung des früher Gesagten einzulassen, möchte ich nur bemerken, dass die von \gesperrt{Riemann} und mir gegebene Begründung der Geometrie gewisse Berührungspunkte mit den Betrachtungen besitzt, die \gesperrt{Grassmann} schon 1844 angestellt hat, die aber freilich bei Weitem nicht so \textit{allgemein} und so präcis sind. Ich glaube, dass der Ausgangspunkt in \gesperrt{Grassmanns}, mir allerdings vage erscheinenden Betrachtungen derselbe ist, wie bei \gesperrt{Riemann}, nämlich die Zahlenmannigfaltigkeit und dass diese Betrachtungen auch in gewissem Sinne als gruppentheoretisch aufzufassen sind.

Auch auf die Elemente der Arithmetik wirft meine Gruppentheorie Licht. Der von \gesperrt{Hamilton} und seinen Nachfolgern herrührende Begriff \textit{eines begränzten Zahlensystems mit associativer Multiplication} ordnet sich, wie \gesperrt{Poincaré} und \gesperrt{Study} gezeigt haben, unter meinen Gruppenbegriff und erhält dadurch eine ganz neue Beleuchtung. Dass auch der allgemeine Begriff eines begränzten Zahlensystems schon an sich ein grosses Interesse besitzt, das zeigt in der merkwürdigsten Weise mein Begriff infinitesimale Transformation und meine Auffassung des \gesperrt{Poissonschen} Klammerausdrucks als einer \textit{Multiplication} von infinitesimalen Transformationen. Endlich lässt sich auch die Rechnung mit den \gesperrt{Grassmannschen} complexen Zahlen als ein gruppentheoretischer Kalkül auffassen.

Dass die Gruppentheorie auch für die Elemente und die Principien der Mechanik von grosser Bedeutung ist, wurde schon oben erwähnt.

Die Gruppentheorie wirft somit nach allen Seiten neues Licht.

\medskip
Zum Schlusse noch einige persönliche Bemerkungen.

Als junger Student hörte ich 1863 bei meinem ausgezeichneten Landsmanne \gesperrt{L.~Sylow} eine kurze Vorlesung über die \gesperrt{Galoissche}
\Folio{XXIII}{Preface}{lie-III-contents}{\PrintNumber{XXIII}{XXIII}}Theorie der algebraischen Gleichungen. Obwohl ich erst viel später (1868) den Gedanken fasste, in der Mathematik als Schriftsteller aufzutreten, so kann es doch keinem Zweifel unterliegen, dass diese Vorlesung Einfluss auf mich geübt hat. Ich gedenke ferner mit Dankbarkeit des Interesses, das von \gesperrt{Clebsch}, sowie von den Herren: \gesperrt{Cremona}, \gesperrt{Felix Klein}, \gesperrt{Adolph Mayer} und besonders \gesperrt{Camille Jordan} schon meinen ersten Untersuchungen über partielle Differentialgleichungen und über \textit{Differentialgleichungen, die infinitesimale Transformationen gestatten}, entgegengebracht wurde. Wenn ich mir auch nicht bewusst bin, von den Genannten in höherem Masse direct Anregung erhalten zu haben, als aus den in diesem Werke gemachten Angaben ersichtlich ist, so muss ich doch bekennen, dass die Theilnahme, die ich bei ihnen fand, für mich von dem grössten Werthe war und noch ist.

Ganz besonders verpflichtet fühle ich mich Herrn \gesperrt{G.~Darboux}, der immer, namentlich für meine \textit{geometrischen} Untersuchungen das grösste Interesse gezeigt hat. Für meine wissenschaftliche Laufbahn war es von unschätzbarer Bedeutung, dass \gesperrt{Darboux} in seinen glänzenden Vorlesungen fortwährend die Aufmerksamkeit seiner Schüler auf meine Untersuchungen lenkte.

Herr \gesperrt{E.~Picard} ist der erste Mathematiker, der die Wichtigkeit meiner \textit{gruppentheoretischen} Untersuchungen nicht blos erkannt und öffentlich anerkannt, sondern auch durch eigne Arbeiten bewiesen hat. Hier brauche ich nicht nochmals auf die verschiedenartigen neuen und \textit{ungemein werthvollen} Anwendungen meiner Theorien einzugehen, die \gesperrt{Picard} seit 1883 gemacht hat. Danken möchte ich ihm aber dafür, dass er bei so vielen Gelegenheiten die Wichtigkeit meiner Gruppentheorie stark betont hat.

Noch vielen andern bin ich Dank schuldig. Herr \gesperrt{Poincaré}, der nach \gesperrt{Cauchys} Vorbild auf allen Gebieten der Mathematik arbeitet, hat wiederholt interessante Anwendungen meiner Gruppentheorie gemacht. Ganz besonders bin ich ihm dafür dankbar, dass er wie später auch \gesperrt{Picard} sich in meinem Kampfe über die Grundlagen der Geometrie auf meine Seite gestellt hat, während meine Gegner versuchten, meine Arbeiten über diesen Gegenstand unbeachtet zu lassen.

Zu danken habe ich auch dem Königlich Sächsischen Cultusministerium, das mir an der altberühmten Universität \textit{Leipzig} einen grössern Wirkungskreis eröffnet hat.

Herrn \gesperrt{Jules Tannery}, der mit hervorragendem Geschick und grossem Erfolge die mathematisch-naturwissenschaftliche Abtheilung der \textit{École Normale Supérieure} zu \textit{Paris} leitet, verdanke ich einen \Folio{XXIV}{Preface}{lie-III-contents}{\PrintNumber{XXIV}{XXIV}}unschätzbaren Zuwachs zu den Schülern, die ich in \textit{Leipzig} gefunden habe. Seit einer Reihe von Jahren hat er die tüchtigsten jungen Mathematiker dieser Anstalt veranlasst, zu mir nach \textit{Leipzig} zu kommen, um meine Theorien bei mir selbst zu studiren. Meiner Dankbarkeit für die hervorragenden Schüler, die mir auf diese Weise zu Theil geworden sind, habe ich in der Widmung dieses Werkes Ausdruck zu geben versucht. Wenn ich von vornherein von den Arbeiten dieser jungen Männer, die mit grosser Begabung ausgezeichnete Kenntnisse verbinden, das Beste erwartete, so darf ich schon jetzt sagen, dass meine Erwartungen vollständig erfüllt worden sind.

Eine ganz besondere Stellung nimmt Herr Professor \gesperrt{Engel} mir gegenüber ein. Auf Veranlassung von \gesperrt{F.~Klein} und \gesperrt{A.~Mayer} ging er im Jahre 1884 nach Christiania, um mich bei der Ausarbeitung einer zusammenhängenden Darstellung meiner Theorien zu unterstützen. Er hat sich dieser Aufgabe, deren Umfang wir damals noch nicht ahnten, mit einer Ausdauer und einer Tüchtigkeit unterzogen, die ihres Gleichen sucht. Er hat während dieser Zeit auch eine Reihe von wichtigen selbständigen Ideen entwickelt, hat aber in höchst uneigennütziger Weise darauf verzichtet, sie ausführlich und zusammenhängend darzustellen, er hat sich vielmehr mit kurzen Mittheilungen darüber begnügt, die in den Mathematischen Annalen und namentlich in den Leipziger Berichten erschienen sind, und hat seine Talente und die ganze freie Zeit, die ihm seine Vorlesungen übrig liessen, unausgesetzt der Aufgabe gewidmet, meine Theorien so ausführlich und vollständig, so systematisch, namentlich aber so \textit{exact} darzustellen, wie nur irgend möglich. Durch diese selbstlose Wirksamkeit, die sich jetzt bereits über einen Zeitraum von neun Jahren erstreckt, hat er mich und ich glaube die ganze wissenschaftliche Welt zu höchstem Danke verpflichtet. Ich persönlich habe ihm ausserdem noch für die Unterstützung zu danken, die meiner Lehrthätigkeit an der Universität \textit{Leipzig} durch seine Vorlesungen zu Theil geworden ist.

So viele Mühe auch wir beide, \gesperrt{Engel} und ich auf das vorliegende Werk verwandt haben, so liegt es doch in der Natur der Sache, dass einzelne kleinere Versehen vorgekommen sein können; solche etwaige Versehen sind durch den Umfang des Werkes und durch die Neuheit der darin dargestellten Theorien zur Genüge entschuldigt. Andrerseits konnten einzelne Gegenstände nur gestreift werden, da versteht es sich denn von selbst, dass die betreffenden Auseinandersetzungen zuweilen noch der Vervollständigung bedürfen. Ich erinnere hier nur an die Darstellung der Berührungstransformationen in Connexcoordinaten (III, 530---532). Dort ist die Aufgabe vollständig gelöst, alle \Folio{XXV}{Preface}{lie-III-contents}{\PrintNumber{XXV}{XXV}}Transformationen aufzustellen, die die drei Ausdrücke: $\Sigma u_\nu x_\nu$, $\Sigma u_\nu dx_\nu$, $\Sigma x_\nu du_\nu$ invariant lassen, es ist andrerseits auch klar, dass jede solche Transformation eine Berührungstransformation darstellt, merkwürdigerweise entziehen sich aber einzelne Berührungstransformationen zum Beispiel die Dualität dieser Darstellung. Ich behalte mir vor, alle diese Beziehungen bei einer andern Gelegenheit ausführlich zu entwickeln. ---

Auch die Wirksamkeit des Herrn Dr. Scheffers in Leipzig kann ich hier nicht unerwähnt lassen. Schon als Student unterstützte Scheffers meine Lehrthätigkeit an der Universität \textit{Leipzig} durch die sorgfältigen Ausarbeitungen, die er von meinen Vorlesungen lieferte. Jetzt liegen von seiner Hand in zwei verschiedenen Bänden ausführliche Bearbeitungen dieser meiner Vorlesungen vor und ich stehe nicht an, diese seine Bearbeitungen als äusserst verdienstvolle Leistungen zu bezeichnen. Wenn die jetzt erscheinenden Vorlesungen zur Einführung in die Gruppentheorie etwas zu umfangreich erscheinen, so liegt das daran, dass diese Vorlesungen bestimmt und geeignet sind, nicht blos in \textit{jeden einzelnen} der drei Abschnitte des vorliegenden Werkes einzuführen, sondern auch in die beiden Werke über Invariantentheorie und über Geometrie, die ich mit der Unterstützung von Engel und von Scheffers zu bearbeiten gedenke.

Ich kann nicht schliessen, ohne der Verlagsbuchhandlung von B. G. Teubner zu gedenken, die sich von jeher so unschätzbare Verdienste um die mathematischen Wissenschaften erworben hat. Es liegt in der Natur der Sache, dass so umfangreiche Werke, die einen so neuen Gegenstand behandeln, dem Verleger keinen sicheren Gewinn in Aussicht stellen. Um so höher muss ich es schätzen, dass die Verlagsbuchhandlung zu jeder Zeit allen Wünschen, die ich und meine Mitarbeiter Engel und Scheffers ausgesprochen haben, mit der grössten Bereitwilligkeit entgegengekommen ist.

\medskip
Im September 1893.
\begin{flushright}
\textbf{Sophus Lie.}
\end{flushright}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-de-S-XXVI}]{Printed contents}

\Folio{XXVI}{Printed contents}{lie-III-contents}{\PrintNumber{XXVI}{XXVI}}
\begin{center}
{\Large Inhaltsverzeichniss.}

\medskip
\rule{2cm}{0.4pt}

\medskip
{\large\textbf{Dritter und letzter Abschnitt.}}
\end{center}

\medskip
\begin{center}
\hyperlink{lie-tg-III-de-Abth-I}{\textbf{Abtheilung I.}}
\end{center}
\noindent\hfill{\small Seite}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Abth-I}{\makebox[2.2cm][l]{}\gesperrt{Die endlichen continuirlichen Gruppen der geraden Linie und der Ebene}}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-1}{1}---\hyperlink{lie-tg-III-de-S-121}{121}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-1}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{1.}}Bestimmung aller endlichen continuirlichen Transformationsgruppen der einfach ausgedehnten Mannigfaltigkeit}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-1}{1}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-2}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{2.}}Bestimmung aller Untergruppen der allgemeinen projectiven Gruppe auf der Geraden und der allgemeinen linearen homogenen Gruppe in der Ebene}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-12}{12}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-3}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{3.}}Bestimmung aller endlichen continuirlichen Gruppen von Punkttransformationen der Ebene}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-28}{28}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-4}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{4.}}Klassification der endlichen continuirlichen Gruppen von Punkttransformationen der Ebene.}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-58}{58}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-5}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{5.}}Bestimmung und Klassificirung aller projectiven Gruppen der Ebene}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-78}{78}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-6}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{6.}}Bestimmung aller linearen homogenen Gruppen in drei Veränderlichen}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-109}{109}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-de-Abth-II}{\textbf{Abtheilung II.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Abth-II}{\makebox[2.2cm][l]{}\gesperrt{Die endlichen continuirlichen Gruppen des gewöhnlichen Raumes}}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-122}{122}---\hyperlink{lie-tg-III-de-S-178}{178}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-7}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{7.}}Bestimmung aller primitiven Gruppen des dreifach ausgedehnten Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-122}{122}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-8}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{8.}}Bestimmung gewisser imprimitiver Gruppen des dreifach ausgedehnten Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-141}{141}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-de-Abth-III}{\textbf{Abtheilung III.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Abth-III}{\makebox[2.2cm][l]{}\gesperrt{Die projectiven Gruppen des gewöhnlichen Raumes}}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-179}{179}---\hyperlink{lie-tg-III-de-S-262}{262}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-9}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{9.}}Curven und Flächen des gewöhnlichen Raumes, die projective Gruppen gestatten}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-180}{180}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-10}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{10.}}Die projective Gruppe einer Fläche zweiten Grades im gewöhnlichen Raume}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-198}{198}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-11}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{11.}}Die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen.}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-210}{210}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-12}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{12.}}Die primitiven projectiven Gruppen des gewöhnlichen Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-224}{224}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-13}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{13.}}Die imprimitiven projectiven Gruppen des gewöhnlichen Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-232}{232}}

\par\Needspace{5\baselineskip}
\Folio{XXVII}{Printed contents}{lie-III-contents}{\vtop{\offinterlineskip\hbox to 32pt{\hfil \PrintNumber{XXVII}{XXVII}}\vskip3pt\hbox to 32pt{\hfil \PrintNumber{[XXVIII]}{[XXVIII]}}}}
\begin{center}
\hyperlink{lie-tg-III-de-Abth-IV}{\textbf{Abtheilung IV.}}
\end{center}
\noindent\hfill{\small Seite}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Abth-IV}{\makebox[2.2cm][l]{}\gesperrt{Untersuchungen über verschiedene Arten von Gruppen des $n$-fach ausgedehnten Raumes}}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-263}{263}---\hyperlink{lie-tg-III-de-S-392}{392}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-14}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{14.}}Gruppen, die mit gewissen projectiven Gruppen gleichzusammengesetzt sind}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-264}{264}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-15}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{15.}}Allgemeines über gewisse primitive projective Gruppen des $n$-fach ausgedehnten Raumes}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-283}{283}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-16}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{16.}}Bestimmung aller endlichen continuirlichen Gruppen des $R_n$, die möglichst transitiv sind}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-296}{296}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-17}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{17.}}Gruppen des $R_n$ mit einer invarianten Gleichung von der Form:\\$\displaystyle\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0.$}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-314}{314}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-18}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{18.}}Einige Eigenschaften der im vorigen Kapitel gefundenen Gruppen}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-346}{346}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-19}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{19.}}Die reellen Gruppen}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-360}{360}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-de-Abth-V}{\textbf{Abtheilung V.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Abth-V}{\makebox[2.2cm][l]{}\gesperrt{Untersuchungen über die Grundlagen der Geometrie}}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-393}{393}---\hyperlink{lie-tg-III-de-S-543}{543}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-20}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{20.}}Bestimmung aller Gruppen des $R_3$, bei denen zwei Punkte eine und nur eine, mehr als zwei Punkte dagegen keine wesentliche Invariante haben}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-399}{399}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-21}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{21.}}Kritik der Helmholtzschen Untersuchungen}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-437}{437}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-22}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{22.}}Erste Lösung des Riemann-Helmholtzschen Problems}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-471}{471}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-23}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{23.}}Zweite Lösung des Riemann-Helmholtzschen Problems.}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-498}{498}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-24}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{24.}}Kritik einiger neuerer Untersuchungen über die Grundlagen der Geometrie}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-524}{524}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-S-535}{\makebox[2.2cm][l]{}Schlussbemerkungen zu Abtheilung V}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-535}{535}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-de-Abth-VI}{\textbf{Abtheilung VI.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Abth-VI}{\makebox[2.2cm][l]{}\gesperrt{Allgemeine Betrachtungen über endliche continuirliche Gruppen}}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-544}{544}---\hyperlink{lie-tg-III-de-S-815}{815}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-25}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Kap.}\makebox[0.8cm][r]{25.}}Die Fundamentalsätze der Gruppentheorie}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-545}{545}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-26}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{26.}}Die Ueberführung der endlichen Gleichungen einer $r$-gliedrigen Gruppe in ihre kanonische Form.}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-607}{607}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-27}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{27.}}Die Bestimmung aller $r$-gliedrigen transitiven Gruppen von gegebener Zusammensetzung.}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-635}{635}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-28}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{28.}}Allgemeines über die Zusammensetzung $r$-gliedriger Gruppen.}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-665}{665}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-Kap-29}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{29.}}Die gruppentheoretischen Arbeiten Andrer}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-753}{753}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-S-816}{\makebox[2.2cm][l]{}Sachregister zu Abschnitt I, II und III}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-816}{816}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-de-S-829}{\makebox[2.2cm][l]{}Namenregister zu Abschnitt I, II und III}~\dotfill~\mbox{\hyperlink{lie-tg-III-de-S-829}{829}}

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{14\baselineskip}
\Folio{1}{Kapitel 1}{lie-III-contents}{\PrintNumber{1}{1}}
\LieAbtheilung{lie-tg-III-de}{I}{Die endlichen continuirlichen Gruppen der geraden Linie und der Ebene.}{Abtheilung I. Die endlichen continuirlichen Gruppen der geraden Linie und der Ebene.}

Die vorliegende erste Abtheilung enthält die Bestimmung aller endlichen continuirlichen Gruppen von Punkttransformationen auf der geraden Linie und der Ebene (\mbox{\hyperlink{lie-tg-III-de-Kap-1}{Kapitel~1}}, 3, 4). Ferner enthält sie die Bestimmung aller projectiven Gruppen auf der Geraden und der Ebene (\mbox{\hyperlink{lie-tg-III-de-Kap-2}{Kap.~2}}, \mbox{\hyperlink{lie-tg-III-de-Par-4}{§~4}} und \mbox{\hyperlink{lie-tg-III-de-Kap-5}{Kap.~5}}). Im Anschluss an diese Untersuchungen werden ausserdem noch alle linearen homogenen Gruppen in zwei und drei Veränderlichen aufgestellt (\mbox{\hyperlink{lie-tg-III-de-Kap-2}{Kap.~2}}, \mbox{\hyperlink{lie-tg-III-de-Par-5}{§~5}} und \mbox{\hyperlink{lie-tg-III-de-Kap-6}{Kap.~6}}). Ausserdem ist noch zu erwähnen, dass durch die Entwickelungen der Kapp. 3 und 4 in Verbindung mit Kap.~23 des Abschnitts II auch die Bestimmung aller endlichen continuirlichen Gruppen von Berührungstransformationen einer Ebene geleistet ist (s. \mbox{\hyperlink{lie-tg-III-de-Kap-4}{Kap.~4}}, \mbox{\hyperlink{lie-tg-III-de-Par-19}{§~19}}).

Durch das Gesagte sind die Ergebnisse der ersten Abtheilung im Allgemeinen gekennzeichnet. Insbesondere möge noch hervorgehoben werden, was sich über die Form der bestimmten Gruppen ergiebt: Es zeigt sich nämlich, dass die endlichen continuirlichen Gruppen der geraden Linie sämmtlich mit projectiven Gruppen ähnlich sind. Für die Ebene gilt das allerdings nicht mehr, aber auch in der Ebene können die infinitesimalen Transformationen einer jeden endlichen continuirlichen Gruppe auf eine sehr einfache Form gebracht werden: bei den transitiven Gruppen treten in dieser Form ausser ganzen rationalen Functionen nur noch Exponentialfunctionen auf, bei den intransitiven kommen willkürliche Functionen vor. Diese wichtigen Ergebnisse über die Form der Gruppen auf der Geraden und der Ebene hat Lie bereits im Jahre 1874 in Nr. 22 der Gött. Nachr. veröffentlicht.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{1}{Bestimmung aller endlichen continuirlichen Transformationsgruppen der einfach ausgedehnten Mannigfaltigkeit.}{Kapitel 1. Bestimmung aller endlichen continuirlichen Transformationsgruppen der einfach ausgedehnten Mannigfaltigkeit.}

Zunächst entwickeln wir zwei verschiedene Methoden, die uns ohne Schwierigkeit alle Transformationsgruppen der einfach ausgedehnten
\Folio{2}{Kapitel 1}{lie-III-contents}{\PrintNumber{2}{2}}Mannigfaltigkeit liefern. Sodann zeigen wir, dass die Bestimmung dieser Gruppen auch schon aus den Ergebnissen des Kap.~29 im I. Abschnitt fast unmittelbar folgt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{1}

Eine $r$-gliedrige Gruppe der einfach ausgedehnten Mannigfaltigkeit $x$ wird durch eine Gleichung von der Form:
\[
x' = f(x, a_1 \ldots a_r)
\]
mit $r$ Parametern $a_1 \ldots a_r$ dargestellt. Sie ist erzeugt von $r$ unabhängigen infinitesimalen Transformationen:
\[
X_1 f = \xi_1(x)\frac{df}{dx},\ \ldots X_r f = \xi_r(x)\frac{df}{dx},
\]
die paarweise Relationen von der Gestalt:
\begin{gather*}
(X_i X_k) = \left(\xi_i \frac{d\xi_k}{dx} - \xi_k \frac{d\xi_i}{dx}\right)\frac{df}{dx} = \sum_{1}^{r}{}^{s} c_{iks} X_s f \\
\range{i, k = 1 \ldots r}
\end{gather*}
erfüllen.

Die allgemeine infinitesimale Transformation unsrer Gruppe lautet:
\[
Xf = \sum_{1}^{r}{}^{k} e_k \xi_k(x) \cdot \frac{df}{dx} = \xi(x)\frac{df}{dx},
\]
wo $e_1 \cdots e_r$ willkürliche Constanten bezeichnen. Da nun $X_1 f \cdots X_r f$ unabhängige infinitesimale Transformationen sind und da in Folge dessen $\xi_1 \ldots \xi_r$ keine lineare Relation:
\[
a_1 \xi_1 + \cdots + a_r \xi_r = 0
\]
mit constanten Coefficienten befriedigen, so ist die Function:
\[
\xi = e_1 \xi_1 + \cdots + e_r \xi_r
\]
mit den $r$ willkürlichen Constanten $e_1 \ldots e_r$ die allgemeine Lösung einer linearen Differentialgleichung $r^{\text{ter}}$ Ordnung:
\[
\frac{d^r \xi}{dx^r} + \alpha_1(x) \cdot \frac{d^{r-1} \xi}{dx^{r-1}} + \cdots + \alpha_{r-1}(x)\frac{d\xi}{dx} + \alpha_r(x) \mathbin{.} \xi = 0,
\]
die ihrerseits die allgemeine infinitesimale Transformation unsrer Gruppe und damit die Gruppe selbst vollständig bestimmt. Wir sehen also: \textit{die Definitionsgleichungen \textup{(vgl. Abschn. I, Kap. 11)} einer $r$-gliedrigen Transformationsgruppe der einfach ausgedehnten Mannigfaltigkeit bestehen aus einer linearen gewöhnlichen Differentialgleichung $r^{\text{ter}}$ Ordnung.}

Wir denken uns jetzt in der Umgebung eines Punktes von allgemeiner Lage, den wir zum Coordinatenanfang wählen, die infinitesimalen Transformationen unsrer Gruppe nach Potenzen von $x$ entwickelt.
\Folio{3}{Kapitel 1}{lie-III-contents}{\PrintNumber{3}{3}}Die Definitionsgleichung, welche nach dem Differentialquotienten $r^{\mathrm{ter}}$ Ordnung von $\xi$ aufgelöst ist, zeigt (a.~a.~O. S.~188~ff.), dass in unsrer Gruppe keine infinitesimale Transformation von $r^{\mathrm{ter}}$ oder höherer Ordnung. in $x$ vorhanden ist, also keine infinitesimale Transformation, deren Reihenentwickelung nach $x$ mit Gliedern $r^{\mathrm{ter}}$ oder höherer Ordnung beginnt. Dagegen können wir uns stets $r$ unabhängige infinitesimale Transformationen der Gruppe derart ausgewählt denken, dass je eine von nullter, erster, $\ldots (r - 1)^{\mathrm{ter}}$ Ordnung in $x$ ist:
\hypertarget{lie-tg-III-de-Kap-1-Eq-1}{}
\begin{equation}\tag{1}
\left\{
\begin{array}{@{}l@{\;}l@{}}
X_0 f &= (1 + a_0 x + \cdots) \frac{df}{dx} \\[4pt]
X_1 f &= (x + a_1 x^2 + \cdots) \frac{df}{dx} \\[4pt]
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .} \\[4pt]
X_{r-1} f &= (x^{r-1} + a_{r-1} x^r + \cdots) \frac{df}{dx} .
\end{array}
\right.
\end{equation}
Diese $r$ unabhängigen infinitesimalen Transformationen können wir natürlich an Stelle der ursprünglich gewählten: $X_1 f \cdots X_r f$ benutzen.

Nunmehr erinnern wir daran, dass zwei infinitesimale Transformationen von bezüglich $i^{\mathrm{ter}}$ und $k^{\mathrm{ter}}$ Ordnung durch Combination eine Transformation von $(i + k - 1)^{\mathrm{ter}}$ oder höherer Ordnung ergeben (a.~a.~O. S.~193, Theor.~30); in unserm Falle finden wir:
\hypertarget{lie-tg-III-de-Kap-1-Eq-2}{}
\begin{equation}\tag{2}
\left((x^i + \cdots) \frac{df}{dx}, \quad (x^k + \cdots) \frac{df}{dx}\right) = \bigl((k - i) x^{i+k-1} + \cdots\bigr) \frac{df}{dx},
\end{equation}
wo auf der rechten Seite das Glied $(i + k - 1)^{\mathrm{ter}}$ Ordnung augenscheinlich niemals verschwinden kann, wenn $i$ und $k$ von einander verschieden sind. Vorhin haben wir aber gesehen, dass unsre $r$-gliedrige Gruppe keine infinitesimale Transformation von $r^{\mathrm{ter}}$ oder höherer Ordnung enthält, folglich können wir schliessen, dass in unsrer Gruppe die Zahlen $i, k$ und $i + k - 1$ stets kleiner als $r$ sein müssen. Wählen wir daher für $i$ den grössten möglichen Werth: $i = r - 1$ und für $k \neq i$ ebenfalls den grössten möglichen Werth: $k = r - 2$, so erhalten wir für die Gliederzahl $r$ unsrer Gruppe die Bedingung:
\[
r - 1 + r - 2 - 1 < r,
\]
das heisst: $r < 4$.

\textit{In der einfach ausgedehnten Mannigfaltigkeit giebt es somit keine endliche continuirliche Gruppe mit mehr als drei Parametern.}

Wir behandeln jetzt die drei möglichen Fälle: $r = 1, 2, 3$ der Reihe nach.

Ist $r = 1$, so enthält die Gruppe nur eine infinitesimale Transformation von der Gestalt:
\[
X_0 f = (1 + \cdots) \frac{df}{dx} .
\]
\Folio{4}{Kapitel 1}{lie-III-contents}{\PrintNumber{4}{4}}Wir führen nun:
\[
x_1 = \int_0^x \frac{dx}{1 + \cdots}
\]
an Stelle von $x$ als neue Veränderliche ein. Das dürfen wir, denn $x_1$ wird eine gewöhnliche Potenzreihe von $x$, die für $x = 0$ verschwindet und ebenso wird $x$ eine gewöhnliche Potenzreihe von $x_1$, die für $x_1 = 0$ verschwindet. In der neuen Veränderlichen $x_1$ erhält $X_0 f$ die Form:
\[
X_0 f = \frac{df}{dx_1} .
\]
Diese infinitesimale Transformation erzeugt eine eingliedrige Gruppe, deren endliche Transformationen lauten: $x_1' = x_1 + a$; es ist das die Gruppe aller Translationen der einfach ausgedehnten Mannigfaltigkeit.

Im Falle $r = 2$ haben wir zwei infinitesimale Transformationen:
\[
X_0 f = (1 + \cdots) \frac{df}{dx}, \quad X_1 f = (x + \cdots) \frac{df}{dx},
\]
die durch Combination ergeben:
\[
(X_0 X_1) = (1 + \cdots) \frac{df}{dx},
\]
es besteht also eine Relation von der Form:
\[
(X_0 X_1) = X_0 f + \lambda \mathbin{.} X_1 f,
\]
oder, wenn wir $X_0 f + \lambda X_1 f$ als neues $X_0 f$ einführen:
\hypertarget{lie-tg-III-de-Kap-1-Eq-3}{}
\begin{equation}\tag{3}
(X_0 X_1) = X_0 f.
\end{equation}
Wählen wir jetzt wie im ersten Falle die Veränderliche $x_1$ so, dass $X_0 f$ die Form: $\frac{df}{dx_1}$ annimmt, so wird: $X_1 f = \xi_1 \frac{df}{dx_1}$ und wegen der Relation \hyperlink{lie-tg-III-de-Kap-1-Eq-3}{(3)}:
\[
\frac{d\xi_1}{dx_1} = 1, \quad \xi_1 = x_1 + \mathrm{Const.},
\]
wo übrigens die Integrationsconstante verschwindet, weil die infinitesimale Transformation $X_1 f$ auch in der neuen Veränderlichen $x_1$ von der ersten Ordnung sein muss (Abschn.~I, S.~197, Satz~1).

Die beiden infinitesimalen Transformationen:
\[
X_0 f = \frac{df}{dx_1}, \quad X_1 f = x_1 \frac{df}{dx_1}
\]
erzeugen eine zweigliedrige Gruppe mit den endlichen Transformationen: $x_1' = a_1 x_1 + a_2$, es ist das die allgemeine lineare Gruppe der einfach ausgedehnten Mannigfaltigkeit.

Ist endlich $r = 3$, so enthält die Gruppe drei infinitesimale Transformationen von der Form:
\Folio{5}{Kapitel 1}{lie-III-contents}{\PrintNumber{5}{5}}\[
X_0 f = (1 + \cdots) \frac{df}{dx}, \quad X_1 f = (x + \cdots) \frac{df}{dx}, \quad X_2 f = (x^2 + \cdots) \frac{df}{dx},
\]
es bestehen daher Relationen von der folgenden Gestalt:
\begin{align*}
(X_0 X_1) &= X_0 f + \lambda_1 X_1 f + \lambda_2 X_2 f, \\
(X_0 X_2) &= 2 X_1 f + \mu X_2 f, \\
(X_1 X_2) &= X_2 f.
\end{align*}
Setzen wir:
\[
\overline{X}_0 f = X_0 f + \alpha_1 X_1 f + \alpha_2 X_2,
\]
so ergiebt sich:
\begin{align*}
(\overline{X}_0 X_1) &= \overline{X}_0 f + (\lambda_1 - \alpha_1) X_1 f + (\lambda_2 - 2\alpha_2) X_2 f, \\
(\overline{X}_0 X_2) &= 2 X_1 f + (\alpha_1 + \mu) X_2 f,
\end{align*}
oder wenn wir $\alpha_1 = \lambda_1$ und $2\alpha_2 = \lambda_2$ wählen:
\[
(\overline{X}_0 X_1) = \overline{X}_0 f, \quad (\overline{X}_0 X_2) = 2 X_1 f + (\lambda_1 + \mu) X_2 f.
\]
Aus der Jacobischen Identität:
\[
\bigl((\overline{X}_0 X_1) X_2\bigr) + \bigl((X_1 X_2) \overline{X}_0\bigr) + \bigl((X_2 \overline{X}_0) X_1\bigr) = 0
\]
folgt schliesslich:
\[
(\overline{X}_0 X_2) + (X_2 \overline{X}_0) + (\lambda_1 + \mu) X_2 f = 0,
\]
also ist: $\lambda_1 + \mu = 0$ und wir haben:
\hypertarget{lie-tg-III-de-Kap-1-Eq-4}{}
\begin{equation}\tag{4}
(\overline{X}_0 X_1) = \overline{X}_0, \quad (\overline{X}_0 X_2) = 2 X_1, \quad (X_1 X_2) = X_2.
\end{equation}

Die infinitesimalen Transformationen $\overline{X}_0 f$ und $X_1 f$ erzeugen für sich offenbar eine zweigliedrige Gruppe, die unter den vorigen Fall gehört und daher durch geeignete Wahl der Veränderlichen $x$ auf die Form:
\[
\overline{X}_0 f = \frac{df}{dx}, \quad X_1 f = x \frac{df}{dx}
\]
gebracht werden kann. Zu gleicher Zeit erhält $X_2 f$ eine gewisse neue Form: $\xi_2 \frac{df}{dx}$, wo $\xi_2$ wegen der Relationen \hyperlink{lie-tg-III-de-Kap-1-Eq-4}{(4)} die Gleichungen:
\[
\frac{d\xi_2}{dx} = 2x, \quad x \frac{d\xi_2}{dx} - \xi_2 = \xi_2
\]
erfüllen muss und in Folge dessen einfach gleich $x^2$ ist. Somit haben wir:
\[
\overline{X}_0 f = \frac{df}{dx}, \quad X_1 f = x \frac{df}{dx}, \quad X_2 f = x^2 \frac{df}{dx} .
\]
Die endlichen Gleichungen der von diesen infinitesimalen Transformationen erzeugten dreigliedrigen Gruppe lauten:
\[
x' = \frac{a_1 + a_2 x}{1 + a_3 x},
\]
\Folio{6}{Kapitel 1}{lie-III-contents}{\PrintNumber{6}{6}}es ist das die allgemeine projective Gruppe der einfach ausgedehnten Mannigfaltigkeit.

Damit haben wir das wichtige Theorem gewonnen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{1}\EDNote{fn10}{6}{*)}{Lie, Gött. Nachr. Dec. 1874 und Math. Ann. Bd. 16, an der zweiten Stelle wird die Methode des Textes benutzt.} \gesperrt{\textit{Jede endliche continuirliche Gruppe der einfach ausgedehnten Mannigfaltigkeit hat höchstens drei Parameter, sie ist ähnlich entweder mit der eingliedrigen Gruppe:}}
\[
x' = x + a
\]
\gesperrt{\textit{aller Translationen oder mit der zweigliedrigen allgemeinen linearen Gruppe:}}
\[
x' = a_1 + a_2 x,
\]
\gesperrt{\textit{oder endlich mit der dreigliedrigen allgemeinen projectiven Gruppe:}}
\[
x' = \frac{a_1 + a_2 x}{1 + a_3 x} .
\]

Wir haben gesehen, dass jede zweigliedrige Gruppe der einfach ausgedehnten Mannigfaltigkeit auf die Form:
\hypertarget{lie-tg-III-de-Kap-1-Eq-5}{}
\begin{equation}\tag{5}
\frac{df}{dx}, \quad x \frac{df}{dx}
\end{equation}
gebracht werden kann. Hieraus lässt sich schliessen, dass zwei unabhängige infinitesimale Transformationen:
\[
X_1 f = \xi_1 \frac{df}{dx}, \quad X_2 f = \xi_2 \frac{df}{dx}
\]
der einfach ausgedehnten Mannigfaltigkeit niemals vertauschbar sein können; wären sie es nämlich, so würden sie eine zweigliedrige Gruppe erzeugen, die mit der Gruppe (5) nicht gleichzusammengesetzt und also auch nicht ähnlich wäre. Uebrigens findet man auch aus der Bedingung der Vertauschbarkeit:
\[
(X_1 X_2) = \left(\xi_1 \frac{d\xi_2}{dx} - \xi_2 \frac{d\xi_1}{dx}\right) \frac{df}{dx} = 0
\]
sofort, dass $\xi_2$ und $\xi_1$ sich nur um einen constanten Factor unterscheiden, dass also $X_1 f$ und $X_2 f$, wenn sie vertauschbar sein sollen, nicht von einander unabhängig sein können. Es ergiebt sich mithin der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{1}{1} \textit{Zwei unabhängige infinitesimale Transformationen der einfach ausgedehnten Mannigfaltigkeit sind niemals vertauschbar.}

Man beachte, dass die Gruppen der einfach ausgedehnten Mannigfaltigkeit sämmtlich transitiv sind. Wenn man will, kann man sogar sagen, dass sie primitiv sind.

\par\Needspace{5\baselineskip}
\Folio{7}{Kapitel 1}{lie-III-contents}{\PrintNumber{7}{7}}
\LiePar{lie-tg-III-de}{2}

Im Anfang des \mbox{\hyperlink{lie-tg-III-de-Par-1}{§~1}} sahen wir, dass zu jeder $r$-gliedrigen Gruppe der einfach ausgedehnten Mannigfaltigkeit eine lineare gewöhnliche Differentialgleichung $r^{\mathrm{ter}}$ Ordnung:
\[
\frac{d^r \xi}{dx^r} + \alpha_1(x) \frac{d^{r-1} \xi}{dx^{r-1}} + \cdots + \alpha_r(x) \xi = 0
\]
gehört, durch die sie vollständig definirt ist: die Definitionsgleichung der betreffenden Gruppe. Man kann nun die Gruppen der einfach ausgedehnten Mannigfaltigkeit auch in der Weise bestimmen, dass man jede Differentialgleichung sucht, die Definitionsgleichung einer Gruppe ist. Das wollen wir jetzt durchführen\EDNote{fn11}{7}{*)}{Lie hat die Gruppen auf der geraden Linie in dieser Weise schon in den 70er Jahren bestimmt oder jedenfalls 1882. Er beschäftigte sich damals mit der Zurückführung der Differentialgleichung $\xi''' + 2\alpha\xi' + \alpha'\xi = 0$ auf die Form $\xi''' = 0$. Aus seiner allgemeinen Integrationstheorie folgt sofort, dass hierzu eine Riccatische Gleichung 1.~O. genügen muss.}.

Soll die lineare Differentialgleichung $r^{\mathrm{ter}}$ Ordnung:
\hypertarget{lie-tg-III-de-Kap-1-Eq-6}{}
\begin{equation}\tag{6}
\xi^{(r)} + \alpha_1(x) \xi^{(r-1)} + \cdots + \alpha_{r-1}(x) \xi' + \alpha_r(x) \xi = 0
\end{equation}
die Definitionsgleichung einer $r$-gliedrigen Gruppe sein, so ist nach Abschn.~I, Theor.~28, S.~187 Folgendes nothwendig und hinreichend: wenn $\xi(x)$ und $\eta(x)$ irgend zwei Lösungen der Differentialgleichung (6) sind, so muss stets auch $\xi \eta' - \xi' \eta$ eine Lösung dieser Gleichung sein.

Um nun die Bedingungen zu finden, die sich hieraus für die Functionen $\alpha_1(x) \allowbreak{}\ldots \alpha_r(x)$ ergeben, bilden wir die Gleichung:
\hypertarget{lie-tg-III-de-Kap-1-Eq-7}{}
\begin{equation}\tag{7}
\frac{d^r(\xi \eta' - \xi' \eta)}{dx^r} + \alpha_1 \cdot \frac{d^{r-1}(\xi \eta' - \xi' \eta)}{dx^{r-1}} + \cdots + \alpha_r (\xi \eta' - \xi' \eta) = 0,
\end{equation}
und drücken in ihr vermöge \hyperlink{lie-tg-III-de-Kap-1-Eq-6}{(6)} und:
\hypertarget{lie-tg-III-de-Kap-1-Eq-6p}{}
\begin{equation}\tag{6'}
\eta^{(r)} + \alpha_1(x) \eta^{(r-1)} + \cdots + \alpha_{r-1}(x) \eta' + \alpha_r(x) \eta = 0
\end{equation}
die $r^{\mathrm{ten}}$ und $(r + 1)^{\mathrm{ten}}$ Ableitungen von $\xi$ und $\eta$ durch:
\hypertarget{lie-tg-III-de-Kap-1-Eq-8}{}
\begin{equation}\tag{8}
\xi, \ \xi' \ldots \xi^{(r-1)}, \ \eta, \ \eta' \ldots \eta^{(r-1)}
\end{equation}
aus. Wir erhalten auf diese Weise zwischen den Grössen (8) eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-1-Eq-9}{}
\begin{equation}\tag{9}
\sum_{i,\, k}^{0 \ldots r-1} \lambda_{ik} (\xi^{(i)} \eta^{(k)} - \xi^{(k)} \eta^{(i)}) = 0,
\end{equation}
und diese Gleichung muss identisch erfüllt sein, welche Lösungen der Differentialgleichung $r^{\mathrm{ter}}$ Ordnung (6) auch $\xi$ und $\eta$ sein mögen. Hieraus folgt sofort, dass (9) überhaupt für alle Werthe der Grössen (8) identisch
\Folio{8}{Kapitel 1}{lie-III-contents}{\PrintNumber{8}{8}}bestehen, dass also der Coefficient jedes einzelnen Ausdrucks: $\xi^{(i)} \eta^{(k)} - \xi^{(k)} \eta^{(i)}$ gleich Null sein muss.

Betrachten wir zunächst die beiden Fälle: $r = 1$ und $r = 2$.

Ist $r = 1$, so hat die Differentialgleichung (6) die Form:
\hypertarget{lie-tg-III-de-Kap-1-Eq-10}{}
\begin{equation}\tag{10}
\xi' + \alpha(x) \xi = 0.
\end{equation}
Sind $\xi(x)$ und $\eta(x)$ irgend zwei Lösungen dieser Gleichung, so verschwindet der Ausdruck $\xi \eta' - \xi' \eta$ augenscheinlich identisch und ist daher wiederum eine Lösung von \hyperlink{lie-tg-III-de-Kap-1-Eq-10}{(10)}. Die Function $\alpha(x)$ ist in Folge dessen gar keiner Beschränkung unterworfen.

Im Falle $r = 2$ hat (6) die Gestalt:
\hypertarget{lie-tg-III-de-Kap-1-Eq-11}{}
\begin{equation}\tag{11}
\xi'' + \alpha_1(x) \xi' + \alpha_2(x) \xi = 0.
\end{equation}
Es ist nun:
\[
\frac{d(\xi \eta' - \xi' \eta)}{dx} = \xi \eta'' - \xi'' \eta, \qquad \frac{d^2(\xi \eta' - \xi' \eta)}{dx^2} = \xi \eta''' - \xi''' \eta + \xi' \eta'' - \xi'' \eta',
\]
also erhält (7) die Form:
\[
\xi(\eta''' + \alpha_1 \eta'' + \alpha_2 \eta') - \eta(\xi''' + \alpha_1 \xi'' + \alpha_2 \xi') + \xi' \eta'' - \xi'' \eta' = 0,
\]
drückt man daher $\xi'',\allowbreak{} \eta'',\allowbreak{} \xi''',\allowbreak{} \eta'''$ durch $\xi,\allowbreak{} \eta,\allowbreak{} \xi',\allowbreak{} \eta'$ aus, so ergiebt sich:
\[
(-\alpha_1' + \alpha_2)(\xi \eta' - \xi' \eta) = 0,
\]
das ist die oben besprochene Gleichung \hyperlink{lie-tg-III-de-Kap-1-Eq-9}{(9)} für unsern Fall. Der Factor von $\xi \eta' - \xi' \eta$ muss hier verschwinden, wir finden daher: $\alpha_1' = \alpha_2$ und erkennen, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-1-Eq-11}{(11)} stets dann aber auch nur dann die Definitionsgleichung einer zweigliedrigen Gruppe ist, wenn sie die Form besitzt:
\[
\xi'' + \alpha(x) \xi' + \alpha'(x) \xi = 0.
\]
Die Function $\alpha(x)$ ihrerseits ist keiner Beschränkung unterworfen.

Wir kommen zu dem Falle $r > 2$.

Es ist, wie man leicht sieht:
\begin{align*}
\frac{d^m(\xi \eta' - \xi' \eta)}{dx^m} &= \xi \eta^{(m+1)} - \xi^{(m+1)} \eta + (m - 1) (\xi' \eta^{(m)} - \xi^{(m)} \eta') + \\
&\quad + \frac{m(m - 3)}{1 \mathbin{.} 2} (\xi'' \eta^{(m-1)} - \xi^{(m-1)} \eta'') + \cdots,
\end{align*}
eine Reihe, die mit dem $\frac{1}{2}(m + 1)^{\mathrm{ten}}$ oder mit dem $\frac{1}{2}(m + 2)^{\mathrm{ten}}$ Gliede schliesst, jenachdem die ganze Zahl $m$ ungerade ist oder gerade. Berücksichtigen wir daher nur alle die Glieder, in denen Ableitungen von mindestens $(r - 1)^{\mathrm{ter}}$ Ordnung vorkommen, so können wir die Gleichung \hyperlink{lie-tg-III-de-Kap-1-Eq-7}{(7)} schreiben wie folgt:
\Folio{9}{Kapitel 1}{lie-III-contents}{\PrintNumber{9}{9}}
\begin{align*}
&\xi\eta^{(r+1)} - \xi^{(r+1)}\eta + (r - 1)(\xi'\eta^{(r)} - \xi^{(r)}\eta') + \frac{r(r - 3)}{1 \mathbin{.} 2}(\xi''\eta^{(r-1)} - \xi^{(r-1)}\eta'') + {} \\
&\qquad + \alpha_1\{\xi\eta^{(r)} - \xi^{(r)}\eta + (r - 2)(\xi'\eta^{(r-1)} - \xi^{(r-1)}\eta')\} + {} \\
&\qquad + \alpha_2(\xi\eta^{(r-1)} - \xi^{(r-1)}\eta) + \cdots = 0.
\end{align*}
Diese Gleichung gestalten wir um, indem wir die Relationen:
\begin{align*}
&\xi^{(r)} + \alpha_1 \xi^{(r-1)} + \cdots = 0, \\
&\xi^{(r+1)} + \alpha_1 \xi^{(r)} + (\alpha_1' + \alpha_2) \xi^{(r-1)} + \cdots = 0
\end{align*}
und die entsprechenden Relationen für $\eta$ benutzen, und finden, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-1-Eq-9}{(9)} die Form hat:
\begin{align*}
&-\alpha_1'(\xi\eta^{(r-1)} - \xi^{(r-1)}\eta) - \alpha_1(\xi'\eta^{(r-1)} - \xi^{(r-1)}\eta') + {} \\
&\qquad + \frac{r(r - 3)}{1 \mathbin{.} 2}(\xi''\eta^{(r-1)} - \xi^{(r-1)}\eta'') + \cdots = 0,
\end{align*}
wo die weggelassenen Glieder nur Ableitungen von niedrigerer als der $(r - 1)^{\mathrm{ten}}$ Ordnung enthalten. Indem wir nunmehr die Coefficienten der einzelnen Ausdrücke $\xi^{(i)}\eta^{(k)} - \xi^{(k)}\eta^{(i)}$ gleich Null setzen, bekommen wir: $r(r - 3) = 0$ und: $\alpha_1 = \alpha_1' = 0$. Es ergiebt sich also, dass $r$ nur dann grösser als 2 sein kann, wenn es gleich 3 ist, und dass für $r = 3$ unsre Differentialgleichung (6) die Form besitzen muss:
\hypertarget{lie-tg-III-de-Kap-1-Eq-12}{}
\begin{equation}
\xi''' + \alpha_2(x)\xi' + \alpha_3(x)\xi = 0. \tag{12}
\end{equation}

Um die Functionen $\alpha_2$ und $\alpha_3$ näher zu bestimmen, bilden wir die Gleichung:
\[
\frac{d^3(\xi\eta' - \xi'\eta)}{dx^3} + \alpha_2 \frac{d(\xi\eta' - \xi'\eta)}{dx} + \alpha_3(\xi\eta' - \xi'\eta) = 0
\]
und finden:
\[
\xi\eta^{(4)} - \xi^{(4)}\eta + 2(\xi'\eta''' - \xi'''\eta') + \alpha_2(\xi\eta'' - \xi''\eta) + \alpha_3(\xi\eta' - \xi'\eta) = 0,
\]
also mit Berücksichtigung der Gleichungen \hyperlink{lie-tg-III-de-Kap-1-Eq-12}{(12)} und:
\[
\xi^{(4)} + \alpha_2\xi'' + (\alpha_2' + \alpha_3)\xi' + \alpha_3'\xi = 0
\]
und der entsprechenden Gleichungen für $\eta$:
\[
(-\alpha_2' + 2\alpha_3)(\xi\eta' - \xi'\eta) = 0.
\]
Demnach muss $\alpha_2' = 2\alpha_3$ sein, das ist aber die einzige Bedingung, der $\alpha_2$ und $\alpha_3$ zu genügen haben.

Setzen wir $\alpha_2(x) = 2\alpha(x)$, so erscheint die Definitionsgleichung der allgemeinsten dreigliedrigen Gruppe der einfach ausgedehnten Mannigfaltigkeit in der Form:
\[
\xi''' + 2\alpha(x)\xi' + \alpha'(x)\xi = 0.
\]

Damit sind alle Gruppen der einfach ausgedehnten Mannigfaltigkeit bestimmt und wir haben den

\par\Needspace{4\baselineskip}
\Folio{10}{Kapitel 1}{lie-III-contents}{\PrintNumber{10}{10}}
\LieSatz{lie-tg-III-de}{1}{2} \textit{Die Definitionsgleichung einer endlichen continuirlichen Gruppe der einfach ausgedehnten Mannigfaltigkeit hat stets eine unter den drei Formen:}
\hypertarget{lie-tg-III-de-Kap-1-Eq-13}{}
\begin{equation}
\left\{\begin{alignedat}{4}
&\xi'   &&+ {}&&\alpha(x)\xi                  &&= 0, \\
&\xi''  &&+ {}&&\alpha(x)\xi'  + \alpha'(x)\xi &&= 0, \\
&\xi''' &&+ {}&&2\alpha(x)\xi' + \alpha'(x)\xi &&= 0;
\end{alignedat}\right. \tag{13}
\end{equation}
\textit{hierbei ist die Function $\alpha(x)$ keiner Beschränkung unterworfen.}

Im Vorstehenden haben wir überhaupt alle Gruppen der einfach ausgedehnten Mannigfaltigkeit gefunden und unter den gefundenen Gruppen sind offenbar auch die drei Typen enthalten, auf die wir im vorigen Paragraphen geführt worden sind; setzen wir nämlich $\alpha = 0$, so erhalten wir die drei Definitionsgleichungen:
\hypertarget{lie-tg-III-de-Kap-1-Eq-14}{}
\begin{equation}
\xi' = 0, \quad \xi'' = 0, \quad \xi''' = 0, \tag{14}
\end{equation}
welche der Reihe nach die drei Gruppen:
\[
\frac{df}{dx}; \quad \frac{df}{dx}, \; x\frac{df}{dx}; \quad \frac{df}{dx}, \; x\frac{df}{dx}, \; x^2\frac{df}{dx}
\]
liefern. Es bleibt daher noch nachzuweisen, dass es möglich ist, die Definitionsgleichungen (13) durch Einführung einer neuen Veränderlichen so umzugestalten, dass sie die einfachen Formen (14) erhalten.

Um diesen Nachweis zu erbringen, denken wir uns: $x_1 = F(x)$ an Stelle von $x$ als neue Veränderliche eingeführt. Dabei nimmt die infinitesimale Transformation:
\[
Xf = \xi(x)\frac{df}{dx}
\]
die Form an:
\[
Xf = \xi(x)\frac{df}{dx} = \xi(x) \cdot F'(x) \cdot \frac{df}{dx_1} = \xi_1(x_1)\frac{df}{dx_1},
\]
es wird also:
\[
\xi = \frac{\xi_1}{F'}.
\]
Ferner wird:
\begin{align*}
\xi' &= \xi_1' - \frac{\xi_1 F''}{F'^2}, \\
\xi'' &= \xi_1'' F' - \xi_1' \frac{F''}{F'} - \xi_1 \frac{F' F''' - 2F''^2}{F'^3}, \\
\xi''' &= \xi_1''' F'^2 - \xi_1' \frac{2F' F''' - 3F''^2}{F'^2} - \xi_1 \frac{d}{dx} \frac{F' F''' - 2F''^2}{F'^3},
\end{align*}
wo der Abkürzung wegen $\xi_1^{(\nu)}$ für $\frac{d^\nu \xi_1}{dx_1^\nu}$ geschrieben ist.

Führen wir jetzt die neue Veränderliche $x_1$ in die Gleichungen \hyperlink{lie-tg-III-de-Kap-1-Eq-13}{(13)} ein, so erhalten diese die folgenden Formen:
\Folio{11}{Kapitel 1}{lie-III-contents}{\PrintNumber{11}{11}}
\begin{align*}
\xi_1'   &+ \phantom{2}\left(\frac{\alpha}{F'} - \frac{F''}{F'^2}\right)\xi_1 = 0, \\
\xi_1''  &+ \phantom{2}\left(\frac{\alpha}{F'} - \frac{F''}{F'^2}\right)\xi_1' + \frac{1}{F'} \frac{d}{dx}\left(\frac{\alpha}{F'} - \frac{F''}{F'^2}\right)\xi_1 = 0, \\
\xi_1''' &+ 2\left(\frac{\alpha}{F'^2} - \frac{F' F''' - \frac{3}{2} F''^2}{F'^4}\right)\xi_1' + \frac{1}{F'} \frac{d}{dx}\left(\frac{\alpha}{F'^2} - \frac{F' F''' - \frac{3}{2} F''^2}{F'^4}\right)\xi_1 = 0,
\end{align*}
sollen aber diese Gleichungen die einfache Gestalt (14) annehmen, so brauchen wir blos in den beiden ersten Fällen für $F$ eine Lösung der Differentialgleichung:
\[
F'' = \alpha F'
\]
einzusetzen, im letzten Falle dagegen eine Lösung der Gleichung:
\[
F' F''' - \frac{3}{2} F''^2 = \alpha F'^2.
\]

Damit ist der verlangte Nachweis geliefert.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{3}

Wir haben bisher die Gruppen der einfach ausgedehnten Mannigfaltigkeit direct bestimmt, ohne von den Theorien des ersten Abschnitts mehr zu benutzen als einige allgemeine Sätze aus den ersten Kapiteln. Es darf aber nicht unerwähnt bleiben, dass die Bestimmung aller Gruppen der einfach ausgedehnten Mannigfaltigkeit schon aus den Ergebnissen des Kap.~29 in Abschnitt I fast unmittelbar folgt.

Wie wir im Anfange von \mbox{\hyperlink{lie-tg-III-de-Par-1}{§~1}} gesehen haben, enthält jede $r$-gliedrige Gruppe der einfach ausgedehnten Mannigfaltigkeit in der Umgebung eines Punktes $x = 0$ von allgemeiner Lage eine infinitesimale Transformation von nullter Ordnung in $x$, ferner je eine von erster, von zweiter, \ldots $(r - 1)^{\mathrm{ter}}$, dagegen keine von $r^{\mathrm{ter}}$ oder höherer Ordnung.

Betrachten wir nun die Fälle $r = 1$, $r = 2$, $r > 2$ etwas näher, so erkennen wir sofort, dass sie genau den drei a. a. O. auf S.~625 unterschiedenen Fällen entsprechen, wenn wir nur daselbst $n = 1$ setzen. Ist nämlich $r = 1$, so enthält unsre $r$-gliedrige Gruppe in der Umgebung von $x = 0$ gerade $n = 1$ infinitesimale Transformationen von nullter, $n^2 - 1 = 0$ von erster und keine von höherer Ordnung. Ist zweitens $r = 2$, so enthält die Gruppe gerade $n$ Transformationen von nullter, $n^2 = 1$ von erster, aber keine von höherer Ordnung. Ist endlich $r > 2$, so enthält die Gruppe $n = 1$ Transformationen von nullter, $n^2 = 1$ von erster und ausserdem noch gewisse von höherer Ordnung. Hieraus folgt, dass wir das Ergebniss, welches in dem Kap.~29 des Abschn. I erhalten wird, sofort auf unsern Fall anwenden können. Thun wir das, so bekommen wir unmittelbar das in \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}} auf \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} ausgesprochene Resultat. Dabei ergiebt sich insbesondere,
\Folio{12}{Kapitel 2}{lie-III-contents}{\PrintNumber{12}{12}}dass die specielle lineare Gruppe eines $n$-fach ausgedehnten Raumes für $n = 1$ in die Gruppe aller Translationen der einfach ausgedehnten Mannigfaltigkeit übergeht.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{2}{Bestimmung aller Untergruppen der allgemeinen projectiven Gruppe auf der Geraden und der allgemeinen linearen homogenen Gruppe in der Ebene.}{Kapitel 2. Bestimmung aller Untergruppen der allgemeinen projectiven Gruppe auf der Geraden und der allgemeinen linearen homogenen Gruppe in der Ebene.}

Die Kenntniss aller Untergruppen der beiden in der Ueberschrift genannten Gruppen ist für die späteren allgemeinen Untersuchungen über die Gruppen der Ebene unentbehrlich\EDNote{fn12}{12}{*)}{Die continuirlichen Untergruppen der allgemeinen linearen homogenen Gruppe: $xp, yp, xq, yq$ in zwei Veränderlichen $x, y$ sind zum ersten Male bestimmt worden im Norwegischen Archiv 1878, vgl. auch Math. Ann. Bd. 16; die Veränderlichen $x, y$ wurden dabei als Cartesische Coordinaten in der Ebene und auch als homogene Coordinaten im Strahlbüschel gedeutet. Später hat \gesperrt{Stephanos} interessante Untersuchungen über die genannte Gruppe angestellt.}. Indem wir diese Untergruppen bestimmen, erhalten wir natürlich zugleich eine Bestimmung aller Untergruppen jeder Gruppe, die mit einer der beiden in der Ueberschrift bezeichneten Gruppen gleichzusammengesetzt ist (s. Abschn. I, Theorem 33, S. 210).

Aus Bequemlichkeitsrücksichten werden wir von jetzt an bei den infinitesimalen Transformationen in einer Veränderlichen $x$ kurz schreiben:
\[
\frac{df}{dx} = p
\]
und ebenso werden wir bei den infinitesimalen Transformationen in zwei Veränderlichen $x, y$ die Abkürzungen anwenden:
\[
\frac{\partial f}{\partial x} = p, \quad \frac{\partial f}{\partial y} = q.
\]
Aehnliche Bezeichnungen haben wir ja schon früher benutzt (s. z. B. Abschn. I, S. 555).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{4}

Die allgemeine projective Gruppe der einfach ausgedehnten Mannigfaltigkeit $x$ ist dreigliedrig, sie soll daher in dem gegenwärtigen Paragraphen kurz „die $G_3$“ genannt werden.

Unsre $G_3$ enthält die $\infty^3$ endlichen Transformationen:
\[
x' = \frac{a_1 x + a_2}{a_3 x + 1},
\]
\Folio{13}{Kapitel 2}{lie-III-contents}{\PrintNumber{13}{13}}erzeugt ist sie von den drei unabhängigen infinitesimalen Transformationen:
\[
X_1 f = p, \quad X_2 f = xp, \quad X_3 f = x^2 p
\]
(s. \mbox{\hyperlink{lie-tg-III-de-Kap-1}{Kap.~1}} oder Abschn. I, S. 554 f.). Ihre allgemeine infinitesimale Transformation besitzt daher die Gestalt:
\[
Xf = (e_1 + e_2 x + e_3 x^2)p,
\]
wo $e_1, e_2, e_3$ willkürliche Constanten bezeichnen.

Die $G_3$ ist transitiv, ja sogar dreifach transitiv (Abschn. I, S. 631 f.), das heisst sie enthält stets eine Transformation, vermöge deren drei beliebige verschiedene Punkte der Mannigfaltigkeit $x$ in drei beliebige andere übergeführt werden können; der unendlich ferne Punkt macht dabei gar keinen Unterschied.

Die Zusammensetzung (Abschn. I, Kap. 17) der $G_3$ wird durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-2-Eq-1}{}
\begin{equation}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f \tag{1}
\end{equation}
bestimmt, ihre adjungirte Gruppe (a. a. O. Kap.~16) lautet demnach folgendermassen:
\begin{alignat*}{4}
E_1 f &= - &&c_2 \frac{\partial f}{\partial e_1} &&- 2e_3 \frac{\partial f}{\partial e_2}, && \\
E_2 f &=   &&e_1 \frac{\partial f}{\partial e_1} &&                        &&- e_3 \frac{\partial f}{\partial e_3}, \\
E_3 f &=   &&                                    &&\phantom{-{}}2e_1 \frac{\partial f}{\partial e_2} &&+ e_2 \frac{\partial f}{\partial e_3}.
\end{alignat*}
Da die $G_3$ keine ausgezeichnete infinitesimale Transformation enthält, so ist diese adjungirte Gruppe dreigliedrig.

Zunächst wollen wir untersuchen, welche Typen von eingliedrigen Untergruppen in unsrer $G_3$ enthalten sind, oder, was auf dasselbe hinauskommt, wir wollen alle in ihr vorhandenen Typen von infinitesimalen Transformationen bestimmen. Dazu bedienen wir uns der im Abschn. I, S. 278---287 entwickelten Vorstellungen und Methoden.

Wir deuten in der allgemeinen infinitesimalen Transformation $Xf$ unsrer $G_3$ die Grössen $e_1, e_2, e_3$ als homogene Punktcoordinaten einer Ebene, dann wird jede infinitesimale Transformation und also auch jede eingliedrige Untergruppe der $G_3$ durch einen Punkt dieser Ebene dargestellt und umgekehrt ist jeder Punkt der Ebene das Bild einer infinitesimalen Transformation und damit zugleich einer eingliedrigen Untergruppe der $G_3$.

Wir denken uns nunmehr die Punkte der Ebene $e_1, e_2, e_3$ durch die adjungirte Gruppe $E_1 f, E_2 f, E_3 f$ unsrer $G_3$ transformirt und suchen alle kleinsten invarianten Mannigfaltigkeiten, die in der Ebene \Folio{14}{Kapitel 2}{lie-III-contents}{\PrintNumber{14}{14}}auftreten (s. Abschn. I, S. 225), das heisst alle invarianten Mannigfaltigkeiten, deren Punkte bei der adjungirten Gruppe so transformirt werden, dass jeder Punkt von allgemeiner Lage auf einer solchen Mannigfaltigkeit in alle andern derartigen Punkte der Mannigfaltigkeit übergeht. Jede solche kleinste invariante Mannigfaltigkeit stellt dann einen Typus von infinitesimalen Transformationen und also auch einen Typus von eingliedrigen Untergruppen der $G_3$ dar. In der angegebenen Weise erhalten wir alle derartigen Typen; denn zwei eingliedrige Untergruppen gehören demselben Typus an, wenn sie innerhalb der $G_3$ mit einander gleichberechtigt sind, das aber tritt dann und nur dann ein, wenn der Bildpunkt der einen durch eine Transformation der adjungirten Gruppe in den Bildpunkt der andern übergeführt werden kann, das heisst, wenn die Bildpunkte beider auf derselben kleinsten invarianten Mannigfaltigkeit liegen.

Gesucht werden also jetzt alle Mannigfaltigkeiten der Ebene $e_1, e_2, e_3$, die bei der adjungirten Gruppe invariant bleiben. Da nun $e_1, e_2, e_3$ homogene Punktcoordinaten sind, so werden die betreffenden Mannigfaltigkeiten durch homogene Gleichungensysteme in $e_1, e_2, e_3$ dargestellt, das heisst durch Gleichungensysteme, welche die infinitesimale Transformation:
\[
Ef = e_1 \frac{\partial f}{\partial e_1} + c_2 \frac{\partial f}{\partial e_2} + c_3 \frac{\partial f}{\partial e_3}
\]
gestatten. Unsre Aufgabe kommt also darauf hinaus, in $e_1, e_2, e_3$ alle Gleichungensysteme zu bestimmen, die bei der viergliedrigen Gruppe: $E_1 f,\allowbreak{} E_2 f,\allowbreak{} E_3 f,\allowbreak{} Ef$ invariant bleiben. Diese Bestimmung führen wir aus nach Anleitung von Abschn. I, Theorem 42, S. 237. Wir bilden also die Matrix:
\hypertarget{lie-tg-III-de-Kap-2-Eq-2}{}
\begin{equation}
\begin{vmatrix}
-e_2 & -2e_3 & 0 \\
e_1 & 0 & -c_3 \\
0 & 2e_1 & e_2 \\
e_1 & e_2 & e_3
\end{vmatrix}. \tag{2}
\end{equation}
Da nicht alle dreireihigen Determinanten dieser Matrix identisch verschwinden, so setzen wir alle dreireihigen Determinanten gleich Null und bekommen so, abgesehen von dem geometrisch bedeutungslosen Gleichungensysteme: $e_1 = e_2 = e_3 = 0$ die Gleichung:
\hypertarget{lie-tg-III-de-Kap-2-Eq-3}{}
\begin{equation}
e_2^2 - 4e_1 e_3 = 0, \tag{3}
\end{equation}
die sicher eine Mannigfaltigkeit von der verlangten Beschaffenheit darstellt. Beachten wir ferner, dass vermöge \hyperlink{lie-tg-III-de-Kap-2-Eq-3}{(3)} nicht alle zweireihigen Determinanten der Matrix (2) verschwinden und dass wir durch \Folio{15}{Kapitel 2}{lie-III-contents}{\PrintNumber{15}{15}}Nullsetzen aller zweireihigen Determinanten nur das unbrauchbare Gleichungensystem: $e_1 = e_2 = e_3 = 0$ bekommen, so erkennen wir, dass die adjungirte Gruppe ausser dem Kegelschnitt (3) keine Punktfigur der Ebene $e_1, e_2, e_3$ invariant lässt.

Damit sind alle Typen von eingliedrigen Untergruppen der $G_3$ gefunden, es sind ihrer zwei: die Untergruppen des ersten Typus werden durch alle Punkte der Ebene dargestellt, die nicht auf dem Kegelschnitt (3) liegen, die Untergruppen des zweiten durch die Punkte dieses Kegelschnitts. Zwei eingliedrige Untergruppen der $G_3$ sind also innerhalb der $G_3$ dann und nur dann mit einander gleichberechtigt, wenn ihre Bildpunkte entweder beide ausserhalb des Kegelschnitts (3) oder beide auf diesem Kegelschnitt liegen.

Wollen wir für jeden der beiden Typen von eingliedrigen Untergruppen einen Repräsentanten haben, so brauchen wir nur irgend zwei Punkte der Ebene auszuwählen, von denen der eine nicht auf dem Kegelschnitte liegt, während der andere darauf liegt. Zwei solche Punkte sind: $e_1 = e_3 = 0$ und $e_2 = e_3 = 0$, also ist die eingliedrige Untergruppe $xp$ ein Repräsentant des ersten, die eingliedrige Untergruppe $p$ einer des zweiten Typus.

Die beiden gefundenen Typen lassen sich in sehr einfacher Weise charakterisiren.

Sucht man nämlich alle Punkte der einfach ausgedehnten Mannigfaltigkeit $x$, die bei der eingliedrigen Gruppe:
\[
Xf = (e_1 + e_2 x + e_3 x^2) p
\]
invariant bleiben, so hat man nur die Gleichung zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-2-Eq-4}{}
\begin{equation}\tag{4}
e_3 x^2 + e_2 x + e_1 = 0
\end{equation}
aufzulösen: die Wurzeln dieser Gleichung sind die Abscissen der gesuchten invarianten Punkte. Ist nun: $e_2^2 - 4 e_1 e_3 \neq 0$, gehört also $Xf$ dem ersten Typus an, so hat die Gleichung \hyperlink{lie-tg-III-de-Kap-2-Eq-4}{(4)} zwei verschiedene Wurzeln, von denen allerdings eine unendlich gross sein kann, folglich lässt $Xf$ in diesem Falle zwei getrennte Punkte invariant, deren einer auch im Unendlichen liegen kann. Ist andrerseits $e_2^2 - 4 e_1 e_3 = 0$, so hat die Gleichung \hyperlink{lie-tg-III-de-Kap-2-Eq-4}{(4)} zwei zusammenfallende Wurzeln, die auch unendlich gross sein können, mithin lässt $Xf$ in diesem Falle einen doppelt zählenden Punkt invariant, der im Endlichen oder im Unendlichen liegen kann. Man sieht leicht, dass in jedem der beiden besprochenen Fälle die eingliedrige Untergruppe $Xf$ durch die Punkte, die sie invariant lässt, vollständig bestimmt ist.

Es seien:
\[
Xf = e_1 X_1 f + e_2 X_2 f + e_3 X_3 f, \quad Yf = \varepsilon_1 X_1 f + \varepsilon_2 X_2 f + \varepsilon_3 X_3 f
\]
\Folio{16}{Kapitel 2}{lie-III-contents}{\PrintNumber{16}{16}}irgend zwei unabhängige infinitesimale Transformationen unsrer $G_3$, es sollen also nicht alle zweireihigen Determinanten der Matrix:
\[
\begin{vmatrix}
e_1 & e_2 & e_3 \\
\varepsilon_1 & \varepsilon_2 & \varepsilon_3
\end{vmatrix}
\]
verschwinden. Durch Combination von $Xf$ mit $Yf$ erhalten wir die infinitesimale Transformation:
\hypertarget{lie-tg-III-de-Kap-2-Eq-5}{}
\begin{equation}\tag{5}
(XY) = (e_1 \varepsilon_2 - e_2 \varepsilon_1) X_1 f + 2(e_1 \varepsilon_3 - e_3 \varepsilon_1) X_2 f + (e_2 \varepsilon_3 - e_3 \varepsilon_2) X_3 f.
\end{equation}

Unter der gemachten Voraussetzung werden $Xf$ und $Yf$ in der Ebene $e_1, e_2, e_3$ durch zwei verschiedene Punkte dargestellt, ebenso $(XY)$ durch einen Punkt mit den homogenen Coordinaten:
\[
\eta_1 = e_1 \varepsilon_2 - e_2 \varepsilon_1, \quad \eta_2 = 2(e_1 \varepsilon_3 - e_3 \varepsilon_1), \quad \eta_3 = e_2 \varepsilon_3 - e_3 \varepsilon_2.
\]
Dieser Punkt lässt sich in sehr einfacher Weise geometrisch definiren; er befriedigt nämlich offenbar die beiden Gleichungen:
\[
e_2 \eta_2 - 2 e_1 \eta_3 - 2 e_3 \eta_1 = 0, \quad \varepsilon_2 \eta_2 - 2 \varepsilon_1 \eta_3 - 2 \varepsilon_3 \eta_1 = 0,
\]
er liegt mithin sowohl auf der Polare von $e_1, e_2, e_3$ in Bezug auf den Kegelschnitt (3) als auf der Polare von $\varepsilon_1,\allowbreak{} \varepsilon_2,\allowbreak{} \varepsilon_3$. Mit andern Worten:

\textit{Sind $Xf$ und $Yf$ irgend zwei unabhängige infinitesimale Transformationen unsrer $G_3$, so findet man den Bildpunkt der infinitesimalen Transformation $(XY)$, indem man die Bildpunkte von $Xf$ und $Yf$ durch eine Gerade verbindet und den Pol dieser Geraden in Bezug auf den Kegelschnitt: $e_2^2 - 4 e_1 e_3 = 0$ sucht.}

Diese geometrische Construction des Bildpunktes von $(XY)$ aus den Bildpunkten von $Xf$ und $Yf$ zeigt deutlich, dass zwei unabhängige infinitesimale Transformationen unserer $G_3$ niemals vertauschbar sind (vgl. \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}}). Sind nämlich $Xf$ und $Yf$ von einander unabhängig, so sind ihre Bildpunkte verschieden und die Verbindungslinie ihrer Bildpunkte besitzt stets einen ganz bestimmten Pol, also kann der Ausdruck $(XY)$ niemals identisch verschwinden.

Nunmehr ist es sehr leicht, alle zweigliedrigen Untergruppen der $G_3$ anzugeben.

Sind $Xf$ und $Yf$ zwei unabhängige infinitesimale Transformationen einer solchen Untergruppe, so lautet die allgemeine infinitesimale Transformation derselben: $\lambda Xf + \mu Yf$, also wird die Untergruppe in der Ebene: $e_1, e_2, e_3$ durch eine Gerade dargestellt. Damit nun aber $Xf$ und $Yf$ wirklich eine zweigliedrige Untergruppe erzeugen, ist noch nothwendig und hinreichend, dass eine Gleichung von der Form:
\[
(XY) = c_1 Xf + c_2 Yf
\]
besteht, mit andern Worten: eine Gerade der Ebene $e_1, e_2, e_3$ stellt nur dann eine zweigliedrige Untergruppe der $G_3$ dar, wenn sie ihren
\Folio{17}{Kapitel 2}{lie-III-contents}{\PrintNumber{17}{17}}Pol in Bezug auf den Kegelschnitt (3) enthält, das heisst wenn sie eine Tangente dieses Kegelschnitts ist. Also:

\textit{Die zweigliedrigen Untergruppen der $G_3$ werden in der Ebene $e_1, e_2, e_3$ durch die Tangenten des Kegelschnitts: $e_2^2 - 4 e_1 e_3 = 0$ dargestellt.}

Es ist klar, dass vermöge der adjungirten Gruppe $E_1 f, E_2 f, E_3 f$ jede Tangente des Kegelschnitts in jede andere übergeführt werden kann, demnach sind die zweigliedrigen Untergruppen unsrer $G_3$ alle innerhalb der $G_3$ mit einander gleichberechtigt: es giebt in der $G_3$ nur einen einzigen Typus von zweigliedrigen Untergruppen. Als Repräsentanten dieses Typus können wir die Tangente im Punkte $e_2 = e_3 = 0$ wählen. Die Gleichung dieser Tangente lautet $e_3 = 0$, demnach finden wir als Repräsentanten die Untergruppe: $p, xp$. Es ist das die grösste in der $G_3$ enthaltene Untergruppe, die den unendlich fernen Punkt invariant lässt. Da nun vermöge unsrer $G_3$ jeder Punkt $x$, auch der unendlich ferne in jeden andern übergeführt werden kann, so ergiebt sich, dass jede zweigliedrige Untergruppe unsrer $G_3$ einen Punkt im Endlichen oder Unendlichen stehen lässt und durch die Angabe dieses invarianten Punktes vollständig bestimmt ist.

Wir fassen jetzt die gewonnenen Ergebnisse zusammen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{2} \gesperrt{\textit{Jede Untergruppe der allgemeinen projectiven Gruppe: $p, xp, x^2 p$ der einfach ausgedehnten Mannigfaltigkeit $x$ ist innerhalb dieser Gruppe mit einer der drei Untergruppen:}}
\[
\boxed{p,\; xp} \qquad \boxed{xp} \qquad \boxed{p}
\]
\gesperrt{\textit{gleichberechtigt; im ersten dieser drei möglichen Fälle lässt sie einen Punkt invariant, im zweiten lässt sie zwei getrennte, im dritten lässt sie zwei zusammenfallende Punkte invariant und zwar ist sie jedesmal durch Angabe der bei ihr invarianten Punkte vollständig bestimmt.}}

Es versteht sich von selbst, dass die vorstehenden Entwickelungen, soweit sie blos von der Zusammensetzung der Gruppe $p, xp, x^2 p$ abhängen, überhaupt auf jede dreigliedrige Gruppe $X_1 f, X_2 f, X_3 f$ von der Zusammensetzung:
\begin{equation}\tag{1}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\end{equation}
Anwendung finden. Insbesondere ergiebt sich sofort, dass jede Untergruppe einer solchen Gruppe innerhalb der Gruppe mit einer der drei Untergruppen:
\[
\boxed{X_1 f,\; X_2 f} \qquad \boxed{X_2 f} \qquad \boxed{X_1 f}
\]
gleichberechtigt ist.

\Folio{18}{Kapitel 2}{lie-III-contents}{\PrintNumber{18}{18}}
Wir wollen jetzt noch einen bemerkenswerthen Satz ableiten, der uns später von Nutzen sein wird.

Es seien:
\[
Y_i f = \alpha_{i1} X_1 f + \alpha_{i2} X_2 f + \alpha_{i3} X_3 f \range{i = 1, 2, 3}
\]
irgend drei infinitesimale Transformationen einer dreigliedrigen Gruppe $X_1 f, X_2 f, X_3 f$, von der wir annehmen, dass sie die Zusammensetzung (1) hat. Deuten wir nun wie oben die $\infty^2$ infinitesimalen Transformationen $e_1 X_1 f + e_2 X_2 f + e_3 X_3 f$ als Punkte einer Ebene, indem wir $e_1, e_2, e_3$ als homogene Punktcoordinaten auffassen, so werden $Y_1 f, Y_2 f, Y_3 f$ durch drei Punkte dargestellt, ferner wird $(Y_1 Y_2)$ der Pol der Geraden zwischen den Punkten $Y_1 f$ und $Y_2 f$ in Bezug auf den Kegelschnitt: $e_2^2 - 4 e_1 e_3 = 0$ und $(Y_1 Y_3)$ wird der Pol der Geraden zwischen $Y_1 f$ und $Y_3 f$. Hieraus folgt, dass $Y_1 f$ der Pol der Geraden ist, welche die beiden Punkte $(Y_1 Y_2)$ und $(Y_1 Y_3)$ mit einander verbindet, es muß
also eine Relation von der Form:
\[
\bigl((Y_1 Y_2),\; (Y_1 Y_3)\bigr) = \varrho \mathbin{.} Y_1 f
\]
bestehen, wo $\varrho$ eine Constante bezeichnet. Durch Ausrechnung findet man $\varrho$ sehr leicht und damit den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{2}{1} \textit{Ist $X_1 f, X_2 f, X_3 f$ eine dreigliedrige Gruppe von der Zusammensetzung:}
\begin{equation}\tag{1}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f,
\end{equation}
\textit{und sind:}
\[
Y_i f = \alpha_{i1} X_1 f + \alpha_{i2} X_2 f + \alpha_{i3} X_3 f \range{i = 1, 2, 3}
\]
\textit{irgend drei infinitesimale Transformationen dieser Gruppe, so besteht eine Relation von der Gestalt:}
\hypertarget{lie-tg-III-de-Kap-2-Eq-6}{}
\begin{equation}\tag{6}
\bigl((Y_1 Y_2),\; (Y_1 Y_3)\bigr) = 2 \begin{vmatrix}
\alpha_{11} & \alpha_{12} & \alpha_{13} \\
\alpha_{21} & \alpha_{22} & \alpha_{23} \\
\alpha_{31} & \alpha_{32} & \alpha_{33}
\end{vmatrix} \cdot Y_1 f.
\end{equation}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{5}

Wir wenden uns zur Betrachtung der allgemeinen linearen homogenen Gruppe:
\hypertarget{lie-tg-III-de-Kap-2-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{aligned}
x' &= a_1 x + a_2 y \\
y' &= a_3 x + a_4 y
\end{aligned}\right.
\end{equation}
einer zweifach ausgedehnten Mannigfaltigkeit $x, y$.

Diese Gruppe ist viergliedrig, sie soll daher in dem gegenwärtigen Paragraphen kurz „die $G_4$“ genannt werden; erzeugt ist sie von den vier unabhängigen infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-2-Eq-8}{}
\begin{equation}\tag{8}
xp,\; yp,\; xq,\; yq.
\end{equation}

\Folio{19}{Kapitel 2}{lie-III-contents}{\PrintNumber{19}{19}}
Aus Abschn. I, Theorem 98, S. 561 geht hervor, dass unsre $G_4$ nur zwei invariante Untergruppen enthält, nämlich die specielle lineare homogene:
\hypertarget{lie-tg-III-de-Kap-2-Eq-9}{}
\begin{equation}\tag{9}
xq,\; xp - yq,\; yp,
\end{equation}
die dreigliedrig ist, und ausserdem noch eine eingliedrige, die von der ausgezeichneten infinitesimalen Transformation:
\[
xp + yq
\]
erzeugt ist. Namentlich ist die dreigliedrige Gruppe (9) wichtig, denn sie ist (Abschn. I, Theorem 96, S. 558) mit der allgemeinen projectiven Gruppe der einfach ausgedehnten Mannigfaltigkeit holoedrisch isomorph; wählt man als Punktcoordinate der einfach ausgedehnten Mannigfaltigkeit die Veränderliche $\mathfrak{x}$ und ordnet man den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-2-Eq-9}{(9)} der Reihe nach die Transformationen:
\hypertarget{lie-tg-III-de-Kap-2-Eq-10}{}
\begin{equation}\tag{10}
+\mathfrak{p}, \quad -2\mathfrak{x}\mathfrak{p}, \quad -\mathfrak{x}^2\mathfrak{p}
\end{equation}
zu, so tritt der holoedrische Isomorphismus der beiden Gruppen (9) und (10) sofort zu Tage.

Da es sich empfiehlt, das Vorhandensein der beiden invarianten Untergruppen unsrer $G_4$ sichtbar zu machen, so ersetzen wir von jetzt ab die vier unabhängigen infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-2-Eq-8}{(8)} unsrer $G_4$ durch die vier folgenden:
\begin{gather*}
X_1 f = xq, \quad X_2 f = xp - yq, \quad X_3 f = yp, \\
X_4 f = xp + yq.
\end{gather*}
Die Zusammensetzung unsrer $G_4$ wird dann durch die Gleichungen:
\begin{gather*}
(X_1 X_2) = -2 X_1 f, \quad (X_1 X_3) = X_2 f, \quad (X_2 X_3) = -2 X_3 f \\
(X_1 X_4) = (X_2 X_4) = (X_3 X_4) = 0
\end{gather*}
dargestellt.

Zunächst bestimmen wir wieder alle in der $G_4$ vorhandenen Typen von eingliedrigen Untergruppen. Zu diesem Zwecke deuten wir in der allgemeinen infinitesimalen Transformation:
\[
e_1 xq + e_2 (xp - yq) + e_3 yp + e_4 (xp + yq)
\]
unsrer $G_4$ die Grössen $e_1 \ldots e_4$ als homogene Punktcoordinaten eines dreifach ausgedehnten Raumes. Sodann denken wir uns diesen Raum durch die adjungirte Gruppe:
\begin{alignat*}{4}
E_1 f &= \phantom{-}2 e_2 \frac{\partial f}{\partial e_1} &&{}- e_3 \frac{\partial f}{\partial e_2} && \\
E_2 f &= -2 e_1 \frac{\partial f}{\partial e_1} && &&{}+ 2 e_3 \frac{\partial f}{\partial e_3} \\
E_3 f &= && \phantom{{}-{}} e_1 \frac{\partial f}{\partial e_2} &&{}- 2 e_2 \frac{\partial f}{\partial e_3} \\
E_4 f &= 0 && &&
\end{alignat*}
\Folio{20}{Kapitel 2}{lie-III-contents}{\PrintNumber{20}{20}}unsrer $G_4$ transformirt und suchen alle kleinsten bei der adjungirten Gruppe invarianten Mannigfaltigkeiten auf, mit andern Worten: wir suchen in den Veränderlichen $e_1 \ldots e_4$ alle Gleichungensysteme, welche die infinitesimalen Transformationen $E_1 f \ldots E_4 f$ und ausserdem noch die Transformation:
\[
Ef = e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3} + e_4 \frac{\partial f}{\partial e_4}
\]
gestatten. Die identisch verschwindende Transformation $E_4 f$ können wir dabei natürlich von vornherein weglassen.

Die Transformationen $E_1 f,\allowbreak{} E_2 f,\allowbreak{} E_3 f,\allowbreak{} Ef$ erzeugen eine viergliedrige Gruppe, deren Determinante
\hypertarget{lie-tg-III-de-Kap-2-Eq-11}{}
\begin{equation}\tag{11}
\begin{vmatrix}
2 e_2 & -e_3 & 0 & 0 \\
-2 e_1 & 0 & 2 e_3 & 0 \\
0 & e_1 & -2 e_2 & 0 \\
e_1 & e_2 & e_3 & e_4
\end{vmatrix}
\end{equation}
identisch verschwindet, während ihre dreireihigen Unterdeterminanten nicht alle identisch null sind. Die vier Gleichungen:
\[
E_1 f = 0, \quad E_2 f = 0, \quad E_3 f = 0, \quad Ef = 0
\]
haben daher eine Lösung gemein, die gleich einer willkürlichen Constanten gesetzt eine Schaar von $\infty^1$ invarianten Flächen liefert, nämlich die Schaar der Flächen zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-2-Eq-12}{}
\begin{equation}\tag{12}
\frac{e_2^2 + e_1 e_3}{e_4^2} = \mathrm{const.},
\end{equation}
unter denen als Gränzfälle ein Kegel: $e_2^2 + e_1 e_3 = 0$ und eine doppeltzählende Ebene: $e_4^2 = 0$ enthalten sind.

Um die übrigen invarianten Mannigfaltigkeiten zu finden, müssen wir die drei- und die zweireihigen Unterdeterminanten von \hyperlink{lie-tg-III-de-Kap-2-Eq-11}{(11)} gleich Null setzen. Durch Nullsetzen der dreireihigen Unterdeterminanten erhalten wir erstens das Gleichungensystem:
\hypertarget{lie-tg-III-de-Kap-2-Eq-13}{}
\begin{equation}\tag{13}
e_2^2 + e_1 e_3 = 0, \quad e_4 = 0,
\end{equation}
also einen invarianten Kegelschnitt: die Schnittcurve des invarianten Kegels: $e_2^2 + e_1 e_3 = 0$ mit der invarianten Ebene $e_4 = 0$. Zweitens erhalten wir:
\hypertarget{lie-tg-III-de-Kap-2-Eq-14}{}
\begin{equation}\tag{14}
e_1 = e_2 = e_3 = 0,
\end{equation}
also einen invarianten Punkt: die Spitze des invarianten Kegels $e_2^2 + e_1 e_3 = 0$; es ist das der Bildpunkt der ausgezeichneten infinitesimalen Transformation unsrer $G_4$, der Transformation $xp + yq$. Durch Nullsetzen aller zweireihigen Unterdeterminanten erhalten wir nur das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-2-Eq-14}{(14)}, also nichts neues.

\Folio{21}{Kapitel 2}{lie-III-contents}{\PrintNumber{21}{21}}
Damit sind alle bei der Gruppe $E_1f \ldots E_4f$ invarianten Mannigfaltigkeiten des Raumes $e_1 \ldots e_4$ gefunden, denn der Kegelschnitt (13) enthält augenscheinlich keine kleinere invariante Mannigfaltigkeit. Uebrigens hätten wir das Auftreten der Ebene $e_4 = 0$ und des darin liegenden Kegelschnitts (13) voraussehen können, denn die dreigliedrige invariante Untergruppe (9) unsrer $G_4$ wird in dem Raume $e_1 \ldots e_4$ gerade durch die Ebene $e_4 = 0$ abgebildet; andrerseits werden die Punkte der Ebene $e_4 = 0$ bei der adjungirten Gruppe $E_1f \ldots E_4f$ offenbar genau so transformirt, wie bei der adjungirten Gruppe $E_1f, E_2f, E_3f$ der dreigliedrigen Gruppe (9), denn $E_4f$ lässt alle Punkte des Raumes und also auch alle Punkte der Ebene $e_4 = 0$ stehen. Aus den Entwickelungen des vorigen Paragraphen ergiebt sich nunmehr sofort, dass in der Ebene $e_4 = 0$ keine andre invariante Mannigfaltigkeit auftritt als ein gewisser Kegelschnitt.

Erwähnt mag noch werden, dass die Gruppe $E_1f, E_2f, E_3f$ nur eine andere Form einer sehr bekannten Gruppe ist. Denkt man sich nämlich das homogene Coordinatensystem im Raume $e_1 \ldots e_4$ so gewählt, dass die Ebene $e_4 = 0$ in die unendlich ferne Ebene übergeht und der Kegelschnitt (13) in den imaginären Kugelkreis, so ist unsre Gruppe nichts andres als die Gruppe aller Rotationen um den Punkt $e_1 = e_2 = e_3 = 0$; die $\infty^1$ Flächen zweiten Grades (12) werden einfach die $\infty^1$ Kugeln mit dem Mittelpunkte $e_1 = e_2 = e_3 = 0$.

Nachdem wir alle bei der Gruppe $E_1f \ldots E_4f$ invarianten Mannigfaltigkeiten gefunden haben, können wir sofort alle Typen von infinitesimalen Transformationen oder, was auf dasselbe hinauskommt, alle Typen von eingliedrigen Untergruppen unsrer $G_4$ angeben. Jeder solche Typus wird ja im Raume $e_1 \ldots e_4$ durch eine bei der adjungirten Gruppe $E_1f \ldots E_4f$ invariante Mannigfaltigkeit dargestellt und zwar durch eine sogenannte kleinste invariante Mannigfaltigkeit (s. \mbox{\hyperlink{lie-tg-III-de-S-14}{S.~14}}). Es ergiebt sich auf diese Weise Folgendes:

1) Jede nicht ausgeartete unter den $\infty^1$ Flächen zweiten Grades (12) stellt einen Typus dar, nur müssen jedesmal alle Punkte des Kegelschnitts (13) von der Fläche ausgeschlossen werden. Das sind also $\infty^1$ verschiedene Typen.

2) Der Kegel $e_2^2 + e_1 e_3 = 0$ stellt einen Typus dar, wenn man die Spitze und den Kegelschnitt (13) weglässt.

Die übrigen Typen sind:

3) Die Ebene $e_4 = 0$ mit Ausschluss des Kegelschnitts (13).

4) Der Kegelschnitt (13).

5) Die Spitze $e_1 = e_2 = e_3 = 0$ des Kegels $e_2^2 + e_1 e_3 = 0$.

Wollen wir für jeden der gefundenen Typen einen Repräsentanten
\Folio{22}{Kapitel 2}{lie-III-contents}{\PrintNumber{22}{22}}haben, so müssen wir jedesmal auf der betreffenden kleinsten invarianten Mannigfaltigkeit einen Punkt auswählen. Im ersten Falle z. B. wird die invariante Mannigfaltigkeit durch eine Gleichung von der Form:
\[
e_4^2 = c^2(e_2^2 + e_1 e_3)
\]
dargestellt, wo $c$ eine endliche von Null verschiedene Constante bedeutet und wo $e_1 \ldots e_4$ alle Werthe annehmen können, welche die Gleichungen \hyperlink{lie-tg-III-de-Kap-2-Eq-13}{(13)} nicht erfüllen. Wir können daher wählen:
\[
e_1 = e_3 = 0, \quad e_2 = 1
\]
und etwa: $e_4 = c$, für die $\infty^1$ Typen von der ersten Art erhalten wir dann die $\infty^1$ Repräsentanten:
\[
1) \qquad xp - yq + c(xp + yq) \qquad (c \neq 0).
\]
Zu bemerken ist hier, dass zwei entgegengesetzt gleiche Werthe von $c$ stets zwei infinitesimale Transformationen liefern, die auf derselben Fläche zweiten Grades liegen, die also innerhalb der $G_4$ mit einander gleichberechtigt sind. Es liegt das daran, dass die Gleichung $e_4^2 = c^2$ sowohl durch $e_4 = c$ als durch $e_4 = -c$ befriedigt wird.

In ähnlicher Weise können wir zu Repräsentanten der übrigen Typen die nachstehenden eingliedrigen Gruppen wählen:
\[
2)\; xq + xp + yq, \qquad 3)\; xp - yq, \qquad 4)\; xq, \qquad 5)\; xp + yq.
\]

Jetzt bleiben noch alle zwei- und alle dreigliedrigen Untergruppen unsrer $G_4$ zu bestimmen.

Es seien:
\[
Y_i f = \alpha_i xq + \beta_i(xp - yq) + \gamma_i yp + \delta_i(xp + yq) \range{i = 1, 2}
\]
zwei unabhängige infinitesimale Transformationen unsrer $G_4$. Lassen wir aus ihnen die Glieder mit $xp + yq$ weg, so erhalten wir die beiden verkürzten infinitesimalen Transformationen:
\[
\overline{Y}_i f = \alpha_i xq + \beta_i(xp - yq) + \gamma_i yp \range{i = 1, 2}.
\]
Diese verkürzten Transformationen brauchen allerdings nicht mehr unabhängig von einander zu sein, jedenfalls ist aber:
\hypertarget{lie-tg-III-de-Kap-2-Eq-15}{}
\begin{equation}\tag{15}
(Y_1 Y_2) = (\overline{Y}_1 \overline{Y}_2),
\end{equation}
da ja $xp + yq$ mit allen infinitesimalen Transformationen der $G_4$ vertauschbar ist.

Die Gleichung \hyperlink{lie-tg-III-de-Kap-2-Eq-15}{(15)} führt uns zu einer sehr einfachen Construction des Bildpunktes von $(Y_1 Y_2)$ aus den Bildpunkten von $Y_1 f$ und $Y_2 f$.

Offenbar gehören nämlich die verkürzten infinitesimalen Transformationen $\overline{Y}_1 f$ und $\overline{Y}_2 f$ der speciellen linearen homogenen Gruppe:
\Folio{23}{Kapitel 2}{lie-III-contents}{\PrintNumber{23}{23}}$xq, xp - yq, yp$ an und werden daher durch Punkte in der Ebene $e_4 = 0$ dargestellt. Die Bildpunkte von $\overline{Y}_1 f$ und $\overline{Y}_2 f$ erhält man, wenn man die Bildpunkte von $Y_1 f$ und $Y_2 f$ mit dem Punkte $xp + yq$, also mit der Spitze des Kegels $e_2^2 + e_1 e_3 = 0$ durch gerade Linien verbindet und die Schnittpunkte dieser Geraden mit der Ebene $e_4 = 0$ aufsucht, oder kürzer: indem man die Punkte $Y_1 f$ und $Y_2 f$ vom Punkte $xp + yq$ aus auf die Ebene $e_4 = 0$ projicirt. Den Punkt $(Y_1 Y_2) = (\overline{Y}_1 \overline{Y}_2)$ findet man daher, wenn man in der Ebene $e_4 = 0$ zu der Verbindungslinie der beiden Punkte $\overline{Y}_1 f,\allowbreak{} \overline{Y}_2 f$ den Pol in Bezug auf den Kegelschnitt (13) sucht.

Die angegebene Construction für den Punkt $(Y_1 Y_2)$ liefert im Allgemeinen stets einen ganz bestimmten Punkt der Ebene: $e_4 = 0$, keinen bestimmten Punkt liefert sie nur dann, wenn die Verbindungslinie der Punkte $Y_1 f$ und $Y_2 f$ durch den Punkt $xp + yq$ geht, dann fallen nämlich entweder die beiden Punkte $\overline{Y}_1 f$ und $\overline{Y}_2 f$ zusammen und es wird $(Y_1 Y_2) = (\overline{Y}_1 \overline{Y}_2) = 0$, oder einer der Punkte $Y_1 f$ und $Y_2 f$ fällt mit dem Punkte $xp + yq$ zusammen und es wird $(Y_1 Y_2) = 0$. Hieraus folgt, \textit{dass zwei unabhängige infinitesimale Transformationen unsrer $G_4$ dann und nur dann vertauschbar sind, wenn die Verbindungslinie ihrer Bildpunkte durch den Punkt $xp + yq$ geht.}

Damit sind alle zweigliedrigen Untergruppen unsrer $G_4$ gefunden, deren infinitesimale Transformationen vertauschbar sind; jede solche Untergruppe wird durch eine Gerade dargestellt, die den Punkt $xp + yq$ enthält. Nun kann aber bei der adjungirten Gruppe unsrer $G_4$ augenscheinlich jede Gerade durch den Punkt $xp + yq$, die keine Erzeugende des Kegels $e_2^2 + e_1 e_3 = 0$ ist, in jede andere Gerade von derselben Beschaffenheit übergehen und ebenso kann jede Erzeugende dieses Kegels in jede andre übergehen. Mit andern Worten:

In unsrer $G_4$ giebt es zwei Typen von zweigliedrigen Untergruppen mit vertauschbaren infinitesimalen Transformationen. Die Untergruppen vom ersten Typus werden durch die Geraden des Raumes $e_1 \ldots e_4$ dargestellt, welche den Punkt $xp + yq$ enthalten, aber keine Erzeugenden des Kegels $e_2^2 + e_1 e_3 = 0$ sind, die vom zweiten Typus sind die Erzeugenden dieses Kegels. Zu Repräsentanten der beiden Typen können wir die zweigliedrigen Untergruppen:
\[
xp - yq,\; xp + yq \quad \text{und} \quad xq,\; xp + yq
\]
wählen.

Jede noch übrige zweigliedrige Untergruppe der $G_4$ wird durch eine Gerade dargestellt, die den Punkt $xp + yq$ nicht trifft. Diese Gerade liegt entweder ganz in der Ebene $e_4 = 0$ oder sie hat mit dieser Ebene blos einen Punkt gemein. Im ersten Falle haben wir
\Folio{24}{Kapitel 2}{lie-III-contents}{\PrintNumber{24}{24}}es offenbar mit einer Untergruppe der speciellen linearen homogenen Gruppe: $xq, xp - yq, yp$ zu thun, die betreffende Untergruppe wird daher nothwendig durch eine Tangente des Kegelschnitts (13) dargestellt. Im zweiten Falle seien $Y_1 f$ und $Y_2 f$ zwei unabhängige infinitesimale Transformationen der Untergruppe, dann muss der Punkt $(Y_1 Y_2)$, der ein ganz bestimmter Punkt der Ebene $e_4 = 0$ ist, auf der Geraden zwischen $Y_1 f$ und $Y_2 f$ liegen, es muss also $(Y_1 Y_2)$ eben der Punkt sein, den die Verbindungslinie von $Y_1 f$ und $Y_2 f$ mit der Ebene $e_4 = 0$ gemein hat. Man erkennt hieraus leicht, dass der Punkt $(Y_1 Y_2)$ auf dem Kegelschnitt (13) liegen und dass die Gerade zwischen $Y_1 f$ und $Y_2 f$ in einer Tangentialebene des Kegels $e_2^2 + e_1 e_3 = 0$ enthalten sein muss. Umgekehrt stellt auch wirklich jede Gerade, die den Kegelschnitt (13) trifft und in einer Tangentialebene des Kegels $e_2^2 + e_1 e_3 = 0$ liegt, eine zweigliedrige Untergruppe dar.

Damit sind alle zweigliedrigen Untergruppen der $G_4$ gefunden, deren infinitesimale Transformationen nicht vertauschbar sind. Es sind das erstens alle Tangenten des Kegelschnitts (13) in der Ebene $e_4 = 0$ und zweitens alle Tangenten des Kegels $e_2^2 + e_1 e_3 = 0$, die den Kegelschnitt (13) treffen, aber weder durch den Punkt $xp + yq$ gehen, noch in der Ebene $e_4 = 0$ liegen.

Die Untergruppen der ersten Kategorie sind innerhalb der $G_4$ alle mit einander gleichberechtigt und bilden einen Typus für sich, zu dessen Repräsentanten wir die Gruppe:
\[
xq,\; xp - yq
\]
wählen können.

Was die Untergruppen der zweiten Kategorie anbetrifft, so bedenke man, dass die nicht ausgearteten unter den Flächen zweiten Grades (12) sämmtlich den Kegel $e_2^2 + e_1 e_3 = 0$ längs des Kegelschnitts (13) berühren, dass also die Erzeugenden dieser Flächen zweiten Grades alle auf den Tangentialebenen des Kegels $e_2^2 + e_1 e_3 = 0$ liegen. Die Untergruppen der zweiten Kategorie werden also im Raume $e_1 \ldots e_4$ durch die Erzeugenden der nicht ausgearteten unter den Flächen zweiten Grades (12) dargestellt. Nun geht bei der adjungirten Gruppe jeder Punkt einer solchen Fläche zweiten Grades, der nicht auf dem Kegel (13) liegt, in jeden andern über, also kann auch jede Erzeugende der Fläche in jede andere Erzeugende derselben Schaar auf der Fläche übergeführt werden, dagegen kann eine solche Erzeugende bei der adjungirten Gruppe niemals in eine Erzeugende einer andern Fläche zweiten Grades und auch nie in eine Erzeugende der andern Schaar auf derselben Fläche übergehen; das letztere folgt daraus, dass die adjungirte Gruppe continuirlich ist. Demnach zerfallen die zweigliedrigen
\Folio{25}{Kapitel 2}{lie-III-contents}{\PrintNumber{25}{25}}Untergruppen der zweiten Kategorie in unendlich viele Typen. Jede nicht ausgeartete unter den Flächen zweiten Grades (12) liefert zwei solche Typen, der eine wird von der ersten Schaar von Erzeugenden der Fläche dargestellt, der andere von der zweiten Schaar. Um für jeden solchen Typus einen Repräsentanten zu haben, brauchen wir nur in irgend einer Tangentialebene des Kegels $e_2^2 + e_1 e_3 = 0$ alle Tangenten dieses Kegels anzugeben, die den Kegelschnitt (13) treffen, aber weder in der Ebene $e_4 = 0$ liegen, noch durch den Punkt $xp + yq$ gehen, denn jede Tangentialebene des Kegels geht ja bei der adjungirten Gruppe in jede andere über. Wählen wir z. B. die Tangentialebene des Kegels, welche den Punkt $xq$ enthält, so bekommen wir für unsre unendlich vielen Typen die Repräsentanten:
\[
xq,\; xp - yq + c(xp + yq),
\]
wo $c$ eine endliche von $0$ verschiedene Constante bezeichnet. Hier liefern entgegengesetzt gleiche Werthe von $c$ stets Untergruppen, die durch zwei Erzeugende derselben Fläche zweiten Grades dargestellt werden, aber diese Erzeugenden gehören verschiedenen Schaaren an, also sind die betreffenden beiden Untergruppen innerhalb der $G_4$ nicht mit einander gleichberechtigt.

Endlich sind noch die dreigliedrigen Untergruppen unsrer $G_4$ zu bestimmen.

Eine dreigliedrige Untergruppe $g_3$ der $G_4$ wird im Raume $e_1 \ldots e_4$ durch eine Ebene dargestellt. Fällt diese Ebene mit der Ebene $e_4 = 0$ zusammen, so ist die $g_3$ nichts anderes als die dreigliedrige invariante Untergruppe:
\begin{equation}\tag{9}
xq,\; xp - yq,\; yp
\end{equation}
der $G_4$. In jedem andern Falle schneidet die Bildebene von $g_3$ die Ebene $e_4 = 0$ in einer Geraden, die nothwendig eine zweigliedrige Untergruppe der $G_4$ und zugleich eine Untergruppe der Gruppe (9) darstellt. Hieraus folgt, dass die betreffende Gerade eine Tangente des Kegelschnitts (13) ist und dass die Bildebene der Untergruppe $g_3$ diesen Kegelschnitt berührt. Sind nun $Y_1 f$ und $Y_2 f$ irgend zwei unabhängige infinitesimale Transformationen von $g_3$ und hat $Y_1 f$ seinen Bildpunkt auf der erwähnten Kegelschnittstangente, während der Bildpunkt von $Y_2 f$ nicht auf dieser Tangente liegt, so muss die infinitesimale Transformation $(Y_1 Y_2)$ entweder identisch verschwinden oder ihren Bildpunkt auf jener Tangente haben; das erste tritt nur ein, wenn die drei Punkte $Y_1 f, Y_2 f$ und $xp + yq$ in einer Geraden liegen, das zweite nur dann, wenn die Ebene, welche durch $Y_2 f$ und die Tangente \Folio{26}{Kapitel 2}{lie-III-contents}{\PrintNumber{26}{26}}bestimmt ist, auch den Punkt $xp + yq$ enthält. Folglich muss die Bildebene von $g_3$, wenn sie nicht mit der Ebene $e_4 = 0$ zusammenfällt, durch den Punkt $xp + yq$ gehen, sie muss eine Tangentialebene des Kegels $e_2^2 + e_1 e_3 = 0$ sein. Wirklich stellt auch, wie man sich leicht überzeugt, jede Tangentialebene dieses Kegels eine dreigliedrige Untergruppe der $G_4$ dar. Alle diese Untergruppen sind innerhalb der $G_4$ mit einander gleichberechtigt, denn bei der adjungirten Gruppe der $G_4$ geht jede Tangentialebene des Kegels in jede andre über.

Es giebt demnach zwei Typen von dreigliedrigen Untergruppen unsrer $G_4$. Der erste Typus wird von der invarianten Untergruppe:
\[
xq,\; xp - yq,\; yp
\]
allein gebildet, die Gruppen des zweiten Typus werden im Raume $e_1 \ldots e_4$ durch die Tangentialebenen des Kegels: $e_2^2 + e_1 e_3 = 0$ abgebildet; ein Repräsentant dieses Typus ist die Gruppe:
\[
xq,\; xp - yq,\quad xp + yq.
\]

Fassen wir jetzt die gewonnenen Ergebnisse zusammen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{3} \gesperrt{\textit{Ist eine Untergruppe der allgemeinen linearen homogenen Gruppe $G_4$:}}
\[
xq,\; xp - yq,\; yp,\; xp + yq
\]
\gesperrt{\textit{der Ebene $x, y$}} \textbf{dreigliedrig}\gesperrt{\textit{, so ist sie entweder die invariante Untergruppe:}}
\begin{equation}\tag*{1}
\boxed{xq,\; xp - yq,\; yp}
\end{equation}
\gesperrt{\textit{oder sie ist innerhalb der allgemeinen linearen homogenen Gruppe mit der Untergruppe:}}
\begin{equation}\tag*{2}
\boxed{xq,\; xp - yq,\; xp + yq}
\end{equation}
\gesperrt{\textit{gleichberechtigt; jede}} \textbf{zweigliedrige} \gesperrt{\textit{Untergruppe der $G_4$ ist innerhalb der $G_4$ mit einer der Untergruppen:}}
\[
\begin{array}{lc@{\qquad}lc}
3 & \boxed{xq,\; xp - yq + c(xp + yq) \quad {\scriptstyle c \neq 0}} & 4 & \boxed{xq,\; xp - yq} \\[4pt]
5 & \boxed{xp - yq,\; xp + yq} & 6 & \boxed{xq,\; xp + yq}
\end{array}
\]
\gesperrt{\textit{gleichberechtigt. Endlich ist jede}} \textbf{eingliedrige} \gesperrt{\textit{Untergruppe der $G_4$ entweder mit einer der Untergruppen:}}
\[
\begin{array}{lc@{\qquad}lc}
7 & \boxed{xp - yq + c(xp + yq) \quad {\scriptstyle c \neq 0}} & 8 & \boxed{xp - yq} \\[4pt]
9 & \boxed{xq + xp + yq} & 10 & \boxed{xq}
\end{array}
\]
\Folio{27}{Kapitel 2}{lie-III-contents}{\PrintNumber{27}{27}}\gesperrt{\textit{gleichberechtigt oder sie ist von der ausgezeichneten infinitesimalen Transformation:}}
\begin{equation}\tag*{11}
\boxed{xp + yq}
\end{equation}
\gesperrt{\textit{der $G_4$ erzeugt. Die in zwei Fällen auftretende willkürliche Constante $c$ ist ein wesentlicher Parameter, das heisst verschiedenen Werthen von $c$ entsprechen Untergruppen, die innerhalb der $G_4$ im Allgemeinen nicht gleichberechtigt sind.}}

Es versteht sich von selbst, dass wir auf Grund der vorstehenden Entwickelungen bei jeder viergliedrigen Gruppe, die mit der allgemeinen linearen homogenen Gruppe der Ebene $x, y$ gleichzusammengesetzt ist, alle Typen von Untergruppen und auch alle Untergruppen überhaupt sofort angeben können.

Während wir uns bisher blos mit der Zusammensetzung der $G_4$:
\[
xq,\; xp - yq,\; yp,\; xp + yq
\]
beschäftigt haben, wollen wir zum Schluss noch über die $G_4$ in ihrer Eigenschaft als Gruppe der Ebene $x, y$ einige Bemerkungen machen.

Die $G_4$ lässt den Punkt $x = y = 0$ invariant und vertauscht die $\infty^1$ durch diesen Punkt gehenden Geraden unter einander. Unter den infinitesimalen Transformationen der $G_4$ giebt es eine aber auch nur eine, die jede Gerade durch den Punkt $x = y = 0$ stehen lässt, es ist das die ausgezeichnete infinitesimale Transformation $xp + yq$ der Gruppe. Folglich werden die $\infty^1$ Geraden durch den Punkt $x = y = 0$ bei unsrer $G_4$ durch eine dreigliedrige Gruppe transformirt, die projectiv und mit der $G_4$ meroedrisch isomorph ist. Diese dreigliedrige Gruppe ist offenbar nichts andres als die allgemeine projective Gruppe der einfach ausgedehnten Mannigfaltigkeit; man kann sich davon leicht direkt überzeugen. Die Veränderlichen $x, y$ lassen sich nämlich als homogene Coordinaten der $\infty^1$ Geraden durch den Punkt $x = y = 0$ auffassen; ersetzt man nun diese zwei homogenen Coordinaten durch eine nichthomogene:
\[
x_1 = \frac{x}{y}
\]
und bestimmt man, wie $x_1$ bei den infinitesimalen Transformationen der $G_4$ transformirt wird, so findet man, dass es gerade durch die allgemeine projective Gruppe $p_1,\allowbreak{} x_1 p_1,\allowbreak{} x_1^2 p_1$ der einfach ausgedehnten Mannigfaltigkeit transformirt wird. Die Ausführung dieser Rechnung s. Abschn. I, S. 579, vgl. auch ebenda S.~558, Theorem 96.

Aus dem Gesagten geht hervor, dass jede $r$-gliedrige Untergruppe unsrer $G_4$ die $\infty^1$ Geraden durch den Punkt $x = y = 0$ entweder
\Folio{28}{Kapitel 3}{lie-III-contents}{\PrintNumber{28}{28}}$r$-gliedrig oder $(r - 1)$-gliedrig transformirt und zwar tritt der erste Fall ein, wenn die infinitesimale Transformation $xp + yq$ in der Untergruppe fehlt, der zweite, wenn $xp + yq$ in der Untergruppe enthalten ist. Die einzige Untergruppe der $G_4$, die jene Geraden ebenso wie die $G_4$ dreigliedrig transformirt, ist die invariante Untergruppe $xq, xp - yq, yp$. Verbinden wir hiermit die Ergebnisse des vorigen Paragraphen, nach denen jede Untergruppe der allgemeinen projectiven Gruppe der einfach ausgedehnten Mannigfaltigkeit entweder einen Punkt oder zwei getrennte Punkte oder zwei zusammenfallende Punkte invariant lässt, so erhalten wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{2}{2} \textit{Die allgemeine lineare homogene Gruppe $G_4$:}
\[
xq,\; xp - yq,\; yp,\; xp + yq
\]
\textit{der Ebene $x, y$ enthält nur eine Untergruppe, die ebenso wie die $G_4$ keine Gerade durch den invarianten Punkt $x = y = 0$ stehen lässt, es ist das die dreigliedrige invariante Untergruppe:}
\[
xq,\; xp - yq,\; yp
\]
\textit{der $G_4$. Jede andre Untergruppe der $G_4$ lässt mindestens eine Gerade durch den Punkt $x = y = 0$ in Ruhe.}

Lässt eine Untergruppe der $G_4$ blos \textit{eine} Gerade durch den Punkt $x = y = 0$ invariant, so ist sie entweder dreigliedrig und gehört dem Typus 2 des Theorems an, oder sie ist zweigliedrig und gehört einem der Typen 3 und 4 an. Lässt sie zwei getrennte Gerade durch den Punkt stehen, so ist sie entweder zweigliedrig und vom Typus 5 oder eingliedrig und von einem der Typen 7 und 8; lässt sie zwei zusammenfallende Gerade stehen, so ist sie zweigliedrig vom Typus 6 oder eingliedrig und von einem der Typen 9 und 10. Uebrig bleibt nur die eingliedrige Untergruppe $xp + yq$, bei der jede Gerade durch den Punkt $x = y = 0$ ihre Lage behält.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{3}{Bestimmung aller endlichen continuirlichen Gruppen von Punkttransformationen der Ebene.}{Kapitel 3. Bestimmung aller endlichen continuirlichen Gruppen von Punkttransformationen der Ebene.}

Wenn es in der Ueberschrift heisst, dass alle\EDNote{fn13}{28}{*)}{Die Bestimmung aller Gruppen der Ebene hat \gesperrt{Lie} schon 1874 in den Göttinger Nachrichten skizzirt. Eine ausführliche Begründung gab er 1878 im Norwegischen Archiv und später in den Math. Ann. Bd. 16. Das im Text benutzte einfache Verfahren zur Bestimmung aller \gesperrt{imprimitiven} Gruppen der Ebene hat \gesperrt{Lie} zuerst 1885 in seinem Archiv angegeben und seit 1886 in seinen Vorlesungen an der Universität Leipzig.} endlichen continuirlichen Gruppen von Punkttransformationen der Ebene bestimmt
\Folio{29}{Kapitel 3}{lie-III-contents}{\PrintNumber{29}{29}}werden sollen, ist das nicht so zu verstehen, als ob wir diese Gruppen alle wirklich hinschreiben wollten. Dies zu thun ist keineswegs unsre Absicht; wir verfahren vielmehr wie in Abschn. I, Kap. 22, S. 434 f. bei der Bestimmung aller $r$-gliedrigen transitiven Gruppen von gegebener Zusammensetzung. Wir theilen die endlichen continuirlichen Gruppen von Punkttransformationen der Ebene in Typen, indem wir zwei dieser Gruppen stets dann aber auch nur dann zu demselben Typus rechnen, wenn die eine mit der andern durch eine Punkttransformation der Ebene ähnlich ist. Auf diese Weise gehört jede der gesuchten Gruppen einem und nur einem Typus an; umgekehrt sind alle einem bestimmten Typus angehörigen Gruppen ohne Weiteres angebbar, wenn man eine unter ihnen kennt, und diese eine Gruppe kann als Repräsentant des ganzen Typus angesehen werden. Demnach dürfen wir die in der Ueberschrift bezeichnete Aufgabe durch die folgende ersetzen:

\textit{Es soll für jeden Typus von endlichen continuirlichen Gruppen von Punkttransformationen der Ebene ein aber auch nur ein Repräsentant angegeben werden.}

Ist diese Aufgabe gelöst, so kennen wir im Grunde alle endlichen continuirlichen Gruppen von Punkttransformationen der Ebene, denn jede dieser Gruppen ist mit einem einzigen der gefundenen Repräsentanten durch eine Punkttransformation der Ebene ähnlich.

Nach Abschn. I, S. 220 f. zerfallen die Gruppen der Ebene in zwei getrennte Kategorien, von denen die erste alle primitiven, die zweite alle imprimitiven Gruppen umfasst; überdies ist klar, dass zwei demselben Typus angehörige Gruppen der Ebene stets entweder beide primitiv oder beide imprimitiv sind. In Folge dessen können wir die Aufgabe, auf deren Erledigung wir das in der Kapitelüberschrift gestellte Problem zurückgeführt haben, der Reihe nach erst für die primitiven und sodann für die imprimitiven Gruppen lösen. Bevor wir jedoch dazu übergehen, müssen wir uns erst noch vergegenwärtigen, woran es sich erkennen lässt, ob eine vorgelegte endliche continuirliche Gruppe von Punkttransformationen der Ebene primitiv ist oder imprimitiv. Wir schicken deshalb einen Paragraphen voraus, in dem wir die allgemeinen Entwickelungen des Abschnitts I über Primitivität und Imprimitivität auf die Gruppen der Ebene übertragen und, soweit es für diesen besonderen Fall nöthig ist, vervollständigen.

\par\Needspace{5\baselineskip}
\Folio{30}{Kapitel 3}{lie-III-contents}{\PrintNumber{30}{30}}
\LiePar{lie-tg-III-de}{6}

Nach Abschnitt I, S. 220 f. ist eine $r$-gliedrige Gruppe:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
der Ebene $x, y$ dann und nur dann imprimitiv, wenn sie eine Schaar von $\infty^1$ Curven $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant lässt. Ist daher die Gruppe $X_1 f \ldots X_r f$ intransitiv, so ist sie zugleich imprimitiv, denn eine intransitive Gruppe der Ebene zerlegt die Ebene in $\infty^1$ Curven: $\psi(x,\allowbreak{} y) = \mathrm{const.}$, die sämmtlich invariant bleiben, sie lässt also zugleich die ganze Curvenschaar: $\psi(x,\allowbreak{} y) = \mathrm{const.}$ invariant.

Die angegebene nothwendige und hinreichende Bedingung für die Imprimitivität der Gruppe $X_1 f \ldots X_r f$ kann nun verschiedene Formen erhalten. Zunächst kommt sie darauf hinaus, dass bei der betreffenden Gruppe eine gewisse lineare partielle Differentialgleichung:
\[
Af = \alpha(x, y)\frac{\partial f}{\partial x} + \beta(x, y)\frac{\partial f}{\partial y} = 0
\]
invariant bleibt (a. a. O. S.~221). Bedenken wir aber, dass mit der linearen partiellen Differentialgleichung $Af = 0$ die gewöhnliche Differentialgleichung:
\hypertarget{lie-tg-III-de-Kap-3-Eq-1}{}
\begin{equation}\tag{1}
\alpha(x, y) \mathbin{.} dy - \beta(x, y) \mathbin{.} dx = 0
\end{equation}
invariant verknüpft ist, so erkennen wir sofort, dass wir auch sagen dürfen:

\textit{Die $r$-gliedrige Gruppe $X_1 f \ldots X_r f$ der Ebene $x, y$ ist dann und nur dann imprimitiv, wenn sie eine gewöhnliche Differentialgleichung erster Ordnung von der Form} (1) \textit{invariant lässt.}

Wir erinnern jetzt daran, dass durch $dx : dy$ in jedem Punkte der Ebene $x, y$ eine gewisse Fortschreitungsrichtung bestimmt wird und dass in Folge dessen $x, y, dx : dy$ als Coordinaten der $\infty^3$ Linienelemente der Ebene aufgefasst werden können. Wollen wir daher wissen, ob unsre Gruppe $X_1 f \ldots X_r f$ eine gewöhnliche Differentialgleichung von der Form (1) invariant lässt, so müssen wir zunächst untersuchen, in welcher Weise sie die Linienelemente der Ebene $x, y$ transformirt und insbesondere feststellen, ob sie eine Schaar von $\infty^2$ Linienelementen invariant lässt, die durch eine Gleichung von der besonderen Form (1) dargestellt wird.

Zu diesem Zwecke betrachten wir wie in Abschn. I, S. 524 ff. die Veränderlichen $x, y$ als Functionen einer Hülfsveränderlichen $t$ und erweitern die infinitesimalen Transformationen $X_k f$ durch Mitnahme der Differentialquotienten:
\[
\frac{dx}{dt} = x', \quad \frac{dy}{dt} = y'.
\]

\Folio{31}{Kapitel 3}{lie-III-contents}{\PrintNumber{31}{31}}
Wir erhalten so in den Veränderlichen $x, y, x', y'$ die erweiterte Gruppe:
\[
X_k' f = \xi_k p + \eta_k q + \xi_k' p' + \eta_k' q' \range{k = 1 \ldots r},
\]
wo von den Abkürzungen:
\begin{alignat*}{2}
x' \frac{\partial \xi_k}{\partial x} + y' \frac{\partial \xi_k}{\partial y} &= \xi_k', &\quad \frac{\partial f}{\partial x'} &= p' \\
x' \frac{\partial \eta_k}{\partial x} + y' \frac{\partial \eta_k}{\partial y} &= \eta_k', &\quad \frac{\partial f}{\partial y'} &= q'
\end{alignat*}
Gebrauch gemacht worden ist. Da nun $x, y, x' : y'$ offenbar ebensogut wie $x, y, dx : dy$ als Coordinaten der $\infty^3$ Linienelemente der Ebene $x, y$ benutzt werden können, so giebt die erweiterte Gruppe $X_1' f \ldots X_r' f$ an, wie die Linienelemente bei der Gruppe $X_1 f \ldots X_r f$ transformirt werden; es handelt sich also jetzt noch darum, zu ermitteln, ob die Gruppe $X_1' f \ldots X_r' f$ eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-1p}{}
\begin{equation}\tag{1'}
\alpha(x, y) \mathbin{.} y' - \beta(x, y) \mathbin{.} x' = 0
\end{equation}
invariant lässt oder nicht.

In der Gruppe $X_1 f \ldots X_r f$ giebt es eine gewisse Anzahl, etwa gerade $r - m$ unabhängige infinitesimale Transformationen, die einen beliebig gewählten Punkt $x_0, y_0$ von allgemeiner Lage stehen lassen; die Zahl $m$ hat hier den Werth 2 oder den Werth 1, jenachdem die Gruppe $X_1 f \ldots X_r f$ transitiv ist oder intransitiv. Diese $r - m$ infinitesimalen Transformationen erzeugen natürlich eine $(r - m)$-gliedrige Untergruppe der Gruppe $X_1 f \ldots X_r f$ (s. Abschn. I, S. 205, Satz 2), ihre Reihenentwickelungen nach Potenzen von $x - x_0, y - y_0$ sind von Gliedern nullter Ordnung frei und haben daher die Form:
\begin{gather*}
Y_k f = \{\lambda_k(x - x_0) + \mu_k(y - y_0) + \cdots\} p + \{\nu_k(x - x_0) + \varrho_k(y - y_0) + \cdots\} q \\
\range{k = 1 \ldots r - m},
\end{gather*}
zugleich ist unter den gemachten Voraussetzungen
\[
e_1 Y_1 f + \cdots + e_{r-m} Y_{r-m} f
\]
die allgemeinste infinitesimale Transformation der Gruppe $X_1 f \ldots X_r f$, die keine Glieder von der nullten Ordnung in $x - x_0, y - y_0$ enthält. Erweitern wir die $Y_k f$ ebenso wie vorhin die $X_k f$, so erhalten wir in den Veränderlichen $x, y, x', y'$ $r - m$ unabhängige infinitesimale Transformationen von der Gestalt:
\begin{gather*}
Y_k' f = Y_k f + \{(\lambda_k + \cdots)x' + (\mu_k + \cdots)y'\} p' + \{(\nu_k + \cdots)x' + (\varrho_k + \cdots)y'\} q' \\
\range{k = 1 \ldots r - m},
\end{gather*}
die ihrerseits eine $(r - m)$-gliedrige Untergruppe der Gruppe $X_1' f \ldots X_r' f$ erzeugen, nämlich die grösste in dieser Gruppe enthaltene Untergruppe, die das Gleichungensystem: $x = x_0, y = y_0$ invariant lässt.

\Folio{32}{Kapitel 3}{lie-III-contents}{\PrintNumber{32}{32}}
Bleibt nun bei der Gruppe $X_1' f \ldots X_r' f$ eine Gleichung von der Form (1') invariant, so bleibt bei der Gruppe $Y_1' f \allowbreak{}\ldots Y_{r-m}' f$ offenbar das Gleichungensystem:
\[
x = x_0,\; y = y_0,\; \alpha(x, y)y' - \beta(x, y)x' = 0
\]
invariant oder, was auf dasselbe hinauskommt, das Gleichungensystem:
\hypertarget{lie-tg-III-de-Kap-3-Eq-2}{}
\begin{equation}\tag{2}
x = x_0,\; y = y_0,\; \alpha(x_0, y_0)y' - \beta(x_0, y_0)x' = 0,
\end{equation}
wo die Coefficienten von $x'$ und $y'$ jedenfalls nicht beide verschwinden, da ja $x_0, y_0$ ein Punkt von allgemeiner Lage ist. Erinnern wir uns daher, dass ein Gleichungensystem von der Form (2) ein durch den Punkt $x_0, y_0$ gehendes Linienelement darstellt, so können wir sagen: Ist die Gruppe $X_1 f \ldots X_r f$ imprimitiv, so lässt die Gruppe $Y_1' f \allowbreak{}\ldots Y_{r-m}' f$ ausser dem Punkte $x_0, y_0$ auch noch ein hindurchgehendes Linienelement invariant.

Aber auch das Umgekehrte gilt: wenn die Gruppe $Y_1' f \allowbreak{}\ldots Y_{r-m}' f$ mit dem Punkte $x_0, y_0$ von allgemeiner Lage zugleich auch ein hindurchgehendes Linienelement $x_0,\allowbreak{} y_0,\allowbreak{} \alpha_0 y' - \beta_0 x' = 0$ invariant lässt, so ist die Gruppe $X_1 f \ldots X_r f$ imprimitiv. In der That, es sei zunächst die Gruppe $X_1 f \ldots X_r f$ transitiv, die Zahl $m$ habe also den Werth 2. Dann gestattet das betreffende Linienelement durch den Punkt $x_0, y_0$ gerade $r - 2$ unabhängige infinitesimale Transformationen der $r$-gliedrigen Gruppe $X_1' f \ldots X_r' f$, es nimmt also bei dieser Gruppe gerade $\infty^2$ verschiedene Lagen an, deren Inbegriff bei dieser Gruppe invariant bleibt (s. Abschn. I, S. 483, Theorem 85). Bedenken wir überdies, dass auch der Punkt $x_0, y_0$ bei der Gruppe $X_1' f \ldots X_r' f$ gerade $\infty^2$ verschiedene Lagen annimmt, so erkennen wir, dass die bei der Gruppe $X_1' f \ldots X_r' f$ invariante Schaar von $\infty^2$ Linienelementen durch eine Gleichung von der Form (1') dargestellt wird, dass also die Gruppe $X_1 f \ldots X_r f$ unter der gemachten Voraussetzung wirklich imprimitiv ist. Uebrig bleibt der Fall, dass die Gruppe $X_1 f \ldots X_r f$ intransitiv ist; in diesem Falle ist aber ihre Imprimitivität von vornherein gewiss, die oben aufgestellte Behauptung ist demnach vollständig bewiesen.

\textit{Will man also feststellen, ob eine vorgelegte $r$-gliedrige continuirliche Gruppe $X_1 f \ldots X_r f$ der Ebene $x, y$ imprimitiv oder primitiv ist, so hat man folgendermassen zu verfahren: man stelle die grösste in der Gruppe $X_1 f \ldots X_r f$ enthaltene Untergruppe auf, die einen beliebig gewählten Punkt $x_0, y_0$ von allgemeiner Lage invariant lässt, und untersuche, wie diese Untergruppe die $\infty^1$ durch den Punkt $x_0, y_0$ gehenden Linienelemente der Ebene $x, y$ transformirt; lässt die Untergruppe eines der betreffenden $\infty^1$ Linienelemente stehen, so ist die Gruppe $X_1 f \ldots X_r f$ imprimitiv, lässt sie keines stehen, so ist die Gruppe $X_1 f \ldots X_r f$ primitiv.}

\Folio{33}{Kapitel 3}{lie-III-contents}{\PrintNumber{33}{33}}
Es bleibt uns jetzt noch übrig, das eben gefundene Kriterium in eine bequeme analytische Form zu kleiden.

Alles kommt darauf an, ob die auf \mbox{\hyperlink{lie-tg-III-de-S-31}{S.~31}} definirte Gruppe $Y_1'f \allowbreak{}\ldots Y_{r-m}'f$ ein Linienelement durch den invarianten Punkt $x_0, y_0$ stehen lässt oder nicht. Um darüber ins Klare zu kommen, brauchen wir aber gar nicht die ganze Gruppe $Y_1'f \allowbreak{}\ldots Y_{r-m}'f$, sondern wir brauchen nur zu ermitteln, wie diese Gruppe die $\infty^{1}$ Linienelemente durch den Punkt $x_0, y_0$ transformirt und das können wir nach Abschn. I, S. 232--234 sehr leicht: wir lassen nämlich aus den $Y_k'f$ die Glieder mit $p$ und $q$ weg und setzen in den übrigen Gliedern $x = x_0$, $y = y_0$, dann erhalten wir in den Veränderlichen $x', y'$ eine lineare homogene Gruppe:
\begin{gather*}
\mathfrak{Y}_k f = (\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \\
\range{k = 1 \ldots r - m},
\end{gather*}
die mit der Gruppe $Y_1'f \allowbreak{}\ldots Y_{r-m}'f$ isomorph ist und die Linienelemente durch den Punkt $x_0, y_0$ gerade so transformirt wie diese.

Nunmehr bleibt noch zu untersuchen, ob die lineare homogene Gruppe $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ ein Linienelement: $\alpha_0 y' - \beta_0 x' = 0$ stehen lässt, oder, was auf dasselbe hinauskommt, ob sie aufgefasst als Gruppe einer Ebene $x', y'$ eine Gerade durch den Punkt $x' = y' = 0$ stehen lässt. Diese Frage aber können wir nach \mbox{\hyperlink{lie-tg-III-de-S-28}{S.~28}} beantworten. Wir erhalten daher das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{4} \gesperrt{\textit{Ob eine vorgelegte $r$-gliedrige Gruppe:}}
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
\gesperrt{\textit{der Ebene $x, y$ primitiv ist oder nicht, lässt sich folgendermassen entscheiden: Man bestimme zunächst die Zahl $r - m$ der von einander unabhängigen infinitesimalen Transformationen $e_1 X_1 f + \cdots + e_r X_r f$, die einen beliebig gewählten Punkt $x_0, y_0$ von allgemeiner Lage invariant lassen, sodann wähle man unter den infinitesimalen Transformationen von dieser Beschaffenheit irgend $r - m$ unabhängige aus, etwa $Y_1 f \allowbreak{}\ldots Y_{r-m} f$ und schreibe ihre Reihenentwickelungen nach Potenzen von $x - x_0$, $y - y_0$ hin, jedoch mit Weglassung aller Glieder von zweiter und höherer Ordnung. Lauten diese Reihenentwickelungen folgendermassen:}}
\begin{gather*}
Y_k f = \{ \lambda_k(x - x_0) + \mu_k(y - y_0) + \cdots \} p + \{ \nu_k(x - x_0) + \varrho_k(y - y_0) + \cdots \} q \\
\range{k = 1 \ldots r - m},
\end{gather*}
\gesperrt{\textit{so bilde man schliesslich in den Veränderlichen $x', y'$ die infinitesimalen Transformationen:}}
\Folio{34}{Kapitel 3}{lie-III-contents}{\PrintNumber{34}{34}}
\begin{gather*}
\mathfrak{Y}_k f = (\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \\
\range{k = 1 \ldots r - m},
\end{gather*}
\gesperrt{\textit{die eine lineare homogene Gruppe erzeugen. Wenn dann die Gruppe $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ eine der beiden Formen:}}
\hypertarget{lie-tg-III-de-Kap-3-Eq-3}{}
\begin{equation}
\tag{3}
\left\{
\begin{gathered}
x'q', \ x'p' - y'q', \ y'p, \ x'p + y'q', \\
x'q', \ x'p' - y'q', \ y'p'
\end{gathered}
\right.
\end{equation}
\gesperrt{\textit{hat, so ist die vorgelegte Gruppe $X_1 f \ldots X_r f$ primitiv, in jedem andern Falle ist sie imprimitiv.}}

Aus diesem Theoreme folgt, dass man, um über die Primitivität oder Imprimitivität der Gruppe $X_1 f \ldots X_r f$ entscheiden zu können, gar nicht die infinitesimalen Transformationen $X_1 f \ldots X_r f$ selbst zu kennen braucht, dass vielmehr dazu schon die Definitionsgleichungen (Abschn. I, Kap. 11) der Gruppe $X_1 f \ldots X_r f$ ausreichend sind. Denn kennt man diese Definitionsgleichungen, so kann man in den Reihenentwickelungen der $Y_k f$ die Glieder von erster Ordnung in $x - x_0$ und $y - y_0$ bestimmen und kann daher auch die lineare homogene Gruppe $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ aufstellen.

Andrerseits folgt, dass eine $r$-gliedrige Gruppe $X_1 f \ldots X_r f$ der Ebene $x, y$ stets imprimitiv ist, wenn ihre Gliederzahl $r$ kleiner ist als fünf. Ist nämlich die betreffende Gruppe transitiv --- offenbar brauchen wir unsre Behauptung nur für diesen Fall zu beweisen --- so ist $m = 2$ und also $r - m < 3$, also hat die zugehörige lineare homogene Gruppe $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ sicher keine der beiden Formen (3).

Nunmehr können wir die auf \mbox{\hyperlink{lie-tg-III-de-S-29}{S.~29}} ausgesprochene Aufgabe in Angriff nehmen. Wir erledigen sie, wie schon angekündigt, zuerst für die primitiven und sodann für die imprimitiven Gruppen.

\begin{center}\textbf{I. Die primitiven Gruppen der Ebene.}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{7}

Soll eine $r$-gliedrige Gruppe $X_1 f \ldots X_r f$ oder kurz $G_r$ der Ebene $x, y$ primitiv sein, so muss sie vor allen Dingen transitiv sein, ferner muss die zu ihr gehörige lineare homogene Gruppe $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$, die wir im vorigen Paragraphen definirt haben, eine der beiden Formen (3) besitzen. Umgekehrt ist nach den Entwicklungen des vorigen Paragraphen jede Gruppe $G_r$, bei der diese beiden Bedingungen erfüllt sind, sicher primitiv.

Denken wir uns die infinitesimalen Transformationen der $G_r$ in der Umgebung eines Punktes $x_0, y_0$ von allgemeiner Lage nach Potenzen von $x - x_0$, $y - y_0$ entwickelt, so ergiebt sich Folgendes:

\Folio{35}{Kapitel 3}{lie-III-contents}{\PrintNumber{35}{35}}
Eine $r$-gliedrige Gruppe $G_r$ der Ebene $x, y$ ist dann und nur dann primitiv, wenn sie in der Umgebung eines Punktes $x_0, y_0$ von allgemeiner Lage die nachstehenden infinitesimalen Transformationen enthält:

\textit{Erstens} zwei infinitesimale Transformationen von nullter Ordnung in $x - x_0$, $y - y_0$, aus denen sich keine Transformation von erster oder höherer Ordnung linear ableiten lässt, also mit andern Worten zwei infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-4}{}
\begin{equation}
\tag{4}
p + \cdots, \qquad q + \cdots,
\end{equation}
wo die weggelassenen Glieder in $x - x_0$, $y - y_0$ von erster oder höherer Ordnung sind. Diese Forderung ist gleichbedeutend mit der, dass die $G_r$ transitiv sein soll.

\textit{Zweitens} entweder vier oder drei infinitesimale Transformationen von erster Ordnung, aus denen sich keine Transformation von zweiter oder höherer Ordnung in $x - x_0$, $y - y_0$ linear ableiten lässt, und zwar müssen diese infinitesimalen Transformationen erster Ordnung entweder die Form:
\begin{gather*}
(x - x_0)q + \cdots, \ (x - x_0)p - (y - y_0)q + \cdots, \ (y - y_0)p + \cdots \\
(x - x_0)p + (y - y_0)q + \cdots
\end{gather*}
besitzen oder die Form:
\[
(x - x_0)q + \cdots, \ (x - x_0)p - (y - y_0)q + \cdots, \ (y - y_0)p + \cdots,
\]
wo beide Male die weggelassenen Glieder von zweiter oder höherer Ordnung in $x - x_0$, $y - y_0$ sein müssen. Diese Form der infinitesimalen Transformationen erster Ordnung folgt sofort aus dem Umstand, dass die früher besprochene lineare homogene Gruppe $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ eine der beiden Formen (3) besitzen muss.

Nun aber haben wir alle endlichen continuirlichen Gruppen, deren infinitesimale Transformationen nullter und erster Ordnung die eben angegebene Form besitzen, schon in Abschnitt I bestimmt, nämlich im 29. Kapitel: wir brauchen nur dort der Zahl $n$ den Werth $2$ zu ertheilen. Demnach können wir sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{5} \gesperrt{\textit{Ist eine endliche continuirliche Gruppe von Punkttransformationen der Ebene $x, y$ primitiv, lässt sie also keine Curvenschaar: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant, so hat sie entweder fünf, oder sechs oder acht Parameter und ist dementsprechend ähnlich entweder mit der speciellen linearen Gruppe:}}
\[
p, \ q, \ xq, \ xp - yq, \ yp,
\]
\gesperrt{\textit{oder mit der allgemeinen linearen Gruppe:}}
\Folio{36}{Kapitel 3}{lie-III-contents}{\PrintNumber{36}{36}}\[
p, \ q, \ xq, \ xp - yq, \ yp, \ xp + yq
\]
\gesperrt{\textit{oder endlich mit der allgemeinen projectiven Gruppe:}}
\[
p, \ q, \ xq, \ xp - yq, \ yp, \ xp + yq, \ x^2 p + xyq, \ xyp + y^2 q.
\]

Damit haben wir alle Typen von primitiven Gruppen der Ebene gefunden und zugleich für jeden dieser Typen einen Repräsentanten. Es giebt, wie man sieht, in der Ebene nur drei Typen von primitiven Gruppen. Man beachte übrigens, dass die Entwicklungen des Kap.~29 in Abschn. I auf die zweifach ausgedehnte Mannigfaltigkeit angewendet noch alle Typen von primitiven Gruppen dieser Mannigfaltigkeit liefern, während sie andrerseits überhaupt alle Gruppentypen der einfach ausgedehnten Mannigfaltigkeit liefern (s. \mbox{\hyperlink{lie-tg-III-de-Kap-1}{Kap.~1}}, \mbox{\hyperlink{lie-tg-III-de-S-11}{S.~11}}).

\begin{center}\textbf{II. Die imprimitiven Gruppen der Ebene.}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{8}

Ist $X_1 f \ldots X_r f$ eine $r$-gliedrige imprimitive Gruppe der Ebene und ist: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ irgend eine bei dieser Gruppe invariante Curvenschaar, so bestehen (vgl. Abschnitt I, S. 139, Satz 1) Relationen von der Form:
\[
X_k \varphi = \omega_k(\varphi) \range{k = 1 \ldots r}.
\]
Führen wir daher $\varphi$ als neues $x$ ein, so erhält unsre Gruppe die Gestalt:
\[
X_k f = \xi_k(x)p + \eta_k(x, y)q \range{k = 1 \ldots r},
\]
wo wir wieder die üblichen Buchstaben $\xi$ und $\eta$ angewendet haben. Wie man sieht, wird jetzt bei der Gruppe: $X_1 f \ldots X_r f$ die Veränderliche $x$ für sich transformirt und zwar (Abschn. I, S. 222) ebenfalls durch eine Gruppe, die von den verkürzten infinitesimalen Transformationen:
\[
\overline{X}_k f = \xi_k(x)p \range{k = 1 \ldots r}
\]
erzeugt ist. Diese neue Gruppe ist mit der Gruppe: $X_1 f \ldots X_r f$ isomorph, denn aus den Relationen:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
folgt augenscheinlich:
\[
(\overline{X}_i \overline{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \overline{X}_s f \range{i, k = 1 \ldots r}
\]
(vgl. auch Abschn. I, S. 307, Satz 4), aber im Allgemeinen wird der Isomorphismus meroedrisch sein, denn aus der Unabhängigkeit der infinitesimalen Transformationen: $X_1 f \ldots X_r f$ folgt die der Transformationen: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ keineswegs.

\Folio{37}{Kapitel 3}{lie-III-contents}{\PrintNumber{37}{37}}
Nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} kann die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ als Gruppe der einfach ausgedehnten Mannigfaltigkeit nicht mehr als drei Parameter haben, sie ist daher entweder drei-, oder zwei-, oder eingliedrig, oder endlich nullgliedrig, das heisst, sie reducirt sich auf die identische Transformation; dieser letzte Fall tritt ein, wenn alle $\overline{X}_k f$ identisch verschwinden. Dementsprechend transformirt die Gruppe: $X_1 f \ldots X_r f$ die Curven: $x = \mathrm{const.}$ entweder drei-, oder zwei-, oder eingliedrig, oder endlich nullgliedrig, das heisst gar nicht. Wir haben also vier Fälle zu unterscheiden, die wir jetzt mit dem letzten anfangend der Reihe nach durchgehen wollen.

\textit{Erstens.} Die Curven: $x = \mathrm{const.}$ werden nullgliedrig transformirt, es verschwinden also alle $\overline{X}_k f$. In diesem Falle enthält die Gruppe: $X_1 f \ldots X_r f$ $r$ unabhängige infinitesimale Transformationen von der Gestalt:
\[
\Phi_1(x, y)q, \quad \ldots \quad \Phi_r(x, y)q.
\]

\textit{Zweitens.} Die Curven: $x = \mathrm{const.}$ werden eingliedrig transformirt. Da die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ in diesem Falle eingliedrig ist, so kann man nach dem oben angeführten Theorem die Veränderliche $x$ so wählen, dass jedes $\overline{X}_k f$ die Form: $a_k p$ und demnach jedes $X_k f$ die Form: $a_k p + \eta_k(x,\allowbreak{} y)q$ erhält, wo die $r$ Constanten $a_1 \ldots a_r$ natürlich nicht alle verschwinden dürfen. Hieraus ergiebt sich, dass die Gruppe: $X_1 f \ldots X_r f$ bei der betreffenden Wahl von $x$ $r$ unabhängige infinitesimale Transformationen von der Form:
\[
\Phi_1(x, y)q, \quad \ldots \quad \Phi_{r-1}(x, y)q, \quad p + \eta(x, y)q
\]
enthält.

\textit{Drittens.} Die Curven $x = \mathrm{const.}$ werden zweigliedrig transformirt. In diesem Falle kann man nach dem bewussten Theoreme die Veränderliche $x$ so wählen, dass jedes $\overline{X}_k f$ die Form: $(a_k + b_k x)p$ erhält und zwar können hier nicht alle Ausdrücke: $a_k b_j - a_j b_k$ verschwinden, weil ja die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ zweigliedrig ist und also zwei unabhängige infinitesimale Transformationen enthalten muss. Man sieht nunmehr sofort, dass die Gruppe: $X_1 f \ldots X_r f$ bei der betreffenden Wahl von $x$ $r$ unabhängige infinitesimale Transformationen von der Form:
\[
\Phi_1(x, y)q, \ \ldots \ \Phi_{r-2}(x, y)q, \ p + \eta_0(x, y)q, \ xp + \eta_1(x, y)q
\]
enthält.

\textit{Viertens.} Die Curven $x = \mathrm{const.}$ werden dreigliedrig transformirt. In diesem Falle kann man die Veränderliche $x$ stets so wählen, dass es in der Gruppe: $X_1 f \ldots X_r f$ $r$ unabhängige infinitesimale Transformationen von der Form:
\Folio{38}{Kapitel 3}{lie-III-contents}{\PrintNumber{38}{38}}
\begin{gather*}
\Phi_1(x, y)q, \ \ldots \ \Phi_{r-3}(x, y)q, \ p + \eta_0(x, y)q, \ xp + \eta_1(x, y)q, \\
x^2 p + \eta_2(x, y)q
\end{gather*}
giebt.

Damit sind vier Kategorien von imprimitiven Gruppen der Ebene gefunden. Jede imprimitive Gruppe der Ebene gehört bei geeigneter Wahl der Veränderlichen $x, y$ einer dieser Kategorien an. Um daher alle imprimitiven Gruppen zu finden, brauchen wir blos für jede einzelne unter den vier Kategorien alle in ihr enthaltenen Gruppen zu bestimmen.

Die Lösung der Aufgabe, auf die wir so geführt worden sind, wird wesentlich erleichtert, wenn wir Folgendes beachten: erstens, dass bei jeder Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-5}{}
\begin{equation}
\tag{5}
x_1 = \mathrm{const.}\, x, \qquad y_1 = \Omega(x, y)
\end{equation}
jede Gruppe, die einer unsrer vier Kategorien angehört, in eine derselben Kategorie angehörige Gruppe übergeht und zweitens, dass jede $r$-gliedrige Gruppe aus einer der drei letzten Kategorien eine $(r - 1)$-gliedrige Untergruppe enthält, die der vorhergehenden Kategorie angehört. Wir können daher folgendermassen verfahren:

Zunächst bestimmen wir alle Gruppen von der Form:
\[
\Phi_1(x, y)q, \ \ldots \ \Phi_r(x, y)q,
\]
und führen sie durch Transformationen von der Gestalt (5) auf eine Reihe von Normalformen zurück. Sodann fügen wir zu jeder unter den gewonnenen Normalformen in allgemeinster Weise eine solche infinitesimale Transformation: $p + \eta(x, y)q$ hinzu, dass sich wieder eine Gruppe ergiebt; so finden wir alle Gruppen der zweiten Kategorie und bringen sie durch Transformationen von der Gestalt (5) auf einfache Normalformen. Zu jeder dieser Normalformen fügen wir wieder in allgemeinster Weise eine Transformation von der Form: $xp + \eta_1(x, y)q$ und bekommen so die Gruppen der dritten Kategorie und endlich aus diesen durch Hinzufügung einer Transformation: $x^2 p + \eta_2(x,\allowbreak{} y)q$ die Gruppen der vierten.

Das hiermit aufgestellte allgemeine Programm wollen wir jetzt im Einzelnen durchführen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{9}

\begin{center}\gesperrt{Die Curven: $x = \mathrm{const.}$ werden nullgliedrig transformirt.}\end{center}

Es handelt sich hier um die Bestimmung aller $r$-gliedrigen Gruppen von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-6}{}
\begin{equation}
\tag{6}
X_k f = \Phi_k(x, y)q \range{k = 1 \ldots r}.
\end{equation}

\Folio{39}{Kapitel 3}{lie-III-contents}{\PrintNumber{39}{39}}
Wie man sieht, transformirt die Gruppe: $X_1f \ldots X_rf$ blos die Veränderliche $y$, während sie $x$ gar nicht transformirt. Ertheilen wir daher dem $x$ irgend einen constanten Werth $a$, so bekommen wir an Stelle der $X_kf$ gewisse infinitesimale Transformationen:
\hypertarget{lie-tg-III-de-Kap-3-Eq-6p}{}
\begin{equation}\tag{6'}
\mathfrak{X}_kf = \Phi_k(a, y)q \range{k = 1 \ldots r},
\end{equation}
die eine mit der Gruppe (6) isomorphe Gruppe in der Veränderlichen $y$ allein erzeugen. Solange nun die Constante $a$ nicht specielle Werthe annimmt, kann offenbar keine der infinitesimalen Transformationen $\mathfrak{X}_kf$ identisch verschwinden, die Gruppe $(6')$ reducirt sich also sicher nicht auf die identische Transformation. Andrerseits kann diese Gruppe nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} nicht mehr als drei Parameter enthalten; demnach zerfallen alle Gruppen (6) in drei Klassen und zwar gehört eine Gruppe von der Form (6) der ersten, zweiten oder dritten Klasse an, jenachdem die Gruppe $(6')$ für einen allgemeinen Werth von $a$ ein-, zwei- oder dreigliedrig ist.

Wir bestimmen jetzt der Reihe nach die Gruppen einer jeden dieser drei Klassen.

Ist die Gruppe $(6')$ eingliedrig, so kann sie nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} durch geeignete Wahl von $y$ die Form $q$ erhalten, mit andern Worten, wenn man in den $\mathfrak{X}_kf$ eine geeignete Funktion $\Omega(a, y)$ von $y$ und der Constanten $a$ als neues $y$ einführt, so bekommen alle $\mathfrak{X}_kf$ die Gestalt:
\[
\mathfrak{X}_kf = F_k(a) \mathbin{.} q \range{k = 1 \ldots r}.
\]
Führt man daher die Function: $\Omega(x, y)$ als neues $y$ in die Gruppe (6) ein --- es ist das eine Transformation von der Gestalt (5) --- so erhält diese Gruppe die Form:
\[
X_kf = F_k(x) \mathbin{.} q \range{k = 1 \ldots r}.
\]
Andrerseits ist klar, dass $r$ infinitesimale Transformationen von der Gestalt:
\[
[1] \qquad \boxed{F_1(x)q, \; F_2(x)q, \ldots F_r(x)q}
\]
stets eine $r$-gliedrige Gruppe erzeugen, welche Functionen von $x$ auch die $F$ sein mögen, vorausgesetzt nur, dass keine Relation:
\[
c_1F_1(x) + \cdots + c_rF_r(x) = 0
\]
mit constanten Coefficienten besteht. Wir haben also hiermit alle Gruppen, die unsrer ersten Klasse angehören, durch Transformationen von der Gestalt (5) auf geeignete Normalformen gebracht.

Es sei zweitens die Gruppe $(6')$ zweigliedrig und also $r$ jedenfalls $> 1$. Dann kann sie nach dem mehrfach angeführten Theorem
\Folio{40}{Kapitel 3}{lie-III-contents}{\PrintNumber{40}{40}}durch geeignete Wahl von $y$ die Form: $q, yq$ erhalten. Auf (6) übertragen heisst das: die Gruppe (6) erhält, wenn eine zweckmässig gewählte Function $\Omega(x, y)$ als neues $y$ eingeführt wird, die Gestalt:
\[
X_kf = \{F_k(x) + G_k(x) \mathbin{.} y\}q \range{k = 1 \ldots r}.
\]
Nun aber finden wir durch Combination:
\[
(X_i X_k) = (F_i G_k - F_k G_i)q = \Omega_{ik}(x) \mathbin{.} q,
\]
wo $\Omega_{ik}$ jedenfalls nicht immer verschwindet, denn wären $X_if$ und $X_kf$ für alle Werthe von $i$ und $k$ durch eine Relation von der Form: $\alpha_{ik}(x)X_if + \beta_{ik}(x)X_kf = 0$ verknüpft, so wäre die Gruppe $(6')$ gegen unsre Voraussetzung blos eingliedrig. Nunmehr kommt bei beliebigem $j$:
\[
(\Omega_{ik}q, \; X_jf) = G_j\Omega_{ik}q
\]
und wenn wir in dieser Gleichung links $G_j\Omega_{ik}q$ an die Stelle von $\Omega_{ik}q$ einsetzen: $G_j^2\Omega_{ik}q$ u. s. w., kurz überhaupt: $G_j^m \mathbin{.} \Omega_{ik}q$, wo die ganze Zahl $m$ beliebig gross gemacht werden kann. Hieraus folgt, dass die $G_j$ alle von $x$ frei sein müssen, denn andernfalls müssten die unendlich vielen infinitesimalen Transformationen:
\[
\Omega_{ik}q, \; G_j\Omega_{ik}q, \; G_j^2\Omega_{ik}q \ldots,
\]
die alle von einander unabhängig sind, sämmtlich der Gruppe: $X_1f \ldots X_rf$ angehören, und das ist unmöglich, weil diese Gruppe endlich ist. Also sind die $G_j$ constant und die infinitesimalen Transformationen unsrer Gruppe haben die Gestalt:
\[
X_kf = \{c_ky + F_k(x)\}q \range{k = 1 \ldots r},
\]
wo die $c_k$ natürlich nicht alle verschwinden. Ist daher etwa $c_r$ nicht gleich Null, so führen wir: $c_ry + F_r(x)$ als neues $y$ ein, dann wird: $X_rf = c_ryq$ und unsre Gruppe enthält $r$ unabhängige infinitesimale Transformationen von der Form:
\[
[2] \qquad \boxed{\begin{gathered}
F_1(x)q, \ldots F_{r-1}(x)q, \; yq \\
{\scriptstyle (r > 1)}
\end{gathered}}.
\]

Es sei endlich drittens die Gruppe $(6')$ dreigliedrig, so dass sie nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} durch geeignete Wahl von $y$ die Form: $q, yq, y^2q$ erhalten kann. Dann ist es stets möglich, eine solche Function: $\Omega(x, y)$ als neues $y$ einzuführen, dass die Gruppe (6) in der Form:
\[
X_kf = \{\varphi_k(x) + y \mathbin{.} \chi_k(x) + y^2 \mathbin{.} \psi_k(x)\}q \range{k = 1 \ldots r}
\]
erscheint. Bedenkt man nun, dass die Veränderliche $x$ bei der Combination zweier infinitesimaler Transformationen: $X_if$ und $X_kf$ blos die Rolle einer Constanten spielt und dass $q, yq, y^2q$ in den Beziehungen:
\Folio{41}{Kapitel 3}{lie-III-contents}{\PrintNumber{41}{41}}\[
(q, yq) = q, \quad (q, y^2q) = 2yq, \quad (yq, y^2q) = y^2q
\]
stehen, so erkennt man, dass der \mbox{\hyperlink{lie-tg-III-de-Kap-2-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-III-de-S-18}{S.~18}} auf je drei der infinitesimalen Transformationen $X_kf$ anwendbar ist, dass also zwischen $X_if$, $X_kf$ und $X_jf$ die Identität:
\[
((X_i X_k), \; (X_i X_j)) = 2 \begin{vmatrix}
\varphi_i & \chi_i & \psi_i \\
\varphi_k & \chi_k & \psi_k \\
\varphi_j & \chi_j & \psi_j
\end{vmatrix} X_if = 2\Delta_{ikj}X_if
\]
besteht. Setzt man in dieser Identität $\Delta_{ikj}X_if$ an die Stelle von $X_if$, so bekommt man $\Delta_{ikj}^2X_if$, in entsprechender Weise erhält man $\Delta_{ikj}^3X_if$ u. s. w., alles infinitesimale Transformationen, die der Gruppe: $X_1f \ldots X_rf$ angehören. Folglich müssen die $\Delta_{ikj}$ \textit{constant} sein: $\Delta_{ikj} = C_{ikj}$ und aus der Identität:
\[
\begin{vmatrix}
X_if & \varphi_i & \chi_i & \psi_i \\
X_kf & \varphi_k & \chi_k & \psi_k \\
X_jf & \varphi_j & \chi_j & \psi_j \\
X_sf & \varphi_s & \chi_s & \psi_s
\end{vmatrix} = 0
\]
ergiebt sich überdies, dass zwischen je vier der infinitesimalen Transformationen $X_1f \ldots X_rf$ eine Relation von der Form:
\[
C_{kjs}X_if - C_{ijs}X_kf + C_{iks}X_jf - C_{ikj}X_sf = 0
\]
besteht. Nun können die $\Delta_{ikj}$ unmöglich alle verschwinden, weil sonst die Gruppe $(6')$ nicht dreigliedrig wäre, wir dürfen daher annehmen, dass etwa $\Delta_{123} = C_{123}$ nicht null ist. Bei dieser Annahme zeigt aber die letzte Gleichung sofort, dass sich $X_4f \ldots X_rf$ linear mit \textit{constanten} Coefficienten aus $X_1f, X_2f, X_3f$ ableiten lassen, dass also die Gruppe $X_1f \ldots X_rf$ ebenso wie die zugehörige Gruppe $(6')$ nur drei unabhängige infinitesimale Transformationen enthält. Die Möglichkeit $r > 3$ ist somit ausgeschlossen und es bleibt nur die: $r = 3$ übrig.

Wir haben also jetzt die dreigliedrige Gruppe:
\[
X_kf = (\varphi_k(x) + y\chi_k(x) + y^2\psi_k(x))q \range{k = 1, 2, 3}
\]
durch eine Transformation von der Form (5) auf eine möglichst einfache Normalform zu bringen. Zu diesem Zwecke erinnern wir daran, dass unsre Gruppe nach Abschn. I, S. 591, Satz 5 sicher zweigliedrige Untergruppen enthält; der Einfachheit wegen wollen wir annehmen, dass $X_1f, X_2f$ eine solche Untergruppe erzeugen.

Weil nun, wie wir oben gesehen haben, die Determinante $\Sigma \pm \varphi_1\chi_2\psi_3$ nicht verschwindet, so werden offenbar auch die beiden infinitesimalen Transformationen:
\[
X_kf = \{\varphi_k(a) + y\chi_k(a) + y^2\psi_k(a)\}q \range{k = 1, 2}
\]
\Folio{42}{Kapitel 3}{lie-III-contents}{\PrintNumber{42}{42}}von einander unabhängig sein und eine zweigliedrige Gruppe erzeugen. Aber diese Gruppe $X_1f, X_2f$ ist projectiv und daher innerhalb der allgemeinen projectiven Gruppe der einfach ausgedehnten Mannigfaltigkeit $y$ mit der Gruppe $q, yq$ gleichberechtigt (s. \mbox{\hyperlink{lie-tg-III-de-Thm-2}{Theorem~2}}, \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}}). Hieraus folgt, dass die Gruppe $X_1f, X_2f$, wenn man eine geeignete Function von der Form:
\[
\frac{\alpha(x)y + \beta(x)}{\gamma(x)y + \delta(x)}
\]
als neues $y$ einführt, die Gestalt:
\[
X_1f = \{F_1(x) + yG_1(x)\}q, \quad X_2f = \{F_2(x) + yG_2(x)\}q
\]
annimmt. Hier erkennt man, wie oben (\mbox{\hyperlink{lie-tg-III-de-S-40}{S.~40}}), dass $G_1$ und $G_2$ constant sind und dass die Gruppe durch geeignete Wahl von $y$ die Form $F_1(x)q, yq$ erhalten kann; indem man schliesslich noch $\frac{1}{F_1(x)}y$ als neues $y$ einführt, erreicht man, dass $F_1(x)$ gleich 1 wird. In den neuen Veränderlichen $x, y$ hat nunmehr die Gruppe $X_1f, X_2f, X_3f$ die Form:
\[
q, \; yq, \; X_3f = \{\varphi(x) + y\chi(x) + y^2\psi(x)\}q,
\]
denn alle von uns angewendeten Transformationen besitzen die Gestalt:
\[
x_1 = x, \qquad y_1 = \frac{\lambda(x)y + \mu(x)}{\nu(x)y + \varrho(x)},
\]
sie ändern also in dem ursprünglichen Ausdruck für $X_3f$ nur die Form der Functionen $\varphi_3,\allowbreak{} \psi_3,\allowbreak{} \chi_3$. Es wird demnach:
\begin{align*}
(q, X_3f) &= (\chi(x) + 2y\psi(x))q \\
(q, (q, X_3f)) &= 2\psi(x)q,
\end{align*}
also müssen $\psi(x)$ und $\chi(x)$ constant sein. Aus der Gleichung:
\[
(yq, X_3f) = -\varphi(x)q + y^2 \mathbin{.} \psi(x)q
\]
folgt endlich noch, dass auch $\varphi(x)$ eine Constante ist.

Damit ist bewiesen, dass jede Gruppe, die unsrer dritten Klasse angehört, durch eine Transformation \hyperlink{lie-tg-III-de-Kap-3-Eq-5}{(5)} auf die Form:
\[
[3] \qquad \boxed{q, \; yq, \; y^2q}
\]
gebracht werden kann.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{10}
\begin{center}\gesperrt{Die Curven: $x = \mathrm{const.}$ werden eingliedrig transformirt.}\end{center}

Nach dem auf \mbox{\hyperlink{lie-tg-III-de-S-38}{S.~38}} aufgestellten Programm haben wir nur zu jeder im vorigen Paragraphen gefundenen Gruppe die Transformation $p + \eta(x, y)q$ hinzuzufügen und $\eta$ in allgemeinster Weise so zu bestimmen, dass eine Gruppe entsteht.

\Folio{43}{Kapitel 3}{lie-III-contents}{\PrintNumber{43}{43}}
Wir suchen zunächst alle $r$-gliedrigen Gruppen von der Gestalt:
\[
F_1(x)q, \ldots F_{r-1}(x)q, \quad p + \eta(x, y)q
\]
auf einfache Normalformen zu bringen.

Ist $r = 1$, so führen wir eine Lösung $\omega(x, y)$ der Differentialgleichung:
\[
\frac{\partial \omega}{\partial x} + \eta \frac{\partial \omega}{\partial y} = 0
\]
als neues $y$ ein und erhalten die Gruppe:
\[
[4] \qquad \boxed{p}.
\]

Ist $r > 1$, so muss eine Gleichung von der Form:
\[
(p + \eta q, \; F_iq) = \sum_{1}^{r-1}{}^{k} c_{ik} F_k \mathbin{.} q
\]
bestehen, denn die linke Seite ist von $p$ frei. Folglich haben wir:
\[
F_i'(x) - F_i \frac{\partial \eta}{\partial y} = \sum_{1}^{r-1}{}^{k} c_{ik} F_k,
\]
so dass $\eta$ in $y$ linear ist:
\[
\eta = y\varphi(x) + \chi(x).
\]
Setzen wir aber:
\[
x_1 = x, \quad y_1 = y\alpha(x) + \beta(x),
\]
so ergiebt sich:
\[
p + \eta q = p_1 + (y\alpha'(x) + \beta'(x) + \alpha \mathbin{.} \eta)q_1;
\]
wenn wir daher $\alpha$ und $\beta$ derart wählen, dass:
\[
\alpha' + \alpha\varphi = 0, \qquad \beta' + \alpha\chi = 0
\]
wird, was immer möglich ist, so kommt einfach: $p + \eta q = p_1$. Da ausserdem die übrigen infinitesimalen Transformationen der Gruppe bei der gemachten Variabelnänderung im Wesentlichen ihre Form behalten, so erscheint die Gruppe jetzt in der Gestalt:
\[
F_1(x)q, \ldots F_{r-1}(x)q, \; p.
\]
Endlich zeigt die Gleichung: $(p, F_iq) = F_i'q$ nunmehr, dass die $F_i$ einem System gewöhnlicher Differentialgleichungen von der Form:
\[
\frac{dF_i}{dx} = \sum_{1}^{r-1}{}^{k} c_{ik} F_k \range{i = 1 \ldots r - 1}
\]
genügen müssen. Dabei sind die Constanten $c_{ik}$ vollkommen willkürlich, denn die Jacobische Identität liefert auf die infinitesimalen Transformationen unsrer Gruppe angewandt, keinerlei Relationen zwischen den $c_{ik}$.

\Folio{44}{Kapitel 3}{lie-III-contents}{\PrintNumber{44}{44}}
Nach bekannten Sätzen befriedigen $F_1 \ldots F_{r-1}$ sämmtlich eine gewisse lineare homogene Differentialgleichung $(r - 1)^{\mathrm{ter}}$ Ordnung mit constanten Coefficienten:
\[
\frac{d^{r-1}F}{dx^{r-1}} + C_{r-2}\frac{d^{r-2}F}{dx^{r-2}} + \cdots + C_1\frac{dF}{dx} + C_0F = 0;
\]
wir können daher $F_1 \ldots F_{r-1}$ durch particuläre Integrale dieser Differentialgleichung ersetzen. Diese particulären Integrale ordnen sich im Allgemeinen in mehrere, etwa in $l > 0$ Systeme von der Form:
\[
\begin{array}{c@{\quad}c@{\;}c@{\;}c}
e^{\alpha_1 x}, & xe^{\alpha_1 x}, & \ldots & x^{m_1}e^{\alpha_1 x} \\
e^{\alpha_2 x}, & xe^{\alpha_2 x}, & \ldots & x^{m_2}e^{\alpha_2 x} \\
\cdot & \cdot & \cdots & \cdot \\
e^{\alpha_l x}, & xe^{\alpha_l x}, & \ldots & x^{m_l}e^{\alpha_l x},
\end{array}
\]
wo $\alpha_1 \allowbreak{}\ldots \alpha_l$ Constanten bezeichnen, die alle von einander verschieden sind, und wo $m_1 \ldots m_l$ ganze Zahlen $\geqq 0$ sind, deren Summe den Werth $r - 1 - l$ besitzt. Unsre Gruppe hat somit die Gestalt:
\[
[5] \qquad \boxed{\begin{gathered}
e^{\alpha_k x}q, \quad xe^{\alpha_k x}q, \quad x^2e^{\alpha_k x}q, \ldots x^{m_k}e^{\alpha_k x}q, \; p \\
{\scriptstyle (k = 1, 2 \ldots l;\; l > 0)}
\end{gathered}}.
\]

Wir wenden uns zu den Gruppen:
\[
F_1(x)q, \ldots F_r(x)q, \; yq, \; p + \eta(x, y)q,
\]
wobei wir nach \mbox{\hyperlink{lie-tg-III-de-S-40}{S.~40}} die Zahl $r > 0$ annehmen müssen.

Es besteht eine Gleichung von der Form:
\[
(p + \eta q, \; yq) = \left(\eta - y\frac{\partial \eta}{\partial y}\right)q = cyq + \sum_{1}^{r}{}^{k} c_k F_k q
\]
und ebenso wird:
\[
(p + \eta q, \; F_iq) = \left(F_i'(x) - F_i\frac{\partial \eta}{\partial y}\right)q = C_iyq + \sum_{1}^{r}{}^{k} C_{ik} F_k q.
\]
Die letzte Gleichung zeigt, dass $\eta$ die Form: $\alpha(x) + y\beta(x) + y^2\gamma(x)$ besitzt; wird aber dieser Ausdruck in die erste Gleichung eingesetzt, so kommt augenblicklich:
\[
\gamma(x) = 0, \quad c = 0, \quad \alpha(x) = \sum_{1}^{r}{}^{k} c_k F_k(x).
\]
Infolgedessen ersetzen wir die infinitesimale Transformation: $p + \eta q$ durch:
\[
p + \left(\eta - \sum_{1}^{r}{}^{k} c_k F_k\right)q = p + y\beta(x)q;
\]
\Folio{45}{Kapitel 3}{lie-III-contents}{\PrintNumber{45}{45}}sodann führen wir ein neues $y$ ein: $y_1 = y \mathbin{.} \psi(x)$ und bekommen:
\[
p + y\beta q = p + \frac{y_1(\psi' + \beta\psi)}{\psi} q_1,
\]
also wenn wir: $\psi' + \beta\psi = 0$ machen, einfach: $p$. Da sich die übrigen infinitesimalen Transformationen bei der gemachten Variabelnänderung nicht wesentlich verändern, hat unsre Gruppe jetzt die Form:
\[
F_1(x)q, \ldots F_r(x)q, \; p, \; yq.
\]
Die $r + 1$ ersten infinitesimalen Transformationen erzeugen hier offenbar eine Untergruppe, die nach dem Vorhergehenden die Form [5] besitzt; demnach erhalten wir die Gruppe:
\[
\text{[6]} \quad \boxed{\begin{gathered}
e^{\alpha_k x} q, \quad x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q, \; yq, \; p \\
{\scriptstyle (k = 1, 2 \ldots l;\ l > 0)}
\end{gathered}} \;.
\]

Jetzt zu den Gruppen:
\[
q, \; yq, \; y^2 q, \; p + \eta(x, y) q.
\]
Es ergiebt sich:
\begin{gather*}
(q, \; p + \eta q) = \frac{\partial \eta}{\partial y} q = (a + 2by + 3cy^2) q \\
(yq, \; p + \eta q) = \left(y \frac{\partial \eta}{\partial y} - \eta\right) q = (\alpha + \beta y + \gamma y^2) q,
\end{gather*}
wo $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ Constanten sind. Setzen wir in die zweite Gleichung den aus der ersten folgenden Werth:
\[
\eta = \varphi(x) + ay + by^2 + cy^3
\]
ein, so kommt: $c = 0$, $\varphi(x) = \mathrm{const.}$, mithin ist unsre Gruppe von den vier unabhängigen infinitesimalen Transformationen:
\[
\text{[7]} \quad \boxed{q, \; yq, \; y^2 q, \; p}
\]
erzeugt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{11}

\begin{center}
\gesperrt{Die Curven: $x = \mathrm{const.}$ werden zweigliedrig transformirt.}
\end{center}

Wir haben hier zu jeder Gruppe des \mbox{\hyperlink{lie-tg-III-de-Par-10}{§~10}} eine infinitesimale Transformation von der Form: $xp + \eta(x, y) q$ hinzuzufügen.

Zuerst betrachten wir die Gruppe:
\[
p, \; xp + \eta(x, y) q
\]
und finden:
\[
(p, \; xp + \eta q) = p + \frac{\partial \eta}{\partial x} q,
\]
also $\frac{\partial \eta}{\partial x} = 0$ oder: $\eta = \varphi(y)$. Zwei Fälle sind demnach zu unterscheiden; entweder ist $\varphi = 0$, das giebt die Gruppe:
\Folio{46}{Kapitel 3}{lie-III-contents}{\PrintNumber{46}{46}}\[
\text{[8]} \quad \boxed{p, \; xp} \;.
\]
oder es ist $\varphi \neq 0$. Im letzteren Falle führen wir $y_1 = \psi(y)$ an Stelle von $y$ ein und bekommen:
\[
xp + \varphi(y) q = xp + \varphi \mathbin{.} \psi' \mathbin{.} q_1;
\]
wählen wir daher $\psi$ so, dass $\varphi \psi' = 1$ wird, so erhalten wir die Gruppe:
\[
\text{[9]} \quad \boxed{p, \; xp + q} \;.
\]

Weiter sind die Gruppen:
\[
\begin{gathered}
e^{\alpha_k x} q, \; x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q, \; p, \; xp + \eta(x, y) q \\
{\scriptstyle (k = 1, 2 \ldots)}
\end{gathered}
\]
oder, wie wir sie zur Abkürzung schreiben wollen, die Gruppen:
\[
F_1(x) q, \ldots F_r(x) q, \; p, \; xp + \eta q \quad (r > 0)
\]
zu bestimmen.

Die Relationen:
\begin{gather*}
(p, \; xp + \eta q) = p + \frac{\partial \eta}{\partial x} q = p + \sum_{1}^{r}{}^{k} a_k F_k q \\
(xp + \eta q, \; F_i q) = \left(x F_i'(x) - F_i \frac{\partial \eta}{\partial y}\right) q = \sum_{1}^{r}{}^{k} b_{ik} F_k q
\end{gather*}
ergeben:
\[
\frac{\partial \eta}{\partial x} = \varphi'(x), \quad \frac{\partial \eta}{\partial y} = \psi(x)
\]
also $\psi'(x) = 0$ und:
\[
\eta = cy + \varphi(x), \quad \varphi'(x) = \sum_{1}^{r}{}^{k} a_k F_k(x).
\]
Setzen wir aber in die Transformation: $(x F_i' - c F_i) q$ für $F_i$ den Ausdruck: $x^{m_k} e^{\alpha_k x}$ ein, so bekommen wir die Transformation:
\[
\alpha_k x^{m_k + 1} e^{\alpha_k x} q + (m_k - c) x^{m_k} e^{\alpha_k x} q,
\]
die nur dann in unsrer Gruppe enthalten sein kann, wenn $\alpha_k$ verschwindet. Die $r$ infinitesimalen Transformationen $F_k q$ haben in Folge dessen die einfache Gestalt:
\[
q, \; xq, \; x^2 q, \ldots x^{r-1} q
\]
und es ist:
\[
\eta = cy + \sum_{0}^{r-1}{}^{k} \frac{a_{k+1}}{k+1} x^{k+1} + \mathrm{const.}
\]
oder, weil wir vermöge der $F_k q$ alle übrigen Glieder wegschaffen können, einfach:
\Folio{47}{Kapitel 3}{lie-III-contents}{\PrintNumber{47}{47}}\[
\eta = cy + h x^r.
\]
Setzen wir nun:
\[
x_1 = x, \quad y_1 = y + \alpha x^r,
\]
so bleibt der Inbegriff aller aus: $q,\allowbreak{} xq,\allowbreak{} \allowbreak{}\ldots x^{r-1}q,\allowbreak{} p$ linear ableitbaren infinitesimalen Transformationen ganz ungeändert, aber es wird:
\begin{align*}
xp + \eta q &= xp_1 + \{cy + (\alpha r + h) x^r\} q_1 \\
&= x_1 p_1 + \{c y_1 + (h + \alpha r - \alpha c) x_1^r\} q_1.
\end{align*}
Ist daher $c \neq r$, so können wir durch geeignete Wahl von $\alpha$ die Gleichung: $h + \alpha(r - c) = 0$ befriedigen und bekommen die Gruppe:
\[
\text{[10]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + cyq \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]
Ist dagegen $c = r$, so dürfen wir jedenfalls voraussetzen, dass $h$ nicht verschwindet, weil wir sonst auf die eben gefundene Gruppe zurückkämen; wir führen daher: $x \sqrt[r]{h}$ als neues $x$ ein und finden die Gruppe:
\[
\text{[11]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + (ry + x^r) q \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]

Nunmehr die Gruppen:
\[
\begin{gathered}
e^{\alpha_k x} q, \; x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q, \; yq, \; p, \; xp + \eta(x, y) q \\
{\scriptstyle (k = 1, 2 \ldots)}
\end{gathered}
\]
oder kürzer geschrieben:
\[
F_1(x) q, \ldots F_r(x) q, \; yq, \; p, \; xp + \eta q \quad (r > 0).
\]

Man bekommt:
\begin{gather*}
(yq, \; xp + \eta q) = \left(y \frac{\partial \eta}{\partial y} - \eta\right) q = ayq + \sum_{1}^{r}{}^{k} a_k F_k q \\
(F_i q, \; xp + \eta q) = \left(F_i \frac{\partial \eta}{\partial y} - x F_i'(x)\right) q = byq + \sum_{1}^{r}{}^{k} b_{ik} F_k q
\end{gather*}
und daraus ohne Schwierigkeit:
\[
a = 0, \quad \eta = y \alpha(x) - \sum_{1}^{r}{}^{k} a_k F_k(x).
\]
Ersetzt man, was offenbar erlaubt ist, $xp + \eta q$ durch die Transformation: $xp + y \alpha(x) q$, so findet man:
\begin{align*}
(p, \; xp + y \alpha q) &= p + y \alpha_x q \\
&= p + cyq + \sum_{1}^{r}{}^{k} c_k F_k(x) q,
\end{align*}
\Folio{48}{Kapitel 3}{lie-III-contents}{\PrintNumber{48}{48}}mithin verschwinden alle $c_k$ und es wird: $\alpha = cx + \mathrm{const.}$, wo die Integrationsconstante ohne Weiteres weggelassen werden kann. An Stelle von $y$ und $x$ führe man jetzt: $y_1 = y e^{-cx}$ und $x_1 = x$ ein, dann erhält man:
\begin{align*}
p &= p_1 - c y e^{-cx} q_1 = p_1 - c y_1 q_1, \\
q &= e^{-cx} q_1 = e^{-c x_1} q_1, \quad yq = y_1 q_1,
\end{align*}
also behalten die Transformationen $F_i q, yq$ im Wesentlichen ihre Form, während:
\[
xp + \eta q = xp + cxyq
\]
in $x_1 p_1$ übergeht. Wie im vorigen Falle sieht man nun noch ein, dass $F_1 q, \ldots F_r q$ die Form: $q,\allowbreak{} xq,\allowbreak{} \allowbreak{}\ldots x^{r-1} q$ haben müssen, man kommt somit auf die Gruppe:
\[
\text{[12]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; yq, \; p, \; xp \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]

Schliesslich bleiben noch die Gruppen:
\[
q, \; yq, \; y^2 q, \; p, \; xp + \eta(x, y) q.
\]
Von den Gleichungen:
\begin{gather*}
(q, \; xp + \eta q) = \frac{\partial \eta}{\partial y} q = (a + 2by + 3cy^2) q \\
(yq, \; xp + \eta q) = \left(y \frac{\partial \eta}{\partial y} - \eta\right) q = (\alpha + \beta y + \gamma y^2) q
\end{gather*}
ergiebt die erste:
\[
\eta = \varphi(x) + ay + by^2 + cy^3
\]
und die zweite: $c = 0$, $\varphi = \mathrm{const.}$, folglich kann $\eta$ gleich Null gesetzt werden und unsre Gruppe hat die Form:
\[
\text{[13]} \quad \boxed{q, \; yq, \; y^2 q, \; p, \; xp} \;.
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{12}

\begin{center}
\gesperrt{Die Curven: $x = \mathrm{const.}$ werden dreigliedrig transformirt.}
\end{center}

Wir haben jetzt zu den in \mbox{\hyperlink{lie-tg-III-de-Par-11}{§~11}} gefundenen Gruppen eine Transformation von der Form: $x^2 p + \eta(x, y) q$ hinzuzufügen.

Bei den Gruppen:
\[
p, \; xp, \; x^2 p + \eta(x, y) q
\]
ergeben sich die Gleichungen:
\begin{gather*}
(p, \; x^2 p + \eta q) = 2xp + \frac{\partial \eta}{\partial x} q = 2xp, \\
(xp, \; x^2 p + \eta q) = x^2 p + x \frac{\partial \eta}{\partial x} q = x^2 p + \eta q,
\end{gather*}
\Folio{49}{Kapitel 3}{lie-III-contents}{\PrintNumber{49}{49}}folglich verschwindet sowohl $\frac{\partial \eta}{\partial x}$ als $\eta$ selbst, es bleibt also nur die Gruppe:
\[
\text{[14]} \quad \boxed{p, \; xp, \; x^2 p} \;.
\]

Für: $p, xp + q$ können wir schreiben: $p, xp + yq$, indem wir $e^y$ als neues $y$ einführen; es sind daher die Gruppen von der Form:
\[
p, \; xp + yq, \quad x^2 p + \eta(x, y) q
\]
zu bestimmen. Wir finden:
\begin{gather*}
(p, \; x^2 p + \eta q) = 2xp + \frac{\partial \eta}{\partial x} q \\
(xp + yq, \; x^2 p + \eta q) = x^2 p + \left(x \frac{\partial \eta}{\partial x} + y \frac{\partial \eta}{\partial y} - \eta\right) q,
\end{gather*}
also ist:
\[
\frac{\partial \eta}{\partial x} = 2y, \quad x \frac{\partial \eta}{\partial x} + y \frac{\partial \eta}{\partial y} = 2\eta,
\]
das heisst: $\eta$ muss die Form: $2xy + \varphi(y)$ besitzen und zugleich in $x$ und $y$ homogen vom zweiten Grade sein: $\eta = 2xy + cy^2$. Wenn nun $c$ verschwindet, führen wir $\sqrt{y}$ als neues $y$ ein und finden die Gruppe:
\[
\text{[15]} \quad \boxed{p, \; 2xp + yq, \quad x^2 p + xyq} \;.
\]
Verschwindet dagegen $c$ nicht, so führen wir $by$ als neues $y$ ein; dabei behält $yq$ seine Form und $y^2 q$ geht in $\frac{1}{b} y^2 q$ über, also brauchen wir blos $b = c$ zu wählen und bekommen:
\[
\text{[16]} \quad \boxed{p, \; xp + yq, \quad x^2 p + (2xy + y^2) q} \;.
\]

Um alle Gruppen von der Form:
\[
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + cyq, \; x^2 p + \eta(x, y) q \quad (r > 0)
\]
zu finden, bilden wir die Gleichungen:
\begin{align*}
(q, \; x^2 p + \eta q) &= \frac{\partial \eta}{\partial y} q = \sum_{0}^{r-1}{}^{k} a_k x^k q \\
(p, \; x^2 p + \eta q) &= 2xp + \frac{\partial \eta}{\partial x} q = 2xp + \left(2cy + \sum_{0}^{r-1}{}^{k} b_k x^k\right) q,
\end{align*}
aus denen sich ergiebt:
\begin{align*}
\eta &= \varphi(x) + y \sum_{0}^{r-1}{}^{k} a_k x^k \\
&= \psi(y) + 2cxy + \sum_{0}^{r-1}{}^{k} \frac{b_k}{k+1} x^{k+1}.
\end{align*}
\Folio{50}{Kapitel 3}{lie-III-contents}{\PrintNumber{50}{50}}Durch Vergleichung dieser beiden Ausdrücke kommt:
\[
\eta = a_0 y + 2cxy + \sum_{0}^{r}{}^{k} g_k x^k
\]
oder, da $g_0,\allowbreak{} g_1 \allowbreak{}\ldots g_{r-1}$ ohne Weiteres gleich Null gesetzt werden können:
\[
\eta = a_0 y + 2cxy + g x^r.
\]
Nunmehr wird:
\begin{align*}
(xp + cyq, \; x^2 p + \eta q) &= x^2 p + \{2cxy + g(r - c) x^r\} q \\
&= x^2 p + \eta q + \sum_{0}^{r-1}{}^{k} h_k x^k q,
\end{align*}
mithin:
\[
a_0 = 0, \quad g(r - c - 1) = 0.
\]
Andrerseits aber ist:
\begin{align*}
(x^{r-1} q, \; x^2 p + \eta q) &= \{(1 - r) x^r + 2c x^r\} q \\
&= \sum_{0}^{r-1}{}^{k} l_k x^k q,
\end{align*}
folglich: $r - 1 = 2c$, das heisst, sobald $r > 1$ ist, kann $r - c - 1$ nicht verschwinden und es wird $g = 0$. Indem wir nun die beiden Fälle: $r > 1$ und: $r = 1, g = 0$ zusammenfassen, erhalten wir die Gruppe:
\[
\text{[17]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; p, \; 2xp + (r - 1)yq, \; x^2 p + (r - 1)xyq \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]
Im Falle: $r = 1, g \neq 0$ dagegen erhalten wir die Gruppe:
\[
q, \; p, \; xp, \; x^2 p + gxq
\]
oder, wenn wir $e^{\frac{y}{g}}$ als neues $y$ einführen, die Gruppe:
\[
\text{[18]} \quad \boxed{yq, \; p, \; xp, \; x^2 p + xyq} \;.
\]

Zur Bestimmung aller Gruppen:
\[
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + (ry + x^r) q, \; x^2 p + \eta(x, y) q \quad (r > 0)
\]
stellen wir die Gleichungen auf:
\begin{align*}
(p, \; x^2 p + \eta q) &= 2xp + \frac{\partial \eta}{\partial x} q = 2xp + 2(ry + x^r) q + \sum_{0}^{r-1}{}^{k} a_k x^k q \\
(q, \; x^2 p + \eta q) &= \phantom{2xp + {}}\frac{\partial \eta}{\partial y} q = \sum_{0}^{r-1}{}^{k} b_k x^k q.
\end{align*}
\Folio{51}{Kapitel 3}{lie-III-contents}{\PrintNumber{51}{51}}Aus diesen ergiebt sich:
\begin{align*}
\eta &= \varphi(x) + y \sum_{0}^{r-1}{}^{k} b_k x^k \\
     &= \psi(y) + 2\left(rxy + \frac{x^{r+1}}{r+1}\right) + \sum_{0}^{r-1}{}^{k} \frac{a_k}{k+1} x^{k+1}
\end{align*}
oder durch Vergleichung beider Ausdrücke:
\[
\eta = b_0 y + 2rxy + ax^r + \frac{2x^{r+1}}{r+1},
\]
wo wir der Kürze wegen die überflüssigen Glieder mit $x^0,\; x^1,\allowbreak{} \allowbreak{}\ldots x^{r-1}$ weggeschafft denken. Ferner bilden wir die Gleichung:
\[
(xp + \{ry + x^r\}q,\; x^2p + \eta q) = x^2p + \left(2rxy + b_0 x^r + \frac{r^2 + r + 2}{r + 1} x^{r+1}\right)q,
\]
deren rechte Seite augenscheinlich die Form: $x^2p + \eta q$ annehmen muss, also kommt:
\[
b_0 = a = 0, \quad \frac{r^2 + r}{r + 1} = r = 0.
\]
Das aber ist unmöglich, weil $r > 0$ sein muss, es giebt demnach überhaupt keine Gruppen von der hier verlangten Art.

Jetzt zu den Gruppen:
\[
q,\; xq, \ldots x^{r-1}q,\; yq,\; p,\; xp,\; x^2p + \eta(x, y)q \quad (r > 0).
\]
Die Gleichungen:
\begin{alignat*}{2}
(p,\; x^2p + \eta q) &= 2xp + \frac{\partial\eta}{\partial x} q &&= 2xp + \sum_{0}^{r-1}{}^{k} a_k x^k q + \alpha yq \\
(q,\; x^2p + \eta q) &= \phantom{2xp +{}} \frac{\partial\eta}{\partial y} q &&= \phantom{2xp +{}} \sum_{0}^{r-1}{}^{k} b_k x^k q + \beta yq \\
(yq,\; x^2p + \eta q) &= \left(y\frac{\partial\eta}{\partial y} - \eta\right) q &&= \phantom{2xp +{}} \sum_{0}^{r-1}{}^{k} c_k x^k q + \gamma yq
\end{alignat*}
zeigen, dass $\eta$ nach Wegschaffung der überflüssigen Glieder von der Form: $\sum g_k x^k + hy$ die Gestalt: $\eta = \alpha xy$ annimmt. Weiter findet man:
\[
(x^{r-1}q,\; x^2p + \alpha xyq) = (1 - r) x^r q + \alpha x^r q
\]
und dieser Ausdruck muss verschwinden, weil die Gruppe keine Transformation $x^r q$ enthält, also ist $\alpha = r - 1$. Wir haben somit die Gruppe:
\begin{equation}\tag*{[19]}
\boxed{\begin{gathered}
q,\; xq, \ldots x^{r-1}q,\; yq,\; p,\; xp,\; x^2p + (r - 1)xyq \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}\;.
\end{equation}

\Folio{52}{Kapitel 3}{lie-III-contents}{\PrintNumber{52}{52}}
Endlich sind noch die Gruppen von der Form:
\[
q,\; yq,\; y^2q,\; p,\; xp,\; x^2p + \eta(x, y)q
\]
zu finden. Wir bekommen:
\begin{alignat*}{2}
(q,\; x^2p + \eta q) &= \frac{\partial\eta}{\partial y} q &&= (a + 2by + 3cy^2)q \\
(yq,\; x^2p + \eta q) &= \left(y\frac{\partial\eta}{\partial y} - \eta\right) q &&= (\alpha + \beta y + \gamma y^2)q.
\end{alignat*}
Von diesen Gleichungen zeigt die erste, dass $\eta$ die Form: $\varphi(x) + ay + by^2 + cy^3$ besitzt, die zweite, dass $c$ verschwindet und $\varphi(x)$ eine Constante ist. Es ergiebt sich also die Gruppe:
\begin{equation}\tag*{[20]}
\boxed{q,\; yq,\; y^2q,\; p,\; xp,\; x^2p}\;.
\end{equation}

Damit sind alle endlichen imprimitiven Transformationsgruppen der Ebene auf gewisse Normalformen zurückgeführt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{13}

Wir haben nunmehr auch die Bestimmung aller imprimitiven Gruppen der Ebene soweit gefördert, dass wir sagen können: jede imprimitive Gruppe der Ebene ist mit einer der in \mbox{\hyperlink{lie-tg-III-de-Par-9}{\S~9}}---12 gefundenen Gruppen durch eine Punkttransformation der Ebene ähnlich. Das Ziel aber, das wir uns auf \mbox{\hyperlink{lie-tg-III-de-S-29}{S.~29}} gesteckt haben, ist damit für die imprimitiven Gruppen noch nicht erreicht. Es kommt uns ja darauf an, für jeden Typus von imprimitiven Gruppen der Ebene einen aber auch nur einen Repräsentanten zu besitzen, und es ist leicht zu sehen, dass in den \S\mbox{\hyperlink{lie-tg-III-de-Par-9}{\S~9}}---12 eine ganze Anzahl Gruppentypen durch mehr als einen Repräsentanten vertreten sind.

So geht z. B. die Gruppe [14] durch die Transformation: $x_1 = x$, $y_1 = y$ in die Gruppe [3] über; beide Gruppen repräsentiren also denselben Typus. Ebenso verwandelt sich die Gruppe [4] bei der genannten Transformation in eine der Gruppen [1], die Gruppe [8] in eine der Gruppen [2] und so weiter.

Ferner lässt sich zeigen, dass die willkürlichen Elemente, die in unsern Gruppen auftreten, zum Theil weggeschafft werden können, dass also die Zahl der verschiedenen Gruppentypen kleiner ist, als es nach der Zahl dieser willkürlichen Elemente den Anschein hat.

Betrachten wir zunächst die Gruppen [1] \mbox{\hyperlink{lie-tg-III-de-S-39}{S.~39}} und suchen wir festzustellen, was für verschiedene Gruppentypen darunter enthalten sind.

Zu diesem Zwecke müssen wir vor allen Dingen sämmtliche
\Folio{53}{Kapitel 3}{lie-III-contents}{\PrintNumber{53}{53}}Punkttransformationen: $x_1 = \alpha(x, y)$, $y_1 = \beta(x, y)$ bestimmen, bei denen der Inbegriff aller Gruppen [1] invariant bleibt, bei denen also jede $r$-gliedrige Gruppe von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-A}{}
\begin{equation}\tag{A}
F_1(x)q, \ldots F_r(x)q
\end{equation}
in eine von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-B}{}
\begin{equation}\tag{B}
\mathfrak{F}_1(x_1)q_1, \ldots \mathfrak{F}_r(x_1)q_1
\end{equation}
übergeht. Nun verwandelt sich die Gruppe (A) bei Einführung der neuen Veränderlichen $x_1, y_1$ in die folgende:
\hypertarget{lie-tg-III-de-Kap-3-Eq-Ap}{}
\begin{equation}\tag{A$'$}
F_k(x)\frac{\partial\alpha}{\partial y} p_1 + F_k(x)\frac{\partial\beta}{\partial y} q_1 \range{k = 1 \ldots r},
\end{equation}
wo man sich die Coefficienten von $p_1$ und $q_1$ durch $x_1$ und $y_1$ ausgedrückt zu denken hat. Die Gruppe (A$'$) aber besitzt dann und nur dann die Form (B), wenn erstens $\alpha_y$ identisch verschwindet und wenn zweitens $\beta_y$ eine Function von $x$ allein ist. Demnach lautet die allgemeinste Punkttransformation, die den Inbegriff aller Gruppen [1] invariant lässt, folgendermassen:
\hypertarget{lie-tg-III-de-Kap-3-Eq-C}{}
\begin{equation}\tag{C}
x_1 = \varphi(x), \quad y_1 = y\chi(x) + \psi(x)
\end{equation}
und zwar erhält die Gruppe (A) bei dieser Transformation die Gestalt:
\hypertarget{lie-tg-III-de-Kap-3-Eq-App}{}
\begin{equation}\tag{A$''$}
F_1(x)\chi(x)q_1, \ldots F_r(x)\chi(x)q_1,
\end{equation}
wo noch $x$ vermöge der Gleichung: $x_1 = \varphi(x)$ durch $x_1$ auszudrücken ist. Man sieht hieraus, dass die Function $\psi(x)$ in der Transformation \hyperlink{lie-tg-III-de-Kap-3-Eq-C}{(C)} auf die Gestalt der transformirten Gruppe (A$''$) gar keinen Einfluss hat. Wir brauchen daher nicht alle Transformationen \hyperlink{lie-tg-III-de-Kap-3-Eq-C}{(C)} zu berücksichtigen, sondern nur die, in denen $\psi(x)$ gleich Null ist.

Jetzt denken wir uns zwei beliebige $r$-gliedrige Gruppen von der Form [1] vorgelegt, etwa (A) und (B). Sollen diese beiden Gruppen demselben Typus angehören, so ist nothwendig und hinreichend, dass die eine mit der andern durch eine Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-Cp}{}
\begin{equation}\tag{C$'$}
x_1 = \varphi(x), \quad y_1 = y\chi(x)
\end{equation}
ähnlich ist, dass also die Gruppe (A$''$), in der man sich natürlich noch $x$ durch $x_1$ ausgedrückt zu denken hat, durch geeignete Wahl von $\varphi(x)$ und $\chi(x)$ mit der Gruppe (B) zusammenfällt. Das tritt dann und nur dann ein, wenn vermöge (C$'$) $r$ Relationen von der Form:
\[
\mathfrak{F}_k(x_1) q_1 = \sum_{1}^{r}{}^{j} c_{kj} F_j(x)\chi(x) q_1 \range{k = 1 \ldots r}
\]
identisch bestehen, wo die $c_{kj}$ Constanten bezeichnen, deren Determinante nicht verschwindet Die Frage, ob die beiden Gruppen (A) und (B)
\Folio{54}{Kapitel 3}{lie-III-contents}{\PrintNumber{54}{54}}demselben Typus angehören, kommt demnach darauf hinaus, zu entscheiden, ob sich die $r$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-3-Eq-D}{}
\begin{equation}\tag{D}
\mathfrak{F}_k(x_1) = \chi(x) \sum_{1}^{r}{}^{j} c_{kj} F_j(x) \range{k = 1 \ldots r}
\end{equation}
dadurch identisch befriedigen lassen, dass man für $x_1$ und $\chi$ gewisse Functionen von $x$ einsetzt und die Constanten $c_{kj}$ so wählt, dass ihre Determinante nicht verschwindet; dabei muss natürlich $x_1$ eine wirkliche Function von $x$ werden, während $\chi$ sich auch auf eine von Null verschiedene Constante reduciren kann.

Die Erledigung der Frage, ob sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-3-Eq-D}{(D)} in der angegebenen Weise befriedigen lassen, bietet zwar theoretisch keine Schwierigkeiten, praktisch aber im Allgemeinen recht grosse, namentlich wegen des Auftretens der $r^2$ unbekannten Constanten $c_{kj}$. Es ist daher nicht überflüssig, noch eine andere Methode zu entwickeln, die ebenfalls zu entscheiden gestattet, ob die beiden Gruppen (A) und (B) demselben Typus angehören, die aber ohne Einführung der Constanten $c_{kj}$ zum Ziele kommt.

Wir bemerken zunächst, dass die allgemeine infinitesimale Transformation:
\[
\sum_{1}^{r}{}^{k} e_k F_k(x) q = F(x) q
\]
der Gruppe (A) sich durch eine gewöhnliche Differentialgleichung $r^{\mathrm{ter}}$ Ordnung definiren lässt, denn $F(x)$ ist augenscheinlich die allgemeinste Lösung einer linearen homogenen Differentialgleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-E}{}
\begin{equation}\tag{E}
\frac{d^r F}{dx^r} + \alpha_1(x)\frac{d^{r-1} F}{dx^{r-1}} + \cdots + \alpha_{r-1}(x)\frac{dF}{dx} + \alpha_r(x) F = 0.
\end{equation}
Ebenso ist in der allgemeinen infinitesimalen Transformation:
\[
\sum_{1}^{r}{}^{k} \mathfrak{e}_k \mathfrak{F}_k(x_1) q_1 = \mathfrak{F}(x_1) q_1
\]
der Gruppe (B) die Function $\mathfrak{F}(x_1)$ die allgemeinste Lösung einer Differentialgleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-3-Eq-G}{}
\begin{equation}\tag{G}
\frac{d^r \mathfrak{F}}{{dx_1}^r} + \mathfrak{a}_1(x_1)\frac{d^{r-1} \mathfrak{F}}{{dx_1}^{r-1}} + \cdots + \mathfrak{a}_{r-1}(x_1)\frac{d\mathfrak{F}}{dx_1} + \mathfrak{a}_r(x_1)\mathfrak{F} = 0.
\end{equation}
Nun erhält die allgemeine infinitesimale Transformation $F(x)q$ bei Ausführung der Transformation (C$'$) die Gestalt: $F(x)\chi(x)q_1$ und es kommt alles darauf an, ob das die allgemeine infinitesimale Transformation der Gruppe (B) ist, das heisst, ob: $F(x)\chi(x)$, ausgedrückt als Function von $x_1$, die allgemeine Lösung der Differentialgleichung
\Folio{55}{Kapitel 3}{lie-III-contents}{\PrintNumber{55}{55}}(G) ist. Demnach werden die beiden Gruppen (A) und (B) stets dann aber auch nur dann demselben Typus angehören, wenn es eine Transformation von der Gestalt:
\hypertarget{lie-tg-III-de-Kap-3-Eq-H}{}
\begin{equation}\tag{H}
x_1 = \varphi(x), \quad \mathfrak{F} = F \mathbin{.} \chi(x)
\end{equation}
giebt, vermöge deren die Differentialgleichung (E) in \hyperlink{lie-tg-III-de-Kap-3-Eq-G}{(G)} übergeht\EDNote{fn14}{55}{*)}{Der erste, der sich mit der Frage beschäftigt hat, unter welchen Bedingungen die Differentialgleichung (E) durch eine Transformation von der Form (H) in \hyperlink{lie-tg-III-de-Kap-3-Eq-G}{(G)} übergeführt werden kann, ist \gesperrt{Laguerre}. Nach ihm haben mehrere Mathematiker, besonders \gesperrt{Halphen}, die Invariantentheorie der linearen Differentialgleichung (E) gegenüber allen Transformationen \hyperlink{lie-tg-III-de-Kap-3-Eq-H}{(H)} behandelt. Diese Theorie hat viele Berührungspunkte mit der allgemeinen Theorie der endlichen und unendlichen Transformationsgruppen.}. Ob es eine solche Transformation giebt, ist theoretisch nicht schwer zu entscheiden, sobald die Gruppen (E) und (G) vorgelegt sind.
Denn führt man die Transformation \hyperlink{lie-tg-III-de-Kap-3-Eq-H}{(H)} auf die Differentialgleichung (E) aus und verlangt man, dass die entstehende Gleichung die Form (G) besitzen soll, so erhält man für $\varphi(x)$ und $\chi(x)$ eine Reihe von gewöhnlichen Differentialgleichungen, von denen man stets feststellen kann, ob sie mit einander verträglich sind oder nicht und ob sie befriedigt werden können, ohne dass sich $\varphi$ auf eine Constante reducirt.

In Folge des Gesagten ist nun auch die Frage nach allen verschiedenen Typen von $r$-gliedrigen Gruppen von der Form [1] auf ein andres Problem zurückgeführt, nämlich auf das Problem zu untersuchen, was für invariante Eigenschaften die lineare Differentialgleichung $r^{\mathrm{ter}}$ Ordnung (E) gegenüber allen Transformationen von der Gestalt (H) besitzt. Wir wollen dieses Problem nicht in Angriff nehmen, da uns das zu weit führen würde, und nur bemerken, dass bei seiner Erledigung die Frage eine grosse Rolle spielt, ob die Differentialgleichung (E) eine infinitesimale Transformation von der Form: $\delta x = \xi(x)\delta t$, $\delta F = F \mathbin{.} \Omega(x)\delta t$ gestattet, in der $\xi$ von Null verschieden ist.

Dagegen wollen wir eine andere Bemerkung nicht unterdrücken. Die allgemeinste $r$-gliedrige Gruppe von der Form [1] enthält $r$ willkürliche Functionen, dagegen haben wir, um die Gestalt dieser Gruppe zu vereinfachen, in der Transformation (C$'$) im Ganzen nur zwei willkürliche Functionen zur Verfügung. Es ist daher von vornherein klar, dass wir von den $r$ willkürlichen Functionen der Gruppe:
\begin{equation}\tag{A}
F_1(x)q, \ldots F_r(x)q
\end{equation}
zwei, aber auch nur zwei fortschaffen können. In der That, wenn wir $\frac{1}{F_1(x)} y$ als neues $y$ einführen, so geht die Gruppe (A) über in:
\Folio{56}{Kapitel 3}{lie-III-contents}{\PrintNumber{56}{56}}\[
q,\; \frac{F_2(x)}{F_1(x)} q, \cdots \frac{F_r(x)}{F_1(x)} q,
\]
ist ferner $r > 1$, so können wir $\frac{F_2(x)}{F_1(x)}$, das sicher keine blose Constante ist, als neues $x$ einführen und erhalten eine Gruppe von der Form:
\[
q,\; xq,\; \Phi_1(x)q, \ldots \Phi_{r-2}(x)q \range{r \geqq 2}.
\]
Wir können daher die Gruppen [1] durch die folgenden ersetzen:
\begin{equation}\tag*{[1$'$]}
\boxed{q} \qquad \boxed{q,\; xq,\; \Phi_1(x)q, \ldots \Phi_{r-2}(x)q, \range{r \geqq 2}}\;.
\end{equation}
Hier sind die $r - 2$ willkürlichen Functionen $\Phi$ in gewissem Sinne wesentlich, das heisst, es lässt sich keine von ihnen durch Einführung neuer Veränderlicher fortschaffen.

Die für die Gruppen [1] gewonnenen Ergebnisse lassen sich ohne Weiteres auf die Gruppen [2], \mbox{\hyperlink{lie-tg-III-de-S-40}{S.~40}} übertragen, denn der Inbegriff dieser Gruppen bleibt ebenfalls bei allen Transformationen von der Form (C$'$) invariant. Wir brauchen uns deshalb bei der Frage nach den verschiedenen Typen, die unter den Gruppen [2] vertreten sind, nicht aufzuhalten. Bemerkt sei nur noch, dass wir die Gruppen [2] durch die nachstehenden:
\begin{equation}\tag*{[2$'$]}
\boxed{q,\; yq} \qquad \boxed{q,\; xq,\; \Phi_1(x)q, \ldots \Phi_{r-2}(x)q,\; yq, \range{r \geqq 2}}
\end{equation}
ersetzen können, wo die $r - 2$ willkürlichen Functionen $\Phi$ in dem oben angegebenen Sinne wesentlich sind.

Auch die Form der Gruppen [6], \mbox{\hyperlink{lie-tg-III-de-S-45}{S.~45}} ist noch einer Vereinfachung fähig. Es lässt sich nämlich stets erreichen, dass eine Constante $\alpha_k$ verschwindet. In der That, es seien alle $\alpha_k \neq 0$, dann führen wir $ye^{-\alpha_1 x}$ als neues $y$ ein, dabei gehen:
\[
e^{\alpha_1 x} q,\; xe^{\alpha_1 x} q, \ldots x^{m_1} e^{\alpha_1 x} q,\; x^{\nu} e^{\alpha_k x} q
\]
über in:
\[
q,\; xq, \ldots x^{m_1} q,\; x^{\nu} e^{(\alpha_k - \alpha_1)x} q,
\]
während $yq$ unverändert bleibt und $p$ die Form: $p - \alpha_1 yq$ annimmt. Demnach dürfen wir die Gruppen [6] durch diese:
\begin{equation}\tag*{[6$'$]}
\boxed{\begin{gathered}
q,\; xq, \ldots x^m q,\; e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; yq,\; p \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots l;\; l \geqq 0)}
\end{gathered}}
\end{equation}
ersetzen.

\Folio{57}{Kapitel 3}{lie-III-contents}{\PrintNumber{57}{57}}
Schliesslich sei noch bemerkt, dass man in den Gruppen [5], \mbox{\hyperlink{lie-tg-III-de-S-44}{S.~44}} und und
ebenso in den Gruppen [6$'$] stets einen der nicht verschwindenden Coefficienten $\alpha_k$ gleich $1$ machen kann, denn ist zum Beispiel $\alpha_1 \neq 0$, so braucht man nur $\alpha_1 x$ als neues $x$ einzuführen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{14}

Im nächsten Kapitel werden wir systematisch untersuchen, welche unter den Gruppen der §\mbox{\hyperlink{lie-tg-III-de-Par-9}{§~9}}---13 verschiedenen Typen angehören und werden dann im Stande sein, eine Tabelle aufzustellen, in der für jeden Gruppentypus ein und nur ein Repräsentant enthalten ist. Für jetzt wollen wir uns damit begnügen, unter Berücksichtigung der in \mbox{\hyperlink{lie-tg-III-de-Par-13}{§~13}} gemachten Bemerkungen die verschiedenen Typen von ein-, zwei-, drei- und viergliedrigen Gruppen zusammenzustellen. Hier sind sie:

I. \textit{Eingliedrige Gruppen.} \quad $\boxed{q}\ .$

II. \textit{Zweigliedrige Gruppen.}

\qquad a. transitive: \quad $\boxed{p,\allowbreak{} q} \qquad \boxed{p,\allowbreak{} xp + yq}$

\qquad b. intransitive: \quad $\boxed{q,\allowbreak{} xq} \qquad \boxed{q,\allowbreak{} yq}\ .$

III. \textit{Dreigliedrige Gruppen.}

\qquad a. transitive:
\begin{gather*}
\boxed{\begin{gathered}
e^x q, e^{\alpha x} q, p \\
{\scriptstyle (\alpha \neq 1, 0)}
\end{gathered}} \quad
\boxed{e^x q, xe^x q, p} \quad
\boxed{q, e^x q, p} \quad
\boxed{q, xq, p} \\[4pt]
\boxed{q, p, xp + cyq} \qquad \boxed{q, p, xp + (x + y)q} \\[4pt]
\boxed{p, 2xp + yq, x^2 p + xyq} \qquad \boxed{p, xp + yq, x^2 p + (2xy + y^2)q}
\end{gather*}

\qquad b. intransitive:
\[
\boxed{q, xq, F(x)q} \qquad \boxed{q, xq, yq} \qquad \boxed{q, yq, y^2 q}\ .
\]

IV. \textit{Viergliedrige Gruppen.}

\qquad a. transitive:
\begin{gather*}
\boxed{\begin{gathered}
e^x q, e^{\alpha x} q, e^{\beta x} q, p \\
{\scriptstyle (\alpha, \beta \neq 0, 1;\; \alpha \neq \beta)}
\end{gathered}} \quad
\boxed{\begin{gathered}
e^x q, xe^x q, e^{\alpha x} q, p \\
{\scriptstyle (\alpha \neq 0, 1)}
\end{gathered}} \quad
\boxed{e^x q, xe^x q, x^2 e^x q, p} \\[4pt]
\boxed{\begin{gathered}
q, e^x q, e^{\alpha x} q, p \\
{\scriptstyle (\alpha \neq 0, 1)}
\end{gathered}} \quad
\boxed{q, e^x q, xe^x q, p} \quad
\boxed{q, xq, e^x q, p} \quad
\boxed{q, xq, x^2 q, p}
\end{gather*}
\Folio{58}{Kapitel 4}{lie-III-contents}{\PrintNumber{58}{58}}
\begin{gather*}
\boxed{q, e^x q, yq, p} \qquad \boxed{q, xq, yq, p} \qquad \boxed{q, yq, y^2 q, p} \\[4pt]
\boxed{q, xq, p, xp + cyq} \qquad \boxed{q, xq, p, xp + (2y + x^2)q} \\[4pt]
\boxed{q, yq, p, xp} \qquad \boxed{yq, p, xp, x^2 p + xyq}
\end{gather*}

\qquad b. intransitive:
\[
\boxed{q, xq, F_1(x)q, F_2(x)q} \qquad \boxed{q, xq, F(x)q, yq}\ .
\]

Die in dieser Tabelle stehen gebliebenen willkürlichen Constanten und willkürlichen Functionen können nicht weggeschafft werden; man kann sich davon in jedem einzelnen Falle leicht überzeugen. Es ist demnach jeder Typus von ein-, zwei-, drei- und viergliedrigen Gruppen der Ebene in unsrer Tabelle im Wesentlichen nur durch einen Repräsentanten vertreten.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{4}{Klassification der endlichen continuirlichen Gruppen von Punkttransformationen der Ebene.}{Kapitel 4. Klassification der endlichen continuirlichen Gruppen von Punkttransformationen der Ebene.}

Im vorigen Kapitel trennten wir zunächst die primitiven Gruppen der Ebene von den imprimitiven. Wir wiesen nach, dass es blos drei verschiedene Typen von primitiven Gruppen giebt und stellten für jeden dieser Typen einen Repräsentanten auf; dagegen ist uns noch nicht gelungen zu entscheiden, wie viele Typen von imprimitiven Gruppen es giebt, wir wissen nur, dass wir für jeden Typus von imprimitiven Gruppen mindestens einen Repräsentanten besitzen. Es liegt das daran, dass wir im vorigen Kapitel nicht eine wirkliche Klassification der imprimitiven Gruppen benutzt haben, sondern nur eine Eintheilung dieser Gruppen in Kategorien, die so gewählt sind, dass eine imprimitive Gruppe sehr gut zweien unsrer Kategorien gleichzeitig angehören kann.

In der That, wir gingen davon aus, dass jede imprimitive Gruppe der Ebene jedenfalls eine Schaar von $\infty^1$ Curven invariant lässt. Unter den bei der Gruppe invarianten Schaaren von $\infty^1$ Curven wählten wir nun irgendeine aus und rechneten die Gruppe zur ersten, zweiten, dritten oder vierten Kategorie, jenachdem sie die Curven der betreffenden Schaar null-, ein-, zwei- oder dreigliedrig transformirte. Wenn nun aber eine imprimitive Gruppe zwei verschiedene Schaaren von je $\infty^1$
\Folio{59}{Kapitel 4}{lie-III-contents}{\PrintNumber{59}{59}}Curven invariant lässt, so kann es sehr gut vorkommen, dass sie zum Beispiel die Curven der einen Schaar eingliedrig, die der andern zweigliedrig transformirt, dass sie also nicht blos der zweiten sondern auch der dritten Kategorie angehört.

Wir müssen uns daher nach einem Eintheilungsgrunde umsehen, der uns gestattet, die imprimitiven Gruppen der Ebene in Klassen einzutheilen derart, dass jede imprimitive Gruppe einer aber auch nur einer dieser Klassen angehört. Ein solcher Eintheilungsgrund bietet sich dar in der Zahl der zur Gruppe gehörigen invarianten Schaaren von je $\infty^1$ Curven. Untersuchen wir daher zunächst, wieviele Schaaren von je $\infty^1$ Curven bei einer imprimitiven Gruppe der Ebene invariant bleiben können.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{15}

Es sei:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
eine $r$-gliedrige imprimitive Gruppe und $x_0, y_0$ sei ein Punkt von allgemeiner Lage. Wir bilden die auf \mbox{\hyperlink{lie-tg-III-de-S-33}{S.~33}} definirte lineare homogene Gruppe:
\[
\mathfrak{Y}_k f = (\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \range{k = 1 \ldots r - m},
\]
die angiebt, in welcher Weise die $\infty^1$ Linienelemente $x' : y'$ durch den Punkt $x_0, y_0$ transformirt werden, sobald man nur solche Transformationen der Gruppe: $X_1 f \ldots X_r f$ mitnimmt, die diesen Punkt stehen lassen.

Da wir die Gruppe: $X_1 f \ldots X_r f$ als imprimitiv vorausgesetzt haben, so lässt die lineare homogene Gruppe: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ mindestens ein Linienelement $x' : y'$ durch den Punkt $x_0, y_0$ in Ruhe (vgl. \mbox{\hyperlink{lie-tg-III-de-S-32}{S.~32}} f.). Nach den Entwickelungen der SS. 27 f. sind aber noch verschiedene Fälle denkbar. Es kann nämlich die Gruppe: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ entweder nur ein einziges Linienelement stehen lassen, oder sie kann deren zwei getrennte oder sie kann endlich jedes der $\infty^1$ Linienelemente durch den Punkt $x_0, y_0$ stehen lassen; giebt es nur ein einziges invariantes Linienelement, so kann insbesondere noch der Fall eintreten, dass dieses Linienelement doppelt zählend ist, dass es also aus zwei zusammenfallenden Linienelementen besteht.

Indem wir diese verschiedenen bei der Gruppe: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ denkbaren Möglichkeiten auf die Gruppe: $X_1 f \ldots X_r f$ übertragen, erhalten wir Folgendes:

Lässt die Gruppe: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ blos ein Linienelement durch den Punkt $x_0, y_0$ stehen, so lässt die Gruppe: $X_1 f \ldots X_r f$ blos eine gewöhnliche Differentialgleichung erster Ordnung:
\[
\alpha(x, y)dy - \beta(x, y)dx = 0
\]
\Folio{60}{Kapitel 4}{lie-III-contents}{\PrintNumber{60}{60}}invariant und demnach auch blos eine einzige Schaar von $\infty^1$ Curven: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ Ist insbesondre jenes invariante Linienelement doppelt zählend, so muss auch die invariante Differentialgleichung und die invariante Curvenschaar als doppelt zählend gerechnet werden; die Gruppe: $X_1 f \ldots X_r f$ lässt dann zwei zusammenfallende oder, wenn man will, zwei unendlich benachbarte Schaaren von je $\infty^1$ Curven in Ruhe.

Wenn die Gruppe: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ zwei und nur zwei getrennte Linienelemente durch den Punkt: $x_0, y_0$ festhält, so lässt die Gruppe: $X_1 f \ldots X_r f$ gerade zwei verschiedene gewöhnliche Differentialgleichungen erster Ordnung invariant und also auch gerade zwei verschiedene Schaaren von je $\infty^1$ Curven.

Lässt endlich die Gruppe: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ jedes einzelne Linienelement stehen, das durch den Punkt $x_0, y_0$ geht, so sind zwei Fälle zu unterscheiden jenachdem die Gruppe: $X_1 f \ldots X_r f$ transitiv ist oder nicht. Im ersten Falle nimmt jedes der $\infty^1$ invarianten Linienelemente bei der erweiterten Gruppe: $X_1' f \ldots X_r' f$ (s. \mbox{\hyperlink{lie-tg-III-de-S-31}{S.~31}}) gerade $\infty^2$ Lagen an, deren Inbegriff augenscheinlich eine bei der Gruppe: $X_1 f \ldots X_r f$ invariante Differentialgleichung erster Ordnung: $\alpha(x,\allowbreak{} y)dy - \beta(x,\allowbreak{} y)dx = 0$ bestimmt, es giebt daher bei der Gruppe: $X_1 f \ldots X_r f$ im Ganzen $\infty^1$ invariante Differentialgleichungen erster Ordnung:
\[
\Phi\left(x, y, \frac{dy}{dx}\right) = \mathrm{const.},
\]
und in Folge dessen auch gerade $\infty^1$ verschiedene invariante Schaaren von je $\infty^1$ Curven. Im zweiten Falle dagegen nimmt jedes der $\infty^1$ invarianten Linienelemente bei der Gruppe: $X_1' f \ldots X_r' f$ blos $\infty^1$ verschiedene Lagen an, die $\infty^3$ Linienelemente der Ebene ordnen sich daher in $\infty^2$ invariante Schaaren, die durch zwei Gleichungen von der Form:
\[
\chi\left(x, y, \frac{y'}{x'}\right) = \mathrm{const.}, \quad \psi\left(x, y, \frac{y'}{x'}\right) = \mathrm{const.}
\]
dargestellt werden; dabei sind die Functionen $\chi$ und $\psi$ sicher nicht beide von $\frac{y'}{x'}$ frei, weil sonst die Gruppe: $X_1 f \ldots X_r f$ jeden Punkt der Ebene stehen lassen müsste. In diesem Falle giebt es $\infty^\infty$ verschiedene bei der Gruppe: $X_1 f \ldots X_r f$ invariante Differentialgleichungen erster Ordnung und also auch $\infty^\infty$ verschiedene invariante Schaaren von je $\infty^1$ Curven; die betreffenden invarianten Differentialgleichungen werden, wie man leicht sieht, durch eine Gleichung von der Form:
\[
\Omega\biggl(\chi\left(x, y, \frac{dy}{dx}\right), \quad \psi\left(x, y, \frac{dy}{dx}\right)\biggr) = 0
\]
\Folio{61}{Kapitel 4}{lie-III-contents}{\PrintNumber{61}{61}}dargestellt, wo die Function $\Omega$ vollkommen willkürlich und nur so zu wählen ist, dass sie von $\frac{dy}{dx}$ nicht frei wird.

Hiermit sind alle möglichen Fälle erschöpft. Es giebt demnach vier verschiedene Klassen von imprimitiven Gruppen der Ebene und von diesen vier zerfällt die erste noch in zwei Unterklassen. Es sind die nachstehenden:
\begin{itemize}
\item[I)] Eine einzige invariante Schaar von $\infty^1$ Curven.
\begin{itemize}
\item[a.] Diese Curvenschaar ist einfach zählend.
\item[b.] Diese Curvenschaar ist doppelt zählend.
\end{itemize}
\item[II)] Zwei verschiedene invariante Schaaren von je $\infty^1$ Curven.
\item[III)] $\infty^1$ verschiedene invariante Schaaren von je $\infty^1$ Curven.
\item[IV)] $\infty^\infty$ verschiedene invariante Schaaren von je $\infty^1$ Curven.
\end{itemize}

Wir wollen jetzt noch nicht gleich dazu übergehen, die gewonnene Klassification der imprimitiven Gruppen der Ebene auf die im vorigen Kapitel gefundenen Gruppen anzuwenden. Wir wollen vielmehr die Frage nach den Schaaren von je $\infty^1$ Curven, die bei einer Gruppe der Ebene invariant bleiben können, noch einmal und zwar rein analytisch erledigen. Wir thun dies, weil die im Vorstehenden gegebene Erledigung dieser Frage auf begrifflichen Ueberlegungen beruhte, die vielleicht manchem Leser zu kurz gefasst sind, dann aber auch, weil wir auf dem neuen Wege die Differentialgleichungen erster Ordnung, denen diese Curvenschaaren genügen, wirklich hinschreiben können und das ist an und für sich wünschenswerth.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{16}

Wir denken uns eine $r$-gliedrige Gruppe:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
der Ebene vorgelegt und fragen nach allen bei dieser Gruppe invarianten Schaaren von je $\infty^1$ Curven oder, was auf dasselbe hinauskommt (s. \mbox{\hyperlink{lie-tg-III-de-S-30}{S.~30}}) nach allen Gleichungen von der Form: $\alpha(x,\allowbreak{} y)y' - \beta(x,\allowbreak{} y)x' = 0$, die bei der erweiterten Gruppe:
\[
X_k' f = \xi_k p + \eta_k q + \xi_k' p' + \eta_k' q' \range{k = 1 \ldots r}
\]
invariant bleiben.

Jede der gesuchten Gleichungen gestattet ausser den infinitesimalen Transformationen $X_k' f$ offenbar auch noch diese:
\[
Uf = x' p' + y' q'.
\]
Nun verschwinden, wie man sich leicht überzeugt, die Ausdrücke: $(X_k' U)$ alle identisch, andrerseits lässt sich $Uf$ sicher nicht aus $X_1' f \ldots$
\Folio{62}{Kapitel 4}{lie-III-contents}{\PrintNumber{62}{62}}$X_r' f$ linear ableiten, denn sonst müsste es aus einer infinitesimalen Punkttransformation: $\xi(x,\allowbreak{} y)p + \eta(x,\allowbreak{} y)q$ durch Erweiterung entstanden sein, was augenscheinlich nicht der Fall ist. Demnach sind die $r + 1$ infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-4-Eq-1}{}
\begin{equation}\tag{1}
X_1' f \ldots X_r' f, \; Uf
\end{equation}
von einander unabhängig und erzeugen eine $(r + 1)$-gliedrige Gruppe in den Veränderlichen $x, y, x', y'$. Unsre Aufgabe aber, alle Gleichungen von der Form: $\alpha(x,\allowbreak{} y)y' - \beta(x,\allowbreak{} y)x' = 0$ zu bestimmen, die bei der Gruppe: $X_1' f \ldots X_r' f$ invariant bleiben, kann nunmehr auch so ausgesprochen werden: es sollen in den Veränderlichen $x, y, x', y'$ alle nicht von $x'$ und $y'$ freien Gleichungen bestimmt werden, welche die Gruppe (1) gestatten. In dieser neuen Form kann unsre Aufgabe auf Grund der Entwickelungen des Kap.~14 in Abschn. I ohne Schwierigkeit erledigt werden.

Wir beginnen mit der Betrachtung des Falles, dass die $(r + 1)$-gliedrige Gruppe (1) in den Veränderlichen $x, y, x', y'$ transitiv ist. Nach den Regeln des angeführten Kapitels haben wir da zu untersuchen, ob alle vierreihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-4-Eq-2}{}
\begin{equation}\tag{2}
\begin{vmatrix}
\xi_1 & \eta_1 & \xi_1' & \eta_1' \\
\cdot & \cdot & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot \\
\xi_r & \eta_r & \xi_r' & \eta_r' \\
0 & 0 & x' & y'
\end{vmatrix}
\end{equation}
vermöge einer von $x'$ und $y'$ nicht freien Gleichung zwischen $x, y, x', y'$ verschwinden können. Nun sind die betreffenden vierreihigen Determinanten sämmtlich ganze homogene Functionen zweiten Grades von $x'$ und $y'$, es kommt daher blos darauf an, festzustellen, ob diese ganzen homogenen Functionen einen von $x'$ und $y'$ nicht freien gemeinsamen Faktor besitzen. Ist ein solcher gemeinsamer Faktor nicht vorhanden, so lässt die Gruppe: $X_1 f \ldots X_r f$ gar keine Schaar von $\infty^1$ Curven invariant, sie ist primitiv. Giebt es dagegen einen solchen gemeinsamen Faktor, so sind verschiedene Fälle zu unterscheiden. Erstens nämlich kann es vorkommen, dass dieser gemeinsame Faktor in $x'$ und $y'$ blos linear ist, dann lässt die Gruppe: $X_1 f \ldots X_r f$ nur eine einzige, einfach zählende Schaar von $\infty^1$ Curven invariant. Zweitens aber kann der gemeinsame Faktor vom zweiten Grade in $x'$ und $y'$ sein; ist er dann durch das Quadrat einer linearen homogenen Function von $x'$ und $y'$ theilbar, so lässt die Gruppe: $X_1 f \ldots X_r f$ blos eine, aber eine doppelt zählende Schaar von $\infty^1$ Curven invariant; ist er
\Folio{63}{Kapitel 4}{lie-III-contents}{\PrintNumber{63}{63}}dagegen nicht durch ein solches Quadrat theilbar, so lässt die Gruppe: $X_1 f \ldots X_r f$ zwei verschiedene Schaaren von je $\infty^1$ Curven invariant.

Um diese Entwickelungen durch ein Beispiel zu erläutern, wollen wir sie auf die Gruppe [15], \mbox{\hyperlink{lie-tg-III-de-S-49}{S.~49}}:
\hypertarget{lie-tg-III-de-Kap-4-Eq-3}{}
\begin{equation}\tag{3}
p,\; 2xp + yq,\; x^2 p + xyq
\end{equation}
anwenden. Die Matrix (2) geht für diese Gruppe in die Determinante:
\[
\begin{vmatrix}
1 & 0 & 0 & 0 \\
2x & y & 2x' & y' \\
x^2 & xy & 2xx' & xy' + x'y \\
0 & 0 & x' & y'
\end{vmatrix} = - y^2 x'^2
\]
über, also ist: $x' = 0$ die einzige invariante Gleichung von der verlangten Beschaffenheit und $x = \mathrm{const.}$ die einzige bei der Gruppe (3) invariante Schaar von $\infty^1$ Curven, aber diese Curvenschaar ist offenbar doppelt zählend.

Wir kommen zu dem Falle, dass die Gruppe (1) in den Veränderlichen $x, y, x', y'$ intransitiv ist, dass also die $r + 1$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-4-Eq-4}{}
\begin{equation}\tag{4}
X_1' f = 0, \ldots X_r' f = 0,\; Uf = 0
\end{equation}
wenigstens eine gemeinsame Lösung besitzen.

Es sei erstens wenigstens die Gruppe: $X_1 f \ldots X_r f$ in den Veränderlichen $x, y$ transitiv; dann lassen sich die Gleichungen: $X_1' f = 0,\allowbreak{} \ldots,\allowbreak{} X_r' f = 0$ nach $p$ und $q$ auflösen, die Gleichungen \hyperlink{lie-tg-III-de-Kap-4-Eq-4}{(4)} sind mithin nach dreien der Differentialquotienten: $p, q, p', q'$ auflösbar und besitzen nur eine gemeinsame Lösung, welche nothwendig die Form: $\chi\left(x,\allowbreak{} y,\allowbreak{} \frac{y'}{x'}\right)$ hat und von $\frac{y'}{x'}$ nicht frei sein kann. Die $\infty^1$ Differentialgleichungen erster Ordnung:
\[
\chi\left(x, y, \frac{dy}{dx}\right) = \mathrm{const.}
\]
bleiben demnach sämmtlich bei der Gruppe: $X_1 f \ldots X_r f$ invariant, sie sind aber zugleich die einzigen, die invariant bleiben.

Zweitens sei zwar die Gruppe: $X_1 f \ldots X_r f$ in den Veränderlichen $x, y$ intransitiv, aber die Zahl $r$ sei grösser als 1. Dann bestehen Relationen von der Form:
\[
X_k f = \varrho_k(x, y) \mathbin{.} X_1 f \range{k = 2, 3 \ldots r},
\]
also ergiebt sich:
\begin{gather*}
X_k' f = \varrho_k X_1' f + \left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right)(\xi_1 p' + \eta_1 q') \\
\range{k = 2, 3 \ldots r}.
\end{gather*}
Da nun keiner der Ausdrücke:
\Folio{64}{Kapitel 4}{lie-III-contents}{\PrintNumber{64}{64}}\[
x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y} \range{k = 2 \ldots r}
\]
identisch verschwinden kann --- sonst wären ja die infinitesimalen Transformationen: $X_1 f \ldots X_r f$ gar nicht von einander unabhängig --- so können die $r + 1$ Gleichungen \hyperlink{lie-tg-III-de-Kap-4-Eq-4}{(4)} durch die drei von einander unabhängigen Gleichungen:
\[
X_1' f = 0,\; \xi_1 p' + \eta_1 q' = 0,\; x' p' + y' q' = 0
\]
ersetzt werden; diese ihrerseits sind, weil der Ausdruck: $\xi_1 y' - \eta_1 x'$ nicht identisch null ist, mit den Gleichungen:
\[
X_1 f = 0,\; p' = 0,\; q' = 0
\]
äquivalent. Mit andern Worten: die Gleichungen \hyperlink{lie-tg-III-de-Kap-4-Eq-4}{(4)} haben unter den gemachten Voraussetzungen blos eine, aber eine von $x'$ und $y'$ freie Lösung: $\varphi(x, y)$ gemein, die nichts andres ist als die Invariante der intransitiven Gruppe: $X_1 f \ldots X_r f$ in $x, y$. Hieraus folgt, dass jede von $x'$ und $y'$ nicht freie Gleichung, welche die Gruppe: $X_1' f \ldots X_r' f$, $Uf$ gestattet, durch Nullsetzen aller dreireihigen Determinanten der Matrix (2) erhalten werden muss. Bedenkt man ferner, dass unter den gemachten Voraussetzungen Relationen von der Form:
\begin{gather*}
\xi_k = \varrho_k \mathbin{.} \xi_1,\quad \xi_k' = \varrho_k \xi_1' + \xi_1\left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right) \\
\eta_k = \varrho_k \mathbin{.} \eta_1,\quad \eta_k' = \varrho_k \eta_1' + \eta_1\left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right) \\
\range{k = 2 \ldots r}
\end{gather*}
bestehen, so erkennt man, dass sich durch Nullsetzen der dreireihigen Determinanten der Matrix (2) die folgenden Gleichungen ergeben:
\[
(\xi_1 y' - \eta_1 x')\left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right) = 0 \range{k = 2, 3 \ldots r};
\]
dabei sind solche nicht verschwindende Faktoren, die nur von $x$ und $y$ abhängen, bereits weggelassen. Eine bei der Gruppe: $X_1 f \ldots X_r f$ invariante Differentialgleichung erster Ordnung ist demnach:
\[
\xi_1 dy - \eta_1 dx = 0;
\]
die $\infty^1$ Integralcurven dieser Differentialgleichung werden offenbar durch die Gleichung: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ dargestellt und bleiben sämmtlich invariant. Ob es nun noch eine zweite invariante Differentialgleichung giebt, das hängt von dem Verhalten der Matrix:
\hypertarget{lie-tg-III-de-Kap-4-Eq-5}{}
\begin{equation}\tag{5}
\begin{vmatrix}
\frac{\partial \varrho_2}{\partial x} & \cdot & \cdot & \frac{\partial \varrho_r}{\partial x} \\[6pt]
\frac{\partial \varrho_2}{\partial y} & \cdot & \cdot & \frac{\partial \varrho_r}{\partial y}
\end{vmatrix}
\end{equation}
\Folio{65}{Kapitel 4}{lie-III-contents}{\PrintNumber{65}{65}}ab. Verschwinden nicht alle zweireihigen Determinanten dieser Matrix identisch, so ist: $\xi_1 dy - \eta_1 dx = 0$ die einzige bei der Gruppe: $X_1 f \ldots X_r f$ invariante Differentialgleichung und zwar ist diese Differentialgleichung einfach zu zählen. Verschwinden dagegen die bewussten zweireihigen Determinanten sämmtlich, so können zwei Fälle eintreten. Entweder nämlich giebt es ausser: $\xi_1 dy - \eta_1 dx = 0$ noch eine zweite, davon verschiedene invariante Differentialgleichung erster Ordnung, nämlich diese:
\[
\frac{\partial \varrho_2}{\partial x}\, dx + \frac{\partial \varrho_2}{\partial y}\, dy = 0,
\]
oder die invariante Differentialgleichung: $\xi_1 dy - \eta_1 dx = 0$ ist doppelt zu zählen.

Endlich ist noch der Fall $r = 1$ zu erledigen. Da haben die Gleichungen \hyperlink{lie-tg-III-de-Kap-4-Eq-4}{(4)} augenscheinlich zwei unabhängige Lösungen gemein, als deren eine wir die Invariante $\varphi(x, y)$ der eingliedrigen Gruppe: $X_1 f$ selbst wählen dürfen, während die andere nicht von $x'$ und $y'$ frei sein kann und daher die Form: $\chi\left(x,\allowbreak{} y,\allowbreak{} \frac{y'}{x'}\right)$ besitzt. Alle bei der eingliedrigen Gruppe: $X_1 f$ invarianten Differentialgleichungen erster Ordnung werden daher durch eine Gleichung von der Form:
\[
\chi\left(x, y, \frac{dy}{dx}\right) = \Omega(\varphi(x, y))
\]
dargestellt, wo $\Omega$ eine willkürliche Function bezeichnet.

Hiermit sind alle Ergebnisse, die wir im vorigen Paragraphen durch begriffliche Ueberlegungen gewonnen haben, analytisch abgeleitet und zugleich nicht unwesentlich vervollständigt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{17}

Wir gehen nunmehr dazu über, für jede der im vorigen Kapitel gefundenen imprimitiven Gruppen die bei ihr invariant bleibenden Schaaren von je $\infty^1$ Curven zu bestimmen. Dabei könnten wir uns der soeben entwickelten allgemeinen Methode bedienen, denn die liefert alle bei einer vorgelegten Gruppe invarianten Differentialgleichungen erster Ordnung und demnach durch Integration auch alle invarianten Schaaren von je $\infty^1$ Curven. Da aber alle Gruppen, die wir zu betrachten haben, in einfachen Normalformen vorliegen, so ziehen wir es vor, einen andern etwas kürzern Weg einzuschlagen.

Gestattet die Curvenschaar: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ eine infinitesimale Transformation $Xf$, so kann das in zwei wesentlich verschiedenen Weisen geschehen. Entweder bleibt jede einzelne Curve der Schaar invariant, der Ausdruck: $X\varphi$ verschwindet also identisch, oder die
\Folio{66}{Kapitel 4}{lie-III-contents}{\PrintNumber{66}{66}}Curven der Schaar werden unter einander vertauscht, es ist also: $X\varphi = \Omega(\varphi)$, wo die Function $\omega$ nicht identisch null ist. Im zweiten Falle kann man, indem man:
\[
\int \frac{d\varphi}{\Omega(\varphi)}
\]
als neues $\varphi$ einführt, erreichen, dass $X\varphi$ den Werth 1 erhält.

Hieraus folgt, dass jede Curvenschaar: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$, die bei der infinitesimalen Transformation: $q$ invariant bleibt, entweder der Gleichung: $\varphi'(y) = 0$ oder der Gleichung: $\varphi'(y) = 1$ genügt; ausser der Schaar: $x = \mathrm{const.}$ gestattet also auch jede Schaar von der Form: $y + \omega(x) = \mathrm{const.}$ die infinitesimale Transformation $q$, unter $\omega(x)$ eine willkürliche Function von $x$ verstanden. Damit sind aber alle bei $q$ invarianten Schaaren von je $\infty^1$ Curven gefunden.

Soll eine von der Schaar: $x = \mathrm{const.}$ verschiedene Curvenschaar ausser $q$ auch eine Transformation von der Form: $F(x)q$ zulassen, so muss sie die Form: $y + \omega(x) = \mathrm{const.}$ haben und überdies muss der Ausdruck:
\[
F(x) \cdot \frac{\partial}{\partial y} (y + \omega(x)) = F(x)
\]
eine Function von: $y + \omega(x)$ allein sein. Da das nicht angeht, so ist: $x = \mathrm{const.}$ die einzige Schaar von $\infty^1$ Curven, die gleichzeitig die beiden infinitesimalen Transformationen: $q, F(x)q$ zulässt und überhaupt die einzige, die zwei unabhängige infinitesimale Transformationen von der Form: $F_1(x)q, F_2(x)q$ gestattet.

Die infinitesimalen Transformationen: $q$ und $yq$ lassen beide die Curvenschaar: $x = \mathrm{const.}$ invariant. Jede andere bei beiden invariante Schaar muss die Form: $y + \omega(x) = \mathrm{const.}$ besitzen und ausserdem muss:
\[
y \cdot \frac{\partial}{\partial y} (y + \omega(x)) = y
\]
eine Function von $y + \omega(x)$ allein sein. Demnach ist $\omega(x)$ eine Constante und es sind: $x = \mathrm{const.}$, $y = \mathrm{const.}$ die einzigen gleichzeitig bei $q$ und $yq$ invarianten Schaaren von je $\infty^1$ Curven. Ebenso bleibt bei den beiden Transformationen: $F(x)q, yq$ ausser: $x = \mathrm{const.}$ nur noch die Schaar: $\frac{y}{F(x)} = \mathrm{const.}$ invariant.

Soll die Schaar: $y + \omega(x) = \mathrm{const.}$ die infinitesimale Transformation $p$ gestatten, so muss $\omega'(x)$ eine Function von $y + \omega(x)$ allein und also eine Constante sein. Die Gleichung:
\[
ax + by = \mathrm{const.}
\]
mit dem willkürlichen Parameter: $a : b$ stellt demnach alle bei $p$ und $q$ invarianten Schaaren von je $\infty^1$ Curven dar.

\Folio{67}{Kapitel 4}{lie-III-contents}{\PrintNumber{67}{67}}
Schliesslich ist noch ein Punkt zu erledigen. Alle imprimitiven Gruppen des vorigen Kapitels lassen die Curvenschaar: $x = \mathrm{const.}$ invariant. Giebt es nun bei einer vorgelegten Gruppe: $X_1 f \ldots X_r f$ ausser der Schaar: $x = \mathrm{const.}$ keine andere invariante Curvenschaar, so bleibt immer noch die Frage offen, ob die Schaar: $x = \mathrm{const.}$ einfach oder doppelt zählend ist. Wie entscheidet man darüber?

Es sei also: $x = \mathrm{const.}$ die einzige Schaar von $\infty^1$ Curven, die bei der vorgelegten $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ invariant bleibt; dann werden alle Transformationen dieser Gruppe, die einen Punkt $x_0, y_0$ von allgemeiner Lage invariant lassen, die $\infty^1$ Linienelemente durch diesen Punkt derart transformiren, dass nur das Linienelement: $x' = 0$ aber kein anderes invariant bleibt. Soll nun insbesondre die Curvenschaar: $x = \mathrm{const.}$ doppelt zählend invariant bleiben, so ist nothwendig und hinreichend, dass das Linienelement: $x' = 0$ doppelt zählend invariant bleibt, das aber tritt (ygl. \mbox{\hyperlink{lie-tg-III-de-Kap-2}{Kap.~2}}, \mbox{\hyperlink{lie-tg-III-de-S-28}{S.~28}}) dann und nur dann ein, wenn die auf \mbox{\hyperlink{lie-tg-III-de-S-33}{S.~33}} definirte lineare homogene Gruppe:
\[
(\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \range{k = 1 \ldots r - m},
\]
die zur Gruppe: $X_1 f \ldots X_r f$ gehört, eine der beiden Formen hat:
\[
x' q' + \alpha(x' p' + y' q'); \qquad x' q',\; x' p' + y' q',
\]
wo $\alpha$ eine beliebige endliche Constante bezeichnet. Demnach wird die Gruppe: $X_1 f \ldots X_r f$ die Schaar: $x = \mathrm{const.}$ stets dann aber auch nur dann doppelt zählend invariant lassen, wenn alle ihre infinitesimalen Transformationen, deren Reihenentwickelungen nach Potenzen von $x - x_0$ und $y - y_0$ mit Gliedern erster Ordnung beginnen, entweder aus einer von der Form:
\[
(x - x_0)q + \alpha\{(x - x_0)p + (y - y_0)q\} + \cdots
\]
oder aus zwei von der Form:
\[
(x - x_0)q + \cdots,\quad (x - x_0)p + (y - y_0)q + \cdots
\]
linear abgeleitet werden können; dabei wird von der Form der Glieder zweiter und höherer Ordnung, die in diesen infinitesimalen Transformationen auftreten, ganz abgesehen.

Nach diesen Vorbemerkungen wollen wir die im vorigen Kapitel gefundenen imprimitiven Gruppen einzeln durchgehen und die bei ihnen invarianten Schaaren von $\infty^1$ Curven bestimmen. Wir machen dabei auch von den in \mbox{\hyperlink{lie-tg-III-de-Par-13}{§~13}} eingeführten Vereinfachungen Gebrauch.

Was zunächst die Gruppen [1$'$], \mbox{\hyperlink{lie-tg-III-de-S-56}{S.~56}} anbetrifft, so lässt die eingliedrige:
\[
q
\]
$\infty^\infty$ verschiedene Curvenschaaren invariant, nämlich ausser der Schaar:
\Folio{68}{Kapitel 4}{lie-III-contents}{\PrintNumber{68}{68}}$x = \mathrm{const.}$ noch jede von der Form: $y + \omega(x) = \mathrm{const.}$, dagegen lassen die Gruppen:
\[
q,\; xq,\; F_1(x)q, \ldots F_r(x)q \range{r \geqq 0}
\]
nur die eine Schaar: $x = \mathrm{const.}$ invariant, diese aber, wie man leicht sieht, doppeltzählend.

Unter den Gruppen [2$'$], \mbox{\hyperlink{lie-tg-III-de-S-56}{S.~56}} lässt die zweigliedrige:
\[
q,\; yq
\]
zwei Schaaren invariant, nämlich: $x = \mathrm{const.}$ und: $y = \mathrm{const.}$; die übrigen Gruppen aber:
\[
q,\; xq,\; F_1(x)q, \ldots F_r(x)q,\; yq \range{r \geqq 0}
\]
lassen nur die Schaar: $x = \mathrm{const.}$ invariant und zwar einfach zählend.

Bei der Gruppe [3], \mbox{\hyperlink{lie-tg-III-de-S-42}{S.~42}}:
\[
q,\; yq,\; y^2 q
\]
treten nur die beiden invarianten Curvenschaaren:
\[
x = \mathrm{const.} \quad \text{und} \quad y = \mathrm{const.}
\]
auf.

Die eingliedrige Gruppe $p$ \mbox{\hyperlink{lie-tg-III-de-S-43}{S.~43}} ist mit der Gruppe $q$ ähnlich und braucht daher nicht besonders berücksichtigt zu werden.

Wir kommen zu den Gruppen [5], \mbox{\hyperlink{lie-tg-III-de-S-44}{S.~44}}, welche die Form haben:
\begin{gather*}
e^{\alpha_k x} q,\; x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; p \\
\range{k = 1, 2 \ldots l}.
\end{gather*}
Hat eine solche Gruppe mehr als zwei Parameter, so lässt sie nur die Schaar: $x = \mathrm{const.}$ invariant, diese aber doppeltzählend. Hat sie dagegen blos zwei Parameter, so verhält sich die Sache anders. Die Gruppe hat dann nämlich die Form: $e^{\alpha x} q, p$, wo $\alpha$ entweder verschwindet oder gleich 1 gesetzt werden kann (vgl. \mbox{\hyperlink{lie-tg-III-de-S-57}{S.~57}}). Im ersten Falle haben wir die Gruppe:
\[
p,\; q
\]
mit den $\infty^1$ invarianten Curvenschaaren: $ax + by = \mathrm{const.}$ Im zweiten Falle haben wir die Gruppe: $e^x q, p$; diese bringen wir zunächst, indem wir $y e^{-x}$ als neues $y$ einführen, auf die Form: $q, p - yq$, endlich führen wir $e^{-x}$ als neues $x$ ein und bekommen die Gruppe:
\[
q,\; xp + yq.
\]
Bei dieser neuen Gruppe tritt zunächst die invariante Curvenschaar: $x = \mathrm{const.}$ auf; jede andere invariante Schaar muss die Form: $y + \omega(x) = \mathrm{const.}$ haben und zwar muss:
\[
x \frac{\partial}{\partial x} (y + \omega) + y \frac{\partial}{\partial y} (y + \omega) = y + x\omega'(x)
\]
eine Function von: $y + \omega(x)$ allein sein, demnach hat $\omega(x)$ die Form:
\Folio{69}{Kapitel 4}{lie-III-contents}{\PrintNumber{69}{69}}$\omega(x) = ax + c$ und es bleibt also auch hier jede der $\infty^1$ Curvenschaaren: $ax + by = \mathrm{const.}$ invariant.

Hat die Gruppe [6$'$], \mbox{\hyperlink{lie-tg-III-de-S-56}{S.~56}}:
\begin{gather*}
q,\; xq, \ldots x^m q,\; e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; yq,\; p \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots l;\; l \geqq 0)}
\end{gather*}
mehr als drei Parameter, so giebt es nur die eine invariante Schaar: $x = \mathrm{const.}$, die überdies blos einfach zählt; hat sie dagegen nur drei Parameter, so besitzt sie die Form:
\[
q,\; yq,\; p
\]
und lässt die beiden Schaaren: $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant.

Die Gruppe [7], \mbox{\hyperlink{lie-tg-III-de-S-45}{S.~45}}:
\[
q,\; yq,\; y^2 q,\; p
\]
lässt nur die beiden Schaaren: $x = \mathrm{const.}$ und: $y = \mathrm{const.}$ invariant.

Die Gruppen: $p, xp$ und: $p, xp + q$ ([8] und [9] auf \mbox{\hyperlink{lie-tg-III-de-S-46}{S.~46}}) können unberücksichtigt bleiben, denn die erste ist mit der Gruppe: $q, yq$, die zweite mit der Gruppe: $q, xp + yq$ ähnlich.

Wenn $r > 0$ ist, giebt es ausser: $x = \mathrm{const.}$ keine Curvenschaar, die bei der Gruppe [10], \mbox{\hyperlink{lie-tg-III-de-S-47}{S.~47}}:
\[
q,\; xq, \ldots x^r q,\; p,\; xp + cyq
\]
invariant bleibt und zwar ist die Schaar: $x = \mathrm{const.}$ einfach zu zählen, wenn $c \neq 1$ ist, dagegen doppelt zu zählen im Falle: $c = 1$. Ist $r = 0$ so haben wir die Gruppe:
\[
q,\; p,\; xp + cyq,
\]
bei der wegen des Vorhandenseins von $p$ und $q$ nur invariante Schaaren von der Form: $ax + by = \mathrm{const.}$ auftreten können. Welche von diesen Schaaren wirklich invariant bleiben, das ergiebt sich aus der Bedingung, dass:
\[
x \frac{\partial}{\partial x} (ax + by) + cy \frac{\partial}{\partial y} (ax + by) = ax + cby
\]
eine Function von $ax + by$ allein werden muss. Man erkennt sofort, dass im Falle: $c = 1$ jede der $\infty^1$ Schaaren: $ax + by = \mathrm{const.}$ invariant bleibt, während es im Falle: $c \neq 1$ nur die beiden invarianten Schaaren: $x = \mathrm{const}$, und: $y = \mathrm{const.}$ giebt.

Bei der Gruppe [11], \mbox{\hyperlink{lie-tg-III-de-S-47}{S.~47}}:
\[
q,\; xq, \ldots x^{r-1} q,\; p,\; xp + (ry + x^r)q \range{r > 0}
\]
bleibt nur die Schaar: $x = \mathrm{const.}$ invariant und zwar doppeltzählend, wenn $r = 1$, sonst blos einfach zählend.

\Folio{70}{Kapitel 4}{lie-III-contents}{\PrintNumber{70}{70}}
Die Gruppe [12], \mbox{\hyperlink{lie-tg-III-de-S-48}{S.~48}}:
\[
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp
\]
lässt, wenn $r > 0$ ist, nur die Schaar $x = \mathrm{const.}$ invariant, wenn aber $r = 0$ ist, so haben wir die Gruppe:
\[
q,\; yq,\; p,\; xp,
\]
bei der ausserdem noch die Schaar: $y = \mathrm{const.}$ invariant bleibt.

Die Gruppe [13], \mbox{\hyperlink{lie-tg-III-de-S-48}{S.~48}}:
\[
q,\; yq,\; y^2 q,\; p,\; xp
\]
ergiebt nur die beiden Schaaren: $x = \mathrm{const.}$ und $y = \mathrm{const.}$

Die Gruppe [14]: $p, xp, x^2 p$ ist mit der Gruppe: $q, yq, y^2 q$ ähnlich und kommt daher in Wegfall.

Von der Gruppe [15], \mbox{\hyperlink{lie-tg-III-de-S-49}{S.~49}}:
\[
p,\; 2xp + yq,\; x^2 p + xyq
\]
sahen wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-63}{S.~63}}, dass sie blos die Schaar: $x = \mathrm{const.}$ invariant lässt, diese aber doppeltzählend.

Bei der Gruppe [16], \mbox{\hyperlink{lie-tg-III-de-S-49}{S.~49}}:
\[
p,\; xp + yq,\; x^2 p + (2xy + y^2)q
\]
können nur Curvenschaaren von der Form: $ax + by = \mathrm{const.}$ invariant bleiben, denn die Untergruppe: $p, xp + yq$ lässt alle diese Curvenschaaren, aber nur sie invariant (vgl. \mbox{\hyperlink{lie-tg-III-de-S-68}{S.~68}}). Es muss ferner der Ausdruck:
\[
x^2 \frac{\partial}{\partial x} (ax + by) + (2xy + y^2) \frac{\partial}{\partial y} (ax + by) = ax^2 + 2bxy + by^2
\]
eine Function von $ax + by$ allein werden, was nur eintritt, wenn entweder $b = 0$ ist oder $a = b$. Die beiden einzigen bei unsrer Gruppe invarianten Curvenschaaren sind demnach: $x = \mathrm{const.}$ und: $x + y = \mathrm{const.}$ Indem wir noch $x + y$ als neues $y$ einführen, erhalten wir aus unsrer Gruppe diese:
\[
p + q,\; xp + yq,\; x^2 p + y^2 q,
\]
mit den beiden invarianten Curvenschaaren: $x = \mathrm{const.}$ und: $y = \mathrm{const.}$

Die Gruppe [17], \mbox{\hyperlink{lie-tg-III-de-S-50}{S.~50}}:
\[
q,\; xq, \ldots x^r q,\; p,\; 2xp + ryq,\; x^2 p + rxyq
\]
ergiebt, wenn $r > 0$, nur die Schaar: $x = \mathrm{const.}$ und zwar im Falle $r = 2$ doppelt zählend, sonst einfach zählend. Ist dagegen $r = 0$, so ist die Gruppe mit der Gruppe: $q, yq, y^2 q, p$ ähnlich und kommt daher in Wegfall.

Zu der Gruppe [18], \mbox{\hyperlink{lie-tg-III-de-S-50}{S.~50}}:
\[
yq,\; p,\; xp,\; x^2 p + xyq
\]
\Folio{71}{Kapitel 4}{lie-III-contents}{\PrintNumber{71}{71}}gehört nur die eine invariante Schaar: $x = \mathrm{const.}$, denn wegen des Vorhandenseins von $p$ und $xp$ könnte nur noch die Schaar: $y = \mathrm{const.}$ in Frage kommen, die aber gestattet die infinitesimale Transformation: $x^2 p + xyq$ nicht. Die einzige invariante Schaar: $x = \mathrm{const.}$ ist einfach zählend.

Die Gruppe [19], \mbox{\hyperlink{lie-tg-III-de-S-51}{S.~51}}:
\[
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp,\; x^2 p + rxyq
\]
ergiebt, wenn $r > 0$, nur die eine invariante Schaar: $x = \mathrm{const.}$, die einfach zählt. Ist $r = 0$, so haben wir die Gruppe: $q, yq, p, xp, x^2 p$, die mit der Gruppe: $q, yq, y^2 q, p, xp$ ähnlich und also nicht zu berücksichtigen ist.

Zu der Gruppe [20], \mbox{\hyperlink{lie-tg-III-de-S-52}{S.~52}}:
\[
q,\; yq,\; y^2 q,\; p,\; xp,\; x^2 p
\]
gehören endlich die beiden invarianten Schaaren: $x = \mathrm{const.}$ und: $y = \mathrm{const.}$

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{18}

Nunmehr können wir endlich dazu übergehen, die Tabelle für die einzelnen Gruppen der Ebene aufzustellen. Auf die imprimitiven Gruppen wenden wir dabei natürlich die in \mbox{\hyperlink{lie-tg-III-de-Par-15}{§~15}} aufgestellte Klassification an. So erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{6} \gesperrt{\textit{Jede endliche continuirliche Gruppe von Punkttransformationen der Ebene $x, y$ ist durch eine Punkttransformation mit einer und im Allgemeinen nur mit einer der nachstehend aufgeführten Gruppen ähnlich:}}

\begin{center}\textbf{A) Primitive Gruppen:}\end{center}
\[
\boxed{p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq,\; x^2 p + xyq,\; xyp + y^2 q}
\]
\[
\boxed{p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq}
\]
\[
\boxed{p,\; q,\; xq,\; xp - yq,\; yp}
\]

\begin{center}\textbf{B) Imprimitive Gruppen:}\end{center}
\begin{center}\gesperrt{I) Gruppen mit einer einzigen invarianten Schaar von $\infty^1$ Curven.}\end{center}
\begin{center}\gesperrt{a) Die invariante Schaar zählt blos einfach.}\end{center}
\[
\boxed{q,\; xq,\; p,\; 2xp + yq,\; x^2 p + xyq}
\]
\Folio{72}{Kapitel 4}{lie-III-contents}{\PrintNumber{72}{72}}\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; p,\; 2xp + ryq,\; x^2 p + rxyq \\[-2pt]
{\scriptstyle (r > 2)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp,\; x^2 p + rxyq \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}
\]
\[
\boxed{yq,\; p,\; xp,\; x^2 p + xyq}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; p,\; xp + cyq \\[-2pt]
{\scriptstyle (r > 0;\; c \neq 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^{r-1} q,\; p,\; xp + (ry + x^r)q \\[-2pt]
{\scriptstyle (r > 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^m q,\; e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; yq,\; p \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots l;\; l \geqq 0;\; l + m + m_1 + \cdots + m_l > 0;\; \alpha_1 = 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq,\; F_1(x)q, \ldots F_r(x)q,\; yq \\[-2pt]
{\scriptstyle (r \geqq 0)}
\end{gathered}}
\]

\begin{center}\gesperrt{b) Die invariante Schaar zählt doppelt.}\end{center}
\[
\boxed{q,\; xq,\; x^2 q,\; p,\; xp + yq,\; x^2 p + 2xyq}
\]
\[
\boxed{p,\; 2xp + yq,\; x^2 p + xyq}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; p,\; xp + yq \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}
\]
\[
\boxed{q,\; p,\; xp + (x + y)q}
\]
\Folio{73}{Kapitel 4}{lie-III-contents}{\PrintNumber{73}{73}}\[
\boxed{\begin{gathered}
e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; p \\[-2pt]
{\scriptstyle (\alpha_1(\alpha_1 - 1) = 0,\; k = 1, 2 \ldots l;\; l > 0;\; l + m_1 + \cdots + m_l > 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq,\; F_1(x)q, \ldots F_r(x)q \\[-2pt]
{\scriptstyle (r \geqq 0)}
\end{gathered}}\;.
\]

\begin{center}\gesperrt{II) Gruppen mit zwei invarianten Schaaren von je $\infty^1$ Curven.}\end{center}
\begin{gather*}
\boxed{q,\; yq,\; y^2 q,\; p,\; xp,\; x^2 p} \qquad \boxed{p + q,\; xp + yq,\; x^2 p + y^2 q} \\[6pt]
\boxed{q,\; yq,\; y^2 q,\; p,\; xp} \qquad \boxed{q,\; yq,\; y^2 q,\; p} \qquad \boxed{q,\; yq,\; y^2 q} \\[6pt]
\boxed{q,\; yq,\; p,\; xp} \quad \boxed{q,\; p,\; xp + cyq \range{c \neq 0, 1}} \quad \boxed{q,\; yq,\; p} \quad \boxed{q,\; yq}
\end{gather*}

\begin{center}\gesperrt{III) Gruppen mit $\infty^1$ invarianten Schaaren von je $\infty^1$ Curven.}\end{center}
\[
\boxed{p,\; q,\; xp + yq} \qquad \boxed{q,\; xp + yq} \qquad \boxed{p,\; q}
\]

\begin{center}\gesperrt{IV) Gruppen mit $\infty^\infty$ invarianten Schaaren von je $\infty^1$ Curven.}\end{center}
\[
\boxed{q}\;.
\]

In dieser Tabelle sind die Gruppen, die nur eine Curvenschaar invariant lassen, so geordnet, dass zuerst alle Gruppen stehen, welche die invariante Curvenschaar dreigliedrig transformiren, dann folgen die, welche diese Schaar zweigliedrig transformiren und so weiter. Aehnlich ist die Anordnung der Gruppen, die zwei Curvenschaaren invariant lassen.

Von den willkürlichen Parametern, die in unsrer Tabelle vorkommen, lässt sich keiner fortschaffen, denn man überzeugt sich leicht, dass in jedem einzelnen Falle schon die Zusammensetzung der betreffenden Gruppe diese Parameter enthält und dass sie aus der Zusammensetzung nicht entfernt werden können. Ebenso lässt sich von den auftretenden willkürlichen Functionen keine beseitigen. Demnach ist in unsrer Tabelle jeder Typus von Gruppen der Ebene im Wesentlichen nur durch einen Repräsentanten vertreten.

\par\Needspace{5\baselineskip}
\Folio{74}{Kapitel 4}{lie-III-contents}{\PrintNumber{74}{74}}
\LiePar{lie-tg-III-de}{19}

Jede endliche continuirliche Gruppe von Punkttransformationen der Ebene $x, y$ lässt sich auch als eine Gruppe von Berührungstransformationen dieser Ebene auffassen und zwar ist sie eine reducible Gruppe von Berührungstransformationen. Umgekehrt kann jede reducible Gruppe von Berührungstransformationen der Ebene $x, y$ stets durch eine Berührungstransformation in eine Gruppe von Punkttransformationen dieser Ebene übergeführt werden (vgl. Abschn. II, S. 390). Durch unsre Aufstellung aller endlichen continuirlichen Gruppen von Punkttransformationen der Ebene $x, y$ ist demnach zugleich die Bestimmung aller endlichen continuirlichen reducibeln Gruppen von Berührungstransformationen dieser Ebene geleistet. Erinnern wir uns schliesslich, dass wir die irreducibeln Gruppen von Berührungstransformationen der Ebene bereits im Abschnitt II aufgestellt haben (s. dort das Theor. 69, S.~433), so bemerken wir, dass uns nunmehr überhaupt alle endlichen continuirlichen Gruppen von Berührungstransformationen der Ebene bekannt sind. Immerhin bleibt noch einiges zu thun.

Unsre Tabelle der Gruppen von Punkttransformationen der Ebene enthält zwar für jeden Typus von reducibeln Berührungstransformationsgruppen dieser Ebene sicher einen Repräsentanten, aber es ist denkbar, dass ein und derselbe Typus von Berührungstransformationsgruppen in unsrer Tabelle durch zwei oder noch mehr Repräsentanten vertreten ist, mit andern Worten: es können sehr gut noch gewisse unter den Gruppen, die unsre Tabelle aufzählt, durch Berührungstransformationen mit einander ähnlich sein, während sie doch durch Punkttransformationen sicher nicht mit einander ähnlich sind.

Wann können nun überhaupt zwei Gruppen von Punkttransformationen einer Ebene, die durch Punkttransformation nicht mit einander ähnlich sind, doch durch eine Berührungstransformation ähnlich sein? Offenbar nur dann, wenn jede von ihnen mindestens eine Schaar von $\infty^2$ Curven der Ebene invariant lässt. Bei jeder wirklichen Berührungstransformation der Ebene geht nämlich die Schaar der $\infty^2$ Punkte dieser Ebene in eine Schaar von $\infty^2$ Curven über und umgekehrt kann man jede Schaar von $\infty^2$ Curven der Ebene stets durch eine Berührungstransformation in die Schaar der $\infty^2$ Punkte überführen (s. Abschn. II, S. 33 f.).

Demnach müssen wir zunächst unter den auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff. zusammengestellten Gruppen alle die aufsuchen, bei denen eine Schaar von $\infty^2$ Curven invariant bleibt; diese Gruppen sind die einzigen, unter denen
\Folio{75}{Kapitel 4}{lie-III-contents}{\PrintNumber{75}{75}}sich möglicherweise solche befinden, die durch Berührungstransformationen mit einander ähnlich sind.

Wir bemerken zuvörderst, dass eine Gruppe von Punkttransformationen, die drei unabhängige infinitesimale Transformationen von der Form:
\[
F_1(x)q, \quad F_2(x)q, \quad F_3(x)q
\]
enthält, niemals eine Schaar von $\infty^2$ Curven invariant lässt; bei der dreigliedrigen Untergruppe, die von diesen drei infinitesimalen Transformationen erzeugt wird, erhält nämlich jede beliebige Curve: $y = f(x)$ die $\infty^3$ verschiedenen Lagen:
\[
y + a_1 F_1(x) + a_2 F_2(x) + a_3 F_3(x) = f(x).
\]
Entsprechendes gilt von allen Gruppen, die drei infinitesimale Transformationen von der Form: $q, yq, y^2 q$ enthalten, denn bei der dreigliedrigen Gruppe: $q, yq, y^2 q$ wird jede Curve: $y = f(x)$ in die $\infty^3$ verschiedenen Lagen:
\[
\frac{b_1 y + b_2}{y + b_3} = f(x)
\]
übergeführt. Endlich machen wir darauf aufmerksam, dass alle Gruppen, die Untergruppen der allgemeinen projectiven Gruppe:
\[
p,\; q,\; xp,\; yp,\; xq,\; yq,\; x^2 p + xyq,\; xyp + y^2 q
\]
sind, die Schaar der $\infty^2$ Geraden invariant lassen.

Auf Grund der eben gemachten Bemerkungen kann man fast bei allen Gruppen der SS.~71---73 entscheiden, ob sie eine Schaar von $\infty^2$ Curven invariant lassen oder nicht. Zweifelhaft bleibt das nur bei den sechs Gruppen:
\hypertarget{lie-tg-III-de-Kap-4-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{array}{@{}l@{\qquad}l@{}}
q,\; xq,\; p,\; xp + (2y + x^2) q & (\mathrm{B},\; \mathrm{I},\; \mathrm{a},\; 7 \text{ für } r = 2) \\[3pt]
q,\; e^x q,\; yq,\; p & (\mathrm{B},\; \mathrm{I},\; \mathrm{a},\; 8 \text{ für } l = 1;\; m = m_1 = 0) \\[3pt]
\begin{array}{@{}l@{}}
q,\; e^x q,\; p;\; e^x q,\; x e^x q,\; p \\[3pt]
\quad e^x q,\; e^{\alpha x} q,\; p \range{\alpha \neq 0, 1}
\end{array}
& (\mathrm{B},\; \mathrm{I},\; \mathrm{b},\; 5 \text{ für } l = 1, 2) \\[12pt]
\quad p + q,\; xp + yq,\; x^2 p + y^2 q, &
\end{array}
\right.
\end{equation}
weil die nicht in projectiver Form vorliegen.

Unter diesen Gruppen lässt die erste keine Schaar von $\infty^2$ Curven invariant. Jede bei der dreigliedrigen Untergruppe: $q, xq, p$ invariante Schaar von $\infty^2$ Curven hat nämlich die Form:
\[
y = a + bx + Cx^2,
\]
wo $a$ und $b$ die beiden Parameter der Schaar sind, während der Werth des Parameters $C$ die einzelne invariante Schaar bestimmt; von diesen $\infty^1$ Schaaren bleibt aber, wie man sich leicht überzeugt (vgl. Abschn. I, S.~467), keine einzige bei der infinitesimalen Transformation:
\Folio{76}{Kapitel 4}{lie-III-contents}{\PrintNumber{76}{76}}\[
xp + (2y + x^2) q
\]
invariant.

Dagegen lässt jede von den fünf übrigen Gruppen (6) mindestens eine Schaar von $\infty^2$ Curven invariant, denn alle diese Gruppen können in projective Gruppen übergeführt werden.

In der That, die Gruppe: $q, e^x q, yq, p$ verwandelt sich, wenn man $e^x$ als neues $x$ einführt, in die projective Gruppe: $q, xq, yq, xp$, bei derselben Transformation geht zugleich die Gruppe: $q, e^x q, p$ in die projective Gruppe: $q, xq, xp$ über. Ferner erhält die Gruppe: $e^x q, x e^x q, p$ bei der Transformation: $x_1 = -x,\allowbreak{} y_1 = y \mathbin{.} e^{-x}$ die projective Form: $q_1,\allowbreak{} x_1 q_1,\allowbreak{} p_1 + y_1 q_1$, ebenso die Gruppe: $e^x q,\allowbreak{} e^{\alpha x} q,\allowbreak{} p$ $(\alpha \neq 0, 1)$ bei der Transformation:
\[
x_1 = e^{(\alpha - 1) x}, \quad y_1 = e^{-x} \mathbin{.} y
\]
die projective Form:
\[
q_1,\; x_1 q_1,\; (\alpha - 1) x_1 p_1 - y_1 q_1 \quad (\alpha \neq 0, 1).
\]
Endlich ist die Gruppe: $p + q,\allowbreak{} xp + yq,\allowbreak{} x^2 p + y^2 q$ durch die Transformation:
\[
x_1 = \frac{x + y}{2}, \quad y_1 = \frac{xy}{2}
\]
mit der projectiven Gruppe:
\[
p_1 + x_1 q_1, \quad x_1 p_1 + 2 y_1 q_1, \quad (x_1^2 - y_1) p_1 + x_1 y_1 q_1
\]
ähnlich.

Wir sprechen zunächst den folgenden bemerkenswerthen Satz aus, der aus den bisherigen Entwickelungen folgt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{4}{1} \textit{Jede endliche continuirliche Gruppe von Punkttransformationen der Ebene $x, y$, die eine Schaar von $\infty^2$ Curven dieser Ebene invariant lässt, kann durch geeignete Wahl der Veränderlichen $x, y$ in eine projective Gruppe übergeführt werden.}

Sodann stellen wir alle Gruppen der Ebene zusammen, die eine Schaar von $\infty^2$ Curven invariant lassen. Nach der Gliederzahl geordnet sind es die folgenden:
\hypertarget{lie-tg-III-de-Kap-4-Eq-mathfrakA}{}
\begin{align}
&p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq,\; x^2 p + xyq,\; xyp + y^2 q \tag{$\mathfrak{A}$} \\
&\left\{\begin{aligned}
&p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq \\
&q,\; xq,\; yq,\; p,\; xp,\; x^2 p + xyq
\end{aligned}\right. \tag{$\mathfrak{B}$} \\
&\left\{\begin{aligned}
&p,\; q,\; xq,\; xp - yq,\; yp \\
&q,\; xq,\; p,\; 2xp + yq,\; x^2 p + xyq \\
&q,\; xq,\; yq,\; p,\; xp
\end{aligned}\right. \tag{$\mathfrak{C}$}
\end{align}
\Folio{77}{Kapitel 4}{lie-III-contents}{\PrintNumber{77}{77}}
\hypertarget{lie-tg-III-de-Kap-4-Eq-mathfrakD}{}
\begin{align}
&\left\{\begin{aligned}
&yq,\; p,\; xp,\; x^2 p + xyq \\
&q,\; xq,\; p,\; xp + cyq \\
&q,\; xq,\; yq,\; p \\
&q,\; e^x q,\; yq,\; p \equiv q,\; xq,\; yq,\; xp \\
&q,\; yq,\; p,\; xp
\end{aligned}\right. \tag{$\mathfrak{D}$} \\
&\left\{\begin{aligned}
&p,\; 2xp + yq,\; x^2 p + xyq \\
&p + q,\; xp + yq,\; x^2 p + y^2 q \equiv \\
&\qquad \equiv p + xq,\; xp + 2yq,\; (x^2 - y) p + xyq \\
&q,\; p,\; xp + (x + y) q \\
&q,\; p,\; xp + cyq \range{c \neq 0, 1} \\
&q,\; p,\; yq \\
&q,\; p,\; xp + yq \\
&q,\; xq,\; p \\
&q,\; e^x q,\; p \equiv q,\; xq,\; xp \\
&e^x q,\; x e^x q,\; p \equiv q,\; xq,\; p + yq \\
&e^x q,\; e^{\alpha x} q,\; p \equiv q,\; xq,\; (\alpha - 1) xp - yq \range{\alpha \neq 0, 1} \\
&q,\; xq,\; yq
\end{aligned}\right. \tag{$\mathfrak{E}$} \\
&\left\{\begin{aligned}
&q,\; p;\; q,\; xq \\
&q,\; xp + yq;\; q,\; yq
\end{aligned}\right. \tag{$\mathfrak{F}$} \\
&q. \tag{$\mathfrak{G}$}
\end{align}

Bei den nicht projectiven Gruppen sind hier jedesmal projective Gruppen hinzugefügt, mit denen sie ähnlich sind.

Nunmehr können wir endlich die Aufgabe erledigen, von der wir ausgegangen sind. Nach dem auf \mbox{\hyperlink{lie-tg-III-de-S-74}{S.~74}} Gesagten ist nämlich klar, dass irgend zwei der in \mbox{\hyperlink{lie-tg-III-de-Thm-6}{Theorem~6}} aufgezählten Gruppen nur dann durch eine Berührungstransformation mit einander ähnlich sein können, wenn sie zu den Gruppen ($\mathfrak{A}$) bis ($\mathfrak{G}$) gehören. Es bleibt daher nur noch zu untersuchen, ob zwei unter diesen Gruppen durch Berührungstransformation mit einander ähnlich sein können.

Wir wollen diese Untersuchung nicht im Einzelnen durchführen, da das bei Benutzung des Theorems~52 auf S.~311 von Abschnitt II keine Schwierigkeit hat. Wir theilen nur ihr Ergebniss mit.

Die beiden Gruppen $\mathfrak{B}, 1$ und $\mathfrak{B}, 2$ sind durch eine Berührungstransformation mit einander ähnlich und zwar durch eine dualistische Transformation, ebenso ist die Gruppe $\mathfrak{C}, 1$ mit der Gruppe $\mathfrak{C}, 2$ durch eine dualistische Transformation ähnlich, ferner die Gruppe $\mathfrak{D}, 4$ mit der Gruppe $\mathfrak{D}, 5$, die Gruppen $\mathfrak{E}, 4$ mit den Gruppen $\mathfrak{E}, 10$,
\Folio{78}{Kapitel 5}{lie-III-contents}{\PrintNumber{78}{78}}sowie $\mathfrak{E}, 5$ mit $\mathfrak{E}, 8$ und $\mathfrak{E}, 6$ mit $\mathfrak{E}, 11$, ausserdem die Gruppen $\mathfrak{E}, 3$ mit $\mathfrak{E}, 9$ und endlich $\mathfrak{F}, 1$ mit $\mathfrak{F}, 2$ und $\mathfrak{F}, 3$ mit $\mathfrak{F}, 4$. Hierzu kommt noch, dass die Gruppe $\mathfrak{E}, 1$ mit der Gruppe $\mathfrak{E}, 2$ durch eine nicht dualistische Berührungstransformation ähnlich ist (s. Abschn. II, S.~312).

Unsre Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}}~ff. liefert demnach für jeden Typus von reducibeln Berührungstransformationsgruppen der Ebene $x, y$ einen und im Allgemeinen auch nur einen Repräsentanten, wenn man die Gruppen $\mathfrak{B},\allowbreak{} 2;\; \mathfrak{C},\allowbreak{} 2;\; \mathfrak{D},\allowbreak{} 4;\; \mathfrak{E},\allowbreak{} 2,\allowbreak{} 3,\allowbreak{} 8,\allowbreak{} 10,\allowbreak{} 11;\; \mathfrak{F},\allowbreak{} 2,\allowbreak{} 4$ weglässt.

Damit ist auch die Bestimmung aller endlichen continuirlichen Berührungstransformationsgruppen einer Ebene zum Abschluss gebracht.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{5}{Bestimmung und Klassificirung aller projectiven Gruppen der Ebene.}{Kapitel 5. Bestimmung und Klassificirung aller projectiven Gruppen der Ebene.}

Die projectiven Gruppen der Ebene $x, y$ sind die Untergruppen der allgemeinen projectiven Gruppe:
\hypertarget{lie-tg-III-de-Kap-5-Eq-1}{}
\begin{equation}\tag{1}
p,\; q,\; xp,\; yp,\; xq,\; yq,\; x^2 p + xyq,\; xyp + y^2 q
\end{equation}
dieser Ebene. Wie überhaupt alle endlichen continuirlichen Gruppen der Ebene, so theilen wir auch die projectiven Gruppen in Typen ein, aber wir rechnen zwei projective Gruppen nur dann zu demselben Typus, wenn sie durch eine projective Transformation mit einander ähnlich, wenn sie also innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt sind. Da nun jeder Typus von projectiven Gruppen durch eine einzige ihm angehörige Gruppe vollständig bestimmt ist und durch diese Gruppe repräsentirt wird, so können wir die in der Ueberschrift bezeichnete Aufgabe schärfer so aussprechen:

\textit{Es soll für jeden Typus von projectiven Gruppen der Ebene ein aber auch nur ein Repräsentant angegeben werden.}

Bei der Lösung dieser Aufgabe ist es nöthig und zugleich in mancher Beziehung vortheilhaft, auch auf die dualistischen Transformationen der Ebene Rücksicht zu nehmen. Die allgemeine projective Gruppe der Ebene geht nämlich bei jeder dualistischen Transformation der Ebene in sich über, sie ist, wie man es auszudrücken pflegt, mit sich dualistisch. Hieraus folgt zunächst, dass jede $r$-gliedrige projective Gruppe der Ebene bei Ausführung einer dualistischen Transformation sich stets wieder in eine $r$-gliedrige projective Gruppe verwandelt. Bedenkt man ferner, dass die allgemeinste dualistische \Folio{79}{Kapitel 5}{lie-III-contents}{\PrintNumber{79}{79}}Transformation der Ebene erhalten wird, wenn man zuerst die allgemeinste projective Transformation ausführt und sodann irgend eine dualistische Transformation, so erkennt man, dass die Typen von projectiven Gruppen der Ebene in zwei verschiedene Arten zerfallen. Jeder Typus der ersten Art bleibt bei allen dualistischen Transformationen der Ebene invariant, während die ihm angehörigen Gruppen unter einander vertauscht werden. Dagegen ordnen sich die Typen der zweiten Art in Paare von je zweien derart, dass die beiden Typen, die ein Paar bilden, bei jeder dualistischen Transformation unter einander vertauscht werden. Gehört eine projective Gruppe einem Typus der ersten Art an, so lässt sich augenscheinlich immer eine dualistische Transformation angeben, bei der die Gruppe in sich übergeht, die Gruppe ist also mit sich dualistisch. Die Gruppen, die Typen der zweiten Art angehören, sind natürlich nicht mit sich selbst dualistisch, aber ihre Bestimmung vereinfacht sich nicht unwesentlich; man braucht nämlich bei jedem Paare zusammengehöriger Typen der zweiten Art nur für einen der beiden Typen einen Repräsentanten aufzusuchen, einen Repräsentanten des andern Typus erhält man dann durch eine beliebige dualistische Transformation.

Für das Folgende ist es nützlich, eine dualistische Transformation zu kennen und zu wissen, wie bei ihr die infinitesimalen projectiven Transformationen sich ändern. Wir wollen deshalb die betreffenden Formeln für die dualistische Transformation aufstellen, welche durch die Gleichung:
\[
xx_1 + yy_1 + 1 = 0
\]
definirt ist, welche also jeden Punkt in seine Polare in Bezug auf den Kegelschnitt: $x^2 + y^2 + 1 = 0$ verwandelt und jede Gerade in ihren Pol in Bezug auf diesen Kegelschnitt.

Die in Rede stehende dualistische Transformation ist eine Berührungstransformation der Ebene; denken wir sie uns als homogene Berührungstransformation geschrieben, so werden ihre Gleichungen nach Abschn. II, Theor. 15, S.~150 aus:
\begin{gather*}
\Omega = xx_1 + yy_1 + 1 = 0 \\
p - \lambda \frac{\partial \Omega}{\partial x} = 0, \quad q - \lambda \frac{\partial \Omega}{\partial y} = 0 \\
p_1 + \lambda \frac{\partial \Omega}{\partial x_1} = 0, \quad q_1 + \lambda \frac{\partial \Omega}{\partial y_1} = 0
\end{gather*}
durch Fortschaffung von $\lambda$ und Auflösung nach $x_1, y_1, p_1, q_1$ erhalten die Transformation lautet daher:
\Folio{80}{Kapitel 5}{lie-III-contents}{\PrintNumber{80}{80}}
\hypertarget{lie-tg-III-de-Kap-5-Eq-2}{}
\begin{equation}\tag{2}
\left\{\begin{aligned}
x_1 &= - \frac{p}{xp + yq}, &\quad y_1 &= - \frac{q}{xp + yq} \\
p_1 &= x(xp + yq), &\quad q_1 &= y(xp + yq).
\end{aligned}\right.
\end{equation}
Um nun die neue Form zu finden, welche die infinitesimalen projectiven Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-1}{(1)} bei unsrer Berührungstransformation erhalten, müssen wir bedenken, dass die Ausdrücke (1) auch als die charakteristischen Functionen gewisser homogener infinitesimaler Berührungstransformationen aufgefasst werden können (a. a. O. S.~265). Demnach brauchen wir blos in die Ausdrücke (1) vermöge \hyperlink{lie-tg-III-de-Kap-5-Eq-2}{(2)} die neuen Veränderlichen $x_1, y_1, p_1, q_1$ an Stelle von $x, y, p, q$ einzuführen (a. a. O. S.~267, Satz~2). Auf diese Weise ergiebt sich die Tabelle:
\hypertarget{lie-tg-III-de-Kap-5-Eq-3}{}
\begin{equation}\tag{3}
\left\{\begin{gathered}
p = x_1^2 p_1 + x_1 y_1 q_1, \quad q = x_1 y_1 p_1 + y_1^2 q_1 \\
xp = - x_1 p_1, \quad yp = - x_1 q_1, \quad xq = - y_1 p_1, \quad yq = - y_1 q_1 \\
x^2 p + xyq = p_1, \quad xyp + y^2 q = q_1
\end{gathered}\right.
\end{equation}
mit Hülfe deren man zu jeder projectiven Gruppe der Ebene sofort die dualistische Gruppe hinschreiben kann, in die sie bei unsrer dualistischen Transformation übergeht.

Zu bemerken ist noch, dass die allgemeine projective Gruppe (1) durch unsre dualistische Transformation isomorph auf sich selbst bezogen wird und zwar genau in der Weise, die uns schon in Abschn. I auf S. 555 begegnet ist.

Die Wichtigkeit der Aufgabe, deren Erledigung das gegenwärtige Kapitel gewidmet ist, lässt es wünschenswerth erscheinen, die Behandlung dieser Aufgabe von dem Früheren möglichst unabhängig zu halten. Deshalb werden wir hier von der in Kap.~\hyperlink{lie-tg-III-de-Kap-3}{3} und \hyperlink{lie-tg-III-de-Kap-4}{4} durchgeführten Bestimmung aller endlichen continuirlichen Gruppen von Punkttransformationen der Ebene keinen Gebrauch machen.

\begin{kleindruck}
Dass es möglich ist, davon Gebrauch zu machen, zeigt die folgende Ueberlegung: Die projectiven Gruppen der Ebene lassen sich auch definiren als die continuirlichen Gruppen der Ebene, bei denen die Schaar aller $\infty^2$ Geraden, oder, was auf dasselbe hinauskommt, die gewöhnliche Differentialgleichung zweiter Ordnung: $y'' = 0$ invariant bleibt. Kennt man daher alle Typen von endlichen continuirlichen Gruppen der Ebene, so wird man unter diesen zunächst alle die auswählen, deren Repräsentanten wenigstens eine gewöhnliche Differentialgleichung zweiter Ordnung invariant lassen, denn nur solche Gruppen können möglicherweise in projective Gruppen übergeführt werden. Ist $G$ der Repräsentant eines der ausgewählten Typen, so bestimme man alle bei $G$ invarianten Differentialgleichungen zweiter Ordnung und bestimme für jede dieser Differentialgleichungen eine Punkttransformation der Ebene, bei der sie in die Gleichung $y'' = 0$ übergeht, \Folio{81}{Kapitel 5}{lie-III-contents}{\PrintNumber{81}{81}}vorausgesetzt natürlich, dass es eine solche Transformation giebt. Dadurch erhält man eine Reihe von Punkttransformationen, vermöge deren $G$ in projective Gruppen übergeht und, wenn man diese projectiven Gruppen aufstellt, bekommt man Repräsentanten für alle Typen von projectiven Gruppen, die mit $G$ durch Punkttransformation ähnlich sind. Indem man die angedeutete Rechnung für alle jene ausgewählten Typen von Gruppen der Ebene durchführt, gelangt man zu allen Typen von projectiven Gruppen der Ebene.

Lie hat durch Anwendung der beschriebenen Methode alle Typen von projectiven Gruppen mit mehr als zwei Parametern wirklich aufgestellt (in seinem Archiv Bd. X, S. 90---101, Kristiania 1885). Bei den zwei- und eingliedrigen projectiven Gruppen ist die Methode nicht gut anwendbar. Die in \mbox{\hyperlink{lie-tg-III-de-Par-20}{§~20}} ff. benutzte Methode steht im Wesentlichen a. a. O. S.~102 ff.
\end{kleindruck}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{20}

Es ist zweckmässig, zuerst die verschiedenen Typen von eingliedrigen projectiven Gruppen aufzustellen, oder, was auf dasselbe hinauskommt, die verschiedenen Typen von infinitesimalen projectiven Transformationen.

Nach Abschn. I, S. 585, Satz~2 lässt jede infinitesimale projective Transformation der Ebene mindestens einen Punkt und eine hindurchgehende Gerade invariant. Denken wir uns nun die invariante Gerade durch eine projective Transformation ins Unendliche verlegt, so wird die betreffende infinitesimale projective Transformation linear, sie erhält also die Form:
\[
(\alpha x + \beta y + \gamma)p + (\alpha' x + \beta' y + \gamma')q.
\]
Denken wir uns ferner durch eine lineare Transformation den invarianten Punkt auf der unendlich fernen Geraden in den unendlich fernen Punkt der $y$-Axe verlegt, so erhalten wir eine infinitesimale projective Transformation, welche die Schaar der Geraden: $x = \mathrm{const.}$ invariant lässt und welche daher die Gestalt:
\hypertarget{lie-tg-III-de-Kap-5-Eq-4}{}
\begin{equation}
(\alpha x + \gamma)p + (\alpha' x + \beta' y + \gamma')q \tag{4}
\end{equation}
besitzt. Wir brauchen daher nur die infinitesimalen projectiven Transformationen von der Form (4) zu untersuchen und festzustellen, was für verschiedene Typen von derartigen Transformationen es in der allgemeinen projectiven Gruppe (1) giebt.

Zunächst seien $\alpha$ und $\gamma$ beide gleich Null. Verschwinden dann auch noch $\alpha'$ und $\beta'$, so haben wir einfach die infinitesimale Transformation: $q$, sonst führen wir durch eine lineare Transformation von der Form:
\[
x = x_1 + a, \quad y = y_1 + b x_1 + c
\]
neue Veränderliche ein und erhalten so die Transformation:
\Folio{82}{Kapitel 5}{lie-III-contents}{\PrintNumber{82}{82}}\[
\{(\alpha' + b\beta')x_1 + \beta' y_1 + (a\alpha' + c\beta' + \gamma')\}q_1,
\]
die durch geeignete Wahl von $a$, $b$ und $c$ stets auf eine der beiden Formen: $x_1 q_1,\; y_1 q_1$ gebracht werden kann. Nun aber geht $x_1 q_1$ durch die projective Transformation:
\[
x_2 = \frac{1}{x_1}, \quad y_2 = \frac{y_1}{x_1}
\]
in $q_2$ über, also kommen in dem gegenwärtigen Falle nur die beiden infinitesimalen Transformationen:
\[
\boxed{q} \qquad \boxed{yq}
\]
in Betracht. Die repräsentiren auch wirklich zwei verschiedene Typen; denn $q$ ist eine infinitesimale Translation und lässt alle Punkte der unendlich fernen Geraden, sowie alle Geraden durch den unendlich fernen Punkt der $y$-Axe in Ruhe, dagegen ist $yq$ eine infinitesimale perspective Transformation, bei der alle Punkte der Geraden: $y = 0$ und alle Geraden durch den unendlich fernen Punkt der $y$-Axe in Ruhe bleiben; da nun der unendlich ferne Punkt der $y$-Axe nicht auf der Geraden: $y = 0$ liegt, so leuchtet ein, dass die beiden infinitesimalen Transformationen $q$ und $yq$ innerhalb der allgemeinen projectiven Gruppe nicht mit einander gleichberechtigt sind.

Zweitens sei in der infinitesimalen Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-4}{(4)} zwar $\alpha = 0$, nicht aber $\gamma$, so dass wir also $\gamma = 1$ wählen können. Wir führen jetzt durch die lineare Transformation:
\[
x_1 = \lambda x, \quad y_1 = y + \mu x + \nu
\]
neue Veränderliche ein, dann erhält unsre Transformation:
\[
p + (\alpha' x + \beta' y + \gamma')q
\]
die Form:
\[
\lambda p_1 + \left\{\frac{\alpha' - \mu\beta'}{\lambda} x_1 + \beta' y_1 + \gamma' + \mu - \nu\beta'\right\}q_1.
\]
Verschwindet $\beta'$ nicht, so wählen wir:
\[
\alpha' - \mu\beta' = 0, \quad \gamma' + \mu - \nu\beta' = 0, \quad \lambda = \beta'
\]
und finden die Transformation: $p_1 + y_1 q_1$. Ist dagegen $\beta' = 0$, so können wir durch geeignete Wahl von $\lambda$ und $\mu$ stets eine der beiden Formen: $p_1 + x_1 q_1,\; p_1$ erreichen. Von den gefundenen Transformationen ist die letzte: $p_1$ mit $q$ gleichberechtigt und daher nicht zu berücksichtigen, dafür repräsentiren aber die beiden Transformationen:
\[
\boxed{p + yq} \qquad \boxed{p + xq}
\]
zwei neue von den oben erhaltenen verschiedene Typen. Die Transformation: $p + yq$ lässt nämlich von Punkten nur die beiden \Folio{83}{Kapitel 5}{lie-III-contents}{\PrintNumber{83}{83}}unendlich fernen Punkte auf den Coordinatenaxen invariant und von Geraden ausser der unendlich fernen nur noch die Gerade: $y = 0$. Dagegen lässt: $p + xq$ keine andere Gerade stehen als die unendlich ferne und keinen andern Punkt als den unendlich fernen Punkt der $y$-Axe.

Es sei endlich drittens in der infinitesimalen Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-4}{(4)} das $\alpha$ von Null verschieden oder, wie wir ohne Beschränkung der Allgemeinheit annehmen dürfen, es sei: $\alpha = 1$. Durch Einführung eines neuen $x$ können wir dann zunächst $\gamma$ gleich Null machen. In die Transformation: $xp + (\alpha' x + \beta' y + \gamma')q$ führen wir sodann die neuen Veränderlichen:
\[
x_1 = x, \quad y_1 = \mu x + \nu y + \varrho
\]
ein und bekommen:
\[
x_1 p_1 + \{(\mu + \nu\alpha' - \mu\beta')x_1 + \beta' y_1 + \nu\gamma' - \varrho\beta'\}q_1.
\]
Ist $\beta'$ weder gleich Null noch gleich $1$, so wählen wir:
\[
\mu(1 - \beta') + \nu\alpha' = 0, \quad \nu\gamma' - \varrho\beta' = 0,
\]
was die Transformation: $x_1 p_1 + \beta' y_1 q_1$ liefert. Ist $\beta' = 1$, so machen wir: $\nu\gamma' - \varrho = 0$ und ausserdem, falls $\alpha'$ nicht verschwindet, auch noch: $\nu\alpha' = 1$, also finden wir die zwei Transformationen: $x_1 p_1 + (x_1 + y_1)q_1,\; x_1 p_1 + y_1 q_1$. Ist $\beta' = 0$, so machen wir: $\mu + \nu\alpha' = 0$ und, sobald $\gamma'$ nicht verschwindet, noch $\nu\gamma' = 1$, wodurch wir auf die beiden Transformationen: $x_1 p_1 + q_1,\; x_1 p_1$ geführt werden.

Von den so gefundenen fünf Transformationen sind nun die beiden letzten bezüglich mit: $p + yq$ und $yq$ gleichberechtigt und liefern daher keine neuen Typen. Das Gleiche ist mit der zweiten und dritten dieser fünf Transformationen der Fall, denn bei Ausführung der projectiven Transformation:
\[
x_2 = \frac{1}{x_1}, \quad y_2 = -\frac{y_1}{x_1}
\]
erhält man:
\[
x_1 p_1 + (x_1 + y_1)q_1 = -(x_2 p_2 + q_2), \quad x_1 p_1 + y_1 q_1 = -x_2 p_2.
\]
Demnach sind die Transformationen von der Gestalt:
\hypertarget{lie-tg-III-de-Kap-5-Eq-5}{}
\begin{equation}
\boxed{xp + cyq \range{c \neq 0, 1}} \tag{5}
\end{equation}
die einzigen, die möglicherweise neue, von den bisher erhaltenen verschiedene Typen repräsentiren.

Jede Transformation von der Form (5) lässt drei Punkte stehen, nämlich den Coordinatenanfang und die beiden unendlich fernen Punkte der Coordinatenaxen, zu gleicher Zeit lässt sie natürlich die Seiten des durch diese Punkte bestimmten Dreiecks in Ruhe. Hieraus folgt zunächst, dass die Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-5}{(5)} ganz neue, von den bisher
\Folio{84}{Kapitel 5}{lie-III-contents}{\PrintNumber{84}{84}}gefundenen verschiedene Typen repräsentiren. Es muss aber jetzt noch untersucht werden, ob nicht etwa der Parameter $c$ fortgeschafft werden kann.

Sollen zwei infinitesimale Transformationen von der Form (5) innerhalb der allgemeinen projectiven Gruppe gleichberechtigt sein, so kann das augenscheinlich nur vermöge einer projectiven Transformation geschehen, die das vorhin beschriebene Dreieck invariant lässt. Die projectiven Transformationen von dieser Beschaffenheit sind aber leicht angebbar, sie bilden nämlich eine Gruppe, die aus mehreren getrennten Schaaren von Transformationen besteht (vgl. Abschn. I, S. 310 ff.). Eine dieser Schaaren wird von allen Transformationen gebildet, die jede einzelne Seite des Dreiecks stehen lassen, sie hat offenbar die Form:
\hypertarget{lie-tg-III-de-Kap-5-Eq-6}{}
\begin{equation}
x_1 = \lambda x, \quad y_1 = \mu y, \tag{6}
\end{equation}
wo $\lambda$ und $\mu$ willkürliche Parameter sind. Die Transformationen der übrigen Schaaren vertauschen die Dreiecksseiten unter einander; sie werden, wie man sich leicht überzeugt, erhalten, indem man zuerst die allgemeine Transformation der Schaar (6) und sodann die beiden Transformationen:
\hypertarget{lie-tg-III-de-Kap-5-Eq-7}{}
\begin{equation}
x_1 = y, \quad y_1 = x; \quad x_1 = \frac{1}{x}, \quad y_1 = \frac{y}{x} \tag{7}
\end{equation}
ein oder mehrmals in geeigneter Reihenfolge ausführt. Nun bleibt bei den Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-6}{(6)} jede einzelne der Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-5}{(5)} invariant, während bei den Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-7}{(7)} die infinitesimale Transformation $xp + cyq$ bezüglich in: $xp + \frac{1}{c} yq$ und: $xp + (1 - c)yq$ übergeht. Demnach werden zwei infinitesimale Transformationen von der Form (5), die bezüglich die Parameter $c$ und $c_1$ haben, nur dann innerhalb der allgemeinen projectiven Gruppe gleichberechtigt sein, wenn $c_1$ einen der sechs Werthe:
\[
c, \quad \frac{1}{c}, \quad 1 - c, \quad \frac{1}{1 - c}, \quad \frac{c - 1}{c}, \quad \frac{c}{c - 1}
\]
besitzt, oder, wie aus der Theorie des Doppelverhältnisses von vier Punkten bekannt ist, wenn die Gleichung besteht:
\[
\frac{(c_1^2 - c_1 + 1)^3}{c_1^2 (c_1 - 1)^2} = \frac{(c^2 - c + 1)^3}{c^2 (c - 1)^2}.
\]

Hiermit ist bewiesen, dass zwei infinitesimale Transformationen von der Form (5) nur ausnahmsweise mit einander gleichberechtigt sind, dass also der Parameter $c$ nicht beseitigt werden kann, dass er wesentlich ist. Die Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-5}{(5)} repräsentiren in Folge dessen unendlich viele verschiedene Typen.

\Folio{85}{Kapitel 5}{lie-III-contents}{\PrintNumber{85}{85}}
Im Ganzen giebt es also innerhalb der allgemeinen projectiven Gruppe der Ebene die folgenden verschiedenen Typen von infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-5-Eq-8}{}
\begin{equation}
\left\{\begin{gathered}
\boxed{xp + cyq \range{c \neq 0, 1}} \\[4pt]
\boxed{p + yq} \qquad \boxed{p + xq} \qquad \boxed{yq} \qquad \boxed{q}\,.
\end{gathered}\right. \tag{8}
\end{equation}
Die Punkte und Geraden, die bei diesen infinitesimalen Transformationen in Ruhe bleiben, bilden der Reihe nach die folgenden Figuren:
\begin{center}
\begin{tikzpicture}[line width=0.5pt]
  \begin{scope}[shift={(0,0)}]
    \coordinate (A) at (0,0.46);
    \coordinate (B) at (-0.42,-0.28);
    \coordinate (C) at (0.42,-0.28);
    \draw (-0.54,-0.28) -- (0.54,-0.28);
    \draw (-0.48,-0.385) -- (0.06,0.565);
    \draw (0.48,-0.385) -- (-0.06,0.565);
    \foreach \P in {A,B,C} {
      \filldraw[fill=white] (\P) circle (2.3pt);
    }
  \end{scope}
  \begin{scope}[shift={(2.4,0)}]
    \draw (-0.56,-0.28) -- (0.56,-0.28);
    \draw (0,-0.44) -- (0,0.58);
    \filldraw[fill=white] (0,-0.28) circle (2.3pt);
    \filldraw[fill=white] (0,0.44) circle (2.3pt);
  \end{scope}
  \begin{scope}[shift={(4.6,0)}]
    \draw (0,-0.44) -- (0,0.58);
    \filldraw[fill=white] (0,0.08) circle (2.3pt);
  \end{scope}
  \begin{scope}[shift={(7.0,0)}]
    \coordinate (V) at (0,0.44);
    \foreach \k in {-3,3} {
      \draw ({-\k*0.025},{0.44+0.10}) -- ({\k*0.17},-0.24);
    }
    \foreach \k in {-2,-1,0,1,2} {
      \draw ({-\k*0.025},{0.44+0.10}) -- ({\k*0.23},-0.48);
    }
    \foreach \k in {-3,-2,-1,0,1,2,3} {
      \filldraw[fill=white] ({\k*0.17},-0.24) circle (0.085cm);
    }
    \filldraw[fill=white] (V) circle (0.09cm);
  \end{scope}
  \begin{scope}[shift={(9.7,0)}]
    \foreach \ang in {0,22.5,45,67.5,-22.5,-45,-67.5} {
      \draw (\ang:0.58) ++(0,0.08) -- ++({\ang+180}:1.16);
    }
    \foreach \k in {-3,-2,-1,0,1,2,3} {
      \filldraw[fill=white] (0,{0.08+\k*0.17}) circle (0.085cm);
    }
  \end{scope}
\end{tikzpicture}
\end{center}
Hier ist die unendlich ferne Gerade immer ins Endliche verlegt, überdies ist zu beachten, dass jedesmal, wenn drei verschiedene Punkte auf einer Geraden oder drei verschiedene Gerade durch einen Punkt invariant bleiben, stets überhaupt alle Punkte der betreffenden Geraden und alle Geraden durch den betreffenden Punkt ihre Lage behalten.

Wie man sieht, gehört zu jedem Typus von infinitesimalen projectiven Transformationen der Ebene eine ganz bestimmte Figur, die von den invarianten Punkten und Geraden gebildet wird. Ist daher eine beliebige infinitesimale projective Transformation $Xf$ vorgelegt und kennt man alle bei $Xf$ invarianten Punkte und Geraden, so kann man sofort angeben, welchem Typus $Xf$ angehört; nur wenn $Xf$ ein nicht ausgeartetes Dreieck invariant lässt, kann der Typus nicht mit solcher Bestimmtheit angegeben werden, denn man weiss dann nur, dass $Xf$ mit einer infinitesimalen projectiven Transformation von der Form:
\[
xp + cyq \range{c \neq 0, 1}
\]
gleichberechtigt ist, es muss daher noch besonders untersucht werden, welchen Werth der Parameter $c$ für die vorgelegte Transformation $Xf$ besitzt.

Denkt man sich zu den oben gezeichneten Figuren die dualistisch entsprechenden, so erhält man in jedem einzelnen Falle Figuren mit genau derselben Vertheilung der Punkte und Geraden. Hieraus folgt sofort, dass die vier Typen, deren Repräsentanten:
\[
p + yq,\; p + xq,\; yq,\; q
\]
sind, bei jeder dualistischen Transformation in sich übergehen; demnach ist jede infinitesimale projective Transformation, die einem dieser Typen angehört, mit sich selbst dualistisch (vgl. \mbox{\hyperlink{lie-tg-III-de-S-79}{S.~79}}). Andrerseits
\Folio{86}{Kapitel 5}{lie-III-contents}{\PrintNumber{86}{86}}geht die infinitesimale Transformation: $xp + cyq$ bei der dualistischen Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-2}{(2)} über in: $-(x_1 p_1 + c y_1 q_1)$, sie ist also ebenfalls mit sich selbst dualistisch. Wir haben daher den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{5}{1} \textit{Jede infinitesimale projective Transformation der Ebene ist mit sich selbst dualistisch, das heisst, es giebt stets dualistische Transformationen, bei denen die betreffende infinitesimale Transformation in sich übergeht.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{21}

Wir wollen die gewonnenen Ergebnisse benutzen, um alle Curven der Ebene zu bestimmen, die eine oder mehrere infinitesimale projective Transformationen zulassen\EDNote{fn15}{86}{*)}{Die Frage nach allen Curven von dieser Beschaffenheit ist zum ersten Male erledigt in einer Abhandlung von \gesperrt{Klein} und \gesperrt{Lie} in den Mathematischen Annalen, Bd. 4, S. 50 ff., vgl. auch die Comptes Rendus von 1870, Bd. 70, S. 1222 ff,}. Die Kenntniss dieser Curven wird uns nachher von grossem Nutzen sein.

Gestattet eine Curve der Ebene eine infinitesimale projective Transformation, so muss sie durch eine projective Transformation in eine Curve übergeführt werden können, die bei einer der infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-8}{(8)} invariant bleibt. Demnach genügt es, wenn wir alle Curven von dieser letzteren Beschaffenheit angeben.

Bei den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-8}{(8)} bleiben zunächst invariant die jedesmaligen Bahncurven, die der Reihe nach durch die folgenden Gleichungen dargestellt werden:
\[
y = a \mathbin{.} x^c; \quad y = a \mathbin{.} e^x; \quad y - \frac{1}{2} x^2 = a; \quad x = a; \quad x = a,
\]
in denen $a$ eine willkürliche Constante bezeichnet. Allerdings muss hinzugefügt werden, dass zu den Bahncurven im ersten Falle auch noch die Gerade: $x = 0$ und in den vier ersten Fällen auch noch die unendlich ferne Gerade gehört. Jede Curve, die bei einer der infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-8}{(8)} invariant bleibt und die keine Bahncurve ist, muss nach Abschn. I, Theor. 15, S.~117 in der Weise invariant bleiben, dass jeder ihrer Punkte seine Lage behält. Dieser Fall tritt aber nur bei den infinitesimalen Transformationen $yq$ und $q$ ein, von denen die erste alle Punkte der Geraden $y = 0$, die zweite alle Punkte der unendlich fernen Geraden stehen lässt.

Nun kann man die Curve: $y - \frac{1}{2} x^2 = a$ stets durch eine projective Transformation in die Curve: $y = \frac{1}{2} x^2$ überführen, die zu den Curven von der Form: $y = a x^c$ gehört. Ferner kann man in den Gleichungen:
\[
y = a x^c; \quad y = a e^x
\]
\Folio{87}{Kapitel 5}{lie-III-contents}{\PrintNumber{87}{87}}die Constante $a$, wenn sie von Null verschieden ist, stets durch eine projective Transformation gleich $1$ machen, also können wir sagen:

\textit{Gestattet eine ebene Curve eine infinitesimale projective Transformation, so ist sie entweder eine gerade Linie oder sie kann durch projective Transformation auf eine der beiden Formen:}
\[
y = x^c; \quad y = e^x
\]
\textit{gebracht werden, wo der Parameter $c$ einen von $0$ und $1$ verschiedenen Werth besitzt.}

Es fragt sich jetzt, ob es Curven giebt, die mehr als eine infinitesimale projective Transformation gestatten.

Zunächst ist klar, dass jede Gerade genau sechs unabhängige infinitesimale projective Transformationen zulässt, denn wir können jede Gerade durch projective Transformation ins Unendliche verlegen, die unendlich ferne Gerade aber gestattet die sechs infinitesimalen Transformationen:
\[
p,\; q,\; xq,\; xp - yq,\; yp,\; xq + yq,
\]
welche die allgemeine lineare Gruppe erzeugen, dagegen keine von diesen sechs unabhängige infinitesimale projective Transformation.

Soll ferner die Curve: $y = x^c$ die infinitesimale projective Transformation:
\begin{gather*}
Xf = e_1 p + e_2 q + e_3 xp + e_4 yp + e_5 xq + e_6 yq + e_7 (x^2 p + xyq) + \\
+ e_8 (xyp + y^2 q)
\end{gather*}
gestatten, so ist nach Abschn. I, S. 109 nothwendig und hinreichend, dass der Ausdruck $X(y - x^c)$ bei der Substitution: $y = x^c$ identisch verschwindet, es müssen also die Constanten $e_1 \ldots e_8$ so beschaffen sein, dass die Gleichung:
\hypertarget{lie-tg-III-de-Kap-5-Eq-9}{}
\begin{equation}
\left\{\begin{gathered}
e_2 + e_5 x - c e_1 x^{c-1} + (e_6 - c e_3) x^c + (1 - c) e_7 x^{c+1} - \\
- c e_4 x^{2c-1} + (1 - c) e_8 x^{2c} = 0
\end{gathered}\right. \tag{9}
\end{equation}
für alle Werthe von $x$ identisch besteht. Da die Werthe $c = 0$ und $c = 1$ ausgeschlossen sind, so kommen in dieser Gleichung sieben Potenzen von $x$ vor, deren Exponenten folgendermassen lauten:
\hypertarget{lie-tg-III-de-Kap-5-Eq-9p}{}
\begin{equation}
0,\; 1,\; c - 1,\; c,\; c + 1,\; 2c - 1,\; 2c. \tag{9'}
\end{equation}
Im Allgemeinen sind diese Exponenten alle von einander verschieden, im Allgemeinen kann also die Gleichung \hyperlink{lie-tg-III-de-Kap-5-Eq-9}{(9)} nur dann bestehen, wenn $e_2,\allowbreak{} e_5,\allowbreak{} e_1,\allowbreak{} e_7,\allowbreak{} e_4,\allowbreak{} e_8$ verschwinden und $e_6 = c e_3$ ist, das heisst, wenn die infinitesimale Transformation $Xf$ die bekannte Form: $xp + cyq$ hat. Es giebt aber auch Werthe von $c$, für welche die sieben Exponenten (9') nicht mehr von einander verschieden sind; die
\Folio{88}{Kapitel 5}{lie-III-contents}{\PrintNumber{88}{88}}einzigen von $0$ und $1$ verschiedenen Werthe von $c$, für die dieser Fall eintritt, sind:
\[
c = 2, \quad c = \frac{1}{2}, \quad c = -1
\]
und zwar giebt es für diese Werthe von $c$ jedesmal unter den Exponenten (9') nur fünf von einander verschiedene, so dass die Gleichung \hyperlink{lie-tg-III-de-Kap-5-Eq-9}{(9)} nur fünf unabhängige Relationen zwischen $e_1 \ldots e_8$ liefert.

Hiermit ist bewiesen, dass es unter den Curven von der Form:
\[
y = x^c \range{c \neq 0, 1}
\]
nur drei giebt, die mehr als eine infinitesimale projective Transformation zulassen, es sind dies die drei Kegelschnitte:
\[
y = x^2, \quad y = x^{\frac{1}{2}}, \quad y = \frac{1}{x},
\]
von denen jeder gerade drei unabhängige infinitesimale projective Transformationen zulässt. Da übrigens die beiden letzten dieser Kegelschnitte durch die projectiven Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-7}{(7)} auf \mbox{\hyperlink{lie-tg-III-de-S-84}{S.~84}} in den ersten übergehen, so ist hiermit, wenn man das früher Gesagte berücksichtigt, zugleich der bekannte Satz bewiesen, dass jeder nicht ausgeartete Kegelschnitt durch projective Transformation in jeden andern übergehen kann.

In ganz ähnlicher Weise erkennt man, dass die Curve: $y = e^x$ keine andre infinitesimale projective Transformation zulässt als die schon bekannte: $p + yq$; die Rechnung braucht wohl nicht erst durchgeführt zu werden.

Demnach gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{5}{2} \textit{Gestattet eine Curve der Ebene mehr als eine infinitesimale projective Transformation dieser Ebene, so gestattet sie entweder sechs oder drei unabhängige infinitesimale Transformationen dieser Art; im ersten Falle ist sie eine Gerade, im zweiten ein nicht ausgearteter Kegelschnitt. Gestattet eine Curve blos eine infinitesimale projective Transformation, so kann ihre Gleichung durch projective Transformation entweder die Form: $y = x^c$ oder die Form: $y = e^x$ annehmen und zwar hat im ersten Falle die Constante $c$ einen von $0$, $\frac{1}{2}$, $1$, $2$ und $-1$ verschiedenen Werth.}

Die drei unabhängigen infinitesimalen projectiven Transformationen, die einen nicht ausgearteten Kegelschnitt invariant lassen, erzeugen selbstverständlich eine dreigliedrige projective Gruppe, die wir auch wohl kurz als die Gruppe des betreffenden Kegelschnitts bezeichnen. Da nun jeder nicht ausgeartete Kegelschnitt durch projective Transformation in jeden andern übergeführt werden kann, so gehören die Gruppen aller nicht ausgearteten Kegelschnitte einem und demselben
\Folio{89}{Kapitel 5}{lie-III-contents}{\PrintNumber{89}{89}}Typus an. Als Repräsentanten dieses Typus wählen wir die Gruppe des Kegelschnitts: $y - \frac{1}{2} x^2 = 0$, die folgendermassen lautet (vgl. \mbox{\hyperlink{lie-tg-III-de-S-76}{S.~76}}):
\hypertarget{lie-tg-III-de-Kap-5-Eq-10}{}
\begin{equation}
\boxed{p + xq,\; xp + 2yq,\; (x^2 - y)p + xyq}\,. \tag{10}
\end{equation}
Da jeder nicht ausgeartete Kegelschnitt mit sich dualistisch ist, ist es auch diese Gruppe.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{22}

Unter allen infinitesimalen projectiven Transformationen sind am einfachsten und zugleich für das Folgende am wichtigsten die, welche mit der infinitesimalen Translation: $q$ gleichberechtigt sind.

Die infinitesimale Translation: $q$ lässt alle Punkte der unendlich fernen Geraden sowie alle Geraden: $x = \mathrm{const.}$, also alle Geraden durch den unendlich fernen Punkt der $y$-Axe in Ruhe, sie ist überdies, wie man sich leicht überzeugt, die einzige infinitesimale projective Transformation, die das thut, sie ist mithin durch die bei ihr invarianten Punkte und Geraden vollständig definirt. Für die mit $q$ gleichberechtigten infinitesimalen projectiven Transformationen muss natürlich entsprechendes gelten: jede solche Transformation lässt alle Punkte einer bestimmten Geraden und alle Geraden durch einen bestimmten Punkt dieser Geraden in Ruhe, und sie ist durch diese invarianten Punkte und Geraden vollständig definirt. Erinnern wir uns daher des in Abschn. II auf S. 4 eingeführten Begriffs „Linienelement“ --- als Linienelement bezeichneten wir ja den Inbegriff eines Punktes und einer hindurchgehenden Geraden --- so können wir sagen:

\textit{Zu jeder infinitesimalen projectiven Transformation, die mit einer infinitesimalen Translation gleichberechtigt ist, gehört ein ganz bestimmtes Linienelement der Ebene und umgekehrt gehört zu jedem Linienelement der Ebene eine ganz bestimmte infinitesimale projective Transformation, die mit einer infinitesimalen Translation gleichberechtigt ist.}

Es giebt demnach im Ganzen $\infty^3$ infinitesimale projective Transformationen, die mit einer infinitesimalen Translation gleichberechtigt sind.

Um zu einer analytischen Darstellung dieser $\infty^3$ Transformationen zu gelangen, betrachten wir irgend ein Linienelement; sein Punkt möge durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-5-Eq-11}{}
\begin{equation}
cx - a = 0, \quad cy - b = 0 \tag{11}
\end{equation}
dargestellt sein, seine Gerade durch die Gleichung:
\hypertarget{lie-tg-III-de-Kap-5-Eq-12}{}
\begin{equation}
\lambda x + \mu y + \nu = 0. \tag{12}
\end{equation}
\Folio{90}{Kapitel 5}{lie-III-contents}{\PrintNumber{90}{90}}Zwischen den homogenen Parametern $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \lambda,\allowbreak{} \mu,\allowbreak{} \nu$ muss hier die Relation:
\hypertarget{lie-tg-III-de-Kap-5-Eq-13}{}
\begin{equation}
\lambda a + \mu b + \nu c = 0 \tag{13}
\end{equation}
bestehen, weil ja die Gerade des Linienelements durch seinen Punkt geht. Soll nun eine infinitesimale projective Transformation:
\hypertarget{lie-tg-III-de-Kap-5-Eq-14}{}
\begin{equation}
\left\{\begin{gathered}
e_1 p + e_2 q + e_3 xp + e_4 yp + e_5 xq + e_6 yq + e_7 (x^2 p + xyq) + \\
+ e_8 (xyp + y^2 q)
\end{gathered}\right. \tag{14}
\end{equation}
alle Punkte der Geraden (12) stehen lassen, so müssen die Coefficienten von $p$ und $q$ durch: $\lambda x + \mu y + \nu$ theilbar sein, die Transformation muss also die Form haben:
\[
(\lambda x + \mu y + \nu)\bigl((\alpha x + \beta)p + (\alpha y + \gamma)q\bigr),
\]
sollen ferner alle Geraden durch den Punkt (11) ihre Lage behalten, so müssen sich $\alpha : \beta : \gamma$ verhalten wie $c : -a : -b$, demnach lautet die allgemeinste infinitesimale projective Transformation, die mit einer Translation gleichberechtigt ist, folgendermassen:
\hypertarget{lie-tg-III-de-Kap-5-Eq-15}{}
\begin{equation}
(\lambda x + \mu y + \nu)\{(cx - a)p + (cy - b)q\}, \quad \lambda a + \mu b + \nu c = 0, \tag{15}
\end{equation}
sie hängt also von sechs homogenen Parametern ab, die durch die Relation zweiten Grades (13) verknüpft sind.

Vergleicht man den Ausdruck (15) mit der allgemeinen Form (14) einer infinitesimalen projectiven Transformation, so erhält man die Parameter $e_1 \ldots e_8$, die zu der allgemeinsten infinitesimalen Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)} gehören, als bilineare Functionen der sechs homogenen Parameter $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \lambda,\allowbreak{} \mu,\allowbreak{} \nu$ dargestellt:
\hypertarget{lie-tg-III-de-Kap-5-Eq-16}{}
\begin{equation}
\left\{\begin{gathered}
e_1 = -\nu a,\quad e_2 = -\nu b \\
e_3 = \nu c - \lambda a,\quad e_4 = -\mu a,\quad e_5 = -\lambda b,\quad e_6 = \nu c - \mu b \\
e_7 = \lambda c,\quad e_8 = \mu c \\
\lambda a + \mu b + \nu c = 0.
\end{gathered}\right. \tag{16}
\end{equation}
Schafft man endlich aus diesen Gleichungen die Parameter $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} a,\allowbreak{} b,\allowbreak{} c$ fort, so erhält man ein System von vier unabhängigen, homogenen, algebraischen Gleichungen:
\hypertarget{lie-tg-III-de-Kap-5-Eq-17}{}
\begin{equation}
\Omega_i\left(\frac{e_1}{e_8},\; \cdots \frac{e_7}{e_8}\right) = 0 \range{i = 1 \ldots 4} \tag{17}
\end{equation}
zwischen $e_1 \ldots e_8$ allein, das seinerseits ebenfalls den Inbegriff aller der infinitesimalen projectiven Transformationen definirt, die mit infinitesimalen Translationen gleichberechtigt sind.

Genau genommen ist es nicht möglich das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-5-Eq-16}{(16)} durch ein System von blos vier Gleichungen zwischen $e_1 \ldots e_8$ allein zu ersetzen, ebensowenig wie es zum Beispiel möglich ist eine Curve dritter Ordnung des gewöhnlichen Raumes durch blos zwei Gleichungen zweiten
\Folio{91}{Kapitel 5}{lie-III-contents}{\PrintNumber{91}{91}}Grades zwischen vier homogenen Coordinaten darzustellen. Denkt man sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-5-Eq-16}{(16)} nach den neun Grössen:
\[
\lambda a,\; \lambda b,\; \lambda c,\; \mu a,\; \mu b,\; \mu c,\; \nu a,\; \nu b,\; \nu c
\]
aufgelöst und schafft man dann $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} a,\allowbreak{} b,\allowbreak{} c$ fort, so erhält man die folgenden neun Gleichungen zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-5-Eq-18}{}
\begin{equation}
\left\{\begin{gathered}
\begin{alignedat}{2}
&3 e_1 e_5 - 2 e_2 e_3 + e_2 e_6 = 0, &\qquad &3 e_2 e_4 - 2 e_1 e_6 + e_1 e_3 = 0 \\
&9 e_1 e_7 - 2 e_3^2 - e_3 e_6 + e_6^2 = 0, &\qquad &9 e_2 e_8 + e_3^2 - e_3 e_6 - 2 e_6^2 = 0 \\
&3 e_1 e_8 - e_3 e_4 - e_4 e_6 = 0, &\qquad &3 e_2 e_7 - e_3 e_5 - e_5 e_6 = 0 \\
&3 e_4 e_7 - 2 e_3 e_8 + e_6 e_8 = 0, &\qquad &3 e_5 e_8 + e_3 e_7 - 2 e_6 e_7 = 0
\end{alignedat} \\
9 e_4 e_5 + 2 e_3^2 - 5 e_3 e_6 + 2 e_6^2 = 0,
\end{gathered}\right. \tag{18}
\end{equation}
unter denen sich allerdings nur vier von einander unabhängige befinden. Ob die Gleichungen \hyperlink{lie-tg-III-de-Kap-5-Eq-18}{(18)} in ihrer Gesammtheit das System der Gleichungen \hyperlink{lie-tg-III-de-Kap-5-Eq-16}{(16)} vollständig ersetzen, soll hier unerörtert bleiben.

Von grosser Wichtigkeit ist es, dass sich aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-5-Eq-16}{(16)} keine lineare homogene Relation zwischen $e_1 \ldots e_8$ allein ableiten lässt. Man überzeugt sich davon sehr leicht. Uebrigens kann man das auch daraus erkennen, dass es möglich ist, acht infinitesimale Transformationen von der Form (15) anzugeben, die von einander unabhängig sind. Solche infinitesimale Transformationen sind zum Beispiel:
\begin{gather*}
p,\; q,\; xq,\; yp,\; x^2 p + xyq,\; xyp + y^2 q, \\
(x + 1)^2 p + (x + 1)yq,\; x(y + 1)p + (y + 1)^2 q.
\end{gather*}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{23}

Nach Abschn. I, S. 211, Satz 6 lässt sich jede $(8 - m)$-gliedrige projective Gruppe der Ebene durch $m$ unabhängige lineare homogene Relationen:
\hypertarget{lie-tg-III-de-Kap-5-Eq-19}{}
\begin{equation}
\sum_{1}^{8}{}^{k} c_{ik} e_k = 0 \range{i = 1, 2 \ldots m} \tag{19}
\end{equation}
zwischen $e_1 \ldots e_8$ definiren; diese Relationen bestimmen die allgemeinste in der Gruppe enthaltene infinitesimale projective Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-14}{(14)}. Wünscht man nun zu wissen, ob es in der Gruppe infinitesimale Transformationen von der Form (15) giebt, so braucht man nur zu untersuchen, ob das bei Vereinigung von \hyperlink{lie-tg-III-de-Kap-5-Eq-19}{(19)} und (17) entstehende Gleichungensystem befriedigt werden kann, ohne dass $e_1 \ldots e_8$ sämmtlich verschwinden. Demnach ergiebt sich ohne Weiteres der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{5}{3} \textit{Hat eine projective Gruppe der Ebene fünf oder mehr Parameter, so enthält sie mindestens eine infinitesimale Transformation, die in}
\Folio{92}{Kapitel 5}{lie-III-contents}{\PrintNumber{92}{92}}\textit{der allgemeinen projectiven Gruppe der Ebene mit einer infinitesimalen Translation gleichberechtigt ist.}

Bei einer projectiven Gruppe mit weniger als fünf Parametern kann es dagegen sehr gut vorkommen, dass sie keine infinitesimale Transformation von der Form (15) enthält, zum Beispiel tritt dieser Fall bei der dreigliedrigen projectiven Gruppe (s. \mbox{\hyperlink{lie-tg-III-de-S-89}{S.~89}}):
\[
p + xq,\; xp + 2yq,\; (x^2 - y)p + xyq
\]
des Kegelschnitts: $y - \frac{1}{2} x^2 = 0$ ein.

Giebt es in einer projectiven Gruppe $g$ eine Anzahl infinitesimaler Transformationen von der Form (15), so muss der Inbegriff dieser infinitesimalen Transformationen bei allen Transformationen der Gruppe invariant bleiben, denn eine infinitesimale Transformation von der Form (15) muss bei jeder Transformation der Gruppe wieder in eine von der Form (15) übergehen. Denken wir uns daher zu jeder in $g$ enthaltenen infinitesimalen Transformation von der Form (15) das Linienelement gezeichnet, das nach \mbox{\hyperlink{lie-tg-III-de-S-89}{S.~89}} zu ihr gehört, so erhalten wir eine Figur von Linienelementen, die ebenfalls bei $g$ invariant bleibt. Hieraus ergiebt sich Folgendes:

Enthält die Gruppe $g$ blos eine Anzahl von isolirten infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)}, so lässt sie jedenfalls ein Linienelement in Ruhe.

Enthält $g$ $\infty^1$ verschiedene Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)}, so sind zwei Fälle zu unterscheiden, denn entweder bilden die zugehörigen $\infty^1$ Linienelemente eine Elementmannigfaltigkeit (s. Abschn. II, S. 14) oder sie thun das nicht. Im ersten Falle umhüllen die $\infty^1$ Linienelemente entweder eine bei $g$ invariante Curve oder einen invarianten Punkt. Im zweiten Falle bilden die Punkte der $\infty^1$ Linienelemente eine invariante Curve und ihre Geraden umhüllen eine invariante Curve oder einen invarianten Punkt.

Kommen in $g$ $\infty^2$ infinitesimale Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)} vor, so bestimmen die zugehörigen $\infty^2$ Linienelemente eine invariante Schaar von $\infty^1$ Elementmannigfaltigkeiten (s. Abschn. II, S. 31), also entweder eine invariante Schaar von $\infty^1$ Curven oder eine invariante Schaar von $\infty^1$ Punkten, das heisst eine invariante Curve.

Enthält endlich die Gruppe $g$ alle $\infty^3$ infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)}, so ist sie die allgemeine projective Gruppe selbst, denn, wie wir auf \mbox{\hyperlink{lie-tg-III-de-S-91}{S.~91}} gesehen haben, lassen sich acht unabhängige infinitesimale projective Transformationen angeben, welche die Form (15) besitzen. Dasselbe ergiebt sich übrigens auch aus dem Umstande, dass die infinitesimalen Transformationen:
\Folio{93}{Kapitel 5}{lie-III-contents}{\PrintNumber{93}{93}}\[
p, \; q, \; x^2 p + xyq, \; xyp + y^2 q,
\]
die der Schaar (15) angehören, durch paarweise Combination die Transformationen:
\begin{align*}
(p, \; x^2 p + xyq) &= 2xp + yq, & (q, \; x^2 p + xyq) &= xq \\
(p, \; xyp + y^2 p) &= yp, & (q, \; xyp + y^2 q) &= xp + 2yq.
\end{align*}
liefern.

Die entwickelten Betrachtungen erlauben uns, zunächst die grössten Untergruppen der allgemeinen projectiven Gruppe zu bestimmen und sodann einen allgemeinen Satz aufzustellen, der die Bestimmung aller projectiven Gruppen der Ebene wesentlich erleichtert.

Eine siebengliedrige projective Gruppe $g_7$ müsste nothwendig $\infty^2$ infinitesimale Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)} enthalten; die zu diesen Transformationen gehörigen $\infty^2$ Linienelemente würden also entweder eine bei $g_7$ invariante Schaar von $\infty^1$ Curven oder eine einzelne invariante Curve bestimmen. Der zweite Fall ist ausgeschlossen, da nach \mbox{\hyperlink{lie-tg-III-de-Kap-5-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-III-de-S-88}{S.~88}} keine Curve der Ebene mehr als sechs infinitesimale projective Transformationen zulässt. Im ersten Falle müsste jede Curve der Schaar eine sechsgliedrige projective Gruppe gestatten, die Schaar bestände mithin aus lauter Geraden, die eine bei $g_7$ invariante Curve oder einen invarianten Punkt umhüllten. Auch das ist unmöglich, \textit{demnach enthält die allgemeine projective Gruppe der Ebene überhaupt keine siebengliedrige Untergruppe.}

Eine sechsgliedrige projective Gruppe enthält entweder $\infty^2$ oder $\infty^1$, mindestens aber $\infty^1$ infinitesimale Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)}. Im ersten Falle bestimmen die zugehörigen $\infty^2$ Linienelemente entweder eine invariante Curve --- natürlich eine Gerade --- oder eine invariante Curvenschaar, die nothwendig aus Geraden bestehen und einen invarianten Punkt umhüllen muss. Im zweiten Falle ergiebt sich ebenso, dass entweder eine invariante Gerade oder ein invarianter Punkt vorhanden sein muss. \textit{Folglich besteht jede sechsgliedrige projective Gruppe der Ebene entweder aus den $\infty^6$ projectiven Transformationen, die eine bestimmte Gerade, oder aus den $\infty^6$, die einen bestimmten Punkt invariant lassen.}

Hat eine projective Gruppe der Ebene fünf Parameter, so enthält sie entweder nur eine endliche Anzahl von isolirten Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)} und lässt dann jedenfalls ein Linienelement in Ruhe, oder sie enthält $\infty^1$ oder $\infty^2$ Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-15}{(15)}. Genau wie vorhin sieht man dann ein, dass die Gruppe entweder einen Punkt oder eine Gerade invariant lässt.

\Folio{94}{Kapitel 5}{lie-III-contents}{\PrintNumber{94}{94}}
Eine projective Gruppe mit vier oder drei Parametern ist immer imprimitiv (s. \mbox{\hyperlink{lie-tg-III-de-S-34}{S.~34}}) und lässt daher eine Schaar von $\infty^1$ Curven invariant; die einzelnen Curven dieser Schaar gestatten jede mindestens zwei unabhängige infinitesimale Transformationen und sind daher entweder gerade Linien oder Kegelschnitte. Das invariante Umhüllungsgebilde der Schaar ist demzufolge entweder ein Punkt oder eine Gerade oder ein Kegelschnitt; ein Kegelschnitt kann es jedoch nur dann sein, wenn die Gruppe blos dreigliedrig ist.

Endlich lässt jede zwei- oder eingliedrige projective Gruppe der Ebene mindestens einen Punkt und eine hindurchgehende Gerade invariant; bei den eingliedrigen folgt das aus Abschn. I, S. 585, Satz~2; bei den zweigliedrigen aus dem Satze~4, S.~589 ebenda, denn jede zweigliedrige projective Gruppe enthält zwei unabhängige infinitesimale Transformationen: $X_1 f$ und $X_2 f$, die in der Beziehung:
\[
(X_1 X_2) = \varepsilon \mathbin{.} X_1 f
\]
stehen, sie hat also die besondere Zusammensetzung, von der in dem zuletzt angeführten Satze gesprochen wird.

Fassen wir jetzt alles Gesagte zusammen, so erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{7} \gesperrt{\textit{Jede Untergruppe der allgemeinen projectiven Gruppe der Ebene lässt entweder einen Punkt oder eine Gerade invariant, oder sie ist die dreigliedrige projective Gruppe eines nicht ausgearteten Kegelschnitts.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{24}

Durch die Untersuchungen des vorigen Paragraphen ist die Bestimmung aller projectiven Gruppen der Ebene wesentlich vereinfacht, denn es handelt sich jetzt nur noch darum, alle projectiven Gruppen der Ebene zu finden, die jedenfalls entweder eine Gerade oder einen Punkt invariant lassen; ausser diesen giebt es ja nur noch zwei Arten von projectiven Gruppen, nämlich erstens die allgemeine projective Gruppe selbst und zweitens den Typus, dessen Repräsentant die dreigliedrige projective Gruppe irgend eines nicht ausgearteten Kegelschnitts ist.

Wir suchen zunächst alle projectiven Gruppen der Ebene, die eine Gerade, aber keinen darauf gelegenen Punkt invariant lassen. Aus diesen Gruppen finden wir dann durch dualistische Transformation alle die, welche einen Punkt, aber keine hindurchgehende Gerade invariant lassen. Ist beides ausgeführt, so brauchen wir nur noch alle projectiven Gruppen zu bestimmen, bei denen ein Punkt und eine hindurchgehende Gerade, mit andern Worten ein Linienelement invariant bleibt.

\Folio{95}{Kapitel 5}{lie-III-contents}{\PrintNumber{95}{95}}
Lässt eine projective Gruppe eine Gerade invariant, so denken wir uns diese Gerade ins Unendliche verlegt und erhalten eine Untergruppe der allgemeinen linearen Gruppe:
\[
\text{[1]} \quad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq} \;.
\]

Nach dem vorhin aufgestellten Programm haben wir daher jetzt alle linearen Gruppen aufzusuchen, bei denen kein Punkt der unendlich fernen Geraden in Ruhe bleibt, oder was auf dasselbe hinauskommt, alle linearen Gruppen, bei denen die Punkte der unendlich fernen Geraden dreigliedrig transformirt werden, denn würden die Punkte dieser Geraden zwei- oder wenigergliedrig transformirt, so bliebe nach \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}} mindestens einer von ihnen invariant. Alle Gruppen von der verlangten Beschaffenheit können wir aber auf Grund von Abschn. I, S. 572---574 sofort hinschreiben; es giebt ihrer blos vier Arten und zwar sind das erstens die allgemeine lineare Gruppe [1] selbst, zweitens ihre fünfgliedrige invariante Untergruppe:
\[
\text{[2]} \quad \boxed{p, \; q, \; xq, \; xp - yq, \; yp}
\]
und ausserdem alle Untergruppen von [1], die innerhalb [1] mit einer der beiden Gruppen:
\[
\text{[3]} \quad \boxed{xp, \; yp, \; xq, \; yq} \qquad \text{[4]} \quad \boxed{xq, \; xp - yq, \; yp}
\]
gleichberechtigt sind.

Da von den Gruppen [1] \ldots\ [4] offenbar keine zwei innerhalb der allgemeinen projectiven Gruppe gleichberechtigt sind, so werden durch sie auch vier verschiedene Typen von projectiven Gruppen repräsentirt. Jede projective Gruppe, die eine Gerade, aber keinen darauf gelegenen Punkt invariant lässt, ist innerhalb der allgemeinen projectiven Gruppe mit einer der Gruppen [1] \ldots\ [4] gleichberechtigt.

Wir sind übrigens nunmehr auch im Stande anzugeben, was für Typen von primitiven projectiven Gruppen es in der Ebene giebt. Nach \mbox{\hyperlink{lie-tg-III-de-Thm-7}{Theorem~7}}, \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}} lässt nämlich jede projective Gruppe der Ebene, wenn sie nicht mit der allgemeinen projectiven Gruppe zusammenfällt, entweder eine Gerade oder einen Punkt invariant, oder sie ist die dreigliedrige projective Gruppe eines Kegelschnitts. Nun ist jede dreigliedrige Gruppe der Ebene sicher imprimitiv, ebenso ist jede projective Gruppe, die einen Punkt invariant lässt, imprimitiv, primitiv können daher ausser der allgemeinen projectiven nur solche projective Gruppen sein, die eine Gerade, aber keinen Punkt invariant lassen.
\Folio{96}{Kapitel 5}{lie-III-contents}{\PrintNumber{96}{96}}Die beiden einzigen Gruppen von dieser Beschaffenheit sind [1] und [2] und die sind nach \mbox{\hyperlink{lie-tg-III-de-Thm-5}{Theorem~5}}, \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}} auch wirklich primitiv, also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{8} \gesperrt{\textit{Ist eine Untergruppe der allgemeinen projectiven Gruppe der Ebene primitiv, so ist sie innerhalb dieser Gruppe entweder mit der allgemeinen linearen:}}
\[
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq
\]
\gesperrt{\textit{oder mit der speciellen linearen:}}
\[
p, \; q, \; xq, \; xp - yq, \; yp
\]
\gesperrt{\textit{gleichberechtigt.}}

Jetzt müssen wir zu [1] \ldots\ [4] die dualistischen Gruppen aufstellen, dabei brauchen wir aber nur die Gruppen [1] und [2] zu berücksichtigen, denn [3] und [4] liefern bei Ausführung einer dualistischen Transformation keine Repräsentanten neuer Typen, sie sind nämlich beide mit sich selbst dualistisch; es folgt das daraus, dass diese beiden Gruppen ausser der unendlich fernen Geraden auch noch den im Endlichen gelegenen Punkt: $x = y = 0$ invariant lassen, man erkennt es aber auch sofort durch Anwendung der dualistischen Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-2}{(2)}, \mbox{\hyperlink{lie-tg-III-de-S-80}{S.~80}}. Die Gruppen nun, die mit [1] und [2] dualistisch sind, lassen jede einen Punkt invariant. Wählen wir als invarianten Punkt den unendlich fernen Punkt der $y$-Axe und berücksichtigen wir, dass mit diesem Punkte zugleich die Geradenschaar: $x = \mathrm{const.}$ invariant bleibt, so erhalten wir die zu [1] dualistische Gruppe in der Form:
\[
\text{[5]} \quad \boxed{p, \; q, \; xq, \; xp, \; yq, \; x^2 p + xyq} \;;
\]
die zu [2] dualistische wird die fünfgliedrige invariante Untergruppe von [5], nämlich:
\[
\text{[6]} \quad \boxed{p, \; q, \; xq, \; 2xp + yq, \; x^2 p + xyq} \;.
\]

Damit sind alle projectiven Gruppen gefunden, die einen Punkt, aber keine hindurchgehende Gerade invariant lassen; jede solche Gruppe ist innerhalb der allgemeinen projectiven Gruppe mit einer der Gruppen: [5], [6], [3], [4] gleichberechtigt.

Nunmehr sind blos noch die projectiven Gruppen zu bestimmen, die ein Linienelement invariant lassen. Wir denken uns natürlich die Gerade dieses Linienelements ins Unendliche und seinen Punkt in den unendlich fernen Punkt der $y$-Axe verlegt, so dass unsre Aufgabe darauf hinauskommt, alle Untergruppen der fünfgliedrigen Gruppe:
\[
\text{[7]} \quad \boxed{p, \; q, \; xq, \; xp, \; yq}
\]
\Folio{97}{Kapitel 5}{lie-III-contents}{\PrintNumber{97}{97}}aufzusuchen. Diese Gruppe ist augenscheinlich mit sich dualistisch, denn sie ist ja die allgemeinste projective Gruppe, die ein bestimmtes Linienelement invariant lässt. Wir wollen sie kurz die $G_5$ nennen.

Die Untergruppen der $G_5$ bestimmen wir in der Weise, dass wir jede solche Untergruppe durch eine geeignete endliche Transformation:
\hypertarget{lie-tg-III-de-Kap-5-Eq-20}{}
\begin{equation}\tag{20}
x_1 = \lambda x + \mu, \quad y_1 = \nu x + \mu y + \varrho
\end{equation}
der $G_5$ auf eine einfache Normalform bringen und dabei für alle Untergruppen, die innerhalb der $G_5$ mit einander gleichberechtigt sind, stets nur eine Normalform aufstellen. Ist das geschehen, so müssen wir noch feststellen, ob es unter den gefundenen Gruppen solche giebt, die, obwohl sie innerhalb der $G_5$ nicht gleichberechtigt sind, es doch innerhalb der allgemeinen projectiven Gruppe sind. Von zwei oder mehreren innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigten Gruppen ist natürlich jedesmal nur eine beizubehalten. Haben wir so alle überflüssigen Gruppen beseitigt, so sind wir sicher, für jeden Typus solcher projectiver Gruppen, die ein Linienelement invariant lassen, einen aber auch nur einen Repräsentanten zu haben.

Was nun die Untergruppen der $G_5$ anlangt, so müssen wir drei Fälle unterscheiden; eine solche Untergruppe kann nämlich die Geraden: $x = \mathrm{const.}$ entweder nullgliedrig oder eingliedrig oder zweigliedrig transformiren. In \mbox{\hyperlink{lie-tg-III-de-Par-25}{§~25}} behandeln wir diese Fälle der Reihe nach.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{25}

\begin{center}
\gesperrt{I) Die Geraden: $x = \mathrm{const.}$ werden nullgliedrig transformirt.}
\end{center}

Die allgemeinste Untergruppe von dieser Beschaffenheit ist die in der $G_5$ invariante $G_3$:
\[
\text{[8]} \quad \boxed{q, \; xq, \; yq}
\]
jede andre hierher gehörige Gruppe ist in dieser $G_3$ enthalten.

Wenn eine \textit{zweigliedrige} Untergruppe der $G_3$ die Transformation $q$ enthält, hat sie die Form:
\[
q, \; (\gamma x + \delta y) q.
\]
Verschwindet hier $\delta$ nicht, so führen wir $\gamma x + \delta y$ als neues $y$ ein; wir erhalten somit die beiden Normalformen:
\[
\text{[9]} \quad \boxed{q, \; xq} \qquad \text{[10]} \quad \boxed{q, \; yq} \;.
\]

Jede zweigliedrige Untergruppe der $G_3$, in der $q$ nicht vorkommt, hat die Gestalt:
\Folio{98}{Kapitel 5}{lie-III-contents}{\PrintNumber{98}{98}}\[
(x + \alpha) q, \; (y + \beta) q
\]
oder bei geeigneter Wahl von $x$ und $y$:
\[
\text{[11]} \quad \boxed{xq, \; yq} \;.
\]

Eine \textit{eingliedrige} Untergruppe: $(\gamma x + \delta y + \varepsilon) q$ der $G_3$ lässt sich stets auf eine der drei Formen:
\[
\text{[12]} \quad \boxed{q} \qquad \boxed{xq} \qquad \boxed{yq}
\]
bringen, wie wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-81}{S.~81}} f. gesehen haben.

\begin{center}
\gesperrt{II) Die Geraden: $x = \mathrm{const.}$ werden eingliedrig transformirt.}
\end{center}

Jede hierher gehörige $r$-gliedrige Untergruppe der $G_5$ enthält, wenn $r > 1$ ist, eine $(r - 1)$-gliedrige Untergruppe, welche die Geraden: $x = \mathrm{const.}$ nullgliedrig transformirt und welche daher auf eine der unter I) gefundenen Formen gebracht werden kann. Wir haben demnach zu jeder von den Gruppen [8] \ldots\ [12] in allgemeinster Weise eine infinitesimale Transformation:
\[
(\alpha x + \beta) p + (\gamma x + \delta y + \varepsilon) q
\]
hinzuzufügen, \textit{in der $\alpha$ und $\beta$ nicht beide verschwinden,} haben die Constanten $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \varepsilon$ in jedem einzelnen Falle so zu bestimmen, dass eine Gruppe entsteht und sodann die gefundenen Gruppen durch geeignete Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-20}{(20)} auf Normalformen zu bringen.

Wir finden zunächst \textit{viergliedrige} Gruppen von der Form:
\[
q, \; xq, \; yq, \; (\alpha x + \beta) p.
\]
Ist hier $\alpha$ nicht gleich Null, so führen wir $\alpha x + \beta$ als neues $x$ ein, mithin ergeben sich im Ganzen zwei Gruppenformen:
\[
\text{[13]} \quad \boxed{q, \; xq, \; yq, \; p} \qquad \text{[14]} \quad \boxed{q, \; xq, \; yq, \; xp} \;.
\]

Jetzt zu den \textit{dreigliedrigen} Gruppen:
\[
q, \; xq, \; (\alpha x + \beta) p + \delta yq.
\]
Verschwindet $\alpha$, nicht aber $\delta$, so führen wir $\frac{\delta x}{\beta}$ als neues $x$ ein; wir bekommen daher, wenn $\alpha$ gleich Null ist, die beiden Gruppen:
\[
\text{[15]} \quad \boxed{q, \; xq, \; p} \qquad \text{[16]} \quad \boxed{q, \; xq, \; p + yq} \;.
\]
Ist dagegen $\alpha \neq 0$, so können wir $\beta$ gleich Null machen; das liefert die Gruppe:
\[
\text{[17]} \quad \boxed{q, \; xq, \; xp + cyq} \;.
\]
\Folio{99}{Kapitel 5}{lie-III-contents}{\PrintNumber{99}{99}}Der darin vorkommende willkürliche Parameter $c$ lässt sich durch die endlichen Transformationen \hyperlink{lie-tg-III-de-Kap-5-Eq-20}{(20)} der $G_5$ nicht fortschaffen.

Bei den dreigliedrigen Gruppen von der Form:
\[
q, \; yq, \; (\alpha x + \beta) p + \gamma x q
\]
zeigt die Relation:
\[
(yq, \; (\alpha x + \beta) p + \gamma x q) = -\gamma x q,
\]
dass $\gamma$ verschwindet, also finden wir in der bekannten Weise die beiden Normalformen:
\[
\text{[18]} \quad \boxed{q, \; yq, \; p} \qquad \text{[19]} \quad \boxed{q, \; yq, \; xp} \;.
\]
Endlich kommen wir zu den Gruppen:
\[
xq, \; yq, \; (\alpha x + \beta) p + \varepsilon q.
\]
Hier ergiebt sich aus den Relationen:
\[
((\alpha x + \beta) p + \varepsilon q, \; yq) = \varepsilon q, \quad ((\alpha x + \beta) p + \varepsilon q, \; xq) = (\alpha x + \beta) q,
\]
dass $\varepsilon = \beta = 0$ sein muss, es bleibt daher nur die Gruppe:
\[
\text{[20]} \quad \boxed{xq, \; yq, \; xp} \;.
\]

Wir wenden uns zu den \textit{zweigliedrigen} Untergruppen unsrer $G_5$, bei denen die Geraden $x = \mathrm{const.}$ eingliedrig transformirt werden.

In den Gruppen:
\[
q, \; (\alpha x + \beta) p + (\gamma x + \delta y) q
\]
können wir $\beta$ stets gleich Null machen, wenn $\alpha$ nicht verschwindet, wir haben daher zwei Hauptformen zu unterscheiden:
\hypertarget{lie-tg-III-de-Kap-5-Eq-21}{}
\begin{equation}\tag{21}
q, \; p + (\gamma x + \delta y) q; \quad q, \; xp + (\gamma x + \delta y) q.
\end{equation}
Wird: $\lambda x + \mu y$ als neues $y$ eingeführt, so erhalten wir im ersten Falle:
\[
q, \; p + \{(\mu\gamma - \lambda\delta) x + \delta y + \lambda\} q.
\]
Ist hier $\delta \neq 0$, so machen wir $\mu\gamma - \lambda\delta = 0$ und führen ausserdem noch $\delta x$ als neues $x$ ein, das giebt die Gruppe:
\[
\text{[21]} \quad \boxed{q, \; p + yq} \;.
\]
Verschwindet $\delta$, aber $\gamma$ nicht, so machen wir $\mu\gamma = 1$; es kommen demnach noch die beiden Gruppen hinzu:
\[
\text{[22]} \quad \boxed{q, \; p + xq} \qquad \text{[23]} \quad \boxed{q, \; p} \;.
\]
Im zweiten der beiden Fälle (21) ergiebt sich bei der vorhin angewendeten Variabelnänderung:
\[
q, \; xp + \{(\mu\gamma - \lambda\delta + \lambda) x + \delta y\} q.
\]
\Folio{100}{Kapitel 5}{lie-III-contents}{\PrintNumber{100}{100}}Hat daher $\delta$ einen von 1 verschiedenen Werth, so machen wir: $\lambda(\delta - 1) = \mu\gamma$. Ist $\delta = 1$ und $\gamma \neq 0$, so machen wir $\mu\gamma = 1$; endlich kann auch noch der Fall: $\delta = 1,\allowbreak{} \gamma = 0$ eintreten. Also bekommen wir zwei Gruppenformen:
\[
\text{[24]} \quad \boxed{q, \; xp + cyq} \qquad \text{[25]} \quad \boxed{q, \; xp + (x + y) q}
\]
wo nunmehr der Parameter $c$ auch den Werth 1 annehmen kann. Dieser Parameter kann übrigens durch Transformationen von der Form (20) nicht beseitigt werden.

Bei den zweigliedrigen Gruppen von der Form:
\[
xq, \; (\alpha x + \beta) p + (\delta y + \varepsilon) q
\]
erhalten wir durch Combination: $(\delta - \alpha) xq - \beta q$, also verschwindet $\beta$ und $\alpha$ darf gleich 1 gesetzt werden. Ist $\delta \neq 0$, so führen wir $\delta y + \varepsilon$ als neues $y$ ein, ist dagegen $\delta = 0$, so machen wir $\varepsilon = 1$, wenn es nicht verschwindet. Es ergeben sich also die zwei Gruppenformen:
\[
\text{[26]} \quad \boxed{xq, \; xp + cyq} \qquad \text{[27]} \quad \boxed{xq, \; xp + q} \;.
\]

Endlich bleiben noch die zweigliedrigen Gruppen:
\[
yq, \; (\alpha x + \beta) p + (\gamma x + \varepsilon) q
\]
zu behandeln. Durch Combination ergiebt sich hier: $(\gamma x + \varepsilon) q$, also verschwinden $\gamma$ und $\varepsilon$ beide und wir finden in bekannter Weise die Gruppen:
\[
\text{[28]} \quad \boxed{yq, \; p} \qquad \text{[29]} \quad \boxed{yq, \; xp} \;.
\]

Die \textit{eingliedrigen} Gruppen:
\[
(\alpha x + \beta) p + (\gamma x + \delta y + \varepsilon) q,
\]
welche die Geraden: $x = \mathrm{const.}$ eingliedrig transformiren, können nach \mbox{\hyperlink{lie-tg-III-de-S-82}{S.~82}}~f. stets eine der sechs Formen:
\[
\text{[30]} \quad \left\{
\begin{array}{c@{\qquad}c@{\qquad}c}
\boxed{p} & \boxed{p + yq} & \boxed{p + xq} \\[4pt]
\boxed{xp + q} & \boxed{xp + (x + y) q} & \boxed{xp + cyq}
\end{array}
\right.
\]
erhalten, von denen keine zwei innerhalb der $G_5$ gleichberechtigt sind.

\begin{center}
\gesperrt{III) Die Geraden: $x = \mathrm{const.}$ werden zweigliedrig transformirt.}
\end{center}

Jede hierher gehörige $r$-gliedrige Untergruppe $g$ der $G_5$ enthält zwei unabhängige infinitesimale Transformationen von der Form:
\Folio{101}{Kapitel 5}{lie-III-contents}{\PrintNumber{101}{101}}\[
p + (\gamma x + \delta y + \varepsilon) q, \quad xp + (\gamma' x + \delta' y + \varepsilon') q.
\]
Es liegt daher auf der Hand, dass die Transformation:
\hypertarget{lie-tg-III-de-Kap-5-Eq-22}{}
\begin{equation}\tag{22}
p + (\gamma x + \delta y + \varepsilon) q
\end{equation}
zusammen mit den in $g$ enthaltenen infinitesimalen Transformationen von der Form: $(\gamma'' x + \delta'' y + \varepsilon'') q$ eine $(r - 1)$-gliedrige invariante Untergruppe von $g$ erzeugt, bei der $x$ eingliedrig transformirt wird. Wir brauchen daher von den unter II) bestimmten Gruppen nur die auszuwählen, die eine Transformation von der Form (22) enthalten und müssen dann zu jeder solchen Gruppe in allgemeinster Weise eine Transformation:
\[
xp + (\gamma' x + \delta' y + \varepsilon') q
\]
so hinzuzufügen, dass wieder eine Gruppe entsteht.

Ausser der $G_5$ selbst erhalten wir so zunächst aus der Gruppe [15] die \textit{viergliedrige}:
\[
\text{[31]} \quad \boxed{q, \; xq, \; p, \; xp + cyq}
\]
aus der der Parameter $c$ nicht fortgeschafft werden kann.

Eine viergliedrige Gruppe von der Form:
\[
q, \; xq, \; p + yq, \; xp + \delta yq
\]
giebt es nicht, denn die müsste auch noch die infinitesimale Transformation:
\[
(p + yq, \; xp + \delta yq) = p
\]
enthalten, was nicht angeht. Auf diesen Widerspruch würden wir im Folgenden überall stossen, wenn die Transformation: $p + yq$ auftritt, ohne dass $p$ und $yq$ einzeln vorhanden sind. Demnach brauchen wir die Gruppe [21] und die zweite der Gruppen [30] gar nicht zu berücksichtigen.

Die Gruppe [18] liefert uns viergliedrige Gruppen von der Form:
\[
q, \; yq, \; p, \; xp + \gamma xq,
\]
weil sich aber durch Combination ergiebt:
\[
(yq, \; xp + \gamma xq) = -\gamma xq,
\]
so verschwindet $\gamma$ und es bleibt nur die Gruppe:
\[
\text{[32]} \quad \boxed{q, \; yq, \; p, \; xp} \;.
\]

Zu \textit{dreigliedrigen} Gruppen führen die Gruppen [22], [23] und [28]. Im ersten Falle erhalten wir Gruppen von der Form:
\[
q, \; p + xq, \; xp + (\gamma x + \delta y) q,
\]
durch Combination der beiden letzten Transformationen ergiebt sich aber:
\Folio{102}{Kapitel 5}{lie-III-contents}{\PrintNumber{102}{102}}\[
p + \gamma q + (\delta - 1) xq,
\]
also muss $\delta$ den Werth 2 haben. Führen wir noch $y + \gamma x$ als neues $y$ ein, so bekommen wir:
\[
\text{[33]} \quad \boxed{q, \; p + xq, \; xp + 2yq} \;.
\]
Im zweiten Falle haben wir es mit Gruppen zu thun von der Form:
\[
q, \; p, \; xp + (\gamma x + \delta y) q;
\]
indem wir hier $\lambda x + \mu y$ als neues $y$ einführen, erkennen wir wie auf \mbox{\hyperlink{lie-tg-III-de-S-99}{S.~99}}~f., dass sich diese Gruppen auf die beiden Formen:
\[
\text{[34]} \quad \boxed{q, \; p, \; xp + cyq} \qquad \text{[35]} \quad \boxed{q, \; p, \; xp + (x + y) q}
\]
zurückführen lassen. Im dritten Falle, bei den Gruppen von der Form:
\[
yq, \; p, \; xp + (\gamma x + \varepsilon) q
\]
ergiebt sich durch Combination der ersten Transformation mit der letzten: $(\gamma x + \varepsilon) q$, also müssen $\gamma$ und $\varepsilon$ beide verschwinden und es bleibt nur die Gruppe:
\[
\text{[36]} \quad \boxed{yq, \; p, \; xp} \;.
\]

Noch sind alle \textit{zweigliedrigen} Untergruppen der $G_5$ zu bestimmen, die $x$ zweigliedrig transformiren.

Hier kommen nur die beiden Möglichkeiten:
\[
p, \; xp + (\gamma x + \delta y + \varepsilon) q; \quad p + xq, \; xp + (\gamma x + \delta y + \varepsilon) q
\]
in Betracht. Im ersten Falle ergiebt sich durch Combination, dass $\gamma$ verschwinden muss; ist $\delta$ von Null verschieden, so kann $\varepsilon$ gleich Null gemacht werden; ist endlich $\delta = 0$, aber $\varepsilon \neq 0$, so kann $\varepsilon$ gleich 1 gemacht werden. Im zweiten Falle ergiebt sich durch Combination:
\[
p + \{(\delta - 1) x + \gamma\} q,
\]
also muss $\delta = 2$ sein und $\gamma$ verschwinden; $\varepsilon$ wird gleich Null, wenn man $y + \frac{1}{2}\varepsilon$ als neues $y$ einführt. Wir erhalten demnach nur drei zweigliedrige Gruppen:
\begin{gather*}
\text{[37]} \quad \boxed{p, \; xp + cyq} \qquad \text{[38]} \quad \boxed{p, \; xp + q} \\
\text{[39]} \quad \boxed{p + xq, \; xp + 2yq} \;.
\end{gather*}

Hiermit sind alle Untergruppen der $G_5$ gefunden, das heisst jede Untergruppe der $G_5$ ist innerhalb der $G_5$ mit einer der Gruppen [8] \ldots\ [39] gleichberechtigt. Dagegen giebt es unter diesen Gruppen keine solchen, die mit einander innerhalb der $G_5$ gleichberechtigt
\Folio{103}{Kapitel 5}{lie-III-contents}{\PrintNumber{103}{103}}wären. Denn dass von den Gruppen unter I) keine mit einer der Gruppen unter II) oder III) gleichberechtigt sein kann, ist an und für sich klar, dass andrerseits in keiner der Abtheilungen I), II), III) zwei mit einander innerhalb der $G_5$ gleichberechtigte vorhanden sind, sieht man in jedem einzelnen Falle sehr leicht ein.

Es bleibt uns jetzt noch zweierlei zu thun. Erstens müssen wir untersuchen, welche von den Gruppen [8] \ldots\ [39] innerhalb der allgemeinen projectiven Gruppe gleichberechtigt sind und zweitens müssen wir feststellen, welche unter diesen Gruppen mit einander dualistisch sind. Der Erledigung dieser beiden Aufgaben ist der nächste Paragraph gewidmet. Dabei brauchen wir natürlich die eingliedrigen Gruppen nicht noch einmal zu behandeln.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{26}

Die $G_5$:
\[
p, \; q, \; xq, \; xp, \; yq
\]
ist die grösste projective Gruppe, bei der ein gewisses Linienelement invariant bleibt, nämlich das Linienelement $L$, das aus der unendlich fernen Geraden und dem unendlich fernen Punkte der $y$-Axe besteht. Sollen daher zwei Untergruppen $g_1$ und $g_2$ der $G_5$, die innerhalb der $G_5$ nicht gleichberechtigt sind, es doch innerhalb der allgemeinen projectiven Gruppe sein, so müssen sie durch eine projective Transformation mit einander ähnlich sein, bei der das Linienelement $L$ nicht invariant bleibt; dieser Fall kann aber nur dann eintreten, wenn jede der beiden Gruppen $g_1$ und $g_2$ ausser dem Linienelemente $L$ mindestens noch ein andres Linienelement invariant lässt. Hieraus ergiebt sich, wie man zu verfahren hat, um festzustellen, welche unter den Gruppen [8] \ldots\ [39] innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt sind.

Ist $g$ irgend eine der Gruppen [8] \ldots\ [39], so bestimme man alle Punkte und alle Geraden, die bei $g$ invariant bleiben, dann kann man sofort auch alle bei $g$ invarianten Linienelemente: $L_1, L_2 \ldots$ angeben. Man bestimme ferner für jedes dieser Linienelemente eine solche projective Transformation, bei der es in das oben besprochene Linienelement $L$ übergeht, und führe die erhaltenen projectiven Transformationen auf die Gruppe $g$ aus. Auf diese Weise erhält man eine Anzahl Untergruppen: $g_1, g_2, \ldots$ der $G_5$, die alle innerhalb der allgemeinen projectiven Gruppe mit $g$ gleichberechtigt sind. Sucht man nun endlich diejenigen unter den Gruppen [8] \ldots\ [39] auf, die innerhalb der $G_5$ mit einer der Gruppen $g_1, g_2 \ldots$ gleichberechtigt sind, so erhält man zugleich alle in der Reihe [8] \ldots\ [39] enthaltenen
\Folio{104}{Kapitel 5}{lie-III-contents}{\PrintNumber{104}{104}}Gruppen, die innerhalb der allgemeinen projectiven Gruppe mit $g$ gleichberechtigt sind.

Unter den Gruppen [8] \ldots\ [39] giebt es eine Anzahl, die kein andres Linienelement als das oben besprochene $L$ invariant lassen. Es sind das von einer eingliedrigen abgesehen die folgenden:
\[
\text{[13]}, \; \text{[15]}, \; \text{[16]}, \; \text{[22]}, \; \text{[31]}, \; \text{[33]}, \; \text{[35]}, \; \text{[39]}.
\]
Von diesen Gruppen ist augenscheinlich keine innerhalb der allgemeinen projectiven Gruppe mit einer der übrigen Gruppen [8] \ldots\ [39] gleichberechtigt.

Nunmehr müssten wir eigentlich die andern Gruppen alle der Reihe nach durchgehen und für jede einzelne die oben angedeutete Untersuchung ausführen; da aber das zu viel Raum beanspruchen würde, wollen wir für die noch übrigen Gruppen nur die Ergebnisse der betreffenden Untersuchungen zusammenstellen.

Von den Gruppen: [8], [9], [14], [23], [29], [32] ist keine innerhalb der allgemeinen projectiven Gruppe mit einer andern der Gruppen: [8] \ldots\ [39] gleichberechtigt.

Jede der Gruppen: [10], [11], [24], [26], [28], [37] ist mit einer von den $\infty^1$ Gruppen:
\[
\text{[40]} \quad \boxed{q, \; axp + cyq}
\]
gleichberechtigt, dagegen giebt es unter den Gruppen [40] keine zwei, die innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt sind.

Nimmt man zu den Gruppen [17] noch die Gruppe [8] hinzu, so erhält man die folgende Schaar von $\infty^1$ Gruppen:
\[
\text{[41]} \quad \boxed{q, \; xq, \; axp + cyq} \;.
\]
Diese Gruppen sind aber paarweise mit einander gleichberechtigt, denn durch Ausführung der projectiven Transformation:
\[
x_1 = \frac{1}{x}, \quad y_1 = \frac{y}{x}
\]
erhält man aus (41) die Gruppe:
\[
q_1, \; x_1 q_1, \; a x_1 p_1 + (a - c) y_1 q_1.
\]

Aehnliches gilt von der Schaar der $\infty^1$ Gruppen:
\[
\text{[42]} \quad \boxed{q, \; p, \; axp + cyq} \;,
\]
die man durch Hinzunahme der Gruppe [18] zu den Gruppen [34] erhält: auch die Gruppen [42] ordnen sich in $\infty^1$ Paare von \Folio{105}{Kapitel 5}{lie-III-contents}{\PrintNumber{105}{105}}gleichberechtigten Gruppen; man sieht das, wenn man in [42] die Veränderlichen $x$ und $y$ mit einander vertauscht.

Die Gruppe [19] ist innerhalb der allgemeinen projectiven Gruppe mit den beiden Gruppen [20] und [36] gleichberechtigt, ebenso die Gruppe [21] mit [38], und [25] mit [27].

Jetzt wissen wir ganz genau, welche unter den Gruppen [8] $\ldots$ [39] dieselben Typen von projectiven Gruppen repräsentiren, wir sind daher im Stande, für jeden Typus von solchen projectiven Gruppen, die ein Linienelement invariant lassen, einen aber auch nur einen Repräsentanten anzugeben. Uebrig bleibt nur noch eins: wir müssen noch feststellen, welche unter den gefundenen Gruppen durch dualistische Transformation in einander übergeführt werden können.

Zu diesem Zwecke ist es wünschenswerth eine dualistische Transformation zu besitzen, bei der die Gruppe [7] in sich übergeht oder, was auf dasselbe hinauskommt, eine dualistische Transformation, bei der das auf \mbox{\hyperlink{lie-tg-III-de-S-103}{S.~103}} definirte Linienelement $L$ invariant bleibt. Eine solche dualistische Transformation ist aber durch die Gleichung:
\[
y + y_1 - xx_1 = 0
\]
definirt, denn bei dieser Transformation geht jeder Punkt in seine Polare in Bezug auf den Kegelschnitt: $y - \frac{1}{2}x^2 = 0$ über und jede Gerade in ihren Pol in Bezug auf diesen Kegelschnitt; das Linienelement $L$ bleibt daher wirklich invariant. Die Gleichungen der betreffenden Transformation lauten (vgl. \mbox{\hyperlink{lie-tg-III-de-S-79}{S.~79}}):
\hypertarget{lie-tg-III-de-Kap-5-Eq-23}{}
\begin{equation}\tag{23}
x_1 = -\frac{p}{q}, \quad y_1 = -\frac{xp}{q} - y, \quad p_1 = xq, \quad q_1 = -q.
\end{equation}

Bei der dualistischen Transformation \hyperlink{lie-tg-III-de-Kap-5-Eq-23}{(23)} gehen nun die infinitesimalen Transformationen $q, p, xq, xp, yq$ über in:
\[
q = -q_1, \quad p = x_1 q_1, \quad xq = p_1, \quad xp = -x_1 p_1, \quad yq = x_1 p_1 + y_1 q_1,
\]
man kann demnach sofort jede der gefundenen Gruppen in eine mit ihr dualistische überführen und insbesondere feststellen, ob die Gruppe mit sich selbst dualistisch ist.

Die Ausführung dieser Betrachtungen im Einzelnen unterdrücken wir.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{27}

Endlich sind wir soweit, dass wir eine Tabelle aufstellen können, in der für jeden Typus von projectiven Gruppen ein und nur ein Repräsentant enthalten ist. Wir schliessen in dieser Tabelle jede projective Gruppe, die mit sich dualistisch ist, in einen starken Rahmen
\Folio{106}{Kapitel 5}{lie-III-contents}{\PrintNumber{106}{106}}ein; zwei Gruppen, die mit einander dualistisch sind, stellen wir neben einander, indem wir sie durch das Zeichen $\sim$ verbinden.

Die Tabelle lautet folgendermassen:

\begin{center}\textbf{Tabelle aller projectiven Gruppen der Ebene.}\end{center}

\begin{center}I)\ \gesperrt{Achtgliedrige Gruppen.}\end{center}
\[
{\setlength{\fboxrule}{1.2pt}\boxed{p, q, xp, yp, xq, yq, x^2 p + xyq, xyp + y^2 q}}\,.
\]

\begin{center}II)\ \gesperrt{Sechsgliedrige Gruppen.}\end{center}
\[
\boxed{p, q, xp, yp, xq, yq} \;\sim\; \boxed{p, q, xq, xp, yq, x^2 p + xyq}\,.
\]

\begin{center}III)\ \gesperrt{Fünfgliedrige Gruppen.}\end{center}
\begin{gather*}
\boxed{p, q, xq, xp - yq, yp} \;\sim\; \boxed{p, q, xq, 2xp + yq, x^2 p + xyq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{p, q, xq, xp, yq}}\,.
\end{gather*}

\begin{center}IV)\ \gesperrt{Viergliedrige Gruppen.}\end{center}
\begin{gather*}
\boxed{q, yq, p, xp} \;\sim\; \boxed{q, xq, xp, yq} \\[4pt]
\boxed{q, p, xq, axp + cyq} \;\sim\; \boxed{q, xq, p, (c - a)xp + cyq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{xp, yp, xq, yq}}\,.
\end{gather*}

\begin{center}V)\ \gesperrt{Dreigliedrige Gruppen.}\end{center}
\begin{gather*}
{\setlength{\fboxrule}{1.2pt}\boxed{p + xq, xp + 2yq, (x^2 - y)p + xyq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{xq, xp - yq, yp}} \\[4pt]
\boxed{q, p, axp + cyq} \;\sim\; \boxed{q, xq, (c - a)xp + cyq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{q, yq, xp}} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{q, xq, p}} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{q, p + xq, xp + 2yq}} \\[4pt]
\boxed{q, xq, p + yq} \;\sim\; \boxed{q, p, xp + (x + y)q}\,.
\end{gather*}

\Folio{107}{Kapitel 5}{lie-III-contents}{\PrintNumber{107}{107}}
\begin{center}VI)\ \gesperrt{Zweigliedrige Gruppen.}\end{center}

\begin{center}A)\ \gesperrt{Mit nicht vertauschbaren infinitesimalen Transformationen.}\end{center}
\begin{gather*}
\boxed{\begin{gathered} q, axp + cyq \\[-2pt] {\scriptstyle (c \neq 0)} \end{gathered}} \;\sim\; \boxed{\begin{gathered} q, (c - a)xp + cyq \\[-2pt] {\scriptstyle (c \neq 0)} \end{gathered}} \\[4pt]
\boxed{q, p + yq} \;\sim\; \boxed{q, xp + (x + y)q} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{p + xq, xp + 2yq}}\,.
\end{gather*}

\begin{center}B)\ \gesperrt{Mit vertauschbaren infinitesimalen Transformationen.}\end{center}
\[
\boxed{q, p} \;\sim\; \boxed{q, xq} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{q, p + xq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{q, xp}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{xp, yq}}\,.
\]

\begin{center}VII)\ \gesperrt{Eingliedrige Gruppen.}\end{center}
\[
{\setlength{\fboxrule}{1.2pt}\boxed{xp + cyq \quad {\scriptstyle (c \neq 0, 1)}}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{p + yq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{p + xq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{yq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{q}}\,.
\]

In dieser Tabelle sind die Gruppen von der Form:
\[
q, p, xq, axp + cyq
\]
und die von der Form:
\[
q, axp + cyq
\]
zweimal aufgeführt, weil die Gruppen dieser beiden Schaaren sich paarweise als dualistisch zusammenordnen. Ferner ist zu bemerken, dass in den Fällen, wo ein willkürlicher Parameter: $a : c$ auftritt, zwei verschiedenen Werthen dieses Parameters doch zwei mit einander gleichberechtigte Gruppen entsprechen können. Wann dies der Fall ist, kann aus der nachstehenden Ergänzungstabelle entnommen werden:
\begin{gather*}
\boxed{q, p, axp + cyq} \;\equiv\; \boxed{p, q, cxp + ayq} \\[4pt]
\boxed{q, xq, (c - a)xp + cyq} \;\equiv\; \boxed{q, xq, (a - c)xp + ayq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{xp + cyq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{cxp + yq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{xp + (1 - c)yq}} \;\equiv \\[4pt]
\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{(1 - c)xp + yq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{cxp + (c - 1)yq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{(c - 1)xp + cyq}}\,.
\end{gather*}
Hier bedeutet das Zeichen $\equiv$, dass die beiden Gruppen, zwischen denen es steht, innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt sind.

\par\Needspace{5\baselineskip}
\Folio{108}{Kapitel 5}{lie-III-contents}{\PrintNumber{108}{108}}
\LiePar{lie-tg-III-de}{28}

Nicht selten kommt man in die Lage, dass eine projective Gruppe $g$ der Ebene vorgelegt ist und dass man die grösste projective Gruppe braucht, in der $g$ als invariante Untergruppe enthalten ist. Handelt es sich dabei blos um die grösste \textit{continuirliche} projective Gruppe, in der $g$ invariant ist, so gelangt man mit Hülfe des folgenden Satzes leicht zum Ziel:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{5}{4} \textit{Lässt eine endliche continuirliche Gruppe eine isolirte Punktfigur invariant, so behält diese Figur ihre Lage überhaupt bei jeder endlichen continuirlichen Gruppe, in der die betreffende Gruppe als invariante Untergruppe enthalten ist.}

Der Beweis dieses Satzes folgt unmittelbar aus dem Satze~3 auf S.~586 von Abschn. I; wenn nämlich die dort betrachtete, bei der Gruppe $G_{r-m}$ invariante Punktfigur $M$ isolirt ist, wenn sie also keiner continuirlichen Schaar von solchen Punktfiguren angehört, die sämmtlich bei der $G_{r-m}$ invariant bleiben, so kann sie bei den Transformationen der $G_r$ keine neuen Lagen annehmen, sondern sie muss auch bei der $G_r$ invariant bleiben.

Um unsern Satz auf den vorliegenden Fall anzuwenden, denken wir uns alle bei der Gruppe $g$ invarianten Punkte und Geraden bestimmt, die isolirt liegen. Diese Punkte und Geraden bilden eine bei $g$ invariante isolirte Punktfigur $F$. Wir haben also nur noch die grösste continuirliche projective Gruppe $G$ aufzusuchen, bei der $F$ seine Lage behält, und dann die grösste continuirliche Untergruppe $\mathfrak{G}$ von $G$ zu bestimmen, in der $g$ als invariante Untergruppe enthalten ist. $\mathfrak{G}$ ist dann die grösste continuirliche projective Gruppe, in der $g$ invariant ist.

Ein Beispiel wird die Brauchbarkeit dieser Methode darthun.

Bei der eingliedrigen Gruppe: $p + xq$ bleibt nur eine Gerade und nur ein Punkt invariant, nämlich die unendlich ferne Gerade und der unendlich ferne Punkt der $y$-Axe. Das auf \mbox{\hyperlink{lie-tg-III-de-S-103}{S.~103}} beschriebene Linienelement $L$ ist demnach die einzige bei der Gruppe: $p + xq$ invariante Punktfigur, die aus isolirten Punkten und Geraden besteht. Die grösste continuirliche projective Gruppe, bei der $L$ invariant bleibt, ist die bekannte $G_5$:
\[
p, q, xq, xp, yq,
\]
wir haben daher noch die grösste Untergruppe der $G_5$ aufzusuchen, in der $p + xq$ als invariante Untergruppe enthalten ist.

Zu diesem Zwecke suchen wir die allgemeinste infinitesimale Transformation:
\[
Xf = e_1 p + e_2 q + e_3 xq + e_4 xp + e_5 yq,
\]
\Folio{109}{Kapitel 6}{lie-III-contents}{\PrintNumber{109}{109}}die so beschaffen ist, dass der Ausdruck:
\[
(p + xq, Xf) = (e_3 - e_1)q + e_4 p + (e_5 - e_4)xq
\]
die Form: $\lambda(p + xq)$ erhält. Wir finden, dass $e_3 = e_1$ und $e_4 = e_5 - e_4$ sein muss, demnach ist:
\[
p + xq, \; q, \; xp + 2yq
\]
die grösste continuirliche projective Gruppe, in der $p + xq$ als invariante Untergruppe enthalten ist, es ist das die Gruppe, die unter V an siebenter Stelle steht.

In dieser Weise kann man leicht für jede der im vorigen Paragraphen aufgezählten Gruppen die grösste continuirliche projective Gruppe aufstellen, in der sie invariant ist. Beispielsweise ergiebt sich, dass die nachstehenden Gruppen:
\[
\text{I, 1;\enspace II, 1 und II, 2;\enspace III, 3;\enspace IV, 1, 2, 5;\enspace V, 1, 5, 7;\enspace VI, A 5 und B 5}
\]
die einzigen sind, die nicht in grösseren continuirlichen projectiven Gruppen als invariante Untergruppen enthalten sind.

Hat man einmal die grösste continuirliche projective Gruppe $G$, in der eine vorgelegte projective Gruppe $g$ als invariante Untergruppe enthalten ist, so kann man ohne Schwierigkeit auch die grösste nicht-continuirliche projective Gruppe angeben, in der $g$ invariant ist --- wenn es überhaupt eine nicht-continuirliche Gruppe von dieser Beschaffenheit giebt. Wir wollen jedoch auf die hierzu nöthigen Ueberlegungen nicht eingehen.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{6}{Bestimmung aller linearen homogenen Gruppen in drei Veränderlichen.}{Kapitel 6. Bestimmung aller linearen homogenen Gruppen in drei Veränderlichen.}

Die allgemeine lineare homogene Gruppe in den drei Veränderlichen $x, y, z$ ist neungliedrig und soll deshalb im Folgenden kurz „die $G_9$“ genannt werden. Sie hat die Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
x' = a_{11} x + a_{12} y + a_{13} z, \quad y' = a_{21} x + a_{22} y + a_{23} z, \\
z' = a_{31} x + a_{32} y + a_{33} z
\end{gathered}\right.
\end{equation}
und ist von den neun unabhängigen infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-6-Eq-2}{}
\begin{equation}\tag{2}
xp, \; yp, \; zp, \; xq, \; yq, \; zq, \; xr, \; yr, \; zr
\end{equation}
erzeugt, wo, unsrer sonstigen Schreibweise entsprechend, $r$ für $\frac{\partial f}{\partial z}$ geschrieben ist.

Wir wollen alle Untergruppen der $G_9$ bestimmen. Zu diesem Zwecke theilen wir, wie gewöhnlich, die Untergruppen der $G_9$ in Typen
\Folio{110}{Kapitel 6}{lie-III-contents}{\PrintNumber{110}{110}}ein, indem wir zwei Untergruppen stets dann aber auch nur dann zu demselben Typus rechnen, wenn sie innerhalb der $G_9$ gleichberechtigt sind. Dann kommt unsre Aufgabe darauf hinaus, dass für jeden Typus von Untergruppen der $G_9$ eine einzige ihm angehörige Gruppe, also \textit{ein} Repräsentant aufgestellt werden soll.

Die Erledigung dieser Aufgabe ist nach Abschn. I, Kap. 28 von grosser Wichtigkeit für die Klassification und die Bestimmung aller Gruppen von Punkttransformationen des dreifach ausgedehnten Raumes.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{29}

Unsre $G_9$ enthält nach Abschn. I, Theor. 98, S.~561 blos zwei invariante Untergruppen, nämlich erstens die achtgliedrige specielle lineare homogene:
\hypertarget{lie-tg-III-de-Kap-6-Eq-3}{}
\begin{equation}\tag{3}
zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp - zr, \; xr, \; zr
\end{equation}
und zweitens eine eingliedrige, die von der ausgezeichneten infinitesimalen Transformation:
\[
xp + yq + zr = U
\]
der $G_9$ erzeugt ist.

Die erste dieser beiden invarianten Untergruppen ist mit der allgemeinen projectiven Gruppe der Ebene holoedrisch isomorph (a. a. O. S.~558, Theor. 96), ja sie ist geradezu die allgemeine projective Gruppe der Ebene, nur geschrieben in drei homogenen Veränderlichen $x, y, z$. Deutet man nämlich $x, y, z$ als rechtwinklige Coordinaten im dreifach ausgedehnten Raume, so kann man sie zugleich als homogene Coordinaten der $\infty^2$ Geraden durch den Punkt: $x = y = z = 0$ auffassen; diese $\infty^2$ Geraden werden offenbar von der Gruppe (3) unter einander vertauscht und zwar durch die allgemeine projective Gruppe der zweifach ausgedehnten Mannigfaltigkeit. Will man den Zusammenhang zwischen der Gruppe (3) und der allgemeinen projectiven Gruppe der Ebene genauer verfolgen, so braucht man nur:
\[
\frac{x}{z} = \mathfrak{x}, \quad \frac{y}{z} = \mathfrak{y}
\]
zu setzen und zu berechnen, wie $\mathfrak{x}$ und $\mathfrak{y}$ bei den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-6-Eq-3}{(3)} transformirt werden, man erhält auf diese Weise (a. a. O. S.~579) die folgende Tabelle:
\hypertarget{lie-tg-III-de-Kap-6-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{gathered}
zp \equiv \mathfrak{p}, \quad zq \equiv \mathfrak{q}, \quad xq \equiv \mathfrak{x}\mathfrak{q}, \quad yp \equiv \mathfrak{y}\mathfrak{p} \\
xp - yq \equiv \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q}, \quad xp - zr \equiv 2\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}, \quad yq - zr \equiv \mathfrak{x}\mathfrak{p} + 2\mathfrak{y}\mathfrak{q} \\
3xp - (xp + yq + zr) = 3\mathfrak{x}\mathfrak{p}, \quad 3yq - (xp + yq + zr) = 3\mathfrak{y}\mathfrak{q} \\
xr \equiv -(\mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q}), \quad yr \equiv -(\mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q}),
\end{gathered}\right.
\end{equation}
\Folio{111}{Kapitel 6}{lie-III-contents}{\PrintNumber{111}{111}}mit Hülfe deren man jede infinitesimale projective Transformation der Ebene, die in den nicht homogenen Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{y}$ vorliegt, sofort in den homogenen Veränderlichen $x, y, z$ schreiben kann und umgekehrt.

Wie die Gruppe (3) mit der allgemeinen projectiven Gruppe:
\hypertarget{lie-tg-III-de-Kap-6-Eq-5}{}
\begin{equation}\tag{5}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q}
\end{equation}
der Ebene gleichzusammengesetzt ist, so ist die $G_9$ augenscheinlich mit der neungliedrigen Gruppe:
\hypertarget{lie-tg-III-de-Kap-6-Eq-6}{}
\begin{equation}\tag{6}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q},\; \mathfrak{r}
\end{equation}
in den drei Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ gleichzusammengesetzt. Wir können daher zunächst alle Untergruppen der Gruppe (6) bestimmen, was gar keine Schwierigkeiten hat, da wir im vorigen Kapitel alle Untergruppen der Gruppe (5) gefunden haben. Kennen wir aber erst alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)}, so kennen wir zugleich auch alle Untergruppen der $G_9$; um sie zu erhalten brauchen wir ja nur in den Untergruppen von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)} mit Hülfe der Tabelle \hyperlink{lie-tg-III-de-Kap-6-Eq-4}{(4)} jede infinitesimale Transformation in $\mathfrak{x},\allowbreak{} \mathfrak{y}$ durch die entsprechende in $x, y, z$ zu ersetzen und ausserdem noch für $\mathfrak{r}$ zu schreiben: $xp + yq + zr$.

Die Untergruppen der Gruppe (6) zerfallen in zwei getrennte Kategorien, nämlich in solche Untergruppen, die die infinitesimale Transformation $\mathfrak{r}$ enthalten und in solche, die $\mathfrak{r}$ nicht enthalten. Jede der ersten Kategorie angehörige Untergruppe hat die Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-7}{}
\begin{equation}\tag{7}
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r},
\end{equation}
jede der zweiten angehörige hat die Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-8}{}
\begin{equation}\tag{8}
\mathfrak{X}_1 f + \alpha_1 \mathfrak{r},\; \ldots,\; \mathfrak{X}_m f + \alpha_m \mathfrak{r},
\end{equation}
wo beide Male: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ eine $m$-gliedrige Untergruppe der Gruppe (5) ist, während $\alpha_1 \allowbreak{}\ldots \alpha_r$ Constanten bezeichnen.

Nun enthält die Gruppe (6) eine ausgezeichnete infinitesimale Transformation, nämlich $\mathfrak{r}$, ihre adjungirte Gruppe ist daher blos achtgliedrig und fällt mit der adjungirten Gruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)} zusammen. Hieraus folgt, dass zwei Untergruppen $g_1$ und $g_2$ von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)} stets dann aber auch nur dann innerhalb dieser Gruppe gleichberechtigt sind, wenn die eine durch eine Transformation der Gruppe (5) in die andre übergehen kann; zugleich ergiebt sich, dass $g_1$ und $g_2$ jedenfalls nur dann innerhalb der Gruppe (6) gleichberechtigt sein können, wenn sie erstens entweder beide die Form (7) oder beide die Form (8) besitzen und wenn zweitens die zu $g_1$ gehörige Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ mit der zu $g_2$ gehörigen Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ innerhalb der Gruppe (5) gleichberechtigt ist.

\Folio{112}{Kapitel 6}{lie-III-contents}{\PrintNumber{112}{112}}
Durch diesen Umstand wird die Bestimmung aller Untergruppen von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)} ganz wesentlich erleichtert. Wir können nämlich in \hyperlink{lie-tg-III-de-Kap-6-Eq-7}{(7)} und (8) die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ von vornherein durch eine Transformation der Gruppe (5) auf eine der in \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}} angegebenen Formen bringen. Sind nun $\mathfrak{g}_1$ und $\mathfrak{g}_2$ zwei verschiedene unter den Gruppen des \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}} und wählen wir als Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ einmal $\mathfrak{g}_1$, das andere Mal $\mathfrak{g}_2$, so erhalten wir zwei Gruppen von der Form (7), die sicher innerhalb (6) nicht gleichberechtigt sind und ebenso zwei nicht mit einander gleichberechtigte Gruppen von der Form (8). Um alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)} zu finden, haben wir demnach folgendermassen zu verfahren.

Wir setzen in \hyperlink{lie-tg-III-de-Kap-6-Eq-7}{(7)} und (8) für: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ der Reihe nach die Gruppen des \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}} ein. Die Gruppen von der Form:
\begin{equation}\tag{7}
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r}
\end{equation}
sind dann sicher keiner Vereinfachung mehr fähig. Dagegen müssen wir bei jeder Gruppe von der Form:
\begin{equation}\tag{8}
\mathfrak{X}_1 f + \alpha_1 \mathfrak{r},\; \ldots,\; \mathfrak{X}_m f + \alpha_m \mathfrak{r}
\end{equation}
noch besonders untersuchen, welche Werthe die Parameter $\alpha_1 \allowbreak{}\ldots \alpha_m$ haben können und ob es nicht möglich ist, die willkürlich bleibenden unter diesen Parametern fortzuschaffen; dabei brauchen zur Fortschaffung dieser Parameter nur solche Transformationen benutzt zu werden, die der Gruppe (5) angehören und ausserdem die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ invariant lassen.

Es sei also: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ eine der Gruppen des \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}}. Dann bestehen Relationen von der Form:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{m}{}^{\mu} c_{ik\mu} \mathfrak{X}_\mu f \range{i, k = 1 \ldots m}.
\]
Andrerseits ergiebt sich:
\[
(\mathfrak{X}_i f + \alpha_i \mathfrak{r},\; \mathfrak{X}_k f + \alpha_k \mathfrak{r}) = (\mathfrak{X}_i \mathfrak{X}_k),
\]
demnach werden die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-6-Eq-8}{(8)} stets dann aber auch nur dann ebenfalls eine $m$-gliedrige Gruppe erzeugen, wenn $\alpha_1 \allowbreak{}\ldots \alpha_m$ den Bedingungen:
\hypertarget{lie-tg-III-de-Kap-6-Eq-9}{}
\begin{equation}\tag{9}
\sum_{1}^{m}{}^{\mu} c_{ik\mu} \alpha_\mu = 0 \range{i, k = 1 \ldots m}
\end{equation}
genügen. Ist daher $l$ die Zahl der von einander unabhängigen unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-6-Eq-9}{(9)}, so bleiben $m - l$ von den $\alpha$ vollkommen willkürlich, während die übrigen $l$ sich als lineare homogene Functionen dieser $m - l$ darstellen lassen.

\Folio{113}{Kapitel 6}{lie-III-contents}{\PrintNumber{113}{113}}
Man kann es insbesondere stets so einrichten, dass $l$ von den $\alpha$ gleich Null werden, während die übrigen $m - l$ willkürlich bleiben. Unter den gemachten Voraussetzungen ist nämlich $l$ auch die Anzahl der von einander unabhängigen unter den infinitesimalen Transformationen: $(\mathfrak{X}_i \mathfrak{X}_k)$. Es lassen sich daher $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ so wählen, dass alle $(\mathfrak{X}_i \mathfrak{X}_k)$ schon aus: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_l f$ linear abgeleitet werden können:
\hypertarget{lie-tg-III-de-Kap-6-Eq-10}{}
\begin{equation}\tag{10}
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{l}{}^{\mu} c_{ik\mu} \mathfrak{X}_\mu f \range{i, k = 1 \ldots m},
\end{equation}
dass aber dabei nicht alle $l$-reihigen Determinanten der Matrix:
\[
\left| \begin{array}{c}
c_{ik1} \ldots c_{ikl} \\
{\scriptstyle (i, k = 1 \ldots m)}
\end{array} \right|
\]
identisch verschwinden. Thut man das, so ergiebt sich aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-6-Eq-9}{(9)}, dass $\alpha_1 \allowbreak{}\ldots \alpha_l$ sämmtlich gleich Null sein müssen, während $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ willkürlich bleiben.

Bei den in \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}} aufgezählten Gruppen sind die infinitesimalen Transformationen stets schon in der eben beschriebenen Weise gewählt.

Wir haben nunmehr eine Gruppe von der Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-8p}{}
\begin{equation}\tag{8'}
\mathfrak{X}_1 f \ldots \mathfrak{X}_l f,\; \mathfrak{X}_{l+1} f + \alpha_{l+1} \mathfrak{r},\; \ldots,\; \mathfrak{X}_m f + \alpha_m \mathfrak{r},
\end{equation}
wo $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ in den Beziehungen (10) stehen, und wir müssen jetzt noch untersuchen, wie sich die willkürlichen Parameter $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ ändern, wenn man auf die Gruppe $(8')$ die allgemeinste in \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)} enthaltene Transformation ausführt, bei der die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ invariant bleibt. Wir wollen ausführlich auseinandersetzen, wie man diese Aufgabe erledigen kann, weil die betreffende Methode überhaupt bei allen ähnlichen Untersuchungen anwendbar ist. An und für sich wäre im vorliegenden Falle die Entwicklung einer solchen allgemeinen Methode nicht nöthig, weil da die Verhältnisse noch sehr einfach liegen.

Es sei zunächst: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ die grösste continuirliche Untergruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)}, in der die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ als invariante Untergruppe enthalten ist. Unter dieser Voraussetzung ist nach Abschn. I, S. 262, Satz 7 auch die von allen $(\mathfrak{X}_\mu \mathfrak{X}_\nu)$ erzeugte Gruppe, also in unserm Falle die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_l f$ in der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ invariant, es bestehen also Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-11}{}
\begin{equation}\tag{11}
(\mathfrak{X}_\lambda \mathfrak{Z}_i) = \sum_{1}^{l}{}^{s} \beta_{\lambda i s} \mathfrak{X}_s f \range{\lambda = 1 \ldots l;\; i = 1 \ldots h}.
\end{equation}
Dagegen werden sich die $(\mathfrak{X}_{l+\mu},\allowbreak{} \mathfrak{Z}_i)$ in der folgenden Weise ausdrücken:
\Folio{114}{Kapitel 6}{lie-III-contents}{\PrintNumber{114}{114}}
\hypertarget{lie-tg-III-de-Kap-6-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{gathered}
(\mathfrak{X}_{l+\mu}, \mathfrak{Z}_i) = \sum_{1}^{l}{}^{s} \beta_{l+\mu,\, i,\, s} \mathfrak{X}_s f + \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \mathfrak{X}_{l+\nu} f \\
\range{\mu = 1 \ldots m - l;\; i = 1 \ldots h}.
\end{gathered}
\right.
\end{equation}
wo die $\gamma$ jedenfalls nicht alle verschwinden.

Führen wir nun auf die Gruppe $(8')$ eine der infinitesimalen Transformationen $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ aus, so geht jede infinitesimale Transformation der Gruppe $(8')$ in eine unendlich benachbarte infinitesimale Transformation dieser Gruppe über, die Gruppe $(8')$ selbst dagegen bleibt invariant. Anders, wenn wir auf die Gruppe $(8')$ eine der infinitesimalen Transformationen $\mathfrak{Z}_i f$ ausführen: da verwandelt sich die Gruppe $(8')$ allerdings in eine Gruppe von derselben Form, aber ihre Parameter $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ erleiden unendlich kleine Aenderungen. Führen wir nämlich auf: $\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r}$ die infinitesimale Transformation $\mathfrak{Z}_i f$ aus, so erhalten wir nach Abschn. I, S. 141 eine infinitesimale Transformation von der Gestalt:
\[
\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r} + \delta t\, (\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r},\; \mathfrak{Z}_i f),
\]
die bei Weglassung der von $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_l f$ abhängigen Glieder so lautet:
\[
\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r} + \delta t \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \mathfrak{X}_{l+\nu} f.
\]
Demnach verwandelt sich die Gruppe $(8')$ bei Ausführung von $\mathfrak{Z}_i f$ in eine unendlich benachbarte Gruppe von derselben Form und diese neue Gruppe ist von den infinitesimalen Transformationen:
\[
\mathfrak{X}_1 f \ldots \mathfrak{X}_l f,\; \mathfrak{X}_{l+\mu} f + (\alpha_{l+\mu} + \delta \alpha_{l+\mu})\mathfrak{r} \range{\mu = 1 \ldots m - l}
\]
erzeugt, wo $\delta \alpha_{l+\mu}$ den folgenden Werth hat:
\[
\delta \alpha_{l+\mu} = - \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \alpha_{l+\nu} \mathbin{.} \delta t \range{\mu = 1 \ldots m - l}.
\]
Mit andern Worten: wenn wir auf die Gruppe $(8')$ die infinitesimale Transformation $\mathfrak{Z}_i f$ ausführen, so hat das dieselbe Wirkung, als ob wir auf die Parameter $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ die infinitesimale Transformation:
\[
\mathsf{A}_i f = - \sum_{1}^{m-l}{}^{\mu} \left\{ \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \alpha_{l+\nu} \right\} \frac{\partial f}{\partial \alpha_{l+\mu}}
\]
ausführten.

Es versteht sich von selbst, dass die $h$ infinitesimalen Transformationen: $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ eine Gruppe erzeugen. Diese Gruppe giebt an, in welcher Weise die Parameter $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ transformirt werden, wenn man auf die Gruppe $(8')$ die Gruppe $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ ausführt, sie ist daher augenscheinlich mit dieser letzteren Gruppe meroedrisch isomorph.

\Folio{115}{Kapitel 6}{lie-III-contents}{\PrintNumber{115}{115}}
Nunmehr ist es leicht zu entscheiden, unter welchen Bedingungen zwei Gruppen von der Form $(8')$ durch eine Transformation der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ mit einander ähnlich sind.

Wir deuten, um uns bequemer ausdrücken zu können, $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ als rechtwinklige Coordinaten in einem $(m - l)$-fach ausgedehnten Raume $R_{m-l}$, so dass also jede Gruppe $(8')$ durch einen Punkt dieses Raumes dargestellt wird und umgekehrt jeder im Endlichen gelegene Punkt des $R_{m-l}$ das Bild einer Gruppe von der Form $(8')$ ist. Die Punkte des $R_{m-l}$ denken wir uns durch die Gruppe: $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ transformirt und denken uns alle kleinsten bei dieser Gruppe invarianten Mannigfaltigkeiten bestimmt (s. Abschn. I, S. 225); dazu sind nur ausführbare Operationen erforderlich, weil die Gruppe: $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ linear und homogen ist. Zwei Gruppen von der Form $(8')$ sind nun offenbar stets dann aber auch nur dann durch eine Transformation der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ ähnlich, wenn ihre Bildpunkte im $R_{m-l}$ auf einundderselben kleinsten invarianten Mannigfaltigkeit liegen.

Wünscht man unter den Gruppen $(8')$ eine Auswahl zu treffen in der Weise, dass von allen Gruppen $(8')$ die mit einander durch Transformationen der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ ähnlich sind, jedesmal nur eine als Repräsentant angegeben werden soll, so kann man auch das jetzt ohne Schwierigkeit ausführen. Man braucht nämlich nur auf jeder kleinsten invarianten Mannigfaltigkeit des $R_{m-l}$, die nicht ganz im Unendlichen liegt, je einen Punkt auszuwählen; die Gruppen $(8')$, deren Bilder diese Punkte sind, erfüllen dann die gestellte Forderung.

Schliesslich ist noch der Fall zu erwähnen, dass die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)}, in der die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ als invariante Untergruppe steckt, nicht continuirlich ist, sondern aus mehreren discreten Schaaren von Transformationen besteht. Tritt dieser Fall ein, so kann es sehr gut vorkommen, dass einzelne unter den Gruppen $(8')$, die man nach der vorhin gegebenen Anleitung ausgewählt hat, durch Transformationen der Gruppe (5) ähnlich sind. Man wird jedesmal noch besonders zu untersuchen haben, ob etwas derartiges vorkommt oder nicht.

Um die vorstehenden allgemeinen Entwickelungen durch ein Beispiel zu erläutern, wählen wir als Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ die Gruppe VI, B, 1 des \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}}. Es handelt sich darum, welche unter den Gruppen von der Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-13}{}
\begin{equation}\tag{13}
\mathfrak{p} + \alpha_1 \mathfrak{r},\; \mathfrak{q} + \alpha_2 \mathfrak{r}
\end{equation}
innerhalb der Gruppe (6) gleichberechtigt sind.

\Folio{116}{Kapitel 6}{lie-III-contents}{\PrintNumber{116}{116}}
Die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-6-Eq-13}{(13)} erzeugen stets eine zweigliedrige Gruppe, welche Werthe auch die Parameter $\alpha_1$ und $\alpha_2$ haben mögen.

Nach den oben aufgestellten Regeln haben wir nun zunächst die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)} aufzusuchen, in der die Gruppe: $\mathfrak{p},\allowbreak{} \mathfrak{q}$ invariant ist; diese Untergruppe ist sechsgliedrig und lautet:
\[
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}.
\]
Sodann haben wir in $\alpha_1$ und $\alpha_2$ die Gruppe $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ aufzustellen; diese wird in unserm Falle viergliedrig und hat die Form:
\[
-\alpha_2 \frac{\partial f}{\partial \alpha_1},\; -\alpha_1 \frac{\partial f}{\partial \alpha_1} + \alpha_2 \frac{\partial f}{\partial \alpha_2},\; -\alpha_1 \frac{\partial f}{\partial \alpha_2},\; -\alpha_1 \frac{\partial f}{\partial \alpha_1} - \alpha_2 \frac{\partial f}{\partial \alpha_2},
\]
sie lässt den Punkt: $\alpha_1 = \alpha_2 = 0$ invariant, sonst aber keine im Endlichen gelegenen Punktfigur.
Demnach ist jede Gruppe von der Form (13) innerhalb der Gruppe (6) entweder mit der Gruppe: $\mathfrak{p},\allowbreak{} \mathfrak{q}$ oder mit der Gruppe: $\mathfrak{p},\allowbreak{} \mathfrak{q} + \mathfrak{r}$ gleichberechtigt.

In dieser Weise kann man nun alle Untergruppen der Gruppe (6) bestimmen und auf einfache Normalformen bringen. Wir unterdrücken die dazu erforderlichen Rechnungen, die keinerlei Schwierigkeit darbieten, und stellen im folgenden Paragraphen sogleich die linearen homogenen Gruppen in $x, y, z$ zusammen, die man ja nach \mbox{\hyperlink{lie-tg-III-de-S-111}{S.~111}} sofort hinschreiben kann, sobald man alle Untergruppen der Gruppe (6) kennt. Für $xp + yq + zr$ benutzen wir dabei die auf \mbox{\hyperlink{lie-tg-III-de-S-110}{S.~110}} eingeführte Abkürzung: $U$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{30}

\begin{center}\gesperrt{Tabelle aller linearen homogenen Gruppen in drei Veränderlichen.}\end{center}

\begin{center}I.\end{center}
\begin{gather*}
\boxed{zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; xr,\; yr,\; zr} \\[4pt]
\boxed{zp,\; zq,\; xq,\; xp - yq,\; yp,\; xr,\; yr,\; xp - zr}\ .
\end{gather*}

\begin{center}II.\end{center}
\begin{gather*}
\boxed{zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp + yq + \alpha U} \quad \boxed{zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; zr} \\[4pt]
\boxed{zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + \alpha U} \quad \boxed{zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr}\ .
\end{gather*}

\Folio{117}{Kapitel 6}{lie-III-contents}{\PrintNumber{117}{117}}
\begin{center}
III.
\end{center}
\begin{gather*}
\boxed{zp, zq, xq, xp - yq, yp} \qquad \boxed{zp, zq, xq, xp - yq, yp, U} \\[4pt]
\boxed{zp, zq, xq, xr, xp - zr} \qquad \boxed{zp, zq, xq, xr, xp - zr, U} \\[4pt]
\boxed{zp, zq, xq, xp + \alpha U, yq + \beta U} \qquad \boxed{zp, zq, xq, xp, yq, zr}\ .
\end{gather*}

\begin{center}
IV.
\end{center}
\begin{gather*}
\boxed{zp, zq, xp + \alpha U, yq + \beta U} \qquad \boxed{zp, zq, xp, yq, zr} \\[4pt]
\boxed{zq, xq, xp + \alpha U, yq + \beta U} \qquad \boxed{zq, xq, xp, yq, zr} \\[4pt]
\boxed{zp, zq, xq, axp + cyq + \alpha U} \qquad \boxed{zp, zq, xq + U, xp + yq + \alpha U} \\[4pt]
\boxed{zp + U, zq, xq, yq + \alpha U} \qquad \boxed{zp, zq, xq, axp + cyq, U} \\[4pt]
\boxed{xq, xp - yq, yp, xp + yq + \alpha U} \qquad \boxed{xq, yp, xp, yq, zr}\ .
\end{gather*}

\begin{center}
V.
\end{center}
\begin{gather*}
\boxed{zp + xq, yq - zr, xr + yp} \qquad \boxed{zp + xq, yq - zr, xr + yp, U} \\[4pt]
\boxed{xq, xp - yq, yp} \qquad \boxed{xq, xp - yq, yp, U} \\[4pt]
\boxed{zp, zq, axp + cyq + \alpha U} \qquad \boxed{zp, zq + U, xp + \alpha U} \\[4pt]
\boxed{zp, zq, axp + cyq, U} \\[4pt]
\boxed{zq, xq, axp + cyq + \alpha U} \qquad \boxed{zq, xq + U, xp + yq + \alpha U} \\[4pt]
\boxed{zq, xq, axp + cyq, U} \\[4pt]
\boxed{zq, xp + \alpha U, yq + \beta U} \qquad \boxed{zq, xp, yq, zr} \\[4pt]
\boxed{zq, xq, zp} \qquad \boxed{zq, xq + U, zp + U} \qquad \boxed{zq, xq + U, zp}
\end{gather*}
\Folio{118}{Kapitel 6}{lie-III-contents}{\PrintNumber{118}{118}}
\begin{gather*}
\boxed{zq, xq, zp + U} \qquad \boxed{zq, xq, zp, U} \\[4pt]
\boxed{zq, zp + xq, yq - zr + \alpha U} \qquad \boxed{zq, zp + xq, yq - zr, U} \\[4pt]
\boxed{zq, xq, zp + yq + \alpha U} \qquad \boxed{zq, xq, zp + yq, U} \\[4pt]
\boxed{zp, zq, xp + (x + y)q + \alpha U} \qquad \boxed{zp, zq, xp + (x + y)q, U}\ .
\end{gather*}

\begin{center}
VI.
\end{center}
\begin{gather*}
\boxed{zq, axp + cyq + \alpha U} \quad \boxed{zq + U, xp + \alpha U} \quad \boxed{zq, axp + cyq, U} \\[4pt]
\boxed{zq, zp + yq + \alpha U} \qquad \boxed{zq, zp + yq, U} \\[4pt]
\boxed{zq, xp + (x + y)q + \alpha U} \qquad \boxed{zq, xp + (x + y)q, U} \\[4pt]
\boxed{zp + xq, yq - zr + \alpha U} \qquad \boxed{zp + xq, yq - zr, U}
\end{gather*}

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\begin{gather*}
\boxed{zp, zq} \qquad \boxed{zp, zq + U} \qquad \boxed{zp, zq, U} \\[4pt]
\boxed{zq, xq} \qquad \boxed{zq, xq + U} \qquad \boxed{zq, xq, U} \\[4pt]
\boxed{zq, zp + xq} \quad \boxed{zq + U, zp + xq + \alpha U} \quad \boxed{zq, zp + xq + U} \\[4pt]
\boxed{zq, zp + xq, U} \\[4pt]
\boxed{zq, xp + \alpha U} \qquad \boxed{zq + U, xp + \alpha U} \\[4pt]
\boxed{zq, xp, U} \\[4pt]
\boxed{xp + \alpha U, yq + \beta U} \qquad \boxed{xp, yq, zr}\ .
\end{gather*}

\Folio{119}{Kapitel 6}{lie-III-contents}{\PrintNumber{119}{119}}
\begin{center}
VII.
\end{center}
\begin{gather*}
\boxed{\begin{gathered}
xp + cyq + \alpha U \\[-2pt]
{\scriptstyle (c \neq 0, 1)}
\end{gathered}} \quad
\boxed{\begin{gathered}
xp + cyq, U \\[-2pt]
{\scriptstyle (c \neq 0, 1)}
\end{gathered}} \quad
\boxed{zp + yq + \alpha U} \quad
\boxed{zp + yq, U} \\[4pt]
\boxed{zp + xq} \quad \boxed{zp + xq + U} \quad \boxed{zp + xq, U} \quad \boxed{yq + \alpha U} \quad \boxed{yq, U} \\[4pt]
\boxed{zq} \qquad \boxed{zq + U} \qquad \boxed{zq, U}\ .
\end{gather*}

\begin{center}
VIII.
\end{center}
\[
\boxed{U}\ .
\]

Bei dieser Tabelle ist zu bemerken, dass die beiden Parameter $a$ und $c$, die in mehreren Gruppen auftreten, niemals gleichzeitig verschwinden dürfen, denn es kommt stets nur auf das Verhältniss dieser beiden Parameter an, nicht auf ihre absoluten Zahlenwerthe.

Ferner beachte man, dass wir die linearen homogenen Gruppen nicht nach ihrer Gliederzahl geordnet haben; die Anordnung der Gruppen ist vielmehr so getroffen, dass unter jeder Nummer alle linearen homogenen Gruppen zusammengefasst sind, welche die $\infty^2$ Geraden durch den Punkt: $x = y = z = 0$ durch eine projective Gruppe von derselben Gliederzahl transformiren. Diese Anordnung empfiehlt sich aus verschiedenen Gründen, namentlich im Hinblick auf die etwaige Verwendung der linearen homogenen Gruppen zur Klassification der Gruppen des Raumes $x, y, z$ (s. Abschn. I, Kap. 28).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{31}

Mit wenigen Worten wollen wir noch einer andern Methode gedenken, die zur Bestimmung aller Untergruppen der Gruppe:
\begin{equation}\tag{6}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{h}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q},\; \mathfrak{r}
\end{equation}
führt.

Man kann nämlich die Untergruppen von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)} auch eintheilen in solche, die zugleich Untergruppen der Gruppe:
\begin{equation}\tag{5}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q}
\end{equation}
sind und in solche, die das nicht sind. Alle Untergruppen der ersten Art kennen wir aus \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}}, folglich bleiben nur noch die der zweiten Art zu bestimmen.

Ist $g_{m+1}$ eine $(m + 1)$-gliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-6}{(6)}, so enthält $g_{m+1}$ $m + 1$ unabhängige infinitesimale Transformationen von der Form:
\Folio{120}{Kapitel 6}{lie-III-contents}{\PrintNumber{120}{120}}\[
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r} + \mathfrak{Z}f,
\]
wo $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}f$ der Gruppe (5) angehören. Man bemerkt nun sofort, dass $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ ihrerseits eine $m$-gliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)} erzeugen und zwar eine, die in $g_{m+1}$ als invariante Untergruppe enthalten ist. Verstehen wir daher unter: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ wieder die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-6-Eq-5}{(5)}, in der die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ invariant ist, so hat $g_{m+1}$ nothwendig die Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-14}{}
\begin{equation}\tag{14}
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r} + \alpha_1 \mathfrak{Z}_1 f + \cdots + \alpha_h \mathfrak{Z}_h f,
\end{equation}
wo die $\alpha$ Parameter bedeuten.

Wir dürfen nun offenbar von vornherein voraussetzen, dass die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ bereits eine der Formen des \mbox{\hyperlink{lie-tg-III-de-Par-27}{§~27}} besitzt. Es handelt sich dann nur noch darum, diese verschiedenen Formen der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ der Reihe nach durchzugehen und in jedem einzelnen Falle durch Transformationen der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ möglichst viele von den Parametern $\alpha_1 \allowbreak{}\ldots \alpha_h$ wegzuschaffen.

Führen wir die infinitesimale Transformation $\mathfrak{Z}_k f$ auf die Gruppe (14) aus, so erhält diese die Form:
\hypertarget{lie-tg-III-de-Kap-6-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
\mathfrak{X}_\mu f + \delta t(\mathfrak{X}_\mu \mathfrak{Z}_k),\quad \mathfrak{r} + \sum_{1}^{h}{}^{i} \alpha_i \mathfrak{Z}_i f + \delta t \left(\mathfrak{r} + \sum_{1}^{h}{}^{i} \alpha_i \mathfrak{Z}_i f,\; \mathfrak{Z}_k f\right) \\
\range{\mu = 1 \ldots m}.
\end{gathered}
\right.
\end{equation}
Unter den gemachten Voraussetzungen bestehen aber Relationen von der Gestalt:
\begin{align*}
(\mathfrak{X}_\mu \mathfrak{Z}_k) &= \sum_{1}^{m}{}^{\nu} \varrho_{\mu k \nu} \mathfrak{X}_\nu f \\
(\mathfrak{Z}_i \mathfrak{Z}_k) &= \sum_{1}^{h}{}^{s} \gamma_{iks} \mathfrak{Z}_s f + \sum_{1}^{m}{}^{\nu} \beta_{ik\nu} \mathfrak{X}_\nu f,
\end{align*}
also lautet die Gruppe (15) so:
\[
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\quad \mathfrak{r} + \sum_{1}^{h}{}^{i} \left\{\alpha_i + \delta t \sum_{1}^{h}{}^{s} \gamma_{ski} \alpha_s\right\} \mathfrak{Z}_i f;
\]
sie hat dieselbe Form wie die Gruppe (14), aber ihre Parameter unterscheiden sich von denen der Gruppe (14) um die unendlich kleinen Grössen:
\[
\delta \alpha_i = \delta t \mathbin{.} \sum_{1}^{h}{}^{s} \gamma_{ski} \alpha_s \range{i = 1 \ldots h}.
\]
Hieraus schliessen wir Folgendes:

Wird die allgemeinste Transformation der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ auf die Gruppe (14) ausgeführt, so werden die Parameter $\alpha_1 \allowbreak{}\ldots \alpha_h$ durch die Gruppe:
\Folio{121}{Kapitel 6}{lie-III-contents}{\PrintNumber{121}{121}}\[
\mathsf{A}_k f = \sum_{1}^{h}{}^{i} \left\{\sum_{1}^{h}{}^{s} \gamma_{ski} \alpha_s\right\} \frac{\partial f}{\partial \alpha_i} \range{k = 1 \ldots h}
\]
transformirt, die mit der Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ meroedrisch isomorph ist.

Die Frage, wieviele von den Parametern $\alpha_1 \allowbreak{}\ldots \alpha_h$ aus der Gruppe (14) fortgeschafft werden können, ist hierdurch auf die Bestimmung aller kleinsten Mannigfaltigkeiten zurückgeführt, welche die Gruppe: $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ in dem $h$-fach ausgedehnten Raume $\alpha_1 \allowbreak{}\ldots \alpha_h$ invariant lässt.

Mit diesen Andeutungen wollen wir uns begnügen. Erwähnt sei noch, dass die eben auseinandergesetzte Methode zur Bestimmung aller Untergruppen der Gruppe (6) diese Untergruppen nach ihrer Gliederzahl geordnet liefert. Im Allgemeinen steht diese neue Methode der des \mbox{\hyperlink{lie-tg-III-de-Par-29}{§~29}} an Bequemlichkeit nach; sie ist insbesondere sehr unbequem, wenn die Zahl $m$ den Werth $1$ hat.

Die beiden hier auseinandergesetzten Methoden zur Bestimmung aller linearen homogenen Gruppen in drei Veränderlichen hat Lie schon 1884 in seinem Archive angegeben\EDNote{fn16}{121}{*)}{Die betreffende schon auf \mbox{\hyperlink{lie-tg-III-de-S-29}{S.~29}} und 81 angeführte Abhandlung befindet sich im ersten Hefte des zehnten Bandes, das am Schlusse des Jahres 1884 erschienen ist. Danach ist die \mbox{\hyperlink{lie-tg-III-de-S-29}{S.~29}} und 81 angegebene Jahreszahl 1885 zu berichtigen.}.

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{14\baselineskip}
\Folio{122}{Kapitel 7}{lie-III-contents}{\PrintNumber{122}{122}}
\LieAbtheilung{lie-tg-III-de}{II}{Die endlichen continuirlichen Gruppen des gewöhnlichen Raumes.}{Abtheilung II. Die endlichen continuirlichen Gruppen des gewöhnlichen Raumes.}

Wollten wir in derselben Weise wie bei der Ebene auch alle endlichen continuirlichen Gruppen des gewöhnlichen, dreifach ausgedehnten Raumes bestimmen, so würden wir ganz unverhältnissmässig viel Platz gebrauchen. Wir werden deshalb die primitiven Gruppen des gewöhnlichen Raumes sämmtlich aufstellen, denn deren Kenntniss ist augenscheinlich von der grössten Wichtigkeit; die imprimitiven Gruppen dagegen theilen wir in drei Kategorien, von denen wir die beiden ersten erschöpfend behandeln, während wir bei der dritten blos kurz andeuten, wie man die zu ihr gehörigen Gruppen finden kann.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{7}{Bestimmung aller primitiven Gruppen des dreifach ausgedehnten Raumes.}{Kapitel 7. Bestimmung aller primitiven Gruppen des dreifach ausgedehnten Raumes.}

Die in der Ueberschrift bezeichneten Gruppen können wir zum Theil auf Grund von Entwickelungen der beiden ersten Abschnitte sofort angeben, nur einige von den primitiven Gruppen des dreifach ausgedehnten Raumes erfordern zu ihrer Bestimmung neue Untersuchungen. Wir werden bei diesen Untersuchungen, abweichend von unserm sonstigen Brauche, die Mongesche Integrationstheorie der partiellen Differentialgleichungen erster Ordnung in drei Veränderlichen wenigstens theilweise als bekannt voraussetzen. Wir thun das aus zwei Gründen, erstens weil die mit Hülfe der Mongeschen Theorie entwickelte Methode an und für sich äusserst lehrreich ist und zweitens weil wir Wiederholungen vermeiden wollen. In einem spätern Kapitel werden wir nämlich für den $n$-fach ausgedehnten Raum gewisse Untersuchungen durchführen, die im Falle $n = 3$ sofort die hier in Frage kommenden primitiven Gruppen des dreifach ausgedehnten Raumes liefern; wir werden dabei die in Kap.~28 des Abschnitts I
\Folio{123}{Kapitel 7}{lie-III-contents}{\PrintNumber{123}{123}}entwickelte Methode benutzen und ziehen deshalb jetzt eine andre Methode vor\EDNote{fn17}{123}{*)}{Die Entwickelungen des gegenwärtigen Kapitels hat Lie dem Wesen der Sache nach schon im X. Bde. seines norwegischen Archivs auf S. 124 ff. auseinandergesetzt (Kristiania 1884).}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{32}

Ist die $m$-gliedrige Gruppe $G_m$ des Raumes $x, y, z$ primitiv, so ist sie nach Abschn. I, S. 221 zugleich transitiv, sie enthält daher gerade $m - 3$ unabhängige infinitesimale Transformationen, die einen beliebig gewählten Punkt $x_0, y_0, z_0$ von allgemeiner Lage invariant lassen. Diese $m - 3$ infinitesimalen Transformationen erzeugen eine $(m - 3)$-gliedrige Untergruppe $G_{m-3}$ der $G_m$ (a. a. O. S..205, Satz 2)
und haben die Form:
\begin{gather*}
\begin{aligned}
Y_k f ={} &\{\lambda_{k1}(x - x_0) + \lambda_{k2}(y - y_0) + \lambda_{k3}(z - z_0)\} p +{} \\
&+ \{\mu_{k1}(x - x_0) + \mu_{k2}(y - y_0) + \mu_{k3}(z - z_0)\} q +{} \\
&+ \{\nu_{k1}(x - x_0) + \nu_{k2}(y - y_0) + \nu_{k3}(z - z_0)\} r + \cdots
\end{aligned} \\
\range{k = 1 \ldots m - 3},
\end{gather*}
wo die weggelassenen Glieder in $x - x_0$, $y - y_0$, $z - z_0$ von der zweiten und von höherer Ordnung sind.

Wie wir in Abschn. I, S. 599 ff. gesehen haben, erzeugen auch die $m - 3$ infinitesimalen Transformationen:
\begin{gather*}
\mathfrak{Y}_k f = (\lambda_{k1} x' + \lambda_{k2} y' + \lambda_{k3} z') p' + (\mu_{k1} x' + \mu_{k2} y' + \mu_{k3} z') q' +{} \\
+ (\nu_{k1} x' + \nu_{k2} y' + \nu_{k3} z') r' \\
\range{k = 1 \ldots m - 3}
\end{gather*}
in den Veränderlichen $x', y'\; z'$ eine Gruppe $\mathfrak{G}$.
Diese Gruppe, die linear und homogen und mit der $G_{m-3}$ isomorph ist, hat eine sehr einfache Bedeutung. Wir können nämlich (a. a. O. S.~600) $x', y', z'$ als homogene Coordinaten der $\infty^2$ Richtungen durch den Punkt $x_0, y_0, z_0$ auffassen; die Gruppe $\mathfrak{G}$ giebt dann an, in welcher Weise diese $\infty^2$ Richtungen bei der Gruppe $G_{m-3}$ transformirt werden. Besonders hervorheben wollen wir noch, dass $\mathfrak{G}$ durch die Glieder erster Ordnung in den Reihenentwickelungen von $Y_1 f \allowbreak{}\ldots Y_{m-3} f$ vollständig bestimmt ist und dass man umgekehrt die Glieder erster Ordnung in der Reihenentwickelung der allgemeinen infinitesimalen Transformation von $G_{m-3}$ sofort hinschreiben kann, wenn man die infinitesimalen Transformationen von $\mathfrak{G}$ kennt.

Die Gruppe $\mathfrak{G}$ transformirt die zweifach ausgedehnte Mannigfaltigkeit der Richtungen durch den Punkt $x_0, y_0, z_0$ projectiv, nach Theor. 7, \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}} sind daher vier Fälle denkbar:

\Folio{124}{Kapitel 7}{lie-III-contents}{\PrintNumber{124}{124}}
1) $\mathfrak{G}$ transformirt die bewussten $\infty^2$ Richtungen in allgemeinster Weise, das heisst achtgliedrig.

2) $\mathfrak{G}$ transformirt diese Richtungen dreigliedrig und zwar durch die allgemeinste Gruppe, die einen gewissen nicht ausgearteten Kegel zweiten Grades von Richtungen invariant lässt.

3) $\mathfrak{G}$ lässt ein ebenes Büschel von $\infty^1$ Richtungen durch den Punkt $x_0, y_0, z_0$ in Ruhe, dagegen keine einzelne Richtung durch diesen Punkt.

4) $\mathfrak{G}$ lässt mindestens eine Richtung durch den Punkt $x_0, y_0, z_0$ in Ruhe.

Der letzte Fall ist hier ausgeschlossen. Liesse nämlich $\mathfrak{G}$ eine Richtung durch den Punkt $x_0, y_0, z_0$ invariant, so gäbe es augenscheinlich ein simultanes System von gewöhnlichen Differentialgleichungen:
\[
\frac{dx}{\alpha(x, y, z)} = \frac{dy}{\beta(x, y, z)} = \frac{dz}{\gamma(x, y, z)},
\]
das bei unsrer $G_m$ invariant bliebe; die $G_m$ wäre also gegen unsre Voraussetzung imprimitiv.

Von den drei übrigen Fällen ist der erste durch die Entwickelungen des Kap.~29 in Abschn. I erledigt. Transformirt nämlich $\mathfrak{G}$ die $\infty^2$ Richtungen durch den Punkt $x_0, y_0, z_0$ in allgemeinster Weise, so ist nach dem angeführten Kapitel die Gruppe $G_m$ durch Punkttransformation ähnlich entweder mit der allgemeinen projectiven Gruppe:
\[
\text{[1]} \quad \boxed{\begin{gathered}
p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr \\
x^2 p + xyq + xzr,\; xyp + y^2 q + yzr,\; xzp + yzq + z^2 r
\end{gathered}}
\]
oder mit der allgemeinen linearen Gruppe:
\[
\text{[2]} \quad \boxed{p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr;\; yr,\; zr}
\]
oder endlich mit der speciellen linearen Gruppe:
\[
\text{[3]} \quad \boxed{p,\; q,\; r,\; xq,\; xp - yq,\; yp,\; zp,\; zq,\; xp - zr,\; xr,\; yr}
\]
des Raumes $x, y, z$.

Wir kommen zum dritten Falle, wo $\mathfrak{G}$ ein ebenes Büschel von $\infty^1$ Richtungen durch den Punkt $x_0, y_0, z_0$ invariant lässt. Da $x_0, y_0, z_0$ ein Punkt von allgemeiner Lage ist, so können wir schliessen, dass hier bei der Gruppe $G_m$ überhaupt mit jedem Punkte von allgemeiner Lage ein ebenes Büschel von $\infty^1$ hindurchgehenden Richtungen invariant verknüpft ist; es giebt in Folge dessen eine gewisse Pfaffsche Gleichung:
\Folio{125}{Kapitel 7}{lie-III-contents}{\PrintNumber{125}{125}}
\hypertarget{lie-tg-III-de-Kap-7-Eq-1}{}
\begin{equation}\tag{1}
\alpha(x, y, z)\, dx + \beta(x, y, z)\, dy + \gamma(x, y, z)\, dz = 0,
\end{equation}
die bei unsrer $G_m$ invariant bleibt. Diese totale Gleichung darf nicht integrabel sein, besässe sie nämlich ein Integral $\varphi(x, y, z)$, so bliebe die Schaar der $\infty^1$ Flächen: $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ bei der $G_m$ invariant, unsre $G_m$ wäre somit imprimitiv. Ist aber die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-1}{(1)} nicht integrabel, so lässt sie sich, wie wir wohl als bekannt voraussetzen dürfen, durch Einführung neuer Veränderlicher $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ auf die Form:
\hypertarget{lie-tg-III-de-Kap-7-Eq-2}{}
\begin{equation}\tag{2}
d\mathfrak{z} - \mathfrak{y}\, d\mathfrak{x} = 0
\end{equation}
bringen; bei Einführung dieser neuen Veränderlichen geht dann $G_m$ in eine Gruppe $\mathfrak{G}_m$ über, die (2) invariant lässt und die in Folge dessen auch als eine $r$-gliedrige Berührungstransformationsgruppe der
Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ aufgefasst werden kann. Es handelt sich demnach jetzt darum, alle Berührungstransformationsgruppen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ zu finden, die als Gruppen von Punkttransformationen des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ primitiv sind.

Nach Abschn. II, S. 394 liefert jede reducible Gruppe von Berührungstransformationen der Ebene eine imprimitive Gruppe des Raumes. Andrerseits (a. a. O. Theor. 73, S.~445) sind unter den irreducibeln Berührungstransformationsgruppen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ nur die zehngliedrigen als Gruppen des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ primitiv, während die sechs- und die siebengliedrigen ebenfalls imprimitiv sind. Da nun jede zehngliedrige irreducible Berührungstransformationsgruppe der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ als Gruppe des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ durch eine Punkttransformation dieses Raumes in die zehngliedrige projective Gruppe eines linearen Complexes übergeführt werden kann (a. a. O. Theor. 74, S.~449), so ergiebt sich Folgendes:

Ist eine $m$-gliedrige Gruppe des Raumes $x, y, z$ primitiv und werden ausserdem, wenn man einen Punkt von allgemeiner Lage festhält, die $\infty^2$ Richtungen durch diesen Punkt derart transformirt, dass ein ebenes Büschel von $\infty^1$ Richtungen invariant bleibt, so ist $m = 10$ und die betreffende Gruppe ist durch Punkttransformation ähnlich mit der zehngliedrigen projectiven Gruppe:
\[
\text{[4]} \quad \boxed{\begin{gathered}
p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp,\; xp + yq + 2zr \\
zp - y(xp + yq + zr),\; zq + x(xp + yq + zr) \\
z(xp + yq + zr)
\end{gathered}}
\]
die den linearen Complex:
\[
dz + x\, dy - y\, dx = 0
\]
invariant lässt.

\par\Needspace{5\baselineskip}
\Folio{126}{Kapitel 7}{lie-III-contents}{\PrintNumber{126}{126}}
\LiePar{lie-tg-III-de}{33}

Es bleibt noch der zweite der oben unterschiedenen vier Fälle zu erledigen. Wir suchen also jetzt alle primitiven Gruppen des Raumes $x, y, z$, die so beschaffen sind, dass bei Festhaltung eines Punktes von allgemeiner Lage die $\infty^2$ Richtungen durch diesen Punkt dreigliedrig transformirt werden und zwar durch die allgemeinste Gruppe, die einen gewissen nicht ausgearteten Kegel zweiten Grades invariant lässt.

Eine Gruppe $G_m$ von der hier verlangten Beschaffenheit enthält augenscheinlich mindestens sechs Parameter und lässt ausserdem eine Gleichung zweiten Grades von der Form:
\hypertarget{lie-tg-III-de-Kap-7-Eq-3}{}
\begin{equation}\tag{3}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\, dy + 2\alpha_{13} dx\, dz + 2\alpha_{23} dy\, dz = 0
\end{equation}
invariant, wo die neun Coefficienten: $\alpha_{ik} = \alpha_{ki}$ Functionen von $x, y, z$ sind, deren Determinante sicher nicht identisch verschwindet. Mit der Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-3}{(3)} bleibt dann bei unsrer $G_m$ zugleich auch eine partielle Differentialgleichung erster Ordnung und zweiten Grades invariant, nämlich die folgende:
\hypertarget{lie-tg-III-de-Kap-7-Eq-4}{}
\begin{equation}\tag{4}
\begin{vmatrix}
0 & \frac{\partial z}{\partial x} & \frac{\partial z}{\partial y} & -1 \\[6pt]
\frac{\partial z}{\partial x} & \alpha_{11} & \alpha_{12} & a_{13} \\[6pt]
\frac{\partial z}{\partial y} & \alpha_{21} & \alpha_{22} & \alpha_{23} \\[6pt]
-1 & \alpha_{31} & \alpha_{32} & \alpha_{33}
\end{vmatrix} = 0;
\end{equation}
sie wird erhalten, wenn man den geometrischen Ort aller Flächenelemente:
\[
x,\; y,\; z,\; \frac{\partial z}{\partial x},\; \frac{\partial z}{\partial y}
\]
des Raumes $x, y, z$ aufsucht, die mit ihrer Ebene den ihrem Punkte zugeordneten Kegel zweiten Grades von Richtungen berühren (vgl. Abschn. II, S. 71 ff.).

Wir setzen nunmehr die Mongesche Integrationstheorie der partiellen Differentialgleichungen erster Ordnung als bekannt voraus.

Nach Monge gehören zu der partiellen Differentialgleichung erster Ordnung (4) $\infty^3$ Curven, ihre Charakteristiken. Durch jeden Punkt des Raumes gehen $\infty^1$ von diesen Charakteristiken, die dem Punkte genau denselben Kegel zweiten Grades von Richtungen zuordnen, wie die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-3}{(3)}. Der Inbegriff aller $\infty^3$ Charakteristiken bleibt mit \hyperlink{lie-tg-III-de-Kap-7-Eq-4}{(4)} zugleich invariant und gestattet daher ebenso wie (4) die Gruppe $G_m$.

\Folio{127}{Kapitel 7}{lie-III-contents}{\PrintNumber{127}{127}}
Bilden wir die $\infty^3$ Charakteristiken als Punkte in einem neuen Raume $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ von drei Dimensionen ab, so erhalten wir in diesem neuen Raume eine mit $G_m$ holoedrisch isomorphe Gruppe $\mathfrak{G}_m$, die angiebt, in welcher Weise die $\infty^3$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-7-Eq-4}{(4)} bei der $G_m$ unter einander vertauscht werden. Holoedrisch isomorph mit $G_m$ ist $\mathfrak{G}_m$ deshalb, weil jede Punkttransformation des Raumes $x, y, z$, die alle $\infty^3$ Charakteristiken in Ruhe lässt, gleichzeitig auch alle Punkte $x, y, z$ stehen lassen muss und also mit der identischen Transformation zusammenfällt. Bei dieser $\mathfrak{G}_m$ bleibt eine gewisse nicht integrable Pfaffsche Gleichung:
\hypertarget{lie-tg-III-de-Kap-7-Eq-5}{}
\begin{equation}\tag{5}
\lambda(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\, d\mathfrak{x} + \mu(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\, d\mathfrak{y} + \nu(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\, d\mathfrak{z} = 0
\end{equation}
invariant, die ausdrückt, dass sich die beiden unendlich benachbarten Charakteristiken: $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ und $\mathfrak{x} + d\mathfrak{x},\allowbreak{} \mathfrak{y} + d\mathfrak{y},\allowbreak{} \mathfrak{z} + d\mathfrak{z}$ der Differentialgleichung (4) in einem Punkte schneiden. Da nun durch jeden Punkt des Raumes $x, y, z$ $\infty^1$ Charakteristiken hindurchgehen, so entsprechen den $\infty^3$ Punkten des Raumes $x, y, z$ im Raume $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ augenscheinlich $\infty^3$ Curven, die alle die Pfaffsche Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-5}{(5)} befriedigen und deren Inbegriff ebenfalls bei der $\mathfrak{G}_m$ invariant bleibt.

Wir wollen der Einfachheit wegen von vornherein uns die Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ so gewählt denken, dass die Pfaffsche Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-5}{(5)} die Gestalt:
\hypertarget{lie-tg-III-de-Kap-7-Eq-6}{}
\begin{equation}\tag{6}
d\mathfrak{z} - \mathfrak{y}\, d\mathfrak{x} = 0
\end{equation}
erhält --- das ist ja immer möglich. Die Gruppe $\mathfrak{G}_m$ lässt sich dann auch auffassen als eine Gruppe von Berührungstransformationen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$. Ebenso lassen sich die $\infty^3$ Curven des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, die den $\infty^3$ Punkten des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ entsprechen,
als Curven der Ebene auffassen, denn jeder Curve des Raumes $x, y, z$, die der Pfaffschen Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-6}{(6)} genügt,
entspricht eine ganz bestimmte Element-$M_1$ der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ (s. Abschn. II, S. 393 f.), den genannten $\infty^3$ Curven des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ entsprechen daher $\infty^3$ Element-$M_1$ und demnach $\infty^3$ Curven der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$. Wir erkennen hieraus, dass unsre $\mathfrak{G}_m$, aufgefasst als Berührungstransformationsgruppe der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$, eine Schaar von $\infty^3$ ebenen Curven:
\hypertarget{lie-tg-III-de-Kap-7-Eq-7}{}
\begin{equation}\tag{7}
\Omega(\mathfrak{x}, \mathfrak{z};\; x, y, z) = 0
\end{equation}
invariant lässt; die drei Parameter dieser Curvenschaar nennen wir $x, y, z$, weil jedem Punkte des Raumes $x, y, z$ eine Curve der Schaar (7) zugeordnet ist. Endlich ist noch zu erwähnen, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-3}{(3)} für die Curvenschaar (7) eine sehr einfache Bedeutung hat, sie ist nämlich augenscheinlich die Bedingung dafür, dass sich die beiden
\Folio{128}{Kapitel 7}{lie-III-contents}{\PrintNumber{128}{128}}unendlich benachbarten Curven: $x, y, z$ und $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ der Schaar (7) berühren.

Die eben durchgeführten Betrachtungen liefern uns sofort eine Methode zur Bestimmung aller primitiven Gruppen des Raumes $x, y, z$ die eine Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-3}{(3)} mit nicht verschwindender Determinante invariant lassen\EDNote{fn18}{128}{*)}{Die hier auseinandergesetzte Methode kann übrigens auch benutzt werden, um alle nicht-linearen partiellen Differentialgleichungen erster Ordnung:
\[
V\left(x, y, z, \frac{\partial z}{\partial x}, \frac{\partial z}{\partial y}\right) = 0
\]
zu bestimmen, die eine endliche continuirliche Gruppe von Punkttransformationen des Raums gestatten. Jede endliche continuirliche Gruppe von Berührungstransformationen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$, die eine gewöhnliche Differentialgleichung dritter Ordnung zwischen $\mathfrak{x}$ und $\mathfrak{z}$ invariant lässt, liefert eine derartige Gruppe des Raumes $x, y, z$ und auf diese Weise findet man sie alle, wie Lie in seinem Archive (Bd. X) ausgeführt hat. Da Lie nicht allein alle Gruppen der Ebene, sondern auch alle zugehörigen invarianten Differentialgleichungen bestimmt hatte, verlangte die Durchführung dieses Gedankens nur gewisse Rechnungen. Diese wurden auf Lies Anregung von de Tannenberg in seiner These (s. Ann. de la Fac. de Toulouse 1891) durchgeführt. Es ergab sich, dass es sieben verschiedene Typen von nicht-linearen partiellen Differentialgleichungen erster Ordnung giebt, die eine Gruppe von Punkttransformationen mit mindestens vier Parametern gestatten. Herr de Tannenberg, dessen Arbeit sich durch ihre vortreffliche Redaktion auszeichnet, erhielt hierbei das schöne Resultat, dass bei geeigneter Wahl der Veränderlichen die Tangenten an die Charakteristiken der betreffenden Differentialgleichungen Liniencomplexe bilden.}.

Jeder $m$-gliedrigen Gruppe $G_m$ von der verlangten Beschaffenheit entspricht nämlich, wie wir gesehen haben, eine gewisse $m$-gliedrige Berührungstransformationsgruppe $\mathfrak{G}_m$ der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$, und zwar lässt diese Gruppe $\mathfrak{G}_m$ eine Schaar von $\infty^3$ Curven der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ invariant. Da nun die Gruppe $G_m$ nach \mbox{\hyperlink{lie-tg-III-de-S-126}{S.~126}} mindestens sechs Parameter enthält, so haben wir folgendermassen zu verfahren:

Wir bestimmen zunächst alle Berührungstransformationsgruppen der Ebene, die mindestens sechs Parameter haben und die wenigstens eine Schaar von $\infty^3$ Curven dieser Ebene invariant lassen. Ist $\mathfrak{G}$ eine der betreffenden Gruppen und ist:
\hypertarget{lie-tg-III-de-Kap-7-Eq-8}{}
\begin{equation}\tag{8}
\Phi(\mathfrak{x}, \mathfrak{z};\; x, y, z) = 0
\end{equation}
mit den drei Parametern $x, y, z$ eine bei $\mathfrak{G}$ invariante Schaar von $\infty^3$ Curven, so stellen wir die Bedingung:
\hypertarget{lie-tg-III-de-Kap-7-Eq-9}{}
\begin{equation}\tag{9}
\Psi(x, y, z, dx, dy, dz) = 0
\end{equation}
dafür auf, dass zwei unendlich benachbarte Curven der Schaar (8) sich berühren. Hat die Bedingung \hyperlink{lie-tg-III-de-Kap-7-Eq-9}{(9)} nicht die Form (3), lässt sich also $\Psi$ nicht so wählen, dass es eine ganze homogene Function zweiten
\Folio{129}{Kapitel 7}{lie-III-contents}{\PrintNumber{129}{129}}Grades von $dx, dy, dz$ wird, so führt die Curvenschaar (8) sicher zu keiner Gruppe von der verlangten Beschaffenheit. Wenn dagegen (9) die Form (3) besitzt, so bestimmen wir nach Anleitung von Abschn. I, Kap. 23 die Gruppe $G$, durch welche die Parameter $x, y, z$ der Schaar (8) bei der Gruppe $\mathfrak{G}$ transformirt werden. $G$ ist dann eine Gruppe von der verlangten Beschaffenheit, wenn es primitiv ist --- das aber lässt sich leicht entscheiden.

In dieser Weise behandeln wir der Reihe nach jede Berührungstransformationsgruppe $\mathfrak{G}$ von der oben definirten Beschaffenheit und jede bei einer solchen Gruppe invariante Schaar von $\infty^3$ Curven; die primitiven unter den Gruppen $G$, die wir dadurch finden, sind dann überhaupt die einzigen primitiven Gruppen des Raumes $x, y, z$, die eine Gleichung von der Form (3) invariant lassen.

Die hiermit beschriebene Methode wollen wir jetzt wirklich durchführen; zuerst erledigen wir den Fall, dass die Gruppe $\mathfrak{G}$ reducibel, dann den Fall, dass sie irreducibel ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{34}

Nach Abschn. II, S. 376 lässt sich jede reducible Berührungstransformationsgruppe der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ durch eine Berührungstransformation in eine Gruppe von Punkttransformationen dieser Ebene überführen. Nun aber haben wir auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff. alle Gruppen von Punkttransformationen der Ebene aufgezählt. Wir müssen daher zunächst unter diesen Gruppen alle die aufsuchen, die eine Schaar von $\infty^3$ Curven der Ebene invariant lassen und dabei mindestens sechs Parameter enthalten.

Die allgemeine projective Gruppe der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ lässt keine Schaar von $\infty^3$ Curven invariant, denn jede Curve einer solchen Schaar müsste $\infty^5$ Collineationen gestatten und daher (s. \mbox{\hyperlink{lie-tg-III-de-S-88}{S.~88}}, Satz 2) eine Gerade sein, gerade Linien giebt es aber überhaupt nur $\infty^2$.

Auch die allgemeine lineare Gruppe:
\[
\mathfrak{p}, \; \mathfrak{r}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{z}\mathfrak{p}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}
\]
der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ lässt keine Schaar von $\infty^3$ Curven invariant. Jede Curve einer solchen Schaar müsste nämlich $\infty^3$ Collineationen gestatten, bei denen zu gleicher Zeit die unendlich ferne Gerade invariant bliebe, die Schaar könnte daher sicher nicht aus Kegelschnitten, sondern nur aus Geraden bestehen und das ist, wie eben gezeigt wurde, ausgeschlossen.

In derselben Weise ergiebt sich, dass auch die Gruppe:
\[
\mathfrak{p}, \; \mathfrak{r}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{z}\mathfrak{r}
\]
\Folio{130}{Kapitel 7}{lie-III-contents}{\PrintNumber{130}{130}}keine Schaar von $\infty^3$ Curven invariant lässt, diese Gruppe besteht ja aus allen Collineationen, bei denen der unendlich ferne Punkt der $\mathfrak{x}$-Axe in Ruhe bleibt.

Schliesslich ist noch zu bemerken, dass eine Schaar von $\infty^3$ Curven der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ niemals vier unabhängige infinitesimale Transformationen von der Form:
\[
\Phi_1(\mathfrak{x})\mathfrak{r}, \quad \Phi_2(\mathfrak{x})\mathfrak{r}, \quad \Phi_3(\mathfrak{x})\mathfrak{r}, \quad \Phi_4(\mathfrak{x})\mathfrak{r}
\]
gestatten kann. Enthält nämlich eine Curvenschaar, die bei diesen vier infinitesimalen Transformationen invariant bleibt, die Curve: $\mathfrak{z} = f(\mathfrak{x})$, so enthält sie zugleich die $\infty^4$ Curven:
\[
\mathfrak{z} = f(\mathfrak{x}) + a_1 \Phi_1(\mathfrak{x}) + a_2 \Phi_2(\mathfrak{x}) + a_3 \Phi_3(\mathfrak{x}) + a_4 \Phi_4(\mathfrak{x}),
\]
wo die $a$ willkürliche Constanten bezeichnen.

Unter den auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff. aufgezählten Gruppen bleiben jetzt nur noch vier übrig, die mehr als fünf Parameter enthalten, es sind dies die folgenden:
\hypertarget{lie-tg-III-de-Kap-7-Eq-A}{}
\begin{gather}
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p} \tag{A} \\
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p} + \mathfrak{z}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{p} + 2\mathfrak{x}\mathfrak{z}\mathfrak{r} \tag{B} \\
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{p} + 2\mathfrak{x}\mathfrak{z}\mathfrak{r} \tag{C} \\
\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{z}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}^2\mathfrak{p}. \tag{D}
\end{gather}

Wir suchen zunächst alle Schaaren von $\infty^3$ Curven, die bei einer der drei ersten Gruppen invariant bleiben.

Es sei $\mathfrak{z} = f(\mathfrak{x})$ irgend eine bestimmte Curve, die einer solchen invarianten Schaar angehört, dann gehören der Schaar nothwendig auch alle Curven an, die man aus: $\mathfrak{z} = f(\mathfrak{x})$ durch Ausführung der eingliedrigen Gruppen: $\mathfrak{r},\allowbreak{} \mathfrak{x}\mathfrak{r},\allowbreak{} \mathfrak{x}^2\mathfrak{r}$ erhält, die betreffende Schaar hat daher die Form:
\hypertarget{lie-tg-III-de-Kap-7-Eq-10}{}
\begin{equation}\tag{10}
\mathfrak{z} = f(\mathfrak{x}) + a + b\mathfrak{x} + c\mathfrak{x}^2,
\end{equation}
wo $a, b, c$ willkürliche Parameter sind, die natürlich in der Function $f(\mathfrak{x})$ nicht vorkommen. Nun muss unsre Schaar auch noch die infinitesimale Transformation $\mathfrak{p}$ gestatten, es muss also mit der Curve (10) stets auch die unendlich benachbarte Curve:
\[
\mathfrak{z} = f(\mathfrak{x}) + a + b\mathfrak{x} + c\mathfrak{x}^2 + \delta t \{f'(\mathfrak{x}) + b + 2c\mathfrak{x}\}
\]
der Schaar angehören. Demnach ist:
\[
f'(\mathfrak{x}) = \mu + 2\nu\mathfrak{x} + 3\varrho\mathfrak{x}^2
\]
und:
\[
f(\mathfrak{x}) = \lambda + \mu\mathfrak{x} + \nu\mathfrak{x}^2 + \varrho\mathfrak{x}^3,
\]
wo $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \varrho$ Constanten sind, die von den Parametern $a, b, c$ nicht abhängen. Hieraus folgt, dass jede Schaar von $\infty^3$ Curven, die bei einer der Gruppen (A), (B), (C) invariant bleibt, die Form:
\Folio{131}{Kapitel 7}{lie-III-contents}{\PrintNumber{131}{131}}
\hypertarget{lie-tg-III-de-Kap-7-Eq-11}{}
\begin{equation}\tag{11}
\mathfrak{z} = a + b\mathfrak{x} + c\mathfrak{x}^2 + \varrho\mathfrak{x}^3
\end{equation}
besitzt, unter $\varrho$ eine bestimmte Zahl verstanden.

Um die möglichen Werthe der Zahl $\varrho$ zu bestimmen, gehen wir davon aus, dass jede der drei Gruppen: A, B, C die infinitesimale Transformation: $\mathfrak{x}\mathfrak{p} + \mathfrak{z}\mathfrak{r}$ enthält, dass also die Schaar (11) auch die eingliedrige Gruppe: $\mathfrak{x}\mathfrak{p} + \mathfrak{z}\mathfrak{r}$ gestatten muss. Nun geht die Schaar der $\infty^3$ Curven (11) bei Ausführung dieser eingliedrigen Gruppe über in:
\[
\mathfrak{z} = \frac{a}{t} + b\mathfrak{x} + ct \mathbin{.} \mathfrak{x}^2 + \varrho t^2 \mathbin{.} \mathfrak{x}^3,
\]
sie bleibt also nur dann invariant, wenn die Gleichung:
\[
\varrho t^2 = \varrho
\]
für jeden Werth von $t$ besteht, das heisst, wenn $\varrho$ verschwindet.

Hiermit ist bewiesen, dass die Schaar:
\hypertarget{lie-tg-III-de-Kap-7-Eq-12}{}
\begin{equation}\tag{12}
\mathfrak{z} = x + 2y\mathfrak{x} + z\mathfrak{x}^2
\end{equation}
mit den drei Parametern $x, y, z$ die einzige Schaar von $\infty^3$ Curven ist, die möglicherweise bei einer der drei Gruppen A, B, C invariant bleibt. Man überzeugt sich schliesslich leicht, dass diese Schaar sogar bei jeder einzelnen der Gruppen A, B, C invariant bleibt.

Die Bedingung für die Berührung zweier unendlich benachbarter Curven der Schaar (12) hat die Form (3), sie lautet nämlich:
\hypertarget{lie-tg-III-de-Kap-7-Eq-13}{}
\begin{equation}\tag{13}
dy^2 - dx\,dz = 0.
\end{equation}
Nach den Auseinandersetzungen auf \mbox{\hyperlink{lie-tg-III-de-S-129}{S.~129}} brauchen wir daher jetzt nur noch die Gruppen aufzustellen, durch welche die Parameter $x, y, z$ der Schaar (12) bei den Gruppen A, B, C transformirt werden, und dann zu untersuchen, ob diese Gruppen in $x, y, z$ primitiv sind oder nicht.

Zur Aufstellung der bezeichneten Gruppen stützen wir uns auf die Entwicklungen des Kapitels~23 in Abschnitt I. Ist nämlich:
\[
\mathfrak{X}f = \mathfrak{a}(\mathfrak{x}, \mathfrak{z})\mathfrak{p} + \mathfrak{c}(\mathfrak{x}, \mathfrak{z})\mathfrak{r}
\]
eine infinitesimale Transformation in $\mathfrak{x},\allowbreak{} \mathfrak{z}$, bei der die Schaar (12) invariant bleibt, so transformirt $\mathfrak{X}f$ die Parameter $x, y, z$ durch eine infinitesimale Transformation:
\[
Xf = \xi(x, y, z)p + \eta(x, y, z)q + \zeta(x, y, z)r.
\]
Man findet dieses $Xf$, wenn man $\xi, \eta, \zeta$ derart als Functionen von $x, y, z$ allein bestimmt, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-12}{(12)} in den fünf Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} x,\allowbreak{} y,\allowbreak{} z$ die infinitesimale Transformation:
\[
\mathfrak{X}f + Xf
\]
gestattet. Insbesondere ergiebt sich, dass bei den infinitesimalen Transformationen:
\Folio{132}{Kapitel 7}{lie-III-contents}{\PrintNumber{132}{132}}\[
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}^2\mathfrak{p} + 2\mathfrak{x}\mathfrak{z}\mathfrak{r}
\]
die Parameter $x, y, z$ der Reihe nach durch die folgenden infinitesimalen Transformationen transformirt werden:
\[
p, \; \tfrac{1}{2}q, \; r, \; xp + yq + zr, \; -(2yp + zq), \; -(yq + 2zr), \; xq + 2yr.
\]
Wir können daher jetzt sofort für die drei Gruppen A, B, C die zugehörigen Gruppen: A$'$, B$'$, C$'$ angeben, durch welche die Parameter $x, y, z$ der Schaar (12) transformirt werden.

Die Gruppe A$'$ brauchen wir gar nicht erst hinzuschreiben. Da nämlich $\mathfrak{r}$ eine eingliedrige invariante Untergruppe von A ist, so ist $p$ eine eingliedrige invariante Untergruppe von A$'$. Die Gruppe A$'$ lässt demnach die lineare partielle Differentialgleichung:
\[
\frac{\partial f}{\partial x} = 0
\]
invariant und ist in Folge dessen sicher imprimitiv.

Die Gruppen B$'$ und C$'$ lauten wie folgt:
\hypertarget{lie-tg-III-de-Kap-7-Eq-Bp}{}
\begin{gather}
p, \; q, \; r, \; 2yp + zq, \; xp - zr, \; xq + 2yr \tag{B$'$} \\
p, \; q, \; r, \; 2yp + zq, \; xp - zr, \; xq + 2yr, \; xp + yq + zr, \tag{C$'$}
\end{gather}
sie lassen natürlich beide die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-13}{(13)} invariant. Hält man einen Punkt von allgemeiner Lage fest, so werden bei beiden Gruppen die $\infty^2$ Richtungen $dx : dy : dz$ durch diesen Punkt durch die allgemeinste projective Gruppe transformirt, die den Kegel zweiten Grades: $dy^2 - dx\,dz = 0$ invariant lässt, also sind beide Gruppen primitiv.

Führen wir $\frac{x - z}{2}$ als neues $x$ und $\frac{x + z}{2i}$ als neues $z$ ein, so verwandelt sich die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-13}{(13)} in:
\hypertarget{lie-tg-III-de-Kap-7-Eq-14}{}
\begin{equation}\tag{14}
dx^2 + dy^2 + dz^2 = 0,
\end{equation}
und gleichzeitig gehen die Gruppen B$'$ und C$'$ über in:
\[
\text{[5]} \quad \boxed{p, \; q, \; r, \; yp - xq, \; zq - yr, \; xr - zp}
\]
\[
\text{[6]} \quad \boxed{p, \; q, \; r, \; yp - xq, \; zq - yr, \; xr - zp, \; xp + yq + zr} \;.
\]
Diese neuen Gruppen lassen beide die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-14}{(14)} invariant; die erste von ihnen ist augenscheinlich die Gruppe aller Bewegungen des Euklidischen Raumes, die zweite besteht aus allen Euklidischen Bewegungen und Aehnlichkeitstransformationen.

Wir kommen jetzt zu der Gruppe:
\hypertarget{lie-tg-III-de-Kap-7-Eq-D}{}
\begin{equation}\tag{D}
\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{z}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}^2\mathfrak{p}
\end{equation}
\Folio{133}{Kapitel 7}{lie-III-contents}{\PrintNumber{133}{133}}und suchen zunächst wieder alle bei ihr invarianten Schaaren von $\infty^3$ Curven.

Ist: $\mathfrak{z} = f(\mathfrak{x})$ eine Curve, die einer solchen Schaar angehört, so enthält diese Schaar zugleich alle Curven, die aus: $\mathfrak{z} = f(\mathfrak{x})$ durch die Transformationen der dreigliedrigen Gruppe: $\mathfrak{r},\allowbreak{} \mathfrak{z}\mathfrak{r},\allowbreak{} \mathfrak{z}^2\mathfrak{r}$ hervorgehen, die Schaar besteht also aus den $\infty^3$ Curven:
\hypertarget{lie-tg-III-de-Kap-7-Eq-15}{}
\begin{equation}\tag{15}
\mathfrak{z} = \frac{af(\mathfrak{x}) + b}{f(\mathfrak{x}) + c}.
\end{equation}
Wir differentiiren diese Gleichung dreimal nach $\mathfrak{x}$:
\begin{gather*}
\mathfrak{z}' = \frac{ac - b}{\{f(\mathfrak{x}) + c\}^2} f'(\mathfrak{x}), \quad \mathfrak{z}'' = -\frac{2(ac - b)}{\{f(\mathfrak{x}) + c\}^3} \{f'(\mathfrak{x})\}^2 + \frac{ac - b}{\{f(\mathfrak{x}) + c\}^2} f''(\mathfrak{x}) \\
\mathfrak{z}''' = \frac{6(ac - b)}{\{f(\mathfrak{x}) + c\}^4} \{f'(\mathfrak{x})\}^3 - \frac{6(ac - b)}{\{f(\mathfrak{x}) + c\}^3} f'(\mathfrak{x})f''(\mathfrak{x}) + \frac{ac - b}{\{f(\mathfrak{x}) + c\}^2} f'''(\mathfrak{x})
\end{gather*}
und erhalten durch Fortschaffung von $a, b, c$ eine Differentialgleichung dritter Ordnung von der Lagrange-Schwarzschen Form:
\hypertarget{lie-tg-III-de-Kap-7-Eq-16}{}
\begin{equation}\tag{16}
\frac{\mathfrak{z}'\mathfrak{z}''' - \frac{3}{2}\mathfrak{z}''^2}{\mathfrak{z}'^2} - F(\mathfrak{x}) = 0.
\end{equation}
Da (16) die Curven der Schaar (15) zu Integralcurven hat, so gestattet es die infinitesimalen Transformationen: $\mathfrak{r},\allowbreak{} \mathfrak{z}\mathfrak{r},\allowbreak{} \mathfrak{z}^2\mathfrak{r}$, und es bleibt in Folge dessen nur noch übrig die Function $F(\mathfrak{x})$ in allgemeinster Weise so zu bestimmen, dass (16) auch die infinitesimalen Transformationen: $\mathfrak{p},\allowbreak{} \mathfrak{x}\mathfrak{p},\allowbreak{} \mathfrak{x}^2\mathfrak{p}$ zulässt.

Soll die Differentialgleichung (16) die infinitesimale Transformation $\mathfrak{p}$ gestatten, so muss nothwendig $F'(\mathfrak{x}) = 0$, also $F(\mathfrak{x}) = \mathrm{const.} = \mathsf{A}$ sein. Soll sie ausserdem auch noch $\mathfrak{x}\mathfrak{p}$ gestatten, so muss die Gleichung:
\hypertarget{lie-tg-III-de-Kap-7-Eq-17}{}
\begin{equation}\tag{17}
\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2 - \mathsf{A}\mathfrak{z}'^2 = 0
\end{equation}
in den Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{z}',\allowbreak{} \mathfrak{z}'',\allowbreak{} \mathfrak{z}'''$ die infinitesimale Transformation:
\[
Uf = \mathfrak{x}\frac{\partial f}{\partial \mathfrak{x}} - \mathfrak{z}'\frac{\partial f}{\partial \mathfrak{z}'} - 2\mathfrak{z}''\frac{\partial f}{\partial \mathfrak{z}''} - 3\mathfrak{z}'''\frac{\partial f}{\partial \mathfrak{z}'''}
\]
gestatten, die aus $\mathfrak{x}\mathfrak{p}$ durch Erweiterung entsteht (s. Abschn. I, § 132, S. 549 f.). Hierzu ist nothwendig und hinreichend, dass der Ausdruck:
\[
U\bigl(\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2 - \mathsf{A}\mathfrak{z}'^2\bigr) = -\mathfrak{z}'\mathfrak{z}''' + 2\mathsf{A}\mathfrak{z}'^2 + 6\mathfrak{z}''^2 - 3\mathfrak{z}'\mathfrak{z}'''
\]
vermöge \hyperlink{lie-tg-III-de-Kap-7-Eq-17}{(17)} verschwindet, es muss also $\mathsf{A}$ gleich Null sein. Endlich haben wir noch zu untersuchen, ob die Gleichung:
\hypertarget{lie-tg-III-de-Kap-7-Eq-18}{}
\begin{equation}\tag{18}
\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2 = 0
\end{equation}
die infinitesimale Transformation $\mathfrak{x}^2\mathfrak{p}$ gestattet. Wir finden, dass sie es wirklich thut, denn aus $\mathfrak{x}^2\mathfrak{p}$ ergiebt sich durch Erweiterung die Transformation:
\Folio{134}{Kapitel 7}{lie-III-contents}{\PrintNumber{134}{134}}\[
Vf = \mathfrak{x}^2\frac{\partial f}{\partial \mathfrak{x}} - 2\mathfrak{x}\mathfrak{z}'\frac{\partial f}{\partial \mathfrak{z}'} - (4\mathfrak{x}\mathfrak{z}'' + 2\mathfrak{z}')\frac{\partial f}{\partial \mathfrak{z}''} - (6\mathfrak{x}\mathfrak{z}''' + 6\mathfrak{z}'')\frac{\partial f}{\partial \mathfrak{z}'''}
\]
und der Ausdruck:
\[
V\bigl(\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2\bigr) = -2\mathfrak{x}\mathfrak{z}'\mathfrak{z}''' + 12\mathfrak{x}\mathfrak{z}''^2 + 6\mathfrak{z}'\mathfrak{z}'' - 6\mathfrak{x}\mathfrak{z}'\mathfrak{z}''' - 6\mathfrak{z}'\mathfrak{z}''
\]
verschwindet vermöge \hyperlink{lie-tg-III-de-Kap-7-Eq-18}{(18)}.

Damit ist bewiesen\EDNote{fn19}{134}{*)}{Die Theorie der Differentialinvarianten (s. Abschn. I, Kap. 25) führt in einfacherer Weise zur Bestimmung aller Differentialgleichungen, die bei einer vorgelegten Gruppe von Punkttransformationen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ invariant bleiben. Später soll das auch näher ausgeführt werden, hier wollten wir aber von der Theorie der Differentialinvarianten noch keinen Gebrauch machen.}, dass (18) die einzige Differentialgleichung dritter Ordnung ist, die bei der Gruppe D invariant bleibt; die $\infty^3$ Integralcurven:
\hypertarget{lie-tg-III-de-Kap-7-Eq-19}{}
\begin{equation}\tag{19}
\mathfrak{z} = \frac{a\mathfrak{x} + b}{\mathfrak{x} + c}
\end{equation}
von \hyperlink{lie-tg-III-de-Kap-7-Eq-18}{(18)} bilden daher die einzige bei der Gruppe D invariante Schaar von $\infty^3$ Curven.

Wir schreiben die Curvenschaar (19) folgendermassen:
\hypertarget{lie-tg-III-de-Kap-7-Eq-20}{}
\begin{equation}\tag{20}
\mathfrak{x}\mathfrak{z} + x\mathfrak{x} + y\mathfrak{z} + z = 0,
\end{equation}
indem wir wie früher die drei Parameter der Schaar $x, y, z$ nennen. Die Bedingung dafür, dass sich zwei unendlich benachbarte Curven unsrer Schaar berühren, erscheint dann in der Gestalt:
\hypertarget{lie-tg-III-de-Kap-7-Eq-21}{}
\begin{equation}\tag{21}
dz^2 + y^2 dx^2 + x^2 dy^2 + (4z - 2xy)dx\,dy - 2x\,dy\,dz - 2y\,dz\,dx = 0,
\end{equation}
sie hat also die Form (3) und ihre Determinante:
\[
\begin{vmatrix}
y^2 & 2z - xy & -y \\
2z - xy & x^2 & -x \\
-y & -x & 1
\end{vmatrix}
= -4(z - xy)^2
\]
verschwindet auch nicht identisch. Nunmehr suchen wir die Gruppe D$'$, durch welche die Parameter $x, y, z$ der Schaar (20) bei der Gruppe D transformirt werden, und finden in der auf \mbox{\hyperlink{lie-tg-III-de-S-131}{S.~131}} angegebenen Weise, dass D$'$ die Form hat:
\[
\text{[7]} \quad \boxed{\begin{gathered}
q + xr, \; yq + zr, \; (xy - z)p + y^2 q + yzr \\
p + yr, \; xp + zr, \; x^2 p + (xy - z)q + xzr
\end{gathered}} \;.
\]
Diese Gruppe lässt natürlich die Gleichung \hyperlink{lie-tg-III-de-Kap-7-Eq-21}{(21)} invariant, ausserdem lässt sie auch noch die Fläche zweiten Grades: $z - xy = 0$ invariant, ja sie ist sogar die grösste projective Gruppe des Raumes $x, y, z$, bei der diese Fläche in sich übergeht. Hieraus folgt unmittelbar, dass
\Folio{135}{Kapitel 7}{lie-III-contents}{\PrintNumber{135}{135}}die Gruppe [7] primitiv ist; man kann dies jedoch auch dadurch einsehen, dass man untersucht, wie die Richtungen durch einen festgehaltenen Punkt von allgemeiner Lage transformirt werden; ein Punkt von allgemeiner Lage ist dabei jeder Punkt, der nicht auf der Fläche: $z - xy = 0$ liegt.

Der Fall, dass die auf \mbox{\hyperlink{lie-tg-III-de-S-128}{S.~128}} f. mit $\mathfrak{G}$ bezeichnete Gruppe reducibel ist, wäre hiermit erledigt, von jetzt ab wollen wir daher vorvoraussetzen, dass $\mathfrak{G}$ irreducibel ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{35}

Nach Abschn. II, Theor. 69, S.~433 ist jede irreducible Berührungstransformationsgruppe der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ entweder sechs-, oder sieben- oder zehngliedrig und kann stets durch eine geeignete Berührungstransformation auf eine der drei Formen:
\hypertarget{lie-tg-III-de-Kap-7-Eq-E}{}
\begin{gather}
\mathfrak{p},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r} \tag{E} \\
\mathfrak{p},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q} + 2\mathfrak{z}\mathfrak{r} \tag{F} \\
\left\{
\begin{gathered}
\mathfrak{p},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r} \\
\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q} + 2\mathfrak{z}\mathfrak{r},\; (\mathfrak{z} - \mathfrak{x}\mathfrak{y})\mathfrak{p} - \frac{1}{2}\mathfrak{y}^2\mathfrak{q} - \frac{1}{2}\mathfrak{x}\mathfrak{y}^2\mathfrak{r},\; \frac{1}{2}\mathfrak{x}^2\mathfrak{p} + \mathfrak{z}\mathfrak{q} + \mathfrak{x}\mathfrak{z}\mathfrak{r} \\
(\mathfrak{x}\mathfrak{z} - \frac{1}{2}\mathfrak{x}^2\mathfrak{y})\mathfrak{p} + (\mathfrak{y}\mathfrak{z} - \frac{1}{2}\mathfrak{x}\mathfrak{y}^2)\mathfrak{q} + (\mathfrak{z}^2 - \frac{1}{4}\mathfrak{x}^2\mathfrak{y}^2)\mathfrak{r}
\end{gathered}
\right. \tag{H}
\end{gather}
gebracht werden; dabei sind $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ die Coordinaten der Linienelemente in der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$.

Wir wissen ferner (a. a. O. Theor. 71, S.~439), dass jede irreducible Berührungstransformationsgruppe der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ nur eine Schaar von $\infty^3$ Curven invariant lässt und dass diese Schaar für die Gruppen E, F, H die uns schon geläufige Form:
\hypertarget{lie-tg-III-de-Kap-7-Eq-22}{}
\begin{equation}\tag{22}
\mathfrak{z} = x + 2y\mathfrak{x} + z\mathfrak{x}^2
\end{equation}
besitzt. Wir müssen daher jetzt die Gruppen E$'$, F$'$ und H$'$ aufstellen, durch welche die Parameter $x, y, z$ der Schaar (22) bei den Gruppen E, F, H transformirt werden und müssen untersuchen, ob E$'$, F$'$, H$'$ primitiv sind oder nicht.

Die Gruppen E$'$ und F$'$ brauchen wir gar nicht aufzustellen, denn wir können schon so einsehen, dass sie imprimitiv sind. In der That, die Gruppen E und F enthalten beide eine eingliedrige invariante Untergruppe, nämlich $\mathfrak{r}$, hieraus aber ergiebt sich wie auf \mbox{\hyperlink{lie-tg-III-de-S-132}{S.~132}}, dass die Gruppen E$'$ und F$'$ in den Veränderlichen $x, y, z$ beide die lineare partielle Differentialgleichung:
\[
\frac{\partial f}{\partial x} = 0
\]
invariant lassen, dass sie also wirklich beide imprimitiv sind.

\Folio{136}{Kapitel 7}{lie-III-contents}{\PrintNumber{136}{136}}
Um die Gruppe H$'$ zu finden bemerken wir zunächst, dass unter den infinitesimalen Transformationen von H die folgenden sechs:
\hypertarget{lie-tg-III-de-Kap-7-Eq-23}{}
\begin{equation}\tag{23}
\mathfrak{r},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{p},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q} + 2\mathfrak{z}\mathfrak{r}
\end{equation}
aus den infinitesimalen Punkttransformationen:
\[
\mathfrak{r},\; \mathfrak{x}\mathfrak{r},\; \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{p},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{x}\mathfrak{p} + 2\mathfrak{z}\mathfrak{r}
\]
der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ durch Erweiterung entstanden sind. Auf Grund von \mbox{\hyperlink{lie-tg-III-de-S-131}{S.~131}} f. können wir daher unmittelbar die infinitesimalen Transformationen angeben, durch welche die Parameter $x, y, z$ der Schaar (22) bei den Transformationen \hyperlink{lie-tg-III-de-Kap-7-Eq-23}{(23)} transformirt werden, sie lauten:
\hypertarget{lie-tg-III-de-Kap-7-Eq-24}{}
\begin{equation}\tag{24}
p,\; \frac{1}{2}q,\; \frac{1}{2}r,\; -(2yp + zq),\; -(yq + 2zr),\; 2xp + yq.
\end{equation}

Es sei andrerseits:
\[
\mathfrak{X}f = \mathfrak{a}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\mathfrak{p} + \mathfrak{b}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\mathfrak{q} + \mathfrak{c}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\mathfrak{r}
\]
eine der Gruppe H angehörige wirkliche infinitesimale Berührungstransformation, die nicht durch Erweiterung einer infinitesimalen Punkttransformation der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ entstanden ist. Um die infinitesimale Transformation:
\[
Xf = \xi(x, y, z)p + \eta(x, y, z)q + \zeta(x, y, z)r
\]
zu finden, durch welche die Parameter der Schaar (22) bei $\mathfrak{X}f$ transformirt werden, schreiben wir die Curvenschaar (22) als eine Schaar von $\infty^3$ Element-$M_1$ der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$, also wie folgt (s. Abschn. II, S. 12 ff.):
\hypertarget{lie-tg-III-de-Kap-7-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{alignedat}{2}
\mathfrak{z} &= x +{} & 2y\mathfrak{x} &+ z\mathfrak{x}^2 \\
\mathfrak{y} &= & 2y\phantom{\mathfrak{x}} &+ 2z\mathfrak{x};
\end{alignedat}
\right.
\end{equation}
sodann bestimmen wir $\xi, \eta, \zeta$ derart als Functionen von $x, y, z$ allein, dass das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-7-Eq-25}{(25)} in den sechs Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z},\allowbreak{} x,\allowbreak{} y,\allowbreak{} z$ die infinitesimale Transformation:
\[
\mathfrak{X}f + Xf
\]
gestattet.

Wählen wir zum Beispiel: $\mathfrak{X}f = \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r}$, so müssen $\xi, \eta, \zeta$ solche Functionen von $x, y, z$ allein werden, dass die beiden Gleichungen:
\begin{align*}
\frac{1}{2}\mathfrak{y}^2 &= 2y\mathfrak{y} + 2z\mathfrak{x}\mathfrak{y} + \xi + 2\eta\mathfrak{x} + \zeta\mathfrak{x}^2 \\
0 &= 2z\mathfrak{y} + 2\eta + 2\zeta\mathfrak{x}
\end{align*}
vermöge \hyperlink{lie-tg-III-de-Kap-7-Eq-25}{(25)} zu Identitäten werden, es ergiebt sich also:
\[
Xf = -2(y^2 p + yzq + z^2 r).
\]
In derselben Weise finden wir, wenn
\[
\mathfrak{X}f = \frac{1}{2}\mathfrak{x}^2\mathfrak{p} + \mathfrak{z}\mathfrak{q} + \mathfrak{x}\mathfrak{z}\mathfrak{r}
\]
gewählt wird:
\[
Xf = \frac{1}{2}(xq + 2yr).
\]
\Folio{137}{Kapitel 7}{lie-III-contents}{\PrintNumber{137}{137}}Die zwei noch fehlenden infinitesimalen Transformationen von H$'$ brauchen wir nicht in dieser Weise zu berechnen, denn wir können sie aus den schon bekannten Transformationen durch Klammeroperation erhalten, ebenso wie wir in Abschn. II auf S. 432 die beiden letzten infinitesimalen Transformationen der Gruppe H fanden.

Schliesslich erkennen wir, dass die Gruppe H$'$ die folgende Form hat:
\hypertarget{lie-tg-III-de-Kap-7-Eq-Hp}{}
\begin{equation}\tag{H$'$}
\left\{
\begin{gathered}
p,\; q,\; r,\; 2yp + zq,\; xp - zr,\; xq + 2yr,\; xp + yq + zr, \\
x^2 p + xyq + y^2 r,\; y^2 p + yzq + z^2 r \\
2xyp + (y^2 + xz)q + 2yzr;
\end{gathered}
\right.
\end{equation}
dass sie primitiv ist, folgt schon daraus, dass sie die beiden primitiven Gruppen (B$'$) und (C$'$) als Untergruppen enthält.

Die Gruppe H$'$ lässt natürlich die bekannte Gleichung:
\begin{equation}\tag{13}
dy^2 - dx\,dz = 0
\end{equation}
invariant. Führen wir daher wie auf \mbox{\hyperlink{lie-tg-III-de-S-132}{S.~132}} $\frac{x - z}{2}$ als neues $x$ und $\frac{x + z}{2i}$ als neues $z$ ein, so erhalten wir aus H$'$ eine neue zehngliedrige Gruppe, bei der die Gleichung:
\begin{equation}\tag{14}
dx^2 + dy^2 + dz^2 = 0
\end{equation}
invariant bleibt. Diese neue Gruppe lautet:
\[
[8] \qquad \boxed{\begin{gathered}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr,\; U \\
2xU - Sp,\; 2yU - Sq,\; 2zU - Sr \\
U = xp + yq + zr,\; S = x^2 + y^2 + z^2
\end{gathered}}
\]
sie besteht aus allen Euklidischen Bewegungen, allen Aehnlichkeitstransformationen und endlich aus allen Transformationen durch reciproke Radien oder, was auf dasselbe hinauskommt\EDNote{fn20}{137}{*)}{\gesperrt{Liouville} hat zuerst gezeigt, dass sich die allgemeinste conforme Transformation des Raumes $x, y, z$ aus den genannten Transformationen zusammensetzen lässt.}, sie besteht aus allen conformen Punkttransformationen des Raumes $x, y, z$, wir nennen sie deshalb die \textit{conforme Gruppe} dieses Raumes.

Uebrigens hätten wir auch unmittelbar zu der Gruppe [8] kommen können, ohne vorher die Gruppe H$'$ aufzustellen; ein Verfahren hierzu haben wir bereits in Abschnitt II auf S. 458 ff. auseinandergesetzt.

Wir haben die Gruppe H im Vorhergehenden als eine Gruppe von Berührungstransformationen der Ebene $\mathfrak{x},\allowbreak{} \mathfrak{z}$ aufgefasst und sind zu der Gruppe H$'$ dadurch gelangt, dass wir untersuchten, in welcher Weise H die $\infty^3$ Curven der invarianten Schaar (22) unter einander vertauscht. Wir
\Folio{138}{Kapitel 7}{lie-III-contents}{\PrintNumber{138}{138}}können aber H auch als eine Gruppe von Punkttransformationen des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ deuten. Legen wir diese Deutung zu Grunde, so stellt das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-7-Eq-25}{(25)} eine Schaar von $\infty^3$ Curven des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ dar, die bei der Gruppe H invariant bleibt; von der Gruppe H gelangen wir zu H$'$, indem wir die $\infty^3$ Curven des Raumes $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ als Punkte in einem neuen dreifach ausgedehnten Raume $x, y, z$ einführen. Hieraus ergiebt sich, dass die beiden Gruppen H und H$'$ durch eine Berührungstransformation zwischen den beiden Räumen $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ und $x, y, z$ mit einander ähnlich sind und zwar durch die Berührungstransformation, die von dem Gleichungensysteme:
\begin{equation}\tag{25}
\left\{
\begin{alignedat}{2}
\mathfrak{z} &= x +{} & 2y\mathfrak{x} &+ z\mathfrak{x}^2 \\
\mathfrak{y} &= & 2y\phantom{\mathfrak{x}} &+ 2z\mathfrak{x}
\end{alignedat}
\right.
\end{equation}
definirt wird (s. Abschn. II, S. 52 f.).

Nun geht die Gruppe H bei Einführung der neuen Veränderlichen:
\[
\mathfrak{x}_1 = \mathfrak{x},\; \mathfrak{z}_1 = \mathfrak{z} - \frac{1}{2}\mathfrak{x}\mathfrak{y},\; \mathfrak{y}_1 = \frac{1}{2}\mathfrak{y}
\]
über in die zehngliedrige projective Gruppe des linearen Complexes:
\hypertarget{lie-tg-III-de-Kap-7-Eq-26}{}
\begin{equation}\tag{26}
d\mathfrak{z}_1 + \mathfrak{x}_1\,d\mathfrak{y}_1 - \mathfrak{y}_1\,d\mathfrak{x}_1 = 0
\end{equation}
(a. a. O. S.~445 f.). Andrerseits verwandelt sich, wie wir vorhin gesehen haben, die Gruppe H$'$ bei Einführung der neuen Veränderlichen:
\[
x_1 = \frac{x - z}{2},\; y_1 = y,\; z_1 = \frac{x + z}{2i}
\]
in die conforme Gruppe des Raumes $x_1, y_1, z_1$. Hieraus ergiebt sich, dass die Gruppe [4] des linearen Complexes und die conforme Gruppe [8] ebenfalls durch eine Berührungstransformation des dreifach ausgedehnten Raumes mit einander ähnlich sind. Diese Berührungstransformation ist durch das Gleichungensystem:
\hypertarget{lie-tg-III-de-Kap-7-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{aligned}
\mathfrak{z}_1 &= x_1 + i z_1 + y_1 \mathfrak{x}_1 \\
\mathfrak{y}_1 &= y_1 - (x_1 - i z_1)\mathfrak{x}_1
\end{aligned}
\right.
\end{equation}
definirt, wo $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ der Raum des linearen Complexes, $x_1, y_1, z_1$ der Raum der conformen Gruppe ist; sie verwandelt die Punkte des Raumes $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ in die Geraden des Raumes $x_1, y_1, z_1$, welche den Kugelkreis treffen, umgekehrt verwandelt sie die Complexgeraden des Raumes $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ in die Punkte des Raumes $x_1, y_1, z_1$. Besonders wichtig ist aber diese Berührungstransformation dadurch, dass sie die Geraden des Raumes $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ in die Kugeln des Raumes $x_1, y_1, z_1$ überführt und auf diese Weise die Plückersche Liniengeometrie in eine Kugelgeometrie verwandelt\EDNote{fn21}{138}{*)}{Die im Text erwähnte Berührungstransformation entdeckte \gesperrt{Lie} im Jahre 1870 und begründete auf dieselbe eine Kugelgeometrie und einen merkwürdigen Zusammenhang zwischen Linien- und Kugelgeometrie, sowie zwischen projectiver und metrischer Geometrie. Da einige Verfasser diese wichtigen Entdeckungen als Ausführungen von Ideen des Herrn \gesperrt{Noether} darstellen, soll hier der factische Zusammenhang angegeben werden. Im Anfange des Jahres 1869 veröffentlichte \gesperrt{Lie} in den Verh. d. G. d. W. zu Christiania eine Darstellung des Imaginären in der ebenen Geometrie. Die Anwendung derselben auf die Dualität führte ihn zu der Abbildung gewisser Liniencomplexe auf den Punktraum. In einer im Herbst 1869 erschienenen Fortsetzung beschäftigte sich \gesperrt{Lie} u. a. eingehend mit derjenigen Abbildung, welche der symmetrischen Dualität (d. h. Theorie der reciproken Polaren) entsprach. In einer damals angekündigten Fortsetzung wollte er die Abbildungen untersuchen, welche der nicht symmetrischen Dualität entsprechen; unter diesen Abbildungen findet sich die Abbildung des linearen Complexes auf den Punktraum, welche somit factisch von \gesperrt{Lie} im Februar, wenn auch nur implicite, veröffentlicht worden war. Herr \gesperrt{Noether} stellte später im Laufe desselben Jahres ganz beiläufig wesentlich dieselben Gleichungen zur Abbildung des linearen Complexes auf; seine Note deutet aber keine einzige Anwendung dieser Abbildung an. Das ist der Sachverhalt in historisch richtiger Darstellung (s. Math. Ann. Bd. V, S. 165 u. 166). Die hiermit in Widerspruch stehenden Angaben auf S.~251, Z. 6---15 v. o. ebd. sind falsch und während der Korrektur in Folge eines Missverständnisses hinzugefügt worden.\par Zu der von \gesperrt{Lie} im Jahre 1870 begründeten Kugelgeometrie haben später \gesperrt{Klein} und besonders \gesperrt{Darboux} in den zu seiner im Jahre 1869 eingereichten Preisschrift später (1873) zugefügten Noten wichtige Beiträge geliefert. Herrn \gesperrt{Reyes} ausführliche Untersuchungen über diesen Gegenstand enthalten kaum etwas wesentlich Neues, haben jedoch zur Verbreitung dieser Theorien beigetragen. Unter den späteren Verfassern auf diesem Gebiete verdient Herr \gesperrt{Loria} besonders genannt zu werden.}.

\par\Needspace{5\baselineskip}
\Folio{139}{Kapitel 7}{lie-III-contents}{\PrintNumber{139}{139}}
\LiePar{lie-tg-III-de}{36}

Wir kennen nunmehr alle primitiven Gruppen des dreifach ausgedehnten Raumes und dürfen daher das folgende Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{9} \gesperrt{\textit{Ist eine endliche continuirliche Gruppe des dreifach ausgedehnten Raumes primitiv, so ist sie durch eine Punkttransformation dieses Raumes mit einer von acht gewissen Gruppen ähnlich; diese acht Gruppen sind:}}

1) \gesperrt{\textit{die fünfzehngliedrige allgemeine projective Gruppe des dreifach ausgedehnten Raumes}} ([1] auf \mbox{\hyperlink{lie-tg-III-de-S-124}{S.~124}});

2) \gesperrt{\textit{die zwölfgliedrige allgemeine lineare Gruppe dieses Raumes}} ([2] auf \mbox{\hyperlink{lie-tg-III-de-S-124}{S.~124}});

3) \gesperrt{\textit{die elfgliedrige specielle lineare Gruppe}} ([3] auf \mbox{\hyperlink{lie-tg-III-de-S-124}{S.~124}});

4) \gesperrt{\textit{die zehngliedrige projective Gruppe eines nicht ausgearteten linearen Complexes}} ([4] auf \mbox{\hyperlink{lie-tg-III-de-S-125}{S.~125}});

5) \gesperrt{\textit{die sechsgliedrige projective Gruppe einer nicht ausgearteten Fläche zweiten Grades oder, was auf dasselbe hinauskommt, die Gruppe aller Bewegungen des nicht-euklidischen Raumes}} ([7] auf \mbox{\hyperlink{lie-tg-III-de-S-134}{S.~134}});

6) \gesperrt{\textit{die sechsgliedrige Gruppe aller Euklidischen Bewegungen}} ([5] auf \mbox{\hyperlink{lie-tg-III-de-S-132}{S.~132}});

\Folio{140}{Kapitel 7}{lie-III-contents}{\PrintNumber{140}{140}}
7) \gesperrt{\textit{die siebengliedrige Gruppe aller Euklidischen Bewegungen und aller Aehnlichkeitstransformationen}} ([6] auf \mbox{\hyperlink{lie-tg-III-de-S-132}{S.~132}});

8) \gesperrt{\textit{die zehngliedrige Gruppe aller Transformationen durch reciproke Radien}} ([8] auf \mbox{\hyperlink{lie-tg-III-de-S-137}{S.~137}}).

Unter den acht in diesem Theoreme aufgezählten Gruppen enthalten vier, nämlich die zweite, dritte, sechste und siebente die Gruppe:
\[
p,\; q,\; r
\]
aller Translationen als invariante Untergruppe. Die fünfte enthält zwei zu einander reciproke einfach transitive Gruppen als invariante Untergruppen, es sind das die beiden Gruppen:
\[
\boxed{q + xr,\; yq + zr,\; (xy - z)p + y^2 q + yzr}
\]
und:
\[
\boxed{p + yr,\; xp + zr,\; x^2 p + (xy - z)q + xzr}
\]
von denen die erste alle Erzeugenden: $x = a$, $z = ay$, die zweite alle Erzeugenden: $y = b$, $z = bx$ der Fläche: $z - xy = 0$ in Ruhe lässt.

Einfache Gruppen giebt es unter unsern acht nur drei, nämlich die erste (s. Abschn. I, Theor. 97, S.~560), die vierte (s. Abschn. II, Theor. 70, S.~437) und die achte, die mit der vierten durch eine Berührungstransformation des Raumes $x, y, z$ ähnlich und daher auch mit ihr gleichzusammengesetzt ist.

Auf Grund der gewonnenen Ergebnisse gelangen wir ohne Schwierigkeit noch zu dem nachstehenden

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{10} \gesperrt{\textit{Im dreifach ausgedehnten Raume giebt es nur dreierlei einfache Gruppen von Punkttransformationen, die mit keiner Gruppe von Punkttransformationen auf der Ebene oder auf der Geraden gleichzusammengesetzt sind. Es sind das:}}

1) \gesperrt{\textit{die allgemeine projective Gruppe,}}

2) \gesperrt{\textit{die zehngliedrige projective Gruppe eines linearen Complexes,}}

3) \gesperrt{\textit{die zehngliedrige Gruppe der reciproken Radien und alle mit diesen drei durch Punkttransformationen ähnlichen Gruppen.}}

\gesperrt{\textit{Unter den genannten drei Gruppen sind die beiden letzten mit einander gleichzusammengesetzt und ausserdem durch eine Berührungstransformation des dreifach ausgedehnten Raumes ähnlich.}}

\par\Needspace{10\baselineskip}
\Folio{141}{Kapitel 8}{lie-III-contents}{\PrintNumber{141}{141}}
\LieKapitel{lie-tg-III-de}{8}{Bestimmung gewisser imprimitiver Gruppen des dreifach ausgedehnten Raumes.}{Kapitel 8. Bestimmung gewisser imprimitiver Gruppen des dreifach ausgedehnten Raumes.}

Im gewöhnlichen Raume $x, y, z$ kann man im Ganzen drei Arten von imprimitiven Gruppen unterscheiden. Es sind das die folgenden:

I. Gruppen, bei denen eine Schaar von $\infty^1$ Flächen: $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant bleibt, die sich nicht in eine invariante Schaar von $\infty^2$ Curven zerlegen lässt; es darf also bei einer derartigen Gruppe keine Curvenschaar von der Form:
\[
\varphi(x, y, z) = \mathrm{const.}, \quad \psi(x, y, z) = \mathrm{const.}
\]
invariant bleiben.

II. Gruppen, bei denen eine Schaar von $\infty^2$ Curven:
\[
\varphi(x, y, z) = \mathrm{const.}, \quad \psi(x, y, z) = \mathrm{const.}
\]
invariant bleibt, die sich nicht in eine invariante Schaar von $\infty^1$ Flächen anordnen lässt; bei einer solchen Gruppe darf keine Flächenschaar von der Form:
\[
\Omega(\varphi(x, y, z), \; \psi(x, y, z)) = \mathrm{const.}
\]
invariant bleiben.

III. Gruppen, die eine Schaar von $\infty^2$ Curven invariant lassen und die Curven dieser Schaar imprimitiv transformiren; bei jeder solchen Gruppe bleibt also eine Curvenschaar: $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ invariant und zugleich auch mindestens eine Flächenschaar von der Form: $\Omega(\varphi,\allowbreak{} \psi) = \mathrm{const.}$

Jede imprimitive Gruppe des Raumes $x, y, z$ gehört nothwendig zu einer von diesen drei Arten; es kann aber auch vorkommen, dass ein und dieselbe Gruppe zu gleicher Zeit zwei verschiedenen unsrer drei Arten angehört, zum Beispiel werden wir finden, dass eine Gruppe der ersten Art unter Umständen auch zur zweiten gehören kann. Eine wirkliche Klassification der imprimitiven Gruppen des dreifach ausgedehnten Raumes ist also durch unsre Unterscheidung der drei Arten nicht gewonnen.

Wir wollen uns damit begnügen, alle Gruppen von der ersten und zweiten Art zu bestimmen. Die Aufstellung aller Gruppen der dritten Art bietet zwar keine grundsätzlichen Schwierigkeiten, erfordert aber ziemlich weitläufige Rechnungen; wir werden uns deshalb mit der Bestimmung dieser Gruppen nicht aufhalten, sondern uns auf einige allgemeine Bemerkungen über sie beschränken.

\Folio{142}{Kapitel 8}{lie-III-contents}{\PrintNumber{142}{142}}
\begin{center}\textbf{I. Gruppen, die eine Flächenschaar: $\varphi = \mathrm{const.}$, aber keine Curvenschaar von der Form: $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ invariant lassen.}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{37}

Wir führen vor allen Dingen die Function $\varphi(x, y, z)$ als neues $z$ ein, unsre Aufgabe kommt dann darauf hinaus, alle Gruppen des Raumes $x, y, z$ zu bestimmen, bei denen die Ebenenschaar: $z = \mathrm{const.}$, dagegen keine Curvenschaar von der Form: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant bleibt.

Ist $G_m$ eine $m$-gliedrige Gruppe von dieser Beschaffenheit, so wird die Veränderliche $z$ bei $G_m$ für sich transformirt und zwar (s. Theor. 1, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}}) höchstens dreigliedrig; zugleich kann man $z$ stets so wählen, dass die infinitesimalen Transformationen von $G_m$ die Form:
\[
\xi_k(x, y, z)p + \eta_k(x, y, z)q + (a_k + b_k z + c_k z^2)r \range{k = 1 \ldots m}
\]
annehmen.

Zunächst betrachten wir die grösste in $G_m$ enthaltene Untergruppe, bei der alle Ebenen: $z = \mathrm{const.}$ in Ruhe bleiben. Diese Untergruppe, die nach Abschn. I, S. 307, Satz 5 in der $G_m$ invariant ist, sei $m_1$-gliedrig und heisse $G_{m_1}$. Wir behaupten, dass auch bei der $G_{m_1}$ keine Curvenschaar: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant bleibt. Bewiesen werden muss das natürlich nur, wenn $m > m_1$.

In der That, gäbe es eine isolirte Curvenschaar: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, die bei der $G_{m_1}$ invariant bliebe, so müsste diese Schaar bei jeder Transformation der $G_m$ wieder in eine bei der $G_{m_1}$ invariante Schaar übergehen (s. Abschn. I, S. 586, Satz~3), sie würde also, da sie isolirt ist, nothwendig auch bei der $G_m$ invariant bleiben; die $G_m$ wäre somit gar keine Gruppe von der verlangten Beschaffenheit.

Blieben andrerseits bei der $G_{m_1}$ unendlich viele Curvenschaaren von der Form: $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant, so blieben gleichzeitig in jeder Ebene: $z = a$ unendlich viele Schaaren von je $\infty^1$ Curven invariant, es würden also (vgl. \mbox{\hyperlink{lie-tg-III-de-S-59}{S.~59}} ff.) die $\infty^{m_1 - 2}$ oder $\infty^{m_1 - 1}$ Transformationen der $G_{m_1}$, die einen Punkt $x_0, y_0, z_0$ von allgemeiner Lage festhalten, zugleich jede der $\infty^1$ in die Ebene $z = z_0$ fallenden Richtungen durch $x_0, y_0, z_0$ stehen lassen. Nun ist $m - m_1 \leqq 3$ und die $G_m$ ist sicher transitiv, sie enthält daher höchstens $\infty^{m_1}$ Transformationen, die $x_0, y_0, z_0$ invariant lassen; diese Transformationen würden unter der gemachten Voraussetzung die $\infty^1$ besprochenen Richtungen durch den Punkt $x_0, y_0, z_0$ höchstens zweigliedrig transformiren und infolgedessen (s. \mbox{\hyperlink{lie-tg-III-de-S-28}{S.~28}}) mindestens eine von diesen Richtungen in Ruhe
\Folio{143}{Kapitel 8}{lie-III-contents}{\PrintNumber{143}{143}}lassen; dann aber gäbe es eine bei der $G_m$ invariante Curvenschaar von der Form: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, was doch nicht sein darf.

Damit ist unsre Behauptung bewiesen, ausserdem aber eröffnet sich uns auch ein Weg, um alle Gruppen von der verlangten Beschaffenheit aufzustellen:

Wir bestimmen zuerst alle Gruppen von der verlangten Beschaffenheit, bei denen die Ebenen: $z = \mathrm{const.}$ alle invariant bleiben oder, wie wir es ausdrücken, nullgliedrig transformirt werden. Ist $G_m$ eine der gefundenen Gruppen, so fügen wir in allgemeinster Weise eine solche infinitesimale Transformation:
\[
\xi(x, y, z)p + \eta(x, y, z)q + r
\]
hinzu, dass eine $(m + 1)$-gliedrige Gruppe entsteht, in der die $G_m$ als invariante Untergruppe enthalten ist: auf diese Weise erhalten wir alle Gruppen von der verlangten Beschaffenheit, bei denen die Ebenen: $z = \mathrm{const.}$ eingliedrig transformirt werden, u. s. w.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{38}

\begin{center}\gesperrt{Die Ebenen: $z = \mathrm{const.}$ werden nullgliedrig transformirt.}\end{center}

Jede $m$-gliedrige Gruppe $G_m$ von der hier gesuchten Art hat die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-1}{}
\begin{equation}\tag{1}
\xi_k(x, y, z)p + \eta_k(x, y, z)q \range{k = 1 \ldots m}.
\end{equation}
Da sie keine Curvenschaar: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant lassen darf, so muss sie die Punkte jeder Ebene: $z = a$ von allgemeiner Lage primitiv transformiren, das heisst, die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-8-Eq-1}{(1)} müssen, wenn $z$ als Constante betrachtet wird, eine primitive Gruppe in den beiden Veränderlichen $x$ und $y$ erzeugen. Nun ist nach \mbox{\hyperlink{lie-tg-III-de-Thm-5}{Theorem~5}}, \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}} jede primitive Gruppe in zwei Veränderlichen entweder acht- oder sechs- oder fünfgliedrig und jenachdem entweder mit der allgemeinen projectiven oder mit der allgemeinen linearen oder mit der speciellen linearen Gruppe ähnlich, folglich ergiebt sich, dass unsre $G_m$ in den drei Veränderlichen $x, y, z$ durch eine geeignete Transformation von der Gestalt:
\[
x_1 = \alpha(x, y, z), \; y_1 = \beta(x, y, z), \; z_1 = z
\]
entweder auf die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-A}{}
\begin{equation}\tag{A}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xp + Z_{k4} yp + Z_{k5} xq + Z_{k6} yq + {} \\
{} + Z_{k7}(x^2 p + xyq) + Z_{k8}(xyp + y^2 q) \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
oder auf die Form:
\Folio{144}{Kapitel 8}{lie-III-contents}{\PrintNumber{144}{144}}
\hypertarget{lie-tg-III-de-Kap-8-Eq-B}{}
\begin{equation}\tag{B}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xp + Z_{k4} yp + Z_{k5} xq + Z_{k6} yq \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
oder endlich auf die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-C}{}
\begin{equation}\tag{C}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xq + Z_{k4}(xp - yq) + Z_{k5} yp \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
gebracht werden kann. Hier ist von den neuen Veränderlichen der Index wieder fortgelassen; die $Z$ sind Functionen von $z$ allein und zwar dürfen im Falle (A) nicht alle achtreihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-8-Eq-2}{}
\begin{equation}\tag{2}
\left|\,\begin{gathered}
Z_{k1} \ldots Z_{k8} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|
\end{equation}
verschwinden, im Falle (B) nicht alle sechsreihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-8-Eq-3}{}
\begin{equation}\tag{3}
\left|\,\begin{gathered}
Z_{k1} \ldots Z_{k6} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|
\end{equation}
im Falle (C) nicht alle fünfreihigen der Matrix:
\hypertarget{lie-tg-III-de-Kap-8-Eq-4}{}
\begin{equation}\tag{4}
\left|\,\begin{gathered}
Z_{k1} \ldots Z_{k5} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|.
\end{equation}

Es sei $G_m$ zunächst eine $m$-gliedrige Gruppe von der Form (A).

Unter den Transformationen von $G_m$ wählen wir alle die aus, bei denen alle Punkte einer bestimmten Ebene: $z = z_1$ von allgemeiner Lage invariant bleiben. Diese Transformationen bilden eine $(m - 8)$-gliedrige Gruppe $G_{m-8}$, die bei jeder Transformation von $G_m$ in eine Gruppe von derselben Beschaffenheit übergeht; da nun die Ebene: $z = z_1$ bei $G_m$ invariant bleibt, so ergiebt sich, dass $G_{m-8}$ eine invariante Untergruppe von $G_m$ ist.

Betrachten wir jetzt irgend eine andere Ebene: $z = z_2$ von allgemeiner Lage. Die Punkte dieser Ebene werden bei der $G_m$ durch eine achtgliedrige Gruppe $g_8$ transformirt, die mit der $G_m$ isomorph ist, bei der Gruppe $G_{m-8}$ werden sie durch eine mit $G_{m-8}$ isomorphe Gruppe $\gamma$ transformirt. Da $G_{m-8}$ in der $G_m$ invariant ist, so muss $\gamma$ in der $g_8$ invariant sein; berücksichtigen wir überdies, dass die $g_8$ als die allgemeine projective Gruppe der Ebene: $z = z_2$ einfach ist, so erkennen wir, dass $\gamma$ entweder mit der $g_8$ zusammenfällt oder blos aus der identischen Transformation besteht. Zugleich ergiebt sich, dass die $G_{m-8}$ entweder nur die identische Transformation enthält oder die Punkte jeder Ebene: $z = a$ von allgemeiner Lage achtgliedrig transformirt und zwar natürlich durch die allgemeine projective Gruppe dieser Ebene; im zweiten Falle ist die $G_{m-8}$ demnach eine Gruppe von derselben Beschaffenheit wie die $G_m$.

\Folio{145}{Kapitel 8}{lie-III-contents}{\PrintNumber{145}{145}}
Indem wir die eben durchgeführten Betrachtungen auf die $G_{m-8}$ anwenden und in derselben Weise fortfahren, finden wir, dass die $G_m$ eine Reihe von invarianten Untergruppen:
\[
G_{m-8}, \; G_{m-2\mathbin{.}8}, \; G_{m-3\mathbin{.}8} \cdots
\]
enthält. Die letzte dieser Untergruppen besteht blos aus der identischen Transformation, so dass also $m$ ein ganzes Vielfaches von acht ist; jede der übrigen Untergruppen ist in allen vorhergehenden invariant und transformirt die Punkte einer jeden Ebene: $z = a$ von allgemeiner Lage achtgliedrig, durch die allgemeine projective Gruppe dieser Ebene.

Unter den erwähnten Untergruppen giebt es eine achtgliedrige $G_8$, die mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-8-Eq-5}{}
\begin{equation}\tag{5}
p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q
\end{equation}
holoedrisch isomorph ist und die Punkte jeder Ebene: $z = a$ von allgemeiner Lage durch die allgemeine projective Gruppe dieser Ebene transformirt. Halten wir jetzt in der Ebene: $z = z_0$ einen Punkt fest, so werden die Punkte jeder andern Ebene: $z = a$ durch eine sechsgliedrige Gruppe $G_6$ transformirt, die nach Seite 93 entweder einen Punkt oder eine Gerade invariant lässt. Da die Continuität gewahrt bleiben muss, ergiebt sich, dass die $G_6$ stets einen Punkt invariant lässt, es ist demnach jedem Punkte der Ebene: $z = z_0$ in jeder Ebene $z = a$ eindeutig umkehrbar ein Punkt zugeordnet. Denken wir uns nunmehr für einen Punkt der Ebene: $z = z_0$ in jeder Ebene: $z = a$ den zugeordneten Punkt construirt, so erhalten wir eine Curve, und denken wir uns dasselbe für alle $\infty^2$ Punkte der Ebene: $z = z_0$ ausgeführt, so erhalten wir eine Schaar von $\infty^2$ Curven, die augenscheinlich bei unsrer $G_8$ invariant bleibt. Diese Curvenschaar wird durch zwei Gleichungen von der Form:
\[
\lambda(x, z) = \mathrm{const.}, \quad \mu(y, z) = \mathrm{const.}
\]
dargestellt, die nach $x$ und nach $y$ auflösbar sind; wir können daher $\lambda$ als neues $x$ und $\mu$ als neues $y$ einführen. Thun wir das, so verwandelt sich die $G_8$ in eine Gruppe $G_8'$, die nur noch die Veränderlichen $x$ und $y$, dagegen $z$ gar nicht mehr enthält; die Gruppe $G_8'$ endlich ist als achtgliedrige primitive Gruppe in zwei Veränderlichen mit der Gruppe (5) durch eine Punkttransformation ähnlich, es ergiebt sich also, dass unsre $G_8$ durch geeignete Wahl der Veränderlichen $x, y, z$ auf die Form:
\[
[1] \qquad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q}
\]
gebracht werden kann.

\Folio{146}{Kapitel 8}{lie-III-contents}{\PrintNumber{146}{146}}
Führen wir die neuen Veränderlichen $x, y, z$, in denen die $G_8$ die Form [1] erhalten hat, in die $G_m$ ein, so müssen die infinitesimalen Transformationen dieser Gruppe wieder die Form (A) annehmen, denn die $G_m$ transformirt ja die Punkte jeder Ebene: $z = a$ genau so wie die $G_8$. Da nun die $G_8$ in der $G_m$ invariant ist, so müssen wir jetzt noch alle Gruppen von der Form (A) aufsuchen, in denen [1] als invariante Untergruppe enthalten ist. Durch Combination der infinitesimalen Transformationen [1] mit denen von der Form (A) finden wir aber sofort, dass [1] nur dann in einer Gruppe von der Form (A) invariant ist, wenn alle $Z_{ki}$ Constanten sind, wenn also die Gruppe (A) mit [1] zusammenfällt.

Damit ist bewiesen, dass jede Gruppe von der Form (A), die keine Curvenschaar: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant lässt, durch eine Punkttransformation des Raumes $x, y, z$ mit der Gruppe [1] ähnlich ist.

Wir suchen jetzt alle Gruppen von der Form:
\begin{equation}\tag{C}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xq + Z_{k4}(xp - yq) + Z_{k5} yp \\
{\scriptstyle (k = 1 \ldots m),}
\end{gathered}\right.
\end{equation}
die von der Form (B) werden wir nachher sehr leicht finden.

Es leuchtet ein, dass mit den $X_k f$ zugleich auch die verkürzten infinitesimalen Transformationen:
\[
\overline{X}_k f = Z_{k3} xq + Z_{k4}(xp - yq) + Z_{k5} yp \range{k = 1 \ldots m}
\]
eine Gruppe erzeugen; diese letztere braucht allerdings nicht immer $m$-gliedrig zu sein, da aber nach \mbox{\hyperlink{lie-tg-III-de-S-144}{S.~144}} nicht alle fünfreihigen Determinanten der Matrix (4) verschwinden, so ist jedenfalls sicher, dass nicht alle dreireihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-8-Eq-6}{}
\begin{equation}\tag{6}
\left|\,\begin{gathered}
Z_{k3} \quad Z_{k4} \quad Z_{k5} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|
\end{equation}
gleich Null sind. Nun ist die Gruppe: $xq,\allowbreak{} \; xp - yq,\allowbreak{} \; yp$ holoedrisch isomorph mit der allgemeinen projectiven Gruppe: $\mathfrak{p},\allowbreak{} \; -2\mathfrak{x}\mathfrak{p},\allowbreak{} \; -\mathfrak{x}^2\mathfrak{p}$ der einfach ausgedehnten Mannigfaltigkeit $\mathfrak{x}$ (vgl. \mbox{\hyperlink{lie-tg-III-de-S-19}{S.~19}}), andrerseits haben wir in \mbox{\hyperlink{lie-tg-III-de-Kap-3}{Kap.~3}} auf \mbox{\hyperlink{lie-tg-III-de-S-40}{S.~40}} ff. gesehen, dass jede Gruppe von der Form:
\[
\overline{\mathfrak{X}}_k f = Z_{k3}\mathfrak{p} - 2Z_{k4}\mathfrak{x}\mathfrak{p} - Z_{k5}\mathfrak{x}^2\mathfrak{p} \range{k = 1 \ldots m},
\]
für die nicht alle dreireihigen Determinanten der Matrix (6) verschwinden, blos dreigliedrig ist und durch eine Transformation von der Gestalt:
\[
\mathfrak{x}_1 = \frac{\gamma(z) + \mathfrak{x}\varepsilon(z)}{\alpha(z) + \mathfrak{x}\beta(z)}
\]
\Folio{147}{Kapitel 8}{lie-III-contents}{\PrintNumber{147}{147}}in die Gruppe: $\mathfrak{p}_1,\allowbreak{} \mathfrak{x}_1 \mathfrak{p}_1,\allowbreak{} \mathfrak{x}_1^2 \mathfrak{p}_1$ übergeführt werden kann. Es ergiebt sich daher ganz in derselben Weise, dass die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_m f$ auch blos dreigliedrig ist und durch eine Transformation von der Gestalt:
\[
x_1 = \alpha(z)x + \beta(z)y; \quad y_1 = \gamma(z)x + \varepsilon(z)y
\]
auf die Form: $x_1 q_1,\allowbreak{} x_1 p_1 - y_1 q_1,\allowbreak{} y_1 p_1$ gebracht werden kann.

Führen wir die neuen Veränderlichen $x_1, y_1$ in die Gruppe (C) ein und lassen wir sodann den Index fort, so erhält diese Gruppe die Form:
\begin{gather*}
xq + Z_{11}p + Z_{12}q, \; xp - yq + Z_{21}p + Z_{22}q, \; yp + Z_{31}p + Z_{32}q \\
Z_{k1}p + Z_{k2}q \range{k = 4 \ldots m}.
\end{gather*}
Hier führen wir $x + Z_{21}$ als neues $x$ und $y - Z_{22}$ als neues $y$ ein, wodurch die zweite infinitesimale Transformation unsrer Gruppe die einfache Form: $xp - yq$ bekommt, während die andern Transformationen ihre Gestalt entweder gar nicht oder doch nicht wesentlich ändern. Durch Klammeroperation ergiebt sich weiter:
\begin{align*}
(xp - yq, \;\; xq + Z_{11}p + Z_{12}q) &= 2xq - Z_{11}p + Z_{12}q \\
(xp - yq, \; 2xq - Z_{11}p + Z_{12}q) &= 4xq + Z_{11}p + Z_{12}q,
\end{align*}
also enthält unsre Gruppe auch die Transformation $xq$ und ebenso natürlich $yp$. Ferner wird:
\[
(Z_{k1}p + Z_{k2}q, \; xp - yq) = Z_{k1}p - Z_{k2}q,
\]
es treten mithin $Z_{k1}p$ und $Z_{k2}q$ für sich auf; endlich kommt:
\[
(Z_{k1}p, \; xq) = Z_{k1}q, \quad (Z_{k2}q, \; yp) = Z_{k2}p,
\]
demnach hat unsre Gruppe die Form:
\[
[2] \qquad \boxed{xq, \; xp - yq, \; yp, \; Z_1 p, \ldots Z_l p, \; Z_1 q, \ldots Z_l q}\;.
\]
Hier bedeuten $Z_1 \ldots Z_l$ Functionen von $z$, die ganz beliebig sind, nur darf zwischen ihnen keine lineare homogene Relation:
\[
a_1 Z_1 + \cdots + a_l Z_l = 0
\]
mit constanten Coefficienten bestehen. Die Zahl $l$ muss selbstverständlich grösser als Null sein, denn die Gliederzahl $m = 2l + 3$ unsrer Gruppe muss mindestens den Werth fünf haben.

Bemerkenswerth ist, dass man von den $l$ Functionen $Z_1 \ldots Z_l$ eine gleich $1$ setzen kann; führt man nämlich $\frac{x}{Z_1}$ als neues $x$ und $\frac{y}{Z_1}$ als neues $y$ ein, so ergiebt sich die Gruppe:
\[
xq, \; xp - yq, \; yp, \; p, \; \frac{Z_2}{Z_1} p, \ldots \frac{Z_l}{Z_1} p, \; q, \; \frac{Z_2}{Z_1} q, \ldots \frac{Z_l}{Z_1} q.
\]

\Folio{148}{Kapitel 8}{lie-III-contents}{\PrintNumber{148}{148}}
Nachdem wir alle Gruppen von der Form (C) gefunden haben, suchen wir noch alle von der Form:
\begin{equation}\tag{B}
\left\{\begin{gathered}
X_k f = Z_{k1}p + Z_{k2}q + Z_{k3}xp + Z_{k4}yp + Z_{k5}xq + Z_{k6}yq \\
{\scriptstyle (k = 1 \ldots m).}
\end{gathered}\right.
\end{equation}

Aus Abschnitt I, S.~261, Satz 6 wissen wir, dass der Inbegriff aller infinitesimalen Transformationen $(X_i X_k)$ eine Gruppe erzeugt, die in der Gruppe (B) invariant ist. Diese neue Gruppe hat augenscheinlich die Form (C) und transformirt auch die Punkte jeder einzelnen Ebene: $z = z_0$ fünfgliedrig, sie kann daher, wie wir soeben gezeigt haben, durch geeignete Wahl der Veränderlichen auf die Form:
\begin{equation}\tag*{[1]}
xq, \; xp - yq, \; yp, \; Z_1 p \ldots Z_l p, \; Z_1 q \ldots Z_l q
\end{equation}
gebracht werden. Die Gruppe (B) ihrerseits hat bei Einführung der neuen Veränderlichen ihre Form im Wesentlichen bewahrt, sie wird also erhalten, indem man zu der Gruppe [1] noch eine oder mehrere infinitesimale Transformationen von der Form:
\[
Xf = \mathfrak{A}p + \mathfrak{B}q + \mathfrak{C}xq + \mathfrak{D}(xp - yq) + \mathfrak{E}yp + \mathfrak{F}(xp + yq)
\]
hinzufügt, unter $\mathfrak{A},\allowbreak{} \mathfrak{B} \allowbreak{}\ldots \mathfrak{F}$ Functionen von $z$ verstanden.

Um die Form der Functionen $\mathfrak{A} \allowbreak{}\ldots \mathfrak{F}$ zu bestimmen, bilden wir die Transformation:
\[
(Xf, \; xp - yq) = \mathfrak{A}p - \mathfrak{B}q - 2\mathfrak{C}xq + 2\mathfrak{E}yp.
\]
Da diese der Gruppe [1] angehören muss, so können wir schliessen, dass alle vier Transformationen:
\[
\mathfrak{A}p, \; \mathfrak{B}q, \; \mathfrak{C}xq, \; \mathfrak{E}yp
\]
der Gruppe [1] angehören und wir dürfen infolgedessen in der Transformation $Xf$ die Coefficienten $\mathfrak{A},\allowbreak{} \mathfrak{B},\allowbreak{} \mathfrak{C},\allowbreak{} \mathfrak{E}$ gleich Null setzen. Nachdem das geschehen ist, bilden wir die Transformation:
\[
(Xf, \; xq) = 2\mathfrak{D}xq
\]
und erkennen in derselben Weise, dass wir auch $\mathfrak{D}$ gleich Null setzen dürfen. Endlich muss auch die Transformation:
\[
(Z_k p, \; \mathfrak{F}(xp + yq)) = Z_k \mathfrak{F}p
\]
der Gruppe [1] angehören, ferner die Transformation:
\[
(Z_k \mathfrak{F}p, \; \mathfrak{F}(xp + yq)) = Z_k \mathfrak{F}^2 p,
\]
die Transformation: $Z_k \mathfrak{F}^3 p$ und so weiter, da aber die Gruppe [1] nicht unendlich viele unabhängige infinitesimale Transformationen enthalten kann, so ergiebt sich, dass $\mathfrak{F}$ eine blose Constante ist.

Wir sehen hieraus, dass jede Gruppe von der Form (B) durch geeignete Wahl der Veränderlichen die Form:
\Folio{149}{Kapitel 8}{lie-III-contents}{\PrintNumber{149}{149}}\[
[3] \qquad \boxed{xq, \; xp - yq, \; yp, \; xp + yq, \; Z_1 p \ldots Z_l p, \; Z_1 q \ldots Z_l q}
\]
erhalten kann; es versteht sich von selbst, dass man auch hier eine der $l$ Functionen $Z_1 \ldots Z_l$ gleich $1$ setzen darf.

Jetzt sind die in der Ueberschrift des gegenwärtigen Paragraphen bezeichneten Gruppen alle gefunden, wir haben daher den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{8}{1} \textit{Lässt eine Gruppe von Punkttransformationen des Raumes $x, y, z$ alle Ebenen der Schaar: $z = \mathrm{const.}$ in Ruhe, lässt sie dagegen keine Curvenschaar von der Form: $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant, so kann sie durch eine Punkttransformation des Raumes $x, y, z$ auf eine der drei Formen: \textup{[1], \mbox{\hyperlink{lie-tg-III-de-S-145}{S.~145}}, [2], \mbox{\hyperlink{lie-tg-III-de-S-147}{S.~147}}, [3], \mbox{\hyperlink{lie-tg-III-de-S-149}{S.~149}}} gebracht werden.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{39}
\begin{center}
\gesperrt{Die Ebenen: $z = \mathrm{const.}$ werden eingliedrig transformirt.}
\end{center}

In Uebereinstimmung mit dem auf \mbox{\hyperlink{lie-tg-III-de-S-143}{S.~143}} Gesagten fügen wir zunächst zu der Gruppe:
\[
[1] \quad p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q
\]
in allgemeinster Weise eine solche infinitesimale Transformation:
\[
Xf = r + \xi(x, y, z)p + \eta(x, y, z)q
\]
hinzu, dass eine neungliedrige Gruppe entsteht, in der [1] als invariante Untergruppe enthalten ist.

Die infinitesimalen Transformationen:
\begin{align*}
(p, \; Xf) &= \xi_x p + \eta_x q \\
(xp, \; Xf) &= (x\xi_x - \xi)p + x\eta_x q
\end{align*}
müssen der Gruppe [1] angehören, es muss also $\xi$ von $z$ frei sein; ebenso ergiebt sich, dass $\eta$ die Veränderliche $z$ nicht enthält. Bestimmt man $\xi$ und $\eta$ wirklich, was gar keine Schwierigkeiten macht, so findet man, dass $\xi p + \eta q$ eine infinitesimale Transformation der Gruppe [1] ist. Unsre neungliedrige Gruppe hat demzufolge die Form:
\[
[4] \qquad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q, \; r}\;.
\]

Zweitens fügen wir zu der Gruppe:
\[
[2] \quad xq, \; xp - yq, \; yp, \; Z_1 p \ldots Z_l p, \; Z_1 q \ldots Z_l q
\]
eine infinitesimale Transformation von der Form:
\[
Xf = r + \xi(x, y, z)p + \eta(x, y, z)q
\]
hinzu.

Da die infinitesimalen Transformationen:
\Folio{150}{Kapitel 8}{lie-III-contents}{\PrintNumber{150}{150}}
\begin{align*}
(Z_1 q, \; Xf) &= Z_1 \xi_y p + (Z_1 \eta_y - Z_1')q \\
(xq, \; Xf) &= x\xi_y p + (x\eta_y - \xi)q
\end{align*}
der Gruppe [2] angehören müssen, so ergiebt sich:
\begin{align*}
Z_1 \xi_y &= ax + by + \sum_{1}^{l}{}^{k} c_k Z_k \\
x\xi_y &= a'x + b'y + \sum_{1}^{l}{}^{k} c_k' Z_k,
\end{align*}
also ist:
\[
x\left(ax + by + \sum_{1}^{l}{}^{k} c_k Z_k\right) = Z_1\left(a'x + b'y + \sum_{1}^{l}{}^{k} c_k' Z_k\right),
\]
woraus folgt, dass $a' = c_1$ ist, während die übrigen Constanten alle verschwinden. Wir haben nunmehr: $\xi_y = c_1$ und: $\xi = c_1 y + \varphi(x,\allowbreak{} z)$, hier aber können wir $c_1$ ohne Weiteres gleich Null setzen, weil unsre Gruppe die infinitesimale Transformation $yp$ enthält; demnach wird $\xi$ frei von $y$ und natürlich ebenso $\eta$ frei von $x$.

Durch Bildung der Transformationen:
\[
(Z_1 p, \; Xf), \quad (xp - yq, \; Xf)
\]
erkennen wir jetzt, dass Gleichungen von der Form:
\begin{align*}
Z_1 \xi_x - Z_1' &= \mathfrak{a}x + \sum_{1}^{l}{}^{k} \mathfrak{c}_k Z_k \\
x\xi_x - \xi &= \mathfrak{a}'x + \sum_{1}^{l}{}^{k} \mathfrak{c}_k' Z_k
\end{align*}
bestehen. Durch Verbindung dieser Gleichungen ergiebt sich, dass $\mathfrak{a}$ gleich Null ist und dass $\xi$ die Form:
\[
\xi = \alpha(z)x + \beta(z)
\]
besitzt; in derselben Weise erhalten wir für $\eta$ die Form:
\[
\eta = \gamma(z)y + \varepsilon(z).
\]
Ferner muss auch die Transformation:
\[
(xq, \; Xf) = \{\gamma(z)x - \alpha(z)x - \beta(z)\}q
\]
der Gruppe [2] angehören, es muss also $\gamma(z) - \alpha(z)$ gleich einer Constanten sein, während $\beta(z)$ und ebenso $\varepsilon(z)$ die Form:
\[
\sum_{1}^{l}{}^{k} C_k Z_k
\]
haben muss. Wir können infolgedessen $Xf$ ohne Weiteres in der Form:
\[
Xf = r + \alpha(z)\{xp + yq\}
\]
\Folio{151}{Kapitel 8}{lie-III-contents}{\PrintNumber{151}{151}}voraussetzen. Hier führen wir endlich $f(z)x$ als neues $x$ und $f(z)y$ als neues $y$ ein, indem wir $f(z)$ aus der Differentialgleichung:
\[
f'(z) + \alpha(z) \mathbin{.} f(z) = 0
\]
bestimmen; dadurch wird $Xf$ einfach $= r$.

Die gesuchte Gruppe hat nunmehr die Gestalt:
\[
xq, \; xp - yq, \; yp, \; Z_1 p \ldots Z_l p, \; Z_1 q \cdots Z_l q, \; r,
\]
wo noch die Functionen $Z_1 \ldots Z_l$ zu bestimmen sind. Zu diesem Zwecke bilden wir die infinitesimale Transformation:
\[
(r, \; Z_k p) = Z_k' p
\]
die nothwendig die Form:
\[
\sum_{1}^{l}{}^{\nu} b_{k\nu} Z_\nu p,
\]
besitzen muss. Hieraus ergiebt sich, dass die $Z_k$ den $l$ Differentialgleichungen:
\[
Z_k' = \sum_{1}^{l}{}^{\nu} b_{k\nu} Z_\nu \range{k = 1 \ldots l}
\]
genügen; Differentialgleichungen von dieser Form sind uns aber schon auf \mbox{\hyperlink{lie-tg-III-de-S-43}{S.~43}} begegnet; wir finden daher, dass die gesuchte Gruppe die Form:
\[
[5] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; r \\
e^{\lambda_k z} p, \; ze^{\lambda_k z} p, \ldots z^{m_k} e^{\lambda_k z} p \\
e^{\lambda_k z} q, \; ze^{\lambda_k z} q, \ldots z^{m_k} e^{\lambda_k z} q \\
{\scriptstyle (k = 1, 2 \ldots h;\; h > 0)}
\end{gathered}}
\]
besitzt. Hier sind $m_1, m_2 \ldots m_h$ positive ganze Zahlen, deren Summe gleich $l - h$ sein muss, dagegen sind $\lambda_1,\allowbreak{} \lambda_2 \allowbreak{}\ldots \lambda_h$ ganz beliebige Zahlen, unter denen nur keine zwei einander gleich sein dürfen.

Drittens haben wir zu der Gruppe:
\[
[3] \quad xq, \; xp - yq, \; yp, \; xp + yq, \; Z_1 p, \ldots Z_l p, \; Z_1 q, \ldots Z_l q
\]
eine infinitesimale Transformation von der Form:
\[
r + \xi(x, y, z)p + \eta(x, y, z)q
\]
hinzuzufügen. Wir finden durch genau dieselben Rechnungen wie im zweiten Fall die Gruppe:
\[
[6] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; xp + yq, \; r \\
e^{\lambda_k z} p, \; ze^{\lambda_k z} p, \ldots z^{m_k} e^{\lambda_k z} p \\
e^{\lambda_k z} q, \; ze^{\lambda_k z} q, \ldots z^{m_k} e^{\lambda_k z} q \\
{\scriptstyle (k = 1, 2 \ldots h;\; h > 0)}
\end{gathered}}\;.
\]

\Folio{152}{Kapitel 8}{lie-III-contents}{\PrintNumber{152}{152}}
Hiermit sind alle Gruppen gefunden, bei denen die invariante Ebenenschaar: $z = \mathrm{const.}$ eingliedrig transformirt wird und bei denen keine Curvenschaar von der Form: $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant bleibt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{40}
\begin{center}
\gesperrt{Die Ebenen: $z = \mathrm{const.}$ werden zwei- oder dreigliedrig transformirt.}
\end{center}

Zunächst müssen wir zu den Gruppen [4], [5], [6] je eine infinitesimale Transformation:
\[
X_1 f = zr + \xi(x, y, z)p + \eta(x, y, z)q
\]
hinzufügen.

Aus der Gruppe [4] ergiebt sich auf diese Weise ohne Schwierigkeit die Gruppe:
\[
[7] \qquad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q, \; r, \; zr}\;.
\]

Soll zweitens aus der Gruppe [5] durch Hinzufügung von $X_1 f$ eine Gruppe entstehen, so können wir $X_1 f$ jedenfalls in der Form:
\[
X_1 f = zr + \alpha(z)(xp + yq)
\]
voraussetzen; das ergiebt sich genau so wie in \mbox{\hyperlink{lie-tg-III-de-Par-39}{§~39}}. Weiter bekommen wir:
\[
(r, \; X_1 f) = r + \alpha'(z)(xp + yq),
\]
also muss $\alpha'(z)$ verschwinden und $\alpha(z)$ von $z$ frei sein:
\[
X_1 f = zr + a(xp + yq).
\]
Nunmehr wird:
\[
(z^{m_k} \mathbin{.} c^{\lambda_k z} p, \; X_1 f) = \{(a - m_k) z^{m_k} e^{\lambda_k z} - \lambda_k z^{m_k + 1} e^{\lambda_k z}\} p
\]
und diese Transformation muss der Gruppe [5] angehören, was offenbar nur dann der Fall ist, wenn $\lambda_k$ verschwindet.

Wir bekommen demnach die Gruppe:
\[
[8] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; r, \; zr + a(xp + yq) \\
p, \; zp, \; z^2 p, \ldots z^m p \\
q, \; zq, \; z^2 q, \ldots z^m q
\end{gathered}}\;.
\]
Der willkürliche Parameter $a$ lässt sich hier nicht fortschaffen.

Soll drittens aus der Gruppe [6] durch Hinzufügung von $X_1 f$ eine Gruppe entstehen, so können wir wiederum annehmen, dass $X_1 f$ die Form hat:
\[
X_1 f = zr + \alpha(z)(xp + yq).
\]
\Folio{153}{Kapitel 8}{lie-III-contents}{\PrintNumber{153}{153}}Aus der Gleichung:
\[
(r, \; X_1 f) = r + \alpha'(z)(xp + yq)
\]
lässt sich aber jetzt nur schliessen, dass $\alpha'(z)$ eine Constante ist und dass $\alpha(z)$ die Form: $az + b$ besitzt, wo $b$ ohne Weiteres gleich Null gesetzt werden kann. Nunmehr ist:
\[
X_1 f = zr + az(xp + yq),
\]
wir bekommen also:
\[
(z^{m_k} e^{\lambda_k z} p, \; X_1 f) = (a - \lambda_k) z^{m_k + 1} e^{\lambda_k z} p - m_k z^{m_k} e^{\lambda_k z} p.
\]
Diese Transformation muss der Gruppe [6] angehören, es müssen also alle $\lambda_k$ gleich $a$ sein, so dass die gesuchte Gruppe die Form hat:
\begin{gather*}
xq, \; xp - yq, \; yp, \; xp + yq, \; r, \; zr + az(xp + yq) \\
e^{az} p, \; ze^{az} p, \ldots z^m e^{az} p, \; e^{az} q, \; ze^{az} q, \ldots z^m e^{az} q.
\end{gather*}
Hier führen wir endlich: $xe^{-az}$ als neues $x$ und $ye^{-az}$ als neues $y$ ein und bekommen die Gruppe:
\[
[9] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; xp + yq, \; r, \; zr \\
p, \; zp, \; z^2 p \ldots z^m p \\
q, \; zq, \; z^2 q \ldots z^m q
\end{gathered}}\;.
\]

Jetzt bleibt uns noch übrig zu den Gruppen [7], [8], [9] je eine Transformation:
\[
X_1 f = z^2 r + \xi(x, y, z)p + \eta(x, y, z)q
\]
hinzuzufügen.

Aus der Gruppe [7] erhalten wir die nachstehende:
\[
[10] \qquad \boxed{\begin{gathered}
p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q \\
r, \; zr, \; z^2 r
\end{gathered}}\;.
\]
Fügen wir zweitens zur Gruppe [8] die Transformation $X_2 f$ hinzu, so erkennen wir zunächst, wie in \mbox{\hyperlink{lie-tg-III-de-Par-39}{§~39}}, dass wir $X_2 f$ in der Form:
\[
X_2 f = z^2 r + \alpha(z)(xp + yq)
\]
annehmen dürfen. Ferner bekommen wir:
\[
(r, \; X_2 f) = 2zr + \alpha'(z)(xp + yq),
\]
also wird: $\alpha'(z) = 2a$ und $\alpha(z) = 2az + b$. Nunmehr ergiebt sich:
\[
(z^m p, \; X_2 f) = bz^m p + (2a - m) z^{m+1} p,
\]
mithin muss $2a = m$ sein; weiter ist:
\[
\left(zr + \frac{m}{2}(xp + yq), \; X_2 f\right) = z^2 r + mz(xp + yq)
\]
und da $xp + yq$ nicht vorkommen darf, so hat $b$ den Werth Null.
\Folio{154}{Kapitel 8}{lie-III-contents}{\PrintNumber{154}{154}}Die von uns gesuchte Gruppe kann in Folge dessen die nachstehende Form erhalten:
\[
[11] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; r, \; 2zr + m(xp + yq), \; z^2 r + mz(xp + yq) \\
p, \; zp, \ldots z^m p, \; q, \; zq, \ldots z^m q,
\end{gathered}}\;.
\]
Ebenso ergiebt sich aus der Gruppe [9] die Gruppe:
\[
[12] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; xp + yq, \; rzr, \; z^2 r + mz(xp + yq) \\
p, \; zp, \ldots z^m p, \; q, \; zq, \ldots z^m q
\end{gathered}}\;.
\]

Damit ist die in \mbox{\hyperlink{lie-tg-III-de-Par-37}{§~37}} gestellte Aufgabe erledigt und wir können den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{8}{2} \textit{Lässt eine endliche continuirliche Gruppe des Raumes $x, y, z$ eine Schaar von $\infty^1$ Flächen: $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant, dagegen keine Curvenschaar von der Form: $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, so kann sie stets durch eine Punkttransformation auf eine der zwölf Formen: \textup{[1]} $\ldots$ \textup{[12]} gebracht werden.}

Wir wenden uns jetzt zur Bestimmung aller Gruppen, die der zweiten unsrer auf \mbox{\hyperlink{lie-tg-III-de-S-141}{S.~141}} unterschiedenen drei Arten angehören.

\begin{center}\textbf{II. Gruppen die eine Curvenschaar: $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ invariant lassen, nicht aber eine Flächenschaar von der Form: $\Omega(\varphi,\allowbreak{} \psi) = \mathrm{const.}$}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{41}

Es sei $G_m$ eine $m$-gliedrige Gruppe, bei der die Curvenschaar: $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ invariant bleibt; wählen wir $\varphi$ als neues $x$ und $\psi$ als neues $y$, so erscheint diese Gruppe in der Form:
\begin{gather*}
X_k f = \xi_k(x, y)p + \eta_k(x, y)q + \zeta_k(x, y, z)r \\
{\scriptstyle (k = 1, \ldots m).}
\end{gather*}
Soll nun die $G_m$ insbesondere eine Gruppe von der verlangten Beschaffenheit sein, so darf sie keine Flächenschaar von der Form: $\Omega(x,\allowbreak{} y) = \mathrm{const.}$ invariant lassen, sie muss also die $\infty^2$ Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ primitiv transformiren oder, was auf dasselbe hinauskommt, die verkürzte Gruppe (s.~Abschn.~I, S.~307, Satz~4):
\[
\overline{X}_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots m}
\]
in den Veränderlichen $x, y$ muss primitiv sein. Diese Bedingung ist nothwendig und zugleich hinreichend, denn die verkürzte Gruppe giebt an, in welcher Weise die $\infty^2$ Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ bei der $G_m$ transformirt werden.

Da die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_m f$ primitiv sein muss, so ist sie (s.~Theorem~5, \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}}) entweder fünf- oder sechs- oder \Folio{155}{Kapitel 8}{lie-III-contents}{\PrintNumber{155}{155}}achtgliedrig und kann durch geeignete Wahl der Veränderlichen $x, y$ auf eine der drei Formen:
\hypertarget{lie-tg-III-de-Kap-8-Eq-mathfrakA}{}
\begin{gather}
p, \; q, \; xq, \; xp - yq, \; yp \tag{$\mathfrak{A}$} \\
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq \tag{$\mathfrak{B}$} \\
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq, \; x^2 p + xyq, \; xyp + y^2 q \tag{$\mathfrak{C}$}
\end{gather}
gebracht werden. Verstehen wir daher unter $h$ eine beliebige der drei Zahlen: fünf, sechs, acht und unter:
\[
\overline{X}_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots h}
\]
die $h$-gliedrige der drei Gruppen $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$, so ist:
\begin{gather*}
\overline{X}_1 f + \zeta_1(x, y, z)r, \ldots, \overline{X}_h f + \zeta_h(x, y, z)r \\
F_1(x, y, z)r, \ldots, F_{m-h}(x, y, z)r
\end{gather*}
die allgemeine Form einer $m$-gliedrigen Gruppe $G_m$ von der verlangten Beschaffenheit.

Unter den infinitesimalen Transformationen unsrer $G_m$ giebt es $m - h$ unabhängige, die jede einzelne Gerade der Schaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ in Ruhe lassen. Diese $m - h$ Transformationen haben die Form:
\[
F_1(x, y, z)r, \ldots F_{m-h}(x, y, z)r,
\]
sie erzeugen nach Abschn.~I, S.~307, Satz~5 eine $(m - h)$-gliedrige invariante Untergruppe $G_{m-h}$ unsrer $G_m$. Wir müssen zunächst untersuchen, was für verschiedene Formen diese $G_{m-h}$ haben kann.

Die $G_{m-h}$ lässt jede Gerade: $x = x_0$, $y = y_0$ invariant, transformirt aber die $\infty^1$ Punkte der Geraden und zwar (s.~Theor.~1, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}}) entweder null-, oder ein- oder zwei- oder dreigliedrig. Der erste Fall tritt nur ein, wenn die $G_{m-h}$ auf die identische Transformation zusammenschrumpft, wenn also $h = m$ ist. In den drei übrigen Fällen führt genau dieselbe Methode zum Ziel, die wir auf \mbox{\hyperlink{lie-tg-III-de-S-38}{S.~38}}~ff. in der Ebene zur Bestimmung aller $m$-gliedrigen Gruppen von der Form:
\[
\Phi_1(x, y)q, \ldots \Phi_m(x, y)q
\]
benutzt haben. Es ergiebt sich nämlich, dass man im zweiten Falle die $G_{m-h}$ stets auf die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-mathfrakD}{}
\begin{equation}\tag{$\mathfrak{D}$}
F_1(x, y)r, \ldots F_{m-h}(x, y)r
\end{equation}
bringen kann, indem man eine geeignete Function von $x, y, z$ als neues $z$ einführt. Im dritten Falle kann man die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-mathfrakE}{}
\begin{equation}\tag{$\mathfrak{E}$}
F_1(x, y)r, \ldots F_{m-h-1}(x, y)r, \; zr
\end{equation}
erreichen. Im vierten Falle endlich ist die $G_{m-h}$ immer dreigliedrig und lässt sich auf die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-mathfrakF}{}
\begin{equation}\tag{$\mathfrak{F}$}
r, \; zr, \; z^2 r
\end{equation}
bringen.

\Folio{156}{Kapitel 8}{lie-III-contents}{\PrintNumber{156}{156}}
Es liegt jetzt auf der Hand, wie wir verfahren müssen, um alle $m$-gliedrigen Gruppen $G_m$ von der verlangten Beschaffenheit zu finden.

Wir beginnen mit der Bestimmung aller Gruppen $G_m$, bei denen die Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ fünfgliedrig transformirt werden, bei denen also die Zahl $h = 5$ ist und die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_h f$ die Form ($\mathfrak{A}$) besitzt. Unter diesen Gruppen suchen wir zuerst die fünfgliedrigen, deren invariante Untergruppe $G_{m-h}$ blos aus der identischen Transformation besteht, sodann suchen wir der Reihe nach alle die, deren invariante Untergruppe eine der Formen: $\mathfrak{D}$, $\mathfrak{E}$, $\mathfrak{F}$ besitzt.

Haben wir in dieser Weise alle Gruppen $G_m$ bestimmt, bei denen die Curven $x = \mathrm{const.}$, $y = \mathrm{const.}$ fünfgliedrig transformirt werden, so fügen wir zu jeder der gefundenen Gruppe in allgemeinster Weise eine solche infinitesimale Transformation:
\[
xp + yq + \zeta(x, y, z)r
\]
hinzu, dass wieder eine Gruppe entsteht. Endlich fügen wir zu den so erhaltenen Gruppen noch zwei infinitesimale Transformationen:
\begin{gather*}
x^2 p + xyq + \zeta_1(x, y, z)r \\
xyp + y^2 q + \zeta_2(x, y, z)r
\end{gather*}
hinzu und bestimmen $\zeta_1$ und $\zeta_2$ in allgemeinster Weise derart, dass wir eine Gruppe erhalten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{42}
\begin{center}
\gesperrt{Die Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ werden fünfgliedrig transformirt.}
\end{center}

Zuerst sind alle fünfgliedrigen Gruppen von der Form:
\[
p + \alpha r, \; q + \beta r, \; xq + \zeta_1 r, \; xp - yq + \zeta_2 r, \; yp + \zeta_3 r
\]
zu bestimmen, unter $\alpha,\allowbreak{} \beta,\allowbreak{} \zeta_1,\allowbreak{} \zeta_2,\allowbreak{} \zeta_3$ Functionen von $x, y, z$ verstanden.

Der Ausdruck:
\[
(p + \alpha r, \; q + \beta r) = (\beta_x + \alpha \beta_z - \alpha_y - \beta \alpha_z)r
\]
muss identisch verschwinden, da eine infinitesimale Transformation von dieser Form in der Gruppe nicht vorkommen darf; die beiden Differentialgleichungen:
\[
\frac{\partial f}{\partial x} + \alpha \frac{\partial f}{\partial z} = 0, \quad \frac{\partial f}{\partial y} + \beta \frac{\partial f}{\partial z} = 0
\]
haben daher eine Lösung gemein, die von $z$ sicher nicht frei ist (s.~Abschn.~I, S.~91, Theor.~12). Führen wir diese Lösung als neues $z$ ein, so werden $\alpha$ und $\beta$ gleich Null, während die übrigen infinitesimalen Transformationen unsrer Gruppe ihre Form nicht wesentlich ändern.

\Folio{157}{Kapitel 8}{lie-III-contents}{\PrintNumber{157}{157}}
Ferner ergiebt sich:
\[
(p, \; xq + \zeta_1 r) = q + \frac{\partial \zeta_1}{\partial x} r, \quad (q, \; xq + \zeta_1 r) = \frac{\partial \zeta_1}{\partial y} r,
\]
also muss $\zeta_1$ und ebenso $\zeta_2$ und $\zeta_3$ von $x$ und $y$ frei und eine Function von $z$ allein sein. Ist nun $\zeta_1 \neq 0$, so bringen wir durch Einführung eines neuen $z$ die Transformation: $xq + \zeta_1 r$ auf die Form: $xq + r$; sodann ergiebt sich:
\[
(xq + r, \; xp - yq + \zeta_2 r) = -2xq + \frac{\partial \zeta_2}{\partial z} \cdot r,
\]
also ist:
\[
\frac{\partial \zeta_2}{\partial z} = -2, \quad \zeta_2 = -2z + a,
\]
wo die Constante $a$ ohne Weiteres gleich Null gesetzt werden kann. Schliesslich finden wir noch: $\zeta_3 = -z^2$ und haben somit die Gruppe:
\[
[13] \qquad \boxed{p, \; q, \; xq + r, \; xp - yq - 2zr, \; yp - z^2 r}\;.
\]
Ist andrerseits $\zeta_1 = 0$, so erkennen wir durch Combination, dass auch $\zeta_2$ und $\zeta_3$ verschwinden, wir bekommen also die Gruppe:
\[
[14] \qquad \boxed{p \; q, \; xq, \; xp - yq, \; yp}
\]
die übrigens schon unter den auf \mbox{\hyperlink{lie-tg-III-de-S-147}{S.~147}} gefundenen Gruppen [2] enthalten ist.

Wir wenden uns jetzt zu den Gruppen von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p + \zeta_1 r, \; q + \zeta_2 r, \; xq + \zeta_3 r, \; xp - yq + \zeta_4 r, \; yp + \zeta_5 r \\
F_1(x, y)r, \ldots F_l(x, y)r;
\end{gathered}\right.
\end{equation}
es sind das die, bei deren invarianter Untergruppe:
\[
F_1(x, y)r, \ldots F_l(x, y)r
\]
die Punkte jeder Geraden: $x = y_0$, $y = y_0$ eingliedrig transformirt werden.

Zunächst sei $l = 1$.

Wir führen ein neues $z$ ein, so dass die Transformation: $F_1 r$ die einfache Form $r$ annimmt. Unsre Gruppe erscheint dann in der Gestalt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-8}{}
\begin{equation}\tag{8}
r, \; p + \zeta_1 r, \; q + \zeta_2 r, \; xq + \zeta_3 r, \; xp - yq + \zeta_4 r, \; yp + \zeta_5 r.
\end{equation}
Durch Combination mit $r$ finden wir jetzt, dass $\zeta_k$ die Form hat:
\[
\zeta_k = a_k z + \varrho_k(x, y) \range{k = 1 \ldots 5},
\]
es ist aber:
\[
(p + (a_1 z + \varrho_1)r, \; xp - yq + (a_4 z + \varrho_4)r) = p + \psi(x, y)r,
\]
also muss $a_1$ verschwinden und in derselben Weise lässt sich einsehen, dass auch $a_2 \ldots a_5$ null sind. Führen wir nunmehr: $z - \int \varrho_1 dx$ als
\Folio{158}{Kapitel 8}{lie-III-contents}{\PrintNumber{158}{158}}neues $z$ ein, so geht die infinitesimale Transformation: $p + \varrho_1 r$ über in: $p$ und die Transformation: $q + \beta_2 r$ bekommt in Folge dessen die Form:
\[
q + (Cx + \chi(y))r,
\]
wo aber die Function $\chi(y)$ ohne Weiteres gleich Null gesetzt werden kann: wir brauchen zu diesem Zwecke blos: $z - \int \chi dy$ als neues $z$ einzuführen. Die Gruppe (8) lautet demnach jetzt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-8p}{}
\begin{equation}\tag{8'}
r, \; p, \; q + Cxr, \; xq + \varrho_3(x, y)r, \; xp - yq + \varrho_4(x, y)r, \; yp + \varrho_5(x, y)r.
\end{equation}

Durch Combination mit $p$ erkennen wir, dass $\varrho_4$ die Form hat:
\[
\varrho_4 = ax + \varphi(y),
\]
andrerseits bekommen wir:
\[
(q + Cxr, \; xp - yq + (ax + \varphi)r) = -q + (\varphi'(y) - Cx)r,
\]
also ist $\varphi'(y)$ constant $= b$ und $\varphi(y) = by$, wenn von der hier überflüssigen Integrationsconstanten abgesehen wird. Führen wir noch: $z - ax + by$ als neues $z$ ein, so bekommen wir einfach die Transformation: $xp - yq$, während: $r$, $p$ und $q + Cxr$ sich nicht wesentlich ändern. Ferner wird:
\[
(p, \; xq + \varrho_3 r) = q + \frac{\partial \varrho_3}{\partial x} r, \quad (q + Cxr, \; xq + \varrho_3 r) = \frac{\partial \varrho_3}{\partial y} r,
\]
also ist, von einer überflüssigen Integrationsconstanten abgesehen:
\[
\varrho_3 = \frac{1}{2} Cx^2 + ky;
\]
aus der Gleichung:
\[
\left(xp - yq, \; xq + \left(\frac{1}{2} Cx^2 + ky\right)r\right) = 2xq + (Cx^2 - ky)r
\]
ergiebt sich überdies, dass die Constante $k$ verschwindet. Endlich finden wir in ganz ähnlicher Weise, dass $\varrho_5 = \frac{1}{2} Cy^2$ ist.

Jetzt sind wir am Ziele. Entweder nämlich ist $C = 0$, dann haben wir die Gruppe:
\[
[15] \qquad \boxed{r, \; p, \; q, \; xq, \; xp - yq, \; yp}
\]
oder es ist $C \neq 0$, dann führen wir $\frac{1}{C} z$ als neues $z$ ein und finden die Gruppe:
\[
[16] \qquad \boxed{r, \; p, \; q + xr, \; xq + \frac{1}{2} x^2 r, \; xp - yq, \; yp + \frac{1}{2} y^2 r}\;.
\]

Von diesen beiden Gruppen ist die erste unter den Gruppen [5] auf \mbox{\hyperlink{lie-tg-III-de-S-151}{S.~151}} enthalten, die zweite ist uns schon aus Abschn.~II, S.~419~f. bekannt und zwar als eine irreducible Berührungstransformationsgruppe der Ebene $x, z$.

In der Gruppe (7) sei nunmehr $l > 1$.

\Folio{159}{Kapitel 8}{lie-III-contents}{\PrintNumber{159}{159}}
Wir combiniren die Transformation: $F_1(x, y) r$ mit: $p + \zeta_1 r$ und bekommen:
\[
\left(F_1 \frac{\partial \zeta_1}{\partial z} - \frac{\partial F_1}{\partial x}\right) r\,;
\]
hier muss der Factor von $r$ eine Function von $x$ und $y$ allein sein, also ergiebt sich:
\[
\zeta_1 = \alpha_1(x, y) z + \beta_1(x, y)
\]
und in gleicher Weise überhaupt:
\[
\zeta_k = \alpha_k(x, y) z + \beta_k(x, y) \range{k = 1 \ldots 5}.
\]
An Stelle von $z$ führen wir jetzt die neue Veränderliche:
\[
z_1 = \varphi(x, y) z + \psi(x, y)
\]
ein; dabei wird:
\[
p + (\alpha_1 z + \beta_1) r = p + \{(\varphi_x + \alpha_1 \varphi) z + \psi_x + \beta_1 \varphi\} r_1,
\]
wir können demnach über $\varphi$ und $\psi$ so verfügen, dass der Coefficient von $r_1$ verschwindet, mit andern Worten: wir dürfen in der Gruppe (7) von vornherein $\zeta_1 = 0$ annehmen.

Weiter bekommen wir:
\[
(p, \; q + (\alpha_2 z + \beta_2) r) = \left(\frac{\partial \alpha_2}{\partial x} z + \frac{\partial \beta_2}{\partial x}\right) r
\]
und schliessen daraus, dass $\alpha_2$ von $x$ frei ist; indem wir noch $\chi(y) z$ als neues $z$ einführen und $\chi'(y) + \alpha_2 \chi = 0$ wählen, erreichen wir überdies, dass $\alpha_2$ verschwindet.

Durch Combination von $p$ und $q + \beta_2(x, y) r$ mit:
\hypertarget{lie-tg-III-de-Kap-8-Eq-9}{}
\begin{equation}\tag{9}
\left\{\begin{gathered}
xq + (\alpha_3 z + \beta_3) r, \quad yp + (\alpha_5 z + \beta_5) r \\
xp - yq + (\alpha_4 z + \beta_4) r
\end{gathered}\right.
\end{equation}
erkennen wir, dass $\alpha_3$, $\alpha_4$ und $\alpha_5$ Constanten sind, und sodann durch paarweise Combination der Transformationen \hyperlink{lie-tg-III-de-Kap-8-Eq-9}{(9)}, dass diese Constanten verschwinden. Unsre Gruppe (7) hat demnach jetzt die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-7p}{}
\begin{equation}\tag{7'}
\left\{\begin{gathered}
p, \; q + \beta_2(x, y) r \\
xq + \beta_3(x, y) r, \quad xp - yq + \beta_4(x, y) r, \quad yp + \beta_5(x, y) r \\
F_1(x, y) r, \ldots F_l(x, y) r.
\end{gathered}\right.
\end{equation}

Zur Bestimmung der Functionen $F_1 \ldots F_l$ bilden wir die Transformation:
\[
(p, \; F_k r) = \frac{\partial F_k}{\partial x} r,
\]
die zeigt, dass $F_k$ einer Differentialgleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-10}{}
\begin{equation}\tag{10}
\frac{\partial F_k}{\partial x} = \sum_{1}^{l}{}^{\nu} c_{k\nu} F_\nu
\end{equation}
\Folio{160}{Kapitel 8}{lie-III-contents}{\PrintNumber{160}{160}}genügt, wo die $c_{k\nu}$ Constanten sind. Durch Combination mit: $yp + \beta_5 r$ bekommen wir ebenso eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-10p}{}
\begin{equation}\tag{10'}
y \frac{\partial F_k}{\partial x} = \sum_{1}^{l}{}^{\nu} c'_{k\nu} F_\nu.
\end{equation}
Durch Verbindung der Gleichungen \hyperlink{lie-tg-III-de-Kap-8-Eq-10}{(10)} und (10') ergiebt sich jetzt leicht, dass jeder der $l + 1$ Ausdrücke:
\[
\frac{\partial^l F_k}{\partial x^l}, \quad y \frac{\partial^l F_k}{\partial x^l}, \quad y^2 \frac{\partial^l F_k}{\partial x^l}, \ldots y^l \frac{\partial^l F_k}{\partial x^l}
\]
sich in der Form: $C_1 F_1 + \cdots + C_l F_l$ mit constanten Coefficienten $C$ darstellen lässt; es muss mithin eine Gleichung von der Form:
\[
(a_0 + a_1 y + \cdots + a_l y^l) \frac{\partial^l F_k}{\partial x^l} = 0
\]
bestehen, in der die Constanten $a$ nicht sämmtlich verschwinden. Daraus aber folgt, dass $F_k$ eine ganze Function von $x$ ist und zwar höchstens vom $(l - 1)^{\mathrm{ten}}$ Grade. Genau in derselben Weise, durch Combination mit: $q + \beta_2 r$ und mit $xq + \beta_3 r$, ergiebt sich, dass $F_k$ auch eine ganze Function von $y$ ist und zwar ebenfalls höchstens vom $(l - 1)^{\mathrm{ten}}$ Grade.

Wir wollen den --- von Null verschiedenen --- Grad, den die Function: $e_1 F_1 + \cdots + e_l F_l$ mit den $l$ willkürlichen Parametern: $e_1 \ldots e_l$ in $x$ und $y$ zusammen besitzt, mit $h$ bezeichnen, dann hat: $\Sigma e_k F_k$ jedenfalls die Form:
\[
\sum_{1}^{l}{}^{k} e_k F_k = \lambda_0 x^h + \lambda_1 x^{h-1} y + \cdots + \lambda_{h-1} x y^{h-1} + \lambda_h y^h + \cdots,
\]
wo die weggelassenen Glieder von der $(h - 1)^{\mathrm{ten}}$ und von niedrigerer Ordnung sind und wo die Constanten $\lambda_0 \allowbreak{}\ldots \lambda_h$ sicher nicht alle verschwinden. Combiniren wir jetzt die Transformation:
\[
\sum_{1}^{l}{}^{k} e_k F_k \mathbin{.} r
\]
eine genügende Anzahl von Malen mit: $xq + \beta_3 r$ und mit: $yp + \beta_5 r$ so erkennen wir, dass unsre Gruppe eine Transformation von der Form:
\[
x^\varrho y^\sigma r
\]
enthält, wo $\varrho$ und $\sigma$ positive ganze Zahlen sind, deren Summe den Werth $h$ besitzt. Durch fortgesetzte Combination mit:
\[
xq + \beta_3 r, \; yp + \beta_5 r, \; p, \; q + \beta_2 r
\]
\Folio{161}{Kapitel 8}{lie-III-contents}{\PrintNumber{161}{161}}ergiebt sich schliesslich, dass unsre Gruppe überhaupt jede Transformation von der Form:
\[
x^\varrho y^\sigma \range{\varrho + \sigma \leqq h}
\]
enthält; es ist mithin: $\Sigma e_k F_k$ die allgemeinste ganze Function $h^{\mathrm{ten}}$ Grades von $x$ und $y$.

Wir sind damit zu der folgenden Form unsrer Gruppe (7) gelangt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-7pp}{}
\begin{equation}\tag{7''}
\left\{\begin{gathered}
r, \; xr, \; yr, \; x^2 r, \; xyr, \; y^2 r, \ldots \\
\ldots x^h r, \; x^{h-1} yr, \ldots y^h r \range{h > 0} \\
p, \; q + \beta_2(x, y) r \\
xq + \beta_3(x, y) r, \quad xp - yq + \beta_4(x, y) r, \quad yp + \beta_5(x, y) r.
\end{gathered}\right.
\end{equation}

Durch Combination mit $p$ zeigt sich, dass $q + \beta_2 r$ die Form hat:
\hypertarget{lie-tg-III-de-Kap-8-Eq-11}{}
\begin{equation}\tag{11}
q + (\mathfrak{a}_0 x^{h+1} + \mathfrak{a}_1 x^h y + \cdots + \mathfrak{a}_h x y^h + Y) r\,;
\end{equation}
hier sind in dem Coefficienten von $r$ alle Glieder von $h^{\mathrm{ter}}$ und niedrigerer Ordnung in $x$ und $y$ weggelassen, weil die überflüssig sind. $Y$ ist eine Function von $y$ allein, kann aber ohne Weiteres gleich Null gesetzt werden, denn führt man: $z - \int Y dy$ als neues $z$ ein, so verschwindet $Y$ und die übrigen Transformationen unsrer Gruppe ändern sich entweder gar nicht oder nur unwesentlich.

Wir finden weiter, dass $xq + \beta_3 r$ nach Weglassung überflüssiger Glieder die Form besitzt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{gathered}
xq + \Bigl\{\mathfrak{a}_0 \frac{x^{h+2}}{h+2} + \mathfrak{a}_1 \frac{x^{h+1}}{h+1} y + \cdots + \mathfrak{a}_h \frac{x^2}{2} y^h + \Phi(y) + {} \\
{} + \mathfrak{b}_0 x^{h+1} + \mathfrak{b}_1 x^h y + \cdots + \mathfrak{b}_h x y^h\Bigr\} r.
\end{gathered}\right.
\end{equation}
Hier dürfen die Constanten $\mathfrak{b}$ alle gleich Null gesetzt werden; um das einzusehen, braucht man nur:
\[
z - \mathfrak{b}_0 x^h y - \mathfrak{b}_1 x^{h-1} \frac{y^2}{2} - \cdots - \mathfrak{b}_h \frac{y^{h+1}}{h+1}
\]
als neues $z$ einzuführen, wobei die übrigen infinitesimalen Transformationen der Gruppe ihre Gestalt nicht wesentlich ändern.

Combiniren wir jetzt die beiden Transformationen \hyperlink{lie-tg-III-de-Kap-8-Eq-11}{(11)} und (12) mit einander, nachdem wir vorher $Y$ und die $\mathfrak{b}$ gleich Null gesetzt haben, so bekommen wir eine Transformation von der Gestalt:
\begin{gather*}
\Bigl\{\mathfrak{a}_1 \left(\frac{1}{h+1} - 1\right) x^{h+1} + 2\mathfrak{a}_2 \left(\frac{1}{h} - 1\right) x^h y + \cdots + {} \\
{} + h\mathfrak{a}_h \left(\tfrac{1}{2} - 1\right) x^2 y^{h-1} + \Phi'(y)\Bigr\} r,
\end{gather*}
die unsrer Gruppe angehören muss. Da nun $h > 0$ ist, so können wir schliessen, dass $\mathfrak{a}_1 \allowbreak{}\ldots \mathfrak{a}_h$ verschwinden; ferner muss $\Phi'(y)$ eine ganze
\Folio{162}{Kapitel 8}{lie-III-contents}{\PrintNumber{162}{162}}Function $h^{\mathrm{ten}}$ Grades von $y$ sein, wir können daher mit Weglassung der Glieder von $h^{\mathrm{ter}}$ und niedriger Ordnung $\Phi(y) = \mathfrak{b} y^{h+1}$ setzen.

Die Transformationen \hyperlink{lie-tg-III-de-Kap-8-Eq-11}{(11)} und (12) lauten nunmehr:
\[
q + \mathfrak{a}_0 x^{h+1} r, \quad xq + \left(\mathfrak{a}_0 \frac{x^{h+2}}{h+2} + \mathfrak{b} y^{h+1}\right) r\,;
\]
indem wir sie mit: $xp - yq + \beta_4(x,\allowbreak{} y) r$ combiniren, finden wir die Transformationen:
\begin{align*}
&- q + \left(\frac{\partial \beta_4}{\partial y} - (h + 1) \mathfrak{a}_0 x^{h+1}\right) r \\
&- 2xq + \left(x \frac{\partial \beta_4}{\partial y} - \mathfrak{a}_0 x^{h+2} + (h + 1) \mathfrak{b} y^{h+1}\right) r,
\end{align*}
es müssen also Gleichungen von der Form:
\begin{align*}
\frac{\partial \beta_4}{\partial y} - (h + 1) \mathfrak{a}_0 x^{h+1} &= - \mathfrak{a}_0 x^{h+1} + G_h(x, y) \\
x \frac{\partial \beta_4}{\partial y} - \mathfrak{a}_0 x^{h+2} + (h + 1) \mathfrak{b} y^{h+1} &= - 2\mathfrak{a}_0 \frac{x^{h+2}}{h+2} - 2\mathfrak{b} y^{h+1} + \mathfrak{G}_h(x, y)
\end{align*}
bestehen, unter $G_h$ und $\mathfrak{G}_h$ ganze Functionen $h^{\mathrm{ten}}$ Grades von $x$ und $y$ verstanden. Diese Gleichungen zeigen zunächst, dass $\mathfrak{b}$ verschwindet und dass $\mathfrak{G}_h$ durch $x$ theilbar ist; weiter lassen sie erkennen, dass auch $\mathfrak{a}_0$ den Werth Null hat und dass $G_h$ die Veränderlichen $x$ und $y$ höchstens im $(h - 1)^{\mathrm{ten}}$ Grade enthält. Hieraus wiederum ergiebt sich, dass $\beta_4$, wenn von überflüssigen Gliedern abgesehen wird, eine Function von $x$ allein ist; durch Combination mit $p$ zeigt sich überdies, dass $\beta_4 = c x^{h+1}$ gesetzt werden kann. Führen wir endlich: $z - c \frac{x^{h+1}}{h+1}$ als neues $z$ ein, so wird auch $c$ gleich Null.

Um die noch übrige Transformation: $yp + \beta_5(x, y) r$ zu bestimmen, combiniren wir sie mit:
\[
p, \; q, \; xq, \; xp - yq
\]
und überzeugen uns zunächst, dass:
\[
\frac{\partial \beta_5}{\partial x}, \quad \frac{\partial \beta_5}{\partial y}, \quad x \frac{\partial \beta_5}{\partial y}, \quad x \frac{\partial \beta_5}{\partial x} - y \frac{\partial \beta_5}{\partial y} + 2\beta_5
\]
sämmtlich ganze Functionen von $x$, $y$ sind und zwar höchstens vom Grade $h$. Das aber ist offenbar nur möglich, wenn die Differentialquotienten:
\[
\frac{\partial \beta_5}{\partial x}, \quad \frac{\partial \beta_5}{\partial y}
\]
höchstens vom $(h - 1)^{\mathrm{ten}}$ Grade sind, wenn also $\beta_5$ selbst den $h^{\mathrm{ten}}$ Grad nicht übersteigt. Infolge dessen können wir $\beta_5$ ohne Weiteres gleich Null setzen und erhalten für unsre Gruppe (7) die einfache Form:
\Folio{163}{Kapitel 8}{lie-III-contents}{\PrintNumber{163}{163}}\[
[17] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; x^\varrho y^\sigma r \\
{\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}\;.
\]
Hierin soll die ganze positive Zahl $h$ allerdings zunächst $> 0$ sein, doch erhalten wir auch im Falle $h = 0$ eine Gruppe, nämlich die früher aufgestellte [15].

Wir kommen zu den Gruppen von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-13}{}
\begin{equation}\tag{13}
\left\{\begin{gathered}
p + \zeta_1 r, \; q + \zeta_2 r, \; xq + \zeta_3 r, \; xp - yq + \zeta_4 r, \; yp + \zeta_5 r \\
F_1(x, y) r, \ldots F_l(x, y) r, \; zr,
\end{gathered}\right.
\end{equation}
also zu denen, deren invariante Untergruppe:
\[
F_1(x, y) r, \ldots F_l(x, y) r, \; zr
\]
die Punkte jeder Geraden: $x = x_0$, $y = y_0$ zweigliedrig transformirt.

Durch Combination mit: $F_1(x, y) r$ bekommen wir Gleichungen von der Form:
\[
\begin{gathered}
F_1(x, y) \frac{\partial \zeta_k}{\partial z} - \chi_k(x, y) = a_k z + \sum_{1}^{l}{}^{\nu} c_{k\nu} F_\nu(x, y) \\
{\scriptstyle (k = 1 \ldots 5),}
\end{gathered}
\]
es ist also:
\[
\zeta_k = \alpha_k(x, y) z^2 + \beta_k(x, y) z + \gamma_k(x, y)\,;
\]
auf der andern Seite ergiebt sich durch Combination mit $zr$:
\[
z \frac{\partial \zeta_k}{\partial z} - \zeta_k = a'_k z + \sum_{1}^{l}{}^{\nu} c'_{k\nu} F_\nu(x, y),
\]
folglich verschwinden die $\alpha_k$, die $\gamma_k$ aber haben die Form:
\[
\gamma_k = - \sum_{1}^{l}{}^{\nu} c'_{k\nu} F_\nu(x, y)
\]
und können demnach gleich Null gesetzt werden.

Nun erzeugen augenscheinlich die sechs infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-8-Eq-14}{}
\begin{equation}\tag{14}
\left\{\begin{gathered}
zr, \; p + \beta_1(x, y) zr, \; q + \beta_2(x, y) zr \\
xq + \beta_3(x, y) zr, \quad xp - yq + \beta_4(x, y) zr, \quad yp + \beta_5(x, y) zr
\end{gathered}\right.
\end{equation}
eine sechsgliedrige Untergruppe der Gruppe (13). Diese Untergruppe nimmt, wenn man $z_1 = lz$ an Stelle von $z$ einführt, die Form (8) auf \mbox{\hyperlink{lie-tg-III-de-S-157}{S.~157}} an; wir können daher die damaligen Auseinandersetzungen über die Gruppe (8) sofort auf die Gruppe (14) übertragen und können schliessen, dass die Gruppe (14) auf die Form:
\begin{gather*}
zr, \; p, \; q + Cxzr, \; xp - yq \\
xq + \tfrac{1}{2} C x^2 zr, \; yp + \tfrac{1}{2} C y^2 zr
\end{gather*}
\Folio{164}{Kapitel 8}{lie-III-contents}{\PrintNumber{164}{164}}gebracht werden kann, wenn man einen geeigneten Ausdruck: $z\varphi(x, y)$ als neues $z$ einführt. Die übrigen infinitesimalen Transformationen:
\[
F_1(x, y) r \ldots F_l(x, y) r
\]
der Gruppe (13) ändern dabei ihre Form nicht wesentlich.

Die Bestimmung der Functionen $F_1 \ldots F_l$ würde sehr einfach sein, wenn die Constante $C = 0$ wäre und wirklich --- es lässt sich nachweisen, dass $C$ keinen von Null verschiedenen Werth haben kann.

Combiniren wir nämlich $F_k r$ mit $p$ und mit $yp + \tfrac{1}{2} C y^2 zr$, so ergeben sich Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{gathered}
\frac{\partial F_k}{\partial x} = \sum_{1}^{l}{}^{\nu} \mathfrak{a}_{k\nu} F_\nu \\
y \frac{\partial F_k}{\partial x} - \tfrac{1}{2} C y^2 F_k = \sum_{1}^{l}{}^{\nu} \mathfrak{b}_{k\nu} F_\nu,
\end{gathered}\right.
\end{equation}
wo die $\mathfrak{a}$ und $\mathfrak{b}$ Constanten sind; hieraus folgt sofort:
\[
\tfrac{1}{2} C y^2 F_k = y \sum_{1}^{l}{}^{\nu} \mathfrak{a}_{k\nu} F_\nu - \sum_{1}^{l}{}^{\nu} \mathfrak{b}_{k\nu} F_\nu.
\]
Wäre $C \neq 0$, so würden überhaupt für jede ganze positive Zahl $\tau > 1$ $l$ Relationen von der Form:
\[
y^\tau F_k = y \sum_{1}^{l}{}^{\nu} \mathfrak{a}_{\tau k\nu} F_\nu + \sum_{1}^{l}{}^{\nu} \mathfrak{b}_{\tau k\nu} F_\nu \range{k = 1 \ldots l}
\]
bestehen, das aber ist nur möglich, wenn $F_1 \ldots F_l$ sämmtlich verschwinden, was ausgeschlossen ist. Folglich muss $C = 0$ sein.

Da $C$ verschwindet, erkennen wir aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-8-Eq-15}{(15)} genau so wie auf \mbox{\hyperlink{lie-tg-III-de-S-159}{S.~159}} f., dass die $F_k$ ganze Functionen von $x$ sind, überhaupt lässt sich die damalige Entwickelung zur Bestimmung der $F_k$ Wort für Wort auf den gegenwärtigen Fall anwenden. Kurz, wir finden, dass unsre Gruppe (13) die Form erhält:
\[
[18] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; zr, \; x^\varrho y^\sigma r \\
{\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
wo $h$ eine positive ganze Zahl $\geqq 0$ bezeichnet. Ist insbesondere $h = 0$, so gehört die Gruppe [18] zu den auf \mbox{\hyperlink{lie-tg-III-de-S-152}{S.~152}} gefundenen Gruppen [8], sie wird erhalten, wenn man dort $a$ und $m$ gleich Null setzt.

Uebrig bleiben nur noch die Gruppen von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-16}{}
\begin{equation}\tag{16}
\left\{\begin{gathered}
p + \zeta_1 r, \; q + \zeta_2 r \\
xq + \zeta_3 r, \quad xp - yq + \zeta_4 r, \quad yp + \zeta_5 r \\
r, \; zr, \; z^2 r,
\end{gathered}\right.
\end{equation}
\Folio{165}{Kapitel 8}{lie-III-contents}{\PrintNumber{165}{165}}deren invariante Untergruppe: $r$, $zr$, $z^2 r$ die Punkte jeder Geraden: $x = x_0$, $y = y_0$ dreigliedrig transformirt.

Um $\zeta_1 \allowbreak{}\ldots \zeta_5$ zu bestimmen, combiniren wir mit $r$ und $zr$ und bekommen Relationen von der Form:
\begin{align*}
\frac{\partial \zeta_k}{\partial z} &= a_k + b_k z + c_k z^2 \\
z \frac{\partial \zeta_k}{\partial z} - \zeta_k &= a'_k + b'_k z + c'_k z^2,
\end{align*}
hieraus aber folgt sofort, dass $\zeta_k$ von $x$ und $y$ frei und eine ganze Function zweiten Grades von $z$ ist; wir können demnach alle $\zeta_k = 0$ setzen und erhalten die Gruppe:
\[
[19] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; r, \; zr, \; z^2 r}
\]
also die Gruppe [11] auf \mbox{\hyperlink{lie-tg-III-de-S-154}{S.~154}} für $m = 0$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{43}
\begin{center}
\gesperrt{Die Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ werden sechsgliedrig transformirt.}
\end{center}

Wir müssen jetzt zu jeder der Gruppen [13] \ldots\ [19] in allgemeinster Weise eine solche infinitesimale Transformation:
\[
Xf = xp + yq + \zeta(x, y, z) r
\]
hinzufügen, dass eine Gruppe entsteht.

Soll $Xf$ zu der Gruppe [13] hinzutreten, so muss $\zeta$ eine blose Constante sein, das ergiebt sich, wenn man $Xf$ der Reihe nach mit $p$, $q$ und $xq + r$ combinirt. Ferner wird:
\[
(xp - yq - 2zr, \; Xf) = 2\zeta r,
\]
also muss $\zeta = 0$ sein und wir bekommen die Gruppe:
\[
[20] \qquad \boxed{p, \; q, \; xq + r, \; xp - yq - 2zr, \; yp - z^2 r, \; xp + yq}\;.
\]

Im Falle der Gruppe [14] erkennen wir durch Combination mit $p$ und $q$, dass $\zeta$ eine Function von $z$ allein ist. Verschwindet $\zeta$, so haben wir die Gruppe:
\[
[21] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq}
\]
ist dagegen $\zeta \neq 0$, so können wir durch geeignete Wahl von $z$ erreichen, dass die gesuchte Gruppe die Form:
\[
[22] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + r}
\]
\Folio{166}{Kapitel 8}{lie-III-contents}{\PrintNumber{166}{166}}annimmt. Von diesen beiden Gruppen haben wir die erste schon einmal gefunden, sie gehört nämlich zu den Gruppen [3] auf \mbox{\hyperlink{lie-tg-III-de-S-149}{S.~149}}.

Die Gruppe [15] brauchen wir nicht besonders zu behandeln, weil sie unter den Gruppen von der Form [17] enthalten ist. Wir fügen daher gleich zu [17] die Transformation $Xf$ hinzu.

Durch Combination mit $p$, $q$, $xq$ und $yp$ ergiebt sich, dass:
\[
\frac{\partial \zeta}{\partial x}, \; \frac{\partial \zeta}{\partial y}, \; x \frac{\partial \zeta}{\partial y}, \; y \frac{\partial \zeta}{\partial x}
\]
ganze Functionen von $x$ und $y$ sind und zwar höchstens vom Grade $h$, folglich hat $\zeta$ die Form:
\[
\zeta = \varphi(z) + \sum_{i, k}^{i + k \leqq h} a_{ik} x^i y^k,
\]
wo die $a_{ik}$ ohne Weiteres gleich Null gesetzt werden können. Um $\varphi(z)$ zu bestimmen, combiniren wir mit $r$ und finden, dass $\varphi$ eine lineare Function von $z$ ist. Demnach lautet die gesuchte Gruppe folgendermassen:
\[
[23] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + azr, \; x^\varrho y^\sigma r \\
{\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}\;.
\]
Der willkürliche Parameter $a$ kann nicht fortgeschafft werden; ist dieser Parameter insbesondere gleich Null und verschwindet überdies $h$, so gehört die Gruppe [23] unter die von der Form [6] auf \mbox{\hyperlink{lie-tg-III-de-S-151}{S.~151}}. Ist $a \neq 0$ aber $h = 0$, so ist die Gruppe [23] unter denen von der Form [8] auf \mbox{\hyperlink{lie-tg-III-de-S-152}{S.~152}} enthalten.

Soll aus der Gruppe [16] durch Hinzufügung von $Xf$ eine Gruppe entstehen, so muss $\zeta$ die Form: $2z + ax + by$ besitzen --- das zeigt sich, wenn man $Xf$ der Reihe nach mit $p$, $r$, $q + xr$ combinirt; durch Combination mit $xp - yq$ erkennt man aber sofort, dass $a$ und $b$ Null sind. Man gelangt also zu der Gruppe:
\[
[24] \qquad \boxed{r, \; p, \; q + xr, \; xq + \tfrac{1}{2} x^2 r, \; xp - yq, \; yp + \tfrac{1}{2} y^2 r, \; xp + yq + 2zr}
\]
die uns schon in Abschn.~II auf S.~425 als irreducible Berührungstransformationsgruppe der Ebene $x$, $z$ begegnet ist.

Aus der Gruppe [18] erhalten wir sehr leicht die nachstehende:
\[
[25] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp \\
xp + yq, \; zr, \; x^\varrho y^\sigma r \\
{\scriptstyle (\sigma + \varrho = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
die, sobald $h$ den Werth Null hat, zu den Gruppen [9] auf \mbox{\hyperlink{lie-tg-III-de-S-153}{S.~153}} gehört. Aus der Gruppe [19] endlich ergiebt sich diese:
\Folio{167}{Kapitel 8}{lie-III-contents}{\PrintNumber{167}{167}}\[
[26] \qquad \boxed{\begin{gathered}
p, \; q, \; xp - yq, \; yp, \; xp + yq \\
r, \; zr, \; z^2 r
\end{gathered}}
\]
die mit der Gruppe [12] auf \mbox{\hyperlink{lie-tg-III-de-S-154}{S.~154}} zusammenfällt, wenn $m = 0$ ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{44}
\begin{center}
\gesperrt{Die Curven: $x = \mathrm{const.}$, $y = \mathrm{const.}$ werden achtgliedrig transformirt.}
\end{center}

Zu jeder von den Gruppen [20] \ldots\ [26] müssen jetzt noch zwei infinitesimale Transformationen von der Gestalt:
\begin{alignat*}{3}
X_1 f &= x^2 p &&{}+ xyq   &&{}+ \zeta_1(x, y, z) r \\
X_2 f &= xyp   &&{}+ y^2 q &&{}+ \zeta_2(x, y, z) r
\end{alignat*}
hinzugefügt werden.

Bei der Gruppe [20] erhalten wir:
\[
(p, \; X_1 f) = 2xp + yq + \frac{\partial \zeta_1}{\partial x} r
\]
und dieser Ausdruck muss die Form:
\[
\tfrac{3}{2}(xp + yq) + \tfrac{1}{2}(xp - yq - 2zr)
\]
besitzen, es ist also:
\[
\frac{\partial \zeta_1}{\partial x} = - z.
\]
Andrerseits ergiebt sich durch Combination mit $q$:
\[
\frac{\partial \zeta_1}{\partial y} = 1,
\]
so dass wir finden:
\[
X_1 f = x^2 p + xyq + \bigl(y - xz + \psi(z)\bigr) r.
\]
Nun aber ist:
\[
(xp + yq, \; X_1 f) = x^2 p + xyq + (y - xz) r,
\]
folglich verschwindet $\psi$; endlich erhalten wir:
\begin{align*}
(yp - z^2 r, \; X_1 f) &= xyp + y^2 q + z(y - xz) r \\
                       &= X_2 f.
\end{align*}
Die gesuchte Gruppe lautet:
\[
[27] \qquad \boxed{\begin{gathered}
p, \; q, \; xq + r, \; xp - yq - 2zr, \; yp - z^2 r, \; xp + yq \\
x^2 p + xyq + (y - xz) r, \; xyp + y^2 q + z(y - xz) r
\end{gathered}}\;.
\]

Aus den Gruppen [21] und [22] erhalten wir, indem wir $X_1 f$ der Reihe nach mit $p$, $q$, $xp - yq$ und $yp$ combiniren, ohne Schwierigkeit die folgenden zwei:
\[
[28] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq, \; x^2 p + xyq, \; xyp + y^2 q}
\]
\[
[29] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + r \\
x^2 p + xyq + \tfrac{3}{2} xr, \; xyp + y^2 q + \tfrac{3}{2} yr
\end{gathered}}
\]
von denen die erste keine andre ist als die Gruppe [1] auf \mbox{\hyperlink{lie-tg-III-de-S-145}{S.~145}}.

\Folio{168}{Kapitel 8}{lie-III-contents}{\PrintNumber{168}{168}}
Um die Gruppe zu finden, die aus der Gruppe [23] durch Hinzufügung von $X_1 f$ und $X_2 f$ entsteht, combiniren wir $X_1 f$ zunächst mit $x^h r$ und mit $y^h r$. Das liefert uns zwei Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-17}{}
\begin{equation}\tag{17}
x^h \frac{\partial \zeta_1}{\partial z} - hx^{h+1} = G_1(x, y), \quad y^h \frac{\partial \zeta_1}{\partial z} - hxy^h = G_2(x, y),
\end{equation}
wo $G_1$ und $G_2$ ganze Functionen $h^{\mathrm{ten}}$ oder niedrigeren Grades von $x$ und $y$ sind. Durch Verbindung dieser beiden Gleichungen erkennen wir, dass:
\hypertarget{lie-tg-III-de-Kap-8-Eq-18}{}
\begin{equation}\tag{18}
\frac{\partial \zeta_1}{\partial z} = hx + b
\end{equation}
ist, wo $b$ eine Constante bezeichnet.

Nunmehr combiniren wir $X_1 f$ der Reihe nach mit $p$, $q$ und $xq$ und erhalten Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
\frac{\partial \zeta_1}{\partial x} = \frac{3a}{2} z + G_3(x, y), \quad \frac{\partial \zeta_1}{\partial y} = G_4(x, y) \\
x \frac{\partial \zeta_1}{\partial y} = G_5(x, y),
\end{gathered}\right.
\end{equation}
unter $G_3$, $G_4$, $G_5$ wieder ganze Functionen $h^{\mathrm{ten}}$ oder niedrigeren Grades von $x$ und $y$ verstanden. Aus (19) folgt unmittelbar, dass $G_4$ höchstens vom $(h - 1)^{\mathrm{ten}}$ Grade in $x$ und $y$ ist und dass $G_3$ die Form besitzt:
\[
G_3(x, y) = cx^h + \sum_{i, k}^{i + k < h} c_{ik} x^i y^k.
\]
Aus (18) und (19) zusammengenommen ergiebt sich ferner: $a = \frac{2}{3} h$ und:
\[
\zeta_1 = hxz + bz + c \frac{x^{h+1}}{h+1},
\]
wo die Glieder von $h^{\mathrm{ter}}$ und niedrigerer Ordnung in $x$ und $y$ als überflüssig weggelassen sind.

Endlich combiniren wir $X_1 f$ mit $xp - yq$ und bekommen:
\[
x \frac{\partial \zeta_1}{\partial x} - y \frac{\partial \zeta_1}{\partial y} = \zeta_1 + \sum_{i, k}^{i + k \leqq h} d_{ik} x^i y^k;
\]
setzen wir hier für $\zeta_1$ den vorhin gefundenen Werth ein, so erkennen wir, dass $b$ verschwindet und dass $X_1 f$ die Form hat:
\[
X_1 f = x^2 p + xyq + hxzr + cxr,
\]
wo $c$ immer $= 0$ ist, wenn $h \neq 0$; zugleich wird:
\[
(yp, \; X_1 f) = xyp + y^2 q + hyzr + cyr = X_2 f.
\]
Ist $h \neq 0$ oder $h = 0$ und $c = 0$, so haben wir die Gruppe:
\[
[30] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + \frac{2h}{3} zr \\
x^2 p + xyq + hxzr, \; xyp + y^2 q + hyzr \\
x^\varrho y^\sigma r \qquad {\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
\Folio{169}{Kapitel 8}{lie-III-contents}{\PrintNumber{169}{169}}die für $h = 0$ mit der Gruppe [4], \mbox{\hyperlink{lie-tg-III-de-S-149}{S.~149}} zusammenfällt. Ist aber $h = 0$ und $c \neq 0$, so führen wir: $e^{\frac{z}{c}}$ als neues $z$ ein und erhalten die Gruppe:
\[
[31] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq, \; zr \\
x^2 p + xyq + xzr, \; xyp + y^2 q + yzr
\end{gathered}}\;.
\]

Aus der Gruppe [24] kann durch Hinzufügung von $X_1 f$ und $X_2 f$ keine Gruppe entstehen, denn durch Combination von $X_1 f$ mit $p$ und $r$ zeigt sich, dass $\zeta_1$ zwei Differentialgleichungen von der Form:
\[
\frac{\partial \zeta_1}{\partial x} = 3z + a, \quad \frac{\partial \zeta_1}{\partial z} = b
\]
genügen müsste, was offenbar unmöglich ist.

Fügen wir $X_1 f$ und $X_2 f$ zu der Gruppe [25] hinzu, so ergeben sich durch Combination von $X_1 f$ mit $x^h r$ und $y^h r$ zwei Gleichungen von der Form:
\begin{alignat*}{2}
&x^h \frac{\partial \zeta_1}{\partial z} - hx^{h+1} &&= G_1(x, y) + a_1 z \\
&y^h \frac{\partial \zeta_1}{\partial z} - hxy^h    &&= G_2(x, y) + a_2 z,
\end{alignat*}
wo $G_1$ und $G_2$ dieselbe Bedeutung haben wie in den Gleichungen \hyperlink{lie-tg-III-de-Kap-8-Eq-17}{(17)} auf \mbox{\hyperlink{lie-tg-III-de-S-168}{S.~168}}. Wir schliessen hieraus, dass $a_1$ und $a_2$ verschwinden und dass:
\[
\frac{\partial \zeta_1}{\partial z} = hx + b
\]
ist. Ferner bekommen wir durch Combination mit $zr$ eine Gleichung:
\[
z \frac{\partial \zeta_1}{\partial z} - \zeta_1 = \sum_{i, k}^{i + k \leqq h} a_{ik} x^i y^k + a_3 z,
\]
es wird also:
\[
\zeta_1 = hxz + bz - a_3 z - \sum_{i, k}^{i + k \leqq h} a_{ik} x^i y^k,
\]
wo aber die Constanten $b$, $a_3$ und $a_{ik}$ ohne Weiteres gleich Null gesetzt werden können. Endlich wird:
\[
(yp, \; X_1 f) = xyp + y^2 q + hyzr,
\]
es entsteht also die Gruppe:
\[
[32] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq \\
x^2 p + xyq + hxzr, \; xyp + y^2 q + hyzr \\
zr, \; x^\varrho y^\sigma r \qquad {\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
die für $h = 0$ mit der Gruppe [7] auf \mbox{\hyperlink{lie-tg-III-de-S-152}{S.~152}} zusammenfällt.

\Folio{170}{Kapitel 8}{lie-III-contents}{\PrintNumber{170}{170}}
Endlich haben wir noch $X_1 f$ und $X_2 f$ zu der Gruppe [26] hinzuzufügen; durch Combination mit $r$ und $zr$ finden wir sofort, dass $\zeta_1$ und $\zeta_2$ von $x$ und $y$ frei und ganze Functionen zweiten Grades von $z$ sein müssen. Die so erhaltene Gruppe:
\[
[33] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq \\
x^2 p + xyq, \; xyp + y^2 q \\
r, \; zr, \; z^2 r
\end{gathered}}
\]
haben wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-153}{S.~153}} als Gruppe [10] kennen gelernt.

Die Aufgabe, die wir uns in \mbox{\hyperlink{lie-tg-III-de-Par-41}{§~41}} gestellt haben, ist nunmehr erledigt. Es gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{8}{3} \textit{Lässt eine endliche continuirliche Gruppe des Raumes $x$, $y$, $z$ eine Curvenschaar:}
\[
\varphi(x, y, z) = \mathrm{const.}, \quad \psi(x, y, z) = \mathrm{const.}
\]
\textit{invariant, dagegen keine Flächenschaar von der Form:}
\[
\Omega\bigl(\varphi(x, y, z), \; \psi(x, y, z)\bigr) = \mathrm{const.},
\]
\textit{so ist sie durch eine Punkttransformation des Raumes $x$, $y$, $z$ mit einer der Gruppen:} [13] \ldots\ [33] \textit{ähnlich.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{45}
\begin{center}
\gesperrt{Allgemeine Bemerkungen über die noch fehlenden imprimitiven Gruppen des Raumes $x$, $y$, $z$.}
\end{center}

Es fehlen jetzt noch alle Gruppen des Raumes, bei denen eine Curvenschaar: $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ invariant bleibt, deren Curven in eine invariante Schaar von $\infty^1$ Flächen: $\Omega(\varphi,\allowbreak{} \psi) = \mathrm{const.}$ zusammengefasst werden können. Wählen wir die Veränderlichen $x$, $y$, $z$ so, dass die invariante Flächenschaar die Form: $x = \mathrm{const.}$ und die invariante Curvenschaar die Form: $x = \mathrm{const.}$, $y = \mathrm{const.}$ erhält, so lauten die infinitesimalen Transformationen einer jeden $m$-gliedrigen Gruppe $G_m$ von der betreffenden Art folgendermassen:
\hypertarget{lie-tg-III-de-Kap-8-Eq-20}{}
\begin{equation}\tag{20}
\left\{\begin{gathered}
X_k f = \xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r \\
{\scriptstyle (k = 1 \ldots m)\,.}
\end{gathered}\right.
\end{equation}
Es würde sich also darum handeln, alle Gruppen von dieser Form zu bestimmen.

Wir begnügen uns, wie schon auf \mbox{\hyperlink{lie-tg-III-de-S-141}{S.~141}} angekündigt wurde, mit einigen Andeutungen.

Zu der Gruppe $G_m$ gehört eine gewisse verkürzte Gruppe in den
\Folio{171}{Kapitel 8}{lie-III-contents}{\PrintNumber{171}{171}}zwei Veränderlichen $x$ und $y$. Diese verkürzte Gruppe wird von den $m$ verkürzten infinitesimalen Transformationen:
\[
\overline{X}_k f = \xi_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots m}
\]
erzeugt, sie ist mit der $G_m$ isomorph und giebt an, in welcher Weise die $\infty^2$ Geraden: $x = \mathrm{const.}$, $y = \mathrm{const.}$ bei der $G_m$ transformirt werden, sie ist überdies augenscheinlich imprimitiv. Insbesondere kann es sogar vorkommen, dass die verkürzte Gruppe auf die identische Transformation zusammenschrumpft.

In Kapitel~\hyperlink{lie-tg-III-de-Kap-3}{3} und \hyperlink{lie-tg-III-de-Kap-4}{4} haben wir alle imprimitiven Gruppen in zwei Veränderlichen auf gewisse Normalformen zurückgeführt, wir können uns daher die Veränderlichen $x$ und $y$ von vornherein so gewählt denken, dass die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_m f$ eine der damals gefundenen Normalformen erhält. Thun wir das und nehmen wir etwa an, dass die verkürzte Gruppe $l$-gliedrig ist, so lassen sich die infinitesimalen Transformationen der $G_m$ folgendermassen schreiben:
\hypertarget{lie-tg-III-de-Kap-8-Eq-21}{}
\begin{equation}\tag{21}
\left\{\begin{alignedat}{3}
X_k f &= \xi_k(x) p + \eta_k(x, y) q + {} && \zeta_k(x, y, z) r && \range{k = 1 \ldots l} \\
X_{l+j} f &= && F_j(x, y, z) r && \range{j = 1 \ldots m - l},
\end{alignedat}\right.
\end{equation}
wo nunmehr die $l$ verkürzten infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-8-Eq-22}{}
\begin{equation}\tag{22}
\overline{X}_k f = \xi_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots l}
\end{equation}
in den Veränderlichen $x$ und $y$ von einander unabhängig sind und eine $l$-gliedrige imprimitive Gruppe erzeugen, die eine der auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff. angegebenen Normalformen besitzt.

Aus den vorstehenden Betrachtungen erhellt, dass die Aufgabe, alle Gruppen von der Form (20) zu bestimmen, in eine Reihe von einzelnen Aufgaben zerfällt; um alle diese Gruppen zu finden, muss man nämlich für die verkürzte Gruppe (22) der Reihe nach alle auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff. zusammengestellten imprimitiven Gruppen in $x$ und $y$ einsetzen und muss jedesmal, wenn man die Gruppe (22) gewählt hat, alle Gruppen von der Form (21) aufsuchen.

Es fragt sich jetzt noch, wie man alle Gruppen von der Form (21) findet, wenn man die verkürzte Gruppe (22) in bestimmter Weise gewählt hat.

Um diese Frage zu beantworten, gehen wir davon aus, dass die $m - l$ unabhängigen infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-8-Eq-23}{}
\begin{equation}\tag{23}
X_{l+j} f = F_j(x, y, z) r \range{j = 1 \ldots m - l}
\end{equation}
eine $(m - l)$-gliedrige invariante Untergruppe der Gruppe (21) erzeugen, nämlich die grösste Untergruppe dieser Gruppe, bei der alle $\infty^2$ Geraden: $x = \mathrm{const.}$, $y = \mathrm{const.}$ in Ruhe bleiben. Wir sind bereits auf \mbox{\hyperlink{lie-tg-III-de-S-155}{S.~155}} Gruppen von der Form (23) begegnet und haben damals
\Folio{172}{Kapitel 8}{lie-III-contents}{\PrintNumber{172}{172}}gezeigt, dass vier Fälle zu unterscheiden sind. Erstens nämlich kann die Gruppe (23) blos aus der identischen Transformation bestehen; das tritt ein, wenn $m - l$ den Werth Null hat. In den drei übrigen Fällen kann man die Gruppe (23) stets dadurch auf eine gewisse einfache Form bringen, dass man eine geeignete Function von $x, y, z$ als neues $z$ einführt, und zwar kann man im zweiten Falle stets die Form:
\[
F_1(x, y) r, \ldots F_{m-l}(x, y) r \range{m - l > 0}
\]
erreichen, im dritten Falle die Form:
\[
F_1(x, y) r, \ldots F_{m-l-1}(x, y) r, \; zr \range{m - l > 1},
\]
im vierten Falle endlich die Form:
\[
r, \; zr, \; z^2 r.
\]

Entsprechend diesen vier Fällen müssen wir auch bei der Gruppe (21) vier Fälle unterscheiden, wenn die verkürzte Gruppe (22) gegeben ist. Im ersten Falle hat die Gruppe (21) die folgende Gestalt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-24}{}
\begin{equation}\tag{24}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r \range{k = 1 \ldots l}
\end{equation}
im zweiten diese:
\hypertarget{lie-tg-III-de-Kap-8-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{array}{cl}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r & \range{k = 1 \ldots l} \\[2pt]
F_j(x, y) r & \range{j = 1 \ldots h}
\end{array}\right.
\end{equation}
wo $h > 0$ ist, im dritten Falle diese:
\hypertarget{lie-tg-III-de-Kap-8-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{array}{cl}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r & \range{k = 1 \ldots l} \\[2pt]
zr, \; F_j(x, y) r & \range{j = 1 \ldots h},
\end{array}\right.
\end{equation}
wo ebenfalls $h > 0$ sein muss, endlich im vierten Falle lautet die Gruppe (21) so:
\hypertarget{lie-tg-III-de-Kap-8-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{array}{cl}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r & \range{k = 1 \ldots l} \\[2pt]
r, \; zr, \; z^2 r. &
\end{array}\right.
\end{equation}

Es kommt demnach jetzt alles darauf an, die Functionen $\zeta_1 \allowbreak{}\ldots \zeta_l$ und $F_1 \ldots F_h$ in jedem Falle in allgemeinster Weise so zu bestimmen, dass eine Gruppe entsteht, und dann diese Gruppe durch geeignete Wahl der Veränderlichen $z$ auf eine möglichst einfache Form zu bringen.

Die Rechnungen, die hierzu erforderlich sind, bieten keine grundsätzlichen Schwierigkeiten. Zum Beispiel können wir alle Gruppen von der Form (27) sofort hinschreiben; in diesem Falle ergiebt sich nämlich durch Combination mit $r$ und $zr$, dass $\zeta_1 \allowbreak{}\ldots \zeta_l$ von $x$ und $y$ frei und ganze Functionen zweiten Grades von $z$ sind, wir dürfen daher $\zeta_1 \allowbreak{}\ldots \zeta_l$ gleich Null setzen und finden, dass zu jeder verkürzten Gruppe (22) blos eine Gruppe von der Form (27) gehört, nämlich diese:
\Folio{173}{Kapitel 8}{lie-III-contents}{\PrintNumber{173}{173}}
\begin{gather*}
\xi_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots l} \\
r, \; zr, \; z^2 r.
\end{gather*}
Weitläufiger gestalten sich die Rechnungen in den übrigen Fällen, aber sie lassen sich immer wirklich durchführen.

Man kann auch noch eine andere Methode anwenden, um die hier besprochenen Gruppen zu bestimmen.

Ist $\mathfrak{G}_m$ eine $m$-gliedrige Gruppe von der verlangten Beschaffenheit, so giebt es mindestens eine bei $\mathfrak{G}_m$ invariante Schaar von $\infty^1$ Flächen. Bringen wir diese Flächenschaar auf die Form: $z = \mathrm{const.}$ und führen wir dann noch eine geeignete Function von $z$ als neues $z$ ein, so erscheint $\mathfrak{G}_m$ in der Form:
\begin{gather*}
\alpha_k(x, y, z) p + \beta_k(x, y, z) q + (a_k + b_k z + c_k z^2) r \\
{\scriptstyle (k = 1 \ldots m).}
\end{gather*}

Unsre $\mathfrak{G}_m$ enthält eine invariante Untergruppe:
\hypertarget{lie-tg-III-de-Kap-8-Eq-28}{}
\begin{equation}\tag{28}
X_j f = \xi_j(x, y, z) p + \eta_j(x, y, z) q \range{j = 1 \ldots l},
\end{equation}
bei der jede der $\infty^1$ Ebenen: $z = \mathrm{const.}$ invariant bleibt und deren Parameterzahl $l$ mindestens gleich $m - 3$ ist. Da überdies die $\mathfrak{G}_m$ mindestens eine Curvenschaar von der Form: $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant lässt, so ist klar, dass die Gruppe (28) jede der $\infty^1$ Ebenen: $z = \mathrm{const.}$ imprimitiv transformirt. Umgekehrt folgt aus den Betrachtungen auf \mbox{\hyperlink{lie-tg-III-de-S-142}{S.~142}} f., dass die $\mathfrak{G}_m$ nur dann eine Curvenschaar von der Form: $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant lässt, wenn ihre invariante Untergruppe (28) jede der $\infty^1$ Ebenen: $z = \mathrm{const.}$ imprimitiv transformirt. Demnach ergiebt sich, dass auch das folgende Verfahren zur Bestimmung der hier gesuchten Gruppen führen muss:

Man sucht zunächst alle Gruppen von der Form (28), bei denen jede der $\infty^1$ Ebenen: $z = \mathrm{const.}$ imprimitiv transformirt wird, und bringt sie durch geeignete Transformationen von der Gestalt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-29}{}
\begin{equation}\tag{29}
x_1 = \chi(x, y, z), \quad y_1 = \psi(x, y, z), \quad z_1 = z
\end{equation}
auf möglichst einfache Normalformen. Zu jeder der gefundenen Gruppen fügt man in allgemeinster Weise eine infinitesimale Transformation von der Form:
\[
r + \alpha_0(x, y, z) p + \beta_0(x, y, z) q
\]
derart hinzu, dass wieder eine Gruppe entsteht und bringt diese Gruppe durch Transformationen \hyperlink{lie-tg-III-de-Kap-8-Eq-29}{(29)} auf Normalformen. Zu den so gefundenen Gruppen fügt man wieder eine Transformation:
\[
zr + \alpha_1(x, y, z) p + \beta_1(x, y, z) q
\]
hinzu und endlich fügt man drittens noch eine Transformation:
\[
z^2 r + \alpha_2(x, y, z) p + \beta_2(x, y, z) q
\]
\Folio{174}{Kapitel 8}{lie-III-contents}{\PrintNumber{174}{174}}hinzu. Dabei darf man übrigens den Fall nicht vergessen, dass die Gruppe (28) auf die identische Transformation zusammenschrumpft.

Wie findet man aber die Gruppen von der Form (28)?

Da die Gruppe (28) jede der $\infty^1$ Ebenen: $z = \mathrm{const.}$ imprimitiv transformirt, so verwandelt sie sich, wenn man dem $z$ einen constanten Werth $c$ ertheilt, in eine imprimitive Gruppe:
\hypertarget{lie-tg-III-de-Kap-8-Eq-30}{}
\begin{equation}\tag{30}
\mathfrak{X}_j f = \xi_j(x, y, c) p + \eta_j(x, y, c) q \range{j = 1 \ldots l}
\end{equation}
in den zwei Veränderlichen $x, y$ und zwar ist die Gruppe (30) augenscheinlich mit der Gruppe (28) isomorph. Die Gruppe (30) kann nun durch geeignete Wahl von $x$ und $y$ in eine der imprimitiven Gruppen übergeführt werden, die auf S.~\hyperlink{lie-tg-III-de-S-71}{71}---\hyperlink{lie-tg-III-de-S-73}{73} zusammengestellt sind. Verstehen wir daher unter:
\[
U_k f = u_k(x) p + v_k(x, y) q \range{k = 1 \ldots h}
\]
eine gewisse unter den imprimitiven Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff., so leuchtet ein, dass die Gruppe (28) stets durch eine Transformation \hyperlink{lie-tg-III-de-Kap-8-Eq-29}{(29)} auf die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-28p}{}
\begin{equation}\tag{28'}
X_j f = \sum_{1}^{h}{}^{\tau} Z_{j\tau} U_\tau f \range{j = 1 \ldots l}
\end{equation}
gebracht werden kann, unter den $Z_{j\tau}$ Functionen von $z$ allein verstanden.

Um daher alle Gruppen von der Form (28) zu finden, bei denen jede Ebene: $z = \mathrm{const.}$ imprimitiv transformirt wird, muss man in (28') für $U_1 f \ldots U_h f$ der Reihe nach jede einzelne der imprimitiven Gruppen auf S.~\hyperlink{lie-tg-III-de-S-71}{71}---\hyperlink{lie-tg-III-de-S-73}{73} einsetzen, sodann muss man in jedem einzelnen Falle die $Z_{j\tau}$ in allgemeinster Weise derart als Functionen von $z$ allein bestimmen, dass eine Gruppe entsteht, deren Gliederzahl mindestens gleich $h$ ist, endlich muss man die Gruppe (28') durch Transformationen von der Form (29) auf möglichst einfache Normalformen bringen; dabei darf man jedoch nur solche Transformationen von der Form (29) benutzen, die so beschaffen sind, dass die Gruppe: $U_1 f \ldots U_h f$ bei der Transformation:
\hypertarget{lie-tg-III-de-Kap-8-Eq-29p}{}
\begin{equation}\tag{29'}
x_1 = \chi(x, y, c), \quad y_1 = \psi(x, y, c)
\end{equation}
mit dem willkürlichen Parameter $c$ invariant bleibt.

Auch diese Rechnungen lassen sich immer durchführen; besonders einfach gestalten sie sich dann, wenn die Gruppe: $U_1 f \ldots U_h f$ der Ebene $x, y$ die $\infty^1$ Curven $x = \mathrm{const.}$ dreigliedrig transformirt, wir wollen daher auf diesen Fall etwas näher eingehen.

Wenn die Gruppe: $U_1 f \ldots U_h f$ die Curven: $x = \mathrm{const.}$ dreigliedrig transformirt, so hat sie die Form:
\Folio{175}{Kapitel 8}{lie-III-contents}{\PrintNumber{175}{175}}
\hypertarget{lie-tg-III-de-Kap-8-Eq-31}{}
\begin{equation}\tag{31}
\left\{\begin{gathered}
V_1 f = p + w_1(x, y) q, \quad V_2 f = xp + w_2(x, y) q \\
V_3 f = x^2 p + w_3(x, y) q \\
W_\tau f = w_{3+\tau}(x, y) q \\
{\scriptstyle (\tau = 1 \ldots h - 3).}
\end{gathered}\right.
\end{equation}
Hier erzeugen $W_1 f \allowbreak{}\ldots W_{h-3} f$ eine $(h - 3)$-gliedrige invariante Untergruppe der ganzen Gruppe, ausserdem kann man es, wie leicht zu erkennen ist, stets so einrichten, dass $V_1 f, V_2 f, V_3 f$ für sich eine dreigliedrige Untergruppe von der bekannten Zusammensetzung (s. \mbox{\hyperlink{lie-tg-III-de-S-13}{S.~13}}):
\[
(V_1 V_2) = V_1 f, \quad (V_1 V_3) = 2 V_2 f, \quad (V_2 V_3) = V_3 f
\]
erzeugen.

Die Gruppe (28') erhält in unserm Falle die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
X_j f = Z_{j1} V_1 f + Z_{j2} V_2 f + Z_{j3} V_3 f + \sum_{1}^{h-3}{}^{\tau} Z_{j,\, 3+\tau} W_\tau f \\
{\scriptstyle (j = 1 \ldots l),}
\end{gathered}\right.
\end{equation}
wo die $Z$ solche Functionen von $z$ allein sind, dass nicht alle $h$-reihigen Determinanten der Matrix:
\[
\begin{vmatrix}
Z_{j1} \ldots Z_{jl} \\
{\scriptstyle (j = 1 \ldots h)}
\end{vmatrix}
\]
verschwinden.

Um die Form der Gruppe (32) zu vereinfachen, bemerken wir, dass die $l$ verkürzten infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-8-Eq-33}{}
\begin{equation}\tag{33}
\overline{X}_j f = Z_{j1} V_1 f + Z_{j2} V_2 f + Z_{j3} V_3 f \range{j = 1 \ldots l}
\end{equation}
eine mit der Gruppe (32) isomorphe Gruppe erzeugen. Auf diese verkürzte Gruppe können wir die Betrachtungen von \mbox{\hyperlink{lie-tg-III-de-S-40}{S.~40}} f. anwenden und erkennen so\EDNote{fn22}{175}{*)}{Zu demselben Ergebnisse gelangt man durch Ueberlegungen, wie wir sie auf \mbox{\hyperlink{lie-tg-III-de-S-144}{S.~144}} f. angewendet haben.}, dass sie dreigliedrig ist. Bedenken wir überdies, dass unter den gemachten Voraussetzungen auch die infinitesimalen Transformationen:
\[
Z_{j1} p + Z_{j2} xp + Z_{j3} x^2 p \range{j = 1 \ldots l}
\]
eine dreigliedrige Gruppe erzeugen und dass diese (s. \mbox{\hyperlink{lie-tg-III-de-S-41}{S.~41}} ff.) durch eine Transformation von der Form:
\[
x_1 = \frac{\lambda(z) x + \mu(z)}{\nu(z) x + \varrho(z)}, \quad z_1 = z
\]
auf die Form: $p_1,\allowbreak{} x_1 p_1,\allowbreak{} x_1^2 p_1$ gebracht werden kann, so erkennen wir unmittelbar, dass die Gruppe (33) durch eine Transformation von der Gestalt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-34}{}
\begin{equation}\tag{34}
x_1 = \frac{\lambda(z) x + \mu(z)}{\nu(z) x + \varrho(z)}, \quad y_1 = \Phi(x, y, \lambda, \mu, \nu, \varrho), \quad z_1 = z
\end{equation}
\Folio{176}{Kapitel 8}{lie-III-contents}{\PrintNumber{176}{176}}die Form: $V_1 f, V_2 f, V_3 f$ erhalten kann; man findet diese Transformation \hyperlink{lie-tg-III-de-Kap-8-Eq-34}{(34)} offenbar, wenn man in der allgemeinsten endlichen Transformation:
\[
x_1 = \frac{\lambda x + \mu}{\nu x + \varrho}, \quad y_1 = \Phi(x, y, \lambda, \mu, \nu, \varrho)
\]
der Gruppe: $V_1 f, V_2 f, V_3 f$ die Parameter $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \varrho$ in geeigneter Weise als Functionen von $z$ bestimmt.

Wenden wir nunmehr die Transformation \hyperlink{lie-tg-III-de-Kap-8-Eq-34}{(34)} auf die Gruppe (32) an, so erhält diese die Form:
\hypertarget{lie-tg-III-de-Kap-8-Eq-32p}{}
\begin{equation}\tag{32'}
\left\{\begin{gathered}
V_k f + \sum_{1}^{h-3}{}^{\tau} Z'_{k\tau} W_\tau f \\
\sum_{1}^{h-3}{}^{\tau} Z_{\nu\tau} W_\tau f \\
{\scriptstyle (k = 1, 2, 3;\; \nu = 1 \ldots l - 3),}
\end{gathered}\right.
\end{equation}
wo die $Z'$ und $Z$ wieder Functionen von $z$ allein sind. Hier aber erkennt man in jedem einzelnen Falle leicht, dass die $Z'$ sämmtlich gleich Null gemacht werden können, dass also die Gruppe (32') die einfache Form erhalten kann:
\hypertarget{lie-tg-III-de-Kap-8-Eq-32pp}{}
\begin{equation}\tag{32''}
V_1 f, \; V_2 f, \; V_3 f, \; \sum_{1}^{h-3}{}^{\tau} Z_{\nu\tau} W_\tau f \range{\nu = 1 \ldots l - 3}.
\end{equation}
Durch paarweise Combination dieser Transformationen bestimmt man endlich die $Z$ leicht in allgemeinster Weise so, dass eine Gruppe mit mindestens $h$ Parametern herauskommt.

Hat zum Beispiel die Gruppe $U_1 f \ldots U_h f$ die Form:
\[
yq, \; p, \; xp, \; x^2 p + xyq
\]
(die dritte Gruppe auf \mbox{\hyperlink{lie-tg-III-de-S-72}{S.~72}}), so setzen wir:
\begin{gather*}
V_1 f = p, \quad V_2 f = 2xp + yq, \quad V_3 f = x^2 p + xyq \\
W_1 f = yq.
\end{gather*}
Die vorstehenden Betrachtungen zeigen dann, dass die Gruppe (32) bei einer geeigneten Transformation von der Form (34) die Gestalt:
\hypertarget{lie-tg-III-de-Kap-8-Eq-35}{}
\begin{equation}\tag{35}
\left\{\begin{gathered}
p, \; 2xp + yq, \; x^2 p + xyq \\
Z_1 yq, \ldots Z_{l-3} yq
\end{gathered}\right.
\end{equation}
annimmt. Dabei muss $l > 3$ sein; die $Z$ sind ganz beliebige Functionen von $z$, die keine Relation:
\[
C_1 Z_1 + \cdots + C_{l-3} Z_{l-3} = 0
\]
mit constanten Coefficienten befriedigen.

\Folio{177}{Kapitel 8}{lie-III-contents}{\PrintNumber{177}{177}}
Etwas umständlicher sind die Rechnungen, wenn die Gruppe $U_1 f \ldots U_h f$ die Curven $x = \mathrm{const.}$ nicht dreigliedrig transformirt, doch sind sie auch da immer durchführbar.

Natürlich wird man bei der grossen Zahl der zu bestimmenden Gruppen nicht blos eine der beiden hier entwickelten Methoden zu ihrer Bestimmung anwenden, sondern man wird die Rechnung nach jeder von beiden Methoden durchführen, um sicher zu sein, dass man keine Gruppe übersehen hat.

Wir halten uns mit diesen Rechnungen nicht weiter auf. Nur eins wollen wir erwähnen. Es zeigt sich nämlich, \textit{dass jede \textup{transitive} Gruppe des Raumes $x, y, z$ auf eine solche Form gebracht werden kann, dass die Coefficienten von $p, q$ und $r$ ganze Functionen von $x, y, z$ und von gewissen Exponentialausdrücken: $e^{\lambda_1},\allowbreak{} e^{\lambda_2},\allowbreak{} \ldots$ werden, unter $\lambda_1,\allowbreak{} \lambda_2 \ldots$ lineare Functionen von $x, y, z$ verstanden}\EDNote{fn23}{177}{*)}{Lie hat die Bestimmung aller imprimitiven Gruppen des Raumes $x, y, z$, allerdings durch ausserordentlich weitläufige Rechnungen, schon in den Jahren 1878 und 1879 durchgeführt und dabei den mitgetheilten Satz über die transitiven Gruppen gefunden. Durch die hier entwickelten Methoden, die Lie erst während dieser Rechnungen fand, ist die Bestimmung aller imprimitiven Gruppen des Raumes $x, y; z$ ungemein erleichtert, denn durch diese Methoden ist die ganze Aufgabe in eine grosse Anzahl von einzelnen Aufgaben zerlegt, deren jede für sich erledigt werden kann, ohne dass man vorher die übrigen erledigt zu haben braucht. Der Leser ist durch die Entwickelungen des Textes in den Stand gesetzt, jede Kategorie von imprimitiven Gruppen des Raumes $x, y, z$, deren Kenntniss ihm wünschenswerth ist, ohne Schwierigkeit zu bestimmen.}. Höchst wahrscheinlich ist, dass ein ähnliches Gesetz auch für die \textit{transitiven} Gruppen des Raumes von $n$ Dimensionen gilt.

\medskip

Schliesslich mag noch erwähnt werden, dass die Rechnungen der §\mbox{\hyperlink{lie-tg-III-de-Par-37}{§~37}}---44 sich ohne Schwierigkeit auf Räume von beliebig vielen Dimensionen ausdehnen lassen.

Ist nämlich $G$ eine endliche continuirliche Gruppe des Raumes $x_1 \ldots x_n$, die eine Schaar von $\infty^1$ ebenen $(n - 1)$-fach ausgedehnten Mannigfaltigkeiten invariant lässt, etwa die Schaar: $x_{n+1} = \mathrm{const.}$ und ist $g$ die invariante Untergruppe von $G$, die jede einzelne Mannigfaltigkeit: $x_{n+1} = \mathrm{const.}$ festhält, so kann man $G$ stets auf gewisse einfache Normalformen zurückführen, wenn $g$ die Punkte jeder Mannigfaltigkeit: $x_{n+1} = \mathrm{const.}$ entweder durch die allgemeine projective oder durch die allgemeine lineare oder durch die specielle lineare Gruppe in $n - 1$ Veränderlichen transformirt. Die betreffenden Normalformen sind Verallgemeinerungen der Gruppen [1] $\ldots$ [12] auf
\Folio{178}{Kapitel 8}{lie-III-contents}{\PrintNumber{178}{178}}S.~\hyperlink{lie-tg-III-de-S-145}{145}---\hyperlink{lie-tg-III-de-S-154}{154} und werden durch genau dieselben Rechnungen gefunden wie diese. Aehnliche Rechnungen führen zum Ziele, wenn $g$ die Punkte jeder Mannigfaltigkeit durch irgend eine andre \textit{primitive} Gruppe in $n - 1$ Veränderlichen transformirt.

Ist andrerseits $\mathfrak{G}$ eine endliche continuirliche Gruppe des $R_n$, bei der die Schaar der $\infty^{n-1}$ Geraden:
\hypertarget{lie-tg-III-de-Kap-8-Eq-36}{}
\begin{equation}\tag{36}
x_1 = \mathrm{const.}, \ldots, x_{n-1} = \mathrm{const.}
\end{equation}
invariant bleibt, so kann man $\mathfrak{G}$ stets auf einfache Normalformen zurückführen, wenn es diese $\infty^{n-1}$ Geraden entweder durch die allgemeine projective oder durch die allgemeine lineare oder durch die specielle lineare Gruppe des $R_{n-1}$ transformirt. Die betreffenden Normalformen entsprechen den Gruppen [13] $\ldots$ [33] auf S.~\hyperlink{lie-tg-III-de-S-157}{157}---\hyperlink{lie-tg-III-de-S-170}{170} und ergeben sich durch dieselben Rechnungen\EDNote{fn24}{178}{*)}{Man beachte, dass diese Rechnungen im Falle $n = 2$ mit den Rechnungen der §\mbox{\hyperlink{lie-tg-III-de-Par-10}{§~10}}---12 (\mbox{\hyperlink{lie-tg-III-de-S-42}{S.~42}} ff.) übereinstimmen, dass sie also für $n = 2$ alle \textit{transitiven} imprimitiven Gruppen der Ebene liefern.}. Aehnliches gilt, wenn $\mathfrak{G}$ die $\infty^{n-1}$ Geraden (36) durch irgend eine andre \textit{primitive} Gruppe des $R_{n-1}$ transformirt.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{179}{Kapitel 8}{lie-III-contents}{\PrintNumber{179}{179}}
\LieAbtheilung{lie-tg-III-de}{III}{Die projectiven Gruppen des gewöhnlichen Raumes.}{Abtheilung III. Die projectiven Gruppen des gewöhnlichen Raumes.}

Es ist nicht unsre Absicht, die projectiven Gruppen des gewöhnlichen dreifach ausgedehnten Raumes ebenso erschöpfend zu behandeln, wie die der Ebene. Wir werden zwar die primitiven sämmtlich aufstellen, die Bestimmung der imprimitiven dagegen nur soweit durchführen, dass man übersieht, in welcher Weise die noch fehlenden unter ihnen gefunden werden können; was alsdann zu thun übrig bleibt, wenn man wirklich alle projectiven Gruppen des Raumes aufstellen will, ist nicht viel und blos Sache der Geduld.

Was den Gang der Untersuchung anbetrifft, so ist Folgendes zu bemerken: Wir suchen zunächst alle Curven und Flächen des Raumes, die möglichst viele unabhängige infinitesimale projective Transformationen gestatten (\mbox{\hyperlink{lie-tg-III-de-Kap-9}{Kap.~9}}). Unter den projectiven Gruppen, zu denen wir so gelangen, betrachten wir zwei näher, nämlich die Gruppe der Fläche zweiten Grades und die Gruppe der Euklidischen Bewegungen, von diesen beiden Gruppen bestimmen wir insbesondere alle Untergruppen (Kap.~\hyperlink{lie-tg-III-de-Kap-10}{10} und \hyperlink{lie-tg-III-de-Kap-11}{11}). Nunmehr wenden wir uns zur Aufstellung aller primitiven projectiven Gruppen des Raumes und führen sie in \mbox{\hyperlink{lie-tg-III-de-Kap-12}{Kapitel~12}} durch unter Benutzung der Ergebnisse von \mbox{\hyperlink{lie-tg-III-de-Kap-9}{Kapitel~9}} bis 11. In \mbox{\hyperlink{lie-tg-III-de-Kap-13}{Kapitel~13}} endlich entwickeln wir zwei Methoden zur Bestimmung aller imprimitiven projectiven Gruppen und geben eine grosse Anzahl dieser Gruppen wirklich an.

Man kann übrigens die primitiven projectiven Gruppen des Raumes auch direkt bestimmen, ohne sich auf die Untersuchungen der Kapitel~\hyperlink{lie-tg-III-de-Kap-9}{9}---\hyperlink{lie-tg-III-de-Kap-11}{11} zu stützen. Man kann nämlich auf Grund des \mbox{\hyperlink{lie-tg-III-de-S-123}{S.~123}} f. Gesagten von vornherein über die Form der infinitesimalen Transforformationen der primitiven projectiven Gruppen nähere Angaben machen; durch einfache Rechnungen gelingt es dann, die betreffenden Gruppen auf Normalformen zu bringen. Wir ziehen trotzdem das hier gewählte Verfahren vor und zwar um Wiederholungen zu vermeiden, denn wir werden später ganz ähnliche Rechnungen in $n$ Veränderlichen durchführen, wo sie sich nebenbei bemerkt viel bequemer gestalten.

\par\Needspace{10\baselineskip}
\Folio{180}{Kapitel 9}{lie-III-contents}{\PrintNumber{180}{180}}
\LieKapitel{lie-tg-III-de}{9}{Curven und Flächen des gewöhnlichen Raumes, die projective Gruppen gestatten.}{Kapitel 9. Curven und Flächen des gewöhnlichen Raumes, die projective Gruppen gestatten.}

Durch jede Curve oder Fläche, die überhaupt eine continuirliche Schaar von projectiven Transformationen gestattet, ist stets eine ganz bestimmte projective Gruppe definirt, die Gruppe nämlich, die von dem Inbegriff aller projectiven Transformationen gebildet wird, bei denen die betreffende Curve oder Fläche invariant bleibt. Diese Gruppe braucht allerdings nicht continuirlich zu sein, sie kann aus einer Anzahl getrennter Schaaren von Transformationen bestehen, aber unter diesen Schaaren giebt es nach Abschn. I, Kap. 18 stets eine und nur eine, die für sich eine continuirliche Gruppe bildet, das ist dann die grösste continuirliche projective Gruppe, bei der die bewusste Curve oder Fläche ihre Lage behält; auch sie ist offenbar durch die Curve oder Fläche vollständig definirt.

Besonders wichtig ist der Fall, dass die invariante Curve oder Fläche, durch welche die projective Gruppe definirt ist, isolirt liegt, also in keiner continuirlichen Schaar gleichfalls bei der Gruppe invarianter Curven oder Flächen enthalten ist; die Definition der Gruppe durch Angabe der invarianten Curve oder Fläche besitzt ja dann allen andern möglichen Definitionen gegenüber etwas ausgezeichnetes, was offenbar nicht der Fall ist, wenn unendlich viele Curven oder Flächen gleichzeitig bei der Gruppe ihre Lage behalten.

Wir werden nun in dem gegenwärtigen Kapitel alle projectiven Gruppen des Raumes aufstellen, die dadurch definirt sind, dass sie eine isolirte Curve oder Fläche invariant lassen; zugleich werden wir alle Curven und Flächen bestimmen, die mehr als zwei unabhängige infinitesimale projective Transformationen gestatten. Wir behandeln zunächst die Gruppen, bei denen eine Curve und dann die, bei denen eine Fläche invariant bleibt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{46}

Die Curven des Raumes zerfallen in drei Klassen, deren eine von den geraden Linien gebildet wird, die zweite besteht aus den ebenen krummen Curven, die dritte aus den gewundenen Curven. Wir gehen diese drei Klassen der Reihe nach durch.

Jede der $\infty^4$ Geraden des Raumes bleibt bei einer elfgliedrigen projectiven Gruppe invariant, die durch Angabe der betreffenden Geraden vollständig definirt ist.

\Folio{181}{Kapitel 9}{lie-III-contents}{\PrintNumber{181}{181}}
Betrachten wir ferner eine beliebige ebene, aber krumme Curve. Jede projective Gruppe, die diese Curve invariant lässt, muss zugleich die Ebene der Curve in Ruhe lassen; denken wir uns daher diese Ebene ins Unendliche verlegt, so verwandelt sich die Gruppe in eine Untergruppe der allgemeinen linearen Gruppe:
\[
p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr.
\]
Nun enthält diese letztere gerade vier unabhängige infinitesimale Transformationen:
\[
p,\; q,\; r,\; xp + yq + zr,
\]
die alle Punkte der unendlich fernen Ebene stehen lassen und diese infinitesimalen Transformationen erzeugen eine viergliedrige Gruppe. Wir sehen also, dass jede ebene krumme Curve eine viergliedrige projective Gruppe gestattet, bei der freilich alle Punkte der Curve und überhaupt alle Curven der zugehörigen Ebene invariant bleiben.

Es sei jetzt $G$ die grösste projective Gruppe, bei der eine vorgelegte ebene, aber krumme Curve $C$ invariant bleibt; die Ebene der Curve sei wie vorhin ins Unendliche verlegt. Unter diesen Voraussetzungen werden die Punkte der unendlich fernen Ebene bei $G$ durch eine meroedrisch imorphe Gruppe $g$ transformirt, die genau vier Parameter weniger enthält als $G$ und die offenbar die grösste projective Gruppe der Ebene ist, bei der die Curve $C$ invariant bleibt. Nun wissen wir (\mbox{\hyperlink{lie-tg-III-de-S-88}{S.~88}}, \mbox{\hyperlink{lie-tg-III-de-Kap-9-Satz-2}{Satz~2}}), dass eine krumme Curve der Ebene, die überhaupt eine infinitesimale projective Transformation zulässt, entweder blos eine oder gerade drei unabhängige Transformationen dieser Art gestattet, also ergiebt sich, dass $G$, wenn es nicht mit der Gruppe $p,\allowbreak{} q,\allowbreak{} r,\allowbreak{} xp + yq + zr$ zusammenfällt, entweder fünf- oder siebengliedrig ist.

Nunmehr ist es leicht, gewisse Normalformen anzugeben, auf die $G$ gebracht werden kann, jenachdem es fünf- oder siebengliedrig ist. $G$ enthält nämlich entweder eine oder drei unabhängige infinitesimale Transformationen, die der speciellen linearen homogenen Gruppe:
\[
zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp - zr,\; xr,\; yr
\]
angehören und die, für sich genommen, eine mit der oben definirten Gruppe $g$ holoedrisch isomorphe Gruppe $g'$ erzeugen. Beachtet man, dass $x, y, z$ auch als homogene Coordinaten der Punkte der unendlich fernen Ebene aufgefasst werden können, so erkennt man, dass $g'$ nichts andres ist als die Gruppe $g$, nur geschrieben in den drei homogenen Veränderlichen $x, y, z$. Um daher für $G$ Normalformen zu finden, braucht man nur die verschiedenen Normalformen von $g$, die aus \mbox{\hyperlink{lie-tg-III-de-Kap-5}{Kap.~5}} bekannt sind, in drei homogenen Veränderlichen zu schreiben und \Folio{182}{Kapitel 9}{lie-III-contents}{\PrintNumber{182}{182}}jedesmal die vier infinitesimalen Transformationen: $p,\allowbreak{} q,\allowbreak{} r,\allowbreak{} xp + yq + zr$ hinzuzufügen.

Ist $g$ eingliedrig, so kann es nach S.~\hyperlink{lie-tg-III-de-S-86}{86}---\hyperlink{lie-tg-III-de-S-88}{88} in zwei nichthomogenen Veränderlichen $\mathfrak{x},\allowbreak{} \mathfrak{y}$ geschrieben, eine der beiden Formen:
\[
\mathfrak{x}\mathfrak{p} + c\mathfrak{y}\mathfrak{q}; \quad \mathfrak{p} + \mathfrak{y}\mathfrak{q}
\]
erhalten, wo der Parameter $c$ keinen der Werthe: $0,\allowbreak{} \pm 1,\allowbreak{} +2,\allowbreak{} +\frac{1}{2}$ annehmen darf, denn sonst liesse $g$ nur gerade Linien oder Kegelschnitte invariant und wäre durch keine seiner invarianten Curven definirt. Demnach kann jede fünfgliedrige projective Gruppe $G$ des Raumes, die eine ebene krumme Curve invariant lässt und durch diesen Umstand definirt ist, auf eine der beiden Formen:
\begin{gather*}
p,\; q,\; r,\; xp + yq + zr,\; xp + cyq \\[-2pt]
{\scriptstyle (c \neq 0,\; \pm 1,\; +2,\; +\frac{1}{2})}
\end{gather*}
und:
\[
p,\; q,\; r,\; xp + yq + zr,\; zp + yq
\]
gebracht werden (vgl. \mbox{\hyperlink{lie-tg-III-de-S-110}{S.~110}} f.).

In beiden Fällen lässt $G$ $\infty^1$ verschiedene Curven der unendlich fernen Ebene invariant, unter denen es entweder drei oder zwei gerade Linien, dagegen keinen Kegelschnitt giebt; durch jede der bei $G$ invarianten krummen Curven ist die Gruppe vollständig definirt.

Uebrig bleibt der Fall, dass $g$ dreigliedrig ist und also aus allen projectiven Transformationen der Ebene besteht, die einen nicht ausgearteten Kegeschnitt invariant lassen. Wählen wir diesen Kegelschnitt so, dass er in homogenen Coordinaten die Gleichung:
\[
x^2 + y^2 + z^2 = 0
\]
erhält, so bekommt $G$ die Form:
\[
p,\; q,\; r,\; xp + yq + zr,\quad xq - yp,\; yr - zq,\; zp - xr.
\]
Es ist das die siebengliedrige Gruppe aller projectiven Transformationen des Raumes, die den Kugelkreis invariant lassen, mit andern Worten: die Gruppe aller Euklidischen Bewegungen und Aehnlichkeitstransformationen.

Die eben gefundene Gruppe ist die einzige projective Gruppe des Raumes, die dadurch definirt ist, dass sie eine isolirte ebene krumme Curve invariant lässt.

\medskip
Wir kommen zu den gewundenen Curven, die infinitesimale projective Transformationen gestatten.

Hätten wir die infinitesimalen projectiven Transformationen des Raumes bereits auf verschiedene Typen zurückgeführt, wie seinerzeit die der Ebene (s. \mbox{\hyperlink{lie-tg-III-de-S-85}{S.~85}}), so würde es sehr leicht sein, überhaupt alle
\Folio{183}{Kapitel 9}{lie-III-contents}{\PrintNumber{183}{183}}gewundenen Curven anzugeben, die mindestens eine infinitesimale projective Transformation gestatten; wir brauchten dann nur unter den betreffenden Typen alle die aufzusuchen, die gewundene Curven invariant lassen, und hätten die betreffenden Curven zu bestimmen. Hier wollen wir uns aber damit begnügen, alle gewundenen Curven zu bestimmen, die mindestens zwei unabhängige infinitesimale projective Transformationen gestatten, das können wir nämlich durchführen, ohne erst jene verschiedenen Typen aufzustellen.

Es ist von vornherein klar, dass eine infinitesimale projective Transformation des Raumes, die eine gewundene Curve invariant lässt, niemals alle Punkte dieser Curve stehen lassen kann, denn bleiben alle Punkte einer gewundenen Curve in Ruhe, so giebt es sicher fünf feste Punkte, von denen niemals je vier in einer Ebene liegen, dieser Fall tritt aber bei keiner andern projectiven Transformation des Raumes ein, als bei der identischen. Hieraus folgt zunächst, dass jede $m$-gliedrige projective Gruppe, die eine gewundene Curve invariant lässt, auch die Punkte der Curve $m$-gliedrig transformirt; da aber diese Punkte eine einfach ausgedehnte Mannigfaltigkeit bilden, so folgt nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} weiter, dass $m$ höchstens gleich drei sein kann und dass die betreffende Gruppe niemals zwei unabhängige infinitesimale Transformationen enthält, die vertauschbar sind. Jede gewundene Curve von der verlangten Beschaffenheit gestattet mithin sicher zwei unabhängige infinitesimale projective Transformationen $X_1f$ und $X_2f$, die eine zweigliedrige Gruppe von der Zusammensetzung:
\[
(X_1 X_2) = X_1f
\]
erzeugen. Diese Gruppe: $X_1f, X_2f$ lässt dann (s. Abschn. I, S. 589, Satz~4) mindestens einen Punkt $\Pi$, eine hindurchgehende Gerade $\Gamma$ und eine durch beide gehende Ebene $\mathsf{E}$ invariant.

Es sei ferner $\Pi'$ ein Punkt von allgemeiner Lage auf unsrer invarianten Curve, das heisst ein solcher, der bei der Gruppe $X_1f, X_2f$ nicht invariant bleibt, und in dessen Umgebung sich die Gleichungen der Curve in der Form darstellen lassen, dass zwei von den Veränderlichen $x, y, z$ durch die dritte vermittelst gewöhnlicher Potenzreihen ausgedrückt werden. Unter dieser Voraussetzung enthält die Gruppe $X_1f, X_2f$ sicher eine, aber auch nur eine infinitesimale Transformation: $c_1 X_1f + c_2 X_2f$, die den Punkt $\Pi'$ in Ruhe lässt.

Die eben definirte Transformation: $c_1 X_1f + c_2 X_2f$ lässt natürlich mit $\Pi'$ auch die zugehörige Tangente $\Gamma'$ und die zugehörige Schmiegungsebene $\mathsf{E}'$ unsrer Curve invariant, ausserdem aber lässt sie von vornherein den Punkt $\Pi$, die Gerade $\Gamma$ und die Ebene $\mathsf{E}$ in Ruhe.
\Folio{184}{Kapitel 9}{lie-III-contents}{\PrintNumber{184}{184}}Hieraus folgt, wie wir zeigen werden, dass bei $c_1 X_1f + c_2 X_2f$ ein nicht ausgeartetes Tetraeder seine Lage behält.

In der That, unter den gemachten Voraussetzungen fällt der Punkt $\Pi'$ sicher nicht mit $\Pi$ zusammen, ausserdem liegt er als Punkt von allgemeiner Lage einer gewundenen Curve sicher nicht auf der Ebene $\mathsf{E}$; ferner können die Tangenten einer gewundenen Curve niemals eine feste Gerade schneiden, also trifft die Tangente $\Gamma'$ der Curve sicher die Gerade $\Gamma$ nicht; endlich können die Schmiegungsebenen einer gewundenen Curve nicht alle durch einen Punkt gehen, also geht die Ebene $\mathsf{E}'$ sicher nicht durch den Punkt $\Pi$. Hieraus ergiebt sich, dass wirklich die Ebenen $\mathsf{E}$ und $\mathsf{E}'$ zusammen mit den beiden Ebenen, die durch $\Pi$ und $\Gamma'$ und durch $\Pi'$ und $\Gamma$ bestimmt sind, ein nicht ausgeartetes Tetraeder bilden, das bei der infinitesimalen Transformation $c_1 X_1f + c_2 X_2f$ invariant bleibt.

Wir wählen das eben gefundene Tetraeder zum Coordinatentetraeder und zwar so, dass $\Pi'$ die Coordinaten $x = y = z = 0$ erhält, dass die Gleichungen der Tangente $\Gamma'$ und der Schmiegungsebene $\mathsf{E}'$ bezüglich: $y = z = 0$ und $z = 0$ werden, während $\mathsf{E}$ mit der unendlich fernen Ebene zusammenfällt und $\Gamma$ und $\Pi$ auf $\mathsf{E}$ durch die Ebene $x = 0$ und durch die Gerade $x = y = 0$ ausgeschnitten werden.

Unter diesen Voraussetzungen erscheinen zunächst die Gleichungen unsrer Curve in der Form:
\hypertarget{lie-tg-III-de-Kap-9-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{aligned}
y &= a_2 x^2 + a_3 x^3 + \cdots \\
z &= b_3 x^3 + b_4 x^4 + \cdots,
\end{aligned}\right.
\end{equation}
wo die rechten Seiten gewöhnliche Potenzreihen von $x$ sind und wo die Constanten $a_2$ und $b_2$ sicher nicht verschwinden, denn $x = y = z = 0$ sollte ja ein Punkt von allgemeiner Lage auf der Curve sein.
Ferner erhält die infinitesimale Transformation: $c_1 X_1f + c_2 X_2f$, weil sie das Coordinatentetraeder invariant lassen muss, die Form:
\[
c_1 X_1f + c_2 X_2f = \alpha x p + \beta y q + \gamma z r,
\]
wo keine der Constanten $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ und auch keine der Differenzen $\alpha - \beta,\allowbreak{} \alpha - \gamma,\allowbreak{} \beta - \gamma$ verschwinden darf, denn sonst liesse
\[
c_1 X_1f + c_2 X_2f
\]
gar keine gewundenen, sondern nur ebene Curven invariant.

Wir haben jetzt noch zu berücksichtigen, dass unsre Curve (1) die infinitesimale Transformation: $c_1 X_1f + c_2 X_2f$ gestatten soll. Diese Forderung kommt analytisch darauf hinaus, dass die beiden Gleichungen:
\begin{align*}
\beta y &= 2 a_2 \alpha x^2 + 3 a_3 \alpha x^3 + \cdots \\
\gamma z &= 3 b_3 \alpha x^3 + 4 b_4 \alpha x^4 + \cdots
\end{align*}
\Folio{185}{Kapitel 9}{lie-III-contents}{\PrintNumber{185}{185}}vermöge \hyperlink{lie-tg-III-de-Kap-9-Eq-1}{(1)} bestehen müssen, da aber $a_2$ und $b_3$ beide von Null verschieden sind, so ist das nur möglich, wenn $\beta = 2\alpha$ und $\gamma = 3\alpha$ ist und wenn ausserdem die Gleichungen \hyperlink{lie-tg-III-de-Kap-9-Eq-1}{(1)} die einfache Form:
\hypertarget{lie-tg-III-de-Kap-9-Eq-2}{}
\begin{equation}\tag{2}
y = a_2 x^2,\; z = b_3 x^3
\end{equation}
besitzen. Hier dürfen wir endlich $a_2$ und $b_3$ ohne Weiteres gleich $1$ setzen, denn bei der projectiven Transformation:
\[
x_1 = x, \quad y_1 = \frac{1}{a_2} y, \quad z_1 = \frac{1}{b_3} z
\]
bleibt unser Coordinatentetraeder invariant, während die Gleichungen \hyperlink{lie-tg-III-de-Kap-9-Eq-2}{(2)} die Form:
\[
y_1 = x_1^2, \quad z_1 = x_1^3
\]
erhalten.

Giebt es also überhaupt eine gewundene Curve, die zwei unabhängige infinitesimale projective Transformationen des Raumes gestattet, so ist sie nothwendig eine rationale Raumcurve dritter Ordnung, deren Gleichungen durch eine geeignete projective Transformation die Gestalt:
\hypertarget{lie-tg-III-de-Kap-9-Eq-3}{}
\begin{equation}\tag{3}
y = x^2, \quad z = x^3
\end{equation}
erhalten können (vgl. Klein und Lie, Comptes Rendus 1870).

Wir kennen bereits eine infinitesimale projective Transformation, bei der die Curve (3) invariant bleibt, nämlich: $xp + 2yq + 3zr$; wir müssen nunmehr noch untersuchen, was für infinitesimale Transformationen von dieser Beschaffenheit ausserdem vorhanden sind.

Die Bestimmung dieser infinitesimalen Transformationen könnte man ähnlich durchführen wie auf \mbox{\hyperlink{lie-tg-III-de-S-87}{S.~87}} die Bestimmung aller infinitesimalen projectiven Transformationen der Ebene, bei denen die Curve: $y = x^c$ invariant bleibt, man müsste dann die allgemeine infinitesimale projective Transformation:
\[
a_1 p + a_2 q + a_3 r + a_4 x p + \cdots + a_{15} (xzp + yzq + z^2 r)
\]
des Raumes $x, y, z$ aufschreiben und die Coefficienten $a_1 \ldots a_{15}$ in allgemeinster Weise so bestimmen, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-9-Eq-3}{(3)} invariant bleibt.
Bequemer ist jedoch das folgende Verfahren:

Soll die Curve (3) bei der infinitesimalen projectiven Transformation:
\[
Xf = \xi(x, y, z) \frac{\partial f}{\partial x} + \eta(x, y, z) \frac{\partial f}{\partial y} + \zeta(x, y, z) \frac{\partial f}{\partial z}
\]
invariant bleiben, so muss es eine Function $\omega(u)$ von solcher Beschaffenheit geben, dass das Gleichungensystem:
\hypertarget{lie-tg-III-de-Kap-9-Eq-3p}{}
\begin{equation}\tag{3$'$}
x = u,\; y = u^2,\; z = u^3
\end{equation}
in den vier Veränderlichen $x, y, z, u$ die infinitesimale Transformation:
\[
Xf + \omega(u) \frac{\partial f}{\partial u}
\]
\Folio{186}{Kapitel 9}{lie-III-contents}{\PrintNumber{186}{186}}gestattet; diese Bedingung ist nothwendig, aber offenbar auch hinreichend. Die Function $\omega(u)$, die zu jeder einzelnen infinitesimalen Transformation $Xf$ von der betreffenden Beschaffenheit gehört, ist dadurch bestimmt, dass die Gleichungen:
\[
\xi(x, y, z) = \omega(u),\; \eta(x, y, z) = 2u\omega(u),\; \zeta(x, y, z) = 3u^2\omega(u)
\]
bei der Substitution (3$'$) zu Identitäten werden müssen; da nun $\xi, \eta, \zeta$ ganze Functionen von $x, y, z$ sind, so ist $\omega(u)$ nothwendig eine ganze Function von $u$, für $Xf = xp + 2yq + 3zr$ findet man insbesondere: $\omega(u) = u$.

Versuchen wir jetzt, ob $\omega(u)$ nicht auch die beiden Werthe $1$ und $u^2$ erhalten kann.

Soll $\omega(u) = 1$ sein, so müssen die Gleichungen:
\[
\xi(x, y, z) = 1,\; \eta(x, y, z) = 2u,\; \zeta(x, y, z) = 3u^2
\]
bei der Substitution (3$'$) zu Identitäten werden, es ist also: $\xi = 1$, $\eta = 2x$ und $\zeta = 3y$; da nämlich $Xf$ eine infinitesimale projective Transformation ist, so kann $\zeta$ kein Glied mit $x^2$ enthalten. Wirklich lässt auch die infinitesimale projective Transformation: $p + 2xq + 3yr$ die Curve (3) invariant.

Soll $\omega(u) = u^2$ sein, so müssen die Gleichungen:
\[
\xi(x, y, z) = u^2,\; \eta(x, y, z) = 2u^3,\; \zeta(x, y, z) = 3u^4
\]
vermöge (3$'$) zu Identitäten werden, berücksichtigt man überdies, dass $Xf$ eine infinitesimale projective Transformation sein soll, so erkennt man, dass:
\[
\xi(x, y, z) = a x^2 + by,\; \eta(x, y, z) = axy + cz,\; \zeta(x, y, z) = axz
\]
ist, wo $a, b, c$ den Bedingungen: $a + b = 1$, $a + c = 2$, $a = 3$ genügen müssen. Hieraus ergiebt sich: $b = -2$, $c = -1$ und wirklich bleibt die Curve (3) bei der infinitesimalen projectiven Transformation:
\[
3x(xp + yq + zr) - 2yp - zq
\]
invariant.

Wir haben hiermit drei unabhängige infinitesimale projective Transformationen gefunden, bei denen die Curve (3) invariant bleibt, es sind die nachstehenden:
\hypertarget{lie-tg-III-de-Kap-9-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{aligned}
X_1 f &= \phantom{x}p + 2xq + 3yr \\
X_2 f &= xp + 2yq + 3zr \\
X_3 f &= 3(x^2 p + xyq + xzr) - 2yp - zq.
\end{aligned}\right.
\end{equation}
Da überdies nach \mbox{\hyperlink{lie-tg-III-de-S-183}{S.~183}} eine gewundene Curve des Raumes $x, y, z$ sicher nicht mehr als drei unabhängige infinitesimale projective Transformationen gestattet, so leuchtet ein, dass $X_1f, X_2f, X_3f$ eine \Folio{187}{Kapitel 9}{lie-III-contents}{\PrintNumber{187}{187}}dreigliedrige Gruppe erzeugen, die grösste projective Gruppe, bei der die Curve (3) invariant bleibt. Es gilt also der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{1} \textit{Gestattet eine gewundene Curve des Raumes $x, y, z$ zwei unabhängige infinitesimale projective Transformationen dieses Raumes, so gestattet sie deren gerade drei unabhängige und ist eine rationale gewundene Curve dritter Ordnung.}

Die Betrachtungen der SS. 183 bis 186 lassen sich auf den Raum von $n$ Dimensionen übertragen; da diese Uebertragung nicht die geringste Schwierigkeit hat, theilen wir gleich jetzt ihr Ergebniss mit, um nicht später darauf zurückkommen zu müssen. Das Ergebniss lautet:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{2} \textit{Gestattet eine möglichst gekrümmte Curve des $n$-fach ausgedehnten Raumes $R_n$ zwei unabhängige infinitesimale projective Transformationen dieses Raumes, so gestattet sie deren gerade drei unabhängige und ist eine möglichst gekrümmte rationale Curve $n^{\textit{ter}}$ Ordnung.}

Unter einer möglichst gekrümmten Curve des $R_n$ verstehen wir hierbei eine Curve, die in keinem ebenen $(n - 1)$fach ausgedehnten Raume liegt.

Denkt man sich das Coordinatensystem so gewählt, dass die rationale Curve $n^{\mathrm{ter}}$ Ordnung durch die Gleichungen:
\[
x_2 = x_1^2,\; x_3 = x_1^3,\; \ldots,\; x_n = x_1^n
\]
dargestellt wird, so gestattet die Curve die drei unabhängigen infinitesimalen projectiven Transformationen:
\begin{gather*}
p_1 + 2x_1 p_2 + 3x_2 p_3 + \cdots + n x_{n-1} p_n \\
x_1 p_1 + 2x_2 p_2 + 3x_3 p_3 + \cdots + n x_n p_n \\
(n - 1) x_2 p_1 + (n - 2) x_3 p_2 + \cdots + x_n p_{n-1} - n x_1 (x_1 p_1 + \cdots + x_n p_n),
\end{gather*}
diese erzeugen natürlich eine dreigliedrige Gruppe, die grösste projective Gruppe des Raumes $x_1 \ldots x_n$, bei der die betreffende Curve invariant bleibt.

Wir wollen jetzt die Gruppe (4) etwas näher untersuchen und zwar wollen wir erstens alle bei ihr invarianten Punktfiguren bestimmen, zweitens aber die in ihr enthaltenen Untergruppen betrachten.

Um das Unendlichferne gleich mitzunehmen, schreiben wir zunächst unsre Gruppe (4) in vier homogenen Veränderlichen (s. Abschn. I, S. 579). Die Gruppe lautet dann folgendermassen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{alignedat}{4}
X_1 f &= \phantom{2} x_4 p_1 &&+ 2 x_1 p_2 &&+ 3 x_2 p_3 && \\
-2 X_2 f &= \phantom{2} x_1 p_1 &&- \phantom{2} x_2 p_2 &&- 3 x_3 p_3 &&+ 3 x_4 p_4 \\
- X_3 f &= 2 x_2 p_1 &&+ \phantom{2} x_3 p_2 && &&+ 3 x_1 p_4;
\end{alignedat}\right.
\end{equation}
alle bei ihr invarianten Punktfiguren werden nunmehr durch solche Gleichungensysteme in $x_1 \ldots x_4$ dargestellt, welche die drei infinitesimalen Transformationen $X_1f, X_2f, X_3f$ und ausserdem noch die vierte:
\[
X_4 f = x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4
\]
\Folio{188}{Kapitel 9}{lie-III-contents}{\PrintNumber{188}{188}}gestatten. Wir brauchen also blos nach den Regeln von Abschn. I, Kap. 14 alle bei der viergliedrigen Gruppe $X_1f \ldots X_4f$ invarianten Gleichungensysteme zu bestimmen.

Eine invariante Gleichung erhalten wir durch Nullsetzen der Determinante von $X_1f \,\allowbreak{} \ldotp\;\ldotp \,\allowbreak{} X_4f$, nämlich:
\hypertarget{lie-tg-III-de-Kap-9-Eq-6}{}
\begin{equation}\tag{6}
\Delta = \begin{vmatrix}
x_4 & 2x_1 & 3x_2 & 0 \\
x_1 & -x_2 & -3x_3 & 3x_4 \\
2x_2 & x_3 & 0 & 3x_1 \\
x_1 & x_2 & x_3 & x_4
\end{vmatrix} = 0.
\end{equation}
Diese Gleichung stellt eine invariante Fläche vierter Ordnung dar, offenbar die Abwickelbare unsrer Curve dritter Ordnung (3); da überdies vermöge $\Delta = 0$ nicht alle dreireihigen Unterdeterminanten von $\Delta$ verschwinden, so ist klar, dass die Punkte dieser Abwickelbaren bei unsrer Gruppe transitiv transformirt werden.

Die $16$ dreireihigen Unterdeterminanten von $\Delta$ können nur dann sämmtlich verschwinden, wenn entweder $x_1 \ldots x_4$ alle null sind, was keine geometrische Bedeutung hat, oder wenn die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-7}{}
\begin{equation}\tag{7}
x_2 x_4 - x_1^2 = 0,\; x_1 x_2 - x_3 x_4 = 0,\; x_2^2 - x_1 x_3 = 0
\end{equation}
bestehen. Das ist ein invariantes Gleichungensystem, das unsre invariante Curve dritter Ordnung (3) als den Schnitt dreier Flächen zweiten Grades darstellt. Es ist hiermit bewiesen, dass unsre Gruppe ausser der Curve dritter Ordnung keine andre Curve des Raumes invariant lässt, dass also die invariante Curve dritter Ordnung isolirt ist.

Die zweireihigen Unterdeterminanten von $\Delta$ verschwinden nur für: $x_1 = x_2 = x_3 = x_4 = 0$ sämmtlich, also lässt unsre Gruppe sicher keinen Punkt des Raumes stehen.

Damit sind alle Punktfiguren gefunden, die bei unsrer Gruppe (4) invariant bleiben; wir können uns also zur Besprechung der Untergruppen dieser Gruppe wenden.

Es ist an und für sich klar, dass die Gruppe (4) mit der allgemeinen projectiven Gruppe der einfach ausgedehnten Mannigfaltigkeit gleichzusammengesetzt ist; in der That wird auch die Zusammensetzung der Gruppe (4) durch die Relationen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-8}{}
\begin{equation}\tag{8}
(X_1 X_2) = X_1 f,\; (X_1 X_3) = 2 X_2 f,\; (X_2 X_3) = X_3 f
\end{equation}
bestimmt. Aus \mbox{\hyperlink{lie-tg-III-de-Kap-2}{Kap.~2}}, \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}} folgt daher, dass es in unsrer Gruppe nur einen Typus von zweigliedrigen und nur zwei Typen von eingliedrigen Untergruppen giebt und dass wir als Repräsentanten dieser Typen der Reihe nach die Untergruppen: $X_1f, X_2f;\; X_2f$ und $X_1f$ wählen können.

\Folio{189}{Kapitel 9}{lie-III-contents}{\PrintNumber{189}{189}}
Die zweigliedrige und daher intransitive Gruppe: $X_1 f, X_2 f$ lässt eine Schaar von $\infty^1$ Flächen invariant, die durch Integration des dreigliedrigen vollständigen Systems:
\[
X_1 f = 0, \quad X_2 f = 0, \quad X_4 f = 0
\]
in den Veränderlichen $x_1 \ldots x_4$ gefunden wird. Die Gleichung dieser Flächenschaar lautet:
\hypertarget{lie-tg-III-de-Kap-9-Eq-9}{}
\begin{equation}\tag{9}
a(x_3 x_4^2 - 3 x_1 x_2 x_4 + 2 x_1^3)^2 + b(x_2 x_4 - x_1^2)^3 = 0.
\end{equation}
Um die übrigen invarianten Punktfiguren zu finden, die zu der Gruppe gehören, schreiben wir uns die Matrix:
\hypertarget{lie-tg-III-de-Kap-9-Eq-10}{}
\begin{equation}\tag{10}
\begin{vmatrix}
x_4 & 2 x_1 & 3 x_2 & 0 \\
x_1 & -x_2 & -3 x_3 & 3 x_4 \\
x_1 & x_2 & x_3 & x_4
\end{vmatrix}
\end{equation}
auf und setzen erstens ihre dreireihigen, zweitens ihre zweireihigen Determinanten alle gleich Null. Die zweireihigen liefern nur den invarianten Punkt: $x_1 = x_2 = x_4 = 0$, die dreireihigen liefern ausser der Curve dritter Ordnung selbst, noch ihre Tangente: $x_1 = x_4 = 0$ im Punkte: $x_1 = x_2 = x_4 = 0$ und endlich in der Schmiegungsebene $x_4 = 0$ dieses Punktes den invarianten Kegelschnitt:
\hypertarget{lie-tg-III-de-Kap-9-Eq-11}{}
\begin{equation}\tag{11}
x_4 = 0, \quad 3 x_2^2 - 4 x_1 x_3 = 0.
\end{equation}

Da für die invariante Ebene: $x_4 = 0$ nicht alle dreireihigen Determinanten der Matrix (10) verschwinden, so muss diese Ebene in der Flächenschaar (9) enthalten sein. Das ist in der That der Fall und zwar für $b = 4a$, dann sondert sich nämlich auf der linken Seite von \hyperlink{lie-tg-III-de-Kap-9-Eq-9}{(9)} der Factor $x_4^2$ ab und wenn der weggelassen wird, bleibt eine Gleichung vierter Ordnung übrig, die augenscheinlich die Abwickelbare (6) unsrer Curve dritter Ordnung darstellt. Mit dieser Abwickelbaren hat die Ebene $x_4 = 0$ die doppeltzählende Gerade: $x_1 = x_4 = 0$ und den Kegelschnitt (11) gemein, mit den übrigen Flächen der Schaar (10)
hat die Ebene $x_4 = 0$ dagegen blos die sechsfach zählende Gerade: $x_1 = x_4 = 0$ gemein, sonst nichts. Hieraus ergiebt sich, dass in der Schaar (10)
keine nicht ausgeartete Fläche zweiten Grades enthalten ist, während allerdings der Fall $a = 0$ den dreifach zählenden Kegel zweiten Grades: $x_2 x_4 - x_1^2 = 0$ liefert.

Wir haben hiermit das nicht unwichtige Ergebniss gewonnen, dass es keine zweigliedrige projective Gruppe giebt, bei der eine nicht ausgeartete Fläche zweiten Grades und eine gewundene Curve dritter Ordnung gleichzeitig ihre Lage behalten. Ebensowenig giebt es eine zweigliedrige projective Gruppe, die zwei verschiedene gewundene Curven
\Folio{190}{Kapitel 9}{lie-III-contents}{\PrintNumber{190}{190}}dritter Ordnung oder die eine Curve dritter Ordnung und eine sie nicht berührende Gerade in Ruhe lässt.

Von eingliedrigen Untergruppen giebt es, wie gesagt, in unsrer Gruppe (4) zwei Typen, deren einer durch $X_2 f$, deren zweiter durch $X_1 f$ repräsentirt wird.

Die Bahncurven von $X_2 f$ findet man durch Integration des zweigliedrigen vollständigen Systems: $X_2 f = 0,\allowbreak{} \; X_4 f = 0$ in $x_1 \ldots x_4$. Sie werden durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{gathered}
\lambda x_1^2 + \mu x_2 x_4 = 0, \quad \nu x_2^2 + \varrho x_1 x_3 = 0 \\
\lambda \nu x_1 x_2 - \mu \varrho x_3 x_4 = 0
\end{gathered}\right.
\end{equation}
mit den zwei Paaren homogener Parameter $\lambda, \mu$ und $\nu, \varrho$ dargestellt und sind im Allgemeinen Curven dritter Ordnung, die von der Curve (3) in den beiden Punkten $x_1 = x_2 = x_3 = 0$ und $x_1 = x_2 = x_4 = 0$ osculirt werden.

Für die Bahncurven von $X_1 f$ ergeben sich in derselben Weise die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-13}{}
\begin{equation}\tag{13}
\left\{\begin{alignedat}{2}
&c(x_2 x_4 - x_1^2) &&= a x_4^2 \\
&c(x_3 x_4 - x_1 x_2) &&= 2 a x_1 x_4 + b x_4^2 \\
&c(x_2^2 - x_1 x_3) &&= a(x_2 x_4 - 2 x_1^2) - b x_1 x_4
\end{alignedat}\right.
\end{equation}
mit den drei homogenen Parametern $a, b, c$. Auch diese Bahncurven sind Curven dritter Ordnung; sie werden von der Curve (3) in dem Punkte $x_1 = x_2 = x_4 = 0$ osculirt.

Wir schliessen hiermit die Untersuchungen über die Curven des Raumes, die projective Transformationen gestatten, und sprechen nur noch den nachstehenden Satz aus, der aus den gewonnenen Ergebnissen folgt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{3} \textit{Ist eine projective Gruppe des Raumes dadurch definirt, dass sie eine isolirte Curve invariant lässt, so besteht sie entweder aus den $\infty^{11}$ Collineationen, die eine Gerade, oder aus den $\infty^7$, die einen nicht ausgearteten Kegelschnitt oder aus den $\infty^3$, die eine gewundene Curve dritter Ordnung invariant lassen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{47}

Wir fragen jetzt nach den projectiven Gruppen, die dadurch definirt sind, dass sie eine Fläche invariant lassen; in der Hauptsache beschränken wir uns auf Gruppen, die mindestens drei Parameter enthalten, in einem besonderen Paragraphen werden wir dann noch andeuten, wie man alle krummen Flächen finden kann, die gerade zwei und nicht mehr unabhängige infinitesimale projective Transformationen gestatten.

\Folio{191}{Kapitel 9}{lie-III-contents}{\PrintNumber{191}{191}}
Jede Ebene des Raumes bleibt bei einer zwölfgliedrigen projectiven Gruppe invariant, die durch die betreffende Ebene vollständig bestimmt ist.

Sehr einfach lässt sich auch der Fall einer krummen abwickelbaren Fläche erledigen. Führen wir nämlich auf die projective Gruppe, bei der eine solche Fläche invariant bleibt, eine dualistische Transformation aus, so erhalten wir eine projective Gruppe, die eine krumme Curve invariant lässt; wir kommen somit auf eine im vorigen Paragraphen erledigte Aufgabe zurück.

Ist die abwickelbare Fläche kein Kegel, so geht sie bei der dualistischen Transformation in eine gewundene Curve über; gestattet daher die Fläche zwei unabhängige infinitesimale projective Transformationen, so gestattet sie deren gerade drei unabhängige und ist von der dritten Klasse, das heisst, sie ist die Abwickelbare einer Raumcurve dritter Ordnung. Die Gruppe, die durch eine solche Fläche definirt wird, ist demnach innerhalb der allgemeinen projectiven Gruppe mit der Gruppe (4) auf \mbox{\hyperlink{lie-tg-III-de-S-186}{S.~186}} gleichberechtigt, und die Gleichung der Fläche kann durch eine projective Transformation auf die Form (6), \mbox{\hyperlink{lie-tg-III-de-S-188}{S.~188}} gebracht werden.

Ist dagegen die invariante Fläche ein Kegel, so sind mehrere Fälle zu unterscheiden, die wir an der Hand des in \mbox{\hyperlink{lie-tg-III-de-Par-46}{§~46}} Gesagten leicht überblicken können.

Jede der hierhergehörigen Gruppen enthält eine viergliedrige invariante Untergruppe, die alle Geraden durch die Kegelspitze stehen lässt. Wird als Kegelspitze der unendlich ferne Träger des Geradenbündels: $x = \mathrm{const.},\allowbreak{} \; y = \mathrm{const.}$ gewählt, so erscheint diese viergliedrige Gruppe in der Gestalt:
\hypertarget{lie-tg-III-de-Kap-9-Eq-14}{}
\begin{equation}\tag{14}
r, \; xr, \; yr, \; zr;
\end{equation}
der Kegel selbst wird ein Cylinder und seine Gleichung von $z$ frei.

Die Gruppe (14) lässt jeden Cylinder: $\Phi(x, y) = 0$ invariant. Soll der Cylinder eine projective Gruppe mit mehr als vier Parametern gestatten, so sind zwei Fälle denkbar: entweder nämlich werden seine Erzeugenden eingliedrig oder sie werden dreigliedrig transformirt.

Im ersten Falle ist der Cylinder nicht vom zweiten Grade, und eine infinitesimale Transformation der Gruppe, bei der seine Erzeugenden wirklich transformirt werden, kann eine der beiden Formen:
\[
xp + cyq \quad (c \neq 0, \; \pm 1, \; \tfrac{1}{2}, \; 2); \quad p + yq
\]
erhalten. Wir gelangen somit zu den beiden fünfgliedrigen Gruppen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{aligned}
&r, \; xr, \; yr, \; zr, \; xp + cyq \quad (c \neq 0, \; \pm 1, \; \tfrac{1}{2}, \; 2) \\
&r, \; xr, \; yr, \; zr, \; p + yq;
\end{aligned}\right.
\end{equation}
\Folio{192}{Kapitel 9}{lie-III-contents}{\PrintNumber{192}{192}}jede dieser beiden Gruppen lässt $\infty^1$ verschiedene Cylinder invariant und ist durch jeden der betreffenden Cylinder, der nicht in eine Ebene ausartet, vollständig definirt.

Uebrig bleibt noch der Fall eines Cylinders zweiten Grades. Ist $y - \frac{1}{2} x^2 = 0$ die Gleichung dieses Cylinders, so lautet die durch ihn definirte Gruppe:
\[
r, \; xr, \; yr, \; zr, \; p + xq, \; xp + 2yq, \; x^2 p + xyq + xzr - yp.
\]

Wir haben also den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{4} \textit{Ist eine projective Gruppe des Raumes dadurch definirt, dass sie eine isolirte abwickelbare Fläche invariant lässt, so besteht sie entweder aus den $\infty^{12}$ Collineationen, die eine Ebene, oder aus den $\infty^7$, die einen nicht ausgearteten Kegel zweiten Grades, oder endlich aus den $\infty^3$, welche die Abwickelbare einer gewundenen Curve dritter Ordnung in sich überführen.}

Nunmehr suchen wir alle \textit{nicht abwickelbaren} Flächen, die $r \geqq 3$ unabhängige infinitesimale projective Transformationen gestatten.

Zunächst sei $r > 3$; dann gestattet jede Haupttangentencurve der Fläche mindestens drei unabhängige infinitesimale projective Transformationen. Für jede der beiden Schaaren von Haupttangentencurven auf der Fläche giebt es daher nur zwei Möglichkeiten: entweder besteht die Schaar aus gewundenen Curven dritter Ordnung oder aus geraden Linien, denn eine Schaar von ebenen krummen Haupttangentencurven kann bei einer nicht abwickelbaren Fläche nicht auftreten. Beide Schaaren von Haupttangentencurven können nicht Curven dritter Ordnung sein, denn es gingen dann durch jeden Punkt von allgemeiner Lage auf der Fläche zwei derartige Curven, die bei einer projectiven Gruppe mit mindestens zwei Parametern invariant blieben; das aber ist nach \mbox{\hyperlink{lie-tg-III-de-S-189}{S.~189}}~f. unmöglich. Ebensowenig kann die eine Schaar von Haupttangentencurven aus Geraden und die andre aus Curven dritter Ordnung bestehen, denn es ginge dann durch jeden Punkt von allgemeiner Lage auf der Fläche eine Curve dritter Ordnung und eine sie nicht berührende Gerade und der Inbegriff beider müsste mindestens zwei unabhängige infinitesimale projective Transformationen gestatten, was nach \mbox{\hyperlink{lie-tg-III-de-S-189}{S.~189}}~f. ebenfalls ausgeschlossen ist. Demnach bestehen beide Schaaren von Haupttangentencurven aus Geraden und die Fläche ist vom zweiten Grade. Da es $\infty^9$ verschiedene nicht ausgeartete Flächen zweiten Grades giebt, so gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{5} \textit{Die nicht ausgeartete Fläche zweiten Grades ist die einzige nicht abwickelbare Fläche des Raumes, die mehr als drei unabhängige infinitesimale projective Transformationen zulässt; sie gestattet deren gerade}
\Folio{193}{Kapitel 9}{lie-III-contents}{\PrintNumber{193}{193}}\textit{sechs unabhängige, die eine sechsgliedrige projective Gruppe erzeugen, und diese Gruppe ist durch die betreffende Fläche vollständig definirt.}

Wir werden diese Gruppe später ausführlich besprechen.

Es sei zweitens $r$ gerade $= 3$; unsre Aufgabe ist also jetzt, alle nicht abwickelbaren Flächen zu finden, die gerade drei und nicht mehr unabhängige infinitesimale projective Transformationen gestatten. Wir sind dabei von vornherein sicher, dass die gesuchten Flächen nicht vom zweiten Grade sein können.

Sind $X_1 f, X_2 f, X_3 f$ drei unabhängige infinitesimale projective Transformationen, bei denen eine Fläche von der verlangten Beschaffenheit invariant bleibt, so gestattet jede Haupttangentencurve der Fläche mindestens zwei unabhängige infinitesimale Transformationen der von $X_1 f, X_2 f, X_3 f$ erzeugten dreigliedrigen Gruppe. Hieraus folgt wie oben, dass jede der beiden Schaaren von Haupttangentencurven auf unsrer Fläche nur aus Geraden oder aus gewundenen Curven dritter Ordnung bestehen kann.

Beständen beide Schaaren von Haupttangentencurven aus Curven dritter Ordnung, so gehörte zu jedem Punkte von allgemeiner Lage auf der Fläche mindestens eine eingliedrige Gruppe:
\[
c_1 X_1 f + c_2 X_2 f + c_3 X_3 f,
\]
bei der der betreffende Punkt und zugleich die beiden hindurchgehenden Haupttangentencurven invariant blieben. Auf \mbox{\hyperlink{lie-tg-III-de-S-190}{S.~190}} aber sahen wir, dass zwei gewundene Curven dritter Ordnung, die bei ein und derselben infinitesimalen projectiven Transformation invariant bleiben, zwei oder wenigstens einen Punkt und zugleich die dazugehörigen Tangenten gemein haben. Demnach würden sich in jedem Punkte von allgemeiner Lage auf unsrer Fläche die beiden zugehörigen Haupttangentencurven berühren, die Fläche wäre also abwickelbar, was ausgeschlossen ist.

Beständen andrerseits beide Schaaren von Haupttangentencurven aus geraden Linien, so wäre die Fläche vom zweiten Grade, was auch nicht sein darf, also bleibt nur noch der Fall zu behandeln, dass die eine Schaar der Haupttangentencurven von Geraden, die andere von Curven dritter Ordnung gebildet wird. Wir werden sehen, dass diesem Fall wirklich eine Fläche von der verlangten Beschaffenheit entspricht.

Die gesuchte dreigliedrige Gruppe: $X_1 f, X_2 f, X_3 f$ enthält offenbar eine zweigliedrige Untergruppe, bei der eine gewundene Curve dritter Ordnung invariant bleibt; wir wollen annehmen, dass $X_1 f, X_2 f$ eine solche Untergruppe ist. Nun giebt es in der projectiven Gruppe einer Curve dritter Ordnung nur $\infty^1$ zweigliedrige Untergruppen, die alle mit einander gleichberechtigt sind, wir können daher als Gruppe
\Folio{194}{Kapitel 9}{lie-III-contents}{\PrintNumber{194}{194}}$X_1 f, X_2 f$ eine beliebige unter diesen $\infty^1$ auswählen und etwa setzen:
\begin{align*}
X_1 f &= p + 2xq + 3yr \\
X_2 f &= xp + 2yq + 3zr.
\end{align*}

Diese zweigliedrige Gruppe lässt auf der Curve dritter Ordnung: $y = x^2, \; z = x^3$ nur einen einzigen, unendlich fernen Punkt $P$ invariant, dagegen lässt jede ihrer $\infty^1$ eingliedrigen Untergruppen:
\[
X_2 f - \lambda X_1 f = (x - \lambda)p + 2(y - \lambda x)q + 3(z - \lambda y)r
\]
noch einen zweiten im Endlichen gelegenen Punkt $\Pi$ der Curve invariant, dessen Coordinaten augenscheinlich die Werthe:
\[
x = \lambda, \quad y = \lambda^2, \quad z = \lambda^3
\]
haben. Natürlich bleibt bei $X_2 f - \lambda X_1 f$ zugleich mit $\Pi$ auch die hindurchgehende geradlinige Haupttangentencurve der gesuchten Fläche in Ruhe. Diese Gerade muss als Haupttangentencurve in der zu $\Pi$ gehörigen Schmiegungsebene der Curve dritter Ordnung liegen, sie darf aber nicht die Tangente sein, weil unsre Fläche sonst mit der Abwickelbaren der Raumcurve dritter Ordnung zusammenfiele.

Um die geradlinige Haupttangentencurve, die durch $\Pi$ geht, wirklich zu finden, bestimmen wir zunächst alle Geraden durch $\Pi$, die bei: $X_2 f - \lambda X_1 f$ invariant bleiben, unter denen muss ja die gesuchte Haupttangentencurve enthalten sein.

Die Gleichungen einer beliebigen durch $\Pi$ gehenden Geraden haben die Form:
\hypertarget{lie-tg-III-de-Kap-9-Eq-A}{}
\begin{equation}\tag{A}
x - \lambda : y - \lambda^2 : z - \lambda^3 = a : b : c;
\end{equation}
soll diese Gerade bei $X_2 f - \lambda X_1 f$ invariant bleiben, so müssen die Gleichungen:
\[
x - \lambda : 2(y - \lambda x) : 3(z - \lambda y) = a : b : c
\]
vermöge \hyperlink{lie-tg-III-de-Kap-9-Eq-A}{(A)} bestehen, $a, b, c$ müssen also die Gleichungen:
\[
a : 2(b - \lambda a) : 3(c - \lambda b) = a : b : c
\]
befriedigen. Hieraus ergeben sich drei Möglichkeiten, nämlich:
\begin{gather*}
a = 0, \; b = 0; \quad a = 0, \; c - 3\lambda b = 0 \\
b - 2\lambda a = 0, \; 2c - 3\lambda b = 0,
\end{gather*}
die einzigen bei $X_2 f - \lambda X_1 f$ invarianten Geraden durch $\Pi$ sind demnach die folgenden drei:
\begin{align*}
&x - \lambda = 0, \quad y - \lambda^2 = 0 \\
&x - \lambda = 0, \quad z - 3\lambda y + 2\lambda^3 = 0 \\
&y - \lambda^2 = 2\lambda(x - \lambda), \quad z - \lambda^3 = 3\lambda^2(x - \lambda).
\end{align*}
\Folio{195}{Kapitel 9}{lie-III-contents}{\PrintNumber{195}{195}}Von diesen ist die erste für unsern Zweck unbrauchbar, denn sie verbindet die beiden invarianten Punkte $\Pi$ und $P$ unsrer Curve dritter Ordnung und liegt daher sicher nicht in der zu $\Pi$ gehörigen Schmiegungsebene:
\[
3\lambda^2 x - 3\lambda y + z - \lambda^3 = 0
\]
der Curve. Die dritte Gerade ist die Tangente von $\Pi$, sie kommt also auch nicht in Betracht, dagegen liegt die zweite in der Schmiegungsebene von $\Pi$ und fällt nicht mit der Tangente zusammen, sie ist also die durch $\Pi$ gehende geradlinige Haupttangentencurve der gesuchten Fläche.

Lassen wir jetzt in den Gleichungen:
\[
x - \lambda = 0, \quad z - 3\lambda y + 2\lambda^3 = 0
\]
das $\lambda$ alle möglichen Werthe annehmen, so erhalten wir alle geradlinigen Haupttangentencurven unsrer gesuchten Fläche, durch Fortschaffung von $\lambda$ bekommen wir daher die Gleichung dieser Fläche selbst, sie lautet:
\hypertarget{lie-tg-III-de-Kap-9-Eq-16}{}
\begin{equation}
z - 3xy + 2x^3 = 0. \tag{16}
\end{equation}
Das ist eine Fläche dritter Ordnung und dritter Klasse, die unter dem Namen „\gesperrt{Cayley}sche Linienfläche“ bekannt ist.

Man überzeugt sich schliesslich leicht, dass die Fläche (16) ausser den beiden infinitesimalen projectiven Transformationen $X_1 f$ und $X_2 f$ noch diese:
\[
X_3 f = q + 3xr
\]
gestattet. Dass sie keine von $X_1 f, X_2 f, X_3 f$ unabhängige infinitesimale projective Transformation gestattet, ist nach dem Früheren klar, also erzeugen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-17}{}
\begin{equation}
\left\{\begin{aligned}
X_1 f &= p + 2xq + 3yr \\
X_2 f &= xp + 2yq + 3zr \\
X_3 f &= q + 3xr
\end{aligned}\right. \tag{17}
\end{equation}
eine dreigliedrige projective Gruppe, die durch die Fläche (16) vollständig definirt ist. Die Zusammensetzung dieser augenscheinlich transitiven Gruppe wird durch die Relationen:
\hypertarget{lie-tg-III-de-Kap-9-Eq-18}{}
\begin{equation}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 0, \quad (X_2 X_3) = -2 X_3 f \tag{18}
\end{equation}
bestimmt.

Um alle bei der Gruppe (17) invarianten Punktfiguren zu bestimmen, schreiben wir die Gruppe in vier homogenen Veränderlichen:
\begin{alignat*}{4}
X_1 f &= x_4 p_1 &&+ 2 x_1 p_2 &&+ 3 x_2 p_3 && \\
-2 X_2 f &= x_1 p_1 &&- x_2 p_2 &&- 3 x_3 p_3 &&+ 3 x_4 p_4 \\
X_3 f &= && \phantom{{}-{}} x_4 p_2 &&+ 3 x_1 p_3 &&
\end{alignat*}
\Folio{196}{Kapitel 9}{lie-III-contents}{\PrintNumber{196}{196}}und fügen noch:
\[
X_4 f = x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4
\]
hinzu.

Durch Nullsetzen der Determinante:
\hypertarget{lie-tg-III-de-Kap-9-Eq-19}{}
\begin{equation}
\begin{vmatrix}
x_4 & 2 x_1 & 3 x_2 & 0 \\
x_1 & - x_2 & - 3 x_3 & 3 x_4 \\
0 & x_4 & 3 x_1 & 0 \\
x_1 & x_2 & x_3 & x_4
\end{vmatrix} \tag{19}
\end{equation}
erhalten wir zwei invariante Flächen, nämlich die Cayleysche Linienfläche:
\hypertarget{lie-tg-III-de-Kap-9-Eq-20}{}
\begin{equation}
x_3 x_4^2 - 3 x_1 x_2 x_4 + 2 x_1^3 = 0 \tag{20}
\end{equation}
und die Ebene $x_4 = 0$. Die dreireihigen Unterdeterminanten von \hyperlink{lie-tg-III-de-Kap-9-Eq-19}{(19)} liefern, gleich Null gesetzt, die invariante Gerade: $x_4 = 0$, $x_1^3 = 0$, in der die \gesperrt{Cayley}sche Linienfläche von der Ebene: $x_4 = 0$ geschnitten wird. Die zweireihigen Unterdeterminanten von \hyperlink{lie-tg-III-de-Kap-9-Eq-19}{(19)} endlich ergeben, gleich Null gesetzt, den invarianten Punkt: $x_4 = 0$, $x_1^2 = 0$, $x_2^2 = 0$, der auf der eben erwähnten Geraden liegt.

Wir beschliessen den Paragraphen, indem wir noch einen Satz aussprechen, der aus den gegebenen Entwickelungen unmittelbar folgt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{6} \textit{Gestattet eine Fläche des Raumes mehr als zwei unabhängige infinitesimale projective Transformationen, so ist sie entweder eine Ebene oder eine Kegelfläche oder die Abwickelbare einer gewundenen Curve dritter Ordnung oder eine Fläche zweiten Grades oder endlich die Cayleysche Linienfläche dritter Ordnung.}

Die Fläche zweiten Grades und die \gesperrt{Cayley}sche Linienfläche sind also die einzigen nicht abwickelbaren Flächen, die der Bedingung dieses Satzes genügen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{48}

Gemäss unserm Versprechen auf \mbox{\hyperlink{lie-tg-III-de-S-190}{S.~190}} wollen wir jetzt kurz andeuten, wie man alle krummen Flächen des Raumes finden kann, die gerade zwei und nicht mehr unabhängige infinitesimale projective Transformationen gestatten.

Gestattet eine krumme Fläche blos zwei unabhängige infinitesimale projective Transformationen, etwa $X_1 f$ und $X_2 f$, so erzeugen diese eine zweigliedrige projective Gruppe $G$, bei der auch die Punkte der Fläche durch eine zweigliedrige Gruppe $g$ transformirt werden, denn unter den infinitesimalen Transformationen: $c_1 X_1 f + c_2 X_2 f$ kann es keine geben, die alle Punkte der Fläche stehen lässt, weil sonst überhaupt alle Punkte des Raumes in Ruhe blieben. Denken wir uns
\Folio{197}{Kapitel 9}{lie-III-contents}{\PrintNumber{197}{197}}nun die Punkte auf der Fläche durch zwei Coordinaten $\mathfrak{x}$ und $\mathfrak{y}$ bestimmt, so wird $g$ eine zweigliedrige Gruppe in $\mathfrak{x}$ und $\mathfrak{y}$, die bei geeigneter Wahl dieser Veränderlichen jedenfalls eine der vier Formen:
\[
\mathfrak{q},\ \mathfrak{x}\mathfrak{q}; \quad \mathfrak{q},\ \mathfrak{y}\mathfrak{q}; \quad \mathfrak{p},\ \mathfrak{x}\mathfrak{p} + \mathfrak{q}; \quad \mathfrak{p},\ \mathfrak{q}
\]
erhalten kann (s. Kap.~3, \mbox{\hyperlink{lie-tg-III-de-S-57}{S.~57}}).

Wir bemerken weiter, dass unsre Fläche sicher nicht abwickelbar ist, denn (s. \mbox{\hyperlink{lie-tg-III-de-S-191}{S.~191}}) jede abwickelbare Fläche gestattet entweder keine oder eine oder mindestens drei unabhängige infinitesimale projective Transformationen. Es giebt demnach auf unsrer Fläche zwei verschiedene Schaaren von Haupttangentencurven, die natürlich beide bei der Gruppe $G$ invariant bleiben. Hieraus aber folgt, dass die Gruppe $g$ in $\mathfrak{x},\allowbreak{} \mathfrak{y}$ mindestens zwei verschiedene Schaaren von je $\infty^1$ Curven invariant lassen muss.

Hierdurch ist es von vornherein ausgeschlossen, dass $g$ dem durch $\mathfrak{q},\allowbreak{} \mathfrak{x}\mathfrak{q}$ repräsentirten Gruppentypus angehört, denn $\mathfrak{q},\allowbreak{} \mathfrak{x}\mathfrak{q}$ lässt nach \mbox{\hyperlink{lie-tg-III-de-S-66}{S.~66}} blos eine Schaar von $\infty^1$ Curven, nämlich die Schaar: $\mathfrak{x} = \mathrm{const.}$ invariant. Aus andern Gründen ist es unmöglich, dass $g$ dem durch $\mathfrak{q},\allowbreak{} \mathfrak{y}\mathfrak{q}$ repräsentirten Typus angehört. Die beiden Schaaren von Haupttangentencurven unsrer Fläche würden nämlich in diesem Falle durch die beiden Gleichungen: $\mathfrak{x} = \mathrm{const.}$ und $\mathfrak{y} = \mathrm{const.}$ dargestellt und es bliebe bei $G$ jede einzelne Curve der Schaar: $\mathfrak{x} = \mathrm{const.}$ in Ruhe. Hieraus folgte sofort, dass die Haupttangentencurven: $\mathfrak{x} = \mathrm{const.}$ entweder gewundene Curven dritter Ordnung oder gerade Linien wären, denn ebene krumme Curven könnten sie nicht sein, da unsre Fläche nicht abwickelbar ist. Aber auch Curven dritter Ordnung könnten sie nicht sein, da nach \mbox{\hyperlink{lie-tg-III-de-S-189}{S.~189}} f. die Gruppe $G$ sicher nicht $\infty^1$ gewundene Curven dritter Ordnung zu gleicher Zeit in Ruhe lässt; also wären die Curven: $\mathfrak{x} = \mathrm{const.}$ nothwendig gerade Linien. In der Gruppe $G$ gäbe es ferner stets eine infinitesimale Transformation: $c_1 X_1 f + c_2 X_2 f$, bei der eine beliebig gewählte unter den Curven: $\mathfrak{y} = \mathrm{const.}$ ihre Lage behielte; da alle Curven $\mathfrak{x} = \mathrm{const.}$ schon von vornherein in Ruhe bleiben, so behielten bei $c_1 X_1 f + c_2 X_2 f$ zugleich alle Punkte der betreffenden Curve: $\mathfrak{y} = \mathrm{const.}$ ihre Lage, also wäre auch diese Curve eine Gerade. Beide Schaaren von Haupttangentencurven unsrer Fläche wären daher unter der gemachten Voraussetzung gerade Linien, das heisst die Fläche wäre von der zweiten Ordnung, das aber ist ausgeschlossen, da sie nicht mehr als zwei unabhängige infinitesimale projective Transformationen gestatten soll.

Aus dem Gesagten geht hervor, dass die Gruppe $G$ entweder dem durch $\mathfrak{p},\allowbreak{} \mathfrak{x}\mathfrak{p} + \mathfrak{q}$ oder dem durch $\mathfrak{p},\allowbreak{} \mathfrak{q}$ repräsentirten Typus angehören
\Folio{198}{Kapitel 10}{lie-III-contents}{\PrintNumber{198}{198}}muss, also erkennen wir, dass $G$ die Punkte der invarianten Fläche transitiv transformirt. Hieraus endlich folgt, dass $X_1 f$ und $X_2 f$ durch keine Identität von der Form:
\[
\varphi_1(x, y, z) X_1 f + \varphi_2(x, y, z) X_2 f \equiv 0
\]
verknüpft sein können. Wir gelangen somit zu dem

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{9}{7} \textit{Gestattet eine krumme Fläche des Raumes $x, y, z$ gerade zwei und nicht mehr unabhängige infinitesimale projective Transformationen des Raumes, etwa $X_1 f$ und $X_2 f$, so sind $X_1 f$ und $X_2 f$ durch keine Identität von der Form:}
\hypertarget{lie-tg-III-de-Kap-9-Eq-21}{}
\begin{equation}
\varphi_1(x, y, z) X_1 f + \varphi_2(x, y, z) X_2 f \equiv 0 \tag{21}
\end{equation}
\textit{verknüpft. Die Fläche ist sicher nicht abwickelbar und auch keine Fläche zweiten Grades.}

Will man alle Flächen von der hier untersuchten Beschaffenheit wirklich aufstellen, so muss man zunächst alle zweigliedrigen projectiven Gruppen des Raumes aufsuchen, zwischen deren infinitesimalen Transformationen $X_1 f$ und $X_2 f$ keine Identität \hyperlink{lie-tg-III-de-Kap-9-Eq-21}{(21)} besteht. Jede dieser Gruppen lässt $\infty^1$ Flächen invariant, deren Gleichungen durch ausführbare Operationen bestimmt werden können, die aber freilich unter Umständen auch sämmtlich abwickelbar oder vom zweiten Grade sein können. Man hat daher schliesslich unter den gefundenen Flächen noch alle die auszusuchen, die weder abwickelbar noch vom zweiten Grade sind.

Wenn $X_1 f$ und $X_2 f$ nicht vertauschbar sind, so ist die Zahl der möglichen Fälle verhältnissmässig gering. Grösser ist sie, wenn $X_1 f$ und $X_2 f$ vertauschbar sind. Am einfachsten ist hier der Fall, dass $X_1 f$ und $X_2 f$ dasselbe nicht ausgeartete Tetraeder invariant lassen; wählt man dieses Tetraeder zum Coordinatentetraeder, so lauten die Gleichungen der betreffenden Flächen:
\[
x_1^{\lambda_1} x_2^{\lambda_2} x_3^{\lambda_3} x_4^{\lambda_4} = \mathrm{const.} \quad (\lambda_1 + \lambda_2 + \lambda_3 + \lambda_4 = 0).
\]
Im Allgemeinen gestattet eine Fläche von dieser Form wirklich nur zwei unabhängige infinitesimale projective Transformationen.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{10}{Die projective Gruppe einer Fläche zweiten Grades im gewöhnlichen Raume.}{Kapitel 10. Die projective Gruppe einer Fläche zweiten Grades im gewöhnlichen Raume.}

Jede nicht ausgeartete Fläche zweiten Grades im gewöhnlichen Raume gestattet gerade sechs unabhängige infinitesimale projective \Folio{199}{Kapitel 10}{lie-III-contents}{\PrintNumber{199}{199}}Transformationen, die eine sechsgliedrige projective Gruppe erzeugen. Wählen wir das Coordinatensystem so, dass die Fläche zweiten Grades durch die Gleichung:
\hypertarget{lie-tg-III-de-Kap-10-Eq-1}{}
\begin{equation}
z - xy = 0 \tag{1}
\end{equation}
dargestellt wird, so lautet diese sechsgliedrige Gruppe (vgl. \mbox{\hyperlink{lie-tg-III-de-S-134}{S.~134}}):
\hypertarget{lie-tg-III-de-Kap-10-Eq-2}{}
\begin{equation}
\left\{\begin{gathered}
X_1 f = p + yr, \quad X_2 f = xp + zr \\
X_3 f = x(xp + yq + zr) - zq \\
X_4 f = q + xr, \quad X_5 f = yq + zr \\
X_6 f = y(xp + yq + zr) - zp,
\end{gathered}\right. \tag{2}
\end{equation}
sie ist die grösste continuirliche projective Gruppe, bei der die Fläche (1) invariant bleibt und ist daher durch diese Fläche vollständig definirt.

Wir bestimmen jetzt zunächst in \mbox{\hyperlink{lie-tg-III-de-Par-49}{§~49}} die sämmtlichen Untergruppen der Gruppe (2), das heisst, wir theilen diese Untergruppen in der bekannten Weise in Typen ein (s. Abschn.~I, S.~281) und stellen dann für jeden Typus von Untergruppen einen Repräsentanten auf. In \mbox{\hyperlink{lie-tg-III-de-Par-50}{§~50}} suchen wir alle bei der Gruppe (2) invarianten Schaaren von $\infty^4$ Curven; die Kenntniss dieser Curvenschaaren wird uns bei der Bestimmung aller primitiven projectiven Gruppen des Raumes nützlich sein. In \mbox{\hyperlink{lie-tg-III-de-Par-51}{§~51}} endlich bestimmen wir alle Untergruppen einer gewissen siebengliedrigen Gruppe, die mit der Gruppe (2) in sehr engem Zusammenhange steht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{49}

Die Gruppe (2) transformirt die Punkte der Fläche (1) durch eine isomorphe Gruppe, die leicht angebbar ist. Wählen wir nämlich $x$ und $y$ zu Coordinaten der Punkte auf der Fläche (1), so erhalten wir nach Abschn.~I, S.~233 f. die infinitesimalen Transformationen der bewussten Gruppe, indem wir in \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)} die Glieder mit $r$ weglassen und in den übrigen Gliedern $z = xy$ setzen. Es ist also:
\hypertarget{lie-tg-III-de-Kap-10-Eq-3}{}
\begin{equation}
p,\ xp,\ x^2 p,\ q,\ yq,\ y^2 q \tag{3}
\end{equation}
die Gruppe, durch welche die Punkte von \hyperlink{lie-tg-III-de-Kap-10-Eq-1}{(1)} bei der Gruppe (2) transformirt werden.

Die Gruppe (3) ist sechsgliedrig und mit \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)} gleichzusammengesetzt; wir können daher, statt die Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)} direkt zu bestimmen, die von \hyperlink{lie-tg-III-de-Kap-10-Eq-3}{(3)} aufsuchen und erhalten dann aus den Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-3}{(3)} ohne Weiteres die von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)}, wenn wir die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-10-Eq-3}{(3)} der Reihe nach durch $X_1 f \ldots X_6 f$ ersetzen.

\Folio{200}{Kapitel 10}{lie-III-contents}{\PrintNumber{200}{200}}
Um die Untergruppen der Gruppe (3) auf einfache Normalformen zu bringen, dürfen wir alle endlichen Transformationen:
\hypertarget{lie-tg-III-de-Kap-10-Eq-4}{}
\begin{equation}
x_1 = \frac{x + a_1}{a_2 x + a_3}, \quad y = \frac{y + a_4}{a_5 y + a_6} \tag{4}
\end{equation}
dieser Gruppe benutzen. Wir wollen aber ausserdem, um die Zahl der aufzuführenden Normalformen zu verringern, auch noch von der Transformation:
\hypertarget{lie-tg-III-de-Kap-10-Eq-5}{}
\begin{equation}
x_1 = y, \quad y_1 = x \tag{5}
\end{equation}
Gebrauch machen, das heisst wir wollen die Vertauschung von $x$ und $y$ zulassen; da die beiden Gleichungen: $x = \mathrm{const.}$ und $y = \mathrm{const.}$ auf der Fläche (1) offenbar die beiden Schaaren von Erzeugenden bestimmen, so kommt das darauf hinaus, dass wir die beiden Schaaren von Erzeugenden der Fläche als gleichberechtigt betrachten. Wir dürfen das, da es projective Transformationen des Raumes giebt, welche die Fläche (1) invariant lassen und dabei ihre beiden Schaaren von Erzeugenden vertauschen.

Man überzeugt sich leicht, dass die Gruppe (3), die wir kurz $G_6$ nennen wollen, blos zwei invariante Untergruppen enthält, nämlich die $g_3$: $p, xp, x^2 p$ und die $\gamma_3$: $q, yq, y^2 q$. Hierauf lässt sich eine naturgemässe Eintheilung der Untergruppen der $G_6$ gründen und zwar unterscheiden wir zwei Arten von Untergruppen: Zur ersten Art rechnen wir alle, die weder mit $\gamma_3$ noch mit $g_3$ eine infinitesimale Transformation gemein haben, es ist klar, dass jede Untergruppe dieser Art höchstens drei Parameter enthalten kann. Zur zweiten Art gehören alle übrigen Untergruppen der $G_6$, jede von diesen hat wenigstens mit einer der beiden Gruppen $g_3$ und $\gamma_3$ eine oder mehrere infinitesimale Transformationen gemein, die dann für sich eine Untergruppe erzeugen (s. Abschn.~I, S.~211, Satz~7).

Die eingliedrigen Untergruppen der ersten Art sind von einer infinitesimalen Transformation:
\[
(\alpha_1 + \alpha_2 x + \alpha_3 x^2) p + (\beta_1 + \beta_2 y + \beta_3 y^2) q
\]
erzeugt, in der weder alle drei $\alpha$, noch alle drei $\beta$ verschwinden dürfen. Auf Grund von \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}} können wir diese infinitesimale Transformation vermöge einer geeigneten Transformation \hyperlink{lie-tg-III-de-Kap-10-Eq-4}{(4)} auf eine Normalform bringen, die verschieden ausfällt, jenachdem es unter den beiden Ausdrücken: $\alpha_2^2 - 4\alpha_1 \alpha_3$ und $\beta_2^2 - 4\beta_1 \beta_3$ zwei, einen oder gar keinen von Null verschiedenen giebt. Diesen drei Fällen entsprechen die vier verschiedenen Normalformen:
\[
xp + cyq\ (c \neq 0); \quad p + yq; \quad xp + q; \quad p + q,
\]
\Folio{201}{Kapitel 10}{lie-III-contents}{\PrintNumber{201}{201}}da wir aber die Vertauschung von $x$ und $y$ zulassen, so sind $p + yq$ und $xp + q$ nicht als verschieden anzusehen, in unsrer ersten Klasse brauchen wir also blos drei verschiedene Typen von eingliedrigen Untergruppen zu berücksichtigen, deren Repräsentanten sind:
\hypertarget{lie-tg-III-de-Kap-10-Eq-6}{}
\begin{equation}\tag{6}
p + q;\quad p + yq;\quad xp + cyq\ (c \neq 0).
\end{equation}

Jede zweigliedrige Untergruppe der ersten Art hat die Form:
\[
\Xi_1 f + \mathsf{H}_1 f, \quad \Xi_2 f + \mathsf{H}_2 f,
\]
wo $\Xi_1 f, \Xi_2 f$ nothwendig eine zweigliedrige Untergruppe der $g_3$ und $\mathsf{H}_1 f,\allowbreak{} \mathsf{H}_2 f$ eine zweigliedrige Untergruppe der $\gamma_3$ erzeugen. Hieraus folgt, dass die infinitesimalen Transformationen unsrer Gruppe nicht vertauschbar sind und also derart gewählt werden können, dass die Gleichung:
\[
(\Xi_1 f + \mathsf{H}_1 f,\; \Xi_2 f + \mathsf{H}_2 f) = \Xi_1 f + \mathsf{H}_1 f
\]
besteht, die sich sofort in die beiden:
\[
(\Xi_1 \Xi_2) = \Xi_1 f, \quad (\mathsf{H}_1 \mathsf{H}_2) = \mathsf{H}_1 f
\]
zerlegt. Auf Grund von \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}} können wir daher die Veränderlichen $x$ und $y$ so wählen, dass:
\[
\Xi_1 f = p, \quad \Xi_2 f = xp, \quad \mathsf{H}_1 f = q, \quad \mathsf{H}_2 f = yq
\]
wird. Unsre Gruppe kann demnach immer die Form:
\hypertarget{lie-tg-III-de-Kap-10-Eq-7}{}
\begin{equation}\tag{7}
p + q, \quad xp + yq
\end{equation}
erhalten.

Jede dreigliedrige Untergruppe der ersten Art enthält nach Abschn.~I, S.~591, Satz~5 sicher eine zweigliedrige Untergruppe, die natürlich auch von der ersten Art ist und daher die Form: $p + q, xp + yq$ erhalten kann. Ausserdem giebt es in der Grnppe
noch eine infinitesimale Transformation, die wir uns auf die Form:
\[
Xf = (\alpha_1 + \alpha_2 x + \alpha_3 x^2) p + y^2 q
\]
gebracht denken können und zwar dürfen $\alpha_1,\allowbreak{} \alpha_2,\allowbreak{} \alpha_3$ nicht alle verschwinden. Durch zweimal wiederholte Combination von $Xf$ mit $xp + yq$ ergeben sich jetzt die Transformationen:
\begin{align*}
&- \alpha_1 p + \alpha_3 x^2 p + y^2 q \\
&+ \alpha_1 p + \alpha_3 x^2 p + y^2 q,
\end{align*}
die ebenfalls unsrer dreigliedrigen Gruppe angehören, da aber $p$ und $xp$ beide nicht auftreten dürfen, so müssen $\alpha_1$ und $\alpha_2$ verschwinden. Combiniren wir endlich $p + q$ mit $\alpha_3 x^2 p + y^2 q$, so finden wir:
\[
2\alpha_3 xp + 2yq,
\]
so dass also $\alpha_3 = 1$ sein muss. Wir gelangen demnach zu der Gruppe:
\hypertarget{lie-tg-III-de-Kap-10-Eq-8}{}
\begin{equation}\tag{8}
p + q, \quad xp + yq, \quad x^2 p + y^2 q.
\end{equation}

\Folio{202}{Kapitel 10}{lie-III-contents}{\PrintNumber{202}{202}}
Jetzt zu den Untergruppen der zweiten Art.

Ist $g$ eine solche Untergruppe, so können wir annehmen, dass $g$ mit $g_3$ mindestens eine infinitesimale Transformation gemein hat und mit $\gamma_3$ jedenfalls nicht mehr Transformationen als mit $g_3$; wäre diese Annahme nicht von vornherein erfüllt, so brauchten wir blos $x$ mit $y$ zu vertauschen. Die in $g$ enthaltenen infinitesimalen Transformationen von $g_3$ erzeugen nun eine Untergruppe von $g_3$, die wir durch geeignete Wahl von $x$ auf eine der vier Formen:
\[
p, xp, x^2 p;\quad p, xp;\quad p;\quad xp
\]
bringen können. Bei jedem dieser vier Fälle können aber in $g$ noch andre infinitesimale Transformationen der $G_6$ auftreten, die dann natürlich der $g_3$ nicht angehören dürfen. Lassen sich diese hinzutretenden Transformationen so wählen, dass sie alle der $\gamma_3$ angehören, so kann man die Normalformen der betreffenden Gruppen leicht angeben, nur muss man darauf sehen, dass von $\gamma_3$ nicht mehr infinitesimale Transformationen auftreten als von $g_3$. Wir stellen diese Untergruppen zusammen wie folgt:
\hypertarget{lie-tg-III-de-Kap-10-Eq-9}{}
\begin{equation}\tag{9}
\left\{
\begin{array}{@{}l@{\qquad}l@{}}
p, xp, x^2 p, q, yq & p, xp, q, yq \\
p, xp, x^2 p, q & p, xp, q \\
p, xp, x^2 p, yq & p, xp, yq \\
p, xp, x^2 p & p, xp \\
\multicolumn{2}{@{}l@{}}{p, q;\quad p, yq;\quad p;\quad xp, q;\quad xp, yq;\quad xp,}
\end{array}
\right.
\end{equation}
doch muss hier die Gruppe $xp, q$ weggelassen werden, weil sie durch Vertauschung von $x$ und $y$ in die Gruppe: $p, yq$ übergeht.

Jede der noch fehlenden Gruppen enthält erstens gewisse und zwar höchstens zwei unabhängige infinitesimale Transformationen von $g_3$, die eine gewisse Gruppe $\mathfrak{g}$ erzeugen, zweitens enthält sie mindestens eine infinitesimale Transformation:
\[
\Xi f + \mathsf{H} f,
\]
die weder $g_3$ noch $\gamma_3$ angehört, dazu können endlich drittens noch infinitesimale Transformationen von $\gamma_3$ kommen. Es ist klar, dass die infinitesimalen Transformationen von $\mathfrak{g}$ mit jedem $\Xi f$ zusammen eine in $g_3$ enthaltene Untergruppe erzeugen, von der $\mathfrak{g}$ eine invariante Untergruppe ist. Da aber in der Gruppe $p, xp, x^2 p$ einzig und allein die eingliedrigen Untergruppen vom Typus $p$ in einer grösseren Untergruppe invariant sind und zwar $p$ selbst in der Untergruppe $p, xp$, so ergiebt sich, dass $\mathfrak{g}$ durch geeignete Wahl von $x$ auf die Form $p$ gebracht werden kann und dass dabei die noch fehlenden Gruppen die Form:
\Folio{203}{Kapitel 10}{lie-III-contents}{\PrintNumber{203}{203}}\[
p,\; xp + (\beta_1 + \beta_2 y + \beta_3 y^2)q
\]
erhalten, wozu allerdings möglicherweise noch gewisse Transformationen von der Form: $(\gamma_1 + \gamma_2 y + \gamma_3 y^2)q$ hinzutreten können.

Da $\beta_1,\allowbreak{} \beta_2,\allowbreak{} \beta_3$ nicht alle verschwinden dürfen, können wir durch geeignete Wahl von $y$ eine der beiden Normalformen:
\[
p, xp + q;\quad p, xp + cyq \range{c \neq 0}
\]
erreichen und es fragt sich jetzt nur noch, was für infinitesimale Transformationen $(\gamma_1 + \gamma_2 y + \gamma_3 y^2)q$ noch hinzutreten können. Im ersten Falle ergiebt sich sofort: $\gamma_1 = \gamma_2 = \gamma_3 = 0$, da $q$ nicht für sich vorkommen darf. Im zweiten Falle findet man durch Combination, dass entweder $q$ oder $y^2 q$ noch vorhanden sein kann; durch die Transformation: $y_1 y = 1$ geht aber $y^2 q$ in $-q_1$ über und zugleich $xp + cyq$ in $xp - cy_1 q_1$, während $p$ ungeändert bleibt, also bleiben im Ganzen nur die drei Gruppen übrig:
\hypertarget{lie-tg-III-de-Kap-10-Eq-10}{}
\begin{equation}\tag{10}
p, xp + q;\quad p, xp + cyq;\quad p, xp + cyq, q \range{c \neq 0}.
\end{equation}

Damit sind die Untergruppen der $G_6$ alle gefunden und wir haben nur noch die Gruppen (6) bis (10) in einer Tabelle zusammenzustellen:

\begin{center}\gesperrt{Alle Typen von Untergruppen der Gruppe:}\end{center}
\begin{equation}\tag{3}
\boxed{p, xp, x^2 p, q, yq, y^2 q}
\end{equation}
\begin{center}\gesperrt{wenn $x$ und $y$ als gleichberechtigt betrachtet werden:}\end{center}

\begin{center}I)\ \gesperrt{Fünfgliedrige:}\end{center}
\[
\boxed{p, xp, x^2 p, q, yq}\,.
\]

\begin{center}II)\ \gesperrt{Viergliedrige:}\end{center}
\[
\boxed{p, xp, x^2 p, q} \qquad \boxed{p, xp, x^2 p, yq} \qquad \boxed{p, xp, q, yq}\,.
\]

\begin{center}III)\ \gesperrt{Dreigliedrige:}\end{center}
\begin{gather*}
\boxed{p, xp, x^2 p} \qquad \boxed{p, xp, q} \qquad \boxed{p, xp, yq} \\[4pt]
\boxed{p + q, xp + yq, x^2 p + y^2 q} \qquad \boxed{p, xp + cyq, q \quad {\scriptstyle(c \neq 0)}}\,.
\end{gather*}

\begin{center}IV)\ \gesperrt{Zweigliedrige:}\end{center}
\begin{gather*}
\boxed{p, xp} \qquad \boxed{p, xp + q} \qquad \boxed{p + q, xp + yq} \\[4pt]
\boxed{p, xp + cyq \quad {\scriptstyle(c \neq 0)}} \qquad \boxed{p, q} \qquad \boxed{p, yq} \qquad \boxed{xp, yq}\,.
\end{gather*}

\Folio{204}{Kapitel 10}{lie-III-contents}{\PrintNumber{204}{204}}
\begin{center}V)\ \gesperrt{Eingliedrige:}\end{center}
\[
\boxed{p} \qquad \boxed{p + q} \qquad \boxed{p + yq} \qquad \boxed{xp} \qquad \boxed{xp + cyq \quad {\scriptstyle(c \neq 0)}}\,.
\]

Durch diese Untergruppen werden alle Typen von Untergruppen unsrer $G_6$ repräsentirt und im Allgemeinen repräsentiren auch zwei verschiedene der angegebenen Untergruppen stets zwei verschiedene Typen, eine Ausnahme davon machen nur die Gruppen, die einen willkürlichen Parameter enthalten. Bei den Gruppen III, 5 liefern nämlich die beiden Parameterwerthe $c$ und $\frac{1}{c}$ stets zwei gleichberechtigte Untergruppen der $G_6$, bei den Gruppen IV, 4 ebenso die beiden Parameterwerthe $c$ und $-c$, bei den Gruppen V, 5 endlich entsprechen den Parameterwerthen: $c$, $-c$, $\frac{1}{c}$, $-\frac{1}{c}$ vier gleichberechtigte Untergruppen der $G_6$. Der Grund hierfür liegt theils in der Vertauschbarkeit von $x$ und $y$, theils darin, dass man $\frac{1}{y}$ als neues $y$ einführen kann.

Aus der oben stehenden Tabelle kann man nun sofort alle Untergruppen der projectiven Gruppe (2) ableiten. Man hat nur überall für $p,\allowbreak{} xp,\allowbreak{} x^2 p,\allowbreak{} q,\allowbreak{} yq,\allowbreak{} y^2 q$ die folgenden infinitesimalen Transformationen einzusetzen:
\hypertarget{lie-tg-III-de-Kap-10-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{aligned}
p &\equiv p + yr, \quad xp \equiv xp + zr \\
x^2 p &\equiv x(xp + yq + zr) - zq \\
q &\equiv q + xr, \quad yq \equiv yq + zr \\
y^2 q &\equiv y(xp + yq + zr) - zp\,.
\end{aligned}
\right.
\end{equation}
Wir unterlassen es, die Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)} wirklich hinzuschreiben, und machen nur noch ein paar allgemeine Bemerkungen über sie.

Auf der Fläche: $z - xy = 0$ giebt es zwei Schaaren von Erzeugenden; jede dieser Schaaren bildet eine projective einfach ausgedehnte Mannigfaltigkeit, die bei der Gruppe (2) und bei allen ihren Untergruppen projectiv transformirt wird. Bedenkt man nun, dass die beiden Schaaren von Erzeugenden auf der Fläche beziehungsweise durch die Gleichungen: $x = \mathrm{const.}$ und $y = \mathrm{const.}$ dargestellt werden, so erkennt man leicht, dass es in der Gruppe (2) nur einen Typus von solchen Untergruppen giebt, die beide Schaaren von Erzeugenden dreigliedrig transformiren; Repräsentant dieses Typus ist die Gruppe:
\hypertarget{lie-tg-III-de-Kap-10-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{gathered}
p + q + (x + y)r \\
xp + yq + 2zr \\
(x + y)(xp + yq + zr) - z(p + q),
\end{gathered}
\right.
\end{equation}
\Folio{205}{Kapitel 10}{lie-III-contents}{\PrintNumber{205}{205}}die der Gruppe: $p + q,\allowbreak{} xp + yq,\allowbreak{} x^2 p + y^2 q$ in der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-203}{S.~203}} f. entspricht. Alle übrigen Untergruppen transformiren jedenfalls eine der beiden Schaaren von Erzeugenden höchstens zweigliedrig und lassen demnach sicher eine Erzeugende der Fläche stehen. Die Gruppe (12) lässt keine Erzeugende stehen, dafür aber die Ebene: $x - y = 0$ und ihren Pol in Bezug auf die Fläche zweiten Grades: $z - xy = 0$; sie ist offenbar die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)}, bei der diese Ebene invariant bleibt. Demnach gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{10}{1} \textit{Jede Untergruppe der sechsgliedrigen projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades lässt entweder eine Erzeugende der Fläche stehen, oder sie ist die dreigliedrige Gruppe, bei der ein nicht auf der Fläche gelegener Punkt nebst seiner Polarebene in Bezug auf die Fläche invariant bleibt.}

Ferner ist zu bemerken, dass jede Untergruppe der Gruppe (2) mit sich dualistisch ist. In der That, durch das Polarsystem:
\[
z + z_1 - (xy_1 + x_1 y) = 0
\]
der Fläche: $z - xy = 0$ ist eine dualistische Transformation bestimmt, bei der die Fläche: $z - xy = 0$ und natürlich auch ihre projective Gruppe (2) invariant bleibt. Schreiben wir diese dualistische Transformation nach Anleitung von Abschn.~II, Theor.~15, S.~150 als eine homogene Berührungstransformation des Raumes $x, y, z$, so erhalten wir ihre Gleichungen in der Form:
\hypertarget{lie-tg-III-de-Kap-10-Eq-13}{}
\begin{equation}\tag{13}
\left\{
\begin{aligned}
x_1 &= -\frac{q}{r}, & y_1 &= -\frac{p}{r}, & z_1 &= -\frac{xp + yq + zr}{r} \\
p_1 &= yr, & q_1 &= xr, & r_1 &= -r.
\end{aligned}
\right.
\end{equation}
Bei der homogenen Berührungstransformation (13) geht aber augenscheinlich jede infinitesimale Transformation der Gruppe (2) in sich über, also ist wirklich jede Untergruppe von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)} mit sich dualistisch und zwar vermöge der Transformation \hyperlink{lie-tg-III-de-Kap-10-Eq-13}{(13)}.

Hat man für jeden Typus von Untergruppen der Gruppe (2) einen Repräsentanten aufgestellt, so kann man noch fragen, ob diese Repräsentanten innerhalb der allgemeinen projectiven Gruppe des Raumes lauter verschiedene Typen repräsentiren. Wir wollen wenigstens erwähnen, dass diese Frage im Allgemeinen mit ja zu beantworten ist; unmittelbar klar ist das für alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)}, die blos die Fläche: $z - xy = 0$ und sonst keine Fläche zweiten Grades invariant lassen.

Endlich möge noch der Thatsache gedacht werden, dass eine projective Gruppe, die zwei verschiedene Flächen zweiten Grades invariant lässt, stets alle Flächen des durch beide bestimmten Büschels von
\Folio{206}{Kapitel 10}{lie-III-contents}{\PrintNumber{206}{206}}Flächen zweiten Grades in Ruhe lässt. Man erkennt das, wenn man für jede Untergruppe von \hyperlink{lie-tg-III-de-Kap-10-Eq-2}{(2)} die zugehörigen invarianten Flächen zweiten Grades bestimmt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{50}

Wir suchen hier alle vierfach unendlichen Curvenschaaren des Raumes, die bei der sechsgliedrigen projectiven Gruppe $\mathfrak{G}_6$ einer nicht ausgearteten Fläche zweiten Grades invariant bleiben.

Wenn eine Schaar von $\infty^4$ Curven bei der genannten $\mathfrak{G}_6$ invariant bleibt, so gestattet jede Curve der Schaar mindestens zwei unabhängige infinitesimale Transformationen der $\mathfrak{G}_6$ und ist daher nach \mbox{\hyperlink{lie-tg-III-de-Par-46}{§~46}} entweder eben oder eine gewundene Curve dritter Ordnung. Der zweite Fall kann nicht eintreten, da eine nicht ausgeartete Fläche zweiten Grades und eine gewundene Curve dritter Ordnung niemals gleichzeitig bei einer projectiven Gruppe mit mehr als einem Parameter invariant bleiben können (s.~\mbox{\hyperlink{lie-tg-III-de-S-189}{S.~189}}), also ergiebt sich, dass die ganze Schaar aus lauter ebenen Curven besteht.

Es sind nun zwei Fälle denkbar, entweder nämlich sind die $\infty^4$ Curven der Schaar im Allgemeinen ebene krumme Curven oder sie sind sämmtlich gerade Linien. Im zweiten Falle haben wir wirklich eine bei unsrer $\mathfrak{G}_6$ invariante Schaar von $\infty^4$ Curven, denn es giebt ja genau $\infty^4$ gerade Linien und deren Inbegriff bleibt bei der $\mathfrak{G}_6$ invariant. Der erste Fall aber kann, wie man sich leicht überzeugt, gar nicht eintreten.

In der That, wir wollen annehmen, dass der erste Fall eintritt, und zwar sei $C$ irgendeine der $\infty^4$ ebenen krummen Curven und es sei $g$ die grösste in $\mathfrak{G}_6$ enthaltene Untergruppe, bei der $C$ invariant bleibt. Bei $g$ werden dann die Punkte der Ebene von $C$ durch eine projective Gruppe $\gamma$ transformirt, die $C$ invariant lässt. Diese Gruppe $\gamma$ ist mit $g$ nothwendig holoedrisch isomorph, denn es giebt ausser der identischen Transformation höchstens noch eine projective Transformation, die eine nicht ausgeartete Fläche zweiten Grades und zugleich alle Punkte einer Ebene in Ruhe lässt. Demnach ist $\gamma$ mindestens zweigliedrig und die ebene krumme Curve $C$ ist ein nicht ausgearteter Kegelschnitt, so dass unsre invariante Schaar von $\infty^4$ Curven aus $\infty^4$ Kegelschnitten besteht. Die Ebenen dieser Kegelschnitte können nicht sämmtlich Tangentialebenen der invarianten Fläche zweiten Grades sein, denn sonst blieben mit jedem der Kegelschnitte zugleich die beiden Erzeugenden der Fläche invariant, die in seiner Ebene liegen, daraus aber würde folgen, dass die zu dem Kegelschnitt gehörige Gruppe $\gamma$ blos eingliedrig wäre, was ein Widerspruch ist. Würden andrerseits die
\Folio{207}{Kapitel 10}{lie-III-contents}{\PrintNumber{207}{207}}Ebenen unsrer $\infty^4$ Kegelschnitte die Fläche zweiten Grades im Allgemeinen in nicht ausgearteten Kegelschnitten treffen, so müssten alle $\infty^4$ Kegelschnitte auf der Fläche liegen, denn sonst bliebe mit jedem unsrer $\infty^4$ Kegelschnitte zugleich noch ein andrer nicht ausgearteter Kegelschnitt derselben Ebene invariant und $\gamma$ wäre wieder blos eingliedrig. Auf der Fläche zweiten Grades giebt es aber überhaupt blos $\infty^3$ Kegelschnitte, also kommen wir abermals auf einen Widerspruch. Der oben bezeichnete erste Fall kann demnach wirklich nicht eintreten.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{10}{2} \textit{Die Schaar aller Geraden ist die einzige Schaar von $\infty^4$ Curven, die bei der sechsgliedrigen projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades invariant bleibt.}

Aus diesem Satze folgt insbesondere, dass die gerade Linie die einzige Curve des Raumes ist, die bei der projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades genau $\infty^4$ verschiedene Lagen annimmt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{51}

Schreibt man die projective Gruppe (2) der Fläche: $z - xy = 0$ in vier homogenen Veränderlichen $x_1 \ldots x_4$ und fügt man noch die infinitesimale Transformation: $x_1 p_1 + \cdots + x_4 p_4$ hinzu, so erhält man eine siebengliedrige Gruppe:
\hypertarget{lie-tg-III-de-Kap-10-Eq-14}{}
\begin{equation}\tag{14}
\left\{\begin{array}{lrl}
x_4 p_1 + x_2 p_3, & x_1 p_1 - x_2 p_2 + x_3 p_3 - x_4 p_4, & x_3 p_2 + x_1 p_4 \\
x_4 p_2 + x_1 p_3, & - x_1 p_1 + x_2 p_2 + x_3 p_3 - x_4 p_4, & x_3 p_1 + x_2 p_4 \\
& \multicolumn{1}{c}{x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4,} &
\end{array}\right.
\end{equation}
die grösste continuirliche lineare homogene Gruppe in $x_1 \ldots x_4$, bei der die Gleichung: $x_3 x_4 - x_1 x_2 = 0$ invariant bleibt. Diese Gruppe, die in der Transformationstheorie des vierfach ausgedehnten Raumes eine Rolle spielt, ist mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-10-Eq-15}{}
\begin{equation}\tag{15}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q,\; r
\end{equation}
des gewöhnlichen Raumes gleichzusammengesetzt; wir können daher alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-14}{(14)} sofort hinschreiben, wenn wir alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-15}{(15)} kennen. Diese Untergruppen wollen wir jetzt noch aufstellen; in \mbox{\hyperlink{lie-tg-III-de-Kap-13}{Kapitel~13}}, bei der Bestimmung aller imprimitiven projectiven Gruppen des Raumes, wird uns das von Nutzen sein.

Da die Gruppe (15) eine ausgezeichnete infinitesimale Transformation enthält, nämlich $r$, und ferner eine sechsgliedrige invariante Untergruppe, nämlich die $G_6$: $p,\allowbreak{} xp,\allowbreak{} x^2 p,\allowbreak{} q,\allowbreak{} yq,\allowbreak{} y^2 q$, von der wir
\Folio{208}{Kapitel 10}{lie-III-contents}{\PrintNumber{208}{208}}die Untergruppen bereits kennen, so ist es sehr leicht, alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-15}{(15)} zu finden.

In der That: Enthält eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-10-Eq-15}{(15)} die infinitesimale Transformation $r$, so entsteht sie aus einer Untergruppe der $G_6$ durch blose Hinzufügung von $r$ und zwar kann man diese Untergruppe der $G_6$ von vornherein auf eine der Normalformen von \mbox{\hyperlink{lie-tg-III-de-S-203}{S.~203}} f. gebracht denken. Enthält dagegen eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-10-Eq-15}{(15)} die Transformation $r$ nicht, so hat sie die Form:
\[
Z_1 f + \alpha_1 r,\; \ldots,\; Z_m f + \alpha_m r,
\]
wo $Z_1 f \ldots Z_m f$ eine $m$-gliedrige Untergruppe der $G_6$ erzeugen, die wir ebenfalls in einer der Formen auf \mbox{\hyperlink{lie-tg-III-de-S-203}{S.~203}} f. annehmen können. Setzen wir insbesondere voraus, dass sich unter den infinitesimalen Transformationen $(Z_i Z_k)$ gerade $l \leqq m$ von einander unabhängige befinden und dass sich alle $(Z_i Z_k)$ aus $Z_1 f \ldots Z_l f$ allein linear ableiten lassen, so ergiebt sich ohne Weiteres, dass $\alpha_1 \allowbreak{}\ldots \alpha_l$ verschwinden und dass unsre Untergruppe die Form hat:
\hypertarget{lie-tg-III-de-Kap-10-Eq-16}{}
\begin{equation}\tag{16}
Z_1 f \ldots Z_l f,\; Z_{l+1} f + \alpha_{l+1} r,\; \ldots,\; Z_m f + \alpha_m r.
\end{equation}
Von den noch übrigen Parametern $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$, die ganz willkürlich sind, können wir im Allgemeinen noch einen oder mehrere gleich 1 machen, indem wir die Gruppe (16) vermöge der grössten Untergruppe der $G_6$ transformiren, in der die Gruppe $Z_1 f \ldots Z_m f$ invariant ist.

Nur zwei Beispiele. In der Gruppe:
\[
p + \alpha_1 r,\; q + \alpha_2 r,\; xp + \alpha_3 r,\; yq + \alpha_4 r
\]
verschwinden $\alpha_1$ und $\alpha_2$, während $\alpha_3$ und $\alpha_4$ beliebig bleiben und auch nicht gleich 1 gemacht werden können. In der Gruppe:
\[
p + \alpha_1 r,\; q + \alpha_2 r
\]
kann man $\alpha_1$, wenn es nicht verschwindet, durch Einführung eines neuen $x$ gleich 1 machen; von $\alpha_2$ gilt entsprechendes. Da $x$ und $y$ vertauscht werden können, ergeben sich demnach die folgenden drei Gruppen:
\[
p,\; q;\; p,\; q + r;\; p + r,\; q + r,
\]
die ebensoviele Typen von Untergruppen der Gruppe (15) repräsentiren.

Wir stellen jetzt die Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-15}{(15)} zusammen, indem wir sie nach der Parameterzahl der Gruppe ordnen, durch die $x$ und $y$ bei jeder von ihnen transformirt werden.

\Folio{209}{Kapitel 10}{lie-III-contents}{\PrintNumber{209}{209}}
\begin{center}\gesperrt{Die Untergruppen der Gruppe:}\end{center}
\begin{equation}\tag{15}
\boxed{p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q,\; r}
\end{equation}
\begin{center}\gesperrt{wenn $x$ und $y$ als gleichberechtigt angesehen werden.}\end{center}

\begin{center}I)\ \gesperrt{$x$ und $y$ sechsgliedrig transformirt:}\end{center}
\[
\boxed{p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q}\,.
\]

\begin{center}II)\ \gesperrt{$x$ und $y$ fünfgliedrig:}\end{center}
\[
\boxed{p,\; xp,\; x^2 p,\; q,\; yq + ar} \qquad \boxed{p,\; xp,\; x^2 p,\; q,\; yq,\; r}\,.
\]

\begin{center}III)\ \gesperrt{$x$ und $y$ viergliedrig:}\end{center}
\begin{gather*}
\boxed{p,\; xp,\; x^2 p,\; q} \qquad \boxed{p,\; xp,\; x^2 p,\; q + r} \qquad \boxed{p,\; xp,\; x^2 p,\; q,\; r} \\[4pt]
\boxed{p,\; xp,\; x^2 p,\; yq + ar} \qquad \boxed{p,\; xp,\; x^2 p,\; yq,\; r} \\[4pt]
\boxed{p,\; xp + ar,\; q,\; yq + br} \qquad \boxed{p,\; xp,\; q,\; yq,\; r}\,.
\end{gather*}

\begin{center}IV)\ \gesperrt{$x$ und $y$ dreigliedrig:}\end{center}
\begin{gather*}
\boxed{p,\; xp,\; x^2 p} \qquad \boxed{p,\; xp,\; x^2 p,\; r} \\[4pt]
\boxed{p,\; xp + ar,\; q} \qquad \boxed{p,\; xp + ar,\; q + r} \qquad \boxed{p,\; xp,\; q,\; r} \\[4pt]
\boxed{p,\; xp + ar,\; yq + br} \qquad \boxed{p,\; xp,\; yq,\; r} \\[4pt]
\boxed{p,\; xp + cyq + ar,\; q \quad {\scriptstyle (c \neq 0)}} \qquad \boxed{p,\; xp + cyq,\; q,\; r \quad {\scriptstyle (c \neq 0)}} \\[4pt]
\boxed{p + q,\; xp + yq,\; x^2 p + y^2 q} \qquad \boxed{p + q,\; xp + yq,\; x^2 p + y^2 q,\; r}\,.
\end{gather*}

\begin{center}V)\ \gesperrt{$x$ und $y$ zweigliedrig:}\end{center}
\begin{gather*}
\boxed{p,\; xp + ar} \qquad \boxed{p,\; xp,\; r} \\[4pt]
\boxed{p,\; xp + q + ar} \qquad \boxed{p,\; xp + q,\; r} \\[4pt]
\boxed{p,\; xp + cyq + ar \quad {\scriptstyle (c \neq 0)}} \qquad \boxed{p,\; xp + cyq,\; r \quad {\scriptstyle (c \neq 0)}} \\[4pt]
\boxed{p + q,\; xp + yq + ar} \qquad \boxed{p + q,\; xp + yq,\; r}
\end{gather*}

\Folio{210}{Kapitel 11}{lie-III-contents}{\PrintNumber{210}{210}}
\begin{gather*}
\boxed{p,\; q} \qquad \boxed{p,\; q + r} \qquad \boxed{p + r,\; q + r} \qquad \boxed{p,\; q,\; r} \\[4pt]
\boxed{p,\; yq + ar} \qquad \boxed{p + r,\; yq + ar} \qquad \boxed{p,\; yq,\; r} \\[4pt]
\boxed{xp + ar,\; yq + br} \qquad \boxed{xp,\; yq,\; r}\,.
\end{gather*}

\begin{center}VI)\ \gesperrt{$x$ und $y$ eingliedrig:}\end{center}
\begin{gather*}
\boxed{p} \qquad \boxed{p + r} \qquad \boxed{p,\; r} \\[4pt]
\boxed{p + q} \qquad \boxed{p + q + r} \qquad \boxed{p + q,\; r} \\[4pt]
\boxed{p + yq + ar} \qquad \boxed{p + yq,\; r} \\[4pt]
\boxed{xp + ar} \qquad \boxed{xp,\; r} \\[4pt]
\boxed{xp + cyq + ar \quad {\scriptstyle (c \neq 0)}} \qquad \boxed{xp + cyq,\; r \quad {\scriptstyle (c \neq 0)}}\,.
\end{gather*}

\begin{center}VII)\ \gesperrt{$x$ und $y$ nullgliedrig:}\end{center}
\[
\boxed{r}\,.
\]

Invariante Untergruppen von \hyperlink{lie-tg-III-de-Kap-10-Eq-15}{(15)} giebt es augenscheinlich nur sechs, nämlich:
\begin{gather*}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q;\quad p,\; xp,\; x^2 p,\; r;\quad q,\; yq,\; y^2 q,\; r; \\
p,\; xp,\; x^2 p;\quad q,\; yq,\; y^2 q;\quad r
\end{gather*}
von diesen sind zwei in der vorstehenden Tabelle nicht mit aufgeführt, da $x$ und $y$ als gleichberechtigt angesehen werden.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{11}{Die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen.}{Kapitel 11. Die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen.}

Wir behandeln hier die in der Ueberschrift genannte Gruppe ähnlich wie im vorigen Kapitel die Gruppe einer nichtausgearteten Fläche zweiten Grades.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{52}

Die siebengliedrige Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen ist die Gruppe aller projectiven \Folio{211}{Kapitel 11}{lie-III-contents}{\PrintNumber{211}{211}}Transformationen, die einen gewissen Kegelschnitt der unendlich fernen Ebene: $t = 0$ invariant lassen. Wählen wir das Coordinatensystem so, dass dieser Kegelschnitt durch die Gleichungen: $t = 0$, $xy - z^2 = 0$ dargestellt wird, so erhält unsre Gruppe die Form:
\hypertarget{lie-tg-III-de-Kap-11-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
p,\; q,\; r,\; xp + yq + zr \\
2zp + yr,\; xp - yq,\; 2zq + xr,
\end{gathered}\right.
\end{equation}
wofür wir kürzer:
\[
p,\; q,\; r,\; U,\; S_1,\; S_2,\; S_3
\]
schreiben wollen.

Verstehen wir unter: $X_1 f \ldots X_m f$ eine gewisse $m$-gliedrige Untergruppe der Gruppe: $S_1, S_2, S_3, U$, so hat jede Untergruppe $\gamma$ von \hyperlink{lie-tg-III-de-Kap-11-Eq-1}{(1)} die Form:
\[
X_k f + \alpha_k p + \beta_k q + \gamma_k r \range{k = 1 \ldots m},
\]
wozu noch gewisse „freie“ Translationen: $\lambda p + \mu q + \nu r$ hinzutreten können. Da die Gruppe $p, q, r$ aller Translationen allen Transformationen der $G_4$: $S_1, S_2, S_3, U$ gegenüber invariant bleibt, so können wir hier die Gruppe $X_1 f \ldots X_m f$ von vornherein durch eine geeignete Transformation der $G_4$ auf eine Normalform bringen.

Die möglichen Normalformen der Gruppe: $X_1 f \ldots X_m f$ können wir aus \mbox{\hyperlink{lie-tg-III-de-Kap-2}{Kapitel~2}} entnehmen, weil die Gruppe: $S_1, S_2, S_3, U$ mit der dort behandelten Gruppe:
\[
xq,\; \tfrac{1}{2}(yq - xp),\; yp,\; xp + yq
\]
gleichzusammengesetzt ist. Es fragt sich daher nur noch, was für freie Translationen: $\lambda p + \mu q + \nu r$ in der Untergruppe $\gamma$ auftreten können.

Jede infinitesimale Translation ist durch einen gewissen Punkt der unendlich fernen Ebene vollständig bestimmt und jede zweigliedrige Gruppe von Translationen durch eine gewisse Gerade dieser Ebene (s. Abschn. I, S. 559). Da nun die in $\gamma$ vorhandenen freien Translationen eine invariante Untergruppe von $\gamma$ erzeugen, so muss die Figur der unendlich fernen Ebene, durch welche diese Gruppe von Translationen bestimmt ist, bei $\gamma$ und zugleich auch bei der Gruppe: $X_1 f \ldots X_m f$ invariant bleiben. Demnach können zwar in $\gamma$ die Translationen alle frei auftreten oder es können freie Translationen ganz fehlen; es kann aber auch eine einzelne oder es können zwei unabhängige infinitesimale Translationen frei auftreten, jenachdem die Gruppe: $X_1 f \ldots X_m f$ einen Punkt oder eine Gerade der unendlich fernen Ebene invariant lässt. Zwei Punkte und ebenso zwei Gerade der unendlich fernen Ebene sind jedoch dann als gleichberechtigt anzusehen, wenn
\Folio{212}{Kapitel 11}{lie-III-contents}{\PrintNumber{212}{212}}sie durch eine solche Transformation der $G_4$ unter einander vertauscht werden können, bei der die Gruppe $X_1 f \ldots X_m f$ invariant bleibt.

Wir stellen zunächst die verschiedenen Typen von Gruppen: $X_1 f \ldots X_m f$ zusammen (s. \mbox{\hyperlink{lie-tg-III-de-S-26}{S.~26}}) und fügen jedesmal die Translationen hinzu, die in den entsprechenden Gruppen $\gamma$ frei auftreten können.

1) Die Punkte des Kegelschnitts werden dreigliedrig transformirt. Gruppe $X_1 f \ldots X_m f$: $S_1, S_2, S_3$; $S_1, S_2, S_3, U$; freie Translationen: keine oder alle.

2) Die Punkte des Kegelschnitts zweigliedrig. Gruppe $X_1 f \ldots X_m f$: $S_1, S_2 + cU$; $S_1, S_2, U$; freie Translationen: keine: $p$; $p, r$; alle.

3) Die Punkte des Kegelschnitts eingliedrig:

A) Gruppe $X_1 f \ldots X_m f$: $S_1$; $S_1 + U$; $S_1, U$; freie Translationen: keine; $p$; $p, r$; alle.

B) Gruppe $X_1 f \ldots X_m f$: $S_2 + cU$; $S_2, U$; freie Translationen: keine; $p$; $r$; $p, r$; $p, q$; alle.

4) Die Punkte des Kegelschnitts nullgliedrig. Gruppe $X_1 f \ldots X_m f$: entweder blos die identische Transformation oder $U$; freie Translationen: $p$; $r$; $p, r$; $p, q$; alle.

Wir wollen blos die beiden Fälle 1) und 2) vollständig behandeln und dann gleich eine Tabelle aller Untergruppen der Gruppe (1) aufstellen.

Treten \textit{im ersten Falle} die Translationen sämmtlich frei auf, so erhalten wir ausser der Gruppe (1) selbst noch die sechsgliedrige Untergruppe:
\hypertarget{lie-tg-III-de-Kap-11-Eq-2}{}
\begin{equation}\tag{2}
p,\; q,\; r,\; 2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr.
\end{equation}
Treten keine Translationen frei auf, so haben wir eine Gruppe von der Form:
\[
S_i + \alpha_i p + \beta_i q + \gamma_i r \range{i = 1, 2, 3},
\]
wozu noch:
\[
U + \alpha_4 p + \beta_4 q + \gamma_4 r
\]
kommen kann. Ist die Transformation $U + \cdots$ vorhanden, so erhalten wir durch Einführung von $x + \alpha_4$, $y + \beta_4$, $z + \gamma_4$ als neuen $x, y, z$ sofort $U$ selbst und erkennen sodann durch Combination, dass alle übrigen $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ verschwinden, wir finden also die Gruppe:
\hypertarget{lie-tg-III-de-Kap-11-Eq-3}{}
\begin{equation}\tag{3}
2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr.
\end{equation}
Tritt $U + \cdots$ nicht auf, so bringen wir durch Einführung neuer $x, y, z$ die Grössen $\alpha_2,\allowbreak{} \beta_2,\allowbreak{} \alpha_1$ zum Verschwinden, durch Combination von $S_1 + \cdots$, $S_2 + \cdots$ ergiebt sich sodann $\beta_1 = \gamma_1 = \gamma_2 = 0$ und durch Combination von $S_1$ und $S_2$ mit $S_3 + \cdots$ auch noch: $\beta_3 = \alpha_3 = \gamma_3 = 0$. Wir bekommen somit die Gruppe:
\Folio{213}{Kapitel 11}{lie-III-contents}{\PrintNumber{213}{213}}
\hypertarget{lie-tg-III-de-Kap-11-Eq-4}{}
\begin{equation}\tag{4}
2zp + yr,\; xp - yq,\; 2zq + xr.
\end{equation}

\textit{Im zweiten Falle} haben wir zwei Transformationen:
\begin{gather*}
S_1 + \alpha_1 p + \beta_1 q + \gamma_1 r \\
S_2 + cU + \alpha_2 p + \beta_2 q + \gamma_2 r,
\end{gather*}
zu denen noch $U + \cdots$ treten kann, doch brauchen wir auf diesen Fall nicht einzugehen.

a) \textit{Keine freien Translationen.} Neues $y$ und neues $z$ ergeben: $\alpha_1 = \gamma_1 = 0$. Durch Combination erhalten wir ferner die Transformation:
\[
S_1 + \beta_1(c - 1)q - 2\gamma_2 p - \beta_2 r,
\]
also ist $\beta_2 = \gamma_2 = 0$ und auch $\beta_1$ verschwindet, wenn nicht $c$ den Werth $2$ hat. Endlich kann $\alpha_2$ durch Einführung eines neuen $x$ gleich Null gemacht werden, ausgenommen wenn $c = -1$ ist. Hat $c$ den Werth $2$ und ist $\beta_1 \neq 0$, so können wir die betreffende Gruppe:
\[
S_1 + \beta_1 q,\; S_2 + 2U
\]
durch die Substitution:
\[
x_1 = \beta_1^2 \mathbin{.} x,\quad y_1 = y,\quad z_1 = \beta_1 z
\]
auf eine einfachere Form bringen. Ist andrerseits $c = -1$ und $\alpha_2 \neq 0$, so wenden wir die Transformation:
\[
x_1 = -\frac{1}{\alpha_2} x,\quad y_1 = -\alpha_2 y,\quad z_1 = z
\]
an. Beide Transformationen gehören der Gruppe $S_1, S_2, S_3, U$ an und lassen jede einzelne der $\infty^1$ Gruppen: $S_1, S_2 + cU$ invariant.

Damit haben wir die Gruppen:
\hypertarget{lie-tg-III-de-Kap-11-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr \\
&2zp + yr + q,\quad 3xp + yq + 2zr \\
&2zp + yr,\quad\phantom{+ q,}\; 2yq + zr + p,
\end{aligned}\right.
\end{equation}
zu denen noch, wenn eine Transformation: $U + \cdots$ auftritt, diese kommt:
\[
2zp + yr,\; xp - yq,\; xp + yq + zr.
\]

b) \textit{Die Translation $p$ tritt frei auf.} Ein neues $y$ ergiebt $\gamma_1 = 0$, durch Combination findet man, dass $\beta_2$ null ist und dass $\beta_1$ verschwindet, wenn $c \neq 2$. Endlich kann $\gamma_2$ durch Einführung eines neuen $z$ zum Verschwinden gebracht werden, so lange $c \neq 0$. Auf diese Weise ergeben sich die Gruppen:
\hypertarget{lie-tg-III-de-Kap-11-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p \\
&2zp + yr + q,\quad 3xp + yq + 2zr,\; p \\
&2zp + yr,\quad\phantom{+ q,}\; xp - yq + r,\; p,
\end{aligned}\right.
\end{equation}
zu denen noch:
\Folio{214}{Kapitel 11}{lie-III-contents}{\PrintNumber{214}{214}}
\hypertarget{lie-tg-III-de-Kap-11-Eq-7}{}
\begin{equation}\tag{7}
2zp + yr,\; xp - yq,\; xp + yq + zr,\; p
\end{equation}
kommt.

c) \textit{Die Translationen $p, r$ treten frei auf.} Es ergiebt sich $\beta_1 = 0$, solange $c \neq 2$, $\beta_2$ kann null gemacht werden, solange $c \neq 1$, also:
\hypertarget{lie-tg-III-de-Kap-11-Eq-8}{}
\begin{equation}\tag{8}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; r \\
&2zp + yr + q,\quad 3xp + yq + 2zr,\; p,\; r \\
&2zp + yr,\quad\phantom{+ q,}\; 2xp + zr + q,\; p,\; r
\end{aligned}\right.
\end{equation}
und ausserdem:
\hypertarget{lie-tg-III-de-Kap-11-Eq-9}{}
\begin{equation}\tag{9}
2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; r.
\end{equation}

d) \textit{Alle Translationen frei:}
\hypertarget{lie-tg-III-de-Kap-11-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; q,\; r \\
&2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; q,\; r.
\end{aligned}\right.
\end{equation}

So fährt man fort und erhält schliesslich die folgende Tabelle:

\begin{center}
\gesperrt{Die Untergruppen der siebengliedrigen Gruppe:}
\end{center}
\begin{equation}\tag{1}
\boxed{p,\; q,\; r,\; 2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr}
\end{equation}
\begin{center}
\gesperrt{die den unendlich fernen Kegelschnitt:} $t = 0,\; xy - z^2 = 0$ \gesperrt{invariant lässt.}
\end{center}

\begin{center}
I) \gesperrt{Die Punkte des Kegelschnitts werden dreigliedrig transformirt:}
\end{center}
\begin{gather*}
\boxed{2zp + yr,\; xp - yq,\; 2zq + xr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; 2zq + xr} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr}\ .
\end{gather*}

\begin{center}
II) \gesperrt{Die Punkte des Kegelschnitts zweigliedrig:}
\end{center}
\begin{gather*}
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; r} \\[4pt]
\boxed{2zp + yr + q,\; 3xp + yq + 2zr,\; p,\; r}
\end{gather*}
\Folio{215}{Kapitel 11}{lie-III-contents}{\PrintNumber{215}{215}}
\begin{gather*}
\boxed{2zp + yr,\; 2xp + zr + q,\; p,\; r} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p} \\[4pt]
\boxed{2zp + yr + q,\; 3xp + yq + 2zr,\; p} \\[4pt]
\boxed{2zp + yr,\; xp - yq + r,\; p} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; xp + yq + zr,\; p} \\[4pt]
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr} \\[4pt]
\boxed{2zp + yr + q,\; 3xp + yq + 2zr} \\[4pt]
\boxed{2zp + yr,\; 2yq + zr + p} \qquad \boxed{2zp + yr,\; xp - yq,\; xp + yq + zr}\ .
\end{gather*}

\begin{center}
III) \gesperrt{Die Punkte des Kegelschnitts eingliedrig:}\\[4pt]
A) \gesperrt{Ein doppeltzählender Punkt des Kegelschnitts fest:}
\end{center}
\begin{gather*}
\boxed{2zp + yr,\; p,\; q,\; r} \qquad \boxed{2zp + yr + xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; p,\; r} \qquad \boxed{2zp + yr + q,\; p,\; r} \\[4pt]
\boxed{2zp + yr + xp + yq + zr,\; p,\; r} \qquad \boxed{2zp + yr,\; xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{2zp + yr,\; p} \qquad \boxed{2zp + yr + q,\; p} \\[4pt]
\boxed{2zp + yr + xp + yq + zr,\; p} \qquad \boxed{2zp + yr,\; xp + yq + zr,\; p} \\[4pt]
\boxed{2zp + yr} \qquad \boxed{2zp + yr + q} \\[4pt]
\boxed{2zp + yr + xp + yq + zr} \qquad \boxed{2zp + yr,\; xp + yq + zr}\ .
\end{gather*}

\Folio{216}{Kapitel 11}{lie-III-contents}{\PrintNumber{216}{216}}
\begin{center}
B) \gesperrt{Zwei getrennte Punkte des Kegelschnitts fest:}
\end{center}
\begin{gather*}
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p,\; q,\; r} \quad \boxed{xp - yq,\; xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p,\; q} \qquad \boxed{xp - yq + r,\; p,\; q} \\[4pt]
\boxed{xp - yq,\; xp + yq + zr,\; p,\; q} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p,\; r} \qquad \boxed{2xp + zr + q,\; p,\; r} \\[4pt]
\boxed{xp - yq,\; xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p} \qquad \boxed{xp - yq + r,\; p} \\[4pt]
\boxed{2xp + zr + q,\; p} \qquad \boxed{xp - yq,\; xp + yq + zr,\; p} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; r} \qquad \boxed{2xp + zr + q,\; r} \\[4pt]
\boxed{xp - yq,\; xp + yq + zr,\; r} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr} \qquad \boxed{xp - yq + r} \\[4pt]
\boxed{2xp + zr + q} \qquad \boxed{xp - yq,\; xp + yq + zr}\ .
\end{gather*}

\begin{center}
IV) \gesperrt{Die Punkte des Kegelschnitts nullgliedrig:}
\end{center}
\begin{gather*}
\boxed{p,\; q,\; r} \qquad \boxed{p,\; q} \qquad \boxed{p,\; r} \qquad \boxed{p} \qquad \boxed{r} \\[4pt]
\boxed{xp + yq + zr,\; p,\; q,\; r} \quad \boxed{xp + yq + zr,\; p,\; q} \quad \boxed{xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{xp + yq + zr,\; p} \qquad \boxed{xp + yq + zr,\; r} \qquad \boxed{xp + yq + zr}\ .
\end{gather*}

Zu bemerken ist, dass in den Gruppen: III, B, 1, 3, 13, 16 die Parameterwerthe $c$ und $-c$ gleichberechtigt sind, da in der Gruppe: $S_1, S_2, S_3, U$ die Transformation:
\[
x_1 = y,\quad y_1 = x,\quad z_1 = z
\]
enthalten ist. Ferner sei erwähnt, dass die Gruppen I, 1; IV, 1, 6 die einzigen invarianten Untergruppen der Gruppe (1) sind. Da es
\Folio{217}{Kapitel 11}{lie-III-contents}{\PrintNumber{217}{217}}überdies zuweilen wünschenswerth ist, alle Untergruppen von gleicher Parameterzahl beisammen zu haben, so geben wir noch eine Tabelle, in der die Untergruppen nach ihrer Gliederzahl geordnet sind:
\begin{center}
\begin{tabular}{r@{\ }l@{\quad}l}
2 & \textit{Sechsgliedrige:} & I, 1; II, 2. \\
4 & \textit{Fünfgliedrige:} & II, 1, 6; III, A, 3, B, 2. \\
12 & \textit{Viergliedrige:} & I, 3; II, 3, 4, 5, 10; III, A, 1, 2, 7, B, 1, 5, 8; \\
   & & \quad IV, 6. \\
18 & \textit{Dreigliedrige:} & I, 2; II, 7, 8, 9, 14; III, A, 4, 5, 6, 11, B, 3, \\
   & & \quad 4, 6, 7, 12, 15; IV, 1, 7, 8. \\
17 & \textit{Zweigliedrige:} & II, 11, 12, 13; III, A, 8, 9, 10, 15, B, 9, 10, 11, \\
   & & \quad 13, 14, 19; IV, 2, 3, 9, 10. \\
9 & \textit{Eingliedrige:} & III, A, 12, 13, 14, B, 16, 17, 18; IV, 4, 5, 11.
\end{tabular}
\end{center}

Die in der vorstehenden Tabelle zusammengestellten Gruppen repräsentiren lauter verschiedene Typen von Untergruppen der Gruppe (1), es kann aber unter ihnen solche geben, die innerhalb der allgemeinen projectiven Gruppe des Raumes mit einander gleichberechtigt sind. Möglich ist das natürlich nur bei solchen Gruppen, die ausser dem Kegelschnitt: $t = 0$, $xy - z^2 = 0$ noch einen andern Kegelschnitt invariant lassen.

Da eine Translation niemals einen im Endlichen liegenden Kegelschnitt invariant lässt, erkennt man leicht, dass es unter allen den aufgeführten Gruppen nur wenige giebt, bei denen ein nicht in der unendlich fernen Ebene liegender Kegelschnitt invariant bleibt, es sind das nur die Gruppen: II, 11 für $c = 1$, ferner III, A, 12 und endlich III, B, 16 für $c = 0,\allowbreak{} \frac{1}{2},\allowbreak{} 1,\allowbreak{} 2,\allowbreak{} 3$; die Werthe $c = -1,\allowbreak{} -\frac{1}{2},\allowbreak{} -2,\allowbreak{} -3$ brauchen wir hier nicht besonders anzuführen, da sie schon innerhalb der Gruppe (1) dieselben Typen liefern, wie bezüglich: $c = +1,\allowbreak{} +\frac{1}{2},\allowbreak{} +2,\allowbreak{} +3$ (s. oben \mbox{\hyperlink{lie-tg-III-de-S-216}{S.~216}}). Aber auch von diesen Gruppen sind nur die zu $c = \frac{1}{2}$ und zu $c = 3$ gehörigen innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt.

Andrerseits lassen die Gruppen III, A sämmtlich die $\infty^1$ Kegelschnitte:
\[
t = 0,\; xy - z^2 + ay^2 = 0
\]
invariant, die Gruppen III, B ebenso die $\infty^1$ Kegelschnitte:
\[
t = 0,\; xy - az^2 = 0,
\]
die Gruppen IV endlich alle unendlich fernen Kegelschnitte überhaupt. Trotzdem giebt es unter den Gruppen III, A und III, B keine, die innerhalb der allgemeinen projectiven Gruppe mit einer der übrigen gleichberechtigt ist, während allerdings die Gruppen IV, 2, 4, 7, 9
\Folio{218}{Kapitel 11}{lie-III-contents}{\PrintNumber{218}{218}}bezüglich mit den Gruppen IV, 3, 5, 8, 10 durch projective Transformationen ähnlich sind.

Wenn man also die Gruppen IV, 3, 5, 8, 10 weglässt, erhält man im Wesentlichen lauter Gruppen, die auch innerhalb der allgemeinen projectiven Gruppe verschiedene Typen von Untergruppen repräsentiren.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{53}

Bei den bisherigen Untersuchungen über die Gruppe, der dieses Kapitel gewidmet ist, wählten wir das Coordinatensystem so, dass der zur Gruppe gehörige invariante Kegelschnitt reell wurde. Wir erhielten auf diese Weise die Gruppe (1) und hatten den Vortheil, dass die Untergruppen dieser Gruppe in sehr einfachen Formen erschienen. Von jetzt an wollen wir die gewöhnliche Darstellungsweise unsrer Gruppe zu Grunde legen, wir wollen also den invarianten Kegelschnitt mit dem unendlich fernen imaginären Kugelkreis:
\[
t = 0,\; x^2 + y^2 + z^2 = 0
\]
zusammenfallen lassen, so dass die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen die Gestalt:
\hypertarget{lie-tg-III-de-Kap-11-Eq-11}{}
\begin{equation}\tag{11}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr,\; xp + yq + zr
\end{equation}
erhält. Die sechsgliedrige invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-11-Eq-11}{(11)}:
\hypertarget{lie-tg-III-de-Kap-11-Eq-12}{}
\begin{equation}\tag{12}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr
\end{equation}
ist dann nichts andres als die Gruppe aller Euklidischen Bewegungen.

Wir stellen uns zunächst die Aufgabe, alle Flächen zu bestimmen, die bei der Gruppe (11) aller Euklidischen Bewegungen und Aehnlichkeitstransformationen gerade $\infty^4$ verschiedene Lagen annehmen.

Da die Gruppe (11) siebengliedrig ist, so gestattet jede Fläche von der verlangten Beschaffenheit gerade drei unabhängige infinitesimale Transformationen von \hyperlink{lie-tg-III-de-Kap-11-Eq-11}{(11)} (s. Abschn. I, S. 482, Satz 10); diese infinitesimalen Transformationen erzeugen eine dreigliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-11-Eq-11}{(11)}, sie sind überdies projectiv, also ist die Fläche nach \mbox{\hyperlink{lie-tg-III-de-S-196}{S.~196}}, Satz 6 entweder eine Ebene oder die Abwickelbare einer gewundenen Curve dritter Ordnung oder eine Cayleysche Linienfläche oder eine Fläche zweiten Grades oder endlich ein Kegel.

Ebenen giebt es überhaupt blos $\infty^3$ verschiedene, also sind die von vornherein ausgeschlossen. Die Abwickelbare einer gewundenen Curve dritter Ordnung und die Cayleysche Linienfläche gestatten allerdings beide je drei unabhängige infinitesimale projective Transformationen, aber keine der beiden dreigliedrigen Gruppen, die von diesen Transformationen erzeugt werden, lässt einen Kegelschnitt \Folio{219}{Kapitel 11}{lie-III-contents}{\PrintNumber{219}{219}}invariant (s. \mbox{\hyperlink{lie-tg-III-de-S-186}{S.~186}} ff. und \mbox{\hyperlink{lie-tg-III-de-S-195}{S.~195}} f.), also kommen auch diese Flächen nicht in Betracht.

Lässt eine dreigliedrige projective Gruppe $\mathfrak{g}_3$ ausser dem Kugelkreis noch eine nicht ausgeartete Fläche zweiten Grades invariant, so muss sie die Punkte der unendlich fernen Ebene dreigliedrig transformiren, denn die grösste continuirliche Untergruppe von $\mathfrak{g}_3$, bei der alle unendlich fernen Punkte in Ruhe bleiben, lässt zugleich alle Punkte der Fläche und also überhaupt alle Punkte des Raumes invariant und fällt demnach mit der identischen Transformation zusammen. Hieraus folgt, dass unsre dreigliedrige Gruppe auf der unendlich fernen Ebene keine andre Punktfigur in Ruhe lässt, als den Kugelkreis; die Fläche zweiten Grades muss somit die unendlich ferne Ebene gerade im Kugelkreis schneiden, sie muss eine \textit{Kugel} sein. Wirklich gestattet auch jede Kugel gerade $\infty^3$ Transformationen der Gruppe (11), nämlich die $\infty^3$ Rotationen um ihren Mittelpunkt.

Zu bestimmen sind jetzt nur noch die Kegel, die gerade drei unabhängige infinitesimale Transformationen der Gruppe (11) gestatten.

Liegt die Spitze eines solchen Kegels im Endlichen, so nimmt sie bei der Gruppe (11) gerade $\infty^3$ verschiedene Lagen an; da nun der Kegel im Ganzen $\infty^4$ Lagen erhalten soll, so muss seine Schnittcurve auf der unendlich fernen Ebene gerade $\infty^1$ verschiedene Lagen bekommen und demnach von den $\infty^3$ Collineationen der unendlich fernen Ebene, die den Kugelkreis invariant lassen, genau $\infty^2$ gestatten. Die einzigen Curven von dieser Beschaffenheit sind aber die Tangenten des Kugelkreises, denn bei jeder zweigliedrigen projectiven Gruppe der Ebene, die einen Kegelschnitt invariant lässt, bleibt ausser dem Kegelschnitt nur noch eine Tangente des Kegelschnitts und sonst keine Curve der Ebene invariant. Demnach ist unser Kegel kein wirklicher, sondern ein ausgearteter Kegel.

Nehmen wir daher an, dass die Spitze unsers Kegels auf der unendlich fernen Ebene liegt und zwar zunächst ausserhalb des Kugelkreises in dem Punkte $P$. Dieser Punkt nimmt bei der Gruppe (11) $\infty^2$ verschiedene Lagen an, halten wir daher $P$ fest, so muss der Kegel selbst noch $\infty^2$ verschiedene Lagen annehmen können. Nun enthält die Gruppe (11) im Ganzen $\infty^5$ Transformationen, die $P$ invariant lassen, unter diesen giebt es aber wieder $\infty^1$, die überhaupt alle Geraden durch $P$ stehen lassen, nämlich die $\infty^1$ Translationen, die nach $P$ gerichtet sind. Bei festgehaltnem $P$ werden demnach die $\infty^2$ Geraden durch $P$ blos durch eine viergliedrige Gruppe $g_4$ transformirt, die ausser der Ebene des Kugelkreises auch noch die beiden Tangenten von $P$ an den Kugelkreis in Ruhe lässt. Es fragt sich
\Folio{220}{Kapitel 11}{lie-III-contents}{\PrintNumber{220}{220}}daher: giebt es einen Kegel mit $P$ als Spitze, der bei der Gruppe $g_4$ gerade $\infty^2$ verschiedene Lagen annimmt oder, was auf dasselbe hinauskommt, gerade $\infty^2$ Transformationen von $g_4$ gestattet? Um diese Frage zu beantworten, kleiden wir sie anders ein. Die $\infty^2$ Geraden durch $P$ bilden nämlich ein ebenes Bündel, das bei $g_4$ projectiv transformirt wird; ersetzen wir die Geraden dieses Bündels durch die Punkte einer Ebene, so geht die unendlich ferne Ebene in eine Gerade über und die beiden Tangenten von $P$ aus an den Kugelkreis verwandeln sich in zwei Punkte dieser Geraden. Unsre Frage ist demnach gleichbedeutend mit der folgenden: welche Curve der Ebene gestattet $\infty^2$ projective Transformationen, bei denen eine Gerade mit zwei darauf liegenden Punkten invariant bleibt? Die einzige Curve von dieser Beschaffenheit ist offenbar die Gerade, also besteht jeder Kegel von der oben verlangten Beschaffenheit blos aus einer Ebene durch $P$, das heisst, er ist wieder kein wirklicher Kegel.

Endlich möge die Spitze $S$ unsers Kegels auf dem Kugelkreise selbst gelegen sein.

Hält man die Spitze $S$ fest, so muss der Kegel selbst noch $\infty^3$ verschiedene Lagen annehmen. In der Gruppe (11) giebt es aber $\infty^6$ verschiedene Transformationen, die $S$ in Ruhe lassen, und unter diesen sind wieder genau $\infty^1$, die alle Geraden durch $S$ stehen lassen, also werden bei festgehaltenem $S$ die $\infty^2$ Geraden durch $S$ durch eine fünfgliedrige Gruppe $g_5$ transformirt, die ausser $S$ selbst noch die unendlich ferne Ebene und die Tangente des Kugelkreises im Punkte $S$ invariant lässt. Giebt es nun in dem Geradenbündel durch $S$ einen wirklichen Kegel, der bei $g_5$ gerade $\infty^3$ verschiedene Lagen annimmt und also $\infty^2$ Transformationen der $g_5$ zulässt? Wir kleiden diese Frage wieder anders ein, indem wir das Geradenbündel, dessen Träger $S$ ist, durch die Punkte einer Ebene ersetzen. Die Frage lautet dann so: giebt es eine krumme Curve der Ebene, die $\infty^2$ Collineationen gestattet, bei denen ausserdem noch eine Gerade und ein darauf liegender Punkt ihre Lage behalten? Die einzige krumme Curve von dieser Beschaffenheit ist offenbar ein Kegelschnitt, der die betreffende Gerade in dem betreffenden Punkte berührt. Also ist der einzige Kegel von der verlangten Beschaffenheit ein nicht ausgearteter Kegel zweiten Grades, dessen Spitze auf dem Kugelkreise liegt, während er die unendlich ferne Ebene längs der zu seiner Spitze gehörigen Tangente des Kugelkreises berührt.

Damit ist der folgende Satz gewonnen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{11}{1} \textit{Die einzigen Flächen, die bei der siebengliedrigen Gruppe:}
\begin{equation}\tag{11}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr,\; xp + yq + zr
\end{equation}
\Folio{221}{Kapitel 11}{lie-III-contents}{\PrintNumber{221}{221}}\textit{der Euklidischen Bewegungen und der Aehnlichkeitstransformationen gerade $\infty^4$ verschiedene Lagen annehmen, sind erstens die Kugeln und zweitens alle die nicht ausgearteten Kegel zweiten Grades, die einen Punkt des Kugelkreises zur Spitze haben und die ausserdem die unendlich ferne Ebene längs der zu dem betreffenden Punkt gehörigen Kugelkreistangente berühren.}

Die Kugeln sind also die einzigen \textit{reellen} Flächen, die bei der Gruppe (11) gerade $\infty^4$ verschiedene Lagen annehmen.

Nunmehr suchen wir ebenso alle Curven, die bei der Gruppe (11) gerade $\infty^4$ verschiedene Lagen annehmen.

Jede solche Curve ist nach \mbox{\hyperlink{lie-tg-III-de-Par-46}{§~46}} entweder eben oder eine gewundene Curve dritter Ordnung, denn sie gestattet gerade $\infty^3$ verschiedene Transformationen der Gruppe (11). Diese $\infty^3$ Transformationen bilden eine Gruppe $\gamma_3$, die auf der unendlich fernen Ebene ausser dem Kugelkreis sicher noch eine andre Punktfigur invariant lässt, die also die Punkte der unendlich fernen Ebene sicher nicht dreigliedrig transformirt. Hieraus folgt, dass $\gamma_3$ mindestens eine infinitesimale Transformation enthält, bei der alle Punkte der unendlich fernen Ebene in Ruhe bleiben. Nun aber haben alle infinitesimalen Transformationen dieser Art, die in der Gruppe (11) enthalten sind, die Form:
\[
a_1 p + a_2 q + a_3 r + a_4 (xp + yq + zr)
\]
und ihre Bahncurven sind, wie man sich leicht überzeugt, sämmtlich gerade Linien, also können die in Rede stehenden Curven, wenn sie im Endlichen liegen, nur gerade Linien sein, im Unendlichen können sie aber nicht liegen, da jede Curve der unendlich fernen Ebene bei der Gruppe (11) blos $\infty^3$ verschiedene Lagen annimmt. In der That gestattet jede Gerade von allgemeiner Lage $\infty^3$ Transformationen der Gruppe (11), schneidet sie den Kugelkreis, so gestattet sie deren sogar $\infty^4$. Also:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{11}{2} \textit{Die geraden Linien sind die einzigen Curven des Raumes, die bei der siebengliedrigen Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen genau $\infty^4$ verschiedene Lagen annehmen.}

Verbindet man diesen Satz mit dem \mbox{\hyperlink{lie-tg-III-de-Kap-11-Satz-1}{Satze~1}}, so erkennt man, dass die Plückersche Liniengeometrie und die neuere Kugelgeometrie unter allen möglichen Versinnlichungen eines vierfach ausgedehnten Raumes eine ausgezeichnete Stellung einnehmen. Allerdings liesse sich auch auf die $\infty^4$ Kegel, die in dem \mbox{\hyperlink{lie-tg-III-de-Kap-11-Satz-1}{Satze~1}} vorkommen, eine Geometrie gründen, aber diese wäre imaginär und kann daher nicht in Betracht kommen.

\Folio{222}{Kapitel 11}{lie-III-contents}{\PrintNumber{222}{222}}
Jetzt wollen wir alle Curven bestimmen, die bei der sechsgliedrigen Gruppe:
\begin{equation}\tag{12}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr
\end{equation}
der Euklidischen Bewegungen gerade $\infty^4$ verschiedene Lagen annehmen.

Jede Curve dieser Art gestattet $\infty^2$ Transformationen der Gruppe (12), ist sie daher keine Gerade, so muss sie entweder eine gewundene Curve dritter Ordnung oder eine ebene krumme Curve sein.

Eine gewundene Curve dritter Ordnung kann sicher nicht mehr als $\infty^2$ Bewegungen gestatten. Andrerseits haben wir gesehen, dass es nur eine Art von zweigliedrigen projectiven Gruppen giebt, die eine Curve dritter Ordnung invariant lassen. Jede solche Gruppe (s. \mbox{\hyperlink{lie-tg-III-de-S-189}{S.~189}}) hielt einen Punkt der Curve fest und ausserdem in der zu diesem Punkt gehörigen Schmiegungsebene einen nicht ausgearteten Kegelschnitt, der auf der abwickelbaren Fläche der Curve lag. Verlegen wir daher den betreffenden Kegelschnitt in den Kugelkreis, so erhalten wir die allgemeinste gewundene Curve dritter Ordnung, die $\infty^2$ Bewegungen gestattet, sie ist dadurch gekennzeichnet, dass ihre Abwickelbare den Kugelkreis enthält. Jede solche Curve nimmt offenbar bei der Gruppe (12) $\infty^4$ verschiedene Lagen an, auch überzeugt man sich leicht, dass es im Ganzen nur $\infty^4$ derartige Curven giebt.

Soll eine ebene krumme Curve bei der Gruppe der Bewegungen $\infty^4$ verschiedene Lagen annehmen, so darf sie nicht in der unendlich fernen Ebene liegen, denn dann würde sie ja bei allen Translationen invariant bleiben und blos $\infty^3$ verschiedene Lagen annehmen. Die zweigliedrige Gruppe $g_2$ von Bewegungen, bei der unsre Curve invariant bleibt, lässt daher ausser der unendlich fernen Ebene noch eine andere Ebene $E$ invariant, in der die invariante Curve liegt. Ferner ist sicher, dass $g_2$ sowohl die Punkte der unendlich fernen Ebene als die von $E$ zweigliedrig transformirt, denn die grösste continuirliche Untergruppe von $g_2$, die alle Punkte einer dieser beiden Ebenen in Ruhe lässt, hält in der andern Ebene alle Tangenten an die darin liegende Curve fest und somit alle Punkte auch dieser Ebene und überhaupt alle Punkte des Raumes, sie fällt demnach mit der identischen Transformation zusammen. Da bei $g_2$ auch die Punkte von $E$ zweigliedrig transformirt werden, so ist die in $E$ liegende invariante Curve ein nicht ausgearteter Kegelschnitt. Auf diesem Kegelschnitt kann ebenso wie auf dem Kugelkreis nur ein Punkt invariant bleiben, folglich muss der Kegelschnitt den Kugelkreis berühren. Hieraus ergiebt sich endlich, dass die gemeinsame Abwickelbare beider Kegelschnitte, die natürlich auch bei der $g_2$ invariant bleibt, ein Kegel zweiten Grades ist, dessen Spitze im Endlichen liegt. Damit stossen
\Folio{223}{Kapitel 11}{lie-III-contents}{\PrintNumber{223}{223}}wir aber auf einen Widerspruch, denn unsre $g_2$ müsste offenbar aus $\infty^2$ Rotationen um die Kegelspitze bestehen, sie liesse daher auch die $\infty^1$ Kugeln um die Kegelspitze invariant und diese Kugeln würden die Ebene $E$ in $\infty^1$ invarianten Kegelschnitten schneiden; die Punkte von $E$ würden also im Widerspruch mit dem oben Gezeigten bei $g_2$ blos eingliedrig transformirt.

Demnach giebt es keine ebene krumme Curve, die bei der Gruppe aller Bewegungen $\infty^4$ verschiedene Lagen annimmt, und wir haben den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{11}{3} \textit{Die $\infty^4$ Geraden und die $\infty^4$ gewundenen Curven dritter Ordnung, deren abwickelbare Flächen den Kugelkreis enthalten, sind die einzigen Curven des Raumes, die bei der Gruppe aller Euklidischen Bewegungen genau $\infty^4$ verschiedene Lagen annehmen.}

Durch das Vorstehende sind wir in den Stand gesetzt, überhaupt alle Schaaren von $\infty^4$ Curven anzugeben, die bei der Gruppe aller Euklidischen Bewegungen invariant bleiben. Jede Curve einer solchen Schaar gestattet nämlich mindestens $\infty^2$ Bewegungen, die Schaar besteht daher entweder aus den $\infty^4$ Geraden, oder aus den $\infty^4$ in \mbox{\hyperlink{lie-tg-III-de-Kap-11-Satz-3}{Satz~3}} bezeichneten Curven dritter Ordnung oder endlich sie besteht aus $\infty^4$ ebenen Curven, die alle in der unendlich fernen Ebene liegen. Es wäre leicht, auch diese letzten Curvenschaaren genauer zu bestimmen, doch wollen wir uns dabei nicht aufhalten und nur noch eine Bemerkung hinzufügen.

Die Schaar der $\infty^4$ Geraden wird nämlich in den rechtwinkligen Coordinaten $x, y, z$ durch die zwei gewöhnlichen Differentialgleichungen zweiter Ordnung:
\[
\frac{d^2 y}{dx^2} = 0, \quad \frac{d^2 z}{dx^2} = 0
\]
definirt. Die Schaar der $\infty^4$ Curven dritter Ordnung dagegen, von denen in \mbox{\hyperlink{lie-tg-III-de-Kap-11-Satz-3}{Satz~3}} die Rede ist, genügt einer Differentialgleichung erster Ordnung, denn alle Tangenten dieser Curven treffen den Kugelkreis; die betreffende Differentialgleichung lautet:
\[
1 + \left(\frac{dy}{dx}\right)^2 + \left(\frac{dz}{dx}\right)^2 = 0.
\]
Endlich genügt jede andre Schaar von $\infty^4$ Curven, die bei der Gruppe der Bewegungen invariant bleibt, der endlichen Gleichung:
\[
t = 0,
\]
da sie aus lauter Curven der unendlich fernen Ebene: $t = 0$ besteht. Hieraus ergiebt sich der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{11}{4} \textit{Bleibt ein System von zwei gewöhnlichen Differentialgleichungen zweiter Ordnung von der Form:}
\Folio{224}{Kapitel 12}{lie-III-contents}{\PrintNumber{224}{224}}
\begin{align*}
\frac{d^2 y}{dx^2} &= \alpha\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right) \\
\frac{d^2 z}{dx^2} &= \beta\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right)
\end{align*}
\textit{bei der Gruppe aller Euklidischen Bewegungen invariant, so hat es die Form:}
\[
\frac{d^2 y}{dx^2} = 0, \quad \frac{d^2 z}{dx^2} = 0
\]
\textit{und seine Integralcurven sind die $\infty^4$ Geraden des Raumes.}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{12}{Die primitiven projectiven Gruppen des gewöhnlichen Raumes.}{Kapitel 12. Die primitiven projectiven Gruppen des gewöhnlichen Raumes.}

Um die in der Ueberschrift genannten Gruppen zu bestimmen, gehen wir davon aus, dass wir in \mbox{\hyperlink{lie-tg-III-de-Kap-7}{Kap.~7}} bereits alle Typen von primitiven Gruppen des Raumes aufgestellt haben. Durch Benutzung der in Kapitel~\hyperlink{lie-tg-III-de-Kap-9}{9}---\hyperlink{lie-tg-III-de-Kap-11}{11} gewonnenen Ergebnisse werden wir ohne Schwierigkeit dazu gelangen, auch alle Typen von primitiven projectiven Gruppen des Raumes zu ermitteln. In einem zweiten Paragraphen werden wir dann noch zwei besondere Kategorien von primitiven projectiven Gruppen des Raumes für sich betrachten und eine neue, direktere Methode zur Bestimmung der betreffenden Gruppen entwickeln.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{54}

Jede primitive projective Gruppe des Raumes ist nothwendig mit einer der acht primitiven Gruppen ähnlich, die in dem \mbox{\hyperlink{lie-tg-III-de-Thm-9}{Theoreme~9}} auf \mbox{\hyperlink{lie-tg-III-de-S-139}{S.~139}} zusammengestellt sind. Wollen wir daher alle primitiven projectiven Gruppen finden, so müssen wir diese acht Gruppen der Reihe nach durchgehen und für jede einzelne unter ihnen feststellen, ob sie mit einer projectiven Gruppe ähnlich ist. Tritt dieser Fall ein, so müssen wir noch untersuchen, ob die betreffende Gruppe mit mehreren projectiven Gruppen ähnlich sein kann, die innerhalb der allgemeinen projectiven Gruppe des Raumes nicht mit einander gleichberechtigt sind.

Aber, wie entscheidet man denn, ob eine beliebige vorgelegte Gruppe des Raumes mit einer projectiven Gruppe ähnlich ist?

Eine jede projective Gruppe ist als solche daran kenntlich, dass sie die Schaar aller $\infty^4$ Geraden invariant lässt, oder, was auf dasselbe hinauskommt, das System der beiden gewöhnlichen Differentialgleichungen zweiter Ordnung:
\Folio{225}{Kapitel 12}{lie-III-contents}{\PrintNumber{225}{225}}\[
\frac{d^2 y}{dx^2} = 0, \quad \frac{d^2 z}{dx^2} = 0,
\]
wofür wir kürzer: $y'' = 0$, $z'' = 0$ schreiben wollen. Soll daher eine beliebige Gruppe $G$ des Raumes mit einer projectiven Gruppe ähnlich sein, so muss sie erstens mindestens ein System von Differentialgleichungen zweiter Ordnung von der Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-1}{}
\begin{equation}\tag{1}
y'' = \alpha(x, y, z, y', z'), \quad z'' = \beta(x, y, z, y', z')
\end{equation}
invariant lassen und es muss zweitens unter den bei $G$ invarianten Systemen von der Form (1) mindestens eines geben, das durch Einführung neuer Veränderlicher $x, y, z$ die Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-2}{}
\begin{equation}\tag{2}
y'' = 0, \quad z'' = 0
\end{equation}
erhalten kann. Diese Bedingungen sind offenbar nothwendig und hinreichend.

Gehen wir jetzt die acht primitiven Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-139}{S.~139}} f. der Reihe nach durch.

Fünf von diesen Gruppen können wir mit einem Schlage erledigen, nämlich die allgemeine projective, die allgemeine lineare, die specielle lineare, die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen und endlich die Gruppe der Euklidischen Bewegungen selbst. Alle diese Gruppen liegen bereits in projectiver Form vor und enthalten die Gruppe der Euklidischen Bewegungen. Da wir von dieser letzteren Gruppe gezeigt haben (s. \mbox{\hyperlink{lie-tg-III-de-S-223}{S.~223}} f.), dass sie ausser dem Systeme: $y'' = z'' = 0$ kein andres System Differentialgleichungen von der Form (1) invariant lässt, so ergiebt sich, dass jede Transformation, die eine der genannten Gruppen wieder in eine projective Gruppe überführt, selbst projectiv sein muss, dass also jede projective Gruppe, die mit einer der genannten Gruppen ähnlich ist, innerhalb der allgemeinen projectiven Gruppe selbst mit ihr gleichberechtigt ist.

Auch die zehngliedrige conforme Gruppe macht keine Schwierigkeiten; sie umfasst nämlich ebenfalls die Gruppe der Euklidischen Bewegungen und da sie überdies gewisse nicht projective infinitesimale Transformationen enthält, so lässt sie nicht einmal das System \hyperlink{lie-tg-III-de-Kap-12-Eq-2}{(2)} invariant. Es giebt demnach überhaupt kein System von der Form (1), das bei der conformen Gruppe invariant bleibt, das heisst: diese Gruppe ist überhaupt mit keiner projectiven Gruppe ähnlich.

Die sechsgliedrige Gruppe einer nicht ausgearteten Fläche zweiten Grades ist schon projectiv, sie lässt überdies nach \mbox{\hyperlink{lie-tg-III-de-S-207}{S.~207}}, Satz 2 keine andre Schaar von $\infty^4$ Curven des Raumes invariant, als die Schaar der $\infty^4$ Geraden. Hieraus folgt, dass diese Gruppe mit einer
\Folio{226}{Kapitel 12}{lie-III-contents}{\PrintNumber{226}{226}}projectiven Gruppe stets nur durch eine projective Transformation ähnlich sein kann.

Nunmehr haben wir nur noch die zehngliedrige projective Gruppe eines linearen Complexes zu untersuchen.

Was für Schaaren von $\infty^4$ Curven bleiben bei dieser Gruppe, die wir kurz $G_{10}$ nennen wollen, invariant? Jede Curve einer solchen Schaar gestattet mindestens sechs unabhängige infinitesimale projective Transformationen, sie ist daher nach \mbox{\hyperlink{lie-tg-III-de-Par-46}{§~46}} entweder eine Gerade oder ein nicht ausgearteter Kegelschnitt. Da die Schaar aller Geraden sowieso bei der Gruppe invariant bleibt, handelt es sich also nur darum, ob eine invariante Schaar von $\infty^4$ Kegelschnitten auftreten kann.

Nehmen wir an, dass es eine solche Schaar giebt. Halten wir dann einen beliebigen Kegelschnitt der Schaar fest, so bleibt gleichzeitig der Pol seiner Ebene in Bezug auf den linearen Complex in Ruhe, da aber der Kegelschnitt mindestens $\infty^6$ Transformationen unsrer $G_{10}$ zulässt, so muss dieser Pol auf dem Kegelschnitt liegen und es ergiebt sich zugleich, dass der Kegelschnitt blos $\infty^6$ Transformationen der $G_{10}$ zulässt, die natürlich eine sechsgliedrige projective $G_6$ bilden. Denken wir uns nun durch alle Punkte des Kegelschnitts die zugehörigen Complexebenen gelegt, die alle durch den Pol der Kegelschnittebene gehen, so erhalten wir $\infty^1$ Ebenen, die einen nicht ausgearteten Kegel zweiten Grades umhüllen. Auch dieser Kegel muss nothwendig bei der $G_6$ invariant bleiben. Nun aber gestattet schon die Figur, die aus einem Kegelschnitt und einem Punkte darauf besteht, blos $\infty^6$ projective Transformationen des Raumes und diese $\infty^6$ Transformationen lassen keinen Kegel zweiten Grades invariant, also kommen wir auf einen Widerspruch, das heisst: es giebt gar keine Schaar von $\infty^4$ Kegelschnitten, die bei unsrer $G_{10}$ invariant bleibt.

Demnach lässt die zehngliedrige projective Gruppe eines linearen Complexes nur eine einzige Schaar von $\infty^4$ Curven invariant, nämlich die der $\infty^4$ Geraden, es ist also auch das System: $y'' = 0$, $z'' = 0$ das einzige bei der Gruppe invariante System Differentialgleichungen von der Form (1). Damit ist bewiesen, dass auch diese Gruppe mit einer projectiven Gruppe nur durch eine projective Transformation ähnlich sein kann.

Die Bestimmung aller primitiven projectiven Gruppen ist hiermit vollendet und wir können das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{11} \gesperrt{\textit{Es giebt im dreifach ausgedehnten Raume nur sieben verschiedene Typen von primitiven projectiven Gruppen; Repräsentanten dieser sieben Typen sind die nachstehenden sieben Gruppen:}}

\Folio{227}{Kapitel 12}{lie-III-contents}{\PrintNumber{227}{227}}
1) \gesperrt{\textit{die fünfzehngliedrige allgemeine projective Gruppe selbst}} (s. \mbox{\hyperlink{lie-tg-III-de-S-124}{S.~124}}, [1]),

2) \gesperrt{\textit{die zwölfgliedrige allgemeine lineare Gruppe}} (s. \mbox{\hyperlink{lie-tg-III-de-S-124}{S.~124}}, [2]),

3) \gesperrt{\textit{die elfgliedrige specielle lineare Gruppe}} (s. \mbox{\hyperlink{lie-tg-III-de-S-124}{S.~124}}, [3]),

4) \gesperrt{\textit{die siebengliedrige Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen}} (s. \mbox{\hyperlink{lie-tg-III-de-S-132}{S.~132}}, [6]),

5) \gesperrt{\textit{die sechsgliedrige Gruppe der Euklidischen Bewegungen}} (s. \mbox{\hyperlink{lie-tg-III-de-S-132}{S.~132}}, [5]),

6) \gesperrt{\textit{die sechsgliedrige projective Gruppe einer nicht ausgearteten Fläche zweiten Grades}} (s. \mbox{\hyperlink{lie-tg-III-de-S-134}{S.~134}}, [7]),

7) \gesperrt{\textit{die zehngliedrige projective Gruppe eines nicht ausgearteten linearen Complexes}} (s. \mbox{\hyperlink{lie-tg-III-de-S-125}{S.~125}}, [4]).

\gesperrt{\textit{Jede primitive projective Gruppe des Raumes ist mit einer dieser sieben Gruppen durch eine projective Gruppe ähnlich und kann überdies durch eine nicht projective Transformation niemals wieder in eine projective Gruppe übergeführt werden.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{55}

Wir entwickeln jetzt die in der Einleitung des Kapitels angekündigte zweite Methode zur Bestimmung gewisser primitiver projectiver Gruppen des Raumes.

Ist $G$ eine primitive projective Gruppe des Raumes und ist $g$ die grösste Untergruppe von $G$, bei der ein Punkt $P$ von allgemeiner Lage invariant bleibt, so kann $g$ die $\infty^2$ Richtungen durch den Punkt $P$ nur auf drei verschiedene Weisen transformiren, nämlich entweder in allgemeinster Weise, oder so, dass ein ebenes Büschel von $\infty^1$ Richtungen seine Lage behält, oder endlich so, dass ein nicht ausgearteter Kegel zweiten Grades von Richtungen invariant bleibt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-123}{S.~123}} f.). Sehen wir von dem ersten Falle ab, der nur auf die allgemeine projective, die allgemeine lineare und die specielle lineare Gruppe führt, so bleiben nur zwei Möglichkeiten übrig, entweder nämlich lässt $G$ eine Pfaffsche Gleichung:
\hypertarget{lie-tg-III-de-Kap-12-Eq-3}{}
\begin{equation}\tag{3}
\alpha(x, y, z) dx + \beta(x, y, z) dy + \gamma(x, y, z) dz = 0
\end{equation}
invariant, die natürlich nicht integrabel sein darf, oder eine Gleichung zweiten Grades von der Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-4}{}
\begin{equation}\tag{4}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\,dy + 2\alpha_{23} dy\,dz + 2\alpha_{31} dz\,dx = 0
\end{equation}
mit nicht verschwindender Determinante. Diese beiden Fälle wollen wir jetzt nach einer neuen Methode behandeln und die primitiven projectiven Gruppen bestimmen, die unter sie gehören.

\Folio{228}{Kapitel 12}{lie-III-contents}{\PrintNumber{228}{228}}
Zunächst sei $G$ eine primitive projective Gruppe, bei der die nicht integrable Pfaffsche Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-3}{(3)} invariant bleibt.

Wir betrachten $x, y, z$ als Functionen einer Hülfsveränderlichen $t$, die bei der gesuchten Gruppe $G$ gar nicht transformirt wird, und setzen:
\[
\frac{dx}{dt} = x', \quad \frac{d^2 x}{dt^2} = x'', \quad \frac{dy}{dt} = y', \ldots,
\]
dann ist:
\hypertarget{lie-tg-III-de-Kap-12-Eq-5}{}
\begin{equation}\tag{5}
\alpha(x, y, z) x' + \beta(x, y, z) y' + \gamma(x, y, z) z' = 0
\end{equation}
eine gewöhnliche Differentialgleichung erster Ordnung, die bei $G$ invariant bleibt. Ausserdem lässt $G$ noch als projective Gruppe ein System von zwei Differentialgleichungen zweiter Ordnung invariant, nämlich:
\hypertarget{lie-tg-III-de-Kap-12-Eq-6}{}
\begin{equation}\tag{6}
x' : y' : z' = x'' : y'' : z'',
\end{equation}
denn durch dieses wird offenbar die Schaar der $\infty^4$ Geraden des Raumes definirt.

Differentiiren wir (5) nach $t$, so muss die erhaltene Gleichung mit \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} zusammen ein bei $G$ invariantes System bilden; auch wenn wir zu diesem System noch die Gleichungen \hyperlink{lie-tg-III-de-Kap-12-Eq-6}{(6)} hinzunehmen, müssen wir ein invariantes System erhalten. Demnach stellen die vier Gleichungen \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)}, (6) und:
\hypertarget{lie-tg-III-de-Kap-12-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
\alpha_x x'^2 + \beta_y y'^2 + \gamma_z z'^2 + (\alpha_y + \beta_x) x' y' + (\beta_z + \gamma_y) y' z' + {} \\
{} + (\gamma_x + \alpha_z) z' x' = 0
\end{gathered}\right.
\end{equation}
ein bei $G$ invariantes Gleichungensystem dar. Es ist nun klar, dass die in diesem Systeme enthaltenen Gleichungen erster Ordnung, nämlich (5) und (7), für sich ebenfalls ein bei $G$ invariantes Gleichungensystem bilden müssen, da aber $G$ primitiv sein soll, so kann dieses Gleichungensystem: (5) und (7) nicht aus zwei unabhängigen Gleichungen bestehen, es würde ja sonst eine bei $G$ invariante Zerlegung des Raumes $x, y, z$ in $\infty^2$ Curven bestimmen. Demnach muss die Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-7}{(7)} eine Folge von \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} sein, oder, wie wir es auch ausdrücken können: die Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} in den sechs Veränderlichen: $x, y, z, x', y', z'$ muss die infinitesimale Transformation:
\[
Wf = x' \frac{\partial f}{\partial x} + y' \frac{\partial f}{\partial y} + z' \frac{\partial f}{\partial z}
\]
gestatten.

Mit Berücksichtigung von Abschn. I, Theor. 15, S.~117 ergiebt sich jetzt, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} auf die Form einer Relation zwischen den Lösungen der Differentialgleichung: $Wf = 0$ gebracht werden kann. Wählen wir daher, um möglichste Symmetrie zu erreichen, unter den Lösungen von $Wf = 0$ die folgenden sechs aus:
\Folio{229}{Kapitel 12}{lie-III-contents}{\PrintNumber{229}{229}}
\hypertarget{lie-tg-III-de-Kap-12-Eq-8}{}
\begin{equation}\tag{8}
x',\; y',\; z', \quad yz' - zy' = u, \quad zx' - xz' = v, \quad xy' - yx' = w,
\end{equation}
zwischen denen die Relation:
\hypertarget{lie-tg-III-de-Kap-12-Eq-9}{}
\begin{equation}\tag{9}
x' u + y' v + z' w = 0
\end{equation}
besteht, so können wir die Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} durch ein System zweier Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-10}{}
\begin{equation}\tag{10}
\Omega(x', y', z', u, v, w) = 0, \quad x' u + y' v + z' w = 0
\end{equation}
ersetzen. Da überdies die Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} auch noch die infinitesimale Transformation:
\[
x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} + z' \frac{\partial f}{\partial z'}
\]
gestattet, so muss das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-12-Eq-10}{(10)} seinerseits die infinitesimale Transformation:
\[
x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} + z' \frac{\partial f}{\partial z'} + u \frac{\partial f}{\partial u} + v \frac{\partial f}{\partial v} + w \frac{\partial f}{\partial w}
\]
gestatten, wir können daher annehmen, dass $\Omega$ eine homogene Function seiner Argumente ist.

Augenscheinlich sind die sechs Veränderlichen: $x', y', z', u, v, w$, zwischen denen die Relation \hyperlink{lie-tg-III-de-Kap-12-Eq-9}{(9)} besteht, nichts anderes als die homogenen Coordinaten der Geraden des Raumes $x, y, z$; das mit der Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} äquivalente Gleichungensystem \hyperlink{lie-tg-III-de-Kap-12-Eq-10}{(10)} stellt demnach eine Schaar von $\infty^3$ Geraden dar, einen sogenannten Liniencomplex. Dieser Complex bleibt selbstverständlich bei unsrer projectiven Gruppe $G$ invariant.

Aus der Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-5}{(5)} ergiebt sich, dass durch jeden Punkt $x, y, z$ von allgemeiner Lage $\infty^1$ Complexgerade gehen und dass diese $\infty^1$ Geraden ein ebenes Büschel bilden. Sind nun $P_1$ und $P_2$ irgend zwei Punkte von allgemeiner Lage, so schneiden sich die Ebenen der zugehörigen Büschel von Complexgeraden in einer Geraden $\gamma$, die zu der Geraden $P_1 P_2$ sicher windschief ist; unserm Complex gehören dann augenscheinlich überhaupt alle die $\infty^2$ Geraden an, von denen die beiden Geraden $P_1 P_2$ und $\gamma$ getroffen werden. Ist ferner $\mathfrak{g}$ irgend eine der übrigen Complexgeraden, also eine, die $P_1 P_2$ und $\gamma$ jedenfalls nicht beide trifft, so kann man zunächst für jeden Punkt von $\mathfrak{g}$, sodann aber überhaupt für jeden Punkt des Raumes $x, y, z$ das zugehörige ebene Büschel von Complexgeraden finden; wir brauchen das wohl nicht näher auszuführen. Durch die ausgewählten Complexgeraden ist somit unser Complex vollständig bestimmt und zwar ist er, wie seine Construction zeigt, ein linearer Complex; das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-12-Eq-10}{(10)}, durch das er dargestellt wird, kann daher auf die Form:
\Folio{230}{Kapitel 12}{lie-III-contents}{\PrintNumber{230}{230}}
\hypertarget{lie-tg-III-de-Kap-12-Eq-11}{}
\begin{equation}\tag{11}
\left\{\begin{gathered}
a_1 x' + a_2 y' + a_3 z' + b_1 u + b_2 v + b_3 w = 0 \\
x' u + y' v + z' w = 0
\end{gathered}\right.
\end{equation}
gebracht werden, wo die $a$ und $b$ Constanten sind.

Schliesslich ist noch zu bemerken, dass unser linearer Complex (11) nicht ausgeartet sein darf, er darf also nicht aus allen $\infty^3$ Geraden bestehen, die eine feste Gerade schneiden. Träte nämlich dieser Fall ein, so würden die $\infty^1$ Ebenen durch die feste Gerade sämmtlich Integralflächen der Pfaffschen Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-3}{(3)} sein, diese Gleichung wäre also gegen unsre Voraussetzung integrabel. Dass der Complex (11) nicht ausgeartet sein darf, kommt analytisch darauf hinaus, dass der Ausdruck: $a_1 b_1 + a_2 b_2 + a_3 b_3$ von Null verschieden sein muss.

Hiermit ist bewiesen, dass jede primitive projective Gruppe des Raumes $x, y, z$, die eine nicht integrable Pfaffsche Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-3}{(3)} invariant lässt, einen nicht ausgearteten linearen Complex in sich überführt. Die betreffende Pfaffsche Gleichung, durch die der lineare Complex vollständig bestimmt ist, hat die Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{gathered}
a_1 dx + a_2 dy + a_3 dz + {} \\
{} + b_1(y\,dz - z\,dy) + b_2(z\,dx - x\,dz) + b_3(x\,dy - y\,dx) = 0,
\end{gathered}\right.
\end{equation}
wo die Constanten $a, b$ der Bedingung: $a_1 b_1 + a_2 b_2 + a_3 b_3 \neq 0$ genügen müssen.

Nach einem Satze der Liniengeometrie kann jeder nicht ausgeartete lineare Complex durch eine projective Transformation in jeden andern übergeführt werden, wir können uns daher die Pfaffsche Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-12}{(12)} von vornherein auf die uns schon bekannte Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-13}{}
\begin{equation}\tag{13}
dz + x\,dy - y\,dx = 0
\end{equation}
gebracht denken (vgl. \mbox{\hyperlink{lie-tg-III-de-S-125}{S.~125}}). Nunmehr ist es leicht einzusehen, dass es nur eine primitive projective Gruppe giebt, bei der die Pfaffsche Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-13}{(13)} invariant bleibt, nämlich die zehngliedrige projective Gruppe des nicht ausgearteten Complexes, der durch \hyperlink{lie-tg-III-de-Kap-12-Eq-13}{(13)} bestimmt ist. Wir wollen uns aber nicht damit aufhalten, dies nachzuweisen.

Es sei jetzt zweitens $G$ eine primitive projective Gruppe, bei der eine Gleichung zweiten Grades:
\begin{equation}\tag{4}
\left\{\begin{gathered}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\,dy + 2\alpha_{23} dy\,dz + {} \\
{} + 2\alpha_{31} dz\,dx = 0
\end{gathered}\right.
\end{equation}
mit nicht verschwindender Determinante invariant bleibt.

Wir betrachten wieder $x, y, z$ als Functionen einer Hülfsveränderlichen $t$ und bilden die Differentialgleichung:
\hypertarget{lie-tg-III-de-Kap-12-Eq-14}{}
\begin{equation}\tag{14}
\alpha_{11} x'^2 + \alpha_{22} y'^2 + \alpha_{33} z'^2 + 2\alpha_{12} x' y' + 2\alpha_{23} y' z' + 2\alpha_{31} z' x' = 0,
\end{equation}
\Folio{231}{Kapitel 12}{lie-III-contents}{\PrintNumber{231}{231}}die ebenfalls bei $G$ invariant bleibt. Genau in derselben Weise wie oben erkennen wir nun, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-14}{(14)} in den sechs Veränderlichen $x, y, z, x', y', z'$ die infinitesimale Transformation:
\[
Wf = x'\frac{\partial f}{\partial x} + y'\frac{\partial f}{\partial y} + z'\frac{\partial f}{\partial z}
\]
gestattet, dass sie sich also durch ein System zweier Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-12-Eq-15}{}
\begin{equation}
\omega(x', y', z', u, v, w) = 0, \quad x'u + y'v + z'w = 0 \tag{15}
\end{equation}
ersetzen lässt, wo $\omega$ eine homogene Function seiner Argumente ist.

Das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-12-Eq-15}{(15)} stellt offenbar einen Liniencomplex dar, dessen $\infty^3$ Gerade sämmtlich Integralcurven der Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-4}{(4)} sind. Durch jeden Punkt $x, y, z$ von allgemeiner Lage gehen $\infty^1$ Complexgerade, die einen nicht ausgearteten Kegel zweiten Grades bilden. Hieraus lässt sich schliessen, dass wir es mit einem Complexe zweiten Grades zu thun haben, dass also $\omega$ gleich einer ganzen homogenen Function zweiten Grades von $x', y', z', u, v, w$ gesetzt werden kann. Die nähere Begründung dieses Schlusses unterdrücken wir, sie ist ja überhaupt Sache der Liniengeometrie.

Es steht also jetzt fest, dass jede primitive projective Gruppe $G$, die eine Gleichung von der Form (4) invariant lässt, einen Liniencomplex zweiten Grades in sich überführt. Dieser Complex hat eine Singularitätenfläche, die natürlich ebenfalls bei $G$ invariant bleibt. Nun aber folgt aus \mbox{\hyperlink{lie-tg-III-de-S-196}{S.~196}}, Satz 6, dass es unter den projectiven Gruppen, die eine krumme Fläche invariant lassen, blos eine primitive giebt, nämlich die sechsgliedrige projective Gruppe einer nicht ausgearteten Fläche zweiten Grades, andrerseits sind alle projectiven Gruppen, die zwei oder mehr getrennte Ebenen invariant lassen, sicher imprimitiv, also ergiebt sich, dass die Singularitätenfläche unsers Complexes keine allgemeine Fläche vierter Ordnung sein kann, sie muss vielmehr zerfallen und zwar entweder in eine doppelt zählende wirkliche Fläche zweiten Grades oder in eine vierfach zählende Ebene. Im ersten Falle besteht der Complex aus den $\infty^3$ Tangenten der Fläche zweiten Grades, im zweiten Falle muss offenbar auf der vierfach zählenden Ebene ein Kegelschnitt liegen, der bei $G$ invariant bleibt, der Complex besteht dann aus den $\infty^3$ Geraden, die diesen Kegelschnitt treffen.

Auf diese Weise erkennen wir, dass es nur drei Typen von primitiven projectiven Gruppen giebt, bei denen eine Gleichung \hyperlink{lie-tg-III-de-Kap-12-Eq-4}{(4)} mit nicht verschwindender Determinante invariant bleibt. Repräsentanten dieser drei Typen sind die sechsgliedrige projective Gruppe
\Folio{232}{Kapitel 13}{lie-III-contents}{\PrintNumber{232}{232}}einer nicht ausgearteten Fläche zweiten Grades, die siebengliedrige Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen, endlich die sechsgliedrige Gruppe der Euklidischen Bewegungen.

Hiermit ist das Ziel des gegenwärtigen Paragraphen erreicht.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{13}{Die imprimitiven projectiven Gruppen des gewöhnlichen Raumes.}{Kapitel 13. Die imprimitiven projectiven Gruppen des gewöhnlichen Raumes.}

Wir haben gesehen, dass fast jede primitive projective Gruppe des Raumes entweder eine Fläche oder eine krumme Curve, also überhaupt eine Punktfigur invariant lässt; eine Ausnahme hiervon machten blos die allgemeine projective Gruppe selbst und die zehngliedrige projective Gruppe eines linearen Complexes. Wir werden jetzt zunächst zeigen, dass von den imprimitiven projectiven Gruppen des Raumes dasselbe gilt, nur ohne Ausnahme: jede imprimitive projective Gruppe lässt mindestens eine Punktfigur invariant, das heisst entweder eine Fläche oder eine Curve oder einen Punkt.

Auf Grund der Entwickelungen von \mbox{\hyperlink{lie-tg-III-de-Kap-9}{Kapitel~9}} werden wir ferner ohne jede Schwierigkeit alle imprimitiven projectiven Gruppen angeben können, die keine ebene Punktfigur, also keinen Punkt, keine Gerade und auch keine Ebene invariant lassen. Um alle übrigen imprimitiven Gruppen zu finden, giebt es dann zwei verschiedene Wege, die beide ausführlich besprochen werden sollen. Wir werden dabei so weit gehen, dass zur wirklichen Aufstellung aller Typen von imprimitiven projectiven Gruppen des Raumes nur noch gewisse vollständig übersehbare Rechnungen erforderlich sind, die keine andre Schwierigkeit mehr darbieten, als dass sie einige Geduld und Ausdauer verlangen.

Im letzten Paragraphen des Kapitels setzen wir schliesslich noch kurz auseinander, wie man alle Typen von Untergruppen der zehngliedrigen projectiven Gruppe des linearen Complexes bestimmen kann.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{56}

Ist eine imprimitive projective Gruppe des Raumes intransitiv, so lässt sie sogar unendlich viele Flächen oder Curven invariant. Es lässt sich aber zeigen, dass auch jede imprimitive projective Gruppe, die transitiv ist, mindestens eine Punktfigur in Ruhe lässt.

Nehmen wir zunächst an, dass unsre imprimitive aber transitive
\Folio{233}{Kapitel 13}{lie-III-contents}{\PrintNumber{233}{233}}projective Gruppe $G$ dreigliedrig ist, also mit andern Worten einfach transitiv.

Um zu beweisen, dass $G$ mindestens eine Punktfigur invariant lässt, schreiben wir die infinitesimalen Transformationen $X_1f, X_2f, X_3f$ von $G$ in vier homogenen Veränderlichen $x_1 \ldots x_4$ (s. Abschn. I, S. 578 f.) und fügen die infinitesimale Transformation:
\[
X_4f = x_1p_1 + x_2p_2 + x_3p_3 + x_4p_4
\]
hinzu, die mit $X_1f, X_2f, X_3f$ zusammen eine viergliedrige lineare homogene Gruppe in $x_1 \ldots x_4$ erzeugt. Die Determinante $\Delta$ der vier infinitesimalen Transformationen $X_1f \ldots X_4f$ kann nicht identisch verschwinden, sonst hätten ja die vier Gleichungen:
\[
X_1f = 0, \ldots, X_4f = 0
\]
eine Lösung: $\omega\left(\frac{x_1}{x_4},\allowbreak{} \frac{x_2}{x_4},\allowbreak{} \frac{x_3}{x_4}\right)$ gemein und es blieben daher die $\infty^1$ Flächen:
\[
\omega\left(\frac{x_1}{x_4},\; \frac{x_2}{x_4},\; \frac{x_3}{x_4}\right) = \mathrm{const.}
\]
bei unsrer Gruppe $G$ invariant, was wegen der Transitivität von $G$ ausgeschlossen ist. Demnach ist $\Delta = 0$ eine Gleichung, die bei der Gruppe: $X_1f \ldots X_4f$ und also auch bei $G$ invariant bleibt, das heisst, es giebt jedenfalls eine Fläche, die bei $G$ ihre Lage behält.

Wir kommen zu den imprimitiven projectiven Gruppen des Raumes, die transitiv sind, die aber mehr als drei, sagen wir $m$ Parameter enthalten.

Ist $g$ eine Gruppe dieser Art, so müssen wir unterscheiden, ob bei $g$ eine Schaar von $\infty^1$ Flächen: $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant bleibt, oder ob es keine solche Flächenschaar giebt, sondern nur eine invariante Schaar von $\infty^2$ Curven: $\alpha(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\beta(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$

Im ersten Falle gestattet jede der $\infty^1$ Flächen $m - 1$, also mindestens drei unabhängige infinitesimale Transformationen von $g$, sie ist daher (s. \mbox{\hyperlink{lie-tg-III-de-S-196}{S.~196}}, Satz 6) entweder eine Ebene oder eine Fläche zweiten Grades oder ein Kegel oder die Abwickelbare einer gewundenen Curve dritter Ordnung oder endlich eine \gesperrt{Cayley}sche Linienfläche dritter Ordnung. Hieraus folgt, dass die invariante Flächenschaar immer eine Umhüllungsfigur --- Fläche, Curve oder Punkt --- besitzt, die natürlich ebenfalls bei $g$ invariant bleibt. Besteht die Schaar insbesondere aus $\infty^1$ Kegeln, so bilden die $\infty^1$ Kegelspitzen eine invariante Curve, die unter Umständen auch auf einen invarianten Punkt zusammenschrumpfen kann. Aehnlich ist es bei einer invarianten Schaar von $\infty^1$ \gesperrt{Cayley}schen Linienflächen, denn auf jeder solchen Fläche
\Folio{234}{Kapitel 13}{lie-III-contents}{\PrintNumber{234}{234}}giebt es einen ausgezeichneten Punkt, der für sie dieselbe Rolle spielt wie für den Kegel seine Spitze (vgl. \mbox{\hyperlink{lie-tg-III-de-S-196}{S.~196}}).

Nunmehr ist noch der zweite Fall zu erledigen, dass unsre $m$-gliedrige Gruppe $g$ zwar keine Schaar von $\infty^1$ Flächen, wohl aber eine Schaar von $\infty^2$ Curven: $\alpha(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\beta(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant lässt. Es ist dann sicher, dass diese $\infty^2$ Curven sich nicht in eine invariante Schaar von $\infty^1$ Flächen anordnen lassen, mit andern Worten: es giebt keine solche Function: $\omega(\alpha,\allowbreak{} \beta)$, dass die Schaar der $\infty^1$ Flächen: $\omega(\alpha,\allowbreak{} \beta) = \mathrm{const.}$ bei $g$ invariant bleibt.

Wir führen $\alpha(x, y, z)$, $\beta(x, y, z)$ und eine dritte geeignete Function $\gamma$ von $x, y, z$ als neue unabhängige Veränderliche ein, dabei bekommen die infinitesimalen Transformationen von $g$ die Gestalt:
\[
X_kf = \varphi_k(\alpha, \beta)\frac{\partial f}{\partial \alpha} + \chi_k(\alpha, \beta)\frac{\partial f}{\partial \beta} + \psi_k(\alpha, \beta, \gamma)\frac{\partial f}{\partial \gamma} \range{k = 1 \ldots m}.
\]
Nach Abschn. I, S. 307, Satz 4 erzeugen die $m$ verkürzten infinitesimalen Transformationen:
\[
\overline{X}_kf = \varphi_k(\alpha, \beta)\frac{\partial f}{\partial \alpha} + \chi_k(\alpha, \beta)\frac{\partial f}{\partial \beta} \range{k = 1 \ldots m}
\]
in den zwei Veränderlichen $\alpha, \beta$ ihrerseits eine Gruppe $\overline{g}$, die mit $g$ isomorph ist und die angiebt, in welcher Weise die $\infty^2$ Curven: $\alpha(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\beta(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ bei $g$ unter einander vertauscht werden. Diese Gruppe $\overline{g}$ ist in unserm Falle offenbar primitiv, sie ist daher mindestens fünfgliedrig und ausserdem mit einer projectiven Gruppe der Ebene ähnlich. Da nun jede projective Gruppe der Ebene die Schaar der $\infty^2$ Geraden invariant lässt, so ergiebt sich, dass bei $\overline{g}$ eine Schaar von $\infty^2$ Curven: $\Pi(\alpha,\allowbreak{} \beta; a,\allowbreak{} b) = 0$ invariant bleibt; hieraus aber folgt, dass bei $g$ selbt
eine Schaar von $\infty^2$ Flächen invariant bleibt, nämlich diese:
\[
\Pi(\alpha(x, y, z),\; \beta(x, y, z);\, a, b) = 0.
\]
Da $g$ ebenso wie $\overline{g}$ mindestens fünfgliedrig ist, so gestattet jede Fläche dieser invarianten Schaar mindestens drei unabhängige infinitesimale Transformationen von $g$ und gehört in Folge dessen zu einer der fünf Flächenarten, die beim ersten Falle namhaft gemacht sind. Hieraus endlich können wir schliessen, dass die $\infty^2$ Flächen: $\Pi = 0$ unter allen Umständen eine Umhüllungsfigur --- Fläche, Curve oder Punkt --- besitzen, die natürlich ebenfalls bei $g$ invariant bleibt.

Hiermit ist der vorhin angekündigte Satz gewonnen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{13}{1} \textit{Jede imprimitive projective Gruppe des gewöhnlichen Raumes lässt entweder eine Fläche oder eine Curve oder einen Punkt invariant.}

\Folio{235}{Kapitel 13}{lie-III-contents}{\PrintNumber{235}{235}}
Wollen wir auch die primitiven Gruppen mit einschliessen, so können wir uns folgendermassen ausdrücken:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{12} \gesperrt{\textit{Im gewöhnlichen Raume giebt es nur zwei projective Gruppen, die weder eine Fläche, noch eine Curve, noch einen Punkt invariant lassen; es sind das erstens die fünfzehngliedrige allgemeine projective Gruppe und zweitens die zehngliedrige projective Gruppe eines nicht ausgearteten linearen Complexes}}\EDNote{fn25}{235}{*)}{\gesperrt{Lie}, Archiv for Math. Bd. 10, 1884.}\gesperrt{\textit{.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{57}

Auf Grund des \mbox{\hyperlink{lie-tg-III-de-Kap-13-Satz-1}{Satzes~1}} können wir die imprimitiven projectiven Gruppen des Raumes in zwei Klassen eintheilen: in die erste rechnen wir alle Gruppen dieser Art, die einen Punkt, eine Gerade oder eine Ebene, kurz also eine \textit{ebene Punktfigur} invariant lassen, in die zweite alle Gruppen, die keine ebene Punktfigur, sondern entweder eine krumme Fläche oder eine gewundene Curve invariant lassen. Da die zur zweiten Klasse gehörigen Gruppen voraussichtlich weit weniger zahlreich sind als die zur ersten gehörigen, sollen zunächst sie bestimmt werden.

Ein- und zweigliedrige projective Gruppen können unter ihnen nicht vorkommen, denn die lassen nach Abschn. I, S. 585 und 589 stets mindestens einen Punkt, eine hindurchgehende Gerade und eine durch beide gehende Ebene invariant. Mithin können nur Gruppen mit mindestens drei Parametern in Frage kommen.

Bleibt bei einer solchen Gruppe eine krumme Fläche invariant, so kann das nur eine nicht ausgeartete Fläche zweiten Grades oder die Abwickelbare einer gewundenen Curve dritter Ordnung sein; dass die Kegel und die \gesperrt{Cayley}sche Linienfläche auszuschliessen sind, ist klar, denn in beiden Fällen bliebe zugleich ein Punkt in Ruhe. Bleibt andrerseits bei der Gruppe eine gewundene Curve invariant, so kann das nur eine von der dritten Ordnung sein.

Nun aber ist die sechsgliedrige projective Gruppe einer nicht ausgearteten Fläche zweiten Grades primitiv, gehört also nicht hierher, ausserdem lässt jede Untergruppe dieser Gruppe entweder eine Erzeugende der Fläche invariant oder eine Ebene nebst ihrem Pole in Bezug auf die Fläche (s. \mbox{\hyperlink{lie-tg-III-de-S-205}{S.~205}}). Demnach bleibt einzig und allein die dreigliedrige projective Gruppe einer gewundenen Curve dritter Ordnung übrig:

\par\Needspace{4\baselineskip}
\Folio{236}{Kapitel 13}{lie-III-contents}{\PrintNumber{236}{236}}
\LieSatz{lie-tg-III-de}{13}{2} \textit{Die dreigliedrige projective Gruppe einer gewundenen Curve dritter Ordnung ist die einzige imprimitive projective Gruppe des gewöhnlichen Raumes, die weder einen Punkt, noch eine Gerade, noch eine Ebene invariant lässt}\EDNote{fn26}{236}{*)}{\gesperrt{Lie}, Archiv for Math. Bd. 10, 1884.}\textit{.}

Jetzt sind noch alle imprimitiven projectiven Gruppen zu bestimmen, bei denen ein Punkt oder eine Gerade oder eine Ebene invariant bleibt. Sehen wir der Einfachheit wegen Gruppen, die zu einander dualistisch sind, als nicht von einander verschieden an, so können wir uns auf die Gruppen beschränken, die entweder eine Ebene oder eine Gerade in Ruhe lassen.

Die projectiven Gruppen, bei denen eine Gerade ihre Lage behält, sind sämmtlich imprimitiv, nicht so die, bei denen eine Ebene in Ruhe bleibt. Unter den letzteren giebt es nämlich offenbar vier Typen von primitiven Gruppen, deren Repräsentanten die folgenden vier Gruppen sind: die allgemeine lineare Gruppe, die specielle lineare, die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen, endlich die Gruppe der Euklidischen Bewegungen selbst. Dagegen ist zu beachten, dass auch diese vier Gruppen bei dualistischer Umformung imprimitive Gruppen liefern.

Die Anzahl der noch fehlenden imprimitiven Gruppen ist recht gross, es erscheint daher empfehlenswerth, gleich zwei verschiedene Methoden zu ihrer Bestimmung zu entwickeln, durch die Anwendung beider und die Vergleichung ihrer Ergebnisse erhält man ja erst Gewissheit darüber, dass man keine Gruppe vergessen hat. Zwei solche Methoden bieten sich nun hier ganz unmittelbar. Erstens nämlich kann man damit beginnen, dass man alle projectiven Gruppen sucht, die eine Ebene stehen lassen, hat man die gefunden, so erhält man durch dualistische Umformung alle die, bei denen ein Punkt in Ruhe bleibt, und es fehlen dann nur noch die wenigen, die eine Gerade, aber weder einen Punkt noch eine Ebene invariant lassen. Zweitens aber kann man auch so verfahren, dass man erst alle projectiven Gruppen sucht, die eine Gerade festhalten, die ordnen sich schon von selbst paarweise als dualistisch zusammen; zu diesen hat man noch alle Gruppen hinzuzufügen, die keine Gerade, dagegen entweder eine Ebene oder einen Punkt stehen lassen. Beide Male sind natürlich die oben aufgeführten vier primitiven Gruppen wegzulassen.

An und für sich verdient kaum eine dieser beiden Methoden vor der andern den Vorzug, und es ist, wie schon gesagt, empfehlenswerth, sie beide anzuwenden, um einen Prüfstein für die Richtigkeit der \Folio{237}{Kapitel 13}{lie-III-contents}{\PrintNumber{237}{237}}Rechnung zu haben. Wir werden deshalb beide Methoden ausführlich besprechen und genau auseinandersetzen, was für Rechnungen zu ihrer Durchführung erforderlich sind. Dagegen werden wir diese Rechnungen selbst nur soweit ausführen, als zum vollen Verständniss der Methoden erforderlich ist; auf die wirkliche Aufstellung aller imprimitiven projectiven Gruppen des Raumes verzichten wir.

Zunächst zeigen wir, wie man alle projectiven Gruppen des Raumes finden kann, die eine Ebene oder einen Punkt invariant lassen, sodann wie man alle bestimmt, die eine Gerade festhalten\EDNote{fn27}{237}{*)}{In der schon angeführten Arbeit, Archiv for Math. Bd. X, 1884, hat \gesperrt{Lie} bereits alle projectiven Gruppen des Raumes aufgestellt, welche die unendlich ferne Ebene invariant lassen und ihre Punkte acht-, sechs- oder fünfgliedrig transformiren.}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{58}

\begin{center}\gesperrt{Die projectiven Gruppen des Raumes, die eine Ebene oder einen Punkt invariant lassen.}\end{center}

Vorerst fragen wir nur nach allen Gruppen, die eine Ebene invariant lassen. Die invariante Ebene verlegen wir durch eine projective Transformation ins Unendliche, dann handelt es sich um die Untergruppen der $G_{12}$:
\hypertarget{lie-tg-III-de-Kap-13-Eq-1}{}
\begin{equation}\tag{1}
p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr,
\end{equation}
der sogenannten allgemeinen linearen Gruppe.

Es kommt uns jetzt sehr zu statten, dass wir in \mbox{\hyperlink{lie-tg-III-de-Kap-6}{Kapitel~6}} alle Untergruppen der $G_9$:
\hypertarget{lie-tg-III-de-Kap-13-Eq-2}{}
\begin{equation}\tag{2}
xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr
\end{equation}
bestimmt haben.

Nach Abschn. I, S. 570 f. lässt sich nämlich die Bestimmung aller Untergruppen unsrer $G_{12}$ auf die Bestimmung aller Untergruppen der allgemeinen linearen homogenen Gruppe (2) zurückführen. Da wir nun in \mbox{\hyperlink{lie-tg-III-de-Kap-6}{Kapitel~6}} bereits alle Untergruppen der $G_9$ aufgestellt haben, so brauchen wir nur noch auseinanderzusetzen, wie man aus den Untergruppen der $G_9$ die der $G_{12}$ finden kann. Das soll jetzt geschehen.

Jede Untergruppe $g$ der $G_{12}$ enthält eine gewisse Zahl, etwa $m$ unabhängige infinitesimale Transformationen, aus denen sich keine infinitesimale Translation: $\lambda p + \mu q + \nu r$ linear ableiten lässt, diese infinitesimalen Transformationen haben die Form:
\hypertarget{lie-tg-III-de-Kap-13-Eq-3}{}
\begin{equation}\tag{3}
X_k f + \alpha_k p + \beta_k q + \gamma_k r \range{k = 1 \ldots m},
\end{equation}
\Folio{238}{Kapitel 13}{lie-III-contents}{\PrintNumber{238}{238}}wo $X_1 f \ldots X_m f$ unabhängige infinitesimale Transformationen der $G_9$ sind, die ihrerseits eine Untergruppe der $G_9$ erzeugen. Ausserdem enthält $g$ noch eine gewisse Zahl, etwa $l$ unabhängige infinitesimale Translationen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-4}{}
\begin{equation}\tag{4}
\lambda_k p + \mu_k q + \nu_k r \range{k = 1 \ldots l},
\end{equation}
die wir kurz als \textit{freie} Translationen bezeichnen. Nun ist die Gruppe der Translationen: $p, q, r$ in der Gruppe $G_{12}$ invariant, sie bleibt also auch bei allen Transformationen der $G_9$ invariant. Demnach können wir uns die Gruppe: $X_1 f \ldots X_m f$ und damit zugleich auch die betreffende Untergruppe $g$ der $G_{12}$ von vornherein auf eine der Normalformen gebracht denken, die \mbox{\hyperlink{lie-tg-III-de-S-116}{S.~116}} ff. zusammengestellt sind. Es bedarf dann in jedem einzelnen Falle nur noch der Bestimmung der Constanten $\alpha_k,\allowbreak{} \beta_k,\allowbreak{} \gamma_k$ und der etwa vorhandenen freien Translationen (4).

Enthält $g$ überhaupt freie Translationen, aber nicht alle drei: $p, q, r$, so fragt es sich, was für Translationen frei auftreten können. Diese Frage lässt sich genau so beantworten wie auf \mbox{\hyperlink{lie-tg-III-de-S-211}{S.~211}} f. Die freien Translationen (4) von $g$ erzeugen nämlich eine ein- oder zweigliedrige invariante Untergruppe $\mathfrak{g}$ von $g$ und diese Untergruppe $\mathfrak{g}$ wird auf der unendlich fernen Ebene entweder durch einen Punkt oder durch eine Gerade abgebildet. Das Bild von $\mathfrak{g}$ bleibt natürlich bei $g$ und also auch bei der Gruppe: $X_1 f \ldots X_m f$ invariant. Demnach muss man zunächst alle Geraden und alle Punkte der unendlich fernen Ebene bestimmen, die bei: $X_1 f \ldots X_m f$ invariant bleiben. Giebt es keine invariante Gerade und auch keinen invarianten Punkt, so enthält $g$ entweder gar keine freien Translationen oder es enthält alle drei: $p, q, r$. Jeder invariante Punkt dagegen zeigt, dass die Translation, deren Bild er ist, frei auftreten kann und entsprechendes gilt für jede invariante Gerade. Jedoch braucht man nicht immer alle invarianten Punkte und alle invarianten Geraden zu berücksichtigen. Lässt nämlich die Gruppe: $X_1 f \ldots X_m f$ zum Beispiel zwei verschiedene Punkte invariant, so sind die dann als gleichberechtigt anzusehen, wenn es in der $G_9$ eine Transformation giebt, die sie untereinander vertauscht und zugleich die Gruppe: $X_1 f \ldots X_m f$ in sich überführt; diese Transformation der $G_9$ vertauscht eben dann auch die beiden Translationen untereinander, die durch die beiden invarianten Punkte abgebildet werden.

Hat man die Translationen bestimmt, die in $g$ frei auftreten können, so muss man noch die möglichen Werthe der Constanten $\alpha_k,\allowbreak{} \beta_k,\allowbreak{} \gamma_k$ ermitteln. Im Allgemeinen wird man bei Anwendung der Klammeroperation finden, dass gewisse dieser Constanten null sein müssen und dass andre durch Relationen verknüpft sind. Die dann noch übrig
\Folio{239}{Kapitel 13}{lie-III-contents}{\PrintNumber{239}{239}}bleibenden kann man zum Theil durch geeignete Transformationen der $G_{12}$ gleich Null oder gleich 1 machen. Man darf dabei erstens alle Translationen:
\[
x' = x + a, \quad y' = y + b, \quad z' = z + c
\]
benutzen und zweitens alle Transformationen der $G_9$, bei denen sowohl die Gruppe: $X_1 f \ldots X_m f$ als die Gruppe der freien Translationen invariant bleibt.

Wir stellen jetzt zusammen, was für Translationen in der Gruppe $g$ frei auftreten können, wenn man als Gruppe $X_1 f \ldots X_m f$ der Reihe nach die einzelnen Gruppen der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-116}{S.~116}} ff. einsetzt.
\begin{longtable}{r@{\ }l@{\,}c@{\ }l}
I, & 1, 2 & : & freie Translationen: keine; alle. \\*
II, & 1, 2 & : & freie Translationen: keine; $p, q$; alle. \\*
II, & 3, 4 & : & keine; $q$; alle. \\*
III, & 1, 2 & : & keine; $p, q$; alle. \\*
III, & 3, 4 & : & keine; $q$; alle. \\*
III, & 5, 6 & : & keine; $q$; $p, q$; alle. \\
IV, & 1, 2 & : & keine; $q$; $p, q$; alle. \\*
IV, & 3, 4 & : & keine; $q$; $p, q$; alle. \\*
IV, & 5, 6, 7, 8 & : & keine; $q$; $p, q$; alle. \\*
IV, & 9, 10 & : & keine; $r$; $p, q$; alle. \\
V, & 1, 2 & : & keine; alle. \\*
V, & 3, 4 & : & keine; $r$; $p, q$; alle. \\*
V, & 5, 6, 7 & : & keine; $p$; $q$; $p, q$; alle. \\*
V, & 8, 9, 10 & : & keine; $q$; $p, q$; $q, r$; alle. \\*
V, & 11, 12 & : & keine; $p$; $q$; $p, q$; $q, r$; alle. \\*
V, & 13---17 & : & keine; $q$; $p, q$; alle. \\*
V, & 18, 19 & : & keine; $q$; $p, q$; alle. \\*
V, & 20, 21 & : & keine; $q$; $p, q$; alle. \\*
V, & 22, 23 & : & keine; $q$; $p, q$; alle. \\
VI, & 1, 2, 3 & : & keine; $p$; $q$; $p, q$; $q, r$; alle. \\*
VI, & 4, 5 & : & keine; $p$; $q$; $p, q$; alle. \\*
VI, & 6, 7 & : & keine; $q$; $p, q$; $q, r$; alle. \\*
VI, & 8, 9 & : & keine; $q$; $p, q$; alle. \\*
VI, & 10, 11, 12 & : & keine; $q$; $p, q$; alle, bei VI, 11 auch noch: $p$. \\*
VI, & 13, 14, 15 & : & keine; $q$; $p, q$; alle, bei VI, 14 auch noch: $q, r$. \\*
VI, & 16---19 & : & keine; $q$; $p, q$; alle. \\*
VI, & 20---22 & : & keine; $q$; $p$; $p, q$; $q, r$; alle. \\*
VI, & 23, 24 & : & keine; $q$; $p, q$; alle. \\*
VII, & 1, 2 & : & keine; $q$; $p, q$; alle. \\*
VII, & 3, 4 & : & keine; $p$; $q$; $p, q$; $p, r$; alle.
\end{longtable}

\Folio{240}{Kapitel 13}{lie-III-contents}{\PrintNumber{240}{240}}
\begin{center}
\begin{tabular}{r@{\ }l@{\,}c@{\ }l}
VII, & 5, 6, 7 & : & keine; $q$; $p, q$; alle. \\
VII, & 8, 9 & : & keine; $p$; $q$; $p, q$; $p, r$; alle. \\
VII, & 10, 11, 12 & : & keine; $p$; $q$; $p, q$; $q, r$; alle. \\
VIII, & 1 & : & keine; $p$; $p, q$; alle.
\end{tabular}
\end{center}

Endlich kann $g$ auch aus lauter Translationen bestehen, wenn nämlich die Gruppe: $X_1 f \ldots X_m f$ sich auf die identische Transformation reducirt. In diesem Falle kann $g$ eine der drei Formen: $p$; $p, q$; $p, q, r$ annehmen.

Hiermit ist alles soweit vorbereitet, dass man durch einfache Rechnungen alle projectiven Gruppen finden kann, die eine Ebene invariant lassen. Wir wollen uns aber hier begnügen, unter den betreffenden Gruppen erstens die aufzustellen, bei denen keine Gerade invariant bleibt und zweitens die, bei denen kein Punkt seine Lage behält.

Lässt eine projective Gruppe des Raumes eine Ebene invariant, dagegen keine Gerade, so transformirt sie die Punkte der invarianten Ebene entweder in allgemeinster Weise, oder sie lässt auf der Ebene einen Punkt und weiter keine Punktfigur in Ruhe oder sie führt einen Kegelschnitt der Ebene in sich über, sie transformirt also die Punkte der invarianten Ebene entweder acht- oder sechs- oder fünf- oder dreigliedrig, denn auf dem etwaigen invarianten Kegelschnitt darf natürlich kein Punkt in Ruhe bleiben, sonst behielte auch die zugehörige Tangente ihre Lage.

Aus Abschnitt I, Theor. 102, S.~574 können wir entnehmen, dass es nur vier Typen von projectiven Gruppen giebt, die eine Ebene invariant lassen und die Punkte dieser Ebene in allgemeinster Weise, das heisst achtgliedrig, transformiren. Verlegen wir die invariante Ebene ins Unendliche, so erhalten wir als Repräsentanten dieser vier Typen die vier Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-5}{}
\begin{align}
&\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp - zr,\; xr,\; yr \\
&zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; xr,\; yr,\; zr
\end{aligned}\right. \tag{5} \\
&\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp - zr,\; xr,\; yr,\; p,\; q,\; r \\
&zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; xr,\; yr,\; zr,\; p,\; q,\; r.
\end{aligned}\right. \tag{6}
\end{align}

Ebenso giebt es nur vier Typen von projectiven Gruppen, die in der unendlich fernen Ebene einen Kegelschnitt invariant lassen und dessen Punkte dreigliedrig transformiren. Aus der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-214}{S.~214}} entnehmen wir die folgenden Repräsentanten dieser vier Typen:
\Folio{241}{Kapitel 13}{lie-III-contents}{\PrintNumber{241}{241}}
\hypertarget{lie-tg-III-de-Kap-13-Eq-7}{}
\begin{align}
&\left\{\begin{aligned}
&2zp + yr,\; xp - yq,\; 2zq + xr \\
&2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr
\end{aligned}\right. \tag{7} \\
&\left\{\begin{aligned}
&2zp + yr,\; xp - yq,\; 2zq + xr,\; p,\; q,\; r \\
&2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr,\; p,\; q,\; r.
\end{aligned}\right. \tag{8}
\end{align}

Noch bleiben die Gruppen zu bestimmen, die blos einen Punkt der unendlich fernen Ebene in Ruhe lassen.

Nehmen wir an, dass $g$ eine solche Gruppe ist und dass $g$ die Punkte der unendlich fernen Ebene sechsgliedrig transformirt; dann hat die zu $g$ gehörige Gruppe: $X_1 f \ldots X_m f$ eine der beiden Formen:
\begin{align*}
&zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr \\
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr)
\end{align*}
(s. \mbox{\hyperlink{lie-tg-III-de-S-116}{S.~116}} II, 4 und 3), demnach hat $g$ selbst, wenn von den freien Translationen abgesehen wird, eine der beiden Formen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-A}{}
\begin{align}
&\left\{\begin{array}{@{}c@{}c@{}c@{}c@{}c@{}c@{}c@{}}
zp &{}+{}& \alpha_1 p &{}+{}& \beta_1 q &{}+{}& \gamma_1 r \\
.  &     & .          &     & .         &     & . \\
zr &{}+{}& \alpha_7 p &{}+{}& \beta_7 q &{}+{}& \gamma_7 r
\end{array}\right. \tag{A} \\
&\left\{\begin{array}{@{}c@{}c@{}c@{}c@{}c@{}c@{}c@{}l@{}}
zp &{}+{}& \alpha_1 p &{}+{}& \beta_1 q &{}+{}& \gamma_1 r & \\
.  &     & .          &     & .         &     & .          & \\
\multicolumn{8}{@{}l@{}}{yq + c(xp + yq + zr) + \alpha_6 p + \beta_6 q + \gamma_6 r.}
\end{array}\right. \tag{B}
\end{align}
Freie Translationen treten in $g$ entweder gar nicht auf oder es kommt nur $q$ vor oder es sind $p, q, r$ alle drei vorhanden.

Im Falle (A) bringt man die in $g$ sicher vorhandene Transformation:
\hypertarget{lie-tg-III-de-Kap-13-Eq-9}{}
\begin{equation}\tag{9}
xp + yq + zr + \alpha p + \beta q + \gamma r
\end{equation}
auf die Form: $xp + yq + zr$, indem man: $x + \alpha,\allowbreak{} y + \beta,\allowbreak{} z + \gamma$ als neue $x, y, z$ einführt. Durch Combination erkennt man sodann, dass alle $\alpha_k,\allowbreak{} \beta_k,\allowbreak{} \gamma_k$ verschwinden. So einfach gestaltet sich übrigens die Rechnung immer, wenn eine Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-9}{(9)} auftritt, mögen nun freie Translationen vorhanden sein oder nicht. Im Falle (A) erhalten wir demnach die drei Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-10}{}
\begin{gather}
\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr \\
&zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr,\; q
\end{aligned}\right. \tag{10} \\
zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr,\; p,\; q,\; r, \tag{11}
\end{gather}
von diesen kommen aber die beiden ersten hier nicht in Betracht, da sie die Gerade: $x = z = 0$ invariant lassen.

Treten bei (B) gar keine Translationen frei auf, so erhält man
\Folio{242}{Kapitel 13}{lie-III-contents}{\PrintNumber{242}{242}}zunächst, wenn man $x + \alpha_5$ und $z - \gamma_5$ als neue $x$ und $z$ einführt, die Transformation:
\[
xp - zr + \beta_5 q.
\]
Combinirt man diese mit den übrigen, so erkennt man, dass
\[
\alpha_1,\; \beta_1,\; \gamma_1,\; \beta_2,\; \gamma_2,\; \alpha_3,\; \beta_3,\; \alpha_4,\; \beta_4,\; \gamma_4,\; \alpha_6,\; \gamma_6
\]
sämmtlich verschwinden. Durch Bildung der Ausdrücke:
\[
(zp,\; xq + \gamma_3 r),\; (zp,\; xr),\; (xq + \gamma_3 r,\; zq + \alpha_2 p)
\]
ergiebt sich ferner: $\gamma_3 = 0$, $\beta_5 = 0$ und $\alpha_2 = \gamma_3 = 0$.
Endlich kann man, wenn $c \neq -1$ ist, auch $\beta_6$ durch Einführung eines neuen $y$ gleich Null machen, ist aber $c = -1$ und $\beta_6 \neq 0$, so kann man $\beta_6$ durch Einführung eines neuen $z$ gleich $-1$ machen.
Man findet demnach die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr) \\
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; xp + zr + q,
\end{aligned}\right.
\end{equation}
die allerdings beide die Gerade: $x = z = 0$ invariant lassen.

Tritt im Falle (B) blos die Translation $q$ frei auf, so führt man neue $x$ und $z$ derart ein, dass $\alpha_5$ und $\gamma_5$ verschwinden, dann zeigt sich durch Combination sofort, dass $\alpha_1,\allowbreak{} \gamma_1,\allowbreak{} \gamma_2,\allowbreak{} \alpha_3,\allowbreak{} \alpha_4,\allowbreak{} \gamma_4,\allowbreak{} \alpha_6,\allowbreak{} \gamma_6$ alle null werden und dass $\gamma_3 = -\alpha_2$ ist. Hat $c$ einen von 1 verschiedenen Werth, so ist auch $\alpha_2 = 0$, ist aber $c = 1$, so kann $\alpha_2 = -\gamma_3$ durch Einführung eines neuen $z$ den Werth 1 erhalten. Somit ergeben sich die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-13}{}
\begin{gather}
zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr),\; q \tag{13} \\
zp,\; zq + p,\; xq - r,\; xr,\; xp - zr,\; xp + 2yq + zr,\; q, \tag{14}
\end{gather}
von denen die erste wiederum die Gerade $x = z = 0$ invariant lässt; die zweite lässt den linearen Complex invariant, der durch die Gleichung: $dy - x\,dz + z\,dx = 0$ dargestellt wird.

Treten im Falle (B) schliesslich alle Translationen $p, q, r$ auf, so haben wir die Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-15}{}
\begin{equation}\tag{15}
zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr),\; p,\; q,\; r.
\end{equation}

Jetzt bleiben noch alle Gruppen zu bestimmen, bei denen die unendlich ferne Ebene und ein Punkt auf ihr invariant bleibt, während die Punkte der unendlich fernen Ebene fünfgliedrig transformirt werden. Die Gruppe $X_1 f \ldots X_m f$, die zu einer solchen Gruppe $g$ gehört, kann eine der beiden Formen:
\begin{align*}
&zp,\; zq,\; xq,\; xr,\; xp - zr \\
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; xp + yq + zr
\end{align*}
(s. \mbox{\hyperlink{lie-tg-III-de-S-117}{S.~117}}, III, 3 und 4) erhalten; freie Translationen treten entweder nicht auf, oder es ist $q$ vorhanden oder alle drei: $p, q, r$.

\Folio{243}{Kapitel 13}{lie-III-contents}{\PrintNumber{243}{243}}
Da die Rechnung, die zur Bestimmung dieser Gruppen führt, fast auf eine Wiederholung der vorhin gemachten Rechnungen hinauskommt, so begnügen wir uns, die Gruppen zusammenstellen, die sich ergeben.
Es sind die folgenden:
\hypertarget{lie-tg-III-de-Kap-13-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; xp + yq + zr \\
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; xp + yq + zr, \; q \\
& zp, \; zq, \; xq, \; xr, \; xp - zr \\
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; q.
\end{aligned}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; xp + yq + zr, \; p, \; q, \; r \\
& zp, \; zq + p, \; xq - r, \; xr, \; xp - zr, \; q \\
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; p, \; q, \; r.
\end{aligned}
\right.
\end{equation}
Die Gruppen (16) lassen wieder die Grade: $x = z = 0$ invariant.

Hiermit sind alle projectiven Gruppen des Raumes gefunden, die eine Ebene, aber keine Gerade in Ruhe lassen, es sind das im Ganzen blos vierzehn Typen, deren Repräsentanten die Gruppen: (5), (6), (7), (8), (11), (14), (15) und (17) sind. Zu bemerken ist, dass zwei dieser Gruppen je einen wesentlichen Parameter enthalten, wir haben es daher hier im Grunde mit je $\infty^1$ verschiedenen Typen oder mit zwei Typengattungen zu thun (vgl. Abschn. I, S. 447 f.). Endlich erwähnen wir, dass es unter den genannten vierzehn Gruppen vier primitive giebt, nämlich die Gruppen (6) und (8), alle übrigen sind imprimitiv und zwar lässt jede von ihnen mindestens eine Schaar von $\infty^2$ Geraden invariant, dagegen giebt es im Allgemeinen keine invariante Schaar von $\infty^1$ Ebenen.

Lässt eine projective Gruppe $G$ die unendlich ferne Ebene stehen, nicht aber einen Punkt des Raumes, so transformirt sie die Punkte der unendlich fernen Ebene entweder acht- oder sechs- oder fünf- oder dreigliedrig. Im ersten Falle hat $G$ offenbar eine der beiden Formen (6) auf \mbox{\hyperlink{lie-tg-III-de-S-240}{S.~240}}, denn die Gruppen (5) lassen beide den Punkt: $x = y = z = 0$ in Ruhe. Im vierten Falle lässt $G$ einen Kegelschnitt auf der unendlich fernen Ebene stehen und kann daher auf eine der beiden Formen (8) gebracht werden, denn die Gruppen (7) halten den Punkt: $x = y = z = 0$ fest. Uebrig bleiben also nur der zweite und dritte Fall, wo beide Male eine Gerade der unendlich fernen Ebene ihre Lage behält.

Lässt $G$ eine Gerade der unendlich fernen Ebene stehen und transformirt es die Punkte der Ebene sechsgliedrig, so kann die zu $G$ gehörige Gruppe $X_1 f \ldots X_m f$ auf eine der beiden Formen:
\Folio{244}{Kapitel 13}{lie-III-contents}{\PrintNumber{244}{244}}
\begin{align*}
& zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr)
\end{align*}
gebracht werden (s. \mbox{\hyperlink{lie-tg-III-de-S-116}{S.~116}} unter II). Hieraus ergiebt sich, dass $G$, abgesehen von den freien Translationen, eine der beiden Formen hat:
\hypertarget{lie-tg-III-de-Kap-13-Eq-C}{}
\begin{equation}\tag{C}
\left\{
\begin{array}{@{}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{}}
zp & + & \alpha_1 p & + & \beta_1 q & + & \gamma_1 r \\
\cdot & & \cdot & & \cdot & & \cdot \\
zr & + & \alpha_7 p & + & \beta_7 q & + & \gamma_7 r
\end{array}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-D}{}
\begin{equation}\tag{D}
\left\{
\begin{array}{@{}l@{}}
zp + \alpha_1 p + \beta_1 q + \gamma_1 r \\
\phantom{z}\cdot \qquad\;\; \cdot \qquad\;\; \cdot \qquad\;\; \cdot \\
xp + yq + c(xp + yq + zr) + \alpha_6 p + \beta_6 q + \gamma_6 r.
\end{array}
\right.
\end{equation}
Freie Translationen treten entweder gar nicht auf oder es kommen blos $p$ und $q$ vor oder endlich alle drei: $p, q, r$.

Im Falle (C) bekommen wir ohne Weiteres die Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-18}{}
\begin{equation}\tag{18}
zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-19}{}
\begin{equation}\tag{19}
\left\{
\begin{aligned}
& zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr, \; p, \; q \\
& zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr, \; p, \; q, \; r,
\end{aligned}
\right.
\end{equation}
von denen allerdings die erste den Punkt $x = y = z = 0$ stehen lässt.

Treten im Falle (D) gar keine Translationen auf, so führen wir $x + \alpha_4$, $y - \beta_4$, $z + \alpha_1$ bezüglich als neue $x$, $y$, $z$ ein, dann werden $\alpha_4$, $\beta_4$, $\alpha_1$ gleich Null und durch Combination erkennt man, dass alle $\alpha$, $\beta$, $\gamma$ verschwinden. Wir finden so die Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-20}{}
\begin{equation}\tag{20}
zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr),
\end{equation}
die allerdings den Punkt: $x = y = z = 0$ stehen lässt.

Treten $p$ und $q$ auf, so erkennt man durch Combination, dass $\gamma_1 \allowbreak{}\ldots \gamma_5$ null sind; ist $c \neq 0$, so kann man durch Einführung eines neuen $z$ auch $\gamma_6 = 0$ machen, ist $c = 0$, so kann $\gamma_6$ einen der beiden Werthe $0$ oder $1$ annehmen. Demnach haben wir die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-21}{}
\begin{equation}\tag{21}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr), \; p, \; q \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + r, \; p, \; q.
\end{aligned}
\right.
\end{equation}
Hierzu kommt endlich noch, wenn $p$, $q$ und $r$ alle auftreten, die Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-22}{}
\begin{equation}\tag{22}
zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr), \; p, \; q, \; r.
\end{equation}

Transformirt $G$ die Punkte der unendlich fernen Ebene blos fünfgliedrig, so kann die zugehörige Gruppe $X_1 f \ldots X_m f$ eine der beiden Formen:
\begin{align*}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr \\
& zp, \; zq, \; xq, \; xp - yq, \; yp
\end{align*}
\Folio{245}{Kapitel 13}{lie-III-contents}{\PrintNumber{245}{245}}erhalten (s. \mbox{\hyperlink{lie-tg-III-de-S-117}{S.~117}} unter III). Hieraus ergeben sich leicht für $G$ selbst die Formen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-23}{}
\begin{equation}\tag{23}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr \\
& zp, \; zq, \; xq, \; xp - yq, \; yp
\end{aligned}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr, \; p, \; q \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr, \; p, \; q, \; r \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; p, \; q \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; p, \; q, \; r.
\end{aligned}
\right.
\end{equation}

Damit sind alle projectiven Gruppen des Raumes $x, y, z$ gefunden, die eine Ebene, aber keinen Punkt invariant lassen, es giebt deren dreizehn Typen, die durch die Gruppen (6), (8), (19), (21), (22), (24) repräsentirt werden. Zwei dieser Typen enthalten je einen wesentlichen Parameter.

Nehmen wir an, wir hätten die im Vorstehenden an einigen Beispielen durchgeführte Rechnung für alle Fälle vollendet. Dann hätten wir allerdings alle projectiven Gruppen, die eine Ebene invariant lassen, aber unsre Aufgabe wäre damit noch nicht zum Abschluss gebracht. Die von uns aufgestellten Gruppen würden nämlich zwar innerhalb der allgemeinen linearen Gruppe (1) auf \mbox{\hyperlink{lie-tg-III-de-S-237}{S.~237}} lauter verschiedene Typen von Untergruppen repräsentiren, es müsste aber noch festgestellt werden, ob es unter ihnen nicht solche giebt, die innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt sind; derartige Gruppen würden dann natürlich innerhalb der allgemeinen projectiven Gruppe ein und denselben Typus repräsentiren, wir hätten daher von ihnen jedesmal nur eine zu berücksichtigen und die übrigen als überflüssig wegzulassen.

Sollen zwei Untergruppen der Gruppe (1), die innerhalb dieser Gruppe nicht gleichberechtigt sind, es doch innerhalb der allgemeinen projectiven Gruppe sein, so müssen sie offenbar ausser der unendlich fernen Ebene noch eine andre Ebene in Ruhe lassen. Um daher die überflüssigen unter den gefundenen Untergruppen der Gruppe (1) auszuscheiden, müssen wir diese Gruppen noch einzeln durchgehen und bei einer jeden untersuchen, ob sie etwa eine im Endlichen gelegene Ebene stehen lässt; die betreffende Ebene müssen wir durch eine projective Transformation ins Unendliche verlegen und dann zusehen, ob wir dadurch eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-1}{(1)} erhalten, die innerhalb dieser Gruppe mit einer der andern von uns gefundenen Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-1}{(1)} gleichberechtigt ist. Haben wir auf diese Weise alle überflüssigen
\Folio{246}{Kapitel 13}{lie-III-contents}{\PrintNumber{246}{246}}Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-1}{(1)} beseitigt, so können wir sagen, dass wir für jeden Typus solcher projectiver Gruppen, die eine Ebene invariant lassen, einen und nur einen Repräsentanten besitzen.

Es bleiben jetzt noch alle projectiven Gruppen zu bestimmen, die einen Punkt invariant lassen; die aber finden wir sofort aus denen, die eine Ebene invariant lassen, durch dualistische Umformung. Offenbar erhalten wir dabei nur aus den Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-1}{(1)}, die keinen Punkt stehen lassen, neue Typen von projectiven Gruppen. Haben wir daher alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-1}{(1)} bestimmt, so kennen wir zugleich alle projectiven Gruppen, die einen Punkt invariant lassen, wenn wir nur zu den Gruppen (6), (8), (19), (21), (22), (24) noch die dualistischen hinzufügen.

Eine hierzu geeignete dualistische Transformation ist die auf \mbox{\hyperlink{lie-tg-III-de-S-205}{S.~205}} unter (13) angegebene, die durch das Polarsystem der Fläche zweiten Grades: $z - xy = 0$ bestimmt ist; diese Transformation führt nämlich die unendlich ferne Ebene in den unendlich fernen Punkt der Geraden: $x = \mathrm{const.}$, $y = \mathrm{const.}$ über. Wenden wir sie auf die genannten Gruppen an, so erhalten wir die Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-6p}{}
\begin{equation}\tag{6'}
\left\{
\begin{gathered}
p, \; q, \; r, \; xp + 2yq + zr, \; yp, \; xq, \; xp - yq, \; xr, \; yr, \\
x(xp + yq + zr), \; y(xp + yq + zr) \\
p, \; q, \; r, \; xp, \; yp, \; xq, \; yq, \; xr, \; yr, \; zr, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-8p}{}
\begin{equation}\tag{8'}
\left\{
\begin{gathered}
r, \; xr, \; yr, \; p - 2y(xp + yq + zr), \; xp - yq, \\
q - 2x(xp + yq + zr) \\
r, \; xr, \; yr, \; zr, \; p - 2y(xp + yq + zr), \; xp - yq, \\
q - 2x(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-19p}{}
\begin{equation}\tag{19'}
\left\{
\begin{gathered}
xr, \; yr, \; xp, \; yp, \; xq, \; yq, \; zr, \; x(xp + yq + zr), \\
y(xp + yq + zr) \\
r, \; xr, \; yr, \; xp, \; yp, \; xq, \; yq, \; zr, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-21p}{}
\begin{equation}\tag{21'}
\left\{
\begin{gathered}
xr, \; yr, \; xq, \; xp - yq, \; yp, \; xp + yq - czr, \; x(xp + yq + zr), \\
y(xp + yq + zr) \\
xr, \; yr, \; xq, \; xp - yq, \; yp, \; xp + yq + r, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-13-Eq-22p}{}
\begin{equation}\tag{22'}
\left\{
\begin{gathered}
r, \; xr, \; yr, \; xq, \; xp - yq, \; yp, \; xp + yq - czr, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\Folio{247}{Kapitel 13}{lie-III-contents}{\PrintNumber{247}{247}}
\hypertarget{lie-tg-III-de-Kap-13-Eq-24p}{}
\begin{equation}\tag{24'}
\left\{
\begin{aligned}
& xr, \; yr, \; xq, \; xp - yq, \; yp, \; zr, \; x(xp + yq + zr), \; y(xp + yq + zr) \\
& r, \; xr, \; yr, \; xq, \; xp - yq, \; yp, \; zr, \; x(xp + yq + zr), \; y(xp + yq + zr) \\
& xr, \; yr, \; xq, \; xp - yq, \; yp, \; x(xp + yq + zr), \; y(xp + yq + zr) \\
& r, \; xr, \; yr, \; xq, \; xp - yq, \; yp, \; x(xp + yq + zr), \; y(xp + yq + zr).
\end{aligned}
\right.
\end{equation}
Es sind das die Repräsentanten aller Typen von projectiven Gruppen, bei denen ein Punkt, aber keine Ebene invariant bleibt.

Die Gruppen $(8')$ lassen den Cylinder: $4xy - 1 = 0$ invariant, sie erhalten eine etwas einfachere Form, wenn man: $y - \frac{1}{2}x^2 = 0$ zum invarianten Cylinder wählt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-192}{S.~192}}).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{59}
\begin{center}\gesperrt{Die projectiven Gruppen des Raumes, die eine Gerade invariant lassen.}\end{center}

Jede der $\infty^4$ Geraden des Raumes gestattet eine elfgliedrige projective Gruppe; verlegen wir die Gerade durch eine projective Transformation derart, dass sie in die Axe des Ebenenbüschels: $z = \mathrm{const.}$ übergeht, so erhält die zugehörige elfgliedrige projective Gruppe die Gestalt:
\hypertarget{lie-tg-III-de-Kap-13-Eq-25}{}
\begin{equation}\tag{25}
p, \; q, \; r, \; xp, \; yp, \; zp, \; xq, \; yq, \; zq, \; zr, \; z(xp + yq + zr).
\end{equation}
Es handelt sich also jetzt darum, die Untergruppen der Gruppe (25) zu bestimmen.

Statt die Untergruppen der Gruppe (25) selbst zu bestimmen, suchen wir zunächst die Untergruppen einer gewissen gleichzusammengesetzten Gruppe des vierfach ausgedehnten Raumes $R_4$. Zu dieser Gruppe des $R_4$ gelangen wir folgendermassen:

Die Gerade des Raumes $x, y, z$ kann auch als ein ausgearteter linearer Complex dieses Raumes aufgefasst werden, denn die $\infty^3$ Geraden, die eine feste Gerade schneiden. bilden einen ausgearteten linearen Complex.
Zum Beispiel stellt die Gleichung:
\hypertarget{lie-tg-III-de-Kap-13-Eq-26}{}
\begin{equation}\tag{26}
dz + \lambda(x\,dy - y\,dx) = 0
\end{equation}
so lange $\lambda \neq 0$ ist, einen nicht ausgearteten Complex dar, ist aber $\lambda = 0$, so stellt sie den ausgearteten Complex aller Geraden dar, welche die Axe des Ebenenbüschels: $z = \mathrm{const.}$ treffen. Dem entsprechend geht die zehngliedrige projective Gruppe des linearen Complexes (26) (vgl. \mbox{\hyperlink{lie-tg-III-de-S-125}{S.~125}}) für $\lambda = 0$ in eine zehngliedrige Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{gathered}
p, \; q, \; r, \; xq, \; xp - yq, \; yp, \; xp + yq + 2zr, \; zp, \; zq, \\
z(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
über, die in der Gruppe (25) als invariante Untergruppe enthalten ist.

\Folio{248}{Kapitel 13}{lie-III-contents}{\PrintNumber{248}{248}}
Nun ist die zehngliedrige Gruppe eines nicht ausgearteten linearen Complexes nach \mbox{\hyperlink{lie-tg-III-de-S-140}{S.~140}} gleichzusammengesetzt mit der Gruppe aller conformen Transformationen des Raumes $x, y, z$, diese letztere Gruppe aber ist ihrerseits gleichzusammengesetzt mit der projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades im $R_4$ oder, was auf dasselbe hinauskommt, mit der Gruppe der nichteuklidischen Bewegungen des $R_4$; wir werden später auf diesen Zusammenhang zurückkommen (in \mbox{\hyperlink{lie-tg-III-de-Kap-18}{Kap.~18}}). Demnach ist auch die Gruppe eines nicht ausgearteten Complexes im $R_3$ gleichzusammengesetzt mit der Gruppe der nichteuklidischen Bewegungen im $R_4$. Es liegt daher recht nahe zu vermuthen, dass die Gruppe (27) als Ausartung der Gruppe des linearen Complexes mit der Gruppe der Euklidischen Bewegungen im $R_4$ gleichzusammengesetzt ist, denn diese letztere Gruppe ist ja eine Ausartung der Gruppe der nichteuklidischen Bewegungen. Die Gruppe (25) selbst wird dann gleichzusammengesetzt sein mit der Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen im $R_4$.

In der That verhält es sich so. Die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen im $R_4$ besteht aus allen projectiven Transformationen des $R_4$, bei denen die unendlich ferne ebene dreifach ausgedehnte Mannigfaltigkeit $M_3$ des $R_4$ und in dieser $M_3$ eine nicht ausgeartete Fläche zweiten Grades in Ruhe bleibt. Sind $x_1, x_2, x_3, x_4$ rechtwinklige Coordinaten des $R_4$, ist ferner $t = 0$ die Gleichung der unendlich fernen ebenen $M_3$ und sind endlich:
\hypertarget{lie-tg-III-de-Kap-13-Eq-28}{}
\begin{equation}\tag{28}
t = 0, \quad x_1 x_2 - x_3 x_4 = 0
\end{equation}
die Gleichungen der invarianten Fläche zweiten Grades in dieser $M_3$, so hat die genannte Gruppe des $R_4$ die folgende Gestalt\EDNote{fn28}{248}{*)}{In Bd. 5 der Math. Annalen hat \gesperrt{Lie} gezeigt, dass die allgemeine projective Gruppe des dreifach ausgedehnten Raumes mit der Gruppe aller Berührungstransformationen, die Krümmungslinien in Krümmungslinien überführen, isomorph ist; gleichzeitig bemerkte er, dass die zuerst genannte Gruppe mit der Gruppe aller conformen Transformationen des vierfach ausgedehnten Raumes gleichzusammengesetzt ist. Er zeigte ferner, dass die grösste projective Gruppe des $R_3$, die eine Gerade invariant lässt, mit der Gruppe aller Aehnlichkeitstransformationen des $R_4$ gleichzusammengesetzt ist. In Bd. 10 des norwegischen Archivs führte er sodann die Bestimmung aller projectiven Gruppen des $R_3$, die eine Gerade invariant lassen, auf die Bestimmung aller Gruppen von Aehnlichkeitstransformationen des $R_4$ zurück.}:
\hypertarget{lie-tg-III-de-Kap-13-Eq-29}{}
\begin{equation}\tag{29}
\left\{
\begin{gathered}
p_1, \; p_2, \; p_3, \; p_4, \quad x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4 = U \\
x_4 p_1 + x_2 p_3 = S_1, \qquad x_3 p_1 + x_2 p_4 = T_1 \\
x_1 p_1 - x_2 p_2 + x_3 p_3 - x_4 p_4 = S_2, \quad x_1 p_1 - x_2 p_2 - x_3 p_3 + x_4 p_4 = T_2 \\
x_3 p_2 + x_1 p_4 = S_3, \qquad x_4 p_2 + x_1 p_3 = T_3.
\end{gathered}
\right.
\end{equation}
\Folio{249}{Kapitel 13}{lie-III-contents}{\PrintNumber{249}{249}}Diese Gruppe ist wirklich mit der Gruppe (25) gleichzusammengesetzt. Man erkennt das sofort, wenn man die infinitesimalen Transformationen beider Gruppen einander in der Weise zuordnet, wie es die nachstehende Tabelle angiebt:
\hypertarget{lie-tg-III-de-Kap-13-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
\begin{alignedat}{3}
S_1 &\equiv xq, &\quad S_2 &\equiv yq - xp, &\quad S_3 &\equiv yp \\
T_1 &\equiv r, &\quad T_2 &\equiv xp + yq + 2zr, &\quad T_3 &\equiv -z(xp + yq + zr) \\
p_1 &\equiv q, &\quad p_2 &\equiv -zp,\quad p_3 \equiv -zq, &\quad p_4 &\equiv p
\end{alignedat} \\
U \equiv xp + yq.
\end{gathered}\right.
\end{equation}

Die Beziehung zwischen beiden Gruppen wird noch klarer, wenn man Folgendes beachtet: Die Transformationen: $S_1, S_2, S_3$ lassen die $\infty^1$ Erzeugenden:
\hypertarget{lie-tg-III-de-Kap-13-Eq-31}{}
\begin{equation}\tag{31}
t = 0,\quad \lambda x_1 - \mu x_3 = 0,\quad \mu x_2 - \lambda x_4 = 0
\end{equation}
der Fläche (28) invariant --- bei den ihnen entsprechenden Transformationen der Gruppe (25) bleiben alle Ebenen des Büschels: $z = \mathrm{const.}$ in Ruhe. Andrerseits lassen die Transformationen: $T_1, T_2, T_3$ alle $\infty^1$ Erzeugenden:
\hypertarget{lie-tg-III-de-Kap-13-Eq-32}{}
\begin{equation}\tag{32}
t = 0,\quad \lambda x_1 - \mu x_4 = 0,\quad \mu x_2 - \lambda x_3 = 0
\end{equation}
der Fläche (28) stehen --- die entsprechenden Transformationen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} halten alle Punkte auf der Axe des Ebenenbüschels: $z = \mathrm{const.}$ fest. Endlich bleiben bei den Transformationen: $p_1,\allowbreak{} p_2,\allowbreak{} p_3,\allowbreak{} p_4,\allowbreak{} U$ alle Punkte der unendlich fernen ebenen $M_3$, also auch alle Erzeugenden der Fläche (28) in Ruhe --- die entsprechenden Transformationen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} halten alle Ebenen $z = \mathrm{const.}$ und alle Punkte auf der Axe dieses Ebenenbüschels fest.

Wir sehen hieraus, dass den $\infty^1$ Ebenen durch die Gerade, die bei der Gruppe (25) invariant bleibt, die $\infty^1$ Erzeugenden (31) der Fläche (28) zugeordnet sind, und den $\infty^1$ Punkten der genannten Geraden die $\infty^1$ Erzeugenden (32) der Fläche (28).

Den Zusammenhang zwischen den beiden Gruppen (25) und (29) wollen wir zunächst benutzen, um eine dualistische Transformation des Raumes $x, y, z$ aufzustellen, bei der die Gruppe (25) invariant bleibt.

Bei der Transformation:
\hypertarget{lie-tg-III-de-Kap-13-Eq-33}{}
\begin{equation}\tag{33}
x_1' = x_1,\quad x_2' = x_2,\quad x_3' = x_4,\quad x_4' = x_3
\end{equation}
bleibt nämlich die Fläche (28) invariant, es werden aber ihre beiden Schaaren von Erzeugenden mit einander vertauscht; zu gleicher Zeit bleibt die Gruppe (29) invariant, es werden aber ihre infinitesimalen Transformationen unter einander vertauscht. Im Raume $x, y, z$ entspricht nun der Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-33}{(33)} eine gewisse Transformation, bei der die Ebenen: $z = \mathrm{const.}$ mit den Punkten ihrer Axe vertauscht
\Folio{250}{Kapitel 13}{lie-III-contents}{\PrintNumber{250}{250}}werden. Diese Transformation erhalten wir, wenn wir die infinitesimalen Transformationen der Gruppe (25) einander so zuordnen, wie die entsprechenden infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)} einander durch die Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-33}{(33)} zugeordnet werden. Auf diese Weise bekommen wir für die gesuchte Transformation des Raumes $x, y, z$ die Gleichungen:
\begin{alignat*}{2}
x'q' &= r, &\quad &y'q' - x'p' = xp + yq + 2zr \\
r' &= xq, &\quad &x'p' + y'q' + 2z'r' = yq - xp
\end{alignat*}
und die Transformation selbst wird:
\hypertarget{lie-tg-III-de-Kap-13-Eq-34}{}
\begin{equation}\tag{34}
\left\{\begin{aligned}
x' &= \frac{r}{q}, & y' &= \frac{xp + yq + zr}{q}, & z' &= -\frac{p}{q} \\
p' &= -zq, & q' &= q, & r' &= xq.
\end{aligned}\right.
\end{equation}
Sie ist eine homogene Berührungstransformation, die aus der Gleichung:
\hypertarget{lie-tg-III-de-Kap-13-Eq-35}{}
\begin{equation}\tag{35}
y' - y + xz' - x'z = 0
\end{equation}
abgeleitet ist (vgl. Abschn. II, Theor. 15, S.~150). Da nun die Gleichung \hyperlink{lie-tg-III-de-Kap-13-Eq-35}{(35)} augenscheinlich einen linearen Complex bestimmt, so ist die Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-34}{(34)} offenbar nichts andres als die dualistische Transformation, die zu diesem linearen Complexe gehört.

Damit ist wirklich eine dualistische Transformation des Raumes $x, y, z$ gefunden, bei der die Gruppe (25) invariant bleibt.

Wir gehen jetzt dazu über, die Untergruppen der $G_{11}$ (29) zu bestimmen; haben wir die gefunden, so können wir vermöge der Tabelle \hyperlink{lie-tg-III-de-Kap-13-Eq-30}{(30)} sofort alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} hinschreiben.

Wesentlich erleichtert wird uns die Untersuchung der $G_{11}$ (29) dadurch, dass die infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-36}{}
\begin{equation}\tag{36}
S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; T_3,\; U
\end{equation}
eine siebengliedrige Untergruppe $G_7$ von \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)} erzeugen, die mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-37}{}
\begin{equation}\tag{37}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q,\; r
\end{equation}
gleichzusammengesetzt ist, denn von dieser letzteren Gruppe haben wir auf \mbox{\hyperlink{lie-tg-III-de-S-207}{S.~207}} ff. alle Untergruppen bestimmt. Allerdings betrachteten wir damals in der Gruppe (37) $x$ und $y$ als gleichberechtigt, aber das schadet nichts, denn es kommt auf dasselbe hinaus, als wenn wir die beiden Schaaren von Erzeugenden der Fläche (28) als gleichberechtigt ansehen, und das wieder ist gleichbedeutend mit der Ausführung der dualistischen Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-34}{(34)}.

Zur Bestimmung aller Untergruppen der $G_{11}$ (29) führen uns nun ähnliche Betrachtungen wie auf \mbox{\hyperlink{lie-tg-III-de-S-211}{S.~211}} und auf \mbox{\hyperlink{lie-tg-III-de-S-237}{S.~237}} f. Wir können uns daher kurz fassen.

\Folio{251}{Kapitel 13}{lie-III-contents}{\PrintNumber{251}{251}}
Jede Untergruppe $g$ der $G_{11}$ enthält erstens gewisse etwa $m$ unabhängige infinitesimale Transformationen:
\[
X_k f + \alpha_{k1} p_1 + \alpha_{k2} p_2 + \alpha_{k3} p_3 + \alpha_{k4} p_4 \range{k = 1 \ldots m},
\]
wo $X_1 f \ldots X_m f$ eine $m$-gliedrige Untergruppe der $G_7$ (36) erzeugen, und zweitens gewisse freie Translationen:
\[
\beta_{j1} p_1 + \beta_{j2} p_2 + \beta_{j3} p_3 + \beta_{j4} p_4 \range{j = 1 \ldots l},
\]
die für sich genommen eine invariante Untergruppe von $g$ erzeugen. Dabei können wir voraussetzen, dass die Gruppe: $X_1 f \ldots X_m f$ eine der Normalformen besitzt, die in der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-209}{S.~209}} f. verzeichnet sind.

Um zu entscheiden, was für freie Translationen in $g$ auftreten können, muss man untersuchen, was für ebene Mannigfaltigkeiten die Gruppe: $X_1 f \ldots X_m f$ auf der unendlich fernen ebenen $M_3$ des $R_4$ invariant lässt. Jeder solchen Mannigfaltigkeit entspricht eine gewisse Gruppe von Translationen, die von den freien Translationen der Gruppe $g$ erzeugt sein kann. Man braucht aber in vielen Fällen nicht alle die betreffenden Mannigfaltigkeiten zu berücksichtigen, denn es kann in der Gruppe (36) Transformationen geben, bei denen die Gruppe: $X_1 f \ldots X_m f$ invariant bleibt, während die bewussten Mannigfaltigkeiten unter einander vertauscht werden; überdies ist nicht zu vergessen, dass die beiden Schaaren von Erzeugenden der $F_2$ (28) als gleichberechtigt betrachtet werden.

Hat man unter den verschiedenen Gruppen von freien Translationen, die in $g$ auftreten können, eine gewählt, etwa die Gruppe $\gamma$, so muss man noch alle Gruppen $g$ bestimmen, die gerade die Translationen von $\gamma$ frei enthalten. Durch Combination findet man zunächst, dass gewisse von den Constanten $\alpha_{k1},\allowbreak{} \alpha_{k2},\allowbreak{} \alpha_{k3},\allowbreak{} \alpha_{k4}$ verschwinden; die noch übrig bleibenden kann man wenigstens zum Theil durch geeignete Transformationen der $G_{11}$ (29) wegschaffen, man darf aber dabei nur solche Transformationen der $G_{11}$ benutzen, bei denen sowohl die Gruppe $\gamma$ als die $(m + 4)$-gliedrige Gruppe:
\[
X_1 f \ldots X_m f,\quad p_1 \ldots p_4
\]
invariant bleibt.

Jetzt wollen wir noch in einer Tabelle für jede der verschiedenen Normalformen der Gruppe: $X_1 f \ldots X_m f$ angeben, welche freien Translationen auftreten können. Wir geben dabei jedesmal an, wie die Gruppe: $X_1 f \ldots X_m f$ die $F_2$ (28) transformirt.

I. \textit{Die $F_2$ wird sechsgliedrig transformirt:}
\[
S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; T_3;\quad S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; T_3,\; U;
\]
freie Translationen: keine; alle.

\Folio{252}{Kapitel 13}{lie-III-contents}{\PrintNumber{252}{252}}
II. \textit{Die $F_2$ fünfgliedrig}, eine Erzeugende der einen Schaar bleibt fest:
\[
S_1,\; S_2,\; S_3,\; T_1,\; T_2 + aU;\quad S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; U;
\]
freie Translationen: keine; $p_1, p_4$; alle.

III. \textit{Die $F_2$ viergliedrig:}

A) Eine doppeltzählende Erzeugende der einen Schaar bleibt fest:
\[
S_1,\; S_2,\; S_3,\; T_1;\quad S_1,\; S_2,\; S_3,\; T_1 + U;\quad S_1,\; S_2,\; S_3,\; T_1,\; U;
\]
freie Translationen: keine; $p_1, p_4$; alle.

B) Zwei Erzeugende der einen Schaar fest:
\[
S_1,\; S_2,\; S_3,\; T_2 + aU;\quad S_1,\; S_2,\; S_3,\; T_2,\; U;
\]
Translationen: keine; $p_1, p_4$; alle.

C) Von jeder Schaar eine Erzeugende:
\[
S_1,\; S_2 + aU,\; T_1,\; T_2 + bU;\quad S_1,\; S_2,\; T_1,\; T_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

IV. \textit{Die $F_2$ dreigliedrig:}

A) Alle Erzeugenden der einen Schaar:
\[
S_1,\; S_2,\; S_3;\quad S_1,\; S_2,\; S_3,\; U.
\]
Translationen: keine; $p_1, p_4$; alle.

B) Eine Erzeugende der einen, eine doppeltzählende der andern Schaar:
\[
S_1,\; S_2 + aU,\; T_1;\quad S_1,\; S_2 + aU,\; T_1 + U;\quad S_1,\; S_2,\; T_1,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

C) Eine Erzeugende der einen, zwei der andern Schaar:
\[
S_1,\; S_2 + aU,\; T_2 + bU;\quad S_1,\; S_2,\; T_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_4$; $p_1, p_{\unclear{3}}$; $p_1, p_3, p_4$; alle.

D) Von jeder Schaar eine Erzeugende:
\[
S_1,\; S_2 + cT_2 + aU,\; T_1\;(c \neq 0);\quad S_1,\; S_2 + cT_2,\; T_1,\; U\;(c \neq 0);
\]
Translationen: keine; $p_1$; $p_1, p_4$; $p_1, p_3, p_4$; alle. Ist $c = 1$, so bleiben noch $\infty^1$ Tangenten der $F_2$ in Ruhe; es können daher auch die Translationen: $p_1, p_3 + p_4$ frei auftreten.

E) Ein Punkt ausserhalb der Fläche nebst seiner Polarebene:
\[
S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3;\quad S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U;
\]
Translationen: keine; $p_3 - p_4$; $p_1, p_2, p_3 + p_4$; alle.

V. \textit{Die $F_2$ zweigliedrig.}

A) Von der einen Schaar eine, von der andern alle Erzeugende:
\[
S_1,\; S_2 + aU;\quad S_1,\; S_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1 p_4$; $p_1, p_3, p_4$; alle.

\Folio{253}{Kapitel 13}{lie-III-contents}{\PrintNumber{253}{253}}
B) Von der einen Schaar eine Erzeugende, von der andern eine doppeltzählende:
\[
S_1,\; S_2 + T_1 + aU;\quad S_1,\; S_2 + T_1,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

C) Von der einen Schaar eine Erzeugende, von der andern zwei:
\[
S_1,\; S_2 + cT_2 + aU\;(c \neq 0);\quad S_1,\; S_2 + cT_2,\; U\;(c \neq 0);
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; alle; ist $c = 1$, so kommt noch der Fall: $p_1, p_3 + p_4$ hinzu.

D) Von jeder Schaar eine Erzeugende und in der hierdurch bestimmten Tangentialebene noch ein Punkt ausserhalb der $F_2$:
\[
S_1 + T_1,\; S_2 + T_2 + aU;\quad S_1 + T_1,\; S_2 + T_2,\; U;
\]
Translationen: keine; $p_1$; $p_3 - p_4$; $p_1,\allowbreak{} p_3 + \lambda p_4$; $p_1, p_3, p_4$; $p_1, p_2, p_3 + p_4$; alle.

E) Von jeder Schaar eine doppeltzählende Erzeugende:
\[
S_1,\; T_1;\quad S_1,\; T_1 + U;\quad S_1 + U,\; T_1 + U;\quad S_1,\; T_1,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_3 + p_4$; $p_1, p_3, p_4$; alle.

F) Von der einen Schaar eine doppeltzählende, von der andern zwei:
\[
S_1,\; T_2 + aU;\quad S_1 + U,\; T_2 + aU;\quad S_1,\; T_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

G) Von jeder Schaar zwei:
\[
S_2 + aU,\; T_2 + bU;\quad S_2,\; T_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_2$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

VI. \textit{Die $F_2$ eingliedrig:}

A) Von der einen Schaar eine doppeltzählende Erzeugende, von der andern alle:
\[
S_1;\quad S_1 + U;\quad S_1,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3 + p_4$; $p_1, p_3, p_4$; alle.

B) Von jeder Schaar eine doppeltzählende:
\[
S_1 + T_1;\quad S_1 + T_1 + U;\quad S_1 + T_1,\; U;
\]
Translationen: keine; $p_1$; $p_3 - p_4$; $p_1,\allowbreak{} p_3 + \lambda p_4$; $p_1, p_3, p_4$; $p_1, p_2, p_3 + p_4$; alle.

C) Von der einen Schaar eine doppelt zählende, von der andern zwei:
\[
S_1 + T_2 + aU;\quad S_1 + T_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

\Folio{254}{Kapitel 13}{lie-III-contents}{\PrintNumber{254}{254}}
D) Von der einen Schaar zwei, von der andern alle:
\[
S_2 + aU;\quad S_2,\; U;
\]
Translationen: keine; $p_1$; $p_1, p_2$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; alle.

E) Von jeder Schaar zwei:
\[
S_2 + cT_2 + aU\;(c \neq 0);\quad S_2 + cT_2,\; U\;(c \neq 0);
\]
Translationen: keine; $p_1$; $p_1, p_2$; $p_1, p_4$; $p_1, p_3, p_4$; alle. Ist $c = 1$, so kommt noch der Fall: $p_1, p_3 + p_4$ hinzu.

VII. \textit{Die $F_2$ nullgliedrig:}

Die Gruppe: $X_1 f \ldots X_m f$ hat hier entweder die Form $U$ oder sie schrumpft auf die identische Transformation zusammen.

Freie Translationen: keine; $p_1$; $p_3 - p_4$; $p_1, p_4$; $p_1, p_3 + p_4$; $p_1, p_2$; $p_1, p_3, p_4$; $p_1, p_2, p_3 + p_4$; alle.

Hiermit ist alles soweit vorbereitet, dass man durch ziemlich einfache Rechnungen alle Untergruppen der $G_{11}$ (29) auf Normalformen bringen kann. Hat man das gethan, so findet man vermöge der Tabelle \hyperlink{lie-tg-III-de-Kap-13-Eq-30}{(30)} auf \mbox{\hyperlink{lie-tg-III-de-S-249}{S.~249}} sogleich Normalformen für die Untergruppen der Gruppe (25). Doch darf man nicht vergessen, dass bei der Bestimmung aller Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)} die beiden Schaaren von Erzeugenden der Fläche als gleichberechtigt angesehen worden sind, man muss daher zu den Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)}, die man erhält, noch die dualistischen hinzufügen, am besten mit Benutzung der dualistischen Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-34}{(34)}. Uebrigens ist es keineswegs nöthig, zu allen Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} die dualistischen hinzuzufügen, in einer Anzahl von Fällen liefert die dualistische Transformation \hyperlink{lie-tg-III-de-Kap-13-Eq-34}{(34)} keine neuen Gruppen.

Auf diese Weise findet man Normalformen für alle Untergruppen der Gruppe (25) und damit Repräsentanten für alle Typen solcher projectiver Gruppen des Raumes $x, y, z$, die eine Gerade invariant lassen. Aber man erhält im Allgemeinen für jeden solchen Typus mehrere Repräsentanten. Die Gruppen, die man findet, sind nämlich zwar innerhalb der Gruppe (25) nicht mit einander gleichberechtigt, aber es kann unter ihnen solche geben, die innerhalb der fünfzehngliedrigen allgemeinen projectiven Gruppe mit einander gleichberechtigt sind. Man hat daher bei jeder einzelnen der gefundenen Gruppen zu untersuchen, ob sie ausser der Axe des Ebenenbüschels: $z = \mathrm{const.}$ noch eine andre Gerade invariant lässt. Thut sie das nicht, so ist ist sie innerhalb der allgemeinen projectiven Gruppe mit keiner andern der gefundenen Gruppen gleichberechtigt; thut sie es, so führt man
\Folio{255}{Kapitel 13}{lie-III-contents}{\PrintNumber{255}{255}}die betreffende Gerade durch eine projective Transformation in die Axe des Ebenenbüschels: $z = \mathrm{const.}$ über und erkennt dann leicht, ob die Untergruppe durch geeignete Wahl dieser Transformation in eine andere der gefundenen Untergruppen verwandelt werden kann.

Wir haben nunmehr gezeigt, wie man alle projectiven Gruppen finden kann, die eine Gerade invariant lassen und sogar die Mittel angegeben, um für jeden Typus von solchen Gruppen einen und nur einen Repräsentanten zu erhalten. Die wirkliche Durchführung der erforderlichen Rechnungen unterlassen wir und begnügen uns damit, alle projectiven Gruppen aufzustellen, die zwar eine Gerade, aber weder eine Ebene noch einen Punkt in Ruhe lassen.

Soll eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} keinen Punkt und auch keine Ebene invariant lassen, so darf die ihr entsprechende Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)} jedenfalls keine Erzeugende der $F_2$ (28) invariant lassen, es kommen daher nur die beiden Fälle: I und IV, E in Betracht.

Im ersten Falle enthält die betreffende Untergruppe jedenfalls sechs infinitesimale Transformationen von der Form:
\begin{gather*}
S_i + \alpha_{i1} p_1 + \cdots + \alpha_{i4} p_4, \quad T_i + \beta_{i1} p_1 + \cdots + \beta_{i4} p_4 \\
\range{i = 1, 2, 3}
\end{gather*}
und ausserdem möglicherweise noch eine von der Form:
\[
U + \alpha_1 p_1 + \cdots + \alpha_4 p_4.
\]
Freie Translationen treten entweder gar keine auf oder alle.

Kommen alle Translationen frei vor, so haben wir die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-38}{}
\begin{equation}\tag{38}
\left\{\begin{aligned}
&S_1, S_2, S_3, T_1, T_2, T_3,\; p_1, p_2, p_3, p_4 \\
&S_1, S_2, S_3, T_1, T_2, T_3, U, p_1, p_2, p_3, p_4.
\end{aligned}\right.
\end{equation}
Kommt keine freie Translation vor und tritt $U + \cdots$ nicht auf, so macht man $\alpha_{21} \allowbreak{}\ldots \alpha_{24}$ durch Einführung neuer $x_1 \ldots x_4$ gleich Null und erkennt sodann durch Combination, dass alle $\alpha$ und $\beta$ verschwinden; tritt die Transformation $U + \cdots$ auf, so bringt man sie zuerst durch Einführung neuer $x_1 \ldots x_4$ auf die Form $U$ und findet nachher durch Combination, dass alle $\alpha$ und $\beta$ null werden. Das giebt die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-39}{}
\begin{equation}\tag{39}
\left\{\begin{aligned}
&S_1, S_2, S_3, T_1, T_2, T_3 \\
&S_1, S_2, S_3, T_1, T_2, T_3, U.
\end{aligned}\right.
\end{equation}

Im zweiten Falle enthält die betreffende Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)} jedenfalls drei Transformationen von der Form:
\Folio{256}{Kapitel 13}{lie-III-contents}{\PrintNumber{256}{256}}\[
S_l + T_i + \alpha_{i1} p_1 + \cdots + \alpha_{i4} p_4 \range{i = 1, 2, 3},
\]
wozu noch eine von der Form:
\[
U + \alpha_1 p_1 + \cdots + \alpha_4 p_4
\]
treten kann. Freie Translationen kommen nach \mbox{\hyperlink{lie-tg-III-de-S-252}{S.~252}} entweder nicht vor oder es kommt $p_3 - p_4$ vor oder $p_1, p_2, p_3 + p_4$ oder endlich alle: $p_1, p_2, p_3, p_4$.

Tritt $U + \cdots$ auf, so bekommen wir ohne Weiteres die Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{aligned}
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U,\; p_3 - p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U,\; p_1,\; p_2,\; p_3 + p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U,\; p_1,\; p_2,\; p_3,\; p_4.
\end{aligned}\right.
\end{equation}
Tritt $U + \cdots$ nicht auf, so ist eine kleine Rechnung nöthig.

Es gebe zunächst keine freien Translationen. Durch Einführung neuer $x_1$ und $x_2$ macht man $\alpha_{21}$ und $\alpha_{22}$ gleich Null. Combinirt man dann $S_1 + T_1 + \cdots$ und $S_3 + T_3 + \cdots$ mit $S_2 + T_2 + \cdots$, so kommt:
\begin{align*}
&2(S_1 + T_1) + 2\alpha_{11} p_1 - 2\alpha_{12} p_2 - (\alpha_{23} + \alpha_{24}) p_1 \\
&2(S_3 + T_3) - 2\alpha_{31} p_1 + 2\alpha_{32} p_2 + (\alpha_{23} + \alpha_{24}) p_2,
\end{align*}
also ergiebt sich:
\[
\alpha_{12} = \alpha_{13} = \alpha_{14} = \alpha_{31} = \alpha_{33} = \alpha_{34} = 0, \quad \alpha_{23} + \alpha_{24} = 0.
\]
Ferner wird:
\[
(S_1 + T_1 + \alpha_{11} p_1,\; S_3 + T_3 + \alpha_{32} p_2) = -(S_2 + T_2) + (\alpha_{11} - \alpha_{32})(p_3 + p_4),
\]
demnach muss $\alpha_{23} = \alpha_{24} = 0$ sein und $\alpha_{11} = \alpha_{32}$. Durch Einführung eines neuen $x_4$ wird endlich $\alpha_{11}$ und damit auch $\alpha_{32} = 0$ und wir finden die Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-41}{}
\begin{equation}\tag{41}
S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3.
\end{equation}
In den übrigen Fällen ergeben sich auf genau dieselbe Weise die Gruppen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-42}{}
\begin{equation}\tag{42}
\left\{\begin{aligned}
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; p_3 - p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; p_1,\; p_2,\; p_3 + p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; p_1,\; p_2,\; p_3,\; p_4.
\end{aligned}\right.
\end{equation}
Damit sind alle Untergruppen der $G_{11}$ (29) gefunden, die keine Erzeugende der Fläche (28) in Ruhe lassen.

Die Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)}, die den Gruppen (38) bis (42) entsprechen, lauten folgendermassen:
\Folio{257}{Kapitel 13}{lie-III-contents}{\PrintNumber{257}{257}}
\hypertarget{lie-tg-III-de-Kap-13-Eq-43}{}
\begin{equation}\tag{43}
\left\{\begin{aligned}
&xq, xp - yq, yp, r, xp + yq + 2zr, z(xp + yq + zr) \\
&xq, xp - yq, yp, r, xp + yq + 2zr, z(xp + yq + zr), xp + yq \\
&xq, xp - yq, yp, r, xp + yq + 2zr, z(xp + yq + zr), p, q, zp, zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr) \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), p + zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq, p + zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), q, zp, p - zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq, q, zp, p - zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), p, q, zp, zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq, p, q, zp, zq.
\end{aligned}\right.
\end{equation}
Es sind das zusammen mit der Gruppe (25) selbst die Repräsentanten aller Typen von projectiven Gruppen, bei denen eine Gerade, aber weder ein Punkt noch eine Ebene invariant bleibt.

Zum Schlusse wollen wir noch alle invarianten Untergruppen der Gruppe (29) bestimmen, um die invarianten Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} angeben zu können.

Die Gruppe (29) lässt auf der unendlich fernen ebenen $M_3$ keine ebene Mannigfaltigkeit invariant, jede ihrer invarianten Untergruppen enthält daher entweder alle Translationen $p_1 \;.\;.\; p_4$
oder gar keine. Enthielte sie gar keine, so hätten alle ihre infinitesimalen Transformationen die Form:
\[
\alpha_1 S_1 + \alpha_2 S_2 + \alpha_3 S_3 + \beta_1 T_1 + \beta_2 T_2 + \beta_3 T_3 + \sum_{1}^{4}{}^{i} \gamma_i p_i,
\]
wo die $\alpha, \beta$ nicht alle verschwinden dürften, durch Combination mit $p_1 \ldots p_4$ käme man aber sofort auf einen Widerspruch; also muss sie alle Translationen enthalten.

Die Translationen $p_1 \ldots p_4$ erzeugen, für sich genommen, schon eine invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)}. Umfasst nun eine invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-29}{(29)} ausser $p_1 \ldots p_4$ noch andre infinitesimale Transformationen, so kann man die stets so wählen, dass sie eine invariante Untergruppe der $G_7$ (36) erzeugen, die invarianten Untergruppen dieser $G_7$ können wir aber nach \mbox{\hyperlink{lie-tg-III-de-S-210}{S.~210}} sofort hinschreiben. Demnach ergiebt sich, dass unsre $G_{11}$ (29) die folgenden invarianten Untergruppen enthält:
\hypertarget{lie-tg-III-de-Kap-13-Eq-44}{}
\begin{equation}\tag{44}
\left\{\begin{aligned}
&p_1, p_2, p_3, p_4;\ p_1, p_2, p_3, p_4, U \\
&p_1, p_2, p_3, p_4,\; S_1, S_2, S_3;\ p_1, p_2, p_3, p_4, S_1, S_2, S_3, U \\
&p_1, p_2, p_3, p_4,\; T_1, T_2, T_3;\ p_1, p_2, p_3, p_4, T_1, T_2, T_3, U \\
&p_1, p_2, p_3, p_4,\; S_1, S_2, S_3,\; T_1, T_2, T_3.
\end{aligned}\right.
\end{equation}
\Folio{258}{Kapitel 13}{lie-III-contents}{\PrintNumber{258}{258}}Damit sind auch die invarianten Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-25}{(25)} gefunden, wir brauchen sie aber wohl nicht erst hinzuschreiben.

Die Methoden zur Bestimmung aller projectiven Gruppen des Raumes $x, y, z$, die entweder einen Punkt oder eine Gerade oder eine Ebene invariant lassen, sind hiermit zur Genüge besprochen. Wir machen zum Schlusse nochmals darauf aufmerksam, dass die Entwickelungen des gegenwärtigen und des vorhergehenden Paragraphen eine wirksame Prüfung der Rechnungsergebnisse ermöglichen, andrerseits aber ergänzen sie auch einander. In \mbox{\hyperlink{lie-tg-III-de-Par-58}{§~58}} haben wir ja alle projectiven Gruppen bestimmt, die einen Punkt oder eine Ebene, aber keine Gerade invariant lassen --- diese Gruppen mussten uns natürlich in dem gegenwärtigen Paragraphen entgehen. Dagegen konnten die Gruppen, bei denen eine Gerade, aber kein Punkt und auch keine Ebene invariant bleibt, in \mbox{\hyperlink{lie-tg-III-de-Par-58}{§~58}} nicht mit berücksichtigt werden --- sie sind dafür in dem gegenwärtigen aufgestellt.

Hat man alle projectiven Gruppen des Raumes $x, y, z$ bestimmt, so kann man ohne Schwierigkeit auch alle linearen homogenen Gruppen in vier Veränderlichen finden; man braucht zu diesem Zwecke nur die in \mbox{\hyperlink{lie-tg-III-de-Kap-6}{Kapitel~6}} entwickelten Methoden anzuwenden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{60}

Die einzige primitive projective Gruppe des Raumes $x, y, z$, deren Untergruppen wir noch nicht näher untersucht haben, ist die zehngliedrige projective Gruppe eines nicht ausgearteten linearen Complexes\EDNote{fn29}{258}{*)}{In seiner Dissertation (Archiv for Math. og Naturv. Bd. 15, 1892) hat Herr \gesperrt{Knothe} eine sorgfältige Bestimmung aller Untergruppen der genannten Gruppe geliefert. Die Methoden, die er dabei benutzt, rühren von \gesperrt{Lie} her, der Herrn \gesperrt{Knothe} die im Folgenden auseinandergesetzte Behandlung dieses Problems mitgetheilt hatte.}. Wir wollen in aller Kürze angeben, wie man ihre Untergruppen leicht finden kann.

Wird der lineare Complex durch die Gleichung:
\hypertarget{lie-tg-III-de-Kap-13-Eq-45}{}
\begin{equation}\tag{45}
dz + x\,dy - y\,dx = 0
\end{equation}
dargestellt, so lautet nach \mbox{\hyperlink{lie-tg-III-de-S-125}{S.~125}} seine zehngliedrige projective Gruppe folgendermassen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-46}{}
\begin{equation}\tag{46}
\left\{\begin{gathered}
p - yr,\; q + xr,\; r \\
xq,\; xp - yq,\; yp,\; xp + yq + 2zr \\
zp - y(xp + yq + zr),\; zq + x(xp + yq + zr) \\
z(xp + yq + zr).
\end{gathered}\right.
\end{equation}

\Folio{259}{Kapitel 13}{lie-III-contents}{\PrintNumber{259}{259}}
Wie entscheidet man nun, was für Typen von Untergruppen diese Gruppe (46) enthält und wie findet man für jeden Typus einen Repräsentanten?

Unter den primitiven projectiven Gruppen des Raumes $x, y, z$ (s. \mbox{\hyperlink{lie-tg-III-de-S-226}{S.~226}} f.) giebt es offenbar keine, die in der Gruppe eines linearen Complexes enthalten sein kann, demnach ist jede Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)} imprimitiv und lässt daher nach \mbox{\hyperlink{lie-tg-III-de-S-236}{S.~236}} entweder eine gewundene Curve dritter Ordnung oder eine Gerade oder einen Punkt mit der hindurchgehenden Complexebene invariant.

Bleibt bei einer Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)} weder eine Gerade noch ein Punkt invariant, so ist sie nothwendig die dreigliedrige projective Gruppe einer gewundenen Curve dritter Ordnung. Diese Curve muss dem Complex angehören. Da nun bekanntlich jede der $\infty^7$ Curven dritter Ordnung des Complexes durch eine projective Transformation, die den Complex invariant lässt, in jede andre übergeführt werden kann, so sind die betreffenden dreigliedrigen Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)} alle innerhalb (46) mit einander gleichberechtigt und bilden nur einen Typus von Untergruppen. Zum Repräsentanten dieses Typus wählen wir die Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-47}{}
\begin{equation}\tag{47}
\left\{\begin{gathered}
p + 2xq - yr,\; xp + 2yq + 3zr \\
zq + x(xp + yq + zr) - \frac{2}{3} yp
\end{gathered}\right.
\end{equation}
bei der die dem Complexe (45) angehörige Curve dritter Ordnung:
\hypertarget{lie-tg-III-de-Kap-13-Eq-48}{}
\begin{equation}\tag{48}
y = x^2, \quad z = -\frac{x^3}{3}
\end{equation}
invariant bleibt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-186}{S.~186}}).

Lässt eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)} eine Gerade invariant, so ist das entweder eine Nichtcomplexgerade oder eine Complexgerade.

Die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)}, bei der eine Nichtcomplexgerade invariant bleibt, ist sechsgliedrig und kann die Form:
\hypertarget{lie-tg-III-de-Kap-13-Eq-49}{}
\begin{equation}\tag{49}
\left\{\begin{gathered}
xq,\; xp - yq,\; yp \\
r,\; xp + yq + 2zr,\; z(xp + yq + zr)
\end{gathered}\right.
\end{equation}
erhalten, wenn wir als invariante Gerade die Axe des Ebenenbüschels: $z = \mathrm{const.}$ wählen. Die Gruppe (49) ist aber augenscheinlich mit der sechsgliedrigen projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades gleichzusammengesetzt, ihre Untergruppen können daher nach \mbox{\hyperlink{lie-tg-III-de-S-203}{S.~203}} f. sofort angegeben werden und es bleibt nur noch zu untersuchen, ob es unter den so erhaltenen Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-49}{(49)} solche giebt, die innerhalb (46) mit einander gleichberechtigt sind.

Die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)}, bei der eine Complexgerade invariant bleibt, ist siebengliedrig und hat die Form:
\Folio{260}{Kapitel 13}{lie-III-contents}{\PrintNumber{260}{260}}
\hypertarget{lie-tg-III-de-Kap-13-Eq-50}{}
\begin{equation}\tag{50}
\left\{\begin{gathered}
p - yr,\; q + xr,\; xq,\; yq + zr \\
r,\; xp + zr,\; zq + x(xp + yq + zr),
\end{gathered}\right.
\end{equation}
wenn wir zur invarianten Complexgeraden die Axe des Ebenenbüschels: $x = \mathrm{const.}$ wählen. Die Gruppe (50) nun ist gleichzusammengesetzt mit der siebengliedrigen Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen (s. \mbox{\hyperlink{lie-tg-III-de-S-211}{S.~211}}). Man erkennt das aus der Tabelle:
\hypertarget{lie-tg-III-de-Kap-13-Eq-51}{}
\begin{equation}\tag{51}
\left\{\begin{gathered}
r \equiv p,\; q + xr \equiv -r,\; xq \equiv q \\
xp + zr \equiv xp - yq,\; yq + zr \equiv xp + yq + zr \\
p - yr \equiv 2zp + yr,\; zq + x(xp + yq + zr) \equiv -(2zq + xr)
\end{gathered}\right.
\end{equation}
in der beide Gruppen holoedrisch isomorph auf einander bezogen sind. Auf Grund der Entwickelungen auf \mbox{\hyperlink{lie-tg-III-de-S-211}{S.~211}} ff. können wir daher ohne Weiteres alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-50}{(50)} hinschreiben und es bleibt wieder nur zu untersuchen, ob gewisse unter den so erhaltenen Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-50}{(50)} innerhalb der Gruppe (46) mit einander gleichberechtigt sind.

Jetzt fehlen nur noch die Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)}, die einen Punkt mit seiner Polarebene invariant lassen, aber keine Gerade.

Wählen wir zum invarianten Punkt den Pol der unendlich fernen Ebene in Bezug auf unsern Complex, so hat die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)}, bei der unser Punkt invariant bleibt, die Form:
\hypertarget{lie-tg-III-de-Kap-13-Eq-52}{}
\begin{equation}\tag{52}
\left\{\begin{gathered}
p - yr,\; q + xr,\; r, \\
xq,\; xp - yq,\; yp,\; xp + yq + 2zr.
\end{gathered}\right.
\end{equation}
Wir müssen daher noch alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-52}{(52)} bestimmen, die keine Gerade invariant lassen.

Die Gruppe (52) enthält eine eingliedrige invariante Untergruppe, nämlich $r$, die sechsgliedrige Gruppe:
\hypertarget{lie-tg-III-de-Kap-13-Eq-53}{}
\begin{equation}\tag{53}
p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq
\end{equation}
ist daher augenscheinlich meroedrisch isomorph mit ihr. Ueberdies erkennt man leicht, dass (53) aufgefasst als projective Gruppe einer Ebene $x, y$ die unendlich fernen Punkte dieser Ebene genau so transformirt, wie (52) die $\infty^1$ Complexgeraden der unendlich fernen Ebene des Raumes $x, y, z$. Ferner erhält man aus jeder Untergruppe $g$ von \hyperlink{lie-tg-III-de-Kap-13-Eq-52}{(52)} durch Weglassung aller Glieder mit $r$ eine verkürzte Gruppe $\gamma$, die mit $g$ holoedrisch oder meroedrisch isomorph ist und die ihrerseits in der Gruppe (53) steckt. Sind $g$ und $g'$ zwei gleichberechtigte Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-52}{(52)}, so sind offenbar die zugehörigen Gruppen $\gamma$ und $\gamma'$ innerhalb (53) mit einander gleichberechtigt.

\Folio{261}{Kapitel 13}{lie-III-contents}{\PrintNumber{261}{261}}
Soll nun eine Untergruppe $g$ von \hyperlink{lie-tg-III-de-Kap-13-Eq-52}{(52)} keine Gerade invariant lassen, so darf sie jedenfalls keine Complexgerade der unendlich fernen Ebene festhalten, die zugehörige verkürzte Gruppe $\gamma$ muss demnach, als Gruppe der Ebene $x, y$ aufgefasst, die unendlich fernen Punkte dieser Ebene dreigliedrig transformiren. Daraus aber folgt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-95}{S.~95}}), dass $\gamma$ durch geeignete Transformationen der Gruppe (53) eine der vier Formen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-54}{}
\begin{equation}
\left\{\begin{aligned}
&xq,\; xp - yq,\; yp \\
&xq,\; xp - yq,\; yp,\; xp + yq \\
&xq,\; xp - yq,\; yp,\; p,\; q \\
&xq,\; xp - yq,\; yp,\; xp + yq,\; p,\; q
\end{aligned}\right. \tag{54}
\end{equation}
erhalten kann. Enthält daher $g$ die Transformation $r$, so muss es auf eine der Formen:
\hypertarget{lie-tg-III-de-Kap-13-Eq-55}{}
\begin{align}
&\left\{\begin{aligned}
&xq,\; xp - yq,\; yp,\; r \\
&xq,\; xp - yq,\; yp,\; xp + yq + 2zr,\; r
\end{aligned}\right. \tag{55} \\
&\left\{\begin{aligned}
&xq,\; xp - yq,\; yp,\; p - yr,\; q + xr,\; r \\
&xq,\; xp - yq,\; yp,\; xp + yq + 2zr,\; p - yr,\; q + xr,\; r
\end{aligned}\right. \tag{55'}
\end{align}
gebracht werden können. Enthält es dagegen $r$ nicht, so kann die zugehörige verkürzte Gruppe $\gamma$ jedenfalls nicht die dritte oder vierte unter den Formen (54) haben, denn sonst enthielte $g$ zwei Transformationen von der Form:
\[
p - yr + \alpha r,\; q + xr + \beta r
\]
und durch Combination würde sich im Widerspruch mit der gemachten Voraussetzung die Transformation $r$ ergeben. Hat aber $\gamma$ eine der beiden ersten unter den Formen (54), so kann $g$, wie man leicht sieht, auf eine der beiden Formen:
\begin{align*}
&xq,\; xp - yq,\; yp \\
&xq,\; xp - yq,\; yp,\; xp + yq
\end{align*}
gebracht werden, diese Gruppen lassen aber ebenso wie die Gruppen (55) die Gerade: $x = y = 0$ invariant, sie gehören also nicht hierher.

Wir sehen hieraus, dass jede Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)}, die keine Gerade invariant lässt, innerhalb (46) entweder mit einer der zwei Gruppen (55') oder mit der Gruppe (47) auf \mbox{\hyperlink{lie-tg-III-de-S-259}{S.~259}} gleichberechtigt ist.

Schliesslich wollen wir noch zeigen, dass jede Untergruppe der Gruppe eines linearen Complexes mit sich dualistisch ist.

Wird die Gleichung des linearen Complexes (45) in der Form:
\hypertarget{lie-tg-III-de-Kap-13-Eq-56}{}
\begin{equation}
z' - z + xy' - yx' = 0 \tag{56}
\end{equation}
\Folio{262}{Kapitel 13}{lie-III-contents}{\PrintNumber{262}{262}}geschrieben, so bestimmt sie eine dualistische Transformation, die, als homogene Berührungstransformation dargestellt, folgendermassen lautet:
\hypertarget{lie-tg-III-de-Kap-13-Eq-57}{}
\begin{equation}
\left\{\begin{gathered}
x' = \frac{q}{r},\quad y' = -\frac{p}{r},\quad z' = \frac{xp + yq + zr}{r} \\
p' = -yr,\quad q' = xr,\quad r' = r.
\end{gathered}\right. \tag{57}
\end{equation}
Da diese dualistische Transformation jede einzelne infinitesimale Transformation der Gruppe (46) invariant lässt, führt sie offenbar auch jede Untergruppe von \hyperlink{lie-tg-III-de-Kap-13-Eq-46}{(46)} in sich über.

\medskip
Hier mögen noch einige Bemerkungen folgen, die sich auf die Bestimmung der projectiven Gruppen des $R_n$ beziehen.

Die grösste projective Gruppe des $R_n$, die eine ebene $q$-fach ausgedehnte Mannigfaltigkeit $M_q$ invariant lässt, hat die Form:
\hypertarget{lie-tg-III-de-Kap-13-Eq-58}{}
\begin{equation}
\left\{\begin{gathered}
P_1 \ldots P_{(n-q)(q+1)},\; U \\
S_1 \ldots S_{q(q+2)},\; T_1 \ldots T_{(n-q-1)(n-q+1)}.
\end{gathered}\right. \tag{58}
\end{equation}
Hier sind die $P$ paarweise vertauschbar und erzeugen eine invariante Untergruppe, die $S$ erzeugen eine Gruppe, die mit der allgemeinen projectiven Gruppe des $R_q$ gleichzusammengesetzt ist, die $T$ eine mit der allgemeinen projectiven Gruppe des $R_{n-q-1}$ gleichzusammengesetzte, endlich ist jedes $S$ mit jedem $T$, und $U$ mit allen $S$ und $T$ vertauschbar. Kennt man nun alle projectiven Gruppen des $R_q$ und des $R_{n-q-1}$, so kann man ähnlich wie in \mbox{\hyperlink{lie-tg-III-de-Kap-10}{Kapitel~10}} alle Untergruppen der Gruppe $U,\allowbreak{} S_1 \ldots,\allowbreak{} T_1 \ldots$ finden und dann durch solche Betrachtungen wie in \mbox{\hyperlink{lie-tg-III-de-Par-59}{§~59}} alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-13-Eq-58}{(58)}, also alle projectiven Gruppen des $R_n$, die eine ebene $M_q$ invariant lassen.

Besonders einfach ist die Bestimmung aller \textit{integrabeln}\EDNote{fn30}{262}{*)}{Integrabel nennen wir aus später anzuführenden Gründen jede Gruppe von der in Abschn. I auf S. 265 definirten Zusammensetzung.} projectiven Gruppen des $R_n$. Jede solche Gruppe lässt nämlich nach Abschn. I, S. 589 mindestens eine ebene $M_{n-1}$ invariant und transformirt deren Punkte durch eine integrable projective Gruppe. Kennt man daher alle integrabeln projectiven Gruppen des $R_{n-1}$, so erfordert die Bestimmung aller derartigen Gruppen des $R_n$ nur die Auflösung \textit{linearer} Gleichungen.

Auch die Betrachtungen des \mbox{\hyperlink{lie-tg-III-de-Par-55}{§~55}} lassen sich zur Bestimmung gewisser projectiver Gruppen des $R_n$ verwerthen.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{263}{Kapitel 13}{lie-III-later}{\PrintNumber{263}{263}}
\LieAbtheilung{lie-tg-III-de}{IV}{Untersuchungen über verschiedene Arten von Gruppen des $n$-fach ausgedehnten Raumes.}{Abtheilung IV. Untersuchungen über verschiedene Arten von Gruppen des n-fach ausgedehnten Raumes.}

Die endlichen continuirlichen Gruppen der Ebene haben wir in \hyperlink{lie-tg-III-de-Abth-I}{Abtheilung~I} sämmtlich aufgestellt. Von den endlichen continuirlichen Gruppen des gewöhnlichen Raumes haben wir in \hyperlink{lie-tg-III-de-Abth-II}{Abtheilung~II} eine grosse Zahl bestimmt, die Bestimmung aller ist nur deshalb unterblieben, weil sie zu viel Raum in Anspruch nehmen würde, nicht wegen besonderer Schwierigkeiten.

Anders ist es im Raume von beliebig vielen, also etwa von $n$ Dimensionen. Wir haben vorläufig noch gar keine Aussicht, alle Gruppen dieses Raumes aufstellen zu können, ja nicht einmal alle primitiven Gruppen des $n$-fach ausgedehnten Raumes sind wir im Stande anzugeben. Wir begnügen uns deshalb hier mit einigen Untersuchungen über mehrere besondere Gruppen des $R_n$ und zwar sind das lauter Gruppen, die uns schon in den Fällen: $n = 2$ und $n = 3$ begegnet sind und die aus den damals besprochenen Gruppen durch Verallgemeinerung auf den Raum von $n$ Dimensionen erhalten werden.

Ein Kapitel --- das letzte der Abtheilung --- ist der Betrachtung reeller Gruppen gewidmet. Wir haben uns bisher die Veränderlichen und die Parameter einer Gruppe stets als complexe Grössen gedacht, in diesem Kapitel dagegen setzen wir voraus, dass die Veränderlichen und die Parameter auf das Gebiet der reellen Zahlen beschränkt sind. Wir verwenden dazu ein ganzes Kapitel, weil die Fragen, die sich bei der Beschränkung auf das Reelle darbieten, an und für sich äusserst anziehend sind, dann aber auch, weil wir in der nächsten Abtheilung, bei den Untersuchungen über die Grundlagen der Geometrie, gewisse Sätze über reelle Gruppen brauchen.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{264}{Kapitel 14}{lie-III-later}{\PrintNumber{264}{264}}
\LieKapitel{lie-tg-III-de}{14}{Gruppen, die mit gewissen projectiven Gruppen gleichzusammengesetzt sind.}{Kapitel 14. Gruppen, die mit gewissen projectiven Gruppen gleichzusammengesetzt sind.}

Wir suchen hier alle Gruppen in möglichst wenig Veränderlichen, die mit gewissen projectiven Gruppen des $R_n$ gleichzusammengesetzt sind, nämlich entweder mit der allgemeinen projectiven Gruppe des $R_n$, oder mit der allgemeinen linearen oder endlich mit der speciellen linearen Gruppe dieses Raumes. Bei der allgemeinen projectiven Gruppe des $R_n$ gehen wir noch einen Schritt weiter, indem wir auch alle mit ihr gleichzusammengesetzten Gruppen in $n + 1$ Veränderlichen aufstellen.

Es liegt in der Natur der Sache, dass man in ähnlicher Weise viele andre Probleme dieser Art lösen kann.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{61}

Die allgemeine projective Gruppe des $R_n$ enthält, wie wir wissen, gerade $n(n + 2) = N$ Parameter, sie möge daher kurz $G_N$ heissen.

Es sei nun $\mathfrak{G}_N$ eine mit $G_N$ gleichzusammengesetzte Gruppe in $m$ Veränderlichen $x_1 \ldots x_m$ und die Zahl $m$ sei so klein als möglich; dann ist $m$ nothwendig gerade gleich $n$, denn wäre $m < n$, so enthielte $\mathfrak{G}_N$ Untergruppen mit mindestens $N - m > N - n$ Parametern, während es doch in $G_N$ keine Untergruppe mit mehr als $N - n$ Parametern giebt (s. Abschn. I, S. 206, Satz 3 und Theor. 101, S.~569). Aus demselben Grunde ist klar, dass die Gruppe $\mathfrak{G}_N$ in den $n$ Veränderlichen $x_1 \ldots x_n$ transitiv sein muss.

Um die möglichen Formen der $\mathfrak{G}_N$ zu bestimmen, denken wir uns ihre infinitesimalen Transformationen in der Umgebung eines Punktes $x_1^0 \ldots x_n^0$ von allgemeiner Lage nach Potenzen von $x_1 - x_1^0,\allowbreak{} \ldots,\allowbreak{} x_n - x_n^0$ entwickelt.

Da die $\mathfrak{G}_N$ transitiv ist, enthält sie gerade $N - n = n(n + 1)$ unabhängige infinitesimale Transformationen, die in den $x_\nu - x_\nu^0$ von der ersten oder von höherer Ordnung sind (s. Abschn. I, S. 217); diese infinitesimalen Transformationen erzeugen eine $n(n + 1)$-gliedrige Untergruppe $\mathfrak{g}'$ der $\mathfrak{G}_N$, die mit der allgemeinen linearen Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-1}{}
\begin{equation}
p_k,\; x_k p_\nu \range{k, \nu = 1 \ldots n} \tag{1}
\end{equation}
des $R_n$ gleichzusammengesetzt ist (a. a. O. S.~205, Satz~2 und S.~569). Unter den infinitesimalen Transformationen der $\mathfrak{G}_N$ giebt es ferner möglicherweise gewisse von zweiter und höherer Ordnung in den $x_\nu - x_\nu^0$, die erzeugen dann eine Untergruppe $\mathfrak{g}''$ der $\mathfrak{G}_N$, die in $\mathfrak{g}'$
\Folio{265}{Kapitel 14}{lie-III-later}{\PrintNumber{265}{265}}als invariante Untergruppe enthalten ist. In derselben Weise ist durch die etwa vorhandenen infinitesimalen Transformationen dritter und höherer Ordnung eine Untergruppe $\mathfrak{g}'''$ bestimmt, die sowohl in $\mathfrak{g}''$ als in $\mathfrak{g}'$ invariant ist u. s. w. Verstehen wir endlich unter $s$ die höchste in $\mathfrak{G}_N$ vorkommende Ordnung einer infinitesimalen Transformation, so erzeugen auch alle infinitesimalen Transformationen $s^{\mathrm{ter}}$ Ordnung von $\mathfrak{G}_N$ eine gewisse Untergruppe $\mathfrak{g}^{(s)}$, die in jeder der Gruppen $\mathfrak{g}',\allowbreak{} \mathfrak{g}'' \allowbreak{}\ldots \mathfrak{g}^{(s-1)}$ invariant ist.

Nun giebt es in der Umgebung des Punktes $x_1^0 \ldots x_n^0$ überhaupt nicht mehr als $nn$ solche unabhängige infinitesimale Transformationen von erster Ordnung in den $x_\nu - x_\nu^0$, aus denen sich keine infinitesimale Transformation zweiter oder höherer Ordnung linear ableiten lässt, unsre Gruppe $\mathfrak{G}_N$ muss daher jedenfalls gewisse infinitesimale Transformationen von zweiter Ordnung in den $x_\nu - x_\nu^0$ enthalten. Hieraus folgt, dass die oben definirte Zahl $s > 1$ ist, zugleich ergiebt sich, dass die infinitesimalen Transformationen von $\mathfrak{g}^{(s)}$ paarweise vertauschbar sind (a. a. O. S.~264, Satz 9).

Andrerseits ist die Gruppe $\mathfrak{g}^{(s)}$ eine invariante Untergruppe der $\mathfrak{g}'$ und die $\mathfrak{g}'$ ist gleichzusammengesetzt mit der allgemeinen linearen Gruppe (1) des $R_n$; von dieser Gruppe (1) wissen wir aber (a. a. O. Theor. 99, S.~562), dass sie nur drei invariante Untergruppen enthält, nämlich diese:
\hypertarget{lie-tg-III-de-Kap-14-Eq-2}{}
\begin{equation}
\left\{\begin{gathered}
p_1 \ldots p_n;\quad p_1 \ldots p_n,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
p_k,\; x_k p_\nu,\; x_k p_k - x_\nu p_\nu \range{k, \nu = 1 \ldots n;\; k \neq \nu}.
\end{gathered}\right. \tag{2}
\end{equation}
Da nun unter den Gruppen (2) blos eine aus lauter vertauschbaren Transformationen besteht und zwar die $n$-gliedrige: $p_1 \ldots p_n$, so können wir schliessen, dass $\mathfrak{g}^{(s)}$ $n$-gliedrig ist.

Wäre $s > 2$, so wären die infinitesimalen Transformationen von $\mathfrak{g}^{(s)}$ auch noch mit denen von $\mathfrak{g}^{(s-1)}$ vertauschbar, denn durch Combination einer infinitesimalen Transformation von $\mathfrak{g}^{(s)}$ mit einer von $\mathfrak{g}^{(s-1)}$ würden wir eine Transformation von mindestens $(2s - 2)^{\mathrm{ter}}$ Ordnung erhalten und die müsste wegen $2s - 2 > s$ identisch verschwinden; ausserdem aber müsste $\mathfrak{g}^{(s-1)}$ als eine invariante Untergruppe von $\mathfrak{g}'$ mit einer der beiden noch übrigen unter den Gruppen (2) gleichzusammengesetzt sein. Da nun die Gruppe: $p_1 \ldots p_n$ zu keiner der beiden andern Gruppen (2) in der Beziehung steht, in der $\mathfrak{g}^{(s)}$ zu $\mathfrak{g}^{(s-1)}$ stehen müsste, so würden wir auf einen Widerspruch stossen, das heisst: $s$ kann nicht grösser als $2$, es muss vielmehr gerade $= 2$ sein.

Demnach enthält unsre Gruppe $\mathfrak{G}_N$ in der Umgebung des Punktes
\Folio{266}{Kapitel 14}{lie-III-later}{\PrintNumber{266}{266}}$x_1^0 \ldots x_n^0$ von allgemeiner Lage nur infinitesimale Transformationen von nullter, von erster und von zweiter Ordnung und zwar $n$ unabhängige von zweiter Ordnung und ferner $nn$ unabhängige von erster Ordnung, aus denen sich keine von zweiter oder höherer Ordnung ableiten lässt. Wir können somit auf $\mathfrak{G}_N$ unmittelbar die Entwickelungen des Kap.~29 von Abschn. I (S. 625 u. 627---629) anwenden und bekommen so das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{13} \gesperrt{\textit{In weniger als $n$ Veränderlichen giebt es keine Gruppen, die mit der allgemeinen projectiven Gruppe des $R_n$ gleichzusammengesetzt sind; in $n$ Veränderlichen sind alle Gruppen von dieser Zusammensetzung mit der allgemeinen projectiven Gruppe des $R_n$ ähnlich.}}

Wesentlich schneller gelangt man zur Bestimmung von $\mathfrak{G}_N$, wenn man sich auf das Theor. 81, S.~446 von Abschn. I stützt.

Man weiss ja, dass die allgemeine projective Gruppe des $R_n$ nur zwei Typen von Untergruppen mit gerade $N - n$ Parametern enthält und dass als Repräsentanten dieser beiden Typen die beiden Gruppen:
\begin{gather*}
p_k,\; x_k p_\nu \range{k, \nu = 1 \ldots n} \\
x_k p_\nu,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \range{k, \nu = 1 \ldots n}
\end{gather*}
gewählt werden können (Abschn. I, Theor. 101, S.~569). Man weiss ferner, dass sich die allgemeine projective Gruppe des $R_n$ derart holoedrisch isomorph auf sich beziehen lässt, dass die beiden genannten Gruppen einander entsprechen (a. a. O. Satz 4). Das vorhin angeführte Theorem 81 zeigt daher, dass alle transitiven Gruppen in $n$ Veränderlichen, die mit der allgemeinen projectiven Gruppe des $R_n$ gleiche Zusammensetzung haben, unter einander und also auch mit der allgemeinen projectiven Gruppe des $R_n$ ähnlich sind.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{62}

Jetzt zur Bestimmung aller Gruppen, die mit der allgemeinen linearen Gruppe:
\begin{equation}
p_k,\; x_k p_\nu \range{k, \nu = 1 \ldots n} \tag{1}
\end{equation}
des $R_n$ gleichzusammengesetzt sind und dabei möglichst wenige, also sicher nicht mehr als $n$ Veränderliche enthalten.

Es lässt sich zeigen, dass die gesuchten Gruppen sämmtlich transitiv sind.

In der That, $m$ sei eine Zahl von solcher Beschaffenheit, dass es in $m$ Veränderlichen noch Gruppen giebt, die mit der Gruppe (1)
\Folio{267}{Kapitel 14}{lie-III-later}{\PrintNumber{267}{267}}gleichzusammengesetzt sind, während in weniger als $m$ Veränderlichen keine Gruppen dieser Art möglich sind. Wäre nun:
\[
X_k f = \sum_{1}^{m}{}^{\mu} \xi_{k\mu}(x_1 \ldots x_m) \frac{\partial f}{\partial x_\mu} \range{k = 1 \ldots n(n + 1)}
\]
eine intransitive, mit \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} gleichzusammengesetzte Gruppe, so würde der Raum $x_1 \ldots x_m$ in $\infty^l$ $(m - l)$-fach ausgedehnte Mannigfaltigkeiten zerfallen, die bei der Gruppe: $X_1 f \ldots$ alle einzeln invariant blieben, und da die Gruppe (1) blos drei invariante Untergruppen enthält, so müsste die Gruppe: $X_1 f \ldots$ die Punkte jeder solchen $(m - l)$-fach ausgedehnten Mannigfaltigkeit durch eine holoedrisch isomorphe Gruppe transformiren (s. Abschn. I, S. 310, Satz 8), es gäbe also schon in $m - l < m$ Veränderlichen eine mit \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} gleichzusammengesetzte Gruppe; das aber würde unsrer Voraussetzung über die Zahl $m$ widersprechen.

Da hiermit bewiesen ist, dass die gesuchten Gruppen alle transitiv sind, so können wir uns, um sie aufzustellen, auf das Kap.~22 des Abschn. I stützen, nur müssen wir vorher die grössten Untergruppen von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} bestimmen, die weder in \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} selbst invariant sind, noch eine invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} enthalten.

Ist $g$ eine der eben definirten Untergruppen von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}, so hat die Zahl der Parameter von $g$ den Werth: $n(n + 1) - m$, wo $m$ sicher nicht grösser als $n$ ist; ausserdem leuchtet ein, dass $g$ nicht alle $n$ Translationen: $p_1 \ldots p_n$ enthalten kann, denn die erzeugen ja eine invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}. Wir können daher annehmen, dass $g$ gerade $q < n$ und nicht mehr unabhängige infinitesimale Translationen enthält, und da alle $q$-gliedrigen Gruppen von Translationen innerhalb der allgemeinen linearen Gruppe (1) mit einander gleichberechtigt sind (s. Abschn. I, S. 558, Satz~1), so können wir insbesondere erreichen, dass $g$ gerade die Translationen $p_1 \ldots p_q$ enthält.

Unter der gemachten Voraussetzung kommt in $g$ jedenfalls keine der $(n - q)(q + 1)$ unabhängigen infinitesimalen Transformationen:
\[
p_{q+\nu},\; x_1 p_{q+\nu}, \ldots, x_q p_{q+\nu} \range{\nu = 1 \ldots n - q}
\]
vor und ebensowenig eine daraus linear abgeleitete Transformation, weil sich sonst durch Combination mit $p_1 \ldots p_q$ eine der ausgeschlossenen Translationen ergeben würde. Demnach können wir schliessen, dass die Zahl $m$ wenigstens so gross ist wie $(n - q)(q + 1)$; andrerseits ist aber $m \leqq n$, folglich ergiebt sich:
\[
(n - q)(q + 1) \leqq m \leqq n
\]
oder:
\[
(n - q - 1)q \leqq 0.
\]
\Folio{268}{Kapitel 14}{lie-III-later}{\PrintNumber{268}{268}}Wegen $q < n$ ist diese Bedingung nur für $q = 0$ und $q = n - 1$ erfüllt, demnach ist $m = n$, das heisst: die in Rede stehenden Untergruppen von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} haben gerade $n(n + 1) - n = nn$ Parameter, überdies ergiebt sich, dass sie entweder gar keine oder gerade $n - 1$ unabhängige infinitesimale Translationen enthalten. Für $n = 1$ fällt natürlich dieser Unterschied weg.

Enthält eine $nn$-gliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} gar keine Translationen, so ist sie von $nn$ unabhängigen infinitesimalen Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-14-Eq-3}{}
\begin{equation}\tag{3}
x_k p_\nu + \sum_{1}^{n}{}^{\tau} \alpha_{k\nu\tau} p_\tau \range{k, \nu = 1 \ldots n}
\end{equation}
erzeugt, sie enthält also jedenfalls eine infinitesimale Transformation von der Gestalt:
\[
\sum_{1}^{n}{}^{\tau} (x_\tau + \alpha_\tau) p_\tau.
\]
Führen wir jedes $x_\tau + \alpha_\tau$ als neues $x_\tau$ ein, so bekommt die zuletztgenannte Transformation die einfache Form:
\[
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau,
\]
und combiniren wir die mit den Transformationen \hyperlink{lie-tg-III-de-Kap-14-Eq-3}{(3)}, so finden wir, dass alle $\alpha_{k\nu\tau}$ verschwinden. Wir erhalten also die Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-4}{}
\begin{equation}\tag{4}
x_k p_\nu \range{k, \nu = 1 \ldots n},
\end{equation}
das ist die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}, die den Punkt $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ invariant lässt.

Enthält andrerseits eine $nn$-gliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} die $n - 1$ Translationen: $p_1 \ldots p_{n-1}$, sonst aber keine Translationen, so kann in keiner ihrer infinitesimalen Transformationen ein Ausdruck von der Form:
\[
\lambda_1 x_1 p_n + \cdots + \lambda_{n-1} x_{n-1} p_n
\]
vorkommen, sonst würde sich ja durch Combination mit einer der Transformationen $p_1 \ldots p_{n-1}$ die ausgeschlossene Translation $p_n$ ergeben; die betreffende Untergruppe ist in Folge dessen von $nn$ unabhängigen infinitesimalen Transformationen von der Form:
\begin{gather*}
p_\nu,\; x_\nu p_k + \alpha_{\nu k} p_n,\; x_n p_k + \alpha_k p_n,\; x_n p_n + \alpha p_n \\
{\scriptstyle (\nu, k = 1 \ldots n - 1)}
\end{gather*}
erzeugt (vgl. Abschn. I, S. 562). Führt man hier $x_n + \alpha$ als neues $x_n$ ein und combinirt man darauf $x_n p_n$ mit den übrigen Transformationen, so erkennt man, dass die Untergruppe die einfache Form:
\Folio{269}{Kapitel 14}{lie-III-later}{\PrintNumber{269}{269}}
\hypertarget{lie-tg-III-de-Kap-14-Eq-5}{}
\begin{equation}\tag{5}
p_\nu,\; x_\nu p_k,\; x_n p_k,\; x_n p_n \range{\nu, k = 1 \ldots n - 1}
\end{equation}
erhalten hat. Augenscheinlich ist das die grösste Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}, bei der die $(n - 1)$-fach ausgedehnte ebene Mannigfaltigkeit: $x_n = 0$ invariant bleibt.

Hiermit sind die oben definirten Untergruppen von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} gefunden. Um das gewonnene Ergebniss festzuhalten, formuliren wir es in einem Satze:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{14}{1} \textit{Wenn eine Untergruppe der allgemeinen linearen Gruppe:}
\begin{equation}\tag{1}
p_\mu,\; x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
\textit{des $R_n$ keine Gruppe enthält, die in der allgemeinen linearen invariant ist, so hat sie höchstens $nn$ Parameter; hat sie gerade $nn$ Parameter, so ist sie innerhalb der allgemeinen linearen Gruppe entweder mit der Gruppe:}
\begin{equation}\tag{4}
x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
\textit{oder mit der Gruppe:}
\begin{equation}\tag{5}
p_k,\; x_k p_j,\; x_n p_j,\; x_n p_n \range{k, j = 1 \ldots n - 1}
\end{equation}
\textit{gleichberechtigt.}

Ist $n = 1$, so fallen die beiden Gruppen (4) und (5) augenscheinlich zusammen, ist aber $n > 1$, so sind sie wesentlich von einander verschieden, denn die Gruppe (4) steckt, wie man sich leicht überzeugt, in keiner grössern Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}, während (5) in der $(nn + 1)$-gliedrigen Gruppe:
\[
p_k,\; x_k p_j,\; x_n p_j,\; p_n,\; x_n p_n \range{k, j = 1 \ldots n - 1}
\]
enthalten ist.

Nunmehr können wir ohne Weiteres die Entwickelungen des Kap.~22 von Abschn. I anwenden. Wir finden auf diese Weise, dass es in weniger als $n$ Veränderlichen keine mit \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} gleichzusammengesetzte transitive Gruppe giebt und dass in $n$ Veränderlichen blos zwei Typen von transitiven Gruppen mit dieser Zusammensetzung vorhanden sind. Der eine Typus ist durch die Untergruppe (4) bestimmt, er besteht aus lauter primitiven Gruppen und wird durch die Gruppe (1) selbst repräsentirt; der zweite durch die Untergruppe (5) bestimmte Typus besteht aus imprimitiven Gruppen (vgl. Abschn. I, Theor. 91, S.~521), auch für ihn können wir leicht einen Repräsentanten angeben, denn wir wissen, dass es im $R_n$ eine imprimitive projective Gruppe giebt, die mit der allgemeinen linearen Gruppe (1) gleichzusammengesetzt ist (a. a. O. S.~569).

Schliesslich sprechen wir noch das Theorem aus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{14} \gesperrt{\textit{In weniger als $n$ Veränderlichen giebt es keine Gruppe, die mit der allgemeinen linearen Gruppe:}}
\Folio{270}{Kapitel 14}{lie-III-later}{\PrintNumber{270}{270}}
\begin{equation}\tag{1}
p_\mu,\; x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{des $R_n$ gleichzusammengesetzt wäre; in $n$ Veränderlichen giebt es blos zwei Typen von Gruppen mit dieser Zusammensetzung: Repräsentant des einen Typus ist die allgemeine lineare Gruppe (1) selbst, als Repräsentant des andern Typus kann die imprimitive Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-14-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_n p_n,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1)}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{dienen, die aus allen projectiven Transformationen des $R_n$ besteht, bei denen ein gewisser unendlich ferner Punkt invariant bleibt. Ist $n = 1$, so fallen beide Typen zusammen.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{63}

Was wir im vorigen Paragraphen für die allgemeine lineare Gruppe des $R_n$ geleistet haben, soll jetzt auch für die specielle lineare Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu)}
\end{gathered}\right.
\end{equation}
durchgeführt werden.

Da die Gruppe (7) ausser der Gruppe: $p_1 \ldots p_n$ keine invariante Untergruppe enthält, so ergiebt sich zunächst genau wie auf \mbox{\hyperlink{lie-tg-III-de-S-266}{S.~266}} f., dass jede mit \hyperlink{lie-tg-III-de-Kap-14-Eq-7}{(7)} gleichzusammengesetzte Gruppe in möglichst wenig Veränderlichen nothwendig transitiv ist. Um aber diese transitiven Gruppen aufstellen zu können, müssen wir offenbar zuerst alle Untergruppen von \hyperlink{lie-tg-III-de-Kap-14-Eq-7}{(7)} bestimmen, die möglichst viele Parameter haben, jedoch nicht alle $n$ Translationen: $p_1 \ldots p_n$ enthalten.

Wie im vorigen Paragraphen sieht man ein, dass jede der eben definirten Untergruppen gerade $n^2 + n - 1 - n = n^2 - 1$ Parameter hat und dass sie entweder gar keine infinitesimalen Translationen enthält oder gerade $n - 1$ unabhängige, im letzteren Falle können wir annehmen, dass sie $p_1 \ldots p_{n-1}$ enthält.

Kommen keine Translationen vor, so ist die betreffende Untergruppe von $n^2 - 1$ unabhängigen infinitesimalen Transformationen von der Form:
\begin{gather*}
x_\mu p_\nu + \sum_{1}^{n}{}^{\tau} \alpha_{\mu\nu\tau} p_\tau,\; x_j p_j - x_n p_n + \sum_{1}^{n} \beta_{j\tau} p_\tau \\
{\scriptstyle (\mu, \nu = 1\,\ldotp\;\ldotp\, n;\; \mu \neq \nu;\; j = 1 \ldots n - 1)}
\end{gather*}
erzeugt. Durch paarweise Combination der $n - 1$ letzten unter diesen Transformationen erkennt man, dass alle $\beta_{jn}$ einander gleich sind und
\Folio{271}{Kapitel 14}{lie-III-later}{\PrintNumber{271}{271}}dass alle übrigen $\beta_{j\tau}$ verschwinden mit Ausnahme der $\beta_{jj}$; führt man daher $x_j + \beta_{jj}$ als neues $x_j$ und $x_n - \beta_{1n}$ als neues $x_n$ ein, so erhält unsre Untergruppe die Form:
\begin{gather*}
x_\mu p_\nu + \sum_{1}^{n}{}^{\tau} \alpha'_{\mu\nu\tau} p_\tau,\; x_j p_j - x_n p_n \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu;\; j = 1 \ldots n - 1),}
\end{gather*}
durch Anwendung der Klammeroperation ergiebt sich schliesslich, dass alle $\alpha'_{\mu\nu\tau}$ verschwinden.

Kommen die $n - 1$ Translationen: $p_1 \ldots p_{n-1}$ vor, so enthält die betreffende Untergruppe ausserdem noch $n^2 - 1 - (n - 1)$ unabhängige infinitesimale Transformationen von der Form:
\begin{gather*}
x_j p_j - x_n p_n + \alpha_j p_n,\; x_n p_j + \beta_j p_n \\
x_j p_k + \alpha_{jk} p_n \\
{\scriptstyle (j, k = 1 \ldots n - 1;\; j \neq k);}
\end{gather*}
führt man aber hier $x_n - \alpha_1$ als neues $x_n$ ein und combinirt man dann $x_1 p_1 - x_n p_n$ mit den übrigen infinitesimalen Transformationen, so findet man, dass die Untergruppe die einfache Form:
\begin{gather*}
p_j,\; x_j p_j - x_n p_n,\; x_n p_j,\; x_j p_k \\
{\scriptstyle (j, k = 1 \ldots n - 1;\; j \neq k)}
\end{gather*}
erhält.

Damit haben wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{14}{2} \textit{Wenn eine Untergruppe der speciellen linearen Gruppe:}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu)}
\end{gathered}\right.
\end{equation}
\textit{des $R_n$ keine Gruppe enthält, die in der speciellen linearen invariant ist, so hat sie höchstens $nn - 1$ Parameter; hat sie gerade $nn - 1$ Parameter, so ist sie innerhalb der speciellen linearen Gruppe entweder mit der Gruppe:}
\hypertarget{lie-tg-III-de-Kap-14-Eq-8}{}
\begin{equation}\tag{8}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
\textit{oder mit der Gruppe:}
\hypertarget{lie-tg-III-de-Kap-14-Eq-9}{}
\begin{equation}\tag{9}
\left\{\begin{gathered}
p_j,\; x_j p_j - x_n p_n,\; x_n p_j,\; x_j p_k \\
{\scriptstyle (j, k = 1 \ldots n - 1;\; j \neq k)}
\end{gathered}\right.
\end{equation}
\textit{gleichberechtigt.}

Aehnlich wie im vorigen Paragraphen folgt hieraus das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{15} \gesperrt{\textit{In weniger als $n$ Veränderlichen giebt es keine Gruppe, die mit der speciellen linearen Gruppe}}
\begin{equation}\tag{7}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
\gesperrt{\textit{des $R_n$ gleichzusammengesetzt wäre; in $n$ Veränderlichen giebt es blos zwei Typen von Gruppen mit dieser Zusammensetzung:}}
\Folio{272}{Kapitel 14}{lie-III-later}{\PrintNumber{272}{272}}\gesperrt{\textit{Repräsentant des einen Typus ist die specielle lineare Gruppe (7) selbst, als Repräsentant des andern Typus kann die imprimitive Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-14-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_k p_k + \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1;\; \nu \neq k)}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{dienen, es ist das die grösste invariante Untergruppe der allgemeinsten projectiven Gruppe des $R_n$, die einen gewissen unendlich fernen Punkt invariant lässt. Ist $n = 1$, so fallen beide Typen zusammen.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{64}

Jetzt haben wir noch alle Gruppen in $n + 1$ Veränderlichen zu bestimmen, die mit der allgemeinen projectiven Gruppe des $R_n$ gleichzusammengesetzt sind.

Die intransitiven Gruppen von der verlangten Beschaffenheit anzugeben ist sehr leicht. Ist nämlich $\gamma$ eine solche intransitive Gruppe, so denken wir uns die Veränderlichen $x_1 \ldots x_{n+1}$ so gewählt, dass die allgemeinste Invariante von $\gamma$ eine willkürliche Function von $x_{m+1} \allowbreak{}\ldots x_{n+1}$ wird. Betrachten wir jetzt in $\gamma$ die Veränderlichen $x_{m+1} \allowbreak{}\ldots x_{n+1}$ als constant, so erhalten wir eine transitive Gruppe $\gamma'$ in den $m \leqq n$ Veränderlichen $x_1 \ldots x_m$, und da $\gamma$ einfach ist, so muss diese Gruppe $\gamma'$ mit $\gamma$ holoedrisch isomorph sein (s. Abschn. I, S. 310, Satz 8); aus \mbox{\hyperlink{lie-tg-III-de-Thm-13}{Theorem~13}}, \mbox{\hyperlink{lie-tg-III-de-S-266}{S.~266}} ergiebt sich daher, dass $m = n$ ist und dass $\gamma'$ durch eine Punkttransformation in den $n$ Veränderlichen $x_1 \ldots x_n$ in die allgemeine projective Gruppe des $R_n$ übergeführt werden kann. Damit ist aber zugleich bewiesen, dass $\gamma$ selbst durch eine Punkttransformation des Raumes $x_1 \ldots x_{n+1}$ mit der Gruppe:
\[
p_\mu,\; x_\mu p_\nu,\; x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \range{\mu, \nu = 1 \ldots n}
\]
ähnlich ist.

Etwas grössere Vorbereitungen erfordert die Aufstellung aller transitiven Gruppen des $R_{n+1}$, die mit der allgemeinen projectiven Gruppe des $R_n$ gleichzusammengesetzt sind. Um diese Aufstellung leisten zu können, müssen wir zuerst alle projectiven Gruppen des $R_n$ bestimmen, die gerade $N - (n + 1) = n^2 + n - 1$ Parameter haben. Das soll jetzt geschehen.

Es empfiehlt sich, unter den gesuchten projectiven Gruppen des
\Folio{273}{Kapitel 14}{lie-III-later}{\PrintNumber{273}{273}}$R_n$ zunächst alle die aufzustellen, die in der allgemeinen linearen Gruppe:
\begin{equation}\tag{1}
p_\mu,\; x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
stecken.

Enthält eine $(n^2 + n - 1)$-gliedrige Untergruppe $g$ von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)} keine infinitesimale Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-14-Eq-11}{}
\begin{equation}\tag{11}
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \sum_{1}^{n}{}^{\nu} \alpha_\nu p_\nu = U + \sum_{1}^{n}{}^{\nu} \alpha_\nu p_\nu,
\end{equation}
so enthält sie sicher $n^2 + n - 1$ unabhängige infinitesimale Transformationen von der Gestalt:
\begin{gather*}
p_\mu,\; x_\mu p_\nu + \alpha_{\mu\nu} U,\; x_j p_j - x_n p_n + \beta_j U \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu;\; j = 1 \ldots n - 1),}
\end{gather*}
durch Combination ergiebt sich aber sofort, dass alle $\alpha_{\mu\nu}$ und $\beta_\nu$ verschwinden, dass also $g$ mit der speciellen linearen Gruppe:
\begin{equation}\tag{7}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
zusammenfällt.

Enthält andrerseits $g$ eine Transformation von der Form (11), so führen wir $x_\tau + \alpha_\tau$ als neues $x_\tau$ ein und bekommen an Stelle von $g$ eine Untergruppe $g'$ von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}, die $U$ enthält. Wäre nun $n = 1$, so bestände $g'$ blos aus der Transformation:
\hypertarget{lie-tg-III-de-Kap-14-Eq-12}{}
\begin{equation}\tag{12}
x_1 p_1;
\end{equation}
wir können daher $n > 1$ annehmen. Für $n > 1$ ist auch $n^2 + n - 1 > n^2$, $g'$ enthält also sicher gewisse Translationen; enthielte es weniger als $n$ unabhängige infinitesimale Translationen, so enthielte es nothwendig $n^2$ Transformationen von der Form:
\[
x_\mu p_\nu + \sum_{1}^{n} \alpha_{\mu\nu\tau} p_\tau \range{\mu, \nu = 1 \ldots n},
\]
daraus würde sich aber durch Combination mit den vorhandenen Translationen ein Widerspruch ergeben, folglich kommen in $g'$ ausser $U$ auch noch alle $n$ Translationen $p_1 \ldots p_n$ vor. Erinnern wir uns jetzt, dass $g'$ $(n^2 + n - 1)$-gliedrig sein soll, so erkennen wir, dass $g'$ mit der speciellen linearen homogenen Gruppe:
\begin{equation}\tag{8}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
gerade $n^2 - 2$ unabhängige infinitesimale Transformationen gemein hat, die natürlich eine $(n^2 - 2)$-gliedrige Untergruppe erzeugen; aber die eben erwähnte Gruppe (8) ist mit der allgemeinen projectiven Gruppe des $R_{n-1}$ gleichzusammengesetzt und enthält daher keine Untergruppen mit mehr als $(n - 1)(n + 1) - (n - 1) = n^2 - n$ Parametern (s. Abschn.
\Folio{274}{Kapitel 14}{lie-III-later}{\PrintNumber{274}{274}}I, S. 558 und 569), eine $(n^2 - 2)$-gliedrige Untergruppe enthält sie demnach nur dann, wenn $n = 2$ ist. Wir sehen hieraus, dass eine Untergruppe $g'$, die $U$ und alle Translationen enthält, blos im Falle $n = 2$ auftreten kann; da ferner die specielle lineare homogene Gruppe des $R_2$ blos einen Typus von $(2^2 - 2)$-gliedrigen Untergruppen enthält und da als Repräsentant dieses Typus die Gruppe: $x_1 p_2,\allowbreak{} x_1 p_1 - x_2 p_2$ gelten kann (s. \mbox{\hyperlink{lie-tg-III-de-S-19}{S.~19}} und Theor. 2, \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}}), so kann die im Falle $n = 2$ auftretende Gruppe $g'$ auf die Form:
\hypertarget{lie-tg-III-de-Kap-14-Eq-13}{}
\begin{equation}\tag{13}
p_1,\; p_2,\; x_1 p_2,\; x_1 p_1 - x_2 p_2,\; x_1 p_1 + x_2 p_2
\end{equation}
gebracht werden; es ist das die grösste projective Gruppe des $R_2$, bei der die unendlich ferne Gerade und der unendlich ferne Punkt der Geraden: $x_1 = 0$ in Ruhe bleiben, also die projective Gruppe eines gewissen Linienelements der Ebene $x_1, x_2$ (vgl. \mbox{\hyperlink{lie-tg-III-de-S-96}{S.~96}}).

Damit sind alle $(n^2 + n - 1)$-gliedrigen projectiven Gruppen des $R_n$ gefunden, die der allgemeinen linearen Gruppe (1) angehören.

Wir erinnern ferner daran, dass die allgemeine projective Gruppe $G_N$ des $R_n$ derart holoedrisch isomorph auf sich selbst bezogen werden kann, dass den infinitesimalen Transformationen:
\[
p_\mu,\; x_\mu p_\nu,\; U,\; x_\mu U
\]
der Reihe nach die folgenden:
\[
x_\mu U,\; - x_\nu p_\mu,\; - U,\; p_\mu
\]
entsprechen (s. Abschn. I, S. 555). Denken wir uns die $G_N$ in dieser Weise holoedrisch isomorph auf sich bezogen, so entsprechen den soeben aufgestellten Untergruppen der allgemeinen linearen Gruppe (1) gewisse $(n^2 + n - 1)$-gliedrige Untergruppen der Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-14}{}
\begin{equation}\tag{14}
x_\mu p_\nu,\; x_\mu U \range{\mu, \nu = 1 \ldots n},
\end{equation}
wir wollen auch diese Untergruppen noch bestimmen.

Der Gruppe (7) entspricht die grösste invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-14}{(14)} nämlich:
\hypertarget{lie-tg-III-de-Kap-14-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{gathered}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu,\; x_\mu U \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu);}
\end{gathered}\right.
\end{equation}
da nun (14) die grösste projective Gruppe des $R_n$ ist, die den Punkt: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ invariant lässt, so ist klar, dass (15) durch eine projective Transformation des $R_n$ in die früher erwähnte Gruppe:
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_k p_k + U,\; x_k U \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1;\; \nu \neq k)}
\end{gathered}\right.
\end{equation}
übergeführt werden kann.

Der Gruppe (12) entspricht wieder die Gruppe (12). Der Gruppe (13) endlich entspricht die Gruppe:
\Folio{275}{Kapitel 14}{lie-III-later}{\PrintNumber{275}{275}}
\hypertarget{lie-tg-III-de-Kap-14-Eq-16}{}
\begin{equation}\tag{16}
x_2 p_1,\; x_1 p_1,\; x_2 p_2,\; x_1 (x_1 p_1 + x_2 p_2),\; x_2 (x_1 p_1 + x_2 p_2),
\end{equation}
also die grösste projective Gruppe der Ebene $x_1, x_2$, die den Punkt $x_1 = x_2 = 0$ und die Gerade: $x_2 = 0$ invariant lässt; es ist klar, dass diese Gruppe (16) mit der Gruppe (13) durch eine projective Transformation der Ebene $x_1, x_2$ ähnlich ist.

Fassen wir die gewonnenen Ergebnisse zusammen, so können wir sagen: ist eine $(n^2 + n - 1)$-gliedrige projective Gruppe des $R_n$ in einer der beiden Gruppen: (1) oder (14) enthalten, so ist sie innerhalb der allgemeinen projectiven Gruppe des $R_n$ mit einer der folgenden Gruppen gleichberechtigt: wenn $n > 2$ ist, entweder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-7}{(7)} oder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-10}{(10)}, wenn $n = 2$ ist, entweder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-7}{(7)} oder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-10}{(10)} oder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-13}{(13)}, wenn $n = 1$ ist, entweder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-7}{(7)} oder mit \hyperlink{lie-tg-III-de-Kap-14-Eq-12}{(12)}; für $n = 1$ fallen nämlich die beiden Gruppen (7) und (10) zusammen.

Nach diesen Vorbereitungen nehmen wir ganz allgemein die Aufgabe in Angriff, alle $(n^2 + n - 1)$-gliedrigen projectiven Gruppen des $R_n$ zu bestimmen, und zwar theilen wir diese Gruppen in zwei Klassen: zur ersten Klasse rechnen wir alle, die eine nicht ausgeartete perspective Transformation enthalten, eine Transformation also, die innerhalb der allgemeinen projectiven Gruppe des $R_n$ mit: $x_1 p_1 + \cdots + x_n p_n$ gleichberechtigt ist, zur zweiten Klasse rechnen wir alle, die keine solche Transformation enthalten.

Wir suchen zuerst alle der ersten Klasse angehörigen Gruppen; ihre Bestimmung kommt offenbar hinaus auf die Bestimmung aller $(n^2 + n - 1)$-gliedrigen projectiven Gruppen, die $U$ enthalten.

$G$ sei eine solche Gruppe und:
\[
S = \sum_{\mu}^{1 \ldots n} \alpha_\mu p_\mu + \sum_{\mu\nu}^{1 \ldots n} \beta_{\mu\nu} x_\mu p_\nu + \sum_{\mu}^{1 \ldots n} \gamma_\mu x_\mu U
\]
sei irgend eine infinitesimale Transformation von $G$; dann gehören auch die Transformationen:
\begin{align*}
(S U) &= \sum_{1}^{n}{}^{\mu} \alpha_\mu p_\mu - \sum_{1}^{n}{}^{\mu} \gamma_\mu x_\mu U \\
\bigl((S U) U\bigr) &= \sum_{1}^{n}{}^{\mu} \alpha_\mu p_\mu + \sum_{1}^{n}{}^{\mu} \gamma_\mu x_\mu U
\end{align*}
der Gruppe $G$ an, folglich lassen sich in $G$ $n^2 + n - 1$ unabhängige infinitesimale Transformationen so auswählen, dass jede von ihnen eine der drei Formen:
\Folio{276}{Kapitel 14}{lie-III-later}{\PrintNumber{276}{276}}\[
\sum_{\mu}^{1 \ldots n} \alpha_\mu p_\mu,\; \sum_{\mu\nu}^{1 \ldots n} \beta_{\mu\nu} x_\mu p_\nu,\; \sum_{1}^{n}{}^{\mu} \gamma_\mu x_\mu U
\]
besitzt.

Wir dürfen $n > 1$ voraussetzen, denn für $n = 1$ fällt $G$ mit der schon oben erwähnten Gruppe: $x_1 p_1$ zusammen. Ist nun $n > 1$, so können unmöglich alle Transformationen von $G$ die Form: $\Sigma \beta_{\mu\nu} x_\mu p_\nu$ besitzen, sondern es müssen auch noch Transformationen vorkommen, die eine der beiden andern Formen haben. Hiernach sind eine Reihe von Fällen zu unterscheiden, jenachdem $G$ gar keine, einige oder alle Translationen, gar keine, einige oder alle Transformationen $\Sigma \gamma_\mu x_\mu U$ enthält; doch ist von vornherein zu bemerken, dass alle Translationen und alle Transformationen: $\Sigma \gamma_\mu x_\mu U$ niemals gleichzeitig auftreten können, sonst würde sich nämlich durch Combination ergeben, dass $G$ mit der allgemeinen projectiven Gruppe selbst zusammenfiele.

Zwei von den möglichen Fällen sind schon erledigt, der nämlich, wo $G$ keine Transformation von der Form: $\Sigma \gamma_\mu x_\mu U$ und der, wo es keine Translation enthält, im ersten Falle ist nämlich $G$ eine Untergruppe der allgemeinen linearen Gruppe (1), im zweiten eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-14-Eq-14}{(14)}.

Die Behandlung der noch übrigen Fälle wird dadurch wesentlich vereinfacht, dass jeder Gruppe $G$ von der verlangten Beschaffenheit eine Gruppe $G'$ von derselben Beschaffenheit entspricht, sobald man die allgemeine projective Gruppe des $R_n$ in der auf \mbox{\hyperlink{lie-tg-III-de-S-274}{S.~274}} angegebenen Weise holoedrisch isomorph auf sich selbst bezieht. Wirklich zu untersuchen brauchen wir in Folge dessen nur den Fall, dass $G$ gewisse, möglicherweise alle Transformationen: $\Sigma \gamma_\mu x_\mu U$ enthält und gewisse, aber nicht alle Translationen. Haben wir diesen Fall erledigt, so haben wir nur noch zu jeder gefundenen Gruppe $G$ die entsprechende Gruppe $G'$ hinzuzufügen.

In dem Falle, der noch zu untersuchen ist, wird $G$ eine gewisse Anzahl, etwa $q$ ($0 < q < n$) unabhängige infinitesimale Translationen enthalten; wir können annehmen, dass $p_1 \ldots p_q$ diese Translationen sind. Hieraus folgt, dass in $G$ keine infinitesimale Transformation vorkommt, die aus den $(n - q)(q + 1)$ folgenden:
\[
p_{q+j},\; x_1 p_{q+j}, \ldots, x_q p_{q+j} \range{j = 1 \ldots n - q}
\]
linear ableitbar ist, da aber $G$ $(n^2 + n - 1)$-gliedrig sein soll, ist das nur möglich, wenn:
\[
(n - q)(q + 1) \leqq n + 1
\]
oder:
\[
q (n - q - 1) \leqq 1.
\]
\Folio{277}{Kapitel 14}{lie-III-later}{\PrintNumber{277}{277}}Wegen $q < n$ wird hier die linke Seite nie negativ, also kommen nur zwei Möglichkeiten in Frage:
\[
q (n - q - 1) = 0,\quad q (n - q - 1) = 1;
\]
die erste ergiebt $q = n - 1$, da $q$ nicht verschwinden kann, die zweite liefert:
\[
n = q + 1 + \frac{1}{q},
\]
was nur angeht, wenn $q = 1$ und gleichzeitig $n = 3$.

Ist $q = 1$ und $n = 3$, so enthält $G$ keine Transformation von der Form:
\[
\alpha_2 p_2 + \alpha_3 p_3 + \beta_2 x_1 p_2 + \beta_3 x_1 p_3,
\]
es kann nicht einmal ein Glied von dieser Form in einer infinitesimalen Transformation von $G$ additiv vorkommen, sonst würde man durch Combination mit $p_1$ oder mit $U$ auf einen Widerspruch stossen. $G$ kann demnach nur die Form haben:
\hypertarget{lie-tg-III-de-Kap-14-Eq-17}{}
\begin{equation}\tag{17}
\left\{\begin{gathered}
p_1,\; x_1 p_1,\; x_2 p_1,\; x_3 p_1,\; x_2 p_2,\; x_3 p_2,\; x_2 p_3,\; x_3 p_3 \\
x_1 U,\; x_2 U,\; x_3 U.
\end{gathered}\right.
\end{equation}
Das ist wirklich eine Gruppe mit $3^2 + 3 - 1 = 11$ Parametern, nämlich die grösste projective Gruppe des Raumes $x_1, x_2, x_3$, bei der die Gerade: $x_2 = x_3 = 0$ invariant bleibt. Die elfgliedrige Gruppe $G'$, die dieser Gruppe (14) entspricht, lässt ebenfalls eine Gerade invariant, sie ist daher mit \hyperlink{lie-tg-III-de-Kap-14-Eq-14}{(14)} durch eine projective Transformation des $R_3$ ähnlich und braucht also nicht angegeben zu werden.

Ist andrerseits $q = n - 1$, so enthält $G$ die infinitesimalen Transformationen: $p_1 \allowbreak{}\ldots p_{n-1},\allowbreak{} U$, dagegen keine Transformation von der Form:
\[
\alpha p_n + \sum_{1}^{n-1}{}^{j} \beta_j x_j p_n,
\]
ja nicht einmal eine mit einem additiven Gliede von dieser Form führen wir daher:
\[
\frac{x_1}{x_n}, \cdots \frac{x_{n-1}}{x_n},\; \frac{1}{x_n}
\]
an Stelle von $x_1 \ldots x_n$ als neue Veränderliche ein, so verwandelt sich $G$ in eine Gruppe $\overline{G}$, die keine Transformation enthält mit einem additiven Gliede von der Form:
\[
- \alpha x_n U - \sum_{1}^{n-1}{}^{j} \beta_j x_j U
\]
(vgl. Abschn. I, S. 566 f.), also in eine Untergruppe der allgemeinen linearen Gruppe (1). Alle $(n^2 + n - 1)$-gliedrigen Untergruppen von \hyperlink{lie-tg-III-de-Kap-14-Eq-1}{(1)}
\Folio{278}{Kapitel 14}{lie-III-later}{\PrintNumber{278}{278}}kennen wir aber schon, also liefert dieser Fall nichts neues; auch die $G$ entsprechende Gruppe $G'$ ist mit einer der schon aufgestellten Gruppen durch eine projective Transformation des $R_n$ ähnlich.

Nunmehr sind alle $(n^2 + n - 1)$-gliedrigen projectiven Gruppen gefunden, die unsrer ersten Klasse (s. \mbox{\hyperlink{lie-tg-III-de-S-275}{S.~275}}) angehören, es fehlen also nur noch die der zweiten Klasse, die keine mit $U$ gleichberechtigte infinitesimale Transformation enthalten. $\mathfrak{G}$ sei eine dieser Gruppen.

Wir wollen zunächst annehmen, dass $\mathfrak{G}$ auch keine Translation enthält. Da $U$ sicher nicht vorkommt, wird $\mathfrak{G}$ in diesem Falle $n^2 + n - 1$ unabhängige infinitesimale Transformationen von der Form:
\begin{gather*}
x_\mu p_\nu + \alpha_{\mu\nu} U + \sum_{1}^{n}{}^{\tau} \beta_{\mu\nu\tau} p_\tau \\
x_j p_j - x_n p_n + \alpha_j U + \sum_{1}^{n}{}^{\tau} \beta_{j\tau} p_\tau \\
x_\nu U + \gamma_\nu U + \sum_{1}^{n}{}^{\tau} \gamma_{\nu\tau} p_\tau \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu;\; j = 1 \ldots n - 1)}
\end{gather*}
enthalten. Hier sind vor allen Dingen die $\alpha_{\mu\nu}$ und $\alpha_j$ sämmtlich gleich Null, wovon man sich durch Combination leicht überzeugen kann. Ferner lässt sich genau wie auf \mbox{\hyperlink{lie-tg-III-de-S-270}{S.~270}} erreichen, dass alle $\beta_{\mu\nu\tau}$ und $\beta_{j\tau}$ null werden, dabei erhält $\mathfrak{G}$ die Form:
\begin{gather*}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
S_\nu = x_\nu U + \gamma'_\nu U + \sum_{1}^{n}{}^{\tau} \gamma'_{\nu\tau} p_\tau \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu).}
\end{gather*}
Nun ist:
\begin{gather*}
(x_\mu p_\nu,\; S_\nu) = x_\mu U - \gamma'_{\nu\mu} p_\nu \\
(x_\nu p_\mu,\; x_\mu U - \gamma'_{\nu\mu} p_\nu) = x_\nu U + \gamma'_{\nu\mu} p_\mu
\end{gather*}
und endlich:
\[
(x_\mu U - \gamma'_{\nu\mu} p_\nu,\; x_\nu U + \gamma'_{\nu\mu} p_\mu) = -\gamma'_{\nu\mu} (2 U + x_\mu p_\mu + x_\nu p_\nu),
\]
wäre daher $\gamma'_{\nu\mu} \neq 0$, so würde $\mathfrak{G}$ die Transformation: $2 U + x_\mu p_\mu + x_\nu p_\nu$ enthalten und in Folge dessen auch $U$ selbst, was ausgeschlossen ist. Demnach ist $\gamma'_{\nu\mu} = 0$ und $\mathfrak{G}$ ist eine Untergruppe der Gruppe (14), von der aber kennen wir bereits alle $(n^2 + n - 1)$-gliedrigen Untergruppen, wir finden also hier nichts neues.

Zu bemerken ist, dass die vorstehenden Betrachtungen nur für $n > 1$ anwendbar sind, das schadet aber auch nichts, da wir ja bereits in \mbox{\hyperlink{lie-tg-III-de-Kap-2}{Kap.~2}} alle projectiven Gruppen in einer Veränderlichen bestimmt
\Folio{279}{Kapitel 14}{lie-III-later}{\PrintNumber{279}{279}}haben. Ferner ist zu bemerken, dass die vorstehenden Betrachtungen zugleich den Fall erledigen, dass $\mathfrak{G}$ keine Transformationen von der Form: $\Sigma \gamma_\mu x_\mu U$ enthält.

Jetzt brauchen wir nur noch einen Fall zu untersuchen, den nämlich, dass $\mathfrak{G}$ gewisse, ja möglicherweise alle Transformationen: $\Sigma \gamma_\mu x_\mu U$ enthält und gewisse, aber nicht alle Translationen. Die Möglichkeit des Auftretens aller Translationen lässt sich offenbar auf diesen Fall zurückführen.

$\mathfrak{G}$ enthalte also $q$ ($0 < q < n$) unabhängige infinitesimale Translationen, etwa $p_1 \ldots p_q$. Da $U$ nicht vorkommen darf und ebensowenig eine mit $U$ gleichberechtigte Transformation, so enthält $\mathfrak{G}$ keine infinitesimale Transformation, die sich aus den $(n - q)(q + 1) + 1$ nachstehenden:
\[
U,\; p_{q+j},\; x_1 p_{q+j},\; \ldots,\; x_q p_{q+j} \range{j = 1 \ldots n - q}
\]
linear ableiten lässt. Andrerseits ist aber $\mathfrak{G}$ $(n^2 + n - 1)$-gliedrig, also ergiebt sich:
\[
(n - q)(q + 1) + 1 \leqq n + 1
\]
oder: $q(n - q - 1) \leq 0$ und somit: $q = n - 1$. Da $x_n p_n + \alpha p_n$ eine nicht ausgeartete perspective Transformation ist, darf $\mathfrak{G}$ auch keine Transformation von der Form: $x_n p_n + \alpha p_n$ enthalten, also überhaupt keine infinitesimale Transformation, die aus den $n + 1$:
\[
x_n p_n,\; p_n,\; x_1 p_n,\; \ldots x_{n-1} p_n
\]
linear abgeleitet werden kann. Führen wir daher:
\[
\frac{x_1}{x_n},\; \cdots \frac{x_{n-1}}{x_n},\; \frac{1}{x_n}
\]
an Stelle von $x_1 \ldots x_n$ als neue Veränderliche ein, so verwandelt sich $\mathfrak{G}$ in eine Gruppe $\overline{\mathfrak{G}}$, die keine Transformation von der Form:
\[
\lambda U + \sum_{1}^{n}{}^{\nu} \gamma_\tau x_\tau U
\]
enthält; die Gruppen von dieser Beschaffenheit haben wir aber bereits oben erledigt. Demnach ergiebt sich auch hier nichts Neues.

Damit sind alle $(n^2 + n - 1)$-gliedrigen projectiven Gruppen des $R_n$ gefunden:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{16} \gesperrt{\textit{Die allgemeine projective Gruppe des $R_n$ enthält, sobald $n > 3$ ist, nur zwei Typen von $(n^2 + n - 1)$-gliedrigen Untergruppen; Repräsentant des einen Typus ist die specielle lineare Gruppe:}}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu),}
\end{gathered}\right.
\end{equation}
\Folio{280}{Kapitel 14}{lie-III-later}{\PrintNumber{280}{280}}\gesperrt{\textit{Repräsentant des andern Typus die Gruppe:}}
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_k p_k + \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1;\; \nu \neq k),}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{überdies kann die allgemeine projective Gruppe des $R_n$ derart holoedrisch isomorph auf sich selbst bezogen werden, dass jeder Untergruppe vom ersten Typus eindeutig umkehrbar eine vom zweiten Typus entspricht. Ist $n = 3$, so kommt zu den beiden genannten Typen von $(n^2 + n - 1)$-gliedrigen Untergruppen noch ein dritter hinzu, der durch die Gruppe:}}
\begin{equation}\tag{17}
\left\{\begin{gathered}
p_1,\; x_1 p_1,\; x_2 p_1,\; x_3 p_1,\; x_2 p_2,\; x_3 p_2,\; x_2 p_3,\; x_3 p_3 \\
x_1 \sum_{1}^{3}{}^{\tau} x_\tau p_\tau,\; x_2 \sum_{1}^{3}{}^{\tau} x_\tau p_\tau,\; x_3 \sum_{1}^{3}{}^{\tau} x_\tau p_\tau
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{repräsentirt wird. Ist $n = 2$, so kommt ebenfalls ein dritter Typus hinzu, dessen Repräsentant die Gruppe:}}
\begin{equation}\tag{13}
p_1,\; p_2,\; x_1 p_1,\; x_1 p_2,\; x_2 p_2
\end{equation}
\gesperrt{\textit{ist. Für $n = 1$ endlich fallen die beiden zuerst genannten Typen zusammen, es tritt aber dafür noch ein Typus auf, der durch die Gruppe}}
\begin{equation}\tag{12}
x_1 p_1
\end{equation}
\gesperrt{\textit{repräsentirt wird.}}

Jetzt sind wir soweit, dass wir in $n + 1$ Veränderlichen auch alle transitiven Gruppen angeben können, die mit der $N$-gliedrigen allgemeinen projectiven Gruppe des $R_n$ gleichzusammengesetzt sind; wir stützen uns dabei auf das Kapitel~22 von Abschnitt I.

Die beiden Typen von Untergruppen, die durch \hyperlink{lie-tg-III-de-Kap-14-Eq-7}{(7)} und (10) repräsentirt werden, liefern nur einen Typus von $N$-gliedrigen transitiven Gruppen in $n + 1$ Veränderlichen und zwar sind die Gruppen dieses Typus alle \textit{systatisch}, da die Gruppe (7) in der allgemeinen linearen (1) invariant ist (s. Abschn. I, S. 520, Satz 9). Repräsentirt wird der betreffende Typus durch die specielle lineare homogene Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-18}{}
\begin{equation}\tag{18}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n + 1;\; \mu \neq \nu}
\end{equation}
in $n + 1$ Veränderlichen.

Die Gruppe (17) ist die grösste projective Gruppe des $R_3$, bei der eine gewisse Gerade dieses Raumes invariant bleibt, sie ist in keiner grösseren Untergruppe der allgemeinen projectiven Gruppe $G_{15}$ des $R_3$ enthalten und liefert daher in vier Veränderlichen einen Typus von \textit{primitiven} mit dieser $G_{15}$ gleichzusammengesetzten Gruppen (s. a. a. O.
\Folio{281}{Kapitel 14}{lie-III-later}{\PrintNumber{281}{281}}Theor. 91, S.~521). Um einen Repräsentanten für den betreffenden Typus zu erhalten, denken wir uns die $\infty^4$ Geraden des $R_3$ auf die Punkte eines $R_4$ abgebildet und sodann die Gruppe dieses $R_4$ aufgestellt, die angiebt, in welcher Weise die $\infty^4$ Geraden des $R_3$ bei der $G_{15}$ unter einander vertauscht werden. Wir finden auf diese Weise als Repräsentanten unsers Typus die fünfzehngliedrige Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{4}{}^{\tau} x_\tau p_\tau \\
2 x_\mu \sum_{1}^{4}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{4}{}^{\tau} x_\tau^2 \\
{\scriptstyle (\mu, \nu = 1 \ldots 4)}
\end{gathered}\right.
\end{equation}
aller conformen Transformationen des $R_4$. In der That, es ist bekannt, dass die $\infty^5$ linearen Complexe des $R_3$ einen ebenen fünffach ausgedehnten $R_5$ bilden, in dem die $\infty^4$ Geraden des $R_3$ durch eine nicht ausgeartete Mannigfaltigkeit zweiten Grades $F_2$ dargestellt werden. Ferner weiss man aus einer Bemerkung von F. Klein, dass die $\infty^5$ linearen Complexe des $R_3$ bei der allgemeinen projectiven Gruppe $G_{15}$ dieses Raumes gerade so transformirt werden, wie die Punkte des $R_5$ bei der grössten projectiven Gruppe $\Gamma_{15}$ dieses Raumes, die jene $F_2$ invariant lässt. Demnach transformirt die $G_{15}$ die $\infty^4$ Geraden des $R_3$ gerade so, wie die $\Gamma_{15}$ die $\infty^4$ Punkte der bewussten $F_2$ transformirt, die $\Gamma_{15}$ aber transformirt ihrerseits die $\infty^4$ Punkte der $F_2$, wenn man die Coordinaten dieser Punkte in geeigneter Weise wählt, durch die Gruppe aller conformen Transformationen des $R_4$.

Die Gruppe (13) ist die grösste projective Gruppe der Ebene, die ein gewisses Linienelement dieser Ebene invariant lässt, sie steckt aber in der allgemeinen linearen Gruppe der Ebene und liefert daher in drei Veränderlichen einen Typus von \textit{imprimitiven} Gruppen, die mit der allgemeinen projectiven Gruppe $G_8$ der Ebene gleichzusammengesetzt sind. Einen Repräsentanten dieses Typus erhält man, wenn man sich die $\infty^3$ Linienelemente der Ebene durch die $G_8$ transformirt denkt und sie sodann auf die Punkte eines $R_3$ abbildet. Man braucht zu diesem Zwecke nur die allgemeine projective Gruppe $G_8$ der Ebene zu erweitern, indem man $x_2$ als Function von $x_1$ ansieht und den ersten Differentialquotienten:
\[
\frac{dx_2}{dx_1} = x_3
\]
mitnimmt (vgl. Abschn. II, S. 5, Satz~1), dabei ergiebt sich die Gruppe:
\Folio{282}{Kapitel 14}{lie-III-later}{\PrintNumber{282}{282}}
\hypertarget{lie-tg-III-de-Kap-14-Eq-20}{}
\begin{equation}\tag{20}
\left\{\begin{gathered}
p_1,\; p_2,\; x_1 p_1 - x_3 p_3,\; x_2 p_2 + x_3 p_3 \\
x_2 p_1 - x_3^2 p_3,\; x_1 p_2 + p_3 \\
x_1^2 p_1 + x_1 x_2 p_2 + (x_2 - x_1 x_3) p_3 \\
x_1 x_2 p_1 + x_2^2 p_2 + (x_2 x_3 - x_1 x_3^2) p_3,
\end{gathered}\right.
\end{equation}
die uns auch schon auf \mbox{\hyperlink{lie-tg-III-de-S-167}{S.~167}} begegnet ist.

Die Gruppe (12) endlich liefert in zwei Veränderlichen einen Typus von imprimitiven mit der allgemeinen projectiven Gruppe des $R_1$ gleichzusammengesetzten Gruppen. Ein Repräsentant dieses Typus ist die Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-21}{}
\begin{equation}\tag{21}
p_1 + p_2,\; x_1 p_1 + x_2 p_2,\; x_1^2 p_1 + x_2^2 p_2
\end{equation}
oder auch die mit ihr ähnliche Gruppe:
\hypertarget{lie-tg-III-de-Kap-14-Eq-22}{}
\begin{equation}\tag{22}
p_1 + x_1 p_2,\; x_1 p_1 + 2 x_2 p_2,\; (x_1^2 - x_2) p_1 + x_1 x_2 p_2,
\end{equation}
die grösste projective Gruppe der Ebene $x_1, x_2$, bei der der Kegelschnitt: $x_2 - \frac{1}{2} x_1^2 = 0$ invariant bleibt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-76}{S.~76}}).

Nunmehr können wir unsre Ergebnisse zusammenfassen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{17} \gesperrt{\textit{Ist $n > 3$, so giebt es in $n + 1$ Veränderlichen nur einen Typus solcher transitiver Gruppen, die mit der allgemeinen projectiven Gruppe des $R_n$ gleichzusammengesetzt sind, Repräsentant dieses Typus ist die specielle lineare homogene Gruppe:}}
\begin{equation}\tag{18}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n + 1;\; \mu \neq \nu}
\end{equation}
\gesperrt{\textit{in $n + 1$ Veränderlichen. Ist $n \leqq 3$, so giebt es in $n + 1$ Veränderlichen ausser dem eben genannten noch je einen, aber auch nur einen Typus transitiver Gruppen von der betreffenden Zusammensetzung; repräsentirt wird dieser Typus für $n = 3$ durch die Gruppe (19) aller conformen Transformationen des $R_4$, für $n = 2$ durch die Gruppe (20), die aus der allgemeinen projectiven Gruppe der Ebene durch Erweiterung erhalten wird, für $n = 1$ durch die grösste projective Gruppe der Ebene, die einen nicht ausgearteten Kegelschnitt invariant lässt. Dagegen giebt es, welchen Werth auch $n$ haben möge, in $n + 1$ Veränderlichen stets nur einen Typus intransitiver Gruppen, die mit der allgemeinen projectiven Gruppe des $R_n$ gleichzusammengesetzt sind; einen Repräsentanten dieses Typus erhält man, wenn man zu der allgemeinen projectiven Gruppe des $R_n$ noch eine $(n + 1)^{\textit{te}}$ Veränderliche $x_{n+1}$ hinzufügt, die nicht transformirt wird.}}

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{283}{Kapitel 15}{lie-III-later}{\PrintNumber{283}{283}}
\LieKapitel{lie-tg-III-de}{15}{Allgemeines über gewisse primitive projective Gruppen des $n$-fach ausgedehnten Raumes.}{Kapitel 15. Allgemeines über gewisse primitive projective Gruppen des n-fach ausgedehnten Raumes.}

Aus den Entwickelungen des \mbox{\hyperlink{lie-tg-III-de-Kap-12}{Kapitels~12}} folgt unter Anderm der Satz: Eine primitive projective Gruppe des dreifach ausgedehnten Raumes kann niemals durch eine nichtprojective Punkttransformation wieder in eine projective Gruppe übergeführt werden. Es muss dahin gestellt bleiben, ob dieser Satz auch für alle primitiven projectiven Gruppen des $R_n$ gilt; wir werden aber zeigen, dass er jedenfalls für gewisse unter ihnen gilt, nämlich für die, die Verallgemeinerungen der primitiven projectiven Gruppen des $R_3$ sind. Wir benutzen dabei ganz andre Methoden als in \mbox{\hyperlink{lie-tg-III-de-Kap-12}{Kapitel~12}} und erhalten daher zugleich einen neuen Beweis für einen Theil der Ergebnisse dieses Kapitels.

Hiermit ist die Aufgabe bezeichnet, deren Erledigung das gegenwärtige Kapitel gewidmet ist\EDNote{fn31}{283}{*)}{Die in diesem Kapitel benutzte Methode hat Lie schon in den Leipziger Berichten von 1890 angewendet und damit eine Anzahl von Sätzen bewiesen, die in den \mbox{\hyperlink{lie-tg-III-de-Thm-18}{Theoremen~18}} und 19 wiedergegeben und vervollständigt sind (a. a. O. S.~313, Satz 13; S.~316, Satz 14; S.~300, Satz 4 und 5; S.~318, Satz 15).}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{65}

Um die folgende Untersuchung zu vereinfachen, denken wir uns zunächst eine beliebige projective Gruppe $G$ des $R_n$ vorgelegt und fragen, ob es eine nichtprojective Transformation giebt, bei der $G$ wieder in eine projective Gruppe übergeht. Wir werden diese Frage auf eine andre zurückführen, deren Beantwortung in jedem einzelnen Falle wesentlich leichter ist.

Die Allgemeinheit unsrer Untersuchung wird offenbar nicht beeinträchtigt, wenn wir uns $G$ von vornherein durch eine projective Transformation auf eine solche Form gebracht denken, dass der Punkt: $x_1 = \cdots = x_n = 0$ der Gruppe gegenüber ein Punkt von allgemeiner Lage ist. Diese Voraussetzung wollen wir daher von jetzt ab machen.

Ist nun $T$ eine nichtprojective Transformation, bei der $G$ wieder in eine projective Gruppe übergeht, und sind $S$ und $S'$ irgend zwei projective Transformationen, so ist stets auch: $T' = STS'$ eine nichtprojective Transformation, die $G$ in eine projective Gruppe überführt. Denken wir uns insbesondere die projectiven Transformationen $S$ und $S'$ geeignet gewählt, so können wir immer erreichen, dass $T'$ den Punkt: $x_1 = \cdots = x_n = 0$ invariant lässt und sich in der Umgebung
\Folio{284}{Kapitel 15}{lie-III-later}{\PrintNumber{284}{284}}dieses Punktes regulär verhält, wir können also immer erreichen, dass $T'$ die Form hat:
\hypertarget{lie-tg-III-de-Kap-15-Eq-1}{}
\begin{equation}\tag{1}
y_i = \sum_{1}^{n}{}^{\nu} a_{i\nu} x_\nu + \cdots \range{i = 1 \ldots n},
\end{equation}
wo die weggelassenen Glieder in $x_1 \ldots x_n$ von höherer als der ersten Ordnung sind und wo die Determinante der $a_{i\nu}$ nicht verschwindet. Demnach giebt es eine nichtprojective Transformation von der angegebenen Beschaffenheit dann und nur dann, wenn es eine nichtprojective Transformation von der Form (1) giebt, bei der sich $G$ wieder in eine projective Gruppe verwandelt.

Aber auch die Transformationen von der Form (1) können noch durch einfachere ersetzt werden. Da nämlich die Determinante der $a_{i\nu}$ nicht verschwindet, so stellen die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-15-Eq-2}{}
\begin{equation}\tag{2}
y_i = \sum_{1}^{n}{}^{\nu} a_{i\nu} x'_\nu \range{i = 1 \ldots n}
\end{equation}
eine projective Transformation des $R_n$ dar, überdies leuchtet ein, dass man jede nichtprojective Transformation von der Form (1) dadurch erhalten kann, dass man zuerst eine gewisse nichtprojective Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-3}{}
\begin{equation}\tag{3}
x'_i = x_i + \cdots \range{i = 1 \ldots n}
\end{equation}
ausführt und sodann die projective Transformation \hyperlink{lie-tg-III-de-Kap-15-Eq-2}{(2)}. Eine nichtprojective Transformation $T$ von der verlangten Beschaffenheit giebt es in Folge dessen dann und nur dann, wenn es eine nichtprojective Transformation von der Form (3) giebt, bei der $G$ wieder in eine projective Gruppe übergeht.

\textit{Wünscht man also zu entscheiden, ob eine vorgelegte projective Gruppe $G$ des $R_n$ durch eine nichtprojective Punkttransformation dieses Raumes in eine projective Gruppe übergeführt werden kann, so hat man folgendermassen zu verfahren: man bringe zunächst $G$ durch eine geeignete projective Transformation auf eine solche Form $\mathfrak{G}$, dass der Punkt: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ der Gruppe $\mathfrak{G}$ gegenüber ein Punkt von allgemeiner Lage ist; hat man das gethan, so braucht man nur noch zu untersuchen, ob es eine nichtprojective Transformation von der Form:}
\begin{equation}\tag{3}
x'_i = x_i + \cdots \range{i = 1 \ldots n}
\end{equation}
\textit{giebt, bei der $\mathfrak{G}$ wieder in eine projective Gruppe übergeht.}

Wenden wir jetzt die hiermit gewonnene Regel auf die primitiven projectiven Gruppen des $R_n$ an, die aus den primitiven projectiven Gruppen des $R_3$ (s. Theor. 11, \mbox{\hyperlink{lie-tg-III-de-S-226}{S.~226}}) durch Verallgemeinerung auf $n$ Dimensionen erhalten werden.

\par\Needspace{5\baselineskip}
\Folio{285}{Kapitel 15}{lie-III-later}{\PrintNumber{285}{285}}
\LiePar{lie-tg-III-de}{66}

In diesem Paragraphen untersuchen wir die allgemeine projective, die allgemeine lineare und die specielle lineare Gruppe des $R_n$.

Da die specielle lineare Gruppe:
\hypertarget{lie-tg-III-de-Kap-15-Eq-4}{}
\begin{equation}\tag{4}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
des $R_n$ sowohl in der allgemeinen linearen als in der allgemeinen projectiven enthalten ist, so liegt es nahe, mit der speciellen linearen Gruppe zu beginnen; gelingt es uns nämlich zu zeigen, dass diese nur durch eine projective Transformation wieder in eine projective Gruppe übergeführt werden kann, so ist dasselbe offenbar zugleich für die beiden andern Gruppen bewiesen.

Der Gruppe (4) gegenüber ist der Punkt: $x_1 = \cdots = x_n = 0$ schon ein Punkt von allgemeiner Lage, wir können also ohne Weiteres unsre oben abgeleitete Regel anwenden und haben demgemäss die allgemeinste Transformation von der Form (3) zu bestimmen, bei der die Gruppe (4) in eine projective Gruppe übergeht.

Verwandelt sich (4) bei der Transformation \hyperlink{lie-tg-III-de-Kap-15-Eq-3}{(3)} wieder in eine projective Gruppe, so erkennt man mit Berücksichtigung von Abschn. I, S. 196 f. sofort, dass vermöge \hyperlink{lie-tg-III-de-Kap-15-Eq-3}{(3)} Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-5}{}
\begin{equation}\tag{5}
\left\{
\begin{gathered}
\begin{aligned}
p_\mu &= p_\mu' + \sum_{ik}^{1 \ldots n} \alpha_{\mu i k} x_i' p_k' + \sum_{\tau}^{1 \ldots n} \beta_{\mu \tau} x_\tau' U' \\
x_\mu p_\nu &= x_\mu' p_\nu' + \sum_{\tau}^{1 \ldots n} \gamma_{\mu \nu \tau} x_\tau' U' \\
x_\mu p_\mu - x_\nu p_\nu &= x_\mu' p_\mu' - x_\nu' p_\nu' + \sum_{\tau}^{1 \ldots n} \delta_{\mu \nu \tau} x_\tau' U'
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{gathered}
\right.
\end{equation}
bestehen, wo $U'$ zur Abkürzung für: $x_1' p_1' + \cdots + x_n' p_n'$ geschrieben ist und wo $\delta_{\mu \nu \tau}$ bei der Vertauschung von $\mu$ und $\nu$ das Zeichen wechselt.

Zunächst wollen wir annehmen, dass $n > 1$ ist.

In diesem Falle ergiebt sich durch Combination:
\begin{align*}
(x_\mu p_\nu,\; x_\nu p_\mu) &= x_\mu p_\mu - x_\nu p_\nu \\
&= x_\mu' p_\mu' - x_\nu' p_\nu' + \gamma_{\nu \mu \nu} x_\mu' U' - \gamma_{\mu \nu \mu} x_\nu' U',
\end{align*}
die $\delta_{\mu \nu \tau}$ sind also durch die $\gamma_{\mu \nu \tau}$ vollständig bestimmt. Ferner wird:
\begin{align*}
(x_\mu p_\mu - x_\nu p_\nu,\; x_\mu p_\nu) &= 2 x_\mu p_\nu \\
&= 2 x_\mu' p_\nu' + 2 \gamma_{\mu \nu \mu} x_\mu' U' - \gamma_{\mu \nu \nu} x_\nu' U' \\
(x_\nu p_\mu,\; x_\mu p_\mu - x_\nu p_\nu) &= 2 x_\nu p_\mu \\
&= 2 x_\nu' p_\mu' - \gamma_{\nu \mu \mu} x_\mu' U' + 2 \gamma_{\nu \mu \nu} x_\nu' U',
\end{align*}
\Folio{286}{Kapitel 15}{lie-III-later}{\PrintNumber{286}{286}}mithin verschwinden alle $\gamma_{\mu \nu \tau}$ mit Ausnahme allein der $\gamma_{\mu \nu \mu}$ und der $\gamma_{\nu \mu \nu}$ und wir haben einfach:
\hypertarget{lie-tg-III-de-Kap-15-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{gathered}
\begin{aligned}
x_\mu p_\nu &= x_\mu' p_\nu' + \gamma_{\mu \nu \mu} x_\mu' U' \\
x_\nu p_\mu &= x_\nu' p_\mu' + \gamma_{\nu \mu \nu} x_\nu' U' \\
x_\mu p_\mu - x_\nu p_\nu &= x_\mu' p_\mu' - x_\nu' p_\nu' + \gamma_{\nu \mu \nu} x_\mu' U' - \gamma_{\mu \nu \mu} x_\nu' U'
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}.
\end{gathered}
\right.
\end{equation}

Ist $n = 2$, so ist jedes $\gamma_{\mu \nu \mu}$ durch das $\nu$ allein vollständig bestimmt, weil es dann zu jedem $\nu$ nur ein $\mu$ giebt, das der Bedingung: $\mu \neq \nu$ genügt. Ist andrerseits $n > 2$ und ist $\tau \neq \mu$ und $\neq \nu$, so bekommen wir:
\[
(x_\mu p_\tau,\; x_\tau p_\nu) = x_\mu p_\nu = x_\mu' p_\nu' + \gamma_{\tau \nu \tau} x_\mu' U',
\]
also ist stets: $\gamma_{\tau \nu \tau} = \gamma_{\mu \nu \mu}$, das heisst: auch für $n > 2$ hängt jedes $\gamma_{\mu \nu \mu}$ nur von dem $\nu$ ab. Wir können daher für $\gamma_{\mu \nu \mu}$ einfach schreiben $\gamma_\nu$ und für $\gamma_{\nu \mu \nu}$ dementsprechend $\gamma_\mu$, so dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-6}{(6)} in der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-6p}{}
\begin{equation}\tag{6'}
\left\{
\begin{gathered}
\begin{aligned}
x_\mu p_\nu &= x_\mu' p_\nu' + \gamma_\nu x_\mu' U' \\
x_\mu p_\mu - x_\nu p_\nu &= x_\mu' p_\mu' - x_\nu' p_\nu' + \gamma_\mu x_\mu' U' - \gamma_\nu x_\nu' U'
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{gathered}
\right.
\end{equation}
erscheinen. Um diese Gleichungen noch weiter zu vereinfachen, machen wir uns den Umstand zu Nutze, dass die infinitesimalen Transformationen auf der rechten Seite sämmtlich die $(n - 1)$-fach ausgedehnte ebene Mannigfaltigkeit:
\[
\sum_{1}^{n}{}^{\tau} \gamma_\tau x_\tau' + 1 = 0
\]
invariant lassen; wir verlegen nämlich diese Mannigfaltigkeit durch die projective Transformation:
\hypertarget{lie-tg-III-de-Kap-15-Eq-7}{}
\begin{equation}\tag{7}
x_\nu'' = \frac{x_\nu'}{1 + \displaystyle\sum_{1}^{n}{}^{\tau} \gamma_\tau x_\tau'} \range{\nu = 1 \ldots n}
\end{equation}
ins Unendliche und bekommen so an Stelle der Gleichungen $(6')$ die nachstehenden:
\hypertarget{lie-tg-III-de-Kap-15-Eq-6pp}{}
\begin{equation}\tag{6''}
\left\{
\begin{gathered}
x_\mu p_\nu = x_\mu'' p_\nu'',\quad x_\mu p_\mu - x_\nu p_\nu = x_\mu'' p_\mu'' - x_\nu'' p_\nu'' \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}.
\end{gathered}
\right.
\end{equation}
Dabei ist noch besonders hervorzuheben, dass die projective Transformation \hyperlink{lie-tg-III-de-Kap-15-Eq-7}{(7)} die Form: $x_\nu'' = x_\nu' + \cdots$ besitzt, wo die weggelassenen Glieder von zweiter und höherer Ordnung in den $x'$ sind.

Es bleibt uns jetzt nur noch übrig, die allgemeinste \Folio{287}{Kapitel 15}{lie-III-later}{\PrintNumber{287}{287}}Transformation von der Form: $x_i'' = x_i + \cdots$ zu bestimmen, bei der die Gruppe (4) wieder in eine projective Gruppe übergeht und vermöge deren insbesondere die Relationen $(6'')$ bestehen. Wir werden finden, dass diese Transformation schon durch die Gleichungen $(6'')$ vollständig bestimmt ist.

Aus $(6'')$ erhält man:
\[
p_\nu'' = \frac{x_\mu p_\nu}{x_\mu''},\quad p_\mu'' = \frac{x_\nu p_\mu}{x_\nu''}
\]
und also:
\[
x_\mu'' p_\mu'' - x_\nu'' p_\nu'' = \frac{x_\mu'' x_\nu}{x_\nu''}\, p_\mu - \frac{x_\nu'' x_\mu}{x_\mu''}\, p_\nu;
\]
da dieser Ausdruck gleich $x_\mu p_\mu - x_\nu p_\nu$ sein muss, so ergiebt sich weiter:
\[
x_\nu'' = \frac{x_\mu'' x_\nu}{x_\mu},
\]
was nur möglich ist, wenn die Transformation: $x_i'' = x_i + \cdots$ die Form hat:
\hypertarget{lie-tg-III-de-Kap-15-Eq-8}{}
\begin{equation}\tag{8}
x_i'' = x_i \mathbin{.} \varrho(x_1 \ldots x_n) \range{i = 1 \ldots n},
\end{equation}
unter $\varrho$ eine gewöhnliche Potenzreihe von der Form: $1 + \cdots$ verstanden. Nun aber folgt aus \hyperlink{lie-tg-III-de-Kap-15-Eq-8}{(8)}:
\[
x_\mu p_\nu = x_\mu \mathbin{.} \varrho \mathbin{.} p_\nu'' + \sum_{1}^{n}{}^{\tau} x_\mu x_\tau \frac{\partial \varrho}{\partial x_\nu}\, p_\tau''
\]
und hier muss die rechte Seite die Form:
\[
x_\mu'' p_\nu'' = x_\mu \mathbin{.} \varrho \mathbin{.} p_\nu''
\]
haben, also müssen alle $n$ Differentialquotienten von $\varrho$ verschwinden und $\varrho$ muss gleich $1$ sein. Demnach ist die identische Transformation: $x_i'' = x_i$ die einzige Transformation von der Form: $x_i'' = x_i + \cdots$, vermöge deren die Gleichungen $(6'')$ bestehen.

Verbinden wir dieses Ergebniss mit dem früher Gesagten, so erkennen wir, dass jede Transformation: $x_i' = x_i + \cdots$, bei der die Gruppe (4) wieder in eine projective Gruppe übergeht, projectiv ist und die Form:
\[
x_i' = \frac{x_i}{1 - \displaystyle\sum_{1}^{n}{}^{\tau} \gamma_\tau x_\tau} \range{i = 1 \, \ldotp\;\ldotp \, n}
\]
besitzt. Damit ist aber nach \mbox{\hyperlink{lie-tg-III-de-Par-65}{§~65}} zugleich bewiesen, dass die specielle lineare Gruppe (4) im Falle $n > 1$ niemals durch eine nichtprojective Transformation wieder in eine projective Gruppe übergeführt werden kann. Wie wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-285}{S.~285}} erwähnten, folgt endlich
\Folio{288}{Kapitel 15}{lie-III-later}{\PrintNumber{288}{288}}hieraus, dass für $n > 1$ auch die allgemeine projective und die allgemeine lineare Gruppe des $R_n$ nur bei projectiven Transformationen wieder in projective Gruppen übergehen.

Ist $n = 1$, so besteht die specielle lineare Gruppe (4) blos aus der Translation $p$ und es giebt allerdings nichtprojective Transformationen, bei denen diese Gruppe wieder in eine projective Gruppe übergeht; die Bestimmung aller derartigen nichtprojectiven Transformationen hat keine Schwierigkeit, wir wollen es deshalb dem Leser überlassen, sie auszuführen. Dagegen gilt für die allgemeine lineare Gruppe: $p, xp$ und für die allgemeine projective: $p, xp, x^2 p$ auch jetzt noch der Satz, dass sie nur bei projectiven Transformationen in projective Gruppen übergehen können.

In der That, wenn die allgemeine lineare Gruppe: $p, xp$ des $R_1$ durch eine Transformation von der Form: $x' = x + \cdots$ wieder in eine projective Gruppe übergeht, so bestehen vermöge dieser Transformation Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-9}{}
\begin{equation}\tag{9}
\left\{
\begin{aligned}
p &= p' + \alpha x' p' + \beta x'^2 p' \\
xp &= x' p' + \gamma x'^2 p'.
\end{aligned}
\right.
\end{equation}
Hieraus ergiebt sich durch Combination:
\[
(p, xp) = p = p' + 2\gamma x' p' + (\alpha\gamma - \beta) x'^2 p',
\]
es ist also: $\alpha = 2\gamma$ und: $\alpha\gamma - \beta = \beta$ und demnach:
\[
p = (1 + \gamma x')^2 p'.
\]
Verbindet man diese Gleichung mit der zweiten der Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-9}{(9)}, so findet man:
\[
x = \frac{x'}{1 + \gamma x'},
\]
die Transformation: $x' = x + \cdots$ ist also projectiv. Damit ist bewiesen, dass die Gruppe: $p, xp$ wirklich nur durch eine projective Transformation wieder in eine projective Gruppe übergeführt werden kann; zugleich ist klar, dass von der Gruppe: $p, xp, x^2 p$ dasselbe gilt.

Fassen wir nunmehr die gewonnenen Ergebnisse in einem Theoreme zusammen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{18} \gesperrt{\textit{Die allgemeine projective und die allgemeine lineare Gruppe des $R_n$ können durch eine nichtprojective Punkttransformation des $R_n$ niemals wieder in projective Gruppen übergeführt werden; ist $n > 1$, so gilt dasselbe auch von der speciellen linearen Gruppe des $R_n$.}}

Man kann den Theil dieses Theorems, der sich auf die allgemeine projective Gruppe bezieht, natürlich auch so ausdrücken: \textit{die projectiven}
\Folio{289}{Kapitel 15}{lie-III-later}{\PrintNumber{289}{289}}\textit{Transformationen sind die einzigen Punkttransformationen des $R_n$, bei denen die allgemeine projective Gruppe dieses Raumes in sich übergeht.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{67}

Wir wollen jetzt von drei andern primitiven projectiven Gruppen des $R_n$ zeigen, dass sie ebenfalls nur durch projective Transformationen wieder in projective Gruppen übergeführt werden können. Es sind das erstens die Gruppe:
\hypertarget{lie-tg-III-de-Kap-15-Eq-10}{}
\begin{equation}\tag{10}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
der Euklidischen Bewegungen, zweitens die Gruppe:
\hypertarget{lie-tg-III-de-Kap-15-Eq-11}{}
\begin{equation}\tag{11}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu,\; U \range{\mu, \nu = 1 \ldots n}
\end{equation}
der Euklidischen Bewegungen und der Aehnlichkeitstransformationen, endlich drittens die grösste continuirliche projective Gruppe des $R_n$, bei der eine nicht ausgeartete $(n - 1)$-fach ausgedehnte Mannigfaltigkeit zweiten Grades invariant bleibt; denken wir uns die betreffende Mannigfaltigkeit durch eine projective Transformation auf die Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-12}{}
\begin{equation}\tag{12}
\sum_{1}^{n}{}^{\tau} x_\tau^2 + 1 = 0
\end{equation}
gebracht, so wird die zuletzt genannte Gruppe in der Gestalt:
\hypertarget{lie-tg-III-de-Kap-15-Eq-13}{}
\begin{equation}\tag{13}
p_\mu + x_\mu U,\; x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
erscheinen. Wir beschränken uns dabei von vornherein auf den Fall $n > 1$, da der Fall $n = 1$ zu wenig Interesse darbietet.

Da die Gruppe (11) die Gruppe (10) als Untergruppe enthält, so brauchen wir offenbar nur von den beiden Gruppen (10) und (13) zu beweisen, dass sie niemals durch nichtprojective Transformationen in projective Gruppen übergeführt werden können. Aber auch die Gruppen (10) und (13) brauchen wir nicht jede für sich zu behandeln, wir können sie vielmehr mit einem Schlage erledigen, indem wir die allgemeinere Gruppe:
\hypertarget{lie-tg-III-de-Kap-15-Eq-14}{}
\begin{equation}\tag{14}
p_\mu + c \mathbin{.} x_\mu U,\; x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
betrachten, von der sie beide besondere Fälle sind.

Die Gruppe (14) hat bereits eine solche Form, dass der Punkt: $x_1 = \cdots = x_n = 0$ ein Punkt von allgemeiner Lage ist; nach \mbox{\hyperlink{lie-tg-III-de-S-284}{S.~284}} haben wir daher nur nöthig, zu untersuchen, welche Transformationen von der Form: $x_i' = x_i + \cdots$ es giebt, bei denen (14) wieder in eine projective Gruppe übergeht.

Ist: $x_i' = x_i + \cdots$ eine Transformation von der eben definirten Beschaffenheit, so bestehen vermöge dieser Transformation Gleichungen von der Form:
\Folio{290}{Kapitel 15}{lie-III-later}{\PrintNumber{290}{290}}
\hypertarget{lie-tg-III-de-Kap-15-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
p_\mu + c x_\mu U = p_\mu' + \sum_{kj}^{1 \ldots n} \alpha_{\mu k j} x_k' p_j' + \sum_{k}^{1 \ldots n} \beta_{\mu k} x_k' U' \\
S_{\mu \nu} = S_{\mu \nu}' + \sum_{k}^{1 \ldots n} \gamma_{\mu \nu k} x_k' U' \\
\range{\mu, \nu = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
wo zur Abkürzung $S_{\mu \nu}$ für $x_\mu p_\nu - x_\nu p_\mu$ und $S_{\mu \nu}'$ für $x_\mu' p_\nu' - x_\nu' p_\mu'$ geschrieben ist und wo natürlich jedes $\gamma_{\mu \nu k} = - \gamma_{\nu \mu k}$ sein muss.

Es sei nun zunächst $n > 2$ und $\mu, \nu, \tau$ seien irgend drei verschiedene unter den Zahlen $1 \ldots n$, dann ergiebt sich:
\begin{align*}
(S_{\mu \nu},\; S_{\nu \tau}) &= S_{\mu \tau} \\
&= S_{\mu \tau}' + \gamma_{\nu \tau \nu} x_\mu' U' - (\gamma_{\nu \tau \mu} + \gamma_{\mu \nu \tau}) x_\nu' U' + \gamma_{\mu \nu \nu} x_\tau' U'
\end{align*}
und somit:
\hypertarget{lie-tg-III-de-Kap-15-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
\gamma_{\mu \tau \mu} = \gamma_{\nu \tau \nu},\quad \gamma_{\mu \tau \tau} = \gamma_{\mu \nu \nu} \\
\gamma_{\mu \tau \nu} + \gamma_{\nu \tau \mu} + \gamma_{\mu \nu \tau} = 0.
\end{gathered}
\right.
\end{equation}
Die letzte dieser Gleichungen liefert, wenn $\nu$ und $\tau$ vertauscht werden:
\[
\gamma_{\mu \nu \tau} + \gamma_{\tau \nu \mu} + \gamma_{\mu \tau \nu} = 0,
\]
mit Berücksichtigung von: $\gamma_{\tau \nu \mu} = - \gamma_{\nu \tau \mu}$ ergiebt sich daher einfach: $\gamma_{\nu \tau \mu} = 0$, das heisst: alle $\gamma_{\mu \nu k}$ mit drei von einander verschiedenen Zeigern sind null. Andrerseits folgt aus den ersten der Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-16}{(16)}, dass jedes $\gamma_{\mu \tau \mu} = - \gamma_{\tau \mu \mu}$ nur von dem $\tau$, nicht aber von dem $\mu$ abhängt, dass wir also $\gamma_{\mu \tau \mu} = \gamma_\tau$ setzen können und dementsprechend: $\gamma_{\mu \tau \tau} = - \gamma_\mu$. Mithin hat die zweite Reihe der Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-15}{(15)} die einfache Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
S_{\mu \nu} = S_{\mu \nu}' + \gamma_\nu x_\mu' U' - \gamma_\mu x_\nu' U' \\
\range{\mu, \nu = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
Schliesslich ist zu bemerken, dass in dem bisher ausgeschlossenen Falle: $n = 2$ die betreffenden unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-15}{(15)} sich schon von vornherein in der Form (17) schreiben lassen; wir können daher die Voraussetzung $n > 2$ jetzt wieder fallen lassen.

Wie man sich leicht überzeugt, bleibt bei allen infinitesimalen Transformationen, die auf der rechten Seite von \hyperlink{lie-tg-III-de-Kap-15-Eq-17}{(17)} stehen, die $(n - 1)$-fach ausgedehnte ebene Mannigfaltigkeit:
\[
\sum_{1}^{n}{}^{k} \gamma_k x_k' + 1 = 0
\]
invariant. Wir verlegen daher genau so wie im vorigen Paragraphen diese Mannigfaltigkeit durch die projective Transformation:
\Folio{291}{Kapitel 15}{lie-III-later}{\PrintNumber{291}{291}}
\hypertarget{lie-tg-III-de-Kap-15-Eq-18}{}
\begin{equation}\tag{18}
x_i'' = \frac{x_i'}{1 + \sum\limits_{1}^{n}{}^{k} \gamma_k x_k'} \range{i = 1 \ldots n}
\end{equation}
ins Unendliche und bekommen an Stelle der Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-17}{(17)} die nachstehenden:
\hypertarget{lie-tg-III-de-Kap-15-Eq-17p}{}
\begin{equation}\tag{17'}
\left\{\begin{gathered}
x_\mu p_\nu - x_\nu p_\mu = x_\mu'' p_\nu'' - x_\nu'' p_\mu'' \\
\range{\mu, \nu = 1 \ldots n},
\end{gathered}\right.
\end{equation}
während die erste Reihe der Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-15}{(15)} die Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
p_\mu + c x_\mu U = p_\mu'' + \sum_{kj}^{1 \ldots n} \alpha'_{\mu k j} x_k'' p_j'' + \sum_{k}^{1 \ldots n} \beta'_{\mu k} x_k'' U'' \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
erhält.

Combinirt man: $p_\mu + c x_\mu U$ mit: $x_\mu p_\nu - x_\nu p_\mu$ ($\nu \neq \mu$), so ergiebt sich wegen \hyperlink{lie-tg-III-de-Kap-15-Eq-19}{(19)} und (17'):
\begin{align*}
p_\nu + c x_\nu U = p_\nu'' &+ \sum_{1}^{n}{}^{k} x_k'' \{ \alpha'_{\mu k \mu} p_\nu'' - \alpha'_{\mu k \nu} p_\mu'' \} - {} \\
&- \sum_{1}^{n}{}^{j} \{ \alpha'_{\mu \nu j} x_\mu'' - \alpha'_{\mu \mu j} x_\nu'' \} p_j'' - {} \\
&- \beta'_{\mu \nu} x_\mu'' U'' + \beta'_{\mu \mu} x_\nu'' U'';
\end{align*}
demnach ist: $\beta'_{\nu\nu} = \beta'_{\mu\mu}$ und für beide kann $\beta'$ gesetzt werden. Andrerseits erhalten wir $\beta'_{\nu\mu} = -\beta'_{\mu\nu}$, aber diese Grösse ist im Falle $n > 2$ stets gleich Null, denn für $n > 2$ giebt es in der Reihe $1 \ldots n$ keine von $\nu$ verschiedene Zahl $\mu$, die $\nu$ gegenüber ausgezeichnet wäre. Combinirt man ferner den vorhin gefundenen Ausdruck für: $p_\nu + c x_\nu U$ mit: $x_\nu p_\mu - x_\mu p_\nu = x_\nu'' p_\mu'' - x_\mu'' p_\nu''$, so ergiebt sich:
\begin{align*}
p_\mu + c x_\mu U = p_\mu'' &+ \sum_{1}^{n}{}^{k} x_k'' \{ \alpha'_{\mu k \mu} p_\mu'' + \alpha'_{\mu k \nu} p_\nu'' \} + {} \\
&+ \sum_{1}^{n}{}^{j} \{ \alpha'_{\mu \nu j} x_\nu'' + \alpha'_{\mu \mu j} x_\mu'' \} p_j'' - {} \\
&- 2 \alpha'_{\mu \nu \nu} x_\mu'' p_\mu'' - 2 \alpha'_{\mu \mu \mu} x_\nu'' p_\nu'' + {} \\
&+ 2 \alpha'_{\mu \nu \mu} x_\mu'' p_\nu'' + 2 \alpha'_{\mu \mu \nu} x_\nu'' p_\mu'' + {} \\
&+ \beta' x_\mu'' U'' + \beta'_{\mu \nu} x_\nu'' U''.
\end{align*}
Vergleicht man das mit \hyperlink{lie-tg-III-de-Kap-15-Eq-19}{(19)}, so erkennt man, dass alle $\alpha'_{\mu k j}$, in denen keine der Zahlen $k, j$ gleich $\mu$ oder $\nu$ ist, verschwinden, und dass ausserdem auch $\alpha'_{\mu\nu\nu},\allowbreak{} \alpha'_{\mu\mu\mu},\allowbreak{} \alpha'_{\mu\nu\mu},\allowbreak{} \alpha'_{\mu\mu\nu}$ gleich Null sind; da aber $\mu$ und $\nu$ zwei beliebige Zahlen der Reihe $1 \ldots n$ sind, so folgt \Folio{292}{Kapitel 15}{lie-III-later}{\PrintNumber{292}{292}}hieraus, dass überhaupt alle $\alpha'_{\mu k j}$ verschwinden und dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-15-Eq-19}{(19)} die Form besitzen:
\hypertarget{lie-tg-III-de-Kap-15-Eq-19p}{}
\begin{equation}\tag{19'}
\left\{\begin{gathered}
\begin{aligned}
p_\mu + c x_\mu U &= p_\mu'' + \beta' x_\mu'' U'' + \beta'_{\mu\nu} x_\nu'' U'' \\
p_\nu + c x_\nu U &= p_\nu'' + \beta' x_\nu'' U'' - \beta'_{\mu\nu} x_\mu'' U''
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}.
\end{gathered}\right.
\end{equation}
Hier ist, wie wir oben sahen, für $n > 2$ das $\beta'_{\mu\nu}$ stets gleich Null.

Nunmehr erhalten wir durch Combination von: $p_\mu + c x_\mu U$ und $p_\nu + c x_\nu U$:
\begin{align*}
c(x_\nu p_\mu - x_\mu p_\nu) = {} &\beta'(x_\nu'' p_\mu'' - x_\mu'' p_\nu'') - {} \\
&- \beta'_{\mu\nu} \{ x_\mu'' p_\mu'' + x_\nu'' p_\nu'' + 2 U'' \},
\end{align*}
also mit Berücksichtigung von (17'): $\beta' = c$ und $\beta'_{\mu\nu} = 0$ auch im Falle $n = 2$. Die Gleichungen (19') können in Folge dessen durch die nachstehenden ersetzt werden:
\hypertarget{lie-tg-III-de-Kap-15-Eq-19pp}{}
\begin{equation}\tag{19''}
\left\{\begin{gathered}
p_\mu + c x_\mu U = p_\mu'' + c x_\mu'' U'' \\
\range{\mu = 1 \ldots n}.
\end{gathered}\right.
\end{equation}
Verbinden wir endlich diese Gleichungen mit den Gleichungen (17'), die sich auch schreiben lassen:
\begin{gather*}
x_\mu(p_\nu + c x_\nu U) - x_\nu(p_\mu + c x_\mu U) = \\
= x_\mu''(p_\nu'' + c x_\nu'' U'') - x_\nu''(p_\mu'' + c x_\mu'' U''),
\end{gather*}
so erkennen wir, dass: $x_\mu'' = x_\mu$ ist.

Nach dem Früheren ist hiermit bewiesen, dass die projective Transformation:
\[
x_i' = \frac{x_i}{1 - \sum\limits_{1}^{n}{}^{\tau} \gamma_\tau x_\tau} \range{i = 1 \ldots n}
\]
die allgemeinste Transformation von der Form: $x_i' = x_i + \cdots$ ist, bei der die Gruppe (14) wieder in eine projective Gruppe übergeht, wir erhalten demnach das:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{19} \gesperrt{\textit{Ist $n > 1$, so kann die Gruppe der Euklidischen Bewegungen des $R_n$ nur durch eine projective Transformation dieses Raumes wieder in eine projective Gruppe übergeführt werden; dasselbe gilt von der Gruppe, die aus den Euklidischen Bewegungen und den Aehnlichkeitstransformationen besteht, und ausserdem auch noch von der grössten continuirlichen projectiven Gruppe des $R_n$, bei der eine nicht ausgeartete $(n - 1)$-fach ausgedehnte Mannigfaltigkeit zweiten Grades invariant bleibt.}}

\par\Needspace{5\baselineskip}
\Folio{293}{Kapitel 15}{lie-III-later}{\PrintNumber{293}{293}}
\LiePar{lie-tg-III-de}{68}

Da es in Räumen von gerader Dimensionenzahl nur ausgeartete lineare Complexe giebt, so kann der projectiven Gruppe eines nicht ausgearteten linearen Complexes des $R_3$ nur in Räumen von ungerader Dimensionenzahl eine primitive projective Gruppe entsprechen. Die betreffende Gruppe haben wir auch schon früher kennen gelernt (s. Abschn. II, S. 521 f.). Wir fanden, dass der lineare Complex:
\hypertarget{lie-tg-III-de-Kap-15-Eq-20}{}
\begin{equation}\tag{20}
dz + \sum_{1}^{n}{}^{\nu} (x_\nu \, dy_\nu - y_\nu \, dx_\nu) = 0
\end{equation}
des Raumes $z,\allowbreak{} x_1 \allowbreak{}\ldots x_n,\allowbreak{} y_1 \allowbreak{}\ldots y_n$, bei der projectiven Gruppe:
\hypertarget{lie-tg-III-de-Kap-15-Eq-21}{}
\begin{equation}\tag{21}
\left\{\begin{gathered}
p_\mu - y_\mu r,\; q_\mu + x_\mu r,\; r,\; U + zr \\
x_\mu q_\nu + x_\nu q_\mu,\; x_\mu p_\nu - y_\nu q_\mu,\; y_\mu p_\nu + y_\nu p_\mu \\
z p_\mu - y_\mu U,\; z q_\mu + x_\mu U,\; z U \\
\range{\mu, \nu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
invariant bleibt; dabei haben wir jetzt von der Abkürzung:
\[
\sum_{1}^{n}{}^{\mu} (x_\mu p_\mu + y_\mu q_\mu) + zr = U
\]
Gebrauch gemacht.

Da der Punkt: $x_\mu = y_\mu = z = 0$ ein Punkt von allgemeiner Lage ist, so haben wir nach \mbox{\hyperlink{lie-tg-III-de-S-284}{S.~284}} nur nöthig, alle Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-22}{}
\begin{equation}\tag{22}
\left\{\begin{gathered}
x_\mu' = x_\mu + \cdots,\quad y_\mu' = y_\mu + \cdots,\quad z' = z + \cdots \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
zu bestimmen, bei denen die Gruppe (21) wieder in eine projective Gruppe übergeht.

Ist (22) eine Transformation von der eben definirten Beschaffenheit, so besteht vermöge \hyperlink{lie-tg-III-de-Kap-15-Eq-22}{(22)} jedenfalls eine Relation von der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-23}{}
\begin{equation}\tag{23}
U + zr = U' + z' r' + \sum_{1}^{n}{}^{\nu} \{ \alpha_\nu x_\nu' U' + \beta_\nu y_\nu' U' \} + \gamma z' U'.
\end{equation}
Hier lässt die infinitesimale Transformation auf der rechten Seite die ebene Mannigfaltigkeit:
\[
1 + \sum_{1}^{n}{}^{\nu} (\alpha_\nu x_\nu' + \beta_\nu y_\nu') + \tfrac{1}{2} \gamma z' = F' = 0
\]
invariant; verlegen wir daher diese Mannigfaltigkeit durch die projective Transformation:
\Folio{294}{Kapitel 15}{lie-III-later}{\PrintNumber{294}{294}}
\hypertarget{lie-tg-III-de-Kap-15-Eq-24}{}
\begin{equation}\tag{24}
\left\{\begin{gathered}
x_\mu'' = \frac{x_\mu'}{F'},\quad y_\mu'' = \frac{y_\mu'}{F'},\quad z'' = \frac{z'}{F'} \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
ins Unendliche, so bekommen wir an Stelle von \hyperlink{lie-tg-III-de-Kap-15-Eq-23}{(23)} die einfache Gleichung:
\hypertarget{lie-tg-III-de-Kap-15-Eq-23p}{}
\begin{equation}\tag{23'}
U + zr = U'' + z'' r''.
\end{equation}
Ueberdies ist klar, dass wir nunmehr nur noch die allgemeinste Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-15-Eq-22p}{}
\begin{equation}\tag{22'}
\left\{\begin{gathered}
x_\mu'' = x_\mu + \cdots,\quad y_\mu'' = y_\mu + \cdots,\quad z'' = z + \cdots \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
aufzusuchen haben, vermöge deren die Gruppe (21) wieder in eine projective Gruppe übergeht und vermöge deren die Gleichung (23') besteht.

Unter den gemachten Voraussetzungen zieht die Transformation (22') auch Gleichungen von der Form:
\begin{align*}
x_\mu q_\nu + x_\nu q_\mu &= x_\mu'' q_\nu'' + x_\nu'' q_\mu'' + \cdots \\
x_\mu p_\nu - y_\nu q_\mu &= x_\mu'' p_\nu'' - y_\nu'' q_\mu'' + \cdots \\
y_\mu p_\nu + y_\nu p_\mu &= y_\mu'' p_\nu'' + y_\nu'' p_\mu'' + \cdots
\end{align*}
nach sich, wo die weggelassenen Glieder auf der rechten Seite überall aus den infinitesimalen Transformationen:
\[
z'' U'',\; x_\nu'' U'',\; y_\nu'' U'' \range{\nu = 1 \ldots n}
\]
linear abgeleitet sind; durch Combination mit: $U + zr = U'' + z'' r''$ erkennt man aber sofort, dass diese nicht mitgeschriebenen Glieder sämmtlich verschwinden und hat somit:
\hypertarget{lie-tg-III-de-Kap-15-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
\begin{aligned}
x_\mu q_\nu + x_\nu q_\mu &= x_\mu'' q_\nu'' + x_\nu'' q_\mu'' \\
x_\mu p_\nu - y_\nu q_\mu &= x_\mu'' p_\nu'' - y_\nu'' q_\mu'' \\
y_\mu p_\nu + y_\nu p_\mu &= y_\mu'' p_\nu'' + y_\nu'' p_\mu''
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n}.
\end{gathered}\right.
\end{equation}
Hieraus ergiebt sich zunächst:
\[
x_\mu \frac{\partial z''}{\partial y_\nu} + x_\nu \frac{\partial z''}{\partial y_\mu} = 0, \quad y_\mu \frac{\partial z''}{\partial x_\nu} + y_\nu \frac{\partial z''}{\partial x_\mu} = 0 \range{\mu, \nu = 1 \ldots n},
\]
also ist $z''$ von den $x_\nu$ und $y_\nu$ frei und eine Function von $z$ allein; andrerseits aber erhält man:
\[
2z \frac{\partial z''}{\partial z} = 2z'',
\]
also wird: $z'' = z$. Ferner ist:
\[
x_\mu q_\mu = x_\mu'' q_\mu'', \quad y_\mu p_\mu = y_\mu'' p_\mu'',
\]
es ergiebt sich daher:
\Folio{295}{Kapitel 15}{lie-III-later}{\PrintNumber{295}{295}}
\begin{alignat*}{2}
x_\mu p_\nu - y_\nu q_\mu &= x_\mu \cdot \frac{y_\nu'' p_\nu''}{y_\nu} &&- y_\nu \cdot \frac{x_\mu'' q_\mu''}{x_\mu} \\
&= x_\mu'' p_\nu'' &&- y_\nu'' q_\mu''
\end{alignat*}
das heisst:
\[
x_\mu y_\nu'' = x_\mu'' y_\nu \range{\mu, \nu = 1 \ldots n}
\]
oder:
\begin{gather*}
\begin{aligned}
x_\mu'' &= x_\mu \mathbin{.} \varrho(x_1 \ldots x_n, \; y_1 \ldots y_n, \; z) \\
y_\mu'' &= y_\mu \mathbin{.} \varrho(x_1 \ldots x_n, \; y_1 \ldots y_n, \; z)
\end{aligned} \\
\range{\mu = 1 \ldots n}.
\end{gather*}
Nun aber bekommen wir:
\begin{align*}
x_\mu q_\mu &= x_\mu \varrho q_\mu'' + \sum_{1}^{n}{}^{\tau} x_\mu \left\{ x_\tau \frac{\partial \varrho}{\partial y_\mu} p_\tau'' + y_\tau \frac{\partial \varrho}{\partial y_\mu} q_\tau'' \right\} \\
y_\mu p_\mu &= y_\mu \varrho p_\mu'' + \sum_{1}^{n}{}^{\tau} y_\mu \left\{ x_\tau \frac{\partial \varrho}{\partial x_\mu} p_\tau'' + y_\tau \frac{\partial \varrho}{\partial x_\mu} q_\tau'' \right\}
\end{align*}
und diese Ausdrücke müssen bezüglich mit $x_\mu'' q_\mu''$ und $y_\mu'' p_\mu''$ übereinstimmen; folglich verschwinden alle Differentialquotienten von $\varrho$ nach den $x_\mu$ und $y_\mu$, das heisst: $\varrho$ ist höchstens eine Function von $z$ allein. Endlich ergiebt sich aus (23'):
\begin{align*}
U + zr &= \left(\varrho + 2z \frac{\partial \varrho}{\partial z}\right) \sum_{1}^{n}{}^{\nu} (x_\nu p_\nu'' + y_\nu q_\nu'') + 2 z r'' \\
&= U'' + z'' r'',
\end{align*}
also ist auch $\frac{\partial \varrho}{\partial z} = 0$, mit andern Worten: $\varrho$ ist eine Constante und zwar hat es offenbar den Werth $1$.

Die einzige Transformation (22') von der oben definirten Beschaffenheit ist demnach die identische Transformation; hieraus aber ergiebt sich sofort, dass die allgemeinste Transformation \hyperlink{lie-tg-III-de-Kap-15-Eq-22}{(22)}, bei der die Gruppe (21) wieder in eine projective Gruppe übergeht, projectiv ist und die Form:
\begin{gather*}
x_\mu' = \frac{x_\mu}{F}, \quad y_\mu' = \frac{y_\mu}{F}, \quad z' = \frac{z}{F} \\
\range{\mu = 1 \ldots n}
\end{gather*}
besitzt, unter $F$ einen Ausdruck von der Form:
\[
F = 1 - \sum_{1}^{n}{}^{\nu} (\alpha_\nu x_\nu + \beta_\nu y_\nu) - \tfrac{1}{2} \gamma z
\]
verstanden. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{20} \gesperrt{\textit{Die projective Gruppe eines nichtausgearteten linearen Complexes im Raume von $2n + 1$ Dimensionen kann nur durch eine projective Transformation dieses Raumes wieder in eine projective Gruppe übergeführt werden.}}

\Folio{296}{Kapitel 16}{lie-III-later}{\PrintNumber{296}{296}}
Hiermit ist die Aufgabe, die wir uns in der Einleitung des gegenwärtigen Kapitels gestellt haben, vollständig erledigt.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{16}{Bestimmung aller endlichen continuirlichen Gruppen des $R_n$, die möglichst transitiv sind.}{Kapitel 16. Bestimmung aller endlichen continuirlichen Gruppen des R n, die möglichst transitiv sind.}

In Uebereinstimmung mit der Ausdrucksweise der Substitutionentheorie nennen wir eine $r$-gliedrige Gruppe des $R_n$ $m$-fach transitiv\EDNote{fn32}{296}{*)}{Diese Ausdrucksweise, die wir schon in Abschn. I auf S. 631 angewendet haben, hat allerdings insofern etwas missliches, als man nach ihr zum Beispiel jede transitive Gruppe des $R_n$, die weniger als $2n$ Parameter enthält, einfach transitiv nennen müsste, während wir doch gewohnt sind, nur die $n$-gliedrigen transitiven Gruppen des $R_n$ als einfach transitiv zu bezeichnen (s. Abschn. I, S. 212). Da jedoch der Begriff $m$-fach transitiv überhaupt nur in dem gegenwärtigen Kapitel eine Rolle spielt, so glauben wir die Bezeichnung „$m$-fach transitiv“ beibehalten zu dürfen, ohne Missverständnisse befürchten zu müssen.}, wenn sie mindestens eine Transformation enthält, bei der $m$ gegebene Punkte von allgemeiner gegenseitiger Lage in $m$ beliebig gewählte Punkte dieser Art übergehen, während sie keine Transformation enthält, bei der $m + 1$ gegebene Punkte von allgemeiner gegenseitiger Lage in $m + 1$ beliebig gewählte derartige Punkte übergeführt werden.

Hält man bei einer $m$-fach transitiven Gruppe des $R_n$ $l$ Punkte von allgemeiner gegenseitiger Lage fest, so werden die Punkte des $R_n$ stets noch transitiv transformirt, wenn $l < m$ ist, dagegen intransitiv, wenn $l \geqq m$ ist. Hieraus folgt, dass bei einer $m$-fach transitiven Gruppe des $R_n$ $l \leqq m$ Punkte noch keine Invariante haben, dass dagegen $m + 1$ Punkte mindestens eine Invariante haben\EDNote{fn33}{296}{**)}{In seiner Arbeit „Erweiterung des Invariantenbegriffs (Math. Ann. Bd. 35, S. 423 ff.) beschäftigt sich Herr Killing mit den Invarianten mehrerer Punkte gegenüber einer endlichen continuirlichen Gruppe und leitet eine Reihe Sätze über diese Invarianten ab. Diese Sätze sind jedoch sämmtlich schon in den Entwickelungen auf S.~218---220 von Abschn. I enthalten; auch der Satz, dass jede Gruppe vollständig bestimmt ist, wenn man die Invarianten genügend vieler Punkte gegenüber der Gruppe kennt, macht hiervon keine Ausnahme, denn dieser Satz folgt unmittelbar aus der a. a. O. auf S.~220 gemachten Bemerkung, dass man stets zu einer Zahl $\varrho_m$ kommt, die verschwindet, während zugleich auch alle Zahlen $\varrho_{m+1},\allowbreak{} \varrho_{m+2} \ldots$ gleich Null sind. Uebrigens hat Herr Killing übersehen, dass die endlichen Gleichungen der Gruppe im Allgemeinen durch die Invarianten nicht eindeutig bestimmt sind, sie sind es nämlich nur dann, wenn man als Invarianten die Hauptlösungen des vollständigen Systems wählt, das die Invarianten definirt. --- Eine Bemerkung, die in Abschn. I nicht ausdrücklich gemacht ist, mag hier noch erwähnt werden, sie besteht darin, dass die Invarianten beliebig vieler Punkte gegenüber einer $r$-gliedrigen Gruppe sich im ungünstigsten Falle durch die Invarianten von $r$ Punkten ausdrücken lassen. Diese Bemerkung, die Herrn Killing entgangen ist, folgt ohne Weiteres aus Abschn. I, S. 66, Satz 5; Lie hat zuerst in den Leipziger Berichten von 1889, S. 288 darauf hingewiesen.}. Man
\Folio{297}{Kapitel 16}{lie-III-later}{\PrintNumber{297}{297}}erkennt daher leicht, dass man auch sagen kann: \textit{Eine $r$-gliedrige Gruppe des $R_n$ ist dann und nur dann $m$-fach transitiv, wenn bei ihr erst $m + 1$ Punkte eine Invariante haben, während $m$ oder weniger Punkte noch keine Invariante haben} (vgl. Abschn. I, S. 218 ff.).
In Abschnitt I auf S. 632 haben wir bereits zwei Sätze über die Gruppen mit möglichst grosser Transitivität aufgestellt. Der erste dieser beiden Sätze sagt aus, dass die Zahl $m$ höchstens den Werth $n + 2$ haben könne, der zweite, dass jede $(n + 2)$-fach transitive Gruppe des $R_n$ mit der allgemeinen projectiven Gruppe dieses Raumes ähnlich sei. Wir sehen uns jedoch veranlasst, hier auf diese Sätze zurückzukommen.

Die damaligen Beweise beider Sätze enthalten nämlich eine Lücke\EDNote{fn34}{297}{*)}{Hierauf hat Lie bereits im WH. 91---92 in seinem Seminare aufmerksam gemacht und zugleich die hier folgenden neuen Beweise beider Sätze mitgetheilt.}, denn es wird in diesen Beweisen als selbstverständlich angenommen, dass bei einer $m$-fach transitiven Gruppe des $R_n$ die $\infty^{n-1}$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage $(m - 1)$-fach transitiv transformirt werden, es wird also, so können wir es ausdrücken, von der Transitivität der Gruppe im Endlichen sogleich auf die Transitivität der Gruppe im Infinitesimalen geschlossen; dieser Schluss ist aber im Allgemeinen unzulässig und, wenn er auch im vorliegenden Falle richtig ist, so bedarf er immer noch einer näheren Begründung.

Wir werden deshalb jetzt die damals aufgestellten Sätze von Neuem beweisen, aber auf einem ganz andern Wege. Das Folgende ist demnach nicht sowohl eine Ausfüllung der früher gebliebenen Lücke, als vielmehr eine vollständig neue Ableitung jener Sätze, eine Ableitung, die zum grössten Theil von ziemlich elementarem Charakter ist, sie macht nämlich wenigstens beim Beweise des ersten der beiden Sätze von dem schwierigen Begriffe der Transitivität im Infinitesimalen gar keinen Gebrauch.

Die Bestimmung der endlichen continuirlichen Gruppen von möglichst grosser Transitivität wird uns in den beiden ersten Paragraphen des gegenwärtigen Kapitels beschäftigen. Im dritten Paragraphen bringen wir dann noch gewisse Untersuchungen, die einen ganz ähnlichen Zweck
\Folio{298}{Kapitel 16}{lie-III-later}{\PrintNumber{298}{298}}verfolgen, wir zeigen da nämlich, dass sich für die primitiven Gruppen des $R_n$ eine blos von der Zahl $n$ abhängige obere Gränze angeben lässt, welche von den Gliederzahlen dieser Gruppen sicher niemals überschritten wird. Diese Untersuchungen sind jedoch nur als vorläufig zu betrachten, denn die Gränze, zu der wir gelangen, ist noch viel zu hoch; es muss späteren Arbeiten vorbehalten bleiben, diese obere Gränze auf ihren niedrigsten Werth zurückzuführen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{69}

Wir beweisen zunächst den Satz, dass eine endliche continuirliche Gruppe des $R_n$ höchstens $(n + 2)$-fach transitiv sein kann.

Für $n = 1$ ist dieser Satz sicher richtig, denn erstens giebt es auf der einfach ausgedehnten Mannigfaltigkeit keine endliche continuirliche Gruppe mit mehr als drei Parametern (s. \mbox{\hyperlink{lie-tg-III-de-S-3}{S.~3}}) und zweitens ist jede dreigliedrige Gruppe der einfach ausgedehnten Mannigfaltigkeit nothwendig $(1 + 2)$-fach transitiv; dass es auch wirklich dreigliedrige Gruppen giebt, zeigt die allgemeine projective Gruppe der betreffenden Mannigfaltigkeit.

Um nun den Satz allgemein zu beweisen, nehmen wir an, dass er für den Raum von $n$ und für alle Räume von weniger Dimensionen richtig ist, und zeigen, dass er unter dieser Voraussetzung auch im Raume von $n + 1$ Dimensionen gilt. Da er für $n = 1$ sicher richtig ist, ist er dann für jedes $n$ bewiesen.

Wir nehmen also als bewiesen an, dass in keinem Raume von $m < n + 1$ Dimensionen eine endliche continuirliche Gruppe existirt, deren Transitivität grösser ist als $(m + 2)$-fach; wir werden beweisen, dass unter dieser Voraussetzung im Raume von $n + 1$ Dimensionen keine endliche continuirliche Gruppe existirt, deren Transitivität grösser ist als $(n + 3)$-fach.

Es sei $G$ eine endliche continuirliche Gruppe des $R_{n+1}$, die möglichst transitiv ist. Da die allgemeine projective Gruppe des $R_{n+1}$ schon $(n + 3)$-fach transitiv ist, muss dann $G$ mindestens auch $(n + 3)$-fach transitiv sein; zugleich ist klar, dass, wenn $G$ $r$-gliedrig ist, $r$ mindestens den Werth $(n + 1)(n + 3)$ haben muss.

Wir zeigen zunächst, dass $G$ nothwendig primitiv ist.

In der That, wäre $G$ imprimitiv, so zerlegte es den $R_{n+1}$ in eine invariante Schaar von $\infty^m$ $(n + 1 - m)$-fach ausgedehnten Mannigfaltigkeiten $\mathsf{M}_{n+1-m}$ $(0 < m < n + 1)$; durch jeden Punkt von allgemeiner Lage ginge eine und nur eine solche Mannigfaltigkeit und diese bliebe stets mit in Ruhe, sobald man den betreffenden Punkt festhielte. Bei
\Folio{299}{Kapitel 16}{lie-III-later}{\PrintNumber{299}{299}}$G$ würden nun die $\infty$
Mannigfaltigkeiten der bewussten Schaar durch eine isomorphe Gruppe $\mathfrak{G}$ unter einander vertauscht und diese Gruppe $\mathfrak{G}$ könnte als eine endliche continuirliche Gruppe in $m < n + 1$ Veränderlichen höchstens $(m + 2)$-fach transitiv sein, das heisst, sobald man $m + 2$ verschiedene $\mathsf{M}_{n+1-m}$ von allgemeiner gegenseitiger Lage festhielte, könnten die $\infty^m$ $\mathsf{M}_{n+1-m}$ nicht mehr transitiv transformirt werden. Hielte man nun auf $m + 2$ verschiedenen $\mathsf{M}_{n+1-m}$ von allgemeiner gegenseitiger Lage je einen Punkt von allgemeiner Lage fest, so blieben die betreffenden $\mathsf{M}_{n+1-m}$ sämmtlich in Ruhe und es würden daher die $\infty^m$ $\mathsf{M}_{n+1-m}$ nicht mehr transitiv transformirt; dann aber würden offenbar auch die Punkte des $R_{n+1}$ nicht mehr transitiv transformirt, das heisst $G$ wäre überhaupt nur $(m + 2)$-fach transitiv, also im günstigsten Falle, wenn nämlich $m$ den Werth $n$ hätte, gerade $(n + 2)$-fach transitiv, während es doch mindestens $(n + 3)$-fach transitiv sein sollte. Das ist ein Widerspruch, folglich muss $G$ primitiv sein.

Denken wir uns jetzt die infinitesimalen Transformationen von $G$ in der Umgebung eines Punktes $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ von allgemeiner Lage nach Potenzen von: $x_1 - x_1^0,\allowbreak{} \ldots,\allowbreak{} x_{n+1} - x_{n+1}^0$ entwickelt.

Die $r$-gliedrige Gruppe $G$ ist als primitive Gruppe zugleich transitiv und enthält daher in der Umgebung von $x_1^0 \ldots x_n^0$
gerade $r - n - 1$ unabhängige infinitesimale Transformationen von erster oder höherer Ordnung in den $x_\nu - x_\nu^0$; diese infinitesimalen Transformationen erzeugen eine $(r - n - 1)$-gliedrige Untergruppe $g$ von $G$ (s. Abschn. I, S. 205, Satz~1). Unter den infinitesimalen Transformationen von $g$ kann es höchstens $(n + 1)^2$ solche geben, die in den $x_\nu - x_\nu^0$ von der ersten Ordnung sind und aus denen sich keine von zweiter oder höherer Ordnung linear ableiten lässt. Nun ist aber $r$ mindestens gleich $(n + 1)(n + 3)$ und also $r - n - 1$ mindestens gleich: $(n + 1)(n + 2)$, folglich enthält $g$ mindestens: $(n + 1)(n + 2) - (n + 1)^2 = n + 1$ unabhängige infinitesimale Transformationen, die in den $x_\nu - x_\nu^0$ von zweiter oder höherer Ordnung sind.

Nach Abschnitt I, Theor. 29, S.~192 gehört zu $g$ eine endliche positive ganze Zahl $s$ von solcher Beschaffenheit, dass $g$ noch infinitesimale Transformationen von $s^{\mathrm{ter}}$ Ordnung in den $x_\nu - x_\nu^0$ enthält, dagegen keine von $(s + 1)^{\mathrm{ter}}$ oder höherer Ordnung. In unserm Falle ist diese Zahl $s$ mindestens gleich $2$. Nehmen wir daher an, dass $g$ gerade $l$ unabhängige infinitesimale Transformationen von $s^{\mathrm{ter}}$ Ordnung enthält, etwa:
\[
Z_j f = \sum_{1}^{n+1}{}^{\nu} \xi_{j\nu}(x_1 \ldots x_{n+1}) \frac{\partial f}{\partial x_\nu} \range{j = 1 \ldots l},
\]
\Folio{300}{Kapitel 16}{lie-III-later}{\PrintNumber{300}{300}}so folgt aus Abschn. I, S. 263 f., dass $Z_1 f \ldots Z_l f$ paarweise vertauschbar sind und eine invariante Untergruppe von $g$ erzeugen.

Ist die Gruppe: $Z_1 f \ldots Z_l f$ intransitiv, so bestimmen die Gleichungen:
\[
Z_1 f = 0, \ldots, Z_l f = 0
\]
ein bei $g$ invariantes vollständiges System, das mindestens eine Lösung besitzt; $g$ ist also imprimitiv und infolgedessen, wie die Entwickelungen auf \mbox{\hyperlink{lie-tg-III-de-S-298}{S.~298}} f. zeigen, höchstens $(n + 2)$-fach transitiv. Hieraus ergiebt sich sofort, dass $G$ selbst in diesem Falle höchstens $(n + 3)$-fach transitiv sein kann.

Ist andrerseits die Gruppe: $Z_1 f \ldots Z_l f$ transitiv, so enthält sie $n + 1$ unabhängige infinitesimale Transformationen: $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_{n+1} f$, die durch keine Relation:
\[
\sum_{1}^{n+1}{}^{\nu} \varphi_\nu(x_1 \ldots x_{n+1}) \mathfrak{Z}_\nu f = 0
\]
verknüpft sind. Da nun alle $Zf$ paarweise vertauschbar sind, so sind es auch die $\mathfrak{Z}f$ und $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_{n+1} f$ erzeugen daher eine $(n + 1)$-gliedrige einfach transitive Gruppe von vertauschbaren Transformationen. Nach Abschn. I, Theor. 64, S.~340 ist diese Gruppe durch eine Punkttransformation des $R_{n+1}$ mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-16-Eq-1}{}
\begin{equation}\tag{1}
\frac{\partial f}{\partial y_1},\ \frac{\partial f}{\partial y_2}, \cdots, \frac{\partial f}{\partial y_{n+1}}
\end{equation}
ähnlich; bedenken wir überdies, dass jede infinitesimale Transformation in $y_1 \ldots y_{n+1}$, die mit allen infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-1}{(1)} vertauschbar ist, aus den Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-1}{(1)} linear abgeleitet werden kann, so erkennen wir, dass die Gruppe: $Z_1 f \ldots Z_l f$ mit der Gruppe: $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_{n+1} f$ zusammenfällt und demnach selbst mit der Gruppe (1) ähnlich ist. Schliesslich ist noch zu beachten, dass $Z_1 f \ldots Z_l f$ eine invariante Untergruppe von $g$ ist; $g$ muss sich also bei Einführung der neuen Veränderlichen $y_1 \ldots y_{n+1}$ in eine Gruppe $\gamma$ verwandeln, in der (1) als invariante Untergruppe steckt. Nun aber ist leicht zu sehen, das
jede Transformation, bei der die Gruppe (1) invariant bleibt, der allgemeinen linearen Gruppe des $R_{n+1}$ angehört, und da diese allmeine
lineare Gruppe blos $(n + 1)(n + 2)$ Parameter hat, so können wir schliessen, dass $g$ in dem vorliegenden Falle höchstens $(n + 1)(n + 2)$ Parameter enthält. Kehren wir daher zu $G$ zurück, so finden wir, dass $G$ höchstens $(n + 1)(n + 3)$-gliedrig sein kann, und damit ist bewiesen, dass $G$ auch in dem hier betrachteten Falle höchstens $(n + 3)$-fach transitiv ist.

Durch die vorstehenden Auseinandersetzungen ist gezeigt, dass
\Folio{301}{Kapitel 16}{lie-III-later}{\PrintNumber{301}{301}}unser Satz wirklich auch für den Raum von $n + 1$ Dimensionen richtig ist, sobald er in jedem Raume von weniger Dimensionen gilt; da er nun in dem Raume von einer Dimension sicher richtig ist, so ist er nunmehr, wie wir schon früher hervorhoben, allgemein bewiesen. Wir können also sagen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{21} \gesperrt{\textit{Im Raume von $n$ Dimensionen giebt es keine endliche continuirliche Gruppe, deren Transitivität grösser ist als $(n + 2)$-fach, mit andern Worten: bei jeder endlichen continuirlichen Gruppe des $R_n$ haben $n + 3$ Punkte mindestens eine Invariante}}\EDNote{fn35}{301}{*)}{Es ist selbstverständlich, dass für die Transitivität der unendlichen continuirlichen Gruppen keine solche obere Gränze angebbar ist, das zeigt schon die unendliche Gruppe aller Punkttransformationen, die offenbar unendlichfach transitiv ist.}\gesperrt{\textit{.}}

Ausserdem liefern uns die bisherigen Entwickelungen noch den folgenden

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{16}{1} \textit{Ist eine endliche continuirliche Gruppe des $R_n$ $(n + 2)$-fach transitiv, haben also bei ihr $n + 2$ Punkte noch keine Invariante, so ist diese Gruppe sicher primitiv. Zerlegt andrerseits eine imprimitive endliche continuirliche Gruppe des $R_n$ diesen Raum in eine invariante Schaar von $\infty^m$ $(n - m)$-fach ausgedehnten Mannigfaltigkeiten, so ist sie höchstens $(m + 2)$-fach transitiv, das heisst, bei ihr haben $m + 3$ Punkte jedenfalls eine Invariante.}

Hier wollen wir noch die beiden Sätze ausdrücklich aufstellen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{16}{2} \textit{Sind die infinitesimalen Transformationen einer \textup{transitiven} Gruppe des $R_n$ paarweise vertauschbar, so ist die Gruppe einfach transitiv und durch eine Punkttransformation des $R_n$ mit der Gruppe: $p_1 \ldots p_n$ aller Translationen dieses Raumes ähnlich.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{16}{3} \textit{Im $R_n$ giebt es keine unendliche Gruppe von Punkttransformationen, in der die Gruppe: $p_1 \ldots p_n$ aller Translationen des $R_n$ als invariante Untergruppe enthalten wäre; die grösste endliche Gruppe des $R_n$, in der die Gruppe: $p_1 \ldots p_n$ aller Translationen als invariante Untergruppe steckt, ist die allgemeine lineare Gruppe dieses Raumes.}

Diese beiden Sätze sind in den auf \mbox{\hyperlink{lie-tg-III-de-S-300}{S.~300}} angestellten Betrachtungen enthalten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{70}

Nunmehr ist noch der Satz zu beweisen, dass jede $(n + 2)$-fach transitive Gruppe des $R_n$ gerade $n(n + 2)$-gliedrig ist und durch eine Punkttransformation in die allgemeine projective Gruppe dieses Raumes übergeführt.
werden kann.

\Folio{302}{Kapitel 16}{lie-III-later}{\PrintNumber{302}{302}}
Auch dieser Satz ist für $n = 1$ sicher richtig, denn in der einfach ausgedehnten Mannigfaltigkeit giebt es, wie wir wissen, keine Gruppen mit mehr als drei Parametern und jede dreigliedrige Gruppe ist mit der allgemeinen projectiven Gruppe dieser Mannigfaltigkeit ähnlich (s. Theor. 1, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}}). Wir verfahren daher wie im vorigen Paragraphen, das heisst wir nehmen an, dass unser Satz in jedem Raume von $n$ und von weniger Dimensionen richtig ist, und zeigen, dass er dann auch im Raume von $n + 1$ Dimensionen gilt.

Wir setzen also voraus, dass es für $n \geqq 1$ in jedem Raume von $m < n + 1$ Dimensionen bewiesen ist, dass alle $(m + 2)$-fach transitiven Gruppen des betreffenden Raumes mit der allgemeinen projectiven Gruppe dieses Raumes ähnlich sind; unter dieser Voraussetzung suchen wir alle $(n + 3)$-fach transitiven Gruppen des $R_{n+1}$.

Ist $G$ eine Gruppe von der verlangten Beschaffenheit, so hat es mindestens $(n + 1)(n + 3)$ Parameter und ist sicher primitiv. Wie im vorigen Paragraphen betrachten wir nun in der Umgebung eines Punktes: $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ von allgemeiner Lage alle infinitesimalen Transformationen von $G$, die in den $x_\nu - x_\nu^0$ von erster oder höherer Ordnung sind. Die von diesen infinitesimalen Transformationen erzeugte Untergruppe nennen wir wieder $g$; von $g$ wissen wir dann Folgendes: $g$ hat mindestens $(n + 1)(n + 2)$ Parameter und ist gerade $(n + 2)$-fach transitiv, es enthält ferner jedenfalls gewisse infinitesimale Transformationen von zweiter Ordnung in den $x_\nu - x_\nu^0$; ist endlich $s > 1$ die höchste Ordnung, die eine in $g$ vorkommende infinitesimale Transformation haben kann, so sind alle infinitesimalen Transformationen $s^{\mathrm{ter}}$ Ordnung:
\[
\mathfrak{X}_j^{(s)} f = \sum_{1}^{n+1}{}^{\nu} \xi_{j\nu}(x_1 \ldots x_{n+1}) \frac{\partial f}{\partial x_\nu} \range{j = 1 \ldots l}
\]
von $g$ paarweise vertauschbar und erzeugen eine invariante Untergruppe von $g$.

Hier sind nun zwei Fälle zu unterscheiden, denn die Gruppe: $\mathfrak{X}_1^{(s)} f \allowbreak{}\ldots \mathfrak{X}_l^{(s)} f$ kann entweder transitiv sein oder intransitiv; diese beiden Fälle müssen wir getrennt behandeln.

Wenn die Gruppe: $\mathfrak{X}_1^{(s)} f \allowbreak{}\ldots \mathfrak{X}_l^{(s)} f$ transitiv ist, so ist sie, wie wir im vorigen Paragraphen gesehen haben, einfach transitiv und mit der Gruppe:
\begin{equation}\tag{1}
\frac{\partial f}{\partial y_1},\ \frac{\partial f}{\partial y_2}, \cdots, \frac{\partial f}{\partial y_{n+1}}
\end{equation}
\Folio{303}{Kapitel 16}{lie-III-later}{\PrintNumber{303}{303}}durch eine Punkttransformation ähnlich; überdies verwandelt sich $g$ bei Einführung der Veränderlichen $y_1 \ldots y_{n+1}$ in eine Gruppe $g'$ von linearen Transformationen. Nun aber hat $g$ und also auch $g'$ mindestens $(n + 1)(n + 2)$ Parameter und andrerseits hängt die allgemeinste lineare Transformation des $R_{n+1}$ gerade von $(n + 1)(n + 2)$ Parametern ab, folglich müssen $g$ und $g'$ beide gerade $(n + 1)(n + 2)$ Parameter haben und $g'$ insbesondere muss mit der allgemeinen linearen Gruppe des $R_{n+1}$ zusammenfallen.

Es lässt sich zeigen, dass man hierdurch auf einen Widerspruch geführt wird.

In der That, die allgemeine lineare Gruppe $g'$ des $R_{n+1}$ ist primitiv und transformirt die $\infty^n$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage in allgemeinster Weise. Dasselbe muss natürlich auch von der mit $g'$ ähnlichen Gruppe $g$ gelten, und da $g$ eine Untergruppe von $G$ ist, so muss auch $G$ die $\infty^n$ Linienelemente durch jeden Punkt von allgemeiner Lage in allgemeinster Weise transformiren. Bedenken wir daher, dass $G$ eine endliche continuirliche Gruppe ist und dass es mindestens $(n + 1)(n + 3)$ Parameter enthält, so erkennen wir aus Abschn. I, Theor. 112, S.~631, dass $G$ gerade $(n + 1)(n + 3)$-gliedrig ist und dass es bei geeigneter Wahl der Veränderlichen $x_1 \ldots x_{n+1}$ mit der allgemeinen projectiven Gruppe des $R_{n+1}$ zusammenfällt. Bei dieser Wahl der Veränderlichen wird aber $g$ die grösste projective Gruppe des $R_{n+1}$, bei der ein Punkt $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ von allgemeiner Lage invariant bleibt, $g$ wird also imprimitiv, während es doch primitiv sein sollte. Das ist ein Widerspruch, folglich kann der Fall, dass die oben besprochene Gruppe: $\mathfrak{X}_1^{(s)}f \allowbreak{}\ldots \mathfrak{X}_l^{(s)}f$ transitiv ist, hier gar nicht eintreten.

Betrachten wir jetzt den zweiten noch möglichen Fall, dass die Gruppe: $\mathfrak{X}_1^{(s)}f \allowbreak{}\ldots \mathfrak{X}_l^{(s)}f$ intransitiv ist.

In diesem Falle ist die Gruppe $g$, wie wir schon im vorigen Paragraphen gesehen haben, imprimitiv, sie zerlegt also den $R_{n+1}$ in eine invariante Schaar von $\infty^m$ $(n + 1 - m)$-fach ausgedehnten Mannigfaltigkeiten, wo $m$ eine der Zahlen $1, 2, \ldots n$ ist. Nun aber kann nach \mbox{\hyperlink{lie-tg-III-de-S-301}{S.~301}}, \mbox{\hyperlink{lie-tg-III-de-Kap-16-Satz-1}{Satz~1}} eine endliche continuirliche Gruppe des $R_{n+1}$, die den Raum in dieser Weise zerlegt, höchstens $(m + 2)$-fach transitiv sein, andrerseits soll aber $g$ gerade $(n + 2)$-fach transitiv sein, folglich ergiebt sich, dass $m = n$ ist und dass $g$ den $R_{n+1}$ in eine invariante Schaar von $\infty^n$ Curven zerlegt.

Um $g$ näher zu bestimmen, denken wir uns an Stelle von $x_1 \ldots x_{n+1}$
\Folio{304}{Kapitel 16}{lie-III-later}{\PrintNumber{304}{304}}solche neue Veränderliche $y_1 \ldots y_{n+1}$ eingeführt, dass die eben erwähnten $\infty^n$ Curven durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-2}{}
\begin{equation}\tag{2}
y_1 = \mathrm{const.}, \ldots, y_n = \mathrm{const.}
\end{equation}
dargestellt werden. Bei Einführung dieser neuen Veränderlichen erhält $g$ die Form:
\begin{gather*}
\sum_{1}^{n}{}^{\nu} \eta_{k\nu}(y_1 \ldots y_n) q_\nu + \eta_{k,\, n+1}(y_1 \ldots y_{n+1}) q_{n+1} \\
{\scriptstyle (k = 1, 2 \ldots).}
\end{gather*}
Die Curven (2) ihrerseits werden bei $g$ durch die mit $g$ isomorphe verkürzte Gruppe:
\hypertarget{lie-tg-III-de-Kap-16-Eq-3}{}
\begin{equation}\tag{3}
\sum_{1}^{n}{}^{\nu} \eta_{k\nu}(y_1 \ldots y_n) q_\nu \range{k = 1, 2 \ldots}
\end{equation}
transformirt. Da nun aber $g$ $(n + 2)$-fach transitiv ist, muss es offenbar auch die $\infty^n$ Curven (2) $(n + 2)$-fach transitiv transformiren, die mit $g$ isomorphe Gruppe (3) in den $n$ Veränderlichen $y_1 \ldots y_n$ muss also ebenfalls $(n + 2)$-fach transitiv sein. Unter den gemachten Voraussetzungen ist daher diese Gruppe (3) durch eine Punkttransformation des $R_n$ mit der allgemeinen projectiven Gruppe dieses Raumes ähnlich, das heisst sie kann bei geeigneter Wahl von $y_1 \ldots y_n$ die Form:
\[
q_k,\; y_\nu q_k,\; y_\nu \sum_{1}^{n}{}^{\tau} y_\tau q_\tau \range{k, \nu = 1 \ldots n}
\]
erhalten. Die Gruppe $g$ selbst bekommt bei dieser Wahl der Veränderlichen $y$ eine solche Gestalt, dass sie erstens $n(n + 2)$ unabhängige infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-16-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{gathered}
q_k + \alpha_k(y_1 \ldots y_{n+1}) q_{n+1} \\
y_\nu q_k + \beta_{\nu k}(y_1 \ldots y_{n+1}) q_{n+1} \\
y_\nu \sum_{1}^{n}{}^{\tau} y_\tau q_\tau + \gamma_\nu(y_1 \ldots y_{n+1}) q_{n+1} \\
{\scriptstyle (k, \nu = 1 \ldots n)}
\end{gathered}\right.
\end{equation}
enthält und zweitens noch eine gewisse Anzahl, etwa $h$ unabhängige infinitesimale Transformationen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-5}{}
\begin{equation}\tag{5}
F_1(y_1 \ldots y_{n+1}) q_{n+1}, \ldots, F_h(y_1 \ldots y_{n+1}) q_{n+1},
\end{equation}
bei denen jede einzelne der $\infty^n$ Curven (2) invariant bleibt. Die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-5}{(5)} erzeugen hier eine $h$-gliedrige invariante Untergruppe von $g$ (s. Abschn. I, S. 307, Satz 5); die Zahl $h$ dieser infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-5}{(5)} ist mindestens gleich $n + 2$, denn die Gruppe $g$ muss ja mindestens $(n + 1)(n + 2)$ Parameter enthalten.

\Folio{305}{Kapitel 16}{lie-III-later}{\PrintNumber{305}{305}}
Da die invariante Untergruppe (5) von $g$ nicht auf die identische Substitution zusammenschrumpfen kann, transformirt sie die Punkte jeder Geraden (2) von allgemeiner Lage mindestens eingliedrig, sie kann daher (vgl. \mbox{\hyperlink{lie-tg-III-de-S-155}{S.~155}}), wenn man eine geeignete Function von $y_1 \ldots y_{n+1}$ als neues $y_{n+1}$ einführt, stets auf eine der drei Formen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-5p}{}
\begin{gather}
F_1(y_1 \ldots y_n) q_{n+1}, \ldots, F_h(y_1 \ldots y_n) q_{n+1} \tag{5$'$} \\
F_1(y_1 \ldots y_n) q_{n+1}, \ldots, F_{h-1}(y_1 \;.\;.\; y_n) q_{n+1},\; y_{n+1} q_{n+1} \tag{5$''$} \\
q_{n+1},\; y_{n+1} q_{n+1},\; y_{n+1}^2 q_{n+1} \tag{5$'''$}
\end{gather}
gebracht werden, ohne dass sich dabei die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-4}{(4)} wesentlich ändern; doch kann die dritte von diesen Formen jedenfalls nur dann auftreten, wenn $n = 1$ ist, denn nur in diesem Falle ist die Gliederzahl der Gruppe $(5''')$ gleich $n + 2$, was ja der kleinste Werth ist, den diese Gliederzahl haben kann.

Um nun die Ergebnisse, die wir über die Gruppe $g$ erhalten haben, zur Bestimmung der Gruppe $G$ verwerthen zu können, wollen wir uns ins Gedächtniss zurückrufen, in welchem Zusammenhange die Gruppen $g$ und $G$ stehen.

Wir gelangten zu $g$, indem wir in dem $(n + 1)$-fach ausgedehnten Raume der Gruppe $G$ einen Punkt: $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ von allgemeiner Lage festhielten: $g$ ist nichts andres als die grösste continuirliche Untergruppe von $G$, bei der dieser Punkt invariant bleibt. Nun ist unser ganzer Zweck nur der, zu beweisen, dass $G$ mit der allgemeinen projectiven Gruppe des $R_{n+1}$ ähnlich ist, und dieser Zweck ist erreicht, wenn es uns gelingt zu beweisen, dass die grösste continuirliche Untergruppe $g$ von $G$, die den Punkt $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ stehen lässt, die $\infty^n$ Linienelemente durch diesen Punkt in allgemeinster Weise, das heisst: $n(n + 2)$-gliedrig transformirt; denn besitzt $g$ diese Eigenschaft, so ist $G$ als eine endliche continuirliche Gruppe mit mindestens $(n + 1)(n + 3)$ Parametern sicher mit der allgemeinen projectiven Gruppe des $R_{n+1}$ ähnlich (s. Abschn. I, Theor. 112, S.~631).

Versuchen wir daher, ob sich aus den bisher gefundenen Eigenschaften der Gruppe $g$ schliessen lässt, wie diese Gruppe die $\infty^n$ Linienelemente durch den invarianten Punkt $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ transformirt.

Es ist klar, dass die $\infty^n$ Linienelemente durch den Punkt: $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ bei $g$ durch eine mit $g$ isomorphe Gruppe $\mathfrak{g}$ transformirt werden und dass diese Gruppe $\mathfrak{g}$ projectiv ist.

Holoedrisch isomorph mit $g$ kann $\mathfrak{g}$ nicht sein, denn $g$ enthält mindestens $(n + 1)(n + 2)$ Parameter, während $\mathfrak{g}$ als eine projective Gruppe des Raumes von $n$ Dimensionen höchstens $n(n + 2)$ Parameter
\Folio{306}{Kapitel 16}{lie-III-later}{\PrintNumber{306}{306}}enthält. Demnach ist $\mathfrak{g}$ sicher nur meroedrisch isomorph mit $g$. Andrerseits darf $\mathfrak{g}$ nicht aus lauter vertauschbaren Transformationen bestehen und überhaupt keine \textit{integrable} Gruppe sein (vgl. \mbox{\hyperlink{lie-tg-III-de-S-262}{S.~262}}). Wäre nämlich $\mathfrak{g}$ integrabel, so liesse es nach Abschn. I, S. 589, Satz 4 mindestens ein Linienelement durch den Punkt $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in Ruhe, bei $G$ wäre also mit jedem Punkte von allgemeiner Lage ein hindurchgehendes Linienelement invariant verknüpft. Hieraus aber würde folgen, dass $G$ ein simultanes System von gewöhnlichen Differentialgleichungen invariant liesse, das heisst $G$ wäre imprimitiv, während es doch, wie wir wissen, primitiv sein muss.

Auf Grund dieser Bemerkungen werden wir jetzt leicht dazu gelangen, die Gliederzahl von $\mathfrak{g}$ zu bestimmen.

Nach Abschn. I, S. 305 kann man die Zusammensetzung aller mit $g$ isomorphen Gruppen sofort angeben, sobald man alle invarianten Untergruppen von $g$ kennt. Nun haben wir gesehen, dass $g$ durch Einführung gewisser neuer Veränderlicher: $y_1 \ldots y_{n+1}$ entweder auf die Form: (4), $(5')$ oder auf die Form: (4), $(5'')$ oder endlich auf die Form: (4), $(5''')$ gebracht werden kann, auf die letzte Form allerdings jedenfalls nur dann, wenn $n$ den Werth $1$ hat. Wir müssen daher diese drei möglichen Formen von $g$ der Reihe nach durchgehen und bei jeder Form die auftretenden invarianten Untergruppen bestimmen; jede solche invariante Untergruppe liefert uns die Zusammensetzung einer Gruppe, die mit $g$ isomorph ist, wenn $g$ auf die gerade betrachtete Form gebracht werden kann. Unter den so gefundenen Zusammensetzungen müssen wir endlich alle die ausschliessen, die integrabel sind, denn $\mathfrak{g}$ darf ja nicht integrabel sein; die dann noch übrigen Zusammensetzungen sind die einzigen, die $\mathfrak{g}$ möglicherweise haben kann. Dabei ist jedoch immer noch zu berücksichtigen, dass $\mathfrak{g}$ höchstens $n(n + 2)$-gliedrig sein kann.

Lässt sich $g$ auf die Form (4), $(5')$ bringen, so sind, was die invarianten Untergruppen von $g$ anlangt, zwei Fälle zu unterscheiden. Jede invariante Untergruppe der Gruppe (4), $(5')$ enthält nämlich entweder nur infinitesimale Transformationen von der Form $(5')$ oder sie enthält auch mindestens eine infinitesimale Transformation, die sich nicht aus denen von der Form $(5')$ linear ableiten lässt.

Der erste Fall liefert lauter solche mit der Gruppe (4), $(5')$ isomorphe Gruppen, die mindestens $n(n + 2)$ Parameter enthalten. Der zweite Fall dagegen kommt hier überhaupt nicht in Betracht. Enthält nämlich eine invariante Untergruppe der Gruppe (4), $(5')$ auch nur eine infinitesimale Transformation von der Form:
\Folio{307}{Kapitel 16}{lie-III-later}{\PrintNumber{307}{307}}
\hypertarget{lie-tg-III-de-Kap-16-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{aligned}
&\phantom{{}+{}} \sum_{\nu}^{1 \ldots n} a_\nu q_\nu + \sum_{k\nu}^{1 \ldots n} b_{k\nu} y_k q_\nu + {} \\
&{} + \sum_{\nu}^{1 \ldots n} c_\nu y_\nu \sum_{\tau}^{1 \ldots n} y_\tau q_\tau + \varphi(y_1 \ldots y_{n+1}) q_{n+1},
\end{aligned}\right.
\end{equation}
in der die $a_\nu$, $b_{k\nu}$ und $c_\nu$ nicht alle verschwinden, so enthält sie überhaupt $n(n + 2)$ infinitesimale Transformationen von der Form (4) (vgl. Abschn. I, S. 560) und liefert daher eine mit der Gruppe (4), $(5')$ isomorphe Gruppe, deren infinitesimale Transformationen paarweise vertauschbar sind; oben aber haben wir gesehen, dass die Transformationen von $\mathfrak{g}$ nicht paarweise vertauschbar sein dürfen.

Lässt sich $g$ andrerseits auf die Form (4), $(5'')$ bringen, so ergiebt sich über die invarianten Untergruppen ganz ähnliches. Enthält nämlich eine invariante Untergruppe der Gruppe (4), $(5'')$ nur infinitesimale Transformationen von der Form $(5'')$, so liefert sie eine mit der Gruppe (4), $(5'')$ isomorphe Gruppe, die mindestens $n(n + 2)$ Parameter hat. Enthält dagegen eine invariante Untergruppe der Gruppe (4), $(5'')$ auch nur eine infinitesimale Transformation von der Form (6), in der nicht alle $a_\nu$, $b_{k\nu}$, $c_\nu$ verschwinden, so enthält sie überhaupt $n(n + 2)$ infinitesimale Transformationen von der Form (4) und liefert eine mit der Gruppe (4), $(5'')$ isomorphe Gruppe, die zugleich mit der Gruppe $(5'')$ isomorph und infolgedessen integrabel ist.

Wir sehen hieraus Folgendes: wenn $g$ die Form (4), $(5')$ oder die Form (4), $(5'')$ erhalten kann, so muss $\mathfrak{g}$ mindestens $n(n + 2)$ Parameter enthalten. Da nun $\mathfrak{g}$ nicht mehr als $n(n + 2)$ Parameter enthalten kann, so enthält es in beiden Fällen deren gerade $n(n + 2)$ und ist die allgemeine projective Gruppe des $R_n$.

Durch die vorstehenden Betrachtungen ist die Frage nach der Gliederzahl von $\mathfrak{g}$ vollständig erledigt, sobald $n > 1$ ist, dagegen muss, wenn $n = 1$ ist, noch berücksichtigt werden, dass $g$ möglicherweise die Form (4), $(5''')$ also mit andern Worten die Form:
\hypertarget{lie-tg-III-de-Kap-16-Eq-7}{}
\begin{equation}\tag{7}
q_1,\; y_1 q_1,\; y_1^2 q_1,\; q_2,\; y_2 q_2,\; y_2^2 q_2
\end{equation}
erhalten kann.

Sollte dieser Fall eintreten, so müsste $\mathfrak{g}$ mit der Gruppe (7) isomorph sein und zwar meroedrisch isomorph, da es als eine projective Gruppe der einfach ausgedehnten Mannigfaltigkeit höchstens dreigliedrig sein kann. Nun aber enthält die Gruppe (7) blos zwei invariante Untergruppen, nämlich: $q_1,\allowbreak{} y_1 q_1,\allowbreak{} y_1^2 q_1$ und $q_2,\allowbreak{} y_2 q_2,\allowbreak{} y_2^2 q_2$; jede mit \hyperlink{lie-tg-III-de-Kap-16-Eq-7}{(7)} meroedrisch isomorphe Gruppe, die sich nicht auf die identische
\Folio{308}{Kapitel 16}{lie-III-later}{\PrintNumber{308}{308}}Transformation reducirt, was ja bei $\mathfrak{g}$ ausgeschlossen ist, ist daher dreigliedrig und mit der Gruppe: $q_1,\allowbreak{} y_1 q_1,\allowbreak{} y_1^2 q_1$ gleichzusammengesetzt. Damit ist bewiesen, dass $\mathfrak{g}$ auch in diesem Falle mit der allgemeinen projectiven Gruppe des $R_n$ identisch ist. Erwähnt sei übrigens, dass der hier betrachtete Fall, dass sich $g$ auf die Form (7) bringen lässt, in Wirklichkeit nie eintreten kann\EDNote{fn36}{308}{*)}{Das folgt schon aus unsrer Aufzählung aller endlichen Gruppen der Ebene (S.~\hyperlink{lie-tg-III-de-S-71}{71}---\hyperlink{lie-tg-III-de-S-73}{73}).}, doch thut das hier nichts zur Sache, denn es genügt uns ja, zu wissen, dass $\mathfrak{g}$ die nöthige Gliederzahl haben müsste, wenn der Fall wirklich einträte.

Nunmehr ist bewiesen, dass die Gruppe $\mathfrak{g}$ unter allen Umständen mit der allgemeinen projectiven Gruppe des $R_n$ zusammenfällt, dass also $g$ unter den gemachten Voraussetzungen die $\infty^n$ Richtungen durch den invarianten Punkt $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in allgemeinster Weise transformirt. Hieraus aber folgt, wie wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-305}{S.~305}} hervorhoben, dass $G$ durch eine Punkttransformation des $R_{n+1}$ mit der allgemeinen projectiven Gruppe dieses Raumes ähnlich ist; der Satz, den zu beweisen wir uns vorgenommen hatten, ist also nach \mbox{\hyperlink{lie-tg-III-de-S-302}{S.~302}} allgemein bewiesen.

Wir sprechen diesen Satz folgendermassen aus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{22} \gesperrt{\textit{Ist eine endliche continuirliche Gruppe des $n$-fach ausgedehnten Raumes $(n + 2)$-fach transitiv, besitzen also $n + 2$ Punkte der Gruppe gegenüber noch keine Invariante, während $n + 3$ Punkte mindestens eine Invariante haben, so ist diese Gruppe gerade $n(n + 2)$-gliedrig und durch eine Punkttransformation des $R_n$ mit der allgemeinen projectiven Gruppe dieses Raumes ähnlich.}}

Beim Beweise des vorstehenden Satzes haben wir das Theorem 112 des Abschnitts I benutzt, das sich auf die endlichen continuirlichen Gruppen mit möglichst grosser Transitivität im Infinitesimalen bezieht. Es ist nicht ohne Interesse, dass man, auch ohne dieses Theorem zu benutzen, zum Ziele kommen kann, dass man also auch beim Beweise des vorstehenden Theorems den Begriff der Transitivität im Infinitesimalen vermeiden kann. Man würde zu diesem Zwecke folgendermassen verfahren:

Man bestimmt zunächst alle Gruppen von der Form (4), $(5')$; (4), $(5'')$ und (4), $(5''')$ und bringt sie durch geeignete Wahl von $y_{n+1}$ auf gewisse Normalformen; die hierzu erforderlichen Rechnungen
\Folio{309}{Kapitel 16}{lie-III-later}{\PrintNumber{309}{309}}sind, wie wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-178}{S.~178}} erwähnt haben, nicht schwierig und ganz ähnlich den auf S.~\hyperlink{lie-tg-III-de-S-155}{155}---\hyperlink{lie-tg-III-de-S-170}{170} durchgeführten. Hat man diese Gruppen bestimmt, so muss man noch feststellen, welche von ihnen $(n + 2)$-fach transitiv sind und welche von den $(n + 2)$-fach transitiven unter ihnen in einer $(n + 3)$-fach transitiven Gruppe enthalten sind. Auch diese Untersuchung macht nicht die geringsten Schwierigkeiten.

Schliesslich sei noch erwähnt, dass man durch ähnliche Betrachtungen auch alle $(n + 1)$-fach transitiven Gruppen des $R_n$ finden kann.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{71}

In \mbox{\hyperlink{lie-tg-III-de-Par-69}{§~69}} haben wir gezeigt, dass für die Transitivität der endlichen continuirlichen Gruppen des $R_n$ eine obere Gränze angebbar ist, denn eine solche Gruppe kann, wie sich ergeben hat, höchstens $(n + 2)$-fach transitiv sein. In \mbox{\hyperlink{lie-tg-III-de-Par-70}{§~70}} fanden wir sodann für die Gliederzahl der $(n + 2)$-fach transitiven Gruppen des $R_n$ eine obere Gränze, indem wir bewiesen, dass eine solche Gruppe nicht mehr als $n(n + 2)$ Parameter enthalten kann. Hierdurch werden wir ganz von selbst auf die Frage geführt, ob sich nicht auch für die Gliederzahlen andrer Kategorien von Gruppen des $R_n$ derartige obere Gränzen angeben lassen.

Die Gliederzahl der transitiven Gruppen des $R_n$ hat, sobald $n > 1$ ist, keine obere Gränze, denn schon in der Ebene giebt es transitive Gruppen mit beliebig vielen Parametern (s. \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff.). Dagegen liegt es sehr nahe zu vermuthen, dass für die Gliederzahl der primitiven Gruppen des $R_n$ eine derartige obere Gränze existirt, denn wir wissen, dass jede primitive Gruppe der Ebene höchstens acht, jede primitive Gruppe des gewöhnlichen Raumes höchstens 15 Parameter enthält.

In der That werden wir jetzt zeigen, dass sich für die Gliederzahl der primitiven Gruppen des $R_n$ eine obere Gränze angeben lässt.

Es sei $G$ eine endliche continuirliche \textit{primitive} Gruppe des $R_n$ und es sei, wie wir ohne Beschränkung der Allgemeinheit annehmen können, der Coordinatenanfang dieser Gruppe gegenüber ein Punkt von allgemeiner Lage. Die Gruppe enthält dann in der Umgebung des Coordinatenanfangs $n$ unabhängige infinitesimale Transformationen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-8}{}
\begin{equation}\tag{8}
p_1 + \cdots,\; p_2 + \cdots,\; \cdots,\; p_n + \cdots
\end{equation}
von nullter Ordnung in den $x$, ferner $\lambda_1$ unabhängige infinitesimale Transformationen von erster Ordnung, aus denen sich keine von zweiter oder höherer Ordnung linear ableiten lässt, endlich überhaupt $\lambda_k$ unabhängige infinitesimale Transformationen von $k^{\mathrm{ter}}$ Ordnung, aus denen
\Folio{310}{Kapitel 16}{lie-III-later}{\PrintNumber{310}{310}}sich keine von $(k + 1)^{\mathrm{ter}}$ oder höherer Ordnung linear ableiten lässt. Da die Gruppe endlich ist, giebt es überdies eine endliche positive ganze Zahl $s \geqq 1$ von solcher Beschaffenheit, dass die Gruppe zwar noch infinitesimale Transformationen von $s^{\mathrm{ter}}$ Ordnung enthält, dagegen keine von $(s + 1)^{\mathrm{ter}}$ oder höherer Ordnung (s. Abschn. I, Kap. 11).

Gelingt es uns nun nachzuweisen, dass die Zahl $s$ bei keiner primitiven Gruppe des $R_n$ eine blos von der Zahl $n$ abhängige obere Gränze überschreiten kann, so ist damit zugleich bewiesen, dass die Gliederzahlen der primitiven Gruppen des $R_n$ eine blos von der Zahl $n$ abhängige obere Gränze nicht überschreiten können, denn eine Gruppe des $R_n$, bei der die Zahl $s$ nicht grösser ist als die endliche positive ganze Zahl $m$, enthält offenbar höchstens soviele Parameter, wie die allgemeinste ganze Function $m^{\mathrm{ten}}$ Grades von $n$ Veränderlichen.

Um nun zu einer solchen oberen Gränze für die Zahl $s$ zu gelangen, betrachten wir zunächst die infinitesimalen Transformationen $s^{\mathrm{ter}}$ Ordnung:
\hypertarget{lie-tg-III-de-Kap-16-Eq-9}{}
\begin{equation}\tag{9}
X_1^{(s)}f \ldots X_{\lambda_s}^{(s)}f
\end{equation}
der Gruppe. Da wir $s$ offenbar grösser als 1 voraussetzen können, sind diese infinitesimalen Transformationen paarweise vertauschbar und erzeugen eine $\lambda_s$-gliedrige invariante Untergruppe der Gruppe:
\hypertarget{lie-tg-III-de-Kap-16-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{array}{lcl}
X_1^{(1)}f & \ldots & X_{\lambda_1}^{(1)}f \\[2pt]
X_1^{(2)}f & \ldots & X_{\lambda_2}^{(2)}f \\[2pt]
\multicolumn{1}{c}{.} & \ldots & \multicolumn{1}{c}{.} \\[2pt]
X_1^{(s-1)}f & \ldots & X_{\lambda_{s-1}}^{(s-1)}f \\[2pt]
X_1^{(s)}f & \ldots & X_{\lambda_s}^{(s)}f,
\end{array}
\right.
\end{equation}
die von allen infinitesimalen Transformationen erster bis $s^{\mathrm{ter}}$ Ordnung von $G$ erzeugt wird (s. Abschn. I, S. 263 und S.~264, Satz 9).

Wäre die Gruppe (9) transitiv, so wäre sie nach \mbox{\hyperlink{lie-tg-III-de-S-301}{S.~301}}, \mbox{\hyperlink{lie-tg-III-de-Kap-16-Satz-2}{Satz~2}} einfach transitiv und mit der Gruppe:
\[
q_1 \ldots q_n
\]
aller Translationen des $R_n$ ähnlich, zugleich verwandelte sich die Gruppe (10), in der (9) als invariante Untergruppe enthalten ist, bei Einführung der neuen Veränderlichen $y_1 \ldots y_n$ in eine lineare Gruppe des $R_n$. Hieraus würde zunächst folgen, dass die Gruppe (10) höchstens $n(n + 1)$ Parameter enthielte und also $G$ selbst höchstens $n(n + 2)$ Parameter. Ausserdem würde sich ergeben, dass $s$ den Werth 2 hätte. Wäre nämlich $s > 2$, so wären die infinitesimalen Transformationen $s^{\mathrm{ter}}$ und $(s - 1)^{\mathrm{ter}}$ Ordnung der Gruppe (10) paarweise
\Folio{311}{Kapitel 16}{lie-III-later}{\PrintNumber{311}{311}}vertauschbar, die Gruppe (10) enthielte also mindestens eine infinitesimale Transformation, die von den Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-9}{(9)} unabhängig und mit ihnen allen vertauschbar wäre; das aber ist unmöglich, denn es giebt im $R_n$ keine lineare infinitesimale Transformation, die mit allen Translationen dieses Raumes vertauschbar ist, ohne selbst eine Translation zu sein.

Der Fall, dass die Gruppe (9) transitiv ist, braucht demnach gar nicht weiter berücksichtigt zu werden.

Ist die Gruppe (9) intransitiv, so giebt es unter den $\lambda_s$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-11}{}
\begin{equation}\tag{11}
X_1^{(s)}f = 0, \ldots,\; X_{\lambda_s}^{(s)}f = 0
\end{equation}
weniger als $n$, etwa gerade $m$ von einander unabhängige, die Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-11}{(11)} bestimmen daher ein $m$-gliedriges vollständiges System, und da die Gruppe (9) in der Gruppe (10) invariant ist, so bleibt dieses vollständige System offenbar bei der Gruppe (10) invariant. Ferner ist klar, dass die infinitesimalen Transformationen $s^{\mathrm{ter}}$ und $(s - 1)^{\mathrm{ter}}$ Ordnung von \hyperlink{lie-tg-III-de-Kap-16-Eq-10}{(10)} wieder eine invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-16-Eq-10}{(10)} erzeugen, es ergiebt sich also, dass auch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{array}{l @{\;} l @{\,} c @{\;} l @{\;} l}
X_1^{(s)}f & {}= 0, & \ldots, & X_{\lambda_s}^{(s)}f & {}= 0 \\[2pt]
X_1^{(s-1)}f & {}= 0, & \ldots, & X_{\lambda_{s-1}}^{(s-1)}f & {}= 0
\end{array}
\right.
\end{equation}
ein bei der Gruppe (10) invariantes vollständiges System bestimmen. Wäre nun das vollständige System \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)} auch blos $m$-gliedrig, wären also die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-13}{}
\begin{equation}\tag{13}
X_1^{(s-1)}f = 0, \ldots,\; X_{\lambda_{s-1}}^{(s-1)}f = 0
\end{equation}
sämmtlich eine Folge der Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-11}{(11)}, so würden die Ausdrücke:
\begin{gather*}
(p_\nu + \cdots,\; X_1^{(s)}f) \cdots (p_\nu + \cdots,\; X_{\lambda_s}^{(s)}f) \\
\range{\nu = 1 \ldots n},
\end{gather*}
die sich offenbar aus den infinitesimalen Transformationen:
\[
X_i^{(s)}f,\quad X_k^{(s-1)}f \range{i = 1 \ldots \lambda_s;\; k = 1 \ldots \lambda_{s-1}}
\]
linear ableiten lassen, sämmtlich vermöge \hyperlink{lie-tg-III-de-Kap-16-Eq-11}{(11)} verschwinden, das $m$-gliedrige vollständige System \hyperlink{lie-tg-III-de-Kap-16-Eq-11}{(11)} gestattete daher nicht blos die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-10}{(10)}, sondern auch die Transformationen \hyperlink{lie-tg-III-de-Kap-16-Eq-8}{(8)}, das heisst es gestattete die ganze Gruppe $G$; die Gruppe $G$ wäre demnach gegen unsre Voraussetzung imprimitiv.

Befinden sich daher unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-11}{(11)} gerade $m < n$ von einander unabhängige, so befinden sich unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)} mindestens $m + 1$ von einander unabhängige.

\Folio{312}{Kapitel 16}{lie-III-later}{\PrintNumber{312}{312}}
Ist das vollständige System \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)} noch nicht $n$-gliedrig und ist $s > 2$, so kann man noch weiter gehen. Dann bestimmen nämlich die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-14}{}
\begin{equation}\tag{14}
\left\{
\begin{gathered}
X_i^{(s)}f = 0,\quad X_k^{(s-1)}f = 0,\quad X_j^{(s-2)}f = 0 \\
\range{i = 1 \ldots \lambda_s;\; k = 1 \ldots \lambda_{s-1};\; j = 1 \ldots \lambda_{s-2}}
\end{gathered}
\right.
\end{equation}
wieder ein vollständiges System, das bei der Gruppe (10) invariant bleibt. Wären nun die Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-14}{(14)} alle eine Folge von \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)}, so müssten die Ausdrücke:
\begin{gather*}
(p_\nu + \cdots,\; X_i^{(s)}f),\quad (p_\nu + \cdots,\; X_k^{(s-1)}f) \\
\range{i = 1 \ldots \lambda_s;\; k = 1 \ldots \lambda_{s-1}}
\end{gather*}
sämmtlich vermöge \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)} verschwinden, das vollständige System \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)} bliebe daher bei der ganzen Gruppe $G$ invariant, $G$ wäre also wieder gegen unsre Voraussetzung imprimitiv. Demnach können wir schliessen, dass sich unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-14}{(14)} mindestens eine befindet, die keine Folge von \hyperlink{lie-tg-III-de-Kap-16-Eq-12}{(12)} ist.

Fährt man in dieser Weise fort, so findet man schliesslich Folgendes: Ist die Zahl $s$, die zu der primitiven Gruppe $G$ gehört, grösser als $n$, so giebt es unter den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-16-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{array}{l @{\;} l @{\,} c @{\;} l @{\;} l}
X_1^{(s)}f & {}= 0, & \ldots, & X_{\lambda_s}^{(s)}f & {}= 0 \\[2pt]
X_1^{(s-1)}f & {}= 0, & \ldots, & X_{\lambda_{s-1}}^{(s-1)}f & {}= 0 \\[2pt]
\multicolumn{1}{c}{.} & & \ldots & \multicolumn{1}{c}{.} & \\[2pt]
X_1^{(s-n+1)}f & {}= 0, & \ldots, & X_{\lambda_{s-n+1}}^{(s-n+1)}f & {}= 0
\end{array}
\right.
\end{equation}
stets $n$ von einander unabhängige.

Nunmehr ist es leicht eine obere Gränze anzugeben, die von der Zahl $s$ sicher nicht überschritten wird; die Gränze, die wir meinen, ist der Werth: $s = 2n + 1$.

Wäre nämlich $s > 2n + 1$, so wäre: $2(s - n) - 1 > s$, die infinitesimalen Transformationen $(s - n)^{\mathrm{ter}}$ und höherer Ordnung der Gruppe (10) wären also nach Abschn. I, S. 264, Satz 9 paarweise vertauschbar und erzeugten eine Gruppe. Da es solcher infinitesimaler Transformationen mindestens $n + 1$ von einander unabhängige giebt, so wäre diese Gruppe mindestens $(n + 1)$-gliedrig, sie müsste andrerseits transitiv sein, weil sich, wie oben gezeigt wurde, schon unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-15}{(15)} gerade $n$ von einander unabhängige befänden. Aber das ist unmöglich, denn nach \mbox{\hyperlink{lie-tg-III-de-Kap-16-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-III-de-S-301}{S.~301}} ist eine transitive Gruppe des $R_n$, deren Transformationen paarweise vertauschbar sind, gerade $n$-gliedrig, folglich kann $s$ niemals $> 2n + 1$ sein.

\Folio{313}{Kapitel 16}{lie-III-later}{\PrintNumber{313}{313}}
Wir sprechen dieses Ergebniss in einem Theoreme aus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{23} \gesperrt{\textit{Eine endliche continuirliche primitive Gruppe des $R_n$ enthält in der Umgebung eines Punktes $x_1^0 \ldots x_n^0$ von allgemeiner Lage niemals infinitesimale Transformationen, deren Ordnung in den $x_\nu - x_\nu^0$ grösser ist als $2n + 1$, die Gruppe hat daher sicher nicht mehr Parameter als die allgemeinste ganze Function $(2n + 1)^{\textit{ten}}$ Grades von $n$ Veränderlichen.}}

Man könnte aus den eben durchgeführten Entwicklungen noch einige andere Sätze ableiten, zum Beispiel ist leicht zu sehen, dass immer, wenn es unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-16-Eq-11}{(11)} gerade $n - m$ von einander unabhängige giebt, die Zahl $s$ nicht grösser sein kann als $2m + 3$. Wir wollen uns aber mit dem \mbox{\hyperlink{lie-tg-III-de-Thm-23}{Theoreme~23}} begnügen, denn dieses Theorem zeigt doch wenigstens, dass die Gliederzahlen der primitiven Gruppen des $R_n$ eine gewisse Gränze nicht überschreiten können, und das ist vorläufig genug. Aber auch nur vorläufig, denn es liegt auf der Hand, dass unsre obere Gränze für die bewussten Gliederzahlen noch viel zu hoch gegriffen ist, die wirkliche Gränze ist sie nicht einmal für $n = 1$. Mit der Zeit wird es unzweifelhaft gelingen, auch für beliebiges $n$ die wahre Gränze anzugeben und da wird sich aller Wahrscheinlichkeit nach herausstellen, dass eine primitive Gruppe des $R_n$ niemals mehr als $n(n + 2)$ Parameter enthalten kann und dass die zugehörige Zahl $s$ höchstens gleich 2 ist.

Da wir uns einmal darauf eingelassen haben, Vermuthungen aufzustellen, so mag hier gleich noch eine andre Vermuthung ausgesprochen werden.

Wir haben gesehen, dass jede primitive Gruppe eines Raumes von $n \leqq 3$ Dimensionen auf eine solche Form gebracht werden kann, dass ihre infinitesimalen Transformationen den Veränderlichen nur solche Zuwachse ertheilen, die ganze rationale Functionen der Veränderlichen sind. Es ist zu vermuthen, dass dieses Gesetz nicht blos auf die genannten Räume beschränkt ist, sondern überhaupt für Räume von beliebig vielen Dimensionen gilt. Im Falle $n = 4$ hat sich diese Vermuthung bereits bestätigt.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{314}{Kapitel 17}{lie-III-later}{\PrintNumber{314}{314}}
\LieKapitel{lie-tg-III-de}{17}{Gruppen des $R_n$ mit einer invarianten Gleichung von der Form:}{Kapitel 17. Gruppen des R n mit einer invarianten Gleichung von der Form:}
\[
\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0.
\]

Wenn eine Gruppe des $R_n$ eine Differentialgleichung zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-17-Eq-1}{}
\begin{equation}\tag{1}
\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0 \qquad (f_{k\nu} = f_{\nu k})
\end{equation}
mit nicht identisch verschwindender Determinante invariant lässt, so besitzt sie offenbar die folgende Eigenschaft: hält man einen Punkt $x_1^0 \ldots x_n^0$ von allgemeiner Lage fest, so werden die $\infty^{n-1}$ Richtungen: $x_1' : x_2' : \cdots : x_n'$ durch diesen Punkt bei den noch übrig bleibenden Transformationen der Gruppe derart transformirt, dass die Gleichung zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-17-Eq-2}{}
\begin{equation}\tag{2}
\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1^0 \ldots x_n^0)\, x_k' x_\nu' = 0
\end{equation}
invariant bleibt (vgl. Abschn. I, Kap. 28); hier hat natürlich die Determinante:
\[
\sum \pm f_{11}(x^0) \ldots f_{nn}(x^0)
\]
einen von Null verschiedenen Werth.

Wir wollen in dem gegenwärtigen Kapitel eine gewisse Kategorie von Gruppen dieser Art untersuchen, wir wollen nämlich alle continuirlichen Gruppen von Punkttransformationen des $R_n$ bestimmen, die eine Differentialgleichung von der Form (1) invariant lassen und dabei so beschaffen sind, dass die $\infty^{n-1}$ Richtungen: $x_1' : \cdots : x_n'$ durch jeden festgehaltenen Punkt $x_1^0 \ldots x_n^0$ von allgemeiner Lage in möglichst allgemeiner Weise transformirt werden, das heisst in so allgemeiner Weise, als es die Invarianz der Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-2}{(2)} zulässt\EDNote{fn37}{314}{*)}{Die hiermit bezeichnete Aufgabe ist zuerst von \gesperrt{Lie} gestellt und erledigt worden und zwar auf dem Wege, der im Folgenden auseinandergesetzt wird (s. Arch. for Math. og Naturvid. Bd. X, S. 389 ff., Kristiania 1885). Auf den Zusammenhang dieses Problems mit dem berühmten \gesperrt{Riemann}schen Satze über Differentialausdrücke zweiten Grades kommen wir später zu sprechen.}. Wir werden sehen, dass für $n > 2$ alle continuirlichen Gruppen von dieser Beschaffenheit endlich sind und auf bestimmte einfache Normalformen gebracht werden können.

\Folio{315}{Kapitel 17}{lie-III-later}{\PrintNumber{315}{315}}
Der erste Theil dieses Ergebnisses, nämlich der Satz, dass die betreffenden Gruppen alle endlich sind, ist ein besonderer Fall eines allgemeinen Satzes, den wir in dem Schlussparagraphen des Kapitels ableiten werden. In \mbox{\hyperlink{lie-tg-III-de-Par-77}{§~77}} zeigen wir nämlich, dass überhaupt jede continuirliche Gruppe von Punkttransformationen des $R_n$, die eine in den $dx_\nu$ homogene Gleichung von der Form:
\[
F(x_1 \ldots x_n,\; dx_1 \ldots dx_n) = 0
\]
invariant lässt, im Allgemeinen nur von einer endlichen Anzahl von Parametern abhängt, sobald die Gleichung in den $dx_\nu$ nicht linear ist.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{72}

Wir suchen also jetzt zunächst alle continuirlichen Gruppen des $R_n$, die eine Gleichung von der Form (1) invariant lassen und die vorhin angegebenen Eigenschaften besitzen.

Der Einfachheit wegen nehmen wir wie gewöhnlich an, dass: $x_1 = x_2 = \cdots = x_n = 0$ ein Punkt von allgemeiner Lage ist. Ausserdem aber wollen wir noch voraussetzen, dass die zum Punkte: $x_1^0 = \cdots = x_n^0 = 0$ gehörige Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-2}{(2)} die einfache Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-3}{}
\begin{equation}\tag{3}
x_1^{\prime 2} + \cdots + x_n^{\prime 2} = 0
\end{equation}
besitzt. Diese Voraussetzung können wir verwirklichen, indem wir durch eine lineare homogene Transformation:
\hypertarget{lie-tg-III-de-Kap-17-Eq-4}{}
\begin{equation}\tag{4}
\overline{x}_k = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu \range{k = 1 \ldots n}
\end{equation}
an Stelle der $x_k$ die neuen Veränderlichen $\overline{x}_k$ einführen; an die Stelle der $x_k'$ treten ja dann die Grössen:
\[
\overline{x}_k' = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu' \range{k = 1 \ldots n},
\]
durch geeignete Wahl der Transformation \hyperlink{lie-tg-III-de-Kap-17-Eq-4}{(4)} können wir daher immer erreichen, dass die Gleichung:
\[
\sum_{k\nu}^{1 \ldots n} f_{\nu k}(0 \ldots 0)\, x_k' x_\nu' = 0
\]
die Form (3) erhält.

Nach Abschn. I, Theor. 109, S.~603 ordnet jede der gesuchten Gruppen dem Punkte: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ eine gewisse lineare homogene Gruppe in den Veränderlichen $x_1' \ldots x_n'$ zu und diese lineare Gruppe giebt an, in welcher Weise die $\infty^{n-1}$ Richtungen: $x_1' : \cdots : x_n'$ durch den Punkt: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ transformirt werden, sobald man den betreffenden Punkt festhält. Wir müssen daher vor allen Dingen
\Folio{316}{Kapitel 17}{lie-III-later}{\PrintNumber{316}{316}}untersuchen, was für lineare homogene Gruppen im vorliegenden Falle auftreten können.

Die allgemeinste lineare homogene Gruppe, bei der die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-3}{(3)} invariant bleibt, wird von den $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ unabhängigen infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-5}{}
\begin{equation}\tag{5}
x_\nu' p_k' - x_k' p_\nu', \quad x_1' p_1' + \cdots + x_n' p_n' \range{\nu, k = 1 \ldots n}
\end{equation}
erzeugt. Unter ihren infinitesimalen Transformationen giebt es eine, aber auch nur eine, bei der alle $\infty^{n-1}$ Richtungen: $x_1' : \cdots : x_n'$ in Ruhe bleiben. Demnach ist klar, dass die genannte Gruppe die $\infty^{n-1}$ Richtungen durch den Punkt: $x_1 = \cdots = x_n = 0$ $\frac{n(n - 1)}{1 \mathbin{.} 2}$-gliedrig transformirt.

Nun soll die dem Punkte: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ zugeordnete lineare homogene Gruppe so beschaffen sein, dass sie die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-3}{(3)} invariant lässt und dabei die Richtungen $x_1' : \cdots : x_n'$ in möglichst allgemeiner Weise, das heisst also $\frac{n(n - 1)}{1 \mathbin{.} 2}$-gliedrig transformirt. Folglich sind zwei Fälle denkbar: entweder ist die betreffende lineare homogene Gruppe mit der Gruppe (5) identisch oder sie ist eine $\frac{n(n - 1)}{1 \mathbin{.} 2}$-gliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-17-Eq-5}{(5)}.

Im zweiten Falle darf die dem Punkte: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ zugeordnete lineare homogene Gruppe natürlich die infinitesimale Transformation: $x_1' p_1' + \cdots + x_n' p_n'$ nicht enthalten, sie ist daher von $\frac{n(n - 1)}{1 \mathbin{.} 2}$ unabhängigen infinitesimalen Transformationen von der Form:
\begin{gather*}
x_\nu' p_k' - x_k' p_\nu' + a_{\nu k}(x_1' p_1' + \cdots + x_n' p_n') \\
{\scriptstyle (k, \nu = 1 \ldots n)}
\end{gather*}
erzeugt, wo $a_{\nu k} = - a_{k\nu}$ eine Constante bezeichnet. Ist $n > 2$, so erkennt man durch Combination sofort, dass alle $a_{\nu k}$ verschwinden, ist dagegen $n = 2$, so braucht die Constante $a_{1,2}$ nicht zu verschwinden, sie kann vielmehr jeden beliebigen Werth haben. Auch sonst besteht zwischen $n = 2$ und $n > 2$ ein sehr wesentlicher Unterschied. Während nämlich für $n > 2$ alle Gruppen des $R_n$ von der hier verlangten Beschaffenheit endlich sind, giebt es für $n = 2$ auch unendliche Gruppen, die unsre Forderung erfüllen.

Wir werden deshalb den Fall $n = 2$ vorläufig ausschliessen, doch wollen wir in einem besondern Paragraphen auch die endlichen continuirlichen Gruppen, die unter diesen Fall gehören, aufstellen; wir können das sehr leicht, da wir bereits alle endlichen continuirlichen Gruppen der Ebene bestimmt haben (s. \mbox{\hyperlink{lie-tg-III-de-Kap-4}{Kap.~4}}). Dagegen werden
\Folio{317}{Kapitel 17}{lie-III-later}{\PrintNumber{317}{317}}wir die unendlichen continuirlichen Gruppen, die im Falle $n = 2$ auftreten, erst später kennen lernen, wenn wir alle unendlichen continuirlichen Gruppen der Ebene aufstellen.

Wenn wir $n$ grösser als $2$ voraussetzen, wie es von jetzt ab bis auf Weiteres geschehen soll, so giebt es nach dem Vorhergehenden nur zwei lineare homogene Gruppen, die dem Punkte: $x_1 = \cdots = x_n = 0$ zugeordnet sein können, nämlich erstens die Gruppe:
\hypertarget{lie-tg-III-de-Kap-17-Eq-6}{}
\begin{equation}\tag{6}
x_\nu' p_k' - x_k' p_\nu' \range{\nu, k = 1 \ldots n}
\end{equation}
und zweitens die Gruppe:
\begin{equation}\tag{5}
x_\nu' p_k' - x_k' p_\nu', \quad x_1' p_1' + \cdots + x_n' p_n' \range{\nu, k = 1 \ldots n}.
\end{equation}
Demnach können wir nunmehr über die Beschaffenheit der gesuchten Gruppen Folgendes aussagen:

Jede dieser Gruppen enthält entweder gerade $\frac{n(n - 1)}{1 \mathbin{.} 2}$ oder gerade $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ solche unabhängige infinitesimale Transformationen von erster Ordnung in $x_1 \cdots x_n$, aus denen sich keine infinitesimale Transformation von zweiter oder höherer Ordnung linear ableiten lässt. In beiden Fällen treten $\frac{n(n - 1)}{1 \mathbin{.} 2}$ infinitesimale Transformationen erster Ordnung von der Form:
\[
x_k p_\nu - x_\nu p_k + \cdots = S_{k\nu} \range{\nu, k = 1 \ldots n;\; k < \nu}
\]
auf, im ersten Falle nur diese, im zweiten Falle kommt aber noch die infinitesimale Transformation:
\[
x_1 p_1 + \cdots + x_n p_n + \cdots = U
\]
hinzu. Die weggelassenen Glieder sind hier jedesmal von zweiter oder noch höherer Ordnung in $x_1 \ldots x_n$.

Da: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ ein Punkt von allgemeiner Lage ist, so kommt jedenfalls auch eine infinitesimale Transformation von nullter Ordnung in $x_1 \ldots x_n$ vor, etwa:
\[
\lambda_1 p_1 + \cdots + \lambda_n p_n + \cdots,
\]
wo natürlich $\lambda_1 \allowbreak{}\ldots \lambda_n$ nicht alle verschwinden dürfen und wo die weggelassenen Glieder von erster oder höherer Ordnung in $x_1 \ldots x_n$ sind. Durch Combination mit den $S_{ik}$ erkennt man jedoch sehr leicht, dass $n$ unabhängige infinitesimale Transformationen nullter Ordnung von der Form:
\[
p_\nu + \cdots = P_\nu \range{\nu = 1 \ldots n}
\]
auftreten. Nach Abschn. I, S. 217, Satz 5 sind also die gesuchten Gruppen sammt und sonders transitiv.

Ueber die infinitesimalen Transformationen nullter und erster \Folio{318}{Kapitel 17}{lie-III-later}{\PrintNumber{318}{318}}Ordnung, die vorkommen können, sind wir jetzt im Reinen; es bleibt noch zu untersuchen, welche Form die etwa auftretenden infinitesimalen Transformationen zweiter und höherer Ordnung haben.

Wenn eine der gesuchten Gruppen die infinitesimale Transformation zweiter Ordnung:
\[
W = \sum_{\tau k j}^{1 \ldots n} b_{\tau k j} x_\tau x_k p_j + \cdots \qquad (b_{\tau k j} = b_{k \tau j})
\]
enthält, so muss sie auch die Transformation erster Ordnung:
\hypertarget{lie-tg-III-de-Kap-17-Eq-7}{}
\begin{equation}\tag{7}
(P_\nu W) = 2 \sum_{k j}^{1 \ldots n} b_{\nu k j} x_k p_j + \cdots
\end{equation}
enthalten; folglich müssen sich die Glieder erster Ordnung in \hyperlink{lie-tg-III-de-Kap-17-Eq-7}{(7)} entweder aus den Gliedern erster Ordnung der $S_{ik}$ allein oder aus den Gliedern erster Ordnung der Transformationen $S_{ik}$ und $U$ linear ableiten lassen. Hieraus ergiebt sich, dass Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-8}{}
\begin{equation}\tag{8}
b_{\nu k j} + b_{\nu j k} = 0 \range{k \neq j}
\end{equation}
bestehen müssen und ausserdem solche von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-9}{}
\begin{equation}\tag{9}
b_{\nu k k} = b_{\nu\nu\nu},
\end{equation}
wo die Coefficienten $b_{\nu k k}$ natürlich sämmtlich verschwinden, wenn $U$ nicht in der Gruppe vorkommt.

Sind die Zahlen $\nu, k, j$ alle drei von einander verschieden, so ergiebt sich aus \hyperlink{lie-tg-III-de-Kap-17-Eq-8}{(8)} durch Vertauschung der Zeiger:
\begin{align*}
b_{\nu k j} &= - b_{\nu j k} = - b_{j \nu k} = b_{j k \nu} = \\
&= \phantom{-} b_{k j \nu} = - b_{k \nu j} = - b_{\nu k j},
\end{align*}
also $b_{\nu k j} = 0$. Die einzigen unter den Coefficienten $b_{\nu k j}$, die nicht zu verschwinden brauchen, sind demnach die mit mindestens zwei gleichen Zeigern, nämlich:
\[
b_{\nu k k},\; b_{k \nu k},\; b_{k k \nu}.
\]
Dabei ist, wie wir wissen, $b_{\nu k k} = b_{k \nu k}$ und ausserdem gelten wegen \hyperlink{lie-tg-III-de-Kap-17-Eq-8}{(8)} und (9) die Gleichungen:
\[
b_{k k \nu} = - b_{k \nu k} = - b_{\nu k k} = - b_{\nu\nu\nu} \range{\nu \neq k},
\]
so dass nunmehr alle möglicherweise nicht verschwindenden Coefficienten $b_{\nu k j}$ durch die $b_{\nu\nu\nu}$ ausgedrückt sind.

Enthält die gesuchte Gruppe die Transformation $U$ nicht, so sind nach dem Frühern alle $b_{\nu\nu\nu} = 0$, es verschwinden daher überhaupt alle $b_{\nu k j}$; die Gruppe enthält alsdann gar keine infinitesimale \Folio{319}{Kapitel 17}{lie-III-later}{\PrintNumber{319}{319}}Transformation von zweiter Ordnung in den $x$ und ebensowenig solche von höherer Ordnung, das heisst sie enthält blos die
\[
n + \frac{n(n - 1)}{1 \mathbin{.} 2} = \frac{n(n + 1)}{1 \mathbin{.} 2}
\]
unabhängigen infinitesimalen Transformationen $P_\nu, S_{\nu k}$.

Kommt dagegen $U$ in der Gruppe vor, so können infinitesimale Transformationen zweiter Ordnung auftreten, und zwar hat jede derartige Transformation die Form:
\[
\sum_{1}^{n}{}^{\nu} b_\nu \Bigl\{ 2 x_\nu \sum_{1}^{n}{}^{k} x_k p_k - \sum_{1}^{n}{}^{k} x_k^2 \mathbin{.} p_\nu \Bigr\} + \cdots = \sum_{1}^{n}{}^{\nu} b_\nu v_\nu + \cdots,
\]
wo die weggelassenen Glieder von der dritten und von höherer Ordnung in $x_1 \ldots x_n$ sind. Nun aber bekommt man, wenn $\tau, k, j$ drei verschiedene Zahlen sind:
\begin{align*}
&\Bigl(S_{\tau k},\; \sum_{1}^{n}{}^{\nu} b_\nu v_\nu + \cdots\Bigr) = b_k v_\tau - b_\tau v_k + \cdots, \\
&(S_{k j},\; b_k v_\tau - b_\tau v_k + \cdots) = b_\tau v_j + \cdots,
\end{align*}
wenn daher eine der verlangten Gruppen überhaupt eine infinitesimale Transformation von zweiter Ordnung enthält, so kommen in ihr alle $n$ Transformationen:
\[
V_\nu = 2 x_\nu \sum_{1}^{n}{}^{k} x_k p_k - \sum_{1}^{n}{}^{k} x_k^2 \mathbin{.} p_\nu + \cdots \range{\nu = 1 \ldots n}
\]
vor; in jeder andern infinitesimalen Transformation von zweiter Ordnung, die der Gruppe angehört, lassen sich die Glieder zweiter Ordnung aus den Gliedern zweiter Ordnung von $V_1 \ldots V_n$ linear ableiten.

Durch paarweise Combination von $V_1 \ldots V_n$ ergeben sich keine infinitesimalen Transformationen von dritter Ordnung, denn die Glieder dritter Ordnung in der Reihenentwicklung von $(V_\nu V_k)$ verschwinden identisch. Trotzdem wäre es denkbar, dass in einer der gesuchten Gruppen auch infinitesimale Transformationen dritter Ordnung aufträten.

Es sei:
\[
\sum_{1}^{n}{}^{\nu} \xi_\nu^{(3)} p_\nu + \cdots
\]
eine solche infinitesimale Transformation dritter Ordnung, $\xi_1^{(3)} \allowbreak{}\ldots \xi_n^{(3)}$ seien die in ihr vorhandnen Glieder dritter Ordnung. Durch Combination mit: $p_\tau + \cdots$ ergiebt sich eine infinitesimale Transformation von zweiter Ordnung, die ebenfalls der Gruppe angehört, folglich müssen die $\xi_\nu^{(3)}$ eine Bedingung von der Form:
\Folio{320}{Kapitel 17}{lie-III-later}{\PrintNumber{320}{320}}\[
\sum_{1}^{n}{}^{\nu} \frac{\partial \xi_\nu^{(3)}}{\partial x_\tau}\, p_\nu = \sum_{1}^{n}{}^{k} \alpha_{\tau k} \Bigl\{ 2 x_k \sum_{1}^{n}{}^{\nu} x_\nu p_\nu - \sum_{1}^{n}{}^{\nu} x_\nu^2 p_k \Bigr\}
\]
erfüllen. Differentiiren wir diese Gleichung nach $x_j$, so bekommen wir:
\[
\sum_{1}^{n}{}^{\nu} \frac{\partial^2 \xi_\nu^{(3)}}{\partial x_\tau \partial x_j}\, p_\nu = 2 \sum_{1}^{n}{}^{k} \alpha_{\tau k}(x_k p_j - x_j p_k) + 2 \alpha_{\tau j} \sum_{1}^{n}{}^{\nu} x_\nu p_\nu;
\]
vertauschen wir hier $\tau$ und $j$, die wir als von einander verschieden annehmen wollen, so darf sich nichts ändern, also ergiebt sich:
\[
\alpha_{\tau k} = \alpha_{j k} = 0 \quad {\scriptstyle(k \neq \tau, j)}, \qquad \alpha_{\tau\tau} + \alpha_{j j} = 0
\]
das heisst, es verschwinden überhaupt alle Coefficienten $\alpha$, denn für $\tau$ und $j$ können ja zwei ganz beliebige unter den Zahlen $1 \ldots n$ gesetzt werden.

Hiermit ist bewiesen, dass alle Differentialquotienten der $\xi_\nu^{(3)}$ verschwinden, wegen der Relation:
\[
\sum_{1}^{n}{}^{\tau} x_\tau \frac{\partial \xi_\nu^{(3)}}{\partial x_\tau} = 3 \xi_\nu^{(3)}
\]
verschwinden daher auch die $\xi_\nu^{(3)}$ selber. Kurz, die gesuchten Gruppen enthalten niemals infinitesimale Transformationen von dritter Ordnung und ebensowenig solche von höherer.

Fassen wir die bisherigen Ergebnisse zusammen, so können wir sagen:

\textit{Lässt eine continuirliche Gruppe des $n$-fach ausgedehnten Raumes $(n > 2)$ eine Differentialgleichung von der Form:}
\begin{equation}\tag{1}
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0
\end{equation}
\textit{mit nicht verschwindender Determinante invariant und ist sie ausserdem so beschaffen, dass die Richtungen durch jeden festgehaltenen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt werden, so kann man stets durch geeignete Wahl der Veränderlichen $x_1 \ldots x_n$ erreichen, dass die Gruppe in der Umgebung des Punktes $x_1 = 0,\allowbreak{} \allowbreak{}\ldots x_n = 0$ von allgemeiner Lage die folgenden infinitesimalen Transformationen enthält:}

\textit{\textup{Erstens} $n$ unabhängige infinitesimale Transformationen nullter Ordnung von der Form:}
\[
P_\nu = p_\nu + \cdots \range{\nu = 1 \ldots n},
\]

\textit{\textup{Zweitens} entweder $\frac{n(n - 1)}{1 \mathbin{.} 2}$ infinitesimale Transformationen von der Form:}
\[
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots \range{k, \nu = 1 \ldots n;\; k < \nu}
\]
\textit{oder $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ solche von der Form:}
\Folio{321}{Kapitel 17}{lie-III-later}{\PrintNumber{321}{321}}
\begin{gather*}
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots, \quad U = x_1 p_1 + \cdots + x_n p_n + \cdots \\
\range{k, \nu = 1 \ldots n; \; k < \nu}.
\end{gather*}

\textit{Tritt der erste dieser beiden Fälle ein, so enthält die Gruppe keine infinitesimale Transformation von zweiter oder höherer Ordnung; tritt dagegen der zweite Fall ein, so enthält die Gruppe entweder keine infinitesimalen Transformationen zweiter Ordnung oder sie enthält deren gerade $n$ unabhängige von der Form:}
\[
V_\nu = 2 x_\nu \sum_{1}^{n}{}^{k} x_k p_k - \sum_{1}^{n}{}^{k} x_k^2 \mathbin{.} p_\nu + \cdots \range{\nu = 1 \ldots n}.
\]
\textit{Infinitesimale Transformationen dritter oder noch höherer Ordnung können auch hier nicht vorkommen.}

Die Beschränkung, dass in $S_{k\nu}$ das $k$ stets $< \nu$ sein soll, kann übrigens auch fallen gelassen werden, nur muss dann immer $S_{\nu k} = - S_{k\nu}$ und also $S_{kk} = 0$ gesetzt werden, was wir im Folgenden thun wollen.

Aus dem vorhin Gesagten ergiebt sich, dass blos drei verschiedene Fälle zu unterscheiden sind: jede Gruppe von der verlangten Beschaffenheit ist entweder von $n + \frac{n(n - 1)}{1 \mathbin{.} 2}$ oder von $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ oder von $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1 + n$ unabhängigen infinitesimalen Transformationen erzeugt. \textit{Demnach giebt es, sobald $n > 2$ ist, sicher keine \textup{unendliche} continuirliche Gruppe, die unsre Forderungen erfüllt.} Das ist an und für sich schon ein beachtenswerthes Ergebniss.

Wir werden jetzt die drei Fälle, auf die wir geführt worden sind, einzeln behandeln.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{73}

Zuerst suchen wir alle Gruppen, die von gerade: $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ unabhängigen infinitesimalen Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{gathered}
P_\mu = p_\mu + \cdots, \quad U = \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots \\
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots \\
\range{\mu, k, \nu = 1 \ldots n; \; S_{k\nu} + S_{\nu k} = 0}
\end{gathered}
\right.
\end{equation}
erzeugt sind.

Zwischen den $S_{k\nu}$ und $U$ bestehen offenbar Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
(S_{k\nu} U) = 0, \quad (S_{k\nu} S_{j\mu}) = \varepsilon_{\nu j} S_{k\mu} - \varepsilon_{\nu\mu} S_{kj} - \varepsilon_{kj} S_{\nu\mu} + \varepsilon_{k\mu} S_{\nu j} \\
\range{k, \nu, j, \mu = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
wo $\varepsilon_{\nu j}$ für $\nu = j$ den Werth $1$, für $\nu \neq j$ den Werth $0$ besitzt. Ferner ist:
\Folio{322}{Kapitel 17}{lie-III-later}{\PrintNumber{322}{322}}\[
(P_\mu U) = P_\mu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \alpha_{k\nu}^{(\mu)} S_{k\nu},
\]
also, wenn wir die rechte Seite als neues $P_\mu$ einführen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-12}{}
\begin{equation}\tag{12}
(P_\mu U) = P_\mu \range{\mu = 1 \ldots n}.
\end{equation}

Um nunmehr die Coefficienten $\beta_{k\nu}$ und $\beta$ in der Gleichung:
\[
(P_\mu S_{j\tau}) = \varepsilon_{\mu j} P_\tau - \varepsilon_{\mu\tau} P_j + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \beta_{k\nu} S_{k\nu} + \beta U
\]
zu bestimmen, bilden wir die Identität:
\[
\bigl((P_\mu S_{j\tau}) U\bigr) + \bigl((S_{j\tau} U) P_\mu\bigr) + \bigl((U P_\mu) S_{j\tau}\bigr) = 0,
\]
die wegen \hyperlink{lie-tg-III-de-Kap-17-Eq-11}{(11)} und (12) die Form:
\[
\bigl((P_\mu S_{j\tau}) U\bigr) = (P_\mu S_{j\tau})
\]
erhält; demnach sind alle $\beta_{k\nu}, \beta$ gleich Null und wir haben einfach:
\hypertarget{lie-tg-III-de-Kap-17-Eq-13}{}
\begin{equation}\tag{13}
(P_\mu S_{j\tau}) = \varepsilon_{\mu j} P_\tau - \varepsilon_{\mu\tau} P_j \range{\mu, j, \tau = 1 \ldots n}.
\end{equation}

Jetzt sind noch die Ausdrücke:
\[
(P_\mu P_j) = \sum_{1}^{n}{}^{\nu} \gamma_\nu P_\nu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \gamma_{k\nu} S_{k\nu} + \gamma U
\]
zu berechnen. Zu diesem Zwecke bilden wir die Identität:
\[
\bigl((P_\mu P_j) U\bigr) + \bigl((P_j U) P_\mu\bigr) + \bigl((U P_\mu) P_j\bigr) = 0
\]
oder:
\[
\bigl((P_\mu P_j) U\bigr) = 2(P_\mu P_j)
\]
und finden so:
\hypertarget{lie-tg-III-de-Kap-17-Eq-14}{}
\begin{equation}\tag{14}
(P_\mu P_j) = 0 \range{\mu, j = 1 \ldots n}.
\end{equation}

Hiermit ist bewiesen, dass eine jede Gruppe von der Form (10) $\frac{n(n + 1)}{1 \mathbin{.} 2} + 1$ infinitesimale Transformationen $P_\mu, S_{k\nu}, U$ enthält, die durch die Relationen \hyperlink{lie-tg-III-de-Kap-17-Eq-11}{(11)} $\ldots$ (14) verknüpft sind, also durch genau dieselben Relationen, wie die infinitesimalen Transformationen der Gruppe:
\hypertarget{lie-tg-III-de-Kap-17-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
p_\mu, \quad x_k p_\nu - x_\nu p_k, \quad \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
\range{\mu, k, \nu = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
die aus den Euklidischen Bewegungen und den Aehnlichkeitstransformationen des $R_n$ besteht. Auf Grund des Theorems 110, S.~614 von Abschn. I können wir daher schliessen, dass jede Gruppe von der Form (10) mit der Gruppe (15) durch eine Punkttransformation des Raumes $x_1 \ldots x_n$ ähnlich ist.

Dasselbe Ergebniss hätten wir übrigens auch ohne die eben
\Folio{323}{Kapitel 17}{lie-III-later}{\PrintNumber{323}{323}}durchgeführten Rechnungen gewinnen können; da nämlich unter den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-17-Eq-10}{(10)} eine von der Form:
\[
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots
\]
vorkommt, so hätten wir ohne Weiteres das Theor. 111, Abschn. I, S. 618 anwenden können.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{74}

Jetzt suchen wir alle Gruppen, die von gerade $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1 + n$ infinitesimalen Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
P_\mu = p_\mu + \cdots, \quad U = \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots \\
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots \\
V_\mu = 2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 + \cdots \\
\range{\mu, k, \nu = 1 \ldots n; \; S_{k\nu} + S_{\nu k} = 0}
\end{gathered}
\right.
\end{equation}
erzeugt sind.

Zwischen den $V_\mu$ und den $S_{k\nu}$ und $U$ bestehen augenscheinlich Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
(V_\mu V_k) = 0, \quad (U V_\mu) = V_\mu, \quad (S_{jk} V_\mu) = \varepsilon_{k\mu} V_j - \varepsilon_{j\mu} V_k \\
\range{\mu, k, j = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
Ferner ist:
\[
(U S_{k\nu}) = \alpha_{k\nu 1} V_1 + \cdots + \alpha_{k\nu n} V_n,
\]
also, wenn wir $S_{k\nu} - \alpha_{k\nu 1} V_1 - \cdots - \alpha_{k\nu n} V_n$ als neues $S_{k\nu}$ einführen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-18}{}
\begin{equation}\tag{18}
(U S_{k\nu}) = 0 \range{k, \nu = \ldots n}.
\end{equation}

Zur Bestimmung der Coefficienten $\beta_\tau$ in den Gleichungen:
\[
(S_{kj} S_{\mu\nu}) = \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{j\nu} S_{k\mu} - \varepsilon_{k\mu} S_{j\nu} + \varepsilon_{k\nu} S_{j\mu} + \sum_{1}^{n}{}^{\tau} \beta_\tau V_\tau
\]
bilden wir die Identität:
\[
\bigl((S_{kj} S_{\mu\nu}) U\bigr) + \bigl((S_{\mu\nu} U) S_{kj}\bigr) + \bigl((U S_{kj}) S_{\mu\nu}\bigr) = 0,
\]
deren zweites und drittes Glied null werden; wir finden, dass alle $\beta_\tau$ null sind, und haben somit einfach:
\hypertarget{lie-tg-III-de-Kap-17-Eq-19}{}
\begin{equation}\tag{19}
\left\{
\begin{gathered}
(S_{kj} S_{\mu\nu}) = \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{j\nu} S_{k\mu} - \varepsilon_{k\mu} S_{j\nu} + \varepsilon_{k\nu} S_{j\mu} \\
\range{k, j, \mu, \nu = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}

Jetzt müssen wir noch die $P_\mu$ so normiren, dass die übrigen Relationen eine möglichst einfache Form erhalten.

\Folio{324}{Kapitel 17}{lie-III-later}{\PrintNumber{324}{324}}
Es ist:
\[
(P_\mu U) = P_\mu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \gamma_{k\nu} S_{k\nu} + \gamma U + \sum_{1}^{n}{}^{\tau} \gamma_\tau V_\tau,
\]
führen wir daher:
\[
P_\mu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \gamma_{k\nu} S_{k\nu} + \gamma U + \tfrac{1}{2} \sum_{1}^{n}{}^{\tau} \gamma_\tau V_\tau
\]
als neues $P_\mu$ ein, so bekommen wir:
\hypertarget{lie-tg-III-de-Kap-17-Eq-20}{}
\begin{equation}\tag{20}
(P_\mu U) = P_\mu \range{\mu = 1 \ldots n}.
\end{equation}
Ferner bilden wir die Identität:
\[
\bigl((P_k S_{\mu\nu}) U\bigr) + \bigl((S_{\mu\nu} U) P_k\bigr) + \bigl((U P_k) S_{\mu\nu}\bigr) = 0,
\]
die sich wegen \hyperlink{lie-tg-III-de-Kap-17-Eq-18}{(18)} und (20) auf:
\[
\bigl((P_k S_{\mu\nu}) U\bigr) = (P_k S_{\mu\nu})
\]
reducirt; aus ihr ergiebt sich sofort:
\hypertarget{lie-tg-III-de-Kap-17-Eq-21}{}
\begin{equation}\tag{21}
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu \range{k, \mu, \nu = 1 \ldots n}.
\end{equation}
In derselben Weise liefert die Identität:
\[
\bigl((P_k V_\nu) U\bigr) + \bigl((V_\nu U) P_k\bigr) + \bigl((U P_k) V_\nu\bigr) = 0,
\]
deren zwei letzte Glieder sich aufheben, die Relation:
\hypertarget{lie-tg-III-de-Kap-17-Eq-22}{}
\begin{equation}\tag{22}
(P_k V_\nu) = 2 \varepsilon_{k\nu} U + 2 S_{\nu k} \range{k, \nu = 1 \ldots n}
\end{equation}
Endlich zeigt die Identität:
\[
\bigl((P_k P_\nu) U\bigr) + (P_\nu P_k) - (P_k P_\nu) = 0,
\]
dass die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-23}{}
\begin{equation}\tag{23}
(P_k P_\nu) = 0 \range{k, \nu = 1 \ldots n}
\end{equation}
bestehen.

Jede Gruppe von der Form (16) enthält demnach $\frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}$ infinitesimale Transformationen: $P_\mu,\allowbreak{} S_{k\nu},\allowbreak{} U,\allowbreak{} V_j$, die in den Beziehungen: (17) $\ldots$ (23) stehen; genau in denselben Beziehungen stehen aber auch die infinitesimalen Transformationen der Gruppe:
\hypertarget{lie-tg-III-de-Kap-17-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{gathered}
p_\mu, \quad x_k p_\nu - x_\nu p_k, \quad \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
2 x_j \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_j \sum_{1}^{n}{}^{\tau} x_\tau^2,
\end{gathered}
\right.
\end{equation}
aus dem schon oben benutzten Theor. 110 auf S.~614 von Abschn. I ergiebt sich daher, dass jede Gruppe von der Form (16) mit der Gruppe (24) durch eine Punkttransformation des Raumes $x_1 \ldots x_n$ ähnlich ist.

\Folio{325}{Kapitel 17}{lie-III-later}{\PrintNumber{325}{325}}
Hätten wir das Theor. 111, Abschn. I, S. 618 benutzen wollen, so wären wir zu diesem Ergebnisse ohne alle Rechnung gelangt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{75}

Es handelt sich schliesslich noch um die Bestimmung aller Gruppen, die von gerade $n + \frac{n(n - 1)}{1 \mathbin{.} 2}$ unabhängigen infinitesimalen Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{gathered}
\begin{aligned}
P_\nu &= p_\nu + \cdots \\
S_{k\nu} &= x_k p_\nu - x_\nu p_k + \cdots
\end{aligned} \\
\range{k, \nu = 1 \ldots n; \; S_{k\nu} + S_{\nu k} = 0}
\end{gathered}
\right.
\end{equation}
erzeugt sind\EDNote{fn38}{325}{*)}{Bei der Behandlung dieses Falles (im norwegischen Archive, Bd. X, S. 399 ff., 1885) sah sich \gesperrt{Lie} veranlasst, zwischen geradem und ungeradem $n$ zu unterscheiden. Bald darauf (1886) fand \gesperrt{Engel}, dass diese Unterscheidung unnöthig ist und auf dem im Texte befolgten Wege vermieden werden kann; diesen Weg hat dann auch \gesperrt{Lie} in seinen Seminarvorträgen an der Universität Leipzig benutzt. Neuerdings hat \gesperrt{Killing} ebenfalls die Aufgabe erledigt, ohne die Unterscheidung zwischen geradem und ungeradem $n$ einzuführen, aber sonderbarerweise erwähnt er dabei \gesperrt{Lies} viel ältere Lösung der Aufgabe gar nicht (s. Crelles Journal, Bd. 109, S. 179 ff., 1892). --- In der citirten Arbeit giebt Herr \gesperrt{Killing} drei Begründungen der \gesperrt{Riemann}schen Theorie der Grundlagen der Geometrie. Diese drei Behandlungen sind indess sehr wenig originell, da sie sich auf \gesperrt{Lipschitzs} und in noch grösserer Ausdehnung auf \gesperrt{Lies} Untersuchungen stützen. Herrn \gesperrt{Killings} Behandlung des \gesperrt{Riemann-Helmholtz}schen Problems enthält mehrere grobe Fehler. --- Wir wollen übrigens nicht unerwähnt lassen, dass die folgenden Rechnungen auch für $n = 2$ zur Bestimmung aller Gruppen von der Form (25) führen.}. Die Zahl $n$ wird $> 2$ vorausgesetzt.

Von vornherein ist klar, dass zwischen den $S_{k\nu}$ Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-26}{}
\begin{equation}\tag{26}
\left\{
\begin{gathered}
(S_{jk} S_{\mu\nu}) = \varepsilon_{k\mu} S_{j\nu} - \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{k\nu} S_{j\mu} + \varepsilon_{j\nu} S_{k\mu} \\
\range{j, k, \mu, \nu = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
bestehen, wo $\varepsilon_{k\mu}$ verschwindet oder gleich Eins ist, jenachdem $k$ und $\mu$ verschieden oder gleich sind. Unter diesen Relationen merken wir uns die folgenden noch besonders an:
\hypertarget{lie-tg-III-de-Kap-17-Eq-26p}{}
\begin{equation}\tag{26$'$}
(S_{1k} S_{1,2}) = S_{2k}, \quad (S_{2k} S_{1,2}) = - S_{1k}, \quad (S_{1k} S_{k2}) = S_{1,2},
\end{equation}
wo $k$ natürlich grösser als $2$ sein muss. Ausserdem ist zu beachten, dass $S_{jk}$, mit zwei verschiedenen $S$ combinirt, stets verschiedenes ergiebt, es sei denn, dass beide Male Null herauskomme.

Unser Bestreben muss jetzt sein, die Relationen, durch die jedes $P_\nu$ mit den $S_{jk}$ und mit den übrigen $P_\nu$ verknüpft ist, auf möglichst einfache Formen zu bringen. Wir werden das erreichen, indem wir
\Folio{326}{Kapitel 17}{lie-III-later}{\PrintNumber{326}{326}}die $P_\nu$ in geeigneter Weise normiren, das heisst, indem wir an Stelle jedes $P_\nu$ einen geeigneten Ausdruck von der Form:
\[
P_\nu + \sum_{\mu\tau}^{1 \ldots n} h_{\nu\mu\tau} S_{\mu\tau} \quad (h_{\nu\mu\tau} + h_{\nu\tau\mu} = 0)
\]
als neues $P_\nu$ einführen (vgl. Abschn. I, S. 610).

Es bestehen Relationen von der Form:
\begin{align*}
(P_1 S_{12}) &= \phantom{-} P_2 + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} \alpha_{kj} S_{kj} \\
(P_2 S_{12}) &= - P_1 - \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} \beta_{kj} S_{kj};
\end{align*}
führen wir in diesen:
\begin{align*}
P_1 &+ \beta_{1,2} S_{1,2} + \sum_{3}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} \beta_{kj} S_{kj} \\
P_2 &+ \alpha_{1,2} S_{1,2} + \sum_{3}^{n-1}{}^{j} \sum_{k+1}^{n}{}^{j} \alpha_{kj} S_{kj}
\end{align*}
als neue $P_1$ und $P_2$ ein, so erhalten wir:
\begin{align*}
(P_1 S_{1,2}) &= \phantom{-} P_2 + \sum_{3}^{n}{}^{j} \{\alpha_{1j} S_{1j} + \alpha_{2j} S_{2j}\} \\
(P_2 S_{1,2}) &= - P_1 - \sum_{3}^{n}{}^{j} \{\beta_{1j} S_{1j} + \beta_{2j} S_{2j}\}.
\end{align*}
Um eine noch grössere Vereinfachung zu erreichen, setzen wir:
\begin{align*}
P_1' &= P_1 + \sum_{3}^{n}{}^{j} \{\lambda_{1j} S_{1j} + \lambda_{2j} S_{2j}\} \\
P_2' &= P_2 + \sum_{3}^{n}{}^{j} \{\mu_{1j} S_{1j} + \mu_{2j} S_{2j}\}
\end{align*}
und bekommen:
\begin{align*}
(P_1' S_{1,2}) &= \phantom{-} P_2' + \sum_{3}^{n}{}^{j} \{(\alpha_{1j} - \lambda_{2j} - \mu_{1j}) S_{1j} +{} \\
&\phantom{= \phantom{-} P_2' + \sum_{3}^{n}{}^{j} \{} + (\alpha_{2j} + \lambda_{1j} - \mu_{2j}) S_{2j}\} \\
(P_2' S_{1,2}) &= - P_1' - \sum_{3}^{n}{}^{j} \{(\beta_{1j} - \lambda_{1j} + \mu_{2j}) S_{1j} +{} \\
&\phantom{= - P_1' - \sum_{3}^{n}{}^{j} \{} + (\beta_{2j} - \lambda_{2j} - \mu_{1j}) S_{2j}\}.
\end{align*}
\Folio{327}{Kapitel 17}{lie-III-later}{\PrintNumber{327}{327}}Offenbar können wir hier nicht alle Coefficienten zum Verschwinden bringen, wir wählen daher die $\lambda$ und $\mu$ so, dass die Gleichungen:
\[
\lambda_{2j} + \mu_{1j} = \alpha_{1j}, \quad \mu_{2j} - \lambda_{1j} = \alpha_{2j} \range{j = 3 \ldots n}
\]
erfüllt werden, auf diese Weise ergiebt sich wenigstens: $(P'_1 S_{1,2}) = P'_2$. Lassen wir jetzt noch die Striche weg und denken wir uns ausserdem $P_3 \ldots P_n$ durch die Gleichungen: $(P_1 S_{1k}) = P_k$ bestimmt, so haben wir die Relationen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{aligned}
(P_1 S_{1,2}) &= P_2, \quad (P_1 S_{1k}) = P_k \range{k = 3 \ldots n} \\
(P_2 S_{1,2}) &= - P_1 - \sum_{3}^{n}{}^{j} (\beta'_{1j} S_{1j} + \beta'_{2j} S_{2j}).
\end{aligned}\right.
\end{equation}

Durch das angewendete Verfahren sind alle $P$ soweit normirt, dass uns nur noch $2(n - 2)$ willkürliche Parameter zur Verfügung stehen; setzen wir nämlich:
\[
\overline{P}_1 = P_1 + \sum_{3}^{n}{}^{j} (\varrho_{1j} S_{1j} + \varrho_{2j} S_{2j})
\]
und daher den Relationen \hyperlink{lie-tg-III-de-Kap-17-Eq-27}{(27)} entsprechend:
\begin{gather*}
\begin{aligned}
\overline{P}_2 &= (\overline{P}_1 S_{1,2}) = P_2 - \sum_{3}^{n}{}^{j} (\varrho_{2j} S_{1j} - \varrho_{1j} S_{2j}) \\
\overline{P}_k &= (\overline{P}_1 S_{1k}) = P_k + \varrho_{2k} S_{1,2} + \sum_{3}^{n}{}^{j} \varrho_{1j} S_{kj}
\end{aligned} \\
\range{k = 3 \ldots n},
\end{gather*}
so bekommen wir:
\[
(\overline{P}_2 S_{1,2}) = - \overline{P}_1 - \sum_{3}^{n}{}^{j} (\beta'_{1j} S_{1j} + \beta'_{2j} S_{2j}),
\]
das heisst: die Gleichungen \hyperlink{lie-tg-III-de-Kap-17-Eq-27}{(27)} behalten bei Einführung von $\overline{P}_1 \allowbreak{}\ldots \overline{P}_n$ ihre Form, welche Werthe auch die Parameter $\varrho_{1j}$, $\varrho_{2j}$ haben mögen.

Um die $\varrho_{1j}$ zu verwerthen, benutzen wir die $n - 2$ Gleichungen:
\[
(P_1 S_{2k}) = \sum_{1}^{n-1}{}^{i} \sum_{i+1}^{n}{}^{j} \alpha_{ij}^{(k)} S_{ij} \range{k > 2},
\]
aus denen sich ergiebt:
\[
(\overline{P}_1 S_{2k}) = (P_1 S_{2k}) - \varrho_{1k} S_{1,2} + \sum_{3}^{n}{}^{j} \varrho_{2j} S_{kj};
\]
indem wir $\varrho_{1k} = \alpha_{1,2}^{(k)}$ setzen, erreichen wir, dass die $n - 2$ Ausdrücke $(\overline{P}_1 S_{2k})$ von $S_{1,2}$ frei werden.

\Folio{328}{Kapitel 17}{lie-III-later}{\PrintNumber{328}{328}}
Nicht so bequem lassen sich die $\varrho_{2k}$ verwerthen; wenn $n > 3$ ist, können wir sie allerdings benutzen, um die Ausdrücke $(\overline{P}_1 S_{2k})$ zu vereinfachen, ist aber $n = 3$, so geht das nicht. In diesem Falle wird nämlich:
\[
(\overline{P}_1 S_{2,3}) = (P_1 S_{2,3}) - \varrho_{1,3} S_{1,2},
\]
also hängt der Ausdruck $(\overline{P}_1 S_{2,3})$ von $\varrho_{2,3}$ gar nicht ab, ja man kann sich sogar leicht überzeugen, dass für $n = 3$ überhaupt alle neun Ausdrücke $(\overline{P}_k S_{\mu\nu})$ von $\varrho_{2,3}$ frei werden. Wollen wir daher den Fall $n = 3$ zugleich mit dem Falle $n > 3$ erledigen, so dürfen wir die $\varrho_{2j}$ nicht zur Vereinfachung der $(\overline{P}_k S_{\mu\nu})$ benutzen, sondern zur Vereinfachung der $(P_k P_\nu)$.

Es besteht eine Relation von der Form:
\[
(P_1 P_2) = \sum_{1}^{n}{}^{\nu} a_\nu P_\nu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} b_{kj} S_{kj};
\]
bei Einführung der $\overline{P}$ erhält diese die Gestalt:
\[
(P_1 \overline{P}_2) = \sum_{1}^{n}{}^{\nu} a_\nu \overline{P}_\nu - 2 \sum_{3}^{n}{}^{j} \varrho_{2j} \overline{P}_j + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} b'_{kj} S_{kj},
\]
durch geeignete Wahl der $\varrho_{2j}$ können wir es somit dahin bringen, dass $(\overline{P}_1 \overline{P}_2)$ von $\overline{P}_3 \allowbreak{}\ldots \overline{P}_n$ frei wird, dabei ist es ganz gleichgültig, ob $n = 3$ oder $> 3$ ist.

Nachdem wir auf diese Weise alle verfügbaren Parameter untergebracht haben, lassen wir die Striche über den $P_\nu$ weg; zwischen $P_1 \ldots P_n$ und $S_{1,2},\allowbreak{} S_{1,3},\allowbreak{} \allowbreak{}\ldots S_{1n}$ haben wir dann die Relationen \hyperlink{lie-tg-III-de-Kap-17-Eq-27}{(27)} und ausserdem wissen wir, dass alle $(P_1 S_{2k})$ $(k > 2)$ von $S_{1,2}$ frei sind, sowie dass $(P_1 P_2)$ jedenfalls $P_3 \ldots P_n$ nicht enthält. Da alle $P_\nu$ vollständig normirt sind, müssen wir nunmehr die übrigen Relationen zwischen den $\frac{n(n+1)}{1 \mathbin{.} 2}$ infinitesimalen Transformationen $P_\nu, S_{kj}$ durch Bildung Jacobischer Identitäten erhalten.

Zunächst bilden wir für $k > 2$ die beiden Identitäten:
\hypertarget{lie-tg-III-de-Kap-17-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{aligned}
&\bigl((P_1 S_{2k}) S_{1,2}\bigr) + P_k - (P_2 S_{2k}) = 0 \\
&\bigl((P_2 S_{1k}) S_{1,2}\bigr) - (P_2 S_{2k}) + P_k + {} \\
&\qquad\qquad\qquad {} + \sum_{3}^{n}{}^{j} \beta'_{1j} S_{kj} + \beta'_{2k} S_{1,2}.
\end{aligned}\right.
\end{equation}
Von diesen zeigt die erste, dass $(P_2 S_{2k})$ die Form hat:
\hypertarget{lie-tg-III-de-Kap-17-Eq-29}{}
\begin{equation}\tag{29}
(P_2 S_{2k}) = P_k + \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{1j} + \gamma_{2j} S_{2j}),
\end{equation}
\Folio{329}{Kapitel 17}{lie-III-later}{\PrintNumber{329}{329}}denn der Ausdruck $\bigl((P_1 S_{2k}) S_{12}\bigr)$ ist von den $P_\nu$ frei und enthält höchstens solche $S_{\mu\nu}$, bei denen ein Zeiger gleich 1 oder gleich 2 ist, $S_{1,2}$ dagegen enthält er nicht. Da von dem Ausdruck $\bigl((P_2 S_{1k}) S_{1,2}\bigr)$ dasselbe gilt, so zeigt die zweite der Identitäten \hyperlink{lie-tg-III-de-Kap-17-Eq-28}{(28)}, dass alle $\beta'_{2k}$ null sind und dass im Falle $n > 3$ zugleich alle $\beta'_{1j}$ verschwinden. Folglich hat der Ausdruck für $(P_2 S_{1,2})$ die einfache Gestalt:
\hypertarget{lie-tg-III-de-Kap-17-Eq-27p}{}
\begin{equation}\tag{27'}
(P_2 S_{1,2}) = - P_1 - \beta S_{1,3},
\end{equation}
wo $\beta$ jedenfalls dann gleich Null ist, wenn $n > 3$, zugleich erhalten die Relationen \hyperlink{lie-tg-III-de-Kap-17-Eq-28}{(28)} die Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-28p}{}
\begin{equation}\tag{28'}
\bigl((P_1 S_{2k}) S_{1,2}\bigr) = \bigl((P_2 S_{1k}) S_{1,2}\bigr) = (P_2 S_{2k}) - P_k.
\end{equation}

Um die $\gamma_{1j}$ und $\gamma_{2j}$ zu bestimmen, bilden wir die beiden Identitäten zwischen $P_1, S_{1k}, S_{1,2}$ und zwischen: $P_2, S_{2k}, S_{1,2}$; sie lauten:
\hypertarget{lie-tg-III-de-Kap-17-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{aligned}
&(P_k S_{1,2}) - (P_1 S_{2k}) - (P_2 S_{1k}) = 0 \\
&\bigl((P_2 S_{2k}) S_{1,2}\bigr) + (P_2 S_{1k}) + (P_1 S_{2k}) - \beta \mathbin{.} \varepsilon_{k3} S_{1,2} = 0.
\end{aligned}\right.
\end{equation}
Nun ist in Folge von \hyperlink{lie-tg-III-de-Kap-17-Eq-29}{(29)}:
\[
\bigl((P_2 S_{2k}) S_{1,2}\bigr) = (P_k S_{1,2}) + \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{2j} - \gamma_{2j} S_{1j}),
\]
also ergiebt sich aus \hyperlink{lie-tg-III-de-Kap-17-Eq-30}{(30)}:
\begin{align*}
(P_k S_{1,2}) &= (P_1 S_{2k}) + (P_2 S_{1k}) \\
&= \frac{1}{2} \beta \mathbin{.} \varepsilon_{k3} S_{1,2} + \frac{1}{2} \sum_{3}^{n}{}^{j} (\gamma_{2j} S_{1j} - \gamma_{1j} S_{2j}).
\end{align*}
Hieraus folgt:
\[
\bigl((P_1 S_{2k}) S_{1,2}\bigr) + \bigl((P_2 S_{1k}) S_{1,2}\bigr) = \frac{1}{2} \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{1j} + \gamma_{2j} S_{2j}),
\]
nach $(28')$ und (29) hat aber die linke Seite dieser Gleichung den Werth:
\[
2(P_2 S_{2k}) - 2 P_k = 2 \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{1j} + \gamma_{2j} S_{2j}),
\]
mithin verschwinden die $\gamma_{1j}$ und $\gamma_{2j}$ sämmtlich und wir haben:
\hypertarget{lie-tg-III-de-Kap-17-Eq-31}{}
\begin{equation}\tag{31}
\left\{\begin{gathered}
(P_2 S_{2k}) = P_k \\
(P_1 S_{2k}) + (P_2 S_{1k}) = (P_k S_{1,2}) = \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} \\
\range{k > 2}.
\end{gathered}\right.
\end{equation}

Jetzt bilden wir die nachstehenden Identitäten:
\hypertarget{lie-tg-III-de-Kap-17-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{aligned}
&\bigl((P_k S_{1k}) S_{1,2}\bigr) - (P_k S_{2k}) + \frac{1}{2} \beta \varepsilon_{k3} S_{2k} = 0 \\
&\bigl((P_k S_{2k}) S_{1,2}\bigr) + (P_k S_{1k}) - \frac{1}{2} \beta \varepsilon_{k3} S_{1k} = 0
\end{aligned}\right.
\end{equation}
\Folio{330}{Kapitel 17}{lie-III-later}{\PrintNumber{330}{330}}
\hypertarget{lie-tg-III-de-Kap-17-Eq-33}{}
\begin{equation}\tag{33}
\left\{\begin{aligned}
&\bigl((P_1 S_{2k}) S_{1k}\bigr) - P_2 &&{} - (P_k S_{2k}) = 0 \\
&\bigl((P_2 S_{1k}) S_{2k}\bigr) - P_1 - \beta S_{1,3} &&{} - (P_k S_{1k}) = 0
\end{aligned}\right.
\end{equation}
\hypertarget{lie-tg-III-de-Kap-17-Eq-34}{}
\begin{equation}\tag{34}
\bigl((P_k S_{1k}) S_{2k}\bigr) + \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} - \bigl((P_k S_{2k}) S_{1k}\bigr) = 0,
\end{equation}
in denen natürlich $k > 2$ angenommen wird.

Aus der ersten der Identitäten \hyperlink{lie-tg-III-de-Kap-17-Eq-32}{(32)} geht hervor, dass $(P_k S_{2k})$ die Form hat:
\hypertarget{lie-tg-III-de-Kap-17-Eq-35}{}
\begin{equation}\tag{35}
(P_k S_{2k}) = - P_2 + \sum_{3}^{n}{}^{j} (h_{1j}^{(k)} S_{1j} + h_{2j}^{(k)} S_{2j}),
\end{equation}
hier ist aber jedenfalls $h_{2k}^{(k)}$ gleich Null; da nämlich $(P_1 S_{2k})$ von $S_{1,2}$ frei ist, so ist $\bigl((P_1 S_{2k}) S_{1k}\bigr)$ von $S_{2k}$ frei, die erste der Identitäten \hyperlink{lie-tg-III-de-Kap-17-Eq-33}{(33)} zeigt in Folge dessen, dass auch $(P_k S_{2k})$ das $S_{2k}$ nicht enthält.

Wird der Werth von $(P_k S_{2k})$ in die zweite der Identitäten \hyperlink{lie-tg-III-de-Kap-17-Eq-32}{(32)} eingesetzt, so kommt:
\hypertarget{lie-tg-III-de-Kap-17-Eq-36}{}
\begin{equation}\tag{36}
\left\{\begin{aligned}
(P_k S_{1k}) &= - P_1 - \beta S_{1,3} + \frac{1}{2} \beta \varepsilon_{k3} S_{1k} + {} \\
&\qquad\qquad {} + \sum_{3}^{n}{}^{j} (h_{2j}^{(k)} S_{1j} - h_{1j}^{(k)} S_{2j});
\end{aligned}\right.
\end{equation}
werden endlich die Werthe von $(P_k S_{1k})$ und $(P_k S_{2k})$ in \hyperlink{lie-tg-III-de-Kap-17-Eq-34}{(34)} eingesetzt, so ergiebt sich:
\begin{gather*}
- (P_1 S_{2k}) + \beta \varepsilon_{k3} S_{1,2} - \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj} + {} \\
{} + \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} + (P_2 S_{1k}) - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj} = 0,
\end{gather*}
denn $h_{2k}^{(k)}$ ist ja gleich Null. Wir finden somit:
\[
(P_1 S_{2k}) - (P_2 S_{1k}) = \beta \varepsilon_{k3} S_{1,2} - 2 \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj},
\]
also mit Benutzung von \hyperlink{lie-tg-III-de-Kap-17-Eq-31}{(31)}:
\[
(P_1 S_{2k}) = \frac{3}{4} \beta \varepsilon_{k3} S_{1,2} - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj};
\]
da aber $(P_1 S_{2k})$ von $S_{1,2}$ frei ist, auch im Falle $n = 3$, so muss $\beta$ auch im Falle $n = 3$ verschwinden und wir bekommen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-37}{}
\begin{equation}\tag{37}
\left\{\begin{aligned}
&(P_1 S_{2k}) = - (P_2 S_{1k}) = - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj} \\
&(P_2 S_{12}) = - P_{1j}, \quad (P_k S_{12}) = 0 \range{k > 3}.
\end{aligned}\right.
\end{equation}
Aus (33) erhalten wir ausserdem noch:
\Folio{331}{Kapitel 17}{lie-III-later}{\PrintNumber{331}{331}}
\begin{align*}
(P_k S_{1k}) &= - P_1 - \sum_{1}^{n}{}^{j} (1 - \varepsilon_{kj}) h_{1j}^{(k)} S_{2j} \\
(P_k S_{2k}) &= - P_2 + \sum_{1}^{n}{}^{j} (1 - \varepsilon_{kj}) h_{1j}^{(k)} S_{1j},
\end{align*}
was mit \hyperlink{lie-tg-III-de-Kap-17-Eq-35}{(35)} und (36) verglichen zeigt, dass alle $h_{2j}^{(k)}$ und alle $h_{1k}^{(k)}$ verschwinden.

Dass auch alle $h_{1j}^{(k)}$ null sind, in denen $k$ und $j$ verschiedene Werthe haben, ist nicht schwer zu beweisen; nöthig ist das natürlich nur für $n > 3$.

Um den Nachweis zu führen, bilden wir die Identitäten:
\begin{gather*}
\bigl((P_1 S_{2k}) S_{2\mu}\bigr) + (P_1 S_{k\mu}) - \bigl((P_1 S_{2\mu}) S_{2k}\bigr) = 0 \\
\bigl((P_2 S_{1k}) S_{1\mu}\bigr) + (P_2 S_{k\mu}) - \bigl((P_2 S_{1\mu}) S_{1k}\bigr) = 0,
\end{gather*}
in denen $k$ und $\mu$ zwei von einander verschiedene Zahlen bedeuten, die beide grösser als 2 sind. Wir finden:
\begin{align*}
(P_1 S_{k\mu}) &= h_{1\mu}^{(k)} S_{2k} - h_{1k}^{(\mu)} S_{2\mu} \\
(P_2 S_{k\mu}) &= h_{1k}^{(\mu)} S_{1\mu} - h_{1\mu}^{(k)} S_{1k}
\end{align*}
und setzen diese Werthe in die Identität zwischen $P_1, P_2, S_{k\mu}$ ein, was mit Berücksichtigung von \hyperlink{lie-tg-III-de-Kap-17-Eq-27}{(27)} und (31) liefert:
\[
\bigl((P_1 P_2) S_{k\mu}\bigr) + 2 h_{1\mu}^{(k)} P_k - 2 h_{1k}^{(u)} P_\mu = 0;
\]
da aber $(P_1 P_2)$ von $P_3 \ldots P_n$ frei ist, so enthält der Ausdruck $\bigl((P_1 P_2) S_{k\mu}\bigr)$ überhaupt keine Glieder mit $P_1 \ldots P_n$, es ergiebt sich also:
\[
h_{1\mu}^{(k)} = h_{1k}^{(\mu)} = 0.
\]
Demnach sind wirklich auch alle $h_{1j}^{(k)} = 0$, das heisst, es bestehen Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-38}{}
\begin{equation}\tag{38}
\left\{\begin{gathered}
(P_1 S_{1,2}) = \phantom{-} P_2, \quad (P_1 S_{1k}) = P_k, \quad (P_1 S_{2k}) = 0 \\
(P_2 S_{1,2}) = - P_1, \quad (P_2 S_{2k}) = P_k, \quad (P_2 S_{1k}) = 0 \\
(P_1 S_{k\mu}) = (P_2 S_{k\mu}) = (P_k S_{1,2}) = 0 \\
(P_k S_{1k}) = - P_1, \quad (P_k S_{2k}) = - P_2 \\
\range{k, \mu > 2;\; k \neq \mu}.
\end{gathered}\right.
\end{equation}

Für den Fall $n = 3$ sind hierin bereits alle Relationen zwischen je einem $P_\nu$ und je einem $S_{k\mu}$ enthalten. Um diese Relationen auch für $n > 3$ alle zu bekommen, bilden wir die Identitäten:
\begin{alignat*}{3}
&\bigl((P_1 S_{1k}) S_{\mu\nu}\bigr) &&{} + 0     &&{} + 0 = 0 \\
&\bigl((P_1 S_{1k}) S_{k\nu}\bigr)   &&{} - P_\nu &&{} + 0 = 0,
\end{alignat*}
\Folio{332}{Kapitel 17}{lie-III-later}{\PrintNumber{332}{332}}in denen $k, \mu, \nu$ irgend drei von einander und von 1 verschiedene Zahlen bedeuten; wegen \hyperlink{lie-tg-III-de-Kap-17-Eq-38}{(38)} ergiebt sich hieraus:
\[
(P_k S_{\mu\nu}) = 0, \quad (P_k S_{k\nu}) = P_\nu.
\]
Damit sind die gewünschten Relationen auch für $n > 3$ sämmtlich bestimmt; sie lassen sich augenscheinlich in die einzige Gleichung:
\hypertarget{lie-tg-III-de-Kap-17-Eq-39}{}
\begin{equation}\tag{39}
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu \range{k, \mu, \nu = 1 \ldots n}
\end{equation}
zusammenfassen.

Jetzt sind nur noch die Ausdrücke $(P_k P_\nu)$ zu berechnen.

Die Identität:
\[
\bigl((P_1 P_2) S_{1,2}\bigr) + 0 + 0 = 0
\]
zeigt, dass $(P_1 P_2)$ auch von $P_1$ und $P_2$ frei ist, dass es also überhaupt kein $P$ enthält; zugleich ist klar, dass in $(P_1 P_2)$ kein $S_{kj}$ mit einem Zeiger 1 oder 2 vorkommen kann, mit alleiniger Ausnahme von $S_{1,2}$. Wenn daher $n = 3$ ist, so haben wir: $(P_1 P_2) = a S_{1,2}$.

Ist $n > 3$, so bilden wir die Identität:
\[
\bigl((P_1 P_2) S_{\mu\nu}\bigr) = 0 \range{\mu, \nu > 2;\; \mu \neq \nu}.
\]
Wäre $n > 4$, so würde hieraus sofort folgen: $(P_1 P_2) = a S_{1,2}$, im Falle $n = 4$ ergiebt sich jedoch blos, dass
\hypertarget{lie-tg-III-de-Kap-17-Eq-40}{}
\begin{equation}\tag{40}
(P_1 P_2) = a S_{1,2} + b S_{3,4}
\end{equation}
sein muss. In dieser Gleichung sind daher alle möglichen Fälle zusammengefasst, wenn wir nur berücksichtigen, dass $b$ für $n = 3$ und $n > 4$ stets null ist.

Aus den Identitäten:
\begin{gather*}
\bigl((P_1 P_2) S_{1,3}\bigr) + (P_2 P_3) = 0 \\
\bigl((P_1 P_2) S_{2,3}\bigr) + (P_3 P_1) = 0
\end{gather*}
folgt nunmehr:
\begin{align*}
(P_2 P_3) &= a S_{2,3} + b S_{1,4} \\
(P_3 P_1) &= a S_{3,1} + b S_{2,4}
\end{align*}
und demnach:
\[
0 = \bigl((P_1 P_2) P_3\bigr) + \bigl((P_2 P_3) P_1\bigr) + \bigl((P_3 P_1) P_2\bigr) = - 3 b P_4,
\]
das heisst, $b$ verschwindet auch für $n = 4$.

Es ist also: $(P_1 P_2) = a S_{1,2}$, schliesslich zeigen noch die Identitäten:
\begin{gather*}
\bigl((P_1 P_2) S_{2k}\bigr) - (P_1 P_k) = 0 \\
\bigl((P_k P_1) S_{1\nu}\bigr) - (P_k P_\nu) = 0,
\end{gather*}
dass die Gleichungen:
\[
(P_1 P_k) = a S_{1k}, \quad (P_k P_\nu) = a S_{k\nu}
\]
gelten. In den Gleichungen:
\Folio{333}{Kapitel 17}{lie-III-later}{\PrintNumber{333}{333}}
\hypertarget{lie-tg-III-de-Kap-17-Eq-41}{}
\begin{equation}\tag{41}
(P_k P_\nu) = a S_{k\nu} \range{k, \nu = 1 \ldots n}
\end{equation}
sind daher alle Relationen zwischen je zwei von den $P_\nu$ enthalten.

Die Grösse $a$ kann verschwinden, braucht es aber nicht.

Ist $a = 0$, so sind die $\frac{n(n + 1)}{1 \mathbin{.} 2}$ infinitesimalen Transformationen $P_\nu, P_{k\mu}$
durch die einfachen Relationen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-42}{}
\begin{equation}\tag{42}
\begin{gathered}
\left\{
\begin{gathered}
(S_{jk} S_{\mu\nu}) = \varepsilon_{k\mu} S_{j\nu} - \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{k\nu} S_{j\mu} + \varepsilon_{j\nu} S_{k\mu} \\
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu, \quad (P_k P_\nu) = 0
\end{gathered}
\right. \\
\range{j, k, \mu, \nu = 1 \ldots n}
\end{gathered}
\end{equation}
verknüpft, also genau durch dieselben Relationen wie die infinitesimalen Transformationen der Gruppe:
\hypertarget{lie-tg-III-de-Kap-17-Eq-43}{}
\begin{equation}\tag{43}
p_\nu,\; x_k p_\nu - x_\nu p_k \range{\nu, k = 1 \ldots n}
\end{equation}
aller Euklidischen Bewegungen des $R_n$. Nach dem Theorem 110 auf S.~614 von Abschn. I ist daher in diesem Falle die Gruppe $P_\nu, S_{k\mu}$ mit der Gruppe (43) durch eine Punkttransformation des Raumes $x_1 \ldots x_n$ ähnlich.

Ist dagegen $a \neq 0$, so führen wir $\frac{1}{\sqrt{a}} P_\nu$ als neues $P_\nu$ ein und haben dann zwischen den $\frac{n(n + 1)}{1 \mathbin{.} 2}$ infinitesimalen Transformationen $P_\nu, S_{k\mu}$ die Relationen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{gathered}
(S_{jk} S_{\mu\nu}) = \varepsilon_{k\mu} S_{j\nu} - \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{k\nu} S_{j\mu} + \varepsilon_{j\nu} S_{k\mu} \\
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu, \quad (P_k P_\nu) = S_{k\nu} \\
\range{j, k, \mu, \nu = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
Genau dieselben Relationen bestehen aber zwischen den infinitesimalen Transformationen einer schon auf \mbox{\hyperlink{lie-tg-III-de-S-289}{S.~289}} erwähnten Gruppe, nämlich zwischen den $\frac{n(n + 1)}{1 \mathbin{.} 2}$ unabhängigen infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-45}{}
\begin{equation}\tag{45}
p_\nu - x_\nu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_k p_\nu - x_\nu p_k \range{k, \nu = 1 \ldots n},
\end{equation}
der grössten continuirlichen projectiven Gruppe des $R_n$, bei der die $(n - 1)$-fach ausgedehnte Mannigfaltigkeit zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-17-Eq-46}{}
\begin{equation}\tag{46}
x_1^2 + \cdots + x_n^2 = 1
\end{equation}
invariant bleibt. Dem vorhin benutzten Theorem zufolge ist daher für $a \neq 0$ die Gruppe $P_k, S_{\mu\nu}$ mit der Gruppe (45) durch eine Punkttransformation des Raumes $x_1 \ldots x_n$ ähnlich.

Hiermit ist die zu Anfang des Kapitels gestellte Aufgabe für $n > 2$ vollständig erledigt, wir können also das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\Folio{334}{Kapitel 17}{lie-III-later}{\PrintNumber{334}{334}}
\LieTheorem{lie-tg-III-de}{24} \gesperrt{\textit{Lässt eine continuirliche Gruppe eines Raumes $x_1 \ldots x_n$ von mehr als zwei Dimensionen eine Differentialgleichung zweiten Grades:}}
\[
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0
\]
\gesperrt{\textit{invariant, deren Determinante nicht identisch verschwindet, und transformirt sie ausserdem die Richtungen durch jeden festgehaltenen Punkt von allgemeiner Lage in möglichst allgemeiner Weise, also gerade $\frac{n(n - 1)}{1 \mathbin{.} 2}$-gliedrig, so ist diese Gruppe stets endlich und hat entweder $\frac{n(n + 1)}{1 \mathbin{.} 2}$ oder $\frac{n(n + 1)}{1 \mathbin{.} 2} + 1$ oder $\frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}$ Parameter; im ersten Falle ist sie durch eine Punkttransformation des Raumes $x_1 \ldots x_n$ entweder mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-17-Eq-I}{}
\begin{equation}\tag{I}
\boxed{p_k,\; x_\mu p_\nu - x_\nu p_\mu \range{k, \mu, \nu = 1 \ldots n}}
\end{equation}
\gesperrt{\textit{oder mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-17-Eq-II}{}
\begin{equation}\tag{II}
\boxed{\begin{gathered}
p_k - x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_\mu p_\nu - x_\nu p_\mu \\[-2pt]
{\scriptstyle (k, \mu, \nu = 1 \ldots n)}
\end{gathered}}
\end{equation}
\gesperrt{\textit{ähnlich, im zweiten Falle ist sie mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-17-Eq-III}{}
\begin{equation}\tag{III}
\boxed{\begin{gathered}
p_k,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\[-2pt]
{\scriptstyle (k, \mu, \nu = 1 \ldots n)}
\end{gathered}}
\end{equation}
\gesperrt{\textit{ähnlich, im dritten mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-17-Eq-IV}{}
\begin{equation}\tag{IV}
\boxed{\begin{gathered}
p_k,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
2 x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_k \sum_{1}^{n}{}^{\tau} x_\tau^2 \\[-2pt]
{\scriptstyle (k, \mu, \nu = 1 \ldots n)}
\end{gathered}}
\end{equation}
\gesperrt{\textit{und zwar ebenfalls jedesmal durch eine Punkttransformation des Raumes $x_1 \ldots x_n$.}}

\Folio{335}{Kapitel 17}{lie-III-later}{\PrintNumber{335}{335}}
Offenbar ist jede der Gruppen (I) \ldots{} (IV) primitiv; denn hält man den Punkt von allgemeiner Lage: $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ fest, so bleibt jedesmal in dem Raume der $\infty^{n-1}$ Richtungen: $x_1' : \cdots : x_n'$ durch diesen Punkt nur die Mannigfaltigkeit zweiten Grades: $x_1'^2 + \cdots + x_n'^2 = 0$ invariant, dagegen keine ebene Mannigfaltigkeit von Richtungen. Da nun unser Theorem für $n > 2$, also insbesondere auch für $n = 3$ bewiesen ist, so liefern die vorstehenden Entwicklungen zugleich eine neue Begründung gewisser Ergebnisse des \mbox{\hyperlink{lie-tg-III-de-Kap-7}{Kapitels~7}} (vgl. \mbox{\hyperlink{lie-tg-III-de-S-122}{S.~122}} und S.~\hyperlink{lie-tg-III-de-S-126}{126}---\hyperlink{lie-tg-III-de-S-137}{137}).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{76}

Nunmehr wenden wir uns zu dem bisher ausgeschlossenen Falle $n = 2$, wir begnügen uns aber, wie schon früher angekündigt, mit der Aufstellung aller endlichen continuirlichen Gruppen des $R_2$, denen die hier verlangten Eigenschaften zukommen.

Es handelt sich also darum, in zwei Veränderlichen $x_1, x_2$ alle endlichen continuirlichen Gruppen aufzustellen, die eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-47}{}
\begin{equation}\tag{47}
\alpha(x_1, x_2)\, dx_1^2 + 2 \beta(x_1, x_2)\, dx_1 dx_2 + \gamma(x_1, x_2)\, dx_2^2 = 0
\end{equation}
mit nicht identisch verschwindender Determinante: $\beta^2 - \alpha\gamma$ invariant lassen und die ausserdem die $\infty^1$ Richtungen: $dx_1 : dx_2$ durch jeden festgehaltenen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformiren.

Halten wir einen Punkt $x_1^0, x_2^0$ von allgemeiner Lage fest, so bleiben offenbar unter den $\infty^1$ Richtungen: $dx_1 : dx_2$ durch diesen Punkt jedenfalls die beiden in Ruhe, die durch die Gleichung:
\[
\alpha(x_1^0, x_2^0)\, dx_1^2 + 2 \beta(x_1^0, x_2^0)\, dx_1 dx_2 + \gamma(x_1^0, x_2^0)\, dx_2^2 = 0
\]
bestimmt sind; sollen daher diese $\infty^1$ Richtungen in möglichst allgemeiner Weise transformirt werden, so müssen sie nothwendig eingliedrig transformirt werden. Andrerseits folgt aus der Invarianz der beiden vorhin definirten Richtungen, dass jede der gesuchten Gruppen zwei verschiedene Schaaren von je $\infty^1$ Curven der Ebene $x_1, x_2$ invariant lässt (s. \mbox{\hyperlink{lie-tg-III-de-S-60}{S.~60}}). Da wir nun alle endlichen continuirlichen Gruppen der Ebene kennen, die zwei verschiedene Schaaren von je $\infty^1$ Curven invariant lassen (s. \mbox{\hyperlink{lie-tg-III-de-S-73}{S.~73}}), so brauchen wir nur unter diesen alle die aufzusuchen, bei denen die $\infty^1$ Richtungen durch jeden festgehaltenen Punkt von allgemeiner Lage gerade eingliedrig transformirt werden.

Auf diese Weise ergiebt sich, dass jede endliche continuirliche
\Folio{336}{Kapitel 17}{lie-III-later}{\PrintNumber{336}{336}}Gruppe der Ebene von der hier verlangten Beschaffenheit bei geeigneter Wahl der Veränderlichen eine der folgenden Formen erhalten kann:
\hypertarget{lie-tg-III-de-Kap-17-Eq-48}{}
\begin{align}
&p_1,\; p_2,\; x_1 p_1 + c x_2 p_2 \range{c \neq 1} \tag{48} \\
&p_1,\; p_2,\; x_1 p_1,\; x_2 p_2 \tag{49} \\
&p_1 + p_2,\; x_1 p_1 + x_2 p_2,\; x_1^2 p_1 + x_2^2 p_2 \tag{50} \\
&p_1,\; x_1 p_1,\; x_1^2 p_1;\; p_1,\; x_1 p_1 \tag{51} \\
&p_1,\; p_2,\; x_1 p_1,\; x_1^2 p_1;\; p_1,\; p_2,\; x_1 p_1,\; x_2 p_2,\; x_1^2 p_1 \tag{52} \\
&p_1,\; p_2,\; x_1 p_1,\; x_2 p_2,\; x_1^2 p_1,\; x_2^2 p_2. \tag{53}
\end{align}
Während es also für $n > 2$ nur vier verschiedene Typen von derartigen Gruppen giebt, erhalten wir für $n = 2$ acht Typen, von denen zwei intransitiv sind und einer einen wesentlichen Parameter enthält.

Die Gruppen (51) und (52) lassen wir bei Seite, da es für $n > 2$ keine ihnen entsprechenden Gruppen giebt. Die übrigen Gruppen dagegen lassen sich auf solche Formen bringen, dass die Analogie mit den Räumen von mehr als zwei Dimensionen deutlich hervortritt. In der That, die Gruppe (50) ist (vgl. \mbox{\hyperlink{lie-tg-III-de-S-76}{S.~76}} und 88) durch eine Punkttransformation der Ebene $x_1, x_2$ ähnlich mit der dreigliedrigen projectiven Gruppe:
\hypertarget{lie-tg-III-de-Kap-17-Eq-50p}{}
\begin{equation}\tag{50$'$}
\left\{
\begin{gathered}
p_1 - x_1(x_1 p_1 + x_2 p_2), \quad p_2 - x_2(x_1 p_1 + x_2 p_2) \\
x_1 p_2 - x_2 p_1
\end{gathered}
\right.
\end{equation}
des Kegelschnitts:
\[
x_1^2 + x_2^2 - 1 = 0.
\]
Die Gruppen (48), (49) und (53) andrerseits verwandeln sich bei der Punkttransformation:
\hypertarget{lie-tg-III-de-Kap-17-Eq-54}{}
\begin{equation}\tag{54}
x_1 = x_1' + i x_2', \quad x_2 = x_1' - i x_2'
\end{equation}
der Reihe nach in die Gruppen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-48p}{}
\begin{gather}
p_1',\; p_2',\; x_1' p_2' - x_2' p_1' + c'(x_1' p_1' + x_2' p_2') \tag{48$'$} \\
p_1',\; p_2',\; x_1' p_2' - x_2' p_1',\; x_1' p_1' + x_2' p_2' \tag{49$'$} \\
\left\{
\begin{aligned}
&p_1',\; p_2',\; x_1' p_2' - x_2' p_1',\; x_1' p_1' + x_2' p_2' \\
&2 x_1'(x_1' p_1' + x_2' p_2') - p_1'(x_1'^2 + x_2'^2) \\
&2 x_2'(x_1' p_1' + x_2' p_2') - p_2'(x_1'^2 + x_2'),
\end{aligned}
\right. \tag{53$'$}
\end{gather}
wo das $c'$ durch die Gleichung:
\[
c' = \frac{i(1 + c)}{1 - c} \range{c \neq 1}
\]
definirt ist und also jeden endlichen Werth annehmen kann.

Wie man sieht, entsprechen die Gruppen (50$'$), (49$'$), (53$'$) genau
\Folio{337}{Kapitel 17}{lie-III-later}{\PrintNumber{337}{337}}den früher für $n > 2$ gefundenen, die Gruppe (48$'$) allerdings hat für $n > 2$ nur dann ein Analogon, wenn $c'$ verschwindet.

\ParHead{lie-tg-III-de}{77}{\EDMark{fn39}{*)}}\PrintNote{fn39}{337\,*)}{Da die Entwicklungen der späteren Kapitel von denen des \S~77 ganz unabhängig sind, so kann der Leser diesen Paragraphen zunächst überschlagen.}

Wir haben gesehen, dass es keine unendlichen, sondern nur endliche continuirliche Gruppen giebt, die eine Gleichung von der Form:
\begin{equation}\tag{1}
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0
\end{equation}
mit nicht verschwindender Determinante invariant lassen und die $\infty^{n-1}$ Linienelemente durch jeden festgehaltnen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformiren. Damit ist aber noch keineswegs bewiesen, dass überhaupt jede continuirliche Gruppe, die eine Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-1}{(1)} mit nicht verschwindender Determinante invariant lässt, endlich ist, es bedarf vielmehr noch einer besondern Untersuchung, wenn man feststellen will, ob sich die Sache so verhält. Statt nun aber diese Untersuchung für die Gleichungen von der Form (1) allein durchzuführen, wollen wir, wie oben auf \mbox{\hyperlink{lie-tg-III-de-S-315}{S.~315}} angekündigt wurde, lieber gleich eine beliebige, in den $dx_\nu$ homogene Gleichung
\begin{equation}\tag{54}
\Omega(x_1 \ldots x_n,\; dx_1 \ldots dx_n) = 0
\end{equation}
betrachten. Wir werden sehen, dass die grösste continuirliche Gruppe von Punkttransformationen, bei der eine solche Gleichung invariant bleibt, unter gewissen Voraussetzungen stets endlich ist.

Wäre die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-54}{(54)} in den $dx_\nu$ linear, wäre sie also eine Pfaffsche Gleichung, so gestattete sie sicher eine unendliche continuirliche Gruppe von Punkttransformationen; den Fall, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-54}{(54)} linear ist, müssen wir daher von vornherein ausschliessen. Wir können ferner ohne Beschränkung der Allgemeinheit voraussetzen, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-54}{(54)}, als Gleichung in den $dx_\nu$ betrachtet, irreducibel ist, dass sie also nicht in mehrere Gleichungen für $dx_1 \ldots dx_n$ zerfällt. Diese Voraussetzung wird immer erfüllt sein, wenn wir uns (54) von vornherein nach einem der $dx_\nu$ aufgelöst denken, also etwa in der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-54p}{}
\begin{equation}\tag{54$'$}
dx_n = dx_{n-1}\,\omega\left(x_1 \ldots x_n,\; \frac{dx_1}{dx_{n-1}} \cdots \frac{dx_{n-2}}{dx_{n-1}}\right),
\end{equation}
wo $\omega$ in der Umgebung irgend eines allgemein gelegenen Werthsystems seiner Argumente in eine gewöhnliche Potenzreihe entwickelt
\Folio{338}{Kapitel 17}{lie-III-later}{\PrintNumber{338}{338}}ist. Natürlich darf hier das Product: $dx_{n-1}\omega$ keine lineare Function von $dx_1 \ldots dx_{n-1}$ sein.

Da jedes Werthsystem $x_\nu, dx_\nu$ ein Linienelement des $R_n$ bestimmt, so ordnet die Gleichung (54$'$) jedem Punkte $x_1 \ldots x_n$ von allgemeiner Lage eine Schaar von $\infty^{n-2}$ hindurchgehenden Linienelementen zu und diese Schaar bildet unter den gemachten Voraussetzungen eine krumme, nicht zerfallende Mannigfaltigkeit in dem Raume der $\infty^{n-1}$ durch den Punkt gehenden Linienelemente. Denken wir uns nun in jedem Punkte des $R_n$ alle hindurchgehenden ebenen $(n - 1)$-fach ausgedehnten Mannigfaltigkeiten:
\hypertarget{lie-tg-III-de-Kap-17-Eq-55}{}
\begin{equation}\tag{55}
\mathfrak{x}_n - x_n = p_1(\mathfrak{x}_1 - x_1) + \cdots + p_{n-1}(\mathfrak{x}_{n-1} - x_{n-1})
\end{equation}
construirt, die die eben besprochene Schaar von $\infty^{n-2}$ Linienelementen berühren, so erhalten wir in jedem Punkte eine Schaar von unendlich vielen hindurchgehenden Mannigfaltigkeiten (55). Berücksichtigen wir daher, dass jeder Punkt $x_1 \ldots x_n$ zusammen mit einer hindurchgehenden ebenen Mannigfaltigkeit (55) ein $M_{n-1}$-element\EDNote{fn40}{338}{*)}{s. Abschn. II, S. 103 f. Dort wird allerdings nur die Bezeichnung: „Element des $R_n$“ eingeführt und in dem ganzen zweiten Abschnitt ist nur von „Elementen“ die Rede. Hier jedoch, wo ja auch von Linienelementen des $R_n$ gesprochen wird, brauchen wir, um Verwechselungen vorzubeugen, den Ausdruck: „Element einer $(n - 1)$-fach ausgedehnten Mannigfaltigkeit des $R_n$“ oder kürzer: „$M_{n-1}$-element des $R_n$“. Diese Ausdrucksweise ist nicht blos leicht verständlich, sondern entspricht auch unserm früheren Gebrauche in der Ebene und im gewöhnlichen Raume, denn wir nannten ja die Elemente der Ebene auch Linienelemente und die Elemente des Raumes auch Flächenelemente (s. Abschn. II, S. 4 u. 47).} des $R_n$ bestimmt, so erkennen wir, dass durch die Gleichung (54$'$) zugleich eine gewisse Schaar von $M_{n-1}$-elementen des $R_n$ gegeben ist.

Die Gleichungen dieser Schaar von $M_{n-1}$-elementen sind leicht zu bestimmen.

Zunächst ist klar, dass die ebene Mannigfaltigkeit (55) dann und nur dann durch das Linienelement: $x_1 \allowbreak{}\ldots x_n,\; dx_1 \allowbreak{}\ldots dx_n$ hindurchgeht, wenn $p_1 \ldots p_n$
die Gleichung:
\hypertarget{lie-tg-III-de-Kap-17-Eq-56}{}
\begin{equation}\tag{56}
dx_n - \sum_{1}^{n-1}{}^{k} p_k\, dx_k = 0
\end{equation}
befriedigen. Setzen wir nun:
\[
\frac{dx_1}{dx_{n-1}} = x_1', \cdots, \frac{dx_{n-2}}{dx_{n-1}} = x_{n-2}'
\]
und:
\[
\omega(x_1 \ldots x_n,\; x_1' \ldots x_{n-2}') = \omega',
\]
so finden wir sofort, dass die Mannigfaltigkeit (55) die dem Punkte
\Folio{339}{Kapitel 17}{lie-III-later}{\PrintNumber{339}{339}}$x_1 \ldots x_n$ zugeordnete Schaar von $\infty^{n-2}$ Linienelementen stets dann, aber auch nur dann berührt, wenn die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{aligned}
p_1 &= \frac{\partial \omega'}{\partial x'_1}, \ldots, p_{n-2} = \frac{\partial \omega'}{\partial x'_{n-2}} \\
p_{n-1} &= \omega' - \sum_{1}^{n-2}{}^{\nu} x'_\nu \frac{\partial \omega'}{\partial x'_\nu}
\end{aligned}\right.
\end{equation}
bestehen; die Gleichungen der vorhin definirten Schaar von $M_{n-1}$-Elementen des $R_n$ werden demnach erhalten, wenn man $x'_1 \ldots x'_{n-2}$ aus \hyperlink{lie-tg-III-de-Kap-17-Eq-57}{(57)} wegschafft.

Wie viele von $x'_1 \ldots x'_{n-2}$ freie Gleichungen sich aus \hyperlink{lie-tg-III-de-Kap-17-Eq-57}{(57)} ergeben, das hängt von der Beschaffenheit der Determinante:
\hypertarget{lie-tg-III-de-Kap-17-Eq-58}{}
\begin{equation}\tag{58}
\sum \pm \frac{\partial^2 \omega'}{\partial x_1^{\prime 2}} \cdots \frac{\partial^2 \omega'}{\partial x_{n-2}^{\prime 2}}
\end{equation}
ab. Verschwindet diese Determinante nicht identisch, so erhält man aus \hyperlink{lie-tg-III-de-Kap-17-Eq-57}{(57)} durch Wegschaffung der $x'$ nur eine Gleichung:
\hypertarget{lie-tg-III-de-Kap-17-Eq-59}{}
\begin{equation}\tag{59}
F(x_1 \ldots x_n, \; p_1 \ldots p_{n-1}) = 0
\end{equation}
zwischen $x_1 \ldots x_n$, $p_1 \ldots p_{n-1}$ allein, verschwindet dagegen die Determinante identisch, so erhält man aus \hyperlink{lie-tg-III-de-Kap-17-Eq-57}{(57)} ein System von mindestens zwei unabhängigen Gleichungen zwischen $x_1 \ldots x_n$, $p_1 \ldots p_{n-1}$.

Wir wollen uns auf den Fall beschränken, dass die Determinante (58) nicht identisch verschwindet, wir wollen also mit andern Worten annehmen, dass die Schaar der $\infty^{n-2}$ Linienelemente, die dem Punkte $x_1 \ldots x_n$ durch die Gleichung $(54')$ zugeordnet wird, $\infty^{n-2}$ verschiedene durch diesen Punkt gehende, $(n-1)$-fach ausgedehnte Tangentialebenen besitzt, oder, was auf dasselbe hinauskommt, dass diese Schaar von $\infty^{n-2}$ Linienelementen in dem $(n-1)$-fach ausgedehnten Raume aller $\infty^{n-1}$ Linienelemente durch den Punkt $x_1 \ldots x_n$ eine nicht abwickelbare Mannigfaltigkeit bildet. Unter Einführung dieser Beschränkung wird es uns ohne Schwierigkeit gelingen, zu zeigen, dass die grösste continuirliche Gruppe von Punkttransformationen des $R_n$, bei der die Gleichung $(54')$ invariant bleibt, nur von einer endlichen Zahl von Parametern abhängt.

Den Fall, dass die Determinante (58) identisch verschwindet, lassen wir ganz bei Seite, weil er sich nicht so allgemein erledigen lässt.

Wir setzen also voraus, dass die Determinante (58) von Null verschieden ist und dass die Gleichung zwischen $x_1 \ldots x_n$, $p_1 \ldots p_{n-1}$, die sich aus \hyperlink{lie-tg-III-de-Kap-17-Eq-57}{(57)} durch Wegschaffung der $x'$ ergiebt, die Form (59) hat.

\Folio{340}{Kapitel 17}{lie-III-later}{\PrintNumber{340}{340}}
Die Grössen $p_1 \ldots p_{n-1}$ sind ursprünglich nichts andres als die Coordinaten der $(n-1)$-fach ausgedehnten Ebenen (55), die durch einen beliebigen Punkt $x_1 \ldots x_n$ gehen; die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} ist daher nach ihrer Ableitung im Grunde nur eine andre analytische Darstellung des geometrischen Gebildes, das durch die Gleichung $(54')$ definirt wird. Nun aber zeigt die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-56}{(56)}, dass man $p_1 \ldots p_{n-1}$ auch als die partiellen Differentialquotienten einer Function $x_n$ der Veränderlichen $x_1 \ldots x_{n-1}$ betrachten kann; die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} lässt sich daher auch als eine partielle Differentialgleichung erster Ordnung mit der unbekannten Function $x_n$ auffassen.

Diese Auffassung der Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} werden wir im Folgenden zu Grunde legen. Da nämlich die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} in gewissem Sinne nur eine andre Form der Gleichung $(54')$ ist, so ist klar, dass diese beiden Gleichungen gegenüber allen Punkttransformationen des $R_n$ invariant mit einander verknüpft sind; hieraus aber folgt, dass der Inbegriff aller Punkttransformationen des $R_n$, die $(54')$ invariant lassen, identisch ist mit dem Inbegriff aller Punkttransformationen, bei denen die partielle Differentialgleichung erster Ordnung (59) invariant bleibt. Haben wir daher bewiesen, dass die grösste continuirliche Gruppe von Punkttransformationen des $R_n$, die (59) invariant lässt, blos endlich ist, so ist damit auch für die Gleichung $(54')$ dasselbe bewiesen.

Wir müssen jetzt Einiges aus der Integrationstheorie der partiellen Differentialgleichungen erster Ordnung als bekannt voraussetzen\EDNote{fn41}{340}{*)}{Die hier benutzten Sätze aus der Integrationstheorie dieser Differentialgleichungen sind allgemein bekannt; in Abschn. II sind sie nicht mit entwickelt worden, weil es da überhaupt nicht unsre Absicht war, eine vollständige Theorie der partiellen Differentialgleichungen erster Ordnung zu geben. Wir werden jedoch in dem gegenwärtigen Abschnitte noch einmal auf diese Integrationstheorie zurückkommen.}.

Die partielle Differentialgleichung (59) scheidet unter den $\infty^{2n-1}$ $M_{n-1}$-elementen des $R_n$ eine Schaar von $\infty^{2n-2}$ Elementen aus. Diese $\infty^{2n-2}$ Elemente lassen sich, wie aus der Integrationstheorie der partiellen Differentialgleichungen erster Ordnung bekannt ist, in ganz bestimmter Weise in $\infty^{2n-3}$ solche Elementmannigfaltigkeiten anordnen, dass jede dieser Elementmannigfaltigkeiten gerade $\infty^1$ Elemente enthält und dass jedes Element von allgemeiner Lage, das der Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} genügt, einer und nur einer derartigen Elementmannigfaltigkeit angehört. Man bezeichnet diese $\infty^{2n-3}$ Elementmannigfaltigkeiten als die Charakteristiken der Differentialgleichung (59).

Nun ordnet aber in unserm Falle die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} jedem Punkte
\Folio{341}{Kapitel 17}{lie-III-later}{\PrintNumber{341}{341}}von allgemeiner Lage eine solche Schaar von $\infty^{n-2}$ hindurchgehenden $M_{n-1}$-elementen zu, die einen Kegel von $\infty^{n-2}$ durch den Punkt gehenden Linienelementen umhüllt, den Kegel nämlich, der von der Gleichung $(54')$ dem Punkte zugeordnet wird. Demnach bestimmen die $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)}, als Punktgebilde des $R_n$ aufgefasst, eine Schaar von $\infty^{2n-3}$ Curven dieses Raumes und es gehen durch jeden Punkt des $R_n$ gerade $\infty^{n-2}$ solche Curven. Denkt man sich durch jeden Punkt des Raumes die $\infty^{n-2}$ hindurchgehenden Charakteristiken gelegt, so erhält man $\infty^n$ verschiedene $(n-1)$-fach ausgedehnte Punktmannigfaltigkeiten, die sämmtlich Integralmannigfaltigkeiten der Differentialgleichung (59) sind, die sogenannten Integralconoide von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)}. Da jede Charakteristik $\infty^1$ verschiedene Punkte enthält, gehen durch sie offenbar auch gerade $\infty^1$ solche Integralconoide.

Für uns sind die Charakteristiken und die Integralconoide deshalb wichtig, weil jede Punkttransformation des $R_n$, bei der die Differentialgleichung (59) invariant bleibt, zugleich auch die Schaar ihrer $\infty^{2n-3}$ Charakteristiken und die Schaar ihrer $\infty^n$ Integralconoide invariant lässt.

Denken wir uns jetzt die $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} mit einer $(n-1)$-fach ausgedehnten ebenen Mannigfaltigkeit $E$ von allgemeiner Lage geschnitten. Jede Charakteristik von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} trifft $E$ im Allgemeinen nur in einem Punkte und das zu diesem Punkte gehörige $M_{n-1}$-element der Charakteristik bestimmt auf $E$ einen Punkt mit einer hindurchgehenden ebenen $(n-2)$-fach ausgedehnten Mannigfaltigkeit, es bestimmt also mit andern Worten ein gewisses $M_{n-2}$-element von $E$. Jeder Charakteristik von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} ist auf diese Weise ein gewisses $M_{n-2}$-element von $E$ zugeordnet. Andrerseits ist klar, dass durch jedes $M_{n-2}$-element von $E$ stets eine gewisse, aber nothwendig discrete Anzahl von solchen $M_{n-1}$-elementen des $R_n$ hindurchgeht, die der Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} genügen. Folglich bestimmt jedes $M_{n-2}$-element von $E$ eine gewisse discrete Anzahl von Charakteristiken der Differentialgleichung (59).

Hieraus ergiebt sich, dass zwischen den $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} und den $\infty^{2n-3}$ $M_{n-2}$-elementen von $E$ ein Entsprechen stattfindet, das jedenfalls innerhalb eines gewissen Bereiches von Charakteristiken und eines gewissen Bereiches von $M_{n-2}$-elementen eindeutig umkehrbar ist. Wir können uns daher die $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} geradezu auf die $\infty^{2n-3}$ $M_{n-2}$-elemente von $E$ abgebildet denken.

Bei der so definirten Abbildung werden offenbar zwei unendlich benachbarte Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)}, die einen Punkt gemein haben,
\Folio{342}{Kapitel 17}{lie-III-later}{\PrintNumber{342}{342}}durch zwei unendlich benachbarte, vereinigt liegende $M_{n-2}$-elemente von $E$ abgebildet. Den $\infty^{n-2}$ Charakteristiken eines beliebigen Integralconoids von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} entsprechen daher innerhalb $E$ $\infty^{n-2}$ $M_{n-2}$-elemente, von denen je zwei unendlich benachbarte vereinigt liegen, mit andern Worten $\infty^{n-2}$ $M_{n-2}$-elemente von $E$, die eine Elementmannigfaltigkeit bilden. Demnach werden die $\infty^n$ Integralconoide von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} auf $E$ durch $\infty^n$ $(n-2)$-fach ausgedehnte Elementmannigfaltigkeiten abgebildet; da überdies die $\infty^{n-2}$ Charakteristiken, die auf einem Integralconoid liegen, $E$ im Allgemeinen in $\infty^{n-2}$ verschiedenen Punkten treffen, so ist klar, dass die $\infty^n$ Elementmannigfaltigkeiten von $E$, die den $\infty^n$ Integralconoiden von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} entsprechen, als Punktmannigfaltigkeiten im Allgemeinen $(n-2)$-fach ausgedehnt sind. Schliesslich ist noch zu bemerken, dass durch jedes $M_{n-2}$-element von $E$ gerade $\infty^1$ von den eben besprochenen $\infty^n$ $(n-2)$-fach ausgedehnten Punktmannigfaltigkeiten gehen; es folgt das daraus, dass durch jede Charakteristik von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} gerade $\infty^1$ Integralconoide von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} gehen\EDNote{fn42}{342}{*)}{Die hier beschriebene Abbildung der Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} auf die $M_{n-2}$-elemente eines $(n-1)$-fach ausgedehnten Raumes haben wir für den Fall $n = 3$ bereits auf \mbox{\hyperlink{lie-tg-III-de-S-126}{S.~126}} ff. kennen gelernt, nur stellten wir sie dort auf etwas andre Weise her.}.

Wählen wir also $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$ zu Coordinaten der Punkte von $E$ und $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ zu Coordinaten der $M_{n-2}$-elemente von $E$, so entspricht innerhalb eines gewissen Bereiches jeder Charakteristik von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} eindeutig umkehrbar ein Element: $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$. Den $\infty^n$ Integralconoiden von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} entsprechen $\infty^n$ Elementmannigfaltigkeiten von $E$, die als Punktgebilde $(n-2)$-fach ausgedehnt sind und in Folge dessen durch Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-60}{}
\begin{equation}\tag{60}
\left\{\begin{gathered}
\mathfrak{z} = \varphi(\mathfrak{x}_1 \ldots \mathfrak{x}_{n-2}; \; x_1 \ldots x_n), \quad \mathfrak{p}_\mu = \frac{\partial \varphi}{\partial \mathfrak{x}_\mu} \\
\range{\mu = 1 \ldots n - 2}
\end{gathered}\right.
\end{equation}
dargestellt werden; die Parameter dieser Schaar nennen wir $x_1 \ldots x_n$, weil jedes Integralconoid von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} durch einen gewissen Punkt $x_1 \ldots x_n$ des $R_n$ bestimmt ist. Endlich wissen wir noch, dass durch jedes Element: $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ gerade $\infty^1$ Mannigfaltigkeiten der Schaar (60) hindurchgehen; hierin liegt, dass sich aus \hyperlink{lie-tg-III-de-Kap-17-Eq-60}{(60)} gerade $\frac{1}{2}(n-2)(n-1) - 1$ unabhängige von $x_1 \ldots x_n$ freie Relationen zwischen den $\frac{1}{2}(n-2)(n-1)$ partiellen Differentialquotienten zweiter Ordnung:
\hypertarget{lie-tg-III-de-Kap-17-Eq-61}{}
\begin{equation}\tag{61}
\frac{\partial^2 \mathfrak{z}}{\partial \mathfrak{x}_\mu \, \partial \mathfrak{x}_\nu} = \mathfrak{p}_{\mu\nu} \range{\mu, \nu = 1 \ldots n - 2}
\end{equation}
\Folio{343}{Kapitel 17}{lie-III-later}{\PrintNumber{343}{343}}von $\mathfrak{z}$ ergeben und dass sich alle Differentialquotienten zweiter und höherer Ordnung von $\mathfrak{z}$ durch $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ und durch einen der Differentialquotienten (61) etwa durch $\mathfrak{p}_{ik}$ ausdrücken lassen. Demnach ist jede Mannigfaltigkeit der Schaar (60) vollkommen bestimmt, wenn ein ihr zugehöriges Element: $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ und ausserdem noch der Werth eines gewissen unter den Differentialquotienten (61), etwa der Werth von $\mathfrak{p}_{ik}$ gegeben ist.

Nunmehr wollen wir annehmen, dass $G$ die grösste continuirliche Gruppe von Punkttransformationen ist, bei der die Gleichung $(54')$ oder, was auf dasselbe hinauskommt, die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} invariant bleibt.

Die Gruppe $G$ vertauscht, wie wir schon erwähnten, die $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} unter einander und zwar natürlich durch eine gewisse isomorphe Gruppe $\mathfrak{G}$. Da jede Transformation von $G$, bei der alle Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} in Ruhe bleiben, nothwendig mit der identischen Transformation zusammenfällt, so ist überdies klar, dass $\mathfrak{G}$ mit $G$ holoedrisch isomorph ist.

Bilden wir jetzt die $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} in der vorhin beschriebenen Weise auf die $\infty^{2n-3}$ $M_{n-2}$-elemente von $E$ ab, so verwandelt sich $\mathfrak{G}$ in eine mit $G$ holoedrisch isomorphe Gruppe $\mathfrak{G}'$ in den Veränderlichen $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$. Nun aber führt $G$ zwei unendlich benachbarte Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)}, die sich schneiden, stets in zwei Charakteristiken von derselben Beschaffenheit über; andrerseits aber entsprechen zwei unendlich benachbarten Charakteristiken dieser Art zwei unendlich benachbarte Elemente: $\mathfrak{z},\allowbreak{} \mathfrak{x}_\nu,\allowbreak{} \mathfrak{p}_\nu$ und $\mathfrak{z} + d\mathfrak{z},\allowbreak{} \mathfrak{x}_\nu + d\mathfrak{x}_\nu,\allowbreak{} \mathfrak{p}_\nu + d\mathfrak{p}_\nu$, die vereinigt liegen. Folglich ergiebt sich, dass die Gruppe $\mathfrak{G}'$ nichts andres ist als eine gewisse Gruppe von Berührungstransformationen des Raumes $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$. Erinnern wir uns endlich, dass $G$ die Schaar der $\infty^n$ Integralconoide von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} invariant lassen muss und dass diese Integralconoide in dem Raume $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$ durch die $\infty^n$ Elementmannigfaltigkeiten (60) abgebildet werden, so erkennen wir, dass die Gruppe $\mathfrak{G}'$ die Schaar der $\infty^n$ Elementmannigfaltigkeiten (60) invariant lassen muss.

Ist $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_1^0 \allowbreak{}\ldots \mathfrak{x}_{n-2}^0,\allowbreak{} \mathfrak{p}_1^0 \allowbreak{}\ldots \mathfrak{p}_{n-2}^0$ irgend ein Element von allgemeiner Lage in dem Raume $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$, so gehen nach dem Frühern durch dieses Element gerade $\infty^1$ von den Elementmannigfaltigkeiten (60) und jede dieser Elementmannigfaltigkeiten ist vollständig bestimmt, wenn der zu dem Element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ gehörige Werth des Differentialquotienten zweiter Ordnung $\mathfrak{p}_{ik}$ gegeben ist. Die in $\mathfrak{G}'$ enthaltenen Berührungstransformationen, bei denen das Element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ in Ruhe
\Folio{344}{Kapitel 17}{lie-III-later}{\PrintNumber{344}{344}}bleibt, vertauschen natürlich die $\infty^1$ besprochenen Elementmannigfaltigkeiten unter einander durch eine Gruppe und es lässt sich zeigen, dass diese Gruppe höchstens dreigliedrig ist.

In der That, die eben definirten Berührungstransformationen transformiren offenbar die $\infty^1$ besprochenen Elementmannigfaltigkeiten genau so, wie sie den Differentialquotienten $\mathfrak{p}_{ik}$ transformiren, sobald man in ihren Gleichungen überall $\mathfrak{z},\allowbreak{} \mathfrak{x}_\nu,\allowbreak{} \mathfrak{p}_\nu$ durch $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ ersetzt und alle Differentialquotienten zweiter Ordnung von $\mathfrak{z}$ durch $\mathfrak{p}_{ik}$ ausgedrückt hat. Ist aber:
\hypertarget{lie-tg-III-de-Kap-17-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\mathfrak{z}' = Z(\mathfrak{z}, \mathfrak{x}, \mathfrak{p}), \quad \mathfrak{x}'_\nu = \Xi_\nu(\mathfrak{z}, \mathfrak{x}, \mathfrak{p}), \quad \mathfrak{p}'_\nu = \Pi_\nu(\mathfrak{z}, \mathfrak{x}, \mathfrak{p}) \\
\range{\nu = 1 \ldots n - 2}
\end{gathered}\right.
\end{equation}
die allgemeinste Berührungstransformation von $\mathfrak{G}'$, bei der das Element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ in Ruhe bleibt, so werden die Differentialquotienten zweiter Ordnung $\mathfrak{p}'_{\mu\nu}$ von $\mathfrak{z}'$ offenbar rationale Functionen der $\mathfrak{p}_{\mu\nu}$ mit Coefficienten, die Functionen von $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ sind. Setzt man daher: $\mathfrak{z} = \mathfrak{z}^0$, $\mathfrak{x}_\nu = \mathfrak{x}_\nu^0$, $\mathfrak{p}_\nu = \mathfrak{p}_\nu^0$ und drückt man alle $\mathfrak{p}_{\mu\nu}$ durch $\mathfrak{p}_{ik}$ aus, so erhält man eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-17-Eq-63}{}
\begin{equation}\tag{63}
\mathfrak{p}'_{ik} = W(\mathfrak{p}_{ik}),
\end{equation}
wo die Function $W$ nur eine endliche Anzahl von Parametern enthält. Da nun die Gleichung \hyperlink{lie-tg-III-de-Kap-17-Eq-63}{(63)} angiebt, in welcher Weise die $\infty^1$ durch $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ gehenden Mannigfaltigkeiten (60) transformirt werden, so ist klar, dass diese Mannigfaltigkeiten durch eine endliche continuirliche Gruppe der einfach ausgedehnten Mannigfaltigkeit transformirt werden. Aus Theor. I, S. 6 ergiebt sich schliesslich, dass die betreffende Gruppe höchstens dreigliedrig sein kann.

Hiermit ist bewiesen, dass die Transformationen von $\mathfrak{G}'$, die ein Element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ von allgemeiner Lage invariant lassen, die $\infty^1$ durch dieses Element gehenden Mannigfaltigkeiten (60) höchstens dreigliedrig transformiren. Kehren wir daher zur Gruppe $G$ zurück, so finden wir, dass die Transformationen von $G$, die eine Charakteristik von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} invariant lassen, die $\infty^1$ Integralconoide von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)}, die durch diese Charakteristik gehen, höchstens dreigliedrig transformiren.

Nun hat es keine Schwierigkeit mehr, zu beweisen, dass $G$ endlich ist.

Halten wir nämlich eine der $\infty^{2n-3}$ Charakteristiken von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} fest, so werden die $\infty^1$ hindurchgehenden Integralconoide höchstens dreigliedrig transformirt; soll daher nicht blos die Charakteristik, sondern auch jedes hindurchgehende Integralconoid in Ruhe bleiben, so sind höchstens $2n - 3 + 3 = 2n$ Bedingungen zu befriedigen. Nun erfüllen die $\infty^1$ Integralconoide, die durch eine Charakteristik von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} gehen,
\Folio{345}{Kapitel 17}{lie-III-later}{\PrintNumber{345}{345}}den ganzen $R_n$ gerade einmal, das heisst durch jeden Punkt von allgemeiner Lage im $R_n$ geht eines und nur eines dieser $\infty^1$ Integralconoide. Andrerseits ist klar, dass es keine lineare partielle Differentialgleichung erster Ordnung giebt, der alle $\infty^n$ Integralconoide von \hyperlink{lie-tg-III-de-Kap-17-Eq-59}{(59)} genügten, denn jedes Element der nichtlinearen partiellen Differentialgleichung (59) gehört sogar $\infty^1$ verschiedenen der $\infty^n$ Integralconoide an. Halten wir demnach $n$ verschiedene Charakteristiken von allgemeiner gegenseitiger Lage fest und ausserdem bei jeder dieser Charakteristiken alle $\infty^1$ hindurchgehenden Integralconoide, so gehen durch jeden Punkt von allgemeiner Lage $n$ feste Integralconoide, die sich nur in diesem Punkte schneiden, es bleibt also jeder Punkt von allgemeiner Lage und demnach überhaupt jeder Punkt des Raumes in Ruhe. Da nun das Festhalten der $n$ Charakteristiken und der hindurchgehenden Integralconoide höchstens $2nn$ Bedingungen repräsentirt, so leuchtet ein, dass $G$ sicher nicht mehr als $2nn$ Parameter enthalten kann, dass es also endlich ist.

Damit ist unsre Aufgabe erledigt und wir haben das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{25} \gesperrt{\textit{Ist die Gleichung:}}
\[
F(x_1 \ldots x_n,\; dx_1 \ldots dx_n) = 0
\]
\gesperrt{\textit{in den $dx$ homogen und als Gleichung in $dx_1 \ldots dx_n$ betrachtet irreducibel und ordnet sie überdies jedem Punkte $x_1 \ldots x_n$ von allgemeiner Lage einen solchen Kegel von $\infty^{n-2}$ Linienelementen: $dx_1 \ldots dx_n$ zu, der $\infty^{n-2}$ verschiedene durch den Punkt $x_1 \ldots x_n$ gehende $(n - 1)$-fach ausgedehnte Tangentialebenen besitzt, so ist die grösste continuirliche Gruppe von Punkttransformationen des $R_n$, bei der die Gleichung: $F = 0$ invariant bleibt, nothwendig endlich und enthält sicher nicht mehr als $2nn$ Parameter.}}

Offenbar kann dieses Theorem auch so gefasst werden:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{26} \gesperrt{\textit{Ist die partielle Differentialgleichung erster Ordnung:}}
\[
\Omega(x_1 \ldots x_n,\; p_1 \ldots p_{n-1}) = 0 \qquad \left(p_\nu = \frac{\partial x_n}{\partial x_\nu}\right)
\]
\gesperrt{\textit{so beschaffen, dass die $\infty^{n-2}$ $(n - 1)$-fach ausgedehnten Ebenen:}}
\[
\mathfrak{x}_n - x_n = p_1(\mathfrak{x}_1 - x_1) + \cdots + p_{n-1}(\mathfrak{x}_{n-1} - x_{n-1}),
\]
\gesperrt{\textit{die sie jedem Punkte $x_1 \ldots x_n$ von allgemeiner Lage zuordnet, einen durch den Punkt $x_1 \ldots x_n$ gehenden Kegel von $n$ Dimensionen umhüllen, so ist die grösste continuirliche Gruppe von Punkttransformationen des $R_n$, bei der die Gleichung: $\Omega = 0$}}
\Folio{346}{Kapitel 18}{lie-III-later}{\PrintNumber{346}{346}}\gesperrt{\textit{invariant bleibt, endlich und enthält sicher nicht mehr als $2nn$ Parameter.}}

Die Methoden, deren wir uns im Vorstehenden bedient haben, führen unter Umständen auch dann noch zum Ziele, wenn ein System von $m < n - 1$ in Bezug auf die $dx$ von einander unabhängigen Gleichungen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-64}{}
\begin{equation}\tag{64}
F_\mu\left(x_1 \ldots x_n,\; \frac{dx_1}{dx_n} \cdots \frac{dx_{n-1}}{dx_n}\right) = 0 \range{\mu = 1 \ldots m}
\end{equation}
vorgelegt ist. Ohne uns auf die Ausführung der hierzu erforderlichen Betrachtungen einzulassen, wollen wir nur mittheilen, dass die grösste continuirliche Gruppe von Punkttransformationen, bei der das System \hyperlink{lie-tg-III-de-Kap-17-Eq-64}{(64)} invariant bleibt, jedenfalls dann endlich ist, wenn die folgenden Bedingungen erfüllt sind: erstens muss das System von partiellen Differentialgleichungen erster Ordnung, das mit dem System \hyperlink{lie-tg-III-de-Kap-17-Eq-64}{(64)} invariant verknüpft ist, aus gerade $m$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-17-Eq-65}{}
\begin{equation}\tag{65}
\Omega_\mu(x_1 \ldots x_n,\; p_1 \ldots p_{n-1}) = 0 \range{\mu = 1 \ldots m}
\end{equation}
bestehen, die in Bezug auf $p_1 \ldots p_{n-1}$ von einander unabhängig und nicht linear sind und zweitens muss das System \hyperlink{lie-tg-III-de-Kap-17-Eq-65}{(65)} unbeschränkt integrabel sein, das heisst, es müssen die Ausdrücke:
\[
[\Omega_\mu \Omega_\nu] = \sum_{1}^{n-1}{}^{\tau} \left\{ \frac{\partial \Omega_\mu}{\partial p_\tau}\left(\frac{\partial \Omega_\nu}{\partial x_\tau} + p_\tau \frac{\partial \Omega_\nu}{\partial x_n}\right) - \frac{\partial \Omega_\nu}{\partial p_\tau}\left(\frac{\partial \Omega_\mu}{\partial x_\tau} + p_\tau \frac{\partial \Omega_\mu}{\partial x_n}\right) \right\}
\]
sämmtlich vermöge \hyperlink{lie-tg-III-de-Kap-17-Eq-65}{(65)} verschwinden.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{18}{Einige Eigenschaften der im vorigen Kapitel gefundenen Gruppen.}{Kapitel 18. Einige Eigenschaften der im vorigen Kapitel gefundenen Gruppen.}

Was die Gruppen (I), (II) und (III) auf \mbox{\hyperlink{lie-tg-III-de-S-334}{S.~334}} bedeuten, haben wir schon gesehen: (I) ist die Gruppe aller Euklidischen Bewegungen des $R_n$, (III) ist die Gruppe der Euklidischen Bewegungen und der Aehnlichkeitstransformationen, (II) endlich ist die projective Gruppe einer nicht ausgearteten, $(n - 1)$-fach ausgedehnten Mannigfaltigkeit zweiten Grades und kann daher auch kurz als eine Gruppe von nichteuklidischen Bewegungen des $R_n$ bezeichnet werden.

Demnach bleibt nur noch die Bedeutung der Gruppe (IV) festzustellen, was im nächsten Paragraphen geschehen soll. Hieran schliesst sich ein Paragraph über gewisse charakteristische Eigenschaften, die den Gruppen (I) und (II) gemeinsam sind, ferner ein Paragraph über
\Folio{347}{Kapitel 18}{lie-III-later}{\PrintNumber{347}{347}}die Zusammensetzung der Gruppen (I) $\ldots$ (IV). In einem vierten Paragraphen werden dann noch zwei wichtige Sätze über die Gruppe (II) bewiesen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{78}

Unter den infinitesimalen Transformationen der Gruppe:
\hypertarget{lie-tg-III-de-Kap-18-Eq-IV}{}
\begin{equation}\tag{IV}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\[4pt]
2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 \\
\range{\mu, \nu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
sind die in der ersten Reihe stehenden Euklidische Bewegungen und Aehnlichkeitstransformationen des $R_n$, alle diese lassen daher die Gleichung:
\hypertarget{lie-tg-III-de-Kap-18-Eq-1}{}
\begin{equation}\tag{1}
dx_1^2 + \cdots + dx_n^2 = 0
\end{equation}
invariant. Man überzeugt sich ferner durch eine einfache Rechnung, die hier auszuführen wohl nicht nöthig ist, dass auch die infinitesimalen Transformationen in der zweiten Reihe von \hyperlink{lie-tg-III-de-Kap-18-Eq-IV}{(IV)} die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant lassen. Hieraus folgt, dass die ganze Gruppe (IV) die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant lässt.

Wir behaupten, dass für $n > 2$ die Gruppe (IV) überhaupt die grösste continuirliche Gruppe von Punkttransformationen des $R_n$ ist, bei der die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant bleibt.

In der That, es sei $G$ die betreffende grösste continuirliche Gruppe, dann muss $G$ jedenfalls die Gruppe (IV) als Untergruppe enthalten. Andrerseits aber müssen bei $G$ die $\infty^{n-1}$ Richtungen: $dx_1 : \cdots : dx_n$ durch jeden festgehaltenen Punkt von allgemeiner Lage derart transformirt werden, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant bleibt, demnach müssen diese Richtungen in möglichst allgemeiner Weise transformirt werden, soweit es die Invarianz der Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} erlaubt. Nehmen wir daher noch unser \mbox{\hyperlink{lie-tg-III-de-Thm-24}{Theorem~24}} auf \mbox{\hyperlink{lie-tg-III-de-S-334}{S.~334}} zu Hülfe, so erkennen wir, dass $G$ nicht mehr Parameter enthalten kann als die Gruppe (IV), das heisst, dass $G$ mit der Gruppe (IV) zusammenfällt.

Nun ist es üblich, jede Punkttransformation des $R_n$, bei der die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant bleibt, als eine \textit{conforme} Transformation dieses Raumes zu bezeichnen. Demnach können wir auch sagen: \textit{In jedem Raume von $n > 2$ Dimensionen ist die Gruppe} (IV) \textit{die grösste continuirliche Gruppe von conformen Transformationen.}

Man kann dieses Ergebniss benutzen, um für $n > 2$ überhaupt alle conformen Transformationen des $R_n$ zu bestimmen.

\Folio{348}{Kapitel 18}{lie-III-later}{\PrintNumber{348}{348}}
Bei jeder conformen Transformation des $R_n$ muss offenbar die Gruppe (IV) als die grösste continuirliche Gruppe von conformen Transformationen dieses Raumes invariant bleiben. Umgekehrt ist jede Transformation des $R_n$, bei der die Gruppe (IV) invariant bleibt, nothwendig eine conforme Transformation, denn die Gruppe (IV) lässt ausser der Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} keine andre Gleichung von dieser Form invariant. Wollen wir daher die allgemeinste conforme Transformation des $R_n$ bestimmen, so haben wir nur die allgemeinste Punkttransformation des $R_n$ aufzusuchen, bei der die Gruppe (IV) in sich übergeht. Das soll jetzt geschehen\EDNote{fn43}{348}{*)}{In Abschn. I, S. 360 f. ist eine allgemeine Methode angegeben, die zur Lösung der hier gestellten Aufgabe benutzt werden kann; die hier auseinandergesetzte Methode ist im Grunde nur eine dem vorliegenden Falle angepasste Umgestaltung jener allgemeinen.}.

Jede Transformation, bei der die Gruppe (IV) in sich übergeht, hat die Form:
\[
x_\nu' = x_\nu'{}^0 + \sum_{1}^{n}{}^{\mu} \alpha_{\nu\mu}(x_\mu - x_\mu^0) + \cdots \range{\nu = 1 \ldots n},
\]
wo $x_\mu^0$ und $x_\nu'{}^0$ zwei Punkte von allgemeiner Lage sind, wo ferner die weggelassenen Glieder auf der rechten Seite von der zweiten und von höherer Ordnung in den $x_\mu - x_\mu^0$ sind und wo endlich die Determinante der $\alpha_{\nu\mu}$ nicht verschwindet. Da aber die Gruppe (IV) alle $n$ Translationen $p_1 \ldots p_n$ enthält, so können wir hier $x_\mu - x_\mu^0$ als neues $x_\mu$ und $x_\nu' - x_\nu'{}^0$ als neues $x_\nu'$ einführen und können uns darauf beschränken, alle Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-18-Eq-2}{}
\begin{equation}\tag{2}
x_\nu' = \sum_{1}^{n}{}^{\mu} \alpha_{\nu\mu} x_\mu + \cdots \range{\nu = 1 \ldots n}
\end{equation}
aufzusuchen, bei denen die Gruppe (IV) in sich übergeht.

Jede Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-2}{(2)} von der verlangten Beschaffenheit lässt die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant, demnach muss auch die verkürzte Transformation:
\hypertarget{lie-tg-III-de-Kap-18-Eq-3}{}
\begin{equation}\tag{3}
x_\nu' = \sum_{1}^{n}{}^{\mu} \alpha_{\nu\mu} x_\mu'' \range{\nu = 1 \ldots n}
\end{equation}
diese Gleichung invariant lassen und also auch die Gruppe (IV) in sich überführen. Folglich können wir die Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-2}{(2)} dadurch erhalten, dass wir zuerst eine Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-18-Eq-4}{}
\begin{equation}\tag{4}
x_\mu'' = x_\mu + \cdots \range{\mu = 1 \ldots n}
\end{equation}
ausführen, bei der die Gruppe (IV) in sich übergeht, und sodann die
\Folio{349}{Kapitel 18}{lie-III-later}{\PrintNumber{349}{349}}Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-3}{(3)}. Suchen wir daher zunächst alle Transformationen von der Form (4), bei denen die Gruppe (IV) in sich übergeht.

Unter den gemachten Voraussetzungen bestehen vermöge der Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-4}{(4)} Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-18-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{gathered}
U = U'' + \sum_{1}^{n}{}^{k} \gamma_k V_k'', \quad V_\mu = V_\mu'' \\
x_\mu p_\nu - x_\nu p_\mu = x_\mu'' p_\nu'' - x_\nu'' p_\mu'' + \sum_{1}^{n}{}^{k} \beta_{\mu\nu k} V_k'' \\
p_\mu = p_\mu'' + \sum_{ik}^{1 \ldots n} \alpha_{\mu i k}(x_i'' p_k'' - x_k'' p_i'') + \sum_{k}^{1 \ldots n} \beta_{\mu k} V_k'',
\end{gathered}\right.
\end{equation}
wo wir von den Abkürzungen:
\begin{gather*}
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau = U \\
2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 = V_\mu
\end{gather*}
Gebrauch gemacht haben. Um diese Relationen zu vereinfachen, gehen wir davon aus, dass $U''$ und die $V_\mu''$ in den Beziehungen:
\[
(U'' V_\mu'') = V_\mu'', \quad (V_\mu'' V_\nu'') = 0
\]
stehen, dass also bei den endlichen Transformationen der eingliedrigen Gruppe:
\[
\sum_{1}^{n}{}^{\mu} \lambda_\mu V_\mu'' = W'' f
\]
erstens die ganze Schaar der $\infty^n$ infinitesimalen Transformationen: $e_0 U'' + e_1 V_1'' + \cdots + e_n V_n''$ und ausserdem jede einzelne der infinitesimalen Transformationen $V_\nu''$ invariant bleibt (s. Abschn. I, S. 252, Theor. 43 und S.~258 f.); wir versuchen daher die $\gamma_k$ durch eine Transformation einer derartigen eingliedrigen Gruppe wegzuschaffen.

Bei der endlichen Transformation:
\begin{gather*}
x_\nu''' = x_\nu'' + \frac{t}{1}\, W'' x_\nu'' + \frac{t^2}{1 \mathbin{.} 2}\, W'' W'' x_\nu'' + \cdots \\
\range{\nu = 1 \ldots n}
\end{gather*}
der eingliedrigen Gruppe $W'' f$ ergiebt sich:
\[
V_\nu'' = V_\nu''' \range{\nu = 1 \ldots n}
\]
und ausserdem:
\[
U'' = \varrho U''' + \sum_{1}^{n}{}^{k} \varrho_k V_k''',
\]
\Folio{350}{Kapitel 18}{lie-III-later}{\PrintNumber{350}{350}}wo $\varrho$ und die $\varrho_k$ gewisse Functionen von $t$ sind, die sich aus den Differentialgleichungen:
\[
\frac{d\varrho}{dt} = 0, \quad \frac{d\varrho_k}{dt} = \lambda_k
\]
und den Anfangsbedingungen: $[\varrho]_{t=0} = 1$, $[\varrho_k]_{t=0} = 0$ bestimmen (a. a. O. Theor. 43), es wird also:
\[
U'' = U''' + \sum_{1}^{n}{}^{k} \lambda_k t V_k''',
\]
das heisst: wenn wir $\lambda_k t = -\gamma_k$ wählen, so erhalten die Gleichungen \hyperlink{lie-tg-III-de-Kap-18-Eq-5}{(5)} bei Einführung der $x_\nu'''$ die einfache Form:
\hypertarget{lie-tg-III-de-Kap-18-Eq-5p}{}
\begin{equation}\tag{5'}
\left\{\begin{gathered}
U = U''', \quad V_\nu = V_\nu''' \range{\nu = 1 \ldots \nu} \\
x_\mu p_\nu - x_\nu p_\mu = x_\mu''' p_\nu''' - x_\nu''' p_\mu''' + \sum_{1}^{n}{}^{k} \beta'_{\mu\nu k} V_k''' \\
p_\mu = p_\mu''' + \sum_{ik}^{1 \ldots n} \alpha'_{\mu i k}(x_i''' p_k''' - x_k''' p_i''') + \sum_{k}^{1 \ldots n} \beta'_{\mu k} V_k'''.
\end{gathered}\right.
\end{equation}
Durch Combination mit der Gleichung: $U = U'''$ ergiebt sich hier noch, dass die $\beta'_{\mu\nu k}$, $\alpha'_{\mu i\nu}$, $\beta'_{\mu k}$ alle verschwinden und aus den Relationen: $U = U'''$, $p_\mu = p_\mu'''$ folgt dann schliesslich: $x_\mu = x_\mu'''$.

Hiermit ist bewiesen, dass die endlichen Transformationen der eingliedrigen Gruppe:
\[
\sum_{1}^{n}{}^{k} \gamma_k V_k
\]
die allgemeinsten Transformationen von der Form (4) sind, bei denen die Gruppe (IV) in sich übergeht. Wir erwähnen noch, dass diese endlichen Transformationen die Form:
\hypertarget{lie-tg-III-de-Kap-18-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{gathered}
x_\mu'' = \frac{\displaystyle x_\mu - \gamma_\mu t \sum_{1}^{n}{}^{\tau} x_\tau^2}{\displaystyle 1 - 2t \sum_{\nu}^{1 \ldots n} \gamma_\nu x_\nu + t^2 \sum_{\nu\tau}^{1 \ldots n} \gamma_\nu^2 x_\tau^2} \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
besitzen, wie man sich durch Integration leicht überzeugt.

Fassen wir das Gesagte zusammen, so erkennen wir, dass jede Transformation, bei der die Gruppe (IV) invariant bleibt, in der Form darstellbar ist: $STS_1$, wo $S$ und $S_1$ Transformationen der Gruppe (IV) selbst sind, während $T$ eine Transformation von der Form (3) bezeichnet, bei der die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant bleibt.

\Folio{351}{Kapitel 18}{lie-III-later}{\PrintNumber{351}{351}}
Nun ist aus der Theorie der quadratischen Formen bekannt, dass im Falle eines ungeraden $n$ die Transformationen \hyperlink{lie-tg-III-de-Kap-18-Eq-3}{(3)}, bei denen die Gleichung \hyperlink{lie-tg-III-de-Kap-18-Eq-1}{(1)} invariant bleibt, stets eine continuirliche Gruppe bilden; diese Gruppe fällt offenbar mit der zusammen, die von den infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-18-Eq-7}{}
\begin{equation}\tag{7}
p_\mu, \; x_\mu p_\nu - x_\nu p_\mu, \; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \range{\mu, \nu = 1 \ldots n}
\end{equation}
erzeugt wird, sie ist also in der Gruppe (IV) enthalten. Demnach ist die Gruppe (IV) bei ungeradem $n$ überhaupt die grösste Gruppe von conformen Transformationen des $R_n$.

Ist andrerseits $n$ gerade, so zerfällt der Inbegriff aller Transformationen \hyperlink{lie-tg-III-de-Kap-18-Eq-3}{(3)}, bei denen (1) invariant bleibt, in zwei getrennte Schaaren, von denen die eine eine continuirliche, von den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-18-Eq-7}{(7)} erzeugte Gruppe bildet, während die andere dadurch erhalten wird, dass man zuerst die allgemeinste Transformation der Gruppe (7) ausführt und sodann eine geeignete Umlegung des $R_n$, etwa diese:
\hypertarget{lie-tg-III-de-Kap-18-Eq-8}{}
\begin{equation}\tag{8}
x_1' = x_1, \ldots, x_{n-1}' = x_{n-1}, \; x_n' = - x_n,
\end{equation}
bei der jede Punktfigur in eine zu ihr symmetrische übergeht. Da nun die Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-8}{(8)} ihrerseits die Gruppe (IV) invariant lässt, so ergiebt sich, dass bei geradem $n$ die allgemeinste conforme Transformation des $R_n$ in zwei Schaaren zerfällt, deren eine die Gruppe (IV) ist, während die andere durch Verbindung der Gruppe (IV) mit der Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-8}{(8)} erhalten wird.

Die vorstehenden Betrachtungen liefern uns noch ein andres beachtenswerthes Ergebniss.

Es ist nämlich bekannt, dass die Euklidischen Bewegungen, die Umlegungen, die Aehnlichkeitstransformationen und die Transformationen durch reciproke Radien im $R_n$ lauter conforme Transformationen sind und es ist ferner bekannt, dass diese Transformationen zusammen eine Gruppe bestimmen --- die sogenannte „Gruppe der reciproken Radien“ --- die gerade $\frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}$ Parameter enthält, also genau so viele wie die Gruppe (IV). Hieraus können wir schliessen, \textit{dass in jedem Raume von mehr als zwei Dimensionen die Gruppe aller conformen Transformationen mit der Gruppe der reciproken Radien zusammenfällt}\EDNote{fn44}{351}{*)}{Dieser Satz ist für $n = 3$ zuerst von \gesperrt{Liouville} aufgestellt und bewiesen worden; für $n > 3$ hat ihn zuerst \gesperrt{Lie} aufgestellt (1871, s. Math. Ann. Bd. 5, S. 186 Anm.); einen Beweis für beliebiges $n > 2$ hat zuerst \gesperrt{Darboux} veröffentlicht.}\textit{.}

\Folio{352}{Kapitel 18}{lie-III-later}{\PrintNumber{352}{352}}
Schliesslich wollen wir noch das folgende Theorem beweisen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{27}\EDNote{fn45}{352}{*)}{s. \gesperrt{Lie}, Leipz. Ber. 1890, S.~312.} \gesperrt{\textit{Ist $n > 1$, so kann die Gruppe:}}
\begin{equation}\tag{IV}
\left\{\begin{gathered}
p_\mu, \; x_\mu p_\nu - x_\nu p_\mu, \; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 \\
\range{\mu, \nu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{niemals durch eine Punkttransformation in eine projective Gruppe übergeführt werden.}}

Für $n > 1$ ist die Gruppe (IV) offenbar nicht projectiv, da sie $n$ nicht projective infinitesimale Transformationen von zweiter Ordnung in $x_1 \ldots x_n$ enthält. Könnte nun die Gruppe (IV) durch eine Punkttransformation:
\hypertarget{lie-tg-III-de-Kap-18-Eq-9}{}
\begin{equation}\tag{9}
y_\nu = y_\nu^0 + \sum_{1}^{n}{}^{k} \alpha_{\nu k} (x_k - x_k^0) + \cdots \range{\nu = 1 \ldots n}
\end{equation}
in eine projective Gruppe $G$ übergeführt werden, so müsste $G$ $n$ infinitesimale Transformationen von zweiter Ordnung in den $y_\nu - y_\nu^0$ enthalten, die, weil $G$ projectiv wäre, die Form hätten:
\[
(y_\nu - y_\nu^0) \sum_{1}^{n}{}^{\tau} (y_\tau - y_\tau^0) q_\tau \range{\nu = 1 \ldots n}.
\]
Nun aber erhalten diese infinitesimalen Transformationen, wenn die Transformation \hyperlink{lie-tg-III-de-Kap-18-Eq-9}{(9)} rückwärts ausgeführt wird, die Form:
\[
\sum_{1}^{n}{}^{k} \alpha_{\nu k} (x_k - x_k^0) \sum_{1}^{n}{}^{\tau} (x_\tau - x_\tau^0) p_\tau + \cdots \range{\nu = 1 \ldots n},
\]
wo die weggelassenen Glieder von der dritten und von höherer Ordnung in den $x_k - x_k^0$ sind, infinitesimale Transformationen von dieser Form sind jedoch augenscheinlich in der Gruppe (IV) nicht enthalten, also kommen wir auf einen Widerspruch und somit ist unser Theorem bewiesen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{79}

Im vorigen Kapitel haben wir Gruppen betrachtet, bei denen eine Gleichung:
\[
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0
\]
\Folio{353}{Kapitel 18}{lie-III-later}{\PrintNumber{353}{353}}mit nicht verschwindender Determinante invariant bleibt. Man kann aber auch verlangen, dass nicht blos eine solche Gleichung, sondern sogar ein Ausdruck von der Form:
\hypertarget{lie-tg-III-de-Kap-18-Eq-10}{}
\begin{equation}\tag{10}
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu
\end{equation}
mit nicht verschwindender Determinante invariant bleibe.

Soll eine continuirliche Gruppe einen Ausdruck von der Form (10) invariant lassen und soll sie ausserdem die $\infty^{n-1}$ Linienelemente durch jeden Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformiren, so kann man stets (vgl. \mbox{\hyperlink{lie-tg-III-de-S-315}{S.~315}}) erreichen, dass sie in der Umgebung eines Punktes $x_1^0 \ldots x_n^0$ von allgemeiner Lage $n$ infinitesimale Transformationen:
\[
p_1 + \cdots, \; \cdots, \; p_n + \cdots
\]
von nullter Ordnung und $\frac{1}{2} n(n - 1)$ Transformationen:
\[
(x_\nu - x_\nu^0) p_k - (x_k - x_k^0) p_\nu + \cdots \range{k, \nu = 1 \ldots n}
\]
von erster Ordnung enthält, während sie dagegen keine Transformation erster Ordnung von der Form:
\[
\sum_{1}^{n}{}^{\tau} (x_\tau - x_\tau^0) p_\tau + \cdots
\]
und also nach \mbox{\hyperlink{lie-tg-III-de-S-320}{S.~320}} f. auch keine Transformation von zweiter oder höherer Ordnung enthalten kann. Die Entwicklungen des vorigen Kapitels zeigen daher unmittelbar, dass das Theorem gilt:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{28} \gesperrt{\textit{Lässt eine continuirliche Gruppe von Punkttransformationen des $R_n$ einen Differentialausdruck zweiten Grades:}}
\begin{equation}\tag{10}
\sum_{k, \nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu
\end{equation}
\gesperrt{\textit{mit nicht verschwindender Determinante invariant und transformirt sie ausserdem die $\infty^{n-1}$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage in möglichst allgemeiner Weise, so enthält sie gerade $\frac{1}{2} n(n + 1)$ Parameter und ist durch eine Punkttransformation des $R_n$ entweder mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-18-Eq-I}{}
\begin{equation}\tag{I}
p_\nu, \; x_k p_\nu - x_\nu p_k \range{\nu, k = 1 \ldots n}
\end{equation}
\gesperrt{\textit{der Euklidischen Bewegungen oder mit der projectiven Gruppe:}}
\Folio{354}{Kapitel 18}{lie-III-later}{\PrintNumber{354}{354}}
\hypertarget{lie-tg-III-de-Kap-18-Eq-II}{}
\begin{equation}\tag{II}
p_\nu - x_\nu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau, \; x_k p_\nu - x_\nu p_k \range{k, \nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{der Mannigfaltigkeit zweiten Grades:}}
\[
\sum_{1}^{n}{}^{\tau} x_\tau^2 - 1 = 0
\]
\gesperrt{\textit{ähnlich.}}

In der That lässt auch die Gruppe (I) den Differentialausdruck:
\hypertarget{lie-tg-III-de-Kap-18-Eq-11}{}
\begin{equation}\tag{11}
dx_1^2 + \cdots + dx_n^2
\end{equation}
invariant und die Gruppe (II) den Differentialausdruck:
\hypertarget{lie-tg-III-de-Kap-18-Eq-12}{}
\begin{equation}\tag{12}
\left\{\frac{\displaystyle\sum_{1}^{n}{}^{\tau} dx_\tau^2 \left\{1 - \sum_{1}^{n}{}^{\varrho} x_\varrho^2\right\} + \left\{\sum_{1}^{n}{}^{\tau} x_\tau\, dx_\tau\right\}^2}{\displaystyle\left\{1 - \sum_{1}^{n}{}^{\tau} x_\tau^2\right\}^2}.\right.
\end{equation}
Zugleich ist offenbar jede dieser beiden Gruppen die grösste continuirliche Gruppe von Punkttransformationen, bei der der betreffende Differentialausdruck invariant bleibt.

Bemerkenswerth ist, dass man die Gruppe (II) auf eine andre Form bringen kann, bei der der zugehörige invariante Differentialausdruck wesentlich einfacher ist. Zu dieser neuen Form der Gruppe (II) gelangt man folgendermassen:

Die conforme Gruppe (IV), \mbox{\hyperlink{lie-tg-III-de-S-334}{S.~334}} lässt die Gleichung: $\Sigma dx_\nu^2 = 0$ invariant und enthält die Gruppe (I) als Untergruppe. Es liegt daher nahe, zu vermuthen, dass die Gruppe (IV) auch eine Untergruppe enthält, die mit der Gruppe (II) ähnlich ist; die wird dann einen Differentialausdruck von der Form:
\[
\varrho(x_1 \cdots x_n)(dx_1^2 + \cdots + dx_n^2)
\]
invariant lassen. Wirklich findet man leicht, dass die Gruppe:
\hypertarget{lie-tg-III-de-Kap-18-Eq-IIp}{}
\begin{equation}\tag{II$'$}
\left\{\begin{gathered}
p_\mu - \tfrac{1}{4}\left\{2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2\right\}, \; x_\mu p_\nu - x_\nu p_\mu \\
\range{\mu, \nu = 1 \ldots n},
\end{gathered}\right.
\end{equation}
die ja eine Untergruppe von \hyperlink{lie-tg-III-de-Kap-18-Eq-IV}{(IV)} ist, dieselbe Zusammensetzung hat wie die Gruppe (II), und daraus kann man nach Abschn. I, Theor. 110, S.~614 schliessen, dass beide Gruppen durch eine Punkttransformation des $R_n$ ähnlich sind. Der invariante Differentialausdruck, der zu der Gruppe (II$'$) gehört, lautet:
\Folio{355}{Kapitel 18}{lie-III-later}{\PrintNumber{355}{355}}
\hypertarget{lie-tg-III-de-Kap-18-Eq-13}{}
\begin{equation}\tag{13}
\left\{\frac{\displaystyle\sum_{1}^{n}{}^{\tau} dx_\tau^2}{\displaystyle\left(1 - \tfrac{1}{4}\sum_{1}^{n}{}^{\tau} x_\tau^2\right)^2},\right.
\end{equation}
er hat also in der That die vermuthete Form.

Die Form (13) ist deshalb von besonderem Interesse, weil sie mit der übereinstimmt, die \gesperrt{Riemann} in seiner Habilitationsrede\EDNote{fn46}{355}{*)}{\gesperrt{Riemanns} gesammelte Werke S.~254---269; der betreffende Differentialausdruck findet sich auf S.~264. Uebrigens theilt \gesperrt{Riemann} seinen Satz mit, ohne den Beweis auszuführen; den vollständigen Beweis haben erst später \gesperrt{Lipschitz} und \gesperrt{Christoffel} geliefert.} angegeben hat. Man sieht hieraus, dass der Inhalt des \mbox{\hyperlink{lie-tg-III-de-Thm-28}{Theorems~28}} mit dem von \gesperrt{Riemann} aufgestellten Satze über Differentialausdrücke zweiten Grades in einem gewissen Zusammenhange steht\EDNote{fn47}{355}{**)}{Auf diesen Zusammenhang hat \gesperrt{Lie} bereits in Bd. X seines Archivs auf S. 411 hingewiesen (Kristiania 1885).}. 
Freilich ist \gesperrt{Riemanns} Ausgangspunkt von dem unsrigen verschieden, selbst wenn man davon absieht, dass \gesperrt{Riemann} nur reelle Werthe der Veränderlichen $x_1 \ldots x_n$ berücksichtigt. \gesperrt{Riemann} denkt sich nämlich das Linienelement des $R_n$ durch einen Ausdruck von der Form (10) bestimmt und verlangt, dass eine gewisse Covariante des Ausdrucks (10), die er als das Krümmungsmass des $R_n$ bezeichnet, für alle Punkte des Raumes denselben Werth habe. Unter dieser Voraussetzung zeigt er, dass der Ausdruck (10) durch eine Punkttransformation des $R_n$ auf die Form:
\[
\frac{\displaystyle\sum_{1}^{n}{}^{\tau} dx_\tau^2}{\displaystyle\left(1 + \frac{\alpha}{4}\sum_{1}^{n}{}^{\tau} x_\tau^2\right)^2}
\]
gebracht werden kann. Trotzdem kann man sagen, dass unser \mbox{\hyperlink{lie-tg-III-de-Thm-28}{Theorem~28}} in gewissem Sinne mit dem \gesperrt{Riemann}schen Satze übereinstimmt, \gesperrt{Riemann} sagt nämlich auf S.~264 seiner Abhandlung: „Der gemeinsame Charakter dieser Mannigfaltigkeiten, deren Krümmungsmass constant ist, kann auch so ausgedrückt werden, dass sich die Figuren in ihnen ohne Dehnung bewegen können. 
Denn offenbar würden die Figuren in ihnen nicht beliebig verschiebbar und drehbar sein, wenn nicht in jedem Punkte in allen Richtungen das Krümmungsmass dasselbe wäre.“ Hierin liegt, dass \gesperrt{Riemanns} Forderung, das \Folio{356}{Kapitel 18}{lie-III-later}{\PrintNumber{356}{356}}Krümmungsmass solle constant sein, mit der Forderung, dass sich alle Figuren ohne Dehnung bewegen können, äquivalent ist. Die letztere Forderung aber kommt, wie hier nicht näher ausgeführt werden soll, auf die Voraussetzung unsers \mbox{\hyperlink{lie-tg-III-de-Thm-28}{Theorems~28}} hinaus, dass bei der gesuchten Gruppe von Transformationen die Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt werden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{80}

Wir wenden uns jetzt zur Untersuchung der Zusammensetzung der Gruppen (I) \ldots{} (IV).

Die Gruppe (IV) ist einfach, sobald $n > 2$ ist. Wäre nämlich $\Gamma$ eine invariante Untergruppe von \hyperlink{lie-tg-III-de-Kap-18-Eq-IV}{(IV)} und
\begin{gather*}
W = \sum_{\nu}^{1 \ldots n} \alpha_\nu p_\nu + \sum_{k\nu}^{1 \ldots n} \beta_{k\nu}(x_k p_\nu - x_\nu p_k) + \beta \sum_{\nu}^{1 \ldots n} x_\nu p_\nu + {} \\
{} + \sum_{\nu}^{1 \ldots n} \gamma_\nu \left\{2 x_\nu \sum_{k}^{1 \ldots n} x_k p_k - p_\nu \sum_{k}^{1 \ldots n} x_k^2\right\}
\end{gather*}
eine infinitesimale Transformation von $\Gamma$, so müsste $\Gamma$ auch die infinitesimalen Transformationen:
\[
(p_k W) \quad \bigl(p_j (p_k W)\bigr)
\]
enthalten, es gäbe daher in $\Gamma$ sicher eine infinitesimale Transformation von der Form:
\[
\lambda_1 p_1 + \cdots + \lambda_n p_n,
\]
in der $\lambda_1 \allowbreak{}\ldots \lambda_n$ nicht sämmtlich verschwänden; durch Combination dieser Transformation mit den $x_k p_\nu - x_\nu p_k$ würde sich, da $n > 2$ ist, ergeben, dass $\Gamma$ alle $p_k$ enthielte, ferner durch Combination der $p_k$ mit den Transformationen:
\hypertarget{lie-tg-III-de-Kap-18-Eq-14}{}
\begin{equation}\tag{14}
2 x_\nu \sum_{\tau}^{1 \ldots n} x_\tau p_\tau - p_\nu \sum_{\tau}^{1 \ldots n} x_\tau^2 \range{\nu = 1 \ldots n},
\end{equation}
dass in $\Gamma$ auch $x_1 p_1 + \cdots + x_n p_n$, sowie alle $x_k p_\nu - x_\nu p_k$ vorkämen, endlich würde man durch Combination von: $x_1 p_1 + \cdots + x_n p_n$ mit den Transformationen \hyperlink{lie-tg-III-de-Kap-18-Eq-14}{(14)} erkennen, dass $\Gamma$ auch alle $n$ Transformationen \hyperlink{lie-tg-III-de-Kap-18-Eq-14}{(14)} enthielte: $\Gamma$ wäre also mit der Gruppe (IV) identisch. Demnach ist die Gruppe (IV) wirklich einfach.

Was die Gruppe (II), \mbox{\hyperlink{lie-tg-III-de-S-334}{S.~334}} anbelangt, so ist klar, dass sie im Falle $n = 3$ nicht einfach ist, denn die sechsgliedrige projective Gruppe
\Folio{357}{Kapitel 18}{lie-III-later}{\PrintNumber{357}{357}}einer nicht ausgearteten Fläche zweiten Grades im dreifach ausgedehnten Raume enthält zwei dreigliedrige invariante Untergruppen (s. \mbox{\hyperlink{lie-tg-III-de-S-199}{S.~199}} f.). Der Fall $n > 3$ erledigt sich durch den Umstand, dass die projective Gruppe (II) einer nicht ausgearteten Fläche zweiten Grades im $R_n$ mit der Gruppe der reciproken Radien im $R_{n-1}$ gleichzusammengesetzt ist, die zuletzt genannte Gruppe kann ja nach einer Bemerkung von \gesperrt{F. Klein}\EDNote{fn48}{357}{*)}{Math. Ann. Bd. 5, S. 267 (1871).} aus der zuerst genannten durch stereographische Projection erhalten werden; da nun die Gruppe der reciproken Radien des $R_{n-1}$ für $n - 1 > 2$ stets einfach ist, wie wir oben gezeigt haben, ist auch die Gruppe (II) für $n > 3$ stets einfach.

Wir haben demnach das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{29}\EDNote{fn49}{357}{**)}{Dieses Theorem hat \gesperrt{Lie} zuerst aufgestellt und bewiesen (s. Archiv for Math. Bd. X, S. 413, Kristiania 1885).} \gesperrt{\textit{Die continuirliche Gruppe der reciproken Radien im $n$-fach ausgedehnten Raume ist für $n > 2$ stets einfach; die continuirliche projective Gruppe einer nicht ausgearteten $(n - 1)$-fach ausgedehnten Mannigfaltigkeit zweiten Grades im Raume von $n$ Dimensionen ist für $n > 3$ stets einfach.}}

Es blieben jetzt noch die Gruppen (I) und (III), \mbox{\hyperlink{lie-tg-III-de-S-334}{S.~334}} zu untersuchen, die offenbar nicht einfach sind, da sie beide die Gruppe aller Translationen als invariante Untergruppe enthalten. Wir begnügen uns aber mit den folgenden Bemerkungen:

Ist $n = 3$ oder $> 4$, so enthält die Gruppe (I) keine andre invariante Untergruppe als die schon genannte: $p_1 \ldots p_n$ und die Gruppe (III) enthält ausser $p_1 \ldots p_n$ nur noch die Gruppe: $p_1,\allowbreak{} \allowbreak{}\ldots p_n,\allowbreak{} x_1 p_1 + \cdots + x_n p_n$ und die Gruppe (I) als invariante Untergruppen; ist dagegen $n = 4$, so treten in der Gruppe (I) noch zwei und in der Gruppe (III) noch vier andre invariante Untergruppen auf. Es rührt das daher, dass die Gruppe:
\hypertarget{lie-tg-III-de-Kap-18-Eq-15}{}
\begin{equation}\tag{15}
x_k p_\nu - x_\nu p_k \range{k, \nu = 1 \ldots n}
\end{equation}
für $n = 3$ und $n > 4$ einfach ist, für $n = 4$ aber zwei dreigliedrige invariante Untergruppen enthält.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{81}

Wir beweisen jetzt noch die beiden in der Einleitung des Kapitels angekündigten Sätze über die projective Gruppe einer Mannigfaltigkeit zweiten Grades im $R_n$; der erste von ihnen lautet folgendermassen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{30}\EDNote{fn50}{357}{***)}{Zuerst aufgestellt und bewiesen von \gesperrt{Lie}, Leipz. Ber. 1890, S.~319 f.} \gesperrt{\textit{Die grösste continuirliche projective Gruppe}}
\Folio{358}{Kapitel 18}{lie-III-later}{\PrintNumber{358}{358}}\gesperrt{\textit{einer nicht ausgearteten Mannigfaltigkeit zweiten Grades des $R_n$ steckt, wenn $n > 1$ ist, in keiner grössern continuirlichen Untergruppe der allgemeinen projectiven Gruppe dieses Raumes.}}

Für $n = 2$ ist dieses Theorem richtig, denn nach \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}}, Theor. 7 lässt jede continuirliche Untergruppe der allgemeinen projectiven Gruppe der Ebene entweder eine Gerade oder einen Punkt oder einen Kegelschnitt invariant; da nun die dreigliedrige projective Gruppe eines nichtausgearteten Kegelschnitts weder eine Gerade, noch einen Punkt invariant lässt, so steckt sie in keiner grössern continuirlichen Untergruppe der allgemeinen projectiven Gruppe der Ebene. Hieraus folgt, dass wir, um unser Theorem zu beweisen, nur zu zeigen brauchen: sobald es für den Raum von $n - 1 \geqq 2$ Dimensionen gilt, gilt es auch für den von $n$ Dimensionen.

Wir nehmen also an, dass unser Theorem für den Raum von $n - 1$ Dimensionen richtig ist, und betrachten nun im $R_n$ die grösste continuirliche projective Gruppe $G$ einer nicht ausgearteten Mannigfaltigkeit zweiten Grades. Wir werden zeigen, dass jede grössere continuirliche projective Gruppe $\mathfrak{G}$ des $R_n$, in der $G$ enthalten ist, mit der allgemeinen projectiven Gruppe dieses Raumes zusammenfällt.

Ist $P$ ein Punkt von allgemeiner Lage in dem $R_n$, so erzeugen alle infinitesimalen Transformationen von $G$, die $P$ invariant lassen, eine continuirliche Gruppe, bei der die $\infty^{n-1}$ Richtungen: $dx_1 : \cdots : dx_n$ durch den Punkt $P$ durch eine continuirliche projective Gruppe $g$ transformirt werden und zwar ist $g$ offenbar die grösste continuirliche projective Gruppe einer gewissen nichtausgearteten Mannigfaltigkeit zweiten Grades in dem $R_{n-1}$ jener $\infty^{n-1}$ Richtungen. Andrerseits erzeugen alle infinitesimalen Transformationen von $\mathfrak{G}$, die $P$ invariant lassen, eine continuirliche Untergruppe von $\mathfrak{G}$, bei der die $\infty^{n-1}$ besprochenen Richtungen durch eine gewisse projective Gruppe $\mathfrak{g}$ transformirt werden.

Es ist klar, dass $g$ in $\mathfrak{g}$ enthalten ist; nun aber steckt $g$ unter den gemachten Voraussetzungen in keiner grössern continuirlichen Untergruppe der allgemeinen projectiven Gruppe des $R_{n-1}$, also ergiebt sich, dass $\mathfrak{g}$ entweder mit $g$ oder mit der allgemeinen projectiven Gruppe des Raumes jener $\infty^{n-1}$ Richtungen zusammenfällt.

Wäre $\mathfrak{g}$ mit $g$ identisch, so wäre $\mathfrak{G}$ nach dem Theor. 24, \mbox{\hyperlink{lie-tg-III-de-S-334}{S.~334}} durch eine Punkttransformation des $R_n$ entweder mit der Gruppe der reciproken Radien des $R_n$ ähnlich oder mit der Gruppe der Euklidischen Bewegungen und Aehnlichkeitstransformationen. Das erste ist ausgeschlossen, weil die Gruppe der reciproken Radien überhaupt nicht durch Punkttransformation in eine projective Gruppe übergeführt werden
\Folio{359}{Kapitel 18}{lie-III-later}{\PrintNumber{359}{359}}kann (s. Theor. 27, \mbox{\hyperlink{lie-tg-III-de-S-352}{S.~352}}). Aber auch der zweite Fall kann nicht eintreten, denn dann wäre $\mathfrak{G}$ nach Theor. 19, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}} mit der Gruppe der Aehnlichkeitstransformationen durch eine projective Transformation ähnlich und liesse in Folge dessen eine $(n - 1)$-fach ausgedehnte ebene Mannigfaltigkeit invariant, während doch $G$ keine solche ebene Mannigfaltigkeit in Ruhe lässt und demnach auch in keiner projectiven Gruppe, die das thut, enthalten sein kann.

Nunmehr bleibt blos die Annahme übrig, dass $\mathfrak{g}$ mit der allgemeinen projectiven Gruppe des $R_{n-1}$ zusammenfällt. Bei dieser Annahme ist $\mathfrak{G}$ nach Abschn. I, Theor. 112, S.~631 entweder mit der allgemeinen projectiven oder mit der allgemeinen linearen oder endlich mit der speciellen linearen Gruppe des $R_n$ ähnlich und zwar durch eine projective Transformation dieses Raumes (s. Theor. 18, \mbox{\hyperlink{lie-tg-III-de-S-288}{S.~288}}). Die zwei zuletzt genannten Gruppen kommen aber gar nicht in Frage, da sie beide je eine ebene $(n - 1)$-fach ausgedehnte Mannigfaltigkeit invariant lassen, also ergiebt sich, dass unter den gemachten Voraussetzungen die allgemeine projective Gruppe des $R_n$ die einzige grössere continuirliche projective Gruppe des $R_n$ ist, in der $G$ steckt.

Damit ist unser Theorem allgemein bewiesen. Man kann es übrigens auch noch verallgemeinern und den Satz aussprechen: \textit{Die grösste projective Gruppe einer nicht ausgearteten Mannigfaltigkeit zweiten Grades des $R_n$ ist in keiner grössern Untergruppe der allgemeinen projectiven Gruppe dieses Raumes enthalten.} Um diesen Satz zu beweisen, würde man sich auf das Kap.~18 des Abschnitts I zu stützen haben.

Der zweite der beiden in der Einleitung des Kapitels angekündigten Sätze lautet so:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{18}{1} \textit{Ist $n > 1$, so steckt die grösste continuirliche projective Gruppe einer nichtausgearteten Mannigfaltigkeit zweiten Grades des $R_n$ ausser in der allgemeinen projectiven Gruppe sonst in keiner endlichen continuirlichen Gruppe des $R_n$, bei der die $\infty^{n-1}$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage in allgemeinster Weise, das heisst gerade $(n^2 - 1)$-gliedrig transformirt werden.}

Es sei $h$ die grösste continuirliche projective Gruppe einer nicht ausgearteten Mannigfaltigkeit zweiten Grades im $R_n$ und $H$ sei eine endliche continuirliche Gruppe des $R_n$, in der $h$ als Untergruppe enthalten ist und bei der die $\infty^{n-1}$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt werden. Dann behauptet unser Satz, dass $H$ die allgemeine projective Gruppe des $R_n$ ist.

In der That, nach Abschn. I, Theor. 112, S.~631 ist $H$ durch eine
\Folio{360}{Kapitel 19}{lie-III-later}{\PrintNumber{360}{360}}Punkttransformation des $R_n$ entweder mit der allgemeinen projectiven oder mit der allgemeinen linearen oder mit der speciellen linearen Gruppe des $R_n$ ähnlich. Bei dieser Punkttransformation verwandelt sich $h$ offenbar wieder in eine projective Gruppe, nach \mbox{\hyperlink{lie-tg-III-de-Thm-19}{Theorem~19}}, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}} ist daher die betreffende Punkttransformation nothwendig projectiv und $H$ ist in Folge dessen selbst eine projective Gruppe. Das \mbox{\hyperlink{lie-tg-III-de-Thm-30}{Theorem~30}}, \mbox{\hyperlink{lie-tg-III-de-S-357}{S.~357}} zeigt nunmehr, dass $H$ mit der allgemeinen projectiven Gruppe des $R_n$ zusammenfällt.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{19}{Die reellen Gruppen.}{Kapitel 19. Die reellen Gruppen.}

Während wir bei allen bisherigen Untersuchungen die auftretenden Veränderlichen und Parameter als complexe Grössen betrachtet haben, wollen wir uns jetzt einmal sowohl die Veränderlichen als die Parameter auf reelle Werthe beschränkt denken und nur Gruppen mit reellen Transformationen betrachten. Wir entwickeln zunächst, allerdings nur sehr kurz\EDNote{fn51}{360}{*)}{Es ist nicht schwer, sich bei den einzelnen Theorien von Abschnitt I und II klar zu machen, wieweit sie sich ohne Aenderung auf reelle Gruppen übertragen lassen und wo sie umgestaltet werden müssen, um auf die reellen Gruppen anwendbar zu sein. Hier besprechen wir nur einige der wichtigsten Punkte (vgl. Abschn. I, S. 1).}, die allgemeine Theorie der reellen Gruppen. Sodann vervollständigen wir die Untersuchungen der ersten Abtheilung soweit, dass wir auf der Geraden und der Ebene alle endlichen reellen Gruppen und alle reellen projectiven Gruppen angeben können. Schliesslich erledigen wir noch die in \mbox{\hyperlink{lie-tg-III-de-Kap-17}{Kapitel~17}} behandelte Aufgabe insbesondere für reelle Gruppen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{82}

Es sei:
\hypertarget{lie-tg-III-de-Kap-19-Eq-1}{}
\begin{equation}\tag{1}
x_\nu' = f_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
eine $r$-gliedrige Gruppe von reellen Transformationen. Die Transformationen der Gruppe seien paarweise zu einander invers; die Functionen $f_1 \ldots f_n$ seien zunächst analytische Functionen ihrer Argumente, im Weierstrassschen Sinne, wir denken sie uns demnach, indem wir unter $x_1^0 \ldots x_n^0$, $a_1^0 \ldots a_r^0$ ein reelles Werthsystem von allgemeiner Lage verstehen, als gewöhnliche, aber natürlich reelle Potenzreihen der $x_\nu - x_\nu^0$, $a_k - a_k^0$ gegeben.

\Folio{361}{Kapitel 19}{lie-III-later}{\PrintNumber{361}{361}}
Unter diesen Voraussetzungen zeigen die Entwicklungen der Kapitel~2, 4 und 9 des Abschnitts I unmittelbar, dass die Gruppe (1) $r$ unabhängige infinitesimale Transformationen:
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
enthält, die paarweise in Beziehungen von der Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-2}{}
\begin{equation}\tag{2}
(X_k X_j) = \sum_{1}^{r}{}^{s} c_{kjs} X_s f \range{k, j = 1 \ldots r}
\end{equation}
stehen, und zwar sind hier die $\xi_{kj}$ reelle gewöhnliche Potenzreihen
von: $x_1 - x_1^0,\allowbreak{} \ldots,\allowbreak{} x_n - x_n^0$ und die $c_{kjs}$ sind reelle Constanten.

Ist nun andrerseits irgend eine infinitesimale Transformation:
\[
Zf = \sum_{1}^{n}{}^{\nu} \xi_\nu(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu}
\]
gegeben, in der die $\zeta$ reelle gewöhnliche Potenzreihen sind, so leuchtet ein, dass die Gleichungen:
\begin{gather*}
x_\nu' = x_\nu + \frac{t}{1} Zx_\nu + \frac{t^2}{1 \mathbin{.} 2} ZZx_\nu + \cdots \\
\range{\nu = 1 \ldots n}
\end{gather*}
mit dem reellen Parameter $t$ eine eingliedrige Gruppe von reellen Transformationen darstellen, eine eingliedrige Gruppe, von der wir natürlich sagen, dass sie von der reellen infinitesimalen Transformation $Zf$ erzeugt sei. Verstehen wir daher unter $e_1 \ldots e_r$ willkürliche reelle Parameter, so stellt der Ausdruck:
\hypertarget{lie-tg-III-de-Kap-19-Eq-3}{}
\begin{equation}\tag{3}
e_1 X_1 f + \cdots + e_r X_r f
\end{equation}
$\infty^{r-1}$ verschiedene reelle infinitesimale Transformationen dar, die ebensoviele reelle eingliedrige Gruppen erzeugen, und es ist unter den oben gemachten Voraussetzungen klar, dass der Inbegriff dieser $\infty^{r-1}$ eingliedrigen Gruppen eben die Gruppe (1) bildet. Demnach können wir sagen: \textit{Jede $r$-gliedrige reelle Gruppe (1) mit paarweise inversen Transformationen ist von $r$ unabhängigen reellen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt, die paarweise in Beziehungen von der Form (2) stehen, unter den $c_{kjs}$ reelle Zahlen verstanden.}

Aber aus den Entwicklungen des Kapitels~9 von Abschnitt I geht zugleich hervor, dass auch das Umgekehrte gilt: \textit{Wenn die $r$ unabhängigen reellen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ paarweise in Beziehungen von der Form (2) stehen, wo die $c_{kjs}$ reelle Zahlen bedeuten, so erzeugen sie eine $r$-gliedrige reelle Gruppe mit paarweise inversen Transformationen.}

\Folio{362}{Kapitel 19}{lie-III-later}{\PrintNumber{362}{362}}
Da die Functionen in den Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-1}{(1)} analytische Functionen ihrer Argumente sind, so behalten die Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-1}{(1)} auch dann noch einen Sinn, wenn man $x_1 \ldots x_n$, $a_1 \ldots a_r$ als complexe Functionen ihrer Argumente auffasst.
Andrerseits ist klar, dass die Bedingungen, aus deren Erfülltsein die Gruppeneigenschaft der Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-1}{(1)} für reelle Werthe von $x_1 \ldots x_n$, $a_1 \ldots a_r$ folgt, von selbst zugleich für die complexen Werthe dieser Grössen erfüllt sind. Die Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-1}{(1)} bestimmen demnach unter den gemachten Voraussetzungen auch dann noch eine $r$-gliedrige Gruppe, wenn man die $x$ und $a$ als complexe Grössen auffasst, natürlich eine Gruppe von complexen Transformationen. Der Ausdruck (3) stellt augenscheinlich die allgemeine infinitesimale Transformation dieser letzteren Gruppe dar, sobald man in ihm die $x_\nu$ als complexe Veränderliche und die $e_k$ als complexe Parameter betrachtet. Also:

\textit{Zu jeder $r$-gliedrigen reellen Gruppe $g_r$ in $n$ reellen Veränderlichen, die durch analytische Gleichungen dargestellt wird, gehört eine ganz bestimmte $r$-gliedrige Gruppe $G_r$ von complexen Transformationen; diese Gruppe $G_r$ wird erhalten, wenn man die Veränderlichen und die Parameter von $g_r$ als complexe Grössen auffasst.}

Die enge Beziehung, in der die Gruppe $G_r$ zu $g_r$ steht, legt es nahe, bei der Untersuchung von $g_r$ stets auch $G_r$ mit in Betracht zu ziehen; es ist daher wünschenswerth, sich allgemein darüber klar zu werden, welche Eigenschaften beiden Gruppen gemeinsam sind und worin sie sich unterscheiden können. Wir werden deshalb jetzt die im ersten Abschnitte eingeführten Begriffe: Transitivität, Intransitivität, Primitivität u. s. w. der Reihe nach durchgehen und prüfen, wie sich $g_r$ und $G_r$ diesen Begriffen gegenüber verhalten.

Wir nennen $g_r$ natürlich \textit{transitiv}, wenn jeder reelle Punkt $x_1 \ldots x_n$ von allgemeiner Lage bei $g_r$ gerade $\infty^n$ verschiedene reelle Lagen annimmt; im entgegengesetzten Falle nennen wir $g_r$ \textit{intransitiv}. Hieraus geht hervor, dass $g_r$ transitiv oder intransitiv ist, jenachdem sich unter den $r$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-4}{}
\begin{equation}\tag{4}
X_1 f = 0, \ldots, X_r f = 0
\end{equation}
gerade $n$ oder weniger von einander unabhängige befinden, mit andern Worten: $G_r$ und $g_r$ sind stets zu gleicher Zeit transitiv, aber auch zu gleicher Zeit intransitiv. Ist insbesondere $g_r$ intransitiv, so haben die Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-4}{(4)} eine gewisse Anzahl etwa $m < n$ unabhängige Lösungen gemein, die offenbar stets als reelle Functionen von $x_1 \ldots x_n$ gewählt werden können; werden diese Lösungen gleich willkürlichen
\Folio{363}{Kapitel 19}{lie-III-later}{\PrintNumber{363}{363}}reellen Constanten gesetzt, so erhält man eine Zerlegung des reellen Raumes $x_1 \ldots x_n$ in $\infty^m$ $(n - m)$-fach ausgedehnte reelle Mannigfaltigkeiten, die sämmtlich bei $g_r$ invariant bleiben.

\textit{Imprimitiv} nennen wir $g_r$, wenn es eine bei $g_r$ invariante Zerlegung des reellen Raumes $x_1 \ldots x_n$ in $\infty^m$ $(n - m)$-fach ausgedehnte reelle Mannigfaltigkeiten giebt, oder, was auf dasselbe hinauskommt, wenn $g_r$ ein $(n - m)$-gliedriges reelles vollständiges System:
\[
Y_k f = \sum_{1}^{n}{}^{\nu} \eta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} = 0 \range{k = 1 \ldots n - m;\; 0 < m < n}
\]
invariant lässt; im entgegengesetzten Falle nennen wir $g_r$ \textit{primitiv}.

Hier kann offenbar der Fall eintreten, dass $g_r$ primitiv ist, $G_r$ aber imprimitiv, denn es ist denkbar, dass $g_r$ kein reelles vollständiges System invariant lässt, während bei $G_r$ ein vollständiges System invariant bleibt, dessen Coefficienten imaginäre Functionen von $x_1 \ldots x_n$ sind. Tritt dieser Fall ein, so muss $G_r$ offenbar auch das conjugirt imaginäre vollständige System invariant lassen. Ueberhaupt ist klar, dass stets, wenn bei $G_r$ nur \textit{ein} $(n - m)$-gliedriges vollständiges System invariant bleibt, dieses System eine reelle Form erhalten kann und auch bei $g_r$ invariant bleibt, dass aber mehrere bei $G_r$ invariante vollständige Systeme, soweit sie nicht durch reelle Gleichungen dargestellt werden können, sich paarweise als conjugirt imaginär zusammenordnen müssen.

\textit{Einfach} nennen wir die Gruppe $g_r$, wenn sie keine reelle invariante Untergruppe enthält. Ist $g_r$ einfach, so kann $G_r$ trotzdem zusammengesetzt sein, die invarianten Untergruppen von $G_r$ müssen sich nur dann paarweise als conjugirt imaginär zusammenordnen. Dieser Fall tritt zum Beispiel bei der projectiven Gruppe der Fläche zweiten Grades: $x^2 + y^2 + z^2 + 1 = 0$ ein. Die Gruppe aller reellen und complexen Transformationen, bei denen diese Fläche zweiten Grades invariant bleibt, enthält nämlich zwei dreigliedrige invariante Untergruppen, die conjugirt imaginär sind, entsprechend den beiden conjugirt imaginären Schaaren von Erzeugenden der Fläche (vgl. \mbox{\hyperlink{lie-tg-III-de-Kap-10}{Kap.~10}}); dagegen enthält die Gruppe aller reellen projectiven Transformationen, bei denen die Fläche in sich übergeht, keine reelle invariante Untergruppe, sie ist also einfach.

Erwähnt sei noch, dass jede $l$-gliedrige invariante Untergruppe von $G_r$, die innerhalb $G_r$ einzig in ihrer Art ist, nothwendig $l$ \Folio{364}{Kapitel 19}{lie-III-later}{\PrintNumber{364}{364}}unabhängige reelle infinitesimale Transformationen enthält, die eine reelle invariante Untergruppe von $g_r$ erzeugen.

Ist $\mathfrak{g}_r$ eine zweite reelle $r$-gliedrige Gruppe in $m$ reellen Veränderlichen $y_1 \ldots y_m$, so sagen wir, dass $g_r$ und $\mathfrak{g}_r$ \textit{gleichzusammengesetzt} sind, wenn $\mathfrak{g}_r$ $r$ unabhängige reelle infinitesimale Transformationen: $Y_1 f \ldots Y_r f$ enthält, die durch Beziehungen von der Form:
\[
(Y_k Y_j) = \sum_{1}^{r}{}^{s} c_{kjs} Y_s f \range{k, j = 1 \ldots r}
\]
mit denselben reellen Constanten $c_{kjs}$ wie bei (2) verknüpft sind. Wenn $g_r$ und $\mathfrak{g}_r$ in diesem Sinne gleichzusammengesetzt sind, so sind natürlich auch die zugehörigen Gruppen $G_r$ und $\mathfrak{G}_r$ von complexen Transformationen gleichzusammengesetzt im Sinne von Abschn. I, S. 291; dagegen folgt aus dem Gleichzusammengesetztsein von $G_r$ und $\mathfrak{G}_r$ noch keineswegs das von $g_r$ und $\mathfrak{g}_r$, denn es ist denkbar, dass sich $\mathfrak{G}_r$ und $G_r$ nur in imaginärer Weise holoedrisch isomorph auf einander beziehen lassen. Ein Beispiel hierfür bieten die beiden Gruppen: $p, xp, x^2 p$ und: $xq - yp,\; yr - zq,\; zp - xr$, die als Gruppen von complexen Transformationen betrachtet gleichzusammengesetzt sind, nicht aber als Gruppen von reellen Transformationen, denn die erste von ihnen enthält reelle zweigliedrige Untergruppen, die zweite nicht.

Zwei $r$-gliedrige reelle Gruppen $g_r$ und $\mathfrak{g}_r$ in den reellen Veränderlichen $x_1 \ldots x_n$ rechnen wir zu demselben \textit{Gruppentypus}, wenn sie durch eine reelle Punkttransformation in $x_1 \ldots x_n$ mit einander ähnlich sind. Sollten $g_r$ und $\mathfrak{g}_r$ nicht durch eine reelle Punkttransformation mit einander ähnlich sein, so könnte immer noch der Fall eintreten, dass die zugehörigen Gruppen $G_r$ und $\mathfrak{G}_r$ von complexen Transformationen durch eine imaginäre Punkttransformation mit einander ähnlich wären.

Wünscht man zu entscheiden, ob zwei $r$-gliedrige reelle \textit{transitive} Gruppen $g_r$ und $\mathfrak{g}_r$ in den reellen Veränderlichen $x_1 \ldots x_n$ durch eine reelle Punkttransformation ähnlich sind, so muss man zunächst feststellen, ob sie in dem angegebenen Sinne gleichzusammengesetzt sind. Sind sie das, so genügt das Theorem 76 auf S.~425 von Abschn. I, um die Frage nach der Aehnlichkeit zu entscheiden; man muss nur noch die zwei Forderungen hinzufügen, dass die in diesem Theorem verlangte holoedrisch isomorphe Beziehung der beiden Gruppen auf einander in reeller Weise möglich sei und dass man für $x_1^0 \ldots x_n^0$ und $y_1^0 \ldots y_n^0$ zwei reelle Punkte von allgemeiner Lage wählen könne. In der That, a. a. O. auf S.~427 wird eine Transformation $\mathsf{T}$ aufgestellt,
\Folio{365}{Kapitel 19}{lie-III-later}{\PrintNumber{365}{365}}vermöge deren die beiden Gruppen: $X_1 f \ldots X_r f$ und: $Z_1 f \ldots Z_r f$ unter den in Theorem 76 gemachten Voraussetzungen mit einander ähnlich sind; es ist nun klar, dass aus den besonderen Forderungen, die wir soeben noch zu diesen Voraussetzungen hinzugefügt haben, ohne Weiteres folgt, dass diese Transformation $\mathsf{T}$ reell wird.

Wir haben uns im Vorhergehenden auf solche reelle Gruppen beschränkt, die durch analytische Gleichungen dargestellt werden. Was lässt sich nun über die reellen Gruppen sagen, deren Transformationsgleichungen nicht analytisch und also blos für reelle Werthe der Veränderlichen und der Parameter definirt sind?

Wir begnügen uns mit einigen kurzen Bemerkungen über diese Gruppen.

Die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-5}{}
\begin{equation}\tag{5}
x_\nu' = F_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n},
\end{equation}
in denen die $F_\nu$ reelle nichtanalytische Functionen ihrer reellen Argumente sind, mögen eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen darstellen. Sollen auf diese Gruppe die im ersten Abschnitt entwickelten Methoden anwendbar sein, so müssen die $F_\nu$ jedenfalls gewisse Differentialquotienten nach den $n + r$ Grössen $x_1 \ldots x_n$, $a_1 \ldots a_r$ besitzen. Wir wollen uns nicht damit aufhalten, die kleinste Zahl von erforderlichen Differentialquotienten festzustellen, wir begnügen uns vielmehr mit der Mittheilung der Thatsache, dass die Existenz aller Differentialquotienten von erster und einer gewissen Anzahl von Differentialquotienten von zweiter Ordnung hinreicht, um die Hauptsätze der Kapitel~2, 4 und 9 von Abschn. I auch für Gruppen von der hier betrachteten Beschaffenheit zu beweisen. Indem man sich etwa auf die Untersuchungen von Cauchy und Lipschitz über die Existenz der Lösungen \textit{reeller} nichtanalytischer Differentialgleichungen stützt, kann man insbesondere die nachfolgenden beiden Theoreme beweisen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{31} \gesperrt{\textit{Wenn die Gleichungen:}}
\begin{equation}\tag{5}
x_\nu' = F_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{eine $r$-gliedrige reelle Gruppe darstellen, deren Transformationen sich paarweise als invers zusammenordnen, und wenn die Functionen $F_\nu$ alle Differentialquotienten erster und eine gewisse, hier nicht näher zu bestimmende Zahl von Differentialquotienten zweiter Ordnung nach $x_1 \ldots x_n$, $a_1 \ldots a_r$ besitzen, so ist die betreffende Gruppe von $r$ unabhängigen reellen infinitesimalen Transformationen:}}
\Folio{366}{Kapitel 19}{lie-III-later}{\PrintNumber{366}{366}}\[
Z_k f = \sum_{1}^{n}{}^{\nu} \zeta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
\gesperrt{\textit{erzeugt, in denen die $\zeta_{k\nu}$ nach jeder von den Veränderlichen $x_1 \ldots x_n$ einmal differentiirbar sind. Diese infinitesimalen Transformationen $Z_k f$ stehen überdies paarweise in Beziehungen von der Form:}}
\hypertarget{lie-tg-III-de-Kap-19-Eq-6}{}
\begin{equation}\tag{6}
(Z_k Z_j) = \sum_{1}^{r}{}^{s} c_{kjs} Z_s f \range{k, j = 1 \ldots r},
\end{equation}
\gesperrt{\textit{unter den $c_{kjs}$ reelle Zahlen verstanden.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{32} \gesperrt{\textit{Sind die $r$ reellen infinitesimalen Transformationen:}}
\[
Z_k f = \sum_{1}^{n}{}^{\nu} \zeta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
\gesperrt{\textit{von einander unabhängig, sind ferner die $rn$ reellen Functionen $\zeta_{k\nu}$ nach jeder der $n$ Veränderlichen $x_1 \ldots x_n$ einmal differentiirbar und bestehen endlich Beziehungen von der Form:}}
\begin{equation}\tag{6}
(Z_k Z_j) = \sum_{1}^{r}{}^{s} c_{kjs} Z_s f \range{k, j = 1 \ldots r},
\end{equation}
\gesperrt{\textit{unter den $c_{kjs}$ reelle Zahlen verstanden, so erzeugen $Z_1 f \ldots Z_r f$ eine $r$-gliedrige reelle Transformationsgruppe mit paarweise inversen Transformationen.}}

Von grosser Wichtigkeit ist ferner das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{33} \gesperrt{\textit{Sind die Transformationen:}}
\begin{equation}\tag{5}
x_\nu' = F_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{einer $r$-gliedrigen reellen Gruppe paarweise zu einander invers, besitzen ferner die $F_\nu$ sämmtliche Differentialquotienten von erster Ordnung nach $x_1 \ldots x_n$, $a_1 \ldots a_r$ und eine gewisse hier nicht näher zu bestimmende Zahl von Differentialquotienten zweiter Ordnung, so kann die betreffende Gruppe, wenn sie}} \textbf{transitiv} \gesperrt{\textit{ist, stets durch Einführung neuer Veränderlicher $y_1 \ldots y_n$ und neuer Parameter $l_1 \ldots l_r$ auf eine solche Form:}}
\[
y_\nu' = f_\nu(y_1 \ldots y_n;\; l_1 \ldots l_r) \range{\nu = 1 \ldots n}
\]
\gesperrt{\textit{gebracht werden, dass die $f_\nu$}} \textbf{analytische} \gesperrt{\textit{Functionen ihrer Argumente sind}}\EDNote{fn52}{366}{*)}{Diesen Satz hat Lie zuerst in den Leipziger Berichten von 1888 ausgesprochen, S. 17.}\gesperrt{\textit{.}}

\Folio{367}{Kapitel 19}{lie-III-later}{\PrintNumber{367}{367}}
Die Wichtigkeit dieses Theorems beruht darauf, dass es uns ermöglicht, \textit{uns bei der Bestimmung reeller transitiver Gruppen von vornherein auf solche Gruppen zu beschränken, die durch reelle analytische Gleichungen dargestellt werden, also mit andern Worten auf solche Gruppen, in deren infinitesimalen Transformationen:}
\[
\sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1, 2 \ldots}
\]
\textit{die $\xi_{k\nu}$ analytische Functionen von $x_1 \ldots x_n$ sind.}

Den Beweis des \mbox{\hyperlink{lie-tg-III-de-Thm-33}{Theorems~33}} wollen wir nur andeuten.

Es seien:
\[
Z_k f = \sum_{1}^{n}{}^{\nu} \zeta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
$r$ unabhängige infinitesimale Transformationen, von denen die transitive Gruppe (5) erzeugt ist. Dann bestehen sicher Relationen von der Form:
\begin{equation}\tag{6}
(Z_k Z_j) = \sum_{1}^{r}{}^{s} c_{kjs} Z_s f \range{k, j = 1 \ldots r},
\end{equation}
in denen die $c_{kjs}$ reelle Zahlen sind. Hieraus folgt zunächst, wie in Abschn. I, Kap. 16, dass zu der Gruppe (5) eine adjungirte Gruppe gehört, die von den infinitesimalen Transformationen:
\[
E_k f = \sum_{\nu s}^{1 \ldots r} c_{\nu k s} e_\nu \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
erzeugt ist. Andrerseits kann man leicht beweisen, dass $E_1 f \ldots E_r f$ gerade in den Beziehungen:
\[
(E_k E_j) = \sum_{1}^{r}{}^{s} c_{kjs} E_s f \range{k, j = 1 \ldots r}
\]
stehen, dass also die $c_{kjs}$ die bekannten Gleichungen:
\begin{gather*}
\sum_{1}^{r}{}^{\nu} \{ c_{kj\nu} c_{\nu hs} + c_{jh\nu} c_{\nu ks} + c_{hk\nu} c_{\nu js} \} = 0 \\
\range{k, j, h, s = 1 \ldots r}
\end{gather*}
befriedigen\EDNote{fn53}{367}{*)}{Aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-6}{(6)} kann man das Bestehen dieser Relationen zwischen dem $c_{kjs}$ nicht direct schliessen, weil man nicht weiss, ob die $\zeta_{k\nu}$ zweite Differentialquotienten besitzen und weil man in Folge dessen die \gesperrt{Jacobi}sche Identität nicht anwenden kann.}. Nach Anleitung von Abschn. II, S. 294 ff. kann man nunmehr eine $r$-gliedrige reelle einfach transitive Gruppe aufstellen, die
\Folio{368}{Kapitel 19}{lie-III-later}{\PrintNumber{368}{368}}mit der Gruppe (5) gleichzusammengesetzt ist und in deren infinitesimalen Transformationen:
\[
U_k f = \sum_{1}^{r}{}^{\nu} \omega_{k\nu}(u_1 \ldots u_r) \frac{\partial f}{\partial u_\nu} \range{k = 1 \ldots r}
\]
die $\omega_{k\nu}$ reelle analytische Functionen ihrer Argumente sind. Da andrerseits die Parametergruppe der Gruppe (5) ebenfalls reell, einfach transitiv und mit der Gruppe (5) gleichzusammengesetzt ist, so ist klar, dass diese Parametergruppe durch eine reelle Punkttransformation mit der Gruppe: $U_1 f \ldots U_r f$ ähnlich ist (vgl. Abschn. I, Theor. 64, S.~340). Berücksichtigt man endlich die Entwicklungen des Kapitels~22 von Abschnitt I und das auf S. 427 f. ebenda Gesagte, so erkennt man leicht, dass auch die Gruppe (5) selbst durch eine reelle Punkttransformation in eine reelle \textit{analytische} Gruppe übergeführt werden kann.

Das \mbox{\hyperlink{lie-tg-III-de-Thm-33}{Theorem~33}} beschränkt sich auf \textit{transitive} reelle Gruppen. Dass für die \textit{intransitiven} reellen Gruppen ein ähnliches Theorem nicht bestehen kann, ergiebt sich schon durch Betrachtung der intransitiven Gruppen der Ebene. Zum Beispiel erzeugen ja die drei infinitesimalen Transformationen:
\[
X_1 f = q, \quad X_2 f = xq, \quad X_3 f = F(x)q
\]
stets eine dreigliedrige intransitive Gruppe der Ebene, welche nicht-lineare Function von $x$ auch $F$ sein mag (vgl. \mbox{\hyperlink{lie-tg-III-de-S-39}{S.~39}}), also auch dann, wenn $F$ eine reelle nichtanalytische Function von $x$ ist. Tritt dieser Fall ein, so lässt sich die Gruppe: $X_1 f, X_2 f, X_3 f$ sicher nicht durch geeignete Wahl der Veränderlichen in eine analytische Gruppe überführen, denn wäre etwa:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1, 2, 3}
\]
eine analytische Form der Gruppe, so müssten zwei Identitäten von der Form:
\[
X_2 f \equiv \varrho_2(x, y) X_1 f, \quad X_3 f \equiv \varrho_3(x, y) X_1 f
\]
bestehen, wo $\varrho_2$ und $\varrho_3$ analytische Functionen wären, die ihrerseits der Identität:
\[
\varrho_3(x, y) \equiv F\bigl(\varrho_2(x, y)\bigr)
\]
genügten, das aber ist offenbar unmöglich, sobald $F$ keine analytische Function seines Arguments ist.

Wir wollen jetzt die vorstehenden allgemeinen Betrachtungen durch einige Beispiele erläutern und zwar wollen wir die Untersuchungen der Kapitel $1 \ldots 5$ insbesondere mit Rücksicht auf die Bestimmung
\Folio{369}{Kapitel 19}{lie-III-later}{\PrintNumber{369}{369}}der reellen Gruppen umgestalten. Wir werden sehen, dass wir zu den damaligen Entwicklungen nur wenig hinzuzufügen brauchen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{83}

\begin{center}\gesperrt{Bestimmung aller reellen endlichen und aller reellen projectiven Gruppen auf der Geraden und der Ebene.}\end{center}

Die endlichen continuirlichen Gruppen auf der Geraden sind sämmtlich transitiv, die reellen unter ihnen können wir uns daher nach \mbox{\hyperlink{lie-tg-III-de-S-366}{S.~366}} f. von vornherein auf eine solche Form gebracht denken, dass die auftretenden Functionen reelle analytische Functionen sind. Hieraus folgt, dass die Entwicklungen der S.~\hyperlink{lie-tg-III-de-S-2}{2}---\hyperlink{lie-tg-III-de-S-6}{6} ohne Weiteres auch zur Bestimmung der reellen Gruppen auf der Geraden führen, nur muss man natürlich den Punkt von allgemeiner Lage, der auf \mbox{\hyperlink{lie-tg-III-de-S-2}{S.~2}} zum Coordinatenanfang gewählt wird, reell annehmen. Das \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}} auf \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} bleibt demnach auch gültig, wenn man sagt: Jede \textit{reelle} endliche continuirliche Gruppe einer \textit{reellen} einfach ausgedehnten Mannigfaltigkeit ist durch \textit{reelle} Punkttransformation ähnlich u. s. w. Zu demselben Ergebnisse gelangt man übrigens auch auf Grund des \mbox{\hyperlink{lie-tg-III-de-Par-2}{§~2}}, \mbox{\hyperlink{lie-tg-III-de-S-7}{S.~7}} ff., denn es macht für das Endergebniss offenbar keinen Unterschied, wenn man der Definitionsgleichung (6) auf \mbox{\hyperlink{lie-tg-III-de-S-7}{S.~7}} eine reelle Form vorschreibt.

Anders ist es bei den \textit{reellen} projectiven Gruppen der Geraden; hier bedürfen die Auseinandersetzungen des \mbox{\hyperlink{lie-tg-III-de-Par-4}{§~4}}, \mbox{\hyperlink{lie-tg-III-de-S-12}{S.~12}} ff. einer kleinen Ergänzung, wenn man die Aufgabe für die reellen Gruppen vollständig erledigen will.

Ist $g$ eine reelle Untergruppe der dreigliedrigen reellen allgemeinen projectiven Gruppe auf der Geraden, so lässt die zugehörige Gruppe $G$ von complexen Transformationen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-362}{S.~362}}) nach \mbox{\hyperlink{lie-tg-III-de-Thm-2}{Theorem~2}}, \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}} entweder zwei verschiedene Punkte invariant oder nur einen, der allerdings doppelt zählen kann. Bleibt nur ein Punkt invariant, so ist der nothwendig reell und kann durch eine reelle projective Transformation ins Unendliche verlegt werden, in diesem Falle kann daher $g$ durch reelle projective Transformationen auf eine der beiden Formen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-7}{}
\begin{equation}\tag{7}
\boxed{p,\; xp} \qquad \boxed{p}
\end{equation}
gebracht werden. Bleiben andrerseits bei $G$ zwei verschiedene Punkte invariant, so sind die entweder beide reell oder beide imaginär und zwar conjugirt imaginär; sind sie reell, so kann man sie durch eine
\Folio{370}{Kapitel 19}{lie-III-later}{\PrintNumber{370}{370}}reelle projective Transformation in die Punkte $0$ und $\infty$ überführen, sind sie imaginär, in die beiden Punkte: $+ i, - i$. Demnach lässt sich dann $g$ durch reelle projective Transformationen in eine der beiden Formen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-8}{}
\begin{equation}\tag{8}
\boxed{xp} \qquad \boxed{(x^2 + 1)p}
\end{equation}
überführen. Damit ist für jeden Typus von reellen Untergruppen der reellen projectiven Gruppe: $p, xp, x^2 p$ ein Repräsentant gefunden.

\textit{Die reellen linearen homogenen Gruppen in zwei Veränderlichen} sind in \mbox{\hyperlink{lie-tg-III-de-Thm-3}{Theorem~3}}, \mbox{\hyperlink{lie-tg-III-de-S-26}{S.~26}} schon fast alle aufgezählt, es fehlen nur die, die zwei conjugirt imaginäre Gerade durch den Punkt: $x = y = 0$ festhalten; da man jedes Paar von solchen Geraden durch eine reelle lineare homogene Transformation in das Geradenpaar: $(x + iy)(x - iy) = 0$ überführen kann, so ist klar, dass man zu den Gruppen des \mbox{\hyperlink{lie-tg-III-de-Thm-3}{Theorems~3}} nur noch die beiden:
\hypertarget{lie-tg-III-de-Kap-19-Eq-9}{}
\begin{equation}\tag{9}
\boxed{xq - yp,\; xp + yq} \qquad \boxed{xq - yp + c(xp + yq)}
\end{equation}
hinzuzufügen braucht. Hier bedeutet $c$ natürlich eine reelle Constante, die man übrigens der Bedingung: $c \geqq 0$ unterwerfen kann, da man durch Vertauschung von $x$ mit $y$ eine Gruppe von derselben Form mit dem Parameter $- c$ erhält. Uebrigens kann man jetzt auch in der Gruppe 7 des \mbox{\hyperlink{lie-tg-III-de-Thm-3}{Theorems~3}} das $c$ auf die Werthe, die $> 0$ sind, beschränken.

Wir kommen zu den \textit{reellen endlichen Gruppen der Ebene}\EDNote{fn54}{370}{*)}{Lie hat schon in den Leipziger Berichten von 1889, S. 156 die Bestimmung der reellen Gruppen der Ebene angedeutet.}.

Ist $g_r$ eine $r$-gliedrige Gruppe dieser Art und ist $g_r$ im Sinne von \mbox{\hyperlink{lie-tg-III-de-S-363}{S.~363}} \textit{primitiv}, so ist es nothwendig zugleich transitiv und kann daher nach \mbox{\hyperlink{lie-tg-III-de-S-366}{S.~366}} auf eine solche Form gebracht werden, dass nur analytische Functionen auftreten. Nehmen wir an, dass $g_r$ bereits eine solche Form hat, so sind noch zwei Fälle denkbar: entweder ist nämlich auch die zugehörige $r$-gliedrige Gruppe $G_r$ von complexen Transformationen (s. \mbox{\hyperlink{lie-tg-III-de-S-362}{S.~362}}) primitiv oder sie ist imprimitiv.

Im ersten Falle werden bei $g_r$ offenbar die $\infty^1$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage durch eine dreigliedrige reelle projective Gruppe transformirt, also in möglichst allgemeiner Weise. Beachten wir daher, dass die Entwicklungen des Kap.~29 in Abschn. I auch dann noch gültig bleiben,
\Folio{371}{Kapitel 19}{lie-III-later}{\PrintNumber{371}{371}}wenn man sich auf reelle Werthe von $x_1 \ldots x_n$ und auf reelle analytische Transformationen beschränkt (vgl. auch \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}} f.), so gelangen wir zu dem Ergebniss, dass $g_r$ in diesem Falle stets durch eine reelle Punkttransformation der Ebene mit einer der drei Gruppen des \mbox{\hyperlink{lie-tg-III-de-Thm-5}{Theorems~5}}, \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}} ähnlich ist.

Im zweiten Falle lässt $G_r$ mindestens eine Schaar von $\infty^1$ Curven der Ebene invariant. Liesse es blos eine solche Schaar invariant, so bestände diese Schaar nach \mbox{\hyperlink{lie-tg-III-de-S-363}{S.~363}} aus den Charakteristiken einer reellen linearen partiellen Differentialgleichung und enthielte somit $\infty^1$ reelle Curven, deren Inbegriff natürlich bei $g_r$ invariant bliebe; $g_r$ wäre also gegen unsre Voraussetzung imprimitiv. Liesse $G_r$ andrerseits unendlich viele Schaaren von je $\infty^1$ Curven invariant, so blieben mit jedem festgehaltenen reellen Punkte von allgemeiner Lage zugleich alle hindurchgehenden Linienelemente in Ruhe und daher auch alle hindurchgehenden reellen Linienelemente, es gäbe folglich sogar unendlich viele bei $g_r$ invariante reelle Schaaren von je $\infty^1$ Curven. Demnach (vgl. \mbox{\hyperlink{lie-tg-III-de-S-61}{S.~61}}) muss $G_r$ nothwendig zwei und nur zwei Schaaren von je $\infty^1$ Curven invariant lassen und diese beiden Schaaren müssen conjugirt imaginär sein, das heisst, sie müssen durch zwei Gleichungen von der Form:
\[
\varphi(x, y) + i\psi(x, y) = \mathrm{const.}; \quad \varphi(x, y) - i\psi(x, y) = \mathrm{const.}
\]
dargestellt werden, wo $\varphi$ und $\psi$ von einander unabhängige reelle Functionen sind. Ueberdies ist klar, dass $G_r$, wenn es die eine der beiden Schaaren gerade $l$-gliedrig transformirt, auch die andre $l$-gliedrig transformiren muss; $G_r$ enthält ja $r$ unabhängige reelle infinitesimale Transformationen und diese Transformationen ändern sich offenbar nicht, wenn man $+ i$ mit $- i$ vertauscht.

Nun kennen wir alle endlichen continuirlichen Gruppen der Ebene, bei denen zwei und nur zwei Schaaren von je $\infty^1$ Curven invariant bleiben (s. \mbox{\hyperlink{lie-tg-III-de-S-73}{S.~73}}), und unter diesen Gruppen giebt es nur vier Typen von solchen Gruppen, bei denen beide invariante Schaaren gleichvielgliedrig transformirt werden, es sind das die Typen, die durch die vier Gruppen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_1,\; x_1 p_1,\; x_1^2 p_1,\; q_1,\; y_1 q_1,\; y_1^2 q_1 \\
p_1,\; x_1 p_1,\; q_1,\; y_1 q_1 \\
p_1 + q_1,\; x_1 p_1 + y_1 q_1,\; x_1^2 p_1 + y_1^2 q_1 \\
p_1,\; q_1,\; x_1 p_1 + c_1 y_1 q_1 \range{c_1 \neq 0, 1}
\end{gathered}\right.
\end{equation}
repräsentirt werden. Da die beiden zu diesen Gruppen gehörigen invarianten Curvenschaaren: $x_1 = \mathrm{const.}$, und: $y_1 = \mathrm{const.}$ reell sind, so
\Folio{372}{Kapitel 19}{lie-III-later}{\PrintNumber{372}{372}}muss offenbar jede Gruppe $G_r$ von der betrachteten Beschaffenheit durch eine imaginäre Transformation mit einer der Gruppen (10) ähnlich sein.

Ist die Gliederzahl $r$ von $G_r$ gleich sechs, so ist $G_r$ durch eine imaginäre Transformation mit der ersten unter den Gruppen (10) ähnlich. Diese Transformation\EDNote{fn55}{372}{*)}{Das hier bei den sechs- und den vier-gliedrigen Gruppen $G_r$ benutzte Verfahren hat Lie bereits in den Leipziger Berichten von 1890 auf S. 406 ff. angewendet.} hat nothwendig die Form:
\[
x_1 = \alpha(x, y) + i\beta(x, y), \quad y_1 = \varphi(\alpha - i\beta),
\]
wo $\alpha$ und $\beta$ zwei reelle von einander unabhängige Functionen sind, während $\varphi$ eine reelle oder imaginäre Function von: $\alpha - i\beta$ ist; bei der bewussten Transformation müssen ja die $\infty^1$ Curven: $x_1 = \mathrm{const.}$ in $\infty^1$ imaginäre Curven übergehen und die Curven: $y_1 = \mathrm{const.}$ in die $\infty^1$ conjugirt imaginären Curven. Führen wir daher in $G_r$ die reellen Functionen $\alpha$ und $\beta$ als neue $x$ und $y$ ein, so erhält $G_r$ eine neue Form, die die ursprüngliche ersetzen kann, und die in Rede stehende Transformation bekommt die Gestalt:
\[
x_1 = x + iy, \quad y_1 = \varphi(x - iy).
\]
Durch Auflösung finden wir hieraus:
\hypertarget{lie-tg-III-de-Kap-19-Eq-11}{}
\begin{equation}\tag{11}
x = \frac{x_1 + \omega(y_1)}{2}, \quad y = \frac{x_1 - \omega(y_1)}{2i},
\end{equation}
wo $\omega$ eine reelle oder imaginäre Function bedeutet. Demnach muss sich die neue Form von $G_r$ ergeben, wenn wir in die erste der Gruppen (10) an Stelle von $x_1, y_1$ die neuen Veränderlichen $x, y$ einführen.

Nun bekommen wir vermöge \hyperlink{lie-tg-III-de-Kap-19-Eq-11}{(11)}:
\begin{align*}
p_1 &= \frac{1}{2i}(ip + q) \\
x_1 p_1 &= \frac{x + iy}{2i}(ip + q) \\
x_1^2 p_1 &= \frac{(x + iy)^2}{2i}(ip + q),
\end{align*}
also sind:
\begin{gather*}
ip + q, \quad xq - yp + i(xp + yq) \\
- 2xyp + (x^2 - y^2)q + i\{(x^2 - y^2)p + 2xyq\}
\end{gather*}
drei imaginäre infinitesimale Transformationen, die in der neuen Form von $G_r$ auftreten. Da aber $G_r$ sechsgliedrig ist und sechs unabhängige reelle infinitesimale Transformationen enthält, so muss es ausser den eben geschriebenen auch noch die zugehörigen conjugirt imaginären Transformationen enthalten, das heisst es muss von den sechs reellen infinitesimalen Transformationen:
\Folio{373}{Kapitel 19}{lie-III-later}{\PrintNumber{373}{373}}
\hypertarget{lie-tg-III-de-Kap-19-Eq-12}{}
\begin{equation}\tag{12}
\boxed{\begin{gathered}
p,\; q,\; xq - yp,\; xp + yq \\
(x^2 - y^2)p + 2xyq,\; 2xyp + (y^2 - x^2)q
\end{gathered}}
\end{equation}
erzeugt sein. Da diese Transformationen wirklich eine sechsgliedrige reelle Gruppe erzeugen, so ist jede sechsgliedrige Gruppe $G_r$ von der hier betrachteten Beschaffenheit durch eine reelle Punkttransformation der Ebene mit der Gruppe (12) ähnlich.

Die Gruppe (12) ist die grösste endliche continuirliche Gruppe der Ebene, bei der die beiden Curvenschaaren: $x + iy = \mathrm{const.}$, $x - iy = \mathrm{const.}$ invariant bleiben; sie ist uns schon auf \mbox{\hyperlink{lie-tg-III-de-S-336}{S.~336}} begegnet, wir erhielten sie damals aus der ersten der Gruppen (10) durch die Transformation:
\hypertarget{lie-tg-III-de-Kap-19-Eq-13}{}
\begin{equation}\tag{13}
x = \frac{x_1 + y_1}{2}, \quad y = \frac{x_1 - y_1}{2i}.
\end{equation}

Ist $G_r$ viergliedrig, so ist es durch eine imaginäre Transformation mit der zweiten der Gruppen (10) ähnlich; die eben angestellten Betrachtungen zeigen daher, dass es durch eine reelle Punkttransformation der Ebene mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-14}{}
\begin{equation}\tag{14}
\boxed{p,\; q,\; xq - yp,\; xp + yq}
\end{equation}
ähnlich ist.

Die Gruppe: $p_1,\allowbreak{} q_1,\allowbreak{} x_1 p_1 + c_1 y_1 q_1$ $(c_1 \neq 0, 1)$ enthält nur eine zweigliedrige invariante Untergruppe, nämlich $p_1, q_1$. Ist daher $G_r$ dreigliedrig und mit der genannten Gruppe durch eine imaginäre Punkttransformation ähnlich, so enthält es eine zweigliedrige invariante Untergruppe, die mit der Gruppe: $p_1, q_1$ durch imaginäre Punkttransformation ähnlich ist und in der es nach \mbox{\hyperlink{lie-tg-III-de-S-363}{S.~363}} f. sicher zwei unabhängige reelle infinitesimale Transformationen giebt. Hieraus folgt, dass die betreffende invariante Untergruppe durch eine reelle Punkttransformation auf die Form: $p, q$ gebracht werden kann und dass $G_r$ zu gleicher Zeit die Form:
\[
p,\; q,\; (a_1 x + a_2 y)p + (a_3 x + a_4 y)q
\]
erhält, wo die $a$ reelle Constanten sind. Berücksichtigt man schliesslich, dass $G_r$ zwei und nur zwei conjugirt imaginäre Schaaren von je $\infty^1$ Curven invariant lassen soll, so findet man auf Grund von \mbox{\hyperlink{lie-tg-III-de-S-370}{S.~370}} leicht, dass $G_r$ durch eine reelle Punkttransformation in die Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-15}{}
\begin{equation}\tag{15}
\boxed{p,\; q,\; yp - xq + c(xp + yq)}
\end{equation}
überführbar ist.

\Folio{374}{Kapitel 19}{lie-III-later}{\PrintNumber{374}{374}}
Endlich müssen wir noch den Fall erledigen, dass $G_r$ dreigliedrig und mit der Gruppe: $p_1 + q_1,\allowbreak{} x_1 p_1 + y_1 q_1,\allowbreak{} x_1^2 p_1 + y_1^2 q_1$ durch eine imaginäre Punkttransformation ähnlich ist. In diesem Falle kommen wir zum Ziel, indem wir die zu der Gruppe $G_3$ gehörige adjungirte Gruppe betrachten.

Sind $X_1 f, X_2 f, X_3 f$ irgend drei reelle unabhängige infinitesimale Transformationen der gesuchten dreigliedrigen Gruppe $G_3$, so bestehen Relationen von der Form:
\[
(X_k X_j) = \sum_{1}^{3}{}^{s} c_{kjs} X_s f \range{k, j = 1, 2, 3},
\]
wo die $c_{kjs}$ reelle Zahlen bedeuten; die adjungirte Gruppe von $G_3$ wird daher von drei unabhängigen reellen linearen homogenen infinitesimalen Transformationen: $E_1 f, E_2 f, E_3 f$ in den drei Veränderlichen $e_1, e_2, e_3$ erzeugt, zwischen denen die Beziehungen:
\[
(E_k E_j) = \sum_{1}^{3}{}^{s} c_{kjs} E_s f \range{k, j = 1, 2, 3}
\]
mit denselben Constanten $c_{kjs}$ bestehen. Deuten wir $e_1, e_2, e_3$ als homogene Coordinaten der Punkte einer Ebene, so bestimmen $E_1 f, E_2 f, E_3 f$ eine dreigliedrige reelle projective Gruppe $\Gamma$ dieser Ebene und zwar ist $\Gamma$ transitiv und lässt einen gewissen nicht ausgearteten Kegelschnitt invariant (vgl. \mbox{\hyperlink{lie-tg-III-de-S-13}{S.~13}} ff.), der offenbar durch eine reelle Gleichung dargestellt wird. Nun gestattet jeder reelle Punkt von allgemeiner Lage in der Ebene von $G_3$ eine und nur eine reelle infinitesimale Transformation: $\mathfrak{e}_1 X_1 f + \mathfrak{e}_2 X_2 f + \mathfrak{e}_3 X_3 f$ von $G_3$ und andrerseits gestattet der reelle Punkt: $\mathfrak{e}_1 : \mathfrak{e}_2 : \mathfrak{e}_3$ in der Ebene von $\Gamma$ nur die infinitesimale Transformation: $\mathfrak{e}_1 E_1 f + \mathfrak{e}_2 E_2 f + \mathfrak{e}_3 E_3 f$ von $\Gamma$, die beiden reellen transitiven Gruppen $G_3$ und $\Gamma$ sind demnach durch eine reelle Punkttransformation mit einander ähnlich (vgl. \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}} f.).

Hiermit ist bewiesen, dass $G_3$ durch eine reelle Punkttransformation in die dreigliedrige reelle projective Gruppe eines Kegelschnitts mit reeller Gleichung übergeführt werden kann; da nun jeder solche Kegelschnitt durch eine reelle projective Transformation entweder die Form: $x^2 + y^2 - 1 = 0$ oder die Form: $x^2 + y^2 + 1 = 0$ erhalten kann, so ergiebt sich, dass jede reelle Gruppe $G_3$ von der hier betrachteten Beschaffenheit durch eine reelle Punkttransformation entweder mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-16}{}
\begin{equation}\tag{16}
\boxed{p - x(xp + yq),\; q - y(xp + yq),\; yp - xq}
\end{equation}
oder mit der Gruppe:
\Folio{375}{Kapitel 19}{lie-III-later}{\PrintNumber{375}{375}}
\hypertarget{lie-tg-III-de-Kap-19-Eq-17}{}
\begin{equation}\tag{17}
\boxed{p + x(xp + yq),\; q + y(xp + yq),\; yp - xq}
\end{equation}
ähnlich ist.

Nunmehr kennen wir alle endlichen continuirlichen reellen Gruppen von Punkttransformationen der Ebene, die als Gruppen von reellen Transformationen primitiv, als Gruppen von complexen Transformationen dagegen imprimitiv sind. Wir wollen jedoch die dreigliedrigen unter diesen Gruppen jetzt noch einmal und zwar auf einem directen Wege bestimmen; wir werden dabei noch zu zwei andern bemerkenswerthen Formen der Gruppen (16) und (17) gelangen.

Ist $G_3$ eine dreigliedrige reelle Gruppe von der verlangten Beschaffenheit, so denken wir uns die infinitesimalen Transformationen von $G_3$ in der Umgebung eines reellen Punktes von allgemeiner Lage in Potenzreihen entwickelt. Verlegen wir den betreffenden Punkt durch eine reelle Punkttransformation in den Coordinatenanfang, so enthält $G_3$, weil es transitiv ist, in der Umgebung von: $x = y = 0$ zwei reelle infinitesimale Transformationen von nullter Ordnung in den $x, y$, etwa:
\[
P = p + \cdots, \quad Q = q + \cdots
\]
und ausserdem noch eine von erster Ordnung, die wir in der Form:
\[
S = yp - xq + c(xp + yq) + \cdots
\]
annehmen können, unter $c$ eine reelle Zahl verstanden; denn mit dem Punkte: $x = y = 0$ bleiben zugleich zwei hindurchgehende conjugirt imaginäre Linienelemente invariant und die können wir stets durch eine reelle lineare homogene Transformation in die beiden Linienelemente: $dx + i\,dy = 0$, $dx - i\,dy = 0$ überführen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-370}{S.~370}}). Noch ist zu bemerken, dass in $P$ und $Q$ die weggelassenen Glieder alle von erster und höherer Ordnung in $x, y$ sind, in $S$ aber alle von zweiter und höherer.

Da $P, Q, S$ reelle unabhängige infinitesimale Transformationen einer dreigliedrigen Gruppe sind, so bestehen Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-18}{}
\begin{equation}\tag{18}
\left\{\begin{gathered}
(PS) = - Q + cP + \alpha S, \quad (QS) = P + cQ + \beta S \\
(PQ) = \lambda P + \mu Q + \gamma S,
\end{gathered}\right.
\end{equation}
wo $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \lambda,\allowbreak{} \mu$ reelle Constanten sind. Setzen wir daher:
\[
P' = P + aS, \quad Q' = Q + bS,
\]
so kommt:
\begin{align*}
(P'S) &= - Q' + cP' + (b - ca + \alpha)S \\
(Q'S) &= \phantom{-} P' + cQ' - (a + cb - \beta)S.
\end{align*}
\Folio{376}{Kapitel 19}{lie-III-later}{\PrintNumber{376}{376}}Hier können wir, da $c$ reell ist, stets zwei solche endliche reelle Zahlen finden, dass rechts die Glieder mit $S$ verschwinden, wir können also in den Gleichungen \hyperlink{lie-tg-III-de-Kap-19-Eq-18}{(18)} $\alpha$ und $\beta$ gleich Null setzen. Durch Bildung der \gesperrt{Jacobi}schen Identität zwischen $P, Q, S$ ergiebt sich sodann:
\[
\lambda(- Q + cP) + \mu(P + cQ) - 2c(PQ) = 0
\]
und mithin:
\[
\mu - \lambda c = 0, \quad \mu c + \lambda = 0, \quad c\gamma = 0,
\]
also, da $c$ reell ist: $\lambda = \mu = 0$, während $\gamma$ jedenfalls nur dann verschieden von Null sein kann, wenn $c$ verschwindet.

Ist $\gamma = 0$, so hat unsre Gruppe die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-19-Eq-19}{}
\begin{equation}\tag{19}
(P, Q) = 0, \quad (PS) = - Q + cP, \quad (QS) = P + cQ.
\end{equation}
Eine reelle Gruppe von dieser Zusammensetzung ist:
\begin{equation}\tag{15}
\boxed{p,\; q,\; yp - xq + c(xp + yq)}\;,
\end{equation}
da nun der Punkt: $x = y = 0$ auch dieser Gruppe gegenüber ein Punkt von allgemeiner Lage ist, so ergiebt sich bei Berücksichtigung des auf \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}} f. Gesagten, dass jede reelle Gruppe: $P, Q, S$ von der Zusammensetzung (19) mit der Gruppe (15) durch eine reelle Punkttransformation ähnlich ist. In der Gruppe (15) kann man überdies noch den reellen Parameter $c$ der Beschränkung: $c \geqq 0$ unterwerfen, da die Gruppen von der Form (15) paarweise durch die Transformation: $x_1 = y$, $y_1 = x$ mit einander ähnlich sind.

Wie wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-336}{S.~336}} gesehen haben, wird die Gruppe (15) aus der letzten der Gruppen (10) durch die Transformation \hyperlink{lie-tg-III-de-Kap-19-Eq-13}{(13)} erhalten und zwar bestehen zwischen den Parametern $c$ und $c_1$ die Beziehungen:
\[
c = i \cdot \frac{c_1 + 1}{c_1 - 1}, \quad c_1 = \frac{c + i}{c - i} = \frac{c^2 - 1 + 2ci}{c^2 + 1},
\]
die Gruppe: $p_1,\allowbreak{} q_1,\allowbreak{} x_1 p_1 + c_1 y_1 q_1$ ($c_1 \neq 0, 1$) verwandelt sich daher bei der Transformation \hyperlink{lie-tg-III-de-Kap-19-Eq-13}{(13)} nur dann in eine reelle Gruppe, wenn der absolute Betrag von $c_1$ den Werth 1 hat.

Ist die oben vorkommende reelle Constante $\gamma \neq 0$, so ist $c = 0$ und unsre $G_3$ hat die Zusammensetzung:
\[
(PQ) = \gamma S, \quad (PS) = - Q, \quad (QS) = P.
\]
Jenachdem nun $\gamma > 0$ oder $< 0$ ist, führen wir entweder:
\[
\frac{2P}{\sqrt{\gamma}}, \quad \frac{2Q}{\sqrt{\gamma}} \quad \text{oder:} \quad \frac{2P}{\sqrt{-\gamma}}, \quad \frac{2Q}{\sqrt{-\gamma}}
\]
als neue $P$ und $Q$ ein und erreichen dadurch, dass $\gamma$ einen der beiden Werthe: $+4, -4$ erhält. Wir haben daher entweder die Zusammensetzung:
\Folio{377}{Kapitel 19}{lie-III-later}{\PrintNumber{377}{377}}
\hypertarget{lie-tg-III-de-Kap-19-Eq-19p}{}
\begin{equation}\tag{19$'$}
(PQ) = 4S, \quad (PS) = - Q, \quad (QS) = P
\end{equation}
oder diese:
\hypertarget{lie-tg-III-de-Kap-19-Eq-19pp}{}
\begin{equation}\tag{19$''$}
(PQ) = - 4S, \quad (PS) = - Q, \quad (QS) = P.
\end{equation}
Es liegt nun nahe zu fragen, ob nicht die Gruppe (12) zwei reelle Untergruppen von derartiger Zusammensetzung enthält, und wirklich findet man leicht, dass die reelle Untergruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-20}{}
\begin{equation}\tag{20}
\boxed{p + (x^2 - y^2)p + 2xyq,\; q + 2xyp + (y^2 - x^2)q,\; yp - xq}
\end{equation}
von \hyperlink{lie-tg-III-de-Kap-19-Eq-12}{(12)} die Zusammensetzung (19$'$) hat, während die Untergruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-21}{}
\begin{equation}\tag{21}
\boxed{p - (x^2 - y^2)p - 2xyq,\; q - 2xyp - (y^2 - x^2)q,\; yp - xq}
\end{equation}
die Zusammensetzung (19$''$) besitzt. Auf Grund des \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}} f. Gesagten können wir daher schliessen, dass jede dreigliedrige reelle Gruppe von der Form: $P, Q, S$ die eine der beiden Zusammensetzungen (19$'$), (19$''$) besitzt, durch reelle Punkttransformation mit der unter den Gruppen (20), (21) ähnlich ist, die dieselbe Zusammensetzung hat.

Von vornherein ist klar, dass die beiden Gruppen (20) und (21) mit der dritten der Gruppen (10) durch eine imaginäre Punkttransformation ähnlich sind; da aber bei dieser letzten Gruppe der Punkt: $x_1 = y_1 = 0$ kein Punkt von allgemeiner Lage ist, so empfiehlt es sich zunächst, in ihr solche neue Veränderliche einzuführen, dass der Coordinatenanfang ein Punkt von allgemeiner Lage wird. Wir erreichen das durch die Transformation:
\[
x_2 = x_1, \quad y_2 = - \frac{1}{y_1},
\]
bei der die Gruppe: $p_1 + q_1,\allowbreak{} \; x_1 p_1 + y_1 q_1,\allowbreak{} \; x_1^2 p_1 + y_1^2 q_1$ die Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-22}{}
\begin{equation}\tag{22}
p_2 + y_2^2 q_2, \quad q_2 + x_2^2 p_2, \quad x_2 p_2 - y_2 q_2
\end{equation}
erhält. Man sieht nun sofort, dass diese Gruppe durch die Transformation:
\hypertarget{lie-tg-III-de-Kap-19-Eq-23}{}
\begin{equation}\tag{23}
x = \frac{x_2 + y_2}{2}, \quad y = \frac{x_2 - y_2}{2i}
\end{equation}
mit der Gruppe (20) und durch die Transformation:
\hypertarget{lie-tg-III-de-Kap-19-Eq-24}{}
\begin{equation}\tag{24}
x = \frac{x_2 - y_2}{2}, \quad y = \frac{x_2 + y_2}{2i}
\end{equation}
mit der Gruppe (21) ähnlich ist.

Hiermit ist die auf \mbox{\hyperlink{lie-tg-III-de-S-375}{S.~375}} angekündigte neue Bestimmung der dreigliedrigen unter den gesuchten Gruppen vollendet. Wir erwähnen nur noch, dass die Gruppen (20) und (21) durch reelle Punkttransformationen bezüglich mit den Gruppen (17) und (16) auf \mbox{\hyperlink{lie-tg-III-de-S-374}{S.~374}} f.
\Folio{378}{Kapitel 19}{lie-III-later}{\PrintNumber{378}{378}}ähnlich sind. Während nun aber die beiden reellen Gruppen (20) und (21) in der ganzen reellen Ebene primitiv sind, ist von den beiden reellen Gruppen (16) und (17) nur die zweite in der ganzen reellen Ebene primitiv, die erste dagegen ist zwar im Innern des Kegelschnitts: $x^2 + y^2 - 1 = 0$, den sie invariant lässt, primitiv, aber in dem übrigen Theile der reellen Ebene ist sie imprimitiv, da sie die Schaar der reellen Tangenten dieses Kegelschnitts invariant lässt.

Nunmehr sprechen wir das Theorem aus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{34} \gesperrt{\textit{Ist eine reelle endliche continuirliche Gruppe der Ebene primitiv, lässt sie also keine Schaar von $\infty^1$ reellen Curven invariant, so ist sie durch eine reelle Punkttransformation der Ebene ähnlich entweder mit der allgemeinen projectiven Gruppe, oder mit der allgemeinen linearen oder mit der speciellen linearen oder mit einer der Gruppen: (12), (14), (15) auf \mbox{\hyperlink{lie-tg-III-de-S-373}{S.~373}}, (20) und (21) auf \mbox{\hyperlink{lie-tg-III-de-S-377}{S.~377}}.}}

Es bleiben jetzt noch die reellen imprimitiven Gruppen der Ebene zu bestimmen, also die, bei denen mindestens eine Schaar von $\infty^1$ reellen Curven invariant bleibt.

Sind: $X_1 f \ldots X_r f$ $r$ unabhängige reelle infinitesimale Transformationen einer solchen Gruppe und ist: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ eine bei der Gruppe invariante reelle Curvenschaar, so bestehen Gleichungen von der Form:
\[
X_k(\varphi) = \omega_k(\varphi) \range{k = 1 \ldots r},
\]
wo die $\omega_k$ reelle Functionen von $\varphi$ sind. Führen wir daher durch eine reelle Punkttransformation das $\varphi$ als neues $x$ ein, so erhält unsre Gruppe die reelle Form:
\[
X_k f = \omega_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots r}
\]
und die verkürzten reellen infinitesimalen Transformationen:
\[
\overline{X}_k f = \omega_k(x) p \range{k = 1 \ldots r}
\]
erzeugen eine reelle mit der Gruppe: $X_1 f \ldots X_r f$ isomorphe Gruppe der einfach ausgedehnten Mannigfaltigkeit. Da nun nach \mbox{\hyperlink{lie-tg-III-de-S-369}{S.~369}} jede reelle endliche continuirliche Gruppe der einfach ausgedehnten Mannigfaltigkeit durch eine reelle Punkttransformation mit einer der Gruppen:
\[
p,\; xp,\; x^2 p;\quad p,\; xp;\quad p
\]
ähnlich ist, so können jetzt ohne Weiteres die Ueberlegungen des \mbox{\hyperlink{lie-tg-III-de-Par-8}{§~8}} (\mbox{\hyperlink{lie-tg-III-de-S-36}{S.~36}} ff.) angewandt werden und das auf \mbox{\hyperlink{lie-tg-III-de-S-38}{S.~38}} aufgestellte Programm bleibt auch jetzt massgebend, nur muss man sich natürlich von \Folio{379}{Kapitel 19}{lie-III-later}{\PrintNumber{379}{379}}vornherein auf reelle Transformationen von der Form (5), \mbox{\hyperlink{lie-tg-III-de-S-38}{S.~38}}, beschränken, wenn man die einzelnen Gruppen auf Normalformen bringen will.

Die Entwicklungen des \mbox{\hyperlink{lie-tg-III-de-Par-9}{§~9}} (\mbox{\hyperlink{lie-tg-III-de-S-38}{S.~38}} ff.) liefern nunmehr alle reellen intransitiven Gruppen der Ebene; die Normalformen dieser Gruppen bleiben die alten: [1], [2], [3], aber die Functionen $F_k(x)$ brauchen jetzt nicht mehr analytische Functionen von $x$ zu sein, sondern sie sind ganz willkürliche reelle Functionen, die \textit{weder differentiirbar noch integrirbar} zu sein brauchen.

Ebenso liefern die in \mbox{\hyperlink{lie-tg-III-de-Par-10}{§~10}}, 11 und 12 (\mbox{\hyperlink{lie-tg-III-de-S-42}{S.~42}} ff.) durchgeführten Rechnungen ohne Weiteres auch alle reellen transitiven Gruppen der Ebene, die eine reelle Schaar von $\infty^1$ Curven invariant lassen. Die dort benutzten Variabelnänderungen sind nämlich so gewählt, dass sie reell ausfallen, sobald die behandelte Gruppe reell ist. Nur einmal, nämlich auf \mbox{\hyperlink{lie-tg-III-de-S-47}{S.~47}}, wird eine Variabelnänderung benutzt, die unter Umständen nicht reell ist, denn es wird die Constante $h$ dadurch fortgeschafft, dass $x\sqrt[r]{h}$ als neues $x$ eingeführt wird; man bemerkt jedoch sofort, dass man zu demselben Ziele gelangt, wenn man: $\frac{1}{h} y$ als neues $y$ einführt und diese Variabelnänderung ist immer reell, wenn die in Frage kommende Gruppe reell ist.

Demnach kann jede reelle Gruppe der Ebene, die eine reelle Schaar von $\infty^1$ Curven invariant lässt, durch eine reelle Punkttransformation auf eine der Formen: [1] \ldots\ [20] des \mbox{\hyperlink{lie-tg-III-de-Kap-3}{Kapitels~3}} gebracht werden, nur bei den beiden Formen [5] und [6] auf \mbox{\hyperlink{lie-tg-III-de-S-44}{S.~44}} f. wird durch die Beschränkung auf reelle Gruppen eine kleine Aenderung nöthig. Die Constanten $\alpha_1 \allowbreak{}\ldots \alpha_l$, die dort auftreten, brauchen nämlich, auch wenn die Gruppe reell ist, nicht alle reell zu sein, sondern sie können auch paarweise conjugirt imaginär sein. Will man daher, wie billig, nur reelle infinitesimale Transformationen der betreffenden reellen Gruppen angeben, so muss man statt der Normalformen [5] und [6] die folgenden wählen:
\begin{equation}\tag*{[5$''$]}
\boxed{\begin{gathered}
\begin{aligned}
&e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \\
&e^{\alpha_k x} \sin \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \sin \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \sin \beta_k x \mathbin{.} q,
\end{aligned} \;\; p \\
{\scriptstyle (k = 1,\; 2 \ldots l;\; l > 0)}
\end{gathered}}
\end{equation}
\begin{equation}\tag*{[6$''$]}
\boxed{\begin{gathered}
\begin{aligned}
&e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; yq \\
&e^{\alpha_k x} \sin \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; p
\end{aligned} \\
{\scriptstyle (k = 1,\; 2 \ldots l;\; l > 0)}
\end{gathered}}
\end{equation}
wo die $\alpha_k$ und $\beta_k$ reelle Constanten sind.

\Folio{380}{Kapitel 19}{lie-III-later}{\PrintNumber{380}{380}}
Die Entwicklungen des \mbox{\hyperlink{lie-tg-III-de-Par-13}{§~13}}, \mbox{\hyperlink{lie-tg-III-de-S-52}{S.~52}} ff. lassen sich, soweit sie intransitive Gruppen betreffen, sofort auf den Fall reeller Gruppen anwenden. Der Schluss des \mbox{\hyperlink{lie-tg-III-de-Par-13}{§~13}} bedarf jedoch bei den reellen Gruppen einer kleinen Umänderung, weil man da von den Normalformen [5$''$] und [6$''$] ausgehen muss. Es ergiebt sich leicht, dass man in den Gruppen von der Form [6$''$] stets eine der nicht verschwindenden Constanten $\alpha_k, \beta_k$ durch Einführung eines neuen $x$ gleich 1 machen kann. Andrerseits kann man in den Gruppen von der Form [6$''$] stets durch eine reelle Transformation erreichen, dass eines der $\alpha_k$ gleich Null wird und dass eine der dann noch von Null verschiedenen Constanten $\alpha_k, \beta_k$ den Werth 1 erhält; dagegen kann man, wenn alle $\alpha_k$ verschwinden und alle $\beta_k$ von Null verschieden sind, niemals durch reelle Transformation erreichen, dass eines der $\beta_k$ gleich Null wird.

Endlich behalten auch die Untersuchungen des \mbox{\hyperlink{lie-tg-III-de-Par-17}{§~17}} (\mbox{\hyperlink{lie-tg-III-de-S-65}{S.~65}} ff.) für reelle Gruppen ihre Gültigkeit.

Nunmehr können wir angeben, wie die Tabelle auf S.~\hyperlink{lie-tg-III-de-S-71}{71}--\hyperlink{lie-tg-III-de-S-73}{73} vervollständigt werden muss, wenn man für jeden Typus (s. \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}}) von endlichen continuirlichen \textit{reellen} Gruppen der Ebene einen und nur einen Repräsentanten zu haben wünscht: man muss zu den primitiven Gruppen noch die fünf Gruppen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
\boxed{p,\; q,\; xq - yp,\; xp + yq,\; (x^2 - y^2)p + 2xyq,\; 2xyp + (y^2 - x^2)q} \\[4pt]
\boxed{p,\; q,\; xq - yp,\; xp + yq} \quad \boxed{p,\; q,\; xq - yp + c(xp + yq) \range{c \geqq 0}} \\[4pt]
\boxed{p + (x^2 - y^2)p + 2xyq,\; q + 2xyp + (y^2 - x^2)q,\; xq - yp} \\[4pt]
\boxed{p - (x^2 - y^2)p - 2xyq,\; q - 2xyp - (y^2 - x^2)q,\; xq - yp}
\end{gathered}\right.
\end{equation}
hinzufügen (s. Theor. 34, \mbox{\hyperlink{lie-tg-III-de-S-378}{S.~378}}) und ausserdem muss man die siebente Gruppe auf \mbox{\hyperlink{lie-tg-III-de-S-72}{S.~72}} durch die Gruppe [6$''$], \mbox{\hyperlink{lie-tg-III-de-S-379}{S.~379}} und die erste Gruppe auf \mbox{\hyperlink{lie-tg-III-de-S-73}{S.~73}} durch die Gruppe [5$''$] ersetzen; dabei ist noch zu beachten, dass die Gruppe [6$''$] mindestens vier und die Gruppe [5$''$] mindestens drei Parameter haben muss.

Schliesslich kommen wir zur Bestimmung aller \textit{reellen projectiven Gruppen} der Ebene.

Ist $g_r$ eine $r$-gliedrige reelle projective Gruppe der Ebene, so ist die zugehörige Gruppe $G_r$ von complexen Transformationen (s. \mbox{\hyperlink{lie-tg-III-de-S-362}{S.~362}}) ebenfalls eine $r$-gliedrige projective Gruppe. Ist daher $r < 8$, so lässt $G_r$ nach \mbox{\hyperlink{lie-tg-III-de-Thm-7}{Theorem~7}}, \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}} entweder einen Punkt oder eine Gerade
\Folio{381}{Kapitel 19}{lie-III-later}{\PrintNumber{381}{381}}invariant oder es ist die dreigliedrige projective Gruppe eines nicht ausgearteten Kegelschnitts.

Tritt der letzte Fall ein, so muss der betreffende Kegelschnitt offenbar durch eine reelle Gleichung zweiten Grades zwischen $x$ und $y$ dargestellt werden, und da bekanntlich jeder solche Kegelschnitt durch eine reelle projective Transformation auf eine der beiden Formen:
\[
x^2 + y^2 + 1 = 0, \quad x^2 + y^2 - 1 = 0
\]
gebracht werden kann, so ist $g_r$ nothwendig durch eine reelle projective Transformation mit einer der beiden schon auf \mbox{\hyperlink{lie-tg-III-de-S-374}{S.~374}} f. erwähnten Gruppen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\boxed{p + x^2p + xyq, \; q + xyp + y^2q, \; yp - xq} \\[4pt]
\boxed{p - x^2p - xyq, \; q - xyp - y^2q, \; yp - xq}
\end{gathered}\right.
\end{equation}
ähnlich.

Lässt $G_r$ andrerseits einen Punkt invariant und ist dieser Punkt imaginär, so muss es jedesmal auch den conjugirt imaginären Punkt und also auch die reelle Verbindungslinie beider Punkte festhalten; lässt es dagegen eine imaginäre Gerade invariant, so muss es offenbar auch die conjugirt imaginäre und den reellen Schnittpunkt beider in Ruhe lassen. Mit andern Worten: jedesmal wenn bei $G_r$ ein imaginärer Punkt oder eine imaginäre Gerade invariant bleibt, bleibt zugleich ein imaginäres Linienelement in Ruhe, von dem aber entweder die Gerade oder der Punkt reell ist.

Wir können in Folge dessen die reellen projectiven Gruppen $g_r$, bei deren zugehörigen Gruppen $G_r$ mindestens ein Punkt oder eine Gerade invariant bleibt, in drei Klassen eintheilen. In die erste Klasse rechnen wir $g_r$, wenn $G_r$ überhaupt kein Linienelement invariant lässt, in die zweite, wenn $G_r$ mindestens ein reelles Linienelement invariant lässt, in die dritte, wenn $G_r$ kein reelles, sondern nur imaginäre Linienelemente invariant lässt.

Gehört $g_r$ der ersten Klasse an, so lässt $G_r$ entweder eine reelle Gerade aber keinen auf ihr liegenden Punkt oder einen reellen Punkt aber keine hindurchgehende Gerade invariant; nach \mbox{\hyperlink{lie-tg-III-de-Par-24}{§~24}}, \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}} ff. ist daher $G_r$ durch eine projective Transformation der Ebene mit einer der Gruppen [1] \ldots\ [6] auf \mbox{\hyperlink{lie-tg-III-de-S-95}{S.~95}} und 96 ähnlich. Es liegt auf der Hand, dass dann auch $g_r$ durch eine reelle projective Transformation mit einer dieser Gruppen ähnlich ist.

Gehört $g_r$ der zweiten Klasse an, so kann es durch eine reelle projective Transformation in eine reelle Untergruppe der fünfgliedrigen reellen Gruppe:
\Folio{382}{Kapitel 19}{lie-III-later}{\PrintNumber{382}{382}}
\begin{equation}\tag*{[7]}
p, \; q, \; xq, \; xp, \; yq
\end{equation}
übergeführt werden (vgl. \mbox{\hyperlink{lie-tg-III-de-S-96}{S.~96}}). Wir brauchen daher blos alle reellen Untergruppen von [7] zu bestimmen.

Da jede reelle Untergruppe von [7] augenscheinlich die $\infty^1$ reellen Geraden: $x = \mathrm{const.}$ entweder null- oder ein- oder zweigliedrig transformirt, so können wir diese Untergruppen genau in derselben Weise bestimmen, wie das in \mbox{\hyperlink{lie-tg-III-de-Par-25}{§~25}}, \mbox{\hyperlink{lie-tg-III-de-S-97}{S.~97}} ff. unter Benutzung der Ergebnisse des \mbox{\hyperlink{lie-tg-III-de-Par-20}{§~20}}, \mbox{\hyperlink{lie-tg-III-de-S-81}{S.~81}} ff. durchgeführt ist. Dass wir uns jetzt auf reelle Gruppen beschränken, macht dabei gar keinen Unterschied, da wir damals nur solche endliche Transformationen der Gruppe [7] benutzt haben, die reell sind, wenn die betrachtete Untergruppe von [7] reell ist\EDNote{fn56}{382}{*)}{Eine Ausnahme hiervon findet nur auf \mbox{\hyperlink{lie-tg-III-de-S-82}{S.~82}} statt, dort kann nämlich die infinitesimale Transformation: $p + (\alpha' x + \beta' y + \gamma')q$ durch \textit{reelle} Transformationen von der benutzten Form nur auf eine der vier Formen: $p_1 + y_1 q_1$; $p_1 + x_1 q_1$; $p_1 - x_1 q_1$; $p_1$ gebracht werden; augenscheinlich geht aber: $p_1 - x_1 q_1$ in: $p_2 + x_2 q_2$ über, wenn man die reelle endliche Transformation: $x_2 = x_1$, $y_2 = -y_1$ der Gruppe [7] anwendet.}. Hieraus folgt, dass jede reelle Untergruppe der Gruppe [7] durch eine reelle Transformation dieser Gruppe auf eine der Formen: [8] \ldots\ [39] (s. \mbox{\hyperlink{lie-tg-III-de-S-97}{S.~97}} ff.) gebracht werden kann. Die Untersuchungen des \mbox{\hyperlink{lie-tg-III-de-Par-26}{§~26}}, \mbox{\hyperlink{lie-tg-III-de-S-103}{S.~103}} ff. zeigen endlich, welche unter den gefundenen Gruppen innerhalb der reellen allgemeinen projectiven Gruppe gleichberechtigt sind. Man überzeugt sich auf diese Weise, dass in der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} f. alle reellen projectiven Gruppen, die ein reelles Linienelement invariant lassen, repräsentirt sind.

Gehört endlich $g_r$ unsrer dritten Klasse an, so lässt $G_r$ entweder eine reelle Gerade und auf ihr zwei conjugirt imaginäre Punkte invariant oder einen reellen Punkt und zwei hindurchgehende conjugirt imaginäre Gerade. Im ersten Falle verlegen wir die beiden invarianten Punkte durch eine reelle projective Transformation in die imaginären Kreispunkte, dann wird $g_r$ eine reelle Untergruppe der viergliedrigen reellen Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-27}{}
\begin{equation}\tag{27}
\boxed{p, \; q, \; yp - xq, \; xp + yq}\,.
\end{equation}
Im zweiten Falle führen wir die beiden invarianten Geraden in die beiden: $x + iy = 0$, $x - iy = 0$ über und damit $g_r$ in eine reelle Untergruppe der viergliedrigen reellen Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-28}{}
\begin{equation}\tag{28}
\boxed{yp - xq, \; xp + yq, \; x^2p + xyq, \; xyp + y^2q}\,,
\end{equation}
die offenbar mit der Gruppe (27) gleichzusammengesetzt und dualistisch
\Folio{383}{Kapitel 19}{lie-III-later}{\PrintNumber{383}{383}}ist. Wir brauchen jedoch nur solche Untergruppen dieser beiden Gruppen zu berücksichtigen, die kein reelles Linienelement stehen lassen.

Enthält eine reelle Untergruppe von \hyperlink{lie-tg-III-de-Kap-19-Eq-27}{(27)} keine infinitesimale Translation, so hat sie eine der drei Formen:
\begin{gather*}
yp - xq + \alpha p + \beta q, \; xp + yq + \lambda p + \mu q \\
yp - xq + c(xp + yq) + \alpha p + \beta q, \\
xp + yq + \alpha p + \beta q.
\end{gather*}
Von diesen Formen braucht die dritte nicht berücksichtigt zu werden, da bei ihr unendlich viele reelle Linienelemente invariant bleiben. In den beiden ersten Fällen kann man durch eine reelle Transformation:
\[
x_1 = x + a, \quad y_1 = y + b
\]
stets die beiden Formen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-29}{}
\begin{equation}\tag{29}
\boxed{yp - xq, \; xp + yq} \qquad \boxed{yp - xq + c(xp + yq)}
\end{equation}
erreichen, wo die reelle Constante $c$ wegen der Vertauschbarkeit von $x$ und $y$ auf die Werthe: $c \geqq 0$ beschränkt werden kann.

Enthielte eine reelle Untergruppe $\gamma$ von \hyperlink{lie-tg-III-de-Kap-19-Eq-27}{(27)} blos eine infinitesimale reelle Translation: $\alpha p + \beta q$, so erzeugte die eine eingliedrige invariante Untergruppe von $\gamma$, $\gamma$ hätte daher, wie man sofort sieht, eine der beiden Formen:
\[
\alpha p + \beta q; \quad \alpha p + \beta q, \; xp + yq + \lambda p + \mu q
\]
und liesse daher unendlich viele reelle Linienelemente in Ruhe.

Enthält endlich eine reelle Untergruppe von \hyperlink{lie-tg-III-de-Kap-19-Eq-27}{(27)}, die kein reelles Linienelement stehen lässt, $p$ und $q$ beide, so hat sie die Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-30}{}
\begin{equation}\tag{30}
\boxed{p, \; q, \; yp - xq + c(xp + yq)}\,,
\end{equation}
wo $c \geqq 0$ angenommen werden kann.

In ähnlicher Weise erkennt man, dass jede reelle Untergruppe von \hyperlink{lie-tg-III-de-Kap-19-Eq-28}{(28)}, die kein reelles Linienelement invariant lässt, durch eine reelle projective Transformation auf eine der Formen (29) und:
\hypertarget{lie-tg-III-de-Kap-19-Eq-31}{}
\begin{equation}\tag{31}
\boxed{yp - xq + c(xp + yq), \; x^2p + xyq, \; xyp + y^2q}
\end{equation}
gebracht werden kann.

Damit sind nunmehr alle reellen projectiven Gruppen der Ebene bestimmt. Da die zweite der Gruppen (26), \mbox{\hyperlink{lie-tg-III-de-S-381}{S.~381}} offenbar durch eine reelle projective Transformation mit der Gruppe:
\[
p + xq, \; xp + 2yq, \; (x^2 - y)p + xyq
\]
\Folio{384}{Kapitel 19}{lie-III-later}{\PrintNumber{384}{384}}des reellen Kegelschnitts: $y - \frac{1}{2} x^2 = 0$ ähnlich ist, so ergiebt sich, dass man zu den Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} f. nur noch die Gruppen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
{\setlength{\fboxrule}{1.2pt}\boxed{p + x^2p + xyq, \; q + xyp + y^2q, \; yp - xq}} \\[4pt]
\boxed{p, \; q, \; yp - xq, \; xp + yq} \;\sim\; \boxed{x^2p + xyq, \; xyp + y^2q, \; yp - xq, \; xp + yq} \\[4pt]
\boxed{\begin{gathered}
p, \; q, \; yp - xq + c(xp + yq) \\[-2pt]
{\scriptstyle (c \geqq 0)}
\end{gathered}} \;\sim\; \boxed{\begin{gathered}
x^2p + xyq, \; xyp + y^2q, \; yp - xq - c(xp + yq) \\[-2pt]
{\scriptstyle (c \geqq 0)}
\end{gathered}} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{yp - xq, \; xp + yq}} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{yp - xq + c(xp + yq) \quad {\scriptstyle (c \geqq 0)}}}
\end{gathered}\right.
\end{equation}
hinzuzufügen braucht, um auch für jeden Typus von reellen projectiven Gruppen der Ebene einen und nur einen Repräsentanten zu haben. Erwähnt sei noch, dass alle Gruppen, die hier oder auf \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} f. als zu einander dualistisch bezeichnet sind, es durch eine \textit{reelle} dualistische Transformation sind.

Ebenso wie wir alle reellen Gruppen von Punkttransformationen der Ebene bestimmt haben, kann man natürlich auch alle reellen endlichen Berührungstransformationsgruppen der Ebene aufsuchen. Wir wollen die Bestimmung dieser Gruppen nicht durchführen, wir beschränken uns vielmehr auf einige Bemerkungen über die irreducibeln unter diesen Gruppen.

Eine reelle Gruppe $G$ von Berührungstransformationen der Ebene ist irreducibel, wenn sie keine reelle Schaar von $\infty^2$ Curven invariant lässt. Ist nun $G$ auch als Gruppe von complexen Berührungstransformationen irreducibel, lässt es also auch keine imaginäre Schaar von $\infty^2$ Curven invariant, so ist es, wie man sich leicht überzeugt, entweder zehn- oder sieben- oder sechsgliedrig und durch eine reelle Berührungstransformation mit einer der drei Gruppen ähnlich, die in Abschn. II auf S. 432, 425 und 419 angegeben sind. Ist andrerseits $G$ als Gruppe von complexen Berührungstransformationen reducibel, so lässt es zwei conjugirt imaginäre Schaaren von je $\infty^2$ Curven invariant und kann, wie Engel bemerkt hat, durch eine reelle Berührungstransformation auf eine solche Form gebracht werden, dass diese beiden invarianten Curvenschaaren durch die gewöhnliche Differentialgleichung zweiter Ordnung:
\[
\left(\frac{d^2 y}{dx^2}\right)^2 + 1 = 0
\]
\Folio{385}{Kapitel 19}{lie-III-later}{\PrintNumber{385}{385}}definirt werden. $G$ ist in diesem Falle durch eine imaginäre Berührungstransformation entweder mit der allgemeinen projectiven Gruppe der Ebene ähnlich oder mit gewissen Untergruppen dieser Gruppe.

Endlich noch ein paar Worte über die reellen Gruppen von Euklidischen Bewegungen im gewöhnlichen Raume.

Alle diese Gruppen sind reelle Untergruppen der Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-33}{}
\begin{equation}\tag{33}
\boxed{p, \; q, \; r, \; xq - yp, \; yr - zq, \; zp - xr}
\end{equation}
ihre Bestimmung kann nach der in \mbox{\hyperlink{lie-tg-III-de-Kap-11}{Kapitel~11}} auseinandergesetzten Methode durchgeführt werden. Da nun die Gruppe:
\[
xq - yp, \; yr - zq, \; zp - xr
\]
augenscheinlich keine reellen zweigliedrigen Untergruppen enthält, so findet man ohne Schwierigkeit, dass jede solche Gruppe, die nicht mit der Gruppe (33) zusammenfällt, durch eine reelle Transformation der Gruppe (33) auf eine der Formen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-34}{}
\begin{equation}\tag{34}
\left\{\begin{gathered}
\boxed{xq - yp, \; yr - zq, \; zp - xr} \qquad \boxed{xq - yp, \; p, \; q, \; r} \\[4pt]
\boxed{xq - yp + cr} \qquad \boxed{xq - yp, \; r} \qquad \boxed{xq - yp + cr, \; p, \; q} \\[4pt]
\boxed{p} \qquad \boxed{p, \; q} \qquad \boxed{p, \; q, \; r}
\end{gathered}\right.
\end{equation}
gebracht werden kann\EDNote{fn57}{385}{*)}{Die reellen Gruppen von Bewegungen hat zuerst C. Jordan aufgestellt, (1868 in den Annali di Matematica), die nichtreellen kommen bei ihm nicht vor.}. Hier bedeutet $c$ natürlich einen reellen Parameter.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{84}
\begin{center}\gesperrt{Reelle Gruppen des $R_n$ mit einer reellen invarianten Gleichung:}\end{center}
\[
\sum \mathfrak{f}_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0.
\]

Wir nehmen jetzt das Problem des \mbox{\hyperlink{lie-tg-III-de-Kap-17}{Kapitels~17}} wieder auf, aber indem wir uns auf reelle Gruppen beschränken. Wir suchen also alle \textit{reellen} Gruppen in den $n$ \textit{reellen} Veränderlichen $x_1 \ldots x_n$, bei denen eine \textit{reelle} Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-35}{}
\begin{equation}\tag{35}
\sum_{k, \nu}^{1 \ldots n} \mathfrak{f}_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0
\end{equation}
\Folio{386}{Kapitel 19}{lie-III-later}{\PrintNumber{386}{386}}mit nicht verschwindender Determinante invariant bleibt und bei denen die $\infty^{n-1}$ \textit{reellen} Linienelemente: $dx_1 \ldots dx_n$ durch jeden festgehaltenen \textit{reellen} Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt werden. \textit{Die Zahl $n$ setzen wir dabei zunächst grösser als 2 voraus.}

Gäbe es unter den gesuchten Gruppen eine intransitive, so zerfiele der Raum bei dieser Gruppe in $\infty^q$ reelle $(n - q)$-fach ausgedehnte Mannigfaltigkeiten, die sämmtlich invariant blieben und wo $q$ einen der Werthe $1, 2 \ldots n - 1$ hätte; dann aber bliebe mit jedem festgehaltenen reellen Punkte von allgemeiner Lage zugleich ein ebenes Bündel von $\infty^{n-q-1}$ hindurchgehenden reellen Linienelementen invariant, die reellen Linienelemente durch den festgehaltenen Punkt würden also sicher nicht in so allgemeiner Weise transformirt, wie es mit der Invarianz der Gleichung \hyperlink{lie-tg-III-de-Kap-19-Eq-35}{(35)} verträglich ist. Demnach sind die gesuchten Gruppen alle transitiv. Auf Grund des \mbox{\hyperlink{lie-tg-III-de-Thm-33}{Theorems~33}}, \mbox{\hyperlink{lie-tg-III-de-S-366}{S.~366}} können wir uns daher von vornherein auf solche Gruppen beschränken, in deren Transformationsgleichungen nur analytische Functionen auftreten.

Es sei nun $x_1^0 \ldots x_n^0$ ein reeller Punkt von allgemeiner Lage. Durch eine reelle Translation können wir dann zunächst diesen Punkt in den Coordinatenanfang verlegen, wir dürfen also ohne Weiteres: $x_1^0 = \cdots = x_n^0 = 0$ annehmen. Ferner können wir, wie sich aus der bekannten Theorie der reellen quadratischen Formen ergiebt, durch eine reelle lineare homogene Transformation in den $x$ stets erreichen, dass die Gleichung:
\[
\sum_{k, \nu}^{1 \ldots n} \mathfrak{f}_{k\nu}(0 \ldots 0)\, dx_k\, dx_\nu = 0
\]
die einfache Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-36}{}
\begin{equation}\tag{36}
dx_1^2 + dx_2^2 + \cdots + dx_m^2 - (dx_{m+1}^2 + \cdots + dx_n^2) = 0
\end{equation}
erhält, wo die positive ganze Zahl $m$ der Bedingung: $\frac{1}{2} n \leqq m \leqq n$ genügt.

Nunmehr ergiebt sich, da $n > 2$ sein soll, in derselben Weise wie auf \mbox{\hyperlink{lie-tg-III-de-S-316}{S.~316}} ff., dass jede Gruppe von der verlangten Beschaffenheit in der Umgebung des Punktes: $x_1 = \cdots = x_n = 0$ von allgemeiner Lage die folgenden infinitesimalen Transformationen enthält:

\textit{Erstens} $n$ reelle infinitesimale Transformationen:
\hypertarget{lie-tg-III-de-Kap-19-Eq-37}{}
\begin{equation}\tag{37}
p_1 + \cdots, \; \cdots, \; p_n + \cdots
\end{equation}
von nullter Ordnung in den $x$.

\textit{Zweitens} entweder $\frac{n(n - 1)}{1 \mathbin{.} 2}$ oder $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ unabhängige reelle
\Folio{387}{Kapitel 19}{lie-III-later}{\PrintNumber{387}{387}}infinitesimale Transformationen erster Ordnung, aus denen sich keine Transformation von zweiter oder höherer Ordnung linear ableiten lässt. Im ersten Falle haben diese Transformationen die Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-38}{}
\begin{equation}\tag{38}
\left\{\begin{gathered}
x_\mu p_\nu - x_\nu p_\mu + \cdots, \quad x_\mu p_{m+k} + x_{m+k} p_\mu + \cdots \\
x_{m+k} p_{m+j} - x_{m+j} p_{m+k} + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m),}
\end{gathered}\right.
\end{equation}
im zweiten kommt zu den eben geschriebenen noch eine reelle Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-39}{}
\begin{equation}\tag{39}
\sum_{1}^{n}{}^{\nu} x_\nu p_\nu + \cdots
\end{equation}
hinzu.

Infinitesimale Transformationen von höherer Ordnung treten entweder gar nicht auf, oder es kommen $n$ solche von zweiter Ordnung vor, nämlich:
\hypertarget{lie-tg-III-de-Kap-19-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{gathered}
2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - \left(\sum_{1}^{m}{}^{\nu} x_\nu^2 - \sum_{1}^{n-m}{}^{k} x_{m+k}^2\right) p_\mu + \cdots \\
2 x_{m+j} \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \left(\sum_{1}^{m}{}^{\nu} x_\nu^2 - \sum_{1}^{n-m}{}^{k} x_{m+k}^2\right) p_{m+k} + \cdots \\
{\scriptstyle (\mu = 1 \ldots m;\; j = 1 \ldots n - m).}
\end{gathered}\right.
\end{equation}

Diese Transformationen, die natürlich reell sein müssen, können jedoch nur dann auftreten, wenn eine Transformation von der Form (39) vorhanden ist. Infinitesimale Transformationen von dritter und höherer Ordnung sind ausgeschlossen.

Enthält daher eine Gruppe von der verlangten Beschaffenheit eine Transformation von der Form (39), so sind nur zwei Fälle denkbar: entweder ist sie von $\frac{n(n+1)}{1 \mathbin{.} 2} + 1$ infinitesimalen Transformationen von der Form: (37), (38), (39) erzeugt oder von $\frac{(n+1)(n+2)}{1 \mathbin{.} 2}$ Transformationen von der Form (37) $\ldots$ (40). Im ersten Falle erkennt man durch Verbindung des auf \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}}\,f. Gesagten mit den Entwicklungen in Abschn.~I, S.~616---618, dass die Gruppe durch eine reelle Punkttransformation des $R_n$ mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-41}{}
\begin{equation}\tag{41}
\boxed{\begin{gathered}
p_1 \cdots p_n,\; x_1 p_1 + \cdots + x_n p_n,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
ähnlich ist. Im zweiten Falle ergiebt sich ebenso, dass die Gruppe durch eine reelle Punkttransformation die Form:
\Folio{388}{Kapitel 19}{lie-III-later}{\PrintNumber{388}{388}}
\hypertarget{lie-tg-III-de-Kap-19-Eq-42}{}
\begin{equation}\tag{42}
\boxed{\begin{gathered}
p_1 \ldots p_n,\; U,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
2 x_\mu U - \left(\sum_{1}^{m}{}^{\tau} x_\tau^2 - \sum_{1}^{n-m}{}^{s} x_{m+s}^2\right) p_\mu \\
2 x_{m+k} U + \left(\sum_{1}^{m}{}^{\tau} x_\tau^2 - \sum_{1}^{n-m}{}^{s} x_{m+s}^2\right) p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
erhalten kann, wo zur Abkürzung: $x_1 p_1 + \cdots + x_n p_n = U$ gesetzt ist.

Jetzt fehlen nur noch die reellen Gruppen des $R_n$, die von $\frac{n(n+1)}{1 \mathbin{.} 2}$ unabhängigen infinitesimalen Transformationen von der Form (37), (38) erzeugt sind.

Es sei $g$ eine solche Gruppe und $G$ sei die nach \mbox{\hyperlink{lie-tg-III-de-S-362}{S.~362}} zu ihr gehörige Gruppe von complexen Transformationen. Denken wir uns in $G$ an Stelle von $x_1 \ldots x_n$ die neuen Veränderlichen:
\[
x_1' = x_1, \ldots, x_m' = x_m,\; x_{m+1}' = i x_{m+1}. \ldots,\; x_n' = i x_n
\]
eingeführt, so erhalten wir eine Gruppe, die von $\frac{n(n+1)}{1 \mathbin{.} 2}$ infinitesimalen Transformationen von der Form:
\[
p_\mu' + \cdots,\; x_\mu' p_\nu' - x_\nu' p_\mu' + \cdots \range{\mu, \nu = 1 \ldots n}
\]
erzeugt ist und die nach \mbox{\hyperlink{lie-tg-III-de-S-333}{S.~333}} durch eine Punkttransformation von der Gestalt:
\[
\mathfrak{x}_1 = x_1' + \cdots,\; \cdots,\; \mathfrak{x}_n = x_n' + \cdots
\]
entweder in die Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-43}{}
\begin{equation}\tag{43}
\mathfrak{p}_\mu,\; \mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
aller Euklidischen Bewegungen übergeführt werden kann oder in die projective Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-44}{}
\begin{equation}\tag{44}
\mathfrak{p}_\mu - \mathfrak{x}_\mu \mathfrak{U},\quad \mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
der Mannigfaltigkeit zweiten Grades: $\mathfrak{x}_1^2 + \cdots + \mathfrak{x}_n^2 - 1 = 0$. Wir können daher schliessen, dass $G$ jedenfalls durch eine reelle oder imaginäre Punkttransformation mit einer der beiden Gruppen (43), (44) ähnlich ist und zwar durch eine Punkttransformation, die sich in der Umgebung des Coordinatenanfangs regulär verhält.

Zuerst betrachten wir den Fall, dass $G$ mit der Gruppe (43) ähnlich ist.

Von der Gruppe (43) der Euklidischen Bewegungen wissen wir (s.~\mbox{\hyperlink{lie-tg-III-de-S-357}{S.~357}}), dass sie nur \textit{eine} $n$-gliedrige invariante Untergruppe mit
\Folio{389}{Kapitel 19}{lie-III-later}{\PrintNumber{389}{389}}paarweise vertauschbaren infinitesimalen Transformationen enthält, nämlich die Gruppe: $\mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_n$ aller Translationen. Für die mit ihr ähnliche Gruppe $G$ gilt natürlich entsprechendes, auch sie kann nur \textit{eine} $n$-gliedrige invariante Untergruppe enthalten, deren Transformationen paarweise vertauschbar sind. Diese invariante Untergruppe $\gamma$ von G
muss nach \mbox{\hyperlink{lie-tg-III-de-S-363}{S.~363}}\,f. $n$ unabhängige \textit{reelle} infinitesimale Transformationen enthalten, die, wie man sich leicht überzeugt, sämmtlich von nullter Ordnung in $x_1 \ldots x_n$ sind und daher die Form:
\[
p_1 + \cdots,\; \cdots,\; p_n + \cdots
\]
haben. Auf Grund von \mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}}\,f. können wir daher schliessen, dass $\gamma$ durch eine reelle Punkttransformation von der Form:
\[
\bar{x}_\nu = x_\nu + \cdots \range{\nu = 1 \ldots n}
\]
mit der Gruppe: $\bar{p}_1 \allowbreak{}\ldots \bar{p}_n$ aller Translationen ähnlich ist. Führen wir diese Transformation auf $G$ aus, so bekommt $G$ die Gestalt:
\hypertarget{lie-tg-III-de-Kap-19-Eq-45}{}
\begin{equation}\tag{45}
\left\{\begin{gathered}
\bar{p}_1 \cdots \bar{p}_n,\; \bar{x}_\mu \bar{p}_\nu - \bar{x}_\nu \bar{p}_\mu + \cdots,\; \bar{x}_\mu \bar{p}_{m+k} + \bar{x}_{m+k} \bar{p}_\mu + \cdots \\
\bar{x}_{m+k} \bar{p}_{m+j} - \bar{x}_{m+j} \bar{p}_{m+k} + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}\right.
\end{equation}
und in dieser neuen Gruppe muss selbstverständlich: $\bar{p}_1 \allowbreak{}\ldots \bar{p}_n$ eine invariante Untergruppe sein. Hieraus folgt sofort, dass in den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-19-Eq-45}{(45)} die weggelassenen Glieder zweiter und höherer Ordnung verschwinden.

Wenn also die Gruppe $G$ durch eine reelle oder imaginäre Punkttransformation mit der Gruppe (43) der Euklidischen Bewegungen ähnlich ist, so ist sie durch eine reelle Punkttransformation mit der Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-46}{}
\begin{equation}\tag{46}
\boxed{\begin{gathered}
p_1 \ldots p_n,\; x_\mu p_\nu - x_\nu p_\mu,\; x_\mu p_{m+k} + x_{m+k} p_\mu \\
x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
ähnlich. Dasselbe gilt natürlich von der reellen Gruppe $g$, zu der $G$ gehört.

Es sei zweitens $G$ durch eine reelle oder imaginäre Punkttransformation mit der Gruppe (44) ähnlich.

Die Gruppe (44) steckt nach \mbox{\hyperlink{lie-tg-III-de-S-359}{S.~359}}, Satz 1 nur in einer einzigen endlichen continuirlichen Gruppe, bei der die $\infty^{n-1}$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage in allgemeinster Weise, das heisst $(n^2 - 1)$-gliedrig transformirt werden, nämlich nur in der $n(n+2)$-gliedrigen allgemeinen projectiven Gruppe:
\hypertarget{lie-tg-III-de-Kap-19-Eq-47}{}
\begin{equation}\tag{47}
\mathfrak{p}_\mu,\; \mathfrak{x}_\mu \mathfrak{p}_\nu,\; \mathfrak{x}_\mu \mathfrak{U} \range{\mu, \nu = 1 \ldots n}
\end{equation}
\Folio{390}{Kapitel 19}{lie-III-later}{\PrintNumber{390}{390}}des Raumes $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$. Die Gruppe $G$, die mit der Gruppe (44) durch eine in der Umgebung des Coordinatenanfangs reguläre Punkttransformation ähnlich ist, kann daher jedenfalls nur in einer einzigen endlichen continuirlichen Gruppe $\Gamma$ stecken, bei der die Linienelemente durch den Coordinatenanfang, sobald dieser festgehalten wird, in allgemeinster Weise transformirt werden. Diese Gruppe $\Gamma$ ist $n(n+2)$-gliedrig und enthält, da sie einzig in ihrer Art ist, $n(n+2)$ unabhängige \textit{reelle} infinitesimale Transformationen, die nach Abschn.~I, Kap.~29 die Form haben:
\begin{gather*}
p_\mu + \cdots,\; x_\mu p_\nu + \cdots,\; x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots n).}
\end{gather*}
Hieraus folgt zunächst, dass $\Gamma$ durch eine reelle Transformation von der Gestalt:
\[
\mathfrak{x}_1 = x_1 + \cdots,\quad \mathfrak{x}_n = x_n + \cdots
\]
mit der Gruppe (47) ähnlich ist (vgl.~\mbox{\hyperlink{lie-tg-III-de-S-364}{S.~364}}\,f.). Zu gleicher Zeit ergiebt sich aber, dass bei dieser Transformation die Gruppe $G$ in eine \textit{projective} Gruppe von der Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-48}{}
\begin{equation}\tag{48}
\left\{\begin{gathered}
\mathfrak{p}_1 + \cdots,\; \cdots,\; \mathfrak{p}_n + \cdots \\
\mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu + \cdots,\; \mathfrak{x}_\mu \mathfrak{p}_{m+k} + \mathfrak{x}_{m+k} \mathfrak{p}_\mu + \cdots \\
\mathfrak{x}_{m+k} \mathfrak{p}_{m+j} - \mathfrak{x}_{m+j} \mathfrak{p}_{m+k} + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}\right.
\end{equation}
übergeht, deren infinitesimale Transformationen sämmtlich reell sind.

Da die Gruppe (48) projectiv und mit der Gruppe (44) ähnlich ist, so ist sie nach Theor.~19, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}} selbst die projective Gruppe einer nicht ausgearteten Mannigfaltigkeit zweiten Grades. Die Gleichung dieser Mannigfaltigkeit ist in unserm Falle offenbar reell, demnach ist auch die zum Coordinatenanfang gehörige $(n - 1)$-fach ausgedehnte Polarebene reell. Da überdies der Coordinatenanfang ein Punkt von allgemeiner Lage ist und also nicht auf seiner Polarebene liegt, so können wir seine Polarebene durch eine reelle projective Transformation von der Gestalt: $\mathfrak{x}_\nu' = \mathfrak{x}_\nu + \cdots$ ins Unendliche verlegen. Die Gruppe (48) wird dabei die einfache Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-48p}{}
\begin{equation}\tag{48'}
\left\{\begin{gathered}
\mathfrak{p}_1 + \cdots,\; \cdots,\; \mathfrak{p}_n + \cdots \\
\mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu,\quad \mathfrak{x}_\mu \mathfrak{p}_{m+k} + \mathfrak{x}_{m+k} \mathfrak{p}_\mu \\
\mathfrak{x}_{m+k} \mathfrak{p}_{m+j} - \mathfrak{x}_{m+j} \mathfrak{p}_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}\right.
\end{equation}
annehmen. Nun aber sind die $\infty^1$ Mannigfaltigkeiten:
\[
\mathfrak{x}_1^2 + \cdots + \mathfrak{x}_m^2 - (\mathfrak{x}_{m+1}^2 + \cdots + \mathfrak{x}_n^2) = \frac{1}{a}
\]
\Folio{391}{Kapitel 19}{lie-III-later}{\PrintNumber{391}{391}}offenbar die einzigen nicht ausgearteten Mannigfaltigkeiten zweiten Grades, die bei den $\frac{n(n-1)}{1 \mathbin{.} 2}$ infinitesimalen Transformationen:
\begin{gather*}
\mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu,\; \mathfrak{x}_\mu \mathfrak{p}_{m+k} + \mathfrak{x}_{m+k} \mathfrak{p}_\mu \\
\mathfrak{x}_{m+k} \mathfrak{p}_{m+j} - \mathfrak{x}_{m+j} \mathfrak{p}_{m+k}
\end{gather*}
invariant bleiben. Die infinitesimalen Transformationen nullter Ordnung unter den Transformationen $(48')$ können daher auf die Form:
\begin{gather*}
\mathfrak{p}_\mu - a \mathfrak{x}_\mu \mathfrak{U},\; \mathfrak{p}_{m+k} + a \mathfrak{x}_{m+k} \mathfrak{U} \\
{\scriptstyle (\mu = 1 \ldots m;\; k = 1 \ldots n - m),}
\end{gather*}
gebracht werden, wo $a$ eine reelle, von Null verschiedene Constante sein muss. Durch eine reelle projective Transformation kann man schliesslich $a$ entweder gleich $-1$ oder gleich $+1$ machen.

Wenn also $G$ durch eine reelle oder imaginäre Punkttransformation mit der Gruppe (44) ähnlich ist, so giebt es stets eine reelle Punkttransformation, bei der $G$ und somit auch $g$ entweder die Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-49}{}
\begin{equation}\tag{49}
\boxed{\begin{gathered}
p_\mu + x_\mu U,\; p_{m+k} - x_{m+k} U,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
oder die Form:
\hypertarget{lie-tg-III-de-Kap-19-Eq-50}{}
\begin{equation}\tag{50}
\boxed{\begin{gathered}
p_\mu - x_\mu U,\; p_{m+k} + x_{m+k} U,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
erhält. Ist insbesondre $n = 2m$, so sind offenbar diese beiden Formen durch die reelle projective Transformation:
\[
x_\mu' = x_{m+\mu},\; x_{m+\mu}' = x_\mu \range{\mu = 1 \ldots m}
\]
mit einander ähnlich.

Hiermit sind auch alle reellen Gruppen von der Form (37), (38) gefunden und die Aufgabe, die wir uns gestellt hatten, ist erledigt. Wir erhalten das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{35} \gesperrt{\textit{Lässt eine reelle continuirliche Gruppe in $n > 2$ reellen Veränderlichen $x_1 \ldots x_n$ eine reelle Gleichung:}}
\[
\sum_{k\nu}^{1 \ldots n} \mathfrak{f}_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0
\]
\gesperrt{\textit{mit nicht identisch verschwindender Determinante invariant und ist sie ausserdem so beschaffen, dass die $\infty^{n-1}$ reellen}}
\Folio{392}{Kapitel 19}{lie-III-later}{\PrintNumber{392}{392}}\gesperrt{\textit{Linienelemente durch jeden festgehaltnen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt werden, so hat sie entweder $\frac{(n+1)(n+2)}{1 \mathbin{.} 2}$ oder $\frac{n(n+1)}{1 \mathbin{.} 2} + 1$ oder $\frac{n(n+1)}{1 \mathbin{.} 2}$ Parameter. Im ersten Falle ist sie durch eine reelle Punkttransformation des $R_n$ ähnlich mit einer Gruppe von der Form (42), \mbox{\hyperlink{lie-tg-III-de-S-388}{S.~388}}, wo $m$ eine der ganzen Zahlen ist, die der Bedingung: $\frac{1}{2} n \leqq m \leqq n$ genügen. Im zweiten Falle ist sie durch eine reelle Punkttransformation ähnlich mit einer Gruppe von der Form (41). Im dritten Falle kann sie durch eine reelle Punkttransformation entweder in eine Gruppe von der Form (46), \mbox{\hyperlink{lie-tg-III-de-S-389}{S.~389}} übergeführt werden, oder in die reelle projective Gruppe einer solchen nicht ausgearteten Mannigfaltigkeit zweiten Grades, die durch eine reelle Gleichung zwischen $x_1 \ldots x_n$ dargestellt wird.}}

Was endlich den Fall $n = 2$ angeht, so können wir uns sehr kurz fassen.

Lässt eine reelle Gruppe der Ebene eine reelle Gleichung:
\[
\alpha(x, y)\, dx^2 + 2\beta(x, y)\, dx\, dy + \gamma(x, y)\, dy^2 = 0
\]
mit nicht identisch verschwindender Determinante: $\beta^2 - \alpha\gamma$ invariant, so kann man zunächst durch eine reelle Punkttransformation erreichen, dass die Gleichung eine der beiden Formen:
\[
dx^2 + dy^2 = 0,\quad dx\, dy = 0
\]
erhält. Ausserdem ist noch die Forderung hinzuzufügen, dass die $\infty^1$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage in möglichst allgemeiner Weise, also eingliedrig transformirt werden. Die verschiedenen Formen, auf die eine derartige Gruppe gebracht werden kann, falls sie endlich ist, ergeben sich sofort, wenn man die Entwicklungen der SS.~370---380 benutzt.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{393}{Kapitel 19}{lie-III-later}{\PrintNumber{393}{393}}
\LieAbtheilung{lie-tg-III-de}{V}{Untersuchungen über die Grundlagen der Geometrie.}{Abtheilung V. Untersuchungen über die Grundlagen der Geometrie.}

Von einer Anzahl einfacher Grundbegriffe und Axiome ausgehend hat \gesperrt{Euklid} die Geometrie rein geometrisch entwickelt, ohne analytische Hülfsmittel zu benutzen. So bewunderungswürdig sein Lehrgebäude auch ist, so lässt es doch, wenn man die darin benutzten Grundlagen ins Auge fasst, noch einiges zu wünschen übrig.

Erstens nämlich übersieht man nicht, ob das System der Euklidischen Grundbegriffe und Axiome wirklich vollständig ist, auch ist es jetzt wohl allgemein anerkannt, dass \gesperrt{Euklid} im Laufe der Entwicklung stillschweigend Voraussetzungen eingeführt hat, die als Axiome hätten formulirt werden müssen. Zum Beispiel beruht die Einführung des Begriffs Flächenraum bei \gesperrt{Euklid} auf einem wirklichen Axiome, das von ihm nicht aufgestellt ist.

Zweitens aber ist es denkbar, dass gewisse unter den Euklidischen Axiomen überflüssig sind, das heisst, dass sie auf Grund der früheren Definitionen und Axiome bewiesen werden können.

Im Grunde ist es \textit{zunächst} viel wichtiger, sich darüber Gewissheit zu verschaffen, ob man ein vollständig ausreichendes System von Grundbegriffen und Axiomen besitzt, als nach etwaigen überflüssigen Axiomen zu fragen. Trotzdem harrt die Frage, inwieweit das Euklidische System von Axiomen vervollständigt werden muss, noch immer der endgültigen Erledigung. Um so eifriger hat man sich mit der zweiten Frage beschäftigt, sind doch die neueren Untersuchungen über die Grundlagen der Geometrie eigentlich nur durch die Frage nach der Beweisbarkeit oder Unbeweisbarkeit des elften Euklidischen Axioms, des Parallelenaxioms veranlasst worden.

\medskip

Nachdem mehrere Mathematiker, namentlich \gesperrt{Legendre}, zahlreiche vergebliche Versuche gemacht hatten, das Parallelenaxiom zu beweisen, gelang es zuerst \gesperrt{Lobatschewski} (1829) und kurz darauf \gesperrt{Bolyay} (1832) die Unbeweisbarkeit des Axioms indirect darzuthun,
\Folio{394}{Kapitel 19}{lie-III-later}{\PrintNumber{394}{394}}sie zeigten nämlich, dass sich eine Geometrie aufbauen lässt, in der das Parallelenaxiom gar nicht benutzt wird. Aus älteren Briefen von \gesperrt{Gauss}, die freilich erst viel später veröffentlicht worden sind, geht hervor, dass \gesperrt{Gauss} schon lange vorher zu ähnlichen Ergebnissen gelangt war.

Heute muss man sich eigentlich wundern, dass die Mathematiker erst auf diesem Umwege über die Nothwendigkeit des Parallelenaxioms aufgeklärt werden mussten, während doch ein einziger Blick auf die Kugeloberfläche ihnen hätte zeigen können, dass auch ohne das Parallelenaxiom eine widerspruchsfreie Geometrie möglich ist, die jedenfalls innerhalb eines passend gewählten Bereichs die vorhergehenden Axiome \gesperrt{Euklids} erfüllt.

\gesperrt{Lobatschewski} und \gesperrt{Bolyay} hatten ihre Geometrie ganz in der Weise \gesperrt{Euklids} entwickelt, also rein geometrisch. \gesperrt{Riemann} war der erste, der analytische Hülfsmittel anwendete, um über die Grundlagen der Geometrie Aufschluss zu gewinnen. Leider besitzen wir von seiner Hand keine ausführliche Darstellung seiner Untersuchungen, sondern wir sind auf die sehr knappen und darum oft schwer verständlichen Auseinandersetzungen in seiner 1854 gehaltenen Habilitationsrede\EDNote{fn58}{394}{*)}{Abh. d. Gött. Akad. Bd. 13, 1867. \gesperrt{Riemanns} ges. Werke, 1. Aufl. S.~254 ff.} angewiesen.

\gesperrt{Riemann} stellt an die Spitze seiner Untersuchung den Satz, dass der Raum eine Zahlenmannigfaltigkeit sei, dass also die Punkte des Raumes durch Coordinaten bestimmt werden können. Sodann fragt er, welche Eigenschaften dieser Zahlenmannigfaltigkeit zugeschrieben werden müssen, damit in ihr die Euklidische oder eine ähnliche Geometrie gelte. Die Beantwortung dieser Frage ist offenbar eine rein analytische Aufgabe, die für sich allein gelöst werden kann.

Allerdings tritt bei \gesperrt{Riemann} die wahre Bedeutung des Satzes, dass der Raum eine Zahlenmannigfaltigkeit sei, nicht hervor. \gesperrt{Riemann} sucht diesen Satz zu beweisen, aber sein Beweis kann nicht als stichhaltig gelten. Will man wirklich beweisen, dass der Raum eine Zahlenmannigfaltigkeit ist, so muss man vorher unzweifelhaft eine nicht geringe Anzahl von Axiomen aufstellen und dessen scheint sich \gesperrt{Riemann} nicht bewusst gewesen zu sein. Man muss dabei freilich auch bedenken, dass es \gesperrt{Riemann} darauf ankam, durch Einführung der Zahlenmannigfaltigkeit dem Problem eine rein analytische Fassung zu geben und dass die Voraussetzungen, unter denen die Einführung der Zahlenmannigfaltigkeit erst möglich ist, für ihn Nebensache waren. Dazu kommt, dass seine Abhandlung eine Probevorlesung
\Folio{395}{Kapitel 19}{lie-III-later}{\PrintNumber{395}{395}}und nicht zum Drucke bestimmt war; wäre er dazu gekommen, sie selbst zu veröffentlichen, er hätte gewiss manches anders gemacht.

Uebrigens ist die Einführung der Zahlenmannigfaltigkeit in die Untersuchungen über die Grundlagen der Geometrie keineswegs eine Willkürlichkeit, sondern in der Natur der Sache begründet. Beim Aufbau der Geometrie sind nämlich verschiedene Stufen zu unterscheiden. Eine Stufe ist vom Parallelenaxiome sowie von den Begriffen Flächeninhalt und irrationale Zahl unabhängig. Es giebt aber auch höhere Stufen, u. A. eine, wo sich der Begriff der irrationalen Zahl nicht vermeiden lässt und wo es als Axiom eingeführt werden muss, dass jedenfalls die Gerade eine Zahlenmannigfaltigkeit sei. Hr. \gesperrt{G. Cantor}
ist der Erste, der auf die Nothwendigkeit hingewiesen hat, ein Axiom dieser Art einzuführen, wenn man das Gebäude der Geometrie zum Abschluss bringen will.

Die Geometrie der Zahlenmannigfaltigkeit begründet \gesperrt{Riemann} auf den Begriff des Bogenelements, aus dem sich durch Integration der Begriff der Länge einer endlichen Linie ergiebt. Er verlangt, dass das Quadrat des Bogenelements eine ganze homogene Function zweiten Grades von den Differentialen der Coordinaten sei; indem er u. A. noch die Forderung hinzufügt, dass sich jede Linie beliebig ohne Aenderung ihrer Länge bewegen könne, gelangt er zu dem Ergebniss, dass ausser der Euklidischen Geometrie noch zwei andre Geometrien möglich seien. Von diesen fällt die eine mit der von \gesperrt{Lobatschewski} aufgestellten zusammen, die andere entspricht der Geometrie auf der Kugeloberfläche.

\gesperrt{Riemanns} Untersuchungen über das Bogenelement, die allerdings von \gesperrt{Riemann} selbst nur skizzirt sind, haben vor allen Dingen vom Standpunkte der Analysis aus das grösste Interesse; sie sind u. A. wahrscheinlich die Veranlassung gewesen, dass später (von 1870 an) die Herren \gesperrt{Lipschitz} und \gesperrt{Christoffel} die Theorie der Differentialausdrücke zweiten Grades entwickelt haben, denn jedenfalls Herr \gesperrt{Lipschitz} verfolgte bei der Entwicklung seiner Theorie zugleich den Zweck, zu entscheiden, ob die von \gesperrt{Riemann} aufgestellten Behauptungen richtig wären. Dagegen kann man nicht leugnen, dass die \gesperrt{Riemann}schen Betrachtungen über den eigentlichen Gegenstand der Untersuchung, nämlich über die Grundlagen der Geometrie wenig Aufschluss geben. \gesperrt{Riemanns} Axiome beziehen sich nämlich alle auf das Bogenelement, also nur auf Eigenschaften des Raumes im Infinitesimalen; will man aus ihnen auf die Beschaffenheit des Raumes innerhalb eines endlichen Bereichs schliessen, so muss man erst eine Integration vornehmen. Da nun Axiome, die zu einem rein \Folio{396}{Kapitel 19}{lie-III-later}{\PrintNumber{396}{396}}geometrischen Aufbau der Geometrie dienen sollen, elementar sein müssen und da weder Bogenelement noch Integration elementare Begriffe sind, so ist klar, dass die \gesperrt{Riemann}schen Axiome für einen solchen Zweck unbrauchbar sind.

Den eben besprochenen Mangel der \gesperrt{Riemann}schen Axiome hat Herr v. \gesperrt{Helmholtz} in seiner bekannten Arbeit\EDNote{fn59}{396}{*)}{„Ueber die Thatsachen, die der Geometrie zu Grunde liegen“, Gött. Nachr. 1868, S.~193---221, s. auch seine ges. wiss. Abh. Bd. II, S. 618---639.} aus dem Jahre 1868, wenn auch unbewusst, vermieden, indem er gewisse Axiome aufstellte, die sich auf endlich von einander entfernte Punkte bezogen, und versuchte, aus ihnen das \gesperrt{Riemann}sche Axiom über das Bogenelement abzuleiten.

Herr v. \gesperrt{Helmholtz} stellt es von vornherein ausdrücklich als Axiom auf, dass der Raum eine Zahlenmannigfaltigkeit sei; hierin liegt \gesperrt{Riemann} gegenüber ein Fortschritt, obwohl allerdings auch Herr v. \gesperrt{Helmholtz} die Tragweite dieses Axioms entschieden unterschätzt, wenn er am Schlusse seiner Arbeit (auf S.~221) behauptet, dass die von ihm aufgestellten Axiome „weniger annehmen, als die gewöhnlich geführten geometrischen Beweise voraussetzen.“ Diese Behauptung ist ganz sicher unrichtig, zumal da die übrigen \gesperrt{Helmholtz}schen Axiome gewisse überflüssige Voraussetzungen enthalten.

Ein weiterer Fortschritt im Vergleich mit \gesperrt{Riemann} besteht darin, dass Herr v. \gesperrt{Helmholtz} direct mit der Schaar der Bewegungen des Raumes operirt, indem er sie als eine Schaar von Transformationen der betreffenden Zahlenmannigfaltigkeit auffasst; er führt sogar \textit{einmal} zwei solche Bewegungen nach einander aus und benutzt den Umstand, dass diese beiden Bewegungen zusammengenommen durch eine dritte Bewegung ersetzt werden können, er macht also gewissermassen von der Gruppeneigenschaft der Bewegungen Gebrauch, allerdings ohne den allgemeinen Gruppenbegriff zu kennen.

Wenn aber auch die \gesperrt{Helmholtz}sche Arbeit in ihren Voraussetzungen den älteren Untersuchungen \gesperrt{Riemanns} gegenüber einen gewissen Fortschritt bezeichnet, so darf man doch nicht übersehen, dass sie an mathematischem Werthe der \gesperrt{Riemann}schen nachsteht. Während es sich nämlich herausgestellt hat, dass die von \gesperrt{Riemann} skizzirte Methode wirklich zum Beweise der von ihm aufgestellten Sätze führt, werden wir später sehen, dass die analytischen Hülfsmittel, deren sich Herr v. \gesperrt{Helmholtz} bedient, nicht ausreichen, um zum Ziele zu gelangen, und dass Herr v. \gesperrt{Helmholtz} im Verlaufe seiner Untersuchung \textit{eine Reihe von unrichtigen Voraussetzungen} einführt.

\Folio{397}{Kapitel 19}{lie-III-later}{\PrintNumber{397}{397}}
Fassen wir die bei \gesperrt{Riemann} und bei Herrn v. \gesperrt{Helmholtz} zu Grunde liegenden Gedanken zusammen, so können wir sagen, dass beide Forscher, wenn auch nur implicite, ein neues Problem aufgestellt haben, das wir als das \gesperrt{Riemann-Helmholtz}sche Problem\EDNote{fn60}{397}{*)}{lm Grunde rührt das Problem wohl eigentlich schon von \gesperrt{Riemann} her. Wir glauben jedoch, dass auch unsre Benennung des Problems ganz berechtigt ist, denn Herr v. \gesperrt{Helmholtz} hat zuerst erkannt, dass durch \gesperrt{Riemanns} Theorie das Problem noch nicht erledigt ist. Eine wirkliche Formulirung des Problems hat keiner von beiden gegeben.} bezeichnen wollen, und das kurz so ausgesprochen werden kann: \textit{Es sollen solche Eigenschaften gefunden werden, die sowohl der Schaar der Euklidischen als den beiden Schaaren von Nichteuklidischen Bewegungen zukommen, und durch die diese drei Schaaren vor allen andern möglichen Schaaren von Bewegungen einer Zahlenmannigfaltigkeit ausgezeichnet sind.}

\medskip

Als \gesperrt{Lie} im Jahre 1869 seine ersten Untersuchungen über continuirliche Gruppen seinem Freunde \gesperrt{F. Klein} mitgetheilt hatte, da lenkte \gesperrt{Klein} sehr bald \gesperrt{Lies} Aufmerksamkeit auf die \gesperrt{Riemann}schen und die \gesperrt{Helmholtz}schen Untersuchungen und hob hervor, dass darin implicite der Begriff der continuirlichen Gruppe eine Rolle spiele (vgl. \gesperrt{Lies} Abhandlung in den Math. Ann. Bd. 16, S. 527). Aber erst im Jahre 1884 unternahm es \gesperrt{Lie} auf wiederholte Aufforderungen von \gesperrt{Klein} hin, die \gesperrt{Helmholtz}schen Entwicklungen genau zu prüfen und eine eingehende gruppentheoretische Behandlung des \gesperrt{Riemann-Helmholtz}schen Problems im gewöhnlichen dreifach ausgedehnten Raume zu geben. Für \gesperrt{Lie} hatte das keine Schwierigkeit, da er damals schon längst alle endlichen continuirlichen Gruppen dieses Raumes bestimmt hatte. Die Ergebnisse dieser Untersuchung machte \gesperrt{Lie} zuerst 1886 in den Leipziger Berichten bekannt, ohne die zu ihrer Ableitung erforderlichen Rechnungen mitzutheilen. In zwei grösseren Abhandlungen aus dem Jahre 1890, ebenfalls in den Leipziger Berichten, gab er sodann nicht blos eine ausführliche Kritik der \gesperrt{Helmholtz}schen Entwicklungen, sondern auch, und das war der Hauptzweck dieser Arbeiten, mehrere neue Lösungen des \gesperrt{Riemann-Helmholtz}schen Problems.

Die folgenden Kapitel sind eine Umarbeitung und theilweise eine Ergänzung der erwähnten Abhandlungen, die \gesperrt{Lie} über den Gegenstand veröffentlicht hat.

\medskip

Das \mbox{\hyperlink{lie-tg-III-de-Kap-20}{Kapitel~20}} enthält gewisse Theorien, die am besten für sich dargestellt werden, ehe man auf die Besprechung der \Folio{398}{Kapitel 19}{lie-III-later}{\PrintNumber{398}{398}}\gesperrt{Helmholtz}schen Entwicklungen eingeht. Ein Theil der von Herrn v. \gesperrt{Helmholtz} aufgestellten Axiome lässt sich nämlich, wie wir sehen werden, so formuliren: Die Schaar der Bewegungen bildet eine Gruppe und bei dieser Gruppe haben zwei Punkte eine und nur eine Invariante und alle Invarianten von mehr als zwei Punkten lassen sich durch die Invarianten von Punktepaaren ausdrücken. Will man nun die Tragweite der \gesperrt{Helmholtz}schen Axiome prüfen, so ist es nöthig, von vornherein alle Gruppen zu kennen, die den eben aufgestellten Forderungen genügen, und da die schon an und für sich wichtige Aufgabe, diese Gruppen zu bestimmen, nicht ohne einigen Aufwand von Rechnung geleistet werden kann, so scheint es empfehlenswerth, diese Bestimmung besonders durchzuführen.

In \mbox{\hyperlink{lie-tg-III-de-Kap-21}{Kapitel~21}} wird eine ausführliche Kritik der \gesperrt{Helmholtz}schen Entwicklungen und Axiome gegeben und es werden dann in den Kapiteln~\hyperlink{lie-tg-III-de-Kap-22}{22} und \hyperlink{lie-tg-III-de-Kap-23}{23} verschiedene Lösungen des \gesperrt{Riemann-Helmholtz}schen Problems im gewöhnlichen und im $n$-fach ausgedehnten Raume auseinandergesetzt. In \mbox{\hyperlink{lie-tg-III-de-Kap-24}{Kapitel~24}} endlich werden einige neuere Untersuchungen über die Grundlagen der Geometrie besprochen und kritisirt.

Wir können diese Vorbemerkungen nicht schliessen, ohne ausdrücklich zu betonen, dass die folgenden Untersuchungen nicht den Anspruch erheben, philosophische Speculationen über die Grundlagen der Geometrie zu sein, sie wollen nicht mehr sein, als eine sorgfältige gruppentheoretische Behandlung des gruppentheoretischen Problems, das wir als das \gesperrt{Riemann-Helmholtz}sche Problem bezeichnet haben. Am Schlusse der Abtheilung werden wir dann noch mit ein paar Worten auf den Nutzen zu sprechen kommen, den die Erledigung dieses Problems für den Aufbau eines Systems der Geometrie gewähren kann. Wenn wir auch hier keinen Versuch dazu machen, so wollen wir doch als unsere Ueberzeugung die Auffassung aussprechen, dass es keineswegs unmöglich ist, ein System von geometrischen Axiomen aufzustellen, das hinreichend ist und dabei nichts Ueberflüssiges enthält. Leider ist unzweifelhaft, dass es nur sehr wenige Untersuchungen giebt, welche das Problem der Grundlagen der Geometrie wirklich gefördert haben.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{399}{Kapitel 20}{lie-III-later}{\PrintNumber{399}{399}}
\LieKapitel{lie-tg-III-de}{20}{Bestimmung aller Gruppen des $R_3$, bei denen zwei Punkte eine und nur eine, mehr als zwei Punkte dagegen keine wesentliche Invariante haben.}{Kapitel 20. Bestimmung aller Gruppen des R 3, bei denen zwei Punkte eine und nur eine, mehr als zwei Punkte dagegen keine wesentliche Invariante haben.}

Die Entwicklungen des gegenwärtigen Kapitels knüpfen an den §~59 des Abschnitts I (S. 218 ff.) an. Wir haben damals den Begriff: „Invariante von mehreren Punkten“ eingeführt, jetzt wollen wir alle endlichen continuirlichen Gruppen des $R_3$ bestimmen, die gewisse Forderungen in Bezug auf die Invarianten beliebig vieler Punkte erfüllen. Es sollen nämlich jeder solchen Gruppe gegenüber zwei Punkte eine und nur eine Invariante haben, dagegen sollen sich alle Invarianten von $s > 2$ Punkten stets durch die Invarianten der Punktepaare ausdrücken lassen, die unter diesen $s$ Punkten enthalten sind. Bezeichnen wir daher in Uebereinstimmung mit Abschn. I, S. 219 eine Invariante von $s$ Punkten dann als \textit{wesentlich}, wenn sie sich nicht durch die Invarianten von Systemen von je $s - 1$ oder noch weniger Punkten ausdrücken lässt, so können wir, wie es schon in der Ueberschrift des Kapitels geschehen ist, unsre Aufgabe auch so fassen:

\textit{Es sollen alle endlichen continuirlichen Gruppen des $R_3$ bestimmt werden, bei denen zwei Punkte eine und nur eine Invariante haben, während mehr als zwei Punkte niemals eine wesentliche Invariante haben.}

Wir werden diese Aufgabe zunächst ohne Rücksicht auf Realitätsverhältnisse lösen und also zunächst alle Gruppen von complexen Transformationen suchen, denen die angegebenen Eigenschaften zukommen, erst nachher lösen wir die Aufgabe auch für Gruppen von reellen Transformationen\EDNote{fn61}{399}{*)}{Die Resultate, zu denen das gegenwärtige Kapitel führt, hat Lie bereits 1886 in den Leipziger Berichten, S. 337 ff. angedeutet; ausführliche Beweise hat er zuerst 1890 gegeben (ebd. S.~355--418). Das Folgende ist eine Umarbeitung der zuletztgenannten Abhandlung.}.

Ueber die Gründe, die uns veranlasst haben, das gegenwärtige Kapitel vorauszuschicken, bevor wir zu den eigentlichen Untersuchungen über die Grundlagen der Geometrie übergehen, haben wir uns bereits auf \mbox{\hyperlink{lie-tg-III-de-S-397}{S.~397}} f. ausgesprochen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{85}
\begin{center}\gesperrt{Charakteristische Eigenschaften der gesuchten Gruppen.}\end{center}

Es sei:
\begin{gather*}
X_k f = \xi_k(x, y, z)\, p + \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r \\
\range{k = 1 \ldots m}.
\end{gather*}
\Folio{400}{Kapitel 20}{lie-III-later}{\PrintNumber{400}{400}}eine $m$-gliedrige Gruppe von der verlangten Beschaffenheit. Sind dann:
\hypertarget{lie-tg-III-de-Kap-20-Eq-1}{}
\begin{equation}\tag{1}
x_1, y_1, z_1;\; x_2, y_2, z_2;\; \ldots;\; x_s, y_s, z_s
\end{equation}
irgend $s$ beliebige Punkte des $R_3$ und setzen wir:
\[
\xi_k(x_\nu, y_\nu, z_\nu)\, p_\nu + \eta_k(x_\nu, y_\nu, z_\nu)\, q_\nu + \zeta_k(x_\nu, y_\nu, z_\nu)\, r_\nu = X_k^{(\nu)} f,
\]
so müssen erstens die $r$ linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-2}{}
\begin{equation}\tag{2}
X_k^{(1)} f + X_k^{(2)} f = 0 \range{k = 1 \ldots m}
\end{equation}
in den 6 Veränderlichen: $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$ eine und nur eine Lösung:
\hypertarget{lie-tg-III-de-Kap-20-Eq-3}{}
\begin{equation}\tag{3}
J(x_1, y_1, z_1;\; x_2, y_2, z_2)
\end{equation}
gemein haben und zweitens müssen sich, wenn $s > 2$ ist, alle gemeinsamen Lösungen der $m$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-4}{}
\begin{equation}\tag{4}
X_k^{(1)} f + X_k^{(2)} f + \cdots + X_k^{(s)} f = 0 \range{k = 1 \ldots m}
\end{equation}
in den $3s$ Veränderlichen $x_k, y_k, z_k$ durch die $\frac{s(s - 1)}{1 \mathbin{.} 2}$ Functionen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-5}{}
\begin{equation}\tag{5}
J(x_\lambda, y_\lambda, z_\lambda;\; x_\mu, y_\mu, z_\mu) \range{\lambda = 1 \ldots s - 1;\; \mu = \lambda + 1, \ldots s}
\end{equation}
ausdrücken lassen.

Vor allen Dingen ist zu bemerken, dass jede Gruppe von der verlangten Beschaffenheit transitiv sein muss. Wäre nämlich die Gruppe: $X_1 f \ldots X_m f$ intransitiv, so hätten schon die Gleichungen:
\[
X_k f = 0 \range{k = 1 \ldots m}
\]
jedenfalls eine Lösung gemein und die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-2}{(2)} besässen daher im Widerspruch mit unsern Forderungen mindestens zwei unabhängige gemeinsame Lösungen.

Um noch andre Eigenschaften der gesuchten Gruppen zu finden, erinnern wir daran, dass die $m$ infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-6}{}
\begin{equation}\tag{6}
X_k^{(1)} f + X_k^{(2)} f + \cdots + X_k^{(s)} f \range{k = 1 \ldots m}
\end{equation}
eine $r$-gliedrige Gruppe in den $3s$ Veränderlichen (1) erzeugen, die angiebt, wie das System der $s$ Punkte (1) des $R_3$ bei der Gruppe: $X_1 f \ldots X_m f$ transformirt wird.
Ferner wollen wir annehmen, dass die $s$ Punkte (1) der Gruppe: $X_1 f \ldots X_m f$ gegenüber nicht nur Punkte von allgemeiner, sondern auch Punkte von allgemeiner \textit{gegenseitiger} Lage seien, so dass also das Werthsystem (1) der Gruppe (6) gegenüber ein Werthsystem von allgemeiner Lage ist.

Unter diesen Voraussetzungen kann man leicht übersehen, welche neuen Lagen das System der $s$ Punkte (1) bei den Transformationen der Gruppe (6) annehmen kann; nach Abschn. I, S. 216 ist nämlich die Beweglichkeit dieses Punktsystems im Allgemeinen durch keine andre Bedingung beschränkt als durch die, dass jede Invariante der
\Folio{401}{Kapitel 20}{lie-III-later}{\PrintNumber{401}{401}}Gruppe (6) für alle Lagen des Punktsystems denselben Zahlenwerth haben muss. Bezeichnen wir daher die Lage des Punktes $x_k, y_k, z_k$ nach einer beliebigen Transformation der Gruppe: $X_1 f \ldots X_m f$ mit: $x_k', y_k', z_k'$ und erinnern wir uns, dass alle Invarianten der Gruppe (6) durch die Invarianten (5) ausdrückbar sein sollen, so erkennen wir, dass die $s$ Punkte (1) in alle Punkte: $x_k', y_k', z_k'$ $(k = 1 \ldots s)$ übergehen können, die den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-7}{}
\begin{equation}\tag{7}
\left\{
\begin{gathered}
J(x_\lambda', y_\lambda', z_\lambda';\; x_\mu', y_\mu', z_\mu') = J(x_\lambda, y_\lambda, z_\lambda;\; x_\mu, y_\mu, z_\mu) \\
\range{\lambda = 1 \ldots, s - 1;\; \mu = \lambda + 1, \ldots s}
\end{gathered}
\right.
\end{equation}
genügen und die so beschaffen sind, dass das Werthsystem:
\hypertarget{lie-tg-III-de-Kap-20-Eq-1p}{}
\begin{equation}\tag{1'}
x_1', y_1', z_1';\; x_2', y_2', z_2';\; \ldots;\; x_s', y_s', z_s'
\end{equation}
in einer gewissen Umgebung des Werthsystems (1) liegt.

Halten wir jetzt die $s - 1$ ersten der Punkte (1) fest, so wird:
\[
x_k' = x_k,\quad y_k' = y_k,\quad z_k' = z_k \range{k = 1 \ldots s - 1},
\]
unter den Bedingungen \hyperlink{lie-tg-III-de-Kap-20-Eq-7}{(7)} sind daher alle die, in denen $\lambda$ und $\mu$ beide $< s$ sind, von selbst erfüllt und es bleiben nur die $s - 1$ Bedingungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-8}{}
\begin{equation}\tag{8}
\left\{
\begin{gathered}
J(x_\lambda, y_\lambda, z_\lambda;\; x_s', y_s', z_s') = J(x_\lambda, y_\lambda, z_\lambda;\; x_s, y_s, z_s) \\
\range{\lambda = 1, 2 \ldots, s - 1}
\end{gathered}
\right.
\end{equation}
übrig, das heisst: nach Festhaltung jener $s - 1$ Punkte kann der Punkt $x_s, y_s, z_s$ noch in alle Punkte $x_s', y_s', z_s'$ übergehen, die den Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-8}{(8)} genügen und die in einer gewissen Umgebung von $x_s, y_s, z_s$ liegen. Da aber die Gruppe: $X_1 f \ldots X_m f$ endlich ist, so muss, wenn man eine genügende Anzahl von Punkten von gegenseitiger allgemeiner Lage festgehalten hat, schliesslich einmal der Fall eintreten, dass überhaupt alle Punkte in Ruhe bleiben, die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-8}{(8)} müssen demnach so beschaffen sein, dass sie, wenn $s$ gross genug ist, nicht mehr durch eine continuirliche Schaar von Werthsystemen $x_s', y_s', z_s'$ befriedigt werden, sondern die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-9}{}
\begin{equation}\tag{9}
x_s' = x_s,\quad y_s' = y_s,\quad z_s' = z_s
\end{equation}
nach sich ziehen. Dieser Fall tritt nach Abschn. I, S. 490 f. spätestens für: $s = m + 1$ ein, wir werden jedoch sehen, dass er unter den hier gemachten Voraussetzungen schon für einen kleineren Werth von $s$ eintritt.

Halten wir blos einen Punkt von allgemeiner Lage, etwa $x_1, y_1, z_1$ fest, so kann jeder andre Punkt $x_2, y_2, z_2$ von allgemeiner Lage noch in die $\infty^2$ Punkte $x_2', y_2', z_2'$ übergehen, die der Gleichung:
\[
J(x_1, y_1, z_1;\; x_2', y_2', z_2') = J(x_1, y_1, z_1;\; x_2, y_2, z_2)
\]
\Folio{402}{Kapitel 20}{lie-III-later}{\PrintNumber{402}{402}}genügen. Da nun unsre Gruppe: $X_1 f \ldots X_m f$ transitiv ist und in Folge dessen durch Festhaltung eines Punktes von allgemeiner Lage die Parameter der Gruppe gerade drei Bedingungen unterworfen werden, so kann der Punkt $x_2, y_2, z_2$ offenbar nur dann noch $\infty^2$ Lagen annehmen, wenn noch mindestens zwei willkürliche Parameter übrig sind, unsre Gruppe ist daher mindestens fünfgliedrig.

Es ist klar, dass nach Festhaltung des Punktes: $x_1, y_1, z_1$ sich die $\infty^3$ Punkte des Raumes in $\infty^1$ invariante Flächen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-10}{}
\begin{equation}\tag{10}
J(x_1, y_1, z_1;\; x, y, z) = \mathrm{const.}
\end{equation}
anordnen. Bei der sechsgliedrigen Gruppe der Euklidischen Bewegungen, die offenbar alle auf \mbox{\hyperlink{lie-tg-III-de-S-399}{S.~399}} gestellten Forderungen erfüllt, sind diese $\infty^1$ Flächen (10) nichts andres als die $\infty^1$ Kugeln mit dem Mittelpunkte: $x_1, y_1, z_1$. Um uns kurz ausdrücken zu können, wollen wir daher die $\infty^1$ Flächen (10) einfach als „die zur Gruppe: $X_1 f \ldots X_m f$ gehörigen \textit{Pseudokugeln} mit dem Mittelpunkte: $x_1, y_1, z_1$“ bezeichnen. Wir können dann auch sagen: wird bei der Gruppe: $X_1 f \ldots X_m f$ ein Punkt: $x_1, y_1, z_1$ von allgemeiner Lage festgehalten, so kann sich jeder andre Punkt im Allgemeinen frei auf der durch ihn gehenden Pseudokugel mit dem Mittelpunkte: $x_1, y_1, z_1$ bewegen. Der Inbegriff aller vorhandenen Pseudokugeln bildet selbstverständlich eine bei der Gruppe: $X_1 f \ldots X_m f$ invariante Flächenschaar. Erwähnt möge auch noch werden, dass die $\infty^1$ Pseudokugeln (10) sich durch eine integrable Pfaffsche Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-11}{}
\begin{equation}\tag{11}
\alpha(x_1, y_1, z_1;\; x, y, z)\, dx + \beta\, dy + \gamma\, dz = 0
\end{equation}
definiren lassen, die aus \hyperlink{lie-tg-III-de-Kap-20-Eq-10}{(10)} durch Differentiation erhalten wird und in der $x_1, y_1, z_1$ die Rolle von Constanten spielen.

Nunmehr denken wir uns zwei Punkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ festgehalten; dann kann, wie wir wissen, jeder dritte Punkt: $x_3, y_3, z_3$ von allgemeiner Lage noch alle Lagen: $x_3', y_3', z_3'$ annehmen, die den beiden Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{aligned}
J(x_1, y_1, z_1;\; x_3', y_3', z_3') &= J(x_1, y_1, z_1;\; x_3, y_3, z_3) \\
J(x_2, y_2, z_2;\; x_3', y_3', z_3') &= J(x_2, y_2, z_2;\; x_3, y_3, z_3)
\end{aligned}
\right.
\end{equation}
genügen und in einer gewissen Umgebung von $x_3, y_3, z_3$ liegen, er kann also mindestens noch $\infty^1$ Lagen annehmen. Da nun durch das Festhalten der beiden Punkte die Parameter der Gruppe fünf Bedingungen unterworfen werden, so kann die Gliederzahl der Gruppe jedenfalls nicht kleiner als sechs sein.

Wären die beiden Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-12}{(12)} in Bezug auf $x_3', y_3', z_3'$ nicht von einander unabhängig, wäre also die zweite Gleichung eine
\Folio{403}{Kapitel 20}{lie-III-later}{\PrintNumber{403}{403}}Folge der ersten, so würden offenbar auch alle $s - 1$ Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-8}{(8)} eine Folge der ersten unter ihnen sein, wie gross man auch $s$ wählen würde; man könnte also im Widerspruch mit dem oben Gesagten $s$ nicht so gross wählen, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-8}{(8)} die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-9}{(9)} nach sich zögen, oder, was auf dasselbe hinauskommt, es würden sich, wenn $s$ gross genug wäre, nicht alle Invarianten von $s$ Punkten durch die Invarianten von Punktepaaren ausdrücken lassen. Demnach können wir schliessen, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-12}{(12)} in Bezug auf $x_3', y_3', z_3'$ von einander unabhängig sind und dass der Punkt $x_3, y_3, z_3$ nach Festhaltung von $x_1, y_1, z_1$ und $x_2, y_2, z_2$ nur noch $\infty^1$ Lagen annehmen kann. Mit andern Worten: die $\infty^1$ Pseudokugeln mit dem Mittelpunkte: $x_2, y_2, z_2$ müssen die $\infty^1$ Pseudokugeln mit dem Mittelpunkte: $x_1, y_1, z_1$ in $\infty^2$ Curven schneiden, die durch die beiden Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-13}{}
\begin{equation}\tag{13}
\left\{
\begin{aligned}
J(x_1, y_1, z_1;\; x, y, z) &= \mathrm{const.} \\
J(x_2, y_2, z_2;\; x, y, z) &= \mathrm{const.}
\end{aligned}
\right.
\end{equation}
oder durch das simultane System:
\hypertarget{lie-tg-III-de-Kap-20-Eq-14}{}
\begin{equation}\tag{14}
\left\{
\begin{aligned}
\alpha(x_1, y_1, z_1;\; x, y, z)\, dx + \beta\, dy + \gamma\, dz &= 0 \\
\alpha(x_2, y_2, z_2;\; x, y, z)\, dx + \beta\, dy + \gamma\, dz &= 0
\end{aligned}
\right.
\end{equation}
bestimmt werden. Insbesondere ergiebt sich, dass die $\infty^1$ Pseudokugeln mit dem Mittelpunkte: $x_1, y_1, z_1$ nicht von ihrem Mittelpunkte unabhängig sein können, dass es also mindestens $\infty^2$ verschiedene Pseudokugeln giebt.

Endlich denken wir uns drei verschiedene Punkte: $x_k, y_k, z_k$ $(k = 1, 2, 3)$ festgehalten, dann kann jeder vierte Punkt $x_4, y_4, z_4$ noch alle Lagen $x_4', y_4', z_4'$ in einer gewissen Umgebung von $x_4, y_4, z_4$ annehmen, die den drei Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{aligned}
J(x_1, y_1, z_1;\; x_4', y_4', z_4') &= J(x_1, y_1, z_1;\; x_4, y_4, z_4) \\
J(x_2, y_2, z_2;\; x_4', y_4', z_4') &= J(x_2, y_2, z_2;\; x_4, y_4, z_4) \\
J(x_3, y_3, z_3;\; x_4', y_4', z_4') &= J(x_3, y_3, z_3;\; x_4, y_4, z_4)
\end{aligned}
\right.
\end{equation}
genügen. Wären nun unter diesen drei Gleichungen blos zwei in Bezug auf $x_4', y_4', z_4'$ von einander unabhängige vorhanden, wäre also etwa die dritte eine Folge der beiden ersten, so würden auch unter den $s - 1$ Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-8}{(8)} die $s - 3$ letzten stets eine Folge der beiden ersten sein, aus \hyperlink{lie-tg-III-de-Kap-20-Eq-8}{(8)} würden daher niemals, wie gross man auch $s$ wählte, die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-9}{(9)} folgen. Demnach müssen schon die Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-15}{(15)} die folgenden:
\[
x_4' = x_4,\quad y_4' = y_4,\quad z_4' = z_4
\]
nach sich ziehen, das heisst nach Festhaltung dreier Punkte von \Folio{404}{Kapitel 20}{lie-III-later}{\PrintNumber{404}{404}}gegenseitiger allgemeiner Lage müssen überhaupt alle Punkte des Raumes in Ruhe bleiben\EDNote{fn62}{404}{*)}{Hieraus folgt unter anderm, dass die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-A}{}
\begin{equation}\tag{A}
J(x_k', y_k', z_k';\; x', y', z') = J(x_k, y_k, z_k;\; x, y, z) \range{k = 1, 2, 3}
\end{equation}
nach $x', y', z'$ auflösbar sind. Unterwirft man die Grössen: $x_k',\allowbreak{} y_k',\allowbreak{} z_k',\allowbreak{} x_k,\allowbreak{} y_k,\allowbreak{} z_k$ den Gleichungen:
\begin{gather*}
J(x_k', y_k', z_k';\; x_j', y_j', z_j') = J(x_k, y_k, z_k;\; x_j, y_j, z_j) \\
\range{k, j = 1, 2, 3;\; k < j}
\end{gather*}
und fasst sie als Parameter auf, so stellen, wie man sich leicht überzeugt, die Auflösungen der Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-A}{(A)} nach $x', y', z'$ die allgemeinste Gruppe des Raumes $x, y, z$ dar, bei der die beiden Punkte: $x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2$ die Invariante: $J(x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2)$ haben. Diese Gruppe umfasst offenbar die Gruppe: $X_1 f \ldots X_m f$, sie braucht aber nicht continuirlich zu sein, sondern sie kann in mehrere getrennte continuirliche Schaaren von Transformationen zerfallen (vgl. Abschn. I, Kap. 18). Wir wollen noch erwähnen, dass man aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-A}{(A)} die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_m f$ erhält, wenn man die Auflösung nach $x', y', z'$ wählt, die für: $x_k' = x_k$, $y_k' = y_k$, $z_k' = z_k$ $(k = 1, 2, 3)$ in die Gleichungen: $x' = x$, $y' = y$, $z' = z$ übergeht..}.

Hieraus ergiebt sich in erster Linie, dass $m$ gerade gleich \textit{sechs} sein muss; zweitens aber folgt, dass die $\infty^2$ Curven (13) nicht alle auf den $\infty^1$ Pseudokugeln mit dem Mittelpunkte $x_3, y_3, z_3$ liegen können, sondern dass jede solche Curve mit jeder solchen Pseudokugel im Allgemeinen nur einen Punkt gemein hat, dass also das simultane System \hyperlink{lie-tg-III-de-Kap-20-Eq-14}{(14)} nicht von $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$ unabhängig sein kann. Hiermit ist bewiesen, dass es im $R_3$ keine Schaar von $\infty^2$ Curven giebt, die so beschaffen ist, dass auf jeder Pseudokugel $\infty^1$ Curven der Schaar liegen. Da nun jede Schaar von $\infty^2$ Curven, die den $R_3$ ganz erfüllt, darstellbar ist als die Schaar der Mongeschen Charakteristiken einer linearen partiellen Differentialgleichung:
\[
\lambda(x, y, z)\frac{\partial f}{\partial x} + \mu(x, y, z)\frac{\partial f}{\partial y} + \nu(x, y, z)\frac{\partial f}{\partial z} = 0,
\]
so können wir auch sagen: die Pseudokugeln sind nicht sämmtlich Integralflächen ein und derselben linearen partiellen Differentialgleichung.

Aus der eben bewiesenen Eigenschaft der Pseudokugeln lässt sich noch eine wichtige Eigenschaft der gesuchten Gruppen ableiten, es lässt sich nämlich beweisen, dass in keiner der gesuchten Gruppen zwei infinitesimale Transformationen vorkommen, die dieselben Bahncurven haben.

In der That, es seien etwa: $X_1 f$ und $X_2 f$ zwei unabhängige infinitesimale Transformationen der Gruppe: $X_1 f \ldots X_6 f$, die genau dieselben Bahncurven haben, es bestehe also eine Identität von der Form:
\[
X_2 f \equiv \varphi(x, y, z)\, X_1 f,
\]
\Folio{405}{Kapitel 20}{lie-III-later}{\PrintNumber{405}{405}}wo $\varphi$ keine blose Constante ist. Bilden wir nun die sechs linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-16}{}
\begin{equation}\tag{16}
X_k f + X_k^{(1)} f = 0 \range{k = 1 \ldots 6},
\end{equation}
deren eine gemeinsame Lösung:
\[
J(x, y, z;\; x_1, y_1, z_1)
\]
gleich einer willkürlichen Constanten gesetzt die $\infty^1$ Pseudokugeln mit dem Mittelpunkte: $x_1, y_1, z_1$ bestimmt, so bemerken wir, dass unter diesen sechs Gleichungen die beiden:
\begin{gather*}
X_1 f + X_1^{(1)} f = 0 \\
\varphi(x, y, z)\, X_1 f + \varphi(x_1, y_1, z_1)\, X_1^{(1)} f = 0
\end{gather*}
enthalten sind, aus denen sofort die Gleichungen:
\[
X_1 f = 0,\quad X_1^{(1)} f = 0
\]
folgen. Da nun die erste dieser beiden Gleichungen von $x_1, y_1, z_1$ unabhängig ist, so ergiebt sich, dass unter den gemachten Voraussetzungen alle Pseudokugeln des Raumes ein und dieselbe lineare partielle Differentialgleichung erster Ordnung befriedigen, was, wie wir vorhin nachgewiesen haben, nicht der Fall sein darf.

Wir können demnach jetzt den Satz aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{20}{1} \textit{Ist eine endliche continuirliche Gruppe von Punkttransformationen des $R_3$ so beschaffen, dass bei ihr zwei Punkte eine und nur eine und $s > 2$ Punkte keine wesentliche Invariante haben, so ist die Gruppe transitiv und sechsgliedrig, sie enthält ferner niemals zwei unabhängige infinitesimale Transformationen, deren Bahncurven übereinstimmen; ausserdem besteht die zur Gruppe gehörige Schaar von Pseudokugeln aus mindestens $\infty^2$ Flächen und es giebt im $R_3$ keine zweifach unendliche Curvenschaar, von deren Curven alle vorhandenen Pseudokugeln erzeugt sind.}

Bevor wir weiter gehen, wollen wir noch die Bedingung dafür, dass zwei Punkte bei einer sechsgliedrigen transitiven Gruppe: $X_1 f \ldots X_6 f$ eine und nur eine Invariante haben, auf eine bequeme Form bringen.

Zunächst kommt die genannte Bedingung darauf hinaus, dass die sechs linearen partiellen Differentialgleichungen (16) eine und nur eine gemeinsame Lösung haben dürfen, dass sich also unter diesen Gleichungen gerade fünf von einander unabhängige befinden müssen. Nun ist die Gruppe: $X_1 f \ldots X_6 f$ transitiv, es werden also etwa: $X_1 f, X_2 f, X_3 f$ durch keine lineare homogene Relation verknüpft sein, während: $X_4 f, X_5 f, X_6 f$ sich linear und homogen durch: $X_1 f, X_2 f, X_3 f$ ausdrücken lassen:
\Folio{406}{Kapitel 20}{lie-III-later}{\PrintNumber{406}{406}}
\hypertarget{lie-tg-III-de-Kap-20-Eq-17}{}
\begin{equation}\tag{17}
X_{3+k} f \equiv \sum_{1}^{3}{}^{j} \varphi_{kj}(x, y, z)\, X_j f \range{k = 1, 2, 3}.
\end{equation}
Mit Berücksichtigung dieser Identitäten können wir die sechs Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-16}{(16)} offenbar durch die folgenden:
\hypertarget{lie-tg-III-de-Kap-20-Eq-18}{}
\begin{equation}\tag{18}
\begin{gathered}
\left\{\begin{gathered}
X_k f + X_k^{(1)} f = 0 \\
\sum_{1}^{3}{}^{j} \bigl\{\varphi_{kj}(x, y, z)\, X_j f + \varphi_{kj}(x_1, y_1, z_1)\, X_j^{(1)} f\bigr\} = 0
\end{gathered}\right. \\
{\scriptstyle (k = 1, 2, 3)}
\end{gathered}
\end{equation}
oder auch durch die folgenden:
\hypertarget{lie-tg-III-de-Kap-20-Eq-19}{}
\begin{equation}\tag{19}
\begin{gathered}
\left\{\begin{gathered}
X_k f + X_k^{(1)} f = 0 \\
\sum_{1}^{3}{}^{j} \bigl\{\varphi_{kj}(x, y, z) - \varphi_{kj}(x_1, y_1, z_1)\bigr\}\, X_j f = 0
\end{gathered}\right. \\
{\scriptstyle (k = 1, 2, 3)}
\end{gathered}
\end{equation}
ersetzen.

Von den sechs Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-19}{(19)} sind die drei ersten unter den gemachten Voraussetzungen nach $p_1, q_1, r_1$ auflösbar, die drei letzten dagegen sind von $p_1, q_1, r_1$ ganz frei; soll es daher unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-19}{(19)} gerade fünf von einander unabhängige geben, so ist nothwendig und hinreichend, dass sich die drei letzten unter ihnen, die wir auch in der Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-20}{}
\begin{equation}\tag{20}
X_{3+k} f - \sum_{1}^{3}{}^{j} \varphi_{kj}(x_1, y_1, z_1)\, X_j f = 0 \range{k = 1, 2.\, 3}
\end{equation}
schreiben können, auf gerade zwei unabhängige reduciren. Bedenken wir daher, dass die drei infinitesimalen Transformationen:
\[
X_{3+k} f - \sum_{1}^{3}{}^{j} \varphi_{kj}(x_1, y_1, z_1)\, X_j f \range{k = 1, 2, 3}
\]
sämmtlich den Punkt $x_1, y, z_1$
invariant lassen und dass sich, wenn dieser Punkt ein Punkt von allgemeiner Lage ist, aus ihnen alle infinitesimalen Transformationen der Gruppe: $X_1 f \ldots X_6 f$ linear ableiten lassen, die den betreffenden Punkt festhalten (s. Abschn. I, S. 203, Satz 7), so erhalten wir den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{20}{2} \textit{Ist $X_1 f \ldots X_6 f$ eine sechsgliedrige transitive Gruppe des $R_3$ und sind:}
\begin{gather*}
Y_k f = \alpha_k(x, y, z)\, p + \beta_k(x, y, z)\, q + \gamma_k(x, y, z)\, r \\
{\scriptstyle (k = 1, 2, 3)}
\end{gather*}
\textit{irgend drei unabhängige infinitesimale Transformationen der Gruppe, die einen Punkt von allgemeiner Lage invariant lassen, so haben der Gruppe:}
\Folio{407}{Kapitel 20}{lie-III-later}{\PrintNumber{407}{407}}\textit{$X_1 f \ldots X_6 f$ gegenüber zwei Punkte stets dann aber auch nur dann eine und nur eine Invariante, wenn die Determinante:}
\hypertarget{lie-tg-III-de-Kap-20-Eq-21}{}
\begin{equation}\tag{21}
\begin{vmatrix}
\alpha_1 & \beta_1 & \gamma_1 \\
\alpha_2 & \beta_2 & \gamma_2 \\
\alpha_3 & \beta_3 & \gamma_3
\end{vmatrix}
\end{equation}
\textit{identisch verschwindet, ohne dass alle ihre zweireihigen Unterdeterminanten verschwinden.}

Durch Benutzung des in diesem Satze enthaltenen Kriteriums können wir jetzt noch eine andre wichtige Eigenschaft der gesuchten Gruppen ableiten; diese Eigenschaft bezieht sich allerdings nur auf die imprimitiven unter ihnen.

Ist eine sechsgliedrige Gruppe von der verlangten Beschaffenheit imprimitiv, so kann es vorkommen, dass sie eine Schaar von $\infty^1$ Flächen: $\omega(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant lässt. Tritt dieser Fall ein, so können wir uns immer die Veränderlichen $x, y, z$ so gewählt denken, dass die invariante Flächenschaar durch die Gleichung: $x = \mathrm{const.}$ dargestellt wird; die betreffende Gruppe wird dann die Form haben:
\[
X_k f = \xi_k(x)\, p + \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r \range{k = 1 \ldots 6},
\]
wo $\xi_1 \ldots \xi_6$ jedenfalls nicht sämmtlich verschwinden, weil sonst die Gruppe intransitiv wäre.

An und für sich sind nun drei Fälle denkbar, die Gruppe: $X_1 f \ldots X_r f$
kann nämlich nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} die Flächen: $x = \mathrm{const.}$ entweder ein-, zwei- oder dreigliedrig transformiren; wir werden jedoch zeigen, dass hier nur der dritte Fall eintreten kann.

Würden die Flächen: $x = \mathrm{const.}$ blos eingliedrig transformirt, so könnte man nach dem eben angeführten Theorem die Veränderliche $x$ so wählen, dass jedes $\xi_k(x)\, p$ die Form: $a_k p$ erhielte. Wäre nun zum Beispiel $a_1 \neq 0$, so könnte man die beiden unabhängigen Lösungen der Gleichung: $X_1 f = 0$ als neues $y$ und neues $z$ einführen und damit die Gruppe auf die Form:
\begin{gather*}
X_1 f = p,\quad X_k f = \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r \\
{\scriptstyle (k = 2 \ldots 6)}
\end{gather*}
bringen. Dann aber hätte die Invariante der beiden Punkte: $x, y, z$ und $x_1, y_1, z_1$ nothwendig die Form: $x - x_1$, es wären also: $x - x_1 = \mathrm{const.}$ oder einfacher: $x = \mathrm{const.}$ die $\infty^1$ Pseudokugeln mit dem Mittelpunkt: $x_1, y_1, z_1$, das heisst, es gäbe überhaupt blos $\infty^1$ verschiedene Pseudokugeln, was nach dem Früheren ausgeschlossen ist.

Würden andrerseits die Flächen: $x = \mathrm{const.}$ zweigliedrig \Folio{408}{Kapitel 20}{lie-III-later}{\PrintNumber{408}{408}}transformirt, so könnten wir nach \mbox{\hyperlink{lie-tg-III-de-Thm-1}{Theorem~1}}, \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} die Gruppe: $X_1 f \ldots X_6 f$ durch geeignete Wahl von $x$ auf die Form:
\begin{gather*}
\begin{aligned}
X_1 f &= \phantom{x}p + \eta_1(x, y, z)\, q + \zeta_1(x, y, z)\, r \\
X_2 f &= xp + \eta_2(x, y, z)\, q + \zeta_2(x, y, z)\, r \\
X_k f &= \phantom{xp +{}} \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r
\end{aligned} \\
{\scriptstyle (k = 3 \ldots 6)}
\end{gather*}
bringen, ein Punkt $x_1, y_1, z_1$ von allgemeiner Lage gestattete demnach drei unabhängige infinitesimale Transformationen von der Form:
\begin{align*}
Y_1 f &= (x - x_1)\, p + \bar{\eta}_1 q + \bar{\zeta}_1 r \\
Y_2 f &= \phantom{(x - x_1)\, p +{}} \bar{\eta}_2 q + \bar{\zeta}_2 r \\
Y_3 f &= \phantom{(x - x_1)\, p +{}} \bar{\eta}_3 q + \bar{\zeta}_3 r
\end{align*}
und die zugehörige Determinante:
\[
\begin{vmatrix}
x - x_1 & \bar{\eta}_1 & \bar{\zeta}_1 \\
0 & \bar{\eta}_2 & \bar{\zeta}_2 \\
0 & \bar{\eta}_3 & \bar{\zeta}_3
\end{vmatrix}
= (x - x_1)
\begin{vmatrix}
\bar{\eta}_2 & \bar{\zeta}_2 \\
\bar{\eta}_3 & \bar{\zeta}_3
\end{vmatrix}
\]
müsste nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-2}{Satz~2}} identisch verschwinden. Dann aber wären die beiden unabhängigen infinitesimalen Transformationen $Y_2 f$ und $Y_3 f$ durch eine Identität von der Form:
\[
Y_3 f \equiv \omega(x, y, z)\, Y_2 f
\]
verknüpft und hätten in Folge dessen die Bahncurven gemein, was nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-1}{Satz~1}} ausgeschlossen ist.

Hiermit ist bewiesen, dass die invariante Flächenschaar: $x = \mathrm{const.}$ dreigliedrig transformirt werden muss:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{20}{3} \textit{Haben bei einer sechsgliedrigen transitiven Gruppe des $R_3$ zwei Punkte eine und nur eine Invariante und $s > 2$ Punkte keine wesentliche Invariante, so transformirt die Gruppe jede Schaar von $\infty^1$ Flächen, die sie etwa invariant lässt, dreigliedrig.}

Wir werden jetzt alle sechsgliedrigen transitiven Gruppen des $R_3$ bestimmen, die gewisse unter den in \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-1}{Satz~1}} und 3 ausgesprochenen Eigenschaften besitzen, also um uns genauer auszudrücken:

Wir suchen jetzt alle sechsgliedrigen transitiven Gruppen $X_1 f \ldots X_6 f$ des $R_3$, bei denen:

\textbf{erstens} \textit{zwei Punkte eine und nur eine Invariante haben, bei denen} \textbf{zweitens} \textit{niemals zwei unabhängige infinitesimale Transformationen die Bahncurven gemein haben und bei denen} \textbf{drittens} \textit{jede etwa invariant bleibende Schaar von $\infty^1$ Flächen dreigliedrig transformirt wird.}

\Folio{409}{Kapitel 20}{lie-III-later}{\PrintNumber{409}{409}}
Um die früher, auf \mbox{\hyperlink{lie-tg-III-de-S-399}{S.~399}} gestellte Aufgabe vollständig zu lösen, müssen wir schliesslich noch bei jeder Gruppe, die sich ergiebt, feststellen, ob $s > 2$ Punkte eine wesentliche Invariante haben oder nicht, denn nur die Gruppen, bei denen sie keine wesentliche Invariante haben, sind für uns brauchbar. Die Entscheidung hierüber wird aber durch den folgenden Satz wesentlich erleichtert:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{20}{4} \textit{Wenn bei einer sechsgliedrigen transitiven Gruppe: $X_1 f \ldots X_6 f$ des $R_3$ zwei Punkte $x, y, z$ und $x_1, y_1, z_1$ eine und nur eine Invariante: $J(x,\allowbreak{} y,\allowbreak{} z;\; x_1,\allowbreak{} y_1,\allowbreak{} z_1)$ haben, so haben $s > 2$ Punkte stets dann aber auch nur dann keine wesentliche Invariante, wenn erstens zu der Gruppe mindestens $\infty^2$ verschiedene Pseudokugeln gehören und wenn es zweitens keine bei der Gruppe invariante Schaar von $\infty^2$ Curven giebt, von deren Curven alle Pseudokugeln erzeugt sind.}

Von der Richtigkeit dieses Satzes überzeugt man sich ohne Schwierigkeit. \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-III-de-S-405}{S.~405}} zeigt nämlich sofort, dass die in dem \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-4}{Satze~4}} angegebenen Bedingungen nothwendig sind; dass sie auch hinreichend sind, sieht man so ein:

Da zwei Punkte eine und nur eine Invariante haben sollen und da es mindestens $\infty^2$ verschiedene Pseudokugeln geben soll, so ist klar, dass zwei Pseudokugeln, deren Mittelpunkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ von allgemeiner gegenseitiger Lage sind, im Allgemeinen nur eine Curve gemein haben, dass also die beiden Functionen:
\[
J(x_1, y_1, z_1;\; x_3, y_3, z_3),\quad J(x_2, y_2, z_2;\; x_3, y_3, z_3),
\]
für die wir kurz: $J_{1,3}$ und $J_{2,3}$ schreiben wollen, in Bezug auf $x_3, y_3, z_3$ von einander unabhängig sind. Hieraus folgt augenscheinlich, dass die drei Functionen: $J_{1,2},\allowbreak{} J_{1,3},\allowbreak{} J_{2,3}$ von einander unabhängige Lösungen der Gleichungen:
\[
X_k^{(1)} f + X_k^{(2)} f + X_k^{(3)} f = 0 \range{k = 1 \ldots 6}
\]
sind, da aber diese Gleichungen unter den gemachten Voraussetzungen sicher nach sechs von den neun Differentialquotienten $p_\nu, q_\nu, r_\nu$ ($\nu = 1, 2, 3$) auflösbar sind und infolge dessen nur drei unabhängige Lösungen gemein haben, so ist hiermit bewiesen, dass sich unter den gemachten Voraussetzungen alle Invarianten von drei Punkten durch die von Punktepaaren ausdrücken lassen, dass also drei Punkte keine wesentliche Invariante haben.

Würden andrerseits drei Pseudokugeln, deren Mittelpunkte: $x_\nu, y_\nu, z_\nu$ ($\nu = 1, 2, 3$) von allgemeiner gegenseitiger Lage sind, stets nicht blos einen Punkt, sondern eine ganze Curve gemein haben, so würden die Pseudokugeln um irgend zwei dieser Punkte eine Schaar von $\infty^2$ Curven bestimmen, die so beschaffen wäre, dass auf jeder
\Folio{410}{Kapitel 20}{lie-III-later}{\PrintNumber{410}{410}}Pseudokugel $\infty^1$ Curven der Schaar lägen; da nun diese Curvenschaar offenbar von der Lage jener drei Punkte unabhängig wäre, so bliebe sie ebenso wie die Schaar aller Pseudokugeln (vgl. \mbox{\hyperlink{lie-tg-III-de-S-402}{S.~402}}) bei der Gruppe $X_1 f \ldots X_6 f$ invariant, während doch in unserm Satze das Auftreten einer derartigen invarianten Curvenschaar ausdrücklich ausgeschlossen ist. Hiermit ist bewiesen, dass drei Pseudokugeln mit drei verschiedenen Mittelpunkten im Allgemeinen nur einen Punkt gemein haben; verstehen wir daher unter $x_4, y_4, z_4$ irgend einen vierten Punkt von allgemeiner Lage, so sind die drei Functionen: $J_{1,4},\allowbreak{} J_{2,4},\allowbreak{} J_{3,4}$ sicher in Bezug auf $x_4, y_4, z_4$ von einander unabhängig. Bedenken wir überdies, dass vier Punkte bei der Gruppe: $X_1 f \ldots X_6 f$ gerade sechs unabhängige Invarianten haben und dass: $J_{1,2},\allowbreak{} J_{1,3},\allowbreak{} J_{2,3},\allowbreak{} J_{1,4},\allowbreak{} J_{2,4},\allowbreak{} J_{3,4}$ sechs solche Invarianten sind, so ergiebt sich, dass unter den gemachten Voraussetzungen auch vier Punkte keine wesentliche Invariante haben. Endlich ist nunmehr zugleich unmittelbar klar, dass $s > 4$ Punkte keine wesentliche Invariante haben; demnach ist unser Satz vollständig bewiesen.

Wir bestimmen jetzt zuerst alle primitiven Gruppen, welche die auf \mbox{\hyperlink{lie-tg-III-de-S-408}{S.~408}} angegebenen Eigenschaften besitzen und nachher die imprimitiven.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{86}

\begin{center}\gesperrt{Die primitiven unter den gesuchten Gruppen.}\end{center}

Von sechsgliedrigen primitiven Gruppen giebt es im $R_3$ überhaupt nur zwei Typen (s. \mbox{\hyperlink{lie-tg-III-de-Thm-9}{Theorem~9}}, \mbox{\hyperlink{lie-tg-III-de-S-139}{S.~139}}) und diese zwei werden repräsentirt erstens durch die Gruppe:
\hypertarget{lie-tg-III-de-Kap-20-Eq-22}{}
\begin{equation}\tag{22}
\boxed{p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr}
\end{equation}
der Euklidischen Bewegungen und zweitens durch die sechsgliedrige projective Gruppe:
\hypertarget{lie-tg-III-de-Kap-20-Eq-23}{}
\begin{equation}\tag{23}
\boxed{\begin{gathered}
p + xU,\; q + yU,\; r + zU \\
xq - yp,\; yr - zq,\; zp - xr
\end{gathered}}
\end{equation}
der Fläche zweiten Grades: $x^2 + y^2 + z^2 + 1 = 0$, wo wie gewöhnlich $U$ für $xp + yq + zr$ geschrieben ist.

Bei der Gruppe (22) haben zwei Punkte bekanntlich eine und nur eine Invariante, nämlich ihre Entfernung im gewöhnlichen Sinne:
\[
(x_1 - x_2)^2 + (y_1 - y_2)^2 + (z_1 - z_2)^2.
\]
\Folio{411}{Kapitel 20}{lie-III-later}{\PrintNumber{411}{411}}Von der Gruppe (23) gilt dasselbe und zwar lautet die betreffende Invariante:
\[
\frac{(x_1 - x_2)^2 + (y_1 - y_2)^2 + (z_1 - z_2)^2 + \{(x_1 y_2 - x_2 y_1)^2 + (y_1 z_2 - y_2 z_1)^2 + (z_1 x_2 - z_2 x_1)^2\}}{(1 + x_1 x_2 + y_1 y_2 + z_1 z_2)^2},
\]
sie ist bekanntlich das Doppelverhältniss zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2$ und den beiden Punkten, die ihre Verbindungsgerade auf der invarianten Fläche zweiten Grades ausschneidet. Man weiss ferner schon längst, dass bei beiden Gruppen die Invarianten beliebig vieler Punkte sich durch die Invarianten von Punktepaaren ausdrücken lassen, dass also $s > 2$ Punkte keine wesentliche Invariante haben; wüsste man das noch nicht, so könnte man es sofort aus \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-III-de-S-409}{S.~409}} schliessen, denn erstens haben in jeder von beiden Gruppen zwei Punkte eine und nur eine Invariante und zweitens lassen beide Gruppen, da sie primitiv sind, überhaupt keine Schaar von $\infty^2$ Curven invariant.

Der Fall der primitiven Gruppen ist hiermit erledigt; wir erwähnen nur noch, dass bei jeder der beiden gefundenen Gruppen eine Gleichung zweiten Grades:
\[
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\, dy + 2\alpha_{23} dy\, dz + 2\alpha_{31} dz\, dx = 0
\]
mit nicht verschwindender Determinante invariant bleibt und dass die $\infty^2$ Richtungen durch jeden festgehaltenen Punkt von allgemeiner Lage dreigliedrig transformirt werden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{87}

\begin{center}\gesperrt{Die imprimitiven unter den gesuchten Gruppen.}\end{center}

Alle die betreffenden Gruppen sind sechsgliedrig und transitiv. Wird nun bei einer sechsgliedrigen transitiven Gruppe des $R_3$ ein Punkt von allgemeiner Lage festgehalten, so wird die zweifach ausgedehnte Mannigfaltigkeit der $\infty^2$ hindurchgehenden Linienelemente durch eine projective Gruppe transformirt, die höchstens dreigliedrig ist. Andrerseits wissen wir aus der Aufzählung der projectiven Gruppen der Ebene (s. \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} f.), dass jede projective Gruppe der Ebene mit nicht mehr als drei Parametern entweder einen Punkt invariant lässt oder aus den $\infty^3$ projectiven Transformationen besteht, die einen nicht ausgearteten Kegelschnitt invariant lassen. Wir können daher schliessen, dass bei den sechsgliedrigen transitiven Gruppen des $R_3$ nur zwei Fälle möglich sind: entweder bleibt mit jedem festgehaltenen Punkte von allgemeiner Lage zugleich ein hindurchgehendes Linienelement invariant, oder es bleibt ein nicht ausgearteter Kegel zweiten Grades invariant und die $\infty^2$ Linienelemente durch den festgehaltenen Punkt werden dreigliedrig transformirt,

\Folio{412}{Kapitel 20}{lie-III-later}{\PrintNumber{412}{412}}
Der zuletzt genannte Fall kann hier nicht eintreten, weil die betreffende sechsgliedrige Gruppe sonst primitiv wäre (vgl. \mbox{\hyperlink{lie-tg-III-de-S-123}{S.~123}} f.), demnach muss jede Gruppe von der hier verlangten Beschaffenheit ein simultanes System:
\[
\frac{dx}{\alpha(x, y, z)} = \frac{dy}{\beta(x, y, z)} = \frac{dz}{\gamma(x, y, z)}
\]
oder, was auf dasselbe hinauskommt, eine Schaar von $\infty^2$ Curven:
\[
\varphi(x, y, z) = \mathrm{const.},\quad \psi(x, y, z) = \mathrm{const.}
\]
invariant lassen. Wählen wir daher die Veränderlichen $x, y, z$ derart, dass die invariante Curvenschaar die Form: $x = \mathrm{const.},\; y = \mathrm{const.}$ bekommt, so erhalten alle die gesuchten Gruppen die Form:
\begin{gather*}
X_k f = \xi_k(x, y) p + \eta_k(x, y) q + \zeta_k(x, y, z) r \\
{\scriptstyle (k = 1 \ldots 6).}
\end{gather*}

Nach Abschnitt I, S. 307, Satz~4 erzeugen die sechs verkürzten infinitesimalen Transformationen:
\[
\overline{X}_k f = \xi_k(x, y) p + \eta_k(x, y) q \range{k = 1 \ldots 6}
\]
in den zwei Veränderlichen $x, y$ eine Gruppe, die mit der Gruppe: $X_1 f \ldots X_6 f$ isomorph ist. Diese verkürzte Gruppe wollen wir zunächst ins Auge fassen.

Hätte die verkürzte Gruppe weniger als fünf Parameter, so enthielte die Gruppe: $X_1 f \ldots X_6 f$ zwei unabhängige infinitesimale Transformationen von der Form:
\[
\omega_1(x, y, z) r,\quad \omega_2(x, y, z) r,
\]
also zwei infinitesimale Transformationen mit gemeinsamen Bahncurven, was nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-III-de-S-405}{S.~405}} nicht sein darf, folglich muss die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ entweder sechsgliedrig oder fünfgliedrig sein. Es fragt sich daher nur noch, welche verschiedenen Formen die verkürzte Gruppe haben kann.

Ist die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ in den zwei Veränderlichen $x, y$ primitiv, so kann sie nach \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} stets durch geeignete Wahl von $x$ und $y$ eine der beiden Formen erhalten:
\hypertarget{lie-tg-III-de-Kap-20-Eq-24}{}
\begin{equation}\tag{24}
\left\{\begin{aligned}
&p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq \\
&p,\; q,\; xq,\; xp - yq,\; yp.
\end{aligned}\right.
\end{equation}
Ist andrerseits die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ imprimitiv, so lässt sie, als Gruppe der Ebene $x, y$ aufgefasst, mindestens eine Schaar: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ von $\infty^1$ Curven invariant, dann aber stellt die Gleichung: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ im Raume $x, y, z$ offenbar eine Schaar von $\infty^1$ Flächen dar, die bei der Gruppe: $X_1 f \ldots X_6 f$ invariant bleibt. Da nun nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-3}{Satz~3}}, \mbox{\hyperlink{lie-tg-III-de-S-408}{S.~408}} die Gruppe: $X_1 f \ldots X_6 f$ jede bei ihr \Folio{413}{Kapitel 20}{lie-III-later}{\PrintNumber{413}{413}}invariante Schaar von $\infty^1$ Flächen dreigliedrig transformiren muss, so ergiebt sich, dass die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ aufgefasst als Gruppe der Ebene, jede bei ihr invariante Schaar von $\infty^1$ Curven dreigliedrig transformiren muss. Unter den fünf- und sechsgliedrigen imprimitiven Gruppen der Ebene giebt es aber, wie die Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-71}{S.~71}} ff. zeigt, verhältnissmässig nur wenige, die diese Forderung erfüllen, und zwar können die sechsgliedrigen durch geeignete Wahl von $x$ und $y$ auf eine der drei Formen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{aligned}
&q,\; xq,\; yq,\; p,\; xp,\; x^2 p + xyq \\
&q,\; xq,\; x^2 q,\; p,\; xp + yq,\; x^2 p + 2xyq \\
&q,\; yq,\; y^2 q,\; p,\; xp,\; x^2 p
\end{aligned}\right.
\end{equation}
gebracht werden und die fünfgliedrigen auf die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-26}{}
\begin{equation}\tag{26}
q,\; xq,\; p,\; 2xp + yq,\; x^2 p + xyq.
\end{equation}

Damit sind alle möglichen Formen der verkürzten Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ gefunden und wir haben nur noch für jede dieser verkürzten Gruppen die sechsgliedrigen Gruppen: $X_1 f \ldots X_6 f$ in $x, y, z$ zu bestimmen, zu denen sie als verkürzte Gruppe gehören kann. Dabei müssen wir natürlich darauf achten, dass die Gruppe: $X_1 f \ldots X_6 f$ keine zwei infinitesimalen Transformationen mit denselben Bahncurven enthalten darf. Haben wir die verschiedenen Formen der Gruppe: $X_1 f \ldots X_6 f$ bestimmt, die dieser Bedingung genügen, so müssen wir schliesslich noch bei jeder der gefundenen Gruppen untersuchen, ob zwei Punkte eine und nur eine Invariante haben und ob $s > 2$ Punkte nicht etwa eine wesentliche Invariante haben.

Zuerst setzen wir voraus, dass die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ sechsgliedrig ist, sodann dass sie fünfgliedrig ist.

\begin{center}\gesperrt{A) Bestimmung aller Gruppen, deren verkürzte Gruppen sechsgliedrig sind.}\end{center}

Ist die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ sechsgliedrig, so kann sie, wie wir gesehen haben, auf eine der folgenden vier Formen gebracht werden:
\begin{align*}
(\mathrm{I}) &\quad p,\; q,\; xq,\; xp + yq,\; xp - yq,\; yp \\
(\mathrm{II}) &\quad p,\; q,\; xq,\; xp + yq,\; xp - yq,\; x^2 p + xyq \\
(\mathrm{III}) &\quad p,\; q,\; xq,\; xp + yq,\; x^2 q,\; x^2 p + 2xyq \\
(\mathrm{IV}) &\quad p,\; q,\; xp,\; yq,\; x^2 p,\; y^2 q.
\end{align*}
Diese vier Fälle müssen wir also der Reihe nach durchgehen.

\Folio{414}{Kapitel 20}{lie-III-later}{\PrintNumber{414}{414}}
\begin{center}\gesperrt{Erster Fall.}\end{center}

Wir suchen zunächst alle sechsgliedrigen Gruppen in $x, y, z$, die unsre Forderungen auf \mbox{\hyperlink{lie-tg-III-de-S-408}{S.~408}} erfüllen und deren verkürzte Gruppen die Form (I) haben. Jede solche Gruppe hat die Gestalt:
\hypertarget{lie-tg-III-de-Kap-20-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{gathered}
p + \varphi_1 r,\quad q + \varphi_2 r,\quad xq + \varphi_3 r,\quad xp + yq + \varphi_4 r \\
xp - yq + \varphi_5 r,\quad yp + \varphi_6 r,
\end{gathered}\right.
\end{equation}
unter $\varphi_1 \allowbreak{}\ldots \varphi_6$ Functionen von $x, y, z$ verstanden. Wir müssen daher jetzt $\varphi_1 \allowbreak{}\ldots \varphi_6$ in allgemeinster Weise so bestimmen, dass die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-27}{(27)} eine sechsgliedrige Gruppe erzeugen, die unsre Forderungen auf \mbox{\hyperlink{lie-tg-III-de-S-408}{S.~408}} erfüllt, jedoch dürfen wir dabei die Veränderliche $z$ in geeigneter Weise wählen, um die Form der Functionen $\varphi_1 \allowbreak{}\ldots \varphi_6$ möglichst zu vereinfachen.

Gleich von vornhein denken wir uns an Stelle von $z$ eine von $z$ nicht freie Lösung der Differentialgleichung:
\[
\frac{\partial f}{\partial x} + \varphi_1(x, y, z) \frac{\partial f}{\partial z} = 0
\]
als neues $z$ eingeführt; auf diese Weise erhält die infinitesimale Transformation: $p + \varphi_1 r$ die einfache Form: $p$, während die andern Transformationen ihre Gestalt nicht wesentlich ändern. Wir können demnach $\varphi_1$ ohne Weiteres gleich Null setzen.

Nunmehr ergiebt sich durch Combination:
\[
(p,\; q + \varphi_2 r) = \frac{\partial \varphi_2}{\partial x}\, r,
\]
da aber unsre Gruppe keine infinitesimale Transformation von der Form: $\psi(x, y, z) r$ enthält, so muss hier der Factor von $r$ identisch verschwinden, das heisst $\varphi_2$ muss von $x$ frei sein. Führen wir überdies: $z_1 = \omega(y, z)$ als neue Veränderliche ein, so behält $p$ seine Form, während:
\[
q + \varphi_2(y, z) r = q + \left(\frac{\partial \omega}{\partial y} + \varphi_2 \frac{\partial \omega}{\partial z}\right) \cdot r_1
\]
wird; wählen wir daher $\omega$ so, dass es die Gleichung: $\omega_y + \varphi_2 \omega_z = 0$ befriedigt, so erhalten die beiden ersten infinitesimalen Transformationen unsrer Gruppe die Form:
\[
p,\; q.
\]

Um $\varphi_3$ zu bestimmen, bilden wir die Gleichungen:
\begin{align*}
(p,\; xq + \varphi_3 r) &= q + \frac{\partial \varphi_3}{\partial x}\, r \\
(q,\; xq + \varphi_3 r) &= \phantom{q +{}} \frac{\partial \varphi_3}{\partial y}\, r,
\end{align*}
\Folio{415}{Kapitel 20}{lie-III-later}{\PrintNumber{415}{415}}die zeigen, dass $\varphi_3$ nur von $z$ abhängt; andrerseits aber darf $\varphi_3$ auch nicht verschwinden, weil sonst unsre Gruppe zwei infinitesimale Transformationen: $q$ und $xq$ mit denselben Bahncurven enthielte und dieser Fall ist auf \mbox{\hyperlink{lie-tg-III-de-S-408}{S.~408}} ausgeschlossen. Wir können demnach eine solche Function von $z$ als neues $z$ einführen, dass $\varphi_3 = 1$ wird, und da dies auf $p$ und $q$ keinen Einfluss hat, so erscheinen die drei ersten infinitesimalen Transformationen unsrer Gruppe jetzt in der Form:
\[
p,\; q,\; xq + r.
\]

Indem wir: $xp + yq + \varphi_4 r$ mit $p$ und $q$ combiniren, erkennen wir geradeso wie bei $\varphi_3$, dass $\varphi_4$ nur von $z$ abhängt; andrerseits ergiebt sich aber:
\[
(xq + r,\; xp + yq + \varphi_4(z)\, r) = \varphi_4'(z)\, r,
\]
also ist auch $\varphi_4'(z) = 0$ und $\varphi_4(z) = c$, so dass wir die infinitesimale Transformation:
\[
xp + yq + cr
\]
bekommen.

Genau so wie bei $\varphi_3$ und $\varphi_4$ ergiebt sich, dass auch $\varphi_5$ nur von $z$ abhängt; überdies erhalten wir:
\[
(xq + r,\; xp - yq + \varphi_5(z)\, r) = -2xq + \varphi_5'(z)\, r
\]
und somit: $\varphi_5'(z) = -2$, das heisst: $\varphi_5(z) = -2z + \mathrm{const.}$, wo aber die Integrationsconstante durch Einführung eines neuen $z$ gleich Null gemacht werden kann, ohne dass sich die Form der früheren infinitesimalen Transformationen ändert. Nunmehr ergiebt sich auch noch:
\[
(xp + yq + cr,\; xp - yq - 2zr) = -2cr,
\]
die Constante $c$ muss also verschwinden.

Um endlich noch $\varphi_6$ zu bestimmen, das natürlich auch nur von $z$ abhängt, bilden wir die Gleichungen:
\begin{gather*}
(xq + r,\; yp + \varphi_6(z)\, r) = xp - yq + \varphi_6'(z)\, r \\
(xp - yq - 2zr,\; yp + \varphi_6(z)\, r) = -2yp - 2\{z\varphi_6'(z) - \varphi_6(z)\}\, r,
\end{gather*}
aus denen sich:
\[
\varphi_6'(z) = -2z,\quad z\varphi_6'(z) = 2\varphi_6(z) = -2z^2
\]
ergiebt. Demnach finden wir, dass die infinitesimalen Transformationen unsrer Gruppe die einfache Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{gathered}
p,\; q,\; xq + r,\; yq + zr,\; xp - zr \\
yp - z^2 r
\end{gathered}\right.
\end{equation}
erhalten können; es ist das, wie nebenbei bemerkt sein mag, die Gruppe, die entsteht, wenn man die allgemeine lineare Gruppe:
\[
p,\; q,\; xq,\; yq,\; xp,\; yp
\]
\Folio{416}{Kapitel 20}{lie-III-later}{\PrintNumber{416}{416}}der Ebene durch Hinzunahme des Differentialquotienten:
\[
\frac{dy}{dx} = z
\]
erweitert (vgl. \mbox{\hyperlink{lie-tg-III-de-S-165}{S.~165}}).

Noch bleibt zu untersuchen, ob unsre Gruppe (28) die Forderungen auf \mbox{\hyperlink{lie-tg-III-de-S-399}{S.~399}} erfüllt, vor allen Dingen also, ob zwei Punkte des Raumes $x, y, z$ der Gruppe gegenüber eine und nur eine Invariante haben.

Unsre Gruppe enthält drei infinitesimale Transformationen, die in $x, y, z$ von der nullten Ordnung sind und aus denen sich keine Transformation von erster oder höherer Ordnung linear ableiten lässt; es sind das:
\[
p,\; q,\; xq + r.
\]
Hieraus geht hervor, dass der Coordinatenanfang: $x = y = z = 0$ ein Punkt von allgemeiner Lage ist. Dieser Punkt bleibt bei den drei infinitesimalen Transformationen:
\[
yp - z^2 r,\; xp - yq - 2zr,\; xp + yq
\]
unsrer Gruppe in Ruhe, nach Satz~2, \mbox{\hyperlink{lie-tg-III-de-S-406}{S.~406}} kommt es daher zunächst darauf an, ob die Determinante:
\[
\begin{vmatrix}
y & 0 & -z^2 \\
x & -y & -2z \\
x & y & 0
\end{vmatrix} = 2y^2 z - 2xyz^2
\]
identisch verschwindet oder nicht. Da nun diese Determinante nicht identisch verschwindet, so haben zwei Punkte des $R_3$ der Gruppe (28) gegenüber sicher keine Invariante, die Gruppe (28) ist also für uns unbrauchbar.

\begin{center}\gesperrt{Zweiter Fall.}\end{center}

Die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ habe jetzt die Form (II) auf \mbox{\hyperlink{lie-tg-III-de-S-413}{S.~413}} und die Gruppe: $X_1 f \ldots X_6 f$ infolgedessen die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-29}{}
\begin{equation}\tag{29}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xq + \varphi_3 r,\; xp + yq + \varphi_4 r \\
xp - yq + \varphi_5 r,\; x^2 p + xyq + \varphi_6 r,
\end{gathered}\right.
\end{equation}
wo $\varphi_1 \allowbreak{}\ldots \varphi_6$ Functionen von $x, y, z$ sind.

Die beim ersten Falle ausgeführten Rechnungen zeigen unmittelbar, dass die fünf ersten der infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-29}{(29)} die Form:
\[
p,\; q,\; xq + r,\; xp + yq,\; xp - yq - 2zr
\]
erhalten können. Da andrerseits die Gleichungen:
\Folio{417}{Kapitel 20}{lie-III-later}{\PrintNumber{417}{417}}
\begin{align*}
(p,\; x^2 p + xyq + \varphi_6 r) &= 2xp + yq + \frac{\partial \varphi_6}{\partial x}\, r \\
(q,\; x^2 p + xyq + \varphi_6 r) &= xq + \frac{\partial \varphi_6}{\partial y}\, r \\
(xp + yq,\; x^2 p + xyq + \varphi_6 r) &= x^2 p + xyq + \left\{x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y}\right\} r
\end{align*}
sofort ergeben:
\begin{gather*}
\frac{\partial \varphi_6}{\partial x} = -z,\quad \frac{\partial \varphi_6}{\partial y} = 1, \\
x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y} = \varphi_6 = y - xz,
\end{gather*}
so erhalten wir die sechs infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
p,\; q,\; xq + r,\; xp + yq,\; xp - yq - 2zr \\
x^2 p + xyq + (y - xz) r.
\end{gathered}\right.
\end{equation}
Diese erzeugen augenscheinlich eine sechsgliedrige Gruppe, die aus der sechsgliedrigen projectiven Gruppe:
\[
p,\; q,\; xq,\; xp + yq,\; xp - yq,\; x^2 p + xyq
\]
der Ebene $x, y$ in derselben Weise durch Erweiterung entsteht, wie die Gruppe (28) aus der allgemeinen linearen Gruppe der Ebene.

Aber auch die Gruppe (30) ist für uns unbrauchbar. Der Punkt: $x = y = z = 0$, der wieder ein Punkt von allgemeiner Lage ist, bleibt nämlich bei den drei infinitesimalen Transformationen:
\[
xp + yq,\; xp - yq - 2zr,\; x^2 p + xyq + (y - xz) r
\]
der Gruppe (30) invariant, aber die zugehörige Determinante:
\[
\begin{vmatrix}
x & y & 0 \\
x & -y & -2z \\
x^2 & xy & y - xz
\end{vmatrix} = -2xy(y - xz)
\]
verschwindet nicht identisch, also haben auch zwei Punkte des $R_3$ der Gruppe (30) gegenüber keine Invariante.

\begin{center}\gesperrt{Dritter Fall.}\end{center}

Die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ hat hier die Form (III), \mbox{\hyperlink{lie-tg-III-de-S-413}{S.~413}} und die Gruppe: $X_1 f \ldots X_6 f$ daher die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-31}{}
\begin{equation}\tag{31}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xq + \varphi_3 r,\; xp + yq + \varphi_4 r \\
x^2 q + \varphi_5 r,\; x^2 p + 2xyq + \varphi_6 r,
\end{gathered}\right.
\end{equation}
unter $\varphi_1 \allowbreak{}\ldots \varphi_6$ Functionen von $x, y, z$ verstanden.

Genau wie im ersten Falle erkennen wir, dass die vier ersten unter den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-31}{(31)} auf die Form:
\[
p,\; q,\; xq + r,\; xp + yq + cr
\]
gebracht werden können.

\Folio{418}{Kapitel 20}{lie-III-later}{\PrintNumber{418}{418}}
Um $\varphi_5$ zu bestimmen, bilden wir die Gleichungen:
\begin{align*}
(p,\; x^2 q + \varphi_5 r) &= 2xq + \frac{\partial \varphi_5}{\partial x}\, r \\
(q,\; x^2 q + \varphi_5 r) &= \phantom{2xq + {}} \frac{\partial \varphi_5}{\partial y}\, r \\
(xq + r,\; x^2 q + \varphi_5 r) &= \left(x \frac{\partial \varphi_5}{\partial y} + \frac{\partial \varphi_5}{\partial z}\right) r \\
(xp + yq + cr,\; x^2 q + \varphi_5 r) &= x^2 q + \left\{x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + c \frac{\partial \varphi_5}{\partial z}\right\} r,
\end{align*}
aus denen sich ergiebt:
\begin{gather*}
\frac{\partial \varphi_5}{\partial x} = 2,\quad \frac{\partial \varphi_5}{\partial y} = \frac{\partial \varphi_5}{\partial z} = 0 \\
x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + c \frac{\partial \varphi_5}{\partial z} = \varphi_5 = 2x.
\end{gather*}
In derselben Weise erhalten wir aus den Gleichungen:
\begin{align*}
(p,\; x^2 p + 2xyq + \varphi_6 r) &= 2xp + 2yq + \frac{\partial \varphi_6}{\partial x}\, r \\
(q,\; x^2 p + 2xyq + \varphi_6 r) &= 2xq + \frac{\partial \varphi_6}{\partial y}\, r \\
(xq + r,\; x^2 p + 2xyq + \varphi_6 r) &= x^2 q + \left(x \frac{\partial \varphi_6}{\partial y} + \frac{\partial \varphi_6}{\partial z}\right) r \\
(xp + yq + cr,\; x^2 p + 2xyq + \varphi_6 r) &= x^2 p + 2xyq + {} \\
&\quad + \left\{x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y} + c \frac{\partial \varphi_6}{\partial z}\right\} r
\end{align*}
die einzige noch unbekannte Function $\varphi_6$, es wird nämlich:
\begin{gather*}
\frac{\partial \varphi_6}{\partial x} = 2c,\quad \frac{\partial \varphi_6}{\partial y} = 2,\quad \frac{\partial \varphi_6}{\partial z} = 0 \\
x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y} + c \frac{\partial \varphi_6}{\partial z} = \varphi_6 = 2(y + cx).
\end{gather*}
Demnach kann unsre Gruppe (31) die Form erhalten:
\hypertarget{lie-tg-III-de-Kap-20-Eq-32}{}
\begin{equation}\tag{32}
\boxed{\begin{gathered}
p,\; q,\; xq + r,\; xp + yq + cr \\
x^2 q + 2xr,\; x^2 p + 2xyq + 2(y + cx) r
\end{gathered}}\,.
\end{equation}

Auch hier ist: $x = y = z = 0$ ein Punkt von allgemeiner Lage. Dieser Punkt bleibt bei den drei infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-33}{}
\begin{equation}\tag{33}
\left\{\begin{gathered}
xp + (y - cx) q,\; x^2 q + 2xr \\
x^2 p + 2xyq + 2(y + cx) r
\end{gathered}\right.
\end{equation}
invariant und die zugehörige Determinante:
\hypertarget{lie-tg-III-de-Kap-20-Eq-34}{}
\begin{equation}\tag{34}
\begin{vmatrix}
x & y - cx & 0 \\
0 & x^2 & 2x \\
x^2 & 2xy & 2(y + cx)
\end{vmatrix} = 2x^3(y + cx) - 4x^3 y + 2x^3(y - cx)
\end{equation}
\Folio{419}{Kapitel 20}{lie-III-later}{\PrintNumber{419}{419}}verschwindet identisch, ohne dass alle ihre zweireihigen Unterdeterminanten verschwinden. Demnach (s. \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-III-de-S-406}{S.~406}}) haben zwei Punkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ des $R_3$ der Gruppe (32) gegenüber eine und nur eine Invariante und zwar findet man bei der Ausrechnung für diese Invariante den folgenden Ausdruck:
\hypertarget{lie-tg-III-de-Kap-20-Eq-35}{}
\begin{equation}\tag{35}
z_1 + z_2 - c\, l(x_2 - x_1)^2 - 2\, \frac{y_2 - y_1}{x_2 - x_1}\,.
\end{equation}
Alles das gilt, welchen Werth auch die Constante $c$ haben mag; da nun diese Constante offenbar nicht durch Einführung neuer Veränderlicher $x, y, z$ weggeschafft werden kann, so ist sie ein wesentlicher Parameter, das heisst die Gruppe (32) repräsentirt $\infty^1$ verschiedene Gruppentypen.

Es ist jetzt noch zu untersuchen, ob die Gruppe (32) auch wirklich zu den Gruppen gehört, die wir suchen, ob also die Invarianten beliebig vieler Punkte sich durch die Invarianten von Punktepaaren ausdrücken lassen. Da wir aber schon wissen, dass zwei Punkte eine und nur eine Invariante haben, da andrerseits die Schaar der Pseudokugeln (vgl. \mbox{\hyperlink{lie-tg-III-de-S-402}{S.~402}}):
\hypertarget{lie-tg-III-de-Kap-20-Eq-36}{}
\begin{equation}\tag{36}
z + z_0 - c\, l(x - x_0)^2 - 2\, \frac{y - y_0}{x - x_0} = \mathrm{const.}
\end{equation}
nicht blos aus $\infty^1$, sondern sogar aus $\infty^3$ verschiedenen Flächen besteht, so brauchen wir nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-III-de-S-409}{S.~409}} nur noch festzustellen, ob es eine bei der Gruppe (32) invariante Schaar von $\infty^2$ Curven giebt, von deren Curven sämmtliche Pseudokugeln erzeugt sind.

Da der Punkt: $x = y = z = 0$ ein Punkt von allgemeiner Lage ist, so muss, wenn er festgehalten wird, von jeder invarianten Schaar von $\infty^2$ Curven die durch ihn gehende Curve in Ruhe bleiben. Nun gestattet der Punkt: $x = y = z = 0$ die drei unabhängigen infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-33}{(33)}, die natürlich eine dreigliedrige Untergruppe von \hyperlink{lie-tg-III-de-Kap-20-Eq-32}{(32)} erzeugen; setzt man aber in der Determinante (34), die zu dieser Untergruppe gehört, alle zweireihigen Determinanten gleich Null, so findet man, dass $x = y = 0$ die einzige durch den Punkt: $x = y = z = 0$ gehende Curve ist, die gleichzeitig mit diesem Punkte invariant bleibt. Da die Curve: $x = y = 0$ bei der Gruppe (32) die $\infty^2$ Lagen: $x = \mathrm{const.}$, $y = \mathrm{const.}$ annimmt, so ist hiermit bewiesen, dass: $x = \mathrm{const.}$, $y = \mathrm{const.}$ die einzige bei der Gruppe (32) invariante Schaar von $\infty^2$ Curven ist; da endlich die Pseudokugeln (36) offenbar nicht von Curven der Schaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ erzeugt sind, so leuchtet ein, dass mehr als zwei Punkte der Gruppe (32) gegenüber keine wesentliche Invariante haben.

Wir erwähnen noch, dass: $x = 0$ die einzige durch den Punkt:
\Folio{420}{Kapitel 20}{lie-III-later}{\PrintNumber{420}{420}}$x = y = z = 0$ gehende Fläche ist, die bei der Gruppe (33) invariant bleibt, und dass infolgedessen ausser der Schaar: $x = \mathrm{const.}$ keine andre Schaar von $\infty^1$ Flächen die Gruppe (32) gestattet.

\begin{center}\gesperrt{Vierter Fall.}\end{center}

Jetzt suchen wir alle sechsgliedrigen Gruppen des Raumes $x, y, z$, die unsre Forderungen auf \mbox{\hyperlink{lie-tg-III-de-S-408}{S.~408}} erfüllen und deren verkürzte Gruppen die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-IV}{}
\begin{equation}\tag{IV}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q
\end{equation}
besitzen. Die infinitesimalen Transformationen dieser Gruppen haben die Gestalt:
\hypertarget{lie-tg-III-de-Kap-20-Eq-37}{}
\begin{equation}\tag{37}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xp + \varphi_3 r,\; yq + \varphi_4 r \\
x^2 p + \varphi_5 r,\; y^2 q + \varphi_6 r,
\end{gathered}\right.
\end{equation}
wo $\varphi_1 \allowbreak{}\ldots \varphi_6$ Functionen von $x, y, z$ sind.

Wie im ersten Falle erkennen wir, dass $\varphi_1$ und $\varphi_2$ ohne Beschränkung der Allgemeinheit gleich Null gesetzt werden können. Durch Combination mit $p$ und $q$ ergiebt sich ferner, dass $\varphi_3$ von $x$ und $y$ frei ist, da überdies $\varphi_3$ augenscheinlich nicht verschwinden darf, so können wir es durch Einführung eines neuen $z$ gleich $1$ machen und haben nunmehr die drei infinitesimalen Transformationen:
\[
p,\; q,\; xp + r.
\]

Combiniren wir jetzt: $yq + \varphi_4 r$ mit den ebengenannten Transformationen, so finden wir, dass $\varphi_4$ von $x, y, z$ frei und also eine blose Constante ist; wir können daher $\varphi_4 = c$ setzen, wo aber die Constante $c$ nicht verschwinden darf.

Um auch $\varphi_5$ zu bestimmen, bilden wir die Gleichungen:
\begin{align*}
(p,\; x^2 p + \varphi_5 r) &= 2xp + \frac{\partial \varphi_5}{\partial x}\, r \\
(q,\; x^2 p + \varphi_5 r) &= \phantom{2xp + {}} \frac{\partial \varphi_5}{\partial y}\, r \\
(yq + cr,\; x^2 p + \varphi_5 r) &= \left(y \frac{\partial \varphi_5}{\partial y} + c \frac{\partial \varphi_5}{\partial z}\right) r \\
(xp + r,\; x^2 p + \varphi_5 r) &= x^2 p + \left(x \frac{\partial \varphi_5}{\partial x} + \frac{\partial \varphi_5}{\partial z}\right) r.
\end{align*}
Von diesen zeigen die drei ersten, dass:
\[
\frac{\partial \varphi_5}{\partial x} = 2,\quad \frac{\partial \varphi_5}{\partial y} = \frac{\partial \varphi_5}{\partial z} = 0
\]
ist, die letzte ergiebt daher: $\varphi_5 = 2x$.

Durch eine ganz ähnliche Rechnung findet man: $\varphi_6 = 2cy$, man gelangt also zu der Gruppe:
\Folio{421}{Kapitel 20}{lie-III-later}{\PrintNumber{421}{421}}
\hypertarget{lie-tg-III-de-Kap-20-Eq-38}{}
\begin{equation}\tag{38}
\boxed{\begin{gathered}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \\
{\scriptstyle (c \neq 0)}
\end{gathered}}\,.
\end{equation}
Der Parameter $c$ ist hier offenbar wesentlich und kann nicht fortgeschafft werden.

Das Vorhandensein der drei infinitesimalen Transformationen: $p, q, xp + r$ zeigt, dass der Coordinatenanfang ein Punkt von allgemeiner Lage ist. Dieser Punkt bleibt bei den drei infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-39}{}
\begin{equation}\tag{39}
yq - cxp,\; x^2 p + 2xr,\; y^2 q + 2cyr \range{c \neq 0}
\end{equation}
der Gruppe (38) in Ruhe. Da nun die zugehörige Determinante:
\hypertarget{lie-tg-III-de-Kap-20-Eq-40}{}
\begin{equation}\tag{40}
\begin{vmatrix}
-cx & y & 0 \\
x^2 & 0 & 2x \\
0 & y^2 & 2cy
\end{vmatrix} = 2c x^2 y^2 - 2c x^2 y^2
\end{equation}
identisch verschwindet, während ihre zweireihigen Unterdeterminanten nicht alle null sind, so können wir schliessen, dass zwei beliebige Punkte des Raumes $x, y, z$ der Gruppe (38) gegenüber eine und nur eine Invariante haben. In der That, durch eine leichte Rechnung überzeugt man sich, dass der Ausdruck:
\hypertarget{lie-tg-III-de-Kap-20-Eq-41}{}
\begin{equation}\tag{41}
z_1 + z_2 - l(x_2 - x_1)^2 - c \mathbin{.} l(y_2 - y_1)^2
\end{equation}
eine und zwar die einzige Invariante der beiden Punkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ ist.

Die Schaar der Pseudokugeln hat für unsre Gruppe (38) die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-42}{}
\begin{equation}\tag{42}
z + z_0 - l(x - x_0)^2 - c \mathbin{.} l(y - y_0)^2 = \mathrm{const.}
\end{equation}
und besteht daher sicher aus mehr als $\infty^1$ Flächen. Andrerseits erkennt man wie im vorigen Falle durch Nullsetzen der zweireihigen Determinanten von \hyperlink{lie-tg-III-de-Kap-20-Eq-40}{(40)}, dass $x = y = 0$ die einzige durch den Punkt: $x = y = z = 0$ gehende Curve ist, die zugleich mit diesem Punkte in Ruhe bleibt, dass also: $x = \mathrm{const.}$, $y = \mathrm{const.}$ die einzige bei der Gruppe (38) invariante Schaar von $\infty^2$ Curven ist. Da nun die Pseudokugeln (42) augenscheinlich nicht von Curven dieser Schaar erzeugt sind, so ist nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-III-de-S-409}{S.~409}} sicher, dass mehr als zwei Punkte der Gruppe (38) gegenüber keine wesentliche Invariante haben.

Erwähnt sei noch, dass es ausser den beiden Schaaren: $x = \mathrm{const.}$ und $y = \mathrm{const.}$ keine bei der Gruppe (38) invariante Schaar von $\infty^1$ Flächen giebt.

\Folio{422}{Kapitel 20}{lie-III-later}{\PrintNumber{422}{422}}
\begin{center}\gesperrt{B) Bestimmung aller Gruppen, deren verkürzte Gruppen fünfgliedrig sind.}\end{center}

Nach \mbox{\hyperlink{lie-tg-III-de-S-412}{S.~412}}\,f. kann hier die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ auf eine der beiden Formen:
\begin{align*}
(\mathrm{V}) &\quad p,\; q,\; xq,\; xp - yq,\; yp \\
(\mathrm{VI}) &\quad p,\; q,\; xq,\; 2xp + yq,\; x^2 p + xyq
\end{align*}
gebracht werden. Wir haben also jetzt noch diese beiden Fälle zu behandeln.

\begin{center}\gesperrt{Fünfter Fall.}\end{center}

Hat die verkürzte Gruppe die Form (V), so hat die Gruppe: $X_1 f \ldots X_6 f$ die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-43}{}
\begin{equation}\tag{43}
\left\{\begin{gathered}
\varphi r,\; p + \varphi_1 r,\; q + \varphi_2 r,\; xp - yq + \varphi_3 r \\
xq + \varphi_4 r,\; yp + \varphi_5 r,
\end{gathered}\right.
\end{equation}
unter $\varphi,\allowbreak{} \varphi_1 \allowbreak{}\ldots \varphi_5$ Functionen von $x, y, z$ verstanden.

Dieser Fall ist bereits auf \mbox{\hyperlink{lie-tg-III-de-S-157}{S.~157}}\,f. erledigt, es ist nämlich dort gezeigt, dass die Gruppe (43) durch geeignete Wahl von $z$ entweder auf die Form:
\[
r,\; p,\; q,\; xq,\; xp - yq,\; yp
\]
oder auf die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-44}{}
\begin{equation}\tag{44}
\left\{\begin{aligned}
&r,\; p,\; q + xr,\; xp - yq \\
&yp + \tfrac{1}{2} y^2 r,\; xq + \tfrac{1}{2} x^2 r
\end{aligned}\right.
\end{equation}
gebracht werden kann. Die erste dieser Gruppen kommt hier nicht in Betracht, da $q$ und $xq$ dieselben Bahncurven haben. Die Gruppe (44) ist uns aus dem Abschnitt II bekannt (s. das. Theor.~66, S.~421); wir wissen ferner, dass diese Gruppe, wenn man die Ausdrücke: $x,\allowbreak{} \frac{1}{2} y,\allowbreak{} z - \frac{1}{2} xy$ an Stelle von $x, y, z$ als neue Veränderliche einführt, in die projective Gruppe:
\hypertarget{lie-tg-III-de-Kap-20-Eq-45}{}
\begin{equation}\tag{45}
\boxed{p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp}
\end{equation}
übergeht (a.~a.~O. S.~445\,f.), wir wollen daher diese projective Form der Gruppe unsrer Untersuchung zu Grunde legen.

Das Auftreten der drei infinitesimalen Transformationen: $p - yr, q + xr, r$ zeigt, dass $x = y = z = 0$ ein Punkt von allgemeiner Lage ist. Da nun dieser Punkt bei den drei infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-46}{}
\begin{equation}\tag{46}
xq,\; xp - yq,\; yp
\end{equation}
der Gruppe (45) invariant bleibt und da die zugehörige Determinante:
\Folio{423}{Kapitel 20}{lie-III-later}{\PrintNumber{423}{423}}
\hypertarget{lie-tg-III-de-Kap-20-Eq-47}{}
\begin{equation}\tag{47}
\begin{vmatrix}
0 & x & 0 \\
x & -y & 0 \\
y & 0 & 0
\end{vmatrix}
\end{equation}
identisch verschwindet, ohne dass alle ihre zweireihigen Unterdeterminanten dasselbe thun, so ist nach \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-III-de-S-406}{S.~406}} sicher, dass zwei Punkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ der Gruppe (45) gegenüber eine und nur eine Invariante haben. Man findet für diese Invariante sehr leicht den Ausdruck:
\hypertarget{lie-tg-III-de-Kap-20-Eq-48}{}
\begin{equation}\tag{48}
z_2 - z_1 + x_1 y_2 - x_2 y_1.
\end{equation}

Die zur Gruppe (45) gehörige Schaar von Pseudokugeln:
\hypertarget{lie-tg-III-de-Kap-20-Eq-49}{}
\begin{equation}\tag{49}
z - z_0 + x_0 y - y_0 x = \mathrm{const.}
\end{equation}
enthält $\infty^3$ verschiedene Flächen und zwar besteht sie aus allen Ebenen des Raumes $x, y, z$. Da überdies die Gruppe (44) nach Abschn. II, Theor. 73, S.~445 keine andre Schaar von $\infty^2$ Curven invariant lässt als die Schaar: $x = \mathrm{const.},\; y = \mathrm{const.}$, so gilt von der Gruppe (45) augenscheinlich dasselbe, und da die $\infty^3$ Pseudokugeln (49) nicht von Curven der Schaar: $x = \mathrm{const.},\; y = \mathrm{const.}$ erzeugt sind, so ergiebt sich aus \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-III-de-S-409}{S.~409}} sofort, dass mehr als zwei Punkte der Gruppe (44) gegenüber keine wesentliche Invariante haben.

Noch ist zu erwähnen, dass die Gruppe (45) überhaupt keine Schaar von $\infty^1$ Flächen invariant lässt (s. Abschn. II, a. a. O.)

\begin{center}\gesperrt{Sechster Fall.}\end{center}

Hat die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ die Form (VI), \mbox{\hyperlink{lie-tg-III-de-S-422}{S.~422}}, so hat die Gruppe: $X_1 f \ldots X_6 f$ nothwendig die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-50}{}
\begin{equation}\tag{50}
\left\{\begin{gathered}
\varphi r,\; p + \varphi_1 r,\; q + \varphi_2 r,\; 2xp + yq + \varphi_3 r \\
xq + \varphi_4 r,\; x^2 p + xyq + \varphi_5 r,
\end{gathered}\right.
\end{equation}
wo $\varphi,\allowbreak{} \varphi_1 \allowbreak{}\ldots \varphi_5$ Functionen von $x, y, z$ sind.

Genau wie auf \mbox{\hyperlink{lie-tg-III-de-S-157}{S.~157}} f. können wir erreichen, dass $\varphi = 1$, $\varphi_1 = 0$ $\varphi_2 = Cx$ wird; dann sind zugleich $\varphi_3$, $\varphi_4$ und $\varphi_5$ sicher von $z$ frei.

Zur Bestimmung von $\varphi_3(x, y)$ bilden wir die Gleichungen:
\begin{align*}
(p,\; 2xp + yq + \varphi_3 r) &= 2p + \frac{\partial \varphi_3}{\partial x}\, r \\
(q + Cxr,\; 2xp + yq + \varphi_3 r) &= q + \left(\frac{\partial \varphi_3}{\partial y} - 2Cx\right) r,
\end{align*}
die ergeben:
\[
\frac{\partial \varphi_3}{\partial x} = D,\quad \frac{\partial \varphi_3}{\partial y} = 3Cx + E,
\]
also: $C = 0$ und $\varphi_3 = Dx + Ey + H$, wo aber $H$ ohne Weiteres weggelassen werden kann, während $D$ und $E$ gleich Null werden,
\Folio{424}{Kapitel 20}{lie-III-later}{\PrintNumber{424}{424}}wenn man: $z - \frac{1}{2} Dx - Ey$ als neues $z$ einführt. Wir haben also jetzt die vier ersten der Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-50}{(50)} in der einfachen Form:
\[
p,\; q,\; r,\; 2xp + yq.
\]

Combiniren wir $xq + \varphi_4(x,\allowbreak{} y) r$ mit $p$ und $q$, so erkennen wir, dass $\varphi_4$ die Form hat: $\varphi_4 = Lx + My$, wo die überflüssige Integrationsconstante bereits weggelassen ist. Ferner erhalten wir:
\[
(2xp + yq,\; xq + (Lx + My) r) = xq + (2Lx + My) r,
\]
so dass $L$ verschwinden muss, während $M$ natürlich nicht verschwinden darf, weil sonst $q$ und $xq$ dieselben Bahncurven hätten. Indem wir daher $\frac{1}{M} z$ als neues $z$ einführen, können wir erreichen, dass $M$ gleich 1 wird.

Endlich bilden wir die Gleichungen:
\begin{align*}
(p,\; x^2 p + xyq + \varphi_5 r) &= 2xp + yq + \frac{\partial \varphi_5}{\partial x}\, r \\
(q,\; x^2 p + xyq + \varphi_5 r) &= \phantom{2xp + {}}\; xq + \frac{\partial \varphi_5}{\partial y}\, r \\
(xq + yr,\; x^2 p + xyq + \varphi_5 r) &= \left(x \frac{\partial \varphi_5}{\partial y} - xy\right) r \\
(2xp + yq,\; x^2 p + xyq + \varphi_5 r) &= 2(x^2 p + xyq) + {} \\
&\qquad\qquad {} + \left(2x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y}\right) r
\end{align*}
und finden aus ihnen:
\begin{gather*}
\frac{\partial \varphi_5}{\partial x} = c,\quad \frac{\partial \varphi_5}{\partial y} = y \\
2x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} = 2cx + y^2 = 2\varphi_5 + K,
\end{gather*}
wo wir jedoch $K$ gleich Null setzen dürfen. Damit sind wir denn zu der Gruppe gelangt:
\hypertarget{lie-tg-III-de-Kap-20-Eq-51}{}
\begin{equation}\tag{51}
\left\{\begin{gathered}
p,\; q,\; r,\; 2xp + yq,\; xq + yr \\
x^2 p + xyq + (\tfrac{1}{2} y^2 + cx) r.
\end{gathered}\right.
\end{equation}

Da $p, q, r$ auftreten, ist der Punkt: $x = y = z = 0$ wieder ein Punkt von allgemeiner Lage. Die infinitesimalen Transformationen der Gruppe (51), die diesen Punkt invariant lassen, lauten:
\[
2xp + yq,\; xq + yr,\; x^2 p + xyq + (\tfrac{1}{2} y^2 + cx) r
\]
und die zugehörige Determinante:
\[
\begin{vmatrix}
2x & y & 0 \\
0 & x & y \\
x^2 & xy & \tfrac{1}{2} y^2 + cx
\end{vmatrix}
\]
hat den Werth:
\Folio{425}{Kapitel 20}{lie-III-later}{\PrintNumber{425}{425}}\[
x^2 y^2 + 2cx^3 - 2x^2 y^2 + x^2 y^2 = 2cx^3,
\]
sie verschwindet also nur dann identisch, wenn die Constante $c$ den Werth Null hat, während ihre zweireihigen Unterdeterminanten auch für $c = 0$ nicht alle verschwinden. Demnach ist die Gruppe:
\hypertarget{lie-tg-III-de-Kap-20-Eq-52}{}
\begin{equation}\tag{52}
\boxed{\begin{gathered}
p,\; q,\; r,\; 2xp + yq,\; xq + yr \\
x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{gathered}}
\end{equation}
unter allen Gruppen von der Form (51) die einzige, bei der zwei Punkte eine und nur eine Invariante haben. Bei der Ausrechnung findet man, dass diese Invariante die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-53}{}
\begin{equation}\tag{53}
z_2 - z_1 - \frac{(y_2 - y_1)^2}{2(x_2 - x_1)}
\end{equation}
besitzt.

Die Schaar der Pseudokugeln:
\hypertarget{lie-tg-III-de-Kap-20-Eq-54}{}
\begin{equation}\tag{54}
z - z_0 - \frac{(y - y_0)^2}{2(x - x_0)} = \mathrm{const.},
\end{equation}
die zu unsrer Gruppe (52) gehört, besteht offenbar aus $\infty^3$ verschiedenen Flächen. Ferner überzeugt man sich leicht, dass die infinitesimalen Transformationen der Gruppe (52), die den Punkt von allgemeiner Lage: $x = y = z = 0$ festhalten, keine andere durch diesen Punkt gehende Curve in Ruhe lassen, als die Gerade: $x = y = 0$; demnach ist: $x = \mathrm{const.},\; y = \mathrm{const.}$ die einzige Schaar von $\infty^2$ Curven, die bei der Gruppe (52) invariant bleibt, und der \mbox{\hyperlink{lie-tg-III-de-Kap-20-Satz-4}{Satz~4}}, \mbox{\hyperlink{lie-tg-III-de-S-409}{S.~409}} zeigt wiederum, dass mehr als zwei Punkte der Gruppe (52) gegenüber keine wesentliche Invariante haben.

Schliesslich bemerken wir noch, dass die Gruppe (52) nur eine einzige Schaar von $\infty^1$ Flächen invariant lässt, nämlich die Schaar: $x = \mathrm{const.}$

\textit{Damit sind auch alle imprimitiven Gruppen des $R_3$ gefunden, die unsre auf \mbox{\hyperlink{lie-tg-III-de-S-399}{S.~399}} gestellten Forderungen erfüllen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{88}

Die in der Einleitung des Kapitels ausgesprochene Aufgabe hat nach den Ergebnissen der beiden letzten Paragraphen folgende Lösung:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{36} \gesperrt{\textit{Ist eine endliche continuirliche Gruppe des Raumes $x, y, z$ so beschaffen, dass zwei Punkte des Raumes bei ihr eine und nur eine Invariante haben und dass alle Invarianten von mehr als zwei Punkten sich durch die Invarianten von Punktepaaren ausdrücken lassen, so ist die Gruppe}}
\Folio{426}{Kapitel 20}{lie-III-later}{\PrintNumber{426}{426}}\gesperrt{\textit{transitiv und sechsgliedrig und zwar ist sie durch eine Punkttransformation des Raumes $x, y, z$ ähnlich entweder mit der Gruppe der Euklidischen Bewegungen oder mit der sechsgliedrigen projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades oder mit einer der nachstehenden vier Gruppen:}}
\begin{equation}\tag*{[1]}
\boxed{\begin{gathered}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \\
{\scriptstyle (c \neq 0)}
\end{gathered}}
\end{equation}
\begin{equation}\tag*{[2]}
\boxed{\begin{gathered}
p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq + cr \\
x^2 p + 2xyq + 2(y + cx) r
\end{gathered}}
\end{equation}
\begin{equation}\tag*{[3]}
\boxed{p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp}
\end{equation}
\begin{equation}\tag*{[4]}
\boxed{\begin{gathered}
p,\; q,\; r,\; xq + yr,\; 2xp + yq \\
x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{gathered}}\,.
\end{equation}
\gesperrt{\textit{Der Parameter $c$ ist hier beide Male wesentlich und kann nicht fortgeschafft werden.}}

Wie wir im vorigen Paragraphen gezeigt haben, lässt jede der vier Gruppen [1] \ldots\ [4] nur eine Schaar von $\infty^2$ Curven invariant, nämlich die Schaar: $x = \mathrm{const.},\; y = \mathrm{const.}$ Wir wollen jetzt noch hinzufügen, dass diese vier Gruppen sämmtlich \textit{systatisch} sind.

In der That, die infinitesimalen Transformationen der genannten vier Gruppen sind alle mit der infinitesimalen Transformation $r$ vertauschbar, damit ist nach Abschn. I, S. 510, Satz~2 bewiesen, dass die Gruppen systatisch sind; man kann sich aber auch direkt davon überzeugen, denn bei jeder der Gruppen [1] \ldots\ [4] lassen alle infinitesimalen Transformationen, die einen Punkt $x_0, y_0, z_0$ von allgemeiner Lage festhalten, zugleich jeden Punkt der Geraden: $x = x_0,\; y = y_0$ in Ruhe.

Schliesslich sei noch erwähnt, dass bei den Gruppen [1], [2], [3] die $\infty^2$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage dreigliedrig transformirt werden, bei der Gruppe [4] dagegen blos zweigliedrig; die Gruppe [4] enthält eben in der Umgebung jedes Punktes: $x_0, y_0, z_0$ von allgemeiner Lage eine infinitesimale Transformation von zweiter Ordnung in: $x - x_0,\; y - y_0,\; z - z_0$.

Man könnte fragen, ob die Gruppen [1], [2], [4], die keine projective Form haben, durch geeignete Wahl von $x, y, z$ in projective Gruppen überführbar sind. Für die Gruppe [4] ist diese Frage sicher
\Folio{427}{Kapitel 20}{lie-III-later}{\PrintNumber{427}{427}}mit Nein zu beantworten, denn sollte sie in eine projective Gruppe übergehen können, so müsste die infinitesimale Transformation zweiter Ordnung, die sie in der Umgebung des Punktes von allgemeiner Lage: $x = y = z = 0$ enthält, die Form:
\[
(\lambda x + \mu y + \nu z)(xp + yq + zr) + \cdots
\]
haben, wo die weggelassenen Glieder in $x, y, z$ von dritter und höherer Ordnung wären; da diese nothwendige Bedingung nicht erfüllt ist, kann die Gruppe [4] sicher nicht mit einer projectiven Gruppe ähnlich sein.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{89}
\begin{center}\gesperrt{Erledigung des Problems für reelle Gruppen.}\end{center}

Bisher betrachteten wir die Veränderlichen $x, y, z$ als complexe Grössen, nunmehr wollen wir sie auf das Gebiet der reellen Zahlen beschränken und wollen die in der Einleitung des Kapitels gestellte Aufgabe unter der Voraussetzung lösen, dass die Gruppen reell und dass nur reelle Punkttransformationen zulässig sind.

\textit{Wir fragen also jetzt nach allen \textup{reellen endlichen continuirlichen} Gruppen des $R_3$, bei denen zwei reelle Punkte eine und nur eine Invariante haben, während drei oder mehr reelle Punkte keine wesentliche Invariante besitzen.} Dabei beschränken wir uns natürlich auf solche reelle Gruppen, deren endliche Gleichungen eine gewisse Anzahl von Differentiationen nach den Veränderlichen und nach den Parametern zulassen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-365}{S.~365}}).

Von vornherein ist klar, dass die gesuchten Gruppen sämmtlich transitiv sind (vgl. \mbox{\hyperlink{lie-tg-III-de-S-400}{S.~400}}). Nach \mbox{\hyperlink{lie-tg-III-de-S-366}{S.~366}} können wir uns daher in jedem einzelnen Falle durch eine reelle Punkttransformation solche neue Veränderliche $x, y, z$ eingeführt denken, dass die betreffende Gruppe durch reelle Gleichungen dargestellt wird, in denen die auftretenden Functionen der Veränderlichen und der Parameter \textit{analytische} Functionen sind im \gesperrt{Weierstrass}schen Sinne. Wir brauchen daher nur solche $m$-gliedrige Gruppen zu betrachten, in deren infinitesimalen Transformationen:
\begin{gather*}
X_k f = \xi_k(x, y, z) p + \eta_k(x, y, z) q + \zeta_k(x, y, z) r \\
{\scriptstyle (k = 1,\; 2 \ldots m)}
\end{gather*}
die $\xi_k$, $\eta_k$, $\zeta_k$ in der Umgebung eines beliebigen reellen Punktes: $x_0, y_0, z_0$ von allgemeiner Lage gewöhnliche Potenzreihen von $x - x_0$, $y - y_0$, $z - z_0$ sind, aber selbstverständlich Potenzreihen mit lauter reellen Coefficienten.

\Folio{428}{Kapitel 20}{lie-III-later}{\PrintNumber{428}{428}}
Es sei: $X_1 f \ldots X_m f$ oder kurz $G_m$ eine solche $m$-gliedrige reelle Gruppe, die unsre Forderungen in Bezug auf die Invarianten zweier und mehrerer Punkte erfüllt. Dann stellt der Ausdruck:
\[
e_1 X_1 f + \cdots + e_m X_m f,
\]
wenn wir in ihm $x, y, z$ als complexe Veränderliche und $e_1 \ldots e_m$ als complexe Parameter betrachten, die allgemeine infinitesimale Transformation einer gewissen $m$-gliedrigen Gruppe $G_m'$ von complexen Transformationen dar (vgl. \mbox{\hyperlink{lie-tg-III-de-S-362}{S.~362}}). Es ist nun leicht zu sehen, dass diese Gruppe $G_m'$ in Bezug auf die Invarianten zweier und mehrerer Punkte ebenfalls unsre Forderungen erfüllt, das heisst: bei $G_m'$ haben zwei Punkte eine und nur eine Invariante, mehr als zwei Punkte dagegen haben keine wesentliche Invariante. In der That, die Invarianten von $s$ Punkten sind bei $G_m$ sowohl wie bei $G_m'$ einfach die Lösungen des vollständigen Systems:
\[
X_k^{(1)} f + X_k^{(2)} f + \cdots + X_k^{(s)} f = 0 \range{k = 1 \ldots m},
\]
auf die Zahl der von einander unabhängigen Lösungen dieses vollständigen Systems hat es aber gar keinen Einfluss, ob man $x, y, z$ als reelle oder als complexe Veränderliche ansieht. Wenn also bei reellen $x, y, z$ zwei Punkte eine und nur eine Invariante haben und alle Invarianten von mehr als zwei Punkten sich durch die von Punktepaaren ausdrücken lassen, so gilt das auch bei complexen $x, y, z$ und umgekehrt; man kann ja sogar immer erreichen, dass alle Invarianten von $s$ Punkten reelle Functionen der $3s$ Veränderlichen: $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} \ldots,\allowbreak{} x_s,\allowbreak{} y_s,\allowbreak{} z_s$ werden.

Hiermit ist Folgendes bewiesen: \textit{Wenn eine $m$-gliedrige reelle Gruppe: $X_1 f \ldots X_m f$ unsre Forderungen in Bezug auf die Invarianten mehrerer Punkte erfüllt, so liefert sie, sobald man $x, y, z$ als complexe Veränderliche auffasst, eine Gruppe, die alle in \mbox{\hyperlink{lie-tg-III-de-Par-85}{§~85}} entwickelten Eigenschaften besitzt; die Gruppe: $X_1 f \ldots X_m f$ ist daher nothwendig sechsgliedrig und durch eine reelle oder complexe Punkttransformation des Raumes $x, y, z$ mit einer der Gruppen des \mbox{\hyperlink{lie-tg-III-de-Thm-36}{Theorems~36}}, \mbox{\hyperlink{lie-tg-III-de-S-425}{S.~425}} ähnlich.}

Die in \mbox{\hyperlink{lie-tg-III-de-Thm-36}{Theorem~36}} aufgezählten Gruppen zerfallen in zwei Klassen. Jede Gruppe der ersten Klasse lässt eine Gleichung zweiten Grades:
\hypertarget{lie-tg-III-de-Kap-20-Eq-55}{}
\begin{equation}\tag{55}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\, dy + 2\alpha_{23} dy\, dz + 2\alpha_{31} dz\, dx = 0
\end{equation}
invariant, wo die $\alpha$ Functionen von $x, y, z$ sind und wo die zugehörige Determinante nicht identisch verschwindet; ausserdem sind diese Gruppen so beschaffen, dass die $\infty^2$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage dreigliedrig transformirt werden. Die Gruppen der zweiten Klasse, die Gruppen [1] \ldots\ [4] zeichnen
\Folio{429}{Kapitel 20}{lie-III-later}{\PrintNumber{429}{429}}sich nach \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} dadurch aus, dass jede von ihnen die Schaar der $\infty^2$ Geraden: $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant lässt, sonst aber keine andre Schaar von $\infty^2$ Curven.

Soll eine sechsgliedrige reelle Gruppe des $R_3$ mit einer Gruppe ähnlich sein, die der ersten unsrer beiden Klassen angehört, so muss sie offenbar eine Gleichung von der Form (55) invariant lassen, deren Determinante nicht identisch verschwindet und in der die $\alpha$ reelle Functionen von $x, y, z$ sind, ausserdem müssen aber noch die $\infty^2$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage dreigliedrig transformirt werden. Jede sechsgliedrige reelle Gruppe von dieser Art ist aber nach \mbox{\hyperlink{lie-tg-III-de-Thm-35}{Theorem~35}}, \mbox{\hyperlink{lie-tg-III-de-S-391}{S.~391}} durch eine reelle Punkttransformation ähnlich entweder mit der Gruppe der Euklidischen Bewegungen, oder mit der sechsgliedrigen reellen projectiven Gruppe, die einen reellen nicht ausgearteten unendlich fernen Kegelschnitt sowie die Volumina invariant lässt, oder mit der sechsgliedrigen projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades, die durch eine reelle Gleichung zwischen $x, y, z$ dargestellt wird; dabei sind jedoch noch drei Fälle zu unterscheiden, denn diese Fläche zweiten Grades kann entweder imaginär, oder reell und nichtgeradlinig, oder reell und geradlinig sein.

Nunmehr suchen wir alle reellen sechsgliedrigen Gruppen, die mit einer der Gruppen: [1] $\ldots$ [4] auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} ähnlich sind.

Da jede der Gruppen: [1] $\ldots$ [4] nur die Schaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$, sonst aber keine Schaar von $\infty^2$ Curven invariant lässt, so muss jede reelle sechsgliedrige Gruppe: $X_1 f \ldots X_6 f$, die mit einer von ihnen ähnlich ist, eine aber auch nur eine Schaar von $\infty^2$ Curven invariant lassen. Ueberdies muss diese Schaar nothwendig reell sein, denn wäre sie imaginär, so bliebe bei der Gruppe: $X_1 f \ldots X_6 f$, die ja reell ist, auch die conjugirt imaginäre Curvenschaar invariant, es gäbe also zwei verschiedene invariante Schaaren, was nicht der Fall sein kann. Durch eine reelle Punkttransformation können wir nun diese eine vorhandene invariante Schaar von $\infty^2$ Curven in die Schaar: $x = \mathrm{const.}$, $y = \mathrm{const.}$ überführen, wir dürfen daher die reelle Gruppe: $X_1 f \ldots X_6 f$ von vornherein in der Form:
\begin{gather*}
X_k f = \xi_k(x, y)p + \eta_k(x, y)q + \zeta_k(x, y, z)r \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots 6)}
\end{gather*}
annehmen, wo natürlich $\xi_k,\allowbreak{} \eta_k,\allowbreak{} \zeta_k$ reelle Functionen ihrer Argumente sind.

Wie früher (s. \mbox{\hyperlink{lie-tg-III-de-S-412}{S.~412}}), so erzeugen auch jetzt die sechs verkürzten infinitesimalen Transformationen:
\Folio{430}{Kapitel 20}{lie-III-later}{\PrintNumber{430}{430}}\[
\overline{X}_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots 6}
\]
eine, offenbar reelle Gruppe in den zwei Veränderlichen $x, y$ und es versteht sich nach \mbox{\hyperlink{lie-tg-III-de-S-412}{S.~412}} von selbst, dass diese verkürzte Gruppe mindestens fünfgliedrig sein muss und dass sie als Gruppe einer Ebene aufgefasst jede reelle oder imaginäre Schaar von $\infty^1$ Curven, die sie invariant lässt, dreigliedrig transformiren muss.

Lässt nun die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ gar keine Schaar von $\infty^1$ Curven der Ebene invariant, so ist sie nach \mbox{\hyperlink{lie-tg-III-de-S-370}{S.~370}} f. durch eine reelle Punkttransformation der Ebene mit einer der beiden Gruppen: (I), \mbox{\hyperlink{lie-tg-III-de-S-413}{S.~413}} und (V), \mbox{\hyperlink{lie-tg-III-de-S-422}{S.~422}} ähnlich. Lässt sie andrerseits blos eine Schaar von $\infty^1$ Curven invariant, so ist diese Schaar nothwendig reell und die Gruppe kann daher auf Grund der Entwicklungen der SS. 378 f. durch eine reelle Punkttransformation auf eine der drei Formen: (II) (III), \mbox{\hyperlink{lie-tg-III-de-S-413}{S.~413}} und (VI), \mbox{\hyperlink{lie-tg-III-de-S-422}{S.~422}} gebracht werden. Lässt die Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ endlich zwei verschiedene Schaaren von $\infty^1$ Curven invariant, so kann sie, wenn diese beiden Schaaren reell sind, die Form (IV), \mbox{\hyperlink{lie-tg-III-de-S-413}{S.~413}} erhalten, wenn sie dagegen conjugirt imaginär sind, die Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-VII}{}
\begin{equation}\tag{VII}
\left\{\begin{gathered}
p,\; q,\; xp + yq,\; yp - xq \\
(x^2 - y^2)p + 2xyq,\; 2xyp + (y^2 - x^2)q
\end{gathered}\right.
\end{equation}
(vgl. \mbox{\hyperlink{lie-tg-III-de-S-380}{S.~380}}) und zwar beide Male durch reelle Punkttransformationen.

Hat die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ eine der Formen (I) $\ldots$ (VI), so führen genau dieselben Rechnungen wie früher (s. S.~\hyperlink{lie-tg-III-de-S-414}{414}--\hyperlink{lie-tg-III-de-S-425}{425}) zur Bestimmung aller möglichen Formen der Gruppe: $X_1 f \ldots X_6 f$, denn bei diesen Rechnungen sind, wie man sich leicht überzeugt, nur solche Transformationen angewendet, bei denen die Gruppe: $X_1 f \ldots X_6 f$, wenn sie einmal reell ist, auch reell bleibt. Wir sehen daraus, dass die Formen (I) und (II) der verkürzten Gruppe auch zu keinen reellen Gruppen von der hier verlangten Beschaffenheit führen und dass jede reelle Gruppe: $X_1 f \ldots X_6 f$, die unsre Forderungen erfüllt und deren verkürzte Gruppe eine der Formen (III) $\ldots$ (VI) besitzt, durch eine reelle Punkttransformation mit einer der Gruppen: [2], [1], [3], [4] ähnlich ist. Natürlich muss aber der Parameter $c$, der in den beiden Gruppen [1] und [2] auftritt, einen reellen Werth haben.

Hat endlich die verkürzte Gruppe: $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ die Form (VII), so muss die Gruppe: $X_1 f \ldots X_6 f$ durch eine imaginäre Transformation mit einer Gruppe von der Form [1] ähnlich sein, denn die Gruppe (IV), \mbox{\hyperlink{lie-tg-III-de-S-413}{S.~413}} entsteht ja aus der Gruppe (VII), wenn man $x + iy$ und $x - iy$ an Stelle von $x$ und $y$ als neue Veränderliche einführt
\Folio{431}{Kapitel 20}{lie-III-later}{\PrintNumber{431}{431}}(s. \mbox{\hyperlink{lie-tg-III-de-S-336}{S.~336}}). Wir wollen jedoch von diesem Umstande keinen Gebrauch machen und ziehen es vor direct alle sechsgliedrigen reellen Gruppen zu bestimmen, die unsre Forderungen erfüllen und deren verkürzte Gruppen die Form (VII) haben.

Wir suchen also jetzt alle sechsgliedrigen reellen Gruppen von der Form:
\hypertarget{lie-tg-III-de-Kap-20-Eq-56}{}
\begin{equation}\tag{56}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xp + yq + \varphi_3 r,\; yp - xq + \varphi_4 r \\
(x^2 - y^2)p + 2xyq + \varphi_5 r,\; 2xyp + (y^2 - x^2)q + \varphi_6 r,
\end{gathered}\right.
\end{equation}
bei denen zwei Punkte eine und nur eine und mehr als zwei Punkte keine wesentliche Invariante haben; $\varphi_1 \allowbreak{}\ldots \varphi_6$ sind dabei natürlich reelle Functionen von $x, y, z$.

Genau wie auf \mbox{\hyperlink{lie-tg-III-de-S-414}{S.~414}} f. sehen wir ein, dass die drei ersten der infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-56}{(56)} durch eine Punkttransformation und zwar durch eine reelle Punkttransformation auf die Form:
\[
p,\; q,\; xp + yq + ar
\]
gebracht werden können, wo $a$ eine reelle Constante bezeichnet.

Combiniren wir: $yp - xq + \varphi_4 r$ mit $p$ und $q$, so ergiebt sich, dass $\varphi_4$ von $x$ und $y$ frei ist. Ferner bekommen wir:
\[
(xp + yq + ar,\; yp - xq + \varphi_4(z)r) = a\varphi_4'(z)r,
\]
wenn also $a$ nicht verschwindet, so ist $\varphi_4$ auch von $z$ frei; ist andrerseits $a = 0$ und $\varphi_4 \neq 0$, so führen wir die reelle Function
\[
\int \frac{dz}{\varphi_4(z)}
\]
als neues $z$ ein und erreichen dadurch, dass $\varphi_4 = 1$ wird. Wir können demnach beide Fälle zusammenfassen, indem wir die vier ersten unter den Transformationen \hyperlink{lie-tg-III-de-Kap-20-Eq-56}{(56)} in der Form:
\[
p,\; q,\; xp + yq + ar,\; yp - xq + br
\]
annehmen, wo $b$ ebenfalls eine reelle Constante bedeutet.

Nunmehr bilden wir die Gleichungen:
\begin{align*}
(p,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= 2(xp + yq) + \frac{\partial \varphi_5}{\partial x} r \\
(q,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= -2(yp - xq) + \frac{\partial \varphi_5}{\partial y} r \\
(xp + yq + ar,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= (x^2 - y^2)p + 2xyq + {} \\
&\quad + \left\{ x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + a \frac{\partial \varphi_5}{\partial z} \right\} r \\
(yp - xq + br,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= 2xyp + (y^2 - x^2)q + {} \\
&\quad + \left\{ y \frac{\partial \varphi_5}{\partial x} - x \frac{\partial \varphi_5}{\partial y} + b \frac{\partial \varphi_5}{\partial z} \right\} r
\end{align*}
\Folio{432}{Kapitel 20}{lie-III-later}{\PrintNumber{432}{432}}
\begin{align*}
(yp - xq + br,\; 2xyp + (y^2 - x^2)q + \varphi_6 r) &= -(x^2 - y^2)p - 2xyq + {} \\
&\quad + \left\{ y \frac{\partial \varphi_6}{\partial x} - x \frac{\partial \varphi_6}{\partial y} + b \frac{\partial \varphi_6}{\partial z} \right\} r
\end{align*}
und erhalten:
\hypertarget{lie-tg-III-de-Kap-20-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{gathered}
\frac{\partial \varphi_5}{\partial x} = 2a,\quad \frac{\partial \varphi_5}{\partial y} = -2b, \\
\begin{aligned}
x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + a \frac{\partial \varphi_5}{\partial z} &= \varphi_5 \\
y \frac{\partial \varphi_5}{\partial x} - x \frac{\partial \varphi_5}{\partial y} + b \frac{\partial \varphi_5}{\partial z} &= \varphi_6 \\
y \frac{\partial \varphi_6}{\partial x} - x \frac{\partial \varphi_6}{\partial y} + b \frac{\partial \varphi_6}{\partial z} &= -\varphi_5.
\end{aligned}
\end{gathered}\right.
\end{equation}
Hieraus ergiebt sich zunächst:
\[
\varphi_5 = 2(ax - by) + \omega(z),\quad a\omega'(z) = \omega(z) = a^2\omega''(z)
\]
und demnach:
\[
\varphi_6 = 2(bx + ay) + b\omega'(z);
\]
setzen wir aber diesen Werth von $\varphi_6$ in die letzte der Gleichungen \hyperlink{lie-tg-III-de-Kap-20-Eq-57}{(57)} ein, so kommt:
\[
b^2\omega''(z) = -\omega(z) = -a^2\omega''(z),
\]
Gleichungen, die für reelle Werthe von $a$ und $b$ nur dann bestehen können, wenn $\omega(z)$ verschwindet.

Damit sind wir zu der Gruppe gelangt:
\hypertarget{lie-tg-III-de-Kap-20-Eq-58}{}
\begin{equation}\tag{58}
\boxed{\begin{gathered}
p,\; q,\; xp + yq + ar,\; yp - xq + br \\
(x^2 - y^2)p + 2xyq + 2(ax - by)r \\
2xyp + (y^2 - x^2)q + 2(bx + ay)r
\end{gathered}}\;.
\end{equation}
Hier dürfen natürlich $a$ und $b$ nicht beide verschwinden, weil sonst die Gruppe intransitiv wäre; ist daher $b = 0$, so können wir durch Einführung eines neuen $z$ stets erreichen, dass $a = 1$ wird, andrerseits können wir das $b$, wenn es nicht verschwindet, stets gleich 1 machen.

Bei der Gruppe (58) haben, wie man leicht findet, zwei Punkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ eine und nur eine Invariante, nämlich diese:
\[
z_1 + z_2 - a \mathbin{.} l \{(x_2 - x_1)^2 + (y_2 - y_1)^2\} + 2b\,\operatorname{arctg} \frac{y_2 - y_1}{x_2 - x_1}.
\]
Man könnte sich auch in der früheren Weise (vgl. z. B. \mbox{\hyperlink{lie-tg-III-de-S-419}{S.~419}}) leicht überzeugen, dass, sobald $a$ und $b$ nicht beide verschwinden, drei und mehr Punkte keine wesentliche Invariante haben; doch ziehen wir es vor, dies dadurch zu beweisen, dass wir die imaginäre Punkttransformation
\Folio{433}{Kapitel 20}{lie-III-later}{\PrintNumber{433}{433}}angeben, bei der die Gruppe (58) in die Gruppe [1], \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} übergeht, denn von der Gruppe [1] wissen wir schon, dass sie alle unsre Forderungen erfüllt.

Führen wir in die Gruppe (58) die neuen Veränderlichen:
\[
x_1 = x + iy,\quad y_1 = x - iy,\quad z_1 = z
\]
ein, so ergiebt sich die Gruppe:
\begin{gather*}
p_1 + q_1,\; i(p_1 - q_1),\; x_1 p_1 + y_1 q_1 + ar_1,\; i(y_1 q_1 - x_1 p_1) + br_1 \\
x_1^2 p_1 + y_1^2 q_1 + \{(a + ib)x_1 + (a - ib)y_1\}r_1 \\
i(y_1^2 q_1 - x_1^2 p_1) + i\{(a - ib)y_1 - (a + ib)x_1\}r_1.
\end{gather*}
Da nun $a + ib \neq 0$ ist, so können wir noch $\frac{2z_1}{a + ib}$ als neues $z_1$ einführen und bekommen so eine Gruppe, die genau die Form [1] hat. Die Gruppe (58) ist demnach mit der Gruppe [1] durch die imaginäre Transformation:
\[
x_1 = x + iy,\quad y_1 = x - iy,\quad z_1 = \frac{2z}{a + ib}
\]
ähnlich und zwar entspricht den Parametern $a$ und $b$ der Gruppe (58) der Werth:
\hypertarget{lie-tg-III-de-Kap-20-Eq-59}{}
\begin{equation}\tag{59}
c = \frac{a - ib}{a + ib}
\end{equation}
des Parameters $c$ der Gruppe [1].

Damit ist bewiesen, dass die reelle Gruppe (58) alle unsre Forderungen erfüllt, und es sind nunmehr überhaupt alle reellen Gruppen des $R_3$ gefunden, die das thun:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{37} \gesperrt{\textit{Ist eine reelle endliche continuirliche Gruppe des Raumes $x, y, z$ so beschaffen, dass ihr gegenüber zwei Punkte eine und nur eine Invariante haben und dass die Invarianten von mehr als zwei Punkten sich sämmtlich durch die von Punktepaaren ausdrücken lassen, so ist sie sechsgliedrig und durch eine reelle Punkttransformation des Raumes mit einer der nachstehenden Gruppen ähnlich:}}
\begin{gather*}
1 \quad \boxed{p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr} \\[4pt]
2 \quad \boxed{p,\; q,\; r,\; xq - yp,\; yr + zq,\; zp + xr} \\[4pt]
3 \quad \boxed{p + xU,\; q + yU,\; r + zU,\; xq - yp,\; yr - zq,\; zp - xr} \\[4pt]
4 \quad \boxed{p - xU,\; q - yU,\; r - zU,\; xq - yp,\; yr - zq,\; zp - xr} \\[4pt]
5 \quad \boxed{p - xU,\; q - yU,\; r + zU,\; xq - yp,\; yr + zq,\; zp + xr}
\end{gather*}
\Folio{434}{Kapitel 20}{lie-III-later}{\PrintNumber{434}{434}}
\begin{gather*}
6 \quad \boxed{\begin{gathered}
p,\; q,\; xp + yq + cr,\; yp - xq + r \\
(x^2 - y^2)p + 2xyq + 2(cx - y)r,\; 2xyp + (y^2 - x^2)q + 2(x + cy)r
\end{gathered}} \\[4pt]
7 \quad \boxed{\begin{gathered}
p,\; q,\; xp + yq + r,\; yp - xq \\
(x^2 - y^2)p + 2xyq + 2xr,\; 2xyp + (y^2 - x^2)q + 2yr
\end{gathered}} \\[4pt]
8 \quad \boxed{\begin{gathered}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \\[-2pt]
{\scriptstyle (c \neq 0)}
\end{gathered}} \\[4pt]
9 \quad \boxed{\begin{gathered}
p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq + cr \\
x^2 p + 2xyq + 2(y + cx)r
\end{gathered}} \\[4pt]
10 \quad \boxed{p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp} \\[4pt]
11 \quad \boxed{\begin{gathered}
p,\; q,\; r,\; xq + yr,\; 2xp + yq \\
x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{gathered}}\;.
\end{gather*}
\gesperrt{\textit{Der reelle Parameter $c$ ist hier jedesmal wesentlich und kann nicht fortgeschafft werden.}}

Um das Verständniss dieser Tabelle zu erleichtern, bemerken wir noch Folgendes:

Für $xp + yq + zr$ ist zur Abkürzung jedesmal $U$ geschrieben.

Die Gruppe 2 lässt den Kegelschnitt invariant, den der reelle Kegel: $x^2 + y^2 - z^2 = 0$ auf der unendlich fernen Ebene ausschneidet, sie entsteht aus der Gruppe 1 der Euklidischen Bewegungen, wenn man $iz$ als neues $z$ einführt.

Die Gruppe 4 lässt die reelle nichtgeradlinige Fläche zweiten Grades: $x^2 + y^2 + z^2 = 1$ invariant und die Gruppe 5 die reelle geradlinige Fläche: $x^2 + y^2 - z^2 = 1$. Diese Gruppen werden aus der Gruppe 3 der Fläche: $x^2 + y^2 + z^2 + 1 = 0$ erhalten, wenn man entweder $ix, iy, iz$ oder $ix, iy, z$ als neue Veränderliche einführt, die zugehörigen Invarianten zweier Punkte sind daher nach \mbox{\hyperlink{lie-tg-III-de-S-410}{S.~410}} f. ohne Weiteres angebbar.

Statt der Gruppe (58) stehen in unsrer Tabelle die beiden Gruppen 6 und 7, weil nach \mbox{\hyperlink{lie-tg-III-de-S-432}{S.~432}} stets einer von den Parametern $a$ und $b$ gleich 1 gemacht werden kann; doch ist zu beachten, dass man in der Gruppe 6 den Parameter $c$ auf solche Werthe beschränken darf, die $\geqq 0$ sind, denn zu den Parametern $+c$ und $-c$ gehören zwei gleichberechtigte Gruppen, wie man sich sofort überzeugt, wenn man $x$ und $y$ vertauscht und $z$ durch $-z$ ersetzt.

\Folio{435}{Kapitel 20}{lie-III-later}{\PrintNumber{435}{435}}
Die Gruppen $8 \ldots 11$ sind die Gruppen $[1] \ldots [4]$ auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}}; insbesondere sei noch erwähnt, dass man in der Gruppe 8 dem Parameter $c$ nur solche Werthe zu ertheilen braucht, dass $c^2 \leqq 1$ ist, denn bei der Transformation:
\[
x_1 = y, \; y_1 = x, \; z_1 = \frac{z}{c}
\]
geht die Gruppe 8 in eine von derselben Form über, deren Parameter den Werth $\frac{1}{c}$ besitzt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{90}

Mit ein paar Worten wollen wir noch auseinandersetzen, wie man das soeben für den dreifach ausgedehnten Raum erledigte Problem in der Ebene lösen kann.

Soll eine endliche continuirliche Gruppe der Ebene so beschaffen sein, dass zwei Punkte eine und nur eine Invariante haben und mehr als zwei Punkte keine wesentliche Invariante, so erkennt man zunächst wie in \mbox{\hyperlink{lie-tg-III-de-Par-85}{§~85}}, dass die Gruppe transitiv und dreigliedrig sein muss und dass sie keine zwei infinitesimalen Transformationen enthalten darf, die die Bahncurven gemein haben.

Umgekehrt ist klar, dass bei jeder dreigliedrigen transitiven Gruppe $G$ der Ebene zwei Punkte stets eine und nur eine Invariante haben. Wenn nun $G$ ausserdem noch keine zwei infinitesimalen Transformationen mit gemeinsamen Bahncurven enthält, so lässt sich zeigen, dass mehr als zwei Punkte keine wesentliche Invariante haben.

In der That, halten wir einen Punkt $P_1$ von allgemeiner Lage fest, so bleibt noch eine eingliedrige Untergruppe von $G$ übrig, bei der sich die andern Punkte der Ebene auf $\infty^1$ Curven bewegen, nämlich auf den zu $G$ gehörigen Pseudokreisen mit dem Mittelpunkte $P_1$. Gäbe es nun blos $\infty^1$ Pseudokreise, hingen also die Pseudokreise nicht von ihren Mittelpunkten ab, so würde die infinitesimale Transformation von $G$, die den Punkt $P_1$ invariant lässt, dieselben Bahncurven haben, wie die von ihr unabhängige infinitesimale Transformation, die irgend einen andern Punkt von allgemeiner Lage invariant lässt. Da das nicht sein darf, so können wir schliessen, dass es mindestens $\infty^2$ Pseudokreise giebt. Halten wir jetzt ausser dem Punkte $P_1$ noch einen zweiten Punkt $P_2$ von allgemeiner Lage fest, so schneiden sich die beiden Pseudokreise mit den Mittelpunkten $P_1$ und $P_2$, die durch einen dritten Punkt $P_3$ von allgemeiner Lage gehen, ausser in $P_3$ höchstens noch in isolirten Punkten; demnach bleibt, sobald $P_1$ und $P_2$ festgehalten sind, überhaupt jeder Punkt $P$ der Ebene in Ruhe und zwar wegen der beiden Invarianten, die zu den beiden \Folio{436}{Kapitel 20}{lie-III-later}{\PrintNumber{436}{436}}Punktepaaren $P_1, P$ und $P_2, P$ gehören. Hieraus folgt, dass unter den gemachten Voraussetzungen alle Invarianten von mehr als drei Punkten durch die von Punktepaaren ausgedrückt werden können (vgl. auch \mbox{\hyperlink{lie-tg-III-de-S-409}{S.~409}} f.).

Wenn wir daher alle Gruppen der Ebene suchen, die in Bezug auf die Invarianten mehrerer Punkte die bekannten Eigenschaften besitzen, und wenn wir zunächst auf die Realitätsverhältnisse keine Rücksicht nehmen, so brauchen wir blos unter den dreigliedrigen Gruppen, die auf \mbox{\hyperlink{lie-tg-III-de-S-57}{S.~57}} zusammengestellt sind, die aufzusuchen, die transitiv sind und bei denen zwei infinitesimale Transformationen niemals dieselben Bahncurven haben. Wir finden auf diese Weise nur die folgenden vier Gruppen:
\hypertarget{lie-tg-III-de-Kap-20-Eq-60}{}
\begin{equation}\tag{60}
\left\{\begin{gathered}
\boxed{\begin{array}{c} p,\; q,\; xp + cyq \\ {\scriptstyle (c \neq 0)} \end{array}} \\[4pt]
\boxed{p + x^2 p + xyq,\; q + xyp + y^2 q,\; yp - xq} \\[4pt]
\boxed{xq,\; xp - yq,\; yp} \\[4pt]
\boxed{p,\; q,\; xp + (x + y)q} \;.
\end{gathered}\right.
\end{equation}
Hier ist die Gruppe:
\[
p,\; xp + yq,\; x^2 p + (2xy + y^2)q
\]
durch die projective Gruppe des Kegelschnitts: $x^2 + y^2 + 1 = 0$ ersetzt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-70}{S.~70}}, 76 und 88). Ebenso ist die Gruppe: $p,\; 2xp + yq,\; x^2 p + xyq$ durch eine mit ihr ähnliche projective Gruppe ersetzt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-95}{S.~95}}).

Die Invarianten der beiden Punkte $x_1, y_1$ und $x_2, y_2$ den Gruppen (60) gegenüber lauten der Reihe nach:
\hypertarget{lie-tg-III-de-Kap-20-Eq-61}{}
\begin{equation}\tag{61}
\left\{\begin{gathered}
c\,l(x_2 - x_1)^2 - l(y_2 - y_1)^2, \quad \frac{(x_2 - x_1)^2 + (y_2 - y_1)^2 + (x_1 y_2 - x_2 y_1)^2}{(1 + x_1 x_2 + y_1 y_2)^2} \\[4pt]
x_1 y_2 - x_2 y_1, \quad (x_2 - x_1) e^{-\frac{y_2 - y_1}{x_2 - x_1}} .
\end{gathered}\right.
\end{equation}

Wünscht man alle reellen Gruppen der Ebene, die die verlangten Eigenschaften besitzen, so muss man zu den Gruppen (60) noch die beiden hinzufügen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-370}{S.~370}} ff. und 428):
\hypertarget{lie-tg-III-de-Kap-20-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\boxed{p,\; q,\; yp - xq + c(xp + yq)} \\[4pt]
\boxed{p - x^2 p - xyq,\; q - xyp - y^2 q,\; yp - xq} \;.
\end{gathered}\right.
\end{equation}
\Folio{437}{Kapitel 21}{lie-III-later}{\PrintNumber{437}{437}}Von diesen liefert die erste die Invariante\EDNote{fn63}{437}{*)}{Herr v. \gesperrt{Helmholtz} hat sich jedenfalls schon 1868 mit Untersuchungen beschäftigt, deren Ziel nach unsrer jetzigen Ausdrucksweise so bezeichnet werden kann: es sollen solche Gruppen der Ebene bestimmt werden, bei denen zwei Punkte eine und nur eine und mehr als zwei Punkte keine wesentliche Invariante haben. Er hat schon damals bemerkt, dass in der Ebene eine Schaar von Bewegungen denkbar ist, bei der zwei Punkte die Invariante (63) besitzen.}:
\hypertarget{lie-tg-III-de-Kap-20-Eq-63}{}
\begin{equation}\tag{63}
\{(x_2 - x_1)^2 + (y_2 - y_1)^2\} e^{2c \operatorname{arctg} \frac{y_2 - y_1}{x_2 - x_1}} ;
\end{equation}
die zweite entsteht aus der zweiten der Gruppen (60), wenn man $ix, iy$ an die Stelle von $x, y$ als neue Veränderliche einführt, die zu ihr gehörige Invariante kann daher sofort angegeben werden\EDNote{fn64}{437}{**)}{Die dreigliedrigen Gruppen der Ebene hatte \gesperrt{Lie} schon in der Zeit von 1874---76 bestimmt, wenn auch ohne alle Rechnungen bis ins Einzelne hinzuschreiben (Gött. Nachr. v. 1874; norwegisches Archiv 1878). Im Jahre 1884 gab er sodann eine detaillirte Aufzählung der verschiedenen Normalformen, auf die sich alle derartigen Gruppen bringen lassen. Später (1887) beschäftigte sich Herr \gesperrt{Poincaré} mit den Grundlagen der Geometrie der Ebene und berücksichtigte auch in seiner darauf bezüglichen Arbeit (Bull. de la Soc. Math. Bd. 15) die älteren gruppentheoretischen Untersuchungen von \gesperrt{Lie}, während er \gesperrt{Lies} Arbeit von 1884 und auch \gesperrt{Lies} erste Mittheilung über die Grundlagen der Geometrie (1886) nicht kannte, ja nicht einmal die \gesperrt{Helmholtz}sche Abhandlung aus dem Jahre 1868. Die interessanten Ergebnisse, zu denen Herr \gesperrt{Poincaré} gelangt, gehen eigentlich unmittelbar aus \gesperrt{Lies} älteren Untersuchungen hervor.}.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{21}{Kritik der Helmholtzschen Untersuchungen.}{Kapitel 21. Kritik der Helmholtzschen Untersuchungen.}

Herr v. \gesperrt{Helmholtz} hat in seiner schon auf \mbox{\hyperlink{lie-tg-III-de-S-396}{S.~396}} angeführten Arbeit eine Behandlung des \gesperrt{Riemann-Helmholtz}schen Problems gegeben, mit der wir uns hier näher beschäftigen wollen.

Wir beginnen damit, dass wir (in \mbox{\hyperlink{lie-tg-III-de-Par-91}{§~91}}) den Wortlaut der von ihm aufgestellten Axiome wiedergeben. Sodann (in \mbox{\hyperlink{lie-tg-III-de-Par-92}{§~92}} und 93) stellen wir fest, welche Fassung diese Axiome erhalten können, wenn man die Begriffe und die Ausdrucksweisen der Gruppentheorie heranzieht. In \mbox{\hyperlink{lie-tg-III-de-Par-94}{§~94}} liefern wir eine Kritik der Schlüsse, die Herr v. \gesperrt{Helmholtz} für den Fall des dreifach ausgedehnten Raumes aus seinen Axiomen zieht, und zeigen, dass er \textit{zu seinem Endergebniss gelangt, indem er stillschweigend eine Reihe Voraussetzungen macht, die sämmtlich unrichtig sind.}

Will man diesen sehr wesentlichen Mangel der \gesperrt{Helmholtz}schen
\Folio{438}{Kapitel 21}{lie-III-later}{\PrintNumber{438}{438}}Entwicklungen beseitigen, so bieten sich zwei verschiedene Wege dar: man kann entweder die Axiome des Herrn v. \gesperrt{Helmholtz} ganz bei Seite lassen und blos seine Rechnungen ins Auge fassen oder man kann, ohne seine Rechnungen zu berücksichtigen, von seinen Axiomen ausgehen.

Den ersten Weg schlagen wir in \mbox{\hyperlink{lie-tg-III-de-Par-95}{§~95}} ein, indem wir zeigen, \textit{welche Axiome aufgestellt werden müssen, damit man durch Rechnungen, die den \gesperrt{Helmholtz}schen ihren Grundgedanken nach verwandt sind, zum Ziele gelangt.}

In \mbox{\hyperlink{lie-tg-III-de-Par-96}{§~96}} verfolgen wir den zweiten Weg und setzen auseinander, welche Schlüsse die Gruppentheorie aus den \gesperrt{Helmholtz}schen Axiomen zu ziehen gestattet. Es ergiebt sich dabei, dass \textit{zwar diese Axiome, wenn man sie in einer nahe liegenden Weise deutet, ausreichen,} um die Euklidischen und die Nichteuklidischen Bewegungen des Raumes von drei Dimensionen zu charakterisiren, dass aber \textit{jedenfalls eins seiner Axiome, das Monodromieaxiom, überflüssig ist.}

Das hiermit gewonnene Ergebniss legt die Frage nahe, ob nicht auch andre Theile der \gesperrt{Helmholtz}schen Axiome entbehrt werden können. Die Antwort auf diese Frage wird in \mbox{\hyperlink{lie-tg-III-de-Kap-23}{Kapitel~23}} gegeben; es zeigt sich, dass \textit{auch seine übrigen Axiome überflüssige Bestandtheile enthalten.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{91}
\begin{center}
\gesperrt{Die Helmholtzschen Axiome.}
\end{center}

Herr v. \gesperrt{Helmholtz} legt seiner Untersuchung die folgenden Axiome, oder, wie er sie nennt, Hypothesen zu Grunde\EDNote{fn65}{438}{*)}{Gött. Nachr. 1868, S.~197 ff.}:

\begin{kleindruck}
„I. Der Raum von $n$ Dimensionen ist eine $n$-fach ausgedehnte Mannigfaltigkeit, das heisst, das bestimmte Einzelne in ihm, der Punct, ist bestimmbar durch Abmessung irgend welcher, continuirlich und unabhängig von einander veränderlicher Grössen (Coordinaten), deren Anzahl $n$ ist. Jede Bewegung eines Punctes ist daher begleitet von einer continuirlichen Aenderung mindestens einer der Coordinaten. Sollten Ausnahmen vorkommen, wo entweder die Aenderung discontinuirlich wird, oder trotz der Bewegung gar keine Aenderung sämmtlicher Coordinaten stattfindet, so sind diese Ausnahmen doch beschränkt auf gewisse durch eine oder mehrere Gleichungen begrenzte Orte (also Puncte, Linien, Flächen u. s. w.), die zunächst von der Untersuchung ausgeschlossen bleiben mögen.

„Zu bemerken ist, dass unter der Continuität der Aenderung bei der Bewegung nicht nur gemeint ist, dass alle zwischen den Endwerthen der sich ändernden Grössen liegenden Zwischenwerthe durchlaufen werden, sondern auch, dass Differentialquotienten existiren, das heisst, dass die Verhältnisse der zusammengehörigen Aenderungen der Coordinaten sich bei
\Folio{439}{Kapitel 21}{lie-III-later}{\PrintNumber{439}{439}}zunehmender Verringerung der Grösse dieser Aenderungen einem festen Verhältnisse nähern.

„II. Es wird die Existenz von beweglichen aber in sich festen Körpern, beziehlich Punctsystemen, vorausgesetzt, wie sie nöthig ist, um Vergleichung der Raumgrössen durch Congruenz vornehmen zu können. Da wir hier noch keine speciellen Messungsmethoden der Raumgrössen voraussetzen dürfen, so kann die Definition eines festen Körpers an dieser Stelle nur folgende sein: \gesperrt{Zwischen den $2n$ Coordinaten eines jeden Punctpaares, welches einem in sich festen Körper angehört, besteht eine von der Bewegung des letzteren unabhängige Gleichung, welche für alle congruenten Punctpaare die gleiche ist.}

„Congruent sind solche Punctpaare, welche gleichzeitig oder nach einander mit demselben Punctpaare des Raumes zusammenfallen können.

„III. \gesperrt{Es wird vollkommen freie Beweglichkeit der festen Körper vorausgesetzt}; das heisst, es wird vorausgesetzt, dass jeder Punct derselben an den Ort jedes andern continuirlich übergehen könne, so weit er nicht durch die Gleichungen, die zwischen ihm und den übrigen Puncten des festen Systems bestehen, zu dem er gehört, gebunden ist.

„Der erste Punct eines in sich festen Systems ist also absolut beweglich. Wenn er festgestellt ist, besteht für den zweiten Punct eine Gleichung, und eine seiner Coordinaten wird Function der $(n - 1)$ übrigen. Nachdem auch der zweite festgestellt ist, bestehen zwei Gleichungen für den Dritten u. s. w. Im Ganzen sind also $\frac{n(n + 1)}{1 \mathbin{.} 2}$ Grössen zur Bestimmung der Lage eines in sich festen Systems erforderlich.

„Aus dieser Annahme und der unter II aufgestellten folgt, \gesperrt{dass zwei in sich feste Punctsysteme $A$ und $B$, die in einer ersten Lage von $A$ zur Congruenz entsprechender Puncte gebracht werden konnten, auch in jeder andern Lage von $A$ zur Congruenz aller derselben Puncte, die vorher congruirten, müssen gebracht werden können.} Das heisst mit andern Worten, die Congruenz zweier Raumgebilde ist nicht von ihrer Lage abhängig, oder alle Theile des Raumes sind, wenn von ihrer Begrenzung abgesehen wird, unter einander congruent.

„IV. Endlich müssen wir dem Raume noch eine Eigenschaft beilegen, die der \gesperrt{Monodromie} der Functionen einer complexen Grösse analog ist, und die sich darin ausspricht, dass zwei congruente Körper auch noch congruent sind, nachdem der eine eine Umdrehung um irgend eine Rotationsaxe erlitten hat. \gesperrt{Drehung} ist analytisch dadurch charakterisirt, dass eine gewisse Anzahl von Puncten des bewegten Körpers während der Bewegung unveränderte Coordinaten behalten, \gesperrt{Umkehr} der Bewegung dadurch, dass früher durchlaufene continuirlich in einander übergehende Werthcomplexe der Coordinaten rückwärts durchlaufen werden. Wir können die betreffende Thatsache so aussprechen: \gesperrt{Wenn ein fester Körper sich um $n - 1$ seiner Puncte dreht, und diese so gewählt sind, dass seine Stellung nur noch von einer unabhängig Veränderlichen abhängt, so führt die Drehung ohne Umkehr schliesslich in die Anfangslage zurück, von der sie ausgegangen ist.}“
\end{kleindruck}

\Folio{440}{Kapitel 21}{lie-III-later}{\PrintNumber{440}{440}}
Die mitgetheilten Axiome des Herrn v. \gesperrt{Helmholtz} schreiben den Bewegungen des $n$-fach ausgedehnten Raumes gewisse Eigenschaften zu, und es handelt sich nun darum, alle möglichen Systeme von Bewegungen zu bestimmen, bei denen die angegebenen Eigenschaften vorkommen. Um auf dieses Problem unsre Gruppentheorie anwenden zu können, müssen wir vor allen Dingen zeigen, dass wir es überhaupt mit einem gruppentheoretischen Probleme zu thun haben. Das soll im nächsten Paragraphen geschehen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{92}
\begin{center}
\gesperrt{Folgerungen aus den Helmholtzschen Axiomen.}
\end{center}

Das \textit{erste} \gesperrt{Helmholtz}sche Axiom sagt blos aus, dass continuirliche Bewegungen möglich seien, und bestimmt, was überhaupt unter einer continuirlichen Bewegung verstanden werden soll.

Wenn wir eine Bewegung im $n$-fach ausgedehnten Raume betrachten, so denken wir uns am bequemsten zwei $n$-fach ausgedehnte Räume in einander liegend, von denen der eine fest, der andre beweglich ist; die besondre Beschaffenheit der betrachteten Bewegung bestimmt dann, in welcher Weise die einzelnen Punkte des beweglichen Raumes innerhalb des festen Raumes ihre Lage ändern. Nun verlangt das Axiom I, dass jede Bewegung von einer continuirlichen Aenderung der Coordinaten der bewegten Punkte begleitet sei. Denken wir uns daher irgend eine Bewegung, die zur Zeit $t = 0$ beginnt und während einer gewissen Zeit $t$ fortgesetzt wird, und nehmen wir an, dass ein beliebiger Punkt des beweglichen Raumes auf den festen Raum bezogen zur Zeit $t = 0$ die Coordinaten $x_1 \ldots x_n$ und zur Zeit $t$ die Coordinaten $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ habe, so wird unsre Bewegung durch Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-1}{}
\begin{equation}\tag{1}
\mathfrak{x}_\nu = F_\nu(x_1 \ldots x_n, \; t) \range{\nu = 1 \ldots n}
\end{equation}
dargestellt, die für $t = 0$ in die Gleichungen: $\mathfrak{x}_\nu = x_\nu$ übergehen; die $F_\nu$ sind dabei reelle Functionen ihrer Argumente.

Wir sehen hieraus, dass jede continuirliche Bewegung des $n$-fach ausgedehnten Raumes eine continuirliche Schaar von $\infty^1$ reellen Punkttransformationen dieses Raumes liefert und zwar eine Schaar, in der die identische Transformation enthalten ist.

Was die Beschaffenheit der Functionen $F_\nu$ anlangt, so ist zu bemerken, dass Herr v. \gesperrt{Helmholtz} jedenfalls die Existenz erster Differentialquotienten nach den $x$ und nach $t$ voraussetzt; das folgt schon aus dem Axiome I, obwohl es da nicht mit der \Folio{441}{Kapitel 21}{lie-III-later}{\PrintNumber{441}{441}}wünschenswerthen Bestimmtheit ausgesprochen ist, ganz zweifellos wird es aber, wenn man die Rechnungen auf S.~202---206 seiner Arbeit ins Auge fasst. Dort benutzt Herr v. Helmholtz übrigens auch die Existenz gewisser \textit{Differentialquotienten zweiter Ordnung}, er differentiirt nämlich zuerst nach den $x$ und dann nach den auftretenden Parametern, dem würde entsprechen, dass die Differentialquotienten der $F_\nu$ nach den $x$ ihrerseits nach $t$ differentiirbar wären.

Zu beachten ist ferner, dass Herr v. Helmholtz solche Stellen, an denen die Stetigkeit unterbrochen ist, von der Betrachtung ausschliesst. Wir können das schärfer ausdrücken, indem wir, wie es auch sonst gebräuchlich ist, festsetzen, dass man sich bei der ganzen Untersuchung auf einen begränzten Theil des Raumes beschränken soll, innerhalb dessen alle auftretenden Functionen und ihre ersten Differentialquotienten stetig sind; es ist das genau dieselbe Festsetzung, die auch wir von jeher bei allen allgemeinen Untersuchungen über continuirliche Gruppen getroffen haben.

In seinem \textit{zweiten} Axiome kennzeichnet Herr v. Helmholtz die Bewegungen des $n$-fach ausgedehnten Raumes näher, indem er angiebt, wie sich zwei beliebige Punkte des oben erwähnten beweglichen Raumes bei den verschiedenen Bewegungen zu einander verhalten. Natürlich beziehen sich die Forderungen des Axioms II und ebenso die der folgenden Axiome nur auf solche Punkte, die sich innerhalb jenes begränzten Theiles des $n$-fach ausgedehnten Raumes befinden und auch während der Bewegung darin bleiben.

Wir betrachten unsern beweglichen Raum in irgend einer Lage innerhalb des festen Raumes und fassen zwei beliebige Punkte des beweglichen Raumes ins Auge, die, auf den festen Raum bezogen, die Coordinaten: $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ haben; die Grössen: $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ besitzen dann bestimmte Zahlenwerthe, die wir uns aber ganz beliebig gewählt denken können. Ferner seien $x_1 \ldots x_n$, $y_1 \ldots y_n$ die Coordinaten der beiden besprochenen Punkte in irgend einer andern Lage des beweglichen Raumes. Das zweite Helmholtzsche Axiom verlangt dann, dass zwischen den Coordinaten $x_1 \ldots x_n$, $y_1 \ldots y_n$ eine von allen Bewegungen unabhängige Gleichung bestehe, also eine Gleichung, die auch in jeder neuen Lage unsers Punktepaares von den Coordinaten seiner beiden Punkte befriedigt wird. In dem Axiome wird überdies ausdrücklich hervorgehoben, dass zwischen den $2n$ Coordinaten eines \textit{jeden} Punktepaares, das einem in sich festen Körper angehört, eine solche Gleichung bestehen solle. Hierin liegt, dass die Gleichung zwischen $x_1 \ldots x_n$, $y_1 \ldots y_n$ stets eine wirkliche Gleichung
\Folio{442}{Kapitel 21}{lie-III-later}{\PrintNumber{442}{442}}sein soll, wie auch die Anfangslagen: $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ der beiden Punkte gewählt sein mögen.

In Axiom II wird nun weiter verlangt, dass die besprochene Gleichung für alle congruenten Punktepaare, also für alle Punktepaare, die durch Bewegungen in einander übergeführt werden können, dieselbe sei, sie hängt daher ausser von $x_1 \ldots x_n$, $y_1 \ldots y_n$ nur noch von den Coordinaten irgend eines beliebig wählbaren congruenten Punktepaares ab, also etwa von $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$, sie kann mithin auf die Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-2}{}
\begin{equation}\tag{2}
\Phi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_n^0,\; x_1 \ldots x_n,\; y_1 \ldots y_n) = 0
\end{equation}
gebracht werden. Insbesondere muss diese Gleichung noch erfüllt sein, wenn das Punktepaar $x_\nu$, $y_\nu$ mit dem Punktepaare $x_\nu^0$, $y_\nu^0$ zusammenfällt, da aber den Grössen $x_\nu^0$, $y_\nu^0$ alle beliebigen Zahlenwerthe ertheilt werden können und da infolgedessen zwischen: $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ allein keine Relation bestehen kann, so ergiebt sich, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} bei der Substitution:
\[
x_\nu = x_\nu^0,\quad y_\nu = y_\nu^0 \range{\nu = 1 \ldots n}
\]
in eine Identität übergehen muss. Hieraus folgt zugleich, dass (2) nicht von allen $2n$ Grössen $x_\nu^0$, $y_\nu^0$ frei sein kann.

Nunmehr denken wir uns das Punktepaar $x_\nu$, $y_\nu$ der continuirlichen Bewegung unterworfen, die durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-21-Eq-1}{(1)} dargestellt wird; es geht dabei in ein neues Punktepaar über, dessen Punkte in dem festen Raume die Coordinaten:
\hypertarget{lie-tg-III-de-Kap-21-Eq-3}{}
\begin{equation}\tag{3}
\left\{\begin{gathered}
\begin{aligned}
\mathfrak{x}_\nu &= F_\nu(x_1 \ldots x_n,\; t) \\
\mathfrak{y}_\nu &= F_\nu(y_1 \ldots y_n,\; t)
\end{aligned} \\
{\scriptstyle (\nu = 1 \ldots n)}
\end{gathered}\right.
\end{equation}
besitzen. Da dieses neue Punktepaar dieselbe Gleichung erfüllen muss wie das Punktepaar $x_\nu$, $y_\nu$, so ergiebt sich, dass die Gleichung:
\hypertarget{lie-tg-III-de-Kap-21-Eq-2p}{}
\begin{equation}\tag{2'}
\Phi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_n^0,\; \mathfrak{x} \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n) = 0
\end{equation}
besteht, welchen Werth auch $t$ haben mag. Machen wir in dieser Gleichung die Substitution (3), so bekommen wir eine Gleichung zwischen $x_1 \ldots x_n$, $y_1 \ldots y_n$ und $t$, die für alle Werthe von $t$ erfüllt sein muss. Erinnern wir uns daher, dass $x_1 \ldots x_n$, $y_1 \ldots y_n$ durch die Relation \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} verknüpft sind und dass diese Relation von allen Bewegungen unabhängig sein soll, so erkennen wir, dass die Gleichung $(2')$ bei der Substitution (3) in eine Gleichung übergehen muss, die mit \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} äquivalent ist. Wäre das nämlich nicht der Fall, ginge also $(2')$ bei der Substitution (3) nicht in eine Gleichung über, die eine Folge von \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} ist, so wäre die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} zwischen den \Folio{443}{Kapitel 21}{lie-III-later}{\PrintNumber{443}{443}}Coordinaten des bewegten Punktepaares offenbar nicht von der Bewegung unabhängig, sondern würde sich im Verlaufe der Bewegung ändern.

Da die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} nicht von allen $2n$ Grössen $x_\nu^0$, $y_\nu^0$ frei sein kann, dürfen wir sie uns nach einer dieser Grössen, etwa nach $y_n^0$ aufgelöst denken:
\hypertarget{lie-tg-III-de-Kap-21-Eq-4}{}
\begin{equation}\tag{4}
y_n^0 = \varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; x_1 \ldots x_n,\; y_1 \ldots y_n).
\end{equation}
Aus dem vorhin Gesagten ergiebt sich nunmehr, dass die Gleichung:
\hypertarget{lie-tg-III-de-Kap-21-Eq-4p}{}
\begin{equation}\tag{4'}
y_n^0 = \varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; \mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n)
\end{equation}
bei der Substitution (3) in \hyperlink{lie-tg-III-de-Kap-21-Eq-4}{(4)} übergeht, und da wir den Grössen $x_\nu^0$, $y_\nu^0$ alle beliebigen Zahlenwerthe ertheilen können, muss das gelten, welche Werthe auch die $x_\nu^0$, $y_\nu^0$ haben mögen, das heisst die Gleichung:
\hypertarget{lie-tg-III-de-Kap-21-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{aligned}
&\phantom{=}\;\varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; \mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n) = \\
&= \varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; x_1 \ldots x_n,\; y_1 \ldots y_n)
\end{aligned}\right.
\end{equation}
muss sich bei der Substitution (3) in eine Identität verwandeln.

Alles das bleibt auch dann noch richtig, wenn wir den Grössen: $x_1^0 \ldots x_n^0$, $y_1^0 \allowbreak{}\ldots y_{n-1}^0$ bestimmte Zahlenwerthe: $\alpha_1 \allowbreak{}\ldots \alpha_n$, $\beta_1 \allowbreak{}\ldots \beta_{n-1}$ ertheilen; setzen wir daher:
\[
\varphi(\alpha_1 \ldots \alpha_n,\; \beta_1 \ldots \beta_{n-1},\; x_1 \ldots x_n,\; y_1 \ldots y_n) = \Omega(x_1 \ldots x_n,\; y_1 \ldots y_n),
\]
so erhalten wir aus \hyperlink{lie-tg-III-de-Kap-21-Eq-5}{(5)} die Gleichung:
\hypertarget{lie-tg-III-de-Kap-21-Eq-6}{}
\begin{equation}\tag{6}
\Omega(\mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n) = \Omega(x_1 \ldots x_n,\; y_1 \ldots y_n),
\end{equation}
die ebenfalls bei der Substitution (3) in eine Identität übergeht. Wir finden also, dass die beiden Punkte $x_1 \ldots x_n$, $y_1 \ldots y_n$ den $\infty^1$ Transformationen \hyperlink{lie-tg-III-de-Kap-21-Eq-1}{(1)} gegenüber die Invariante: $\Omega(x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n)$ besitzen. Zugleich ergiebt sich, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-2}{(2)} oder die mit ihr äquivalente Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-4}{(4)} auf die Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-7}{}
\begin{equation}\tag{7}
\Omega(x_1 \ldots x_n,\; y_1 \ldots y_n) = \Omega(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_n^0)
\end{equation}
gebracht werden kann.

Die Gleichungen \hyperlink{lie-tg-III-de-Kap-21-Eq-1}{(1)} stellten eine beliebige unter den continuirlichen Bewegungen dar, die in dem $n$-fach ausgedehnten Raume als möglich angenommen wurden; die eben durchgeführten Betrachtungen zeigen daher, dass die Function $\Omega(x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n)$ der Coordinaten des Punktepaares $x_1 \ldots x_n$, $y_1 \ldots y_n$ bei allen Bewegungen, deren dieses Punktepaar fähig ist, ihren Zahlenwerth beibehält, dass also bei Zugrundelegung des zweiten Helmholtzschen Axioms jedes Punktepaar des früher erwähnten beweglichen Raumes allen Bewegungen gegenüber eine \textit{Invariante} besitzt. Mit andern Worten:

\Folio{444}{Kapitel 21}{lie-III-later}{\PrintNumber{444}{444}}
\textit{Ist:}
\begin{equation}\tag{1}
\mathfrak{x}_\nu = F_\nu(x_1 \ldots x_n,\; t) \range{\nu = 1 \ldots n}
\end{equation}
\textit{die Schaar von $\infty^1$ Transformationen, die durch eine beliebige continuirliche Bewegung des $n$-fach ausgedehnten Raumes bestimmt wird, so besitzen zwei Punkte: $x_1 \ldots x_n$, $y_1 \ldots y_n$ der Schaar} (1) \textit{gegenüber stets eine Invariante:}
\[
\Omega(x_1 \ldots x,\; y_1 \ldots y_n)
\]
\textit{und zwar haben die beiden Punkte diese Invariante gegenüber jeder Schaar von $\infty^1$ Transformationen, die durch eine der als möglich angenommenen continuirlichen Bewegungen des Raumes bestimmt wird.}

Doch muss hervorgehoben werden, dass die Existenz einer solchen Invariante blos eine Folge des zweiten Helmholtzschen Axioms ist, \textit{dass dagegen die Forderung, es solle eine solche Invariante existiren, dieses Axiom nicht vollständig ersetzt.}

In der That, das zweite Axiom verlangt, wie wir oben sahen, dass zwischen den Coordinaten je zweier von einander verschiedener Punkte unsers beweglichen Raumes eine von der Bewegung unabhängige Gleichung bestehe und zwar eine wirkliche Gleichung, also eine, die nicht für einzelne Punktepaare bedeutungslos wird. Haben nun zwei Punkte: $x_1 \ldots x_n$ und $y_1 \ldots y_n$ des beweglichen Raumes allen Bewegungen gegenüber die Invariante: $\Omega(x, y)$, so folgt daraus allerdings im Allgemeinen, dass zwischen ihren $2n$ Coordinaten eine von allen Bewegungen unabhängige Gleichung besteht, nämlich die Gleichung:
\begin{equation}\tag{7}
\Omega(x_1 \ldots x_n;\; y_1 \ldots y_n) = \Omega(x_1^0 \ldots x_n^0;\; y_1^0 \ldots y_n^0),
\end{equation}
in der die beiden von einander verschiedenen Werthsysteme: $x_1^0 \ldots x_n^0$ und: $y_1^0 \ldots y_n^0$ die Coordinaten des Punktepaares: $x_1 \ldots x_n$, $y_1 \ldots y_n$ bei irgend einer bestimmten Lage des beweglichen Raumes bezeichnen; in besondern Fällen kann es jedoch vorkommen, dass (7) keine wirkliche Gleichung zwischen $x_1 \ldots x_n$, $y_1 \ldots y_n$ darstellt, zum Beispiel dann, wenn die rechte Seite von \hyperlink{lie-tg-III-de-Kap-21-Eq-7}{(7)} für gewisse Werthsysteme: $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ die Form: Null durch Null annimmt.

Hieraus folgt, dass wir, um den Inhalt des zweiten Helmholtzschen Axioms vollständig zu erschöpfen, uns nicht begnügen dürfen, für jedes Punktepaar die Existenz einer Invariante zu verlangen, sondern dass wir noch eine zweite Forderung hinzufügen müssen, die etwa so ausgedrückt werden kann:

\textit{Die Invariante $\Omega(x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n)$ des Punktepaares: $x_1 \ldots x_n$, $y_1 \ldots y_n$ muss so beschaffen sein, dass die Gleichung} (7) \textit{stets eine wirkliche Gleichung zwischen $x_1 \ldots x_n$ und $y_1 \ldots y_n$ ist, welche zwei von \Folio{445}{Kapitel 21}{lie-III-later}{\PrintNumber{445}{445}}einander verschiedenen Werthsysteme man auch für $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ einsetzen mag.}

Selbstverständlich braucht diese Forderung nur für alle Werthsysteme: $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ erfüllt zu sein, die dem früher erwähnten begränzten Bereiche des $n$-fach ausgedehnten Raumes angehören.

Bevor wir zur Betrachtung des dritten Helmholtzschen Axioms übergehen, wollen wir erst gewisse Folgerungen erwähnen, die sich aus der Existenz der Invariante $\Omega(x, y)$ ziehen lassen.

Die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-21-Eq-8}{}
\begin{equation}\tag{8}
x_\nu' = F_\nu(x_1 \ldots x_n;\; t) \range{\nu = 1 \ldots n}
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-21-Eq-9}{}
\begin{equation}\tag{9}
x_\nu'' = \Phi_\nu(x_1' \ldots x_n';\; \tau) \range{\nu = 1 \ldots n}
\end{equation}
mögen irgend zwei continuirliche Bewegungen des $n$-fach ausgedehnten Raumes darstellen. Denken wir uns zuerst die Bewegung (8) während der Zeit $t$ ausgeführt und dann die Bewegung (9) während der Zeit $\tau$, so wird der Punkt: $x_1 \ldots x_n$ schliesslich in die Lage: $x_1'' \ldots x_n''$ kommen, die durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-21-Eq-10}{}
\begin{equation}\tag{10}
x_\nu'' = \Phi_\nu(F_1(x, t) \ldots F_n(x, t);\; \tau) \range{\nu = 1 \ldots n}
\end{equation}
bestimmt ist. Da nun die Gleichungen \hyperlink{lie-tg-III-de-Kap-21-Eq-10}{(10)} offenbar eine Transformation darstellen, so ergiebt sich, dass wir durch Ausführung zweier continuirlicher Bewegungen nach einander stets eine gewisse Transformation des Raumes erhalten. Dasselbe gilt natürlich von der Ausführung beliebig vieler derartiger Bewegungen nach einander.

Erinnern wir uns jetzt, dass die beiden Punkte: $x_1 \ldots x_n$, $y_1 \ldots y_n$ sowohl der Transformation \hyperlink{lie-tg-III-de-Kap-21-Eq-8}{(8)} als der Transformation \hyperlink{lie-tg-III-de-Kap-21-Eq-9}{(9)} gegenüber die Invariante $\Omega(x, y)$ haben, so sehen wir sofort, dass sie diese Invariante auch jeder Transformation \hyperlink{lie-tg-III-de-Kap-21-Eq-10}{(10)} gegenüber besitzen und überhaupt jeder Transformation gegenüber, die durch Ausführung mehrerer continuirlicher Bewegungen nach einander erhalten wird. Also:

\textit{Führt man eine continuirliche Bewegung aus oder mehrere solche Bewegungen nach einander, so erhält man stets eine Transformation, bei der zwei beliebige Punkte: $x_\nu$ und $y_\nu$ die Invariante $\Omega(x, y)$ haben.}

Durch die als möglich angenommenen continuirlichen Bewegungen ist demnach eine gewisse Schaar von Transformationen des Raumes bestimmt, der gegenüber zwei Punkte $x_\nu$ und $y_\nu$ die Invariante $\Omega(x, y)$ haben. Von welcher besonderen Beschaffenheit diese Schaar ist, das können wir vorläufig noch nicht sagen, darüber giebt erst das dritte Helmholtzsche Axiom Auskunft. Lässt sich doch aus dem \Folio{446}{Kapitel 21}{lie-III-later}{\PrintNumber{446}{446}}Wortlaute des zweiten Axioms noch nicht einmal schliessen, ob zwei Punkte \textit{nur} eine Invariante haben sollen.

Das \textit{dritte} Axiom des Herrn v. Helmholtz (s. \mbox{\hyperlink{lie-tg-III-de-S-439}{S.~439}}, Z. 14---24 v. o.) besteht aus zwei Theilen.

Der erste Theil (Z. 14---18) kann mit Berücksichtigung des früher Gesagten so gefasst werden: Jeder Punkt des beweglichen Raumes soll continuirlich an den Ort jedes andern Punktes dieses Raumes übergehen können, soweit er nicht dadurch gebunden ist, dass die Invarianten aller Punktepaare des beweglichen Raumes, denen er angehört, während der Bewegung ihre Zahlenwerthe behalten müssen.

Hierin liegt, dass jede Invariante, die ein beliebiges Punktsystem: $P_1, P_2, P_3 \ldots$ allen Bewegungen gegenüber besitzt, sich durch die Invarianten der in dem Systeme enthaltenen Punktepaare ausdrücken lassen muss. Ist nämlich $J$ irgend eine Invariante, die das Punktsystem: $P_1,\allowbreak{} P_2,\allowbreak{} P_3,\allowbreak{} \ldots$ gegenüber allen Bewegungen hat, so behält die Function $J$ bei allen Bewegungen ihren Zahlenwerth. Liesse sich nun $J$ nicht durch die Invarianten der Punktepaare: $P_1,\allowbreak{} P_2;\; P_1,\allowbreak{} P_3;\; P_2,\allowbreak{} P_3;\; \ldots$ ausdrücken, so wäre die Beweglichkeit des Punktsystems: $P_1, P_2, P_3 \ldots$ nicht blos dadurch beschränkt, dass die Invarianten jener Punktepaare während der Bewegung ihre Zahlenwerthe behalten müssen, sondern auch durch die davon unabhängige Bedingung, dass $J$ stets seinen Zahlenwerth behalten muss; das aber widerspräche dem oben aufgestellten Axiome.

Aus dem ersten Theile des dritten Helmholtzschen Axioms folgt demnach, dass ein Punkt allen Bewegungen gegenüber gar keine Invariante hat und dass drei oder mehr Punkte gegenüber allen Bewegungen nur solche Invarianten haben, die sich durch die Invarianten der unter ihnen enthaltenen Punktepaare ausdrücken, mit andern Worten: \textit{ein einzelner Punkt hat überhaupt keine Invariante, zwei Punkte haben allen möglichen Bewegungen gegenüber jedenfalls eine Invariante, drei oder mehr Punkte dagegen haben keine} wesentliche \textit{Invariante.} Da wir jedoch noch nicht wissen, ob diese Eigenschaft der Bewegungen die in jenem ersten Theile aufgestellten Forderungen vollständig ersetzt, so müssen wir nach wie vor die Forderung hinzufügen, \textit{dass jeder Punkt $P$ des beweglichen Raumes in seiner Bewegung nur durch die Invarianten beschränkt sei, die er mit den andern Punkten des beweglichen Raumes hat.}

Es bleibt jetzt noch der zweite Theil des dritten Helmholtzschen Axioms zu besprechen (s. \mbox{\hyperlink{lie-tg-III-de-S-439}{S.~439}}, Z. 19---24 v. o.).

Der zweite Theil des Axioms III scheint auf den ersten Blick blos
\Folio{447}{Kapitel 21}{lie-III-later}{\PrintNumber{447}{447}}Folgerungen aus dem ersten Theile zu enthalten, und auch Herr v. \gesperrt{Helmholtz} hat ihn offenbar so gemeint. Es verhält sich jedoch anders. Zwar die Zeilen 19---22 sprechen nur Thatsachen aus, die eine unmittelbare Folge der früher gemachten Voraussetzungen sind, insbesondere sind die Worte: „Der erste Punct \ldots{} beweglich“ nur ein andrer Ausdruck dafür, dass ein einzelner Punkt keine Invariante besitzt. Aber in den Zeilen 23 und 24 steckt eine neue Voraussetzung, die aus den früheren nicht folgt.

Herr v. \gesperrt{Helmholtz} denkt sich nämlich eine Anzahl, etwa $m$ Punkte: $P_1, P_2 \ldots P_m$ des beweglichen Raumes festgehalten. Nach Axiom II bestehen dann für die Coordinaten jedes andern Punktes $P$ des beweglichen Raumes gewisse Gleichungen, die aussagen, dass die Invarianten der $m$ Punktepaare: $P,\allowbreak{} P_1;\; P,\allowbreak{} P_2;\; \ldots;\; P,\allowbreak{} P_m$ während aller noch möglichen Bewegungen ihre Zahlenwerthe behalten. Ueber die Zahl und die Beschaffenheit dieser Gleichungen sagen aber die früheren Voraussetzungen nichts aus, darüber geben erst gewisse Annahmen Aufschluss, die in den Zeilen 23 und 24 stillschweigend gemacht werden.

Herr v. \gesperrt{Helmholtz} verlangt da, so können wir es ausdrücken, Folgendes: Wenn die $m$ Punkte: $P_1, P_2, \ldots P_m$ festgehalten werden, so sollen zwischen den $n$ Coordinaten jedes andern Punktes $P$ gerade $m$ und nicht mehr Gleichungen bestehen und \textit{diese Gleichungen sollen im Allgemeinen von einander unabhängig} sein, das heisst, sie sollen so lange von einander unabhängig sein, als $P_1 \ldots P_m$ Punkte von allgemeiner gegenseitiger Lage sind\EDNote{fn66}{447}{*)}{So müssen die Worte auf \mbox{\hyperlink{lie-tg-III-de-S-439}{S.~439}}, Z. 20---24 v. o. verstanden werden. Herr v. \gesperrt{Helmholtz} sagt zwar auch hier nicht ausdrücklich, dass, wenn der erste Punkt eines in sich festen Systems festgehalten wird, für jeden andern Punkt eine und nur eine Gleichung bestehen soll; da er aber hinzufügt: „eine seiner Coordinaten wird eine Function der übrigen“, so ist klar, dass er das Bestehen zweier Gleichungen für den zweiten ausschliesst. Ebenso geht aus allem deutlich hervor, dass nach Festhaltung von $m$ Punkten für jeden andern Punkt gerade $m$ im Allgemeinen von einander unabhängige Gleichungen bestehen sollen.}.

Hieraus folgt zunächst, dass nach Festhaltung eines Punktes $P_1$ für jeden andern Punkt $P$ eine und nur eine Gleichung besteht; da nun ein einzelner Punkt keine Invariante haben sollte, so ergiebt sich, \textit{dass zwei Punkte eine und nur eine Invariante haben.}

Ferner zeigen die \gesperrt{Helmholtz}schen Forderungen, dass nach Festhaltung von $m$ Punkten: $P_1 \ldots P_m$ von allgemeiner gegenseitiger Lage immer noch continuirliche Bewegung möglich ist, sobald $m$ einen der Werthe $1, 2, \ldots n - 1$ hat, dass dagegen im Falle $m = n$ keine continuirliche Bewegung mehr möglich ist, dass vielmehr nach Festhaltung von $n$ derartigen Punkten überhaupt alle Punkte des Raumes in
\Folio{448}{Kapitel 21}{lie-III-later}{\PrintNumber{448}{448}}Ruhe bleiben. Werden nämlich die $m$ Punkte: $P_1 \ldots P_m$ festgehalten, so bestehen zwischen den $n$ Coordinaten jedes andern Punktes $P$ von allgemeiner Lage $m$ von einander unabhängige Gleichungen. Da das nach dem Früheren die einzigen Bedingungen sind, denen die Beweglichkeit von $P$ unter den gemachten Vorausssetzungen unterworfen ist, so kann $P$ noch durch continuirliche Bewegung in jeden andern Punkt $P'$ übergehen, dessen Coordinaten jene $m$ Gleichungen erfüllen und der mit $P$ durch eine continuirliche Reihe von solchen Punkten verbunden ist. Hat daher $m$ insbesondere den Werth $n$, so kann $P$ keine continuirliche Bewegung mehr ausführen, sondern muss in Ruhe bleiben.

Wir sahen oben, dass man durch Ausführung beliebig vieler continuirlicher Bewegungen nach einander stets eine ganz bestimmte Punkttransformation des $R_n$ erhält. Wir können jetzt genaueren Aufschluss über die Schaar der so entstehenden Transformationen geben.

Wir betrachten unsern beweglichen Raum in irgend einer Lage innerhalb des festen Raumes. $P_1 \ldots P_n$ seien $n$ Punkte von allgemeiner gegenseitiger Lage im beweglichen Raume und $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ die Punkte des festen Raumes, mit denen sie gerade zusammenfallen. Ist dann $P$ irgend ein andrer Punkt des beweglichen Raumes, so hat auch der innerhalb des festen Raumes eine ganz bestimmte Lage $\mathfrak{P}$, denn es giebt ja keine continuirliche Bewegung, bei der $P_1 \ldots P_n$ sämmtlich ihre Lagen: $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ behalten.

Jetzt denken wir uns den beweglichen Raum beliebig vielen continuirlichen Bewegungen unterworfen. Wir werden sehen, dass die allgemeinste Punkttransformation des $R_n$, die wir auf diese Weise erhalten, nur von einer endlichen Anzahl von willkürlichen Parametern abhängt.

In der That, durch continuirliche Bewegung können wir zunächst den Punkt $P_1$ aus der Lage $\mathfrak{P}_1$ in jeden andern Punkt $\mathfrak{P}_1'$ überführen, die allgemeinste Lage von $\mathfrak{P}_1'$ hängt also von $n$ willkürlichen Parametern ab. Ist $\mathfrak{P}_1'$ fest gewählt, so kann $P_2$ noch in jeden Punkt $\mathfrak{P}_2'$ übergehen, der einer gewissen Gleichung genügt, $\mathfrak{P}_2'$ hängt also, wenn $\mathfrak{P}_1'$ gewählt ist, noch von $n - 1$ Parametern ab u. s. w. Kurz, durch continuirliche Bewegungen können wir erreichen, dass $P_1 \ldots P_n$ die neuen Lagen $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ erhalten, wo das Punktsystem: $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ von:
\[
n + (n - 1) + (n - 2) + \cdots + 1 = \frac{n(n + 1)}{1 \mathbin{.} 2}
\]
Parametern abhängt. Damit sind aber auch alle Möglichkeiten erschöpft, sobald nämlich $P_1 \ldots P_n$ die neuen Lagen: $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ erhalten, bekommt
\Folio{449}{Kapitel 21}{lie-III-later}{\PrintNumber{449}{449}}zugleich jeder andre Punkt $P$ des beweglichen Raumes die ganz bestimmte neue Lage $\mathfrak{P}'$, denn es giebt ja keine continuirliche Bewegung, bei der $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ sämmtlich in Ruhe bleiben.

Hierin liegt, dass durch den Uebergang des Punktsystems $P_1 \ldots P_n$ aus der Anfangslage: $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ in die neue Lage: $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ eine ganz bestimmte Punkttransformation definirt ist; wie man auch durch eine Reihe von auf einander folgenden continuirlichen Bewegungen diesen Uebergang bewirken mag, man erhält durch die Ausführung dieser Bewegungen nach einander stets dieselbe Punkttransformation. Da man nun bei der Wahl des Punktsystems $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ gerade $\frac{1}{2} n(n + 1)$ willkürliche Parameter zur Verfügung hat, wenn man sich das Punktsystem $P_1 \ldots P_n$ auf alle möglichen Weisen bewegt denkt, so ergiebt sich, dass der Inbegriff aller Punkttransformationen, die durch beliebig viele continuirliche Bewegungen des beweglichen Raumes von einer bestimmten Anfangslage aus erhalten werden, eine Schaar mit gerade $\frac{1}{2} n(n + 1)$ wesentlichen Parametern bildet.

Wir bemerken nun weiter, dass diese Schaar von Punkttransformationen von der gewählten Anfangslage des beweglichen Raumes unabhängig ist; denn wie man auch die Anfangslage wählen mag, es giebt stets $n$ Punkte $\overline{P}_1 \allowbreak{}\ldots \overline{P}_n$ des beweglichen Raumes, die mit den Punkten: $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ des festen Raumes zusammenfallen. \textit{Hierin liegt, dass die eben definirte Schaar von Punkttransformationen eine} \textbf{Gruppe} \textit{bildet.} Bringen wir nämlich den beweglichen Raum durch irgend eine Transformation unsrer Schaar aus der Lage $R$ in die Lage $R'$ und dann durch eine andre Transformation unsrer Schaar aus der Lage $R'$ in die Lage $R''$, so giebt es stets eine ganz bestimmte der Schaar angehörige Transformation, bei der $R$ in $R''$ übergeht.

Die hiermit gefundene Gruppe ist sicher transitiv, denn sie kann jeden Punkt des Raumes in jeden andern überführen. Ferner ist leicht einzusehen, dass ihre Transformationen sich paarweise als invers zusammenordnen. Ist nämlich $S$ die Transformation unsrer Gruppe, die $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ in $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ überführt, so ist es stets möglich, durch eine Anzahl von continuirlichen Bewegungen zu erreichen, dass die Punkte des beweglichen Raumes, die in irgend einer Lage dieses Raumes mit $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ zusammenfallen, schliesslich in die Lagen: $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ gelangen. Demnach gehört mit $S$ stets zugleich auch $S^{-1}$ unsrer Gruppe an.

Endlich lässt sich auch beweisen, dass unsre Gruppe, die wir kurz $g$ nennen wollen, continuirlich ist. Wäre sie es nämlich nicht, so bestände sie nach Abschn. I, Kap. 18 aus einer Reihe von getrennten continuirlichen Schaaren, deren jede $\frac{1}{2} n(n + 1)$ Parameter enthielte und unter diesen Schaaren gäbe es eine continuirliche, die eine
\Folio{450}{Kapitel 21}{lie-III-later}{\PrintNumber{450}{450}}$\frac{1}{2} n(n + 1)$-gliedrige Gruppe $\mathfrak{g}$ mit paarweise inversen Transformationen bildete. Diese Gruppe $\mathfrak{g}$ wäre die einzige unter den betreffenden continuirlichen Schaaren, der die identische Transformation angehörte. Nun aber enthält jede continuirliche Schaar von $\infty^1$ Transformationen, die durch eine continuirliche Bewegung bestimmt wird, die identische Transformation (s. \mbox{\hyperlink{lie-tg-III-de-S-440}{S.~440}}) und gehört also der Gruppe $\mathfrak{g}$ an; demnach umfasst $\mathfrak{g}$ auch alle Transformationen, die durch Ausführung beliebig vieler continuirlicher Bewegungen nach einander entstehen. Hieraus folgt, dass $g$ in $\mathfrak{g}$ enthalten ist und da $\mathfrak{g}$ eine Untergruppe von $g$ war, so können wir schliessen, dass $g$ mit $\mathfrak{g}$ zusammenfällt, das heisst, dass $g$ wirklich continuirlich ist.

Unter den von Herrn v. \gesperrt{Helmholtz} gemachten Voraussetzungen gilt demnach Folgendes:

\textit{Wenn man die als möglich angenommenen continuirlichen Bewegungen des Raumes in beliebiger Anzahl nach einander ausführt, so erhält man eine endliche continuirliche transitive Gruppe $g$ von reellen Transformationen, die gerade $\frac{1}{2} n(n + 1)$ Parameter enthält und deren Transformationen paarweise zu einander invers sind.}

Es versteht sich von selbst, dass bei dieser Gruppe zwei Punkte eine und nur eine Invariante haben und $s > 2$ Punkte keine wesentliche Invariante. Hätten nämlich zum Beispiel zwei Punkte der Gruppe gegenüber mehr als eine Invariante, so hätten sie diese Invarianten offenbar auch bei allen continuirlichen Bewegungen, während sie doch denen gegenüber nur eine Invariante haben sollten.

Durch das Vorstehende ist bewiesen, dass wir es mit einer endlichen continuirlichen Gruppe zu thun haben und dass bei dieser Gruppe zwei Punkte eine und nur eine Invariante haben, $s > 2$ Punkte aber keine wesentliche Invariante. Gruppen dieser Art haben wir aber in \mbox{\hyperlink{lie-tg-III-de-Kap-20}{Kapitel~20}} behandelt und obwohl wir uns damals auf den Raum von drei Dimensionen beschränkten, so lässt sich doch wenigstens ein Theil der dort gegebenen Entwicklungen unmittelbar auf den Fall des $n$-fach ausgedehnten Raumes übertragen, es sind das die Entwicklungen der SS. 399---404. Wir erkennen daraus, dass jede Gruppe von der soeben definirten Beschaffenheit die folgenden Eigenschaften besitzt: wird ein Punkt von allgemeiner Lage festgehalten, so kann jeder andre Punkt von allgemeiner Lage noch $\infty^{n-1}$ verschiedene Lagen annehmen, hält man zwei Punkte von allgemeiner gegenseitiger Lage fest, so kann jeder dritte Punkt von allgemeiner Lage noch $\infty^{n-2}$ verschiedene Lagen annehmen u. s. w., kurz, wir finden, dass die Endlichkeit der Gruppe und die über die Invarianten zweier und
\Folio{451}{Kapitel 21}{lie-III-later}{\PrintNumber{451}{451}}mehrerer Punkte gemachten Annahmen die auf \mbox{\hyperlink{lie-tg-III-de-S-447}{S.~447}} angegebenen Forderungen des Herrn v. \gesperrt{Helmholtz} nach sich ziehen, die Forderungen nämlich, es solle nach Festhaltung eines Punktes für jeden andern eine und nur eine Gleichung bestehen u. s. w. Wir brauchen daher diese Forderungen nicht mehr besonders aufzuführen.

Schliesslich mag noch erwähnt werden, dass die endliche continuirliche Gruppe $g$, die durch die continuirlichen Bewegungen des Raumes bestimmt wird, noch zu einer andern Gruppe in einer einfachen Beziehung steht. Wir meinen die Gruppe $g'$ aller Punkttransformationen, denen gegenüber zwei beliebige Punkte $x_\nu, y_\nu$ die Invariante $\Omega(x, y)$ haben.

Dass es eine solche Gruppe $g'$ giebt, ist von vornherein klar, denn wie wir auch die Function $\Omega(x, y)$ wählen mögen, es giebt immer Transformationen, denen gegenüber zwei Punkte die Invariante $\Omega(x, y)$ haben, und der Inbegriff dieser Transformationen bildet auch immer eine gewisse Gruppe $g'$, die allerdings unter Umständen auf die identische Transformation zusammenschrumpfen kann.

In unserm Falle ist nun leicht zu sehen, dass die allgemeinste Transformation von $g'$ gerade $\frac{1}{2} n(n + 1)$ willkürliche Parameter enthält, es folgt das ohne Weiteres aus den besonderen Eigenschaften, die die Invariante $\Omega(x, y)$ unter den hier gemachten Voraussetzungen hat. Demnach ist klar, dass $g$ die grösste continuirliche in $g'$ enthaltene Gruppe ist; sollte $g'$ selbst continuirlich sein, so würde es natürlich mit $g$ zusammenfallen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{93}

\begin{center}\gesperrt{Gruppentheoretische Formulirung der Helmholtzschen Axiome.}\end{center}

Wir werden jetzt die Ergebnisse des vorigen Paragraphen zusammenfassen. Dabei wollen wir jedoch, um uns bequemer ausdrücken zu können, die auf \mbox{\hyperlink{lie-tg-III-de-S-449}{S.~449}} f. definirte Gruppe $g$ kurz als \textit{eine Gruppe von Bewegungen des $R_n$} bezeichnen. Wir nennen dementsprechend jede Transformation dieser Gruppe kurz eine Bewegung, so dass wir also unter einer Bewegung stets die Transformation verstehen, die den beweglichen Raum aus einer Lage in eine andre überführt. Was wir bisher continuirliche Bewegung nannten, ist dann einfach eine continuirliche Schaar von $\infty^1$ Bewegungen, in der die identische Transformation enthalten ist.

Diese Ausdrucksweise entspricht offenbar der jetzt allgemein \Folio{452}{Kapitel 21}{lie-III-later}{\PrintNumber{452}{452}}üblichen und auch von uns früher angewandten, wo man von der Gruppe der Euklidischen Bewegungen spricht und auch unter einer Bewegung jedesmal eine Transformation dieser Gruppe versteht.

Indem wir nunmehr die Ergebnisse des vorigen Paragraphen zusammenfassen, können wir sagen, dass die drei ersten \gesperrt{Helmholtz}schen Axiome mit den folgenden Forderungen gleichbedeutend sind:

A) \textit{Jeder Punkt des $n$-fach ausgedehnten Raumes ist durch $n$ Coordinaten: $x_1 \ldots x_n$ bestimmbar.}

B) \textit{Durch die in dem Raume möglichen continuirlichen Bewegungen ist eine endliche continuirliche Gruppe:}
\hypertarget{lie-tg-III-de-Kap-21-Eq-11}{}
\begin{equation}
x_\nu' = f_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n} \tag{11}
\end{equation}
\textit{bestimmt, die reell und transitiv ist und die wir als die Gruppe der Bewegungen bezeichnen. Die Gliederzahl $r$ dieser Gruppe besitzt den Werth $\frac{1}{2} n(n + 1)$ und die Transformationen der Gruppe sind paarweise zu einander invers. Die Functionen $f_1 \ldots f_n$ sind sowohl nach den $x$ als nach den $a$ differentiirbar und die Differentialquotienten nach den $x$ sind ihrerseits wieder nach den $a$ differentiirbar.}

C) \textit{Der Gruppe} (11) \textit{gegenüber haben zwei Punkte eine und nur eine Invariante und $s > 2$ Punkte haben keine wesentliche Invariante. Ist: $J(x_1 \allowbreak{}\ldots x_n;\; y_1 \allowbreak{}\ldots y_n)$ die Invariante der beiden Punkte $x_\nu$ und $y_\nu$, so muss sich innerhalb des $n$-fach ausgedehnten Raumes ein gewisser endlicher $n$-fach ausgedehnter Bereich so abgränzen lassen, dass die Relation:}
\hypertarget{lie-tg-III-de-Kap-21-Eq-12}{}
\begin{equation}
J(x_1 \ldots x_n;\; y_1 \ldots y_n) = J(x_1^0 \ldots x_n^0;\; y_1^0 \ldots y_n^0) \tag{12}
\end{equation}
\textit{stets eine wirkliche Gleichung zwischen: $x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n$ liefert, welche von einander verschiedenen Punkte des Bereiches man auch für $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ wählen mag.}

D) \textit{Innerhalb des vorhin definirten Bereiches sind alle Punkte bei der Gruppe} (11) \textit{vollkommen frei beweglich, soweit sie nicht durch die Invarianten, die die einzelnen Punktepaare der Gruppe gegenüber haben, gebunden sind. Wenn also zum Beispiel: $x_1^0 \allowbreak{}\ldots x_n^0;\; y_1^0 \allowbreak{}\ldots y_n^0$ irgend zwei verschiedene Punkte jenes Bereichs sind, so soll, sobald der erste von ihnen festgehalten wird, der zweite noch alle Lagen: $y_1 \ldots y_n$ annehmen können, die der Gleichung:}
\hypertarget{lie-tg-III-de-Kap-21-Eq-13}{}
\begin{equation}
J(x_1^0 \ldots x_n^0;\; y_1 \ldots y_n) = J(x_1^0 \ldots x_n^0;\; y_1^0 \ldots y_n^0) \tag{13}
\end{equation}
\textit{genügen, dabei vorausgesetzt, dass von $y_1^0 \ldots y_n^0$ nach $y_1 \ldots y_n$ ein continuirlicher Uebergang durch lauter reelle Werthsysteme, die} (13) \textit{erfüllen, möglich ist.}

Hierzu kommt nun noch das vierte \gesperrt{Helmholtz}sche Axiom, das wir bisher noch gar nicht berücksichtigt haben, das vielgenannte \textit{Monodromieaxiom.} Wir können diesem jetzt folgende Fassung geben:

\Folio{453}{Kapitel 21}{lie-III-later}{\PrintNumber{453}{453}}
E) \textit{Hält man innerhalb des früher besprochenen Bereichs $n - 1$ Punkte von allgemeiner gegenseitiger Lage fest, also $n - 1$ Punkte, die so gewählt sind, dass sie nur bei einer eingliedrigen Gruppe von Bewegungen gleichzeitig in Ruhe bleiben, und ist $Xf$ die infinitesimale Transformation dieser eingliedrigen Gruppe, so sollen die zugehörigen endlichen Gleichungen:}
\hypertarget{lie-tg-III-de-Kap-21-Eq-14}{}
\begin{equation}
x_\nu' = x_\nu + \frac{t}{1} X x_\nu + \frac{t^2}{1 \mathbin{.} 2} X X x_\nu + \cdots \range{\nu = 1 \ldots n} \tag{14}
\end{equation}
\textit{so beschaffen sein, dass bei von Null an stets wachsendem $t$ schliesslich alle andern Punkte: $x_1 \ldots x_n$ des Bereichs zu gleicher Zeit in ihre Anfangslagen zurückkommen. Kurz, es wird verlangt, dass die Gleichungen} (14) \textit{eine Bewegung mit reeller Periode darstellen.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{94}

\begin{center}\gesperrt{Kritik der Schlüsse, die Herr v. Helmholtz aus seinen Axiomen zieht.}\end{center}

Im vorigen Paragraphen haben wir den \gesperrt{Helmholtz}schen Axiomen eine solche Fassung gegeben, dass der gruppentheoretische Charakter des ganzen Problems deutlich hervortritt. Wir wollen jetzt die Folgerungen, die Herr v. \gesperrt{Helmholtz} aus seinen Axiomen gezogen hat, kritisch beleuchten. Um das möglichst bequem ausführen zu können, übersetzen wir zunächst diese Folgerungen, soweit das möglich ist, in die Sprache der Gruppentheorie. Da Herr v. \gesperrt{Helmholtz} sich bei seiner Untersuchung auf den Raum von drei Dimensionen beschränkt hat, so thun wir natürlich dasselbe.

Im Raume von drei Dimensionen ist jede Gruppe von Bewegungen, die den \gesperrt{Helmholtz}schen Forderungen genügt, sechsgliedrig. Herr v. \gesperrt{Helmholtz} betrachtet nun\EDNote{fn67}{453}{*)}{Gött. Nachr. 1868, S.~202 ff. Bemerkenswerth ist die Weise, in der er diese Bewegungen construirt. Er wählt eine bestimmte Bewegung $S$ aus, bei der ein bestimmter Punkt $P_1$ in die neue Lage $P$ übergeht, andrerseits denkt er sich die allgemeinste in der Gruppe enthaltene Bewegung $T$ aufgestellt, bei der ebenfalls $P_1$ in $P$ übergeführt wird. Unter diesen Voraussetzungen ist augenscheinlich $S^{-1} T$ die allgemeinste der Gruppe angehörige Bewegung, bei der $P$ in Ruhe bleibt. Damit ist nicht blos bewiesen, dass es derartige Bewegungen giebt, sondern es sind auch die Gleichungen der betreffenden Bewegungen auf eine solche Form gebracht, dass sie auf die dem Punkte $P$ unendlich benachbarten Punkte anwendbar sind. Natürlich rechnet Herr v. \gesperrt{Helmholtz} nicht symbolisch mit Transformationen; bei ihm kommt nicht einmal der Begriff \textit{Schaar von Transformationen explicite} vor. Wir geben überhaupt den \gesperrt{Helmholtz}schen Entwicklungen durch Benutzung der Begriffe und Ausdrucksweisen der Gruppentheorie eine schärfere Form.}, so können wir es ausdrücken, alle
\Folio{454}{Kapitel 21}{lie-III-later}{\PrintNumber{454}{454}}in der Gruppe enthaltenen Bewegungen, die einen bestimmten Punkt invariant lassen. Da die Gruppe der Bewegungen transitiv ist, so bildet der Inbegriff aller Bewegungen, die einen bestimmten Punkt in Ruhe lassen, eine dreigliedrige Gruppe. Denken wir uns der Einfachheit wegen den invarianten Punkt zum Coordinatenanfang gewählt, so werden die Gleichungen dieser dreigliedrigen Gruppe die Form haben:
\hypertarget{lie-tg-III-de-Kap-21-Eq-15}{}
\begin{equation}
\left\{\begin{aligned}
x' &= \lambda_1 x + \lambda_2 y + \lambda_3 z + \cdots \\
y' &= \mu_1 x + \mu_2 y + \mu_3 z + \cdots \\
z' &= \nu_1 x + \nu_2 y + \nu_3 z + \cdots,
\end{aligned}\right. \tag{15}
\end{equation}
wo die $\lambda, \mu, \nu$ und die weggelassenen Glieder höherer Ordnung noch von drei willkürlichen Parametern abhängen und wo die Determinante der $\lambda, \mu, \nu$ sicher nicht identisch verschwindet.

Herr v. \gesperrt{Helmholtz} betrachtet aber nicht die Gruppe (15) selbst, sondern er untersucht blos, wie die dem Coordinatenanfang unendlich benachbarten Punkte bei der Gruppe (15) transformirt werden, mit andern Worten: er beschränkt sich auf die Betrachtung der Transformationen:
\hypertarget{lie-tg-III-de-Kap-21-Eq-16}{}
\begin{equation}
\left\{\begin{aligned}
dx' &= \lambda_1 dx + \lambda_2 dy + \lambda_3 dz \\
dy' &= \mu_1 dx + \mu_2 dy + \mu_3 dz \\
dz' &= \nu_1 dx + \nu_2 dy + \nu_3 dz,
\end{aligned}\right. \tag{16}
\end{equation}
die man erhält, wenn man die Gleichungen \hyperlink{lie-tg-III-de-Kap-21-Eq-15}{(15)} differentiirt und nachher: $x = y = z = 0$ setzt. Es ist klar, dass diese Transformationen in den Veränderlichen: $dx, dy, dz$ eine Gruppe bilden und zwar ist das keine andre Gruppe als die lineare homogene Gruppe, die dem Coordinatenanfang von der Gruppe aller Bewegungen zugeordnet wird und die namentlich angiebt, wie die Linienelemente: $dx : dy : dz$ durch den Coordinatenanfang transformirt werden, sobald man ihn festhält (s. Abschn. I, Theor. 109, S.~603).

Soweit sind die Entwicklungen des Herrn v. \gesperrt{Helmholtz} einwandfrei. Jetzt aber nimmt er stillschweigend und ohne ein Wort der Begründung an, dass alle seine Axiome, die er über die nach Festhaltung eines Punktes noch möglichen Bewegungen aufgestellt hat, auch auf die Punkte anwendbar bleiben, die dem festen Punkte unendlich benachbart sind, dass also aus ihrem Erfülltsein für endlich von einander entfernte zugleich folge, dass sie für unendlich benachbarte Punkte erfüllt seien. Schärfer ausgedrückt: er denkt sich die lineare homogene Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-16p}{}
\begin{equation}
\left\{\begin{aligned}
x' &= \lambda_1 x + \lambda_2 y + \lambda_3 z \\
y' &= \mu_1 x + \mu_2 y + \mu_3 z \\
z' &= \nu_1 x + \nu_2 y + \nu_3 z
\end{aligned}\right. \tag{16'}
\end{equation}
\Folio{455}{Kapitel 21}{lie-III-later}{\PrintNumber{455}{455}}als eine Gruppe von Bewegungen, die den Coordinatenanfang invariant lässt, und setzt voraus, dass die Gruppe $(16')$ jedes seiner Axiome stets dann erfülle, wenn die Gruppe (15) dies thue. Auf dieser Annahme beruhen alle seine nachfolgenden Entwicklungen.

Wir wollen zunächst zeigen, dass diese Voraussetzung mit einer andern gleichbedeutend ist, die sich bequemer aussprechen lässt, und dann \textit{werden wir an einer Reihe von Beispielen die Unzulässigkeit der ganzen Voraussetzung deutlich machen.}

Die Gruppe (15) ist von drei unabhängigen infinitesimalen Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-17}{}
\begin{equation}
\left\{\begin{gathered}
\begin{aligned}
&\phantom{{}+{}} (\alpha_{k1} x + \alpha_{k2} y + \alpha_{k3} z + \cdots) p + {} \\
&+ (\beta_{k1} x + \beta_{k2} y + \beta_{k3} z + \cdots) q + {} \\
&+ (\gamma_{k1} x + \gamma_{k2} y + \gamma_{k3} z + \cdots) r
\end{aligned} \\
\range{k = 1, 2, 3}
\end{gathered}\right. \tag{17}
\end{equation}
erzeugt, wo die $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ Constanten bedeuten und wo die weggelassenen Glieder von höherer Ordnung in den $x, y, z$ sind. Die sechsgliedrige Gruppe aller Bewegungen enthält ausser den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-21-Eq-17}{(17)} noch drei von der Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-18}{}
\begin{equation}
p + \cdots,\quad q + \cdots,\quad r + \cdots. \tag{18}
\end{equation}
Die Gruppe $(16')$ andrerseits ist die zur Gruppe (17) gehörige verkürzte Gruppe und ihre infinitesimalen Transformationen\EDNote{fn68}{455}{*)}{Wir wollen nicht unerwähnt lassen, dass Herr v. \gesperrt{Helmholtz} mit den infinitesimalen Transformationen der \textit{linearen homogenen} Gruppe $(16')$ operirt, man kann sogar sagen, dass er, wenn auch unbewusst, die eingliedrigen Gruppen betrachtet, die von gewissen unter diesen infinitesimalen Transformationen erzeugt werden. Dagegen findet sich bei ihm keineswegs der allgemeine Begriff einer infinitesimalen Transformation, geschweige denn der allgemeine Begriff einer eingliedrigen Gruppe.}:
\hypertarget{lie-tg-III-de-Kap-21-Eq-19}{}
\begin{equation}
\left\{\begin{gathered}
L_k f = (\alpha_{k1} x + \alpha_{k2} y + \alpha_{k3} z) p + (\beta_{k1} x + \beta_{k2} y + \beta_{k3} z) q + {} \\
{} + (\gamma_{k1} x + \gamma_{k2} y + \gamma_{k3} z) r \\
\range{k = 1, 2, 3}
\end{gathered}\right. \tag{19}
\end{equation}
entstehen aus \hyperlink{lie-tg-III-de-Kap-21-Eq-17}{(17)} durch Weglassung aller Glieder von höherer Ordnung, sie brauchen jedoch nicht von einander unabhängig zu sein. Wir bemerken ausserdem (vgl. Abschn. I, S. 606), dass unter den gemachten Voraussetzungen auch die infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-21-Eq-20}{}
\begin{equation}
p,\; q,\; r,\; L_1 f,\; L_2 f,\; L_3 f \tag{20}
\end{equation}
eine transitive Gruppe erzeugen, die allerdings nicht sechsgliedrig zu sein braucht. Diese Gruppe (20) ist nichts andres als die zur Gruppe (17), (18) aller Bewegungen gehörige verkürzte Gruppe.

\Folio{456}{Kapitel 21}{lie-III-later}{\PrintNumber{456}{456}}
Die von Herrn v. \gesperrt{Helmholtz} stillschweigend eingeführte Voraussetzung hat nun einfach den Sinn, dass die Gruppe (19) dann jedes Axiom erfüllt, das über die nach Festhaltung des Coordinatenanfangs noch möglichen Bewegungen gemacht worden ist, wenn die Gruppe (17) dieses Axiom erfüllt. Andrerseits aber ist klar, dass die Gruppe (17), (18) aller Bewegungen dann und nur dann alle \gesperrt{Helmholtz}schen Axiome erfüllt, wenn die Gruppe (17) den nach Festhaltung des Coordinatenanfangs noch übrig bleibenden Axiomen genügt. Endlich leuchtet ein, dass zwischen den beiden Gruppen (20) und (19) genau dieselbe Beziehung besteht, wie zwischen den Gruppen (17), (18) und (17). Demnach kommt die \gesperrt{Helmholtz}sche Annahme einfach auf die Voraussetzung hinaus, \textit{dass die verkürzte Gruppe} (20) \textit{immer dann jede von ihm aufgestellte Forderung erfülle, wenn die ursprüngliche Gruppe} (17), (18) \textit{dies thue.}

Diese Annahme wird von Herrn v. \gesperrt{Helmholtz} stillschweigend gemacht, ohne die geringste Andeutung eines Beweises, ja ohne eine Andeutung, dass sie überhaupt eines Beweises bedürfe. Wir wollen an einer Reihe von Beispielen\EDNote{fn69}{456}{*)}{\gesperrt{Lie} hat diese Beispiele zuerst in den Comptes Rendus von 1892 mitgetheilt (Bd. 114, S. 463).} zeigen, dass diese Annahme unberechtigt ist. Wir werden finden, dass eine sechsgliedrige transitive Gruppe des $R_3$ sehr gut gewisse von den \gesperrt{Helmholtz}schen Forderungen erfüllen kann, während die zugehörige verkürzte Gruppe das nicht thut; wir werden andrerseits sehen, dass zu einer sechsgliedrigen transitiven Gruppe, die gewisse von den \gesperrt{Helmholtz}schen Forderungen nicht erfüllt, eine verkürzte Gruppe gehören kann, die die betreffenden Forderungen erfüllt.

Wie wir gesehen haben, kommt ein Theil der \gesperrt{Helmholtz}schen Forderungen darauf hinaus, dass zwei Punkte der Gruppe aller Bewegungen gegenüber eine und nur eine Invariante haben. Nun haben die beiden Punkte: $x_1, y_1, z_1$ und $x_2, y_2, z_2$ bei der sechsgliedrigen transitiven Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-21}{}
\begin{equation}
q,\; xq + r,\; x^2 q + 2xr,\; x^3 q + 3x^2 r,\; x^4 q + 4x^3 r,\; p \tag{21}
\end{equation}
nur die eine Invariante: $x_2 - x_1$, bei der zugehörigen verkürzten Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-21p}{}
\begin{equation}
q,\; r,\; xr,\; p \tag{21'}
\end{equation}
dagegen haben sie die beiden Invarianten: $x_2 - x_1$ und $y_2 - y_1$. Andrerseits haben die beiden Punkte bei der sechsgliedrigen transitiven Gruppe:
\Folio{457}{Kapitel 21}{lie-III-later}{\PrintNumber{457}{457}}
\hypertarget{lie-tg-III-de-Kap-21-Eq-22}{}
\begin{equation}
q,\; xq + r,\; x^2 q + 2xr,\; x^3 q + 3x^2 r,\; p,\; xp - zr \tag{22}
\end{equation}
gar keine Invariante, während sie bei der zugehörigen verkürzten Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-22p}{}
\begin{equation}
q,\; r,\; xr,\; p,\; xp - zr \tag{22'}
\end{equation}
die Invariante: $y_2 - y_1$ haben.

Hieraus geht hervor, dass die beiden Gruppen (17), (18) und (20) im Allgemeinen die hier angenommene Forderung nicht gleichzeitig erfüllen.

Betrachten wir ferner die Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-23}{}
\begin{equation}
\left\{\begin{gathered}
q,\; p,\; xq + r,\; x^2 q + 2xr,\; xp + yq + cr \\
x^2 p + 2xyq + 2(cx + y)r,
\end{gathered}\right. \tag{23}
\end{equation}
die uns schon auf \mbox{\hyperlink{lie-tg-III-de-S-418}{S.~418}} begegnet ist. Bei dieser Gruppe haben nach \mbox{\hyperlink{lie-tg-III-de-S-419}{S.~419}} zwei Punkte eine und nur eine Invariante und $s > 2$ Punkte haben keine wesentliche Invariante, sie erfüllt also gewisse Forderungen, die aus den \gesperrt{Helmholtz}schen Axiomen folgen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-452}{S.~452}}). Aber die zugehörige verkürzte Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-23p}{}
\begin{equation}
q,\; p,\; r,\; xr,\; xp + yq - cxq,\; yr \tag{23'}
\end{equation}
erfüllt diese Forderungen nicht, denn sie enthält sogar drei infinitesimale Transformationen, nämlich: $r, xr, yr$, welche die Bahncurven gemein haben, und das darf nach \mbox{\hyperlink{lie-tg-III-de-S-405}{S.~405}}, Satz 1 nicht eintreten, wenn zwei Punkte eine und nur eine und $s > 2$ Punkte keine wesentliche Invariante haben sollen.

Demnach braucht auch die hier betrachtete Forderung von der Gruppe (20) nicht immer erfüllt zu werden, wenn sie von der Gruppe (17), (18) erfüllt wird.

Endlich gehört auch das Monodromieaxiom zu den Forderungen, die sehr gut bei der Gruppe (17), (18) erfüllt sein können, ohne dass sie es bei der Gruppe (20) sind.

Den Beweis hierfür liefert die Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-24}{}
\begin{equation}
\left\{\begin{gathered}
p,\; q,\; xp + yq + r,\; yp - xq \\
(x^2 - y^2)p + 2xyq + 2xr \\
2xyp + (y^2 - x^2)q + 2yr,
\end{gathered}\right. \tag{24}
\end{equation}
die wir auf \mbox{\hyperlink{lie-tg-III-de-S-432}{S.~432}} gefunden haben. Diese \textit{äusserst merkwürdige} Gruppe erfüllt nämlich alle Forderungen des \gesperrt{Helmholtz}schen Monodromieaxioms, während die zugehörige verkürzte Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-24p}{}
\begin{equation}
p,\; q,\; r,\; yp - xq,\; xr,\; yr \tag{24'}
\end{equation}
dies nicht thut.

\Folio{458}{Kapitel 21}{lie-III-later}{\PrintNumber{458}{458}}
Dass die Gruppe $(24')$ das Monodromieaxiom nicht erfüllt, ist leicht einzusehen. Halten wir nämlich zwei Punkte von allgemeiner gegenseitiger Lage fest, etwa den Coordinatenanfang und den Punkt $x_0, y_0, z_0$, wo $x_0$ und $y_0$ nicht beide verschwinden, so bilden die noch möglichen Bewegungen eine eingliedrige Gruppe, die von der infinitesimalen Transformation: $(x_0 y - y_0 x)r$ erzeugt ist, deren endliche Gleichungen also die Form haben:
\[
x' = x,\quad y' = y,\quad z' = z + t(x_0 y - y_0 x).
\]
Augenscheinlich kehrt aber hier der Punkt $x, y, z$ niemals in seine Anfangslage zurück, wenn $t$ von Null an beständig wächst.

Um uns andrerseits zu überzeugen, dass die Gruppe (24) das Monodromieaxiom erfüllt, müssen wir auf die Bewegungen dieser Gruppe etwas näher eingehen.

Hält man bei der Gruppe (24) einen Punkt $x_0, y_0, z_0$ fest, so bewegt sich im Allgemeinen jeder andre Punkt $x, y, z$ ganz frei auf der hindurchgehenden Pseudokugel:
\hypertarget{lie-tg-III-de-Kap-21-Eq-25}{}
\begin{equation}
\{(x - x_0)^2 + (y - y_0)^2\} e^{-z} = \mathrm{const.} \tag{25}
\end{equation}
mit dem Mittelpunkte: $x_0, y_0, z_0$; nur die Punkte der Geraden: $x = x_0$, $y = y_0$, die offenbar selbst eine Pseudokugel ist, machen eine Ausnahme, denn sie bleiben sämmtlich in Ruhe. Wollen wir daher zwei verschiedene Punkte festhalten, die nur bei einer eingliedrigen Untergruppe von \hyperlink{lie-tg-III-de-Kap-21-Eq-24}{(24)} gleichzeitig in Ruhe bleiben, so müssen wir diese Punkte so wählen, dass ihre Verbindungslinie nicht zur $z$-Axe parallel wird.

Zwei derartige Punkte sind der Coordinatenanfang und ein beliebiger Punkt $x_0, y_0, z_0$, für den $x_0$ und $y_0$ nicht beide verschwinden. Die endlichen Gleichungen der eingliedrigen Gruppe, bei der diese beiden Punkte invariant bleiben, bestimmen sich aus dem simultanen System:
\hypertarget{lie-tg-III-de-Kap-21-Eq-26}{}
\begin{equation}
\left\{\begin{aligned}
\frac{dx'}{dt} &= \phantom{-{}} y' + \frac{y_0(x'^2 - y'^2)}{x_0^2 + y_0^2} - \frac{2 x_0 x' y'}{x_0^2 + y_0^2} \\
\frac{dy'}{dt} &= - x' + \frac{2 y_0 x' y'}{x_0^2 + y_0^2} + \frac{x_0(x'^2 - y'^2)}{x_0^2 + y_0^2} \\
\frac{dz'}{dt} &= \frac{2(y_0 x' - x_0 y')}{x_0^2 + y_0^2}
\end{aligned}\right. \tag{26}
\end{equation}
mit den bekannten Anfangsbedingungen: $[x']_{t=0} = x$ u. s. w. Aus (26) findet man:
\[
\frac{d}{dt}(x' + i y') = - i \left\{x' + i y' - \frac{(x' + i y')^2}{x_0 + i y_0}\right\}
\]
und hieraus durch Integration:
\Folio{459}{Kapitel 21}{lie-III-later}{\PrintNumber{459}{459}}
\hypertarget{lie-tg-III-de-Kap-21-Eq-27}{}
\begin{equation}\tag{27}
x' + i y' = \frac{(x_0 + i y_0)(x + i y)}{\{x - x_0 + i(y - y_0)\} e^{it} + x + i y} .
\end{equation}
Andrerseits weiss man, dass sich der Punkt $x, y, z$ auf der durch ihn gehenden Pseudokugel bewegt, die den Coordinatenanfang zum Mittelpunkt hat, man bekommt also zwischen $x, y, z$ und $x', y', z'$ noch die Gleichung:
\[
(x'^2 + y'^2) e^{-z'} = (x^2 + y^2) e^{-z},
\]
aus der sich sofort ergiebt:
\hypertarget{lie-tg-III-de-Kap-21-Eq-28}{}
\begin{equation}\tag{28}
z' = z + l \frac{x'^2 + y'^2}{x^2 + y^2} .
\end{equation}
Damit sind die endlichen Transformationen der in Rede stehenden eingliedrigen Gruppe vollständig bestimmt. Es wäre auch leicht, sie in reeller Form anzugeben, aber das ist für unsern Zweck gar nicht nöthig, denn schon die Gleichungen \hyperlink{lie-tg-III-de-Kap-21-Eq-27}{(27)} und (28) zeigen, dass unsre Gruppe (24) das Monodromieaxiom erfüllt. Unterwirft man nämlich den Raum der continuirlichen Bewegung, die durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-21-Eq-27}{(27)}, (28) bestimmt ist, und lässt man die Veränderliche $t$ alle reellen Werthe zwischen $0$ und $2\pi$ durchlaufen, so kehren für $t = 2\pi$ alle Punkte gleichzeitig in ihre Anfangslagen zurück\EDNote{fn70}{459}{*)}{Die $\infty^2$ Bahncurven, die hierbei von den Punkten des Raumes durchlaufen werden, sind die Schnittcurven der beiden Schaaren von Pseudokugeln: \[(x^2 + y^2) e^{-z} = \mathrm{const.}, \quad \{(x - x_0)^2 + (y - y_0)^2\} e^{-z} = \mathrm{const.}\] Ihre Projectionen auf die $x, y$-Ebene sind daher im Allgemeinen Kreise, in Ausnahmefällen aber auch gerade Linien.}.

Wir sehen hieraus, dass die Gruppe (24) in der That das Monodromieaxiom erfüllt, während die zugehörige verkürzte Gruppe $(24')$ es nicht erfüllt.

Die Gruppe (24) ist auch noch deshalb besonders merkwürdig, weil sie in der schlagendsten Weise zeigt, wie wenig sich aus dem Verhalten endlich von einander entfernter Punkte auf das Verhalten unendlich benachbarter Punkte schliessen lässt, und wie gefährlich es ist, wenn man, wie Herr v. \gesperrt{Helmholtz}, die für jene aufgestellten Axiome auf diese überträgt.

Hält man nämlich bei der Gruppe (24) einen Punkt fest, etwa den Coordinatenanfang, so bewegt sich, wie wir oben sahen, jeder andre Punkt im Allgemeinen auf einer der $\infty^1$ invarianten Flächen:
\[
(x^2 + y^2) e^{-z} = \mathrm{const.}
\]
Die Punkte jeder solchen Fläche werden dreigliedrig transformirt und zwar durch eine Gruppe, die, wie man sich leicht überzeugt, mit der
\Folio{460}{Kapitel 21}{lie-III-later}{\PrintNumber{460}{460}}\textit{Gruppe der Euklidischen Bewegungen} einer Ebene gleichzusammengesetzt und überdies durch eine reelle Punkttransformation \textit{ähnlich} ist.

Ganz anders verhalten sich die dem Coordinatenanfang unendlich benachbarten Punkte. Um sich ein Bild davon zu machen, wie diese Punkte transformirt werden, wenn der Coordinatenanfang festgehalten wird, fasst man am besten die Gruppe ins Auge, von welcher die $\infty^2$ Linienelemente durch den Coordinatenanfang transformirt werden, denn jeder dem Coordinatenanfang unendlich benachbarte Punkt bestimmt ein solches Linienelement. Versteht man unter $x', y', z'$ die homogenen Coordinaten eines Linienelements, so lautet diese Gruppe:
\[
y' p' - x' q', \quad x' r', \quad y' r'
\]
und man erkennt sofort, dass bei ihr die Mannigfaltigkeit der $\infty^2$ Linienelemente durch eine projective Gruppe transformirt wird, \textit{die zu der Gruppe der Euklidischen Bewegungen einer Ebene dualistisch ist.}

Man sieht hieraus, dass \textit{beim Uebergang von endlich entfernten Punkten zu unendlich benachbarten ein vollständiger Sprung stattfinden kann und dass die unendlich benachbarten Punkte unter Umständen ganz andern Gesetzen gehorchen als die endlich von einander entfernten.}

Durch die vorstehenden Beispiele ist zur Genüge dargethan, dass die auf \mbox{\hyperlink{lie-tg-III-de-S-455}{S.~455}} ff. genauer beschriebene Annahme, die Herr v. \gesperrt{Helmholtz} stillschweigend eingeführt hat, unrichtig ist. Da nun seine übrigen Betrachtungen sämmtlich von dieser Annahme ausgehen und nur auf Grund dieser Annahme Beweiskraft haben, so kommen wir zu dem Ergebnisse, dass Herr v. \gesperrt{Helmholtz} die Behauptungen, die er am Schlusse seiner Arbeit aufstellt, nicht bewiesen hat: er hat nicht bewiesen, dass seine Axiome zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen hinreichen.

Nachdem wir uns auf diese Weise überzeugt haben, dass die Entwicklungen des Herrn v. \gesperrt{Helmholtz} keine Beweiskraft haben, werden wir zunächst in \mbox{\hyperlink{lie-tg-III-de-Par-95}{§~95}} an die Voraussetzungen anknüpfen, die Herr v. \gesperrt{Helmholtz} im Laufe seiner Rechnungen aufgestellt hat.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{95}

\begin{center}\gesperrt{An die Helmholtzschen \textbf{Rechnungen} anknüpfende Betrachtungen.}\end{center}

Wir sahen im vorigen Paragraphen, dass Herr v. \gesperrt{Helmholtz} seine Axiome ohne Weiteres auf unendlich benachbarte Punkte anwendet. In der unrichtigen Voraussetzung, dass das zulässig sei, lag
\Folio{461}{Kapitel 21}{lie-III-later}{\PrintNumber{461}{461}}die Schwäche der \gesperrt{Helmholtz}schen Entwicklungen; die Einführung dieser Voraussetzung nahm seinen Ueberlegungen die Beweiskraft.

Man kann nun diesen Fehler vermeiden, wenn man von vornherein die \gesperrt{Helmholtz}schen Axiome so umgestaltet, dass sie sich blos auf unendlich benachbarte Punkte beziehen; dabei kann man es immer so einrichten, dass die \gesperrt{Helmholtz}schen Rechnungen bei Zugrundelegung der in dieser Weise formulirten Axiome wirklich zum Ziele führen. Da das in verschiedenen Weisen möglich ist und da es nicht lohnt, die verschiedenen Möglichkeiten durchzusprechen, so begnügen wir uns mit Folgendem: Wir stellen ein System von Axiomen auf, das sich auf unendlich benachbarte Punkte bezieht und das mit den Voraussetzungen, die Herr v. \gesperrt{Helmholtz} bei seinen Rechnungen stillschweigend eingeführt hat, wenn auch nicht übereinstimmt, so doch mit ihnen nahe verwandt ist. Sodann beweisen wir \textit{durch Rechnungen, die im Principe von den Helmholtzschen nicht abweichen}, dass dieses System von Axiomen zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen des gewöhnlichen Raumes hinreicht.

Die Axiome, die wir aufstellen, lauten so:

I) \textit{Der dreifach ausgedehnte Raum ist eine Zahlenmannigfaltigkeit.}

II) \textit{Die Bewegungen dieses Raumes bilden eine reelle continuirliche Gruppe von Punkttransformationen.}

III) \textit{Hält man einen reellen Punkt von allgemeiner Lage fest, so hat die lineare homogene Gruppe, die bestimmt, in welcher Weise die $\infty^2$ reellen durch den Punkt gehenden Linienelemente transformirt werden, gerade drei Parameter.}

IV) \textit{Jede reelle eingliedrige Untergruppe der eben erwähnten linearen homogenen Gruppe ist so beschaffen, dass bei ihr alle reellen Linienelemente, die nicht in Ruhe bleiben, reelle Kegel beschreiben, bei deren continuirlicher Durchlaufung sie, ohne umzukehren, schliesslich gleichzeitig in ihre Anfangslagen zurückkommen; oder genauer ausgedrückt: sind:}
\begin{align*}
x_1' &= \alpha_1(t) x' + \alpha_2(t) y' + \alpha_3(t) z' \\
y_1' &= \beta_1(t) x' + \beta_2(t) y' + \beta_3(t) z' \\
z_1' &= \gamma_1(t) x' + \gamma_2(t) y' + \gamma_3(t) z'
\end{align*}
\textit{die endlichen Gleichungen einer solchen eingliedrigen Gruppe in ihrer kanonischen Form, so tritt, wenn die reelle Veränderliche $t$ von $0$ an beständig wächst, für einen endlichen positiven Werth von $t$ schliesslich der Fall ein, dass sich: $x_1' : y_1' : z_1'$ verhalten wie: $x' : y' : z'$.}

Wir werden zeigen, dass diese Axiome vollständig genügen, um die Euklidischen und die Nichteuklidischen Bewegungen zu charakterisiren.

\Folio{462}{Kapitel 21}{lie-III-later}{\PrintNumber{462}{462}}
Zunächst müssen wir bestimmen, welche Form die in den Axiomen erwähnte lineare homogene Gruppe besitzt.

Es seien: $x_1', x_2', x_3'$ die homogenen Coordinaten der Linienelemente durch einen festgehaltenen reellen Punkt von allgemeiner Lage; die dem Punkte zugeordnete lineare homogene Gruppe $g$ enthält dann unter den gemachten Voraussetzungen drei unabhängige infinitesimale Transformationen von der Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-29}{}
\begin{equation}\tag{29}
\sum_{\mu\nu}^{1, 2, 3} \alpha_{k\mu\nu} x_\mu' p_\nu' \range{k = 1, 2, 3}.
\end{equation}
Unter diesen infinitesimalen Transformationen kann es höchstens eine geben, die jedes Linienelement: $x_1' : x_2' : x_3'$ stehen lässt, demnach ist sicher, dass die zweifach ausgedehnte Mannigfaltigkeit der $\infty^2$ Linienelemente: $x_1' : x_2' : x_3'$ bei $g$ durch eine projective Gruppe $\mathfrak{g}$ transformirt wird, die entweder drei oder zwei Parameter hat.

Beziehen wir unsre $\infty^2$ Linienelemente projectiv auf die reellen Punkte einer Ebene, so erscheint $\mathfrak{g}$ als eine reelle drei- oder zweigliedrige projective Gruppe $\mathfrak{g}'$ der Ebene. Jede reelle eingliedrige Untergruppe von $\mathfrak{g}'$ ist dann so beschaffen, dass in der \textit{kanonischen} Form:
\[
\mathfrak{x}' = \varphi(\mathfrak{x}, \mathfrak{y};\; t), \quad \mathfrak{y}' = \psi(\mathfrak{x}, \mathfrak{y};\; t)
\]
ihrer endlichen Gleichungen die Grössen $\mathfrak{x}'$ und $\mathfrak{y}'$ periodische Functionen der reellen Veränderlichen $t$ sind. Alle reellen Punkte, die bei einer solchen eingliedrigen Gruppe nicht invariant bleiben, bewegen sich daher bei ihr auf reellen Curven, die sie in ihrer ganzen Ausdehnung continuirlich durchlaufen und zwar derart, dass sie, ohne umzukehren, schliesslich gleichzeitig in ihre Anfangslagen zurückkommen; sollte die unendlich ferne Gerade bei der betreffenden eingliedrigen Gruppe nicht invariant bleiben, so kann natürlich auch ein im Endlichen gelegener Punkt bei seiner Bewegung durch das Unendliche hindurchgehen.

Wir werden jetzt zuerst alle reellen eingliedrigen projectiven Gruppen der Ebene aufsuchen, die von der eben geschilderten Beschaffenheit sind. Kennen wir die, so wird es uns nicht schwer fallen, alle zwei- und dreigliedrigen reellen projectiven Gruppen der Ebene aufzufinden, die nur reelle eingliedrige Untergruppen von dieser Beschaffenheit enthalten. Daraus endlich werden wir schliessen können, welche Form die lineare homogene Gruppe (29) hat.

Nach \mbox{\hyperlink{lie-tg-III-de-S-107}{S.~107}} und 384 lässt sich jede reelle eingliedrige projective Gruppe der Ebene durch eine reelle projective Transformation dieser Ebene auf eine der sieben Formen:
\Folio{463}{Kapitel 21}{lie-III-later}{\PrintNumber{463}{463}}
\hypertarget{lie-tg-III-de-Kap-21-Eq-30}{}
\begin{equation}\tag{30}
\left\{
\begin{gathered}
\mathfrak{p} + \mathfrak{y}\mathfrak{q}; \quad \mathfrak{p} + \mathfrak{x}\mathfrak{q}; \quad \mathfrak{y}\mathfrak{q}; \quad \mathfrak{q} \\
\mathfrak{x}\mathfrak{p} + \mathfrak{c}\mathfrak{y}\mathfrak{q} \; {\scriptstyle(\mathfrak{c} \neq 0, 1)}; \quad \mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q} + \mathfrak{c}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}) \range{\mathfrak{c} \neq 0} \\
\mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q}
\end{gathered}
\right.
\end{equation}
bringen. Welche von diesen eingliedrigen Gruppen haben nun die hier von uns verlangte Beschaffenheit?

Die ersten fünf haben sie sicher nicht. Bei jeder von ihnen bleibt nämlich mindestens eine reelle Gerade in Ruhe, deren Punkte eingliedrig transformirt werden und zwar derart, dass auf dieser Geraden entweder zwei getrennte oder zwei zusammenfallende \textit{reelle} Punkte ihre Lage behalten. Hieraus folgt, dass ein reeller Punkt einer solchen Geraden, der nicht in Ruhe bleibt, sich zwar im Allgemeinen frei auf der Geraden bewegen kann, dass er aber nicht im Stande ist, die Gerade continuirlich derart zu durchlaufen, dass er, ohne umzukehren, schliesslich in seine Anfangslage zurückkommt; er kann ja keinen der invarianten Punkte der Geraden überschreiten.

Ebensowenig erfüllt die eingliedrige Gruppe:
\[
\mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q} + \mathfrak{c}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}) \range{\mathfrak{c} \neq 0}
\]
unsre Forderung. Bei ihr beschreibt nämlich jeder nicht invariante reelle Punkt eine logarithmische Spirale; durchläuft er nun diese Spirale continuirlich ohne umzukehren, so kommt er offenbar niemals in seine Anfangslage zurück.

Demnach ist die eingliedrige Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-31}{}
\begin{equation}\tag{31}
\mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q},
\end{equation}
bei der jeder reelle Punkt einen Kreis beschreibt, die einzige unter den Gruppen (30), die unsre Forderung erfüllt.

Betrachten wir nun die verschiedenen Typen der reellen zwei- und dreigliedrigen projectiven Gruppen in der Ebene (s. \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} f. und \mbox{\hyperlink{lie-tg-III-de-S-384}{S.~384}}), so erkennen wir sofort, dass fast jede von ihnen eine reelle eingliedrige Untergruppe enthält, die eine der sechs ersten unter den Formen (30) besitzt oder doch wenigstens durch eine reelle projective Transformation auf eine dieser Formen gebracht werden kann. Die einzige reelle projective Gruppe mit zwei oder drei Parametern, die keine solche eingliedrige Gruppe enthält, ist die dreigliedrige reelle projective Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-32}{}
\begin{equation}\tag{32}
\mathfrak{p} + \mathfrak{x}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}), \quad \mathfrak{q} + \mathfrak{y}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}), \quad \mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q}
\end{equation}
des imaginären Kegelschnitts: $\mathfrak{x}^2 + \mathfrak{y}^2 + 1 = 0$.

Hieraus folgt, dass die auf \mbox{\hyperlink{lie-tg-III-de-S-462}{S.~462}} definirte Gruppe $\mathfrak{g}$ unter den gemachten Voraussetzungen stets dreigliedrig ist und durch eine reelle projective Transformation auf die Form (32) gebracht werden kann.
\Folio{464}{Kapitel 21}{lie-III-later}{\PrintNumber{464}{464}}Kehren wir daher zu der linearen homogenen Gruppe (29) zurück, so erkennen wir unmittelbar (vgl. \mbox{\hyperlink{lie-tg-III-de-S-110}{S.~110}}), dass diese durch eine reelle lineare homogene Transformation die Form:
\[
x_\mu' p_\nu' - x_\nu' p_\mu' + \alpha_{\mu\nu} (x_1' p_1' + x_2' p_2' + x_3' p_3') \range{\mu, \nu = 1, 2, 3;\; \alpha_{\mu\nu} + \alpha_{\nu\mu} = 0}
\]
erhält. Durch paarweise Combination dieser Transformationen ergiebt sich endlich, dass alle $\alpha_{\mu\nu}$ verschwinden.

Damit sind wir zu dem Ergebnisse gelangt, dass die reelle lineare homogene Gruppe (29) unter den gemachten Voraussetzungen stets in der Form:
\[
x_1' p_2' - x_2' p_1', \quad x_2' p_3' - x_3' p_2', \quad x_3' p_1' - x_1' p_3'
\]
angenommen werden kann. Hieraus aber folgt, dass jede reelle Gruppe von Transformationen, die unsre Axiome III und IV erfüllt, in der Umgebung jedes reellen Punktes: $x_1^0, x_2^0, x_3^0$ von allgemeiner Lage drei unabhängige infinitesimale Transformationen von erster Ordnung in den $x_\nu - x_\nu^0$ enthält, die man sich auf die Form:
\[
(x_\mu - x_\mu^0) p_\nu - (x_\nu - x_\nu^0) p_\mu + \cdots \range{\mu, \nu = 1, 2, 3;\; \mu < \nu}
\]
gebracht denken kann, dass sie dagegen sonst keine infinitesimale Transformation von erster Ordnung enthält und insbesondere keine von der Form:
\[
(x_1 - x_1^0) p_1 + (x_2 - x_2^0) p_2 + (x_3 - x_3^0) p_3 + \cdots .
\]
Hiermit ist aber die Bestimmung aller dieser Gruppen auf das in \mbox{\hyperlink{lie-tg-III-de-Par-84}{§~84}} (\mbox{\hyperlink{lie-tg-III-de-S-365}{S.~365}} ff.) erledigte Problem zurückgeführt. Wir können daher zunächst schliessen, dass die betreffenden Gruppen endlich sind und zwar sechsgliedrig. Ausserdem ergiebt sich aber, dass sie durch eine reelle Punkttransformation ähnlich sind entweder mit der Gruppe der Euklidischen Bewegungen oder mit der reellen projectiven Gruppe einer der beiden Flächen zweiten Grades:
\[
x_1^2 + x_2^2 + x_3^2 + 1 = 0, \quad x_1^2 + x_2^2 + x_3^2 - 1 = 0 .
\]

Demnach lässt sich jede reelle Gruppe des dreifach ausgedehnten Raumes, die unsre Axiome III und IV erfüllt, durch eine reelle Punkttransformation entweder in die Gruppe der Euklidischen Bewegungen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen überführen. Mit andern Worten: Unsre Axiome I $\ldots$ IV reichen wirklich zur Charakterisirung dieser drei Arten von Bewegungen aus.

\par\Needspace{5\baselineskip}
\Folio{465}{Kapitel 21}{lie-III-later}{\PrintNumber{465}{465}}
\LiePar{lie-tg-III-de}{96}

\begin{center}\gesperrt{Welche Schlüsse lassen sich aus den Helmholtzschen Axiomen ziehen?}\end{center}

Wir wollen nunmehr von den Untersuchungen, die Herr v. \gesperrt{Helmholtz} selbst auf Grund seiner Axiome angestellt hat, ganz absehen und wollen, wie schon auf \mbox{\hyperlink{lie-tg-III-de-S-438}{S.~438}} angekündigt, feststellen, was aus den \gesperrt{Helmholtz}schen Axiomen an sich für Schlüsse gezogen werden können. Wir beschränken uns dabei wiederum auf den gewöhnlichen, dreifach ausgedehnten Raum.

In \mbox{\hyperlink{lie-tg-III-de-Par-93}{§~93}} haben wir angegeben, wie sich die \gesperrt{Helmholtz}schen Axiome formuliren lassen, wenn man sie in der in \mbox{\hyperlink{lie-tg-III-de-Par-92}{§~92}} auseinandergesetzten Weise deutet und wenn man die Begriffe und Ausdrucksweisen der Gruppentheorie hinzunimmt. Sehen wir nun zu, welche Gruppen des dreifach ausgedehnten Raumes den in \mbox{\hyperlink{lie-tg-III-de-Par-93}{§~93}} aufgestellten Forderungen genügen.

Jede der verlangten Gruppen ist reell, endlich und continuirlich, zwei Punkte haben bei ihr eine und nur eine Invariante und mehr als zwei Punkte haben keine wesentliche Invariante. Nach \mbox{\hyperlink{lie-tg-III-de-Thm-37}{Theorem~37}}, \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} ist aber jede derartige Gruppe durch eine reelle Punkttransformation ähnlich mit einer der auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} f. zusammengestellten Gruppen, es bleibt uns daher nur noch übrig, unter den dortigen Gruppen alle die auszuschliessen, die den übrigen Forderungen des \mbox{\hyperlink{lie-tg-III-de-Par-93}{§~93}} nicht entsprechen.

Diese übrigen Forderungen kommen alle darauf hinaus, dass unsre Gruppen innerhalb eines gewissen endlichen Bereichs des dreifach ausgedehnten Raumes gewisse Eigenschaften besitzen sollen. Da der Coordinatenanfang bei allen den Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} f. ein Punkt von allgemeiner Lage ist, so können wir offenbar annehmen, dass der betreffende Bereich aus allen reellen Punkten bestehe, die in einer gewissen Umgebung des Coordinatenanfangs liegen. Demnach brauchen wir nur noch zu untersuchen, welche unter den Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} f. die nachstehenden Eigenschaften besitzen:

\textit{Erstens} muss die Invariante: $J(x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2)$ zweier Punkte so beschaffen sein, dass die Relation:
\hypertarget{lie-tg-III-de-Kap-21-Eq-33}{}
\begin{equation}\tag{33}
J(x_1, y_1, z_1;\; x_2, y_2, z_2) = J(x_1^0, y_1^0, z_1^0;\; x_2^0, y_2^0, z_2^0)
\end{equation}
für jedes Paar von einander verschiedener reeller Werthsysteme: $x_1^0, y_1^0, z_1^0$ und $x_2^0, y_2^0, z_2^0$ in einer gewissen Umgebung des Coordinatenanfangs eine wirkliche Gleichung zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$ liefert.

\Folio{466}{Kapitel 21}{lie-III-later}{\PrintNumber{466}{466}}
\textit{Zweitens} muss bei Festhaltung des Coordinatenanfangs jeder beliebige Punkt $x_0, y_0, z_0$, der in einer gewissen Umgebung des Coordinatenanfangs liegt, noch in alle Punkte $x, y, z$ dieser Umgebung übergehen können, die der Gleichung:
\hypertarget{lie-tg-III-de-Kap-21-Eq-34}{}
\begin{equation}\tag{34}
J(x, y, z;\; 0, 0, 0) = J(x_0, y_0, z_0;\; 0, 0, 0)
\end{equation}
genügen und nach denen überhaupt ein continuirlicher Uebergang durch Punkte dieser Art möglich ist\EDNote{fn71}{466}{*)}{Allerdings wird in \mbox{\hyperlink{lie-tg-III-de-Par-93}{§~93}} eigentlich noch mehr verlangt, aber wir werden sehen, dass schon diese Forderung vollständig genügt.}.

\textit{Drittens} muss das Monodromieaxiom erfüllt sein.

Wir untersuchen zunächst, bei jeder einzelnen unter den Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} f., ob sie die erste unter diesen Forderungen erfüllt, thut sie das, so fragen wir, ob sie die zweite erfüllt; das Monodromieaxiom ziehen wir erst in letzter Linie in Betracht. Da übrigens die Gruppe der Euklidischen und die beiden Gruppen von Nichteuklidischen Bewegungen offenbar alle unsre Forderungen erfüllen, so lassen wir sie gleich von vornherein bei Seite.

Dass die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-21-Eq-35}{}
\begin{equation}\tag{35}
p,\; q,\; r,\; xq - yp,\; yr + zq,\; zp + xr
\end{equation}
und:
\[
p - xU,\; q - yU,\; r + zU,\; xq - yp,\; yr + zq,\; zp + xr
\]
unsre erste Forderung erfüllen, liegt auf der Hand, denn z. B. für die erste von ihnen lautet die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-33}{(33)} so:
\hypertarget{lie-tg-III-de-Kap-21-Eq-36}{}
\begin{equation}\tag{36}
\left\{\begin{gathered}
(x_2 - x_1)^2 + (y_2 - y_1)^2 - (z_2 - z_1)^2 = \\
= (x_2^0 - x_1^0)^2 + (y_2^0 - y_1^0)^2 - (z_2^0 - z_1^0)^2
\end{gathered}\right.
\end{equation}
und das ist immer eine wirkliche Gleichung zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. Dagegen erfüllen sie die zweite Forderung nicht. Für beide Gruppen hat nämlich die zugehörige Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-34}{(34)} die Form:
\hypertarget{lie-tg-III-de-Kap-21-Eq-37}{}
\begin{equation}\tag{37}
x^2 + y^2 - z^2 = x_0^2 + y_0^2 - z_0^2.
\end{equation}
Nun kann allerdings im Allgemeinen der Punkt $x_0, y_0, z_0$ nach Festhaltung des Coordinatenanfangs noch in alle reellen Punkte übergehen, die der Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-37}{(37)} genügen, aber für alle Punkte $x_0, y_0, z_0$, die auf dem Kegel zweiten Grades: $x_0^2 + y_0^2 - z_0^2 = 0$ liegen, gilt das nicht mehr; für diese Punkte erhält ja die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-37}{(37)} die Form:
\[
x^2 + y^2 - z^2 = 0
\]
und es ist klar, dass jeder solche Punkt in alle Punkte übergehen kann, die dieser Gleichung genügen, nur nicht in den Coordinatenanfang, denn der bleibt unter den gemachten Voraussetzungen in Ruhe.

\Folio{467}{Kapitel 21}{lie-III-later}{\PrintNumber{467}{467}}
Wir sehen hieraus, dass die Gruppen (35) und (36) schon auszuschliessen sind, ohne dass man das Monodromieaxiom benutzt.

Für die Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-38}{}
\begin{equation}\tag{38}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \range{c \neq 0}
\end{equation}
lässt sich die zugehörige Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-33}{(33)} in der Form:
\[
\frac{(x_2 - x_1)(y_2 - y_1)^c}{e^{\frac{1}{2}(z_1 + z_2)}} = \frac{(x_2^0 - x_1^0)(y_2^0 - y_1^0)^c}{e^{\frac{1}{2}(z_1^0 + z_2^0)}}
\]
schreiben. Ist $c$ negativ, so wird diese Gleichung zu einer Identität, sobald man $x_2^0 = x_1^0$ und $y_2^0 = y_1^0$ setzt, ist dagegen $c$ positiv, so liefert sie für jedes Paar von einander verschiedener Werthsysteme $x_1^0, y_1^0, z_1^0$ und $x_2^0, y_2^0, z_2^0$ eine wirkliche Gleichung zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. Die Gruppe (38) erfüllt daher unsre erste Forderung nur dann, wenn $c$ positiv ist.

Aber die zweite Forderung erfüllt sie auch im Falle: $c > 0$ nicht. Die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-34}{(34)} erhält nämlich für unsre Gruppe die Form:
\[
\frac{x \mathbin{.} y^c}{e^{\frac{1}{2} z}} = \frac{x_0 \mathbin{.} y_0^c}{e^{\frac{1}{2} z_0}},
\]
es müsste also nach Festhaltung des Coordinatenanfangs der Punkt $x_0, y_0, z_0$ noch alle Lagen $x, y, z$ in einer gewissen Umgebung des Coordinatenanfangs annehmen können, die dieser Gleichung genügen. Für Punkte $x_0, y_0, z_0$ von allgemeiner Lage ist das allerdings der Fall. Ist jedoch z. B. $x_0 = y_0 = 0$, so müsste der Punkt $x_0, y_0, z_0$ noch in alle in einer gewissen Umgebung des Coordinatenanfangs liegenden Punkte übergehen können, die der Gleichung: $xy^c = 0$ genügen, das ist aber unmöglich, da bei Festhaltung des Coordinatenanfangs überhaupt alle Punkte der Geraden: $x = y = 0$ in Ruhe bleiben (s. \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}}).

Also ist auch die Gruppe (38) auszuschliessen, ohne dass man genöthigt wäre, das Monodromieaxiom herbeizuziehen.

Bei der Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-39}{}
\begin{equation}\tag{39}
\left\{\begin{gathered}
p,\; q,\; xp + yq + ar,\; yp - xq + r \\
(x^2 - y^2)p + 2xyq + 2(ax - y)r \\
2xyp + (y^2 - x^2)q + 2(x + ay)r
\end{gathered}\right.
\end{equation}
ist sogar schon unsre erste Forderung niemals erfüllt, die zugehörige Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-33}{(33)} liefert nämlich stets, wenn: $x_2^0 = x_1^0$, $y_2^0 = y_1^0$ gesetzt wird, keine wirkliche Gleichung zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$.

\Folio{468}{Kapitel 21}{lie-III-later}{\PrintNumber{468}{468}}
Anders ist es bei der Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{gathered}
p,\; q,\; xp + yq + r,\; yp - xq \\
(x^2 - y^2)p + 2xyq + 2xr \\
2xyp + (y^2 - x^2)q + 2yr.
\end{gathered}\right.
\end{equation}
Bei ihr lautet nämlich die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-33}{(33)} so:
\begin{gather*}
\{(x_2 - x_1)^2 + (y_2 - y_1)^2\} e^{-(z_1 + z_2)} = \\
= \{(x_2^0 - x_1^0)^2 + (y_2^0 - y_1^0)^2\} e^{-(z_1^0 + z_2^0)}
\end{gather*}
und das ist immer eine wirkliche Gleichung zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. Unsre erste Forderung ist also erfüllt; dafür aber die zweite nicht.

In der That, die Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-34}{(34)} lautet jetzt:
\[
(x^2 + y^2) e^{-z} = (x_0^2 + y_0^2) e^{-z_0},
\]
sollte daher unsre zweite Forderung erfüllt sein, so müsste zum Beispiel jeder Punkt $x_0, y_0, z_0$, für den $x_0 = y_0 = 0$ ist, nach Festhaltung des Coordinatenanfangs noch in alle Punkte $x, y, z$ übergehen können, die der Gleichung: $x^2 + y^2 = 0$ genügen, oder, da es sich um reelle Grössen handelt, den beiden Gleichungen: $x = y = 0$. Das aber ist unmöglich, weil mit dem Coordinatenanfange zugleich überhaupt alle Punkte der Geraden: $x = y = 0$ in Ruhe bleiben.

Demnach kommen auch die Gruppen (39) und (40) für uns nicht in Betracht.

Die beiden Gruppen:
\hypertarget{lie-tg-III-de-Kap-21-Eq-41}{}
\begin{equation}\tag{41}
\left\{\begin{gathered}
p,\; q,\; xq + r,\; xp + yq + cr,\; x^2 q + 2xr, \\
x^2 p + 2xyq + 2(y + cx)r
\end{gathered}\right.
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-21-Eq-42}{}
\begin{equation}\tag{42}
p,\; q,\; r,\; 2xp + yq,\; xq + yr,\; x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{equation}
erfüllen nicht einmal unsre erste Forderung; die zugehörige Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-33}{(33)} liefert nämlich beide Male keine wirkliche Gleichung zwischen $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$, sobald man $x_2^0 = x_1^0$, $y_2^0 = y_1^0$ setzt.

Die Gruppe:
\hypertarget{lie-tg-III-de-Kap-21-Eq-43}{}
\begin{equation}\tag{43}
r,\; p - yr,\; q + xr,\; xq,\; xp - yq,\; yp
\end{equation}
endlich erfüllt zwar unsre erste Forderung, nicht aber die zweite. Die zugehörige Gleichung \hyperlink{lie-tg-III-de-Kap-21-Eq-34}{(34)} lautet nämlich: $z = z_0$, demnach müsste bei Festhaltung des Coordinatenanfangs jeder andre Punkt $x_0, y_0, z_0$ noch in alle Punkte $x, y, z$ übergehen können, die auf der Ebene: $z = z_0$
\Folio{469}{Kapitel 21}{lie-III-later}{\PrintNumber{469}{469}}liegen. Dass dies nicht der Fall ist, zeigen die Punkte, für die $x_0 = y_0 = 0$ ist, denn die bleiben bei Festhaltung des Coordinatenanfangs alle in Ruhe.

Durch das Vorstehende ist bewiesen, \textit{dass die Gruppe der Euklidischen Bewegungen und die beiden Gruppen von Nichteuklidischen Bewegungen die einzigen Gruppen sind, die den in \mbox{\hyperlink{lie-tg-III-de-Par-93}{§~93}} aufgestellten Forderungen genügen; sie sind die einzigen Gruppen dieser Art selbst dann noch, wenn man das Monodromieaxiom ganz fallen lässt.}

Wir sehen hieraus, dass die \gesperrt{Helmholtz}schen Axiome zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen ausreichend sind, \textit{wenn man sie in der Weise deutet}, wie es in \mbox{\hyperlink{lie-tg-III-de-Par-92}{§~92}} und 93 geschehen ist, wir sehen aber zugleich, dass bei Zugrundelegung dieser Deutung jedenfalls das Monodromieaxiom überflüssig ist. Wenn aber einmal eines der \gesperrt{Helmholtz}schen Axiome sich als entbehrlich herausgestellt hat, so liegt es recht nahe, zu fragen, ob nicht auch noch andre Theile dieser Axiome entbehrt werden können. In \mbox{\hyperlink{lie-tg-III-de-Kap-23}{Kapitel~23}} werden wir zeigen, dass diese Frage zu bejahen ist.

Aber es giebt noch einen Punkt, der in Erwägung gezogen zu werden verdient. In \mbox{\hyperlink{lie-tg-III-de-Par-92}{§~92}} und 93 haben wir die \gesperrt{Helmholtz}schen Axiome in gewisser Weise gedeutet. Es liegt uns fern zu behaupten, dass diese unsre Deutung die einzig mögliche sei, wir geben vielmehr unumwunden zu, dass die bewussten Axiome verschiedene Deutungen zulassen. Das liegt in der Natur der Sache: Herr v. \gesperrt{Helmholtz}, dem die Begriffe und die ausgebildete Kunstsprache der Gruppentheorie nicht zu Gebote standen, musste sich mit langen Umschreibungen helfen, durch die er doch nicht allen denkbaren Ausnahmen gerecht werden konnte; daher ist es ganz erklärlich, dass seine Axiome, je sorgfältiger man sie durchdenkt, um so vieldeutiger erscheinen. Wenn wir nun auch nicht die einzig mögliche Deutung der \gesperrt{Helmholtz}schen Axiome gegeben zu haben behaupten, so glauben wir doch, dass wir ihnen die günstigste Deutung untergelegt haben, die mit ihrem Wortlaute verträglich ist; manchem Leser mögen wir sogar schon zu viel in sie hineingelegt haben.

Wir wollen nicht näher auf die verschiedenen Auffassungen eingehen, die bei den \gesperrt{Helmholtz}schen Axiomen möglich sind; nur eins wollen wir noch kurz besprechen.

Wie man nämlich auch diese Axiome deuten möge, es wird im Wesentlichen stets darauf ankommen, ob man aus ihnen herausliest, dass sie innerhalb eines gewissen Bereichs ausnahmelos gelten sollen, oder ob man annimmt, dass sie nur im Allgemeinen, also für Punkte
\Folio{470}{Kapitel 21}{lie-III-later}{\PrintNumber{470}{470}}von allgemeiner gegenseitiger Lage gelten sollen. Wir haben uns in \mbox{\hyperlink{lie-tg-III-de-Par-92}{§~92}} und 93 für die erste Auffassung entschieden, aber auch die zweite hat eine gewisse Berechtigung, wenigstens bei dem dritten \gesperrt{Helmholtz}schen Axiome, dem Axiome über die freie Beweglichkeit. Um zu zeigen, welchen Einfluss diese Auffassung auf die Tragweite der \gesperrt{Helmholtz}schen Axiome hat, wollen wir zum Schluss noch untersuchen, was herauskommt, wenn die \gesperrt{Helmholtz}schen Axiome nur für Punkte von allgemeiner gegenseitiger Lage erfüllt sind. Wir werden sehen, dass diese Axiome dann nicht einmal mit Hinzunahme des Monodromieaxioms zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen hinreichen.

Soll eine reelle Gruppe die \gesperrt{Helmholtz}schen Axiome nur für Punkte von allgemeiner gegenseitiger Lage erfüllen, so muss sie, wenn zunächst vom Monodromieaxiom abgesehen wird, die folgenden Eigenschaften besitzen: Wird ein Punkt von allgemeiner Lage festgehalten, so bewegt sich jeder andre Punkt von allgemeiner Lage frei auf einer Fläche; werden zwei Punkte von allgemeiner gegenseitiger Lage festgehalten, so bewegt sich jeder dritte Punkt von allgemeiner Lage frei auf einer Curve; werden drei Punkte von allgemeiner gegenseitiger Lage festgehalten, so bleiben alle Punkte in Ruhe. Es ist klar, dass die auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} f. zusammengestellten Gruppen alle diese Forderungen erfüllen und dass sie die einzigen sind, die das thun.

Nehmen wir nun das Monodromieaxiom hinzu, so werden dadurch eine ganze Anzahl von den bewussten Gruppen ausgeschlossen, weil sie das Monodromieaxiom nicht erfüllen; es bleiben aber nicht blos die Euklidischen und die Nichteuklidischen Bewegungen übrig, sondern ausserdem noch eine Gruppe, nämlich die Gruppe 7 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}}. Von dieser Gruppe haben wir auf \mbox{\hyperlink{lie-tg-III-de-S-457}{S.~457}} ff. gezeigt, dass sie das \gesperrt{Helmholtz}sche Monodromieaxiom vollständig befriedigt. Das Monodromieaxiom genügt daher unter den gemachten Voraussetzungen nicht, um auch diese Gruppe auszuschliessen.

Alles in Allem können wir die Ergebnisse unsers gegenwärtigen Paragraphen kurz so aussprechen:

\textit{Die Euklidischen und die Nichteuklidischen Bewegungen werden durch die Helmholtzschen Axiome vollständig charakterisirt, wenn man diese Axiome so deutet, dass sie innerhalb eines gewissen Bereiches für alle Punkte ohne Ausnahme erfüllt sein sollen; deutet man sie aber so, dann ist das Monodromieaxiom überflüssig. Verlangt man jedoch nur, dass die Helmholtzschen Axiome für Punkte von allgemeiner gegenseitiger Lage erfüllt seien, so sind sie nicht genügend, um die Euklidischen und die Nichteuklidischen Bewegungen}
\Folio{471}{Kapitel 22}{lie-III-later}{\PrintNumber{471}{471}}\textit{zu charakterisiren, sie reichen dann nicht einmal bei Mitnahme des Monodromieaxioms aus.}

Wir haben gesehen, dass die \gesperrt{Helmholtz}schen Axiome zwar zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen hinreichen, wenn man sie in gewisser Weise deutet, dass sie aber, wenn man sie so deutet, überflüssige Bestandtheile enthalten und infolgedessen keine wirkliche Lösung des \gesperrt{Riemann-Helmholtz}schen Problems darstellen. Wir werden jetzt in den beiden nächsten Kapiteln das \gesperrt{Riemann-Helmholtz}sche Problem von Neuem behandeln und es in zwei verschiedenen Weisen lösen, nämlich in \mbox{\hyperlink{lie-tg-III-de-Kap-22}{Kapitel~22}} durch Aufstellung gewisser Axiome, die sich auf unendlich benachbarte Punkte beziehen, und in \mbox{\hyperlink{lie-tg-III-de-Kap-23}{Kapitel~23}} durch Axiome über endlich von einander entfernte Punkte.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{22}{Erste Lösung des Riemann-Helmholtzschen Problems.}{Kapitel 22. Erste Lösung des Riemann-Helmholtzschen Problems.}

Das \gesperrt{Riemann-Helmholtz}sche Problem, wie wir es auf \mbox{\hyperlink{lie-tg-III-de-S-397}{S.~397}} formulirt haben, verlangt die Angabe solcher Eigenschaften, die der Schaar der Euklidischen und den beiden Schaaren von Nichteuklidischen Bewegungen gemeinsam sind und durch die sich diese drei Schaaren vor allen andern möglichen Schaaren von Bewegungen auszeichnen.

An und für sich ist diese Aufgabe unbestimmt, wir bestimmen sie daher von vornherein näher durch die Forderung, dass der Inbegriff der anzugebenden Eigenschaften zur Charakterisirung unsrer drei Schaaren nicht blos hinreichend sei, sondern auch nothwendig, das heisst, dass nicht schon ein Theil der betreffenden Eigenschaften jene drei Schaaren von Bewegungen vollständig charakterisire. Aber auch in dieser bestimmteren Fassung lässt die Aufgabe noch sehr verschiedene Lösungen zu, da man in der Auswahl der verlangten Eigenschaften sonst keiner Beschränkung weiter unterworfen ist.

Unter den Eigenschaften, die unsern drei Schaaren von Bewegungen gemeinsam sind, liegt uns am nächsten die, dass jede der drei Schaaren eine reelle continuirliche Gruppe bildet, deren Transformationen paarweise invers sind. Wir nehmen daher diese Eigenschaft von vornherein als etwas Gegebenes\EDNote{fn72}{471}{*)}{Wir wollen nicht unerwähnt lassen, dass es sehr gut möglich ist, andre Forderungen aufzustellen, aus denen die Gruppeneigenschaft folgt. Aber man darf wohl behaupten, dass es naturgemäss ist, die Forderung der Gruppeneigenschaft von vornherein aufzustellen. In dem Begriffe der Bewegung liegt es ja, dass man zwei Bewegungen nach einander ausführen kann, und hieraus folgt unmittelbar, dass der Inbegriff der Transformationen, welche die im Raume durch Bewegung möglichen Ortsveränderungen darstellen, eine Gruppe bildet. Wir fügen nur noch die Voraussetzung hinzu, dass die Gruppe continuirlich ist und aus paarweise zu einander inversen Transformationen besteht. Uebrigens haben wir ja in \mbox{\hyperlink{lie-tg-III-de-Kap-21}{Kap.~21}} eine Lösung gegeben, die die Gruppeneigenschaft nicht benutzt.} an und brauchen nun blos
\Folio{472}{Kapitel 22}{lie-III-later}{\PrintNumber{472}{472}}noch zu fragen: \textit{Durch welche Eigenschaften sind die Gruppe der Euklidischen und die beiden Gruppen von Nichteuklidischen Bewegungen unter allen reellen continuirlichen Gruppen mit paarweise inversen Transformationen ausgezeichnet?} Der Bequemlichkeit wegen lassen wir im Folgenden die Worte „mit paarweise inversen Transformationen“ immer weg, sie sind daher jedesmal mit hinzuzudenken.%
In dem gegenwärtigen Kapitel werden wir diese Frage in der Weise beantworten, dass wir uns auf solche Eigenschaften unsrer drei Gruppen beschränken, die sich auf unendlich benachbarte Punkte beziehen. Wir werden einen neuen Begriff einführen, nämlich den Begriff \textit{der freien Beweglichkeit im Infinitesimalen} und werden zeigen, dass jede reelle continuirliche Gruppe eines Raumes von mehr als zwei Dimensionen, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt, durch eine reelle Punkttransformation dieses Raumes entweder mit der Gruppe der Euklidischen oder mit einer der beiden Gruppen von Nichteuklidischen Bewegungen des betreffenden Raumes ähnlich ist. Damit ist dann bewiesen, dass die Eigenschaften, die wir in dem Begriffe der freien Beweglichkeit im Infinitesimalen zusammengefasst haben, solche charakteristische Eigenschaften sind, wie wir sie suchen\EDNote{fn73}{472}{*)}{Das Folgende ist eine Neubearbeitung der \gesperrt{Lie}schen Abhandlung auf S.~284---321 der Leipziger Berichte von 1890.}.

In \mbox{\hyperlink{lie-tg-III-de-Par-97}{§~97}} betrachten wir zunächst die Ebene, in der allerdings der Begriff der freien Beweglichkeit im Infinitesimalen noch nicht zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen hinreicht. In \mbox{\hyperlink{lie-tg-III-de-Par-98}{§~98}} behandeln wir den gewöhnlichen dreifach ausgedehnten Raum und in \mbox{\hyperlink{lie-tg-III-de-Par-99}{§~99}} den Raum von beliebig vielen Dimensionen. In \mbox{\hyperlink{lie-tg-III-de-Par-100}{§~100}} endlich gehen wir kurz auf die Beziehungen ein, die zwischen unsern Entwicklungen und denen \gesperrt{Riemanns} bestehen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{97}

Es sei $\mathfrak{G}$ eine reelle continuirliche Gruppe irgend eines Raumes und $F$ sei eine beliebige Figur in diesem Raume. Wenn dann $\mathfrak{G}$ eine
\Folio{473}{Kapitel 22}{lie-III-later}{\PrintNumber{473}{473}}reelle continuirliche Untergruppe mit mindestens einem Parameter enthält, bei der die Figur $F$ invariant bleibt, so wollen wir sagen, dass bei der Gruppe $\mathfrak{G}$ nach Festhaltung von $F$ noch continuirliche Bewegung möglich sei. Wenn dagegen die grösste continuirliche Untergruppe von $\mathfrak{G}$, die $F$ invariant lässt, blos aus der identischen Transformation besteht, so sagen wir, dass nach Festhaltung von $F$ keine continuirliche Bewegung mehr möglich sei.

Unter Benutzung dieser Ausdrucksweise definiren wir nunmehr, was wir in der Ebene unter freier Beweglichkeit im Infinitesimalen verstehen:

\textbf{Definition.} \textit{Eine reelle continuirliche Gruppe der Ebene besitzt in dem reellen Punkte $P$ freie Beweglichkeit im Infinitesimalen, wenn sie die folgenden Forderungen erfüllt: Nach Festhaltung von $P$ soll noch continuirliche Bewegung möglich sein, dagegen soll keine continuirliche Bewegung mehr möglich sein, sobald man ausser $P$ noch ein beliebiges reelles Linienelement durch $P$ festhält.}

Wir suchen jetzt alle reellen continuirlichen Gruppen der Ebene, die in irgend einem reellen Punkte \textit{von allgemeiner Lage} freie Beweglichkeit im Infinitesimalen besitzen.

Es sei $G$ eine Gruppe von der verlangten Beschaffenheit und $P$ sei der reelle Punkt von allgemeiner Lage, in dem $G$ freie Beweglichkeit im Infinitesimalen besitzt. Ist dann $g$ die grösste continuirliche Untergruppe von $G$, bei der $P$ in Ruhe bleibt, so muss sich bei $g$ jedes durch $P$ gehende reelle Linienelement continuirlich um $P$ drehen können; denn wäre dies nicht der Fall, so liesse $g$ mindestens eines dieser Linienelemente in Ruhe, $g$ wäre also die grösste continuirliche Untergruppe von $G$, bei der der Punkt $P$ und das betreffende Linienelement invariant bliebe, es müsste demnach auf die identische Transformation zusammenschrumpfen, während wir doch voraussetzen, dass nach Festhaltung von $P$ noch continuirliche Bewegung möglich sei.

Hieraus folgt sofort, dass $G$ nicht nur transitiv, sondern sogar reell-primitiv\EDNote{fn74}{473}{*)}{Als reell-primitiv bezeichnen wir der Kürze wegen jede reelle Gruppe, die primitiv ist, sobald man sich auf das Reelle beschränkt, wenn sie auch im complexen Gebiete imprimitiv sein sollte (vgl. \mbox{\hyperlink{lie-tg-III-de-S-363}{S.~363}}).} ist. Wäre es nämlich intransitiv oder reell-imprimitiv, so liesse es eine reelle Curvenschaar: $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant, mit jedem reellen Punkte $x, y$ von allgemeiner Lage bliebe daher zugleich das hindurchgehende reelle Linienelement: $dx : dy$ in Ruhe, das durch
\Folio{474}{Kapitel 22}{lie-III-later}{\PrintNumber{474}{474}}die Gleichung: $\varphi_x dx + \varphi_y dy = 0$ bestimmt wäre; da aber bei Festhaltung des Punktes $P$, der ja auch von allgemeiner Lage ist, kein hindurchgehendes reelles Linienelement in Ruhe bleibt, so gelangten wir hiermit zu einem Widerspruch.

Es ist ferner leicht zu erkennen, dass unsre Gruppe $G$ dreigliedrig ist. In der That, wenn man den Punkt $P$ und ein beliebiges hindurchgehendes reelles Linienelement festhält, so ist keine continuirliche Bewegung mehr möglich, es bleibt also kein willkürlicher Parameter in der Gruppe mehr übrig. Da überdies $P$ als Punkt von allgemeiner Lage wegen der Transitivität der Gruppe $\infty^2$ verschiedene Lagen annehmen kann und da nach Festhaltung von $P$ die reellen Linienelemente durch $P$ sich alle noch continuirlich um $P$ drehen können, so liefert das Festhalten des Punktes und des Linienelements gerade \textit{drei} Bedingungen für die Parameter von $G$, die Zahl dieser Parameter ist mithin gleich \textit{drei}. Nun aber haben wir alle dreigliedrigen reellen reell-primitiven Gruppen der Ebene bereits auf \mbox{\hyperlink{lie-tg-III-de-S-370}{S.~370}} ff. bestimmt, also erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{38} \gesperrt{\textit{Besitzt eine reelle continuirliche Gruppe der Ebene in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen, so ist sie dreigliedrig und durch eine reelle Punkttransformation dieser Ebene ähnlich entweder mit der dreigliedrigen reellen continuirlichen projectiven Gruppe des Kegelschnitts:}}
\[
x^2 + y^2 + 1 = 0
\]
\gesperrt{\textit{oder mit der reellen continuirlichen projectiven Gruppe des Kegelschnitts:}}
\[
x^2 + y^2 - 1 = 0
\]
\gesperrt{\textit{oder mit einer dreigliedrigen projectiven Gruppe von der Form:}}
\[
p,\; q,\; yp - xq + c(xp + yq),
\]
\gesperrt{\textit{wo $c$ eine reelle Constante bedeutet.}}

An den hier gefundenen Gruppen ist zunächst bemerkenswerth, dass sie alle in sämmtlichen reellen Punkten eines gewissen Theils der Ebene freie Beweglichkeit im Infinitesimalen besitzen, während wir nur verlangt hatten, dass sie diese Eigenschaft in \textit{einem} reellen Punkte von allgemeiner Lage besässen. Diese Erscheinung hat ihren Grund darin, dass jede Gruppe die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt, diese Eigenschaft auch in allen reellen Punkten hat, die in einer gewissen Umgebung des betreffenden Punktes liegen.

Andrerseits zeigen die gefundenen Gruppen, dass in der Ebene
\Folio{475}{Kapitel 22}{lie-III-later}{\PrintNumber{475}{475}}die freie Beweglichkeit im Infinitesimalen noch nicht genügt, um die Gruppe der Euklidischen und die beiden Gruppen von Nichteuklidischen Bewegungen zu charakterisiren, denn ausser diesen drei Gruppen besitzt ja noch jede Gruppe von der Form:
\[
p,\; q,\; yp - xq + c(xp + yq) \range{c \gtrless 0}
\]
in jedem reellen, nicht unendlich fernen Punkte freie Beweglichkeit im Infinitesimalen. Will man diese Gruppen ausschliessen, um nur die Euklidischen und die Nichteuklidischen Bewegungen zu behalten, so muss man ein besondres Axiom aufstellen. Diese Bemerkung deckt sich jedoch nicht mit Herrn v. \gesperrt{Helmholtzs} Bemerkung, dass in der Ebene die Euklidischen und die beiden Nichteuklidischen Gruppen nicht die einzigen sind, bei denen zwei Punkte nur eine und mehr als zwei Punkte keine wesentliche Invariante haben.

Wir vervollständigen nunmehr die gewonnenen Ergebnisse, indem wir auch alle reellen continuirlichen \textit{projectiven} Gruppen der Ebene aufsuchen, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzen. Die Bekanntschaft mit diesen Gruppen wird uns nachher bei der Betrachtung des dreifach ausgedehnten Raumes von Nutzen sein.

Genau wie oben erkennen wir zunächst, dass jede projective Gruppe der Ebene, die unsern Forderungen genügt, dreigliedrig und transitiv ist. Aus unsrer Aufzählung der dreigliedrigen projectiven Gruppe der Ebene (s. \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}}) ergiebt sich weiter, dass jede der verlangten Gruppen entweder einen Kegelschnitt oder einen Punkt invariant lässt.

Bleibt ein Kegelschnitt invariant, so muss dessen Gleichung reell sein, denn sonst bliebe auch der conjugirt imaginäre Kegelschnitt invariant und unsre Gruppe könnte daher nicht dreigliedrig sein. Da nun jeder Kegelschnitt, dessen Gleichung reell ist, durch eine reelle projective Transformation auf eine der beiden Formen: $x^2 + y^2 \pm 1 = 0$ gebracht werden kann, so ist dieser Fall schon erledigt.

Bleibt andrerseits ein Punkt invariant, so kann der nicht reell sein, denn sonst könnte sich, wenn ein reeller Punkt von allgemeiner Lage festgehalten würde, nicht jedes hindurchgehende reelle Linienelement um ihn drehen, es gäbe also keinen reellen Punkt von allgemeiner Lage, in dem die Gruppe freie Beweglichkeit im Infinitesimalen besässe. Der invariante Punkt ist demnach imaginär und es bleibt zugleich der conjugirt imaginäre Punkt sowie die reelle Verbindungsgerade beider in Ruhe. Verlegen wir daher die beiden invarianten
\Folio{476}{Kapitel 22}{lie-III-later}{\PrintNumber{476}{476}}Punkte durch eine reelle projective Transformation in die beiden Kreispunkte, so verwandelt sich unsre Gruppe in eine dreigliedrige Untergruppe der viergliedrigen Gruppe:
\hypertarget{lie-tg-III-de-Kap-22-Eq-1}{}
\begin{equation}\tag{1}
p,\; q,\; yp - xq,\; xp + yq,
\end{equation}
wir brauchen somit nur noch alle dreigliedrigen Untergruppen dieser Gruppe aufzusuchen, die unsre Forderung erfüllen.

Besitzt eine dreigliedrige reelle Untergruppe $G$ von \hyperlink{lie-tg-III-de-Kap-22-Eq-1}{(1)} in dem reellen Punkte $x_0, y_0$ von allgemeiner Lage freie Beweglichkeit im Infinitesimalen, so werden, wenn man diesen Punkt festhält, die $\infty^1$ reellen Linienelemente: $dx : dy$ durch ihn eingliedrig transformirt. Denken wir uns daher den Punkt: $x_0, y_0$ durch eine reelle Transformation der zweigliedrigen Gruppe: $p, q$ in den Coordinatenanfang verlegt, so bekommt $G$ eine neue Form, in der es jedenfalls eine infinitesimale Transformation von der Gestalt:
\hypertarget{lie-tg-III-de-Kap-22-Eq-2}{}
\begin{equation}\tag{2}
yp - xq + c(xp + yq)
\end{equation}
enthält, denn: $xp + yq$ lässt überhaupt jedes Linienelement durch den Coordinatenanfang in Ruhe. Ausserdem enthält $G$ als transitive Gruppe noch zwei infinitesimale Transformationen von der Form:
\[
p + \alpha(xp + yq),\quad q + \beta(xp + yq).
\]
Combinirt man nun die mit \hyperlink{lie-tg-III-de-Kap-22-Eq-2}{(2)}, so ergiebt sich:
\[
-q + cp,\quad p + cq
\]
und da $c$ reell ist, $G$ aber blos drei unabhängige infinitesimale Transformationen enthalten kann, lässt sich schliessen, dass $\alpha$ und $\beta$ beide verschwinden, dass also $G$ die Form:
\[
p,\; q,\; yp - xq + c(xp + yq)
\]
besitzt. Mithin gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{22}{1} \textit{Besitzt eine reelle continuirliche projective Gruppe der Ebene in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen, so ist sie dreigliedrig und durch eine reelle projective Transformation der Ebene mit einer der in \mbox{\hyperlink{lie-tg-III-de-Thm-38}{Theorem~38}} angegebenen projectiven Gruppen ähnlich.}

Unter den in \mbox{\hyperlink{lie-tg-III-de-Thm-38}{Theorem~38}} zusammengestellten projectiven Gruppen giebt es zwei, die in gewissen reellen Punkten der Ebene keine freie Beweglichkeit im Infinitesimalen besitzen, nämlich erstens die Gruppe des Kegelschnitts: $x^2 + y^2 - 1 = 0$ und zweitens die Gruppe: $p,\allowbreak{} q,\allowbreak{} yp - xq + c(xp + yq)$. Bei der ersten findet in allen reellen Punkten des Kegelschnitts und in allen ausserhalb des Kegelschnitts liegenden reellen Punkten keine freie Beweglichkeit im Infinitesimalen statt, bei der zweiten in allen reellen Punkten der unendlich fernen
\Folio{477}{Kapitel 22}{lie-III-later}{\PrintNumber{477}{477}}Geraden. Dagegen giebt es bei der Gruppe des Kegelschnitts: $x^2 + y^2 + 1 = 0$ keine derartigen Ausnahmepunkte. Also:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{39} \gesperrt{\textit{Besitzt eine reelle continuirliche projective Gruppe ohne Ausnahme in allen reellen Punkten der Ebene freie Beweglichkeit im Infinitesimalen, so ist sie dreigliedrig und transitiv und kann durch eine reelle projective Transformation in die dreigliedrige reelle projective Gruppe des Kegelschnitts: $x^2 + y^2 + 1 = 0$ übergeführt werden.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{98}

Die Untersuchungen des vorigen Paragraphen sollen jetzt für den gewöhnlichen dreifach ausgedehnten Raum durchgeführt werden. Wir definiren daher zunächst, was wir hier unter freier Beweglichkeit im Infinitesimalen verstehen:

\textbf{Definition.} \textit{Eine reelle continuirliche Gruppe des dreifach ausgedehnten Raumes besitzt in dem reellen Punkte $P$ freie Beweglichkeit im Infinitesimalen, wenn sie die folgenden Forderungen erfüllt: Hält man den Punkt $P$ und ein beliebiges hindurchgehendes reelles Linienelement fest, so soll stets noch continuirliche Bewegung möglich sein, hält man dagegen ausser $P$ und jenem Linienelemente noch ein beliebiges reelles Flächenelement fest, das durch beide geht, so soll keine continuirliche Bewegung mehr möglich sein} (vgl. \mbox{\hyperlink{lie-tg-III-de-S-472}{S.~472}} f.).

Wir suchen nun alle reellen continuirlichen Gruppen des $R_3$, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzen.

Es sei $G$ eine Gruppe von der verlangten Beschaffenheit und $P$ der reelle Punkt von allgemeiner Lage, in dem $G$ freie Beweglichkeit im Infinitesimalen besitzt. Hält man dann $P$ und ausserdem noch ein beliebiges reelles Linienelement durch ihn fest, so muss sich jedes durch beide gehende reelle Flächenelement noch continuirlich um das betreffende Linienelement drehen können, sonst wäre ja im Widerspruch mit unsrer Voraussetzung nach Festhaltung des bewussten Linienelements keine continuirliche Bewegung mehr möglich.

Hieraus lässt sich schliessen, dass $G$ transitiv ist. Blieben nämlich bei $G$ $\infty^1$ reelle Flächen: $\varphi(x_1,\allowbreak{} x_2,\allowbreak{} x_3) = \mathrm{const.}$ invariant, so würde $P$ zusammen mit der Tangentialebene an die durch ihn gehende Fläche: $\varphi = \mathrm{const.}$ ein reelles Flächenelement bestimmen, das sich um keines der in ihm liegenden Linienelemente drehen könnte. Blieben andrerseits $\infty^2$ reelle Curven invariant, so könnte man die auf unbegränzt viele Weisen in Schaaren von je $\infty^1$ invarianten Flächen \Folio{478}{Kapitel 22}{lie-III-later}{\PrintNumber{478}{478}}anordnen, man käme also auf den soeben als unmöglich nachgewiesenen Fall zurück.

Durch unsern Punkt $P$ gehen $\infty^2$ reelle Linienelemente: $dx_1 : dx_2 : dx_3$, die eine ebene zweifach ausgedehnte Mannigfaltigkeit bilden. Halten wir $P$ fest, so wird diese Mannigfaltigkeit durch eine reelle projective Gruppe $\mathfrak{g}$ transformirt, die offenbar so beschaffen ist, dass bei Festhaltung eines beliebigen reellen Linienelements sich jedes hindurchgehende reelle Flächenelement continuirlich um das Linienelement drehen kann, während gar keine continuirliche Bewegung mehr möglich ist, sobald man ein beliebig reelles Linienelement
und ein beliebiges hindurchgehendes reelles Flächenelement festhält. Beziehen wir nun aber die $\infty^2$ reellen Linienelemente durch $P$ projectiv auf die reellen Punkte einer Ebene, so verwandelt sich die Gruppe $\mathfrak{g}$ in eine holoedrisch isomorphe reelle projective Gruppe $\mathfrak{g}'$ dieser Ebene, zugleich aber entsprechen den reellen Flächenelementen durch $P$ die reellen Linienelemente dieser Ebene, wir erkennen daher sofort, dass die Gruppe $\mathfrak{g}'$ ohne Ausnahme in allen Punkten ihrer Ebene freie Beweglichkeit im Infinitesimalen besitzt. Nach \mbox{\hyperlink{lie-tg-III-de-Thm-39}{Theorem~39}} folgt hieraus, dass $\mathfrak{g}'$ dreigliedrig und transitiv ist und durch eine reelle projective Transformation der Ebene in die Gruppe des Kegelschnitts: $x^2 + y^2 + 1 = 0$ übergeführt werden kann. Demnach ist auch die Gruppe $\mathfrak{g}'$
transitiv und dreigliedrig und lässt einen imaginären Kegel von Linienelementen invariant, dessen Gleichung wir uns durch eine reelle lineare homogene Transformation von $dx_1, dx_2, dx_3$ auf die Form:
\hypertarget{lie-tg-III-de-Kap-22-Eq-3}{}
\begin{equation}\tag{3}
dx_1^2 + dx_2^2 + dx_3^2 = 0
\end{equation}
gebracht denken können.

Auf die Gruppe $G$ angewandt ergiebt das zunächst, dass $G$ sechsgliedrig ist. Wird nämlich der Punkt $P$, ein reelles hindurchgehendes Linienelement und ein beliebiges durch beide gehendes reelles Flächenelement festgehalten, so werden dadurch die Parameter von $G$ genau $3 + 2 + 1 = 6$ Bedingungen unterworfen, das folgt aus der Transitivität von $G$ und aus der oben geschilderten Beschaffenheit von $\mathfrak{g}$. Da nun aber unter den eben gemachten Voraussetzungen gar keine continuirliche Bewegung mehr möglich ist, so muss die Zahl dieser Parameter gerade gleich sechs sein.

Ferner ist klar, dass die sechsgliedrige transitive Gruppe $G$ nach Festhaltung von $P$ die $\infty^2$ reellen Linienelemente durch $P$ dreigliedrig transformirt und zwar derart, dass ein imaginärer Kegel zweiten Grades von Linienelementen invariant bleibt. Denken wir uns daher $P$ durch eine reelle Punkttransformation in den Coordinatenanfang \Folio{479}{Kapitel 22}{lie-III-later}{\PrintNumber{479}{479}}verlegt und sodann durch eine reelle lineare homogene Transformation in $x_1, x_2, x_3$ bewirkt, dass der $P$ zugeordnete Kegel von Linienelementen durch die Gleichung \hyperlink{lie-tg-III-de-Kap-22-Eq-3}{(3)} dargestellt wird, so bekommt $G$ eine solche neue Form, dass es in der Umgebung des Coordinatenanfangs sechs unabhängige infinitesimale Transformationen von der Form:
\begin{gather*}
p_1 + \cdots,\; p_2 + \cdots,\; p_3 + \cdots, \\
x_\mu p_\nu - x_\nu p_\mu + \alpha_{\mu\nu}(x_1 p_1 + x_2 p_2 + x_3 p_3) + \cdots \\
\range{\mu, \nu = 1, 2, 3;\; \mu < \nu}
\end{gather*}
enthält. Wegen der Sechsgliedrigkeit von $G$ müssen hier die reellen Constanten $\alpha_{\mu\nu}$ sämmtlich verschwinden, wie man sich leicht durch Combination überzeugt.

Die Gruppe $G$ gehört demnach zu den reellen Gruppen, die wir auf \mbox{\hyperlink{lie-tg-III-de-S-385}{S.~385}} ff. bestimmt haben; da sie überdies sechsgliedrig ist, so erhalten wir das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{40} \gesperrt{\textit{Besitzt eine reelle continuirliche Gruppe des dreifach ausgedehnten Raumes in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen, so ist sie sechsgliedrig und transitiv und durch eine reelle Punkttransformation dieses Raumes ähnlich entweder mit der Gruppe der Euklidischen Bewegungen dieses Raumes oder mit einer der beiden Gruppen von Nichteuklidischen Bewegungen dieses Raumes, also im zweiten Falle entweder mit der sechsgliedrigen reellen continuirlichen projectiven Gruppe, bei der die imaginäre Fläche: $x_1^2 + x_2^2 + x_3^2 + 1 = 0$ invariant bleibt oder mit der reellen continuirlichen projectiven Gruppe der reellen nichtgeradlinigen Fläche: $x_1^2 + x_2^2 + x_3^2 - 1 = 0$.}}

Wir sehen hieraus, dass im dreifach ausgedehnten Raume die freie Beweglichkeit im Infinitesimalen vollkommen genügt, um die Euklidischen und die Nichteuklidischen Bewegungen zu charakterisiren, ein neues Beispiel dafür, dass der dreifach ausgedehnte Raum sich wesentlich von dem zweifach ausgedehnten unterscheidet.

Jetzt können wir sofort auch alle reellen continuirlichen projectiven Gruppen des gewöhnlichen Raumes angeben, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzen.

Jede projective Gruppe $\mathfrak{G}$ von dieser Beschaffenheit ist nämlich durch eine reelle Punkttransformation mit einer der drei Gruppen des eben bewiesenen Theorems ähnlich. Nach Theor. 19, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}} kann aber jede dieser drei Gruppen nur durch eine projective Transformation
\Folio{480}{Kapitel 22}{lie-III-later}{\PrintNumber{480}{480}}wieder in eine projective Gruppe übergeführt werden, demnach ergiebt sich, dass die reelle Punkttransformation, durch die $\mathfrak{G}$ mit einer unsrer drei Gruppen ähnlich ist, projectiv ist. Beachten wir schliesslich noch, dass eine der Gruppen des \mbox{\hyperlink{lie-tg-III-de-Thm-40}{Theorems~40}} ohne Ausnahme in jedem reellen Punkte des Raumes freie Beweglichkeit im Infinitesimalen besitzt, während den andern beiden Gruppen diese Eigenschaft nur in einem Theile des Raumes zukommt, so können wir unser Ergebniss folgendermassen aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{41} \gesperrt{\textit{Besitzt eine reelle continuirliche projective Gruppe des gewöhnlichen dreifach ausgedehnten Raumes ohne Ausnahme in allen reellen Punkten dieses Raumes freie Beweglichkeit im Infinitesimalen, so ist sie sechsgliedrig und transitiv und besteht aus allen reellen projectiven Transformationen, bei denen eine nicht ausgeartete imaginäre Fläche zweiten Grades invariant bleibt, die durch eine reelle Gleichung dargestellt wird.}}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{22}{2} \textit{Besitzt eine reelle continuirliche projective Gruppe des gewöhnlichen dreifach ausgedehnten Raumes nicht in allen reellen Punkten dieses Raumes, sondern nur in allen reellen Punkten eines gewissen Bereichs freie Beweglichkeit im Infinitesimalen, so ist sie sechsgliedrig und transitiv und zwar ist sie entweder die continuirliche reelle projective Gruppe einer nicht ausgearteten reellen nichtgeradlinigen Fläche zweiten Grades oder sie ist durch eine reelle projective Transformation mit der Gruppe der Euklidischen Bewegungen ähnlich.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{99}

Bevor wir dazu übergehen die Sätze des vorigen Paragraphen auf Räume von beliebig vielen Dimensionen auszudehnen, müssen wir mit ein paar Worten gewisse Ausdrucksweisen erklären, von denen wir Gebrauch machen werden (vgl. auch \mbox{\hyperlink{lie-tg-III-de-S-338}{S.~338}}, Anm.).

Durch jeden Punkt eines $n$-fach ausgedehnten Raumes $x_1 \ldots x_n$ gehen $\infty^{n-1}$ Linienelemente: $dx_1 : \cdots : dx_n$, die eine $(n - 1)$-fach ausgedehnte projective Mannigfaltigkeit bilden. Im gewöhnlichen dreifach ausgedehnten Raume bezeichneten wir nun jedes ebene Büschel von $\infty^1$ solchen Linienelementen mit dem Namen: Flächelement,
im $R_n$ wollen wir dafür lieber sagen: Element einer Mannigfaltigkeit von zwei Dimensionen oder kürzer: $M_2$-element. Ebenso soll jedes ebene Bündel von $\infty^2$ Linienelementen als Element einer Mannigfaltigkeit von drei Dimensionen oder kurz als $M_3$-element bezeichnet werden und so weiter. Endlich wollen wir uns vorbehalten, auch für die Linienelemente die Benennung: $M_1$-elemente anzuwenden.

\Folio{481}{Kapitel 22}{lie-III-later}{\PrintNumber{481}{481}}
Nunmehr können wir definiren, was wir im $R_n$ unter freier Beweglichkeit im Infinitesimalen verstehen.

\textbf{Definition.} \textit{Eine reelle Gruppe von Punkttransformationen des $R_n$ besitzt in dem reellen Punkte $P$ freie Beweglichkeit im Infinitesimalen, wenn sie folgende Forderungen erfüllt: Wird der Punkt $P$ festgehalten, ferner ein beliebiges hindurchgehendes reelles $M_1$-element, ein beliebiges durch beide gehendes reelles $M_2$-element, ein beliebiges durch alle drei gehendes reelles $M_3$-element, und sofort, schliesslich ein beliebiges reelles $M_q$-element, das durch jedes der vorherigen Elemente geht, so soll continuirliche Bewegung möglich sein so lange aber auch nur so lange als $q < n - 1$ ist.}

Es liegt nahe zu vermuthen, dass die Sätze, die wir in \mbox{\hyperlink{lie-tg-III-de-Par-98}{§~98}} für den Raum von drei Dimensionen gefunden haben, sich auch auf jeden Raum von $n > 3$ Dimensionen übertragen lassen. Mit andern Worten, es liegt nahe zu vermuthen, dass die folgenden Sätze gelten:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{42} \gesperrt{\textit{Besitzt eine reelle continuirliche Gruppe des $R_n$ $(n \geqq 3)$ in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen, so ist sie $\frac{1}{2} n(n + 1)$-gliedrig und transitiv nnd
durch eine reelle Punkttransformation des $R_n$ ähnlich entweder mit der Gruppe der Euklidischen Bewegungen dieses Raumes oder mit einer der beiden Gruppen von Nichteuklidischen Bewegungen, also im zweiten Falle entweder mit der reellen continuirlichen projectiven Gruppe der Mannigfaltigkeit:}}
\[
x_1^2 + x_2^2 + \cdots + x_n^2 + 1 = 0
\]
\gesperrt{\textit{oder mit der reellen continuirlichen projectiven Gruppe der Mannigfaltigkeit:}}
\[
x_1^2 + x_2^2 + \cdots + x_n^2 - 1 = 0.
\]

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{43} \gesperrt{\textit{Besitzt eine reelle continuirliche \textup{projective}
Gruppe des $R_n$ $(n \geqq 3)$ ohne Ausnahme in allen reellen Punkten dieses Raumes freie Beweglichkeit im Infinitesimalen, so ist sie $\frac{1}{2} n(n + 1)$-gliedrig und transitiv und besteht aus allen reellen projectiven Transformationen, bei denen eine nicht ausgeartete imaginäre Mannigfaltigkeit zweiten Grades invariant bleibt, die durch eine reelle Gleichung dargestellt wird.}}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{22}{3} \textit{Besitzt eine reelle continuirliche projective Gruppe des $R_n$ $(n \geqq 3)$ nicht in allen reellen Punkten dieses Raumes, sondern nur in allen reellen Punkten eines gewissen Bereichs freie Beweglichkeit im Infinitesimalen, so ist sie $\frac{1}{2} n(n + 1)$-gliedrig und transitiv und zwar ist sie entweder die continuirliche reelle projective Gruppe einer nicht \Folio{482}{Kapitel 22}{lie-III-later}{\PrintNumber{482}{482}}ausgearteten reellen nichtgeradlinigen Mannigfaltigkeit zweiten Grades oder sie ist durch eine reelle projective Transformation des $R_n$ mit der Gruppe der Euklidischen Bewegungen dieses Raumes ähnlich.}

Wir werden jetzt zeigen, dass es sich wirklich so verhält. Zu dem Ende brauchen wir offenbar nur zu zeigen, dass aus der Gültigkeit unsrer Sätze in einem Raume von $n \geqq 3$ Dimensionen stets ihre Richtigkeit im Raume von $n + 1$ Dimensionen folgt; denn da unsre Sätze für $n = 3$ bereits als richtig erkannt sind, so ist damit ihre Richtigkeit für jedes $n \geqq 3$ dargethan.

Wir setzen also voraus, dass die \mbox{\hyperlink{lie-tg-III-de-Thm-42}{Theoreme~42}} und 43 und der \mbox{\hyperlink{lie-tg-III-de-Kap-22-Satz-3}{Satz~3}} für den Raum von $n \geqq 3$ Dimensionen bereits bewiesen sind. Unter dieser Voraussetzung suchen wir zunächst alle reellen continuirlichen Gruppen des $R_{n+1}$, die in irgend einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzen.

Es sei $G$ eine reelle continuirliche Gruppe des $R_{n+1}$, die in dem reellen Punkte $P$ von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt. Wird dann der Punkt $P$ festgehalten, ferner ein beliebiges reelles $M_1$-element durch ihn, ein beliebiges durch beide gehendes reelles $M_2$-element, u. s. f., endlich ein beliebiges reelles $M_{n-1}$-element, das durch alle vorigen Elemente geht, so muss sich jedes reelle $M_n$-element, das durch das festgehaltene $M_{n-1}$-element geht, noch continuirlich um dieses drehen können; denn könnte es das nicht, so wäre schon nach Festhaltung der $n - 1$ genannten Elemente keine continuirliche Bewegung mehr möglich.

Hieraus folgt, dass $G$ transitiv ist. Wäre es nämlich intransitiv, so zerfiele der $R_{n+1}$ auf eine oder sogar auf unendlich viele Weisen in $\infty^1$ invariante reelle $n$-fach ausgedehnte Mannigfaltigkeiten, es ginge daher durch den Punkt $P$, der von allgemeiner Lage ist, mindestens ein reelles $M_n$-element, das zugleich mit $P$ invariant bliebe und sich in Folge dessen um keines der in ihm liegenden reellen $M_{n-1}$-elemente continuirlich drehen könnte.

Ferner erinnern wir daran, dass die $\infty^n$ reellen $M_1$-elemente durch $P$ eine ebene $n$-fach ausgedehnte Mannigfaltigkeit bilden, die bei festgehaltenem $P$ durch eine reelle projective Gruppe $\mathfrak{g}$ transformirt wird. Die $M_1$-elemente dieser Mannigfaltigkeit denken wir uns auf die reellen Punkte eines ebenen $n$-fach ausgedehnten Raumes $R_n'$ projectiv bezogen; dabei verwandelt sich jedes $M_1$-element durch $P$ in einen Punkt des $R_n'$, jedem reellen $M_2$-element durch $P$ entspricht eindeutig umkehrbar ein reelles $M_1'$-element des $R_n'$, überhaupt entspricht jedem reellen $M_q$-element durch $P$ eindeutig umkehrbar ein reelles $M_{q-1}'$-\Folio{483}{Kapitel 22}{lie-III-later}{\PrintNumber{483}{483}}element des $R_n'$, der Gruppe $\mathfrak{g}$ endlich entspricht eine holoedrisch isomorphe reelle projective Gruppe $\mathfrak{g}'$ des $R_n'$. Halten wir nun in dem $R_n'$ einen Punkt fest, ferner ein beliebiges hindurchgehendes reelles $M_1'$-element, ein beliebiges durch beide gehendes reelles $M_2'$-element u. s. f., schliesslich ein beliebiges reelles $M_{n-2}'$-element, das durch alle vorherigen Elemente geht, so muss sich jedes reelle $M_{n-1}'$-element, das durch den Punkt und durch alle diese Elemente geht, noch continuirlich um das $M_{n-2}'$-element drehen können; sonst wäre ja bei unsrer Gruppe $G$ die Forderung der freien Beweglichkeit im Infinitesimalen in dem Punkte $P$ nicht erfüllt. Demnach besitzt die reelle projective Gruppe $\mathfrak{g}'$ des $R_n'$ ohne Ausnahme in jedem reellen Punkte des $R_n'$ freie Beweglichkeit im Infinitesimalen.

Nach unsrer Voraussetzung gilt aber in dem $n$-fach ausgedehnten Raume $R_n'$ das \mbox{\hyperlink{lie-tg-III-de-Thm-43}{Theorem~43}}, die Gruppe $\mathfrak{g}'$ ist daher $\frac{1}{2} n(n + 1)$-gliedrig und kann durch eine reelle projective Transformation des $R_n'$ auf eine solche Form gebracht werden, dass sie die imaginäre Mannigfaltigkeit zweiten Grades:
\[
x_1^{\prime 2} + x_2^{\prime 2} + \cdots + x_n^{\prime 2} + 1 = 0
\]
invariant lässt. Demnach ist auch die Gruppe $\mathfrak{g}$ $\frac{1}{2} n(n + 1)$-gliedrig und kann durch eine reelle lineare homogene Transformation der Differentiale: $dx_1 \ldots dx_{n+1}$ auf eine solche Form gebracht werden, dass sie die imaginäre Mannigfaltigkeit von $M_1$-elementen invariant lässt, die durch die Gleichung:
\hypertarget{lie-tg-III-de-Kap-22-Eq-4}{}
\begin{equation}
dx_1^2 + \cdots + dx_n^2 + dx_{n+1}^2 = 0 \tag{4}
\end{equation}
dargestellt wird.

Kehren wir jetzt zur Gruppe $G$ zurück, so erkennen wir, dass bei dieser Gruppe nach Festhaltung von $P$ die $\infty^n$ reellen $M_1$-elemente $\frac{1}{2} n(n + 1)$-gliedrig transformirt werden und zwar derart, dass eine gewisse imaginäre Mannigfaltigkeit zweiten Grades von $M_1$-elementen invariant bleibt. Denken wir uns insbesondere den Punkt $P$ durch eine reelle Punkttransformation in den Coordinatenanfang verlegt, so können wir stets durch eine reelle lineare homogene Transformation in den Veränderlichen $x_1 \ldots x_{n+1}$ erreichen, dass diese imaginäre Mannigfaltigkeit durch die Gleichung \hyperlink{lie-tg-III-de-Kap-22-Eq-4}{(4)} dargestellt wird.

Endlich ist noch zu bemerken, dass $G$ $\frac{1}{2}(n + 1)(n + 2)$-gliedrig ist. Halten wir nämlich den Punkt $P$ fest, so werden die Parameter von $G$ $n + 1$ Bedingungen unterworfen, halten wir ferner alle $\infty^n$ reellen $M_1$-elemente durch $P$ fest, so werden die Parameter von $G$ $\frac{1}{2} n(n + 1)$ weiteren Bedingungen unterworfen, denn diese $\infty^n$ $M_1$-elemente werden ja nach Festhaltung von $P$ gerade $\frac{1}{2} n(n + 1)$-gliedrig transformirt.
\Folio{484}{Kapitel 22}{lie-III-later}{\PrintNumber{484}{484}}Da nun, sobald $P$ und alle hindurchgehenden reellen $M_1$-elemente festgehalten werden, zugleich alle reellen $M_2$-, $M_3$-, $\ldots$ $M_n$-elemente durch $P$ in Ruhe bleiben und in Folge dessen gar keine continuirliche Bewegung mehr möglich ist, so muss die Parameterzahl von $G$ gerade gleich:
\[
n + 1 + \frac{n(n + 1)}{1 \mathbin{.} 2} = \frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}
\]
sein.

Nunmehr ist es leicht, $G$ zu bestimmen.

Denken wir uns nämlich die Veränderlichen $x_1 \ldots x_{n+1}$ so gewählt wie oben, also insbesondere so, dass $P$ der Coordinatenanfang wird, so enthält $G$ in der Umgebung des Coordinatenanfangs augenscheinlich $\frac{1}{2}(n + 1)(n + 2)$ unabhängige infinitesimale Transformationen von der Form:
\begin{gather*}
p_1 + \cdots, \quad \cdots, \quad p_{n+1} + \cdots, \quad x_\mu p_\nu - x_\nu p_\mu + \alpha_{\mu\nu} \sum_{1}^{n+1}{}^{\tau} x_\tau p_\tau + \cdots, \\
\range{\mu, \, \nu = 1 \ldots n + 1; \; \mu < \nu},
\end{gather*}
wo die $\alpha_{\mu\nu}$ reelle Constanten sind. Da $G$ gerade $\frac{1}{2}(n + 1)(n + 2)$-gliedrig ist, ergiebt sich überdies durch Combination sofort, dass alle $\alpha_{\mu\nu}$ verschwinden. Demnach gehört $G$ zu den reellen Gruppen, die wir auf \mbox{\hyperlink{lie-tg-III-de-S-385}{S.~385}} ff. bestimmt haben, und zwar ergiebt sich, dass $G$ durch eine reelle Punkttransformation des $R_{n+1}$ entweder in die Gruppe der Euklidischen Bewegungen dieses Raumes übergeführt werden kann oder in die reelle continuirliche projective Gruppe einer der beiden Mannigfaltigkeiten zweiten Grades:
\[
x_1^2 + \cdots + x_{n+1}^2 \pm 1 = 0.
\]

\textit{Hiermit ist bewiesen, dass, sobald das \mbox{\hyperlink{lie-tg-III-de-Thm-43}{Theorem~43}} in einem Raume von $n \geqq 3$ Dimensionen gilt, stets das \mbox{\hyperlink{lie-tg-III-de-Thm-42}{Theorem~42}} in dem Raume von $n + 1$ Dimensionen gültig ist.}

Wenn aber das \mbox{\hyperlink{lie-tg-III-de-Thm-42}{Theorem~42}} im Raume von $n + 1$ Dimensionen gilt, so gilt in diesem Raume zugleich das \mbox{\hyperlink{lie-tg-III-de-Thm-43}{Theorem~43}} und der \mbox{\hyperlink{lie-tg-III-de-Kap-22-Satz-3}{Satz~3}}.

In der That, jede reelle continuirliche projective Gruppe $\mathfrak{G}$ des $R_{n+1}$, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt, ist unter der eben gemachten Voraussetzung durch eine reelle Punkttransformation ähnlich entweder mit der Gruppe der Euklidischen Bewegungen des $R_{n+1}$, oder mit einer der beiden Gruppen von Nichteuklidischen Bewegungen dieses Raumes. Nach \mbox{\hyperlink{lie-tg-III-de-Thm-19}{Theorem~19}}, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}} ist aber diese reelle Punkttransformation nothwendig projectiv, demnach kommen wir unter der
\Folio{485}{Kapitel 22}{lie-III-later}{\PrintNumber{485}{485}}gemachten Voraussetzung ohne Weiteres auf das \mbox{\hyperlink{lie-tg-III-de-Thm-43}{Theorem~43}} und den \mbox{\hyperlink{lie-tg-III-de-Kap-22-Satz-3}{Satz~3}}.

\textit{Hiermit ist bewiesen, dass, sobald die \mbox{\hyperlink{lie-tg-III-de-Thm-42}{Theoreme~42}} und 43 und der \mbox{\hyperlink{lie-tg-III-de-Kap-22-Satz-3}{Satz~3}} in einem Raume von $n \geqq 3$ Dimensionen gelten, sie auch in dem Raume von $n + 1$ Dimensionen richtig sind. Da wir sie nun im gewöhnlichen dreifach ausgedehnten Raume schon bewiesen haben, so sind sie allgemein gültig.}

\medskip

\gesperrt{\textit{Ist also $n \geqq 3$, so sind die Gruppe der Euklidischen und die beiden Gruppen von Nichteuklidischen Bewegungen des $R_n$ vollständig durch die Forderung charakterisirt, dass sie in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen haben sollen.}}

Wir erwähnen noch, dass die vorstehenden Entwicklungen nicht blos für solche reelle Gruppen gelten, deren endliche Transformationen durch analytische Gleichungen dargestellt werden, sondern auch für solche, deren endliche Gleichungen nichtanalytisch sind, vorausgesetzt nur, dass diese Gleichungen eine gewisse Anzahl Differentiationen nach den Veränderlichen und den Parametern zulassen (s. \mbox{\hyperlink{lie-tg-III-de-S-365}{S.~365}} u. 366).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{100}

\begin{center}\gesperrt{Ueber Riemanns Habilitationsrede.}\end{center}

Die eben durchgeführten Untersuchungen über die freie Beweglichkeit im Infinitesimalen stehen in Zusammenhang mit gewissen Ueberlegungen, die \gesperrt{Riemann} in seiner Habilitationsrede angedeutet hat. Wir wollen daher überhaupt auf den Inhalt dieser Rede etwas näher eingehen, umsomehr da sie mit allen neueren Untersuchungen über die Grundlagen der Geometrie viele Berührungspunkte hat.

\gesperrt{Riemann} ist niemals leicht lesbar, aber seine berühmte Rede „Ueber die Hypothesen, welche der Geometrie zu Grunde liegen“ bietet dem Verständnisse Schwierigkeiten von ganz besonderer Art. \gesperrt{Riemann} musste seine Rede vor einer Versammlung halten, die nur zum Theil aus Mathematikern bestand, er war deshalb bestrebt, möglichst allgemein verständlich zu sein; darunter hat aber die Schärfe und Bestimmtheit des Ausdrucks an sehr vielen Stellen gelitten und die Folge ist, dass nun gerade der Mathematiker öfter in Zweifel ist, was \gesperrt{Riemann} eigentlich hat sagen wollen.

Besonders fühlbar macht sich dieser Mangel in der Darstellung da, wo \gesperrt{Riemann} über die Beweglichkeit der Figuren eines $n$-fach ausgedehnten Raumes spricht; \gesperrt{Riemann} hilft sich da mit Ausdrücken,
\Folio{486}{Kapitel 22}{lie-III-later}{\PrintNumber{486}{486}}die zwar dem Nichtmathematiker anschaulich vorkommen mögen, deren wahren Sinn aber der Mathematiker nur errathen kann.

Leider hat bis jetzt noch Niemand den Inhalt der \gesperrt{Riemann}schen Rede nach allen Seiten hin so genau untersucht, wie wir es in \mbox{\hyperlink{lie-tg-III-de-Kap-21}{Kapitel~21}} mit dem Inhalte der \gesperrt{Helmholtz}schen Abhandlung „Ueber die Thatsachen, die der Geometrie zu Grunde liegen“ gethan haben. Man hat zwar die Theorie des \gesperrt{Riemann}schen Krümmungsmasses eines $R_n$ nach \gesperrt{Riemanns} Andeutungen wiederhergestellt und hat sich überzeugt, dass das Bogenelement wirklich, sobald das \gesperrt{Riemann}sche Krümmungsmass überall constant ist, auf die von \gesperrt{Riemann} angegebene Form gebracht werden kann. Aber gerade die Betrachtungen \gesperrt{Riemanns} über die Beweglichkeit der Figuren scheinen wenig oder gar nicht beachtet worden zu sein, obwohl doch gerade diese Betrachtungen für \gesperrt{Riemanns} Auffassung der Frage nach den Grundlagen der Geometrie von ganz besonderer Wichtigkeit sind. Andrerseits giebt es auch sonst noch eine Reihe von Stellen in \gesperrt{Riemanns} Rede, deren Aufklärung dringend zu wünschen ist.

Es wäre sehr verdienstvoll, wenn sich jemand der Mühe unterzöge, \gesperrt{Riemanns} Gedankengang Schritt für Schritt zu verfolgen und die verschiedenen Fragen, die sich da aufdrängen, soweit als möglich zu beantworten. Wir beabsichtigen jedoch nicht, dies auszuführen, sondern begnügen uns mit einigen Andeutungen, die hoffentlich dazu beitragen, eine derartige Durcharbeitung der \gesperrt{Riemann}schen Gedanken anzuregen.

\medskip

Wie schon früher erwähnt, denkt sich \gesperrt{Riemann} zunächst die Punkte des $n$-fach ausgedehnten Raumes durch $n$ Coordinaten $x_1 \ldots x_n$ bestimmt. Wir sagten damals (s. \mbox{\hyperlink{lie-tg-III-de-S-394}{S.~394}}), dass \gesperrt{Riemann} dies zu beweisen versuche. Vielleicht haben wir aber damit \gesperrt{Riemann} Unrecht gethan. Man kann es auch so auffassen, dass \gesperrt{Riemann} die Bestimmbarkeit der Punkte durch Coordinaten als \textit{selbstverständlich} ansieht. Herr v. \gesperrt{Helmholtz} scheint anzunehmen, dass \gesperrt{Riemann} die betreffende Voraussetzung als Axiom aufstellt\EDNote{fn75}{486}{*)}{s. Gött. Nachr. 1868. S.~198.}.

Um innerhalb des $n$-fach ausgedehnten Raumes Massbestimmungen ausführen zu können, stellt \gesperrt{Riemann} als nächstliegende Annahme die auf, dass jede Linie, also jede einfach ausgedehnte Mannigfaltigkeit durch jede andre messbar sei\EDNote{fn76}{486}{**)}{s. \gesperrt{Riemanns} ges. Werke, 1. Ausg. S.~259 ff.}. Zur wirklichen Ausführung der Messung ist es dann nöthig einen Ausdruck für das Bogenelement
\Folio{487}{Kapitel 22}{lie-III-later}{\PrintNumber{487}{487}}zu besitzen, also einen Ausdruck für die Länge des unendlich kleinen Linienstücks zwischen zwei unendlich benachbarten Punkten $x_\nu$ und $x_\nu + dx_\nu$. Er setzt voraus, dass dieses Bogenelement eine homogene Function ersten Grades von $dx_1 \ldots dx_n$ ist, die ungeändert bleibt, sobald alle $dx_\nu$ das Zeichen wechseln, und die ausserdem noch von $x_1 \ldots x_n$ abhängt.

Es handelt sich jetzt darum, die Form des Bogenelements näher zu bestimmen. Zu diesem Zwecke nimmt \gesperrt{Riemann} ohne ein Wort der Begründung an, dass auch zwei beliebige nicht unendlich benachbarte Punkte des $R_n$ einen ganz bestimmten Abstand von einander haben, er setzt nämlich ohne Weiteres die Existenz einer Function:
\[
\Omega(x_1 \ldots x_n; \; x_1^0 \ldots x_n^0)
\]
voraus, die für alle Punkte $x_1 \ldots x_n$, die von dem Punkte $x_1^0 \ldots x_n^0$ „gleich weit abstehen“, denselben Werth hat. Es ist nicht zu ersehen, ob \gesperrt{Riemann} damit eine neue Voraussetzung hat machen wollen, oder ob er meint, dass aus der Existenz eines Bogenelementes von der angegebenen Beschaffenheit die Existenz einer solchen Function $\Omega$ folge. Das letztere ist jedenfalls nicht unmittelbar klar, denn es ist sicher, dass aus der Existenz eines Bogenelements die Existenz einer solchen Function $\Omega$ nur dann folgt, wenn durch das Bogenelement zugleich zwischen je zwei Punkten eine kürzeste Linie bestimmt ist; es müsste daher erst bewiesen werden, dass die Existenz solcher kürzesten Linien aus den vorher über das Bogenelement gemachten Voraussetzungen folgt.

\medskip

Man kann sich direct überzeugen, dass die Existenz eines Bogenelements:
\[
\omega(x_1 \ldots x_n; \; dx_1 \ldots dx_n),
\]
das eine \textit{beliebige} homogene Function ersten Grades von $dx_1 \ldots dx_n$ ist, nicht immer die Existenz einer Abstandsfunction:
\[
\Omega(x_1 \ldots x_n; \; y_1 \ldots y_n)
\]
zweier endlich von einander entfernter Punkte nach sich zieht.

Es sei nämlich $\Gamma$ die grösste continuirliche Gruppe von reellen Punkttransformationen des $R_n$, bei der das Bogenelement $\omega(x, dx)$ invariant bleibt. Dann können wir die Existenz dieses Bogenelements offenbar auch so ausdrücken, dass wir sagen: die beiden unendlich benachbarten Punkte $x_\nu$ und $x_\nu + dx_\nu$ haben $\Gamma$ gegenüber die Invariante: $\omega(x, dx)$. Zugleich würde die Existenz einer Abstandsfunction $\Omega(x, y)$ darauf hinauskommen, dass die beiden endlich von einander entfernten Punkte $x_\nu$ und $y_\nu$ der Gruppe $\Gamma$ gegenüber die Invariante $\Omega(x, y)$ hätten.

Nun aber können bei einer Gruppe die beiden unendlich benachbarten Punkte $x_\nu$ und $x_\nu + dx_\nu$ sehr gut eine Invariante von der Form $\omega(x, dx)$
\Folio{488}{Kapitel 22}{lie-III-later}{\PrintNumber{488}{488}}haben, ohne dass die beiden Punkte $x_\nu$ und $y_\nu$ eine Invariante haben. Das zeigt schon die auf \mbox{\hyperlink{lie-tg-III-de-S-457}{S.~457}} erwähnte Gruppe:
\[
q, \quad xq + r, \quad x^2 q + 2xr, \quad x^3 q + 3x^2 r, \quad p, \quad xp - zr
\]
des $R_3$. Bei dieser haben nämlich die beiden unendlich benachbarten Punkte $x, y, z$ und $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ die Invariante: $dy - z\,dx$, während zwei endlich von einander entfernte Punkte keine Invariante haben.

\medskip

Es ist freilich noch denkbar, dass sich die Sache anders verhält, wenn man mit \gesperrt{Riemann} die Voraussetzung hinzufügt, dass das Bogenelement $\omega(x, dx)$ seinen Werth nicht ändert, sobald alle $dx_\nu$ das Zeichen wechseln. In diesem Falle lässt sich aus dem eben angeführten Beispiele nichts schliessen, da die Invariante: $dz - y\,dx$ die \gesperrt{Riemann}sche Forderung nicht erfüllt. Wir wollen jedoch die hiermit angeregte Frage auf sich beruhen lassen.

\medskip

Wir fahren in dem Berichte über \gesperrt{Riemanns} Gedankengang fort.

\gesperrt{Riemann} setzt also voraus, dass es eine Function
\[
\Omega(x_1 \ldots x_n; \; x_1^0 \ldots x_n^0)
\]
giebt, die für alle von $x_1^0 \ldots x_n^0$ gleich weit entfernten Punkte denselben Werth hat. Wie es scheint, tritt hier zum ersten Male der allgemeine Begriff einer Abstandsfunction im $n$-fach ausgedehnten Raume auf.

Von der Function $\Omega$ nimmt \gesperrt{Riemann} an, dass sie als Function von $x_1 \ldots x_n$ in der Umgebung des Werthsystems: $x_1^0 \ldots x_n^0$ nach allen Seiten wächst und also für: $x_\nu = x_\nu^0$ ein Minimum hat, er nimmt weiter an, dass ihre ersten und zweiten Differentialquotienten für $x_\nu = x^{\nu 0}$ alle endlich sind. Unter diesen Voraussetzungen muss das erste Differential von $\Omega$ für $x_\nu = x_\nu^0$ verschwinden und das zweite:
\[
d^2\Omega = \sum_{\mu\nu}^{1 \ldots n} \frac{\partial^2\Omega}{\partial x_\mu \partial x_\nu}\, dx_\mu\, dx_\nu
\]
darf nach der Substitution: $x_\nu = x_\nu^0$ für kein Werthsystem: $dx_1 \ldots dx_n$ negativ werden.

\gesperrt{Riemann} beschränkt sich auf die Betrachtung des Falles, wo das Differential $d^2\Omega$ für $x_\nu = x_\nu^0$ in eine beständig positive quadratische Form von $dx_1 \ldots dx_n$ übergeht. Das Quadrat des zu dem Punkte $x_1^0 \ldots x_n^0$ gehörigen Bogenelements $ds$ kann sich dann von dem Ausdruck
\[
\sum_{\mu\nu}^{1 \ldots n} \left[ \frac{\partial^2\Omega}{\partial x_\mu \partial x_\nu} \right]_{x=x^0} dx_\mu\, dx_\nu
\]
\Folio{489}{Kapitel 22}{lie-III-later}{\PrintNumber{489}{489}}nur um einen constanten, von $x_1^0 \ldots x_n^0$ abhängigen Factor unterscheiden und das Bogenelement in einem beliebigen Punkte $x_1 \ldots x_n$ ist demnach durch eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-22-Eq-5}{}
\begin{equation}
ds^2 = \sum_{\mu\nu}^{1\ldots n} \alpha_{\mu\nu}(x_1 \ldots x_n)\, dx_\mu dx_\nu \tag{5}
\end{equation}
bestimmt, wo die $\alpha_{\mu\nu}$ reelle Functionen sind, deren Determinante nicht identisch verschwindet, und wo die rechte Seite für allgemeine Werthe von $x_1 \ldots x_n$ eine beständig positive Function von $dx_1 \ldots dx_n$ ist.

Wir haben diese Ableitung des Ausdrucks für das Bogenelement so ausführlich wiedergegeben, weil sie namentlich durch die Einführung der Abstandsfunction von besonderem Interesse ist.

Der für das Bogenelement gefundene Ausdruck erlaubt die Variationsrechnung anzuwenden, und es ergiebt sich, dass zwischen je zwei Punkten, die innerhalb eines gewissen Bereichs liegen, eine und nur eine kürzeste Linie möglich ist, die ganz diesem Bereiche angehört. Ueberdies ist klar, dass durch jeden Punkt $x_1 \ldots x_n$ nur eine kürzeste Linie geht, die ein gegebenes Linienelement: $dx_1 : \cdots : dx_n$ durch den Punkt enthält.

\gesperrt{Riemann} betrachtet nun in einem beliebigen Punkte $x_1 \ldots x_n$ ein beliebiges hindurchgehendes $M_2$-element und denkt sich durch jedes der $\infty^1$ Linienelemente dieses $M_2$-elements die hindurchgehende kürzeste Linie gelegt. Die so entstehende zweifach ausgedehnte Mannigfaltigkeit ist durch das ausgewählte $M_2$-element eindeutig bestimmt und ihr \gesperrt{Gauss}sches Krümmungsmaass hat in dem Punkte $x_1 \ldots x_n$ einen ganz bestimmten Werth. Den Werth dieses \gesperrt{Gauss}schen Krümmungsmasses, der nur von der Form (5) des angenommenen Bogenelements abhängt, bezeichnet \gesperrt{Riemann} als das Mass der Krümmung, die der $n$-fach ausgedehnte Raum mit dem Bogenelemente (5) in dem Punkte $x_1 \ldots x_n$ in der Richtung des ausgewählten $M_2$-elements hat. Er behauptet überdies, dass umgekehrt das Bogenelement (5) eines $n$-fach ausgedehnten Raumes im Allgemeinen vollständig bestimmt ist, sobald das Krümmungsmass in jedem Punkte in den Richtungen von $\frac{1}{2} n(n - 1)$ $M_2$-elementen von allgemeiner gegenseitiger Lage gegeben ist.

Unter den $n$-fach ausgedehnten Mannigfaltigkeiten, die ein Bogenelement von der obigen Form (5) haben, betrachtet \gesperrt{Riemann} insbesondere alle die, bei denen das Krümmungsmass allenthalben constant ist, bei denen es also in allen Punkten in allen hindurchgehenden $M_2$-elementen denselben Werth hat. Er sagt über sie Folgendes:

„Der gemeinsame Charakter dieser Mannigfaltigkeiten, deren
\Folio{490}{Kapitel 22}{lie-III-later}{\PrintNumber{490}{490}}Krümmungsmass constant ist, kann auch so ausgedrückt werden, dass sich die Figuren in ihnen ohne Dehnung\EDNote{fn77}{490}{*)}{Hier hätte \gesperrt{Riemann} eigentlich schon das Wort „beliebig“ hinzufügen müssen} bewegen lassen. Denn offenbar würden die Figuren in ihnen nicht beliebig verschiebbar und drehbar sein können, wenn nicht in jedem Punkte in allen Richtungen das Krümmungsmass dasselbe wäre. Andererseits aber sind durch das Krümmungsmass die Massverhältnisse der Mannigfaltigkeit vollständig bestimmt; es sind daher um einen Punkt nach allen Richtungen die Massverhältnisse genau dieselben, wie um einen andern, und also von ihm aus dieselben Constructionen ausführbar, und folglich kann in den Mannigfaltigkeiten mit constantem Krümmungsmass den Figuren jede beliebige Lage gegeben werden.“

In diesen Worten ist ausgesprochen, dass die Forderung, das Krümmungsmass solle überall constant sein, gleichbedeutend ist mit gewissen Forderungen über die Beweglichkeit der Figuren. Stellen wir diese letzteren Forderungen an die Spitze, so können wir Riemanns Gedankengang etwas präciser, wenn auch nicht völlig präcis, folgendermassen wiedergeben:

\textit{\gesperrt{Riemann} sucht unter den Mannigfaltigkeiten, deren Bogenelement die Form (5) hat, alle die auf, in denen die Figuren jede beliebige Lage erhalten können, das heisst, in denen sich die Figuren beliebig verschieben und drehen lassen, ohne Dehnung zu erleiden. Er gelangt zu dem Ergebnisse, dass die Mannigfaltigkeiten, deren Krümmungsmass allenthalben constant ist, die einzigen sind, in denen die Figuren in dieser Weise beweglich sind.}

Was ist nun aber darunter zu verstehen, dass die Figuren jede beliebige Lage erhalten können oder dass sie ohne Dehnung beliebig verschiebbar und drehbar sein sollen?

Zunächst wollen wir feststellen, was es heisst, dass die Figuren überhaupt ohne Dehnung beweglich sein sollen.

Wenn \gesperrt{Riemann} von einer Bewegung der Figuren spricht, so denkt er sich diese Bewegung unzweifelhaft als continuirlich, das zeigen namentlich die Worte „verschiebbar“ und „drehbar“, die er braucht. Nun bringt aber jede continuirliche Bewegung continuirliche Aenderungen der Coordinaten der bewegten Punkte mit sich und liefert daher eine continuirliche Schaar von $\infty^1$ reellen Transformationen:
\hypertarget{lie-tg-III-de-Kap-22-Eq-6}{}
\begin{equation}
x'_\nu = f_\nu(x_1 \ldots x_n;\; t) \range{\nu = 1 \ldots n} \tag{6}
\end{equation}
\Folio{491}{Kapitel 22}{lie-III-later}{\PrintNumber{491}{491}}der Mannigfaltigkeit $x_1 \ldots x_n$ und zwar eine Schaar, in der die identische Transformation steckt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-440}{S.~440}}). Sollen bei dieser Bewegung die Figuren keine Dehnung erleiden, so muss die Länge jeder Linie ungeändert bleiben, mit andern Worten: die $\infty^1$ Transformationen \hyperlink{lie-tg-III-de-Kap-22-Eq-6}{(6)} müssen das Bogenelement (5) invariant lassen. Umgekehrt leuchtet ein, dass jede Schaar (6) von $\infty^1$ Transformationen, die das Bogenelement (5) invariant lässt und der die identische Transformation angehört, eine continuirliche Bewegung darstellt, bei der die Figuren keine Dehnung erleiden. Demnach kommt die Forderung, dass überhaupt Bewegung der Figuren ohne Dehnung möglich sei, darauf hinaus, dass es mindestens eine continuirliche Schaar (6) von $\infty^1$ Transformationen geben soll, die das Bogenelement (5) invariant lässt und die identische Transformation enthält.

Nun bildet der Inbegriff aller reellen Transformationen, bei denen das Bogenelement (5) invariant bleibt, sicher eine Gruppe $\mathfrak{G}$ und diese Gruppe $\mathfrak{G}$ enthält stets eine gewisse continuirliche Untergruppe $G$, die in keiner grösseren continuirlichen Untergruppe von $\mathfrak{G}$ steckt. Ist dann (6) irgend eine Schaar von $\infty^1$ reellen Transformationen, die die identische Transformation enthält und die der Gruppe $G$ angehört, so bestimmt diese Schaar augenscheinlich eine continuirliche Bewegung, bei der keine Dehnung der Figuren stattfindet. Ist umgekehrt (6) eine continuirliche Bewegung, bei der keine Dehnung stattfindet, so gehört die Schaar (6) offenbar der Gruppe $G$ an. Hieraus folgt, dass $G$ durch den Inbegriff aller Bewegungen, bei denen die Figuren keine Dehnung erleiden, vollständig bestimmt ist; zugleich ist klar, dass die Transformationen von $G$ den Inbegriff aller der Lagen bestimmen, die man den Figuren durch continuirliche Bewegungen ohne Dehnung geben kann.

Was heisst es nun aber, wenn \gesperrt{Riemann} verlangt, dass die Figuren ohne Dehnung \textit{beliebig verschiebbar und drehbar} seien?

Offenbar ist das Wort „beliebig“ viel zu unbestimmt, als dass man daraus irgend welche Schlüsse ziehen könnte. Man ist also auf Vermuthungen angewiesen.

Wir glauben, dass \gesperrt{Riemann} sich die \textit{beliebige Verschiebbarkeit} der Figuren so gedacht hat, dass bei den Bewegungen, die eine Figur ausführen kann, ohne Dehnung zu erleiden, ein beliebig ausgewählter Punkt der Figur in jeden andern Punkt des Raumes übergehen kann. Bei dieser Deutung kommt die Forderung der beliebigen Verschiebbarkeit offenbar darauf hinaus, dass die oben definirte Gruppe $G$ \textit{transitiv} sein soll.

Andrerseits kann \gesperrt{Riemann} unter Drehungen jedenfalls nur solche
\Folio{492}{Kapitel 22}{lie-III-later}{\PrintNumber{492}{492}}Bewegungen verstehen, die nach Festhaltung eines beliebigen Punktes noch möglich sind. Die Forderung der \textit{beliebigen Drehbarkeit} der Figuren verstehen wir nun so, dass die allgemeinste nach Festhaltung des Coordinatenanfangs noch mögliche Bewegung ohne Dehnung von so vielen Parametern abhängen soll, als es \textit{mit der Invarianz des Ausdrucks:}
\[
\sum_{\mu\nu}^{1\ldots n} \alpha_{\mu\nu}(0 \ldots 0)\, dx_\mu dx_\nu
\]
\textit{verträglich ist}, dass also die transitive Gruppe $G$ möglichst viele Parameter enthalten soll.

Um uns über die Tragweite dieser Forderung Rechenschaft zu geben, müssen wir untersuchen, was für Bewegungen ohne Dehnung nach Festhaltung eines reellen Punktes von allgemeiner Lage noch möglich sind.

Der Einfachheit wegen nehmen wir an, dass der Coordinatenanfang ein Punkt von allgemeiner Lage sei, und denken uns überdies das Bogenelement durch eine reelle lineare homogene Transformation der $x$ auf eine solche Form gebracht, dass es für:
\[
x_1 = x_2 = \cdots = x_n = 0
\]
den Werth:
\hypertarget{lie-tg-III-de-Kap-22-Eq-7}{}
\begin{equation}
dx_1^2 + dx_2^2 + \cdots + dx_n^2 \tag{7}
\end{equation}
annimmt. Jede nach Festhaltung des Coordinatenanfangs etwa noch mögliche Bewegung ohne Dehnung wird dann durch eine Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-22-Eq-8}{}
\begin{equation}
x'_k = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu + \cdots \range{k = 1 \ldots n} \tag{8}
\end{equation}
dargestellt, bei der das Bogenelement (5) invariant bleibt; hierbei darf die Determinante der $\alpha_{k\nu}$ nicht verschwinden und die weggelassenen Glieder sind von zweiter und höherer Ordnung in den $x$.

Unter den gemachten Voraussetzungen ist klar, dass die zu (8) gehörige verkürzte Transformation:
\hypertarget{lie-tg-III-de-Kap-22-Eq-9}{}
\begin{equation}
x'_k = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu \range{k = 1 \ldots n} \tag{9}
\end{equation}
den Differentialausdruck (7) invariant lassen muss. Ferner ist leicht zu sehen, dass die Transformation \hyperlink{lie-tg-III-de-Kap-22-Eq-8}{(8)} vollständig bestimmt ist, sobald man die zugehörige verkürzte Transformation \hyperlink{lie-tg-III-de-Kap-22-Eq-9}{(9)} kennt. Die verkürzte Transformation \hyperlink{lie-tg-III-de-Kap-22-Eq-9}{(9)} giebt nämlich an, wie die $\infty^{n-1}$ Linienelemente durch den Coordinatenanfang transformirt werden. Nun
\Folio{493}{Kapitel 22}{lie-III-later}{\PrintNumber{493}{493}}geht durch jedes Linienelement $dx_1 : \cdots : dx_n$ des Coordinatenanfangs nur eine kürzeste Linie und jeder Punkt $x_1 \ldots x_n$ dieser kürzesten Linie ist vollständig bestimmt, wenn man ausser dem bewussten Linienelement noch seinen Abstand $r$ vom Coordinatenanfang kennt. Weiss man daher, dass bei der Transformation \hyperlink{lie-tg-III-de-Kap-22-Eq-8}{(8)}, die das Bogenelement (5) invariant lässt, das Linienelement: $dx_1 : \cdots : dx_n$ in das Linienelement: $dx_1' : \cdots : dx_n'$ übergeht, so ist zugleich auch die neue Lage $x_1' \ldots x_n'$ bestimmt, die der Punkt $x_1 \ldots x_n$ bei der Transformation \hyperlink{lie-tg-III-de-Kap-22-Eq-8}{(8)} erhält, $x_1' \ldots x_n'$ ist nämlich offenbar der Punkt, der auf der kürzesten Linie durch das Linienelement: $dx_1' : \cdots : dx_n'$ in der Entfernung $r$ vom Coordinatenanfange liegt.

Wir sehen hieraus, dass jede Bewegung ohne Dehnung, die nach Festhaltung des Coordinatenanfangs noch möglich ist, vollkommen bestimmt ist durch die Art und Weise, in der sie die $\infty^{n-1}$ Linienelemente durch den Coordinatenanfang bewegt. Verlangen wir daher, dass die allgemeinste nach Festhaltung des Coordinatenanfangs noch mögliche Bewegung ohne Dehnung von möglichst vielen Parametern abhänge, so kommt das darauf hinaus, zu verlangen, dass bei der Gruppe $G$ nach Festhaltung des Coordinatenanfangs die Linienelemente durch diesen Punkt durch eine projective Gruppe von möglichst grosser Gliederzahl transformirt werden.

Fassen wir die gewonnenen Ergebnisse zusammen, so können wir sagen: \textit{Wenn \gesperrt{Riemann} verlangt, dass ein beständig positives Bogenelement von der Form (5) existire und dass die Figuren des Raumes $x_1 \ldots x_n$ ohne Dehnung beliebig verschiebbar und drehbar seien, so verlangt er damit genau dasselbe, als wenn man fordert, dass das Bogenelement (5) bei einer continuirlichen Gruppe $G$ invariant bleibe, die erstens transitiv ist und die zweitens die $\infty^{n-1}$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt} (vgl. \mbox{\hyperlink{lie-tg-III-de-S-355}{S.~355}} f.).

Verbinden wir nun die Entwicklungen auf \mbox{\hyperlink{lie-tg-III-de-S-353}{S.~353}} f. mit denen auf \mbox{\hyperlink{lie-tg-III-de-S-385}{S.~385}} ff., so erkennen wir sofort, dass jede reelle Gruppe $G$ von der hier verlangten Beschaffenheit durch eine reelle Punkttransformation überführbar ist entweder in die Gruppe der Euklidischen Bewegungen des $R_n$ oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen. Die Forderungen, die \gesperrt{Riemann} an die Beweglichkeit der Figuren stellt, reichen demnach zusammen mit der Forderung eines Bogenelements hin, um diese drei Gruppen von Bewegungen zu charakterisiren.

Wir schalten zunächst noch ein paar Bemerkungen ein über die Lösung, die \gesperrt{Riemann} selbst von seinem Probleme giebt.

\Folio{494}{Kapitel 22}{lie-III-later}{\PrintNumber{494}{494}}
\gesperrt{Riemann} sagt: „Offenbar würden die Figuren nicht beliebig verschiebbar und drehbar sein können, wenn nicht in jedem Punkte in allen Richtungen das Krümmungsmass dasselbe wäre.“ Aus der Constanz des Krümmungsmasses schliesst er nun, dass die Massverhältnisse um jeden Punkt nach allen Richtungen genau dieselben sind wie um jeden andern und daraus wieder ergiebt sich, dass die Figuren ohne Dehnung beliebig verschiebbar und drehbar sind in der oben beschriebenen Weise.

Nun ist die Forderung, dass das Krümmungsmass in allen Punkten in allen Richtungen der hindurchgehenden $M_2$-elemente constant sei, offenbar nothwendig, wenn die Gruppe $G$ transitiv sein und wenn sie ausserdem so beschaffen sein soll, dass nach Festhaltung eines reellen Punktes von allgemeiner Lage noch jedes reelle $M_2$-element durch den Punkt in jedes andre übergehen kann. Ist umgekehrt die Gruppe $G$ so beschaffen, dass nach Festhaltung eines reellen Punktes von allgemeiner Lage noch jedes reelle $M_2$-element in jedes andre übergehen kann, so folgt leicht, dass die Gruppe transitiv ist und dass das Krümmungsmass in allen Punkten in allen hindurchgehenden $M_2$-elementen denselben Werth hat. Hieraus aber folgt nach \gesperrt{Riemann}, dass die Figuren beliebig ohne Dehnung verschiebbar und drehbar sind und das wieder kommt darauf hinaus, dass bei $G$ nach Festhaltung eines reellen Punktes von allgemeiner Lage die Linienelemente durch den Punkt in möglichst allgemeiner Weise transformirt werden.

Aus den \gesperrt{Riemann}schen Entwicklungen folgt demnach der Satz:

\textit{Ist $G$ die grösste reelle continuirliche Gruppe, die einen beständig positiven Differentialausdruck von der Form (5) invariant lässt, und ist diese Gruppe so beschaffen, dass bei Festhaltung eines reellen Punktes von allgemeiner Lage jedes reelle $M_2$-element durch den Punkt in jedes andre übergehen kann, so transformirt sie die $\infty^{n-1}$ Linienelemente durch diesen Punkt in möglichst allgemeiner Weise.}

\gesperrt{Riemann} setzt voraus, dass das Quadrat des Bogenelements ein beständig positiver Differentialausdruck zweiten Grades ist und fügt die Forderung hinzu, dass die Figuren, ohne Dehnung zu erleiden, beliebig verschiebbar und drehbar seien. Diese letztere Forderung ist, wenn man sie so deutet, wie wir gethan haben, gleichbedeutend mit der, dass der bewusste Differentialausdruck eine continuirliche reelle Gruppe $G$ gestatte, die transitiv ist und die reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage in möglichst allgemeiner Weise transformirt.

Es ist klar, dass die reelle Gruppe $G$ unter diesen Voraussetzungen
\Folio{495}{Kapitel 22}{lie-III-later}{\PrintNumber{495}{495}}in jedem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt. Andrerseits haben wir in \mbox{\hyperlink{lie-tg-III-de-Par-97}{§~97}}---99 bewiesen, dass jede reelle Gruppe $\mathfrak{G}$ des $R_n (n > 2)$, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt, durch eine reelle Punkttransformation entweder in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen überführbar ist. Demnach genügen die beiden \gesperrt{Riemann}schen Forderungen: Existenz eines quadratischen beständig positiven Bogenelements und beliebige Verschiebbarkeit und Drehbarkeit der Figuren zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen, vorausgesetzt dass man die beliebige Verschiebbarkeit und Drehbarkeit so deutet, wie es oben geschehen ist. Wir sehen aber zugleich, \textit{dass die Forderung der freien Beweglichkeit im Infinitesimalen zusammen mit der Forderung, dass die Bewegungen eine Gruppe bilden sollen, diese beiden anscheinend weitergehenden} \gesperrt{\textit{Riemann}}\textit{schen Forderungen vollständig ersetzt.}

Wir werden jetzt noch zeigen, dass man aus der Forderung der freien Beweglichkeit im Infinitesimalen direct die Existenz eines beständig positiven quadratischen Bogenelements schliessen kann, ohne sich auf die Entwicklungen der §\mbox{\hyperlink{lie-tg-III-de-Par-97}{§~97}}---99 zu stützen.

Zunächst kann man in wesentlich einfacherer Weise als damals zeigen, dass jede reelle \textit{projective} Gruppe, die in allen reellen Punkten des Raumes freie Beweglichkeit im Infinitesimalen besitzt, mit der reellen projectiven Gruppe einer imaginären Fläche zweiten Grades zusammenfällt, deren Gleichung reell ist.

Für die Ebene beweisen wir das wie in \mbox{\hyperlink{lie-tg-III-de-Par-97}{§~97}}. Um es allgemein zu beweisen, nehmen wir an, dass es im Raume von $n - 1 \geqq 2$ Dimensionen
bewiesen ist, und beweisen sodann, dass der Satz auch im Raume von $n$ Dimensionen gültig ist.

Ist nämlich der Satz für den Raum von $n - 1$ Dimensionen bewiesen, so ergiebt sich sofort, dass jede reelle projective Gruppe $\gamma$ des $R_n$, die in der Umgebung eines Punktes von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt, $\frac{1}{2} n(n + 1)$ Parameter hat und durch eine reelle projective Transformation auf die Form:
\begin{gather*}
p_\mu + \sum_{jk}^{1 \ldots n} \alpha_{\mu j k} x_j p_k + \sum_{\tau}^{1 \ldots n} \beta_{\mu\tau} x_\tau U \\
x_\mu p_\nu - x_\nu p_\mu + \sum_{\tau}^{1 \ldots n} \gamma_{\mu\nu\tau} x_\tau U \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \gamma_{\mu\nu\tau} + \gamma_{\nu\mu\tau} = 0)}
\end{gather*}
gebracht werden kann. Hieraus aber folgt durch Rechnungen, die sich von denen auf \mbox{\hyperlink{lie-tg-III-de-S-290}{S.~290}} ff. fast gar nicht unterscheiden, dass $\gamma$ durch eine reelle projective Transformation die Form:
\Folio{496}{Kapitel 22}{lie-III-later}{\PrintNumber{496}{496}}\[
p_\mu + c x_\mu U, \quad x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\]
erhalten kann. Soll nun $\gamma$ insbesondere in allen reellen Punkten des Raumes freie Beweglichkeit im Infinitesimalen besitzen, so muss $c$ positiv sein, folglich besteht $\gamma$ in diesem Falle bei geeigneter Wahl der Veränderlichen aus allen reellen projectiven Transformationen, die die Mannigfaltigkeit:
\[
x_1^2 + \cdots + x_n^2 + 1 = 0
\]
invariant lassen.

Hiermit ist direct bewiesen, dass unser Satz für den $R_n$ gilt, wenn er für den $R_{n-1}$ gilt, und da er in der Ebene richtig ist, so ist er allgemein bewiesen.

Betrachten wir jetzt eine beliebige Gruppe $G$ des $R_n$, die in der Umgebung eines reellen Punktes von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt. Dann ergiebt sich in derselben Weise wie auf \mbox{\hyperlink{lie-tg-III-de-S-482}{S.~482}} ff., dass $G$ transitiv und $\frac{1}{2} n(n + 1)$-gliedrig ist und dass es durch eine reelle Transformation auf die Form:
\[
p_\nu + \cdots, \quad x_\mu p_\nu - x_\nu p_\mu + \cdots \range{\mu, \nu = 1 \ldots n}
\]
gebracht werden kann.

Hieraus folgt, dass bei Festhaltung des Coordinatenanfangs die Differentiale $dx_1 \ldots dx_n$ so transformirt werden, dass der Differentialausdruck:
\hypertarget{lie-tg-III-de-Kap-22-Eq-10}{}
\begin{equation}\tag{10}
dx_1^2 + \cdots + dx_n^2
\end{equation}
invariant bleibt. Da nun der Coordinatenanfang ein Punkt von allgemeiner Lage ist und da unsre Gruppe transitiv ist, so erhalten wir überhaupt zu jedem Punkte von allgemeiner Lage einen derartigen Differentialausdruck zugeordnet und zwar finden wir den zu dem Punkte $x_1^0 \ldots x_n^0$ gehörigen Differentialausdruck, wenn wir auf den Ausdruck (10) irgend eine Transformation
\[
x_\nu' = f_\nu(x_1 \ldots x_n) \range{\nu = 1 \ldots n}
\]
ausführen, die den Coordinatenanfang in den Punkt $x_1^0 \ldots x_n^0$ überführt, und wenn wir nachher in den Coefficienten des so erhaltenen Ausdrucks die Substitution: $x_\nu' = x_\nu^0$ machen.

Die Differentialausdrücke, die auf diese Weise den Punkten des Raumes zugeordnet sind, werden bei den Transformationen unsrer Gruppe genau so unter einander vertauscht wie die Punkte selbst und daraus folgt wiederum, dass unsre Gruppe einen gewissen Differentialausdruck von der Form:
\[
\sum_{k\nu}^{1 \ldots n} \alpha_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu
\]
invariant lässt, der im Coordinatenanfang die Form (10) annimmt und daher für reelle Punkte $x_1 \ldots x_n$ von allgemeiner Lage in eine beständig positive quadratische Form von $dx_1 \ldots dx_n$ übergeht.

Hiermit ist ohne Benutzung des \mbox{\hyperlink{lie-tg-III-de-Thm-42}{Theorems~42}}, \mbox{\hyperlink{lie-tg-III-de-S-481}{S.~481}} bewiesen, dass jede reelle Gruppe, die in einem reellen Punkte von allgemeiner Lage freie Beweglichkeit im Infinitesimalen besitzt, einen beständig positiven
\Folio{497}{Kapitel 22}{lie-III-later}{\PrintNumber{497}{497}}Differentialausdruck zweiten Grades invariant lässt, es ist also gezeigt, dass man mit Hülfe des Axioms der freien Beweglichkeit im Infinitesimalen das \gesperrt{Riemann}sche Axiom über das Bogenelement ableiten kann, ohne die Gruppen, die freie Beweglichkeit im Infinitesimalen besitzen, selbst aufzustellen\EDNote{fn78}{497}{*)}{Lie hat hierauf bereits 1890 in den Leipziger Berichten hingewiesen (s. das. S.~292 Anm.).}.

Wir wollen schliesslich noch mit ein paar Worten auf eine Stelle der \gesperrt{Riemann}schen Probevorlesung eingehen, die uns in der vorliegenden Fassung unverständlich erscheint. Wir meinen die Stelle auf S.~265 seiner gesammelten Werke (1. Ausg.), wo \gesperrt{Riemann} seine Untersuchungen über die Bestimmung der Massverhältnisse einer $n$-fach ausgedehnten Grösse auf den Raum anwendet.

Das „erstens“ in den Worten: „Sie lassen sich erstens u. s. w.“ ist es zunächst, was Schwierigkeiten macht. Dieses „erstens“ weist auf ein nachfolgendes „zweitens“ hin, das auch kommt, es kommt in den Worten: „Setzt man aber zweitens u. s. w.“ Aber dieses „zweitens“ entspricht dem „erstens“ gar nicht. Während nämlich unter „erstens“ die Bedingungen angegeben werden, die zur Bestimmung der Massverhältnisse des (Euklidischen) Raumes hinreichend und nothwendig sind, wenn gewisse Voraussetzungen gemacht werden, giebt \gesperrt{Riemann} unter „zweitens“ nicht, wie man eigentlich erwarten sollte, eine andere Fassung dieser Bedingungen, sondern er führt ganz neue Voraussetzungen ein. Die Worte: „Setzt man aber zweitens u. s. w.“ entsprechen also nicht dem „erstens“, sondern den Worten: „wenn Unabhängigkeit der Linien vom Ort \ldots\ vorausgesetzt wird“. Man sieht hieraus, dass das „erstens“ mit dem „zweitens“ gar nichts zu thun hat, dass es im Grunde ganz überflüssig ist. In der That wird die ganze Stelle ziemlich klar\EDNote{fn79}{497}{**)}{Allerdings bliebe immer noch festzustellen, was die Worte „Endlich könnte man drittens u. s. w.“ bedeuten, das ist uns aber nicht gelungen. Uebrigens finden sich auch sonst noch in der \gesperrt{Riemann}schen Vorlesung Stellen, die uns mindestens unverständlich erscheinen.}, wenn man das erstens weglässt,
zwischen den Worten „vorausgesetzt wird“ und „Sie lassen sich so ausdrücken u. s. w.“ keinen Absatz macht, und endlich, wie oben angedeutet, das Wort „Euklidisch“ hinzufügt.

Nach einer Mittheilung, die wir der Güte des Herrn \gesperrt{H. Weber}, des Herausgebers der \gesperrt{Riemann}schen Werke verdanken, unterliegt es keinem Zweifel, dass \gesperrt{Riemann} wirklich das „erstens“ geschrieben hat; die Möglichkeit einer andern Lesart ist also ausgeschlossen. Es wird in Folge dessen wohl nichts andres übrig bleiben, als anzunehmen, dass hier jedenfalls ein stilistisches Versehen \gesperrt{Riemanns} vorliegt.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{498}{Kapitel 23}{lie-III-later}{\PrintNumber{498}{498}}
\LieKapitel{lie-tg-III-de}{23}{Zweite Lösung des Riemann-Helmholtzschen Problems.}{Kapitel 23. Zweite Lösung des Riemann-Helmholtzschen Problems.}

Wir erinnern zuvörderst an die in der Einleitung des vorigen Kapitels gemachten Bemerkungen (s. \mbox{\hyperlink{lie-tg-III-de-S-471}{S.~471}} f.). Den dort eingenommenen Standpunkt behalten wir auch hier bei, wir fragen also wieder nach solchen Eigenschaften, die der Gruppe der Euklidischen und den beiden Gruppen von Nichteuklidischen Bewegungen gemeinsam sind und durch die diese drei Gruppen unter allen continuirlichen Gruppen mit paarweise inversen Transformationen ausgezeichnet sind. Während aber die im vorigen Kapitel betrachteten charakteristischen Eigenschaften sich blos auf unendlich benachbarte Punkte beziehen, wollen wir jetzt nur solche Eigenschaften benutzen, die das gegenseitige Verhalten endlich von einander entfernter Punkte betreffen.

Bei \gesperrt{Riemann} wird die Unterscheidung zwischen Axiomen, die sich auf unendlich benachbarte, und solchen, die sich auf endlich von einander entfernte Punkte beziehen, noch nicht gemacht. Die von \gesperrt{Riemann} benutzten Axiome, die bei ihm freilich nicht ausdrücklich oder doch jedenfalls nicht scharf und deutlich formulirt sind, beziehen sich theils auf die eine, theils auf die andre Art von Punkten. \gesperrt{Riemanns} Forderung über die Existenz eines Bogenelements bezieht sich auf unendlich benachbarte Punkte. Aus der Existenz eines Bogenelements folgt nun aber, wie wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-487}{S.~487}} f. hervorhoben, die Existenz einer Abstandsfunction zweier endlich von einander entfernter Punkte noch nicht, so lange man nichts genaures über die Beschaffenheit des Bogenelementes weiss. Trotzdem setzt \gesperrt{Riemann} ohne nähere Begründung auch die Existenz einer solchen Abstandsfunction voraus und das ist eine Annahme, die sich auf endlich von einander entfernte Punkte bezieht. Endlich beziehen sich \gesperrt{Riemanns} allerdings sehr unbestimmt ausgedrückte Forderungen über die Beweglichkeit der Figuren ohne Dehnung offenbar auch auf endlich von einander entfernte Punkte, sie lassen sich aber wegen der besondern Beschaffenheit des Bogenelements, das \gesperrt{Riemann} aus der von ihm angenommenen Abstandsfunction ableitet, sofort auf unendlich benachbarte Punkte anwenden (vgl. \mbox{\hyperlink{lie-tg-III-de-S-490}{S.~490}} ff.).

Die Axiome des Herrn v. \gesperrt{Helmholtz} beziehen sich in der Fassung, die er ihnen am Anfang seiner Arbeit gegeben hat, auf endlich von einander entfernte Punkte; er wendet sie aber nicht blos auf solche Punkte an, sondern auch auf unendlich benachbarte, ein Verfahren, dessen Unzulässigkeit wir in \mbox{\hyperlink{lie-tg-III-de-Kap-21}{Kapitel~21}} zur Genüge dargethan haben.

\Folio{499}{Kapitel 23}{lie-III-later}{\PrintNumber{499}{499}}
Der Wesensunterschied zwischen beiden Arten von Axiomen, zwischen den auf endlich entfernte Punkte und den auf unendlich benachbarte Punkte bezüglichen, kommt in unsrer Darstellung zum ersten Male deutlich zum Ausdruck. \gesperrt{Riemann} macht allerdings Andeutungen, die auf die Vermuthung führen können, dass er ähnliche Gedanken gehabt hat, aber seine Ausdrücke\EDNote{fn80}{499}{*)}{S. seine ges. Werke, 1. Ausg., S.~267.} sind viel zu allgemein gehalten, als dass man entscheiden könnte, was er gemeint hat.

Unsre sogenannte \textit{erste} Lösung des \gesperrt{Riemann-Helmholtz}schen Problems bezieht sich nur auf unendlich benachbarte Punkte, genauer ausgedrückt: sie erledigt die Aufgabe, alle Gruppen zu bestimmen, die durch gewisse Eigenschaften im Infinitesimalen definirt sind. Allerdings muss zugestanden werden, dass die Forderung, die Bewegungen sollen eine Gruppe bilden, sich auf endlich von einander entfernte Punkte bezieht, aber eine derartige Forderung lässt sich überhaupt nicht vermeiden, da es sich bei der Betrachtung der Bewegungen nothwendig um endliche Ortsveränderungen handelt.

Unsre \textit{zweite} Lösung behandelt ein Problem, das sich nur auf endlich von einander entfernte Punkte bezieht; der Begriff der unendlich benachbarten Punkte spielt nur insofern ein, als wir verlangen, dass getrennte Punkte auch getrennt bleiben, dass also zwei endlich von einander entfernte Punkte bei allen Bewegungen endlich von einander entfernt bleiben und niemals in unendlich benachbarte Punkte übergehen\EDNote{fn81}{499}{**)}{Denselben Charakter trägt die Lösung des \gesperrt{Riemann-Helmholtz}schen Problems, die wir in \mbox{\hyperlink{lie-tg-III-de-Kap-21}{Kapitel~21}} auf Grund der \gesperrt{Helmholtz}schen Axiome gegeben haben.}.

Legt man bei dem \gesperrt{Riemann-Helmholtz}schen Probleme Axiome zu Grunde, die sich auf endlich von einander entfernte Punkte beziehen, so ist die Lösung ungleich schwieriger, als wenn man Axiome über unendlich benachbarte Punkte benutzt. Aus diesem Grunde ist unsre \textit{erste} Lösung (s. \mbox{\hyperlink{lie-tg-III-de-Kap-22}{Kap.~22}}) auch für den Raum von $n$ Dimensionen \textit{endgültig} abgeschlossen, \textit{unsre zweite Lösung dagegen}, die in dem gegenwärtigen Kapitel auseinandergesetzt wird, \textit{erledigt blos den, freilich wichtigsten Fall des Raumes von drei Dimensionen wenigstens in gewissem Sinne endgültig.} Für den Raum von $n$ Dimensionen zeigen wir nur, dass es ausreichend ist, gewisse Axiome aufzustellen, die sich auf \textit{endlich von einander entfernte} Punkte beziehen und die jedenfalls weniger verlangen als die \gesperrt{Helmholtz}schen; wir behaupten jedoch nicht, dass
\Folio{500}{Kapitel 23}{lie-III-later}{\PrintNumber{500}{500}}diese Axiome für $n > 3$ keine überflüssigen Elemente enthalten, wir erachten es sogar für wahrscheinlich, dass sie welche enthalten.

In \mbox{\hyperlink{lie-tg-III-de-Par-101}{§~101}} entwickeln wir zunächst einen allgemeinen Satz über Gruppen, bei denen zwei Punkte eine Invariante haben. In \mbox{\hyperlink{lie-tg-III-de-Par-102}{§~102}} behandeln wir sodann den Raum von drei Dimensionen, wobei uns der in \mbox{\hyperlink{lie-tg-III-de-Par-101}{§~101}} bewiesene Satz von einigem Nutzen sein wird. In \mbox{\hyperlink{lie-tg-III-de-Par-103}{§~103}} endlich erledigen wir den Fall eines Raumes von vier Dimensionen und deuten schliesslich noch an, wie man in Räumen von mehr als vier Dimensionen zum Ziele kommt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{101}

Bei der Besprechung der \gesperrt{Helmholtz}schen Arbeit erwähnten wir schon, dass man äusserst vorsichtig sein muss, wenn man daraus, wie sich endlich von einander entfernte Punkte bei einer Gruppe verhalten, auf das Verhalten unendlich benachbarter Punkte schliessen will. Damit ist jedoch nicht gesagt, dass man aus dem Verhalten jener Punkte überhaupt nicht auf das Verhalten dieser schliessen könne. Es gilt nämlich jedenfalls das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{44} \gesperrt{\textit{Haben bei einer continuirlichen, von infinitesimalen Transformationen erzeugten Gruppe des $n$-fach ausgedehnten Raumes zwei endlich von einander entfernte Punkte $x_1 \ldots x_n$ und $y_1 \ldots y_n$ eine Invariante, so haben auch zwei unendlich benachbarte Punkte $x_\nu$ und $x_\nu + dx_\nu$ der Gruppe gegenüber \textup{mindestens eine} Invariante oder schärfer ausgedrückt: die Gruppe lässt mindestens einen Ausdruck von der Form:}}
\[
J(x_1 \ldots x_n,\; dx_1 \ldots dx_n)
\]
\gesperrt{\textit{invariant.}}

Der Einfachheit wegen beweisen wir dieses Theorem zunächst für endliche continuirliche Gruppen.

Es sei:
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
eine beliebige $r$-gliedrige Gruppe und es möge:
\[
Y_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(y_1 \ldots y_n) \frac{\partial f}{\partial y_\nu}
\]
gesetzt werden. Sollen dann die beiden Punkte $x_\nu$ und $y_\nu$ eine Invariante $\Omega(x, y)$ haben, so ist nothwendig und hinreichend, dass die $r$ Gleichungen:
\Folio{501}{Kapitel 23}{lie-III-later}{\PrintNumber{501}{501}}
\hypertarget{lie-tg-III-de-Kap-23-Eq-1}{}
\begin{equation}
X_k f + Y_k f = 0 \range{k = 1 \ldots r} \tag{1}
\end{equation}
in den $2n$ Veränderlichen $x_\nu$ und $y_\nu$ eine Lösung gemein haben oder, was auf dasselbe hinauskommt, dass alle $2n$-reihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-23-Eq-2}{}
\begin{equation}
\begin{vmatrix}
\xi_{k1}(x) \ldots \xi_{kn}(x) \quad \xi_{k1}(y) \ldots \xi_{kn}(y) \\
{\scriptstyle (k = 1,\; 2 \ldots r)}
\end{vmatrix} \tag{2}
\end{equation}
identisch verschwinden.

Ist nun diese Bedingung erfüllt und setzen wir: $y_\nu = x_\nu + dx_\nu$, so ergiebt sich sofort, dass auch alle $2n$-reihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-23-Eq-2p}{}
\begin{equation}
\begin{vmatrix}
\xi_{k1}(x) \ldots \xi_{kn}(x) \quad d\xi_{k1}(x) \ldots d\xi_{kn}(x) \\
{\scriptstyle (k = 1 \ldots r)}
\end{vmatrix} \tag{2'}
\end{equation}
identisch verschwinden, demnach ist die aus $X_1 f \ldots X_r f$ durch Erweiterung (vgl. Abschn. I, S. 524 ff.) entstehende Gruppe:
\[
X_k f + \sum_{1}^{n}{}^{\nu} \left\{ \sum_{1}^{n}{}^{\tau} \frac{\partial \xi_{k\nu}(x)}{\partial x_\tau} x_\tau' \right\} \frac{\partial f}{\partial x_\nu'} \range{k = 1 \ldots r}
\]
in den $2n$ Veränderlichen $x_\nu, x_\nu'$ sicher intransitiv und lässt mindestens eine Function: $\omega(x_1 \allowbreak{}\ldots x_n,\; x_1' \allowbreak{}\ldots x_n')$ invariant. Es ist überdies leicht zu sehen, dass man diese Function $\omega$ immer so wählen kann, dass sie nicht von allen $x'$ frei ist. Haben nämlich die $r$ Gleichungen \hyperlink{lie-tg-III-de-Kap-23-Eq-1}{(1)} keine von $y_1 \ldots y_n$ freie gemeinsame Lösung, so haben offenbar auch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-23-Eq-3}{}
\begin{equation}
X_k f + \sum_{1}^{n}{}^{\nu} \left\{ \sum_{1}^{n}{}^{\tau} \frac{\partial \xi_{k\nu}(x)}{\partial x_\tau} x_\tau' \right\} \frac{\partial f}{\partial x_\nu'} = 0 \range{k = 1 \ldots r} \tag{3}
\end{equation}
keine von $x_1' \ldots x_n'$ freie Lösung gemein. Haben andrerseits die Gleichungen \hyperlink{lie-tg-III-de-Kap-23-Eq-1}{(1)} die von allen $y$ freie Lösung: $\Omega(x_1 \allowbreak{}\ldots x_n)$ gemein, so haben sie auch die von allen $x$ freie Lösung: $\Omega(y_1 \allowbreak{}\ldots y_n)$ und es ist dann augenscheinlich der Ausdruck:
\[
\sum_{1}^{n}{}^{\tau} \frac{\partial \Omega(x_1 \ldots x_n)}{\partial x_\tau} x_\tau'
\]
eine nicht von allen $x'$ freie gemeinsame Lösung der Gleichungen \hyperlink{lie-tg-III-de-Kap-23-Eq-3}{(3)}.

Hieraus folgt, dass die beiden unendlich benachbarten Punkte $x_\nu$ und $x_\nu + dx_\nu$ der Gruppe $X_1 f \ldots X_r f$ gegenüber stets eine Invariante haben, sobald die beiden Punkte $x_\nu$ und $y_\nu$ eine haben, und es ist somit die Richtigkeit unsers \mbox{\hyperlink{lie-tg-III-de-Thm-44}{Theorems~44}} für alle endlichen continuirlichen Gruppen bewiesen.

\Folio{502}{Kapitel 23}{lie-III-later}{\PrintNumber{502}{502}}
Bisher haben wir uns beim Beweise des \mbox{\hyperlink{lie-tg-III-de-Thm-44}{Theorems~44}} auf endliche continuirliche Gruppen beschränkt, es ist aber nicht schwer zu sehen, dass unser Beweis überhaupt auf alle endlichen oder unendlichen continuirlichen Gruppen anwendbar ist, die von infinitesimalen Transformationen erzeugt sind.

Ist nämlich $Xf$ die allgemeine infinitesimale Transformation einer Gruppe und hat $Yf$ dieselbe Bedeutung wie oben, so haben die beiden Punkte $x_\nu$ und $y_\nu$ dieser Gruppe gegenüber dann und nur dann eine Invariante, wenn in dem Inbegriff aller Gleichungen:
\[
Xf + Yf = 0
\]
nicht mehr als $2n - 1$ von einander unabhängige Gleichungen enthalten sind. Ist aber diese Bedingung erfüllt, so sind auch in dem Inbegriff aller Gleichungen:
\[
Xf + \sum_{1}^{n}{}^{\nu} \left\{ \sum_{1}^{n}{}^{\tau} \frac{\partial \xi_\nu(x)}{\partial x_\tau} x_\tau' \right\} \frac{\partial f}{\partial x_\nu'} = 0
\]
höchstens $2n - 1$ von einander unabhängige Gleichungen enthalten und die beiden Punkte $x_\nu$ und $x_\nu + dx_\nu$ haben infolgedessen sicher eine Invariante.

Damit ist unser Theorem allgemein bewiesen.

Weiss man schon, dass die beiden endlich von einander entfernten Punkte $x_\nu$ und $y_\nu$ bei einer gegebenen continuirlichen Gruppe die Invariante $\Omega(x, y)$ haben, so erhebt sich die Frage, ob man nicht aus $\Omega$ eine Invariante der beiden unendlich benachbarten Punkte $x_\nu$ und $x_\nu + dx_\nu$ ableiten kann; denn dass diese beiden Punkte eine Invariante haben, folgt aus \mbox{\hyperlink{lie-tg-III-de-Thm-44}{Theorem~44}}. Wir wollen uns auf die Beantwortung dieser Frage nicht weiter einlassen und nur erwähnen, dass man die gesuchte Invariante der Punkte $x_\nu$ und $x_\nu + dx_\nu$ stets dann ohne Weiteres angeben kann, wenn der Ausdruck $\Omega(x, x + dx)$ in eine gewöhnliche Potenzreihe von $dx_1 \ldots dx_n$ entwickelbar ist; man erhält nämlich dann die gewünschte Invariante, wenn man die ganze homogene Function niedrigsten Grades von $dx_1 \ldots dx_n$ aufsucht, die in der Entwicklung von $\Omega(x, x + dx)$ nach Potenzen von $dx_1 \ldots dx_n$ enthalten ist. Wenn dagegen $\Omega(x, x + dx)$ nicht in eine gewöhnliche Potenzreihe von $dx_1 \ldots dx_n$ entwickelbar ist, so kann die Invariante von $x_\nu$ und $x_\nu + dx_\nu$ nicht unmittelbar aus dem Ausdrucke $\Omega(x, x + dx)$ abgeleitet werden.

Es ist wünschenswerth ein einfaches Kriterium zu besitzen, an dem man erkennen kann, ob zwei unendlich benachbarte Punkte einer
\Folio{503}{Kapitel 23}{lie-III-later}{\PrintNumber{503}{503}}Gruppe gegenüber eine Invariante haben oder nicht. Hat man sich nämlich überzeugt, dass sie keine Invariante haben, so ist auf Grund von \mbox{\hyperlink{lie-tg-III-de-Thm-44}{Theorem~44}} unmittelbar klar, dass auch zwei endlich von einander entfernte Punkte keine Invariante haben. Wir werden deshalb zeigen, wie man zu einem derartigen Kriterium gelangt.

Wir betrachten irgend eine endliche oder unendliche continuirliche Gruppe $G$, die von infinitesimalen Transformationen erzeugt ist. Unter den infinitesimalen Transformationen von $G$, die einen Punkt $x_1^0 \ldots x_n^0$ von allgemeiner Lage invariant lassen, giebt es eine gewisse Zahl, etwa gerade $m \leqq n^2$ von einander unabhängige:
\hypertarget{lie-tg-III-de-Kap-23-Eq-4}{}
\begin{equation}
\sum_{\mu\nu}^{1 \ldots n} \alpha_{k\mu\nu} (x_\mu - x_\mu^0) \frac{\partial f}{\partial x_\nu} + \cdots \range{k = 1 \ldots m}, \tag{4}
\end{equation}
die in den $x_\mu - x_\mu^0$ von der ersten Ordnung sind und aus denen sich keine Transformation von zweiter oder höherer Ordnung in den $x_\mu - x_\mu^0$ linear ableiten lässt. Die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-4}{(4)} sind dann offenbar so beschaffen, dass sich die Glieder erster Ordnung in jeder infinitesimalen Transformation von $G$, die den Punkt $x_1^0 \ldots x_n^0$ festhält, aus den Gliedern erster Ordnung der Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-4}{(4)} linear ableiten lassen.

Hieraus folgt, dass die infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-23-Eq-5}{}
\begin{equation}
A_k f = \sum_{\mu\nu}^{1 \ldots n} \alpha_{k\mu\nu} x_\mu' \frac{\partial f}{\partial x_\nu'} \range{k = 1 \ldots m} \tag{5}
\end{equation}
in den Veränderlichen $x_1' \ldots x_n'$ ihrerseits eine $m$-gliedrige lineare homogene Gruppe erzeugen, die durch die Gruppe $G$ und den Punkt $x_1^0 \ldots x_n^0$ vollständig bestimmt ist. Diese lineare homogene Gruppe, deren Vorhandensein uns im Falle einer endlichen continuirlichen Gruppe $G$ bereits aus Abschn. I, S. 599 ff. bekannt ist, hat eine sehr einfache Bedeutung, sie giebt nämlich an, in welcher Weise die dem Punkte $x_1^0 \ldots x_n^0$ unendlich benachbarten Punkte:
\[
x_\nu^0 + dx_\nu = x_\nu^0 + x_\nu' dt \range{\nu = 1 \ldots n}
\]
bei der Gruppe $G$ transformirt werden, sobald man den Punkt $x_1^0 \ldots x_n^0$ festhält. Man erkennt das sofort, wenn man bedenkt, dass die Glieder erster Ordnung in den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-4}{(4)} die einzigen sind, bei denen die dem Punkte $x_1^0 \ldots x_n^0$ unendlich benachbarten Punkte wirklich transformirt werden\EDNote{fn82}{503}{*)}{Bisher haben wir $x_1' \ldots x_n'$ gewöhnIich als homogene Coordinaten der $\infty^{n-1}$ Linienelemente durch den Punkt $x_1^0 \ldots x_n^0$ aufgefasst, doch haben wir die hier angegebene Deutung der Gruppe (5) auch schon erwähnt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-454}{S.~454}}).}.

\Folio{504}{Kapitel 23}{lie-III-later}{\PrintNumber{504}{504}}
Haben nun die beiden unendlich benachbarten Punkte $x_\nu$ und $x_\nu + dx_\nu$ bei der Gruppe $G$ die Invariante $\omega(x_1 \allowbreak{}\ldots x_n,\; dx_1 \allowbreak{}\ldots dx_n)$, so ist klar, dass nach Festhaltung des Punktes $x_\nu^0$ die unendlich benachbarten Punkte: $x_\nu^0 + dx_\nu$ derart transformirt werden, dass der Ausdruck: $\omega(x_1^0 \allowbreak{}\ldots x_n^0,\; dx_1 \allowbreak{}\ldots dx_n)$ invariant bleibt, es ist somit in diesem Falle $\omega(x_1^0 \allowbreak{}\ldots x_n^0,\; x_1' \allowbreak{}\ldots x_n')$ eine Invariante der Gruppe (5).

Besitzt andrerseits die Gruppe (5) eine Invariante: $\varphi(x_1' \allowbreak{}\ldots x_n')$, so folgt daraus, dass zwei beliebige unendlich benachbarte Punkte bei $G$ eine Invariante haben. Ist nämlich $G$ intransitiv und $\chi(x_1 \ldots x_n)$ irgend eine Invariante von $G$, so ist der Ausdruck:
\[
\sum_{1}^{n}{}^{\nu} \frac{\partial \chi(x)}{\partial x_\nu} dx_\nu
\]
augenscheinlich eine Invariante der beiden unendlich benachbarten Punkte $x_\nu$ und $x_\nu + dx_\nu$. Ist aber $G$ transitiv, so denke man sich alle Transformationen von $G$ auf den Ausdruck:
\[
\varphi(dx_1 \ldots dx_n)
\]
ausgeführt; man erhält dann jedem Punkte des Raumes einen ganz bestimmten Ausdruck dieser Art zugeordnet und alle diese Ausdrücke werden bei den Transformationen von $G$ unter einander vertauscht, das aber heisst nichts andres, als dass es einen bei $G$ invarianten Ausdruck:
\[
\omega(x_1 \ldots x_n,\; dx_1 \ldots dx_n),
\]
giebt, dass also zwei beliebige unendlich benachbarte Punkte bei $G$ eine Invariante haben (vgl. \mbox{\hyperlink{lie-tg-III-de-S-496}{S.~496}}).

Wir sehen hieraus, dass zwei beliebige unendlich benachbarte Punkte bei $G$ dann und nur dann eine Invariante haben, wenn die vorhin definirte lineare homogene Gruppe (5) in den Veränderlichen $x_1' \ldots x_n'$ eine Invariante besitzt. Dieses Ergebniss sprechen wir so aus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{23}{1} \textit{Wünscht man zu entscheiden, ob zwei beliebige unendlich benachbarte Punkte bei einer continuirlichen, von infinitesimalen Transformationen erzeugten Gruppe eine Invariante haben, so braucht man nicht die infinitesimalen Transformationen dieser Gruppe selbst zu kennen, sondern es genügt, wenn man von den infinitesimalen Transformationen der Gruppe, die einen Punkt $x_1^0 \ldots x_n^0$ von allgemeiner Lage invariant lassen, die Glieder von erster Ordnung in den $x_\nu - x_\nu^0$ kennt.}

Besonders wichtig ist es, entscheiden zu können, ob zwei unendlich benachbarte Punkte $x_\nu$ und $x_\nu + dx_\nu$ eine Invariante $\omega(x, dx)$ besitzen, die in den $dx_\nu$ homogen von erster Ordnung ist. Haben sie
\Folio{505}{Kapitel 23}{lie-III-later}{\PrintNumber{505}{505}}nämlich eine solche Invariante, so kann man die als das Bogenelement einer Curve betrachten und findet durch Quadratur, dass jede Curve eine gewisse Länge hat.

Es ist nicht schwer festzustellen, ob eine derartige Invariante existirt oder nicht; man braucht zu diesem Zwecke offenbar blos festzustellen, ob die Gruppe (5) eine Invariante besitzt, die in den $x_\nu'$ homogen von erster Ordnung ist. Das aber ist sehr leicht.

Lässt sich aus den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-5}{(5)} die Transformation:
\[
Uf = \sum_{1}^{n}{}^{\nu} x_\nu' \frac{\partial f}{\partial x_\nu'}
\]
linear ableiten, so sind alle etwaigen Invarianten von \hyperlink{lie-tg-III-de-Kap-23-Eq-5}{(5)} homogen von nullter Ordnung und es giebt sicher keine, die homogen von erster Ordnung wäre. Lässt sich dagegen $Uf$ aus den Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-5}{(5)} nicht linear ableiten und hat die Gruppe (5) überhaupt eine Invariante, so hat sie immer auch eine, die homogen von erster Ordnung ist; denn unter den gemachten Voraussetzungen haben die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-23-Eq-5p}{}
\begin{equation}
A_k f = \sum_{\mu\nu}^{1 \ldots n} \alpha_{k\mu\nu} x_\mu' \frac{\partial f}{\partial x_\nu'} = 0 \range{k = 1 \ldots m} \tag{5'}
\end{equation}
sicher eine Lösung gemein. Da nun die Gleichung $Uf = 0$ keine Folge der Gleichungen (5') ist und da die $m$ Ausdrücke $(A_k U)$ identisch verschwinden, so ist klar, dass die Gleichungen:
\[
A_1 f = 0,\; \ldots,\; A_m f = 0,\; Uf = f
\]
ebenfalls eine Lösung gemein haben.

Man sieht hieraus, dass aus der Existenz einer Invariante zweier endlich entfernter Punkte nicht mit Sicherheit auf die Existenz eines Bogenelements geschlossen werden kann, \textit{dass also zu zwei endlich von einander entfernten Punkten sehr gut eine Abstandsfunction gehören kann, ohne dass die Curven eine Länge haben.} Wenn nämlich zwei endlich von einander entfernte Punkte eine Invariante haben, so folgt zwar aus \mbox{\hyperlink{lie-tg-III-de-Thm-44}{Theorem~44}}, dass zwei unendlich benachbarte Punkte $x_\nu$ und $x_\nu + dx_\nu$ mindestens eine Invariante haben, aber die betreffenden Invarianten können alle homogen von nullter Ordnung in den $dx_\nu$ sein, während doch die Curven nur dann eine Länge haben, wenn eine Invariante $\omega(x, dx)$ existirt, die in den $dx_\nu$ homogen von erster Ordnung ist.

Ein Beispiel hierfür liefert die dreigliedrige Gruppe:
\[
p,\; q,\; xp + yq
\]
\Folio{506}{Kapitel 23}{lie-III-later}{\PrintNumber{506}{506}}der Ebene. Bei ihr haben zwei endlich von einander entfernte Punkte eine und nur eine Invariante, nämlich:
\[
\frac{y_2 - y_1}{x_2 - x_1}
\]
und ebenso haben zwei unendlich benachbarte Punkte eine und nur eine Invariante, nämlich:
\[
\frac{dy}{dx}.
\]
Während also zu endlich von einander entfernten Punkten eine Abstandsfunction gehört, haben doch die Curven dieser Gruppe gegenüber keine Länge.

Umgekehrt sahen wir früher, dass aus der Existenz einer Invariante $\omega(x, dx)$, die in den $dx$ homogen von erster Ordnung ist, keineswegs die Existenz einer Abstandsfunction zweier endlich von einander entfernter Punkte folgt (s. \mbox{\hyperlink{lie-tg-III-de-S-487}{S.~487}} f.). Wir können das jetzt auch so ausdrücken: \textit{Wenn auch die Curven eine Länge haben, so braucht deswegen doch zu zwei endlich von einander entfernten Punkten weder eine Abstandsfunction noch eine kürzeste Verbindungslinie zu gehören.}

Die vorstehenden Betrachtungen über die Beziehungen zwischen den Invarianten endlich von einander entfernter Punkte und denen unendlich benachbarter Punkte lassen sich noch wesentlich vervollständigen; man kann sie auch verallgemeinern, indem man drei und mehr Punkte einführt, die Differentiale zweiter und höherer Ordnung der $x_\nu$ mitnimmt und so weiter. Wir behalten uns vor, auf diese Fragen bei einer andern Gelegenheit ausführlich einzugehen.

Wir wenden uns jetzt zur eigentlichen Aufgabe des gegenwärtigen Kapitels, zur Lösung des \gesperrt{Riemann-Helmholtz}schen Problems und zwar beschränken wir uns, wie oben angekündigt, zunächst auf den dreifach ausgedehnten Raum.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{102}

Wir behaupten, dass die Euklidischen und die Nichteuklidischen Bewegungen des $R_3$ vollständig charakterisirt sind, wenn man die folgenden Axiome aufstellt:

I) \textit{Der $R_3$ ist eine Zahlenmannigfaltigkeit.}

II) \textit{Die Bewegungen des $R_3$ bilden eine reelle continuirliche, von infinitesimalen Transformationen erzeugte Gruppe.}

III) \textit{Hält man einen beliebigen reellen Punkt: $y_1^0, y_2^0, y_3^0$ von allgemeiner Lage fest, so befriedigen alle reellen Punkte: $x_1, x_2, x_3$, in die}
\Folio{507}{Kapitel 23}{lie-III-later}{\PrintNumber{507}{507}}\textit{ein andrer reeller Punkt: $x_1^0, x_2^0, x_3^0$ dann noch übergehen kann, eine reelle Gleichung von der Form:}
\hypertarget{lie-tg-III-de-Kap-23-Eq-6}{}
\begin{equation}
W(y_1^0, y_2^0, y_3^0;\; x_1^0, x_2^0, x_3^0;\; x_1, x_2, x_3) = 0, \tag{6}
\end{equation}
\textit{die für: $x_1 = y_1^0,\; x_2 = y_2^0,\; x_3 = y_3^0$ nicht erfüllt ist und die (im Allgemeinen) eine reelle, durch den Punkt: $x_1^0, x_2^0, x_3^0$ gehende Fläche darstellt.}

IV) \textit{Um den Punkt: $y_1^0, y_2^0, y_3^0$ herum lässt sich ein endlicher dreifach ausgedehnter Bereich derart abgränzen, dass nach Festhaltung des Punktes: $y_1^0, y_2^0, y_3^0$ jeder andre reelle Punkt: $x_1^0, x_2^0, x_3^0$ des Bereichs noch continuirlich in jeden dem Bereiche angehörigen reellen Punkt übergehen kann, der die Gleichung} (6) \textit{befriedigt und der mit dem Punkte: $x_1^0, x_2^0, x_3^0$ durch eine irreducible continuirliche Reihe von Punkten verbunden ist.}

Werden die eingeklammerten Worte gestrichen, so genügen diese Axiome sicher; das zeigt das Folgende, wenn man überall das Eingeklammerte weglässt. Behält man in Axiom III und im Folgenden die eingeklammerten Worte bei, so zeigt das Folgende, wenn wir nicht irren, dass auch dann noch die Axiome genügen.

Unter $G$ wollen wir eine beliebige endliche oder unendliche continuirliche Gruppe verstehen, die von infinitesimalen Transformationen erzeugt ist und die Axiome III und IV erfüllt.

Da die Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-6}{(6)} für: $x_1 = x_1^0,\; x_2 = x_2^0,\; x_3 = x_3^0$ identisch erfüllt ist, so giebt es unter dem Inbegriff aller reellen Punkte: $x_1, x_2, x_3$, die der Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-6}{(6)} genügen, stets eine continuirliche, nicht zerfallende Schaar, in der der Punkt: $x_1^0, x_2^0, x_3^0$ enthalten ist. Diese Schaar von Punkten bildet nach Axiom III (im Allgemeinen) eine durch den Punkt: $x_1^0, x_2^0, x_3^0$ gehende Fläche, (es ist aber auch denkbar, dass sie auf eine durch diesen Punkt gehende Curve oder gar auf den Punkt selbst zusammenschrumpft. Wie dem auch sei,) wir wollen sie als eine zu der Gruppe $G$ gehörige \textit{Pseudokugel} bezeichnen und zwar als eine Pseudokugel mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ (vgl. \mbox{\hyperlink{lie-tg-III-de-S-402}{S.~402}}).

Unser Axiom III sagt jetzt offenbar aus, \textit{dass eine Pseudokugel mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ niemals durch ihren Mittelpunkt geht.} Hierin liegt, dass bei allen Transformationen von $G$ zwei getrennte Punkte auch getrennt bleiben, dass also zwei endlich von einander entfernte Punkte niemals in zwei unendlich benachbarte übergehen können (vgl. \mbox{\hyperlink{lie-tg-III-de-S-499}{S.~499}}).

Unser Axiom IV aber kann nunmehr so ausgesprochen werden: Um den Punkt: $y_1^0, y_2^0, y_3^0$ herum lässt sich ein endlicher dreifach
\Folio{508}{Kapitel 23}{lie-III-later}{\PrintNumber{508}{508}}ausgedehnter Bereich so abgränzen, dass nach Festhaltung des Punktes: $y_1^0, y_2^0, y_3^0$ jeder andre reelle Punkt des Bereichs sich innerhalb des Bereichs ganz frei auf der durch ihn gehenden Pseudokugel mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ bewegen kann.

Bevor wir dazu übergehen, alle Gruppen $G$ zu bestimmen, die unsre Axiome erfüllen, wollen wir noch in aller Kürze unsre Axiome mit den Helmholtzschen vergleichen.

Herr v. Helmholtz verlangt in seinen Axiomen thatsächlich mehr als wir, selbst wenn man von seinem Monodromieaxiom ganz absieht. Wie früher gezeigt wurde, folgt ja aus seinen drei ersten Axiomen, dass die Bewegungen eine \textit{endliche} continuirliche Gruppe bilden, die von infinitesimalen Transformationen erzeugt ist; wir jedoch verlangen in unserm Axiome II blos, dass sie überhaupt eine continuirliche, von infinitesimalen Transformationen erzeugte Gruppe bilden, wir schliessen also die Möglichkeit, dass die Gruppe \textit{unendlich} ist, von vornherein nicht aus. Andrerseits verlangen unsre Axiome III und IV wesentlich weniger als das dritte Helmholtzsche Axiom.

Während nämlich Herr v. Helmholtz fordert, dass jeder Punkt vollkommen frei beweglich sei, soweit er nicht durch die Gleichungen gebunden ist, die zwischen ihm und den übrigen bewegten Punkten bestehen, verlangen wir blos, dass nach Festhaltung \textit{eines} Punktes jeder andre Punkt vollkommen frei beweglich sei, soweit er nicht durch die zwischen ihm und dem festgehaltenen Punkt bestehende Gleichung gebunden ist. Allerdings fügen wir noch die anscheinend neue Forderung hinzu, dass eine Pseudokugel niemals durch ihren Mittelpunkt gehe, aber diese Forderung ist nichts weiter als eine präcise Fassung dessen, was auch Herr v. Helmholtz implicite verlangt. Dieser fordert nämlich insbesondere, dass nach Festhaltung des Punktes: $y_1^0, y_2^0, y_3^0$ jeder andre Punkt sich ganz frei auf der hindurchgehenden Pseudokugel mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ bewegen könne. Ginge nun eine der betreffenden Pseudokugeln durch ihren Mittelpunkt, so könnte sich nach Festhaltung von: $y_1^0, y_2^0, y_3^0$ kein Punkt $P$ dieser Pseudokugel ganz frei auf seiner Pseudokugel bewegen, denn unter den nicht ausgearteten Transformationen von $G$, die den Punkt: $y_1^0, y_2^0, y_3^0$ in Ruhe lassen, giebt es keine, die den Punkt $P$ in den invarianten Punkt: $y_1^0, y_2^0, y_3^0$ überführt.

Jetzt zur Bestimmung aller Gruppen, die unsre Axiome erfüllen.

Wir zeigen zunächst, dass jede derartige Gruppe $G$ \textit{transitiv ist} und dass \textit{zwei endlich von einander entfernte Punkte bei $G$ eine und nur eine Invariante haben.}

Wäre $G$ intransitiv, so liesse es sicher $\infty^1$ reelle Flächen invariant, deren Gleichungen wir durch eine reelle Punkttransformation auf die Form: $x_3 = \mathrm{const.}$ bringen könnten. Hielten wir nun einen reellen Punkt: $y_1^0, y_2^0, y_3^0$ von allgemeiner Lage fest, so könnte offenbar jeder andre Punkt: $x_1^0, x_2^0, x_3^0$ nur noch solche Lage annehmen,
die der Gleichung: $x_3 = x_3^0$ genügten, die Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-6}{(6)} hätte daher
\Folio{509}{Kapitel 23}{lie-III-later}{\PrintNumber{509}{509}}nothwendig die Form: $x_3 = x_3^0$. Demnach würden die Pseudokugeln mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ durch die Gleichung: $x_3 = \mathrm{const.}$ dargestellt und es ginge infolgedessen eine dieser Pseudokugeln durch ihren Mittelpunkt, was ausgeschlossen ist. Also kann $G$ nicht intransitiv, sondern es muss \textit{transitiv} sein.

Aus Axiom IV folgt ferner, dass nach Festhaltung eines reellen Punktes von allgemeiner Lage jeder andre reelle Punkt (im Allgemeinen) noch gerade $\infty^2$ verschiedene Lagen annehmen kann. Es ist daher klar, dass bei $G$ nicht jedes Punktepaar des $R_3$ in jedes andre übergehen kann, dass vielmehr ein Punktepaar bei $G$ höchstens $\infty^5$ verschiedene Lagen annimmt. Ist also $Xf$ eine beliebige infinitesimale Transformation von $G$ und hat $Yf$ dieselbe Bedeutung wie auf \mbox{\hyperlink{lie-tg-III-de-S-500}{S.~500}}, so giebt es unter den sämmtlichen Gleichungen: $Xf + Yf = 0$ sicher nicht mehr als fünf von einander unabhängige, diese Gleichungen haben daher mindestens eine Lösung: $\Omega(x_1,\allowbreak{} x_2,\allowbreak{} x_3;\; y_1,\allowbreak{} y_2,\allowbreak{} y_3)$ gemein, das heisst die beiden Punkte $x_\nu$ und $y_\nu$ haben bei $G$ jedenfalls eine Invariante, nämlich die Invariante $\Omega(x, y)$.

Aus der Transitivität von $G$ ergiebt sich nun sofort, dass die beiden Punkte $x_\nu$ und $y_\nu$ bei $G$ nur eine Invariante haben; hätten sie nämlich zwei oder gar drei Invarianten, so nähme jedes Punktepaar bei $G$ höchstens $\infty^4$ verschiedene Lagen an, nach Festhaltung eines Punktes von allgemeiner Lage könnte sich daher jeder andre Punkt höchstens auf einer Curve bewegen, was mit Axiom IV in Widerspruch steht.

Demnach ist $G$ wirklich transitiv und zwei endlich von einander entfernte Punkte $x_\nu$ und $y_\nu$ haben bei $G$ nur die eine Invariante: $\Omega(x, y)$. Wir können daraus schliessen, dass sich die Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-6}{(6)} auf die Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-6p}{}
\begin{equation}
\Omega(x_1, x_2, x_3;\; y_1^0, y_2^0, y_3^0) = \Omega(x_1^0, x_2^0, x_3^0;\; y_1^0, y_2^0, y_3^0) \tag{6'}
\end{equation}
bringen lässt.

Wir zeigen jetzt, dass unsre Gruppe $G$ \textit{reell primitiv} ist.

(Da der Inbegriff aller Pseudokugeln mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ durch \textit{eine} Gleichung dargestellt wird und da sich unter diesen Pseudokugeln $\infty^1$ reelle Flächen befinden, so ist klar, dass nur eine discrete Anzahl von Pseudokugeln mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ auf Curven oder Punkte zusammenschrumpfen kann.) Da (überdies) keine der Pseudokugeln mit dem Mittelpunkte: $y_1^0, y_2^0, y_3^0$ durch ihren Mittelpunkt gehen kann, so leuchtet ein, dass bei Festhaltung des Punktes: $y_1^0, y_2^0, y_3^0$ keine durch diesen Punkt gehende reelle Curve oder Fläche in Ruhe bleiben kann, dass also $G$ wirklich reell primitiv ist.

\Folio{510}{Kapitel 23}{lie-III-later}{\PrintNumber{510}{510}}
Nunmehr ist es auch leicht zu beweisen, dass $G$ endlich und zwar höchstens \textit{sechsgliedrig} ist.

Zunächst ist nämlich sicher, dass zu $G$ mindestens $\infty^2$ verschiedene Pseudokugeln gehören. Gäbe es nämlich blos $\infty^1$ Pseudokugeln, so ginge durch jeden Punkt blos eine Pseudokugel und jeder Punkt wäre Mittelpunkt der durch ihn gehenden Pseudokugel; das aber darf nicht sein.

Es seien ferner $P_1, P_2, P_3$ und $P$ irgend vier reelle Punkte von allgemeiner gegenseitiger Lage. Da es $\infty^2$ verschiedene Pseudokugeln giebt, so schneiden sich die zwei durch $P$ gehenden Pseudokugeln mit den Mittelpunkten $P_1$ und $P_2$ nothwendig in einer reellen Curve $C$ durch $P$. Läge nun $C$ auch auf der durch $P$ gehenden Pseudokugel mit dem Mittelpunkte $P_3$, so schnitten sich überhaupt alle durch $P$ gehenden Pseudokugeln in der Curve $C$; wenn man also $P$ festhielte, bliebe nothwendig zugleich auch die Curve $C$ durch $P$ in Ruhe. Das aber haben wir vorhin als unmöglich nachgewiesen. Es ergiebt sich somit, dass die drei durch $P$ gehenden Pseudokugeln mit den Mittelpunkten $P_1, P_2$ und $P_3$ nur den Punkt $P$ gemein haben, nicht aber eine durch diesen Punkt gehende reelle Curve. Halten wir nun die drei Punkte $P_1, P_2$ und $P_3$ fest, so kann sich $P$ jedenfalls nur auf der Schnittmannigfaltigkeit der drei durch $P$ gehenden Pseudokugeln mit den Mittelpunkten $P_1, P_2$ und $P_3$ bewegen und da diese Schnittmannigfaltigkeit nur aus dem Punkte $P$ besteht, so muss $P$ in Ruh\unclear{e}
bleiben. Mit andern Worten: sobald man drei reelle Punkte von allgemeiner gegenseitiger Lage festhält, bleiben überhaupt alle Punkte des $R_3$ in Ruhe. Da nun $G$ transitiv ist und da nach Festhaltung eines Punktes jeder andre reelle Punkt von allgemeiner Lage noch eine Fläche beschreiben kann, so kommt das Festhalten von drei Punkten auf höchstens sechs Bedingungen hinaus. Die Gruppe $G$ ist demnach endlich und zwar höchstens sechsgliedrig.

Halten wir einen reellen Punkt $P$ von allgemeiner Lage fest, so wird die projective Mannigfaltigkeit der $\infty^2$ reellen Linienelemente durch $P$ durch eine reelle projective Gruppe $g$ transformirt, die offenbar höchstens dreigliedrig ist. Nun aber ergiebt sich aus unsrer Bestimmung aller reellen projectiven Gruppen der Ebene (s. \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} f. u. 380 ff.), dass jede reelle projective Gruppe der Ebene, die weniger als drei Parameter hat, mindestens einen reellen Punkt in Ruhe lässt. Hätte demnach $g$ weniger als drei Parameter, so liesse es mindestens ein reelles Linienelement durch $P$ in Ruhe und daraus würde folgen, dass $G$ reell-imprimitiv wäre, während es doch reell-primitiv sein muss. Demnach ist $g$ gerade dreigliedrig und $G$ infolge dessen gerade sechsgliedrig. Also:

\Folio{511}{Kapitel 23}{lie-III-later}{\PrintNumber{511}{511}}
\textit{Wenn eine reelle Gruppe $G$ unsre Axiome III und IV erfüllt, so ist sie sechsgliedrig und reell-primitiv, ferner haben zwei endlich von einander entfernte Punkte bei ihr blos eine Invariante und ausserdem ist sie so beschaffen, dass die $\infty^2$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage dreigliedrig transformirt werden.}

Vor allen Dingen müssen wir jetzt feststellen, was für verschiedene Formen die oben definirte Gruppe $g$ haben kann. Wir wissen, dass $g$ dreigliedrig ist und dass es kein reelles Linienelement invariant lässt. Beziehen wir daher die $\infty^2$ reellen Linienelemente durch $P$ projectiv auf die reellen Punkte einer Ebene, so verwandelt sich $g$ in eine dreigliedrige reelle projective Gruppe $\mathfrak{g}$ dieser Ebene und zwar in eine Gruppe, bei der kein reeller Punkt invariant bleibt. Nach \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}} und 384 ist aber jede solche Gruppe $\mathfrak{g}$ entweder die dreigliedrige reelle projective Gruppe eines nicht ausgearteten Kegelschnitts, der durch eine reelle Gleichung dargestellt wird, oder sie ist durch eine reelle projective Transformation der Ebene mit der Gruppe:
\[
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q} + \mathfrak{c}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q})
\]
ähnlich. Demnach lässt $g$ entweder einen nicht ausgearteten Kegel zweiten Grades von Linienelementen invariant, der durch eine reelle Gleichung dargestellt wird, oder es lässt ein reelles Flächenelement invariant und in diesem zwei conjugirt imaginäre Linienelemente.

Wenn der zweite Fall eintritt, so ist bei $G$ mit jedem reellen Punkte von allgemeiner Lage ein hindurchgehendes reelles Flächenelement invariant verknüpft, $G$ lässt also eine reelle Pfaffsche Gleichung invariant, die natürlich wegen der Primitivität von $G$ nicht integrabel sein darf. Denken wir uns diese Gleichung durch eine reelle Punkttransformation des $R_3$ auf die Form: $dz - y\,dx = 0$ gebracht, so verwandelt sich $G$ in eine sechsgliedrige reelle Gruppe $G'$, bei der die Gleichung: $dz - y\,dx = 0$ invariant bleibt. Ueberdies können wir es durch eine reelle Punkttransformation, bei der die genannte Pfaffsche Gleichung invariant bleibt, so einrichten, dass der Coordinatenanfang: $x = y = z = 0$ bei $G'$ ein Punkt von allgemeiner Lage ist (s. Abschn. II, S. 402 f.).

Halten wir den Coordinatenanfang fest, so bleibt das Flächenelement: $dz = 0$ invariant und in diesem zwei conjugirt imaginäre Linienelemente, die wir immer durch eine reelle Transformation, bei der der Coordinatenanfang und die Gleichung: $dz - y\,dx = 0$ invariant bleiben, in die Linienelemente:
\hypertarget{lie-tg-III-de-Kap-23-Eq-7}{}
\begin{equation}
dz = dx + i\,dy = 0, \quad dz = dx - i\,dy = 0 \tag{7}
\end{equation}
\Folio{512}{Kapitel 23}{lie-III-later}{\PrintNumber{512}{512}}überführen können. Da nun $G'$ transitiv ist und da bei Festhaltung des Coordinatenanfangs die hindurchgehenden Linienelemente dreigliedrig transformirt werden, so muss $G'$ in der Umgebung des Coordinatenanfangs drei unabhängige infinitesimale Transformationen von erster Ordnung in den $x, y, z$ enthalten, dagegen keine Transformation von zweiter oder höherer Ordnung. Andrerseits kennen wir aber alle infinitesimalen Transformationen, die die Gleichung: $dz - y\,dx = 0$ invariant lassen und die in den $x, y, z$ von erster Ordnung sind (s. Abschnitt II, S. 405), und wir erkennen sofort, dass es unter diesen Transformationen blos vier giebt, bei denen die beiden Linienelemente (7) invariant bleiben und aus denen sich keine Transformation von zweiter oder höherer Ordnung linear ableiten lässt, es sind das die vier:
\[
yp - xq + \cdots, \quad xp + yq + 2zr + \cdots, \quad zp + \cdots, \quad zq + \cdots,
\]
wo die weggelassenen Glieder in $x, y, z$ von zweiter und höherer Ordnung sind. Bedenken wir, dass unsre Gruppe $G'$ gerade drei unabhängige infinitesimale Transformationen von erster Ordnung enthält und dass diese kein reelles Linienelement durch den Coordinatenanfang in Ruhe lassen dürfen, so finden wir leicht, dass die infinitesimalen Transformationen von $G'$, die den Coordinatenanfang in Ruhe lassen, die Form haben:
\[
yp - xq + c(xp + yq + 2zr) + \cdots, \quad zp + \cdots, \quad zq + \cdots.
\]
Ausserdem enthält $G'$ natürlich als transitive Gruppe noch drei infinitesimale Transformationen nullter Ordnung von der Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-8}{}
\begin{equation}
p + \cdots, \quad q + \cdots, \quad r + \cdots. \tag{8}
\end{equation}

Die lineare homogene Gruppe, die $G'$ dem Coordinatenanfang zuordnet (vgl. \mbox{\hyperlink{lie-tg-III-de-S-503}{S.~503}}), hat offenbar die Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-9}{}
\begin{equation}
y'p' - x'q' + c(x'p' + y'q' + 2z'r'), \quad z'p', \quad z'q'. \tag{9}
\end{equation}
Nun aber sollen bei $G'$ zwei endlich von einander entfernte Punkte eine Invariante haben, also muss nach \mbox{\hyperlink{lie-tg-III-de-S-502}{S.~502}} ff. die lineare homogene Gruppe (9) eine Invariante besitzen, was augenscheinlich nur eintritt, wenn $c$ verschwindet, also ergiebt sich, dass $G'$ ausser den Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-8}{(8)} noch drei von der Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-10}{}
\begin{equation}
yp - xq + \cdots, \quad zp + \cdots, \quad zq + \cdots \tag{10}
\end{equation}
enthält und dass jede infinitesimale Transformation von $G'$ sich aus diesen sechs linear ableiten lässt.

Wir erinnern jetzt daran, dass die infinitesimalen Transformationen von $G$
auch als infinitesimale Berührungstransformationen der Ebene $x, z$ aufgefasst werden können und dass zu jeder dieser infinitesimalen
\Folio{513}{Kapitel 23}{lie-III-later}{\PrintNumber{513}{513}}Berührungstransformationen eine charakteristische Function gehört, durch die sie vollständig bestimmt ist. Insbesondere lauten die charakteristischen Functionen der Transformationen \hyperlink{lie-tg-III-de-Kap-23-Eq-10}{(10)} so:
\[
x^2 + y^2 + \cdots,\quad yz + \beta_3(x, y) + \cdots,\quad xz + \alpha_3(x, y) + \cdots,
\]
wo $\alpha_3$ und $\beta_3$ gewisse ganze homogene Functionen dritten Grades von $x$ und $y$ sind und wo die weggelassenen Glieder jedesmal von höherer Stufe in $x, y, z$ sind als die geschriebenen (s. Abschn. II, S. 526 u. S.~532 f.). Nun aber muss $G'$ nothwendig auch die infinitesimale Transformation enthalten, deren charakteristische Function die Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-11}{}
\begin{equation}
\{yz + \beta_3 + \cdots,\; xz + \alpha_3 + \cdots\} = z^2 + \lambda_2(x, y)z + \lambda_4(x, y) + \cdots \tag{11}
\end{equation}
besitzt, unter $\lambda_2$ und $\lambda_4$ ganze homogene Functionen zweiten und vierten Grades von $x$ und $y$ verstanden (a. a. O. S.~321 und S.~526 f.). Allein eine infinitesimale Transformation, deren charakteristische Function die Form (11) besitzt, wäre von zweiter Ordnung in $x, y, z$, während doch $G'$ gar keine infinitesimalen Transformationen von zweiter Ordnung enthält. Wir kommen demnach zu dem Ergebniss, dass es gar keine sechsgliedrige Gruppe $G'$ von der hier betrachteten Beschaffenheit giebt, dass also der zweite der auf \mbox{\hyperlink{lie-tg-III-de-S-511}{S.~511}} unterschiedenen beiden Fälle gar nicht eintreten kann.

Will man die Rechnung mit charakteristischen Functionen vermeiden, so kann man auch folgendermassen verfahren: $G'$ lässt die Pfaffsche Gleichung: $dz - y\,dx = 0$ invariant und, wenn man einen reellen Punkt von allgemeiner Lage festhält, so bleiben in dem reellen Flächenelement, das die Gleichung: $dz - y\,dx = 0$ dem Punkte zuordnet, zwei conjugirt imaginäre Linienelemente in Ruhe. Hieraus folgt, dass $G'$, aufgefasst als Berührungstransformationsgruppe der Ebene $x, z$, zwei conjugirt imaginäre gewöhnliche Differentialgleichungen zweiter Ordnung invariant lässt. Durch eine (imaginäre) Berührungstransformation der Ebene können wir daher erreichen, dass die Integralcurven der einen von diesen Differentialgleichungen in die Punkte der Ebene übergehen. Demnach können wir uns die Veränderlichen $x, y, z$ von vornherein so gewählt denken, dass $G'$ als Gruppe von Berührungstransformationen der Ebene $x, z$ aufgefasst, aus lauter erweiterten Punkttransformationen besteht und ausserdem noch eine gewöhnliche Differentialgleichung zweiter Ordnung invariant lässt. Nun aber haben wir auf \mbox{\hyperlink{lie-tg-III-de-S-76}{S.~76}} gesehen, dass jede endliche continuirliche Gruppe von Punkttransformationen der Ebene, die eine gewöhnliche Differentialgleichung zweiter Ordnung invariant lässt, durch Punkttransformation mit einer projectiven Gruppe der Ebene ähnlich ist. Folglich können wir annehmen, dass $G'$, wenn es überhaupt existirt, durch Erweiterung einer sechsgliedrigen projectiven Gruppe der Ebene entstanden ist; dabei brauchen wir natürlich zwei projective Gruppen, die innerhalb der allgemeinen projectiven Gruppe mit einander gleichberechtigt oder zu einander dualistisch
\Folio{514}{Kapitel 23}{lie-III-later}{\PrintNumber{514}{514}}sind, nicht als von einander verschieden zu betrachten, wir dürfen daher annehmen, dass $G'$ aus der allgemeinen linearen Gruppe:
\[
p,\; r,\; xp,\; zp,\; xr,\; zr
\]
der Ebene durch Erweiterung entstanden ist und somit in den gewählten Veränderlichen $x, y, z$ die Form:
\[
p,\; r,\; xp - yq,\; zp - y^2 q,\; xr + q,\; zr + yq
\]
besitzt. Aber von dieser Gruppe haben wir bereits auf \mbox{\hyperlink{lie-tg-III-de-S-415}{S.~415}} f. gezeigt, dass bei ihr zwei endlich von einander entfernte Punkte keine Invariante haben. Also ergiebt sich wieder, dass eine Gruppe $G'$ von der hier verlangten Beschaffenheit gar nicht existirt.

\medskip

Es bleibt noch der erste der beiden auf \mbox{\hyperlink{lie-tg-III-de-S-511}{S.~511}} unterschiedenen Fälle zu behandeln.

Tritt dieser Fall ein, so werden bei $G$ die $\infty^2$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage dreigliedrig transformirt und zwar derart, dass ein nicht ausgearteter Kegel zweiten Grades von Linienelementen invariant bleibt. $G$ lässt demnach eine reelle Gleichung von der Form:
\[
\sum_{\mu\nu}^{1, 2, 3} \alpha_{\mu\nu}(x_1, x_2, x_3)\, dx_\mu dx_\nu = 0
\]
invariant, deren Determinante nicht verschwindet. Da nun unser $G$ sechsgliedrig ist, so ergiebt sich aus \mbox{\hyperlink{lie-tg-III-de-Thm-35}{Theorem~35}}, \mbox{\hyperlink{lie-tg-III-de-S-391}{S.~391}}, dass es durch eine reelle Punkttransformation des $R_3$ überführbar ist entweder in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen oder in eine der beiden Gruppen:
\begin{gather*}
p_1,\; p_2,\; p_3,\quad x_1 p_2 - x_2 p_1,\quad x_2 p_3 + x_3 p_2,\quad x_3 p_1 + x_1 p_3; \\[4pt]
p_1 + x_1 U_1,\quad p_2 + x_2 U_2,\quad p_3 - x_3 U_3, \\
x_1 p_2 - x_2 p_1,\quad x_2 p_3 + x_3 p_2,\quad x_3 p_1 + x_1 p_3.
\end{gather*}
Allein die beiden letzten Gruppen erfüllen unser Axiom III nicht, denn bei beiden ist der Coordinatenanfang ein Punkt von allgemeiner Lage, und eine der Pseudokugeln, die den Coordinatenanfang zum Mittelpunkt haben, ist der Kegel:
\[
x_1^2 + x_2^2 - x_3^2 = 0;
\]
diese Pseudokugel geht aber durch ihren Mittelpunkt, was eben durch das Axiom III ausgeschlossen ist.

\textit{Damit ist bewiesen, dass die Euklidischen und die Nichteuklidischen Bewegungen wirklich durch die auf \mbox{\hyperlink{lie-tg-III-de-S-506}{S.~506}} f. aufgestellten Axiome vollständig charakterisirt sind.}

\par\Needspace{5\baselineskip}
\Folio{515}{Kapitel 23}{lie-III-later}{\PrintNumber{515}{515}}
\LiePar{lie-tg-III-de}{103}

Wir werden jetzt zeigen, dass die Euklidischen und die Nichteuklidischen Bewegungen des $R_4$ vollständig charakterisirt sind, wenn man die folgenden Axiome aufstellt:

I) \textit{Der $R_4$ ist eine Zahlenmannigfaltigkeit.}

II) \textit{Die Bewegungen des $R_4$ bilden eine reelle, continuirliche, von infinitesimalen Transformationen erzeugte Gruppe.}

III) \textit{Hält man einen beliebigen reellen Punkt: $y_1^0 \ldots y_4^0$ von allgemeiner Lage fest, so befriedigen alle reellen Punkte: $x_1 \ldots x_4$, in die ein andrer reeller Punkt: $x_1^0 \ldots x_4^0$ dann noch übergehen kann, eine reelle Gleichung von der Form:}
\hypertarget{lie-tg-III-de-Kap-23-Eq-12}{}
\begin{equation}
W(y_1^0 \ldots y_4^0;\; x_1^0 \ldots x_4^0;\; x_1 \ldots x_4) = 0, \tag{12}
\end{equation}
\textit{die für: $x_1 = y_1^0,\allowbreak{} \ldots,\allowbreak{} x_4 = y_4^0$ nicht erfüllt ist und die im Allgemeinen eine reelle durch den Punkt: $x_1^0 \ldots x_4^0$ gehende dreifach ausgedehnte Mannigfaltigkeit darstellt.}

IV) \textit{Um den Punkt: $y_1^0 \ldots y_4^0$ herum lässt sich ein endlicher vierfach ausgedehnter Bereich derart abgränzen, dass die folgenden Bedingungen erfüllt sind: Hält man den Punkt: $y_1^0 \ldots y_4^0$ fest, so kann jeder andre reelle Punkt: $x_1^0 \ldots x_4^0$ des Bereichs noch continuirlich in alle reellen Punkte: $x_1 \ldots x_4$ übergehen, die der Gleichung} (12) \textit{genügen. Hält man ausser dem Punkte: $y_1^0 \ldots y_4^0$ noch einen zweiten reellen Punkt: $z_1^0 \ldots z_4^0$ des Bereichs fest, so kann jeder andre reelle Punkt: $x_1^0 \ldots x_4^0$ des Bereichs noch continuirlich in alle reellen Punkte: $x_1 \ldots x_4$ des Bereichs übergehen, die den beiden Gleichungen:} (12) \textit{und:}
\hypertarget{lie-tg-III-de-Kap-23-Eq-13}{}
\begin{equation}
W(z_1^0 \ldots z_4^0;\; x_1^0 \ldots x_4^0;\; x_1 \ldots x_4) = 0 \tag{13}
\end{equation}
\textit{genügen. Dabei wird jedesmal vorausgesetzt, dass die beiden Punkte: $x_1^0 \ldots x_4^0$ und $x_1 \ldots x_4$ durch eine irreducible continuirliche Reihe von Punkten derselben Art mit einander verbunden sind.}

Wir machen aber nochmals ausdrücklich darauf aufmerksam, dass diese Axiome möglicherweise noch gewisse überflüssige Bestandtheile enthalten, obwohl sie weniger verlangen als die Helmholtzschen. Herr v. \gesperrt{Helmholtz} verlangt nämlich ausserdem, dass wenn drei Punkte festgehalten werden, jeder vierte Punkt noch ganz frei beweglich sei, soweit es die Gleichungen erlauben, die ihn mit den festgehaltenen Punkten verknüpfen; hierzu kommt sogar noch sein Monodromieaxiom.

\medskip

Es sei wieder $G$ irgend eine Gruppe, die unsre Axiome erfüllt. Die durch den Punkt: $x_1^0 \ldots x_4^0$ gehende reelle Mannigfaltigkeit, die durch die Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-12}{(12)} definirt wird, nennen wir natürlich wieder
\Folio{516}{Kapitel 23}{lie-III-later}{\PrintNumber{516}{516}}eine zu $G$ gehörige Pseudokugel mit dem Mittelpunkte: $y_1^0 \ldots y_4^0$. Unser Axiom III sagt dann aus, dass die Pseudokugeln im Allgemeinen reelle dreifach ausgedehnte Mannigfaltigkeiten sind und dass eine Pseudokugel niemals durch ihren Mittelpunkt geht.

Genau wie im vorigen Paragraphen lässt sich jetzt beweisen, dass $G$ transitiv ist und dass zwei endlich von einander entfernte Punkte: $x_1 \ldots x_4$ und: $y_1 \ldots y_4$ bei $G$ eine und nur eine Invariante: $\Omega(x, y)$ haben. Daraus folgt dann sofort, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-12}{(12)} auf die Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-14}{}
\begin{equation}
\Omega(x_1 \ldots x_4;\; y_1^0 \ldots y_4^0) = \Omega(x_1^0 \ldots x_4^0;\; y_1^0 \ldots y_4^0) \tag{14}
\end{equation}
gebracht werden kann. Wir brauchen uns damit wohl nicht länger aufzuhalten.

Auch der Beweis, dass $G$ \textit{reell-primitiv} ist, gestaltet sich fast genau so wie in \mbox{\hyperlink{lie-tg-III-de-Par-102}{§~102}}. Unter den Pseudokugeln mit dem Mittelpunkte: $y_1^0 \ldots y_4^0$ giebt es nur eine discrete Anzahl von solchen, die nicht reelle Mannigfaltigkeiten von drei Dimensionen sind, sondern blos zweifach oder einfach ausgedehnt sind oder gar auf einen Punkt zusammenschrumpfen. Da überdies keine Pseudokugel durch ihren Mittelpunkt geht, so kann bei Festhaltung des Punktes: $y_1^0 \ldots y_4^0$ sicher keine durch diesen Punkt gehende reelle Punktmannigfaltigkeit in Ruhe bleiben. $G$ muss also \textit{reell-primitiv} sein.

Schliesslich kann man auch genau so wie in \mbox{\hyperlink{lie-tg-III-de-Par-102}{§~102}} beweisen, dass $G$ endlich und zwar höchstens zehngliedrig ist.

Sind nämlich $P_1 \ldots P_4$ und $P$ fünf Punkte von allgemeiner gegenseitiger Lage, so können sich die vier durch $P$ gehenden Pseudokugeln mit den Mittelpunkten $P_1 \ldots P_4$ nur in $P$ schneiden; denn schnitten sie sich in einer durch $P$ gehenden reellen Mannigfaltigkeit $M$, die nicht blos aus dem Punkte $P$ bestände, so schnitten sich überhaupt alle durch $P$ gehenden Pseudokugeln in $M$ und infolgedessen bliebe bei Festhaltung von $P$ zugleich auch $M$ in Ruhe, was ausgeschlossen ist. Wenn wir nun die vier Punkte $P_1 \ldots P_4$ festhalten, so kann sich $P$ offenbar nur noch auf dem Schnitte der durch $P$ gehenden Pseudokugeln mit den Mittelpunkten $P_1 \ldots P_4$ bewegen und da dieser Schnitt blos aus dem Punkte $P$ selbst besteht, so muss $P$ in Ruhe bleiben, und weil $P$ ein Punkt von allgemeiner Lage ist, zugleich überhaupt jeder Punkt des Raumes. Das Festhalten von $P_1 \ldots P_4$ erfordert unter den hier gemachten Voraussetzungen höchstens: $4 + 3 + 2 + 1 = 10$ Bedingungen, also ergiebt sich, dass $G$ endlich und zwar \textit{höchstens zehngliedrig} ist.

\Folio{517}{Kapitel 23}{lie-III-later}{\PrintNumber{517}{517}}
Wir wählen jetzt unter den Pseudokugeln mit dem Mittelpunkte $P_1$ irgend eine von allgemeiner Lage aus und nennen sie $K_1$. Ist $P_2$ irgend ein Punkt von $K_1$, so giebt es $\infty^1$ Pseudokugeln mit dem Mittelpunkte $P_2$, von denen aber keine mit $K_1$ zusammenfällt, denn eine Pseudokugel enthält ja niemals ihren Mittelpunkt.

Halten wir $P_1$ fest, so kann sich $P_2$ ganz frei auf der Pseudokugel $K_1$ bewegen, die unter den gemachten Voraussetzungen sicher eine dreifach ausgedehnte reelle Mannigfaltigkeit ist. Halten wir ausser $P_1$ auch noch $P_2$ fest, so kann sich jeder andre Punkt $P_3$ von $K_1$ nur auf der Mannigfaltigkeit $M'$ bewegen, in der $K_1$ von der durch $P_3$ gehenden Pseudokugel mit dem Mittelpunkte $P_2$ geschnitten wird; auf dieser Mannigfaltigkeit aber kann er sich nach Axiom IV ganz frei bewegen. Wir können hinzufügen, dass $M'$ unter den gemachten Voraussetzungen im Allgemeinen eine zweifach ausgedehnte reelle Mannigfaltigkeit ist.

Bestimmen wir die Punkte von $K_1$ durch drei Coordinaten: $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ und nennen wir die Coordinaten von $P_2$: $\mathfrak{y}_1^0,\allowbreak{} \mathfrak{y}_2^0,\allowbreak{} \mathfrak{y}_3^0$ und die von $P_3$: $\mathfrak{x}_1^0,\allowbreak{} \mathfrak{x}_2^0,\allowbreak{} \mathfrak{x}_3^0$, so können wir alles das auch so ausdrücken: Wird $P_1$ festgehalten, so werden die Punkte: $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ der Pseudokugel $K_1$ derart transformirt, dass nach Festhaltung eines reellen Punktes: $\mathfrak{y}_1^0,\allowbreak{} \mathfrak{y}_2^0,\allowbreak{} \mathfrak{y}_3^0$ von $K_1$ jeder andre reelle Punkt: $\mathfrak{x}_1^0,\allowbreak{} \mathfrak{x}_2^0,\allowbreak{} \mathfrak{x}_3^0$ von $K_1$ noch in alle reellen Punkte: $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ von $K_1$ übergehen kann, die einer Gleichung von der Form:
\[
\mathfrak{W}(\mathfrak{y}_1^0, \mathfrak{y}_2^0, \mathfrak{y}_3^0;\; \mathfrak{x}_1^0, \mathfrak{x}_2^0, \mathfrak{x}_3^0;\; \mathfrak{x}_1, \mathfrak{x}_2, \mathfrak{x}_3) = 0
\]
genügen; diese Gleichung bestimmt im Allgemeinen eine auf $K_1$ liegende zweifach ausgedehnte reelle Mannigfaltigkeit. Nun aber werden, wenn man $P_1$ festhält, die Punkte der dreifach ausgedehnten Mannigfaltigkeit $K_1$ offenbar durch eine Gruppe $G_1$ transformirt; aus dem eben Gesagten geht überdies hervor, dass diese Gruppe alle im vorigen Paragraphen aufgestellten Axiome erfüllt, folglich können wir schliessen, dass $G_1$ sechsgliedrig ist und durch eine reelle Punkttransformation in den Veränderlichen: $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ entweder in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen des $R_3$ übergeführt werden kann. Andrerseits sahen wir oben, dass $G$ transitiv und höchstens zehngliedrig ist, die Untergruppe von $G$, bei der $P_1$ invariant bleibt, hat daher sicher nicht mehr als sechs Parameter. Demnach ergiebt sich, dass $G$ gerade zehn Parameter hat, und dass bei Festhaltung von $P_1$ die Punkte des $R_4$ durch eine sechsgliedrige Gruppe transformirt werden; zugleich werden die Punkte jeder allgemein gelegenen Pseudokugel mit dem Mittelpunkte
\Folio{518}{Kapitel 23}{lie-III-later}{\PrintNumber{518}{518}}$P_1$ durch eine sechsgliedrige holoedrisch isomorphe Gruppe transformirt, die durch eine reelle Punkttransformation des $R_3$ entweder mit der Gruppe der Euklidischen oder mit einer der beiden Gruppen von Nichteuklidischen Bewegungen ähnlich ist.

Halten wir $P_1$ und $P_2$ fest, so werden die Punkte von $K_1$ noch dreigliedrig transformirt und ebenso die Punkte jeder andern allgemein gelegenen Pseudokugel mit dem Mittelpunkte $P_1$. Die betreffenden dreigliedrigen reellen Gruppen sind natürlich mit einander holoedrisch isomorph. Aber wenn eine dreigliedrige reelle Untergruppe der Euklidischen oder der Nichteuklidischen Bewegungen des $R_3$ holoedrisch isomorph ist mit der dreigliedrigen Untergruppe, die einen reellen Punkt invariant lässt, so ist sie offenbar selbst die dreigliedrige Untergruppe, bei der ein gewisser reeller Punkt invariant bleibt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-385}{S.~385}} und \mbox{\hyperlink{lie-tg-III-de-Kap-10}{Kap.~10}}).
 Demnach muss, wenn $P_1$ und $P_2$ festgehalten werden, überhaupt auf jeder allgemein gelegenen Pseudokugel mit dem Mittelpunkte $P_1$ ein reeller Punkt in Ruhe bleiben, und zwar müssen die betreffenden Punkte augenscheinlich eine continuirliche Curve bilden, die durch $P_2$ geht. Die Symmetrie zeigt, dass bei Festhaltung von $P_1$ und $P_2$ zugleich auch durch $P_1$ eine continuirliche Curve geht, deren Punkte sämmtlich in Ruhe bleiben.

Wenn wir also $P_1$ und $P_2$ festhalten, so geht durch $P_1$ und durch $P_2$ je eine continuirliche reelle Curve, deren Punkte in Ruhe bleiben. Es ist denkbar, dass diese beiden Curven zusammenfallen, es ist aber auch denkbar, dass sie von einander verschieden sind. Wir wollen dahingestellt sein lassen, ob der zweite Fall wirklich eintreten kann. Um uns aber bequem ausdrücken zu können, wollen wir den Inbegriff der beiden Curven als eine \textit{Pseudogerade} bezeichnen. Dann können wir sagen: Durch je zwei Punkte $P_1$ und $P_2$ des $R_4$ ist eine Pseudogerade bestimmt, die durch $P_1$ und $P_2$ geht; hält man $P_1$ und $P_2$ fest, so bleiben die Punkte dieser Pseudogeraden sämmtlich in Ruhe.

Es ist klar, dass jeder Punkt der Pseudokugel $K_1$ eine durch $P_1$ gehende Pseudogerade bestimmt und dass die so bestimmten Pseudogeraden überhaupt alle durch $P_1$ gehenden Pseudogeraden sind; denn halten wir mit $P_1$ zugleich einen nicht auf $K_1$ liegenden Punkt $P$ von allgemeiner Lage fest, so bleibt auch auf $K_1$ ein Punkt $P'$ in Ruhe und die durch $P_1$ und $P$ bestimmte Pseudogerade fällt daher mit der durch $P_1$ und $P'$ bestimmten zusammen. Durch den Punkt $P_1$ sind demnach im Ganzen genau $\infty^3$ verschiedene Pseudogerade bestimmt, da aber jede dieser Pseudogeraden möglicherweise aus zwei Curven besteht, von denen blos die eine durch $P_1$ selbst geht, so ist es von
\Folio{519}{Kapitel 23}{lie-III-later}{\PrintNumber{519}{519}}vornherein nicht sicher, dass die Schaar der durch $P_1$ gehenden Curven, die durch diese $\infty^3$ Pseudogeraden bestimmt wird, aus $\infty^3$ verschiedenen Curven besteht.

Da durch $P_1$ $\infty^3$ verschiedene Pseudogerade bestimmt sind und andrerseits auch $\infty^3$ verschiedene reelle Linienelemente, so wird es unter diesen Linienelementen eine gewisse Anzahl, nämlich $\infty^m$ $(0 \leqq m \leqq 3)$ verschiedene geben, die so beschaffen sind, dass durch jedes von ihnen gewisse jener Pseudogeraden gehen, während durch keines der übrigen Linienelemente eine solche Pseudogerade geht. Wir werden zeigen, dass die betreffende Zahl $m$ gleich drei ist.

In der That, wenn $P_1$ festgehalten wird, so werden die durch $P_1$ bestimmten Pseudogeraden unter einander vertauscht, es bleibt also die vorhin definirte Mannigfaltigkeit von $\infty^m$ Linienelementen in Ruhe. Da überdies jedem Punkte der Pseudokugel $K_1$ eine der Pseudogeraden durch $P_1$ zugeordnet ist und da nach Festhaltung von $P_1$ jeder Punkt von $K_1$ noch in jeden andern übergehen kann, so muss nach Festhaltung von $P_1$ auch jede der durch $P_1$ bestimmten Pseudogeraden in jede andre übergehen können und demnach auch jedes jener $\infty^m$ Linienelemente in jedes andre. Hieraus folgt, dass durch jedes dieser $\infty^m$ Linienelemente $\infty^{3-m}$ verschiedene Pseudogerade hindurchgehen und dass die Pseudokugel $K_1$ derart in $\infty^m$ $(3 - m)$-fach ausgedehnte reelle Mannigfaltigkeiten zerfällt, dass jedem unsrer $\infty^m$ Linienelemente eine dieser Mannigfaltigkeiten zugeordnet ist; bei Festhaltung von $P_1$ werden natürlich diese $\infty^m$ $(3 - m)$-fach ausgedehnten Mannigfaltigkeiten von $K_1$ unter einander vertauscht. Wäre nun $m = 1$ oder $= 2$, so würden bei Festhaltung von $P_1$ die Punkte von $K_1$ reell-imprimitiv transformirt, was offenbar nicht der Fall ist. Wäre andrerseits $m = 0$, so bliebe mit $P_1$ zugleich eine discrete Anzahl von hindurchgehenden reellen Linienelementen in Ruhe und unsre zehngliedrige Gruppe $G$ wäre also reell-imprimitiv, während sie doch reell-primitiv sein muss.

Demnach ist wirklich die oben definirte Zahl $m = 3$ und es geht in Folge dessen im Allgemeinen durch jedes reelle Linienelement von $P_1$ eine Pseudogerade.

Hiermit ist bewiesen, dass zwischen den $\infty^3$ reellen Linienelementen von $P_1$ und den $\infty^3$ reellen Punkten der Pseudokugel $K_1$ eine Beziehung besteht, die jedenfalls innerhalb gewisser Bereiche eindeutig umkehrbar ist und die bei allen Transformationen von $G$, welche den Punkt $P_1$ invariant lassen, erhalten bleibt. Erinnern wir uns daher, dass bei Festhaltung von $P_1$ die $\infty^3$ hindurchgehenden Linienelemente durch eine reelle projective Gruppe $\mathfrak{g}$ transformirt werden, so erkennen wir sofort, dass diese Gruppe $\mathfrak{g}$ mit der Gruppe $G_1$ ähnlich ist, durch
\Folio{520}{Kapitel 23}{lie-III-later}{\PrintNumber{520}{520}}welche gleichzeitig die Punkte von $K_1$ transformirt werden, und zwar ähnlich durch eine reelle Punkttransformation des $R_3$. Aber $G_1$ war seinerseits durch eine reelle Punkttransformation des $R_3$ ähnlich entweder mit der Gruppe der Euklidischen oder mit einer der beiden Gruppen von Nichteuklidischen Bewegungen dieses Raumes, also ergiebt sich mit Berücksichtigung von Theor. 19, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}}, dass $\mathfrak{g}$ sechsgliedrig ist und durch eine reelle projective Transformation des $R_3$ in eine der drei genannten Gruppen von Bewegungen übergeführt werden kann.

\textit{Also unsre zehngliedrige Gruppe $G$ ist so beschaffen, dass bei Festhaltung eines reellen Punktes von allgemeiner Lage die $\infty^3$ hindurchgehenden reellen Linienelemente sechsgliedrig und zwar entweder Euklidisch oder Nichteuklidisch transformirt werden.}

Werden die bewussten Linienelemente Euklidisch transformirt, so bleibt mit jedem reellen Punkte von allgemeiner Lage zugleich ein hindurchgehendes reelles Bündel von $\infty^2$ Linienelementen invariant, $G$ lässt also eine reelle Pfaffsche Gleichung:
\hypertarget{lie-tg-III-de-Kap-23-Eq-15}{}
\begin{equation}
\sum_{1}^{4}{}^{\nu} \alpha_\nu(x_1 \ldots x_4)\, dx_\nu = 0 \tag{15}
\end{equation}
invariant, die natürlich nicht integrabel sein darf, weil sonst $G$ reell-imprimitiv wäre. Nun aber ist aus der Theorie des Pfaffschen Problems bekannt, dass mit jeder nicht integrabeln Pfaffschen Gleichung in vier Veränderlichen ein simultanes System invariant verknüpft ist. Dieses simultane System, das für die reelle Gleichung \hyperlink{lie-tg-III-de-Kap-23-Eq-15}{(15)} ebenfalls reell wird, müsste natürlich bei $G$ invariant bleiben, also wäre $G$ auch in diesem Falle reell-imprimitiv, also kommt der Fall, dass die $\infty^3$ Linienelemente durch einen festgehaltenen reellen Punkt Euklidisch transformirt werden, überhaupt nicht in Betracht.

Werden andrerseits die bewussten Linienelemente Nichteuklidisch transformirt, so ist mit jedem reellen Punkte von allgemeiner Lage ein imaginärer oder reeller Kegel zweiten Grades von Linienelementen verknüpft, der bei geeigneter Wahl der Veränderlichen entweder die Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-16}{}
\begin{equation}
dx_1^2 + \cdots + dx_4^2 = 0 \tag{16}
\end{equation}
oder die Form:
\hypertarget{lie-tg-III-de-Kap-23-Eq-17}{}
\begin{equation}
dx_1^2 + dx_2^2 + dx_3^2 - dx_4^2 = 0 \tag{17}
\end{equation}
erhält. Da nun $G$ zehngliedrig ist und die Linienelemente durch jeden festgehaltenen reellen Punkt sechsgliedrig transformirt, so ergiebt sich aus den Entwicklungen auf \mbox{\hyperlink{lie-tg-III-de-S-385}{S.~385}} ff., dass $G$ durch eine reelle Punkttransformation des $R_4$ entweder in die Gruppe der Euklidischen oder
\Folio{521}{Kapitel 23}{lie-III-later}{\PrintNumber{521}{521}}in eine der beiden Gruppen von Nichteuklidischen Bewegungen des $R_4$ übergeführt werden kann --- diese Fälle sind möglich, wenn die Form (16) auftritt --- oder dass es durch eine reelle Punkttransformation des $R_4$ ähnlich ist entweder mit der projectiven Gruppe einer der beiden Mannigfaltigkeiten:
\[
x_1^2 + x_2^2 + x_3^2 - x_4^2 = \pm 1
\]
oder mit der Gruppe:
\[
p_1 \ldots p_4, \quad x_\mu p_\nu - x_\nu p_\mu, \quad x_\mu p_4 + x_4 p_\mu \range{\mu, \nu = 1, 2, 3}
\]
--- diese Fälle entsprechen der Form (17).

Aber die drei letzten Gruppen kommen hier gar nicht in Betracht, denn bei jeder von ihnen giebt es augenscheinlich unter den Pseudokugeln mit gegebenem Mittelpunkt immer eine, die durch ihren Mittelpunkt geht. \textit{Demnach bleiben nur die Euklidischen und die Nichteuklischen
Bewegungen übrig und es ist somit bewiesen, dass diese drei Schaaren von Bewegungen des $R_4$ durch die auf \mbox{\hyperlink{lie-tg-III-de-S-515}{S.~515}} angegebenen Axiome vollständig charakterisirt sind.}

\medskip

Nunmehr wollen wir noch andeuten, wie sich diese Betrachtungen für Räume von mehr als vier Dimensionen gestalten.

Im $R_n$ $(n > 2)$ verlangen wir ebenfalls, dass der Raum eine Zahlenmannigfaltigkeit sei und dass die Bewegungen eine continuirliche, von infinitesimalen Transformationen erzeugte Gruppe bilden. Wird ein reeller Punkt: $y_1^0 \ldots y_n^0$ von allgemeiner Lage festgehalten, so soll jeder andre reelle Punkt: $x_1^0 \ldots x_n^0$ nur noch in solche reelle Punkte: $x_1 \ldots x_n$ übergehen, die einer gewissen Gleichung:
\[
W(y_1^0 \ldots y_n^0;\; x_1^0 \ldots x_n^0;\; x_1 \ldots x_n) = 0
\]
genügen. Dabei setzen wir voraus, dass diese Gleichung im Allgemeinen eine $(n - 1)$-fach ausgedehnte reelle Mannigfaltigkeit darstellt und dass sie für: $x_1 = y_1^0,\allowbreak{} \ldots,\allowbreak{} x_n = y_n^0$ nicht erfüllt ist.

Die durch den Punkt: $x_1^0 \ldots x_n^0$ gehende reelle Mannigfaltigkeit, die durch die Gleichung: $W = 0$ bestimmt ist, bezeichnen wir natürlich als eine Pseudokugel mit dem Mittelpunkte: $y_1^0 \ldots y_n^0$. Unsre letzte Forderung sagt dann offenbar aus, dass eine Pseudokugel niemals durch ihren Mittelpunkt gehen darf.

Schliesslich verlangen wir noch, dass in dem $R_n$ ein endlicher $n$-fach ausgedehnter Bereich abgegränzt werden kann, innerhalb dessen die folgenden Forderungen erfüllt sind: Hält man einen Punkt $P_1$ des Bereichs fest, so soll jeder andre Punkt des Bereichs sich innerhalb des Bereichs ganz frei auf der durch ihn gehenden Pseudokugel mit
\Folio{522}{Kapitel 23}{lie-III-later}{\PrintNumber{522}{522}}dem Mittelpunkte $P_1$ bewegen können. Hält man $q$ Punkte $P_1 \ldots P_q$ des Bereichs fest, die von allgemeiner gegenseitiger Lage sind, so soll stets, wenn $q < n - 1$ ist, jeder andre dem Bereiche angehörige Punkt $P$ von allgemeiner Lage sich ganz frei auf der Mannigfaltigkeit bewegen können, in der sich die $q$ durch $P$ gehenden Pseudokugeln mit den Mittelpunkten $P_1 \ldots P_q$ schneiden.

Wir behaupten, dass diese Forderungen zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen ausreichen. Den Beweis für diese Behauptung wollen wir aber nur andeuten.

Wir nehmen an, dass unsre Behauptung für den Raum von $n - 1$ Dimensionen schon bewiesen ist und zeigen auf Grund dieser Voraussetzung, dass unsre Behauptung auch für den Raum von $n$ Dimensionen richtig ist. Da wir sie in den Fällen $n = 3$ und $n = 4$ schon bewiesen haben, ist damit ihre Allgemeingültigkeit dargethan.

Um aber zu beweisen, dass unsre Behauptung im $R_n$ richtig ist, sobald sie es im $R_{n-1}$ ist, verfahren wir wie im Fall $n = 4$. Wir zeigen, dass jede Gruppe $G$, die unsre Axiome erfüllt, transitiv ist und dass bei ihr zwei endlich von einander entfernte Punkte eine und nur eine Invariante haben, ferner dass sie reell-primitiv und endlich ist und höchstens $\frac{1}{2} n(n + 1)$ Parameter enthält. Halten wir nunmehr einen reellen Punkt $P_1$ von allgemeiner Lage fest, so ergiebt sich leicht, dass die Punkte jeder allgemein gelegenen Pseudokugel mit dem Mittelpunkte $P_1$ durch eine Gruppe transformirt werden, die alle für den $R_{n-1}$ aufgestellten Axiome erfüllt, die also unter der gemachten Voraussetzung durch eine reelle Punkttransformation des $R_{n-1}$ entweder in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen dieses Raumes übergeführt werden kann.

Hieraus folgt zunächst, dass $G$ gerade $\frac{1}{2} n(n + 1)$ Parameter enthält. Ferner lässt sich genau wie im Falle: $n = 4$ beweisen, dass je zwei Punkte des $R_n$ eine Pseudogerade bestimmen. Man muss sich dabei auf die Untersuchungen des Herrn \gesperrt{Werner} stützen, der auf \gesperrt{Lies} Veranlassung die grössten Untergruppen bestimmt hat, die in der projectiven Gruppe einer nicht ausgearteten Mannigfaltigkeit zweiten Grades des Raumes von $n > 5$ Dimensionen enthalten sind\EDNote{fn83}{522}{*)}{Math. Ann. Bd. 35, S. 161 ff.}.

Nachdem die Existenz von Pseudogeraden erkannt ist, zeigt man, wiederum genau wie im Falle: $n = 4$, dass bei $G$ die $\infty^{n-1}$ reellen Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage entweder Euklidisch oder Nichteuklidisch transformirt werden.
\Folio{523}{Kapitel 23}{lie-III-later}{\PrintNumber{523}{523}}Schliesslich beweist man leicht, dass sie sicher nicht Euklidisch transformirt werden können, und durch Betrachtung der übrigen Fälle ergiebt sich, dass $G$ durch eine reelle Punkttransformation des $R_n$ entweder in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen des $R_n$ übergeführt werden kann.

\medskip

Wir wollen das gegenwärtige Kapitel damit beschliessen, dass wir ein kleines Versehen berichtigen, das sich auf \mbox{\hyperlink{lie-tg-III-de-S-446}{S.~446}} ff. eingeschlichen hat. Dort wird nämlich gesagt, dass das dritte Axiom des Herrn v. \gesperrt{Helmholtz} aus zwei Theilen bestehe, von denen der zweite gewisse Forderungen enthalte, die aus den im ersten Theile gestellten Forderungen nicht folgen, obwohl er seiner Fassung nach blos Folgerungen aus dem ersten Theile zu enthalten scheine.

In der That verhält es sich aber doch etwas anders. \textit{Wenn man nämlich den damals sogenannten ersten Theil des} \gesperrt{\textit{Helmholtz}}\textit{schen Axioms so versteht}, dass, wenn ein Punkt $P_1$ festgehalten wird, jeder andre Punkt sich ganz frei auf der durch ihn gehenden Pseudokugel mit dem Mittelpunkte $P_1$ bewegen können soll, und wenn man daraus den Schluss zieht, dass eine Pseudokugel niemals durch ihren Mittelpunkt gehen darf, so enthält allerdings der von uns sogenannte zweite Theil des dritten \gesperrt{Helmholtz}schen Axioms nichts, was nicht schon aus dem ersten Theile folgt; das zeigen ähnliche Ueberlegungen wie die, die wir in dem gegenwärtigen Kapitel benutzt haben, um z. B. im $R_3$ zu beweisen, dass drei Pseudokugeln, deren Mittelpunkte von allgemeiner gegenseitiger Lage sind, sich im Allgemeinen nur in einem Punkte schneiden. Da wir nun im Verlaufe unsrer Untersuchung über die \gesperrt{Helmholtz}schen Axiome es immer so aufgefasst haben, dass eine Pseudokugel nicht durch ihren Mittelpunkt gehen darf (vgl. \mbox{\hyperlink{lie-tg-III-de-S-465}{S.~465}} f.), so ist unsre auf \mbox{\hyperlink{lie-tg-III-de-S-446}{S.~446}} f. aufgestellte Eintheilung des \gesperrt{Helmholtz}schen dritten Axioms in zwei Theile unrichtig. Freilich bleibt immer noch die Thatsache bestehen, dass Herr v. \gesperrt{Helmholtz} die Folgerungen, die er aus seinem dritten Axiome zieht, hinstellt, ohne sie zu begründen, obwohl ihre Begründung gar nicht so einfach ist.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{524}{Kapitel 24}{lie-III-later}{\PrintNumber{524}{524}}
\LieKapitel{lie-tg-III-de}{24}{Kritik einiger neuerer Untersuchungen über die Grundlagen der Geometrie.}{Kapitel 24. Kritik einiger neuerer Untersuchungen über die Grundlagen der Geometrie.}

Auf die Untersuchungen \gesperrt{Riemanns} und des Herrn v. \gesperrt{Helmholtz} sind eine grosse Anzahl von Arbeiten über die Grundlagen der Geometrie gefolgt, die zum grössten Theile durch jene Untersuchungen veranlasst worden sind. Wir können hier nur auf einige von diesen Rücksicht nehmen und zwar natürlich nur auf solche, die directe Berührungspunkte mit der Gruppentheorie darbieten. Daher beschränken wir uns auf die \textit{metrische} Geometrie, die Untersuchungen über die Grundlagen der \textit{projectiven} Geometrie lassen wir bei Seite\EDNote{fn84}{524}{*)}{Dass man mit Hülfe der Gruppentheorie auch über die Grundlagen der projectiven Geometrie gewisse Aufschlüsse gewinnen können muss, liegt auf der Hand; einen wichtigen Beitrag dazu haben wir bereits in \mbox{\hyperlink{lie-tg-III-de-Kap-16}{Kap.~16}} geliefert. Dort haben wir ja gezeigt, dass die allgemeine projective Gruppe des $R_n$ und die mit ihr ähnlichen Gruppen die einzigen endlichen continuirlichen Gruppen von Punkttransformationen des $R_n$ sind, bei denen erst $n + 3$ verschiedene Punkte eine Invariante haben. Hieraus folgt, dass zum Aufbau der projectiven Geometrie einer $n$-fach ausgedehnten Zahlenmannigfaltigkeit nur ein Axiom erforderlich ist, nämlich dieses: Es giebt in der betreffenden Mannigfaltigkeit eine endliche continuirliche Gruppe von Punkttransformationen, bei der $n + 2$ Punkte keine Invariante haben.}.

Wir wenden uns zuerst zur Arbeit des Herrn \gesperrt{de Tilly}: Sur les principes fondamentaux de la géométrie et de la mécanique\EDNote{fn85}{524}{**)}{Mémoires de la société des sciences phys. et nat. de Bordeaux, II. Série, Tome 3 (Jahrgang 1878---79).}, sodann gehen wir kurz auf gewisse Bemerkungen ein, die von den Herren \gesperrt{F. Klein} und \gesperrt{Lindemann} gemacht worden sind\EDNote{fn86}{524}{***)}{Die folgenden Bemerkungen über die Herren: \gesperrt{de Tilly}, \gesperrt{F. Klein} und \gesperrt{Lindemann} finden sich zum Theil schon in einer Note von \gesperrt{Lie} (Leipziger Berichte 1892, S. 106 ff.).}, endlich besprechen wir zwei Arbeiten des Herrn \gesperrt{Killing}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{104}

Herr \gesperrt{de Tilly} macht den Versuch, die Geometrie des dreifach ausgedehnten Raumes zu begründen und solche Axiome aufzustellen, die entweder auf die Euklidische Geometrie oder auf eine der beiden Nichteuklidischen führen.

Er definirt zunächst die Fläche als Gränze zweier Raumtheile, die Curve als Gränze zweier Flächentheile, den Punkt als Gränze zweier Curventheile.

\Folio{525}{Kapitel 24}{lie-III-later}{\PrintNumber{525}{525}}
Sodann führt er den Begriff Entfernung zweier Punkte ein. Er versteht darunter vorläufig nur eine Grösse, die durch die beiden Punkte bestimmt ist; um aber den Begriff genauer festzustellen, denkt er sich zwei Punkte $A$ und $B$ durch irgend eine Curve verbunden und lässt einen Punkt $P$ diese Curve in der Richtung von $B$ nach $A$ durchlaufen: er verlangt, \textit{dass sich die Entfernung $AP$ dabei continuirlich ändere, immer positiv bleibe und schliesslich gegen Null convergire.}

Ausser dieser Voraussetzung macht Herr \gesperrt{de Tilly} nur noch die folgende: \textit{Wenn ein System von beliebig vielen Punkten: $A, B, C, D\ldots$ gegeben ist und wenn der Punkt $B'$ so beschaffen ist, dass die beiden Entfernungen $AB'$ und $AB$ einander gleich sind, so soll es stets auch solche Punkte: $C', D'\ldots$ geben, dass die Gleichungen:}
\begin{gather*}
AC = AC', \quad AD = AD', \ldots \\
BC = B'C', \quad BD = B'D', \ldots \\
CD = C'D', \ldots
\end{gather*}
\textit{erfüllt sind.}

Auf Grund dieser wenigen Voraussetzungen glaubt Herr \gesperrt{de Tilly} beweisen zu können, dass entweder die Euklidische Geometrie gilt oder eine der beiden Nichteuklidischen.

Man kann gegen die \gesperrt{de Tilly}schen Voraussetzungen sofort einwenden, dass es keinen Sinn hat, von einer \textit{continuirlichen} Aenderung der Entfernung zu reden, so lange man noch gar nicht weiss, dass die Punkte des $R_3$ durch Coordinaten bestimmbar sind. Wüsste man das, so wäre unmittelbar klar, dass die Entfernung zweier Punkte $A$ und $B$ eine Function der Coordinaten von $A$ und $B$ ist, und es wäre ganz berechtigt, zu verlangen, dass sich die Entfernung $AP$ continuirlich ändere, wenn $P$ eine zwischen $A$ und $B$ gedachte Curve durchläuft. So aber, wo man über die Bestimmbarkeit der Punkte durch Coordinaten noch gar nichts weiss, ist es offenbar unerlaubt, von einer continuirlichen Aenderung der Entfernung zu sprechen.

Dieser Einwand wird auch dadurch nicht hinfällig, dass Herr \gesperrt{de Tilly} an einer andern Stelle ohne Benutzung des Begriffs der Entfernung beweist oder vielmehr zu beweisen versucht, dass die Punkte des $R_3$ durch Coordinaten bestimmbar sind. Denn selbst wenn der \gesperrt{de Tilly}sche Beweis hierfür unanfechtbar wäre, so würde doch die Nothwendigkeit bestehen bleiben, in dem Axiome über die Entfernung ausdrücklich hervorzuheben, dass die Punkte durch Coordinaten bestimmt gedacht werden, es würde also auch dann noch die \textit{Fassung} des \gesperrt{de Tilly}schen Axioms ungenügend sein.

\Folio{526}{Kapitel 24}{lie-III-later}{\PrintNumber{526}{526}}
Nun aber ist Herrn \gesperrt{de Tillys} Beweis für die Bestimmbarkeit der Punkte durch Coordinaten alles andre als unanfechtbar. Denn dieser Beweis stützt sich nicht blos auf den Begriff: geschlossene Fläche, der auf dem \gesperrt{de Tilly}schen Standpunkte kaum definirbar ist, sondern auch auf allerhand andre Betrachtungen von zweifelhafter Beschaffenheit. Ueberhaupt ist es ja von vornherein ganz aussichtslos, beweisen zu wollen, dass jeder Punkt des $R_3$ durch drei Coordinaten bestimmbar ist, solange man nur die Begriffe: Fläche, Curve und Punkt hat; macht sich doch jetzt immer mehr und mehr die Auffassung geltend, dass die Einführung des Coordinatenbegriffs in die Geometrie auf einem besonderen Axiome beruht. Wie freilich dieses Axiom zu fassen ist, darüber dürften noch verschiedene Meinungen möglich sein.

Hieraus folgt, dass das Axiom des Herrn \gesperrt{de Tilly} über die Entfernung vollständig in der Luft schwebt und dass es so, wie es vorliegt, ganz und gar ungeeignet ist, um darauf Schlüsse zu bauen. Die Betrachtungen, die Herr \gesperrt{de Tilly} an sein Axiom knüpft, können infolgedessen auch keine Beweiskraft haben, obwohl sie in mancher Beziehung nicht ohne Interesse sind.

Etwas andres ist es, wenn man Herrn \gesperrt{de Tillys} Voraussetzungen dadurch vervollständigt, dass man von vornherein das Axiom aufstellt: \textit{Der $R_3$ ist eine Zahlenmannigfaltigkeit.} Thut man das, so kann man der Definition, die Herr \gesperrt{de Tilly} von der Entfernung giebt, eine vollständig befriedigende Fassung geben. Fügt man überdies noch die Annahme hinzu, dass die Bewegungen des $R_3$ eine continuirliche Gruppe bilden, deren Gleichungen gewisse Differentialquotienten besitzen, so lässt sich sogar zeigen, dass die Voraussetzungen des Herrn \gesperrt{de Tilly}, wenn sie in dieser Weise vervollständigt werden, ausreichend sind, um die Euklidischen und die Nichteuklidischen Bewegungen des $R_3$ zu charakterisiren.

In der That, unter den gemachten Annahmen zeigen die \gesperrt{de Tilly}schen Voraussetzungen, dass nach Festhaltung eines reellen Punktes $P$ des $R_3$ jeder andre reelle Punkt dieses Raumes sich ganz frei auf einer reellen Fläche bewegen kann, die niemals durch $P$ hindurchgeht. Hieraus aber folgt nach den Entwicklungen des vorigen Kapitels sofort, dass die Gruppe der Bewegungen des $R_3$ durch eine reelle Punkttransformation entweder in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen übergeführt werden kann.

Wir sehen hieraus, dass es möglich ist, die Voraussetzungen des
\Folio{527}{Kapitel 24}{lie-III-later}{\PrintNumber{527}{527}}Herrn \gesperrt{de Tilly} so zu vervollständigen, dass sie zur Charakterisirung der Euklidischen und der Nichteuklidischen Bewegungen des $R_3$ hinreichen. Soviel wir daher auch gegen Herrn \gesperrt{de Tillys} ganze Untersuchungen einzuwenden haben, so glauben wir doch gern, dass sein Werk Beachtung verdient.

Herr \gesperrt{Killing} kommt zweimal auf die \gesperrt{de Tilly}sche Arbeit zu sprechen, zuerst in seinem Braunsberger Programm von 1884 „Erweiterung des Raumbegriffs“ und dann in Bd. 35 der Math. Annalen, auf S. 430.

An der ersten Stelle drückt sich Herr \gesperrt{Killing} sehr unklar aus, so dass es uns nicht gelungen ist, den wahren Sinn seiner kritischen Bemerkungen zu verstehen. An der zweiten Stelle dagegen thut er Herrn \gesperrt{de Tilly} Unrecht; dort behauptet er nämlich, dass die Voraussetzungen des Herrn \gesperrt{de Tilly} darauf hinauskämen, dass bei der Gruppe der Bewegungen des $R_3$ zwei Punkte eine und nur eine und mehr als zwei Punkte keine wesentliche Invariante haben sollten. Diese Behauptung ist nicht richtig. Allerdings folgt aus Herrn \gesperrt{de Tillys} Voraussetzungen, wenn man sie in der früher angegebenen Weise vervollständigt, dass die Gruppe der Bewegungen die betreffenden Eigenschaften hat; aber Herr \gesperrt{de Tilly} verlangt ausserdem noch, dass nach Festhaltung eines Punktes $P$ jeder andre Punkt sich ganz frei auf einer nicht durch $P$ gehenden Fläche bewege und durch diese Forderung werden eben die Gruppen ausgeschlossen, die nicht in die Gruppe der Euklidischen oder in eine der beiden Gruppen von Nichteuklidischen Bewegungen übergeführt werden können.

Auch Herr \gesperrt{Veronese} erwähnt in seinem Werke: \textit{Fondamenti di geometria} die Arbeit des Herrn \gesperrt{de Tilly}, aber auch nicht in ganz zutreffender Weise. Er sagt nämlich unter Anderm, bereits Herr \gesperrt{de Tilly} habe behauptet, dass das \gesperrt{Helmholtz}sche Monodromieaxiom überflüssig sei. Nun benutzt allerdings Herr \gesperrt{de Tilly} das Monodromieaxiom nicht, denn er verlangt von vornherein nicht einmal, dass nach Festhaltung von zwei Punkten noch continuirliche Bewegung möglich sei, vielmehr versucht er dies auf Grund seiner Voraussetzungen zu beweisen und überdies zu zeigen, dass nach Festhaltung zweier Punkte alle andern Punkte geschlossene Bahncurven beschreiben und schliesslich gleichzeitig in ihre Anfangslagen zurückkommen. Dagegen behauptet Herr \gesperrt{de Tilly} keineswegs, dass das \gesperrt{Helmholtz}sche Monodromieaxiom aus den übrigen Axiomen des Herrn v. \gesperrt{Helmholtz} folge, auch können seine Betrachtungen, selbst wenn sie \Folio{528}{Kapitel 24}{lie-III-later}{\PrintNumber{528}{528}}stichhaltig wären, nicht als Beweis für eine derartige Behauptung gelten, denn Herr \gesperrt{de Tilly} macht über die Abstandsfunction Voraussetzungen, die bei Herrn v. \gesperrt{Helmholtz} nicht vorkommen, überhaupt \textit{hat er ja alle \gesperrt{Helmholtz}schen Axiome durch andre ersetzt.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{105}

In einer Abhandlung aus dem Jahre 1890 in Bd. 37 der Math. Ann. kommt Herr F. \gesperrt{Klein} auch auf das \gesperrt{Helmholtz}sche Monodromieaxiom zu sprechen (a. a. O. S.~564 f.).

Herr \gesperrt{Klein} erhebt dort den Anspruch, die Ueberflüssigkeit eines Theils des \gesperrt{Helmholtz}schen Monodromieaxioms durch eine einfache Ueberlegung ohne alle Rechnung dargethan zu haben, während nach seiner Ansicht \gesperrt{Lie} eines ausführlichen Beweises bedarf, um zu demselben Ergebnisse zu gelangen\EDNote{fn87}{528}{*)}{Herr \gesperrt{Klein} führt hier die \gesperrt{Lie}sche Note an: Bemerkungen zu v. \gesperrt{Helmholtz}'s Arbeit über die Thatsachen, welche der Geometrie zu Grunde liegen (Leipz. Ber. 1886). In dieser Note theilt jedoch \gesperrt{Lie} blos Resultate mit, ohne die Beweise auszuführen. Den ausführlichen Beweis für die Ueberflüssigkeit des \textit{wirklichen} Monodromieaxioms veröffentlichte \gesperrt{Lie} erst 1890 in den Leipziger Berichten, die betreffende Abhandlung lag aber Herrn \gesperrt{Klein} noch nicht vor, als er seine Arbeit schrieb.}. Herr \gesperrt{Veronese}, der in seinem schon erwähnten Buche: Fondamenti di geometria die wichtigsten Ergebnisse, zu denen \gesperrt{Lie} bei seinen Untersuchungen über die Grundlagen der Geometrie gelangt ist, ganz richtig wiedergiebt, bestätigt diese \gesperrt{Klein}sche Auffassung und behauptet sogar, Herr \gesperrt{Klein} habe einen viel einfacheren Beweis für die Ueberflüssigkeit des genannten Axioms in seiner ganzen Ausdehnung geliefert.

Sehen wir uns nun die \gesperrt{Klein}schen Betrachtungen näher an, so bemerken wir sofort',
dass Herr \gesperrt{Klein} in Wirklichkeit für das von \gesperrt{Lie} gewonnene Ergebniss überhaupt gar keinen Beweis liefert, geschweige denn einen viel einfacheren als \gesperrt{Lie}. Herr \gesperrt{Klein} stellt sich nämlich gar nicht auf den \gesperrt{Helmholtz}schen Standpunkt, er geht gar nicht von den drei ersten \gesperrt{Helmholtz}schen Axiomen aus und versucht zu beweisen, dass aus diesen ein Theil des Monodromieaxioms folgt, sondern er wendet Ueberlegungen an, deren Anwendbarkeit erst aus den \gesperrt{Helmholtz}schen Axiomen bewiesen werden müsste, bei ihm aber auch nicht mit einem Worte bewiesen wird.

In der That, Herr \gesperrt{Klein} spricht von Drehungen um eine Axe und sein Verfahren besteht darin, dass er sich die Axe um einen
\Folio{529}{Kapitel 24}{lie-III-later}{\PrintNumber{529}{529}}ihrer Punkte soweit gedreht denkt, bis sie in umgekehrter Richtung in ihre ursprüngliche Lage fällt. Nun aber kann man, wenn man blos die \gesperrt{Helmholtz}schen Axiome voraussetzt, unter Drehungen um eine Axe nur die Bewegungen verstehen, die nach Festhaltung zweier Punkte $P_1$ und $P_2$ noch möglich sind; ob bei diesen Bewegungen ausser $P_1$ und $P_2$ noch andre Punkte in Ruhe bleiben, darüber weiss man vorläufig noch gar nichts, unter der Axe der betreffenden Drehungen könnte man daher nur den Inbegriff der beiden Punkte: $P_1$ und $P_2$ verstehen. Dass man aber auf eine solche Axe die \gesperrt{Klein}schen Betrachtungen nicht anwenden kann, liegt, wie uns scheint, auf der Hand.

Es ist überhaupt sicher, dass man, um zu beweisen, dass das Monodromieaxiom aus den übrigen Axiomen des Herrn v. \gesperrt{Helmholtz} folgt, ganz andre Hülfsmittel anwenden muss, als die Herren v. \gesperrt{Helmholtz} und \gesperrt{Klein} benutzt haben. Dass die Gruppentheorie zur Erledigung der Frage führt, haben wir gesehen.

Herr \gesperrt{Lindemann} erwähnt in seinen Vorlesungen\EDNote{fn88}{529}{*)}{s. Bd. II, Thl. 1, S.~546 Anm.} über Geometrie ebenfalls die aus dem Jahre 1886 stammende \gesperrt{Lie}sche Note, es sind ihm aber dabei eine Reihe Missverständnisse untergelaufen, nicht blos gegenüber \gesperrt{Lie} selbst, sondern auch Herrn v. \gesperrt{Helmholtz} gegenüber.

Wenn Herr \gesperrt{Lindemann} anführt, dass Herr v. \gesperrt{Helmholtz} sich ebenso wie er auf projective Gruppen beschränke, so thut er Herrn v. \gesperrt{Helmholtz} Unrecht. In seiner Abhandlung in den Göttinger Nachrichten von 1868 denkt Herr v. \gesperrt{Helmholtz} gar nicht daran, zu verlangen, dass bei den Bewegungen jede Gerade wieder in eine Gerade übergehe, in seinen Axiomen kommt ja weder das Wort Gerade noch ein Begriff dieser Art vor. Andrerseits bezeichnet Herr v. \gesperrt{Helmholtz} in seinen populären Vorträgen allerdings die kürzeste Linie zwischen zwei Punkten als eine \gesperrt{\textit{Geradeste}}\textit{, aber er braucht diese Benennung eben im Gegensatze zu dem Worte Gerade.}

Ferner irrt sich Herr \gesperrt{Lindemann}, wenn er behauptet, unter diesen Umständen werde \gesperrt{Lies} Bedenken hinfällig, dass es nicht ohne Weiteres erlaubt sei, die unendlich kleinen Bewegungen durch lineare Functionen darzustellen. Denn selbst wenn Herr v. \gesperrt{Helmholtz} blos projective Transformationen in Betracht zöge, was er aber, wie gesagt, nicht thut, selbst wenn das der Fall wäre, so wäre es doch nicht von vornherein erlaubt anzunehmen, dass unter den infinitesimalen Transformationen, die den Punkt: $x = x_0$, $y = y_0$, $z = z_0$ invariant lassen,
\Folio{530}{Kapitel 24}{lie-III-later}{\PrintNumber{530}{530}}keine auftrete, die blos Glieder von zweiter Ordnung in: $x - x_0$, $y - y_0$, $z - z_0$ enthielte. Eine andre Sache ist es, dass in Folge der Fehler, die Herr v. \gesperrt{Helmholtz} begangen hat, seine Resultate eigentlich nur für \textit{lineare}, also nicht einmal für projective Gruppen bewiesen sind.

Ein Missverständniss ist es endlich, wenn Herr \gesperrt{Lindemann} angiebt, \gesperrt{Lie} halte es für wahrscheinlich, dass die Forderung, der Kreis solle eine geschlossene Linie sein, sich aus den übrigen \gesperrt{Helmholtz}schen Axiomen als Folgerung ergebe, und wenn er hinzufügt, dass diese Vermuthung für die parabolische Geometrie unzutreffend sei. \gesperrt{Lie} hat stets betont, dass in der Ebene, wenn man die an und für sich betrachtet, die Forderung: der Kreis solle eine geschlossene Curve sein, nicht aus den übrigen \gesperrt{Helmholtz}schen Axiomen folgt; dagegen hat er nicht blos behauptet, sondern bewiesen, dass die Sache anders liegt, wenn man die Ebene als einen Theil des dreifach ausgedehnten Raumes ansieht: in diesem Falle ist das Monodromieaxiom überflüssig, wenn man das \gesperrt{Helmholtz}sche Axiom der freien Beweglichkeit des Raumes in geeigneter Weise deutet\EDNote{fn89}{530}{*)}{In den vorstehenden Auseinandersetzungen sind übrigens die Missverständnisse, die Herr \gesperrt{Lindemann} in wenig Zeilen begangen hat, noch nicht erschöpft; es ist aber unnöthig, weiter darauf einzugehen.}.

\begin{kleindruck}
Wir benutzen diese Gelegenheit, um auch eine Stelle in dem ersten Bande des \gesperrt{Lindemann}schen Werkes zu berichtigen; wir meinen die Stelle auf S. 1023 ff., wo Herr \gesperrt{Lindemann} den Versuch macht, die von \gesperrt{Lie} geschaffene Theorie der Berührungstransformationen für den Fall zu entwickeln, dass man die \gesperrt{Clebsch}schen Connexcoordinaten zu Grunde legt. Obwohl die Lösung dieser Aufgabe aus den damals von \gesperrt{Lie} schon längst gegebenen Formeln für homogene Berührungstransformationen unmittelbar abgelesen werden kann, sind doch nicht blos die \gesperrt{Lindemann}schen Entwicklungen sondern auch seine Kriterien unrichtig.

Wir wollen uns begnügen, die richtigen Kriterien abzuleiten und zwar gleich für den Raum von beliebig vielen Dimensionen.

Es seien $x_1 \ldots x_{n+1}$ homogene Punktcoordinaten im Raume von $n$ Dimensionen und $u_1 \ldots u_{n+1}$ seien homogene Coordinaten der ebenen $(n - 1)$-fach ausgedehnten Mannigfaltigkeiten dieses Raumes; besteht dann zwischen den $x$ und den $u$ die Gleichung:
\hypertarget{lie-tg-III-de-Kap-24-Eq-1}{}
\begin{equation}
\sum_{1}^{n+1}{}^{\nu} u_\nu x_\nu = 0, \tag{1}
\end{equation}
so sind: $x_1 \ldots x_{n+1}$, $u_1 \ldots u_{n+1}$ die homogenen Coordinaten der $M_{n-1}$-elemente oder, wie wir früher sagten, der Elemente des $R_n$ (s. \mbox{\hyperlink{lie-tg-III-de-S-480}{S.~480}} u. Abschn. II, S. 103).

Die Berührungstransformationen des $R_n$ lassen sich nun, was jedoch eines Beweises bedarf, ohne wesentliche Beschränkung der Allgemeinheit definiren als diejenigen Transformationen von der Form:
\Folio{531}{Kapitel 24}{lie-III-later}{\PrintNumber{531}{531}}
\hypertarget{lie-tg-III-de-Kap-24-Eq-2}{}
\begin{equation}\tag{2}
\left\{
\begin{gathered}
\begin{aligned}
x'_\nu &= F_\nu(x_1 \ldots x_{n+1},\quad u_1 \ldots u_{n+1}) \\
u'_\nu &= \Phi_\nu(x_1 \ldots x_{n+1},\quad u_1 \ldots u_{n+1})
\end{aligned} \\
{\scriptstyle (\nu = 1 \ldots n + 1)},
\end{gathered}
\right.
\end{equation}
die so beschaffen sind, dass die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-24-Eq-3}{}
\begin{equation}\tag{3}
\left\{
\begin{aligned}
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu F_\nu &= \sum_{1}^{n+1}{}^{\nu} u_\nu x_\nu \\
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu d F_\nu &= \sum_{1}^{n+1}{}^{\nu} u_\nu d x_\nu \\
\sum_{1}^{n+1}{}^{\nu} F_\nu d \Phi_\nu &= \sum_{1}^{n+1}{}^{\nu} x_\nu d u_\nu
\end{aligned}
\right.
\end{equation}
identisch erfüllt sind. Die charakteristischen Eigenschaften dieser Transformationen kann man aber auf Grund von Abschn.\ II, S.\ 135 ff.\ ohne Weiteres angeben.

In der That, dort ist gezeigt, dass die Gleichung:
\hypertarget{lie-tg-III-de-Kap-24-Eq-4}{}
\begin{equation}\tag{4}
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu d F_\nu = \sum_{1}^{n+1}{}^{\nu} u_\nu d x_\nu
\end{equation}
dann und nur dann identisch besteht, wenn die $F_\nu$ homogen von nullter Ordnung und die $\Phi_\nu$ homogen von erster Ordnung in den $u$ sind und wenn ausserdem die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-24-Eq-5}{}
\begin{equation}\tag{5}
\left\{
\begin{gathered}
(F_\mu F_\nu)_{x,\, u} = (\Phi_\mu \Phi_\nu)_{x,\, u} = (\Phi_\mu F_\nu)_{x,\, u} = 0 \\
(\Phi_\mu F_\mu)_{x,\, u} = 1 \\
{\scriptstyle (\mu,\, \nu = 1 \ldots n + 1;\; \mu \neq \nu)}
\end{gathered}
\right.
\end{equation}
identisch erfüllt sind; zugleich ist bewiesen, dass dann die $2n + 2$ Functionen: $F_1 \ldots F_{n+1}$, $\Phi_1 \allowbreak{}\ldots \Phi_{n+1}$ immer von einander unabhängig sind. Der Ausdruck $(F\Phi)_{x,\, u}$ hat dabei die Bedeutung:
\[
(F\Phi)_{x,\, u} = \sum_{1}^{n+1}{}^{\nu} \left\{\frac{\partial F}{\partial u_\nu} \frac{\partial \Phi}{\partial x_\nu} - \frac{\partial F}{\partial x_\nu} \frac{\partial \Phi}{\partial u_\nu}\right\}.
\]
Soll andrerseits die Gleichung:
\hypertarget{lie-tg-III-de-Kap-24-Eq-4p}{}
\begin{equation}\tag{4'}
\sum_{1}^{n+1}{}^{\nu} F_\nu d \Phi_\nu = \sum_{1}^{n+1}{}^{\nu} x_\nu d u_\nu
\end{equation}
identisch bestehen, so ist aus demselben Grunde offenbar nothwendig und hinreichend, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-5}{(5)} erfüllt sind und dass die $F_\nu$ homogen von erster und die $\Phi_\nu$ homogen von nullter Ordnung in den $x$ sind. Demnach sind die Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-5}{(5)} und
\Folio{532}{Kapitel 24}{lie-III-later}{\PrintNumber{532}{532}}
\hypertarget{lie-tg-III-de-Kap-24-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{gathered}
\begin{aligned}
\sum_{1}^{n+1}{}^{\tau} x_\tau \frac{\partial F_\nu}{\partial x_\tau} &= F_\nu, & \sum_{1}^{n+1}{}^{\tau} x_\tau \frac{\partial \Phi_\nu}{\partial x_\tau} &= 0 \\
\sum_{1}^{n+1}{}^{\tau} u_\tau \frac{\partial \Phi_\nu}{\partial u_\tau} &= \Phi_\nu, & \sum_{1}^{n+1}{}^{\tau} u_\tau \frac{\partial F_\nu}{\partial u_\tau} &= 0
\end{aligned} \\
{\scriptstyle (\nu = 1 \ldots n + 1)}
\end{gathered}
\right.
\end{equation}
zusammen die nothwendigen und hinreichenden Bedingungen für das identische Bestehen der Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-4}{(4)} und $(4')$.

Aber die Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-5}{(5)} und (6) sind zugleich auch die nothwendigen und hinreichenden Bedingungen für das identische Bestehen der Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-3}{(3)}. Sollen nämlich die Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-3}{(3)} erfüllt sein, so ist jedenfalls nothwendig, dass (4) und $(4')$ identisch befriedigt sind, das aber tritt, wie wir soeben sahen, dann und nur dann ein, wenn die $F_\nu$ und $\Phi_\nu$ den Bedingungen \hyperlink{lie-tg-III-de-Kap-24-Eq-5}{(5)} und (6) genügen. Ist diese Forderung erfüllt, so sind die Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-4}{(4)} und $(4')$ Identitäten, es besteht also zugleich auch eine Identität von der Form:
\[
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu F_\nu = \sum_{1}^{n+1}{}^{\nu} u_\nu x_\nu + C,
\]
das ist aber wegen der Homogeneitätsbedingungen (6) dann und nur dann möglich, wenn $C$ verschwindet. Unter den gemachten Voraussetzungen sind also alle drei Gleichungen \hyperlink{lie-tg-III-de-Kap-24-Eq-3}{(3)} identisch erfüllt.

\textit{Wir sehen hieraus, dass das Bestehen der Gleichungen \textup{(5)} und \textup{(6)} nothwendig und hinreichend ist, damit die Gleichungen \textup{(2)} eine Berührungstransformation des $R_n$ darstellen.}

\end{kleindruck}
\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{106}

Herr \gesperrt{Killing} hat eine ganze Reihe von Arbeiten über die Grundlagen der Geometrie veröffentlicht, von denen aber nur zwei einen gruppentheoretischen Charakter tragen, nämlich das schon erwähnte Braunsberger Programm von 1884 und eine 1892 erschienene Abhandlung im Crelleschen Journal (Bd.\ 109, S.\ 121---186).

Das Programm von 1884 lassen wir hier bei Seite, da die darin abgeleiteten Ergebnisse über die Grundlagen der Geometrie sich auf die Ebene beschränken, wir werden aber später aus andern Gründen auf dieses Programm zurückkommen.

Was nun die Abhandlung im Crelleschen Journal angeht, so können wir natürlich nicht der ganzen langen Abhandlung von Anfang bis zu Ende nachgehen, sondern wir müssen uns begnügen, einige Stellen auszuwählen, die ganz besonders die Kritik herausfordern.

Nachdem Herr \gesperrt{Killing} gewisse Axiome aufgestellt hat, die sich auf endlich von einander entfernte Punkte beziehen, versucht er in \mbox{\hyperlink{lie-tg-III-de-Par-10}{§~10}} seiner Arbeit (S.\ 159 ff.) die Existenz eines quadratischen \Folio{533}{Kapitel 24}{lie-III-later}{\PrintNumber{533}{533}}Bogenelementes zu beweisen. Er verfällt aber dabei nicht blos in denselben Fehler wie Herr v.\ \gesperrt{Helmholtz}, sondern begeht noch andre wesentliche Fehler.

Die Betrachtungen auf S.\ 161 erscheinen uns unverständlich.

Auf S.\ 162 wird ohne Weiteres aus dem Verhalten unendlich benachbarter Punkte auf das endlich von einander entfernter Punkte geschlossen. Herr \gesperrt{Killing} betrachtet alle Transformationen einer Gruppe, die einen bestimmten Punkt $P$ invariant lassen, und nimmt an, dass die dem Punkte $P$ unendlich benachbarten Punkte: $dx_1 \ldots dx_n$ derart transformirt werden, dass ein linearer Ausdruck:
\[
c_1 dx_1 + \cdots + c_n dx_n
\]
invariant bleibt. Er schliesst daraus, dass dann mit dem Punkte $P$ zugleich ein $(n - 1)$-dimensionales Gebiet durch $P$ in Ruhe bleibt. Dieser Schluss ist aber offenbar ganz unzulässig, denn unter den gemachten Voraussetzungen ist es zwar sicher, dass die betreffende Gruppe einen \gesperrt{Pfaff}schen Ausdruck:
\[
\sum_{1}^{n}{}^{\nu} \alpha_\nu(x_1 \ldots x_n)\, dx_\nu
\]
invariant lässt, aber dieser Ausdruck bestimmt nur dann eine $(n - 1)$-fach ausgedehnte Mannigfaltigkeit durch $P$, die gleichzeitig mit $P$ in Ruhe bleibt, wenn er, gleich Null gesetzt, eine integrable \gesperrt{Pfaff}sche Gleichung liefert.

Auf S.\ 163 werden mit den infinitesimalen Transformationen der dort betrachteten linearen homogenen Gruppe Operationen vorgenommen, die einfach unerlaubt sind. Kein Wunder daher, dass Herr \gesperrt{Killing} auf S.\ 166 zu einem ganz falschen Satze über lineare homogene Gruppen gelangt. Dass dieser Satz falsch ist, zeigt schon die lineare homogene Gruppe:
\begin{alignat*}{4}
  x_4 p_1 &{}+{}& 2 x_1 p_2 &{}+{}& 3 x_2 p_3 &      & \\
  x_1 p_1 &{}-{}&   x_2 p_2 &{}-{}& 3 x_3 p_3 &{}+{}& 3 x_4 p_4 \\
2 x_2 p_1 &{}+{}&   x_3 p_2 &     &           &{}+{}& 3 x_1 p_4
\end{alignat*}
in den vier Veränderlichen $x_1 \ldots x_4$ (vgl.\ S.\ 187 d.\ Abschn.). Diese Gruppe lässt nämlich kein „ebenes Gebilde“ in Ruhe, sie ist auch nicht transitiv und doch zerlegt sie den Raum nicht „in quadratische Gebilde, von denen ein jedes in sich bewegt wird“.

In \mbox{\hyperlink{lie-tg-III-de-Par-11}{§~11}} und 12 seiner Arbeit geht Herr \gesperrt{Killing} davon aus, dass das Quadrat des Bogenelements ein Differentialausdruck zweiten Grades ist, dessen Determinante nicht verschwindet, und fragt --- so können wir es ausdrücken --- unter welchen Bedingungen dieses \Folio{534}{Kapitel 24}{lie-III-later}{\PrintNumber{534}{534}}Bogenelement bei einer $\frac{1}{2} n(n + 1)$-gliedrigen Gruppe invariant bleibt, die die Linienelemente durch jeden festgehaltenen reellen Punkt von allgemeiner Lage $\frac{1}{2} n(n - 1)$-gliedrig transformirt.

Er giebt drei Lösungen für diese Aufgabe. Die erste beruht auf einer Verbindung der Untersuchungen der Herren \gesperrt{Christoffel} und \gesperrt{Lipschitz} mit der Lieschen Theorie der Definitionsgleichungen einer Gruppe. Die dritte Lösung ist nur eine Umgestaltung der Lösung, die Lie bereits 1885 in Bd.\ X seines norwegischen Archivs veröffentlicht hat (vgl.\ S.\ 325) und doch wird dieser Umstand gar nicht einmal erwähnt. Die zweite Lösung endlich beruht zwar zum Theil auf \gesperrt{Killings} eignen Untersuchungen über die Zusammensetzung der Gruppen, dagegen in noch höherem Masse auf Lies Theorien\EDNote{fn90}{534}{*)}{Erwähnt sei beiläufig, dass Herr \gesperrt{Killing} die Begriffe \textit{systatisch} und \textit{imprimitiv} sowie \textit{asystatisch} und \textit{primitiv} verwechselt.}.

Die vorstehenden Bemerkungen, die sich noch beträchtlich vermehren liessen, zeigen zur Genüge, dass die \gesperrt{Killing}sche Arbeit keinen Fortschritt in den Untersuchungen über die Grundlagen der Geometrie bezeichnet; es ist das um so mehr zu verwundern, als Herrn \gesperrt{Killing} bei der Abfassung seiner Arbeit die ganze Theorie der Transformationsgruppen zu Gebote stand. Dass Herr \gesperrt{Killing} es nicht für nöthig gehalten hat, Lies zwei, bereits 1890 erschienene, grosse Arbeiten über die Grundlagen der Geometrie anzuführen, sei nur nebenbei erwähnt.

\medskip

An dieser Stelle mag noch mit ein paar Worten \gesperrt{Grassmanns} gedacht werden.

In einem Anhange zu dem 1878 erschienenen Neudrucke seiner Ausdehnungslehre von 1844 spricht \gesperrt{Grassmann} über die Grundlagen der Geometrie und macht dabei einige Bemerkungen, die gegen \gesperrt{Riemann} und Herrn v.\ \gesperrt{Helmholtz} gerichtet sind. Diese Bemerkungen, die übrigens während \gesperrt{Grassmanns} letzter Krankheit und kurz vor seinem Tode geschrieben sind, zeigen aber nur, dass dieser hervorragende Geometer nicht mehr dazu gekommen ist, die \gesperrt{Riemann}schen und die \gesperrt{Helmholtz}schen Untersuchungen genauer zu studiren und die darin enthaltenen Leistungen zu würdigen. Besonders merkwürdig ist, dass \gesperrt{Grassmann} dabei anscheinend übersehen hat, dass er selbst schon in seiner Ausdehnungslehre von 1862 Nichteuklidische Geometrie im Raume von beliebig vielen Dimensionen getrieben hat; denn der Begriff des Normalsystems, den \gesperrt{Grassmann} auf S.\ 112 ff.\ dieser Ausdehnungslehre einführt, kommt einfach darauf hinaus, dass jedesmal, wenn in einem Raume von $n$ Dimensionen die Euklidische Geometrie
\Folio{535}{Kapitel 24}{lie-III-later}{\PrintNumber{535}{535}}gilt, in dem Bündel der $\infty^{n-1}$ Geraden durch einen Punkt dieses Raumes die von \gesperrt{Riemann} entdeckte \textit{Nichteuklidische} Geometrie gültig ist.

Da \gesperrt{Grassmann} 1862 die \gesperrt{Riemann}sche Probevorlesung noch nicht kennen konnte, ist diese Thatsache immerhin bemerkenswerth, und da sie jedenfalls nicht allgemein bekannt ist, ist es vielleicht ganz gut, einmal darauf hinzuweisen.

\begin{center}\textbf{Schlussbemerkungen zu \hyperlink{lie-tg-III-de-Abth-V}{Abtheilung~V}.}\end{center}

Wir wollen diese Abtheilung beschliessen, indem wir uns noch kurz über die Tragweite der darin ausgeführten Untersuchungen Rechenschaft geben.

Die Grundlagen der Geometrie sind ein Gebiet, dessen Bearbeitung schwierig und, sagen wir es offen, ziemlich undankbar ist; giebt es doch unter den vielen, die sich damit beschäftigt haben, nur wenige die von allen ihren Nachfolgern anerkannt worden sind, und keinen, der ganz unangefochten geblieben wäre.
Wenn sich Lie trotzdem nicht damit begnügt hat, über diesen Gegenstand nachzudenken --- welcher Mathematiker thäte das nicht auch wenigstens gelegentlich --- wenn er sogar eine ganze Reihe von grösseren und kleineren Arbeiten darüber veröffentlicht hat, so wurde er dazu durch mehrere Gründe bestimmt.

Die ursprüngliche Veranlassung war die Thatsache, dass in \gesperrt{Riemanns} Untersuchungen über die Grundlagen der Geometrie ein bestimmtes mathematisches Problem auftritt, bei dessen Behandlung die \textit{ganze Analysis} verwerthet werden kann. Dieses \gesperrt{Riemann}sche Problem ist dasselbe, das wir bisher gewöhnlich als das \gesperrt{Riemann-Helmholtz}sche Problem bezeichnet haben. Dazu kam aber die Bemerkung, dass alle Mathematiker, die bisher dieses Problem behandelt hatten, in eine Reihe von groben Fehlern verfallen waren, die daher stammten, dass die betreffenden Verfasser entweder gar keine gruppentheoretischen Begriffe besassen oder doch nur ganz mangelhafte. Es erschien daher wünschenswerth, zu zeigen, erstens dass eine Reihe von Fehlern vorlagen, und zweitens, dass durch die Gruppentheorie eine einwandfreie Behandlung des von \gesperrt{Riemann} angeregten Problems ermöglicht wird. Auf diese Weise konnte zugleich an einem für jedermann interessanten Beispiele die Leistungsfähigkeit der Gruppentheorie deutlich gemacht werden.

Es handelte sich also einmal darum, die früheren Arbeiten über den Gegenstand zu kritisiren, und andrerseits darum, eine wirkliche Erledigung jenes Problems zu liefern. Der zweite Theil dieser \Folio{536}{Kapitel 24}{lie-III-later}{\PrintNumber{536}{536}}Aufgabe war wesentlich leichter als der erste. Da nämlich die Verfasser der bewussten Arbeiten entweder gar keine gruppentheoretischen Kenntnisse besassen oder, wenn sie deren besassen, nur sehr ungenügende, so sind ihre Auseinandersetzungen häufig unklar. Schon um ihre Axiome und Hypothesen zu deuten, ist man oft selbst genöthigt, Hypothesen zu machen und nach und nach verschiedene Hypothesen zu versuchen. Es ist daher kein Wunder, wenn Lie im Laufe der Zeit namentlich über die \gesperrt{Helmholtz}sche Arbeit verschiedene Auffassungen ausgesprochen hat; sogar in der hier gegebenen Darstellung kommt es vor, dass nicht überall dieselbe Auffassung consequent durchgeführt worden ist. Soweit wir bemerkt haben, dass hierdurch Versehen verursacht worden sind, haben wir bereits darauf aufmerksam gemacht.

Wenn aber auch unsre Auseinandersetzungen in der soeben genannten Richtung und wohl auch in andern Beziehungen nicht vollkommen sind, so glauben wir doch, dass sie seit \gesperrt{Riemanns} Arbeit das Beste sind, was über das von \gesperrt{Riemann} angeregte Problem geschrieben worden ist.

\medskip

Welchen Nutzen hat nun aber die Geometrie von unsrer Erledigung des \gesperrt{Riemann}schen Problems? Wir wollen versuchen, diese Frage wenigstens andeutungsweise zu beantworten.

Die Geometrie soll in ihren verschiedenen Stufen soweit möglich rein geometrisch begründet werden; das ist eine Forderung, die gewiss jeder unterschreiben wird.

Für die erste Stufe der Geometrie sind erstens gewisse Grundbegriffe erforderlich, wie Raum, Punkt, Curve und Fläche, zweitens aber gewisse Axiome, zum Beispiel über die Eigenschaften der geraden Linie, die Existenz der Kugel und so weiter. Jede andre denkbare Stufe ist charakterisirt durch Einführung besondrer Axiome, eine z.\ B.\ durch das Parallelenaxiom, eine andre durch das \gesperrt{Cantor}sche Axiom. Auf dieses Axiom lassen sich die geometrischen Grössenbegriffe: Flächenraum, Bogenlänge u.\ s.\ w.\ rationell begründen, während Euklid dazu faktisch besondrer Axiome bedarf.

Die grosse Frage ist jetzt, welche Axiome auf jeder einzelnen Stufe nicht blos hinreichend, sondern auch nothwendig, also mit andern Worten unentbehrlich sind. Durch die Beantwortung dieser Frage wäre \textit{das ganze Problem der Grundlagen der Geometrie erledigt}. Allein es giebt kaum eine strenge Methode zu ihrer Beantwortung.

\gesperrt{Riemann} hat, \textit{wenn auch wohl unbewusst}, einen Weg vorgezeichnet, auf dem man wenigstens etwas erreichen kann. \gesperrt{Riemann} beschränkt sich ja auf die Betrachtung einer Zahlenmannigfaltigkeit und
\Folio{537}{Kapitel 24}{lie-III-later}{\PrintNumber{537}{537}}versucht solche Axiome aufzustellen, die zur Begründung der Geometrie dieser Zahlenmannigfaltigkeit ausreichen. Hieraus ergiebt sich, dass man zur Erledigung des Problems über die Grundlagen der Geometrie den folgenden Weg einschlagen kann:

Es sei $Z$ das Axiom, das aussagt, dass der $R_3$ eine Zahlenmannigfaltigkeit ist. Ferner seien $A$ die Axiome, die bei Voraussetzung des Axioms $Z$ noch nothwendig und hinreichend sind, um die Geometrie des $R_3$ zu begründen. Ein derartiges System $A$ von Axiomen, das nichts überflüssiges enthält, haben wir in \mbox{\hyperlink{lie-tg-III-de-Kap-23}{Kapitel~23}} aufgestellt.

Da $Z$ und $A$ zusammengenommen keine überflüssigen Bestandtheile enthalten, werden die Axiome $A$ für sich genommen sicher keine entbehrlichen Bestandtheile enthalten. Man muss daher versuchen unter Beibehaltung der Axiome $A$ solche weitere möglichst einfache Axiome hinzuzufügen, dass diese zusammen mit den Axiomen $A$ zum Aufbau der Geometrie genügen.

Hierin besteht der Nutzen, den die Erledigung des von \gesperrt{Riemann} aufgestellten Problems für die Grundlagen der Geometrie hat; in der Eröffnung des Weges, der zu diesem Ergebnisse führt, besteht zugleich im Wesentlichen das Verdienst, das sich \gesperrt{Riemann} um die Grundlagen der Geometrie erworben hat. Im übrigen liegt der Werth der \gesperrt{Riemann}schen Arbeit mehr auf rein analytischem Gebiete.

\medskip

Man würde nun ungefähr folgenden Weg zu gehen haben:

Zunächst stellt man gewisse \textit{Grundbegriffe} auf, wie Raum, Punkt, Curve, Fläche, dazu den Begriff der Bewegung, der allerdings streng genommen nicht nothwendig ist, der aber, wie schon Herr \gesperrt{de Tilly} mit Recht hervorgehoben hat, die Sprache ausserordentlich erleichtert.

Als erstes \textit{Axiom} wäre das folgende aufzustellen: \textit{Wird ein Punkt $P$ festgehalten, so kann jeder andre Punkt noch eine Fläche beschreiben, die nicht durch den festen Punkt $P$ hindurchgeht.} Hierin liegt, dass getrennte Punkte bei allen Bewegungen auch getrennt bleiben.

Man darf wohl behaupten, dass die hier eingeführten Begriffe irreducibel, also wirkliche Grundbegriffe sind, und dass ebenso das aufgestellte Axiom irreducibel ist.

Als nächstes Axiom wäre wohl aufzustellen: \textit{Werden zwei verschiedene Punkte $P_1$ und $P_2$ festgehalten, so giebt es unendlich viele Punkte, die gleichzeitig in Ruhe bleiben, und diese Punkte bilden eine einzige durch $P_1$ und $P_2$ gehende Linie.}

Gewiss genügen diese Axiome noch nicht, nicht einmal für die erste Stufe der Geometrie; aber wir wollen uns auf Weiteres nicht einlassen.

\Folio{538}{Kapitel 24}{lie-III-later}{\PrintNumber{538}{538}}
Schliesslich noch eine kurze Andeutung darüber, wie man vom gruppentheoretischen Standpunkte aus am einfachsten die Trennung zwischen der Euklidischen und den beiden Nichteuklidischen Geometrieen des $R_n$ bewirkt. Die Gruppe der Euklidischen Bewegungen, wir meinen natürlich wie in den letzten Kapiteln immer die reelle Gruppe, enthält eine invariante reelle Untergruppe. Unter den beiden Gruppen von Nichteuklidischen Bewegungen giebt es keine, die eine reelle invariante Untergruppe enthält. Was die Unterscheidung zwischen den beiden Gruppen von Nichteuklidischen Bewegungen angeht, so beschränken wir uns hier auf den $R_3$. Die beiden Gruppen haben in diesem Falle reelle viergliedrige Untergruppen, die aber im Falle der \gesperrt{Lobatschewski}schen Geometrie integrabel, im Falle der \gesperrt{Riemann}schen nicht integrabel sind.

\medskip

Auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} berührten wir bereits die Frage, ob die dortigen Gruppen: [1], [2], [4] durch Punkttransformationen des $R_3$ in projective Gruppen dieses Raumes überführbar seien; wir zeigten aber damals nur, dass diese Frage jedenfalls bei der Gruppe [4] mit Nein zu beantworten ist. Jetzt wollen wir die Frage von Neuem in Angriff nehmen und vollständig erledigen.

Soll eine Gruppe von Punkttransformationen des $R_3$ mit einer projectiven Gruppe dieses Raumes ähnlich sein, so ist nach \mbox{\hyperlink{lie-tg-III-de-S-224}{S.~224}} f. nothwendig, aber im Allgemeinen noch nicht hinreichend, dass sie eine Schaar von $\infty^4$ Curven invariant lässt, die durch zwei gewöhnliche Differentialgleichungen zweiter Ordnung von der Form:
\hypertarget{lie-tg-III-de-Kap-24-Eq-A}{}
\begin{equation}\tag{A}
\frac{d^2 y}{dx^2} = \varphi\!\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right), \qquad
\frac{d^2 z}{dx^2} = \chi\!\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right)
\end{equation}
definirt ist. Wir stellen uns zunächst die allgemeinere Aufgabe, für jede der Gruppen [1], [2], [4] alle derartigen Schaaren von Curven zu bestimmen, die bei ihr invariant bleiben. Die Grössen $x, y, z$ betrachten wir dabei als \textit{complexe} Veränderliche.

Wir schicken die Bemerkung voraus, dass bei jeder der Gruppen [1], [2], [4] auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} die $\infty^2$ Linienelemente durch jeden festgehaltenen Punkt von allgemeiner Lage transitiv transformirt werden.

In der That, der Coordinatenanfang: $x = y = z = 0$ ist bei jeder unsrer drei Gruppen ein Punkt von allgemeiner Lage. Wählen wir nun $x' : y' : z'$ zu homogenen Coordinaten der $\infty^2$ Linienelemente durch den Coordinatenanfang, so bestimmen die drei linearen homogenen Gruppen:
\hypertarget{lie-tg-III-de-Kap-24-Eq-B}{}
\begin{equation}\tag{B}
\left\{
\begin{gathered}
x' r',\; y' r,\; y' q' - c x' p' \\
x' r',\; y' r',\; x' p' + y' q' - c x' q' \\
x' q' + y' r',\; 2 x' p' + y' q'
\end{gathered}
\right.
\end{equation}
wie diese Linienelemente bei den Gruppen [1], [2], [4] nach Festhaltung des Coordinatenanfangs transformirt werden (vgl. Abschn. I, S. 603). Dass aber jede der drei Gruppen (B) die $\infty^2$ Linienelemente: $x' : y' : z'$ transitiv transformirt, davon überzeugt man sich leicht; denn fügt man die infinitesimale Transformation: $x' p' + y' q' + z' r'$ hinzu (s. Abschn. I, S. 580), so erhält man aus jeder der Gruppen (B) eine transitive Gruppe in den \Folio{539}{Kapitel 24}{lie-III-later}{\PrintNumber{539}{539}}Veränderlichen: $x', y', z'$, demnach hat keine der Gruppen (B) eine Invariante, die in $x', y', z'$ homogen von nullter Ordnung wäre.

Nunmehr wollen wir untersuchen, welche unter den Gruppen [1], [2], [4] auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} eine Schaar von $\infty^4$ Curven invariant lassen, die durch zwei Differentialgleichungen von der Form (A) definirt ist.

Es sei $G$ eine beliebige unsrer drei Gruppen und $S$ sei eine derartige bei $G$ invariante Schaar von $\infty^4$ Curven. Durch jeden Punkt $P$ von aligemeiner Lage gehen dann $\infty^2$ verschiedene Curven der Schaar $S$.
Diese $\infty^2$ Curven sind so beschaffen, dass durch jeden Punkt $P'$ von allgemeiner Lage in einer gewissen Umgebung von $P$ eine und nur eine geht; ebenso geht im Allgemeinen durch jedes der $\infty^2$ Linienelemente von $P$ eine und nur eine. Halten wir daher den Punkt $P$ und ein beliebiges durch ihn gehendes Linienelement $L$ von allgemeiner Lage fest, so bleibt zugleich die durch beide bestimmte Curve $C$ der Schaar $S$ in Ruhe. Halten wir andrerseits ausser $P$ noch einen beliebigen Punkt $P'$ von allgemeiner Lage auf der eben definirten Curve $C$ fest, so bleibt $C$ ebenfalls in Ruhe.

Da bei $G$ die $\infty^2$ Linienelemente durch den festgehaltenen Punkt $P$ transitiv transformirt werden und da $G$ selbst transitiv ist, so enthält die grösste Untergruppe $g$ von $G$, die $P$ und das Linienelement $L$ in Ruhe lässt, gerade einen Parameter. Da andrerseits nach Festhaltung von $P$ der Punkt $P'$ noch $\infty^2$ verschiedene Lagen annehmen kann, so enthält auch die grösste Untergruppe $g'$ von $G$, die die beiden Punkte $P$ und $P'$ in Ruhe lässt, blos einen Parameter. Nun aber ist die eingliedrige Gruppe $g$ offenbar zugleich die grösste in $G$ enthaltene Untergruppe, bei der der Punkt $P$ und die Curve $C$ in Ruhe bleibt; bedenken wir daher, dass bei der eingliedrigen Gruppe $g'$ ebenfalls der Punkt $P$ und die Curve $C$ ihre Lage behalten, so erkennen wir, dass $g'$ mit $g$ zusammenfällt. Hierin liegt, dass bei $g$ auch der Punkt $P'$ invariant bleibt, und, da $P'$ ein Punkt von allgemeiner Lage auf $C$ war, so muss dasselbe überhaupt von allen Punkten der Curve $C$ gelten.

\textit{Wenn also eine der Gruppen [1], [2], [4] eine Schaar $S$ von $\infty^4$ Curven invariant lässt, die durch zwei Differentialgleichungen von der Form (A) definirt wird, so ist die Gruppe so beschaffen, dass stets, wenn man einen Punkt $P$ von allgemeiner Lage und ein durch $P$ gehendes Linienelement $L$ von allgemeiner Lage festhält, zugleich alle Punkte auf der durch $P$ und $L$ bestimmten Curve der Schaar $S$ in Ruhe bleiben.}

Nunmehr lässt sich zunächst leicht beweisen, dass die Gruppe [4], \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} keine Curvenschaar von der hier verlangten Beschaffenheit invariant lässt.

In der That, bei der Gruppe [4] werden die $\infty^2$ Linienelemente durch jeden festgehaltenen Punkt $P$ von allgemeiner Lage zwar transitiv, aber blos zweigliedrig transformirt. Hält man daher ausser $P$ noch ein hindurchgehendes Linienelement $L$ von allgemeiner Lage fest, so bleibt überhaupt jedes durch $P$ gehende Linienelement in Ruhe. Liesse nun die Gruppe [4] eine Schaar $S$ von der hier verlangten Beschaffenheit invariant, so bliebe bei Festhaltung von $P$ und $L$ nicht blos jede der $\infty^2$ durch $P$ gehenden Curven von $S$ in Ruhe, sondern es müssten auch, nach dem Obigen, auf jeder dieser Curven alle Punkte in Ruhe bleiben; da aber im Allgemeinen durch jeden Punkt des Raumes eine dieser Curven ginge, würde hieraus folgen, dass nach Festhaltung von $P$ und $L$ überhaupt jeder
\Folio{540}{Kapitel 24}{lie-III-later}{\PrintNumber{540}{540}}Punkt des Raumes seine Lage behielte. Das ist ein Widerspruch, denn die Gruppe [4] enthält eine eingliedrige Untergruppe, bei der $P$ und zugleich alle $\infty^2$ Linienelemente durch $P$ invariant bleiben, sie enthält ja in der Umgebung jedes Punktes $x_0, y_0, z_0$ von allgemeiner Lage eine infinitesimale Transformation von zweiter Ordnung in: $x - x_0,\; y - y_0,\; z - z_0$ (s. \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}}).

Aber auch von den beiden Gruppen [1] und [2] lässt keine eine Curvenschaar von der hier verlangten Beschaffenheit invariant.

Betrachten wir zunächst die Gruppe [1]. Wir halten den Coordinatenanfang fest, der ja ein Punkt von allgemeiner Lage ist, und ausserdem ein beliebiges Linienelement: $x'_0 : y'_0 : z'_0$ von allgemeiner Lage durch den Coordinatenanfang; die dann noch übrig bleibenden Transformationen von [1] bilden eine eingliedrige Gruppe, die von der infinitesimalen Transformation:
\hypertarget{lie-tg-III-de-Kap-24-Eq-C}{}
\begin{equation}\tag{C}
c y'_0 x^2 p - x'_0 y^2 q + 2c (y'_0 x - x'_0 y) r \range{c \neq 0}
\end{equation}
erzeugt ist. Bliebe nun bei der Gruppe [1] eine Schaar $S$ von der verlangten Beschaffenheit in Ruhe, so müsste es bei der eingliedrigen Gruppe (C) eine invariante Curve geben, die durch den Coordinatenanfang und durch das Linienelement: $x'_0 : y'_0 : z'_0$ ginge und deren Punkte sämmtlich in Ruhe blieben. Nun aber sind alle bei der eingliedrigen Gruppe (C) invarianten Punkte durch die Gleichungen:
\[
c y'_0 x^2 = 0, \quad x'_0 y^2 = 0, \quad c (y'_0 x - x'_0 y) = 0
\]
definirt (s. Abschn. I, S. 116 f.); diese Gleichungen jedoch sind, solange: $x'_0 : y'_0 : z'_0$ ein Linienelement von allgemeiner Lage ist, nur für die Punkte der Geraden: $x = y = 0$ erfüllt und diese Gerade geht nicht durch das betreffende Linienelement. Demnach kann bei [1] keine Curvenschaar $S$ von der verlangten Beschaffenheit invariant bleiben.

Bei der Gruppe [2] gestaltet sich die Sache ähnlich. Der Coordinatenanfang und das Linienelement: $x'_0 : y'_0 : z'_0$ bleiben nämlich hier bei der eingliedrigen Gruppe:
\hypertarget{lie-tg-III-de-Kap-24-Eq-D}{}
\begin{equation}\tag{D}
\left\{
\begin{aligned}
x'_0 x^2 p &+ \{ 2 x'_0 xy - (y'_0 + c x'_0) x^2 \} q +{} \\
           &+ 2 \{ x'_0 (y + cx) - (y'_0 + c x'_0) x \} r
\end{aligned}
\right.
\end{equation}
invariant. Alle Punkte aber, die bei dieser eingliedrigen Gruppe ihre Lage behalten, sind durch die Gleichungen:
\begin{align*}
x'_0 x^2 = 0, \quad 2 x'_0 xy - (y'_0 + c x'_0) x^2 &= 0 \\
x'_0 (y + cx) - (y'_0 + c x'_0) x &= 0
\end{align*}
definirt, oder da: $x'_0 : y'_0 : z'_0$ ein Linienelement von allgemeiner Lage sein soll, durch die Gleichungen: $x = y = 0$. Demnach giebt es keine durch den Coordinatenanfang und durch das Linienelement: $x'_0 : y'_0 : z'_0$ gehende Curve, deren Punkte bei der eingliedrigen Gruppe (D) sämmtlich in Ruhe bleiben, und daraus folgt wieder, dass auch die Gruppe [2] keine
\Folio{541}{Kapitel 24}{lie-III-later}{\PrintNumber{541}{541}}Schaar von $\infty^4$ Curven von der hier verlangten Beschaffenheit invariant lässt\EDNote{fn91}{541}{*)}{Es hat grosses Interesse, alle continuirlichen Gruppen des $R_3$ zu bestimmen, die eine Schaar von $\infty^4$ Curven von der hier betrachteten Beschaffenheit invariant lassen. Hier erwähnen wir nur, dass diese Gruppen, wie man sich leicht überzeugt, alle endlich sind.}.

Damit ist die Aufgabe, die wir uns auf \mbox{\hyperlink{lie-tg-III-de-S-538}{S.~538}} gestellt hatten, erledigt; es ist bewiesen, dass keine der Gruppen: [1], [2], [4] auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} eine Schaar von $\infty^4$ Curven invariant lässt, die durch zwei Differentialgleichungen von der Form (A) definirt ist. Offenbar folgt hieraus zugleich, dass keine dieser Gruppen durch eine Punkttransformation des $R_3$ in eine projective Gruppe übergeführt werden kann.

Was wir über die Gruppen auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} gefunden haben, überträgt sich natürlich sofort auf die Gruppen: 6, 7, 8, 9, 11 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}}, die ja mit den Gruppen: [1], [2], [4] auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} ähnlich sind. Es ergiebt sich daher, dass keine der Gruppen: 6, 7, 8, 9, 11 eine Schaar von $\infty^4$ Curven invariant lässt, die zwei Differentialgleichungen von der Form (A) erfüllt, und dass keine dieser Gruppen durch eine Punkttransformation des $R_3$ mit einer projectiven Gruppe dieses Raumes ähnlich ist. Nun kann nach Theor. 19, \mbox{\hyperlink{lie-tg-III-de-S-292}{S.~292}} keine der projectiven Gruppen: 1 \ldots\ 5 auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} durch eine nichtprojective Transformation wieder in eine projective Gruppe übergeführt werden. Andrerseits kommt, wie man sich leicht überzeugt, der projectiven Gruppe 10 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}} dieselbe Eigenschaft zu. Demnach ergiebt sich aus dem \mbox{\hyperlink{lie-tg-III-de-Thm-37}{Theoreme~37}}, \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} noch der Satz:

\textit{Ist eine reelle projective Gruppe des Raumes $x, y, z$ so beschaffen, dass ihr gegenüber zwei Punkte eine und nur eine Invariante und mehr als zwei Punkte keine wesentliche Invariante haben, so ist sie sechsgliedrig und durch eine reelle projective Transformation des Raumes $x, y, z$ überführbar entweder in eine der Gruppen: 1 \ldots\ 5 auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} oder in die Gruppe 10 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}}.}

\medskip

Wir sahen vorhin, dass keine der Gruppen: 6, 7, 8, 9, 11 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}} eine Schaar von $\infty^4$ Curven invariant lässt, die zwei Differentialgleichungen von der Form (A) erfüllt. Hieraus folgt nach \mbox{\hyperlink{lie-tg-III-de-S-539}{S.~539}}, dass keine der genannten Gruppen so beschaffen ist, dass bei Festhaltung zweier beliebiger Punkte $P_1$ und $P_2$ alle Punkte einer continuirlichen Curve zwischen $P_1$ und $P_2$ in Ruhe bleiben. Man kann sich davon auch direct überzeugen. Hält man nämlich bei einer der Gruppen: 6, 7, 8, 9, 11 den Coordinatenanfang fest und ausserdem einen beliebigen Punkt: $x_0, y_0, z_0$, der dem Coordinatenanfange gegenüber von allgemeiner Lage ist, so findet man jedesmal, dass zugleich alle Punkte der beiden Geraden: $x = y = 0$ und: $x = x_0,\; y = y_0$ in Ruhe bleiben, sonst aber keine Punkte weiter. Es bleiben also zwar unendlich viele Punkte fest, aber die bilden keine continuirliche Curve zwischen dem Coordinatenanfang und dem Punkte: $x_0, y_0, z_0$.

Hierin liegt, dass die Gruppen: 6, 7, 8, 9, 11 \gesperrt{\textit{Euklids}} \textit{Geradenaxiom} nicht erfüllen, denn dieses Axiom verlangt, dass es zwischen je zwei Punkten $P_1$ und $P_2$ eine aber auch nur eine continuirliche Curve gebe, deren Punkte bei Festhaltung von $P_1$ und $P_2$ sämmtlich in Ruhe bleiben.

\Folio{542}{Kapitel 24}{lie-III-later}{\PrintNumber{542}{542}}
Man überzeugt sich schliesslich leicht, dass auch die Gruppe 10 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}} das Axiom der Geraden nicht erfüllt. Hält man nämlich bei dieser Gruppe den Coordinatenanfang und einen beliebigen andern Punkt: $x_0, y_0, z_0$ von allgemeiner Lage fest, so bleiben überhaupt alle Punkte der Ebene: $y_0 x - x_0 y = 0$ in Ruhe, es ist also hier die Forderung nicht erfüllt, dass es zwischen den beiden festgehaltenen Punkten nur \textit{eine} Curve gebe, deren Punkte sämmtlich in Ruhe bleiben.

Man sieht hieraus, dass die Gruppen 1 \ldots\ 5 auf \mbox{\hyperlink{lie-tg-III-de-S-433}{S.~433}} die einzigen reellen Gruppen des $R_3$ sind, bei denen zwei Punkte eine und nur eine und mehr als zwei Punkte keine wesentliche Invariante haben und bei denen ausserdem das Axiom der Geraden erfüllt ist. \textit{Durch das Axiom der Geraden werden also unter den Gruppen des \mbox{\hyperlink{lie-tg-III-de-Thm-37}{Theorems~37}} alle die ausgezeichnet, zu denen ein quadratisches Bogenelement gehört.}

\medskip

Schliesslich noch zwei Bemerkungen, von denen die eine zur Berichtigung, die andre zur Vervollständigung des Früheren dienen soll.

Auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} ist gesagt, dass der Parameter $c$ beide Male wesentlich ist und nicht fortgeschafft werden kann. Diese Behauptung ist jedoch nur für die Gruppe [1] richtig; bei der Gruppe [2] dagegen kann der Parameter $c$ doch fortgeschafft werden.

In der That, ist $c \neq 0$, so kann man durch die Transformation:
\[
x_1 = cx, \quad y_1 = y, \quad z_1 = \frac{z}{c}
\]
stets erreichen, dass $c = 1$ wird. Statt der einen Gruppe [2] mit dem willkürlichen Parameter $c$ muss man daher in die Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-426}{S.~426}} die beiden Gruppen:
\begin{equation}\tag*{[2$'$]}
\boxed{p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq,\; x^2 p + 2xyq + 2yr}
\end{equation}
\begin{equation}\tag*{[2$''$]}
\boxed{\begin{gathered}
p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq + r \\
x^2 p + 2xyq + 2(x + y)r
\end{gathered}}
\end{equation}
einsetzen, die beide keinen Parameter mehr enthalten. Dieselben beiden Gruppen sind natürlich in der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}} an Stelle der Gruppe 9 einzusetzen\EDNote{fn92}{542}{*)}{Das stimmt mit den Angaben von \gesperrt{Lie} in seiner ersten kurzen Arbeit über den Gegenstand (Leipz. Ber. 1886, S.~341).}.

\medskip

Wir erwähnten auf \mbox{\hyperlink{lie-tg-III-de-S-460}{S.~460}}, dass die Gruppe 7 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}} eine merkwürdige Eigenschaft besitzt: Hält man nämlich bei dieser Gruppe einen Punkt $P$ fest, so werden die $\infty^2$ reellen Punkte jeder Pseudokugel mit dem Mittelpunkte $P$ durch eine dreigliedrige reelle Gruppe transformirt, die mit der Gruppe der Euklidischen Bewegungen der Ebene ähnlich ist; dagegen
\Folio{543}{Kapitel 24}{lie-III-later}{\PrintNumber{543}{543}}werden die $\infty^2$ reellen Linienelemente durch $P$ durch eine projective Gruppe transformirt, die mit der Gruppe der Euklidischen Bewegungen der Ebene dualistisch ist.

Wir wollen jetzt noch hinzufügen, dass sich die Gruppen 6, 8 und 9 auf \mbox{\hyperlink{lie-tg-III-de-S-434}{S.~434}} genau ebenso verhalten: Hält man bei einer solchen Gruppe einen Punkt $P$ fest, so werden die $\infty^2$ reellen Punkte jeder Pseudokugel mit dem Mittelpunkte $P$ durch eine dreigliedrige reelle Gruppe $g$ transformirt, die $\infty^2$ reellen Linienelemente durch $P$ werden durch eine dreigliedrige reelle projective Gruppe $\mathfrak{g}$ transformirt, und diese beiden Gruppen $g$ und $\mathfrak{g}$ sind durch eine reelle Berührungstransformation der Ebene mit einander ähnlich, nicht aber durch eine Punkttransformation.

Diese merkwürdige Eigenschaft der genannten Gruppen hat zur Folge, dass stets, wenn man den Punkt $P$ und ausserdem noch einen andern Punkt $P'$ von allgemeiner Lage festhält, zugleich in jedem der beiden Punkte $P$ und $P'$ ein Flächenelement von allgemeiner Lage in Ruhe bleibt.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{544}{Kapitel 24}{lie-III-later}{\PrintNumber{544}{544}}
\LieAbtheilung{lie-tg-III-de}{VI}{Allgemeine Betrachtungen über endliche continuirliche Gruppen.}{Abtheilung VI. Allgemeine Betrachtungen über endliche continuirliche Gruppen.}

Die gegenwärtige Abtheilung bildet den Schluss des dritten Abschnitts und damit den Schluss des ganzen Werkes über \textit{endliche} continuirliche Transformationsgruppen; sie enthält eine Reihe von allgemeinen Untersuchungen, die ihrem Charakter nach den Untersuchungen des ersten Abschnitts am nächsten stehen.

In \mbox{\hyperlink{lie-tg-III-de-Kap-25}{Kapitel~25}} beschäftigen wir uns von Neuem mit den Sätzen, die die Grundlage der ganzen Gruppentheorie bilden. Jetzt aber, wo wir mit den Begriffen: infinitesimale Transformation, eingliedrige Gruppe, Schaar von infinitesimalen Transformationen, Schaar von eingliedrigen Gruppen und andern vollkommen vertraut sind, können wir diese Sätze von einem höheren Standpunkte aus betrachten. Wir sprechen deshalb jetzt eingehend über den begrifflichen Inhalt dieser Sätze und namentlich über den begrifflichen Inhalt der Beweise, die wir früher für sie gegeben haben. Dadurch erhalten wir erst den richtigen Einblick in das Wesen der betreffenden Sätze und ihrer Beweise, zugleich aber auch bemerkenswerthe neue Ergebnisse.

Wir könnten übrigens noch weiter gehen. Die eben erwähnten Begriffe: infinitesimale Transformation u. s. w., die wir im Folgenden als bekannt voraussetzen, besitzen nämlich einen durchaus elementaren Charakter, während wir sie in Abschnitt I als Ausflüsse aus sehr allgemeinen Betrachtungen gewonnen haben; es wäre daher leicht, auch diese Begriffe selbständig von Neuem zu entwickeln und so die Betrachtungen des \mbox{\hyperlink{lie-tg-III-de-Kap-25}{Kapitels~25}} ganz unabhängig von allem Früheren zu machen. Wir halten es jedoch für überflüssig, das auszuführen.

In Abschnitt I haben wir gesehen, dass jede $r$-gliedrige Gruppe durch Einführung neuer Parameter auf eine gewisse kanonische Form gebracht werden kann; waren die endlichen Gleichungen der Gruppe vorgelegt, so waren die betreffenden neuen Parameter durch gewisse gewöhnliche Differentialgleichungen definirt (s. Abschn. I, Kap. 4 und S. 171). In \mbox{\hyperlink{lie-tg-III-de-Kap-26}{Kapitel~26}} zeigen wir nun, dass diese \Folio{545}{Kapitel 25}{lie-III-later}{\PrintNumber{545}{545}}Differentialgleichungen immer integrirt werden können und dass zu ihrer Lösung ausser Differentiationen und Eliminationen im ungünstigsten Falle nur noch eine gewisse Anzahl von einander unabhängiger Quadraturen erforderlich ist. Hieraus ziehen wir wichtige Schlüsse.

Das \mbox{\hyperlink{lie-tg-III-de-Kap-27}{Kapitel~27}} liefert die Bestimmung aller $r$-gliedrigen transitiven Gruppen von gegebener Zusammensetzung; es schliesst sich als Fortsetzung an die Entwicklungen von Kapitel~22 des Abschnitts I an.

Bereits in Abschnitt I haben wir uns in mehreren Kapiteln mit der Theorie der Zusammensetzung der endlichen continuirlichen Gruppen beschäftigt, wir nennen nur die Kapitel über die adjungirte Gruppe, über Zusammensetzung und Isomorphismus, über die Aehnlichkeit $r$-gliedriger Gruppen und über die Bestimmung aller $r$-gliedrigen Gruppen von gegebener Zusammensetzung (Abschn. I, Kap. 16, 17, 19 und 22). Jetzt widmen wir dieser ausserordentlich wichtigen Theorie ein neues Kapitel, das achtundzwanzigste. Während wir uns in Abschnitt I auf die Sätze über Zusammensetzung beschränkten, die zur Begründung der allgemeinen Theorie der endlichen continuirlichen Gruppen erforderlich sind, behandeln wir in \mbox{\hyperlink{lie-tg-III-de-Kap-28}{Kap.~28}} die Theorie der Zusammensetzung mehr um ihrer selbst willen. Jedoch beschränken wir uns fast ganz auf solche Sätze, die \gesperrt{Lie} schon im Jahre 1884 besass und damals bereits veröffentlicht hatte. Auf die Untersuchungen, die seit 1886 von andrer Seite über den Gegenstand ausgeführt worden sind, kommen wir erst in dem Schlusskapitel zu sprechen.

In \mbox{\hyperlink{lie-tg-III-de-Kap-29}{Kapitel~29}} endlich geben wir einen kurzen kritischen Ueberblick über die neueren Arbeiten auf dem Gebiete der endlichen continuirlichen Transformationsgruppen.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{25}{Die Fundamentalsätze der Gruppentheorie.}{Kapitel 25. Die Fundamentalsätze der Gruppentheorie.}

Wünscht man einen Ueberblick über die Sätze zu haben, auf denen die ganze Theorie der endlichen continuirlichen Gruppen aufgebaut ist, so unterscheidet man am Besten drei Sätze, die füglich als \textit{die drei Fundamentalsätze der Gruppentheorie} bezeichnet werden können.

Jeder dieser drei Fundamentalsätze ist ein Doppelsatz, das heisst er besteht eigentlich aus zwei Sätzen, von denen aber jedesmal der eine \textit{die Umkehrung des andern} ist.

Der \textit{erste Fundamentalsatz} sagt aus, dass jede $r$-gliedrige Gruppe gewissen Differentialgleichungen von ganz besonderer Beschaffenheit,
\Folio{546}{Kapitel 25}{lie-III-later}{\PrintNumber{546}{546}}nämlich den sogenannten grundlegenden Differentialgleichungen genügt und dass umgekehrt jede Schaar von $\infty^r$ Transformationen, die derartige Differentialgleichungen erfüllt und ausserdem noch die identische Transformation enthält, eine $r$-gliedrige Gruppe bildet.

Der \textit{zweite Fundamentalsatz} sagt aus, dass jede $r$-gliedrige Gruppe mit paarweise inversen Transformationen von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist, die paarweise in Beziehungen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-A}{}
\begin{equation}\tag{A}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen, und dass umgekehrt $r$ unabhängige infinitesimale Transformationen, die in diesen Beziehungen stehen, stets eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen erzeugen.

Der \textit{dritte Fundamentalsatz} endlich sagt aus, dass die $r^3$ Constanten $c_{iks}$, die in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-A}{(A)} auftreten, gewisse Relationen erfüllen und dass umgekehrt zu jedem gegebenen System von $r^3$ Constanten $c_{iks}$, das die betreffenden Relationen erfüllt, $r$ unabhängige infinitesimale Transformationen: $X_1 f \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} X_r f$ gefunden werden können, die gerade in den Beziehungen (A) stehen.

Keiner dieser drei Fundamentalsätze ist entbehrlich, wenn man ein vollständiges Gebäude der Gruppentheorie errichten will; fragt man dagegen, welcher unter ihnen am häufigsten benutzt wird, so muss man sagen, dass der zweite Fundamentalsatz bei allen gruppentheoretischen Untersuchungen ohne Vergleich die häufigste Anwendung findet. Wir bezeichnen deshalb diesen zweiten Satz wohl auch als den \textit{Hauptsatz} der ganzen Gruppentheorie.

Wir wollen jetzt die drei \textit{Fundamentalsätze} der Reihe nach etwas eingehender besprechen; es kommt uns dabei hauptsächlich darauf an, den begrifflichen Inhalt dieser Sätze und der früher für sie gelieferten Beweise möglichst durchsichtig zu machen. Wir bemerken jedoch gleich hier, dass wir dabei alle Fragen über die Bereiche, innerhalb deren die auftretenden Functionen definirt sind, bei Seite lassen und betreffs dieser Fragen auf die Entwicklungen des Abschnitts I verweisen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{107}

Die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-1}{}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
mit den $r$ wesentlichen Parametern: $a_1 \ldots a_r$ mögen eine beliebige Schaar von $\infty^r$ verschiedenen Transformationen darstellen, also \Folio{547}{Kapitel 25}{lie-III-later}{\PrintNumber{547}{547}}vorläufig noch nicht gerade eine $r$-gliedrige Gruppe; die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} dieser Schaar möge der Kürze wegen mit $S_{(a)}$ bezeichnet werden.

Ist nun $S_{(a+\delta a)}$ eine beliebige, in der Schaar (1) enthaltene Transformation, die der Transformation $S_{(a)}$ unendlich benachbart ist, so kann man $S_{(a+\delta a)}$ auf zwei verschiedene Weisen aus der Transformation $S_{(a)}$ und aus einer infinitesimalen Transformation zusammensetzen, nämlich entweder, indem man zuerst die Transformation $S_{(a)}$ ausführt und dann die infinitesimale Transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$ oder indem man zuerst die infinitesimale Transformation: $S_{(a+\delta a)} S_{(a)}^{-1}$ und dann die Transformation $S_{(a)}$ ausführt.

\textit{Durch die beiden unendlich benachbarten Transformationen: $S_{(a)}$ und $S_{(a+\delta a)}$ der Schaar (1) sind demnach zwei infinitesimale Transformationen: $S_{(a)}^{-1} S_{(a+\delta a)}$ und: $S_{(a+\delta a)} S_{(a)}^{-1}$ definirt.} Die Identität:
\[
S_{(a)}^{-1} \mathbin{.} S_{(a+\delta a)} S_{(a)}^{-1} \mathbin{.} S_{(a)} = S_{(a)}^{-1} S_{(a+\delta a)}
\]
zeigt jedoch, dass diese beiden infinitesimalen Transformationen in einer sehr einfachen Beziehung zu einander stehen: \textit{die Transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$ wird nämlich erhalten, wenn man in die Transformation: $S_{(a+\delta a)} S_{(a)}^{-1}$ vermöge der Transformation $S_{(a)}$ neue Veränderliche einführt.}

Setzt man voraus, dass sich durch Auflösung der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} nach $x_1 \ldots x_n$ ergiebt:
\hypertarget{lie-tg-III-de-Kap-25-Eq-1p}{}
\begin{equation}\tag{1'}
x_i = F_i(x_1' \ldots x_n';\; a_1 \ldots a_r) \range{i = 1 \ldots n},
\end{equation}
so kann man die besprochenen infinitesimalen Transformationen wirklich hinschreiben. Man findet für die infinitesimale Transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$ die Gleichungen:
\[
x_i' = f_i\bigl(F_1(x, a) \ldots F_n(x, a);\; a_1 + \delta a_1, \ldots, a_r + \delta a_r\bigr),
\]
die wegen der Identitäten:
\[
f_i\bigl(F_1(x, a) \ldots F_n(x, a);\; a_1 \ldots a_r\bigr) \equiv x_i
\]
die Gestalt:
\hypertarget{lie-tg-III-de-Kap-25-Eq-2}{}
\begin{equation}\tag{2}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \range{i = 1 \, \ldotp\;\ldotp \, n}
\end{equation}
annehmen. Für die infinitesimale Transformation: $S_{(a+\delta a)} S_{(a)}^{-1}$ findet man ebenso die Gleichungen:
\[
x_i' = F_i\bigl(f_1(x, a + \delta a) \ldots f_n(x, a + \delta a);\; a_1 \ldots a_r\bigr),
\]
aus denen durch Entwicklung nach den unendlich kleinen Grössen: $\delta a_1 \allowbreak{}\ldots \delta a_r$ die Gleichungen:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{n}{}^{\nu} \frac{\partial f_\nu(x, a)}{\partial a_k} \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial \mathfrak{x}_\nu}\right]_{\mathfrak{x} = f(x, a)} \range{i = 1 \ldots n}
\]
\Folio{548}{Kapitel 25}{lie-III-later}{\PrintNumber{548}{548}}hervorgehen. Diese Gleichungen kann man aber sehr wesentlich vereinfachen. Aus der Identität:
\[
F_i\bigl(f_1(x, a) \ldots f_n(x, a);\; a_1 \ldots a_r\bigr) \equiv x_i
\]
ergiebt sich nämlich durch Differentiation nach $a_k$:
\[
\sum_{1}^{n}{}^{\nu} \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial \mathfrak{x}_\nu}\right]_{\mathfrak{x} = f(x, a)} \frac{\partial f_\nu(x, a)}{\partial a_k} + \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = f(x, a)} \equiv 0,
\]
also bekommt die infinitesimale Transformation: $S_{(a+\delta a)} S_{(a)}^{-1}$ die einfache Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-3}{}
\begin{equation}\tag{3}
x_i' = x_i - \sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = f(x, a)} \range{i = 1 \ldots n}.
\end{equation}
Noch schneller hätte man zu dieser Form gelangen können, wenn man beachtet hätte, dass
\[
S_{(a+\delta a)} S_{(a)}^{-1} = \Bigl(\bigl(S_{(a)}^{-1}\bigr)^{-1} S_{(a+\delta a)}^{-1}\Bigr)^{-1},
\]
eine Gleichung, die in Formeln gekleidet unmittelbar zu den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-3}{(3)} führt.

\medskip

Ertheilt man den $a$ bestimmte Werthe, lässt aber die $\delta a$ willkürlich, so stellen die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-2}{(2)} und (3) zwei Schaaren von infinitesimalen Transformationen dar, die der Transformation: $x_i' = f_i(x, a)$ durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} zugeordnet sind. Es ist leicht zu sehen, dass beide Schaaren im Allgemeinen aus je $\infty^{r-1}$ verschiedenen infinitesimalen Transformationen bestehen.

In der That, die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-2}{(2)} sind sämmtlich aus den $r$ infinitesimalen Transformationen:
\[
Z_k f = \sum_{1}^{n}{}^{i} \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
linear abgeleitet. Nun aber sind unter den gemachten Voraussetzungen die $r$ Parameter $a_1 \ldots a_r$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} wesentlich, was nach Abschn. I, S. 13 dann und nur dann eintritt, wenn es nicht möglich ist, $r$ solche nicht sämmtlich verschwindende Functionen: $\chi_1 \ldots \chi_r$ von den $a$ allein anzugeben, dass die $n$ Gleichungen:
\[
\sum_{1}^{r}{}^{k} \chi_k(a_1 \ldots a_r) \frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k} = 0 \range{i = 1 \ldots n}
\]
identisch bestehen. Demnach können auch die infinitesimalen Transformationen: $Z_1 f \ldots Z_r f$ keine Relation von der Form:
\Folio{549}{Kapitel 25}{lie-III-later}{\PrintNumber{549}{549}}\[
\sum_{1}^{r}{}^{k} \chi_k(a_1 \ldots a_r) Z_k f = 0
\]
befriedigen, ohne dass $\chi_1 \ldots \chi_r$ alle verschwinden. Hierin liegt, dass die $r$ infinitesimalen Transformationen: $Z_1 f \ldots Z_r f$ für allgemeine Werthe der $a$ von einander unabhängig sind, und das kommt wieder darauf hinaus, dass die Schaar (2) für jedes Werthsystem: $a_1 \ldots a_r$ von allgemeiner Lage aus $\infty^{r-1}$ verschiedenen infinitesimalen Transformationen besteht. Für die Schaar (3) gilt natürlich dasselbe, denn aus ihr wird ja die Schaar (2) erhalten, wenn man vermöge der Transformation $S_{(a)}$ neue Veränderliche einführt.

\textit{Wir sehen also, dass die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} jeder ihrer Transformationen $S_{(a)}$ zwei Schaaren (2) und (3) von je $\infty^{r-1}$ infinitesimalen Transformationen zuordnet. Diese beiden Schaaren sind so beschaffen, dass man jede der Transformation $S_{(a)}$ unendlich benachbarte Transformation $S_{(a+\delta a)}$ der Schaar (1) erhält, indem man entweder zuerst $S_{(a)}$ und dann eine geeignete infinitesimale Transformation der Schaar (2) ausführt, oder indem man zuerst eine geeignete infinitesimale Transformation der Schaar (3) und dann die Transformation $S_{(a)}$ ausführt.}

Besonders erwähnt sei noch ein Umstand, der aus den soeben angestellten Betrachtungen folgt: es ergiebt sich nämlich, dass umgekehrt, wenn die Schaar (2) für allgemeine Werthe der $a$ $r$ unabhängige infinitesimale Transformationen enthält und also aus $\infty^{r-1}$ verschiedenen infinitesimalen Transformationen besteht, zugleich die Schaar (1) aus $\infty^r$ verschiedenen endlichen Transformationen besteht. \textit{Demnach deckt sich die Forderung, dass die Schaar (2) für allgemeine Werthe von $a_1 \ldots a_r$ gerade $r$ unabhängige infinitesimale Transformationen enthalte, mit der Forderung, dass die $r$ Parameter $a_1 \ldots a_r$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} wesentlich seien.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{108}

Nunmehr wollen wir insbesondere voraussetzen, dass die $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} eine $r$-gliedrige Gruppen bilden, dass also die Gleichungen, die sich aus \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} und:
\hypertarget{lie-tg-III-de-Kap-25-Eq-4}{}
\begin{equation}\tag{4}
x_i'' = f_i(x_1' \ldots x_n';\; b_1 \ldots b_r) \range{i = 1 \ldots n}
\end{equation}
durch Fortschaffung der $x'$ ergeben, nämlich die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-5}{}
\begin{equation}\tag{5}
x_i'' = f_i\bigl(f_1(x, a) \ldots f_n(x, a);\; b_1 \ldots b_r\bigr) \range{i = 1 \ldots n}
\end{equation}
die Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-5p}{}
\begin{equation}\tag{5'}
x_i'' = f_i(x_1 \ldots x_n;\; c_1 \ldots c_r) \range{i = 1 \ldots n}
\end{equation}
\Folio{550}{Kapitel 25}{lie-III-later}{\PrintNumber{550}{550}}erhalten können, wo die $c$ gewisse Functionen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-6}{}
\begin{equation}\tag{6}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}
\end{equation}
der $a$ und $b$ allein sind. Diese Voraussetzung kann offenbar kürzer durch die symbolische Gleichung:
\hypertarget{lie-tg-III-de-Kap-25-Eq-7}{}
\begin{equation}\tag{7}
S_{(a)} S_{(b)} = S_{(c)}
\end{equation}
ausgedrückt werden.

Ertheilen wir den $b$ feste Werthe, während wir die $a$ willkürlich lassen, so bestimmt die linke Seite der Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-7}{(7)} augenscheinlich eine Schaar von $\infty^r$ Transformationen; von der rechten Seite muss dasselbe gelten, folglich sind die $c_k$ unabhängige Functionen von $a_1 \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} a_r$. Genau so ergiebt sich, dass die $c_k$ auch unabhängige Functionen von $b_1 \ldots b_r$ sind: kurz, die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-6}{(6)} sind sowohl nach den $a$ als nach den $b$ auflösbar, ein Ergebniss, dass wir in Abschnitt I (auf S. 17 f.) rein analytisch, aber deshalb auch auf ziemlich umständliche Weise abgeleitet haben.

Aus der Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-7}{(7)} folgt ohne Weiteres die nachstehende:
\[
S_{(a+\delta a)} S_{(b+\delta b)} = S_{(c+\delta c)},
\]
wo die $\delta c$ aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-6}{(6)} durch Differentiation gefunden werden. Da die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-6}{(6)} sowohl nach $a_1 \ldots a_r$ als nach $b_1 \ldots b_r$ auflösbar sind, so können wir die $\delta a$ und die $\delta b$ stets so bestimmen, dass die $\delta c$ alle verschwinden; die betreffenden Werthe der $\delta a$ und $\delta b$ sind dann durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-8}{}
\begin{equation}\tag{8}
\sum_{1}^{r}{}^{j} \left\{\frac{\partial \varphi_k(a, b)}{\partial a_j} \delta a_j + \frac{\partial \varphi_k(a, b)}{\partial b_j} \delta b_j\right\} = 0 \range{k = 1 \ldots r}
\end{equation}
definirt, und wir haben, sobald diese Gleichungen erfüllt sind:
\hypertarget{lie-tg-III-de-Kap-25-Eq-9}{}
\begin{equation}\tag{9}
S_{(a+\delta a)} S_{(b+\delta b)} = S_{(c)} = S_{(a)} S_{(b)}.
\end{equation}
Nun aber können wir nach \mbox{\hyperlink{lie-tg-III-de-Par-107}{§~107}} die Transformation $S_{(a+\delta a)}$ erhalten, indem wir zuerst die Transformation $S_{(a)}$ und dann die der Schaar (2) angehörige infinitesimale Transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$ ausführen, und ebenso können wir $S_{(b+\delta b)}$ erhalten, wenn wir zuerst die infinitesimale Transformation: $S_{(b+\delta b)} S_{(b)}^{-1}$ und dann die Transformation: $S_{(b)}$ ausführen. Demnach können wir die Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-9}{(9)} auch schreiben:
\[
S_{(a)} \mathbin{.} S_{(a)}^{-1} S_{(a+\delta a)} \mathbin{.} S_{(b+\delta b)} S_{(b)}^{-1} \mathbin{.} S_b = S_{(a)} \mathbin{.} S_{(b)},
\]
und hieraus ergiebt sich:
\[
S_{(a)}^{-1} S_{(a+\delta a)} \mathbin{.} S_{(b+\delta b)} S_{(b)}^{-1} = 1,
\]
das heisst gleich der identischen Transformation. \textit{Die beiden infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a+\delta a)}$ und $S_{(b+\delta b)} S_{(b)}^{-1}$ sind also unter}
\Folio{551}{Kapitel 25}{lie-III-later}{\PrintNumber{551}{551}}\textit{den gemachten Voraussetzungen zu einander invers}; da überdies die zu $S_{(b+\delta b)} S_{(b)}^{-1}$ inverse Transformation offenbar die Form hat: $S_{(b-\delta b)} S_{(b)}^{-1}$, so bekommen wir schliesslich:
\hypertarget{lie-tg-III-de-Kap-25-Eq-10}{}
\begin{equation}\tag{10}
S_{(a)}^{-1} S_{(a+\delta a)} = S_{(b-\delta b)} S_{(b)}^{-1}.
\end{equation}

Die Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)} ist eine Folge der Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-7}{(7)}, sie enthält aber die Grössen: $c_1 \ldots c_r$ nicht mehr. Da nun die $a$ und $b$ an und für sich durch gar keine Relation verknüpft sind, so muss die Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)} bei beliebiger Wahl von $a_1 \ldots a_r$ und $b_1 \ldots b_r$ gültig sein für alle Werthe der $\delta a_k$ und $\delta b_k$, die den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-8}{(8)} genügen. Die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-8}{(8)} lassen sich aber sowohl nach den $\delta a_k$ als nach den $\delta b_k$ auflösen und daher entweder in der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-8p}{}
\begin{equation}\tag{8'}
\delta b_j = \sum_{1}^{r}{}^{k} \Psi_{jk}(a_1 \ldots a_r;\; b_1 \ldots b_r)\, \delta a_k \range{j = 1 \ldots r}
\end{equation}
oder in der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-8pp}{}
\begin{equation}\tag{8''}
\delta a_j = \sum_{1}^{r}{}^{k} A_{kj}(a_1 \ldots a_r;\; b_1 \ldots b_r)\, \delta b_k \range{j = 1 \ldots r}
\end{equation}
schreiben (vgl. Abschn. I, S. 29 und 30); aus ihnen ergiebt sich mithin weder zwischen $\delta b_1 \allowbreak{}\ldots \delta b_r$ allein eine Relation, noch eine zwischen $\delta a_1 \allowbreak{}\ldots \delta a_r$ allein. Denken wir uns daher für $a_1 \ldots a_r$ und $b_1 \ldots b_r$ zwei beliebig aber fest gewählte Werthsysteme von allgemeiner Lage eingesetzt und die $\delta a$ und $\delta b$ den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-8}{(8)} unterworfen, sonst jedoch ganz willkürlich, so stellt die linke Seite von \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)} die erste der beiden Schaaren von je $\infty^{r-1}$ infinitesimalen Transformationen dar, die nach \mbox{\hyperlink{lie-tg-III-de-Par-107}{§~107}} der Transformation $S_{(a)}$ zugeordnet sind; die rechte Seite von \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)} dagegen stellt die zweite der beiden Schaaren von je $\infty^{r-1}$ infinitesimalen Transformationen dar, die der Transformation $S_{(b)}$ zugeordnet sind, denn es liegt auf der Hand, dass die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen $S_{(b-\delta b)} S_{(b)}^{-1}$ mit der Schaar: $S_{(b+\delta b)} S_{(b)}^{-1}$ identisch ist. Demnach sagt die Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)} aus, dass die erste der zwei $S_{(a)}$ zugeordneten Schaaren von $\infty^{r-1}$ infinitesimalen Transformationen mit der zweiten der zwei $S_{(b)}$ zugeordneten Schaaren zusammenfällt.

Halten wir jetzt blos $b_1 \ldots b_r$ fest, während wir $a_1 \ldots a_r$ sich ändern lassen, so ergiebt sich aus \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)}, dass die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a+\delta a)}$ stets dieselbe bleibt, wie sich auch $a_1 \ldots a_r$ ändern mögen. Genau in entsprechender Weise erkennt man, dass auch die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen: $S_{(b-\delta b)} S_{(b)}^{-1}$ sich nicht mit $b_1 \ldots b_r$ ändert. Da nun wegen der Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)} die beiden Schaaren: $S_{(a)}^{-1} S_{(a+\delta a)}$ und $S_{(b-\delta b)} S_{(b)}^{-1}$
\Folio{552}{Kapitel 25}{lie-III-later}{\PrintNumber{552}{552}}zusammenfallen, so liegt hierin zugleich, dass die beiden Schaaren von $\infty^{r-1}$ infinitesimalen Transformationen, die durch die beiden Ausdrücke: $S_{(a)}^{-1} S_{(a+\delta a)}$ und $S_{(a+\delta a)} S_{(a)}^{-1}$ dargestellt werden, mit einander identisch sind und sich beide nicht mit $a_1 \ldots a_r$ ändern\EDNote{fn93}{552}{*)}{Wenn wir uns auch hier auf die Untersuchung der Bereiche, innerhalb deren die auftretenden Functionen definirt sind, nicht einlassen, so können wir doch eine Bemerkung nicht unterdrücken. Aus den vorstehenden Betrachtungen ergiebt sich nämlich, dass die in Abschn. I auf S. 15 f. gemachten Voraussetzungen durch allgemeinere ersetzt werden können. Man braucht nicht zu verlangen, dass es innerhalb der dort definirten Bereiche $(x)$ und $(a)$ zwei kleinere Bereiche $((x))$ und $((a))$ gebe, die so beschaffen sind, dass jedesmal, wenn die $a$ und $b$ innerhalb $((a))$ und die $x$ innerhalb $((x))$ liegen, zugleich die $x'$ in den Bereich $(x)$ und die $c$ in den Bereich $(a)$ fallen; es genügt vielmehr, anzunehmen, dass es in dem Bereiche $(x)$ einen kleineren Bereich $((x))$ und in dem Bereiche $(a)$ zwei kleinere Bereiche $((a))$ und $((b))$ gebe, die so beschaffen sind, dass jedesmal, wenn die $x$ in $((x))$, die $a$ in $((a))$ und die $b$ in $((b))$ liegen, die $x'$ dem Bereiche $(x)$ und die $c$ dem Bereiche $(a)$ angehören.}.

Wir sehen hieraus, dass alle die Schaaren von $\infty^{r-1}$ infinitesimalen Transformationen, die die Schaar (1) den $\infty^r$ ihr angehörigen Transformationen zuordnet, mit einander identisch sind, sobald die Schaar (1) eine $r$-gliedrige Gruppe bildet. Mit andern Worten:

\textit{Zu jeder $r$-gliedrigen Gruppe (1) von $\infty^r$ Punkttransformationen gehört eine \gesperrt{ganz} bestimmte Schaar von $\infty^{r-1}$ infinitesimalen Transformationen. Diese Schaar besteht aus allen infinitesimalen Transformationen, die aus $r$ gewissen, von einander unabhängigen infinitesimalen Transformationen linear ableitbar sind, und sie ist so beschaffen, dass man aus jeder Transformation $S_{(a)}$ der Gruppe (1) jede unendlich benachbarte Transformation $S_{(a+\delta a)}$ der Gruppe erhalten kann, indem man entweder zuerst die Transformation $S_{(a)}$ ausführt und dann eine geeignete infinitesimale Transformation der bewussten Schaar, oder indem man zuerst eine geeignete infinitesimale Transformation dieser Schaar ausführt und dann die Transformation $S_{(a)}$.}

Wir wollen jetzt zusehen, was für analytische Ergebnisse aus den vorhin angestellten begrifflichen Ueberlegungen folgen.

Die infinitesimale Transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$ wird nach \mbox{\hyperlink{lie-tg-III-de-S-547}{S.~547}} durch die Gleichungen:
\begin{equation}\tag{2}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \range{i = 1 \ldots n}
\end{equation}
dargestellt und die infinitesimale Transformation: $S_{(b-\delta b)} S_{(b)}^{-1}$ nach \mbox{\hyperlink{lie-tg-III-de-S-548}{S.~548}} durch die Gleichungen:
\Folio{553}{Kapitel 25}{lie-III-later}{\PrintNumber{553}{553}}
\hypertarget{lie-tg-III-de-Kap-25-Eq-3p}{}
\begin{equation}\tag{3'}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta b_k \left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} \range{i = 1 \ldots n}.
\end{equation}
Unterwirft man insbesondere die $\delta a$ und $\delta b$ den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-8}{(8)}, so gilt die Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-10}{(10)}, vermöge \hyperlink{lie-tg-III-de-Kap-25-Eq-8}{(8)} wird also:
\[
\sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} = \sum_{1}^{r}{}^{k} \delta b_k \left(\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)}
\]
für alle Werthe der $x$, $a$ und $b$. Drücken wir daher mit Hülfe der Gleichungen $(8')$, die ja mit \hyperlink{lie-tg-III-de-Kap-25-Eq-8}{(8)} äquivalent sind, die $\delta b$ durch die $\delta a$ aus und berücksichtigen wir, dass zwischen $\delta a_1 \allowbreak{}\ldots \delta a_r$ allein keine Relation besteht, so ergiebt sich:
\hypertarget{lie-tg-III-de-Kap-25-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
\left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \equiv \sum_{1}^{r}{}^{j} \Psi_{jk}(a, b) \left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_j}\right]_{\mathfrak{x} = f(x, b)} \\
\range{i = 1 \ldots n;\; k = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}
In derselben Weise ergeben sich durch Benutzung der Gleichungen $(8'')$ die mit \hyperlink{lie-tg-III-de-Kap-25-Eq-11}{(11)} äquivalenten Identitäten:
\hypertarget{lie-tg-III-de-Kap-25-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{gathered}
\left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} \equiv \sum_{1}^{r}{}^{j} A_{kj}(a, b) \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_j}\right]_{\mathfrak{x} = F(x, a)} \\
\range{i = 1 \ldots n;\; k = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}
Hier haben, wie schon oben angedeutet, die $\Psi$ und die $A$ dieselbe Bedeutung wie auf S.~29 f. von Abschnitt I. Andrerseits ist nach der auf S.~28 daselbst angewandten Bezeichnung:
\hypertarget{lie-tg-III-de-Kap-25-Eq-13}{}
\begin{equation}\tag{13}
\left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} = \Phi_{ki}(x_1 \ldots x_n;\; b_1 \ldots b_r);
\end{equation}
allerdings wurden damals die $\Phi$ auf andre Weise gebildet, man überzeugt sich aber leicht, dass die linke Seite von \hyperlink{lie-tg-III-de-Kap-25-Eq-13}{(13)} mit der damals gebildeten Function: $\Phi_{ki}(x, b)$ übereinstimmt.

Da die Identitäten \hyperlink{lie-tg-III-de-Kap-25-Eq-11}{(11)} und (12) für alle Werthe der $x$, der $a$ und der $b$ gültig sind, so bleiben sie auch dann noch erfüllt, wenn man für $b_1 \ldots b_r$ irgend ein festes Werthsystem: $\omega_1 \allowbreak{}\ldots \omega_r$ von allgemeiner Lage einsetzt. Thut man das und wendet man dieselben Abkürzungen an wie auf S.~31 von Abschn. I, so erhält man aus (11) und (12) die folgenden neuen Identitäten:
\hypertarget{lie-tg-III-de-Kap-25-Eq-11p}{}
\begin{align}
\left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} &\equiv \sum_{1}^{r}{}^{j} \psi_{jk}(a)\, \xi_{ji}(x) \tag{11'} \\
\xi_{ki}(x) &\equiv \sum_{1}^{r}{}^{j} \alpha_{kj}(a) \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_j}\right]_{\mathfrak{x} = F(x, a)}, \tag{12'}
\end{align}
\Folio{554}{Kapitel 25}{lie-III-later}{\PrintNumber{554}{554}}die natürlich auch mit einander äquivalent sind. Aus $(11')$ und (12) ergiebt sich schliesslich noch die Identität:
\hypertarget{lie-tg-III-de-Kap-25-Eq-12pp}{}
\begin{equation}\tag{12''}
\left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} = \sum_{1}^{r}{}^{\tau} \left\{\sum_{1}^{r}{}^{j} A_{kj}(a, b)\, \psi_{\tau j}(a)\right\} \xi_{\tau i}(x).
\end{equation}

Hiermit ist das Ergebniss, zu dem wir vorhin durch begriffliche Ueberlegungen gelangt sind, analytisch ausgedrückt. Da nämlich unter den gemachten Voraussetzungen die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth hat, so zeigen die Identitäten $(11')$ unmittelbar, dass die $\infty^{r-1}$ infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a+\delta a)}$, die durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-2}{(2)} auf \mbox{\hyperlink{lie-tg-III-de-S-552}{S.~552}} dargestellt werden, aus den $r$ infinitesimalen Transformationen:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
linear abgeleitet sind. Ebenso zeigen die Identitäten $(12'')$, dass von den $\infty^{r-1}$ infinitesimalen Transformationen: $S_{(b+\delta b)} S_{(b)}^{-1}$ dasselbe gilt. Hierin aber liegt, dass die $r$ infinitesimalen Transformationen: $X_1 f \ldots X_r f$ von einander unabhängig sind und dass die Schaar von $\infty^{r-1}$ infinitesimalen Transformationen, die durch den Ausdruck:
\hypertarget{lie-tg-III-de-Kap-25-Eq-14}{}
\begin{equation}\tag{14}
\sum_{1}^{r}{}^{k} \lambda_k X_k f
\end{equation}
mit den $r$ Parametern $\lambda_1 \allowbreak{}\ldots \lambda_r$ dargestellt wird, eben die Schaar von $\infty^{r-1}$ infinitesimalen Transformationen ist, die im Sinne von \mbox{\hyperlink{lie-tg-III-de-S-552}{S.~552}} zu der Gruppe (1) gehört.

Macht man in den Identitäten $(11')$ und $(12')$ die Substitution: $x = f(\mathfrak{x},\allowbreak{} a)$ und schreibt man dann $x'$ für $x$ und $x$ für $\mathfrak{x}$, so erhält man neue Identitäten, die aussagen, dass die beiden mit einander äquivalenten Systeme von Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-15}{}
\begin{equation}\tag{15}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\, \xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-25-Eq-16}{}
\begin{equation}\tag{16}
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(a) \frac{\partial x_i'}{\partial a_j} \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
bei der Substitution: $x_i' = f_i(x, a)$ identisch erfüllt werden. Damit sind wir wieder zu den grundlegenden Differentialgleichungen des Theorems~3 auf S.~33 von Abschnitt I gelangt. Aber diese Differentialgleichungen erscheinen uns jetzt in einem andern Lichte. Da sie
\Folio{555}{Kapitel 25}{lie-III-later}{\PrintNumber{555}{555}}nämlich mit den Identitäten $(11')$ gleichbedeutend sind, so sagen sie einfach aus, dass man aus einer beliebig gewählten Transformation $S_{(a)}$ der Gruppe (1) jede unendlich benachbarte Transformation $S_{(a+\delta a)}$ der Gruppe erhalten kann, indem man zuerst $S_{(a)}$ und dann eine geeignete infinitesimale Transformation der Schaar (14) ausführt. Die betreffende infinitesimale Transformation ist übrigens auch leicht angebbar, sie wird ja durch den Ausdruck: $S_{(a)}^{-1} S_{(a+\delta\alpha)}$ dargestellt und besitzt daher die Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-17}{}
\begin{equation}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n}. \tag{17}
\end{equation}

Man beachte übrigens, dass die eben ausgesprochene Deutung der grundlegenden Differentialgleichungen nicht davon abhängig ist, dass die Schaar (1), die unsre Differentialgleichungen erfüllt, eine Gruppe bildet. Hat man nämlich irgend eine Schaar (1) von $\infty^r$ Transformationen, die den Differentialgleichungen (15) oder den äquivalenten (16) genügt, so bestehen für diese Schaar die Identitäten $(11')$ und es lässt sich demnach jede Transformation $S_{(a+\delta a)}$ der Schaar dadurch herstellen, dass man zuerst die Transformation $S_{(a)}$ und sodann eine geeignete infinitesimale Transformation der Schaar (14) ausführt.

Wir kommen im nächsten Paragraphen hierauf zurück.

Aus den Identitäten $(12'')$ ergiebt sich ein System von Differentialgleichungen, das ein Seitenstück zu dem Systeme \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} bildet. Die Ableitung dieses Systems ist fast genau so wie auf S.~40 f. von Abschnitt I. Wie dort beweist man, dass der Ausdruck:
\[
\sum_{1}^{r}{}^{j} A_{kj}(a, b) \psi_{\tau j}(a)
\]
von $a_1 \ldots a_r$ frei ist und durch eine Function: $\vartheta_{\tau k}(b)$ von den $b$ allein ersetzt werden kann. Sodann findet man leicht, dass die Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-18}{}
\begin{equation}
\frac{\partial x_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \vartheta_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{18}
\end{equation}
bei der Substitution: $x_i = F_i(x', a)$ identisch erfüllt werden, dass also $x_1 \ldots x_n$, wenn man sie sich aus den Gleichungen: $x_i' = f_i(x, a)$ als Functionen der $x'$ und der $a$ bestimmt denkt, den Differentialgleichungen (18) genügen.

Da die Differentialgleichungen (18) mit den Identitäten $(12'')$ gleichbedeutend sind, so sagen sie offenbar aus, dass jede Transformation $S_{(a+\delta a)}$ der Gruppe (1) dadurch erhalten werden kann, dass
\Folio{556}{Kapitel 25}{lie-III-later}{\PrintNumber{556}{556}}man zuerst eine geeignete infinitesimale Transformation der Schaar (14) und dann die Transformation $S_{(a)}$ ausführt. Die betreffende infinitesimale Transformation wird durch den Ausdruck: $S_{(a+\delta a)} S_{(a)}^{-1}$ dargestellt und lautet daher:
\hypertarget{lie-tg-III-de-Kap-25-Eq-19}{}
\begin{equation}
x_i' = x_i - \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{r}{}^{j} \vartheta_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n} \tag{19}
\end{equation}
(vgl. \mbox{\hyperlink{lie-tg-III-de-S-548}{S.~548}} und \mbox{\hyperlink{lie-tg-III-de-S-554}{S.~554}} Gl. $(12'')$).

Auch hier ist zu bemerken, dass diese Deutung der Differentialgleichungen (18) nicht daran hängt, dass die Schaar (1) eine Gruppe bildet; denn wenn für irgend eine Schaar (1) von $\infty^r$ Transformationen die Differentialgleichungen (18) erfüllt sind, so hat das immer den Sinn, dass die Transformation $S_{(\alpha+\delta a)}$ der Schaar (1) in der eben beschriebenen Weise erhalten werden kann, mag nun die Schaar (1) eine Gruppe bilden oder nicht.

Wir sahen auf \mbox{\hyperlink{lie-tg-III-de-S-547}{S.~547}}, dass die beiden infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a+\delta a)}$ und $S_{(a+\delta a)} S_{(a)}^{-1}$ in der einfachen Beziehung stehen:
\[
S_{(a)}^{-1} \mathbin{.} S_{(a+\delta a)} S_{(a)}^{-1} \mathbin{.} S_{(a)} = S_{(a)}^{-1} S_{(a+\delta a)},
\]
dass also die erste erhalten wird, wenn man in die zweite vermöge der Transformation $S_{(a)}$ neue Veränderliche einführt. Ertheilen wir den $a$ feste Werthe, während wir die $\delta a$ willkürlich lassen, so stellen die beiden Ausdrücke: $S_{(a)}^{-1} S_{(a+\delta a)}$ und $S_{(a+\delta a)} S_{(a)}^{-1}$ zwei Schaaren von je $\infty^{r-1}$ infinitesimalen Transformationen dar und diese beiden Schaaren sind unter den Voraussetzungen des gegenwärtigen Paragraphen mit einander und mit der Schaar (14) identisch (s. \mbox{\hyperlink{lie-tg-III-de-S-551}{S.~551}} f. und \mbox{\hyperlink{lie-tg-III-de-S-554}{S.~554}}). Demnach ergiebt sich, dass \textit{die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} bei jeder Transformation $S_{(a)}$ unsrer Gruppe invariant bleibt.}

Um dieses Ergebniss analytisch auszudrücken, erinnern wir daran, dass die infinitesimale Transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-17}{(17)} und die infinitesimale Transformation $S_{(a+\delta a)} S_{(a)}^{-1}$ durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-19}{(19)} dargestellt wird. Setzen wir daher: $\delta a_k = u_k \delta t$, wo $u_1 \ldots u_r$ endliche Grössen sind, so wird das Symbol der infinitesimalen Transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$ sein:
\hypertarget{lie-tg-III-de-Kap-25-Eq-20}{}
\begin{equation}
\sum_{1}^{r}{}^{k} u_k \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j f \tag{20}
\end{equation}
und das Symbol von $S_{(a+\delta a)} S_{(a)}^{-1}$:
\Folio{557}{Kapitel 25}{lie-III-later}{\PrintNumber{557}{557}}
\hypertarget{lie-tg-III-de-Kap-25-Eq-21}{}
\begin{equation}
-\sum_{1}^{r}{}^{k} u_k \sum_{1}^{r}{}^{j} \vartheta_{jk}(a) X_j f. \tag{21}
\end{equation}
Wegen der oben geschilderten Beziehung zwischen beiden infinitesimalen Transformationen muss nun der Ausdruck (21) bei der Transformation $S_{(a)}$ die Form (20) erhalten und zwar muss das bei beliebigen Werthen von $u_1 \ldots u_r$ gelten. Führen wir demnach die Abkürzung ein:
\[
\sum_{1}^{n}{}^{i} \xi_{ki}(x_1' \ldots x_n') \frac{\partial f}{\partial x_i'} = X_k' f,
\]
so ergiebt sich, dass vermöge der Gleichungen:
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
unsrer Gruppe die Relationen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-22}{}
\begin{equation}
\sum_{1}^{r}{}^{j} \vartheta_{jk}(a) X_j f + \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j' f = 0 \range{k = 1 \ldots r} \tag{22}
\end{equation}
bestehen, unter $f$ eine beliebige Function von $x_1 \ldots x_n$ verstanden. Es sind das dieselben Gleichungen, die wir in Abschnitt I auf S. 44 abgeleitet haben.

Das Bestehen der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-22}{(22)} ist eine Folge der Differentialgleichungen (15) und (18) und ausserdem der Identität:
\[
S_{(a)}^{-1} \mathbin{.} S_{(a+\delta a)} S_{(a)}^{-1} \mathbin{.} S_{(a)} = S_{(a)}^{-1} S_{(a+\delta a)},
\]
die für jede Schaar (1) von $\infty^r$ Transformationen gültig ist. Demnach ist das Bestehen der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-22}{(22)} nicht daran geknüpft, dass die Schaar (1) eine Gruppe bildet, sondern nur daran, dass für diese Schaar die Differentialgleichungen (15) und (18) erfüllt sind. Das gleichzeitige Erfülltsein der Differentialgleichungen (15) und (18) sagt eben aus, dass die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} bei jeder Transformation der Schaar (1) invariant bleibt, mag nun die Schaar (1) eine Gruppe bilden oder nicht.

Durch das Vorstehende sind alle Ergebnisse des 2. Kapitels von Abschnitt I wieder gewonnen, soweit sie sich nicht auf die Gültigkeitsbereiche der auftretenden Functionen beziehen. Dass unsre jetzige Ableitung dieser Ergebnisse grössere Durchsichtigksit besitzt, liegt auf der Hand; aber dieser Vorzug ist nur erreicht durch die Benutzung einer Reihe von gruppentheoretischen Begriffen, die wir damals nicht als bekannt voraussetzen konnten.

\par\Needspace{5\baselineskip}
\Folio{558}{Kapitel 25}{lie-III-later}{\PrintNumber{558}{558}}
\LiePar{lie-tg-III-de}{109}

Wie in Abschn. I, Kap. 4 auf S. 67 ff. betrachten wir jetzt zunächst eine beliebige Schaar:
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
von $\infty^r$ Transformationen und setzen nur voraus, dass diese Schaar Differentialgleichungen von der Form:
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{15}
\end{equation}
erfüllt.

Unter diesen Voraussetzungen lässt sich nach \mbox{\hyperlink{lie-tg-III-de-S-554}{S.~554}} f. jede Transformation $S_{(a+\delta a)}$ der Schaar (1), die der Transformation: $S_{(a)}$ unendlich benachbart ist, dadurch herstellen, dass man zuerst die Transformation $S_{(a)}$ und sodann eine geeignete infinitesimale Transformation der Schaar:
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
ausführt, nämlich die infinitesimale Transformation:
\begin{equation}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n}. \tag{17}
\end{equation}
Hierin liegt nach \mbox{\hyperlink{lie-tg-III-de-S-549}{S.~549}} zugleich, dass die $r$ infinitesimalen Transformationen:
\[
\sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j f \range{k = 1 \ldots r}
\]
für allgemeine Werthe der $a$ von einander unabhängig sind, es verschwindet also erstens die Determinante der $\psi_{jk}(a)$ nicht identisch und zweitens sind: $X_1 f \ldots X_r f$ nothwendig unabhängige infinitesimale Transformationen. Die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} lassen sich in Folge dessen für allgemeine Werthe der $a$ auflösen und auf die Form (16) bringen.

Denken wir uns jetzt zuerst die Transformation: $S_{(a)}$ ausgeführt und dann die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)}, so müssen wir eine $S_{(a)}$ unendlich benachbarte Transformation $S_{(a+\delta a)}$ erhalten. Diese Transformation $S_{(a+\delta a)}$ ist leicht angebbar. Die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} lautet nämlich ausführlich geschrieben:
\hypertarget{lie-tg-III-de-Kap-25-Eq-14p}{}
\begin{equation}
x_i' = x_i + \delta t \sum_{1}^{r}{}^{j} \lambda_j \xi_{ji}(x) \range{i = 1 \ldots n} \tag{14'}
\end{equation}
und daraus ergeben sich durch Vergleichung mit \hyperlink{lie-tg-III-de-Kap-25-Eq-17}{(17)} wegen der Unabhängigkeit von $X_1 f \ldots X_r f$ die Gleichungen:
\Folio{559}{Kapitel 25}{lie-III-later}{\PrintNumber{559}{559}}
\hypertarget{lie-tg-III-de-Kap-25-Eq-23}{}
\begin{equation}
\sum_{1}^{r}{}^{k} \psi_{jk}(a) \delta a_k = \lambda_j \delta t \range{j = 1 \ldots r} \tag{23}
\end{equation}
zur Bestimmung von $\delta a_1 \allowbreak{}\ldots \delta a_r$. Nehmen wir daher an, dass $a_1 \ldots a_r$ ein Werthsystem von allgemeiner Lage ist, für das die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth besitzt, und berücksichtigen wir, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} für allgemeine Werthe der $a$ die Form (16) erhalten können, so bekommen wir für $\delta a_1 \allowbreak{}\ldots \delta a_r$ die Ausdrücke:
\hypertarget{lie-tg-III-de-Kap-25-Eq-24}{}
\begin{equation}
\delta a_k = \delta t \sum_{1}^{r}{}^{j} \lambda_j \alpha_{jk}(a) \range{k = 1 \ldots r}. \tag{24}
\end{equation}
Wenn wir also zuerst die Transformation $S_{(a)}$ ausführen, in der $a_1 \ldots a_r$ ein Werthsystem von allgemeiner Lage bedeutet, und dann die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)}, so bekommen wir die $S_{(a)}$ unendlich benachbarte Transformationen $S_{(a+\delta a)}$, in der $\delta a_1 \allowbreak{}\ldots \delta a_r$ durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-24}{(24)} bestimmt sind.

Die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-24}{(24)} können als ein simultanes System von gewöhnlichen Differentialgleichungen aufgefasst werden, welches $a_1 \ldots a_r$ als Functionen von $t$ bestimmt. Integriren wir dieses simultane System unter Zugrundelegung der Anfangsbedingungen: $a_k = a_k^0$ für $t = 0$, wo $a_1^0 \ldots a_r^0$ ein Werthsystem von allgemeiner Lage bedeutet, so erhalten wir:
\hypertarget{lie-tg-III-de-Kap-25-Eq-25}{}
\begin{equation}
a_k = a_k^0 + \frac{t}{1} \sum_{1}^{r}{}^{j} \lambda_j \alpha_{jk}(a^0) + \cdots \range{k = 1 \ldots r} \tag{25}
\end{equation}
oder da $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ auf den rechten Seiten nur in den Verbindungen: $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ vorkommen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-25p}{}
\begin{equation}
a_k = \chi_k(\lambda_1 t, \ldots, \lambda_r t;\; a_1^0 \ldots a_r^0) \range{k = 1 \ldots r}. \tag{25'}
\end{equation}
Denken wir uns hier $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $a_1^0 \ldots a_r^0$ fest gewählt, dagegen $t$ als willkürlichen Parameter, so bestimmen die Gleichungen $(25')$ innerhalb der Schaar (1) eine Schaar von $\infty^1$ Transformationen, und diese Schaar ist offenbar so beschaffen, dass jedesmal, wenn man zuerst die Transformation mit dem Parameter $t$ und dann die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} ausführt, man die der Schaar angehörige Transformation mit dem Parameter $t + \delta t$ erhält.

Nun enthält die durch $(25')$ bestimmte Schaar von $\infty^1$ Transformationen insbesondere die Transformation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-26}{}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1^0 \ldots a_r^0) \range{i = 1 \ldots n}, \tag{26}
\end{equation}
nämlich für $t = 0$. Denkt man sich daher zuerst die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-26}{(26)} ausgeführt und dann die infinitesimale Transformation $(14')$
\Folio{560}{Kapitel 25}{lie-III-later}{\PrintNumber{560}{560}}unendlich oft nach einander, so erhält man stets eine von den $\infty^1$ Transformationen der durch $(25')$ bestimmten Schaar. Aber wenn man die infinitesimale Transformation $(14')$ unendlich oft nach einander ausführt, bekommt man stets eine endliche Transformation der von ihr erzeugten eingliedrigen Gruppe, demnach ist zu vermuthen, dass man auch, wenn man zuerst die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-26}{(26)} ausführt und dann irgend eine Transformation der von der infinitesimalen Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} erzeugten eingliedrigen Gruppe, stets eine Transformation der durch $(25')$ definirten Schaar erhält.

Um den soeben durchgeführten Betrachtungen eine schärfere Fassung zu geben, denken wir uns zuerst die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-26}{(26)} ausgeführt und dann irgend eine Transformation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-27}{}
\begin{equation}
x_i'' = V_i(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n} \tag{27}
\end{equation}
der von \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} erzeugten eingliedrigen Gruppe. Wir werden zeigen, dass die so entstehende Transformation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-28}{}
\begin{equation}
x_i'' = V_i(f_1(x, a^0) \ldots f_n(x, a^0);\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n} \tag{28}
\end{equation}
mit der Transformation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-29}{}
\begin{equation}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{29}
\end{equation}
zusammenfällt, vorausgesetzt, dass man sich $a_1 \ldots a_r$ durch die Gleichungen $(25')$ bestimmt denkt.

In der That, die $x_i''$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-28}{(28)} sind vollständig definirt durch die Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-30}{}
\begin{equation}
\frac{dx_i''}{dt} = \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x'') \range{i = 1 \ldots n} \tag{30}
\end{equation}
zusammen mit den Anfangsbedingungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-31}{}
\begin{equation}
[x_i'']_{t=0} = f_i(x_1 \ldots x_n;\; a_1^0 \ldots a_r^0) \range{i = 1 \ldots n}. \tag{31}
\end{equation}
Andrerseits erfüllen die $y_i$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-29}{(29)} als Functionen von $a_1 \ldots a_r$ betrachtet die Differentialgleichungen:
\[
\frac{\partial y_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(y) \range{k = 1 \ldots r;\; i = 1 \ldots n}
\]
und die Anfangsbedingungen:
\[
[y_i]_{a=a^0} = f_i(x_1 \ldots x_n;\; a_1^0 \ldots a_r^0) \range{i = 1 \ldots n}.
\]
Drücken wir aber $a_1 \ldots a_r$ vermöge $(25')$ durch $t$ aus, so werden die $y_i$ Functionen von $t$ und erfüllen als solche die Differentialgleichungen:
\[
\frac{dy_i}{dt} = \sum_{1}^{r}{}^{k} \frac{\partial y_i}{\partial a_k} \frac{da_k}{dt} = \sum_{kj}^{1 \ldots r} \psi_{jk}(a) \xi_{ji}(x') \frac{da_k}{dt},
\]
\Folio{561}{Kapitel 25}{lie-III-later}{\PrintNumber{561}{561}}die wegen \hyperlink{lie-tg-III-de-Kap-25-Eq-24}{(24)} und wegen der Beziehungen zwischen den $\psi$ und den $\alpha$ die einfache Form:
\[
\frac{dy_i}{dt} = \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(y) \range{i = 1 \ldots n}
\]
annehmen. Bedenkt man überdies, dass man für $t = 0$ erhält: $a_k = a_k^0$ und also: $y_i = f_i(x, a^0)$, so erkennt man sofort, dass $y_i = x_i''$ ist, dass also die beiden Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-28}{(28)} und (29) wirklich mit einander zusammenfallen, wenn man in \hyperlink{lie-tg-III-de-Kap-25-Eq-29}{(29)} für $a_1 \ldots a_r$ die aus $(25')$ folgenden Werthe einsetzt.

Wir führten vorhin zuerst die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-26}{(26)} der Schaar (1) aus und sodann die endliche Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-27}{(27)} der von der infinitesimalen Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-14}{(14)} erzeugten eingliedrigen Gruppe. Wir haben gesehen, dass die so entstehende Transformation wieder der Schaar (1) angehört, und dass ihre Parameter $a_1 \ldots a_r$ durch die Gleichungen $(25')$ bestimmt sind. Lassen wir nun $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ sich ändern, so ändern sich auch die Werthe von $a_1 \ldots a_r$, die sich aus den Gleichungen $(25')$ ergeben. Man kann sogar durch geeignete Wahl von $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ erreichen, dass $a_1 \ldots a_r$ jedes beliebige Werthsystem wird, das in einer gewissen Umgebung von $a_1^0 \ldots a_r^0$ liegt; denn die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-25}{(25)}, die ja mit $(25')$ äquivalent sind, lassen sich, da die Determinante der $\alpha_{jk}(a^0)$ unter den gemachten Voraussetzungen nicht verschwindet, nach $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ auflösen und ergeben für: $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ gewöhnliche Potenzreihen von: $a_1 - a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r - a_r^0$, die jedenfalls in einer gewissen Umgebung von $a_1^0 \ldots a_r^0$ unbedingt convergiren. Demnach gelangen wir zu dem Satz:

\textit{Wenn eine Schaar (1) von $\infty^r$ verschiedenen Transformationen Differentialgleichungen von der Form (15) erfüllt, so besitzt sie die folgende Eigenschaft: Führt man zuerst eine beliebige, der Schaar (1) angehörige Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-26}{(26)} aus, für deren Parameter $a_1^0 \ldots a_r^0$ die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth hat, und führt man sodann eine beliebige endliche Transformation der eingliedrigen Gruppe aus, die von einer infinitesimalen Transformation von der Form:}
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
\textit{erzeugt wird, so gehört die entstehende Transformation stets wieder der Schaar (1) an. Insbesondere kann man die betreffende eingliedrige Gruppe und ihre endliche Transformation stets so wählen, dass man auf die angegebene Weise jede beliebige Transformation der Schaar (1) erhält, deren Parameter $a_1 \ldots a_r$ in einer gewissen Umgebung von $a_1^0 \ldots a_r^0$ liegen.}

\Folio{562}{Kapitel 25}{lie-III-later}{\PrintNumber{562}{562}}
Der vorstehende Satz ist im Wesentlichen mit dem Theorem~9 auf S.~72 von Abschnitt I identisch und auch sein Beweis unterscheidet sich von unserm damaligen Beweise dieses Theorems fast gar nicht. Trotzdem haben wir es vorgezogen, den Satz hier noch einmal zu beweisen, weil es uns nämlich darauf ankam, zu zeigen, dass das in Abschnitt I benutzte Beweisverfahren nur scheinbar auf einem Kunstgriffe (s. Abschn. I, S. 69) beruht. In der That entwickelt sich bei der jetzt gegebenen Darstellung Alles naturgemäss und ohne dass von einem Kunstgriffe die Rede sein könnte.

Aus dem soeben bewiesenen Satze lassen sich bemerkenswerthe Folgerungen ziehen.

Zunächst ist klar, dass die in dem Satze ausgesprochenen Eigenschaften insbesondere jeder solchen Schaar (1) zukommen, die eine $r$-gliedrige Gruppe bildet, denn in diesem Falle bestehen ja eben nach \mbox{\hyperlink{lie-tg-III-de-Par-108}{§~108}} Differentialgleichungen von der Form (15).

Aber der Satz leistet noch mehr; er zeigt nämlich unter gewissen Umständen unmittelbar, dass eine Schaar (1), die Differentialgleichungen von der Form (15) befriedigt, eine $r$-gliedrige Gruppe bildet.

In der That, es sei (1) eine Schaar von $\infty^r$ Transformationen, die Differentialgleichungen von der Form (15) erfüllt, es möge aber ausserdem noch vorausgesetzt werden, dass die Schaar (1) die identische Transformation enthält, und zwar mögen die Parameter: $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ der identischen Transformation so beschaffen sein, dass die Determinante der $\psi_{jk}(a)$ für: $a = \bar{a}$ einen endlichen von Null verschiedenen Werth besitzt.

Wenden wir nun den oben bewiesenen Satz auf die Transformation: $x_i' = f_i(x,\allowbreak{} \bar{a})$ an, die unter den gemachten Voraussetzungen mit der identischen Transformation zusammenfällt, so ergiebt sich unmittelbar, dass die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} mit der Schaar der Transformationen zusammenfällt, die von den $\infty^{r-1}$-eingliedrigen
Gruppen mit den infinitesimalen Transformationen:
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
gebildet wird; jedenfalls stimmen beide Schaaren von Transformationen in einer gewissen Umgebung der identischen Transformation mit einander überein. Wenden wir jetzt den Satz noch einmal an und zwar auf eine Transformation: $x_i' = f_i(x, a)$, deren Parameter $a_1 \ldots a_r$ in einer gewissen Umgebung von $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ liegen, so ergiebt sich bei Berücksichtigung des eben Gesagten Folgendes: Führt man zuerst die
\Folio{563}{Kapitel 25}{lie-III-later}{\PrintNumber{563}{563}}Transformation: $x_i' = f_i(x, a)$ aus und dann eine beliebige andre Transformation: $x_i' = f_i(x, b)$ der Schaar (1), wo die Parameter $b_1 \ldots b_r$ ebenfalls in einer gewissen Umgebung von $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ liegen, so erhält man stets eine der Schaar (1) angehörige Transformation. Mit andern Worten: die Schaar (1) bildet unter den gemachten Voraussetzungen eine $r$-gliedrige Gruppe.

Wir können hinzufügen, dass diese Gruppe aus paarweise inversen Transformationen besteht. Es folgt das unmittelbar daraus, dass die Schaar (1) jedenfalls in einer gewissen Umgebung der identischen Transformation mit der Schaar der $\infty^{r-1}$ eingliedrigen Gruppen (14) zusammenfällt und dass die Transformationen jeder dieser eingliedrigen Gruppen in jeder Umgebung der identischen Transformation paarweise zu einander invers sind.

Ein Theil der im vorigen und im gegenwärtigen Paragraphen gewonnenen Ergebnisse bildet den Inhalt des Satzes, den wir als den ersten Fundamentalsatz der Gruppentheorie bezeichnen (s. \mbox{\hyperlink{lie-tg-III-de-S-545}{S.~545}}). Wir wollen zum Schluss diesen Satz ausdrücklich formuliren:

\par\medskip\noindent\satz*{Erster Fundamentalsatz.} \textit{Bildet die Schaar der $\infty^r$ Transformationen:}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
\textit{eine $r$-gliedrige Gruppe, so befriedigen die $x_i'$, als Functionen der $a$ betrachtet, gewisse Differentialgleichungen von der Form:}
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a_1 \ldots a_r)\,\xi_{ji}(x_1' \ldots x_n') \range{i = 1 \ldots n;\; k = 1 \ldots r}, \tag{15}
\end{equation}
\textit{wo die Determinante der $\psi_{jk}$ nicht identisch verschwindet und wo die $\xi_{ji}(x')$ solche Functionen ihrer Argumente sind, dass die $r$ Ausdrücke:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{ebensoviele unabhängige infinitesimale Transformationen darstellen.}

\textit{Erfüllt umgekehrt eine Schaar (1) von $\infty^r$ Transformationen Differentialgleichungen von der Form (15) und enthält sie die identische Transformation, aber derart, dass die Determinante der $\psi_{jk}(a)$ für die Parameter der identischen Transformation einen endlichen von Null verschiedenen Werth besitzt, so bildet die betreffende Schaar (1) eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen und fällt zusammen mit dem Inbegriff aller Transformationen der eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen:}
\Folio{564}{Kapitel 25}{lie-III-later}{\PrintNumber{564}{564}}
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
\textit{erzeugt werden. Mit andern Worten: die Schaar (1) bildet unter diesen Voraussetzungen eine $r$-gliedrige Gruppe, die von den $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist.}

In Abschnitt I ist blos der erste Theil dieses Satzes ausdrücklich ausgesprochen, nämlich in dem Theoreme~3 auf S.~33 f. Der zweite Theil ergiebt sich zwar unmittelbar als Folge des allgemeinen Theorems~9 auf S.~72 ebd., aber er wird erst in Kap.~9 auf S.~153 f. aus diesem Theoreme abgeleitet, um zum Beweise des Theorems~23 zu dienen; deshalb wird er auch da nicht als besonderer Satz aufgestellt. Jedenfalls würden die Entwicklungen des Kapitels~9 an Durchsichtigkeit gewonnen haben, wenn dieser zweite Theil schon in Kapitel~4 abgeleitet und als Satz formulirt worden wäre.

Herr Schur hat für den ersten Fundamentalsatz einen analytisch sehr eleganten Beweis geliefert, der die Einführung der Parameter $\lambda_1 \allowbreak{}\ldots \lambda_r$ vermeidet (s. mathematische Annalen Bd. 35, S. 163---173 u. Bd. 38, S. 265). Aber sein Beweis erfordert grössere Hülfsmittel als der unsrige, denn er stützt sich nicht blos auf die Integrationstheorie der Systeme von Differentialgleichungen von der Form (15), während wir diese Integrationstheorie gar nicht nöthig haben, sondern er benutzt auch explicite den hier noch nicht nothwendigen Begriff Parametergruppe. Dazu kommt, dass bei uns der ganze erste Fundamentalsatz als specieller Fall viel umfassenderer Sätze hervortritt.

Wir wollen hier gleich noch erwähnen, dass Herr Schur sich von vornherein auf solche $r$-gliedrige Gruppen:
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
beschränkt, in denen die identische Transformation enthalten ist, und zwar setzt er (explicite) nur voraus, dass sich die Functionen $f_1 \ldots f_n$ in der Umgebung der Parameter der identischen Transformation regulär verhalten.

Wir leugnen nicht, dass dieser Standpunkt, den Herr Schur eingenommen hat, ein gewisses Interesse darbietet, wir halten ihn jedoch nicht für den besten, denn wenn man einmal einen praktischen Standpunkt einnimmt und von vornherein das Vorhandensein der identischen Transformation annimmt, thut man am Besten, gleich noch vorauszusetzen, dass die Transformationen der Gruppe paarweise zu einander invers sind. Bei allen Anwendungen ist ja diese Voraussetzung erfüllt. Will man dagegen einen philosophischen Standpunkt einnehmen, so erscheint es uns richtiger, sich gleich auf den allgemeinsten Standpunkt zu stellen und auch von der Forderung, dass die identische Transformation vorhanden sei, abzusehen, mit andern Worten: so zu verfahren, wie wir es in Abschnitt I und im Vorhergehenden gethan haben. Denn die Voraussetzung, dass die identische Transformation vorhanden sei, bringt verhältnissmässig wenig Vereinfachungen mit sich und die Schwierigkeiten sind durchaus nicht grösser, wenn man auch auf diese Voraussetzung verzichtet.

\Folio{565}{Kapitel 25}{lie-III-later}{\PrintNumber{565}{565}}
Bevor wir weitergehen, wollen wir noch ein paar Bemerkungen hinzufügen, die uns später von Nutzen sein werden.

Es sei (1) eine Schaar von $\infty^r$ Transformationen, die Differentialgleichungen von der Form (15) erfüllt, und $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ sei irgend ein Werthsystem von allgemeiner Lage, für das die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth hat. Bezeichnen wir nun, wie bisher immer, die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} mit $S_{(a)}$, so stellt der Ausdruck: $S_{(\bar{a})}^{-1} S_{(a)}$ offenbar wiederum eine Schaar von $\infty^r$ verschiedenen Transformationen dar. Die Gleichungen dieser neuen Schaar lauten ausführlich geschrieben so:
\hypertarget{lie-tg-III-de-Kap-25-Eq-1pp}{}
\begin{equation}
x_i' = f_i\bigl(F_1(x, \bar{a}) \ldots F_n(x, \bar{a});\; a_1 \ldots a_r\bigr) \range{i = 1 \ldots n}. \tag{1''}
\end{equation}
Da nun die $x_i'$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)}, als Functionen der $a$ betrachtet, Differentialgleichungen von der Form (15) erfüllen, so ist klar, dass auch die $x_i'$ in den Gleichungen $(1'')$ als Functionen der $a$ angesehen diesen Differentialgleichungen genügen. Bedenken wir überdies, dass die Schaar der $\infty^r$ Transformationen $(1'')$ die identische Transformation enthält, nämlich für: $a = \bar{a}$, und dass für diese Parameterwerthe die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth besitzt, so erkennen wir sofort, dass auf die Schaar $(1'')$ der zweite Theil des ersten Fundamentalsatzes anwendbar ist. Wir gelangen somit zu dem

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{25}{1} \textit{Genügt eine Schaar:}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
\textit{oder $S_{(a)}$ von $\infty^r$ Transformationen Differentialgleichungen von der Form:}
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{15}
\end{equation}
\textit{und ist $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ ein Werthsystem, für das die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth besitzt, so bildet die Schaar der $\infty^r$ Transformationen: $S_{(\bar{a})}^{-1} S_{(a)}$ eine $r$-gliedrige Gruppe, die aus paarweise inversen Transformationen besteht und die von den $r$ unabhängigen infinitesimalen Transformationen:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{erzeugt ist.}

Dieser Satz ist besonders dann von Wichtigkeit, wenn eine Schaar (1) von $\infty^r$ Transformationen vorgelegt ist, die eine Gruppe mit paarweise inversen Transformationen bildet. Jede solche Schaar erfüllt nämlich Differentialgleichungen von der Form (15) und enthält \Folio{566}{Kapitel 25}{lie-III-later}{\PrintNumber{566}{566}}überdies die identische Transformation; aber es ist nicht nöthig, dass die Determinante der $\psi_{jk}(a)$ für die Parameter der identischen Transformation einen endlichen von Null verschiedenen Werth annimmt, der erste Fundamentalsatz ist daher auf eine solche Schaar nicht ohne Weiteres anwendbar. Da hilft nun der \mbox{\hyperlink{lie-tg-III-de-Kap-25-Satz-1}{Satz~1}} aus.

In der That, da die Schaar (1) eine Gruppe mit paarweise inversen Transformationen bildet, so enthält sie auch jede Transformation von der Form: $S_{(\bar{a})}^{-1} S_{(a)}$, unter $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ irgend ein bestimmtes Werthsystem verstanden, für das die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth hat. Aber der Ausdruck: $S_{(\bar{a})}^{-1} S_{(a)}$ stellt seinerseits eine Schaar von $\infty^r$ verschiedenen Transformationen dar. Diese Schaar ist in der Gruppe (1) enthalten, sie ist daher offenbar mit der Gruppe (1) identisch. Mit Berücksichtigung von \mbox{\hyperlink{lie-tg-III-de-Kap-25-Satz-1}{Satz~1}} erhalten wir daher den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{25}{2} \textit{Jede $r$-gliedrige Gruppe:}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}, \tag{1}
\end{equation}
\textit{deren Transformationen paarweise zu einander invers sind, ist von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt, das heisst sie besteht aus den eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma \lambda_k X_k f$ erzeugt werden. Man findet die betreffenden infinitesimalen Transformationen, wenn man die Differentialgleichungen:}
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{15}
\end{equation}
\textit{aufstellt, denen die Gruppe (1) nach dem ersten Fundamentalsatze genügt; dann ist nämlich einfach:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}.
\]

Man vergleiche hierzu Abschn. I S. 165 ff., wo wir den vorstehenden Satz auf einem directen Wege abgeleitet haben.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{110}

Die Betrachtungen der §\mbox{\hyperlink{lie-tg-III-de-Par-108}{§~108}} und 109 sind einer wesentlichen Verallgemeinerung fähig, die wir jetzt kurz auseinandersetzen wollen.

Wir denken uns zwei beliebige Schaaren von je $\infty^r$ Transformationen gegeben, etwa die Schaar:
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
und die Schaar:
\Folio{567}{Kapitel 25}{lie-III-later}{\PrintNumber{567}{567}}
\hypertarget{lie-tg-III-de-Kap-25-Eq-32}{}
\begin{equation}\tag{32}
\mathfrak{x}_i' = \mathfrak{f}_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; b_1 \ldots b_r) \range{i = 1 \ldots n}.
\end{equation}
Führen wir zuerst die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} aus und dann die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-32}{(32)}, so erhalten wir eine Transformation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-33}{}
\begin{equation}\tag{33}
x_i'' = \mathfrak{f}_i\bigl(f_1(x, a) \ldots f_n(x, a);\; b_1 \ldots b_r\bigr) \range{i = 1 \ldots n}
\end{equation}
mit formell $2r$ willkürlichen Parametern. Die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-33}{(33)} stellen daher eine Schaar von höchstens $\infty^{2r}$ verschiedenen Transformationen dar; andrerseits ist klar, dass diese Schaar mindestens $\infty^r$ verschiedene Transformationen enthält.

\textit{Wir stellen uns nun die Aufgabe, zu entscheiden, unter welchen Bedingungen die Schaar (33) wiederum blos aus $\infty^r$ verschiedenen Transformationen besteht.}

Soll die Schaar (33) blos aus $\infty^r$ verschiedenen Transformationen bestehen, so muss sie die Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-34}{}
\begin{equation}\tag{34}
x_i'' = g_i(x_1 \ldots x_n;\; c_1 \ldots c_r) \range{i = 1 \ldots n}
\end{equation}
erhalten können, wo $c_1 \ldots c_r$ gewisse Functionen der $a$ und der $b$ allein sind:
\hypertarget{lie-tg-III-de-Kap-25-Eq-35}{}
\begin{equation}\tag{35}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}.
\end{equation}
Genau wie auf \mbox{\hyperlink{lie-tg-III-de-S-550}{S.~550}} sieht man zugleich ein, dass diese Functionen $\varphi_1 \allowbreak{}\ldots \varphi_r$ sowohl in Bezug auf $a_1 \ldots a_r$ als in Bezug auf $b_1 \ldots b_r$ von einander unabhängig sind.

Um jetzt die Betrachtungen des \mbox{\hyperlink{lie-tg-III-de-Par-108}{§~108}} anwenden zu können, führen wir für die Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)}, (32), (34) der Reihe nach die Abkürzungen: $S_{(a)},\allowbreak{} T_{(b)},\allowbreak{} U_{(c)}$ ein, so dass sich unsre Forderung, die Schaar (33) solle die Form (34) erhalten können, durch die symbolische Gleichung:
\hypertarget{lie-tg-III-de-Kap-25-Eq-36}{}
\begin{equation}\tag{36}
S_{(a)} T_{(b)} = U_{(c)}
\end{equation}
ausdrückt. Wie auf \mbox{\hyperlink{lie-tg-III-de-S-550}{S.~550}} wählen wir nunmehr die unendlich kleinen Grössen: $\delta a_1 \allowbreak{}\ldots \delta a_r$ und $\delta b_1 \allowbreak{}\ldots \delta b_r$ so, dass sich aus \hyperlink{lie-tg-III-de-Kap-25-Eq-35}{(35)} ergiebt: $\delta c_k = 0$, dann bekommen wir aus \hyperlink{lie-tg-III-de-Kap-25-Eq-36}{(36)}:
\[
S_{(a + \delta a)} T_{(b + \delta b)} = U_{(c)} = S_{(a)} T_{(b)}
\]
oder:
\hypertarget{lie-tg-III-de-Kap-25-Eq-37}{}
\begin{equation}\tag{37}
S_{(a)}^{-1} S_{(a + \delta a)} \mathbin{.} T_{(b + \delta b)} T_{(b)}^{-1} = 1,
\end{equation}
wofür wir offenbar auch schreiben können:
\hypertarget{lie-tg-III-de-Kap-25-Eq-37p}{}
\begin{equation}\tag{37'}
S_{(a)}^{-1} S_{(a + \delta a)} = \left(T_{(b + \delta b)} T_{(b)}^{-1}\right)^{-1} = T_{(b - \delta b)} T_{(b)}^{-1}.
\end{equation}
Hier sind die $\delta a$ und $\delta b$ durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-38}{}
\begin{equation}\tag{38}
\sum_{1}^{r}{}^{j} \left(\frac{\partial \varphi_k}{\partial a_j} \delta a_j + \frac{\partial \varphi_k}{\partial b_j} \delta b_j\right) = 0 \range{k = 1 \ldots r}
\end{equation}
\Folio{568}{Kapitel 25}{lie-III-later}{\PrintNumber{568}{568}}gebunden, sonst aber ganz willkürlich; da überdies die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-38}{(38)} unter den gemachten Voraussetzungen sowohl nach den $\delta a$ als nach den $\delta b$ auflösbar sind, so können in $(37')$ nach Belieben entweder die $\delta a$ oder die $\delta b$ willkürlich gewählt werden.

Nach \mbox{\hyperlink{lie-tg-III-de-S-548}{S.~548}} f. stellt der Ausdruck: $S_{(a)}^{-1} S_{(a + \delta a)}$ bei fest gewählten $a$ und bei willkürlichen $\delta a$ im Allgemeinen eine Schaar von $\infty^{r-1}$ verschiedenen infinitesimalen Transformationen dar, die alle aus $r$ von einander unabhängigen unter ihnen linear ableitbar sind. Andrerseits gilt von dem Ausdrucke: $T_{(b - \delta b)} T_{(b)}^{-1}$ entsprechendes. Da nun zwischen $a_1 \ldots a_r$ und $b_1 \ldots b_r$ allein keine Relation besteht, so können wir in $(37')$ für die $a$ und die $b$ irgend zwei feste Werthsysteme von allgemeiner Lage einsetzen. Denken wir uns dann die $\delta a$ und $\delta b$, abgesehen davon, dass sie den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-38}{(38)} genügen müssen, ganz willkürlich, so stellt in $(37')$ jeder der beiden Ausdrücke: $S_{(a)}^{-1} S_{(a + \delta a)}$ und $T_{(b - \delta b)} T_{(b)}^{-1}$ eine Schaar von $\infty^{r-1}$ infinitesimalen Transformationen dar, die die eben beschriebene Beschaffenheit hat; die Gleichung $(37')$ selbst aber bedeutet einfach, dass diese beiden Schaaren von infinitesimalen Transformationen zusammenfallen. Berücksichtigen wir ferner, dass die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a + \delta a)}$ von $b_1 \ldots b_r$ gar nicht abhängt, so ergiebt sich, dass diese Schaar stets dieselbe ist, welche Werthe auch $a_1 \ldots a_r$ haben mögen. Aus demselben Grunde ist endlich auch die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen: $T_{(b - \delta b)} T_{(b)}^{-1}$ stets dieselbe, welche Werthe auch $b_1 \ldots b_r$ haben mögen.

Demnach sagt die Gleichung $(37')$ aus, dass alle die unendlich vielen Schaaren von je $\infty^{r-1}$ infinitesimalen Transformationen, die durch die Ausdrücke: $S_{(a)}^{-1} S_{(a + \delta a)}$ und: $T_{(b - \delta b)} T_{(b)}^{-1}$ dargestellt werden, mit einander identisch sind. Wir können daher alle diese Schaaren in einfacher Weise ausdrücken, wenn wir irgend eine unter ihnen auswählen, etwa wie auf \mbox{\hyperlink{lie-tg-III-de-S-553}{S.~553}}, indem wir in $T_{(b - \delta b)} T_{(b)}^{-1}$ für $b_1 \ldots b_r$ ein bestimmtes Werthsystem: $\omega_1 \allowbreak{}\ldots \omega_r$ von allgemeiner Lage einsetzen.

Wir wollen wie auf \mbox{\hyperlink{lie-tg-III-de-S-553}{S.~553}} annehmen, dass die infinitesimale Transformation: $T_{(b - \delta b)} T_{(b)}^{-1}$ für: $b_k = \omega_k$ die Form:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta b_k\, \xi_{ki}(x_1 \ldots x_n) \range{i = 1 \ldots n}
\]
erhält, wo die $r$ Ausdrücke:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\Folio{569}{Kapitel 25}{lie-III-later}{\PrintNumber{569}{569}}sicher ebensoviele von einander unabhängige infinitesimale Transformationen darstellen. Dann fällt die Schaar der $\infty^{r-1}$ infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a + \delta a)}$ für alle Werthe von $a_1 \ldots a_r$ mit der Schaar:
\hypertarget{lie-tg-III-de-Kap-25-Eq-39}{}
\begin{equation}\tag{39}
\sum_{1}^{r}{}^{k} \lambda_k X_k f
\end{equation}
zusammen und dasselbe gilt von der Schaar der $\infty^{r-1}$ infinitesimalen Transformationen: $T_{(b + \delta b)} T_{(b)}^{-1}$ für alle Werthe von $b_1 \ldots b_r$; unter $\lambda_1 \allowbreak{}\ldots \lambda_r$ verstehen wir dabei wie früher $r$ willkürliche Parameter.

Erinnern wir uns jetzt an die auf \mbox{\hyperlink{lie-tg-III-de-S-547}{S.~547}} ff. entwickelte Bedeutung der infinitesimalen Transformationen: $S_{(a)}^{-1} S_{(a + \delta a)}$ und $T_{(b + \delta b)} T_{(b)}^{-1}$, so ergiebt sich Folgendes: \textit{Führt man zuerst die Transformation $S_{(a)}$ der Schaar (1) aus und dann eine beliebige infinitesimale Transformation der Schaar (39), so erhält man stets eine zu $S_{(a)}$ unendlich benachbarte Transformation der Schaar (1) und zwar kann man in dieser Weise bei geeigneter Wahl der infinitesimalen Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-39}{(39)} jede Transformation von der Form $S_{(a + \delta a)}$ erhalten. Führt man andrerseits zuerst eine beliebige infinitesimale Transformation der Schaar (39) aus und dann die Transformation $T_{(b)}$ der Schaar (32), so erhält man stets eine zu $T_{(b)}$ unendlich benachbarte Transformation der Schaar (32) und zwar kann man in dieser Weise jede Transformation von der Form $T_{(b + \delta b)}$ erhalten, wenn man nur die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-39}{(39)} passend wählt.}

Nach \mbox{\hyperlink{lie-tg-III-de-S-552}{S.~552}} ff. kann dieses Ergebniss auch analytisch ausgedrückt werden, es kommt nämlich einfach darauf hinaus, dass in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} die $x_i'$ als Functionen der $x$ und $a$ betrachtet Differentialgleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-40}{}
\begin{equation}\tag{40}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{k = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
befriedigen, während in \hyperlink{lie-tg-III-de-Kap-25-Eq-32}{(32)} die $\mathfrak{x}$ als Functionen der $\mathfrak{x}'$ und der $b$ angesehen Differentialgleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-41}{}
\begin{equation}\tag{41}
\frac{\partial \mathfrak{x}_i}{\partial b_k} = \sum_{1}^{r}{}^{j} \vartheta_{jk}(b)\,\xi_{ji}(\mathfrak{x}) \range{k = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
erfüllen.

Es sei jetzt $a_1^0 \ldots a_r^0$ irgend ein Werthsystem von allgemeiner Lage, also eines, für das die Determinante der $\psi_{jk}(a)$, die ja sicher nicht identisch verschwindet, einen endlichen von Null verschiedenen Werth besitzt. Der Ausdruck: $S_{(a^0)}^{-1} S_{(a)}$ stellt dann eine Schaar von $\infty^r$ Transformationen dar, die nach \mbox{\hyperlink{lie-tg-III-de-Kap-25-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-III-de-S-565}{S.~565}} eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen bildet und zwar eine Gruppe,
\Folio{570}{Kapitel 25}{lie-III-later}{\PrintNumber{570}{570}}die von den $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist.

Hiermit ist bewiesen, dass die Schaar der Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} in einer gewissen Umgebung von $a_1^0 \ldots a_r^0$ mit der Schaar von Transformationen übereinstimmt, die man erhält, wenn man zuerst die Transformation $S_{(a^0)}$ und dann die allgemeine Transformation der von $X_1 f \ldots X_r f$ erzeugten $r$-gliedrigen Gruppe ausführt. In ähnlicher Weise ergiebt sich, dass die Schaar (32) jedenfalls in einer gewissen Umgebung von $b_1^0 \ldots b_r^0$ mit der Schaar von Transformationen zusammenfällt, die entsteht, wenn man zuerst die allgemeine Transformation der von $X_1 f \ldots X_r f$ erzeugten Gruppe ausführt und dann die Transformation $T_{(b^0)}$. Wir brauchen auf den Beweis hierfür nicht näher einzugehen und erwähnen nur, dass er durch Benutzung der Differentialgleichungen (41) sehr leicht zu erbringen ist, aus diesen ergiebt sich nämlich sofort, dass die $\infty^r$ Transformationen:
\[
\left(T_{(b_0)}^{-1}\right)^{-1} T_{(b)}^{-1} = \left(T_{(b)} T_{(b_0)}^{-1}\right)^{-1}
\]
eine $r$-gliedrige von $X_1 f \ldots X_r f$ erzeugte Gruppe mit paarweise inversen Transformationen bilden.

Durch das Vorstehende ist gezeigt, dass zwei Schaaren (1) und (32) von je $\infty^r$ Transformationen, die die auf \mbox{\hyperlink{lie-tg-III-de-S-567}{S.~567}} verlangte Beschaffenheit haben, eine sehr einfache Form erhalten können. Bezeichnen wir nämlich die allgemeine Transformation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-42}{}
\begin{equation}\tag{42}
x_i' = x_i + \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x) + \cdots \range{i = 1 \ldots n}
\end{equation}
der von $X_1 f \ldots X_r f$ erzeugten Gruppe mit $E_{(\lambda)}$, so kann die Schaar (1) die Form: $S_{(a^0)} E_{(\lambda)}$ und die Schaar (32) die Form: $E_{(\mu)} T_{(b^0)}$ erhalten.

Aber unsre Betrachtungen liefern noch mehr. Sind nämlich $S$ und $T$ irgend zwei beliebige Transformationen und ist $E_{(\lambda)}$ die allgemeine Transformation der von $X_1 f \ldots X_r f$ erzeugten Gruppe, so stehen die beiden Schaaren von je $\infty^r$ Transformationen, die durch die Ausdrücke: $S E_{(\lambda)}$ und $E_{(\mu)} T$ dargestellt werden, genau in der auf \mbox{\hyperlink{lie-tg-III-de-S-567}{S.~567}} verlangten Beziehung. Denn führt man zuerst die Transformation: $S E_{(\lambda)}$ aus und dann die Transformation $E_{(\mu)} T$, so erhält man die Transformation:
\[
S E_{(\lambda)} \mathbin{.} E_{(\mu)} T,
\]
die aber hängt wiederum nur von $r$ wesentlichen Parametern ab, weil ja die Transformation: $E_{(\lambda)} E_{(\mu)}$ der von $X_1 f \ldots X_r f$ erzeugten Gruppe
\Folio{571}{Kapitel 25}{lie-III-later}{\PrintNumber{571}{571}}angehört und also in der Form $E_{(\nu)}$ darstellbar ist, wo $\nu_1 \ldots \nu_r$ Functionen von $\lambda_1 \allowbreak{}\ldots \lambda_r$, $\mu_1 \ldots \mu_r$ allein sind.

Demnach gilt das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{45} \gesperrt{\textit{Sollen zwei Schaaren:}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\gesperrt{\textit{und:}}
\begin{equation}\tag{32}
\mathfrak{x}_i' = \mathfrak{f}_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; b_1 \ldots b_r) \range{i = 1 \ldots n}
\end{equation}
\gesperrt{\textit{von je $\infty^r$ Transformationen so beschaffen sein, dass man, wenn man zuerst die allgemeine Transformation der ersten und dann die allgemeine Transformation der zweiten ausführt, wieder nur eine Schaar von gerade $\infty^r$ Transformationen erhält, so ist nothwendig und hinreichend, dass es eine gewisse $r$-gliedrige Gruppe mit paarweise inversen Transformationen giebt, die von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist und die zu den beiden Schaaren (1) und (32) in der folgenden Beziehung steht: Bedeutet $S$ eine beliebige aber allgemein gelegene Transformation der Schaar (1), $T$ eine beliebige aber allgemein gelegene Transformation der Schaar (32), versteht man endlich unter $E_{(\lambda)}$ die allgemeine Transformation der bewussten $r$-gliedrigen Gruppe, so ist die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} in der Form: $S E_{(\lambda)}$ und die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-32}{(32)} in der Form: $E_{(\lambda)} T$ darstellbar.}}

Wir wollen jetzt insbesondre annehmen, dass die Schaar (32) mit mit der Schaar (1) zusammenfällt.
Aus unserm \mbox{\hyperlink{lie-tg-III-de-Thm-45}{Theoreme~45}} ergiebt sich dann, dass die Schaar (1) sowohl in der Form: $S E_{(\lambda)}$ als in der Form: $E_{(\lambda)} S$ darstellbar ist, unter $S$ eine beliebige aber allgemein gelegene Transformation der Schaar (1) verstanden. Es muss daher bei beliebig gewählten $\lambda_1 \allowbreak{}\ldots \lambda_r$ stets möglich sein, die $r$ Parameter $\mu_1 \ldots \mu_r$ so zu bestimmen, dass die Gleichung:
\[
E_{(\lambda)} S = S E_{(\mu)}
\]
erfüllt ist. Diese Gleichung aber lässt sich in der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-43}{}
\begin{equation}\tag{43}
S^{-1} E_{(\lambda)} S = E_{(\mu)}
\end{equation}
schreiben und zeigt, dass die $r$-gliedrige Gruppe $E_{(\lambda)}$ bei der Transformation $S$ invariant bleibt.

Ist nun umgekehrt $E_{(\lambda)}$ eine beliebige $r$-gliedrige Gruppe, die von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist, und $S$ eine beliebige Transformation, bei der die Gruppe
\Folio{572}{Kapitel 25}{lie-III-later}{\PrintNumber{572}{572}}$E_{(\lambda)}$ invariant bleibt, so besteht eine Gleichung von der Form (43), in der $\mu_1 \ldots \mu_r$ gewisse Functionen von $\lambda_1 \allowbreak{}\ldots \lambda_r$ sind. Demnach wird:
\begin{align*}
S E_{(\lambda)} S E_{(\nu)} &= S^2 \mathbin{.} S^{-1} E_{(\lambda)} S \mathbin{.} E_{(\nu)} \\
&= S^2 \mathbin{.} E_{(\mu)} E_{(\nu)} \\
&= S^2 \mathbin{.} E_{(\varrho)},
\end{align*}
wo die $r$ Parameter $\varrho_1 \allowbreak{}\ldots \varrho_r$ gewisse Functionen von $\mu_1 \ldots \mu_r$ und $\nu_1 \ldots \nu_r$ sind. Demnach hat die Schaar der $\infty^r$ Transformationen: $S E_{(\lambda)}$ die Eigenschaft, dass die Schaar: $S E_{(\lambda)} \mathbin{.} S E_{(\nu)}$, die formell $2r$ Parameter enthält, wiederum nur aus $\infty^r$ verschiedenen Transformationen besteht.

Damit sind wir zu dem Theoreme gelangt:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{46} \gesperrt{\textit{Soll eine Schaar:}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \, \ldotp\;\ldotp \, n}
\end{equation}
\gesperrt{\textit{von $\infty^r$ Transformationen so beschaffen sein, dass die allgemeinste Transformation, die man durch Nacheinanderausführung zweier beliebiger Transformationen der Schaar erhält, nur von $r$ wesentlichen Parametern abhängt, so ist nothwendig und hinreichend, dass es eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen giebt, die von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist und die zu der Schaar (1) in der folgenden Beziehung steht: Ist $S$ eine beliebige aber allgemein gelegene Transformation der Schaar (1) und ist $E_{(\lambda)}$ die allgemeine Transformation der bewussten $r$-gliedrigen Gruppe, so ist die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} in der Form: $S E_{(\lambda)}$ darstellbar und ausserdem bleibt die Gruppe der $\infty^r$ Transformationen $E_{(\lambda)}$ bei der Transformation $S$ invariant.}}

Das eben abgeleitete Theorem führt zur Beantwortung einer sehr allgemeinen Frage, nämlich der Frage nach den Bedingungen, unter denen eine Schaar:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
von $\infty^r$ Transformationen die Eigenschaft besitzt, dass je $m$ Transformationen der Schaar nach einander ausgeführt stets wieder eine der Schaar angehörige Transformation liefern, während je $2$, oder je $3, \ldots$ oder je $m - 1$ Transformationen der Schaar, nach einander ausgeführt, niemals eine der Schaar angehörige Transformation ergeben.

Soll die Schaar (1) die angegebene Eigenschaft besitzen, so muss sie jedenfalls so beschaffen sein, dass die allgemeinste Transformation,
\Folio{573}{Kapitel 25}{lie-III-later}{\PrintNumber{573}{573}}die man durch Nacheinanderausführung je zweier Transformationen der Schaar erhält, nur von $r$ wesentlichen Parametern abhängt; denn hinge diese Transformation von $r + 1$ oder noch mehr wesentlichen Parametern ab, so hinge auch die allgemeinste Transformation, die man durch Nacheinanderausführung von je $m$ Transformationen der Schaar (1) erhielte, mindestens von $r + 1$ wesentlichen Parametern ab und könnte daher der Schaar (1) nicht angehören. Demnach fällt die Schaar (1) unter das \mbox{\hyperlink{lie-tg-III-de-Thm-46}{Theorem~46}}, das heisst, sie hat die Form: $S E_{(\lambda)}$, wo $S$ und $E_{(\lambda)}$ die in dem Theoreme angegebene Bedeutung haben, wo also insbesondere eine Relation von der Form:
\[
S^{-1} E_{(\lambda)} S = E_{(\mu)}
\]
besteht.

Führen wir zwei beliebige Transformationen: $S E_{(\lambda)}$ und $S E_{(\nu)}$ der Schaar (1) nach einander aus, so erhalten wir die Transformation: $S E_{(\lambda)} \mathbin{.} S E_{(\nu)}$, die nach \mbox{\hyperlink{lie-tg-III-de-S-572}{S.~572}} die Form: $S^2 E_{(\varrho)}$ bekommen kann. Führen wir daher $k$ beliebige Transformationen der Schaar (1) nach einander aus, so bekommen wir eine Transformation, die sich auf die Form:
\[
S^k E_{(\sigma)}
\]
bringen lässt. Nun aber soll diese Transformation für $k = m$ stets wieder der Schaar (1) angehören, während sie der Schaar (1) nicht angehören darf, wenn $k$ einen der Werthe: $2, 3, \ldots, m - 1$ besitzt. Demnach muss für $k = m$ eine Gleichung von der Form:
\[
S^k E_{(\sigma)} = S E_{(\tau)}
\]
oder, was auf dasselbe hinauskommt, eine Gleichung von der Form:
\[
S^{k-1} = E_{(\tau)} E_{(\sigma)}^{-1} = E_{(\pi)}
\]
bestehen, während für $k = 2,\allowbreak{} 3,\allowbreak{} \ldots,\allowbreak{} m - 1$ keine Gleichung von dieser Form bestehen darf. Mit andern Worten: die Transformation $S$ muss ausser der in \mbox{\hyperlink{lie-tg-III-de-Thm-46}{Theorem~46}} angegebenen Eigenschaft auch noch die besitzen, dass $S^{m-1}$ der $r$-gliedrigen Gruppe $E_{(\lambda)}$ angehört, während von den Transformationen: $S,\allowbreak{} S^2 \allowbreak{}\ldots S^{m-2}$ keine in dieser Gruppe enthalten ist.

Die eben gefundene Bedingung für die Transformation $S$ ist nothwendig, damit unsre Schaar (1) die auf \mbox{\hyperlink{lie-tg-III-de-S-572}{S.~572}} verlangte Eigenschaft besitzt, sie ist aber offenbar auch hinreichend, es ergiebt sich also das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{47} \gesperrt{\textit{Soll eine Schaar}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\gesperrt{\textit{von $\infty^r$ Transformationen so beschaffen sein, dass je $m$ Transformationen der Schaar nach einander ausgeführt stets wieder eine der Schaar angehörige Transformation liefern, während}}
\Folio{574}{Kapitel 25}{lie-III-later}{\PrintNumber{574}{574}}\gesperrt{\textit{man keine der Schaar (1) angehörige Transformation erhält, wenn man je $2$, oder je $3, \ldots$ oder je $m - 1$ Transformationen der Schaar nach einander ausführt, so ist nothwendig und hinreichend, dass es eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen giebt, die von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist und die zu der Schaar (1) in der folgenden Beziehung steht: Ist $S$ eine beliebige aber allgemein gelegene Transformation der Schaar (1) und ist $E_{(\lambda)}$ die allgemeine Transformation der bewussten $r$-gliedrigen Gruppe, so ist erstens die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} in der Form: $S E_{(\lambda)}$ darstellbar, zweitens lässt die Transformation $S$ die $r$-gliedrige Gruppe $E_{(\lambda)}$ invariant und drittens gehört die Transformation $S^{m-1}$ der Gruppe $E_{(\lambda)}$ an, während dies bei den Transformationen: $S^2,\allowbreak{} S^3,\allowbreak{} \allowbreak{}\ldots S^{m-1}$ nicht der Fall ist}}\EDNote{fn94}{574}{*)}{Herr Dr. \gesperrt{Waelsch}, der im Winterhalbjahr 1892---93 an \gesperrt{Lies} gruppentheoretischen Vorlesungen theilnahm, stellte für $m > 2$ die Frage, die in dem \mbox{\hyperlink{lie-tg-III-de-Thm-47}{Theoreme~47}} ihre allgemeine Erledigung gefunden hat. Die übrigen in diesem Kapitel entwickelten Betrachtungen rühren dagegen aus viel älterer Zeit her.}.

Wählt man $m = 2$, so liefert dieses Theorem offenbar die nothwendigen und hinreichenden Bedingungen dafür, dass die Schaar (1) eine $r$-gliedrige Gruppe bildet. Es ergiebt sich in diesem Falle, dass die Transformation $S$ und demnach überhaupt jede Transformation der Schaar (1) in der von $X_1 f \ldots X_r f$ erzeugten Gruppe enthalten ist. Mit andern Worten: \textit{Wenn eine Schaar (1) von $\infty^r$ verschiedenen Transformationen eine Gruppe bildet, so gehören alle ihre Transformationen einer gewissen $r$-gliedrigen Gruppe an, die von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist und aus paarweise zu einander inversen Transformationen besteht.}

Schon im ersten Abschnitt, auf S. 163, stellten wir einen Satz auf, der mit dem eben gefundenen fast identisch ist, wenn er auch in der Fassung von ihm abweicht. Der Unterschied zwischen den damaligen Betrachtungen und den jetzigen besteht darin, dass wir jetzt mit dem allgemeinen Begriffe: \textit{Schaar von Transformationen} operiren und nicht wie damals darauf Rücksicht nehmen, dass in den Gleichungen:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
einer Schaar von $\infty^r$ Transformationen durch Einführung neuer Parameter $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ an Stelle der $a$ gewisse Transformationen verloren
\Folio{575}{Kapitel 25}{lie-III-later}{\PrintNumber{575}{575}}gehen können. Wird nämlich der Uebergang von den $a$ zu den $\bar{a}$ durch Gleichungen von der Form:
\[
a_k = \Pi_k(\bar{a}_1 \ldots \bar{a}_r) \range{k = 1 \ldots r}
\]
bestimmt, so ist es denkbar, dass $a_1 \ldots a_r$ stets innerhalb gewisser natürlicher Gränzen bleiben, welche Werthe auch $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ annehmen mögen.

Das \mbox{\hyperlink{lie-tg-III-de-Thm-46}{Theorem~46}} führt insbesondere in sehr einfacher Weise zu dem grössten Theile der Ergebnisse des Kapitels~18 von Abschnitt I. Wir begnügen uns jedoch mit einigen Andeutungen.

Sollen $m$ verschiedene Schaaren:
\hypertarget{lie-tg-III-de-Kap-25-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{array}{@{}cl@{}}
x_i' = f_i^{(k)}(x_1 \ldots x_n;\; a_1 \ldots a_r) & \range{i = 1 \ldots n} \\
{\scriptstyle (k = 1 \ldots m)} &
\end{array}
\right.
\end{equation}
von je $\infty^r$ Transformationen zusammengenommen eine Gruppe bilden, so muss jede einzelne dieser Schaaren die in \mbox{\hyperlink{lie-tg-III-de-Thm-46}{Theorem~46}} angegebenen Eigenschaften besitzen, die $m$ Schaaren müssen daher in der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-45}{}
\begin{equation}\tag{45}
S_k E_{(\lambda)} \range{k = 1 \ldots m}
\end{equation}
darstellbar sein, wo $E_{(\lambda)}$ die allgemeine Transformation einer gewissen Gruppe bedeutet, die von $r$ unabhängigen infinitesimalen Transformationen erzeugt ist, während $S_1 \ldots S_m$ ganz bestimmte Transformationen sind, die alle diese $r$-gliedrige Gruppe invariant lassen. Das genügt aber noch nicht, es muss nämlich ausserdem noch jede der $m^2$ Transformationen: $S_i S_k$ einer der Schaaren (45) angehören, oder was auf dasselbe hinauskommt, es muss zu jeder der Transformationen $S_i S_k$ ein solches $S_j$ ($j = 1 \ldots m$) angebbar sein, dass die Transformation: $S_i S_k S_j^{-1}$ der $r$-gliedrigen Gruppe der $E_{(\lambda)}$ angehört. Stets dann aber auch nur dann, wenn diese Bedingungen erfüllt sind, bilden die $m$ Schaaren (44) zusammen eine Gruppe. Dies ist im Wesentlichen der Inhalt des Theor. 59, S.~321 von Abschn. I, nur sind wir jetzt noch etwas weiter gegangen als damals, wir haben nämlich nicht vorausgesetzt, dass die Transformationen der Gruppe (44) paarweise zu einander invers sind.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{111}

Wir wenden uns jetzt zur Besprechung des zweiten Fundamentalsatzes.

Bei der Ableitung des ersten Fundamentalsatzes stiessen wir bereits auf $r$-gliedrige Gruppen, die von infinitesimalen Transformationen erzeugt sind; wir fanden sogar, dass die Untersuchung jeder $r$-gliedrigen Gruppe im Wesentlichen darauf hinauskommt, eine $r$-\Folio{576}{Kapitel 25}{lie-III-later}{\PrintNumber{576}{576}}gliedrige von $r$ unabhängigen infinitesimalen Transformationen erzeugte Gruppe zu untersuchen. Demnach ist es naturgemäss, jetzt nach den Bedingungen zu fragen, die nothwendig und hinreichend sind, damit $r$ unabhängige infinitesimale Transformationen eine $r$-gliedrige Gruppe erzeugen. Diese Bedingungen bilden den Inhalt des zweiten Fundamentalsatzes.

Zu den nothwendigen Bedingungen kann man auf verschiedenen Wegen gelangen. Der nächstliegende unter diesen dürfte der sein, den Lie bei seinen allerersten Untersuchungen über vollständige Systeme und über Gruppen eingeschlagen hat. Wir wollen daher die Gedanken, von denen Lie damals geleitet worden ist, kurz wiedergeben.

Enthält eine endliche oder unendliche continuirliche Gruppe, deren Transformationen paarweise invers sind, die beiden infinitesimalen Transformationen: $X f$ und $Y f$, oder ausführlich geschrieben:
\hypertarget{lie-tg-III-de-Kap-25-Eq-46}{}
\begin{equation}\tag{46}
x_i' = x_i + \xi_i(x_1 \ldots x_n)\,\delta t \range{i = 1 \ldots n}
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-25-Eq-47}{}
\begin{equation}\tag{47}
x_i' = x_i + \eta_i(x_1 \ldots x_n)\,\delta\tau \range{i = 1 \ldots n},
\end{equation}
so enthält sie auch die infinitesimale Transformation, die durch Nacheinanderausführung dieser beiden entsteht. Bei der Ausrechnung findet man, dass diese infinitesimale Transformation die Form hat:
\[
x_i'' = x_i + \xi_i(x)\,\delta t + \eta_i(x)\,\delta\tau \range{i = 1 \ldots n}.
\]
Da nun das Verhältniss der beiden unendlich kleinen Grössen $\delta t$ und $\delta\tau$ jeden beliebigen Werth annehmen kann, so lässt sich dieses Ergebniss auch so fassen:

\textit{Enthält eine endliche oder unendliche continuirliche Gruppe mit paarweise inversen Transformationen die beiden infinitesimalen Transformationen $X f$ und $Y f$, so enthält sie auch jede aus ihnen linear ableitbare infinitesimale Transformation: $a X f + b Y f$.}

Mit den beiden infinitesimalen Transformationen $X f$ und $Y f$ enthält aber die Gruppe zugleich die von ihnen erzeugten eingliedrigen Gruppen, sie enthält also, wenn man nicht blos die unendlich kleinen Grössen erster, sondern auch die von zweiter Ordnung mitnimmt, die beiden Transformationen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-46p}{}
\begin{equation}\tag{46'}
x_i' = x_i + \xi_i(x)\,\delta t + X\xi_i\,\frac{\delta t^2}{1 \mathbin{.} 2} \range{i = 1 \ldots n}
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-25-Eq-47p}{}
\begin{equation}\tag{47'}
x_i' = x_i + \eta_i(x)\,\delta\tau + Y\eta_i\,\frac{\delta\tau^2}{1 \mathbin{.} 2} \range{i = 1 \ldots n},
\end{equation}
\Folio{577}{Kapitel 25}{lie-III-later}{\PrintNumber{577}{577}}die wir kurz $S$ und $T$ nennen wollen. Dann aber enthält sie auch noch die Transformation $S T$, die offenbar bis auf unendlich kleine Grössen zweiter Ordnung genau die Form hat:
\hypertarget{lie-tg-III-de-Kap-25-Eq-48}{}
\begin{equation}\tag{48}
\left\{
\begin{aligned}
x_i' = x_i &+ \xi_i(x)\,\delta t + \eta_i(x)\,\delta\tau + {} \\
&+ X\xi_i\,\frac{\delta t^2}{1 \mathbin{.} 2} + X\eta_i\,\delta t\,\delta\tau + Y\eta_i\,\frac{\delta\tau^2}{1 \mathbin{.} 2}
\end{aligned}
\right.
\end{equation}
und ebenso die Transformation: $T S$, die durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-49}{}
\begin{equation}\tag{49}
\left\{
\begin{aligned}
\bar{x}_i = x_i &+ \eta_i(x)\,\delta\tau + \xi_i(x)\,\delta t + {} \\
&+ Y\eta_i\,\frac{\delta\tau^2}{1 \mathbin{.} 2} + Y\xi_i\,\delta\tau\,\delta t + X\xi_i\,\frac{\delta t^2}{1 \mathbin{.} 2}
\end{aligned}
\right.
\end{equation}
dargestellt wird.

Durch Vergleichung von \hyperlink{lie-tg-III-de-Kap-25-Eq-48}{(48)} und (49) ergiebt sich sofort die einfache Relation:
\hypertarget{lie-tg-III-de-Kap-25-Eq-50}{}
\begin{equation}\tag{50}
x_i' - \bar{x}_i = (X\eta_i - Y\xi_i)\,\delta t\,\delta\tau \range{i = 1 \ldots n},
\end{equation}
die nach verschiedenen Richtungen hin beachtenswerth ist. Erstens zeigt sie nämlich, dass die beiden Transformationen $S$ und $T$ bei Vernachlässigung aller unendlich kleinen Grössen dritter und höherer Ordnung stets dann aber auch nur dann vertauschbar sind, wenn die $n$ Gleichungen: $X\eta_i - Y\xi_i = 0$ identisch bestehen, wenn also der Ausdruck: $(X Y)$ verschwindet. Auf diese Weise gelangt man also ohne Weiteres zu dem Kriterium für die Vertauschbarkeit der beiden infinitesimalen Transformationen: $X f$ und $Y f$ (s. Abschn. I, S. 259). Zweitens aber zeigt die Gleichung \hyperlink{lie-tg-III-de-Kap-25-Eq-50}{(50)}, dass unsre Gruppe mit $X f$ und $Y f$ zugleich stets auch noch eine gewisse dritte infinitesimale Transformation enthält.

In der That, der Punkt $x_i'$ ist aus dem Punkte $x_i$ durch die Transformation $S T$ entstanden und der Punkt $\bar{x}_i$ aus $x_i$ durch die Transformation: $T S$; als Gruppe mit paarweise inversen Transformationen muss nun unsre Gruppe auch die Transformation: $(T S)^{-1} = S^{-1} T^{-1}$ enthalten, die den Punkt $\bar{x}_i$ in den Punkt $x_i$ überführt, und demnach auch die Transformation: $S^{-1} T^{-1} S T$, die dem Punkte $\bar{x}_i$ die neue Lage $x_i'$ ertheilt. Diese Transformation: $S^{-1} T^{-1} S T$ wird aber, wie aus \hyperlink{lie-tg-III-de-Kap-25-Eq-50}{(50)} unmittelbar hervorgeht, bei Vernachlässigung aller unendlich kleinen Grössen dritter und höherer Ordnung durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-51}{}
\begin{equation}\tag{51}
x_i' = x_i + (X\eta_i - Y\xi_i)\,\delta t\,\delta\tau \range{i = 1 \ldots n}
\end{equation}
dargestellt, sie ist demnach nichts andres als die infinitesimale Transformation mit dem Symbole: $(X Y)$. Also:

\textit{Enthält eine endliche oder unendliche continuirliche Gruppe mit paarweise inversen Transformationen die beiden infinitesimalen \Folio{578}{Kapitel 25}{lie-III-later}{\PrintNumber{578}{578}}Transformationen: $X f$ und $Y f$, so enthält sie stets auch die infinitesimale Transformation: $(X Y)$.}

Beschränken wir uns nun auf endliche continuirliche Gruppen und nehmen wir an, dass alle infinitesimalen Transformationen einer solchen Gruppe aus den $r$ von einander unabhängigen: $X_1 f \ldots X_r f$ linear ableitbar sind, so ergiebt sich, dass auch alle infinitesimalen Transformationen: $(X_i X_k)$ aus $X_1 f \ldots X_r f$ linear ableitbar sind; das heisst, es müssen Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-52}{}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
bestehen, wo die $c_{iks}$ Constanten sind.

Das Bestehen der Relationen \hyperlink{lie-tg-III-de-Kap-25-Eq-52}{(52)} ist demnach jedenfalls nothwendig, wenn es eine endliche continuirliche Gruppe geben soll, der die infinitesimalen Transformationen: $X_1 f \ldots X_r f$ angehören und deren infinitesimale Transformationen sämmtlich aus $X_1 f \ldots X_r f$ linear ableitbar sind.

In dieser oder doch in ganz ähnlicher Weise ist Lie seinerzeit auf die Relationen \hyperlink{lie-tg-III-de-Kap-25-Eq-52}{(52)} geführt worden\EDNote{fn95}{578}{*)}{Vgl. den Schluss von \gesperrt{Lies} erster Abhandlung über unendliche continuirliche Gruppen, Ges. d. W. zu Kristiania 1883.}. Freilich können die eben angestellten Betrachtungen nicht eigentlich als ausgeführte Beweise gelten, sie müssten vielmehr noch nach verschiedenen Richtungen hin vervollständigt werden, um als solche gelten zu können; sie sind aber jedenfalls der naturgemässe Weg, um zu den Relationen \hyperlink{lie-tg-III-de-Kap-25-Eq-52}{(52)} zu gelangen, und führen mit Nothwendigkeit darauf, dass man die Tragweite dieser Relationen näher untersucht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{112}

Will man infinitesimale Betrachtungen vermeiden, so geht man am Besten von den grundlegenden Differentialgleichungen aus.

Wir wissen, dass jede Schaar:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
von $\infty^r$ Transformationen, die eine Gruppe bildet, Differentialgleichungen von der Form:
\begin{equation}\tag{15}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
befriedigt, wo die Determinante der $\psi_{jk}(a)$ nicht identisch verschwindet und wo die $r$ infinitesimalen Transformationen:
\Folio{579}{Kapitel 25}{lie-III-later}{\PrintNumber{579}{579}}\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
von einander unabhängig sind. Wir wissen ferner, dass unter diesen Voraussetzungen die $r$ infinitesimalen Transformationen: $X_1 f \ldots X_r f$ eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen erzeugen, die zu der Gruppe (1) in sehr naher Beziehung steht und sogar unter Umständen mit ihr zusammenfällt.

Es ist daher ganz naturgemäss zu fragen, welchen Bedingungen die infinitesimalen Transformationen: $X_1 f \ldots X_r f$ genügen. Der zunächst sich darbietende Weg, um zur Beantwortung dieser Frage zu gelangen, ist der, dass man die Integrabilitätsbedingungen der Differentialgleichungen (15) bildet\EDNote{fn96}{579}{*)}{Lie hat diesen Weg bereits 1879 in Bd.~16 der Math.~Ann. eingeschlagen (auf S.~461 f.).}. Wir wollen jetzt diese Integrabilitätsbedingungen aufstellen, machen aber vorher noch darauf aufmerksam, dass sie selbstverständlich davon unabhängig sind, dass die Schaar (1) eine Gruppe bildet; sie bleiben dieselben, auch wenn die Schaar (1), die den Differentialgleichungen (15) genügt, keine Gruppe bildet. Deshalb werden wir vorläufig ganz von der Forderung absehen, dass die Schaar (1) eine Gruppe bilden soll.

Wir können zunächst die $n \mathbin{.} r$ Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} durch blos $r$ Gleichungen ersetzen. Ist nämlich $f(x_1' \allowbreak{}\ldots x_n') = f'$ eine beliebige Function von $x_1' \ldots x_n'$ allein und setzen wir entsprechend unsern sonstigen Bezeichnungen:
\[
\sum_{1}^{n}{}^{i} \xi_{ki}(x_1' \ldots x_n') \frac{\partial f'}{\partial x_i'} = X_k' f',
\]
so ergeben sich aus \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} offenbar die $n$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-53}{}
\begin{equation}\tag{53}
\frac{\partial f'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j' f' \range{k = 1 \ldots r},
\end{equation}
die ihrerseits, so lange $f'$ eine unbestimmte Function seiner Argumente ist, die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} vollständig ersetzen.

Die Integrabilitätsbedingungen der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-53}{(53)} haben nun die Form:
\[
\frac{\partial}{\partial a_\tau} \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j' f' = \frac{\partial}{\partial a_k} \sum_{1}^{r}{}^{j} \psi_{j\tau}(a) X_j' f'.
\]
Führen wir die Differentiationen aus und berücksichtigen wir, dass die
\Folio{580}{Kapitel 25}{lie-III-later}{\PrintNumber{580}{580}}Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-53}{(53)} für jede Function $f'$ gültig sind, also auch dann, wenn man $X_\tau' f'$ an Stelle von $f'$ einsetzt, so erhalten wir:
\begin{align*}
\sum_{j}^{1 \ldots r} \left\{\frac{\partial \psi_{jk}(a)}{\partial a_\tau} - \frac{\partial \psi_{j\tau}(a)}{\partial a_k}\right\} X_j' f' &= \sum_{j\pi}^{1 \ldots r} \left\{\psi_{j\tau} \psi_{\pi k} X_\pi' X_j' f' - \psi_{jk} \psi_{\pi\tau} X_\pi' X_j' f'\right\} \\
&= \sum_{j\pi}^{1 \ldots r} \psi_{j\tau} \psi_{\pi k} (X_\pi' X_j' f' - X_j' X_\pi' f').
\end{align*}
Auf der rechten Seite kommt hier der Ausdruck: $X_\pi' X_j' f' - X_j' X_\pi' f'$ zweimal vor, einmal multiplicirt mit: $\psi_{j\tau} \psi_{\pi k}$, das andre Mal mit dem Factor: $-\psi_{\pi\tau} \psi_{jk}$, folglich können wir die letzte Gleichung auch so schreiben:
\hypertarget{lie-tg-III-de-Kap-25-Eq-54}{}
\begin{equation}\tag{54}
\left\{\begin{gathered}
\sum_{1}^{r-1}{}^{j} \sum_{j+1}^{r}{}^{\pi} (\psi_{j\tau} \psi_{\pi k} - \psi_{\pi\tau} \psi_{jk})(X_\pi' X_j' f' - X_j' X_\pi' f') = \\
= \sum_{1}^{r}{}^{j} \left\{\frac{\partial \psi_{jk}}{\partial a_\tau} - \frac{\partial \psi_{j\tau}}{\partial a_k}\right\} X_j' f'.
\end{gathered}\right.
\end{equation}
Da überdies die Determinante der $r^2$ Functionen $\psi_{jk}$ nicht verschwindet und mithin auch die Determinante der Ausdrücke: $\psi_{j\tau} \psi_{\pi k} - \psi_{\pi\tau} \psi_{jk}$ einen von Null verschiedenen Werth hat, so können wir die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-54}{(54)} auflösen und bekommen:
\[
X_\pi' X_j' f' - X_j' X_\pi' f' = \sum_{1}^{r}{}^{s} \chi_{\pi js}(a_1 \ldots a_r) X_s' f'.
\]
Da zwischen den $x'$ und den $a$ allein keine Relation besteht, müssen diese Gleichungen für alle Werthe der $x'$ und der $a$ identisch erfüllt sein, ihre rechten Seiten müssen also ebenso wie die linken Functionen von $x_1' \ldots x_n'$ allein sein; das aber ist wegen der Unabhängigkeit der infinitesimalen Transformationen: $X_1' f' \allowbreak{}\ldots X_r' f'$ nur dann möglich, wenn die $\chi_{\pi js}$ blose Constanten sind. Lassen wir schliesslich die Striche weg und bedenken wir, dass: $X_\pi X_j f - X_j X_\pi f = (X_\pi X_j)$ ist, so gelangen wir wieder zu den oben auf anderm Wege gefundenen Relationen:
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r},
\end{equation}
in denen die $c_{iks}$ numerische Constanten bedeuten.

\textit{Befriedigt also eine Schaar (1) vvn $\infty^r$ Transformationen Differentialgleichungen von der Form (15), so stehen die $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ paarweise in Beziehungen von der Form (52).}

Es ist das ein Theil von dem Inhalte des Theorems~21 auf S.~149
\Folio{581}{Kapitel 25}{lie-III-later}{\PrintNumber{581}{581}}von Abschn.~I. Zu dem übrigen Inhalte dieses Theorems führt die hier befolgte Methode nicht direct, sie liefert aber dafür noch gewisse bemerkenswerthe Beziehungen zwischen den $\psi_{jk}$. In der That, wenn man in den ersten Gleichungen auf \mbox{\hyperlink{lie-tg-III-de-S-580}{S.~580}} für: $X_\pi' X_j' f' - X_j' X_\pi' f'$ seinen Werth: $\Sigma c_{\pi js} X_s' f'$ einsetzt und wenn man ausserdem beachtet, dass $X_1' f' \allowbreak{}\ldots X_r' f'$ unabhängige infinitesimale Transformationen sind, so erhält man die Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-55}{}
\begin{equation}\tag{55}
\left\{\begin{gathered}
\frac{\partial \psi_{sk}}{\partial a_\tau} - \frac{\partial \psi_{s\tau}}{\partial a_k} = \sum_{j\pi}^{1 \ldots r} c_{\pi js} \psi_{\pi k} \psi_{j\tau} \\
\range{s, k, \tau = 1 \ldots r},
\end{gathered}\right.
\end{equation}
die natürlich von den $\psi_{jk}$ identisch befriedigt werden müssen\EDNote{fn97}{581}{*)}{Die Differentialgleichungen (55) hat \gesperrt{Lie} 1879 nicht mit aufgestellt, sie gehen aber unmittelbar aus den Relationen hervor, die er damals in Bd.~16 der Math.~Ann. abgeleitet hat. Veröffentlicht hat sie zuerst \gesperrt{Maurer}, Ber. d. Münchner Akad.~1888, S.~117.}.

Besonders elegant ist die Methode, die wir in Abschnitt~I auf S.~146---149 benutzt haben, um zu den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-52}{(52)} zu gelangen, vor der eben entwickelten hat sie überdies den Vorzug, dass sie sich nicht auf die Integrationstheorie der Systeme von Differentialgleichungen von der Form (15) stützt, sondern auf die einfachere Theorie der vollständigen Systeme. Wir wollen wenigstens ihren Gedankengang noch einmal zusammenfassen.

Zunächst wird das System \hyperlink{lie-tg-III-de-Kap-25-Eq-15}{(15)} durch das äquivalente System:
\begin{equation}\tag{16}
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(a) \frac{\partial x_i'}{\partial a_j} \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
ersetzt. Denkt man sich ferner die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-1}{(1)} nach den $x$ aufgelöst: $x_i = F_i(x', a)$, so ergiebt sich aus \hyperlink{lie-tg-III-de-Kap-25-Eq-16}{(16)} unmittelbar, dass $F_1 \ldots F_n$ als Functionen der $x'$ und der $a$ betrachtet gemeinsame Lösungen der $r$ linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-56}{}
\begin{equation}\tag{56}
X_k' F + A_k F = 0 \range{k = 1 \ldots r}
\end{equation}
sind, wo $X_k' F$ die auf \mbox{\hyperlink{lie-tg-III-de-S-557}{S.~557}} angegebene Bedeutung hat, während:
\[
A_k F = \sum_{1}^{r}{}^{j} \alpha_{kj}(a_1 \ldots a_r) \frac{\partial F}{\partial a_j} \range{k = 1 \ldots r}
\]
ist. Da die Determinante der $\alpha_{kj}$ nicht verschwindet, so sind die $r$ Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-56}{(56)} von einander unabhängig, da sie überdies gerade $n + r$ unabhängige Veränderliche enthalten und gerade $n$ unabhängige \Folio{582}{Kapitel 25}{lie-III-later}{\PrintNumber{582}{582}}Lösungen gemein haben, so bilden sie ein $r$-gliedriges vollständiges System. Drückt man diese Eigenschaft der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-56}{(56)} analytisch aus, so findet man leicht (s.~Abschn.~I, S.~148 f.), dass nicht blos Relationen von der Form:
\[
X_k' X_j' F - X_j' X_k' F = \sum_{1}^{r}{}^{s} c_{kjs} X_s' F
\]
bestehen, sondern auch solche von der Form:
\[
A_k A_j F - A_j A_k F = \sum_{1}^{r}{}^{s} c_{kjs} A_s F,
\]
wo die $c_{kjs}$ beide Male dieselben Constanten sind.

\textit{Befriedigt also eine Schaar (1) von $\infty^r$ Transformationen Differentialgleichungen von der Form (15) oder, was auf dasselbe hinauskommt, solche von der Form (16), so stehen die $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ paarweise in Beziehungen von der Form (52) und gleichzeitig stehen die $r$ unabhängigen infinitesimalen Transformationen:}
\[
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(a_1 \ldots a_r) \frac{\partial f}{\partial a_j} \range{k = 1 \ldots r}
\]
\textit{paarweise in Beziehungen von der Form:}
\[
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r},
\]
\textit{wo die $c_{iks}$ dieselben Constanten sind wie in \hyperlink{lie-tg-III-de-Kap-25-Eq-52}{(52)}.}

Die bisherigen Entwicklungen galten für jede Schaar (1) von $\infty^r$ Transformationen, die Differentialgleichungen von der Form (15) erfüllt. Nehmen wir nun insbesondere an, dass die Schaar (1) eine Gruppe bildet und fügen wir noch die Voraussetzung hinzu, dass die Transformationen dieser Gruppe paarweise zu einander invers sind. Nach \mbox{\hyperlink{lie-tg-III-de-S-566}{S.~566}} ist dann sicher, dass unsre Gruppe von den infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist. Andrerseits folgt aber aus den eben durchgeführten Betrachtungen, dass diese infinitesimalen Transformationen in den Beziehungen (52) stehen, also gelangen wir zu dem wichtigen Ergebnisse:

\textit{Jede $r$-gliedrige Gruppe (1) mit paarweise inversen Transformationen enthält $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$, die paarweise in Beziehungen von der Form:}
\Folio{583}{Kapitel 25}{lie-III-later}{\PrintNumber{583}{583}}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{stehen; sie ist von diesen infinitesimalen Transformationen erzeugt, das heisst, sie besteht aus den endlichen Transformationen der $\infty^{r-1}$ eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen: $\lambda_1 X_1 f + \cdots + \lambda_r X_r f$ erzeugt werden.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{113}

Wir könnten jetzt direct zum Beweise der Umkehrung des eben gefundenen Satzes übergehen und also zeigen, dass $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$, die in Beziehungen von der Form (52) stehen, immer in dem angegebenen Sinne eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen erzeugen. Wir wollen uns aber auf einen etwas allgemeineren Standpunkt stellen. Wir wollen uns nämlich in den $n$ Veränderlichen $x_1 \ldots x_n$ irgend $r$ unabhängige infinitesiniale Transformationen: $X_1 f \ldots X_r f$ vorgelegt denken und wollen feststellen, unter welchen Bedingungen es eine $r$-gliedrige continuirliche Gruppe giebt, der diese infinitesimalen Transformationen und die von ihnen erzeugten eingliedrigen Gruppen angehören.

Soll es eine $r$-gliedrige continuirliche Gruppe $G_r$ geben, der die $r$ eingliedrigen Gruppen:
\begin{gather*}
x_i' = x_i + \lambda_k \xi_{ki}(x) + \frac{{\lambda_k}^2}{1 \mathbin{.} 2} X_k \xi_{ki} + \cdots \range{i = 1 \ldots n} \\
\range{k = 1 \ldots r}
\end{gather*}
angehören, so muss diese Gruppe auch die Transformation enthalten, die sich ergiebt, wenn man zuerst die allgemeine Transformation der eingliedrigen Gruppe $X_1 f$, dann die allgemeine Transformation von $X_2 f, \ldots,$ schliesslich die allgemeine Transformation von $X_r f$ ausführt. Demnach enthält $G_r$ sicher eine Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-57}{}
\begin{equation}\tag{57}
x_i' = x_i + \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x) + \cdots \range{i = 1 \ldots n},
\end{equation}
wo $\lambda_1 \allowbreak{}\ldots \lambda_r$ willkürliche Parameter bedeuten und wo die weggelassenen Glieder von der zweiten und von höherer Ordnung in $\lambda_1 \allowbreak{}\ldots \lambda_r$ sind\EDNote{fn98}{583}{*)}{Dieses Ergebniss gilt natürlich überhaupt für jede Gruppe, der die eingliedrigen Gruppen: $X_1 f \ldots X_r f$ angehören, also namentlich nicht blos für endliche Gruppen, sondern auch für unendliche.}.

\Folio{584}{Kapitel 25}{lie-III-later}{\PrintNumber{584}{584}}
Nun aber stellen die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-57}{(57)} mit den $r$ willkürlichen Parametern $\lambda_1 \allowbreak{}\ldots \lambda_r$ eine Schaar von Transformationen dar, die wegen der Unabhängigkeit von: $X_1 f \ldots X_r f$ aus gerade $\infty^r$ verschiedenen Transformationen besteht (s.~Abschn.~I, S.~65, Satz~4), andrerseits enthält unsre Gruppe $G_r$, wenn sie überhaupt existirt, auch blos $\infty^r$ verschiedene Transformationen, also können wir schliessen, dass unsre Gruppe mit der Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-57}{(57)} zusammenfällt.

Die Schaar (57) muss also eine $r$-gliedrige Gruppe bilden, als solche muss sie aber Differentialgleichungen von der Form:
\[
\frac{\partial x_i'}{\partial \lambda_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(\lambda)\, \zeta_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r}
\]
befriedigen, wo die Determinante der $\psi_{jk}(\lambda)$ nicht identisch verschwindet und wo die $r$ unabhängigen infinitesimalen Transformationen:
\[
Z_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
von einander unabhängig sind. Bedenken wir überdies, dass sich für: $\lambda_1 = \cdots = \lambda_r = 0$ ergiebt: $x_i' = x_i$ und dass aus \hyperlink{lie-tg-III-de-Kap-25-Eq-57}{(57)} folgt:
\[
\left[\frac{\partial x_i'}{\partial \lambda_k}\right]_{\lambda = 0} = \xi_{ki}(x),
\]
so erkennen wir sofort, dass Relationen von der Form:
\[
\sum_{1}^{r} \psi_{jk}(0)\, \zeta_{ji}(x) = \xi_{ki}(x) \range{k = 1 \ldots r;\; i = 1 \ldots n}
\]
bestehen. Das aber ist offenbar nur möglich, wenn die Determinante der $\psi_{jk}(\lambda)$ für $\lambda = 0$ einen endlichen von Null verschiedenen Werth besitzt und wenn sich die $r$ infinitesimalen Transformationen: $Z_1 f \ldots Z_r f$ aus $X_1 f \ldots X_r f$ linear ableiten lassen. Verbinden wir endlich hiermit den zweiten Theil des ersten Fundamentalsatzes (s.~\mbox{\hyperlink{lie-tg-III-de-S-563}{S.~563}} f.) und die Ergebnisse des vorigen Paragraphen, so können wir sagen:

\textit{Enthält eine $r$-gliedrige continuirliche Gruppe in den $n$ Veränderlichen $x_1 \ldots x_n$ die $r$ unabhängigen infinitesimalen Transformationen:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{und die von diesen erzeugten eingliedrigen Gruppen, so sind ihre Transformationen paarweise zu einander invers und sie besteht aus den Transformationen der $\infty^{r-1}$ eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen: $\lambda_1 X_1 f + \cdots + \lambda_r X_r f$ erzeugt werden; die}
\Folio{585}{Kapitel 25}{lie-III-later}{\PrintNumber{585}{585}}\textit{infinitesimalen Transformationen: $X_1 f \ldots X_r f$ aber stehen ihrerseits paarweise in Beziehungen von der Form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}.
\end{equation}

Damit ist aber die Frage, die wir uns auf \mbox{\hyperlink{lie-tg-III-de-S-583}{S.~583}} stellten, noch nicht vollständig erledigt. Wir wollten ja feststellen, unter welchen Bedingungen es eine $r$-gliedrige continuirliche Gruppe giebt, die $r$ vorgelegte unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ und die von ihnen erzeugten eingliedrigen Gruppen enthält. Bisher haben wir aber blos nothwendige Bedingungen für die Existenz einer solchen Gruppe gefunden, wir haben nämlich gesehen, dass es eine solche Gruppe nur dann geben kann, wenn Relationen von der Form (52) bestehen, und dass die Gruppe, wenn sie existirt, aus den $\infty^{r-1}$ eingliedrigen Gruppen besteht, deren infinitesimale Transformationen durch den Ausdruck: $\Sigma \lambda_k X_k f$ mit den willkürlichen Parametern $\lambda_1 \allowbreak{}\ldots \lambda_r$ dargestellt werden. Es bleibt daher noch zu beweisen, dass diese nothwendigen Bedingungen zugleich hinreichend sind, dass also jedesmal, wenn $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ in Beziehungen von der Form (52) stehen, die endlichen Transformationen der $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \lambda_k X_k f$ eine $r$-gliedrige Gruppe bilden.

Der Beweis hierfür ist bereits in Kap.~9 von Abschn. I erbracht, da aber die dort gegebene Darstellung der ganzen Untersuchung sowohl in der Anordnung als in der Form von der hier gegebenen nicht unwesentlich abweicht, so wollen wir die dem Beweise zu Grunde liegenden Gedanken noch einmal kurz auseinandersetzen.

Es soll bewiesen werden, dass die endlichen Transformationen der $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \lambda_k X_k f$ zusammengenommen eine $r$-gliedrige Gruppe bilden, sobald die $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ in Beziehungen von der Form (52) stehen. Erinnern wir uns nun des ersten Fundamentalsatzes (\mbox{\hyperlink{lie-tg-III-de-S-563}{S.~563}}), so erkennen wir sofort, dass dieser Beweis geleistet ist, sobald es uns gelingt, eine Schaar:
\hypertarget{lie-tg-III-de-Kap-25-Eq-58}{}
\begin{equation}\tag{58}
\mathfrak{x}_i = f_i(x_1 \ldots x_n,\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
von Transformationen anzugeben, die folgende Eigenschaften besitzt: Erstens muss sie Differentialgleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-15p}{}
\begin{equation}\tag{15'}
\frac{\partial \mathfrak{x}_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(\mathfrak{x}) \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
\Folio{586}{Kapitel 25}{lie-III-later}{\PrintNumber{586}{586}}befriedigen, in denen die Determinante der $\psi_{jk}(a)$ nicht identisch verschwindet, und zweitens muss sie die identische Transformation enthalten, aber so, dass die Determinante der $\psi_{jk}(a)$ für die Parameter der identischen Transformation einen endlichen von Null verschiedenen Werth besitzt. Gelingt es uns nämlich eine solche Schaar (58) anzugeben, so ist nach dem ersten Fundamentalsatze sicher, dass diese Schaar eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen bildet und zwar eine Gruppe, die aus den $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \lambda_k X_k f$ besteht. Damit ist aber zugleich bewiesen, dass die Schaar dieser eingliedrigen Gruppen eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen bildet.

Es handelt sich also nur noch darum, eine Schaar (58) von der eben beschriebenen Beschaffenheit zu finden.

Da die Determinante der $\psi_{jk}(a)$ nicht identisch verschwinden darf, lassen sich die Gleichungen (15') auf die Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-16p}{}
\begin{equation}\tag{16'}
\xi_{ki}(\mathfrak{x}) = \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\,\frac{\partial \mathfrak{x}_i}{\partial a_j} \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
bringen. Differentialgleichungen von dieser Form erfüllt aber die Schaar (58) nach \mbox{\hyperlink{lie-tg-III-de-S-581}{S.~581}} dann und nur dann, wenn in der Auflösung: $x_i = F_i(\mathfrak{x},\allowbreak{} a)$ der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-58}{(58)} die $n$ Functionen $F_i(\mathfrak{x}, a)$ gemeinsame Lösungen der $r$ linearen partiellen Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-59}{}
\begin{equation}\tag{59}
\sum_{1}^{n}{}^{\nu} \xi_{k\nu}(\mathfrak{x})\,\frac{\partial f}{\partial \mathfrak{x}_\nu} + \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\,\frac{\partial f}{\partial a_j} = 0 \range{k = 1 \ldots r}
\end{equation}
sind. Gelingt es uns nun, $r$ infinitesimale Transformationen:
\[
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\,\frac{\partial f}{\partial a_j} \range{k = 1 \ldots r}
\]
anzugeben, die paarweise in Beziehungen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-60}{}
\begin{equation}\tag{60}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen und für die die Determinante der $\alpha_{kj}(a)$ nicht identisch verschwindet, so ist damit zugleich auch die Existenz einer Schaar (58) von der verlangten Beschaffenheit bewiesen. Wegen der Relationen \hyperlink{lie-tg-III-de-Kap-25-Eq-52}{(52)} und (60) bilden dann nämlich die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-59}{(59)} ein $r$-gliedriges vollständiges System, das nach den $r$ Differentialquotienten von $f$ nach $a_1 \ldots a_r$ auflösbar ist. Ist $a_1^0 \ldots a_r^0$ ein Werthsystem, für das die Determinante der $\alpha_{kj}(a)$ einen endlichen von Null verschiedenen Werth besitzt, so hat dieses vollständige System $n$ Hauptlösungen
\Folio{587}{Kapitel 25}{lie-III-later}{\PrintNumber{587}{587}}in Bezug auf: $a_k = a_k^0$, das heisst $n$ Lösungen: $F_1(\mathfrak{x},\allowbreak{} a) \allowbreak{}\ldots F_n(\mathfrak{x},\allowbreak{} a)$, die sich für: $a_k = a_k^0$ auf bezüglich: $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ reduciren (s. Abschn. I, Theor. 12, S.~91). Hieraus aber folgt, dass die Gleichungen: $x_i = F_i(\mathfrak{x},\allowbreak{} a)$ nach $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ aufgelöst werden können und dass die betreffende Auflösung: $\mathfrak{x}_i = f_i(x,\allowbreak{} a)$ eine Schaar (58) von der verlangten Beschaffenheit darstellt; denn diese Schaar befriedigt Differentialgleichungen von der Form (16'), also auch solche von der Form (15'), ausserdem aber enthält sie die identische Transformation und für die zugehörigen Parameter: $a_k = a_k^0$ hat die Determinante der $\psi_{jk}(a)$ einen endlichen von Null verschiedenen Werth.

Jetzt fehlt nur noch eins, nämlich der Nachweis, dass es $r$ unabhängige infinitesimale Transformationen: $A_1 f \ldots A_r f$ von der eben vorausgesetzten Beschaffenheit giebt. Dieser Nachweis ist genau so zu führen wie auf S.~156 f. von Abschn. I; wir werden ihn aber wenigstens andeuten, weil wir noch eine Bemerkung daran knüpfen wollen.

Man setzt:
\[
\mathfrak{X}_k^{(\mu)} f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(\mathfrak{x}_1^{(\mu)} \ldots \mathfrak{x}_n^{(\mu)})\,\frac{\partial f}{\partial \mathfrak{x}_\nu^{(\mu)}} \range{k = 1 \ldots r}
\]
und bildet die $r$ Ausdrücke:
\[
W_k f = \sum_{1}^{r}{}^{\mu} \mathfrak{X}_k^{(\mu)} f \range{k = 1 \ldots r},
\]
zwischen denen nach Abschn. I, S. 66, Satz~5 sicher keine lineare Relation besteht. Die $W_k f$ sind dann offenbar durch Relationen von der Form:
\[
(W_i W_k) = \sum_{1}^{r}{}^{s} c_{iks} W_s f \range{i, k = 1 \ldots r}
\]
verknüpft, die $r$ Gleichungen:
\[
W_1 f = 0, \ldots, W_r f = 0
\]
in den $n \mathbin{.} r$ Veränderlichen $\mathfrak{x}_\nu^{(\mu)}$ bilden daher ein $r$-gliedriges vollständiges System mit $nr - r$ unabhängigen Lösungen: $u_1 \allowbreak{}\ldots u_{nr - r}$. Führt man diese Lösungen zusammen mit $r$ geeigneten Grössen $a_1 \ldots a_r$ als neue Veränderliche ein, so ergiebt sich:
\[
W_k f = \sum_{1}^{r}{}^{j} \omega_{kj}(a_1 \ldots a_r;\; u_1 \ldots u_{nr - r})\,\frac{\partial f}{\partial a_j} \range{k = 1 \ldots r}.
\]
Betrachtet man endlich in diesen Ausdrücken die $u$ als Constanten und nur die $a$ als Veränderliche, so hat man $r$ unabhängige infinitesimale Transformationen, die alle oben von $A_1 f \ldots A_r f$ verlangten Eigenschaften besitzen.

\Folio{588}{Kapitel 25}{lie-III-later}{\PrintNumber{588}{588}}
Damit ist der Beweis dafür, dass die Schaar der $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \lambda_k X_k f$ unter der auf \mbox{\hyperlink{lie-tg-III-de-S-585}{S.~585}} gemachten Voraussetzung stets eine Gruppe bildet, vollständig erbracht. Wenn sich auch dieser Beweis in den zu Grunde liegenden Gedanken von dem in Abschnitt I gelieferten fast gar nicht unterscheidet, so glauben wir doch, dass die vorstehenden Entwicklungen nicht überflüssig sind, denn sie lassen eben die dem Beweise zu Grunde liegenden Gedanken deutlicher hervortreten, als es auf dem damaligen Standpunkte möglich war.

Jetzt noch die vorhin angekündigte Bemerkung.

Wir dachten uns oben die Functionen: $F_i(\mathfrak{x}, a)$ als die Hauptlösungen des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-25-Eq-59}{(59)} bestimmt; ferner bildeten wir $r$ infinitesimale Transformationen: $A_1 f \ldots A_r f$ von der verlangten Beschaffenheit, indem wir von den Ausdrücken $W_k f$ ausgingen. Diese beiden Schritte kann man nun in einen zusammenziehen; man kann nämlich die $F_i(\mathfrak{x}, a)$ direct aus dem vollständigen System:
\hypertarget{lie-tg-III-de-Kap-25-Eq-61}{}
\begin{equation}\tag{61}
\mathfrak{X}_k f + \sum_{1}^{r}{}^{\mu} \mathfrak{X}_k^{(\mu)} f = 0 \range{k = 1 \ldots r}
\end{equation}
bestimmen, wo
\[
\sum_{1}^{n}{}^{\nu} \xi_{k\nu}(\mathfrak{x})\,\frac{\partial f}{\partial \mathfrak{x}_\nu} = \mathfrak{X}_k f
\]
gesetzt ist. Man braucht zu diesem Zwecke nur unter den $nr$ Veränderlichen $\mathfrak{x}_\nu^{(\mu)}$ $r$ solche auszuwählen, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-61}{(61)} nach den $r$ zugehörigen Differentialquotienten von $f$ auflösbar sind. Diese $r$ ausgewählten Veränderlichen nenne man $a_1 \ldots a_r$, die $nr - r$ übrigen $v_1 \allowbreak{}\ldots v_{nr - r}$. Ist dann $a_k^0$, $v_\tau^0$ irgend ein Werthsystem von allgemeiner Lage, so bestimme man die $n$ Hauptlösungen:
\[
\Omega_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; a_1 \ldots a_r;\; v_1 \ldots v_{nr - r}) \range{i = 1 \ldots n}
\]
des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-25-Eq-61}{(61)}, die sich für: $a_k = a_k^0$ auf bezüglich: $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ reduciren, und setze endlich:
\[
x_i = \Omega_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; a_1 \ldots a_r;\; v_1^0 \ldots v_{nr - r}^0) \range{i = 1 \ldots n}.
\]
Durch Auflösung dieser Gleichungen nach $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ erhält man die endlichen Gleichungen der von $X_1 f \ldots X_r f$ erzeugten Gruppe.

Was diesen Betrachtungen ein gewisses Interesse verleiht, ist der Umstand, dass die $\Omega_i$ als Lösungen des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-25-Eq-61}{(61)} zugleich Invarianten der Gruppe sind, die von den infinitesimalen Transformationen:
\[
\mathfrak{X}_k f + \sum_{1}^{r}{}^{\mu} \mathfrak{X}_k^{(\mu)} f \range{k = 1 \ldots r}
\]
\Folio{589}{Kapitel 25}{lie-III-later}{\PrintNumber{589}{589}}erzeugt wird. Hieraus folgt nämlich, dass die $\Omega_i$ nichts andres sind, als Invarianten der $r + 1$ Punkte: $\mathfrak{x}_\nu,\allowbreak{} \mathfrak{x}_\nu^{(1)} \allowbreak{}\ldots \mathfrak{x}_\nu^{(r)}$ gegenüber der Gruppe: $X_1 f \ldots X_r f$. Unser ganzes Verfahren kommt in Folge dessen einfach darauf hinaus, dass die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ durch die Invarianten dieser Punkte ausgedrückt werden. Lautet nämlich die Function $\Omega_i$ geschrieben in den Veränderlichen: $\mathfrak{x}_\nu,\allowbreak{} \mathfrak{x}_\nu^{(1)} \allowbreak{}\ldots \mathfrak{x}_\nu^{(r)}$ folgendermassen:
\[
\Psi_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{x}_1^{(1)} \ldots \mathfrak{x}_n^{(1)}, \ldots \mathfrak{x}_n^{(r)}),
\]
und sind:
\begin{equation}\tag{58}
\mathfrak{x}_\nu = f_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$, so bestehen vermöge \hyperlink{lie-tg-III-de-Kap-25-Eq-58}{(58)} und:
\hypertarget{lie-tg-III-de-Kap-25-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\mathfrak{x}_\nu^{(\mu)} = f_\nu(x_1^{(\mu)} \ldots x_n^{(\mu)};\; a_1 \ldots a_r) \range{\nu = 1 \, \ldotp\;\ldotp \, n} \\
{\scriptstyle(\mu = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
$n$ Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-63}{}
\begin{equation}\tag{63}
\left\{\begin{gathered}
\Psi_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; \mathfrak{x}_1^{(1)} \ldots \mathfrak{x}_n^{(r)}) = \Psi_i(x_1 \ldots x_n;\; x_1^{(1)} \ldots x_n^{(r)}) \\
{\scriptstyle(i = 1 \ldots n)}.
\end{gathered}\right.
\end{equation}
Die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ können daher auch durch Auflösung der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-63}{(63)} nach $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ erhalten werden, nur muss man unter den verschiedenen möglichen Auflösungen die wählen, die für $\mathfrak{x}_\nu^{(\mu)} = x_\nu^{(\mu)}$ ergiebt: $\mathfrak{x}_\nu = x_\nu$ (vgl. \mbox{\hyperlink{lie-tg-III-de-S-404}{S.~404}}, Anm.). Was wir oben gemacht haben, ist nur ein specieller Fall hiervon; wir ertheilten nämlich den $x_\nu^{(\mu)}$ feste Werthe: $a_k^0, v_\tau^0$ und andrerseits ersetzten wir die unter den $\mathfrak{x}_\nu^{(\mu)}$, die wir mit $v_1 \allowbreak{}\ldots v_{nr - r}$ bezeichnet hatten, durch $v_1^0 \allowbreak{}\ldots v_{nr - r}^0$, die übrigen $\mathfrak{x}_\nu^{(\mu)}$ aber durch $a_1 \ldots a_r$.

Alles das ist nur eine begriffliche Deutung gewisser Betrachtungen des Kapitels~9 von Abschn. I. Dass wir damals diese Deutung nicht ausdrücklich geben konnten, liegt auf der Hand, denn wir führten die Begriffe Invariante und Invariante von mehreren Punkten erst später ein. Factisch aber enthält das Kap.~9 von Abschn. I schon die Bestimmung der endlichen Gleichungen einer endlichen continuirlichen Gruppe durch die Invarianten, die $r + 1$ Punkte gegenüber der Gruppe haben. Deshalb können wir nicht zugeben, dass Herr Killing, als er auf die Möglichkeit dieser Bestimmung hinwies (Math. Ann. Bd. 35, S. 430 f.) etwas wirklich Neues geleistet hat, zumal da er nicht einmal beachtet hat, dass man die Gleichungen, die von den Invarianten geliefert werden, in ganz bestimmter Weise auflösen muss, um zu den endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ zu gelangen (vgl. auch \mbox{\hyperlink{lie-tg-III-de-S-296}{S.~296}} Anm.).

\Folio{590}{Kapitel 25}{lie-III-later}{\PrintNumber{590}{590}}
Es ist jetzt Zeit die Ergebnisse des vorigen und des gegenwärtigen Paragraphen zusammenzufassen. Wir erhalten so den zweiten Fundamentalsatz:

\par\medskip\noindent\satz*{Zweiter Fundamentalsatz.} \textit{Jede $r$-gliedrige Gruppe:}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\textit{mit paarweise inversen Transformationen enthält $r$ unabhängige infinitesimale Transformationen:}
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r},
\]
\textit{die paarweise in Beziehungen von der Form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{stehen; alle infinitesimalen Transformationen der Gruppe sind aus $X_1 f \ldots X_r f$ linear ableitbar und die Gruppe selbst besteht aus den $\infty^{r-1}$ eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma \lambda_k X_k f$ erzeugt werden.}

\textit{Umgekehrt erzeugen $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$, die paarweise in Beziehungen von der Form (52) stehen, stets eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen, das heisst, unter den gemachten Voraussetzungen bildet die Schaar der $\infty^{r-1}$ eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma \lambda_k X_k f$ erzeugt werden, eine $r$-gliedrige Gruppe mit paarweise inversen Transformationen.}

Dieser Satz ist, wie schon auf \mbox{\hyperlink{lie-tg-III-de-S-546}{S.~546}} erwähnt wurde, unter den drei Fundamentalsätzen der Gruppentheorie der praktisch wichtigste, das heisst der, der am häufigsten angewendet wird. Wir bezeichnen ihn deshalb geradezu als den \textit{Hauptsatz} der Gruppentheorie.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{114}

Bei der grossen Bedeutung, die der zweite Fundamentalsatz für die ganze Gruppentheorie besitzt, ist es selbstverständlich, dass sich Lie vielfach mit dem Beweise dieses Satzes beschäftigt und nach und nach verschiedene Beweise dafür aufgestellt hat. Dabei handelte es sich weniger um den ersten Theil des Fundamentalsatzes als um den zweiten, denn dass jede $r$-gliedrige Gruppe mit paarweise inversen Transformationen von $r$ unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt ist, die in Beziehungen von der Form (52) stehen, das ist offenbar leichter zu beweisen als der umgekehrte Satz, dass $r$
\Folio{591}{Kapitel 25}{lie-III-later}{\PrintNumber{591}{591}}unabhängige infinitesimale Transformationen, die in den Beziehungen (52) stehen, stets eine $r$-gliedrige Gruppe erzeugen.

Der erste Beweis, den Lie für diesen letzteren Satz veröffentlicht hat, stammt aus dem Jahre 1878\EDNote{fn99}{591}{*)}{Archiv for Math. og Naturv. Bd. III, S. 94---100 (Kristiania).}. Er ist streng, wenn auch formell noch der Verbesserung fähig und beruht darauf, dass die infinitesimalen Transformationen der kanonischen Parametergruppe aufgestellt werden, die zu der Gruppe: $X_1 f \ldots X_r f$ gehört, jedoch wird der Begriff der kanonischen Parametergruppe nicht ausdrücklich eingeführt. Wir werden die bei diesem Beweise benutzten Ueberlegungen in \mbox{\hyperlink{lie-tg-III-de-Kap-27}{Kap.~27}} verwerthen, wo wir von Neuem auf die Bestimmung aller transitiven Gruppen von gegebener Zusammensetzung eingehen.

Der in Abschnitt I gelieferte Beweis, den wir in dem gegenwärtigen Kapitel ohne Aenderung der zu Grunde liegenden Gedanken, aber in etwas veränderter Form dargestellt haben, lässt an Einfachheit und Strenge nichts zu wünschen übrig. Trotzdem glauben wir nichts Ueberflüssiges zu thun, wenn wir jetzt noch einen andern Beweis mittheilen, der von den bisherigen Entwicklungen des gegenwärtigen Kapitels unabhängig erscheint, wenngleich eine tiefergehende Betrachtung zeigt, dass zwischen beiden Beweisen kein Wesensunterschied besteht. Unser neuer Beweis ist in der Hauptsache nur eine durchsichtige begriffliche Fassung unsers ursprünglichen Beweises\EDNote{fn100}{591}{**)}{Lie hat diesen Beweis 1890 veröffentlicht in der Abhandlung: Neuer Beweis des zweiten Fundamentalsatzes u. s. w. (Leipz. Berichte 1890, S. 453 ff., vgl. namentlich S.~472---476).}.

Wir beginnen mit einigen allgemeinen Betrachtungen. Sind:
\[
x_1^{(\mu)} \ldots x_n^{(\mu)} \range{\mu = 1 \ldots m}
\]
die Coordinaten von $m$ verschiedenen Punkten $P_1 \ldots P_m$ des Raumes $x_1 \ldots x_n$, so nennen wir den Inbegriff dieser $m$ Punkte kurz ein \textit{$m$-Eck} und wenn $P_1 \ldots P_m$ Punkte von allgemeiner gegenseitiger Lage sind, so bezeichnen wir das $m$-Eck als ein \textit{$m$-Eck von allgemeiner Lage}.

Denken wir uns nun irgend eine Schaar:
\hypertarget{lie-tg-III-de-Kap-25-Eq-64}{}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
von $\infty^r$ Transformationen vorgelegt und die Transformationen dieser Schaar auf ein $m$-Eck von allgemeiner Lage ausgeführt. Unser $m$-Eck erhält dabei eine gewisse Anzahl von neuen Lagen, die durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-65}{}
\begin{equation}\tag{65}
\left\{\begin{gathered}
y_i^{(\mu)} = f_i(x_1^{(\mu)} \ldots x_n^{(\mu)};\; a_1 \ldots a_r) \range{i = 1 \ldots n} \\
{\scriptstyle(\mu = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
\Folio{592}{Kapitel 25}{lie-III-later}{\PrintNumber{592}{592}}bestimmt werden. Die Anzahl dieser neuen Lagen ist offenbar höchstens gleich $\infty^r$ und mindestens gleich $\infty^1$, wir können daher annehmen, dass sie gerade gleich $\infty^{l_m}$ ist, wo die positive ganze Zahl $l_m$ der Bedingung: $0 < l_m \leqq r$ genügt und nur von dem Werthe von $m$ abhängt; $l_m$ ist nämlich augenscheinlich nichts andres als die Zahl derjenigen unter den $a$, nach denen sich die $m \mathbin{.} n$ Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-65}{(65)} auflösen lassen und diese Zahl ist nur von $m$ abhängig, solange $P_1 \ldots P_m$ Punkte von allgemeiner gegenseitiger Lage sind.

Unter der gemachten Annahme zerfällt die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} derart in $\infty^{l_m}$ Unterschaaren von je $\infty^{r-l_m}$, dass jedesmal alle $\infty^{r-l_m}$ Transformationen einer solchen Unterschaar das $m$-Eck: $P_1 \ldots P_m$ in dieselbe neue Lage: $Q_1 \ldots Q_m$ überführen, während zwei Transformationen der Schaar (64), die zwei verschiedenen Unterschaaren dieser Art angehören, dem $m$-Eck: $P_1 \ldots P_m$ zwei verschiedene neue Lagen ertheilen.

Fügen wir jetzt zu unserm $m$-Eck noch einen $(m + 1)$-ten Punkt: $x_1^{(m+1)} \allowbreak{}\ldots x_n^{(m+1)}$ oder $P_{m+1}$ von allgemeiner Lage hinzu, sodass ein $(m + 1)$-Eck von allgemeiner Lage entsteht. Dieses $(m + 1)$-Eck wird dann bei den $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} gerade $\infty^{l_{m+1}}$ verschiedene Lagen annehmen. Wir wollen untersuchen, welchen Werth die Zahl $l_{m+1}$ besitzt.

Wir betrachten unter den $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} alle die $\infty^{r-l_m}$, bei denen das $m$-Eck $P_1 \ldots P_m$ in irgend eine bestimmte seiner $\infty^{l_m}$ neuen Lagen übergeht, etwa in die Lage: $Q_1 \ldots Q_m$. Ist $r - l_m > 0$, so erhält $P_{m+1}$ als Punkt von allgemeiner Lage bei diesen $\infty^{r-l_m}$ Transformationen mindestens $\infty^1$ verschiedene Lagen, also erhält auch das $(m + 1)$-Eck: $P_1 \ldots P_{m+1}$ bei ihnen mindestens $\infty^1$ verschiedene Lagen, die aber alle dadurch ausgezeichnet sind, dass sie das $m$-Eck: $Q_1 \ldots Q_m$ gemein haben; da nun das $m$-Eck: $P_1 \ldots P_m$ bei den $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} gerade $\infty^{l_m}$ verschiedene Lagen annimmt, so ergiebt sich, dass das $(m + 1)$-Eck: $P_1 \ldots P_{m+1}$ bei diesen $\infty^r$ Transformationen mindestens $\infty^{l_{m+1}}$
verschiedene Lagen erhält, dass also $l_{m+1} > l_m$ ist. Hat dagegen $r - l_m$ den Werth Null, so nehmen das $m$-Eck und das $(m + 1)$-Eck bei den $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} beide gleichviele Lagen an, nämlich $\infty^r$, also die grösste überhaupt mögliche Zahl, es ist demnach: $l_{m+1} = l_m$.

Wir sehen hieraus, dass jedesmal, wenn $l_m < r$ ist, $l_{m+1} > l_m$ ist, während im Falle $l_m = r$ nothwendig auch $l_{m+1},\allowbreak{} l_{m+2} \ldots$ den Werth $r$ haben. Da nun $l_1$ mindestens gleich $1$ ist, so ergiebt sich, dass $l_m$ höchstens dann $< r$ sein kann, wenn $m < r$ ist, dass aber auch dann $l_m$ mindestens den Werth $m$ hat. Es gilt also der

\par\Needspace{4\baselineskip}
\Folio{593}{Kapitel 25}{lie-III-later}{\PrintNumber{593}{593}}
\LieSatz{lie-tg-III-de}{25}{3} \textit{Bei einer Schaar:}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{von $\infty^r$ Transformationen erhält jedes $r$-Eck, $(r + 1)$-Eck, $\ldots$ von allgemeiner Lage gerade $\infty^r$ verschiedene Lagen; ist $m < r$, so erhält jedes $m$-Eck von allgemeiner Lage bei ihr mindestens $\infty^m$ und höchstens $\infty^r$ verschiedene Lagen; ein $m$-Eck und ein $(m + 1)$-Eck, die beide von allgemeiner Lage sind, erhalten bei ihr dann und nur dann gleichviele verschiedene Lagen, wenn sie beide $\infty^r$ verschiedene Lagen annehmen.}

Hieraus ergiebt sich zugleich noch der folgende

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{25}{4} \textit{Enthält eine Schaar:}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{von Transformationen $r$ willkürliche Parameter und nimmt bei dieser Schaar irgend ein $m$-Eck von allgemeiner Lage $(m \leqq r)$ blos $\infty^{m-1}$ verschiedene Lagen an, so besteht die Schaar blos aus $\infty^{m-1}$ verschiedenen Transformationen, unter den $r$ Parametern: $a_1 \ldots a_r$ sind also blos $m - 1$ wesentlich.}

Wären nämlich unter den $r$ Parametern $m$ oder noch mehr wesentlich, bestände also die Schaar (64) aus mindestens $\infty^m$ verschiedenen Transformationen, so müsste sie nach dem vorigen Satze jedes $m$-Eck von allgemeiner Lage in mindestens $\infty^m$ neue Lagen überführen, was nicht der Fall ist; enthielte andrerseits die Schaar (64) nicht $\infty^{m-1}$ verschiedene Transformationen, sondern weniger, etwa blos $\infty^{m-2}$, so könnte sie ein $m$-Eck von allgemeiner Lage nur in $\infty^{m-2}$ verschiedene Lagen überführen, was ebenfalls der Voraussetzung des Satzes widerspricht.

Der vorstehende Satz liefert uns ein neues Kriterium dafür, ob eine vorgelegte Schaar (64) mit $r$ Parametern aus $\infty^r$ verschiedenen Transformationen besteht, ob also die $r$ Parameter alle wesentlich sind. Offenbar besteht nämlich die Schaar (64) dann und nur dann aus $\infty^r$ verschiedenen Transformationen, wenn sie ein beliebig gewähltes $r$-Eck von allgemeiner Lage in $\infty^r$ verschiedene Lagen überführt. Will man dieses Kriterium anwenden, so muss man in den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-65}{(65)} $m = r$ wählen und dann untersuchen, ob diese Gleichungen nach $a_1 \ldots a_r$ auflösbar sind oder nicht; stets dann aber auch nur dann, wenn sie es sind, besteht die Schaar (64) aus $\infty^r$ verschiedenen Transformationen. Allerdings kommt dieses Verfahren im Wesentlichen auf das hinaus, das wir in Abschn. I auf S. 13 f. angegeben haben.

Nehmen wir jetzt an, dass die Schaar unsrer $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} \textit{die identische Transformation} enthält. Bezeichnen wir dann
\Folio{594}{Kapitel 25}{lie-III-later}{\PrintNumber{594}{594}}wie früher, die allgemeine Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} unsrer Schaar mit $S_{(a)}$, so leuchtet ein, dass die Schaar der Transformationen: $S_{(a)} S_{(b)}$ die Schaar der $S_{(a)}$ umfasst.

Soll die Schaar (64) insbesondre eine $r$-gliedrige Gruppe bilden, so ist nothwendig und hinreichend, dass die Schaar: $S_{(a)} S_{(b)}$ mit der Schaar $S_{(a)}$ zusammenfällt, was unter der gemachten Voraussetzung dann und nur dann eintritt, wenn die Schaar $S_{(a)} S_{(b)}$ mit den $2r$ Parametern: $a_1 \ldots a_r$, $b_1 \ldots b_r$ ebenfalls blos aus $\infty^r$ Transformationen besteht, wenn sie also (s. \mbox{\hyperlink{lie-tg-III-de-Kap-25-Satz-4}{Satz~4}}) jedes $(r + 1)$-Eck von allgemeiner Lage blos in $\infty^r$ verschiedene Lagen überführt. Da aber jedes $(r + 1)$-Eck von allgemeiner Lage schon bei der Schaar $S_{(a)}$ $\infty^r$ verschiedene Lagen annimmt, so ist diese Bedingung sicher dann und nur dann erfüllt, wenn die Schaar der $\infty^r$ $(r + 1)$-Ecke, in die ein beliebig gewähltes $(r + 1)$-Eck von allgemeiner Lage bei der Schaar $S_{(a)}$ übergeht, bei jeder Transformation $S_{(b)}$ invariant bleibt. Mit andern Worten:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{25}{5} \textit{Eine Schaar:}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{von $\infty^r$ Transformationen, der die identische Transformation angehört, bildet dann und nur dann eine $r$-gliedrige Gruppe, wenn sich die $(r + 1)$-Ecke des Raumes $x_1 \ldots x_n$ derart in Schaaren von je $\infty^r$ anordnen, dass jede dieser Schaaren bei allen $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-64}{(64)} invariant bleibt.}

Nach diesen Vorbereitungen denken wir uns irgend $r$ unabhängige infinitesimale Transformationen:
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
vorgelegt und wollen untersuchen, unter welchen Bedingungen die $\infty^{r-1}$ eingliedrigen Gruppen, die von den $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma \lambda_k X_k f$ erzeugt werden, zusammengenommen eine $r$-gliedrige Gruppe bilden.

Die endlichen Transformationen unsrer $\infty^{r-1}$ eingliedrigen Gruppen werden durch die Gleichungen:
\[
y_i = x_i + t \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x) + \frac{t^2}{1 \mathbin{.} 2} \sum_{kj}^{1 \ldots r} \lambda_k \lambda_j X_k \xi_{ji} + \cdots \range{i = 1 \ldots n}
\]
dargestellt, wofür wir der Kürze wegen schreiben wollen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-66}{}
\begin{equation}\tag{66}
y_i = f_i(x_1 \ldots x_n;\; e_1 \ldots e_r) \range{i = 1 \ldots n},
\end{equation}
indem wir: $\lambda_k t = e_k$ setzen. Aus Theorem~8 auf S.~65 von Abschn. I wissen wir dann bereits, dass die Schaar (66) aus $\infty^r$ verschiedenen
\Folio{595}{Kapitel 25}{lie-III-later}{\PrintNumber{595}{595}}Transformationen besteht. Ueberdies enthält die Schaar (66) die identische Transformation, ihre Transformationen sind ja sogar paarweise zu einander invers; der Anwendung des \mbox{\hyperlink{lie-tg-III-de-Kap-25-Satz-5}{Satzes~5}} steht also nichts im Wege.

Jedes $(r + 1)$-Eck: $x_1^{(\mu)} \allowbreak{}\ldots x_n^{(\mu)}$ $(\mu = 1 \ldots,\; r + 1)$ von allgemeiner Lage nimmt bei den $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-66}{(66)} $\infty^r$ verschiedene Lagen an, die durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-67}{}
\begin{equation}\tag{67}
\left\{\begin{gathered}
y_i^{(\mu)} = f_i(x_1^{(\mu)} \ldots x_n^{(\mu)};\; e_1 \ldots e_r) \range{i = 1 \ldots n} \\
{\scriptstyle(\mu = 1 \ldots,\; r + 1)}
\end{gathered}\right.
\end{equation}
bestimmt werden. Diese Gleichungen stellen zugleich die endlichen Gleichungen der $\infty^{r-1}$ eingliedrigen Gruppen dar, die von den $\infty^{r-1}$ infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-68}{}
\begin{equation}\tag{68}
\sum_{1}^{r}{}^{k} \lambda_k \sum_{1}^{r+1}{}^{\mu} X_k^{(\mu)} f = \sum_{1}^{r}{}^{k} \lambda_k W_k f
\end{equation}
in den $n(r + 1)$ Veränderlichen $x_i^{(\mu)}$ erzeugt werden; unter $X_k^{(\mu)} f$ verstehen wir dabei wie früher den Ausdruck:
\[
X_k^{(\mu)} f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1^{(\mu)} \ldots x_n^{(\mu)}) \frac{\partial f}{\partial x_i^{(\mu)}}.
\]

Deuten wir die $n(r + 1)$ Veränderlichen $x_i^{(\mu)}$ als Punktcoordinaten in einem Raume von $n(r + 1)$ Dimensionen, so können wir den \mbox{\hyperlink{lie-tg-III-de-Kap-25-Satz-5}{Satz~5}}, angewendet auf unsre Schaar (66), etwas anschaulicher so aussprechen: Die Schaar der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-66}{(66)} bildet dann und nur dann eine $r$-gliedrige Gruppe, wenn die Schaar der Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-67}{(67)} den $n(r + 1)$-fach ausgedehnten Raum $x_i^{(\mu)}$ derart in lauter $r$-fach ausgedehnte Mannigfaltigkeiten zerlegt, dass jede dieser Mannigfaltigkeiten bei der Schaar (67) invariant bleibt.

Jede Zerlegung des Raumes $x_i^{(\mu)}$ in $r$-fach ausgedehnte Mannigfaltigkeiten wird durch $n(r + 1) - r$ von einander unabhängige Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-25-Eq-69}{}
\begin{equation}\tag{69}
\left\{\begin{gathered}
\Omega_\tau(x_1^{(1)} \ldots x_n^{(1)},\; x_1^{(2)} \mathinner{\ldotp\ldotp\ldotp\ldotp} x_n^{(r+1)}) = C_\tau \\
{\scriptstyle(\tau = 1,\; 2 \ldots,\; (r + 1)n - r)}
\end{gathered}\right.
\end{equation}
dargestellt, wo die $C_\tau$ willkürliche Constanten sind. Soll nun jede der hierdurch definirten $r$-fach ausgedehnten Mannigfaltigkeiten bei den $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-67}{(67)} invariant bleiben, so ist nothwendig und hinreichend, dass die $(r + 1)n - r$ Functionen $\Omega_\tau$ bei jeder der $\infty^{r-1}$ eingliedrigen Gruppen (68) invariant bleiben, das aber tritt (vgl. Abschn. I, S. 96 f.) dann und nur dann ein, wenn die $\Omega_\tau$ gemeinsame Lösungen der $r$ linearen partiellen Differentialgleichungen:
\Folio{596}{Kapitel 25}{lie-III-later}{\PrintNumber{596}{596}}
\hypertarget{lie-tg-III-de-Kap-25-Eq-70}{}
\begin{equation}\tag{70}
W_1 f = 0, \ldots, W_r f = 0
\end{equation}
sind.

Unsre Schaar (67) bildet demnach dann und nur dann eine $r$-gliedrige Gruppe, wenn die $r$ linearen partiellen Differentialgleichungen (70) $(r + 1)n - r$ unabhängige Lösungen gemein haben. Die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-70}{(70)} sind aber nach Abschn. I, S. 66, Satz~5 sicher von einander unabhängig, sie haben daher die verlangte Zahl von Lösungen nur dann gemein, wenn sie ein $r$-gliedriges vollständiges System bilden, das heisst, wenn Identitäten von der Form:
\[
(W_i W_k) \equiv \sum_{1}^{r}{}^{s} \omega_{iks}(x_1^{(1)} \ldots x_n^{(r+1)})\, W_s f \range{i, k = 1 \ldots r}
\]
bestehen (s. Abschn. I, S. 88, Satz 8). Diese Identitäten zerlegen sich wegen der Beschaffenheit der $W_k f$ sofort in die folgenden:
\hypertarget{lie-tg-III-de-Kap-25-Eq-71}{}
\begin{equation}\tag{71}
(X_i^{(\mu)} X_k^{(\mu)}) \equiv \sum_{1}^{r}{}^{s} \omega_{iks} X_s^{(\mu)} f \range{i, k = 1 \ldots r},
\end{equation}
wo $\mu$ alle Werthe von $1$ bis $r + 1$ annehmen kann.

Aus dem schon benutzten Satze~5 auf S.~66 von Abschn. I geht nun hervor, dass schon die unter den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-71}{(71)}, in denen $\mu$ einen der Werthe $1, 2 \ldots r$ besitzt, die $\omega_{iks}$ vollständig bestimmen, und zwar liefern diese Gleichungen, da sie von den $x_i^{(r+1)}$ frei sind, auch für die $\omega_{iks}$ Ausdrücke, die von den $x_i^{(r+1)}$ frei sind. In derselben Weise ergiebt sich aber überhaupt, dass die $\omega_{iks}$ von allen $x_i^{(\mu)}$ frei sind, sie sind also blose Constanten.

Wir sind damit wieder zu dem Satze gelangt:

\textit{Sind: $X_1 f \ldots X_r f$ unabhängige infinitesimale Transformationen, so bilden die endlichen Transformationen der $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \lambda_k X_k f$ dann und nur dann eine $r$-gliedrige Gruppe, wenn die $X_k f$ paarweise in Beziehungen von der Form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{stehen, wo die $c_{iks}$ Constanten bedeuten.}

Die Betrachtungen, die uns jetzt zu diesem Satze geführt haben, stehen in sehr enger Beziehung zu denen, die im zweiten Theile des vorigen Paragraphen benutzt worden sind. Wir begnügen uns jedoch, darauf hinzuweisen.

Schliesslich wollen wir noch an das merkwürdige Theorem~45 auf S.~258 von Abschn. I erinnern. Dieses Theorem sagt aus, dass
\Folio{597}{Kapitel 25}{lie-III-later}{\PrintNumber{597}{597}}die Schaar $S_{(e)}$ der $\infty^r$ Transformationen \hyperlink{lie-tg-III-de-Kap-25-Eq-66}{(66)} stets dann, und wir können hinzufügen: nur dann eine $r$-gliedrige Gruppe bildet, wenn auch jede Transformation von der Form: $S_{(\varepsilon)}^{-1} S_{(e)} S_{(\varepsilon)}$ der Schaar (66) angehört. Es ist aber leicht zu sehen, dass diese Bedingung darauf hinauskommt, dass die $r$ unabhängigen Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-70}{(70)} ein $r$-gliedriges vollständiges System bilden.

In der That, wenn die Schaar (66) die bewusste Eigenschaft hat, so gilt dasselbe auch von der Schaar (67), das heisst: wenn wir die Transformation \hyperlink{lie-tg-III-de-Kap-25-Eq-67}{(67)} mit $T_{(e)}$ bezeichnen, so gehört auch jede Transformation von der Form: $T_{(\varepsilon)}^{-1} T_{(e)} T_{(\varepsilon)}$ der Schaar (67) an. Erinnern wir uns nun, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-67}{(67)} die endlichen Gleichungen der $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \lambda_k W_k f$ darstellen, so ergiebt sich, dass jede endliche Transformation einer jeden eingliedrigen Gruppe: $\Sigma \lambda_k W_k f$ den Raum $x_i^{(\mu)}$ so transformirt, dass die Bahncurven der $\infty^{r-1}$ eingliedrigen Gruppen: $\Sigma \varrho_k W_k f$ unter einander vertauscht werden, das aber ist gleichbedeutend damit, dass die $r$ unabhängigen Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-70}{(70)} ein $r$-gliedriges vollständiges System bilden.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{115}

Wir kommen zu dem dritten Fundamentalsatze, der das Theorem~27 auf S.~170 und den Satz~1 auf S.~297 von Abschn. I zusammenfasst. Wir sprechen ihn zunächst aus:

\par\medskip\noindent\satz*{Dritter Fundamentalsatz.} \textit{Sind:}
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
\textit{unabhängige infinitesimale Transformationen einer $r$-gliedrigen Gruppe in den Veränderlichen $x_1 \ldots x_n$, bestehen also Relationen von der Form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r},
\end{equation}
\textit{so erfüllen die $r^3$ Constanten $c_{iks}$, die die Zusammensetzung der betreffenden Gruppe bestimmen, die Gleichungen:}
\hypertarget{lie-tg-III-de-Kap-25-Eq-72}{}
\begin{equation}\tag{72}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} \{ c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s} \} = 0 \\
\range{i, k, j, s = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}

\textit{Kennt man umgekehrt $r^3$ Constanten $c_{iks}$, die den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-72}{(72)} genügen, so giebt es stets, wenn man die Zahl $n$ genügend gross wählt, in $n$ Veränderlichen: $x_1 \ldots x_n$ $r$ unabhängige infinitesimale Transformationen:}
\Folio{598}{Kapitel 25}{lie-III-later}{\PrintNumber{598}{598}}\textit{$X_1 f \ldots X_r f$, die gerade in den Beziehungen (52) stehen und also eine $r$-gliedrige Gruppe von der gegebenen Zusammensetzung $c_{iks}$ erzeugen.}

Der erste Theil dieses Satzes kann nicht einfacher bewiesen werden, als es auf S.~169 von Abschn. I geschehen ist, nämlich durch Einsetzen der Werthe:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f
\]
in die Identitäten:
\begin{gather*}
(X_i X_k) + (X_k X_i) = 0 \\
((X_i X_k) X_j) + ((X_k X_j) X_i) + ((X_j X_i) X_k) = 0,
\end{gather*}
die beide sehr leicht aus der Definition:
\[
(X_i X_k) = X_i X_k f - X_k X_i f
\]
des Klammerausdrucks folgen\EDNote{fn101}{598}{*)}{Die in Abschnitt I auf S. 95 gegebene einfache Begründung der speciellen \gesperrt{Jacobi}schen Identität rührt von \gesperrt{Engel} her.}.

Wir wenden uns daher gleich zu dem zweiten Theile des dritten Fundamentalsatzes, also zu dem Satze, dass zu jedem Systeme von $r^3$ Constanten $c_{iks}$, das die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-72}{(72)} erfüllt, $r$-gliedrige Gruppen von der Zusammensetzung $c_{iks}$ gehören.

Bei der Ausarbeitung des ersten Abschnitts sollte für diesen Satz der Beweis gegeben werden, den \gesperrt{Lie} in Bd. 25 der Math. Ann. auf S. 92 ff. mitgetheilt hatte. Während des Druckes stellte sich aber heraus, dass dieser Beweis nicht in allen Fällen anwendbar war. Er beruhte nämlich auf der Bildung einer linearen homogenen Gruppe von der Zusammensetzung $c_{iks}$, aber diese lineare homogene Gruppe\EDNote{fn102}{598}{**)}{Die Lücke der betreffenden Auseinandersetzungen in den Math. Ann. Bd. 25, S. 92 ff. beruht darauf, dass eine $r$-gliedrige Gruppe $X_1 f \ldots X_r f$ und ihre adjungirte Gruppe $E_1 f \ldots E_r f$ zwar immer isomorph, \textit{aber nicht immer holoedrisch isomorph} sind. Hieraus folgt, dass der an jener Stelle gegebene Beweis des Satzes, \textit{dass jede $r$-gliedrige Gruppe mit einer linearen homogenen Gruppe gleichzusammengesetzt} ist, nicht allgemein gültig ist. Wir bezweifeln jedoch keineswegs, dass der soeben formulirte Satz ausnahmelos richtig ist, es ist uns aber nicht gelungen einen Beweis zu finden, der alle Möglichkeiten umfasst. Dass unser Satz jedenfalls für alle Transformationsgruppen in zwei Veränderlichen besteht, ergiebt sich ohne weiteres. Wir halten es für richtig, ausdrücklich darauf hinzuweisen, dass ein allgemein gültiger Beweis dieses Satzes, der gelegentlich auch von andrer Seite benutzt worden ist, noch fehlt. Ist es uns auch gelungen, die hier besprochene Lücke in \gesperrt{Lies} älteren Untersuchungen durch andere Hülfsmittel auszufüllen, so ist es doch aus vielen Gründen wünschenswerth, dass die Frage, ob es lineare homogene Gruppen von allen möglichen Zusammensetzungen giebt, definitiv entschieden werde.} war unter Umständen blos meroedrisch isomorph mit den $r$-gliedrigen Gruppen von der Zusammensetzung $c_{iks}$. Da nun damals bereits für
\Folio{599}{Kapitel 25}{lie-III-later}{\PrintNumber{599}{599}}den zweiten Abschnitt ein viel allgemeinerer Satz abgeleitet war, der den hier in Rede stehenden Satz als besondern Fall umfasste, so wurde vorgezogen, den Satz über die Existenz von Gruppen von gegebener Zusammensetzung im ersten Abschnitte ohne Beweis mitzutheilen (s. das. S.~297) und den Beweis erst im zweiten Abschnitte zu erbringen. Dort findet mau jenen allgemeineren Satz in Kapitel~13 und seine Anwendung auf den vorliegenden besondern Fall in Kap.~17.

\gesperrt{Lie} hat den allgemeinen Satz des Kapitels~13 von Abschn. II und den daraus folgenden Satz, der uns hier am nächsten angeht, zuerst 1888 mit ausgeführtem Beweis veröffentlicht\EDNote{fn103}{599}{*)}{Ges. d. Wiss. zu Kristiania 1888; ohne Beweis sind diese Sätze auch in den Leipz. Ber. von 1888 mitgetheilt (S.~14 f.).}. Ohne \gesperrt{Lies} Beweis des letzten Satzes zu kennen, zeigte Herr \gesperrt{Schur} später auf anderm Wege, dass zu jedem Systeme von $c_{iks}$, das die Relationen \hyperlink{lie-tg-III-de-Kap-25-Eq-72}{(72)} erfüllt, $r$-gliedrige Gruppen von der Zusammensetzung $c_{iks}$ gefunden werden können, er stellte nämlich die infinitesimalen Transformationen derartiger Gruppen durch gewöhnliche Potenzreiben dar\EDNote{fn104}{599}{**)}{Leipz. Ber. 1889, S.~229 ff. u. Math. Ann. Bd. 35, S. 179. Herr \gesperrt{Schur} hat mittlerweile (Math. Ann. Bd. 41, S. 529, Anm.) ausdrücklich darauf hingewiesen, dass \gesperrt{Lie} auch in Bezug auf den Beweis die Priorität hat.}. Dieser Beweis, den Herr \gesperrt{Schur} mittlerweile sehr wesentlich vereinfacht hat, ist gewiss von grossem Interesse, dafür hat aber der von \gesperrt{Lie} gegebene den Vorzug, dass die Bestimmung aller Gruppen von gegebener Zusammensetzung direct auf die Integration \textit{gewöhnlicher} Differentialgleichungen zurückgeführt wird, was bei Herrn \gesperrt{Schur} nicht geschieht; dazu kommt, dass die \gesperrt{Lie}sche Methode zugleich ein viel umfassenderes Problem erledigt; \gesperrt{Lies} Betrachtungen stellen u. A., wie wir später zeigen, die \textit{Tragweite der Jacobischen Identität} genau fest.

Wenn wir jetzt von Neuem auf den Beweis des zweiten Theils unsers dritten Fundamentalsatzes eingehen, so hat das folgenden Grund: Der in Abschnitt II gegebene Beweis beruht auf der Theorie der Functionengruppen und insbesondere auf der Bestimmung aller Functionengruppen von gegebener Zusammensetzung. Dadurch wird der Anschein erweckt, als ob es zum Verständnisse des Beweises erforderlich sei, die Theorie der Functionengruppen und der Berührungstransformationen zu kennen. Dem ist aber nicht so, vielmehr lässt sich der Beweis sehr gut so führen, dass von diesen Theorien gar nichts benutzt wird. Wir werden daher wenigstens andeuten, wie das zu machen ist.

Wir denken uns also $r^3$ Constanten $c_{iks}$ gegeben, die den \Folio{600}{Kapitel 25}{lie-III-later}{\PrintNumber{600}{600}}Bedingungen \hyperlink{lie-tg-III-de-Kap-25-Eq-72}{(72)} genügen und versuchen $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ zu bestimmen, die in den Beziehungen (52) stehen.

Wir wählen irgend $r$ Grössen: $H_1 \ldots H_r$ zu unabhängigen Veränderlichen und setzen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-73}{}
\begin{equation}\tag{73}
\sum_{1}^{r}{}^{s} c_{iks} H_s = |H_i H_k| \range{i, k = 1 \ldots r}.
\end{equation}
Für das Symbol $|H_i H_k|$ bestehen dann wegen der Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-72}{(72)} die Identitäten:
\hypertarget{lie-tg-III-de-Kap-25-Eq-74}{}
\begin{equation}\tag{74}
\left\{
\begin{gathered}
|H_i H_k| + |H_k H_i| \equiv 0 \\
||H_i H_k| H_j| + ||H_k H_j| H_i| + ||H_j H_i| H_k| \equiv 0 \\
\range{i, k, j = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}
Sind ferner $U$ und $V$ irgend zwei beliebige Functionen von $H_1 \ldots H_r$, so setzen wir:
\hypertarget{lie-tg-III-de-Kap-25-Eq-75}{}
\begin{equation}\tag{75}
\left\{
\begin{aligned}
|UV| &= \sum_{ik}^{1 \ldots r} |H_i H_k| \frac{\partial U}{\partial H_i} \frac{\partial V}{\partial H_k} \\
     &= \sum_{ik}^{1 \ldots r} \left\{ \sum_{1}^{r}{}^{s} c_{iks} H_s \right\} \frac{\partial U}{\partial H_i} \frac{\partial V}{\partial H_k}.
\end{aligned}
\right.
\end{equation}

Das hierdurch definirte Symbol: $|UV|$ genügt erstens der Identität:
\hypertarget{lie-tg-III-de-Kap-25-Eq-76}{}
\begin{equation}\tag{76}
|UV| + |VU| \equiv 0
\end{equation}
und zweitens, wenn $W$ irgend eine dritte Function von $H_1 \ldots H_r$ bezeichnet, der Identität:
\hypertarget{lie-tg-III-de-Kap-25-Eq-77}{}
\begin{equation}\tag{77}
||UV| W| + ||VW| U| + ||WU| V| \equiv 0,
\end{equation}
die der \gesperrt{Jacobi}schen Identität analog ist. Das erste leuchtet unmittelbar ein und das zweite beweist man genau so wie auf S.~236 f. von Abschn. II, indem man nämlich zunächst zeigt, dass die Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-77}{(77)} für: $U = H_i$, $V = H_k$ bei beliebigem $W$ besteht, dann dass sie für: $U = H_i$ bei beliebigen $V$ und $W$ und endlich, dass sie bei beliebigen $U$, $V$, $W$ erfüllt ist.

Mit Berücksichtigung von \hyperlink{lie-tg-III-de-Kap-25-Eq-76}{(76)} lässt sich die Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-77}{(77)} auch schreiben:
\hypertarget{lie-tg-III-de-Kap-25-Eq-78}{}
\begin{equation}\tag{78}
|U |VW|| - |V |UW|| \equiv ||UV| W|.
\end{equation}
Setzt man daher: $U = H_i$, $V = H_k$ und $W = f$, so ergiebt sich wegen \hyperlink{lie-tg-III-de-Kap-25-Eq-73}{(73)}:
\hypertarget{lie-tg-III-de-Kap-25-Eq-79}{}
\begin{equation}\tag{79}
|H_i |H_k f|| - |H_k |H_i f|| \equiv \sum_{1}^{r}{}^{s} c_{iks} |H_s f|;
\end{equation}
\Folio{601}{Kapitel 25}{lie-III-later}{\PrintNumber{601}{601}}die $r$ infinitesimalen Transformationen:
\[
|H_k f| = A_k f \range{k = 1 \ldots r}
\]
in den $r$ Veränderlichen: $H_1 \ldots H_r$ stehen somit in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-80}{}
\begin{equation}\tag{80}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r}.
\end{equation}
Wären also: $A_1 f \ldots A_r f$ von einander unabhängig, so hätten wir bereits, ohne Integration, eine $r$-gliedrige Gruppe von der gegebenen Zusammensetzung.

Aber freilich brauchen: $A_1 f \ldots A_r f$ nicht immer von einander unabhängig zu sein; sind sie es nicht, so erzeugen sie zwar eine Gruppe, aber diese Gruppe ist nur meroedrisch isomorph mit der gesuchten $r$-gliedrigen Gruppe von der Zusammensetzung $c_{iks}$. Tritt dieser Fall ein, so müssen wir andre Mittel und Wege finden, um unsre Aufgabe zu erledigen.

Uebrigens ist uns die Gruppe: $A_1 f \ldots A_r f$ nicht unbekannt, sie ist die zur adjungirten dualistische Gruppe, die wir in Kap.~19 von Abschn. II eingehend untersucht haben.

Um nun in jedem Falle eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ angeben zu können, versuchen wir zunächst $r$ solche von einander unabhängige Functionen: $U_1 \ldots U_r$ von $H_1 \ldots H_r$ zu bestimmen, dass die Ausdrücke: $|U_i U_k|$ möglichst einfach, also entweder $= 0$ oder $= 1$ werden. Das erreichen wir genau in derselben Weise wie in Abschn. II auf S. 238---240, wir wollen daher die dortigen Entwicklungen, die von der Theorie der Berührungstransformationen ganz unabhängig sind, nicht noch einmal wiederholen und nur ihr Ergebniss mittheilen: Es gelingt durch Integration einer Reihe von Systemen simultaner gewöhnlicher Differentialgleichungen\EDNote{fn105}{601}{*)}{von denen das erste in unserm Falle sogar linear und homogen ist und lauter constante Coefficienten hat.} $r = 2m + q$ unabhängige Functionen: $P_1 \ldots P_{m+q}$, $X_1 \ldots X_m$ von $H_1 \ldots H_r$ zu bestimmen, die in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-81}{}
\begin{equation}\tag{81}
\left\{
\begin{gathered}
|P_\mu P_\tau| = |P_\mu X_\nu| = |X_\pi X_\nu| = 0 \quad {\scriptstyle(\mu \neq \nu)} \qquad |P_\nu X_\nu| = 1 \\
\range{\mu, \tau = 1 \ldots m + q;\; \nu, \pi = 1 \, \ldotp\;\ldotp \, m}
\end{gathered}
\right.
\end{equation}
stehen.

Denkt man sich jetzt umgekehrt: $H_1 \ldots H_r$ als Functionen von: $P_1 \ldots P_{m+q}$, $X_1 \ldots X_m$ ausgedrückt:
\hypertarget{lie-tg-III-de-Kap-25-Eq-82}{}
\begin{equation}\tag{82}
H_k = \Omega_k(P_1 \ldots P_{m+q},\; X_1 \ldots X_m) \range{k = 1 \ldots r},
\end{equation}
so ergiebt sich (vgl. Abschn. II, S. 241):
\Folio{602}{Kapitel 25}{lie-III-later}{\PrintNumber{602}{602}}
\hypertarget{lie-tg-III-de-Kap-25-Eq-83}{}
\begin{equation}\tag{83}
\left\{
\begin{aligned}
|H_i H_k| = |\Omega_i \Omega_k| &= \sum_{1}^{m}{}^{\mu} \left( \frac{\partial \Omega_i}{\partial P_\mu} \frac{\partial \Omega_k}{\partial X_\mu} - \frac{\partial \Omega_i}{\partial X_\mu} \frac{\partial \Omega_k}{\partial P_\mu} \right) \\
&= \sum_{1}^{r}{}^{s} c_{iks} \Omega_s
\end{aligned}
\right.
\end{equation}
und ausserdem, wenn $f$ eine beliebige Function von $H_1 \ldots H_r$ bedeutet:
\[
|H_i f| = |\Omega_i f| = \sum_{1}^{m}{}^{\mu} \left( \frac{\partial \Omega_i}{\partial P_\mu} \frac{\partial f}{\partial X_\mu} - \frac{\partial \Omega_i}{\partial X_\mu} \frac{\partial f}{\partial P_\mu} \right) = \overline{B}_i f.
\]
Hier stellt der Ausdruck: $\overline{B}_i f$ die infinitesimale Transformation in den Veränderlichen: $X_1 \ldots X_m$, $P_1 \ldots P_{m+q}$ dar, die aus der infinitesimalen Transformation $|H_i f|$ entsteht, wenn man an Stelle der $H$ vermöge \hyperlink{lie-tg-III-de-Kap-25-Eq-82}{(82)} die neuen Veränderlichen $X, P$ einführt. Mit Berücksichtigung von \hyperlink{lie-tg-III-de-Kap-25-Eq-79}{(79)} ergiebt sich daher, dass die $\overline{B}_i f$ in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-84}{}
\begin{equation}\tag{84}
(\overline{B}_i \overline{B}_k) = \sum_{1}^{r}{}^{s} c_{iks} \overline{B}_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen.

Hiermit ist freilich anscheinend noch nicht viel gewonnen, denn unter den infinitesimalen Transformationen: $\overline{B}_1 f \allowbreak{}\ldots \overline{B}_r f$ befinden sich offenbar genau so viele von einander unabhängige wie unter: $|H_1 f| \ldots |H_r f|$, also haben wir noch immer keine in allen Fällen ausreireichende Darstellung für eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$. Aber dafür ist es jetzt sehr leicht, zu einer solchen Darstellung zu gelangen, wir brauchen nämlich blos die infinitesimalen Transformationen: $\overline{B}_i f$ durch Hinzunahme neuer Veränderlicher zu erweitern, um $r$ unabhängige infinitesimale Transformationen zu erhalten, die in den verlangten Beziehungen (52) stehen.

Bei den infinitesimalen Transformationen: $\overline{B}_i f$ werden unter den Veränderlichen: $X_1 \ldots X_m$, $P_1 \ldots P_{m+q}$ nur $X_1 \ldots X_m$, $P_1 \ldots P_m$ transformirt. Da nun in dem Bildungsgesetze der $B_i f$ eine gewisse Reciprocität zwischen $P_1 \ldots P_m$ und $X_1 \ldots X_m$ unverkennbar ist, so liegt es recht nahe, $q$ Veränderliche: $X_{m+1} \allowbreak{}\ldots X_{m+q}$ hinzuzufügen, die in $\Omega_1 \allowbreak{}\ldots \Omega_r$ nicht vorkommen, und diese Veränderlichen den $P_{m+1} \allowbreak{}\ldots P_{m+q}$ in derselben Weise entsprechen zu lassen, wie $X_1 \ldots X_m$ den $P_1 \ldots P_m$ entsprechen. Mit andern Worten: es liegt nahe, in den $2(m + q)$ Veränderlichen: $X_1 \ldots X_{m+q}$, $P_1 \ldots P_{m+q}$ die $r$ infinitesimalen Transformationen:
\[
B_i f = \sum_{1}^{m+q}{}^{j} \left( \frac{\partial \Omega_i}{\partial P_j} \frac{\partial f}{\partial X_j} - \frac{\partial \Omega_i}{\partial X_j} \frac{\partial f}{\partial P_j} \right) \range{i = 1 \ldots r}
\]
\Folio{603}{Kapitel 25}{lie-III-later}{\PrintNumber{603}{603}}zu bilden und zu untersuchen, ob die nicht etwa in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-85}{}
\begin{equation}\tag{85}
(B_i B_k) = \sum_{1}^{r}{}^{s} c_{iks} B_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen und von einander unabhängig sind. Wir werden sehen, dass man damit das Richtige getroffen hat.

In der That, da $\Omega_1 \allowbreak{}\ldots \Omega_r$ von $X_{m+1} \allowbreak{}\ldots X_{m+q}$ frei sind, so lassen sich die infinitesimalen Transformationen $B_i f$ auch so schreiben:
\[
B_i f = \overline{B}_i f + \sum_{1}^{q}{}^{\tau} \frac{\partial \Omega_i}{\partial P_{m+\tau}} \frac{\partial f}{\partial X_{m+\tau}}.
\]
Da $X_{m+1} \ldots X_r$ in den Coefficienten von: $B_1 f \ldots B_r f$ nicht vorkommen und da: $P_{m+1} \ldots P_r$ bei: $B_1 f \ldots B_r f$ gar nicht transformirt werden, so ergiebt sich:
\[
(B_i B_k) = (\overline{B}_i \overline{B}_k) + \sum_{1}^{q}{}^{\tau} \left( \overline{B}_i \frac{\partial \Omega_k}{\partial P_{m+\tau}} - \overline{B}_k \frac{\partial \Omega_i}{\partial P_{m+\tau}} \right) \frac{\partial f}{\partial X_{m+\tau}}.
\]
Nun aber ist augenscheinlich:
\begin{align*}
\overline{B}_i \frac{\partial \Omega_k}{\partial P_{m+\tau}} - \overline{B}_k \frac{\partial \Omega_i}{\partial P_{m+\tau}} &= \frac{\partial}{\partial P_{m+\tau}} \sum_{1}^{m}{}^{\mu} \left( \frac{\partial \Omega_i}{\partial P_\mu} \frac{\partial \Omega_k}{\partial X_\mu} - \frac{\partial \Omega_i}{\partial X_\mu} \frac{\partial \Omega_k}{\partial P_\mu} \right) \\
&= \sum_{1}^{r}{}^{s} c_{iks} \frac{\partial \Omega_s}{\partial P_{m+\tau}},
\end{align*}
wegen \hyperlink{lie-tg-III-de-Kap-25-Eq-83}{(83)}, berücksichtigt man daher noch die Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-84}{(84)}, so sieht man unmittelbar, dass: $B_1 f \ldots B_r f$ wirklich in den Beziehungen (85) stehen.

Schliesslich ist auch leicht zu zeigen, dass $B_1 f \ldots B_r f$ von einander unabhängig sind. Wären sie es nämlich nicht, so müsste es möglich sein, $r$ solche nicht verschwindende Constanten $e_1 \ldots e_r$ anzugeben, dass der Ausdruck:
\[
\sum_{1}^{r}{}^{i} e_i B_i f
\]
für jede Function $f$ der $2m + 2q$ Veränderlichen: $P_1 \ldots P_{m+q}$, $X_1 \ldots X_{m+q}$ identisch verschwände. Setzte man daher für $f$ der Reihe nach die Werthe: $P_1 \ldots P_{m+q}$, $X_1 \ldots X_{m+q}$ ein, so müssten die $2m + 2q$ Ausdrücke:
\[
\sum_{1}^{r}{}^{i} e_i \frac{\partial \Omega_i}{\partial P_j}, \quad \sum_{1}^{r}{}^{i} e_i \frac{\partial \Omega_i}{\partial X_j} \range{j = 1 \ldots m + q}
\]
alle identisch verschwinden, $\Sigma e_i \Omega_i$ wäre also eine blose Constante; das aber ist unmöglich, da $\Omega_1 \allowbreak{}\ldots \Omega_r$ unabhängige Functionen der $2m + q = r$ Veränderlichen: $P_1 \ldots P_{m+q}$, $X_1 \ldots X_m$ sind.

\Folio{604}{Kapitel 25}{lie-III-later}{\PrintNumber{604}{604}}
Demnach sind: $B_1 f \ldots B_r f$ unabhängige infinitesimale Transformationen, die in den Beziehungen (85) stehen und infolgedessen eine $r$-gliedrige Gruppe von der gegebenen Zusammensetzung $c_{iks}$ erzeugen. Unsre Aufgabe ist also gelöst und zwar ohne die Theorie der Berührungstransformationen und der Functionengruppen zu benutzen. Freilich ist nicht zu leugnen, dass die ganze Entwicklung bei Benutzung dieser Theorien durchsichtiger und naturgemässer wird; dagegen wird sie nicht wesentlich kürzer, denn nur der Beweis, dass: $B_1 f \ldots B_r f$ eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ erzeugen, ist hier etwas länger als in Abschnitt II, wo wir von der allgemeinen \gesperrt{Jacobi}schen Identität Gebrauch machen konnten.

Wir wollen noch eine bemerkenswerthe Form erwähnen, auf die die gefundene Gruppe: $B_1 f \ldots B_r f$ gebracht werden kann. Führt man nämlich in $B_1 f \ldots B_r f$ an Stelle von: $X_1 \ldots X_{m+q}$, $P_1 \ldots P_{m+q}$ die $r + q = 2m + 2q$ unabhängigen Veränderlichen: $H_1 \ldots H_r$, $X_{m+1} \allowbreak{}\ldots X_{m+q}$ ein, so ergiebt sich:
\[
B_i f = \sum_{1}^{r}{}^{k} |H_i H_k| \frac{\partial f}{\partial H_k} + \sum_{1}^{q}{}^{\tau} \left[ \frac{\partial \Omega_i}{\partial P_{m+\tau}} \right] \frac{\partial f}{\partial X_{m+\tau}} \range{i = 1 \ldots r},
\]
wo die eckige Klammer andeuten soll, dass: $X_1 \ldots X_m$, $P_1 \ldots P_{m+q}$ durch $H_1 \ldots H_r$ auszudrücken sind. Diese Form der Gruppe: $B_1 f \ldots B_r f$ zeigt unmittelbar, dass es in $r + q$ Veränderlichen eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ giebt, bei der die $r$ Veränderlichen: $H_1 \ldots H_r$ für sich transformirt werden und zwar durch die lineare homogene Gruppe:
\[
A_i f = \sum_{1}^{r}{}^{k} |H_i H_k| \frac{\partial f}{\partial H_k} \range{i = 1 \ldots r},
\]
die zu der adjungirten Gruppe der $r$-gliedrigen Gruppen von der Zusammensetzung $c_{iks}$ dualistisch ist.

Zum Schlusse noch ein paar Worte über die Entwicklungen des Kapitels~13 von Abschnitt II. Ausser ihrer Bedeutung für die Theorie der Gruppen von Berührungstransformationen und von Punkttransformationen zeichnen sich diese Entwicklungen auch noch dadurch aus, dass sie über die Tragweite der \gesperrt{Jacobi}schen Identität Aufschluss geben.

Sind $\varphi$, $\chi$ und $\psi$ irgend drei Functionen der $2n$ Veränderlichen: $x_1 \ldots x_n$, $p_1 \ldots p_n$ und setzt man:
\[
\sum_{1}^{n}{}^{\nu} \left( \frac{\partial \varphi}{\partial p_\nu} \frac{\partial \chi}{\partial x_\nu} - \frac{\partial \varphi}{\partial x_\nu} \frac{\partial \chi}{\partial p_\nu} \right) = (\varphi \chi),
\]
\Folio{605}{Kapitel 25}{lie-III-later}{\PrintNumber{605}{605}}so gilt für das Symbol: $(\quad)$ die Identität:
\hypertarget{lie-tg-III-de-Kap-25-Eq-86}{}
\begin{equation}\tag{86}
(\varphi \chi) + (\chi \varphi) \equiv 0
\end{equation}
und ausserdem noch die \gesperrt{Jacobi}sche Identität:
\hypertarget{lie-tg-III-de-Kap-25-Eq-87}{}
\begin{equation}\tag{87}
\bigl((\varphi \chi)\psi\bigr) + \bigl((\chi \psi)\varphi\bigr) + \bigl((\psi \varphi)\chi\bigr) \equiv 0
\end{equation}
(s. Abschn. II, S. 171, Satz~1).

Will man die \gesperrt{Jacobi}sche Identität verallgemeinern, das heisst eine möglichst allgemeine Identität aufstellen, von der die \gesperrt{Jacobi}sche Identität ein besonderer Fall ist, so liegt es am nächsten, davon auszugehen, dass der Ausdruck $(\varphi \chi)$ sowohl in den Differentialquotienten von $\varphi$ als in denen von $\chi$ linear und homogen ist und dass er bei Vertauschung von $\varphi$ und $\chi$ das Zeichen wechselt. Man wird sich daher aus zwei Functionen: $u$ und $v$ der $r$ Veränderlichen: $z_1 \ldots z_r$ einen Ausdruck:
\hypertarget{lie-tg-III-de-Kap-25-Eq-88}{}
\begin{equation}\tag{88}
|u v| = \sum_{ik}^{1 \ldots r} \omega_{ik} \frac{\partial u}{\partial z_i} \frac{\partial v}{\partial z_k}
\end{equation}
gebildet denken und nun versuchen, die $\omega_{ik}$ in allgemeinster Weise so zu bestimmen, dass erstens:
\hypertarget{lie-tg-III-de-Kap-25-Eq-89}{}
\begin{equation}\tag{89}
|u v| + |v u| \equiv 0
\end{equation}
ist und zweitens für je drei Functionen: $u$, $v$, $w$ von $z_1 \ldots z_r$ die Identität:
\hypertarget{lie-tg-III-de-Kap-25-Eq-90}{}
\begin{equation}\tag{90}
||u v|\, w| + ||v w|\, u| + ||w u|\, v| \equiv 0
\end{equation}
besteht.

Die Lösung dieser Aufgabe ergiebt sich unmittelbar aus Kap.~13 von Abschn. II.

Die Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-89}{(89)} besteht nämlich offenbar dann und nur dann, wenn die $\omega_{ik}$ den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-91}{}
\begin{equation}\tag{91}
\omega_{ik} + \omega_{ki} = 0 \range{i, k = 1 \ldots r}
\end{equation}
genügen. Andrerseits besteht die Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-90}{(90)} jedenfalls nur dann für beliebige Functionen: $u$, $v$, $w$, wenn sie für: $u = z_i$, $v = z_k$, $w = z_j$ erfüllt ist, wenn also die $\omega_{ik}$ die Bedingungen:
\hypertarget{lie-tg-III-de-Kap-25-Eq-92}{}
\begin{equation}\tag{92}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{s} \left( \omega_{sj} \frac{\partial \omega_{ik}}{\partial z_s} + \omega_{si} \frac{\partial \omega_{kj}}{\partial z_s} + \omega_{sk} \frac{\partial \omega_{ji}}{\partial z_s} \right) = 0 \\
\range{i, k, j = 1 \ldots r}
\end{gathered}\right.
\end{equation}
befriedigen. Aus S.~237, Satz~2 von Abschn. II geht aber hervor, dass jedesmal, wenn die $r^2$ Functionen $\omega_{ik}$ den Bedingungen \hyperlink{lie-tg-III-de-Kap-25-Eq-91}{(91)} und (92) genügen, zwischen drei beliebigen Functionen: $u$, $v$, $w$ von $z_1 \ldots z_r$ die Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-90}{(90)} besteht. Es bleibt also nur noch übrig, alle Systeme
\Folio{606}{Kapitel 25}{lie-III-later}{\PrintNumber{606}{606}}von $r^2$ Functionen $\omega_{ik}$ anzugeben, die den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-91}{(91)} und (92) genügen.

Um das zu erreichen, bemerken wir, dass nach Kap.~13 von Abschn. II zu jedem System von $r^2$ Functionen $\omega_{ik}$, das den Gleichungen \hyperlink{lie-tg-III-de-Kap-25-Eq-91}{(91)} und (92) genügt, $r$-gliedrige Functionengruppen gehören, die gerade die durch die $\omega_{ik}$ bestimmte Zusammensetzung haben, und dass jede solche Functionengruppe durch eine Berührungstransformation auf die Form: $p_1 \ldots p_{m+q}$, $x_1 \ldots x_m$ ($2m + q = r$) gebracht werden kann. Hieraus ergiebt sich, dass man alle Functionensysteme $\omega_{ik}$ von der verlangten Beschaffenheit folgendermassen erhalten kann:

Man wählt die beiden ganzen positiven Zahlen $m$ und $q$ in allgemeinster Weise so, dass $2m + q = r$ wird, ohne dabei auszuschliessen, dass entweder $m$ oder $q$ verschwindet. Sodann wählt man in allgemeinster Weise $r$ unabhängige Functionen: $z_1 \ldots z_r$ von $p_1 \ldots p_{m+q}$, $x_1 \ldots x_m$ und berechnet die Functionen:
\[
(z_i z_k)_{xp} = \omega_{ik}(z_1 \ldots z_r) \range{i, k = 1 \ldots r}.
\]
Die so gefundenen Functionen $\omega_{ik}$ sind die allgemeinsten von der verlangten Beschaffenheit. Damit ist dann zugleich auch das allgemeinste Symbol (88) gefunden, das der Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-89}{(89)} und der verallgemeinerten \gesperrt{Jacobi}schen Identität \hyperlink{lie-tg-III-de-Kap-25-Eq-90}{(90)} genügt.

Uebrigens sind die Ausdrücke von der Form (88) noch nicht die allgemeinsten, die eine der \gesperrt{Jacobi}schen analoge Identität erfüllen. Man erhält noch allgemeinere, wenn man verlangt, dass $|u v|$ sowohl in $u$ und seinen Differentialquotienten als in $v$ und seinen Differentialquotienten homogen sei. Ein Beispiel hierfür liefert das in Abschn. II auf S. 320 eingeführte Symbol:
\begin{gather*}
\{U V\} = \sum_{1}^{n}{}^{\nu} \left( \frac{\partial U}{\partial p_\nu} \left( \frac{\partial V}{\partial x_\nu} + p_\nu \frac{\partial V}{\partial z} \right) - \frac{\partial V}{\partial p_\nu} \left( \frac{\partial U}{\partial x_\nu} + p_\nu \frac{\partial U}{\partial z} \right) \right) - {} \\
{} - \left( U \frac{\partial V}{\partial z} - V \frac{\partial U}{\partial z} \right),
\end{gather*}
für das ebenfalls eine Identität von der Form (90) besteht (a. a. O. S.~536). Wir wollen aber darauf nicht weiter eingehen.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{607}{Kapitel 26}{lie-III-later}{\PrintNumber{607}{607}}
\LieKapitel{lie-tg-III-de}{26}{Die Ueberführung der endlichen Gleichungen einer $r$-gliedrigen Gruppe in ihre kanonische Form.}{Kapitel 26. Die Ueberführung der endlichen Gleichungen einer r-gliedrigen Gruppe in ihre kanonische Form.}

Es seien:
\hypertarget{lie-tg-III-de-Kap-26-Eq-1}{}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
die endlichen Gleichungen einer $r$-gliedrigen Gruppe, die von den $r$ unabhängigen infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-2}{}
\begin{equation}\tag{2}
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\end{equation}
erzeugt ist. Diese endlichen Gleichungen können unbegränzt viele verschiedene Formen erhalten, denn man kann nicht blos an Stelle von $x_1 \ldots x_n$ beliebige neue Coordinaten einführen, sondern auch an Stelle der $a$ irgend $r$ unabhängige Functionen von ihnen als neue Parameter.

Wir beschäftigen uns hier nur mit den verschiedenen Formen, die die endlichen Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} unsrer Gruppe durch Einführung neuer \textit{Parameter} erhalten können. Unter diesen Formen giebt es nämlich eine ausgezeichnete, die \textit{kanonische} Form (s. Abschn. I, S. 171) und die wollen wir jetzt näher betrachten.

Man findet die \textit{kanonische} Form folgendermassen: man bilde das simultane System:
\hypertarget{lie-tg-III-de-Kap-26-Eq-3}{}
\begin{equation}\tag{3}
\frac{dx_1'}{\displaystyle\sum_{k}^{1 \ldots r} \lambda_k \xi_{k1}'} = \cdots = \frac{dx_n'}{\displaystyle\sum_{k}^{1 \ldots r} \lambda_k \xi_{kn}'} = dt,
\end{equation}
wo für $\xi_{ki}(x_1' \allowbreak{}\ldots x_n')$ kurz $\xi_{ki}'$ geschrieben ist, und integrire es unter Zugrundelegung der Anfangsbedingungen: $x_1' = x_1,\allowbreak{} \ldots,\allowbreak{} x_n' = x_n$ für $t = 0$. Die so erhaltenen Integralgleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-4}{}
\begin{equation}\tag{4}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n}
\end{equation}
sind die gewünschte kanonische Form. Da diese Integralgleichungen die Grössen: $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ nur in den Verbindungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-5}{}
\begin{equation}\tag{5}
\lambda_1 t = u_1, \ldots, \lambda_r t = u_r
\end{equation}
enthalten, so lassen sie sich auch schreiben:
\hypertarget{lie-tg-III-de-Kap-26-Eq-6}{}
\begin{equation}\tag{6}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; u_1 \ldots u_r) \range{i = 1 \ldots n}.
\end{equation}
Je nach Bedarf wird man bald die eine, bald die andre Darstellung der kanonischen Form vorziehen.

\Folio{608}{Kapitel 26}{lie-III-later}{\PrintNumber{608}{608}}
Was die kanonische Form vor den andern Formen der endlichen Gleichungen einer $r$-gliedrigen Gruppe auszeichnet, ist zunächst der Umstand, dass in der kanonischen Form die $\infty^{r-1}$ eingliedrigen Gruppen, aus denen die Gruppe besteht, deutlich hervortreten; ertheilt man nämlich in den Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-4}{(4)} den Grössen: $\lambda_1 \allowbreak{}\ldots \lambda_r$ feste Werthe, während man $t$ willkürlich lässt, so erhält man die $\infty^1$ Transformationen einer eingliedrigen Gruppe, und lässt man $\lambda_1 \allowbreak{}\ldots \lambda_r$ nach und nach alle möglichen Werthe annehmen, so bekommt man überhaupt alle eingliedrigen Gruppen, die der $r$-gliedrigen Gruppe angehören.

Aber die kanonische Form ist unter den möglichen Formen der Gruppe (1) keineswegs die einzige, der diese Eigenschaft zukommt, denn führt man in \hyperlink{lie-tg-III-de-Kap-26-Eq-4}{(4)} an Stelle der $\lambda$ neue Parameter $\nu_1 \ldots \nu_r$ ein, die durch Gleichungen von der Form:
\[
\nu_k = \lambda_k \mathbin{.} \Omega_k \left( \frac{\lambda_1}{\lambda_r},\; \cdot\;\cdot\;\cdot\;\cdot,\; \frac{\lambda_{r-1}}{\lambda_r} \right) \range{k = 1 \ldots r}
\]
bestimmt sind, so erhält man offenbar wieder eine Form der Gruppe (1), bei der jedem Werthsystem: $\nu_1 \ldots \nu_r$ eine eingliedrige Untergruppe entspricht. Vollständig charakterisirt wird daher die kanonische Form durch die besprochene Eigenschaft noch nicht.

Wirklich charakteristisch für die kanonische Form ist nun aber die Eigenschaft, dass in der kanonischen Form (6) der Gruppe (1) jede continuirliche Untergruppe dieser Gruppe durch lineare homogene Gleichungen zwischen $u_1 \ldots u_r$ bestimmt werden kann und dass man, wenn man vermöge dieser Gleichungen gewisse von den $u$ durch die übrigen willkürlich bleibenden ausdrückt, zugleich die betreffende Untergruppe in der kanonischen Form erhält. Diese uns schon aus Abschn. I bekannte Eigenschaft der kanonischen Form (s. das. Kap.~12 u. Kap.~16, S.~279) hat darin ihren Grund, dass einerseits jedes System von linearen homogenen Gleichungen zwischen $u_1 \ldots u_r$ unter den $\infty^{r-1}$ eingliedrigen Gruppen der Gruppe (1) ein ebenes Bündel von eingliedrigen Gruppen ausscheidet, das heisst eine Schaar von eingliedrigen Gruppen, deren infinitesimale Transformationen ein ebenes Bündel bilden, während andrerseits die eingliedrigen Gruppen \textit{jeder} endlichen continuirlichen Gruppe ein ebenes Bündel bilden.

Wenn wir sagen, dass die eben angegebene Eigenschaft für die kanonische Form der Gruppe (1) charakteristisch sei, so soll das heissen, dass jede Form der Gruppe, die diese Eigenschaft besitzt, eine kanonische Form der Gruppe ist. In Wahrheit giebt es nämlich unendlich viele verschiedene kanonische Formen der Gruppe (1), denn man erhält aus der kanonischen Form (6) stets wieder eine kanonische
\Folio{609}{Kapitel 26}{lie-III-later}{\PrintNumber{609}{609}}Form, wenn man an Stelle der $u$ durch irgend eine lineare homogene Transformation $r$ neue Parameter einführt, oder, was auf dasselbe hinauskommt, wenn man $X_1 f \ldots X_r f$ durch irgend $r$ andre unabhängige infinitesimale Transformationen der Gruppe ersetzt. Aber die kanonische Form (6) ist so beschaffen, dass sie \textit{nur} bei linearer homogener Transformation der Parameter wieder in eine kanonische Form übergeht, sie ist also \textit{eindeutig bestimmt}, wenn man solche Parametersysteme, die durch lineare homogene Transformationen aus einander hervorgehen, nicht als wesentlich verschieden ansieht.

Wir werden jetzt untersuchen, was für Operationen, insbesondere was für Integrationen erforderlich sind, um die kanonische Form einer $r$-gliedrigen Gruppe aufzustellen, sobald man irgend eine Form der endlichen Gleichungen dieser Gruppe kennt. Wir werden zeigen, dass dazu an Integrationen im ungünstigsten Falle nur eine Anzahl von Quadraturen erforderlich ist. Dieses wichtige Ergebniss werden wir sodann benutzen, um eine Reihe anderer bemerkenswerther Sätze abzuleiten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{116}

Wir denken uns also die endlichen Gleichungen einer $r$-gliedrigen Gruppe in irgend einer Form:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
vorgelegt. Unsre Aufgabe ist, an Stelle von $a_1 \ldots a_r$ solche neue Parameter $u_1 \ldots u_r$ einzuführen, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} in die kanonischen Gleichungen unsrer Gruppe übergehen.

Unser erster Schritt besteht darin, dass wir irgend $r$ unabhängige infinitesimale Transformationen unsrer Gruppe aufstellen. Zu diesem Zwecke bilden wir nach Anleitung von Abschn. I, S. 27---32 durch Differentiationen und Eliminationen die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-7}{}
\begin{equation}\tag{7}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a_1 \ldots a_r) \xi_{ji}(x_1' \ldots x_n') \range{i = 1 \ldots n;\; k = 1 \ldots r},
\end{equation}
die bei der Substitution: $x_1' = f_1,\allowbreak{} \ldots,\allowbreak{} x_n' = f_n$ identisch erfüllt werden. Da die Determinante der $\psi_{jk}(a)$ nicht identisch verschwindet, wie damals gezeigt worden ist, so lassen sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-7}{(7)} nach den $\xi_{ji}(x')$ auflösen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-8}{}
\begin{equation}\tag{8}
\xi_{ji}(x_1' \ldots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \ldots a_r) \frac{\partial x_i'}{\partial a_k} \range{j = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
und es sind nunmehr:
\Folio{610}{Kapitel 26}{lie-III-later}{\PrintNumber{610}{610}}\[
X_j f = \sum_{1}^{n}{}^{i} \xi_{ji}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{j = 1 \ldots r}
\]
$r$ von einander unabhängige infinitesimale Transformationen der $r$-gliedrigen Gruppe (1). Zugleich sind:
\[
A_j f = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \ldots a_r) \frac{\partial f}{\partial a_k} \range{j = 1 \ldots r}
\]
unabhängige infinitesimale Transformationen der zugehörigen Parametergruppe (s. Abschn. I, S. 401---406).

Wir erinnern daran, dass die Parametergruppe mit der Gruppe (1) gleichzusammengesetzt ist: wenn die Zusammensetzung der Gruppe (1) durch die Relationen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-9}{}
\begin{equation}\tag{9}
(X_i X_j) = \sum_{1}^{r}{}^{s} c_{ijs} X_s f \range{i, j = 1 \ldots r}
\end{equation}
bestimmt wird, so bestehen zwischen $A_1 f \ldots A_r f$ Relationen von derselben Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-10}{}
\begin{equation}\tag{10}
(A_i A_j) = \sum_{1}^{r}{}^{s} c_{ijs} A_s f \range{i, j = 1 \ldots r}
\end{equation}
mit denselben Coefficienten $c_{ijs}$.

Wie auf \mbox{\hyperlink{lie-tg-III-de-S-607}{S.~607}} gesagt wurde, kann jetzt die unbekannte kanonische Form (4) der Gruppe (1) dadurch gefunden werden, dass man das simultane System:
\begin{equation}\tag{3}
\frac{d x_1'}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{k1}'} = \cdots = \frac{d x_n'}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{kn}'} = dt
\end{equation}
mit den Anfangsbedingungen: $x_i' = x_i$ für $t = 0$ integrirt. Wir können aber sofort dieses Integrationsproblem durch ein andres ersetzen, das leichter zu behandeln ist.

Die kanonische Form (4) der Gruppe (1) muss nämlich aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} auch dadurch erhalten werden können, dass man an Stelle von $a_1 \ldots a_r$ geeignete Functionen von $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ einführt, und es ist nicht schwer, ein simultanes System aufzustellen, das von diesen Functionen befriedigt wird. Wir multipliciren (8) mit $\lambda_j$ und summiren nach $j$ von $1 \ldots r$; mit Berücksichtigung von \hyperlink{lie-tg-III-de-Kap-26-Eq-3}{(3)} ergiebt sich auf diese Weise:
\[
\frac{d x_i'}{dt} = \sum_{kj}^{1 \ldots r} \lambda_j \alpha_{jk}(a_1 \ldots a_r) \frac{\partial x_i'}{\partial a_k},
\]
\Folio{611}{Kapitel 26}{lie-III-later}{\PrintNumber{611}{611}}demnach befriedigen $a_1 \ldots a_r$ als Functionen von $t$ betrachtet das simultane System:
\hypertarget{lie-tg-III-de-Kap-26-Eq-11}{}
\begin{equation}\tag{11}
\frac{d a_k}{dt} = \sum_{1}^{r}{}^{j} \lambda_j \alpha_{jk}(a \ldots a_r) \range{k = 1 \ldots r}.
\end{equation}
Da nun $x_i'$ für $t = 0$ den Werth $x_i$ annimmt, so müssen $a_1 \ldots a_r$ für $t = 0$ nothwendig die Werthe $a_1^0 \ldots a_r^0$ annehmen, die in \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} eingesetzt die identische Transformation liefern. Durch diese Bedingungen sind aber $a_1 \ldots a_r$ als Functionen von $\lambda_1 \allowbreak{}\ldots \lambda_r$ vollständig definirt; integrirt man das simultane System \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} mit den Anfangsbedingungen: $a_k = a_k^0$ für $t = 0$, so erhält man für $a_1 \ldots a_r$ ganz bestimmte Functionen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-12}{}
\begin{equation}\tag{12}
a_k = \mathfrak{A}_k(\lambda_1 t, \ldots, \lambda_r t) \range{k = 1 \ldots r},
\end{equation}
die in die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} eingesetzt die gewünschte kanonische Form (4) unsrer Gruppe (1) liefern. Da übrigens die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-12}{(12)} $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ nur in den Verbindungen (5) enthalten, so lassen sie sich auch schreiben:
\hypertarget{lie-tg-III-de-Kap-26-Eq-13}{}
\begin{equation}\tag{13}
a_k = \mathfrak{A}_k(u_1 \ldots u_r) \range{k = 1 \ldots r}
\end{equation}
und es sind demnach:
\hypertarget{lie-tg-III-de-Kap-26-Eq-14}{}
\begin{equation}\tag{14}
x_i' = f_i(x_1 \ldots x_n;\; \mathfrak{A}_1(u) \ldots \mathfrak{A}_r(u)) \range{i = 1 \ldots n}
\end{equation}
die kanonischen Gleichungen unsrer Gruppe geschrieben in der Form (6).

\textit{Wollen wir also die Gruppe (1) auf ihre kanonische Form bringen, so haben wir nur nöthig, das simultane System \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} unter Zugrundelegung der Anfangsbedingungen: $a_k = a_k^0$ für $t = 0$ zu integriren.}

Mit Benutzung der Symbole: $A_1 f \ldots A_r f$ können wir dieses Integrationsproblem auch so ausdrücken:

\textit{Es soll in den Veränderlichen: $a_1 \ldots a_r, t$ ein Gleichungensystem bestimmt werden, das die infinitesimale Transformation:}
\hypertarget{lie-tg-III-de-Kap-26-Eq-15}{}
\begin{equation}\tag{15}
Af = \lambda_1 A_1 f + \cdots + \lambda_r A_r f + \frac{\partial f}{\partial t}
\end{equation}
\textit{gestattet; das betreffende Gleichungensystem muss nach $a_1 \ldots a_r$ auflösbar sein und ausserdem von dem Werthsysteme:}
\hypertarget{lie-tg-III-de-Kap-26-Eq-16}{}
\begin{equation}\tag{16}
a_1 = a_1^0, \ldots, a_r = a_r^0, \quad t = 0
\end{equation}
\textit{identisch befriedigt werden.}

Bei allen diesen Betrachtungen wird selbstverständlich vorausgesetzt, dass sich die $\psi_{jk}$ für die Parameter $a_1^0 \ldots a_r^0$ der identischen Transformation unsrer Gruppe regulär verhalten und dass die Determinante der $\psi_{jk}(a)$ für: $a_\nu = a_\nu^0$ einen endlichen von Null verschiedenen Werth annimmt; dann verhalten sich offenbar auch die $\alpha_{jk}(a)$ für $a_\nu = a_\nu^0$ regulär und zugleich besitzt ihre Determinante einen \Folio{612}{Kapitel 26}{lie-III-later}{\PrintNumber{612}{612}}endlichen, von Null verschiedenen Werth. Sollten diese Voraussetzungen nicht von vornherein erfüllt sein, so denken wir uns die Gruppe (1) in der auf \mbox{\hyperlink{lie-tg-III-de-S-565}{S.~565}} f. beschriebenen Weise auf eine Form gebracht, in der diese Voraussetzungen erfüllt sind (vgl. auch Abschn. I, S. 165 ff.).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{117}

Die Integration des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} gestaltet sich deswegen besonders einfach, weil man von vornherein durch ausführbare Operationen gewisse Integralgleichungen des Systems aufstellen kann. Man gelangt zu diesen Integralgleichungen durch Betrachtung der adjungirten Gruppe der Gruppe (1).

Führt man in die allgemeine infinitesimale Transformation:
\[
\sum_{1}^{r}{}^{k} e_k \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} = \sum_{1}^{r}{}^{k} e_k X_k f
\]
der Gruppe (1) vermöge der allgemeinsten endlichen Transformation \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} dieser Gruppe die neuen Veränderlichen $x_1' \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} x_n'$
ein, so ergiebt sich (s. Abschn. I, S. 81, Satz 4) eine Gleichung von der Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-17}{}
\begin{equation}\tag{17}
\sum_{1}^{r}{}^{k} e_k' X_k' f = \sum_{1}^{r}{}^{k} e_k X_k f,
\end{equation}
wo die $e_k'$ lineare homogene Functionen der $e_k$ sind:
\hypertarget{lie-tg-III-de-Kap-26-Eq-18}{}
\begin{equation}\tag{18}
e_k' = \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(a_1 \ldots a_r) \mathbin{.} e_\pi \range{k = 1 \ldots r}.
\end{equation}
Diese Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-18}{(18)}, die unter den gemachten Voraussetzungen ohne Integration gefunden werden können, stellen die adjungirte Gruppe der Gruppe (1) dar (a. a. O. S.~270 ff.).

Wären nun die Integralgleichungen (12) des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} schon bekannt, so würden wir die adjungirte Gruppe ohne Weiteres in ihrer kanonischen Form hinschreiben können, wir brauchten zu diesem Zwecke blos in \hyperlink{lie-tg-III-de-Kap-26-Eq-18}{(18)} die Substitution:
\begin{equation}\tag{12}
a_k = \mathfrak{A}_k(\lambda_1 t, \ldots, \lambda_r t) \range{k = 1 \ldots r}
\end{equation}
auszuführen; die kanonische Form der adjungirten Gruppe wäre dann:
\hypertarget{lie-tg-III-de-Kap-26-Eq-18p}{}
\begin{equation}\tag{18'}
e_k' = \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(\mathfrak{A}_1(\lambda t) \ldots \mathfrak{A}_r(\lambda t)) e_\pi \range{k = 1 \ldots r}.
\end{equation}
Aber auch jetzt, wo wir die Integralgleichungen (12) noch nicht kennen, sind wir doch im Stande, die kanonische Form der adjungirten Gruppe anzugeben.

\Folio{613}{Kapitel 26}{lie-III-later}{\PrintNumber{613}{613}}
Die adjungirte Gruppe ist ja von den $r$ infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-19}{}
\begin{equation}\tag{19}
E_j f = \sum_{k\pi}^{1 \ldots r} c_{\pi j k} e_\pi \frac{\partial f}{\partial e_k} \range{j = 1 \ldots r}
\end{equation}
erzeugt, die paarweise in Beziehungen von der Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-20}{}
\begin{equation}\tag{20}
(E_i E_j) = \sum_{1}^{r}{}^{s} c_{ijs} E_s f \range{i, j = 1 \ldots r}
\end{equation}
stehen. Ihre kanonischen Gleichungen werden demnach erhalten, wenn man das simultane System:
\hypertarget{lie-tg-III-de-Kap-26-Eq-21}{}
\begin{equation}\tag{21}
\frac{d e_1'}{\displaystyle\sum_{1}^{r}{}^{j} \lambda_j \mathfrak{e}_{j1}'} = \cdots = \frac{d e_r'}{\displaystyle\sum_{1}^{r}{}^{j} \lambda_j \mathfrak{e}_{jr}'} = dt
\end{equation}
mit den Anfangsbedingungen: $e_k' = e_k$ für $t = 0$ integrirt, wobei zur Abkürzung:
\hypertarget{lie-tg-III-de-Kap-26-Eq-22}{}
\begin{equation}\tag{22}
\sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \mathfrak{e}_{jk}' \range{j, k = 1 \ldots r}
\end{equation}
gesetzt ist. Denken wir uns die Integration des Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-21}{(21)} ausgeführt, was nur die Auflösung einer algebraischen Gleichung erfordert, so finden wir die kanonischen Gleichungen der adjungirten Gruppe in der Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-23}{}
\begin{equation}\tag{23}
e_k' = \sum_{1}^{r}{}^{\pi} \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) e_\pi \range{k = 1 \ldots r},
\end{equation}
deren Coefficienten $\sigma_{k\pi}$ die Grössen: $\lambda_1 \allowbreak{}\ldots \lambda_r,\allowbreak{} t$ nur in den Verbindungen: $\lambda_k t = u_k$ enthalten.

Die kanonische Form (23) der adjungirten Gruppe, die wir soeben gefunden haben, muss natürlich mit der oben abgeleiteten kanonischen Form (18') identisch sein; da wir nun die Gleichungen (18') aus der andern uns bekannten Form (18) der adjungirten Gruppe durch die noch unbekannte Substitution (12) gebildet hatten, so ergiebt sich, dass diese unbekannte Substitution die $rr$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-24}{}
\begin{equation}\tag{24}
\varrho_{k\pi}(a_1 \ldots a_r) = \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) \range{k, \pi = 1 \ldots r}
\end{equation}
in lauter Identitäten verwandeln muss.

Wir sehen also, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)}, die wir durch ausführbare Operationen aufstellen können, Integralgleichungen des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} sind.

Da die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} sich bei der Substitution (12) in Identitäten verwandeln, so werden sie offenbar von dem Werthsysteme:
\Folio{614}{Kapitel 26}{lie-III-later}{\PrintNumber{614}{614}}
\begin{equation}\tag{16}
a_1 = a_1^0, \ldots, a_r = a_r^0, \quad t = 0
\end{equation}
identisch befriedigt; zugleich ist klar, dass sich aus ihnen keine von $a_1 \ldots a_r$ freie Relation ableiten lässt. Ebensowenig lässt sich aber aus \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} eine Relation zwischen $a_1 \ldots a_r$ allein ableiten und zwar deswegen, weil die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-12}{(12)} nach $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ aufgelöst werden können.

In einem Falle ist unser Integrationsproblem bereits durch die Aufstellung der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} vollständig erledigt, dann nämlich, wenn die Gruppe (1) keine ausgezeichnete infinitesimale Transformation enthält. In diesem Falle ist ja die adjungirte Gruppe der Gruppe (1) $r$-gliedrig (Abschn. I, S. 277), es giebt also unter den $rr$ Functionen $\varrho_{k\pi}(a_1 \allowbreak{}\ldots a_r)$ gerade $r$ von einander unabhängige, hieraus aber folgt, dass sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} nach $a_1 \ldots a_r$ auflösen lassen; durch die betreffende Auflösung erhalten wir ohne Integration die gewünschten Integralgleichungen (12) des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} und können mithin auch die kanonische Form der Gruppe (1) ohne Integration angeben. Es gilt also das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{48} \gesperrt{\textit{Kennt man irgend eine Form:}}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\gesperrt{\textit{der endlichen Gleichungen einer $r$-gliedrigen Gruppe, die keine ausgezeichneten infinitesimalen Transformationen enthält, so kann man die kanonische Form der endlichen Gleichungen dieser Gruppe ohne Integration aufstellen, es ist dazu ausser Differentiationen und Eliminationen nur die Auflösung einer algebraischen Gleichung erforderlich.}}

Anders wird die Sache, wenn die Gruppe (1) ausgezeichnete infinitesimale Transformationen enthält; in diesem Falle lässt sich unser Integrationsproblem nicht ohne Integration erledigen, aber, wie schon auf \mbox{\hyperlink{lie-tg-III-de-S-609}{S.~609}} angekündigt wurde: die erforderlichen Integrationen beschränken sich auf Quadraturen. Um das nachweisen zu können, schalten wir zunächst einen Paragraphen ein, in dem wir gewisse allgemeine Eigenschaften der adjungirten Gruppe und des Gleichungensystems \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} entwickeln.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{118}

Wie wir wissen, gehen die Gleichungen:
\begin{equation}\tag{8}
\xi_{ji}(x_1' \ldots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \ldots a_r) \frac{\partial x_i'}{\partial a_k} \range{j = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
bei der Substitution:
\Folio{615}{Kapitel 26}{lie-III-later}{\PrintNumber{615}{615}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
in Identitäten über. Diese Thatsache kann offenbar auch so ausgesprochen werden: das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} gestattet die $r$ infinitesimalen Transformationen:
\[
X_j' f + A_j f \range{j = 1 \ldots r}
\]
in den Veränderlichen: $x_1' \ldots x_n'$, $a_1 \ldots a_r$; unter $X_j' f$ verstehen wir dabei wie gewöhnlich den Ausdruck:
\[
X_j' f = \sum_{1}^{n}{}^{i} \xi_{ji}(x_1' \ldots x_n')\,\frac{\partial f}{\partial x_i'} = \sum_{1}^{n}{}^{i} \xi_{ji}'\,\frac{\partial f}{\partial x_i'}.
\]

Da wir über die Gruppe (1) nichts weiter vorausgesetzt haben, als dass sie $r$-gliedrig sein sollte, so ist die im Vorstehenden angegebene Eigenschaft des Gleichungensystems \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} augenscheinlich eine allgemeingültige Beziehung zwischen den endlichen Gleichungen einer $r$-gliedrigen Gruppe, den infinitesimalen Transformationen dieser Gruppe und den infinitesimalen Transformationen der Parametergruppe, die durch die betreffenden endlichen Gleichungen bestimmt ist.

Nun stellen die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
\begin{aligned}
x_i' &= f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \\
e_k' &= \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(a_1 \ldots a_r)\, e_\pi
\end{aligned} \\
{\scriptstyle (i = 1 \ldots n;\; k = 1 \ldots r),}
\end{gathered}\right.
\end{equation}
die durch Zusammenfassung der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-1}{(1)} und (18) entstanden sind, offenbar eine $r$-gliedrige Gruppe in den $n + r$ Veränderlichen $x_1 \ldots x_n$, $e_1 \ldots e_r$ dar. Diese Gruppe (25) hat genau dieselbe Parametergruppe wie die Gruppe (1), ausserdem ist sie von den $r$ unabhängigen infinitesimalen Transformationen:
\[
X_j f + E_j f \range{j = 1 \ldots r}
\]
erzeugt. Es ergiebt sich daher sofort, dass das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-25}{(25)} die $r$ infinitesimalen Transformationen:
\[
X_j' f + E_j' f + A_j f \range{j = 1 \ldots r}
\]
in den Veränderlichen: $x_1' \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} x_n'$, $e_1' \ldots e_r'$, $a_1 \ldots a_r$ gestattet. Hieraus aber folgt wiederum, dass das Gleichungensystem:
\begin{equation}\tag{18}
e_k' = \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(a_1 \ldots a_r)\, e_\pi \range{k = 1 \ldots r}
\end{equation}
für sich genommen die $r$ infinitesimalen Transformationen:
\[
E_j' f + A_j f \range{j = 1 \ldots r}
\]
\Folio{616}{Kapitel 26}{lie-III-later}{\PrintNumber{616}{616}}in den $2r$ Veränderlichen: $e_1' \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} e_r'$, $a_1 \ldots a_r$ gestattet. Mit andern Worten: Vermöge der endlichen Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-18}{(18)} der adjungirten Gruppe bestehen die Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \sum_{1}^{r}{}^{\pi} \alpha_{j\pi}(a_1 \ldots a_r)\,\frac{\partial e_k'}{\partial a_\pi} \\
{\scriptstyle (j,\, k = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
identisch\EDNote{fn106}{616}{*)}{Dieses Ergebniss ist allerdings nur in dem Falle neu, wenn die adjungirte Gruppe nicht $r$-gliedrig ist; ist sie $r$-gliedrig, so versteht es sich von selbst und hätte keines besondern Beweises bedurft.}.

Aus der gefundenen Eigenschaft des Gleichungensystems \hyperlink{lie-tg-III-de-Kap-26-Eq-18}{(18)} können wir ersehen, wie sich die Functionen $\varrho_{k\pi}(a)$ gegenüber den infinitesimalen Transformationen $A_j f$ verhalten. Es müssen ja die Gleichungen:
\[
\sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \sum_{1}^{r}{}^{\pi} A_j \varrho_{k\pi} \mathbin{.} e_\pi
\]
identisch erfüllt sein, wenn man $e_1' \ldots e_r'$ mit Hülfe von \hyperlink{lie-tg-III-de-Kap-26-Eq-18}{(18)} durch $e_1 \ldots e_r$ und $a_1 \ldots a_r$ ausdrückt. Vergleichen wir in diesen Identitäten die Coefficienten von $e_1 \ldots e_r$ auf beiden Seiten, so erkennen wir, dass sich die $A_j \varrho_{k\pi}$ linear und homogen mit constanten Coefficienten durch die $\varrho_{k\pi}$ ausdrücken:
\hypertarget{lie-tg-III-de-Kap-26-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{gathered}
A_j \varrho_{k\pi} \equiv \sum_{1}^{r}{}^{s} c_{s j k} \varrho_{s\pi}(a_1 \ldots a_r) \\
{\scriptstyle (j,\, k,\, \pi = 1 \ldots r).}
\end{gathered}\right.
\end{equation}

Betrachten wir jetzt die kanonische Form:
\begin{equation}\tag{23}
e_k' = \sum_{1}^{r}{}^{\pi} \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t)\, e_\pi \range{k = 1 \ldots r}
\end{equation}
der adjungirten Gruppe.

Wir haben die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-23}{(23)} durch Integration des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-21}{(21)} gefunden. Hieraus folgt, dass das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-23}{(23)} die infinitesimale Transformation:
\[
\sum_{1}^{r}{}^{j} \lambda_j E_j' f + \frac{\partial f}{\partial t}
\]
gestattet. Diesen Umstand benutzen wir, um die Differentialquotienten der $\sigma_{k\pi}$ nach $t$ zu berechnen.

Wegen der angegebenen Eigenschaft des Gleichungensystems \hyperlink{lie-tg-III-de-Kap-26-Eq-23}{(23)} müssen die Gleichungen:
\Folio{617}{Kapitel 26}{lie-III-later}{\PrintNumber{617}{617}}\[
\sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \sum_{1}^{r}{}^{\pi} \frac{\partial \sigma_{k\pi}}{\partial t} \cdot e_\pi
\]
zu Identitäten werden, wenn man in ihnen die aus \hyperlink{lie-tg-III-de-Kap-26-Eq-23}{(23)} folgenden Werthe von $e_1' \ldots e_r'$ einsetzt. Durch Vergleichung der Coefficienten von $e_1 \ldots e_r$ in den so entstehenden Identitäten ergiebt sich aber:
\hypertarget{lie-tg-III-de-Kap-26-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{gathered}
\frac{\partial \sigma_{k\pi}}{\partial t} \equiv \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{s j k} \sigma_{s\pi}(\lambda_1 t, \ldots, \lambda_r t) \\
{\scriptstyle (k,\, \pi = 1 \ldots r).}
\end{gathered}\right.
\end{equation}

Hält man die Identitäten \hyperlink{lie-tg-III-de-Kap-26-Eq-28}{(28)} mit den Identitäten \hyperlink{lie-tg-III-de-Kap-26-Eq-27}{(27)} zusammen, so erkennt man augenblicklich, dass sich:
\[
\sum_{1}^{r}{}^{j} \lambda_j \mathbin{.} A_j \varrho_{k\pi} = \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{s j k} \varrho_{s\pi}
\]
genau in derselben Weise durch die $\varrho_{s\pi}$ ausdrückt, wie $\frac{\partial \sigma_{k\pi}}{\partial t}$ durch die $\sigma_{s\pi}$. Hierin liegt, dass der Ausdruck:
\[
A(\varrho_{k\pi} - \sigma_{k\pi}) = \sum_{1}^{r}{}^{j} \lambda_j \mathbin{.} A_j \varrho_{k\pi} - \frac{\partial \sigma_{k\pi}}{\partial t}
\]
vermöge des Gleichungensystems:
\begin{equation}\tag{24}
\varrho_{k\pi}(a_1 \ldots a_r) = \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) \range{k,\, \pi = 1 \ldots r}
\end{equation}
verschwindet. Kurz: \textit{das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} gestattet die infinitesimale Transformation:}
\[
Af = \sum_{1}^{r}{}^{j} \lambda_j A_j f + \frac{\partial f}{\partial t}.
\]

Diese Eigenschaft des Gleichungensystems \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} ist von der grössten Wichtigkeit für die Erledigung unsers Integrationsproblems. Bisher wussten wir nämlich blos, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} Integralgleichungen des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} sind. Nunmehr können wir hinzufügen, dass sie Integralgleichungen von ganz besonderer Beschaffenheit sind; differentiirt man nämlich die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} nach $t$, indem man $a_1 \ldots a_r$ als Functionen von $t$ ansieht, und schafft man aus den erhaltenen Gleichungen mit Hülfe des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-11}{(11)} die Differentialquotienten von $a_1 \ldots a_r$ nach $t$ fort, so erhält man zwischen $a_1 \ldots a_r$, $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $t$ nur solche Relationen, die schon eine Folge von \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} sind.

Enthält die Gruppe (1) ausgezeichnete infinitesimale Transformationen, so besitzt das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} noch eine andre Eigenschaft, die uns ebenfalls nachher von Nutzen sein wird.

\Folio{618}{Kapitel 26}{lie-III-later}{\PrintNumber{618}{618}}
Ist: $\varepsilon_1 X_1 f + \cdots + \varepsilon_r X_r f$ eine ausgezeichnete infinitesimale Transformation der Gruppe (1), so verschwindet die infinitesimale Transformation:
\[
\varepsilon_1 E_1' f + \cdots + \varepsilon_r E_r' f
\]
der adjungirten Gruppe identisch. Da nun das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-18}{(18)} die infinitesimale Transformation:
\[
\sum_{1}^{r}{}^{k} \varepsilon_k (E_k' f + A_k f)
\]
gestattet und diese Transformation sich unter der gemachten Voraussetzung auf:
\hypertarget{lie-tg-III-de-Kap-26-Eq-29}{}
\begin{equation}\tag{29}
\varepsilon_1 A_1 f + \cdots + \varepsilon_r A_r f
\end{equation}
reducirt, so ergiebt sich, dass die Ausdrücke:
\[
\varepsilon_1 A_1 \varrho_{k\pi} + \cdots + \varepsilon_r A_r \varrho_{k\pi} \range{k,\, \pi = 1 \ldots r}
\]
alle identisch verschwinden; hieraus aber folgt, dass das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} auch noch die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-26-Eq-29}{(29)} gestattet.

Wir können dieses Ergebniss kurz so aussprechen: \textit{Das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} gestattet ausser der infinitesimalen Transformation $Af$ auch noch jede ausgezeichnete infinitesimale Transformation der Parametergruppe: $A_1 f \ldots A_r f$.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{119}

Wir wollen jetzt annehmen, dass unsre Gruppe (1) eine gewisse Anzahl, etwa gerade $r - m$ unabhängige ausgezeichnete infinitesimale Transformationen enthält, und wollen uns $X_1 f \ldots X_r f$ gleich so gewählt denken, dass $X_{m+1} f \allowbreak{}\ldots X_r f$ solche ausgezeichnete Transformationen sind.

Um die Gruppe (1) auf ihre kanonische Form zu bringen, haben wir nach \mbox{\hyperlink{lie-tg-III-de-S-611}{S.~611}} ein Gleichungensystem von der Form:
\begin{equation}\tag{12}
a_k = \mathfrak{A}_k(\lambda_1 t, \ldots, \lambda_r t)
\end{equation}
aufzustellen, das die infinitesimale Transformation:
\[
Af = \lambda_1 A_1 f + \cdots + \lambda_r A_r f + \frac{\partial f}{\partial t}
\]
in den Veränderlichen: $a_1 \ldots a_r, t$ gestattet und das ausserdem von dem Werthsysteme:
\begin{equation}\tag{16}
a_1 = a_1^0, \ldots, a_r = a_r^0,\; t = 0
\end{equation}
identisch befriedigt wird.

\Folio{619}{Kapitel 26}{lie-III-later}{\PrintNumber{619}{619}}
Wir kennen bereits ein Gleichungensystem, das die infinitesimale Transformation $Af$ gestattet und das von dem Werthsysteme (16) befriedigt wird, nämlich das Gleichungensystem:
\begin{equation}\tag{24}
\varrho_{k\pi}(a_1 \ldots a_r) = \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) \range{k,\, \pi = 1 \ldots r}.
\end{equation}
Wir wissen überdies, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} bei der noch unbekannten Substitution: $a_1 = \mathfrak{A}_1,\allowbreak{} \ldots,\allowbreak{} a_r = \mathfrak{A}_r$ in Identitäten übergehen, dass also das gesuchte Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-12}{(12)} die uns bekannten Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} umfasst. Wir brauchen daher, um das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-12}{(12)} zu finden, nur gewisse geeignete Gleichungen zu den Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} hinzuzufügen.

Unter der zu Anfang des Paragraphen gemachten Voraussetzung ist nun die adjungirte Gruppe der Gruppe (1) blos $m$-gliedrig, es giebt also unter den Functionen $\varrho_{k\pi}(a)$ im Ganzen nur $m$ von einander unabhängige, infolgedessen enthält auch das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} blos $m$ von einander unabhängige Gleichungen. Mithin können wir die zu lösende Aufgabe genauer so aussprechen:

\textit{Es sollen zu den Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} noch $r - m$ solche Gleichungen zwischen $a_1 \ldots a_r$ und $t$ hinzugefügt werden, dass ein nach $a_1 \ldots a_r$ auflösbares Gleichungensystem entsteht, das die infinitesimale Transformation $Af$ gestattet und das von dem Werthsysteme (16) identisch befriedigt wird.}

Wir führen zunächst diese Aufgabe auf die Integration einer gewissen linearen partiellen Differentialgleichung zurück.

Zu diesem Zwecke lösen wir die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} nach $m$ von den Grössen $a_1 \ldots a_r$ auf, was immer möglich ist, denn auf \mbox{\hyperlink{lie-tg-III-de-S-614}{S.~614}} haben wir ja gesehen, dass sich aus \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} keine von den $a$ freie Gleichung herleiten lässt. Der Einfachheit wegen wollen wir uns die Benennung von $a_1 \ldots a_r$ gleich so gewählt denken, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} nach $a_1 \ldots a_m$ aufgelöst werden können. Die betreffenden Auflösungen mögen lauten:
\hypertarget{lie-tg-III-de-Kap-26-Eq-30}{}
\begin{equation}\tag{30}
a_\mu = \omega_\mu(a_{m+1} \ldots a_r;\; \lambda_1 t, \ldots, \lambda_r t) \range{u = 1 \ldots m};
\end{equation}
natürlich gestattet dann auch das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} die infinitesimale Transformation $Af$.

Nunmehr bilden wir aus $Af$ eine verkürzte infinitesimale Transformation in den Veränderlichen $t$, $a_{m+1} \ldots a_r$, indem wir die Differentialquotienten:
\[
\frac{\partial f}{\partial a_1} \cdots \frac{\partial f}{\partial a_m}
\]
weglassen und in den Coefficienten der übrigen Differentialquotienten für $a_1 \ldots a_m$ ihre aus \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} folgenden Werthe einsetzen. Auf diese Weise erhalten wir eine verkürzte infinitesimale Transformation:
\Folio{620}{Kapitel 26}{lie-III-later}{\PrintNumber{620}{620}}
\hypertarget{lie-tg-III-de-Kap-26-Eq-31}{}
\begin{equation}\tag{31}
\bar{A} f = \frac{\partial f}{\partial t} + \sum_{1}^{r}{}^{j} \lambda_j \bar{A}_j f,
\end{equation}
wo $\bar{A}_j f$ die zu $A_j f$ gehörige verkürzte infinitesimale Transformation ist und die Form besitzt:
\hypertarget{lie-tg-III-de-Kap-26-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
\bar{A}_j f = \sum_{1}^{r-m}{}^{k} \bar{\alpha}_{j,\, m+k}(a_{m+1} \ldots a_r;\; \lambda_1 t, \ldots, \lambda_r t) \;\frac{\partial f}{\partial a_{m+k}} \\
{\scriptstyle (j = 1 \ldots r).}
\end{gathered}\right.
\end{equation}
Um das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-12}{(12)} zu finden, brauchen wir jetzt nur in den Veränderlichen $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ ein System von $r - m$ nach $a_{m+1} \ldots a_r$ auflösbaren Gleichungen zu bestimmen, das die infinitesimale Transformation $\bar{A} f$ gestattet und von dem Werthsysteme:
\hypertarget{lie-tg-III-de-Kap-26-Eq-33}{}
\begin{equation}\tag{33}
a_{m+1} = a_1^0, \ldots, a_r = a_r^0,\; t = 0
\end{equation}
identisch befriedigt wird (vgl. Abschn. I, S. 126 f.). Fügen wir diese Gleichungen zu (30) hinzu, so erhalten wir ein nach $a_1 \ldots a_r$ auflösbares Gleichungensystem von der verlangten Beschaffenheit.

Die Aufgabe, auf die wir so geführt worden sind, ist erledigt, wenn es uns gelingt, irgend $r - m$ solche unabhängige Lösungen:
\[
\Omega_1(a_{m+1} \ldots a_r, t) \ldots \Omega_{r-m}(a_{m+1} \ldots a_r, t)
\]
der linearen partiellen Differentialgleichung:
\hypertarget{lie-tg-III-de-Kap-26-Eq-34}{}
\begin{equation}\tag{34}
\bar{A} f = 0
\end{equation}
zu finden, die sich in der Umgebung des Werthsystems (33) regulär verhalten.

Da nämlich die Gleichung \hyperlink{lie-tg-III-de-Kap-26-Eq-34}{(34)} in aufgelöster Form vorliegt, so sind $\Omega_1 \allowbreak{}\ldots \Omega_{r-m}$ unabhängige Functionen von $a_{m+1} \ldots a_r$ (s. Abschn. I, Theorem 12, S. 91). Bilden wir nun die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-35}{}
\begin{equation}\tag{35}
\Omega_\nu(a_{m+1} \ldots a_r, t) = \Omega_\nu(a_{m+1}^0 \ldots a_r^0,\; 0) \range{\nu = 1 \ldots r - m},
\end{equation}
so sind diese nach $a_{m+1} \ldots a_r$ auflösbar und werden von dem Werthsysteme (33) identisch befriedigt; überdies gestattet das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-35}{(35)} die infinitesimale Transformation $\bar{A} f$. Folglich bilden die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} und (35) zusammengenommen ein nach $a_1 \ldots a_r$ auflösbares Gleichungensystem, das die infinitesimale Transformation $Af$ gestattet und von dem Werthsysteme (16) befriedigt wird, kurz ein Gleichungensystem von der verlangten Beschaffenheit.

Nicht unerwähnt bleiben darf übrigens, dass das System der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)}, (35) das einzige Gleichungensystem von der verlangten Beschaffenheit ist, das es giebt. Soll nämlich ein \Folio{621}{Kapitel 26}{lie-III-later}{\PrintNumber{621}{621}}Gleichungensystem in den Veränderlichen $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ die infinitesimale Transformation $\bar{A} f$ gestatten, so muss es sich wegen der besonderen Form von $\bar{A} f$ durch Relationen zwischen den Lösungen: $\Omega_1 \allowbreak{}\ldots \Omega_{r-m}$ der Gleichung \hyperlink{lie-tg-III-de-Kap-26-Eq-34}{(34)} darstellen lassen (s. Abschn. I, S. 117, Theor. 15), soll es ausserdem nach $a_{m+1} \ldots a_r$ auflösbar sein, so muss es nothwendig die Form haben:
\[
\Omega_1 = \mathrm{const.},\; \ldots,\; \Omega_{r-m} = \mathrm{const.}
\]

Es bleibt uns jetzt nur noch zu zeigen, wie die Lösungen der linearen partiellen Differentialgleichung (34) gefunden werden können. Wir werden nachweisen, dass dazu nur Quadraturen erforderlich sind.

Auf \mbox{\hyperlink{lie-tg-III-de-S-618}{S.~618}} sahen wir, dass das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} jede ausgezeichnete infinitesimale Transformation der Gruppe: $A_1 f \ldots A_r f$ gestattet. Unter den gemachten Voraussetzungen sind aber: $A_{m+1} f \allowbreak{}\ldots A_r f$ unabhängige ausgezeichnete infinitesimale Transformationen dieser Gruppe, also muss das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-24}{(24)} und ebenso das äquivalente Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} die infinitesimalen Transformationen: $A_{m+1} f \allowbreak{}\ldots A_r f$ gestatten.

Nun sind $A_{m+1} f \allowbreak{}\ldots A_r f$ als ausgezeichnete infinitesimale Transformationen unter einander und zugleich mit der infinitesimalen Transformation $A f$ vertauschbar und da auch $A f$ das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} invariant lässt, so ergiebt sich, dass die $r - m + 1$ paarweise vertauschbaren infinitesimalen Transformationen:
\[
A f,\; A_{m+1} f \ldots A_r f
\]
eine Gruppe erzeugen, bei der das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} invariant bleibt. Hieraus aber folgt nach Abschn. I, S. 233 f., dass auch die verkürzten infinitesimalen Transformationen:
\[
\bar{A} f,\; \bar{A}_{m+1} f \ldots \bar{A}_r f
\]
in den Veränderlichen: $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ eine Gruppe erzeugen und dass sie paarweise vertauschbar sind. Mit andern Worten (a. a. O. S.~140 ff.):

\textit{Die lineare partielle Differentialgleichung: $\bar{A} f = 0$ in den Veränderlichen $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ gestattet die $r - m$ infinitesimalen Transformationen: $\bar{A}_{m+1} f \allowbreak{}\ldots \bar{A}_r f$ in diesen Veränderlichen.}

Ausserdem ist noch zu bemerken, dass die zu $\bar{A}_{m+1} f \allowbreak{}\ldots \bar{A}_r f$ gehörige $(r - m)$-reihige Determinante:
\hypertarget{lie-tg-III-de-Kap-26-Eq-36}{}
\begin{equation}\tag{36}
\begin{vmatrix}
\bar{\alpha}_{m+1,\, m+1} & \cdot & \bar{\alpha}_{m+1,\, r} \\
\cdot & \cdot & \cdot \\
\bar{\alpha}_{r,\, m+1} & \cdot & \bar{\alpha}_{r,\, r}
\end{vmatrix}
\end{equation}
\Folio{622}{Kapitel 26}{lie-III-later}{\PrintNumber{622}{622}}nicht identisch verschwindet; wir werden sogar nachweisen, dass diese Determinante für das Werthsystem (33) einen endlichen, von Null verschiedenen Werth annimmt.

In der That, wir setzen nach \mbox{\hyperlink{lie-tg-III-de-S-611}{S.~611}} voraus, dass sich die $\alpha_{jk}(a)$ für: $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ alle regulär verhalten und dass die Determinante:
\[
\sum \pm \alpha_{11}(a) \ldots \alpha_{rr}(a)
\]
für: $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ einen endlichen, von Null verschiedenen Werth hat; es sind demnach auch die $(r - m)$-reihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-26-Eq-37}{}
\begin{equation}\tag{37}
\begin{vmatrix}
\alpha_{m+1,\, 1} & \cdot & \cdot & \alpha_{m+1,\, r} \\
\cdot & \cdot & \cdot & \cdot \\
\alpha_{r,\, 1} & \cdot & \cdot & \alpha_{rr}
\end{vmatrix}
\end{equation}
für: $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ alle endlich und nicht alle gleich Null. Nun gestattet das Gleichungensystem \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} die infinitesimalen Transformationen: $A_{m+1} f \allowbreak{}\ldots A_r f$, die Gleichungen:
\begin{gather*}
\alpha_{m+k,\, \mu}(a) = \sum_{1}^{r-m}{}^{\nu} \alpha_{m+k,\, m+\nu}(a) \cdot \frac{\partial \omega_\mu}{\partial a_{m+\nu}} \\
{\scriptstyle (k = 1 \ldots r - m;\; \mu = 1 \ldots m)}
\end{gather*}
sind also eine Folge der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-30}{(30)} und werden wie diese durch die Substitution:
\begin{equation}\tag{16}
a_1 = a_1^0,\; \ldots,\; a_r = a_r^0,\; t = 0
\end{equation}
identisch befriedigt. Hieraus ergiebt sich, dass unter den $(r - m)$-reihigen Determinanten der Matrix (37) jedenfalls die folgende:
\hypertarget{lie-tg-III-de-Kap-26-Eq-38}{}
\begin{equation}\tag{38}
\begin{vmatrix}
\alpha_{m+1,\, m+1} & \cdot & \alpha_{m+1,\, r} \\
\cdot & \cdot & \cdot \\
\alpha_{r,\, m+1} & \cdot & \alpha_{rr}
\end{vmatrix}
\end{equation}
für: $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ einen endlichen, von Null verschiedenen Werth annimmt. Da endlich die Determinante (38) für: $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ augenscheinlich denselben Werth annimmt, wie die Determinante (36) für das Werthsystem (33), so ist der versprochene Nachweis geliefert.

Um jetzt die Lösungen der linearen partiellen Differentialgleichung $\bar{A} f = 0$ zu finden, verfahren wir folgendermassen\EDNote{fn107}{622}{*)}{Das hier behandelte Integrationsproblem ist ein specieller Fall des von Lie formulirten und gelösten Problems: eine Differentialgleichung $A f = 0$ zu integriren, die bekannte infinitesimale Transformationen gestattet.}:

\Folio{623}{Kapitel 26}{lie-III-later}{\PrintNumber{623}{623}}
Wir stellen die $r - m$ Gleichungen auf:
\hypertarget{lie-tg-III-de-Kap-26-Eq-39}{}
\begin{equation}\tag{39}
\left\{\begin{gathered}
\bar{A} f = 0,\quad \bar{A}_{m+1} f = 0,\; \ldots,\; \bar{A}_{m+k-1} f = 0, \\
\bar{A}_{m+k+1} f = 0,\; \ldots,\; \bar{A}_r f = 0,
\end{gathered}\right.
\end{equation}
unter $k$ eine der Zahlen $1, 2 \ldots r - m$ verstanden. Diese $r - m$ Gleichungen sind augenscheinlich von einander unabhängig und bilden ein $(r - m)$-gliedriges vollständiges System in den $r - m + 1$ Veränderlichen: $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$, sie haben daher eine Lösung $\Omega_k(a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t)$ gemein und ihre allgemeinste gemeinsame Lösung ist eine beliebige Function von $\Omega_k$. Andrerseits ist klar, dass das vollständige System \hyperlink{lie-tg-III-de-Kap-26-Eq-39}{(39)} die infinitesimale Transformation $\bar{A}_{m+k} f$ gestattet, es besteht daher eine Relation von der Form:
\[
\bar{A}_{m+k} \Omega_k = \chi(\Omega_k),
\]
wo die Function $\chi$ jedenfalls nicht identisch verschwindet, denn $\Omega_k$ kann nicht auch noch eine Lösung von $\bar{A}_{m+k} f = 0$ sein. Denkt man sich insbesondere an Stelle von $\Omega_k$ die Function:
\[
\int \frac{d\Omega_k}{\chi(\Omega_k)}
\]
als neues $\Omega_k$ eingeführt, so wird einfach: $\bar{A}_{m+k} \Omega_k = 1$.

Die unbekannte Lösung $\Omega_k$ des vollständigen Systems befriedigt also die Gleichungen:
\begin{gather*}
\bar{A} \Omega_k = 0,\quad \bar{A}_{m+1} \Omega_k = 0,\; \ldots,\; \bar{A}_{m+k-1} \Omega_k = 0 \\
\bar{A}_{m+k+1} \Omega_k = 0,\; \ldots,\; \bar{A}_r \Omega_k = 0,\quad \bar{A}_{m+k} \Omega_k = 1.
\end{gather*}
Diese Gleichungen aber lassen sich nach den Differentialquotienten:
\[
\frac{\partial \Omega_k}{a_{m+1}} \cdots \frac{\partial \Omega_k}{\partial a_r},\quad \frac{\partial \Omega_k}{\partial t}
\]
auflösen, weil, wie wir oben sahen, die Determinante (36) nicht identisch verschwindet; da überdies die bewusste Determinante für das Werthsystem (33) einen endlichen von Null verschiedenen Werth hat, so ist zugleich sicher, dass sich die betreffenden Auflösungen in der Umgebung des Werthsystems (33) regulär verhalten. Wir können somit alle Differentialquotienten von $\Omega_k$ als Functionen von $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ ausdrücken und finden $\Omega_k$ selbst durch eine Quadratur; dabei versteht es sich von selbst, dass sich $\Omega_k$ in der Umgebung des Werthsystems (33) regulär verhält. Ertheilen wir endlich der ganzen Zahl $k$ der Reihe nach die Werthe: $1, 2 \ldots, r - m$, so finden wir $r - m$ Lösungen: $\Omega_1 \allowbreak{}\ldots \Omega_{r-m}$ der linearen partiellen Differentialgleichung:
\Folio{624}{Kapitel 26}{lie-III-later}{\PrintNumber{624}{624}}$\bar{A} f = 0$ und zwar $r - m$ unabhängige Lösungen, wie aus dem Bestehen der Gleichungen:
\[
\bar{A}_{m+1} \Omega_1 = 1,\; \ldots,\; \bar{A}_{m+r-m} \Omega_m = 1
\]
unmittelbar hervorgeht.

Hiermit ist bewiesen, dass man durch $r - m$ Quadraturen $r - m$ solche unabhängige Lösungen der Differentialgleichung: $\bar{A} f = 0$ finden kann, die sich in der Umgebung des Werthsystems (33) regulär verhalten; die betreffenden Quadraturen sind von einander unabhängig, das heisst, sie können in ganz beliebiger Reihenfolge ausgeführt werden.

Die Aufgabe, die uns in dem gegenwärtigen Paragraphen beschäftigt hat, ist nunmehr nach \mbox{\hyperlink{lie-tg-III-de-S-620}{S.~620}} erledigt und wir haben das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{49} \gesperrt{\textit{Kennt man irgend eine Form:}}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\gesperrt{\textit{der endlichen Gleichungen einer $r$-gliedrigen Gruppe, die gerade $r - m$ unabhängige ausgezeichnete infinitesimale Transformationen enthält, so erfordert die Aufstellung der endlichen Gleichungen dieser Gruppe in kanonischer Form ausser Differentiationen und Eliminationen nur noch $r - m$ von einander unabhängige Quadraturen.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{120}

Wir stellen jetzt eine Reihe wichtiger Anwendungen der beiden \mbox{\hyperlink{lie-tg-III-de-Thm-48}{Theoreme~48}} und 49 zusammen.

Es seien wiederum die endlichen Gleichungen einer $r$-gliedrigen Gruppe in irgend einer Form:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
gegeben. Hat man nun durch Differentiationen und Eliminationen irgend $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ dieser Gruppe bestimmt, so kann man nach Abschn. I, S. 210, Theor. 33 auch die infinitesimalen Transformationen einer jeden Untergruppe der Gruppe (1) finden und zwar durch algebraische Operationen.

Wir werden zeigen, dass man auch die endlichen Gleichungen einer jeden Untergruppe der Gruppe (1) aufstellen kann.

In der That, die allgemeine infinitesimale Transformation:
\[
\lambda_1 X_1 f + \cdots + \lambda_r X_r f
\]
einer $m$-gliedrigen Untergruppe der Gruppe (1) wird durch gewisse lineare homogene Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-40}{}
\begin{equation}\tag{40}
\lambda_k = l_{k1} v_1 + \cdots + l_{km} v_m \qquad{\scriptstyle(k =}
\end{equation}
\Folio{625}{Kapitel 26}{lie-III-later}{\PrintNumber{625}{625}}dargestellt, in denen die $l_{k\mu}$ Constanten, die $v_\mu$ dagegen willkürliche Parameter bedeuten. Denken wir uns jetzt in der oben beschriebenen Weise die endlichen Gleichungen der Gruppe (1) in der kanonischen Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-41}{}
\begin{equation}\tag{41}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; \lambda_1 t,\; \ldots,\; \lambda_r t) \range{i = 1 \ldots n}
\end{equation}
aufgestellt, wozu im ungünstigsten Falle nur gewisse Quadraturen erforderlich sind, so werden wir die endlichen Gleichungen unsrer Untergruppe einfach dadurch erhalten, dass wir in \hyperlink{lie-tg-III-de-Kap-26-Eq-41}{(41)} für $\lambda_1 \allowbreak{}\ldots \lambda_r$ ihre aus \hyperlink{lie-tg-III-de-Kap-26-Eq-40}{(40)} folgenden Werthe einsetzen. Selbstverständlich bekommen wir auf diese Weise die endlichen Gleichungen der Untergruppe in kanonischer Form.

Hat man die endlichen Gleichungen:
\[
x_i' = \chi_i(x_1 \ldots x_n;\; v_1 \ldots v_m) \range{i = 1 \ldots n}
\]
einer $m$-gliedrigen Untergruppe der Gruppe (1) bestimmt, so kann man nach Abschn. I, S. 226, Theor. 37 alle bei dieser Untergruppe invarianten Gleichungensysteme durch blose Eliminationen finden. Dieses Ergebniss ist besonders im Falle $m = 1$ bemerkenswerth, denn es zeigt, dass die Bahncurven einer jeden infinitesimalen Transformation der Gruppe (1) aufgestellt werden können:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{26}{1} \textit{Kennt man irgend eine Form:}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{der endlichen Gleichungen einer $r$-gliedrigen Gruppe, so kann man die Bahncurven einer jeden infinitesimalen Transformation dieser Gruppe angeben; es sind dazu ausser Differentiationen und Eliminationen im ungünstigsten Falle nur noch Quadraturen erforderlich und zwar gerade $r - m$ von einander unabhängige Quadraturen, wenn die Gruppe \textup{(1)} gerade $r - m$ unabhängige ausgezeichnete infinitesimale Transformationen enthält.}

Man kann diesem Satze offenbar auch die folgende Fassung geben:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{26}{2} \textit{Erzeugen die $r$ unabhängigen infinitesimalen Transformationen:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{eine $r$-gliedrige Gruppe in den Veränderlichen $x_1 \ldots x_n$ und kennt man irgend eine Form:}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\textit{der endlichen Gleichungen dieser Gruppe, so kann die Integration des simultanen Systems:}
\Folio{626}{Kapitel 26}{lie-III-later}{\PrintNumber{626}{626}}\[
\frac{dx_1}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{k1}(x)} = \cdots = \frac{dx_n}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{kn}(x)}
\]
\textit{stets geleistet werden; sie erfordert ausser Differentiationen und Eliminationen nur noch ebensoviele unabhängige Quadraturen, als die Gruppe: $X_1 f \ldots X_r f$ unabhängige ausgezeichnete infinitesimale Transformationen enthält.}

Wendet man diesen Satz auf die allgemeine projective Gruppe der Ebene an, so erkennt man, dass die Differentialgleichung:
\begin{gather*}
(a_1 + b_1 x + b_2 y + c_1 x^2 + c_2 xy)\, dy - \\
- (a_2 + b_3 x + b_4 y + c_1 xy + c_2 y^2)\, dx = 0
\end{gather*}
zu ihrer Integration ausser Differentiationen und Eliminationen blos algebraische Operationen erfordert; es ist das offenbar eine sogenannte Jacobische Gleichung.

Als zweites, allerdings triviales Beispiel möge die allgemeine lineare Gruppe:
\[
x_i' = \sum_{1}^{n}{}^{\nu} b_{i\nu} x_\nu + c_i \range{i = 1 \ldots n}
\]
in $n$ Veränderlichen dienen. Auf diese Gruppe angewendet zeigt unser Satz, dass jedes simultane System von der Form:
\[
\frac{dx_1}{\displaystyle\sum_{1}^{n}{}^{\nu} \beta_{1\nu} x_\nu + \gamma_1} = \cdots = \frac{dx_n}{\displaystyle\sum_{1}^{n}{}^{\nu} \beta_{n\nu} x_\nu + \gamma_n}
\]
durch algebraische Operationen integrirt werden kann, eine Thatsache, die d'Alembert zuerst bemerkt hat.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{121}

Die Sätze des vorigen Paragraphen lassen sich in gewissen Fällen auch auf solche Gruppen ausdehnen, von denen nicht die endlichen, sondern blos die infinitesimalen Transformationen gegeben sind.

Sind die infinitesimalen Transformationen: $X_1 f \ldots X_r f$ einer $r$-gliedrigen \textit{asystatischen} Gruppe vorgelegt, so kann man nach Abschn. I, S. 518, Satz 7 durch ausführbare Operationen, das heisst durch Auflösung einer algebraischen Gleichung und durch Eliminationen die endlichen Gleichungen dieser Gruppe in kanonischer Form aufstellen. Folglich gilt der

\par\Needspace{4\baselineskip}
\Folio{627}{Kapitel 26}{lie-III-later}{\PrintNumber{627}{627}}
\LieSatz{lie-tg-III-de}{26}{3} \textit{Kennt man $r$ unabhängige infinitesimale Transformationen:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{einer $r$-gliedrigen asystatischen Gruppe des Raumes $x_1 \ldots x_n$, so kann man ohne Integration, blos durch algebraische Operationen und durch Eliminationen die Bahncurven einer jeden infinitesimalen Transformation: $\lambda_1 X_1 f + \cdots + \lambda_r X_r f$ dieser Gruppe finden.}

Es sei zweitens:
\hypertarget{lie-tg-III-de-Kap-26-Eq-42}{}
\begin{equation}\tag{42}
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\end{equation}
eine $r$-gliedrige \textit{systatische} Gruppe, wir wollen aber voraussetzen, dass jede mit: $X_1 f \ldots X_r f$ vertauschbare infinitesimale Transformation:
\[
Zf = \sum_{1}^{n}{}^{i} \zeta_i(x_1 \ldots x_n) \frac{\partial f}{\partial x_i}
\]
der Gruppe: $X_1 f \ldots X_r f$ selbst angehört. Mit andern Worten: die ausgezeichneten infinitesimalen Transformationen der Gruppe (42), deren es gerade $l > 0$ unabhängige geben möge, sollen die einzigen infinitesimalen Transformationen in den Veränderlichen $x_1 \ldots x_n$ sein, die mit: $X_1 f \ldots X_r f$ vertauschbar sind. Der Einfachheit wegen möge noch angenommen werden, dass: $X_1 f \ldots X_l f$ unabhängige ausgezeichnete Transformationen unsrer Gruppe sind.

Aus Abschnitt I, S.~377, Satz 2 folgt zunächst, dass die Gruppe: $X_1 f \ldots X_r f$ transitiv ist, dass also die $r$ Gleichungen:
\[
X_1 f = 0, \ldots, X_r f = 0
\]
keine Lösung gemein haben. Ferner ergiebt sich aus dem Theor.~67, S.~376 a.~a.~O., dass die infinitesimalen Transformationen: $X_1 f \ldots X_l f$ sicher keine lineare Identität:
\hypertarget{lie-tg-III-de-Kap-26-Eq-43}{}
\begin{equation}\tag{43}
\sum_{1}^{l}{}^{\mu} \chi_\mu(x_1 \ldots x_n)\, X_\mu f \equiv 0
\end{equation}
befriedigen. Wir können demnach voraussetzen, dass von den infinitesimalen Transformationen: $X_1 f \ldots X_r f$ die ersten $n$ durch keine lineare Identität:
\[
\sum_{1}^{n}{}^{\nu} \chi_\nu(x_1 \ldots x_n)\, X_\nu f \equiv 0
\]
verknüpft sind, während $X_{n+1} f \allowbreak{}\ldots X_r f$ sich linear durch $X_1 f \ldots X_n f$ ausdrücken lassen:
\Folio{628}{Kapitel 26}{lie-III-later}{\PrintNumber{628}{628}}
\hypertarget{lie-tg-III-de-Kap-26-Eq-44}{}
\begin{equation}\tag{44}
X_{n+k} f \equiv \sum_{1}^{n}{}^{\nu} \varphi_{k\nu}(x_1 \ldots x_n)\, X_\nu f \range{k = 1 \ldots r - n}.
\end{equation}
Unter den $n(r - n)$ Functionen $\varphi_{k\nu}$ giebt es dann gerade $n - l$ von einander unabhängige und ausserdem sind alle diese Functionen $\varphi_{k\nu}$ Lösungen des $l$-gliedrigen vollständigen Systems:
\hypertarget{lie-tg-III-de-Kap-26-Eq-45}{}
\begin{equation}\tag{45}
X_1 f = 0, \ldots, X_l f = 0;
\end{equation}
die allgemeinste Lösung dieses vollständigen Systems ist demnach eine willkürliche Function der $\varphi_{k\nu}$.

Wollen wir jetzt die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ in kanonischer Form finden, so müssen wir das simultane System:
\hypertarget{lie-tg-III-de-Kap-26-Eq-46}{}
\begin{equation}\tag{46}
\frac{dx_i'}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}'} = dt \range{i = 1 \ldots n}
\end{equation}
mit den Anfangsbedingungen: $x_i' = x_i$ für $t = 0$ integriren. Diese Aufgabe kommt darauf hinaus, $n$ unabhängige Lösungen:
\[
\Omega_\nu(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) \range{\nu = 1 \ldots n}
\]
der linearen partiellen Differentialgleichung:
\hypertarget{lie-tg-III-de-Kap-26-Eq-47}{}
\begin{equation}\tag{47}
X' f = \sum_{1}^{r}{}^{k} \lambda_k X_k' f + \frac{\partial f}{\partial t} = 0
\end{equation}
zu bestimmen. Kennt man nämlich $n$ solche Lösungen, so sind die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-48}{}
\begin{equation}\tag{48}
\left\{
\begin{gathered}
\Omega_\nu(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) = \Omega_\nu(x_1 \ldots x_n;\; 0 \ldots 0) \\
\range{\nu = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
die verlangten Integralgleichungen des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-46}{(46)}. Löst man (48) nach $x_1' \ldots x_n'$ auf, so sind die entstehenden Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-49}{}
\begin{equation}\tag{49}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n}
\end{equation}
die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ in kanonischer Form.

Wir werden zeigen, dass sich gewisse Lösungen der partiellen Differentialgleichung (47) ohne Integration angeben lassen.

Denkt man sich in die allgemeine infinitesimale Transformation: $e_1 X_1 f + \cdots + e_r X_r f$ unsrer Gruppe vermöge der unbekannten Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} die Veränderlichen $x'$ an Stelle der $x$ eingeführt, so erhält man eine Gleichung von der Form:
\Folio{629}{Kapitel 26}{lie-III-later}{\PrintNumber{629}{629}}
\hypertarget{lie-tg-III-de-Kap-26-Eq-50}{}
\begin{equation}\tag{50}
\sum_{1}^{r}{}^{k} e_k' X_k' f = \sum_{1}^{r}{}^{k} e_k X_k f,
\end{equation}
wo die $e'$ mit den $e$ durch gewisse Relationen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-51}{}
\begin{equation}\tag{51}
e_k' = \sum_{1}^{r}{}^{j} \sigma_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, e_j \range{k = 1 \ldots r}
\end{equation}
verknüpft sind. Diese Relationen stellen die endlichen Gleichungen der adjungirten Gruppe unsrer Gruppe: $X_1 f \ldots X_r f$ dar und zwar in kanonischer Form, sie können daher durch Auflösung einer algebraischen Gleichung gefunden werden.

Setzt man die Werthe der $e_k'$ aus \hyperlink{lie-tg-III-de-Kap-26-Eq-51}{(51)} in \hyperlink{lie-tg-III-de-Kap-26-Eq-50}{(50)} ein und vergleicht man die Coefficienten von $e_1 \ldots e_r$ auf beiden Seiten, so bekommt man die nachstehenden Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-52}{}
\begin{equation}\tag{52}
\sum_{1}^{r}{}^{j} \sigma_{jk}(\lambda_1 t, \ldots, \lambda_r t)\, X_j' f = X_k f \range{k = 1 \ldots r},
\end{equation}
die natürlich vermöge der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} identisch bestehen. In unserm Falle lässt sich sogar über die Form der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-52}{(52)} noch etwas genaueres sagen. Da nämlich $X_1 f \ldots X_l f$ ausgezeichnete infinitesimale Transformationen unsrer $r$-gliedrigen Gruppe sind, so müssen sie bei jeder endlichen Transformation \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} dieser Gruppe ihre Form bewahren, es müssen also vermöge \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} $l$ Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-53}{}
\begin{equation}\tag{53}
X_1' f = X_1 f, \ldots, X_l' f = X_l f
\end{equation}
bestehen, das heisst die $l$ ersten der Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-52}{(52)} müssen die Form (53) besitzen.

Zur Abkürzung setzen wir:
\[
\sum_{1}^{r}{}^{j} \sigma_{jk}(\lambda_1 t, \ldots, \lambda_r t)\, X_j' f = \Xi_k' f \range{k = 1 \ldots r},
\]
dann sind: $\Xi_1' f \allowbreak{}\ldots \Xi_n' f$ durch keine lineare Identität:
\[
\sum_{1}^{n}{}^{\nu} \chi_\nu(x_1' \ldots x_n')\, \Xi_\nu' f \equiv 0
\]
verknüpft, dagegen drücken sich aber $\Xi_{n+1}' f \allowbreak{}\ldots \Xi_r' f$ linear durch $\Xi_1' f \allowbreak{}\ldots \Xi_n' f$ aus:
\hypertarget{lie-tg-III-de-Kap-26-Eq-54}{}
\begin{equation}\tag{54}
\left\{
\begin{gathered}
\Xi_{n+k}' f \equiv \sum_{1}^{n}{}^{\nu} \Phi_{k\nu}(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t)\, \Xi_\nu' f \\
\range{k = 1 \ldots r - n}.
\end{gathered}
\right.
\end{equation}
\Folio{630}{Kapitel 26}{lie-III-later}{\PrintNumber{630}{630}}Es würde sogar leicht sein, die Functionen $\Phi_{k\nu}$ wirklich hinzuschreiben, man brauchte zu diesem Zwecke nur zu berücksichtigen, dass zwischen: $X_1' f \ldots X_r' f$ Identitäten von derselben Form bestehen, wie die Identitäten \hyperlink{lie-tg-III-de-Kap-26-Eq-44}{(44)} zwischen $X_1 f \ldots X_r f$.

Durch Benutzung der Identitäten \hyperlink{lie-tg-III-de-Kap-26-Eq-44}{(44)} und (54) erhalten jetzt die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-52}{(52)} die Form:
\begin{gather*}
\Xi_1' f = X_1 f, \ldots, \Xi_n' f = X_n f \\
\sum_{1}^{n}{}^{\nu} \Phi_{k\nu}(x', \lambda t)\, \Xi_\nu' f = \sum_{1}^{n}{}^{\nu} \varphi_{k\nu}(x)\, X_\nu f \\
\range{k = 1 \ldots r - n},
\end{gather*}
also ergiebt sich:
\[
\sum_{1}^{n}{}^{\nu} \{\Phi_{k\nu}(x', \lambda t) - \varphi_{k\nu}(x)\}\, X_\nu f = 0 \range{k = 1 \ldots r - n}.
\]
Diese Gleichungen müssen zu Identitäten werden, wenn man für $x_1' \ldots x_n'$ ihre Werthe aus \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} einsetzt; da aber zwischen $X_1 f \ldots X_n f$ keine lineare Identität besteht, so können wir schliessen, dass die $n(r - n)$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-55}{}
\begin{equation}\tag{55}
\left\{
\begin{gathered}
\Phi_{k\nu}(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) = \varphi_{k\nu}(x_1 \ldots x_n) \\
\range{k = 1 \ldots r - n;\; \nu = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
vermöge der unbekannten Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} in Identitäten übergehen.

Bedenken wir jetzt noch, dass die Grössen $x_1 \ldots x_n$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-49}{(49)} nichts anderes sind, als die $n$ willkürlichen Integrationsconstanten, die sich bei der Integration des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-46}{(46)} ergeben, so erkennen wir unmittelbar, dass jede Gleichung von der Form:
\[
\Phi_{k\nu}(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) = \mathrm{const.}
\]
eine Integralgleichung des simultanen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-46}{(46)} ist, mit andern Worten: die $n(r - n)$ Functionen $\Phi_{k\nu}(x'; \lambda t)$ sind Lösungen der linearen partiellen Differentialgleichung (47).

Damit sind also wirklich ohne Integration Lösungen der Differentialgleichung (47) gefunden. Es ist zugleich klar, dass sich unter den betreffenden Lösungen gerade $n - l$ von einander unabhängige befinden; denn die Gleichungen \hyperlink{lie-tg-III-de-Kap-26-Eq-55}{(55)} zeigen, dass es unter den $\Phi_{k\nu}(x'; \lambda t)$ genau so viele von einander unabhängige giebt, wie unter den $\varphi_{k\nu}(x)$, unter den $\varphi_{k\nu}(x)$ giebt es aber nach \mbox{\hyperlink{lie-tg-III-de-S-628}{S.~628}} gerade $n - l$ von einander unabhängige.

Noch eine Eigenschaft besitzen die $\Phi_{k\nu}(x'; \lambda t)$, die uns nachher von Nutzen sein wird. Wie nämlich die $n(r - n)$ Functionen $\varphi_{k\nu}(x)$
\Folio{631}{Kapitel 26}{lie-III-later}{\PrintNumber{631}{631}}Lösungen des $l$-gliedrigen vollständigen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-45}{(45)} sind, so sind augenscheinlich die $\Phi_{k\nu}(x',\allowbreak{} \lambda t)$ Lösungen des $l$-gliedrigen vollständigen Systems:
\hypertarget{lie-tg-III-de-Kap-26-Eq-56}{}
\begin{equation}\tag{56}
X_1' f = 0, \ldots, X_l' f = 0.
\end{equation}
Dieser Umstand ist deshalb so wichtig, weil die infinitesimalen Transformationen: $X_1' f \ldots X_l' f$ als ausgezeichnete infinitesimale Transformationen der Gruppe: $X_1' f \ldots X_r' f$ sämmtlich mit der infinitesimalen Transformation:
\[
X' f = \sum_{1}^{r}{}^{k} \lambda_k X_k' f + \frac{\partial f}{\partial t}
\]
vertauschbar sind und weil infolge dessen die lineare partielle Differentialgleichung:
\begin{equation}\tag{47}
X' f = \sum_{1}^{r}{}^{k} \lambda_k X_k' f + \frac{\partial f}{\partial t} = 0
\end{equation}
die $l$ paarweise vertauschbaren infinitesimalen Transformationen: $X_1' f \ldots X_l' f$ gestattet.

Die Bestimmung der noch fehlenden Lösungen der Differentialgleichung (47) gestaltet sich jetzt äusserst einfach.

Wir wollen annehmen, dass:
\[
\Phi_\mu(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) \range{\mu = 1 \ldots n - l}
\]
irgend $n - l$ von einander unabhängige unter den $n(r - n)$ Functionen $\Phi_{k\nu}(x'; \lambda t)$ sind, und wollen uns ausserdem die Benennung der Grössen $x_1' \ldots x_n'$ so gewählt denken, dass $\Phi_1 \allowbreak{}\ldots \Phi_{n-l}$ gerade in Bezug auf $x_{l+1}' \ldots x_n'$ von einander unabhängig sind. Setzen wir dann:
\[
y_1' = \Phi_1, \ldots, y_{n-l}' = \Phi_{n-l},
\]
so können wir: $x_1' \allowbreak{}\ldots x_l',\,\allowbreak{} y_1' \allowbreak{}\ldots y_{n-l}',\,\allowbreak{} t$ an Stelle von: $x_1' \allowbreak{}\ldots x_n',\,\allowbreak{} t$ als neue Veränderliche einführen. Da $\Phi_1 \allowbreak{}\ldots \Phi_{n-l}$ Lösungen der Differentialgleichung (47) sind, so erhält diese in den neuen Veränderlichen die Form:
\hypertarget{lie-tg-III-de-Kap-26-Eq-57}{}
\begin{equation}\tag{57}
\overline{X}' f = \sum_{1}^{l}{}^{\tau} \zeta_\tau(x_1' \ldots x_l',\, y_1' \ldots y_{n-l}',\, t) \frac{\partial f}{\partial x_\tau'} + \frac{\partial f}{\partial t} = 0.
\end{equation}
Andrerseits sind aber $\Phi_1 \allowbreak{}\ldots \Phi_{n-l}$ auch Lösungen des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-26-Eq-56}{(56)}, folglich bekommen $X_1' f \ldots X_l' f$ in den neuen Veränderlichen die Gestalt:
\hypertarget{lie-tg-III-de-Kap-26-Eq-58}{}
\begin{equation}\tag{58}
X_\pi' f = \overline{X}_\pi' f = \sum_{1}^{l}{}^{\tau} \zeta_{\pi\tau}(x_1' \ldots x_l',\, y_1' \ldots y_{n-l}',\, t) \frac{\partial f}{\partial x_\tau'} \range{\pi = 1 \ldots l}.
\end{equation}

\Folio{632}{Kapitel 26}{lie-III-later}{\PrintNumber{632}{632}}
Selbstverständlich gestattet hier die Differentialgleichung (57) die $l$ infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-26-Eq-58}{(58)} und diese ihrerseits sind paarweise vertauschbar. Endlich ist noch zu bemerken, dass die Determinante:
\[
\sum \pm \zeta_{11} \ldots \zeta_{ll}
\]
sicher nicht verschwindet, denn da: $X_1' f \ldots X_l' f$ nach \mbox{\hyperlink{lie-tg-III-de-S-627}{S.~627}} durch keine lineare Identität:
\[
\sum_{1}^{l}{}^{\tau} \chi_\tau(x_1' \ldots x_n')\, X_\tau' f = 0
\]
verknüpft sind, so kann auch zwischen: $\overline{X}_1' f \allowbreak{}\ldots \overline{X}_l' f$ keine lineare Identität:
\hypertarget{lie-tg-III-de-Kap-26-Eq-59}{}
\begin{equation}\tag{59}
\sum_{1}^{l}{}^{\tau} \psi_\tau(x_1' \ldots x_l',\, y_1' \ldots y_{n-l}',\, t)\, \overline{X}_\tau' f \equiv 0
\end{equation}
bestehen.

Die Bestimmung der noch fehlenden Lösungen der Differentialgleichung (47) ist nunmehr auf die Bestimmung von $l$ unabhängigen Lösungen der Differentialgleichung (57) in den $l + 1$ Veränderlichen $x_1' \allowbreak{}\ldots x_l',\,\allowbreak{} t$ zurückgeführt; überdies ist bekannt, dass die Differentialgleichung (57) die $l$ paarweise vertauschbaren infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-26-Eq-58}{(58)} gestattet, zwischen denen sicher keine lineare Identität \hyperlink{lie-tg-III-de-Kap-26-Eq-59}{(59)} besteht. Wir haben also hier genau denselben Fall, wie auf \mbox{\hyperlink{lie-tg-III-de-S-621}{S.~621}}~ff.; genau in derselben Weise wie damals ergiebt sich, dass die Lösungen der Differentialgleichung (57) durch $l$ unabhängige Quadraturen gefunden werden können.

Wir erhalten demnach das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{50} \gesperrt{\textit{Ist eine $r$-gliedrige Gruppe, deren infinitesimale Transformationen:}}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\gesperrt{\textit{gegeben sind, so beschaffen, dass jede infinitesimale Transformation:}}
\[
Zf = \sum_{1}^{n}{}^{i} \zeta_i(x_1 \ldots x_n) \frac{\partial f}{\partial x_i},
\]
\gesperrt{\textit{die mit allen $X_k f$ vertauschbar ist, der Gruppe: $X_1 f \ldots X_r f$ selbst angehört, so verlangt die Aufstellung der endlichen Gleichungen dieser Gruppe in der kanonischen Form, abgesehen von algebraischen Operationen und von gewissen Eliminationen,}}
\Folio{633}{Kapitel 26}{lie-III-later}{\PrintNumber{633}{633}}\gesperrt{\textit{nur noch Quadraturen und zwar gerade $l$ unabhängige Quadraturen, wenn die Gruppe gerade $l$ unabhängige ausgezeichnete infinitesimale Transformationen enthält.}}

Den soeben bewiesenen Satz haben wir bereits in Abschnitt I auf S.~518 am Schlusse von \S~125 angekündigt.

Aus dem \mbox{\hyperlink{lie-tg-III-de-Thm-50}{Theoreme~50}} wollen wir jetzt noch ein wichtiges Ergebniss ableiten.

Es seien $r$ unabhängige infinitesimale Transformationen:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
vorgelegt, die eine $r$-gliedrige Gruppe erzeugen; ausserdem setzen wir voraus, dass die allgemeinste infinitesimale Transformation:
\[
Zf = \sum_{1}^{n}{}^{i} \zeta_i(x_1 \ldots x_n) \frac{\partial f}{\partial x_i},
\]
die mit $X_1 f \ldots X_r f$ vertauschbar ist, sich aus einer endlichen Anzahl, etwa aus $m$ von einander unabhängigen infinitesimalen Transformationen:
\[
Z_\mu f = \sum_{1}^{n}{}^{i} \zeta_{\mu i}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{u = 1 \ldots m}
\]
linear ableiten lässt und dass wir $m$ derartige infinitesimale Transformationen: $Z_1 f \ldots Z_m f$ kennen.

Die gemachten Voraussetzungen können nach Abschn. I, S.~377, Satz~2 nur dann eintreten, wenn die Gruppe $X_1 f \ldots X_r f$ transitiv ist. Sind sie erfüllt, so erzeugen: $Z_1 f \ldots Z_m f$ augenscheinlich eine $m$-gliedrige Gruppe; da überdies alle $Z_\mu f$ mit allen $X_k f$ vertauschbar sind, so erzeugen auch die infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-26-Eq-60}{}
\begin{equation}\tag{60}
X_1 f \ldots X_r f,\; Z_1 f \ldots Z_m f
\end{equation}
eine Gruppe und zwar eine $(r + m - l)$-gliedrige, wenn die Gruppe: $X_1 f \ldots X_r f$ gerade $l$ unabhängige ausgezeichnete infinitesimale Transformationen enthält.

Die Gruppe (60) erfüllt nun die Forderungen des \mbox{\hyperlink{lie-tg-III-de-Thm-50}{Theorems~50}}, denn jede infinitesimale Transformation, die mit allen infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-26-Eq-60}{(60)} vertauschbar ist, hat augenscheinlich die Form:
\[
e_1 Z_1 f + \cdots + e_m Z_m f
\]
und gehört mithin der Gruppe (60) an. Folglich können wir die endlichen Gleichungen der Gruppe (60) in kanonischer Form durch eine Anzahl von einander unabhängiger Quadraturen bestimmen. Hieraus
\Folio{634}{Kapitel 26}{lie-III-later}{\PrintNumber{634}{634}}aber ergiebt sich nach \mbox{\hyperlink{lie-tg-III-de-S-624}{S.~624}}~f., dass wir auch die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$, die ja eine Untergruppe der Gruppe (60) ist, durch blose Quadraturen in der kanonischen Form finden können. Die Anzahl der erforderlichen Quadraturen ist gleich der Anzahl der unabhängigen ausgezeichneten infinitesimalen Transformationen der Gruppe (60), sie ist also mindestens gleich $l$.

Sind zum Beispiel:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
$n$ unabhängige infinitesimale Transformationen einer $n$-gliedrigen einfach transitiven Gruppe des $n$-fach ausgedehnten Raumes $x_1 \ldots x_n$, so lässt sich jede infinitesimale Transformation $Zf$, die mit allen $X_k f$ vertauschbar ist, aus $n$ von einander unabhängigen infinitesimalen Transformationen:
\[
Z_k f = \sum_{1}^{n}{}^{i} \zeta_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
linear ableiten und zwar erzeugen: $Z_1 f \ldots Z_n f$ ebenfalls eine $n$-gliedrige einfach transitive Gruppe, nämlich die zur Gruppe: $X_1 f \ldots X_n f$ reciproke Gruppe (s. Abschn. I, Theor. 68, S.~380).

Kennt man ausser den infinitesimalen Transformationen: $X_1 f \ldots X_n f$ auch noch: $Z_1 f \ldots Z_n f$, so sind die vorhin gemachten Voraussetzungen erfüllt, es ergiebt sich demnach das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{51} \gesperrt{\textit{Kennt man $n$ unabhängige infinitesimale Transformationen:}}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
\gesperrt{\textit{einer $n$-gliedrigen einfach transitiven Gruppe in den $n$ Veränderlichen $x_1 \ldots x_n$ und kennt man zugleich die infinitesimalen Transformationen:}}
\[
Z_k f = \sum_{1}^{n}{}^{i} \zeta_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
\gesperrt{\textit{der zugehörigen reciproken einfach transitiven Gruppe, so kann man die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_n f$ in der kanonischen Form aufstellen und zwar sind dazu ausser algebraischen Operationen nur noch gewisse Eliminationen und endlich gerade $l$ von einander unabhängige Quadraturen \Folio{635}{Kapitel 27}{lie-III-later}{\PrintNumber{635}{635}}erforderlich, wenn die Gruppe: $X_1 f \ldots X_n f$ gerade $l$ unabhängige ausgezeichnete infinitesimale Transformationen enthält. Operationen von genau derselben Beschaffenheit genügen, wenn man die endlichen Gleichungen der Gruppe: $Z_1 f \ldots Z_n f$ und die endlichen Gleichungen der $(2n - l)$-gliedrigen Gruppe: $X_1 f \ldots X_n f$, $Z_1 f \ldots Z_n f$ in der kanonischen Form aufstellen will.}}

Dieses Theorem wird uns im nächsten Kapitel von grossem Nutzen sein\EDNote{fn108}{635}{*)}{Den Hauptsatz dieses Kapitels, dass es immer möglich ist die kanonische Form einer jeden Gruppe zu finden, deren endliche Gleichungen: $x_i' = f_i(x, a)$ in irgend einer Form vorliegen, benutzte \gesperrt{Lie} bei vielen Gelegenheiten in seinen älteren Untersuchungen, ohne ihn aber ausdrücklich zu formuliren, geschweige denn zu beweisen. Ausführlich dargestellt wurden die Theorien dieses Kapitels zum ersten Male in seiner Abhandlung: Reduction einer Gruppe auf ihre kanonische Form, Leipziger Berichte 1889. In Bd.~25 der Math. Ann. benutzte \gesperrt{Lie} \textit{ohne es ausdrücklich hervorzuheben}, den folgenden\par \par\medskip\noindent\satz*{Satz.} \textit{Kennt man die endlichen Gleichungen einer Gruppe:}
\[
x_i' = f_i(x_1 \ldots x_n,\; a_1 \ldots a_r) \range{i = 1 \ldots n},
\]
\textit{so ist es immer möglich, die Invarianten jeder ihrer Untergruppen zu finden.}\par Dieser Satz ist offenbar eine einfache Folge der allgemeinen Entwicklungen dieses Kapitels.}.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{27}{Die Bestimmung aller $r$-gliedrigen transitiven Gruppen von gegebener Zusammensetzung.}{Kapitel 27. Die Bestimmung aller r-gliedrigen transitiven Gruppen von gegebener Zusammensetzung.}

In Kap.~22 von Abschn.~I haben wir die in der Ueberschrift bezeichnete Aufgabe unter der Voraussetzung erledigt, dass die endlichen Gleichungen irgend einer $r$-gliedrigen Gruppe von der gegebenen Zusammensetzung bekannt waren. Wir dachten uns damals durch Differentiationen und Eliminationen die infinitesimalen Transformationen zweier reciproker einfach transitiver Gruppen von der gegebenen Zusammensetzung bestimmt und zeigten, dass die Erledigung der Aufgabe dann nur noch algebraische Operationen und die Integration gewisser simultaner Systeme von gewöhnlichen Differentialgleichungen verlangt.

Wir lassen jetzt die damals gemachte Voraussetzung fallen; wir denken uns blos eine Zusammensetzung gegeben, also ein System von $r^3$ Constanten $c_{iks}$, das die Gleichungen:
\Folio{636}{Kapitel 27}{lie-III-later}{\PrintNumber{636}{636}}
\hypertarget{lie-tg-III-de-Kap-27-Eq-1}{}
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} \{ c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s} \} = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
befriedigt, und suchen alle $r$-gliedrigen transitiven Gruppen von der Zusammensetzung $c_{iks}$. Mit andern Worten: Wir suchen in $n$ Veränderlichen: $x_1 \ldots x_n$ ($0 < n \leqq r$) alle $r$-gliedrigen Gruppen:
\[
X_k f = \sum_{1}^{n}{}^{\tau} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r},
\]
die transitiv sind und deren infinitesimale Transformationen: $X_1 f \ldots X_r f$ gerade in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-2}{}
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen.

In Abschn.~I haben wir diese allgemeinere Aufgabe bereits erwähnt (S.~433~f.), aber nur theilweise erledigt, denn wir konnten zwar in gewissen Fällen durch ausführbare Operationen die endlichen Gleichungen einer $r$-gliedrigen Gruppe von der gegebenen Zusammensetzung $c_{iks}$ aufstellen, aber im Allgemeinen war uns das noch nicht möglich, wir hatten ja damals noch nicht einmal den Satz bewiesen, dass zu jedem Systeme von $r^3$ $c_{iks}$, das die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-1}{(1)} erfüllt, $r$-gliedrige Gruppen von der Zusammensetzung $c_{iks}$ gehören.

Diesen Satz haben wir zwar mittlerweile in Kapitel~17 von Abschn.~II bewiesen, indem wir zeigten, dass zu jedem derartigen Systeme von $c_{iks}$ eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ gefunden werden kann und dass sich die Bestimmung einer solchen Gruppe durch Integration von simultanen Systemen gewöhnlicher Differentialgleichungen leisten lässt (vgl. auch \mbox{\hyperlink{lie-tg-III-de-Par-115}{\S~115}} in Kap.~25 d. jetz. Abschn.), aber praktisch ist damit für die Erledigung unsrer gegenwärtigen Aufgabe nicht viel gewonnen, weil die betreffenden Integrationen zu schwierig sind.

Wir werden deshalb einen andern Weg einschlagen, um unsre gegenwärtige Aufgabe auf die in Kap.~22 von Abschn.~I erledigte zurückführen.
Wir werden nämlich zeigen, dass jedesmal, wenn ein System von $r^3$ Constanten $c_{iks}$ gegeben ist, man die infinitesimalen Transformationen zweier $r$-gliedriger reciproker einfach transitiver Gruppen von der Zusammensetzung $c_{iks}$ aufstellen kann und dass dazu nur die Auflösung einer algebraischen Gleichung erforderlich ist. Haben wir diesen Nachweis geführt, so ist aus den Entwicklungen
\Folio{637}{Kapitel 27}{lie-III-later}{\PrintNumber{637}{637}}von Kap.~22 des Abschn.~I unmittelbar klar, dass die Bestimmung aller $r$-gliedrigen transitiven Gruppen von der Zusammensetzung $c_{iks}$ ausser algebraischen Operationen nur noch die Integration gewisser simultaner Systeme von gewöhnlichen Differentialgleichungen erfordert.

Merkwürdigerweise lassen sich nun aber diese Differentialgleichungen sammt und sonders integriren. Gestützt auf die Entwicklungen des vorigen Kapitels werden wir nämlich zeigen, dass, \textit{sobald die infinitesimalen Transformationen jener beiden reciproken einfach transitiven Gruppen gefunden sind, ausser algebraischen Operationen nur noch gewisse Eliminationen und im ungünstigsten Falle gewisse Quadraturen erfordert werden, damit man die endlichen Gleichungen aller transitiven Gruppen von der gegebenen Zusammensetzung hinschreiben kann}\EDNote{fn109}{637}{*)}{Nachdem \gesperrt{Lie} schon im Jahre 1874 (Math. Ann. 1880, Bd.~16, S.~528) erkannt hatte, dass die complicirten Functionalgleichungen, welche alle $r$-gliedrigen Gruppen in $n$ Veränderlichen bestimmen, durch die Integration von \textit{gewöhnlichen} Differentialgleichungen erledigt werden können, bemerkte er im Sept.~1884 (Ges. d. W. zu Christiania 1884, Nr.~9), dass man immer \textit{ohne Integration} von Differentialgleichungen zuerst eine einfach transitive Gruppe gegebener Zusammensetzung und sodann alle gleichzusammengesetzten Gruppen aufstellen kann. Dieselbe Behauptung wurde, ebenfalls ohne Beweis, in den Math. Ann. Bd.~25, S.~135 unterm Text wiederholt. Dasselbe Problem wurde sodann in den Leipz. Berichten vom 13.~Febr. 1888 folgendermassen besprochen:\par „Die Bestimmung aller $r$-gliedrigen Gruppen von Punkttransformationen kann jedenfalls durch Integration von gewöhnlichen Differentialgleichungen geleistet werden. Schliesst man alle Gruppen mit ausgezeichneten infinitesimalen Transformationen aus, so lassen sich die betreffenden Differentialgleichungen leicht integriren. Lässt man dagegen die soeben eingeführte Beschränkung fallen, so wird die Integration jener Differentialgleichungen wesentlich schwieriger. Ich bin indess auch für diesen Fall zu dem Resultate gekommen, dass sich die betreffende Integration durchführen lässt. Diese Frage ist indess so verwickelt, dass ich mir eine definitive Entscheidung derselben für eine spätere Gelegenheit vorbehalten muss.“\par Endlich veröffentlichte \gesperrt{Lie} in den Leipz. Ber. vom 1.~Dec. 1890 die Note: „Bestimmung aller $r$-gliedrigen transitiven Gruppen durch ausführbare Operationen“, in der er die früher angegebenen Ergebnisse durch allgemeingültige Methoden bewies.}.

Begnügt man sich mit den \textit{infinitesimalen} Transformationen der gesuchten Gruppen, so ist auch dieses Ergebniss noch einer Vereinfachung fähig, die wir in Kap.~29 besprechen werden.

Die Aufgabe, die uns zunächst beschäftigen wird, ist folgende: \textit{Gegeben sind $r^3$ Constanten $c_{iks}$, die den Gleichungen} (1) \textit{genügen, gesucht werden die infinitesimalen Transformationen zweier $r$-gliedriger reciproker einfach transitiver Gruppen von der Zusammensetzung $c_{iks}$.} Wir müssen
\Folio{638}{Kapitel 27}{lie-III-later}{\PrintNumber{638}{638}}jedoch, um diese Aufgabe erledigen zu können, einige vorbereitende Betrachtungen einschalten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{122}

Es sei:
\hypertarget{lie-tg-III-de-Kap-27-Eq-3}{}
\begin{equation}\tag{3}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
irgend eine $r$-gliedrige Gruppe, die von den $r$ unabhängigen infinitesimalen Transformationen $X_1 f \ldots X_r f$ erzeugt ist und die Zusammensetzung $c_{iks}$ besitzt. Wenn wir auch vorläufig noch keine solche Gruppe kennen, so wissen wir doch, dass es welche giebt; wie sie gefunden werden, das kommt hier noch nicht in Betracht.

Die Gruppe (3) genügt den bekannten Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-4}{}
\begin{equation}\tag{4}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\, \xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r},
\end{equation}
sie besteht überdies aus paarweise inversen Transformationen und enthält die identische Transformation. Wir können daher nach \mbox{\hyperlink{lie-tg-III-de-S-565}{S.~565}}~f. voraussetzen, dass sich die $\psi_{jk}(a)$ für die Parameter: $a_1^0 \ldots a_r^0$ der identischen Transformation regulär verhalten und dass ihre Determinante für: $a = a^0$ einen endlichen von Null verschiedenen Werth besitzt. Dann sind auch in den Auflösungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-5}{}
\begin{equation}\tag{5}
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\, \frac{\partial x_i'}{\partial a_j} \range{k = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
der Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-4}{(4)} die $\alpha_{kj}(a)$ so beschaffen, dass sie sich für: $a_k = a_k^0$ regulär verhalten und dass zu gleicher Zeit ihre Determinante endlich und von Null verschieden bleibt.

Nach Abschn.~I, Kap.~21 gehört nun zu der Gruppe (3) eine mit ihr gleichzusammengesetzte einfache transitive Gruppe, ihre Parametergruppe.
Um diese Parametergruppe zu finden, führe man zuerst eine Transformation von der Form (3) mit den Parametern $a_1 \ldots a_r$ aus, dann eine mit den Parametern $b_1 \ldots b_r$; die entstehende Transformation hat wieder die Form (3) und ihre Parameter: $c_1 \ldots c_r$ drücken sich durch die $a$ und die $b$ in bekannter Weise aus:
\hypertarget{lie-tg-III-de-Kap-27-Eq-6}{}
\begin{equation}\tag{6}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}.
\end{equation}
Fasst man hier die $a$ und die $c$ als Veränderliche auf, die $b$ aber als Parameter, so stellen diese Gleichungen die Parametergruppe der Gruppe (3) dar.

Die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-6}{(6)} stellen aber nach Abschn.~I, S.~428~f. noch eine andre Gruppe dar; fasst man nämlich in ihnen die $b$ und die $c$ als Veränderliche und die $a$ als Parameter auf, so stellen sie die zur
\Folio{639}{Kapitel 27}{lie-III-later}{\PrintNumber{639}{639}}Parametergruppe reciproke Gruppe dar. Wir wollen diese letztere Gruppe von jetzt ab als die \textit{zweite Parametergruppe} bezeichnen, während die bisher Parametergruppe genannte Gruppe die \textit{erste Parametergruppe} heissen soll. Doch wollen wir festsetzen, dass jedesmal, wenn von der Parametergruppe schlechthin gesprochen wird, darunter die \textit{erste} Parametergruppe zu verstehen ist.

Wir wollen jetzt die infinitesimalen Transformationen der beiden Parametergruppen bilden und zwar zunächst die der \textit{ersten}.

Da die Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-3}{(3)} für: $a_k = a_k^0$ in die identische Transformation übergeht, so müssen die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-6}{(6)} für: $b_k = a_k^0$ ergeben: $c_k = a_k$. Wir werden daher jedenfalls gewisse infinitesimale Transformationen der ersten Parametergruppe finden, wenn wir in \hyperlink{lie-tg-III-de-Kap-27-Eq-6}{(6)} den $b_k$ solche Werthe: $a_k^0 + \delta \omega_k$ ertheilen, die von den $a_k^0$ unendlich wenig abweichen. Die infinitesimalen Transformationen der ersten Parametergruppe, die wir auf diese Weise erhalten, haben die Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-7}{}
\begin{equation}\tag{7}
a_k' = a_k + \sum_{1}^{r}{}^{j} \left[\frac{\partial \varphi_k(a, b)}{\partial b_j}\right]_{b = a^0} \delta \omega_j \range{k = 1 \ldots r},
\end{equation}
wo wir aus leicht begreiflichen Gründen $a_k'$ für $c_k$ geschrieben haben.

Es lässt sich nun auch leicht zeigen, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-7}{(7)} die allgemeine infinitesimale Transformation der ersten Parametergruppe darstellen, dass also unter den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-27-Eq-7}{(7)} $r$ unabhängige vorhanden sind. Nach Abschn.~I, S.~405 erfüllen ja die $\varphi_k(a, b)$ Identitäten von der Form:
\[
\frac{\partial \varphi_k(a, b)}{\partial b_j} \equiv \sum_{1}^{r}{}^{\tau} \psi_{\tau j}(b)\, \alpha_{\tau k}\bigl(\varphi_1(a, b) \ldots \varphi_r(a, b)\bigr)
\]
und die gehen bei der Substitution: $b_k = a_k^0$ über in:
\[
\left[\frac{\partial \varphi_k(a, b)}{\partial b_j}\right]_{b = a^0} \equiv \sum_{1}^{r}{}^{\tau} \psi_{\tau j}(a^0) \mathbin{.} \alpha_{\tau k}(a_1 \ldots a_r).
\]
Da nun die Determinante der $\psi_{\tau j}(a^0)$ endlich und von Null verschieden ist, und da die Determinante der $\alpha_{\tau k}(a)$ nicht identisch verschwindet, so folgt hieraus augenscheinlich, dass die $r$ infinitesimalen Transformationen:
\begin{gather*}
a_k' = a_k + \left[\frac{\partial \varphi_k(a, b)}{\partial b_j}\right]_{b = a^0} \delta \omega_j \range{k = 1 \ldots r} \\
{\scriptstyle (j = 1 \ldots r)}
\end{gather*}
von einander unabhängig sind.

\Folio{640}{Kapitel 27}{lie-III-later}{\PrintNumber{640}{640}}
In ganz ähnlicher Weise gelangt man zu den infinitesimalen Transformationen der \textit{zweiten} Parametergruppe.

Macht man in \hyperlink{lie-tg-III-de-Kap-27-Eq-6}{(6)} die Substitution: $a_k = a_k^0$, so ergiebt sich: $c_k = b_k$, man wird daher eine infinitesimale Transformation der zweiten Parametergruppe bekommen, wenn man die $a_k$ durch $a_k^0 + \delta \omega_k$ ersetzt. Die so entstehende infinitesimale Transformation lautet:
\hypertarget{lie-tg-III-de-Kap-27-Eq-8}{}
\begin{equation}\tag{8}
b_k' = b_k + \sum_{1}^{r}{}^{j} \left[\frac{\partial \varphi_k(a, b)}{\partial a_j}\right]_{a = a^0} \delta \omega_j \range{k = 1 \ldots r},
\end{equation}
wo $b_k'$ an Stelle von $c_k$ geschrieben ist; dass sie die allgemeine infinitesimale Transformation der zweiten Parametergruppe ist, könnte man in ähnlicher Weise einsehen, wie vorhin, doch würde das zu umständlich sein, da wir in Abschn.~I die grundlegenden Differentialgleichungen für die zweite Parametergruppe nicht mit angegeben haben. Wir schlagen deshalb einen andern Weg ein, der zugleich über die Bedeutung der zweiten Parametergruppe Licht verbreitet.

Bezeichnen wir wie üblich die Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-3}{(3)} mit $S_{(a)}$ und denken wir uns die $a$, $b$ und $c$ den Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-6}{(6)} unterworfen, so ist: $S_{(a)} S_{(b)} = S_{(c)}$, eine Gleichung, die sich offenbar auch schreiben lässt:
\hypertarget{lie-tg-III-de-Kap-27-Eq-9}{}
\begin{equation}\tag{9}
S_{(b)}^{-1} S_{(a)}^{-1} = S_{(c)}^{-1}.
\end{equation}
In unserm Falle stimmt nun die Schaar der $\infty^r$ Transformationen $S_{(a)}^{-1}$ mit der Schaar $S_{(a)}$ überein, $S_{(a)}^{-1}$ ist also nur eine andre Form der Gruppe: $X_1 f \ldots X_r f$. Legen wir aber diese Form der Gruppe: $X_1 f \ldots X_r f$ zu Grunde, so ergiebt sich aus Gleichung \hyperlink{lie-tg-III-de-Kap-27-Eq-9}{(9)} sofort, dass die beiden Parametergruppen ihre Rollen vertauscht haben, die bisher die zweite war, ist jetzt die erste und umgekehrt. Mit andern Worten: \textit{Die zweite Parametergruppe der Gruppe: $S_{(a)}$ ist zugleich die erste Parametergruppe der Gruppe: $S_{(a)}^{-1}$.}

Bedenkt man endlich, dass die Gruppe: $X_1 f \ldots X_r f$ in der Form: $S_{(a)}^{-1}$ durch Gleichungen von der Gestalt:
\[
x_i = F_i(x_1' \ldots x_n';\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
dargestellt wird und dass hier die $x_i$ als Functionen der $a$ betrachtet Differentialgleichungen von der Form:
\[
\frac{\partial x_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \vartheta_{jk}(a)\, \xi_{ji}(x) \range{i = 1 \ldots n;\; k = 1 \ldots r}
\]
befriedigen (s.~\mbox{\hyperlink{lie-tg-III-de-S-555}{S.~555}}), und beachtet man überdies, dass die Determinante der $\vartheta_{jk}$ für: $a = a^0$ einen endlichen von Null verschiedenen Werth hat, so übersieht man sofort, dass die bei der ersten \Folio{641}{Kapitel 27}{lie-III-later}{\PrintNumber{641}{641}}Parametergruppe angestellten Betrachtungen sich unmittelbar auf die infinitesimale Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-8}{(8)} anwenden lassen und dass (8) wirklich die allgemeine infinitesimale Transformation der zweiten Parametergruppe darstellt.

Die gefundenen Ausdrücke für die infinitesimalen Transformationen der beiden Parametergruppen haben einen begrifflichen Sinn, den wir jetzt noch entwickeln wollen, weil er für die praktische Berechnung dieser infinitesimalen Transformationen von Bedeutung ist.

Die rechten Seiten der Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-7}{(7)} stellen die Parameter einer gewissen Transformation unsrer Gruppe (3) dar. Aus der Ableitung der Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-7}{(7)} geht hervor, dass man diese Transformation erhält, wenn man zuerst die Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-3}{(3)} ausführt und dann die ebenfalls der Schaar (3) angehörige Transformation $S_{(a^0 + \delta \omega)}$, die augenscheinlich die Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-10}{}
\begin{equation}\tag{10}
x_i' = x_i + \sum_{1}^{r}{}^{k} \left[\frac{\partial f_i(x, a)}{\partial a_k}\right]_{a = a_0} \delta \omega_k \range{i = 1 \ldots n}
\end{equation}
besitzt. Nun stellen die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-10}{(10)}, wenn man $\delta \omega_1 \allowbreak{}\ldots \delta \omega_r$ willkürlich lässt, die allgemeine infinitesimale Transformation der Gruppe (3) dar (s.~Abschn.~I, S.~77~f.), andrerseits stellen die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-7}{(7)} die allgemeine infinitesimale Transformation der ersten Parametergruppe dar, also ergiebt sich, dass man diese letztere infinitesimale Transformation folgendermassen berechnen kann:

\textit{Man führt zuerst die allgemeine Transformation $S_{(a)}$ der Gruppe (3) aus, dann ihre allgemeine infinitesimale Transformation: $\Sigma \lambda_k X_k f$ und berechnet die der Transformation $S_{(a)}$ unendlich benachbarte Transformation $S_{(a + \delta a)}$, die auf diese Weise entsteht. Die Ausdrücke: $\delta a_1 \allowbreak{}\ldots \delta a_r$ stellen dann die unendlich kleinen Zuwachse dar, die $a_1 \ldots a_r$ bei der allgemeinen infinitesimalen Transformation der ersten Parametergruppe erhalten.}

Für die zweite Parametergruppe ergiebt sich ebenso die Regel:

\textit{Man führt zuerst die allgemeine infinitesimale Transformation: $\Sigma \lambda_k X_k f$ der Gruppe (3) aus und dann die allgemeine endliche Transformation $S_{(a)}$ dieser Gruppe und berechnet die der Transformation $S_{(a)}$ unendlich benachbarte Transformation $S_{(a + \delta a)}$, die auf diese Weise entsteht. Die Ausdrücke: $\delta a_1 \allowbreak{}\ldots \delta a_r$ sind dann die unendlich kleinen Zuwachse, die $a_1 \ldots a_r$ bei der allgemeinen infinitesimalen Transformation der zweiten Parametergruppe erhalten.}

Alles das ist selbstverständlich nur unter der Voraussetzung gültig, die wir auf \mbox{\hyperlink{lie-tg-III-de-S-638}{S.~638}} gemacht haben, unter der Voraussetzung nämlich,
\Folio{642}{Kapitel 27}{lie-III-later}{\PrintNumber{642}{642}}dass sich die $\psi_{jk}(a)$ in der Umgebung der Parameter: $a_1^0 \ldots a_r^0$ der identischen Transformation regulär verhalten und dass die Determinante der $\psi_{jk}(a^0)$ nicht verschwindet. Diese Voraussetzung kann aber durch eine andre ersetzt werden, die für die praktischen Anwendungen viel bequemer ist. Man braucht blos zu verlangen, \textit{dass sich die $f_i(x, a)$ in der Umgebung von $a_1^0 \ldots a_r^0$ regulär verhalten und dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-10}{(10)} bei willkürlichen $\delta \omega_k$ eine Schaar von $\infty^{r-1}$ verschiedenen infinitesimalen Transformationen darstellen.}

In der That, wenn die vorhin wiederholte Voraussetzung erfüllt ist, so sind es offenbar auch die eben angegebenen Forderungen. Sind umgekehrt diese Forderungen erfüllt, so ist es auch jene Voraussetzung. Dann bestehen nämlich wegen der Differentialgleichungen (4) die Identitäten:
\[
\left[\frac{\partial f_i(x, a)}{\partial a_k}\right]_{a = a^0} \equiv \sum_{1}^{r}{}^{j} \psi_{jk}(a^0)\, \xi_{ji}(x).
\]
Setzt man nun in diesen für $x_1 \ldots x_n$ der Reihe nach $r$ verschiedene Werthsysteme: $x_1^{(\mu)} \allowbreak{}\ldots x_n^{(\mu)}$ ($\mu = 1 \ldots r$) von allgemeiner gegenseitiger Lage, so erhält man ein Gleichungssystem, das nach den $\psi_{jk}(a^0)$ auflösbar ist (s.~Abschn.~I, S.~66, Satz~5) und zwar ergeben sich offenbar für alle $\psi_{jk}(a^0)$ endliche Werthe. Dass andrerseits die Determinante der $\psi_{jk}(a^0)$ nicht identisch verschwindet, folgt daraus, dass es unter den infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-27-Eq-10}{(10)} $r$ von einander unabhängige giebt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{123}

Wir wenden uns jetzt zur Erledigung der auf \mbox{\hyperlink{lie-tg-III-de-S-637}{S.~637}} gestellten Aufgabe.

Da die $r^3$ Constanten $c_{iks}$, die uns gegeben sind, den Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-1}{(1)} genügen, so ist es sicher, dass es in einer geeigneten Zahl von Veränderlichen, etwa in den $n$ Veränderlichen $x_1 \ldots x_n$ $r$ unabhängige infinitesimale Transformationen:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
giebt, die paarweise in Beziehungen von der Form:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks}\, X_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen und also eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ erzeugen. Die endlichen Gleichungen dieser Gruppe lauten dann in der kanonischen Form:
\Folio{643}{Kapitel 27}{lie-III-later}{\PrintNumber{643}{643}}
\hypertarget{lie-tg-III-de-Kap-27-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
x_i' = x_i + \frac{t}{1} \sum_{k}^{1 \ldots r} \lambda_k \xi_{ki} + \frac{t^2}{1 \mathbin{.} 2} \sum_{kj}^{1 \ldots r} \lambda_k \lambda_j X_k \xi_{ji} + \cdots \\
{\scriptstyle (i = 1 \ldots n)}
\end{gathered}
\right.
\end{equation}
und nach Abschn.~I, S.~255 können wir den Ausdruck:
\hypertarget{lie-tg-III-de-Kap-27-Eq-12}{}
\begin{equation}\tag{12}
t \sum_{1}^{r}{}^{k} \lambda_k X_k f = \sum_{1}^{r}{}^{k} e_k X_k f \qquad (\lambda_k t = e_k)
\end{equation}
geradezu als Symbol der endlichen Transformation benutzen, die durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-11}{(11)} dargestellt wird. Bei Anwendung dieser Symbolik müssen wir aber, um folgerichtig zu sein, als Symbol der allgemeinen infinitesimalen Transformation der Gruppe einen Ausdruck von der Form:
\[
\sum_{1}^{r}{}^{k} \delta \omega_k X_k f
\]
verwenden, unter $\delta \omega_1 \allowbreak{}\ldots \delta \omega_r$ willkürliche unendlich kleine Grössen verstanden.

Obwohl wir nun in Wahrheit noch keine infinitesimalen Transformationen: $X_1 f \ldots X_r f$ von der hier angenommenen Beschaffenheit kennen, so werden wir doch mit Hülfe der im vorigen Paragraphen gegebenen Vorschriften dazu gelangen, die infinitesimalen Transformationen der beiden Parametergruppen zu berechnen, die zu der Gruppe (11) gehören. Damit sind dann zugleich die infinitesimalen Transformationen zweier $r$-gliedriger reciproker einfach transitiver Gruppen von der Zusammensetzung $c_{iks}$ gefunden.

Dass die Vorschriften des vorigen Paragraphen auf den gegenwärtigen Fall anwendbar sind, unterliegt nach \mbox{\hyperlink{lie-tg-III-de-S-642}{S.~642}} keinem Zweifel, denn die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-11}{(11)} verhalten sich ja in der Umgebung der Parameter: $\lambda_1 = \cdots = \lambda_r = 0$ der identischen Transformation regulär und ausserdem erhält man, wenn man in \hyperlink{lie-tg-III-de-Kap-27-Eq-11}{(11)} die Parameter $\lambda_k$ unendlich klein, etwa $= \delta \lambda_k$ wählt, eine Schaar:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta \lambda_k\, \xi_{ki}(x_1 \ldots x_n) \range{i = 1 \ldots n}
\]
von infinitesimalen Transformationen, die wegen der Unabhängigkeit von: $X_1 f \ldots X_r f$ aus $\infty^{r-1}$ verschiedenen Transformationen besteht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{124}

Wir suchen zuerst die infinitesimalen Transformationen der \textit{zweiten} Parametergruppe der Gruppe (11).

Nach der auf \mbox{\hyperlink{lie-tg-III-de-S-641}{S.~641}} gegebenen Regel finden wir diese \Folio{644}{Kapitel 27}{lie-III-later}{\PrintNumber{644}{644}}infinitesimalen Transformationen folgendermassen: Wir führen zuerst die allgemeine infinitesimale Transformation: $\Sigma \delta \omega_k X_k f$ der Gruppe (11) aus und dann ihre allgemeine endliche Transformation: $\Sigma e_k X_k f$. Durch Nacheinanderausführung dieser beiden Transformationen müssen wir eine Transformation von der Form: $\Sigma (e_k + \delta e_k) X_k f$ erhalten, wo $\delta e_1 \allowbreak{}\ldots \delta e_r$ die unendlich kleinen Zuwachse sind, die $e_1 \ldots e_r$ bei der allgemeinen infinitesimalen Transformation der zweiten Parametergruppe bekommen.

Es handelt sich also darum, $\delta e_1 \allowbreak{}\ldots \delta e_r$ durch: $\delta \omega_1 \allowbreak{}\ldots \delta \omega_r$ auszudrücken; das aber gelingt uns durch ein Verfahren, das Lie schon 1878 in seinem norwegischen Archive entwickelt hat.

Wir lösen zunächst die umgekehrte Aufgabe, das heisst wir drücken die $\delta \omega_k$ durch die $\delta e_k$ aus. Wir setzen: $e_k = \lambda_k t$ und definiren $\delta \lambda_k$ durch die Gleichung: $t \delta \lambda_k = \delta e_k$, dann kommt diese umgekehrte Aufgabe darauf hinaus, die infinitesimale Transformation: $\Sigma \delta \omega_k X_k f$ so zu bestimmen, dass durch Nacheinanderausführung der beiden Transformationen: $\Sigma \delta \omega_k X_k f$ und: $t \Sigma \lambda_k X_k f$ die Transformation:
\[
t \Sigma (\lambda_k + \delta \lambda_k) X_k f
\]
entsteht.

Um die Lösung dieser Aufgabe zu vereinfachen, führen wir an Stelle der $x$ neue Veränderliche: $y_1 \ldots y_n$ ein, die so gewählt sind, dass der Ausdruck: $\Sigma \lambda_k X_k f$ die einfache Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-13}{}
\begin{equation}\tag{13}
\sum \lambda_k X_k f = \frac{\partial f}{\partial y_n}
\end{equation}
bekommt. Das ist immer möglich und zwar hängen die neuen Veränderlichen ausser von den $x$ natürlich auch noch von $\lambda_1 \allowbreak{}\ldots \lambda_r$ ab. Wir können daher annehmen, dass $X_1 f \ldots X_r f$ in den neuen Veränderlichen die Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-14}{}
\begin{equation}\tag{14}
X_k f = \sum_{1}^{n}{}^{i} \eta_{ki}(y_1 \ldots y_n) \frac{\partial f}{\partial y_i} \range{k = 1 \ldots r}
\end{equation}
erhält, wo die $\eta_{ki}$ ebenfalls von $\lambda_1 \allowbreak{}\ldots \lambda_r$ abhängen.

In den neuen Veränderlichen hat die Transformation mit dem Symbole: $t \Sigma \lambda_k X_k f$ das Symbol:
\[
t \sum_{1}^{r}{}^{k} \lambda_k X_k f = t \frac{\partial f}{\partial y_n}
\]
(s.~Abschn.~I, S.~255), ihre Gleichungen lauten daher einfach:
\hypertarget{lie-tg-III-de-Kap-27-Eq-15}{}
\begin{equation}\tag{15}
y_1' = y_1, \ldots, y_{n-1}' = y_{n-1},\quad y_n' = y_n + t.
\end{equation}
Denken wir uns demnach zuerst die infinitesimale Transformation: $\Sigma \delta \omega_k X_k f$ und dann die endliche Transformation: $t \Sigma \lambda_k X_k f$ ausgeführt,
\Folio{645}{Kapitel 27}{lie-III-later}{\PrintNumber{645}{645}}so finden wir eine Transformation, die in den neuen Veränderlichen geschrieben die Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
\begin{aligned}
y_n' &= y_n + t + \sum_{1}^{r}{}^{k} \delta \omega_k \eta_{kn}(y_1 \ldots y_{n-1},\, y_n) \\
y_i' &= y_i \phantom{{}+ t} + \sum_{1}^{r}{}^{k} \delta \omega_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n)
\end{aligned} \\
\range{i = 1 \ldots n - 1}
\end{gathered}
\right.
\end{equation}
besitzt.

Andrerseits erhält die Transformation mit dem Symbole:
\[
t \Sigma (\lambda_k + \delta \lambda_k) X_k f
\]
jetzt das Symbol:
\[
t \sum_{1}^{r}{}^{k} (\lambda_k + \delta \lambda_k) X_k f = t \frac{\partial f}{\partial y_n} + t \sum_{1}^{r}{}^{k} \delta \lambda_k X_k f,
\]
ihre Gleichungen sind demnach durch das simultane System:
\hypertarget{lie-tg-III-de-Kap-27-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
\begin{aligned}
\frac{dy_n'}{dt} &= 1 + \sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{kn}(y_1' \ldots y_n') \\
\frac{dy_i'}{dt} &= \phantom{1 +{}} \sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1' \ldots y_n')
\end{aligned} \\
\range{i = 1 \ldots n - 1}
\end{gathered}
\right.
\end{equation}
mit den Anfangsbedingungen: $y_\nu' = y_\nu$ für $t = 0$ bestimmt.

Bei der Integration des simultanen Systems \hyperlink{lie-tg-III-de-Kap-27-Eq-17}{(17)} müssen wir berücksichtigen, dass $\delta \lambda_1 \allowbreak{}\ldots \delta \lambda_r$ unendlich kleine Grössen sind; wir brauchen also blos die Glieder von erster Ordnung in den $\delta \lambda$ mitzunehmen. Wären die $\delta \lambda$ gleich Null, so stellten die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-15}{(15)} die Integralgleichungen des simultanen Systems \hyperlink{lie-tg-III-de-Kap-27-Eq-17}{(17)} dar; wollen wir daher die Integralgleichungen dieses simultanen Systems bis auf die Glieder von erster Ordnung in den $\delta \lambda$ genau haben, so müssen wir auf den rechten Seiten von \hyperlink{lie-tg-III-de-Kap-27-Eq-17}{(17)} für $y_1' \ldots y_n'$ die Werthe (15) einsetzen und dann von $0$ bis $t$ integriren. Die gewünschten Integralgleichungen lassen sich auf diese Weise in der Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
\begin{aligned}
y_n' &= y_n + t + \sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{kn}(y_1 \ldots y_{n-1},\, y_n + t)\, dt \\
y_i' &= y_i \phantom{{}+ t} + \sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)\, dt
\end{aligned} \\
\range{i = 1 \ldots n - 1}
\end{gathered}
\right.
\end{equation}
darstellen.

\Folio{646}{Kapitel 27}{lie-III-later}{\PrintNumber{646}{646}}
Die zu erledigende Aufgabe kommt jetzt darauf hinaus, nachzuweisen, dass sich die $\delta \omega_k$ derart als Functionen von $\delta \lambda_1 \allowbreak{}\ldots \delta \lambda_r$ und $t$ bestimmen lassen, dass die beiden Transformationen \hyperlink{lie-tg-III-de-Kap-27-Eq-16}{(16)} und (18) zusammenfallen, dass also die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-19}{}
\begin{equation}\tag{19}
\left\{
\begin{gathered}
\sum_{1}^{r}{}^{k} \delta \omega_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n) = \sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)\, dt \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
zu Identitäten werden. Dieser Nachweis gelingt ziemlich leicht, weil es hier in unserm Falle möglich ist, die Integrale auf den rechten Seiten von \hyperlink{lie-tg-III-de-Kap-27-Eq-19}{(19)} auszuführen.

Zu diesem Zwecke versuchen wir $r$ Functionen: $\chi_1 \ldots \chi_r$ von $t$ und den $\delta \lambda$ ausfindig zu machen, die $n$ Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-20}{}
\begin{equation}\tag{20}
\left\{
\begin{gathered}
\sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) = \sum_{1}^{r}{}^{k} \chi_k \eta_{ki}(y_1 \ldots y_n) \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
identisch befriedigen; ist uns das nämlich gelungen, so brauchen wir blos:
\hypertarget{lie-tg-III-de-Kap-27-Eq-21}{}
\begin{equation}\tag{21}
\delta \omega_k = \int\limits_{0}^{t} \chi_k\, dt \range{k = 1 \ldots r}
\end{equation}
zu setzen, um auch die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-19}{(19)} identisch zu erfüllen.

Die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-20}{(20)} bestehen offenbar dann und nur dann identisch, wenn die $\chi_k$ den Gleichungen:
\[
\sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1 \ldots y_n) = \sum_{1}^{r}{}^{k} \chi_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n - t)
\]
oder, was auf dasselbe hinauskommt, den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-22}{}
\begin{equation}\tag{22}
\frac{\partial}{\partial t} \sum_{1}^{r}{}^{k} \chi_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n - t) = 0 \range{i = 1 \ldots n}
\end{equation}
und den Anfangsbedingungen: $\chi_k = \delta \lambda_k$ für $t = 0$ genügen. Nun ist aber unter den gemachten Voraussetzungen:
\[
\left( \sum_{1}^{r}{}^{k} \lambda_k X_k f,\, X_j f \right) = \sum_{ks}^{1 \ldots r} \lambda_k c_{kjs} X_s f
\]
oder wegen \hyperlink{lie-tg-III-de-Kap-27-Eq-13}{(13)}:
\[
\sum_{1}^{n}{}^{i} \frac{\partial \eta_{ji}(y_1 \ldots y_n)}{\partial y_n} \frac{\partial f}{\partial y_i} = \sum_{ks}^{1 \ldots r} \lambda_k c_{kjs} \sum_{1}^{n}{}^{i} \eta_{si}(y_1 \ldots y_n) \frac{\partial f}{\partial y_i},
\]
\Folio{647}{Kapitel 27}{lie-III-later}{\PrintNumber{647}{647}}woraus sich ergiebt:
\hypertarget{lie-tg-III-de-Kap-27-Eq-23}{}
\begin{equation}\tag{23}
\left\{
\begin{gathered}
\frac{\partial \eta_{ji}(y_1 \ldots y_n)}{\partial y_n} = \sum_{ks}^{1 \ldots r} \lambda_k c_{kjs} \eta_{si}(y_1 \ldots y_n) \\
\range{j = 1 \ldots r;\; i = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
Auf Grund dieser Gleichungen erhält (22) bei Ausführung der Differentiation die Form:
\begin{gather*}
\sum_{1}^{r}{}^{k} \frac{\partial \chi_k}{\partial t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n - t) - \\
- \sum_{kjs}^{1 \ldots r} \chi_k \lambda_j c_{jks} \eta_{si}(y_1 \ldots y_{n-1},\, y_n - t) = 0
\end{gather*}
und diese Gleichungen zerfallen endlich, wegen der Unabhängigkeit der infinitesimalen Transformation: $X_1 f \ldots X_r f$ in die folgenden:
\hypertarget{lie-tg-III-de-Kap-27-Eq-24}{}
\begin{equation}\tag{24}
\frac{\partial \chi_k}{\partial t} = \sum_{1}^{r}{}^{j} \lambda_j \sum_{\mathrm{I}}^{r}{}^{s} c_{jsk} \chi_s \range{k = 1 \ldots r},
\end{equation}
die zusammen mit den Anfangsbedingungen: $\chi_k = \delta \lambda_k$ für $t = 0$ die Functionen $\chi_k$ vollständig bestimmen.

Die Differentialgleichungen (24) erinnern lebhaft an die Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-25}{}
\begin{equation}\tag{25}
\frac{de_k'}{dt} + \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{jsk} e_s' = 0 \range{k = 1 \ldots r},
\end{equation}
die nach S.~273 von Abschn.~I zusammen mit den Anfangsbedingungen: $e_k' = e_k$ für $t = 0$ die endlichen Gleichungen einer gewissen linearen homogenen Gruppe bestimmen, nämlich die endlichen Gleichungen der adjungirten Gruppe\EDNote{fn110}{647}{*)}{Dass hier die adjungirte Gruppe auftritt, kann nicht überraschen; denn führt man in die allgemeine infinitesimale Transformation: $\Sigma e_k X_k f$ der Gruppe: $X_1 f \ldots X_r f$ neue Veränderliche ein vermöge der Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-15}{(15)} dieser Gruppe, so erhält man nothwendig eine infinitesimale Transformation von der Form: $\Sigma e_k' X_k f$, wo die Beziehung zwischen den $e_k'$ und den $e_k$ durch eine Transformation der adjungirten Gruppe bestimmt ist (s. Abschn.~I, S.~270 ff.).}, die zu den $r$-gliedrigen Gruppen von der Zusammensetzung $c_{iks}$ gehört. In der That verwandeln sich die Differentialgleichungen (24) sofort in die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-25}{(25)}, wenn man $t$ durch $-t$ und $\chi_k$ durch $e_k'$ ersetzt. Nehmen wir daher an, dass wir durch Integration von \hyperlink{lie-tg-III-de-Kap-27-Eq-25}{(25)} die endlichen Gleichungen der adjungirten Gruppe in der Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-26}{}
\begin{equation}\tag{26}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, e_j \range{k = 1 \ldots r}
\end{equation}
\Folio{648}{Kapitel 27}{lie-III-later}{\PrintNumber{648}{648}}gefunden haben --- es ist das nebenbei bemerkt die kanonische Form dieser endlichen Gleichungen --- so lauten die gesuchten Lösungen der Differentialgleichungen (24) folgendermassen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-27}{}
\begin{equation}\tag{27}
\chi_k = \sum_{1}^{r}{}^{j} \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \delta \lambda_j \range{k = 1 \ldots r}.
\end{equation}
Durch Einsetzen dieser Werthe von $\chi_1 \ldots \chi_r$ müssen sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-20}{(20)} in Identitäten verwandeln, wir haben also:
\hypertarget{lie-tg-III-de-Kap-27-Eq-20p}{}
\begin{equation}\tag{20'}
\left\{
\begin{gathered}
\begin{aligned}
&\sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) \equiv \\
\equiv{}&\sum_{kj}^{1 \ldots r} \delta \lambda_j \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n)
\end{aligned} \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
für alle Werthe der $\delta \lambda_k$, der $y_i$ und von $t$. Andrerseits bekommen wir nach \hyperlink{lie-tg-III-de-Kap-27-Eq-21}{(21)} die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-28}{}
\begin{equation}\tag{28}
\delta \omega_k = \sum_{1}^{r}{}^{j} \delta \lambda_j \int\limits_{0}^{t} \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, dt \range{k = 1 \ldots r}
\end{equation}
zur Bestimmung der $\delta \omega_k$.

Die Functionen $\varrho_{kj}(\lambda t)$ lassen sich durch ausführbare Operationen bestimmen. Da nämlich die Differentialgleichungen (25) linear und homogen sind und lauter constante Coefficienten haben, so kann man bekanntlich ihre Integration durchführen, sobald man die algebraische Gleichung:
\hypertarget{lie-tg-III-de-Kap-27-Eq-29}{}
\begin{equation}\tag{29}
\left|\,
\begin{gathered}
\varepsilon_{sk} \sigma + \sum_{1}^{r}{}^{j} c_{jsk} \lambda_j \\
{\scriptstyle (s,\, k = 1 \ldots r)}
\end{gathered}
\,\right| = 0
\end{equation}
aufgelöst hat, wo $\sigma$ die Unbekannte ist und wo $\varepsilon_{sk}$ wie gewöhnlich $= 0$ oder $= 1$ ist, jenachdem $s$ und $k$ ungleich oder gleich sind. Bezeichnen wir die von einander verschiedenen Wurzeln dieser Gleichung mit: $\sigma_1 \allowbreak{}\ldots \sigma_m$, so werden bekanntlich die $\varrho_{kj}(\lambda t)$ lineare Functionen der $m$ Ausdrücke:
\hypertarget{lie-tg-III-de-Kap-27-Eq-30}{}
\begin{equation}\tag{30}
e^{\sigma_1 t} \ldots e^{\sigma_m t}
\end{equation}
mit Coefficienten, die ihrerseits ganze Functionen von $t$ und rationale Functionen der Grössen: $\lambda_1 \allowbreak{}\ldots \lambda_r$, $\sigma_1 \allowbreak{}\ldots \sigma_m$ sind.

Hieraus ergiebt sich ferner, dass auch die Integrale in den \Folio{649}{Kapitel 27}{lie-III-later}{\PrintNumber{649}{649}}Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-28}{(28)} ausführbar sind. In der That, es wird offenbar das Integral:
\[
\int\limits_{0}^{t} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, dt
\]
wieder eine lineare Function der $m$ Ausdrücke (30), mit Coefficienten, die ganze Functionen von $t$ und rationale Functionen von $\lambda_1 \allowbreak{}\ldots \lambda_r$, $\sigma_1 \allowbreak{}\ldots \sigma_m$ sind. Bedenken wir überdies, dass dieses Integral für $t = 0$ verschwindet und dass $\varrho_{kj}$ die Grössen $t$ und $\lambda_1 \allowbreak{}\ldots \lambda_r$ nur in den Verbindungen: $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ enthält, so können wir setzen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-31}{}
\begin{equation}\tag{31}
\int\limits_{0}^{t} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, dt = t \mathbin{.} \psi_{kj}(\lambda_1 t, \ldots, \lambda_r t),
\end{equation}
wo die $\psi_{kj}(\lambda t)$ Functionen von genau derselben Beschaffenheit sind, wie die $\varrho_{kj}(\lambda t)$.

Durch Benutzung dieser Formeln ergeben sich aus den Identitäten (20') die nachstehenden:
\hypertarget{lie-tg-III-de-Kap-27-Eq-20pp}{}
\begin{equation}\tag{20''}
\left\{
\begin{gathered}
\begin{aligned}
&\sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)\, dt \equiv \\
\equiv{}&\sum_{kj}^{1 \ldots r} t \delta \lambda_j \psi_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n)
\end{aligned} \\
\range{i = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
die ebenfalls für alle Werthe der $\delta \lambda_k$, der $y_i$ und von $t$ gültig sind. Ausserdem aber bekommen wir nach \hyperlink{lie-tg-III-de-Kap-27-Eq-28}{(28)}:
\hypertarget{lie-tg-III-de-Kap-27-Eq-28p}{}
\begin{equation}\tag{28'}
\delta \omega_k = \sum_{1}^{r}{}^{j} t \delta \lambda_j \psi_{kj}(-\lambda_1 t, \ldots, -\lambda_r t) \range{k = 1 \ldots r}
\end{equation}
als endgültige Darstellung der $\delta \omega_k$.

Wir wollen hier gleich noch erwähnen, dass $\varrho_{kj}(\lambda t)$ für: $t = 0$ den Werth $\varepsilon_{kj}$ annimmt, was unmittelbar einleuchtet und woraus offenbar folgt, dass für: $t = 0$ auch $\psi_{kj}(\lambda t) = \varepsilon_{kj}$ wird. Hierin liegt, dass die Determinante der $\psi_{kj}(\lambda t)$ nicht identisch verschwindet und für $t = 0$ den Werth $1$ besitzt.

Durch die vorstehenden Entwicklungen ist Folgendes bewiesen: Wenn man zuerst die infinitesimale Transformation: $\Sigma \delta \omega_k X_k f$ ausführt, wo die $\delta \omega_k$ aus (28') zu entnehmen sind, und dann die endliche Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-15}{(15)}, so ergiebt sich die Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-18}{(18)}. Kehren wir daher zu den ursprünglichen Veränderlichen: $x_1 \ldots x_n$
\Folio{650}{Kapitel 27}{lie-III-later}{\PrintNumber{650}{650}}zurück und setzen wir wieder: $\lambda_k t = e_k$ und: $t \mathbin{.} \delta \lambda_k = \delta e_k$, so können wir auch sagen:

\textit{Führt man zuerst die infinitesimale Transformation mit dem Symbole:}
\[
\sum_{1}^{r}{}^{k} \delta \omega_k \mathbin{.} X_k f = \sum_{jk}^{1 \ldots r} \delta e_j \psi_{kj}(-e_1, \ldots, -e_r)\, X_k f
\]
\textit{aus und dann die endliche Transformation mit dem Symbole:}
\begin{equation}\tag{12}
\sum_{1}^{r}{}^{k} e_k X_k f,
\end{equation}
\textit{so erhält man eine Transformation, deren Symbol die Gestalt:}
\[
\sum_{1}^{r}{}^{k} (e_k + \delta e_k)\, X_k f
\]
\textit{besitzt.}

Was die Form der Functionen: $\psi_{kj}$ angeht, so ist Folgendes zu bemerken: Die Grössen: $\sigma_1 \allowbreak{}\ldots \sigma_m$ sind algebraische Functionen von $\lambda_1 \allowbreak{}\ldots \lambda_r$ und zwar sind sie homogen von erster Ordnung, demnach enthalten $\sigma_1 t,\allowbreak{} \ldots,\allowbreak{} \sigma_m t$ die $\lambda$ und $t$ nur in den Verbindungen: $\lambda_k t = e_k$ und werden, wenn man sie durch: $e_1 \ldots e_r$ ausdrückt, die $m$ verschiedenen Wurzeln der Gleichung:
\hypertarget{lie-tg-III-de-Kap-27-Eq-29p}{}
\begin{equation}\tag{29'}
\left|\,
\begin{gathered}
\varepsilon_{sk} \sigma' + \sum_{1}^{r}{}^{s} c_{jsk} e_j \\
{\scriptstyle (s,\, k = 1 \ldots r)}
\end{gathered}
\,\right| = 0.
\end{equation}
Setzen wir daher: $\sigma_\mu t = \sigma_\mu'$, so werden die $\psi_{kj}(e_1 \allowbreak{}\ldots e_r)$ lineare Functionen der $m$ Ausdrücke:
\hypertarget{lie-tg-III-de-Kap-27-Eq-30p}{}
\begin{equation}\tag{30'}
e^{\sigma_1'} \ldots e^{\sigma_m'},
\end{equation}
mit Coefficienten, die ihrerseits rationale Functionen von: $e_1 \ldots e_r$ und: $\sigma_1' \allowbreak{}\ldots \sigma_m'$ sind.

Jetzt sind wir aber auch im Stande die infinitesimalen Transformationen der \textit{zweiten} Parametergruppe anzugeben. Da nämlich die Determinante der $\psi_{kj}(\lambda t)$ nicht verschwindet, so sind die $r$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-28pp}{}
\begin{equation}\tag{28''}
\delta \omega_k = \sum_{1}^{r}{}^{j} \delta e_j \psi_{kj}(-e_1, \ldots, -e_r) \range{k = 1 \ldots r}
\end{equation}
nach: $\delta e_1 \allowbreak{}\ldots \delta e_r$ auflösbar. Wir können also bei ganz beliebigen $\delta \omega_k$ stets die Transformation: $\Sigma (e_k + \delta e_k) X_k f$ berechnen, die durch Nacheinanderausführung der beiden Transformationen: $\Sigma \delta \omega_k X_k f$ und: $\Sigma e_k X_k f$ entsteht; die betreffenden Werthe von: $\delta e_1 \allowbreak{}\ldots \delta e_r$ stellen dann nach \mbox{\hyperlink{lie-tg-III-de-S-644}{S.~644}} die unendlich kleinen Zuwachse dar, die $e_1 \ldots e_r$
\Folio{651}{Kapitel 27}{lie-III-later}{\PrintNumber{651}{651}}bei der allgemeinen infinitesimalen Transformation der zweiten Parametergruppe erhalten.

Um die Auflösung der Gleichungen $(28'')$ durchzuführen, denken wir uns $r^2$ Functionen: $\alpha_{kj}(e_1 \allowbreak{}\ldots e_r)$ aus den $r^2$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-32}{}
\begin{equation}\tag{32}
\sum_{1}^{r}{}^{k} \alpha_{ks}(e_1 \ldots e_r) \psi_{kj}(e_1 \ldots e_r) = \varepsilon_{sj} \range{s,\, j = 1 \ldots r}
\end{equation}
berechnet. Diese Functionen werden in Folge der Beschaffenheit der $\psi_{kj}$ rationale Functionen von: $e_1 \ldots e_r$, $\sigma_1' \allowbreak{}\ldots \sigma_m'$ und den Grössen $(30')$; mit ihrer Hülfe lassen sich die Auflösungen der Gleichungen $(28'')$ in der Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-33}{}
\begin{equation}\tag{33}
\delta e_s = \sum_{1}^{r}{}^{k} \delta\omega_k \alpha_{ks}(-e_1, \ldots, -e_r) \range{s = 1 \ldots r}
\end{equation}
darstellen und es sind demnach:
\hypertarget{lie-tg-III-de-Kap-27-Eq-34}{}
\begin{equation}\tag{34}
B_k f = \sum_{1}^{r}{}^{s} \alpha_{ks}(-e_1, \ldots, -e_r) \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\end{equation}
infinitesimale Transformationen der \textit{zweiten} Parametergruppe. Dass diese infinitesimalen Transformationen von einander unabhängig sind, ist von vornherein sicher, es folgt aber auch daraus, dass die Determinante der $\psi_{kj}$ und also auch die der $\alpha_{ks}$ nicht identisch verschwindet.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{125}

Nunmehr wollen wir die infinitesimalen Transformationen der \textit{ersten} Parametergruppe der Gruppe (11) berechnen. Dabei können wir uns etwas kürzer fassen als bei der \textit{zweiten}.

Wir denken uns die Veränderlichen: $y_1 \ldots y_n$ so gewählt wie auf \mbox{\hyperlink{lie-tg-III-de-S-644}{S.~644}}, führen aber nun zuerst die endliche Transformation:
\begin{equation}\tag{15}
y_1' = y_1, \ldots, y_{n-1}' = y_{n-1},\quad y_n' = y_n + t
\end{equation}
aus und dann die infinitesimale: $\Sigma \delta\bar{\omega}_k X_k f$, so dass wir die Transformation:
\hypertarget{lie-tg-III-de-Kap-27-Eq-35}{}
\begin{equation}\tag{35}
\left\{
\begin{gathered}
\begin{aligned}
y_n' &= y_n + t + \sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \eta_{kn}(y_1 \ldots y_{n-1},\, y_n + t) \\
y_i' &= y_i \phantom{{} + t} + \sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)
\end{aligned} \\
{\scriptstyle (i = 1 \ldots n - 1)}
\end{gathered}
\right.
\end{equation}
erhalten. Die $\delta\bar{\omega}_k$ suchen wir so zu wählen, dass diese Transformation das Symbol: $t \Sigma (\lambda_k + \delta\lambda_k) X_k f$ und also die Form (18) erhält.

\Folio{652}{Kapitel 27}{lie-III-later}{\PrintNumber{652}{652}}
Zu diesem Zwecke ist es nöthig, die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-36}{}
\begin{equation}\tag{36}
\left\{
\begin{aligned}
&\sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) = {} \\
= {} &\sum_{1}^{r}{}^{k} \delta\lambda_k \int_{0}^{t} \eta_{ki}(y_1 \, \ldotp\;\ldotp \, y_{n-1},\, y_n + t)\, dt
\end{aligned}
\right.
\end{equation}
durch geeignete Wahl der $\delta\bar{\omega}_k$ zu befriedigen.

Wir erinnern zu diesem Zwecke an die Identitäten $(20')$ und $(20'')$, vermöge deren die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-36}{(36)} offenbar die Form:
\begin{align*}
&\sum_{kj}^{1 \ldots r} \delta\bar{\omega}_j \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n) = {} \\
= {} &\sum_{kj}^{1 \ldots r} t\, \delta\lambda_j \psi_{kj}(-\lambda_1 t_1, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n)
\end{align*}
annehmen. Wegen der Unabhängigkeit der infinitesimalen Transformationen: $X_1 f \ldots X_r f$ ergiebt sich hieraus:
\hypertarget{lie-tg-III-de-Kap-27-Eq-37}{}
\begin{equation}\tag{37}
\left\{
\begin{gathered}
\sum_{1}^{r}{}^{j} \delta\bar{\omega}_j \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t) = \sum_{1}^{r}{}^{j} t\, \delta\lambda_j \psi_{kj}(-\lambda_1 t, \ldots -\lambda_r t) \\
{\scriptstyle (k = 1 \ldots r)}.
\end{gathered}
\right.
\end{equation}
Um diese Gleichungen nach den $\delta\bar{\omega}_j$ aufzulösen, bemerken wir, dass man durch Auflösung der Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-26}{(26)} erhält:
\hypertarget{lie-tg-III-de-Kap-27-Eq-26p}{}
\begin{equation}\tag{26'}
e_k = \sum_{1}^{r}{}^{j} \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, e_j' \range{k = 1 \ldots r};
\end{equation}
wir schliessen daraus, dass sich die Auflösungen der Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-37}{(37)} in der Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-37p}{}
\begin{equation}\tag{37'}
\left\{
\begin{gathered}
\delta\bar{\omega}_k = \sum_{j\tau}^{1 \ldots r} t\, \delta\lambda_j \psi_{\tau j}(-\lambda_1 t, \ldots, -\lambda_r t)\, \varrho_{k\tau}(\lambda_1 t, \ldots, \lambda_r t) \\
{\scriptstyle (k = 1 \ldots r)}
\end{gathered}
\right.
\end{equation}
darstellen lassen.

Hiermit wären die $\delta\bar{\omega}_k$ gefunden, wir wollen aber gleich noch eine andre Darstellung für sie ableiten.

Wir differentiiren die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-36}{(36)} nach $t$, indem wir die $\delta\bar{\omega}_k$ als Functionen von $t$ und die $\delta\lambda_k$ als Constanten betrachten:
\Folio{653}{Kapitel 27}{lie-III-later}{\PrintNumber{653}{653}}
\begin{align*}
&\sum_{1}^{r}{}^{k} \frac{\partial \delta\bar{\omega}_k}{\partial t}\, \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) + {} \\
+ {} &\sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \frac{\partial}{\partial t}\, \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) = {} \\
= {} &\sum_{1}^{r}{}^{k} \delta\lambda_k\, \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t).
\end{align*}
Drückt man hier den Differentialquotienten von $\eta_{ki}$ vermöge \hyperlink{lie-tg-III-de-Kap-27-Eq-23}{(23)} aus, so ergeben sich Gleichungen, die sich ohne Weiteres in die folgenden zerlegen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-38}{}
\begin{equation}\tag{38}
\frac{\partial \delta\bar{\omega}_k}{\partial t} = \delta\lambda_k - \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{jsk}\, \delta\bar{\omega}_s \range{k = 1 \ldots r}.
\end{equation}
Durch diese Differentialgleichungen zusammen mit den Anfangsbedingungen: $\delta\bar{\omega}_k = 0$ für $t = 0$ sind die $\delta\bar{\omega}_k$ offenbar vollständig bestimmt.

Die Integration der Differentialgleichungen (38) ist sehr leicht durchzuführen. Differentiirt man nämlich nach $t$, so kommt:
\[
\frac{\partial}{\partial t} \frac{\partial \delta\bar{\omega}_k}{\partial t} + \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{jsk} \frac{\partial \delta\bar{\omega}_s}{\partial t} = 0 \range{k = 1 \, \ldotp\;\ldotp \, r},
\]
was genau die Differentialgleichungen (25) sind; da sich nun aus \hyperlink{lie-tg-III-de-Kap-27-Eq-38}{(38)} ergiebt:
\[
\left[\frac{\partial \delta\omega_k}{\partial t}\right]_{t=0} = \delta\lambda_k,
\]
so kommt einfach:
\[
\frac{\partial \delta\bar{\omega}_k}{\partial t} = \sum_{1}^{r}{}^{j} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, \delta\lambda_j
\]
und mit Benutzung von \hyperlink{lie-tg-III-de-Kap-27-Eq-31}{(31)}:
\hypertarget{lie-tg-III-de-Kap-27-Eq-37pp}{}
\begin{equation}\tag{37''}
\delta\bar{\omega}_k = \sum_{1}^{r}{}^{j} t\, \delta\lambda_j \psi_{kj}(\lambda_1 t, \ldots, \lambda_r t),
\end{equation}
Gleichungen, die ganz den früher für die $\delta\omega_k$ gefundenen Gleichungen $(28')$ entsprechen.

Kehren wir jetzt zu den ursprünglichen Veränderlichen $x_1 \ldots x_n$ zurück und setzen wir wieder: $\lambda_k t = e_k$ und: $t \delta\lambda_k = \delta e_k$, so können wir alles das so ausdrücken:

\textit{Führt man zuerst die endliche Transformation mit dem Symbole:}
\Folio{654}{Kapitel 27}{lie-III-later}{\PrintNumber{654}{654}}
\begin{equation}\tag{12}
\sum_{1}^{r}{}^{k} e_k X_k f
\end{equation}
\textit{aus und dann die infinitesimale Transformation mit dem Symbole:}
\[
\sum_{1}^{r}{}^{k} \delta\bar{\omega}_k X_k f = \sum_{jk}^{1 \ldots r} \delta e_j \psi_{kj}(e_1 \ldots e_r)\, X_k f,
\]
\textit{so erhält man eine Transformation, die das Symbol:}
\[
\sum_{1}^{r}{}^{k} (e_k + \delta e_k)\, X_k f
\]
\textit{besitzt.}

Nach \mbox{\hyperlink{lie-tg-III-de-S-641}{S.~641}} erhalten wir daher die infinitesimalen Transformationen der \textit{ersten} Parametergruppe, wenn wir hier $\delta\bar{\omega}_1 \allowbreak{}\ldots \delta\bar{\omega}_r$ als willkürliche unendliche kleine Grössen betrachten
und $\delta e_1 \allowbreak{}\ldots \delta e_r$ durch sie ausdrücken. Das ist aber leicht gemacht. Die Auflösungen der Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-39}{}
\begin{equation}\tag{39}
\delta\bar{\omega}_k = \sum_{1}^{r}{}^{j} \delta e_j \psi_{kj}(e_1 \ldots e_r) \range{k = 1 \ldots r}
\end{equation}
lauten nämlich offenbar:
\hypertarget{lie-tg-III-de-Kap-27-Eq-39p}{}
\begin{equation}\tag{39'}
\delta e_j = \sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \alpha_{kj}(e_1 \ldots e_r) \range{j = 1 \ldots r}
\end{equation}
und es sind demnach:
\hypertarget{lie-tg-III-de-Kap-27-Eq-40}{}
\begin{equation}\tag{40}
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \ldots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\end{equation}
$r$ unabhängige infinitesimale Transformationen der \textit{ersten} Parametergruppe.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{126}

Die gewünschten infinitesimalen Transformationen der zwei Parametergruppen der Gruppe (11) sind jetzt gefunden. Es ist nun zwar von vornherein sicher, dass diese Parametergruppen beide die Zusammensetzung $c_{iks}$ besitzen, es empfiehlt sich aber doch, das sichtbar zu machen, indem man ermittelt, wie sich die $(A_i A_k)$ aus den $A_s f$ und die $(B_i B_k)$ aus den $B_s f$ linear zusammensetzen. Das lässt sich folgendermassen bewerkstelligen:

Bezeichnen wir die allgemeine Transformation: $\Sigma e_k X_k f$ der Gruppe (11) mit $S_{(e)}$, so können wir, wie oben gezeigt wurde, jede $S_{(e)}$ unendlich benachbarte Transformation: $S_{(e + \delta e)}$ dadurch erhalten, dass wir zuerst $S_{(e)}$ und dann die infinitesimale Transformation:
\Folio{655}{Kapitel 27}{lie-III-later}{\PrintNumber{655}{655}}\[
\sum_{jk}^{1 \ldots r} \delta e_j \psi_{kj}(e)\, X_k f
\]
ausführen. Nach \mbox{\hyperlink{lie-tg-III-de-S-554}{S.~554}} f. kommt das darauf hinaus, dass die $x_i'$ in den Gleichungen:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} e_k \xi_{ki}(x) + \cdots \range{i = 1 \ldots n}
\]
der Transformation $S_{(e)}$ den Differentialgleichungen:
\[
\frac{\partial x_i'}{\partial e_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(e)\, \xi_{ji}(x')
\]
genügen. Diese Differentialgleichungen aber lassen sich wegen \hyperlink{lie-tg-III-de-Kap-27-Eq-32}{(32)} auch so schreiben:
\[
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(e) \frac{\partial x_i'}{\partial e_j};
\]
da nun: $X_1 f \ldots X_r f$ nach unsrer Voraussetzung in den Beziehungen:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks}\, X_s f
\]
stehen, so ergiebt sich hieraus nach \mbox{\hyperlink{lie-tg-III-de-S-582}{S.~582}}, dass: $A_1 f \ldots A_r f$ die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-41}{}
\begin{equation}\tag{41}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks}\, A_s f \range{i,\, k = 1 \ldots r}
\end{equation}
identisch erfüllen.

Nimmt man hierzu noch die unmittelbar einleuchtende Thatsache, dass sich, sobald man: $-e_1, \ldots, -e_r$ an Stelle von $e_1 \ldots e_r$ als neue Veränderliche einführt, $A_k f$ in: $-B_k f$ verwandelt, so erkennt man, dass: $B_1 f \ldots B_r f$ ihrerseits in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-42}{}
\begin{equation}\tag{42}
(B_i B_k) = \sum_{1}^{r}{}^{s} c_{kis}\, B_s f
\end{equation}
stehen.

Endlich wollen wir noch einmal daran erinnern, dass unsre beiden Parametergruppen reciproke einfach transitive Gruppen sind, dass also die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-43}{}
\begin{equation}\tag{43}
(A_i B_k) = 0 \range{i,\, k = 1 \ldots r}
\end{equation}
identisch bestehen. Zugleich mag erwähnt werden, dass wir ihre infinitesimalen Transformationen gerade in der Form gefunden haben, die wir auf S.~379 von Abschn. I für die infinitesimalen Transformationen zweier beliebiger reciproker einfach transitiver Gruppen angenommen haben.

\par\Needspace{5\baselineskip}
\Folio{656}{Kapitel 27}{lie-III-later}{\PrintNumber{656}{656}}
\LiePar{lie-tg-III-de}{127}

Wir kennen also jetzt die infinitesimalen Transformationen der beiden Parametergruppen, die zu der Gruppe (11) auf \mbox{\hyperlink{lie-tg-III-de-S-643}{S.~643}} gehören. Bei der Bestimmung dieser infinitesimalen Transformationen haben wir nur vorausgesetzt, dass die infinitesimalen Transformationen: $X_1 f \ldots X_r f$ der Gruppe (11) in den Beziehungen:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks}\, X_s f \range{i,\, k = 1 \ldots r}
\end{equation}
stehen und dass die Gruppe (11) die kanonische Form besitzt. Dagegen nahmen wir keineswegs an, dass uns $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ von jener Beschaffenheit gegeben waren, sondern wir stützten uns nur auf den früher bewiesenen Satz, dass es stets, wenn die $c_{iks}$ die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-1}{(1)} erfüllen, $r$ solche infinitesimale Transformationen: $X_1 f \ldots X_r f$ giebt.

Nun sind die Ausdrücke, die wir für die infinitesimalen Transformationen unsrer beiden Parametergruppen gefunden haben, offenbar von der besondern Form der infinitesimalen Transformationen: $X_1 f \ldots X_r f$ ganz unabhängig, denn sie sind ja durch die Werthe der Constanten $c_{iks}$ vollständig bestimmt. Demnach sehen wir, dass überhaupt jede $r$-gliedrige Gruppe von der Form (11), deren infinitesimale Transformationen: $X_1 f \ldots X_r f$ in den Beziehungen (2) stehen, die von uns gefundenen Gruppen zu Parametergruppen hat. Hierin liegt, dass unsre jetzigen Entwicklungen zugleich einen neuen Beweis für den Satz 1 auf S.~414 f. von Abschn. I enthalten; nur leisten sie natürlich viel mehr, da sie ausserdem nicht blos für die in diesem Satze erwähnte \textit{erste} Parametergruppe die infinitesimalen Transformationen finden lehren, sondern auch für die \textit{zweite}.

Da die beiden von uns gefundenen Parametergruppen zu einer $r$-gliedrigen Gruppe gehören, die die kanonische Form besitzt, so wollen wir sie als \textit{kanonische Parametergruppen} bezeichnen. In diesem Sinne gehören allerdings zu jeder $r$-gliedrigen Gruppe unendlich viele Paare von kanonischen Parametergruppen, nämlich ebensoviele als die Gruppe kanonische Formen besitzt. Da aber aus einer kanonischen Form einer $r$-gliedrigen Gruppe jede andre durch eine lineare homogene Transformation der Parameter der Gruppe erhalten wird (s. \mbox{\hyperlink{lie-tg-III-de-S-608}{S.~608}} f.), so ist klar, dass man aus einem vorgelegten Paare von kanonischen Parametergruppen einer $r$-gliedrigen Gruppe jedes andre Paar dadurch ableiten kann, dass man in den beiden vorgelegten Parametergruppen
\Folio{657}{Kapitel 27}{lie-III-later}{\PrintNumber{657}{657}}die Veränderlichen: $e_1 \ldots e_r$ einer linearen homogenen Transformation unterwirft.

Aus dem oben Gesagten geht nun hervor, dass jedes Paar von kanonischen Parametergruppen einer $r$-gliedrigen Gruppe zugleich für jede andre $r$-gliedrige Gruppe von der betreffenden Zusammensetzung ein Paar von kanonischen Parametergruppen ist. Hierin liegt, dass die kanonischen Parametergruppen jeder $r$-gliedrigen Gruppe eine von der besondern Form dieser Gruppe ganz unabhängige Existenz haben und dass sie nur von der Zusammensetzung der betreffenden Gruppe abhängen. Wir können daher auch sagen:

\textit{Zu jeder Zusammensetzung, die eine $r$-gliedrige Gruppe haben kann, gehören unendlich viele Paare von kanonischen Parametergruppen. Kennt man ein solches Paar, so findet man alle andern, indem man die Veränderlichen der beiden bekannten kanonischen Parametergruppen in allgemeinster Weise linear und homogen transformirt.}

Die unendlich vielen Paare von kanonischen Parametergruppen, die hier auftreten, entsprechen den unendlich vielen verschiedenen analytischen Darstellungen, die es für die Zusammensetzung einer jeden $r$-gliedrigen Gruppe giebt. Nach Abschn. I, S. 289 f. ist ja die Zusammensetzung einer $r$-gliedrigen Gruppe durch die Constanten $c_{iks}$ in den Relationen \hyperlink{lie-tg-III-de-Kap-27-Eq-2}{(2)} bestimmt, es giebt aber im Allgemeinen unendlich viele verschiedene Systeme von $c_{iks}$, die dieselbe Zusammensetzung bestimmen. Unsre obigen Entwicklungen zeigen nun, dass jedes dieser Systeme von $c_{iks}$ ein ganz bestimmtes Paar von kanonischen Parametergruppen liefert. Ueberdies erhält man augenscheinlich alle Paare von kanonischen Parametergruppen, die zu einer bestimmten Zusammensetzung gehören, wenn man sich zu jedem einzelnen Systeme von $c_{iks}$, das die betreffende Zusammensetzung darstellt, das zugehörige Paar von kanonischen Parametergruppen aufgestellt denkt.

Wir fassen jetzt noch die Ergebnisse der letzten Paragraphen zusammen in dem

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{52} \gesperrt{\textit{Kennt man ein System von $r^3$ Constanten $c_{iks}$, das die Gleichungen:}}
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} \{ c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s} \} = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
\gesperrt{\textit{befriedigt und also nach dem dritten Fundamentalsatze}} (s. \mbox{\hyperlink{lie-tg-III-de-S-597}{S.~597}}) \gesperrt{\textit{die Zusammensetzung gewisser $r$-gliedriger Gruppen darstellt,}}
\Folio{658}{Kapitel 27}{lie-III-later}{\PrintNumber{658}{658}}\gesperrt{\textit{so braucht man blos eine algebraische Gleichung aufzulösen, um die infinitesimalen Transformationen zweier $r$-gliedriger reciproker einfach transitiver Gruppen von der Zusammensetzung $c_{iks}$ aufstellen zu können. Wählt man $r$ Grössen: $e_1 \ldots e_r$ zu Veränderlichen, so wird die aufzulösende Gleichung durch Nullsetzen der Determinante:}}
\[
\left|\,\begin{gathered}
\varepsilon_{ks} \sigma' + \sum_{j}^{1 \ldots r} c_{jks} e_j \\
{\scriptstyle (k, s = 1 \ldots r)}
\end{gathered}\,\right|
\]
\gesperrt{\textit{erhalten, wo $\varepsilon_{ks}$ wie gewöhnlich gleich 0 oder 1 ist, jenachdem $k$ und $s$ von einander verschieden oder gleich sind. Bezeichnet man nun die von einander verschiedenen Wurzeln dieser Gleichung mit: $\sigma_1' \allowbreak{}\ldots \sigma_m'$, so haben die infinitesimalen Transformationen der ersten von den beiden gewünschten einfach transitiven Gruppen die Form:}}
\begin{equation}\tag{40}
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \ldots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r},
\end{equation}
\gesperrt{\textit{wo die $\alpha_{kj}(e)$ gewisse rationale Functionen von: $e_1 \ldots e_r$, von $\sigma_1' \allowbreak{}\ldots \sigma_m'$ und von:}}
\[
e^{\sigma_1'} \ldots e^{\sigma_m'}
\]
\gesperrt{\textit{sind; andrerseits haben die infinitesimalen Transformationen der reciproken einfach transitiven Gruppe die Form:}}
\begin{equation}\tag{34}
B_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(-e_1, \ldots, -e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}.
\end{equation}
\gesperrt{\textit{Die beiden Gruppen: $A_1 f \ldots A_r f$ und $B_1 f \ldots B_r f$ sind durch das gegebene System von $c_{iks}$ vollständig bestimmt und bilden eines der zu der Zusammensetzung $c_{iks}$ gehörigen Paare von kanonischen Parametergruppen.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{128}

Bevor wir unsre Ergebnisse auf die Bestimmung der $r$-gliedrigen transitiven Gruppen von gegebener Zusammensetzung anwenden, wollen wir noch einen Paragraphen einschalten.

Wir erwähnten schon auf \mbox{\hyperlink{lie-tg-III-de-S-591}{S.~591}} den ersten Beweis, den Lie für den zweiten Theil des zweiten Fundamentalsatzes veröffentlicht hat, und bemerkten, dass dieser Beweis auf gewissen Betrachtungen beruhe, die im gegenwärtigen Kapitel Verwerthung finden sollten. Gemeint waren damit die Betrachtungen des \mbox{\hyperlink{lie-tg-III-de-Par-124}{§~124}}, die --- nach unsrer jetzigen
\Folio{659}{Kapitel 27}{lie-III-later}{\PrintNumber{659}{659}}Ausdrucksweise --- zur Bestimmung der infinitesimalen Transformationen der zweiten Parametergruppe führen. Wenn nun auch diese Betrachtungen hier in erster Linie zu andern Zwecken entwickelt sind als zu dem, die Grundlage für einen abermaligen Beweis der zweiten Hälfte des zweiten Fundamentalsatzes zu bilden, so kann es doch nur nützlich sein, wenn wir zeigen, dass sie auch zu diesem Zwecke sehr geeignet sind. Wir werden deshalb den Gedankengang jenes ältesten Beweises, den Lie für den erwähnten Satz geliefert hat, kurz wiedergeben\EDNote{fn111}{659}{*)}{Die folgenden Auseinandersetzungen werden zeigen, dass der Liesche Beweis, wie wir auf \mbox{\hyperlink{lie-tg-III-de-S-591}{S.~591}} behaupteten, streng ist. Allerdings ist zu bemerken, dass er in der Fassung, die ihm Lie damals gegeben hat, dem Verständnisse einige Schwierigkeiten bereitet, weil die Bezeichnungen an Durchsichtigkeit zu wünschen übrig lassen. Auch ein kleines Versehen findet sich; es ist nämlich an einer Stelle (Archiv for Math. og Naturv. Bd. III, S. 98) die Reihenfolge zweier Transformationen, die nach einander ausgeführt werden, verwechselt, aber dieses Versehen hat auf die Strenge des Beweises selbst gar keinen Einfluss.}.

Wir denken uns in $n$ Veränderlichen: $x_1 \ldots x_n$ irgend $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ vorgelegt, die in den Beziehungen:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen. Um nun zu beweisen, dass unter dieser Voraussetzung die Schaar der Transformationen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{gathered}
x_i' = x_i + \sum_{k}^{1 \ldots r} c_k \xi_{ki}(x) + \genfrac{}{}{0pt}{}{1}{1 \mathbin{.} 2} \sum_{kj}^{1 \ldots r} e_k e_j X_k \xi_{ji} + \cdots \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
eine Gruppe bildet, verfahren wir folgendermassen\EDNote{fn112}{659}{**)}{Wir wenden hier natürlich überall die uns jetzt geläufigen Bezeichnungen an, insbesondere benutzen wir daher den Ausdruck: $\Sigma e_k X_k f$ als Symbol für die Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-44}{(44)}, denn dieses Symbol bleibt offenbar auch noch in dem Falle anwendbar, dass die Schaar der Transformationen \hyperlink{lie-tg-III-de-Kap-27-Eq-44}{(44)} keine Gruppe bildet.}:

Wir zeigen zunächst, dass man, wenn man erst die infinitesimale Transformation: $\Sigma \delta \omega_k X_k f$ und dann die Transformation: $\Sigma e_k X_k f$ ausführt, eine Transformation mit dem Symbole: $\Sigma (e_k + \delta e_k) X_k f$ erhält, wo die $\delta e_k$ berechnet werden können. Der Beweis hierfür gestaltet sich ganz genau so wie in \mbox{\hyperlink{lie-tg-III-de-Par-124}{§~124}}, denn obwohl wir es damals als bekannt voraussetzten, dass die Schaar (44) eine Gruppe bildet, haben wir doch in \mbox{\hyperlink{lie-tg-III-de-Par-124}{§~124}} von dieser unsrer Kenntniss gar keinen Gebrauch gemacht.

Erlauben wir uns mit den Symbolen: $\Sigma e_k X_k f$ u. s. w. ebenso zu
\Folio{660}{Kapitel 27}{lie-III-later}{\PrintNumber{660}{660}}rechnen wie die Substitutionentheorie mit den Symbolen: $S, T \ldots$ einzelner Substitutionen, so können wir unser Ergebniss durch die symbolische Gleichung:
\hypertarget{lie-tg-III-de-Kap-27-Eq-45}{}
\begin{equation}\tag{45}
\sum \delta \omega_k X_k f \mathbin{.} \sum e_k X_k f = \sum (e_k + \delta e_k) X_k f
\end{equation}
ausdrücken, wo die $\delta e_k$ aus den $\delta \omega_k$ mit Hülfe der Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-46}{}
\begin{equation}\tag{46}
\delta e_j = \sum_{1}^{r}{}^{k} \delta \omega_k \alpha_{kj}(-e_1, \ldots, -e_r) \range{j = 1 \ldots r}
\end{equation}
zu berechnen sind (s. \mbox{\hyperlink{lie-tg-III-de-S-651}{S.~651}}).

Setzen wir: $\delta \omega_k = -\lambda_k \delta t$, wo die $\lambda_k$ endliche Grössen sind, und berücksichtigen wir, dass die beiden infinitesimalen Transformationen: $\Sigma \delta \omega_k X_k f$ und: $-\Sigma \delta \omega_k X_k f$ zu einander invers sind, so ergiebt sich, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-27-Eq-45}{(45)} auf die Form:
\hypertarget{lie-tg-III-de-Kap-27-Eq-45p}{}
\begin{equation}\tag{45'}
\sum \lambda_k \delta t\, X_k f \mathbin{.} \sum (e_k + \delta e_k) X_k f = \sum e_k X_k f
\end{equation}
gebracht werden kann, wo die Beziehung zwischen den $\delta e_k$ und den $\lambda_k \delta t$ durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-46p}{}
\begin{equation}\tag{46'}
\delta e_j = -\delta t \sum_{1}^{r}{}^{k} \lambda_k \alpha_{kj}(-e_1, \ldots, -e_r) \range{j = 1 \ldots r}
\end{equation}
bestimmt ist. Erinnern wir uns endlich, dass die Schaar der $\infty^1$ Transformationen: $\Sigma \lambda_k t X_k f$ mit dem willkürlichen Parameter $t$ eine eingliedrige Gruppe bildet, dass also die Gleichung:
\[
\sum \lambda_k t X_k f \mathbin{.} \sum \lambda_k \delta t\, X_k f = \sum \lambda_k (t + \delta t) X_k f
\]
besteht, so erkennen wir, dass aus $(45')$ die Gleichung:
\hypertarget{lie-tg-III-de-Kap-27-Eq-47}{}
\begin{equation}\tag{47}
\sum \lambda_k (t + \delta t) X_k f \mathbin{.} \sum (e_k + \delta e_k) X_k f = \sum \lambda_k t X_k f \mathbin{.} \sum e_k X_k f
\end{equation}
folgt.

Nunmehr fassen wir die Gleichungen $(46')$ als ein simultanes System auf und denken uns aus ihnen: $e_1 \ldots e_r$ als Functionen von $t$ bestimmt, etwa mit Hülfe der Anfangsbedingungen: $e_k = e_k^0$ für: $t = 0$; dabei möge sich ergeben:
\hypertarget{lie-tg-III-de-Kap-27-Eq-48}{}
\begin{equation}\tag{48}
e_k = \vartheta_k(\lambda_1 t, \ldots, \lambda_r t;\; e_1^0 \ldots e_r^0) \range{k = 1 \ldots r}.
\end{equation}
Setzen wir diese Werthe der $e_k$ in die Transformation:
\hypertarget{lie-tg-III-de-Kap-27-Eq-49}{}
\begin{equation}\tag{49}
\sum \lambda_k t X_k f \mathbin{.} \sum e_k X_k f
\end{equation}
ein, so wird diese, wie die Gleichung \hyperlink{lie-tg-III-de-Kap-27-Eq-47}{(47)} zeigt, von $t$ unabhängig; wir können daher, ohne die Transformation \hyperlink{lie-tg-III-de-Kap-27-Eq-49}{(49)} zu ändern, $t$ den Werth Null ertheilen und erhalten so die Gleichung:
\Folio{661}{Kapitel 27}{lie-III-later}{\PrintNumber{661}{661}}
\hypertarget{lie-tg-III-de-Kap-27-Eq-50}{}
\begin{equation}\tag{50}
\sum \lambda_k t X_k f \mathbin{.} \sum e_k X_k f = \sum e_k^0 X_k f,
\end{equation}
denn die Transformation: $\Sigma \lambda_k t X_k f$ fällt für: $t = 0$ mit der identischen Transformation zusammen.

Die Gleichung \hyperlink{lie-tg-III-de-Kap-27-Eq-50}{(50)} wird durch die Substitution (48) identisch erfüllt. Nun aber lassen sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-27-Eq-48}{(48)} auch nach: $e_1^0 \ldots e_r^0$ auflösen und zwar lauten ihre Auflösungen einfach:
\hypertarget{lie-tg-III-de-Kap-27-Eq-48p}{}
\begin{equation}\tag{48'}
e_k^0 = \vartheta_k(-\lambda_1 t, \ldots, -\lambda_r t;\; e_1, \ldots, e_r) \range{k = 1 \ldots r}
\end{equation}
(s. Abschn. I, S. 82 f.); demnach wird die Gleichung \hyperlink{lie-tg-III-de-Kap-27-Eq-50}{(50)} auch dann zu einer Identität, wenn man rechts für: $e_1^0 \ldots e_r^0$ ihre aus $(48')$ folgenden Werthe einsetzt. Da alles das bei ganz beliebiger Wahl der $\lambda_k t$ und der $e_k$ gilt, so ist hiermit bewiesen, dass zwei beliebige Transformationen der Schaar (44) nach einander ausgeführt stets wieder eine dieser Schaar angehörige Transformation liefern, dass also die Schaar (44) unter den gemachten Voraussetzungen eine Gruppe bildet.

Der vorstehende Beweis für den zweiten Theil des Fundamentalsatzes stammt, wie gesagt, aus dem Jahre 1878. Er zeichnet sich dadurch aus, dass er nur mit der kanonischen Form der Gruppe: $X_1 f \ldots X_r f$ operirt. So verschieden er nun auch von dem in Abschnitt I gelieferten Beweise zu sein scheint, so ist doch leicht zu sehen, dass beide Beweise im Grunde ziemlich nahe verwandt sind. Der Beweis in Abschnitt I beruht nämlich --- so können wir es jetzt ausdrücken --- auf der Bildung von $r$ unabhängigen infinitesimalen Transformationen, die eine einfach transitive Gruppe von der Zusammensetzung $c_{iks}$ erzeugen, unser jetziger Beweis aber beruht ebenfalls auf der Bildung von $r$ solchen infinitesimalen Transformationen, nur sind es hier infinitesimale Transformationen von ganz besonderer Beschaffenheit, nämlich die der zweiten kanonischen Parametergruppe der Gruppe (44).

Wir wollen schliesslich noch erwähnen, dass unser jetziger Beweis unmittelbar auf den Fall anwendbar ist, dass die $r$ infinitesimalen Transformationen: $X_1 f \ldots X_r f$, die in den Beziehungen:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen, nicht von einander unabhängig sind. Die Betrachtungen des \mbox{\hyperlink{lie-tg-III-de-Par-124}{§~124}} bleiben nämlich in allen wesentlichen Punkten auch für diesen Fall gültig und es sind nur ganz wenige formelle Aenderungen erforderlich. Hieraus geht hervor, dass man den eben geführten Beweis
\Folio{662}{Kapitel 27}{lie-III-later}{\PrintNumber{662}{662}}auch benutzen kann, um die Uebereinstimmung zwischen den beiden Definitionen des meroedrischen Isomorphismus endlicher continuirlicher Gruppen in neuer Weise zu begründen (s. Abschn. I, Kap. 17 u. 21).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{129}

Wir wenden uns jetzt zur Erledigung der eigentlichen Aufgabe unsers Kapitels. Wir denken uns also $r^3$ Constanten $c_{iks}$ vorgelegt, die den Gleichungen:
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s}) = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
genügen, und suchen alle $r$-gliedrigen transitiven Gruppen von der Zusammensetzung $c_{iks}$.

Nach Anleitung der §\mbox{\hyperlink{lie-tg-III-de-Par-124}{§~124}} und 125 bestimmen wir zunächst die infinitesimalen Transformationen zweier $r$-gliedriger reciproker einfach transitiver Gruppen von der Zusammensetzung $c_{iks}$. Dazu ist, wie wir wissen, nur die Auflösung einer algebraischen Gleichung erforderlich; wir können daher die infinitesimalen Transformationen dieser beiden Gruppen als bekannt voraussetzen und annehmen, dass die der ersten die Form:
\begin{equation}\tag{40}
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \ldots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\end{equation}
haben, während die der zweiten die Gestalt:
\begin{equation}\tag{34}
B_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(-e_1, \ldots, -e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\end{equation}
besitzen.

Wollen wir nun für jeden Typus $r$-gliedriger transitiver Gruppen von der Zusammensetzung $c_{iks}$ einen Repräsentanten haben, so ist, wie sich aus Kap.~22 von Abschn. I ergiebt, nur nöthig, dass wir die folgende Aufgabe lösen können: \textit{Gegeben sind $m$ unabhängige infinitesimale Transformationen:}
\[
C_\mu f = \sum_{1}^{r}{}^{k} h_{\mu k} B_k f \range{\mu = 1 \ldots m}
\]
\textit{irgend einer $m$-gliedrigen Untergruppe der Gruppe: $B_1 f \ldots B_r f$, gesucht werden die Invarianten dieser Untergruppe, also mit andern Worten irgend $r - m$ unabhängige Lösungen des $m$-gliedrigen vollständigen Systems:}
\hypertarget{lie-tg-III-de-Kap-27-Eq-51}{}
\begin{equation}\tag{51}
C_1 f = 0, \ldots, C_m f = 0.
\end{equation}

\Folio{663}{Kapitel 27}{lie-III-later}{\PrintNumber{663}{663}}
Sind nämlich: $u_1(e) \allowbreak{}\ldots u_{r-m}(e)$ irgend $r - m$ unabhängige Lösungen dieses vollständigen Systems, so sind die $r(r - m)$ Ausdrücke: $A_k u_\nu$ Functionen von: $u_1 \ldots u_{r-m}$ allein und die $r$ infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-27-Eq-52}{}
\begin{equation}\tag{52}
\left\{
\begin{gathered}
\sum_{1}^{r-m}{}^{\nu} A_k u_\nu \frac{\partial f}{\partial u_\nu} = \sum_{1}^{r-m}{}^{\nu} \omega_{k\nu}(u_1 \ldots u_{r-m}) \frac{\partial f}{\partial u_\nu} = U_k f \\
\range{k = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
erzeugen in den $r - m$ Veränderlichen: $u_1 \ldots u_{r-m}$ eine transitive Gruppe, die, wenn sie $r$-gliedrig ist, die gegebene Zusammensetzung $c_{iks}$ besitzt (s. Abschn. I, Theor. 78, S.~439). Ueberdies kann man (a. a. O. Theor. 79, S.~443) durch geeignete Wahl der Untergruppe: $C_1 f \ldots C_m f$ stets erreichen, dass die Gruppe (52) mit jeder beliebigen $r$-gliedrigen transitiven Gruppe von der Zusammensetzung $c_{iks}$ ähnlich wird. Da nun die Bestimmung der infinitesimalen Transformationen aller Untergruppen der Gruppe: $B_1 f \ldots B_r f$ nur algebraische Operationen erfordert (a. a. O. Theor. 33, S.~210), so ist klar, dass wir die infinitesimalen Transformationen jeder $r$-gliedrigen transitiven Gruppe von der Zusammensetzung $c_{iks}$ sofort angeben können, sobald es uns gelingt, die oben ausgesprochene Aufgabe für jede beliebige Untergruppe: $C_1 f \ldots C_m f$ der Gruppe (34) zu lösen.

Die Lösung der in Rede stehenden Aufgabe ist äusserst einfach.

Da nämlich die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-27-Eq-40}{(40)} und (34), die uns bekannt sind, zwei reciproke einfach transitive Gruppen erzeugen, so ist es nach Theor. 51, \mbox{\hyperlink{lie-tg-III-de-S-634}{S.~634}} möglich, die endlichen Gleichungen jeder dieser beiden Gruppen in kanonischer Form aufzustellen, und zwar sind dazu ausser algebraischen Operationen und Eliminationen nur noch soviele von einander unabhängige Quadraturen erforderlich, als die Gruppe (40) unabhängige ausgezeichnete infinitesimale Transformationen enthält. Wir können also annehmen, dass uns die endlichen Gleichungen jeder der beiden Gruppen (40) und (34) bekannt sind und zwar in der kanonischen Form.

Nunmehr sind wir aber nach \mbox{\hyperlink{lie-tg-III-de-S-624}{S.~624}} f. sofort im Stande, auch die endlichen Gleichungen der Untergruppe: $C_1 f \ldots C_m f$ der Gruppe (34) aufzustellen und zwar ebenfalls in kanonischer Form; die Invarianten: $u_1 \ldots u_{r-m}$ dieser Untergruppe finden wir dann in bekannter Weise durch Elimination. Sind endlich diese Invarianten gefunden, so erhalten wir wieder durch Elimination die infinitesimalen Transformationen der Gruppe (52).

Aber wir brauchen uns nicht mit den infinitesimalen \Folio{664}{Kapitel 27}{lie-III-later}{\PrintNumber{664}{664}}Transformationen dieser Gruppe zu begnügen, wir können auch ihre endlichen Transformationen angeben.

In der That, sind:
\hypertarget{lie-tg-III-de-Kap-27-Eq-53}{}
\begin{equation}\tag{53}
e_k' = \mathfrak{A}_k(e_1 \mathinner{\ldotp\ldotp} e_r;\; \lambda_1 \ldots \lambda_r) \range{k = 1 \ldots r}
\end{equation}
die endlichen Gleichungen der Gruppe (40), die wir nach dem Obigen als bekannt voraussetzen können, so müssen die $r - m$ Ausdrücke:
\[
u_1(e_1' \ldots e_r') \ldots u_{r-m}(e_1' \ldots e_r')
\]
bei der Substitution (53) eine solche Form erhalten, dass sie sich durch: $u_1(e) \allowbreak{}\ldots u_{r-m}(e)$ und $\lambda_1 \allowbreak{}\ldots \lambda_r$ allein ausdrücken lassen, es müssen also vermöge \hyperlink{lie-tg-III-de-Kap-27-Eq-53}{(53)} Relationen von der Form:
\[
u_\nu(e') = \Omega_\nu(u_1(e) \ldots u_{r-m}(e);\; \lambda_1 \ldots \lambda_r) \range{\nu = 1 \ldots r - m}
\]
bestehen. Denkt man sich diese Relationen aufgestellt, was wiederum nur Eliminationen erfordert, so sind offenbar:
\hypertarget{lie-tg-III-de-Kap-27-Eq-54}{}
\begin{equation}\tag{54}
u_\nu' = \Omega_\nu(u_1 \ldots u_{r-m};\; \lambda_1 \ldots \lambda_r) \range{\nu = 1 \ldots r - m}
\end{equation}
die endlichen Gleichungen der Gruppe (52) und zwar ebenfalls in der kanonischen Form.

Wir können daher jetzt unter Berücksichtigung der Ergebnisse des Kap.~22 von Abschn. I das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{53} \gesperrt{\textit{Kennt man ein System von $r^3$ Constanten $c_{iks}$, das die Gleichungen:}}
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
\gesperrt{\textit{befriedigt und also eine mögliche Zusammensetzung einer $r$-gliedrigen Gruppe darstellt, so kann man stets durch sogenannte ausführbare Operationen die infinitesimalen Transformationen und auch die endlichen Gleichungen aller $r$-gliedrigen transitiven Gruppen von der Zusammensetzung $c_{iks}$ aufstellen; die dazu erforderlichen ausführbaren Operationen sind erstens gewisse algebraische Operationen, zweitens gewisse Eliminationen und drittens soviele von einander unabhängige Quadraturen, als eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ unabhängige ausgezeichnete infinitesimale Transformationen enthält. Man kann es insbesondere stets so einrichten, dass man für jeden Typus $r$-gliedriger Gruppen von der Zusammensetzung $c_{iks}$ eine und nur eine Gruppe als Repräsentanten erhält}}
\Folio{665}{Kapitel 28}{lie-III-later}{\PrintNumber{665}{665}}\gesperrt{\textit{und dass man die endlichen Gleichungen jedes solchen Repräsentanten in kanonischer Form bekommt.}}

In \mbox{\hyperlink{lie-tg-III-de-Kap-29}{Kapitel~29}} werden wir sehen, dass die in \mbox{\hyperlink{lie-tg-III-de-Thm-53}{Theorem~53}} erwähnten Quadraturen erspart werden können, sobald man sich mit der Aufstellung der infinitesimalen Transformationen der gesuchten Gruppen begnügt.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{28}{Allgemeines über die Zusammensetzung $r$-gliedriger Gruppen.}{Kapitel 28. Allgemeines über die Zusammensetzung r-gliedriger Gruppen.}

Der Ausgangspunkt für \gesperrt{Lies} allgemeine Untersuchungen über endliche continuirliche Gruppen war die Aufgabe: eine lineare homogene partielle Differentialgleichung erster Ordnung zu integriren, die bekannte infinitesimale Transformationen gestattet. \gesperrt{Lie} führte diese Aufgabe auf den besonderen Fall zurück, dass zwischen den bekannten infinitesimalen Transformationen Relationen von der Form:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
bestehen. Damit war der Begriff der endlichen continuirlichen Gruppe gegeben und es galt nun insbesondere festzustellen, wie sich die Kenntniss von solchen infinitesimalen Transformationen, die eine vorgelegte lineare partielle Differentialgleichung invariant lassen und dabei eine endliche continuirliche Gruppe erzeugen, für die Integration dieser Differentialgleichung verwerthen lässt. Es stellte sich heraus, dass die Untersuchung über die Verwerthbarkeit der bekannten infinitesimalen Transformationen eine rein algebraische Aufgabe war, dass also die Schwierigkeit der noch erforderlichen Integrationen durch blose algebraische Operationen bestimmt werden konnte. Da die betreffenden algebraischen Operationen nur von den Constanten $c_{iks}$ in den Relationen: $(X_i X_k) = \sum c_{iks} X_s f$ abhängen, so war hiermit auch der Begriff der Zusammensetzung einer endlichen continuirlichen Gruppe gegeben.

In der That, jedes Integrationsproblem, bei dem eine endliche continuirliche Gruppe auftritt, konnte auf die Integration einer Reihe von Hülfsgleichungen zurückgeführt werden, deren Ordnungen nur von der Zusammensetzung der betreffenden Gruppe abhingen. \gesperrt{Lie} wurde daher mit Nothwendigkeit darauf geführt, die endlichen \Folio{666}{Kapitel 28}{lie-III-later}{\PrintNumber{666}{666}}continuirlichen Gruppen losgelöst von ihrer besonderen Form, blos auf ihre Zusammensetzung hin zu untersuchen, sich also auf den Standpunkt zu stellen, dass gleichzusammengesetzte Gruppen nicht als wesentlich verschieden betrachtet werden. Andrerseits behandelte er aber auch schon sehr früh die Aufgabe, alle Gruppen von gegebener Zusammensetzung zu bestimmen, und erledigte diese Aufgabe schon 1876 für die Gruppen von Berührungstransformationen\EDNote{fn113}{666}{*)}{Norwegisches Archiv Bd.~I in der 2.~Abhandlung über Transformationsgruppen. Man sieht hieraus, dass \gesperrt{Lie} sich schon damals mit den beiden Problemen beschäftigte, alle Zusammensetzungen $r$-gliedriger Gruppen und alle $r$-gliedrigen Gruppen von gegebener Zusammensetzung zu bestimmen. Erst später hat \gesperrt{Cayley} auf die entsprechenden Probleme in der Theorie der Substitutionengruppen hingewiesen, uns scheint aber, dass man mit viel mehr Recht \gesperrt{Galois} und \gesperrt{C. Jordan} als die Urheber dieser substitutionentheoretischen Probleme bezeichnen kann.}.

Auch in \gesperrt{Lies} ältesten Untersuchungen über die Transformationsgruppen der Ebene und des Raumes spielte der Begriff der Zusammensetzung und der daraus abgeleitete Begriff der adjungirten Gruppe eine sehr grosse Rolle. Als \gesperrt{Lie} in dem Jahre 1874 zum ersten Male alle endlichen Gruppen von Punkttransformationen und von Berührungstransformationen einer Ebene bestimmte, da gelangte er hauptsächlich dadurch zum Ziele, dass er eine Reihe von Sätzen über die Zusammensetzung von Gruppen und über die adjungirte Gruppe fortwährend anwendete und so schrittweise von den zwei-, drei- und viergliedrigen Gruppen zu Gruppen mit immer mehr Parametern aufstieg. Da aber das Operiren mit der adjungirten Gruppe der Darstellung nicht geringe Schwierigkeiten bereitet, indem es zu einem fortwährenden Wechseln zwischen verschiedenen Räumen nöthigt, so drängte \gesperrt{Lie} in seinen Abhandlungen nach und nach diese Methode immer mehr zurück, was ihm namentlich durch Einführung des Rechnens mit den Reihenentwicklungen der infinitesimalen Transformationen ermöglicht wurde. So kommt es, dass sich in Bd.~III des norwegischen Archivs bei der Bestimmung der endlichen continuirlichen Gruppen der Ebene nur noch mehr oder minder deutliche Spuren jener älteren Methode finden und dass in Bd.~16 der Math. Annalen auch diese Spuren fast vollständig verschwunden sind. Nichtsdestoweniger benutzte \gesperrt{Lie} auch später noch in vielen Fällen jene ältere Methode, nur in seinen Veröffentlichungen trat sie sehr wenig hervor.

Es ist nicht unsre Absicht auf diese Methode einzugehen, doch werden wir einige von den Sätzen über Zusammensetzung, die \gesperrt{Lie} bei seinen ältesten gruppentheoretischen Untersuchungen fortwährend benutzte, in dem gegenwärtigen Kapitel mittheilen und zwar in \Folio{667}{Kapitel 28}{lie-III-later}{\PrintNumber{667}{667}}Verbindung mit gewissen fundamentalen Sätzen über Zusammensetzung, die aus dem Jahre 1882 herrühren.

Das gegenwärtige Kapitel enthält mit einer einzigen später angegebenen Ausnahme nur solche Sätze über die Zusammensetzung, die \gesperrt{Lie} schon 1883 oder noch früher gefunden hat. Die neueren Untersuchungen über die Zusammensetzung, die von anderer Seite angestellt worden sind, werden hier nicht mit berücksichtigt, über sie werden wir in \mbox{\hyperlink{lie-tg-III-de-Kap-29}{Kapitel~29}} berichten.

Was die Gliederung des gegenwärtigen Kapitels anbetrifft, so ist Folgendes zu bemerken. In \mbox{\hyperlink{lie-tg-III-de-Par-130}{§~130}} und 131 erinnern wir kurz an die adjungirte Gruppe und an die Untersuchungen des Abschnitts I über gewisse Gruppen, die wir jetzt integrable Gruppen nennen werden. In \mbox{\hyperlink{lie-tg-III-de-Par-132}{§~132}} bestimmen wir die Zusammensetzungen aller $r$-gliedrigen einfachen Gruppen, deren grösste Untergruppen entweder $r - 1$, oder $r - 2$, oder $r - 3$ Parameter haben. In \mbox{\hyperlink{lie-tg-III-de-Par-133}{§~133}} und 134 entwickeln wir einige allgemeine Sätze über Untergruppen beliebiger Gruppen. In \mbox{\hyperlink{lie-tg-III-de-Par-135}{§~135}} zeigen wir, dass zu jeder beliebigen Gruppe eine Reihe von Zusammensetzungen einfacher Gruppen gehört, und beweisen im Anschlusse daran einen allgemeinen Satz, der für die Integrationstheorie von der weittragendsten Bedeutung ist. Leider können wir auf die so wichtigen Beziehungen zwischen der Gruppentheorie und der Integration der Differentialgleichungen nur kurz eingehen.

Diesen allgemeinen Untersuchungen lassen wir dann noch einige von speciellerem Charakter folgen. In \mbox{\hyperlink{lie-tg-III-de-Par-136}{§~136}} und 137 bestimmen wir nämlich die Zusammensetzungen aller zwei-, drei- und viergliedrigen Gruppen und in \mbox{\hyperlink{lie-tg-III-de-Par-138}{§~138}} die Zusammensetzungen aller nicht integrabeln fünf- und sechsgliedrigen Gruppen.

Nach einigen Bemerkungen verschiedenen Inhalts in \mbox{\hyperlink{lie-tg-III-de-Par-139}{§~139}} besprechen wir in \mbox{\hyperlink{lie-tg-III-de-Par-140}{§~140}} noch kurz den Zusammenhang der höheren complexen Zahlen mit der Gruppentheorie.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{130}

Die adjungirte Gruppe einer $r$-gliedrigen Gruppe haben wir in Kap.~16 von Abschn. I definirt und näher untersucht. Wir wollen aber jetzt noch einmal auf sie zurückkommen und die früheren Betrachtungen etwas vervollständigen.

Es sei:
\hypertarget{lie-tg-III-de-Kap-28-Eq-1}{}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
irgend eine Form der endlichen Gleichungen einer $r$-gliedrigen Gruppe, die aus paarweise inversen Transformationen besteht und von den $r$
\Folio{668}{Kapitel 28}{lie-III-later}{\PrintNumber{668}{668}}unabhängigen infinitesimalen Transformationen: $X_1 f \ldots X_r f$ erzeugt wird. Unter $S_{(a)}$ verstehen wir, wie gewöhnlich, die allgemeine endliche Transformation dieser Gruppe.

Wir denken uns irgend eine Transformation $S_{(\mathfrak{a})}$ unsrer Gruppe auf die allgemeine Transformation $S_{(a)}$ der Gruppe ausgeführt. Die Transformation, die wir auf diese Weise erhalten, lautet: $S_{(\mathfrak{a})}^{-1} S_{(a)} S_{(\mathfrak{a})}$ und gehört unter den gemachten Voraussetzungen wieder der Gruppe (1) an, sie kann also die Form: $S_{(a')}$ erhalten, wo die Parameter: $a_1' \ldots a_r'$ gewisse Functionen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-2}{}
\begin{equation}\tag{2}
a_k' = \omega_k(a_1 \ldots a_r;\; \mathfrak{a}_1 \ldots \mathfrak{a}_r) \range{k = 1 \ldots r}
\end{equation}
der $a$ und der $\mathfrak{a}$ sind. Führen wir weiter auf die Transformation $S_{(a')}$ die Transformation $S_{(\mathfrak{b})}$ aus, so erhalten wir die Transformation: $S_{(\mathfrak{b})}^{-1} S_{(a')} S_{(\mathfrak{b})}$, die auf die Form $S_{(a'')}$ gebracht werden kann, wo die $a''$ augenscheinlich durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-3}{}
\begin{equation}\tag{3}
a_k'' = \omega_k(a_1' \ldots a_r';\; \mathfrak{b}_1 \ldots \mathfrak{b}_r) \range{k = 1 \ldots r}
\end{equation}
bestimmt sind. Nun aber ist:
\begin{align*}
S_{(a'')} &= S_{(\mathfrak{b})}^{-1} S_{(a')} S_{(\mathfrak{b})} = S_{(\mathfrak{b})}^{-1} S_{(\mathfrak{a})}^{-1} S_{(a)} S_{(\mathfrak{a})} S_{(\mathfrak{b})} \\
          &= (S_{(\mathfrak{a})} S_{(\mathfrak{b})})^{-1} (S_{(a)} S_{(\mathfrak{a})} S_{(\mathfrak{b})})
\end{align*}
und andrerseits besteht eine Gleichung von der Form: $S_{(\mathfrak{a})} S_{(\mathfrak{b})} = S_{(\mathfrak{c})}$, in der die $\mathfrak{c}_k$ sich in bekannter Weise:
\hypertarget{lie-tg-III-de-Kap-28-Eq-4}{}
\begin{equation}\tag{4}
\mathfrak{c}_k = \varphi_k(\mathfrak{a}_1 \ldots \mathfrak{a}_r;\; \mathfrak{b}_1 \ldots \mathfrak{b}_r) \range{k = 1 \ldots r}
\end{equation}
durch die $\mathfrak{a}$ und die $\mathfrak{b}$ ausdrücken, demnach wird auch:
\[
S_{(a'')} = S_{(\mathfrak{c})}^{-1} S_{(a)} S_{(\mathfrak{c})},
\]
also ergiebt sich, dass zwischen den $a_k$ und den $a_k''$ die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-5}{}
\begin{equation}\tag{5}
a_k'' = \omega_k(a_1 \ldots a_r;\; \mathfrak{c}_1 \ldots \mathfrak{c}_r) \range{k = 1 \ldots r}
\end{equation}
bestehen. Die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-5}{(5)} sind also eine Folge der Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-2}{(2)}, (3) und (4).

Aus dem Gesagten geht hervor, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-2}{(2)} mit den $r$ Parametern $\mathfrak{a}_1 \allowbreak{}\ldots \mathfrak{a}_r$ eine Gruppe in den $r$ Veränderlichen $a_1 \ldots a_r$ darstellen. Diese Gruppe ist augenscheinlich mit der Gruppe (1) isomorph; sie giebt an, wie die $\infty^r$ Transformationen der Gruppe (1) unter einander vertauscht werden, wenn man auf die Schaar dieser $\infty^r$ Transformationen die allgemeine Transformation der Gruppe (1) ausführt.

Da die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-1}{(1)} der Gruppe: $X_1 f \ldots X_r f$ unbegränzt viele verschiedene Formen erhalten können (vgl. \mbox{\hyperlink{lie-tg-III-de-S-607}{S.~607}}), so ist klar, dass zu der Gruppe: $X_1 f \ldots X_r f$ unbegränzt viele verschiedene Gruppen (2) gehören. Aber alle Gruppen (2), die man für die Gruppe: $X_1 f \ldots X_r f$
\Folio{669}{Kapitel 28}{lie-III-later}{\PrintNumber{669}{669}}bilden kann, sind mit einander ähnlich, denn aus der Form (1) erhält man ja jede andre Form der endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$, indem man an Stelle der $a$ neue Parameter einführt, und dabei verwandelt sich ja die Gruppe (1) in eine mit ihr ähnliche Gruppe.

Unter den Gruppen (2), die zu der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ gehören, ist eine ausgezeichnet, die nämlich, die man erhält, wenn man die endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ in ihrer kanonischen Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-1p}{}
\begin{equation}\tag{1'}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; e_1 \ldots e_r) \range{i = 1 \ldots n}
\end{equation}
zu Grunde legt. Wird der Uebergang von den Parametern: $a_1 \ldots a_r$ zu den kanonischen Parametern: $e_1 \ldots e_r$ durch die Gleichungen:
\[
a_k = \mathfrak{A}_k(e_1 \ldots e_r) \range{k = 1 \ldots r}
\]
vermittelt, ist also:
\[
f_i\bigl(x_1 \ldots x_n;\; \mathfrak{A}_1(e) \ldots \mathfrak{A}_r(e)\bigr) \equiv \mathfrak{f}_i(x_1 \ldots x_n;\; e_1 \ldots e_r)
\]
(vgl. \mbox{\hyperlink{lie-tg-III-de-S-610}{S.~610}} f.), so wird die Gruppe (2), die zu der Form $(1')$ der endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ gehört, durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-2p}{}
\begin{equation}\tag{2'}
\mathfrak{A}_k(e_1' \ldots e_r') = \omega_k\bigl(\mathfrak{A}_1(e) \ldots \mathfrak{A}_r(e);\; \mathfrak{A}_1(\mathfrak{e}) \ldots \mathfrak{A}_r(\mathfrak{e})\bigr) \range{k = 1 \ldots r}
\end{equation}
dargestellt, unter den $\mathfrak{e}$ Parameter verstanden.

Die Gruppe $(2')$ ist nichts anderes als die adjungirte Gruppe der Gruppe: $X_1 f \ldots X_r f$ und zwar die adjungirte Gruppe in der kanonischen Form.

In der That, zu der adjungirten Gruppe der Gruppe: $X_1 f \ldots X_r f$ gelangten wir auf S.~270 ff. von Abschn. I dadurch, dass wir in die allgemeine infinitesimale Transformation: $\Sigma e_k X_k f$ vermöge \hyperlink{lie-tg-III-de-Kap-28-Eq-1}{(1)} die neuen Veränderlichen: $x_1' \ldots x_n'$ einführten. Aus der Gleichung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-6}{}
\begin{equation}\tag{6}
\sum_{1}^{r}{}^{k} e_k X_k f = \sum_{1}^{r}{}^{k} e_k' X_k' f,
\end{equation}
die wir so erhielten, folgten gewisse Relationen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-7}{}
\begin{equation}\tag{7}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}(a_1 \ldots a_r)\, e_j \range{k = 1 \ldots r},
\end{equation}
die eine Gruppe darstellten, eben die adjungirte Gruppe. Da wir nun den Ausdruck: $\Sigma e_k X_k f$ geradezu als Symbol der endlichen Transformation $(1')$ auffassen können (a. a. O. S.~255), so ist klar, dass die adjungirte Gruppe (7) angiebt, wie die Schaar der $\infty^{r}$ Transformationen $(1')$ transformirt wird, wenn man auf sie die Transformation \hyperlink{lie-tg-III-de-Kap-28-Eq-1}{(1)} ausführt. Hieraus aber folgt offenbar, dass die Gleichungen:
\Folio{670}{Kapitel 28}{lie-III-later}{\PrintNumber{670}{670}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-7p}{}
\begin{equation}\tag{7'}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}\bigl(\mathfrak{A}_1(\mathfrak{e}) \ldots \mathfrak{A}_r(\mathfrak{e})\bigr)\, e_j \range{k = 1 \ldots r}
\end{equation}
die Gruppe (2) darstellen, die zu der Form $(1')$ der endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ gehört, dass also die Gleichungen $(2')$ die Form $(7')$ erhalten können. Endlich ist von vornherein klar, dass $(7')$ die kanonische Form der endlichen Gleichungen der adjungirten Gruppe darstellt, unsre oben aufgestellte Behauptung ist also vollständig bewiesen.

Wir sehen also, \textit{dass zu jeder Form (1) der endlichen Gleichungen einer $r$-gliedrigen Gruppe eine ganz bestimmte isomorphe Gruppe (2) gehört; alle diese Gruppen (2) sind mit einander ähnlich und unter ihnen ist die adjungirte Gruppe der Gruppe: $X_1 f \ldots X_r f$ enthalten.}

Diese Einführung der adjungirten Gruppe hat vor der in Abschn. I gewählten den Vorzug, dass sie die adjungirte Gruppe nicht als etwas ganz einzig dastehendes erscheinen lässt, sondern als ein allerdings ausgezeichnetes Glied in einer Kette von mit einander ähnlichen Gruppen. Die adjungirte Gruppe spielt offenbar unter diesen Gruppen genau dieselbe Rolle wie die beiden kanonischen Parametergruppen unter allen den Paaren von Parametergruppen, die zu einer $r$-gliedrigen Gruppe gehören (vgl. \mbox{\hyperlink{lie-tg-III-de-S-656}{S.~656}} f. u. Abschn. I, Kap. 21).

Wir werden jetzt die wichtigsten unter den Betrachtungen, die wir in Kap.~16 des Abschn. I an die adjungirte Gruppe angeknüpft haben, noch einmal kurz auseinandersetzen, um das Verständniss der späteren Paragraphen des gegenwärtigen Kapitels möglichst zu erleichtern.

Ist die Zusammensetzung der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ durch die Relationen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-8}{}
\begin{equation}\tag{8}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i,\, k = 1 \ldots r}
\end{equation}
bestimmt, so wird die adjungirte Gruppe von den infinitesimalen Transformationen:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
erzeugt, die ihrerseits in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-9}{}
\begin{equation}\tag{9}
(E_i E_k) = \sum_{1}{}^{s} c_{iks} E_s f \range{i\;\; k = 1 \ldots r}
\end{equation}
\Folio{671}{Kapitel 28}{lie-III-later}{\PrintNumber{671}{671}}stehen. Enthält die Gruppe: $X_1 f \ldots X_r f$ gerade $l$ unabhängige ausgezeichnete infinitesimale Transformationen, so giebt es unter den infinitesimalen Transformationen $E_k f$ gerade $r - l$ von einander unabhängige und die adjungirte Gruppe ist gerade $(r - l)$-gliedrig.

Dass die infinitesimalen Transformationen $E_k f$ in den Beziehungen (9) stehen, folgt, wie schon in Abschn. I auf S. 295 bemerkt wurde, daraus, dass die $c_{iks}$ die bekannten Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0 \\
{\scriptstyle (i,\, k,\, j,\, s = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
erfüllen. Andrerseits wissen wir jetzt, dass es jedesmal, wenn die $r^3$ Constanten $c_{iks}$ die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-10}{(10)} erfüllen, $r$-gliedrige Gruppen von der Zusammensetzung $c_{iks}$ giebt. Demnach können wir auch von der Gruppe: $X_1 f \ldots X_r f$ ganz absehen und brauchen uns nur irgend $r^3$ Constanten $c_{iks}$ gegeben zu denken, die (10) erfüllen; dann ist die Gruppe: $E_1 f \ldots E_r f$ die adjungirte Gruppe einer jeden Gruppe von der Zusammensetzung $c_{iks}$ und kann daher füglich als \textit{die zu der Zusammensetzung $c_{iks}$ gehörige adjungirte Gruppe bezeichnet werden.}

Man wird diesen Standpunkt immer dann einnehmen, wenn es sich darum handelt, eine Gruppe blos auf ihre Zusammensetzung hin zu untersuchen, also ihre Untergruppen zu bestimmen oder ähnliche Aufgaben zu lösen. Ist nämlich diese Untersuchung für eine Gruppe durchgeführt, so ist sie es zugleich für jede gleichzusammengesetzte Gruppe, man wird daher gut thun, nicht eine einzelne Gruppe zu bevorzugen, sondern sofort alle gleichzusammengesetzten Gruppen zusammenzufassen, indem man von dem Begriffe der Zusammensetzung $c_{iks}$ Gebrauch macht. Zur Erleichterung der Darstellung wird man freilich auch dann immer von einer $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ sprechen, deren infinitesimale Transformationen in den Beziehungen (8) stehen, nur hat man sich unter dieser Gruppe: $X_1 f \ldots X_r f$ nicht eine bestimmte Gruppe in einem bestimmten Raume zu denken, sondern schlechthin die $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$, soweit diese Gruppe Eigenschaften besitzt, die von ihrer analytischen Darstellung als Transformationsgruppe in einem bestimmten Raume unabhängig sind; mit einem Worte: man hat sich unter der Gruppe: $X_1 f \ldots X_r f$ die $r$-gliedrige Gruppe von Operationen zu denken, deren Zusammensetzung durch das gegebene System der $c_{iks}$ bestimmt wird.

Obwohl die adjungirte Gruppe, die zu einer gegebenen Zusammensetzung $c_{iks}$ von $r$-gliedrigen Gruppen gehört, nicht immer $r$-gliedrig
\Folio{672}{Kapitel 28}{lie-III-later}{\PrintNumber{672}{672}}ist, so giebt ihre Untersuchung doch ein vollständiges Bild aller wesentlichen Eigenschaften der betreffenden Zusammensetzung. Das beruht darauf, dass man die infinitesimalen Transformationen der $r$-gliedrigen Gruppe von der Zusammensetzung $c_{iks}$ als Individuen auffassen kann, die von der adjungirten Gruppe unter einander vertauscht werden. Bei dieser Auffassung, die wir bereits auf S.~287 von Abschn. I kennen gelernt haben, müssen wir jetzt etwas verweilen, weil sie damals eigentlich nur beiläufig erwähnt worden ist.

In der allgemeinen infinitesimalen Transformation:
\[
e_1 X_1 f + \cdots + e_r X_r f
\]
der $r$-gliedrigen Gruppe $X_1 f \ldots X_r f$ von der Zusammensetzung $c_{iks}$ deuten wir die Grössen $e_1 \ldots e_r$ als homogene Punktcoordinaten eines $(r - 1)$-fach ausgedehnten ebenen Raumes $R_{r-1}$. Jede infinitesimale Transformation: $\Sigma \lambda_k X_k f$ unsrer Gruppe wird dann in dem $R_{r-1}$ durch einen ganz bestimmten Punkt abgebildet, umgekehrt ist jeder Punkt des $R_{r-1}$ das Bild einer ganz bestimmten infinitesimalen Transformation der Gruppe: $X_1 f \ldots X_r f$ und zwei verschiedene Punkte des $R_{r-1}$ sind die Bilder von zwei unabhängigen infinitesimalen Transformationen der Gruppe.

Durch die eben beschriebene Abbildung bekommen wir aber auch eine Abbildung der infinitesimalen Transformationen der adjungirten Gruppe: $E_1 f \ldots E_r f$, die zu der Zusammensetzung $c_{iks}$ gehört. Jeder Punkt: $\lambda_1 : \cdots : \lambda_r$ des $R_{r-1}$ repräsentirt nämlich zu gleicher Zeit die infinitesimale Transformation $\Sigma \lambda_k X_k f$ der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ und die infinitesimale Transformation: $\Sigma \lambda_k E_k f$ der adjungirten Gruppe, nur brauchen zwei verschiedenen Punkten des $R_{r-1}$ nicht immer zwei unabhängige infinitesimale Transformationen der adjungirten Gruppe zu entsprechen.

Bei unsrer Abbildung werden die infinitesimalen Transformationen jeder $m$-gliedrigen Untergruppe der Gruppe: $X_1 f \ldots X_r f$ durch eine $(m - 1)$-fach ausgedehnte ebene Mannigfaltigkeit $\mathsf{E}_{m-1}$ des $R_{r-1}$ abgebildet, wir können daher $\mathsf{E}_{m-1}$ geradezu als Bild der betreffenden $m$-gliedrigen Untergruppe auffassen. Die $\mathsf{E}_{m-1}$ ist dann offenbar zugleich das Bild einer gewissen Untergruppe der adjungirten Gruppe, nur braucht diese Untergruppe nicht auch $m$-gliedrig zu sein.

Denken wir uns jetzt den Raum $R_{r-1}$ durch die endlichen Transformationen der adjungirten Gruppe: $E_1 f \ldots E_r f$ transformirt, so werden seine Punkte genau so unter einander vertauscht, wie die $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma \lambda_k X_k f$ unter einander vertauscht werden, wenn man auf sie die endlichen Transformationen
\Folio{673}{Kapitel 28}{lie-III-later}{\PrintNumber{673}{673}}der Gruppe: $X_1 f \ldots X_r f$ ausführt. Hieraus lassen sich mehrere wichtige Schlüsse ziehen, deren Begründung wir wohl nicht auszuführen brauchen. Es sind die folgenden:

Eine ebene $(m - 1)$-fach ausgedehnte Mannigfaltigkeit $\mathsf{E}_{m-1}$ des $R_{r-1}$ stellt dann und nur dann eine $m$-gliedrige Untergruppe der Gruppe: $X_1 f \ldots X_r f$ dar, wenn sie bei allen den infinitesimalen Transformationen der adjungirten Gruppe invariant bleibt, deren Bilder ihre Punkte sind. Hieraus ergiebt sich insbesondere, dass jeder Punkt des $R_{r-1}$ bei der infinitesimalen Transformation der Adjungirten invariant bleibt, deren Bild er ist, ein Ergebniss, das man auch leicht analytisch beweisen kann. In der That, der Ausdruck:
\[
\sum_{k}^{1 \ldots r} e_k E_k f = \sum_{s}^{1 \, \ldotp\,\ldotp \; r} \left\{ \sum_{kj}^{1 \ldots r} c_{jks} e_j e_k \right\} \frac{\partial f}{\partial e_s}
\]
verschwindet wegen der Relationen: $c_{kjs} + c_{jks} = 0$ identisch\EDNote{fn114}{673}{*)}{Hieraus folgt, nebenbei bemerkt, dass die adjungirte Gruppe $E_1 f \ldots E_r f$ als Gruppe des $r$-fach ausgedehnten Raumes $e_1 \ldots e_r$ betrachtet immer intransitiv ist.}, der Punkt: $\lambda_1 : \cdots : \lambda_r$ bleibt also wirklich bei der infinitesimalen Transformation: $\Sigma \lambda_k E_k f$ invariant.

Ist eine $(m - 1)$-fach ausgedehnte ebene Mannigfaltigkeit $\mathsf{E}_{m-1}$ das Bild einer $m$-gliedrigen Untergruppe $g_m$ der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$, so stellen die $(m - 1)$-fach ausgedehnten ebenen Mannigfaltigkeiten, in die $\mathsf{E}_{m-1}$ bei den endlichen Transformationen der adjungirten Gruppe übergeht, alle innerhalb der Gruppe: $X_1 f \ldots X_r f$ mit $g_m$ gleichberechtigten $m$-gliedrigen Untergruppen dar. Bei Berücksichtigung des früher Gesagten ergiebt sich daher, dass eine $(m - 1)$-fach ausgedehnte ebene Mannigfaltigkeit des $R_{r-1}$ stets dann aber auch nur dann eine $m$-gliedrige invariante Untergruppe der Gruppe: $X_1 f \ldots X_r f$ darstellt, wenn sie bei der adjungirten Gruppe invariant bleibt.

Da jede infinitesimale Transformation: $\Sigma e_k X_k f$ im $R_{r-1}$ durch einen Punkt abgebildet wird, so ist es bequem, kurz von dem Punkte: $\Sigma e_k X_k f$ zu reden und also den Ausdruck: $\Sigma e_k X_k f$ je nach Bedarf als Symbol einer infinitesimalen Transformation oder als Symbol des Punktes: $e_1 : \cdots : e_r$ zu betrachten. Denken wir uns nun auf den Punkt $\Sigma e_k X_k f$ die infinitesimale Transformation: $\Sigma \lambda_k E_k f$ der adjungirten Gruppe ausgeführt, so geht er in den unendlich benachbarten Punkt:
\[
\sum_{k}^{1 \ldots r} e_k X_k f + \delta t \sum_{kjs}^{1 \ldots r} c_{kjs} e_k \lambda_j X_s f
\]
\Folio{674}{Kapitel 28}{lie-III-later}{\PrintNumber{674}{674}}über, also mit andern Worten in den Punkt:
\[
\sum_{1}^{r}{}^{k} e_k X_k f + \delta t \biggl( \sum_{1}^{r}{}^{k} e_k X_k f,\;\; \sum_{1}^{r}{}^{j} \lambda_j X_j f \biggr)
\]
(vgl. Abschn. I, S. 288). Von dieser Bemerkung wollen wir noch eine Anwendung machen.

Es sei:
\[
Y_\mu f = \sum_{1}^{r}{}^{k} h_{\mu k} X_k f \range{\mu = 1 \ldots m}
\]
oder kurz $g_m$ eine $m$-gliedrige Untergruppe der Gruppe: $X_1 f : \ldotp\ldotp X_r f$
und $\mathsf{E}_{m-1}$ sei das Bild von $g_m$. Soll nun $g_m$ in einer $(m + 1)$-gliedrigen Untergruppe von $X_1 f \ldots X_r f$ stecken, so ist jedenfalls nothwendig, dass bei der Untergruppe der adjungirten Gruppe, deren Bild $\mathsf{E}_{m-1}$ ist, eine durch $\mathsf{E}_{m-1}$ gehende $m$-fach ausgedehnte ebene Mannigfaltigkeit $\mathsf{E}_m$ invariant bleibt. Diese nothwendige Bedingung ist aber zugleich hinreichend.

In der That, es gebe eine Mannigfaltigkeit $\mathsf{E}_m$ von jener Beschaffenheit und $\Sigma \lambda_k X_k f = Zf$ sei ein nicht auf $\mathsf{E}_{m-1}$ liegender Punkt von $\mathsf{E}_m$. Dann liegt der Punkt:
\[
Zf + \delta t(ZY_\mu),
\]
in den der Punkt: $Zf$ bei der infinitesimalen Transformation: $\Sigma h_{\mu j} E_j f$ der adjungirten Gruppe übergeht, ebenfalls auf $\mathsf{E}_m$, es bestehen also $m$ Relationen von der Form:
\[
(ZY_\mu) = a_\mu Zf + \sum_{1}^{m}{}^{\nu} b_{\mu\nu} Y_\nu f \range{\mu = 1 \ldots m},
\]
wo die $a$ und $b$ Constanten sind, das aber heisst, dass: $Y_1 f \allowbreak{}\ldots Y_m f,\,\allowbreak{} Zf$ eine $(m + 1)$-gliedrige Untergruppe der Gruppe: $X_1 f \ldots X_r f$ erzeugen. Wir haben daher den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{1} \textit{Ist $g_m$ eine $m$-gliedrige Untergruppe der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ und ist $\mathsf{E}_{m-1}$ die $(m - 1)$-fach ausgedehnte ebene Mannigfaltigkeit, durch die $g_m$ in dem $(r - 1)$-fach ausgedehnten Raume der $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma e_k X_k f$ abgebildet wird, so steckt $g_m$ dann aber auch nur dann in einer $(m + 1)$-gliedrigen Untergruppe der Gruppe: $X_1 f \ldots X_r f$, wenn die Untergruppe der adjungirten Gruppe: $E_1 f \ldots E_r f$, die durch $\mathsf{E}_{m-1}$ abgebildet wird, eine durch $\mathsf{E}_{m-1}$ gehende $m$-fach ausgedehnte ebene Mannigfaltigkeit invariant lässt.}

Wir sahen oben, dass jede ebene Mannigfaltigkeit des $R_{r-1}$, die bei der adjungirten Gruppe invariant bleibt, eine invariante Untergruppe
\Folio{675}{Kapitel 28}{lie-III-later}{\PrintNumber{675}{675}}der Gruppe: $X_1 f \ldots X_r f$ darstellt. Aber auch die krummen Mannigfaltigkeiten, die bei der adjungirten Gruppe invariant bleiben, haben eine begriffliche Bedeutung. Jede \textit{kleinste} bei der adjungirten Gruppe invariante Mannigfaltigkeit ist nämlich das Bild eines Typus von eingliedrigen Untergruppen oder, was auf dasselbe hinauskommt, das Bild eines Typus von infinitesimalen Transformationen der Gruppe: $X_1 f \ldots X_r f$ (vgl. Abschn.~I, S.~282~ff.). Unter einer \textit{kleinsten} invarianten Mannigfaltigkeit verstehen wir dabei (a. a. S.~224~f.)
eine solche invariante Mannigfaltigkeit, die für jeden ihrer Punkte von allgemeiner Lage die kleinste invariante Mannigfaltigkeit ist, der der betreffende Punkt angehört. Wir können daher eine kleinste invariante Mannigfaltigkeit auch als eine solche invariante Mannigfaltigkeit definiren, deren Punkte bei der adjungirten Gruppe transitiv transformirt werden.

Besonders wichtig unter den kleinsten bei der adjungirten Gruppe invarianten Mannigfaltigkeiten sind alle die, die isolirt liegen, die also keiner continuirlichen Schaar von invarianten Mannigfaltigkeiten angehören.

Ist $M$ eine kleinste bei der adjungirten Gruppe invariante Mannigfaltigkeit, so können auf $M$ immer noch invariante Mannigfaltigkeiten von geringerer Dimensionenzahl liegen; das heisst dann, dass der durch $M$ repräsentirte Typus von eingliedrigen Gruppen ausarten kann. Die einfachsten Typen von eingliedrigen Gruppen sind daher die, die durch solche kleinste invariante Mannigfaltigkeiten repräsentirt werden, auf denen keine invariante Mannigfaltigkeit von geringerer Dimensionenzahl liegt. Unter diesen Typen sind aber offenbar wiederum die die wichtigsten, deren Bildmannigfaltigkeiten isolirt liegen.

Man sieht hieraus, dass unter allen bei der adjungirten Gruppe invarianten Mannigfaltigkeiten in erster Linie die Beachtung verdienen, die isolirt liegen und keine invarianten Mannigfaltigkeiten von geringerer Dimensionenzahl enthalten. In der That haben wir auch schon bei verschiedenen Gelegenheiten aus der Betrachtung derartiger Mannigfaltigkeiten Nutzen gezogen. Wir erinnern namentlich an die Bestimmung der grössten projectiven Gruppen in der Ebene, wo die Mannigfaltigkeit aller infinitesimalen projectiven Transformationen, die mit den infinitesimalen Translationen gleichberechtigt sind, eine sehr grosse Rolle spielt (s. \mbox{\hyperlink{lie-tg-III-de-S-89}{S.~89}}~ff.). In Kap.~26 von Abschn.~I beruht ebenfalls fast Alles auf der Betrachtung dieser Mannigfaltigkeit\EDNote{fn115}{675}{*)}{In seinen Veröffentlichungen aus dem Jahre 1884 benutzte Lie bei vielen Gelegenheiten die bei der adjungirten Gruppe invarianten Mannigfaltigkeiten und lenkte wiederholt die Aufmerksamkeit stark auf sie.}.

\Folio{676}{Kapitel 28}{lie-III-later}{\PrintNumber{676}{676}}
Die Aufgabe alle bei der adjungirten Gruppe invarianten Mannigfaltigkeiten des $R_{r-1}$ zu finden, kommt darauf hinaus, in den Veränderlichen: $e_1 \ldots e_r$ alle Gleichungensysteme zu bestimmen, die bei der Gruppe: $E_1 f \ldots E_r f$, $Ef$ invariant bleiben, unter $Ef$ die infinitesimale Transformation:
\[
Ef = \sum_{1}^{r}{}^{k} e_k \frac{\partial f}{\partial e_k}
\]
verstanden. Die Lösung dieser Aufgabe erfordert jedenfalls nur ausführbare Operationen, nämlich die Auflösung einer algebraischen Gleichung und ausserdem noch gewisse Eliminationen (s. Abschn.~I, S.~282~ff.). Selbstverständlich hat es grosses Interesse, Methoden zu kennen, die die Lösung dieser Aufgabe in jedem einzelnen Falle vereinfachen, wir können uns aber hier nicht auf diesen Punkt einlassen, sondern begnügen uns mit der Mittheilung eines schönen Satzes, der allerdings im Folgenden keine Anwendung findet. Doch heben wir hervor, dass sich eine Reihe analoger Sätze aufstellen lassen.

Wir betrachten den Fall, dass die adjungirte Gruppe den Raum $R_{r-1}$ transitiv transformirt. Dieser Fall tritt offenbar dann und nur dann ein, wenn die Gruppe: $E_1 f \ldots E_r f$, $Ef$ in den $r$ Veränderlichen $e_1 \ldots e_r$ transitiv ist, wenn also in der Matrix:
\hypertarget{lie-tg-III-de-Kap-28-Eq-11}{}
\begin{equation}\tag{11}
\begin{vmatrix}
\mathfrak{e}_{11} & \cdot & \mathfrak{e}_{1r} \\
\cdot & \cdot & \cdot \\
\mathfrak{e}_{r1} & \cdot & \mathfrak{e}_{rr} \\
e_1 & \cdot & e_r
\end{vmatrix}
\end{equation}
in der $\mathfrak{e}_{ks}$ den Ausdruck:
\hypertarget{lie-tg-III-de-Kap-28-Eq-12}{}
\begin{equation}\tag{12}
\mathfrak{e}_{ks} = \sum_{1}^{r}{}^{j} c_{jks} e_j \range{k, s = 1 \ldots r}
\end{equation}
bedeutet, nicht alle $r$-reihigen Determinanten verschwinden.

Es ist leicht, die $r$-reihigen Determinanten der Matrix (11) in einfacher Form hinzuschreiben, setzen wir nämlich:
\[
\Delta = \Sigma \pm \mathfrak{e}_{11} \ldots \mathfrak{e}_{rr},
\]
so erhalten wir ausser $\Delta$ selbst nur noch die $r$ Determinanten:
\hypertarget{lie-tg-III-de-Kap-28-Eq-13}{}
\begin{equation}\tag{13}
\Delta_k = \sum_{1}^{r}{}^{s} e_s \frac{\partial \Delta}{\partial \mathfrak{e}_{ks}} \range{k = 1 \ldots r}.
\end{equation}
Da nun nach \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}} der Ausdruck $\Sigma e_k E_k f$ identisch verschwindet und infolgedessen von $\Delta$ dasselbe gilt, so dürfen unter den gemachten Voraussetzungen $\Delta_1 \allowbreak{}\ldots \Delta_r$ nicht sämmtlich verschwinden, demnach ist:
\hypertarget{lie-tg-III-de-Kap-28-Eq-14}{}
\begin{equation}\tag{14}
\Delta_1 = 0, \ldots, \Delta_r = 0
\end{equation}
\Folio{677}{Kapitel 28}{lie-III-later}{\PrintNumber{677}{677}}ein bei der Gruppe: $E_1 f \ldots E_r f$, $Ef$ invariantes Gleichungensystem oder, was auf dasselbe hinauskommt, eine bei der adjungirten Gruppe invariante Mannigfaltigkeit des Raumes $R_{r-1}$.

Aus (13) ergiebt sich durch Multiplication mit $\mathfrak{e}_{k\mu}$ und Summation nach $k$:
\begin{align*}
\sum_{1}^{r}{}^{k} \mathfrak{e}_{k\mu} \Delta_k &= \sum_{1}^{r}{}^{s} e_s \sum_{1}^{r}{}^{k} \mathfrak{e}_{k\mu} \frac{\partial \Delta}{\partial \mathfrak{e}_{ks}} \\
&= e_\mu \Delta = 0,
\end{align*}
andrerseits ist aber auch:
\[
\sum_{1}^{r}{}^{k} \mathfrak{e}_{k\mu} e_k = 0
\]
und da unter den gemachten Voraussetzungen nicht alle $(r - 1)$-reihigen Unterdeterminanten von $\Delta$ verschwinden können, so folgt hieraus:
\[
\Delta_1 : \Delta_2 : \cdots : \Delta_r = e_1 : e_2 : \cdots : e_r.
\]
Demnach ist jedes $\Delta_k$ durch $e_k$ theilbar und es wird:
\[
\Delta_k = e_k \mathbin{.} g(e_1 \ldots e_r) \range{k = 1 \ldots r},
\]
wo $g$ eine von $k$ unabhängige ganze Function $(r - 1)$-ten Grades von $e_1 \ldots e_r$ ist.

Da das Verschwinden aller $e$ keine geometrische Bedeutung hat, so reducirt sich das invariante Gleichungensystem \hyperlink{lie-tg-III-de-Kap-28-Eq-14}{(14)} einfach auf: $g = 0$, diese Gleichung stellt also eine bei der adjungirten Gruppe invariante Mannigfaltigkeit des $R_{r-1}$ dar. Wir können hinzufügen, dass jede andre bei der adjungirten Gruppe invariante Mannigfaltigkeit des $R_{r-1}$ nothwendig ganz auf der Mannigfaltigkeit: $g = 0$ liegt.

Da die Gleichung: $g = 0$ bei der Gruppe: $E_1 f \ldots E_r f$, $Ef$ invariant bleibt und da die infinitesimalen Transformationen $E_k f$ linear und homogen sind, so müssen $r$ Identitäten von der Form:
\[
E_k g \equiv c_k \mathbin{.} g \range{k = 1 \ldots r}
\]
bestehen, wo die $c_k$ Constanten sind. Hieraus folgt aber:
\[
\sum_{1}^{r}{}^{k} e_k E_k g \equiv 0 \equiv g \sum_{1}^{r}{}^{k} c_k c_k,
\]
was nur möglich ist, wenn alle $c_k$ verschwinden. Demnach ergiebt sich noch, dass $g$ eine Invariante der adjungirten Gruppe: $E_1 f \ldots E_r f$ ist. Da die $r$ Gleichungen: $E_k f = 0$ in unserm Falle nur eine Lösung gemein haben, so ist offenbar jede andre Invariante der adjungirten Gruppe eine Function von $g$ allein. Wir haben somit den

\par\Needspace{4\baselineskip}
\Folio{678}{Kapitel 28}{lie-III-later}{\PrintNumber{678}{678}}
\LieSatz{lie-tg-III-de}{28}{2}\EDNote{fn116}{678}{*)}{Dieser von Lie herrührende Satz ist neueren Datums, denn er stammt aus dem Winter 1892. Dem Beweis für die Invarianz von $g$ hat Engel die jetzige einfache Form gegeben.} \textit{Es sei:}
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} = \sum_{s}^{1 \ldots r} \mathfrak{e}_{ks} \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
\textit{die adjungirte Gruppe einer $r$-gliedrigen Gruppe von der Zusammensetzung $c_{iks}$, ferner sei:}
\[
Ef = \sum_{s}^{1 \ldots r} e_s \frac{\partial f}{\partial e_s},
\]
\textit{und endlich setze man die Determinante:}
\[
\Sigma \pm \mathfrak{e}_{11} \ldots \mathfrak{e}_{rr},
\]
\textit{die immer identisch verschwindet, gleich $\Delta$. Verschwinden dann die $r$ übrigen $r$-reihigen Determinanten:}
\[
\Delta_k = \sum_{1}^{r}{}^{s} e_s \frac{\partial \Delta}{\partial \mathfrak{e}_{ks}} \range{k = 1 \ldots r}
\]
\textit{der Matrix:}
\begin{equation}\tag{11}
\begin{vmatrix}
\mathfrak{e}_{11} & \cdot & \mathfrak{e}_{1r} \\
\cdot & \cdot & \cdot \\
\mathfrak{e}_{r1} & \cdot & \mathfrak{e}_{rr} \\
e_1 & \cdot & e_r
\end{vmatrix}
\end{equation}
\textit{nicht alle identisch, so ist:}
\[
\frac{\Delta_1}{e_1} \equiv \frac{\Delta_2}{e_2} \equiv \cdots \equiv \frac{\Delta_r}{e_r}
\]
\textit{gleich einer ganzen Function $g(e_1 \ldots e_r)$ $(r - 1)$-Grades von den $e$.
Die Gleichung: $g = 0$ ist in diesem Falle die einzige bei der Gruppe: $E_1 f \ldots E_r f$, $Ef$ invariante Gleichung, überdies ist die ganze Function $g$ eine Invariante der adjungirten Gruppe: $E_1 f \ldots E_r f$ und jede andre Invariante dieser Gruppe ist durch $g$ allein ausdrückbar.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{131}

Ist: $X_1 f \ldots X_r f$ oder kurz $G_r$ eine $r$-gliedrige Gruppe, so erzeugen alle $(X_i X_k)$ eine invariante Untergruppe der $G_r$ (s. Abschn.~I, S.~261, Satz~6). Wir wollen diese invariante Untergruppe als die \textit{derivirte} oder \textit{abgeleitete} Gruppe der $G_r$ bezeichnen oder auch kurz als ihre \textit{Derivirte}. Den Ausdruck abgeleitete Gruppe haben wir übrigens schon auf S.~597 von Abschn.~I gelegentlich gebraucht.

\Folio{679}{Kapitel 28}{lie-III-later}{\PrintNumber{679}{679}}
Die derivirte Gruppe der $G_r$ hat ihrerseits eine derivirte Gruppe, die wir als die \textit{zweite derivirte} oder \textit{zweite abgeleitete} Gruppe der $G_r$ bezeichnen. Im Gegensatz dazu nennen wir die derivirte Gruppe der $G_r$ auch deren \textit{erste} Derivirte. Was unter der $m$-ten derivirten Gruppe einer Gruppe zu verstehen ist, leuchtet hiernach unmittelbar ein.

Bei Anwendung der eingeführten Bezeichnung kann der Satz~7 auf S.~262 von Abschn.~I kurz so ausgesprochen werden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{3} \textit{Die derivirte Gruppe einer invarianten Untergruppe einer $r$-gliedrigen Gruppe ist stets in der $r$-gliedrigen invariant.}

Es ist somit klar, dass alle derivirten Gruppen der $G_r$: $X_1 f \,\allowbreak{} \ldotp\;\ldotp \,\allowbreak{} X_r f$ in der $G_r$ invariant sind.

Fällt die erste Derivirte einer $r$-gliedrigen Gruppe $G_r$ mit der $G_r$ selbst zusammen, ist also, wie wir uns ausdrücken wollen, \textit{die $G_r$ ihre eigene Derivirte}, so fallen auch alle folgenden Derivirten der $G_r$ mit dieser zusammen. Man könnte den von Herrn G.~Cantor in seiner Theorie der Punktmengen benutzten Ausdruck: perfect auf die Gruppentheorie übertragen und derartige Gruppen \textit{perfect} nennen; wir glauben jedoch, dass es besser ist, abzuwarten, ob nicht ein bezeichnenderer Ausdruck gefunden werden kann.

Ist eine $r$-gliedrige Gruppe $G_r$ nicht ihre eigne Derivirte, so denke man sich der Reihe nach ihre erste, ihre zweite, \ldots\ derivirte Gruppe aufgestellt. Da die Gliederzahl der $m$-ten Derivirten niemals grösser ist als die der $(m - 1)$-ten, so muss einmal, etwa zuerst bei der $q$-ten Derivirten der Fall eintreten, dass die $(q + 1)$-te Derivirte mit der $q$-ten zusammenfällt, dass also die $q$-te Derivirte ihre eigne Derivirte ist. Hier sind aber noch zwei Möglichkeiten denkbar, entweder nämlich besteht die $q$-te Derivirte blos aus der identischen Transformation, die infinitesimalen Transformationen der $(q - 1)$-ten Derivirten sind also paarweise vertauschbar, oder die $q$-te Derivirte hat noch eine von Null verschiedene Gliederzahl.

\textit{Wir wollen} aus später zu erörternden Gründen \textit{jede $r$-gliedrige Gruppe, deren soundsovielte Derivirte blos aus der identischen Transformation besteht, als integrabel bezeichnen, jede $r$-gliedrige Gruppe dagegen, von der keine Derivirte blos aus der identischen Transformation besteht, als nicht integrabel}\EDNote{fn117}{679}{*)}{Den \textit{Begriff} integrable Gruppe führte Lie in den Verh. d. Ges. d. W. zu Christiania 1874 ein. Den Begriff derivirte Gruppe verwerthete er zum ersten Male in Bd.~8 seines norwegischen Archivs for Math., Christiania 1883.}. Dann gelten die folgenden Sätze:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{4} \textit{Jede Untergruppe einer integrabeln Gruppe ist ebenfalls integrabel.}

\par\Needspace{4\baselineskip}
\Folio{680}{Kapitel 28}{lie-III-later}{\PrintNumber{680}{680}}
\LieSatz{lie-tg-III-de}{28}{5} \textit{Ist eine $(r - m)$-gliedrige Gruppe mit einer $r$-gliedrigen integrabeln Gruppe meroedrisch isomorph, so ist sie selbst integrabel.}

Der erste dieser beiden Sätze bedarf keines Beweises, der Beweis des zweiten liegt auf der Hand. Ist nämlich: $X_1 f \ldots X_r f$ die $r$-gliedrige integrable Gruppe und sind:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
die Gleichungen, die ihre Zusammensetzung bestimmen, so kann man in der $(r - m)$-gliedrigen meroedrisch isomorphen Gruppe $r$ infinitesimale Transformationen: $Y_1 f \ldots Y_r f$ so auswählen, dass sich unter ihnen gerade $r - m$ unabhängige befinden und dass die Relationen:
\[
(Y_i Y_k) = \sum_{1}^{r}{}^{s} c_{iks} Y_s f \range{i, k = 1 \ldots r}
\]
bestehen. Da nun die soundsovielte, etwa die $q$-te Derivirte der Gruppe $X_1 f \ldots X_r f$ blos aus der identischen Transformation besteht, kann offenbar auch die $q$-te Derivirte der Gruppe: $Y_1 f \ldots Y_r f$ nur aus der identischen Transformation bestehen.

Der Name: integrable Gruppe ist zwar neu, aber der Begriff ist uns schon früher begegnet. In der That, wir haben auf S.~265~ff. von Abschn.~I eine Klasse von Gruppen betrachtet, die mit der Klasse der integrabeln Gruppen zusammenfällt. Bei Anwendung unsrer jetzigen Bezeichnungen können wir daher den Satz~12, S.~270 a. a. O. etwas kürzer so aussprechen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{6} \textit{Die $r$-gliedrige Gruppe: $X_1 f \ldots X_r f$ ist stets dann aber auch nur dann integrabel, wenn sich in ihr $r$ unabhängige infinitesimale Transformationen: $Y_1 f \ldots Y_r f$ so auswählen lassen, dass Relationen von der Form:}
\hypertarget{lie-tg-III-de-Kap-28-Eq-15}{}
\begin{equation}\tag{15}
(Y_i Y_{i+k}) = \sum_{1}^{i+k-1}{}^{s} c_{i,\, i+k,\, s} Y_s f \range{i = 1 \ldots r - 1;\; k = 1 \ldots r - i}
\end{equation}
\textit{bestehen, dass also $Y_1 f \ldots Y_i f$ jedesmal eine $i$-gliedrige Untergruppe erzeugen, die in der $(i + 1)$-gliedrigen: $Y_1 f \allowbreak{}\ldots Y_{i+1} f$ invariant ist.}

Ueber die Gruppen von der Zusammensetzung (15) haben wir aber in Kap.~27 von Abschn.~I noch mehrere andre Sätze aufgestellt, die sich jetzt viel bequemer aussprechen lassen. Wir meinen den Satz~4 auf S.~589 und die Theor.~107 und 108 auf S.~595 und 597. Es verlohnt sich, diese Sätze neu zu formuliren:

\par\Needspace{4\baselineskip}
\Folio{681}{Kapitel 28}{lie-III-later}{\PrintNumber{681}{681}}
\LieSatz{lie-tg-III-de}{28}{7} \textit{Jede integrable projective Gruppe des $n$-fach ausgedehnten Raumes lässt mindestens einen Punkt in Ruhe, ferner eine durch diesen gehende Gerade, eine durch die Gerade gehende zweifach ausgedehnte ebene Mannigfaltigkeit, \ldots endlich eine durch alle diese Mannigfaltigkeiten gehende $(n - 1)$-fach ausgedehnte ebene Mannigfaltigkeit.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{8} \textit{Jede $(r - m)$-gliedrige integrable Untergruppe einer $r$-gliedrigen Gruppe steckt in mindestens einer $(r - m + 1)$-gliedrigen Untergruppe der $r$-gliedrigen.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{9} \textit{Eine $r$-gliedrige Gruppe: $X_1 f \ldots X_r f$ ist dann und nur dann integrabel, wenn sich in ihr $r$ unabhängige infinitesimale Transformationen: $Y_1 f \ldots Y_r f$ so auswählen lassen, dass Relationen von der Form:}
\hypertarget{lie-tg-III-de-Kap-28-Eq-16}{}
\begin{equation}\tag{16}
(Y_i Y_{i+k}) = \sum_{1}^{i}{}^{s} c_{i,\, i+k,\, s} Y_s f \range{i = 1 \ldots r - 1;\; k = 1 \ldots r - i}
\end{equation}
\textit{bestehen, dass also $Y_1 f \ldots Y_i f$ jedesmal eine $i$-gliedrige Untergruppe erzeugen, die in der $r$-gliedrigen invariant ist.}

Es fällt uns selbstverständlich nicht ein, alle diese Sätze nochmals zu beweisen; nur dem Beweise des zweiten von ihnen wollen wir noch ein paar Worte widmen, um daran die Anwendung der adjungirten Gruppe zu erläutern.

Es sei: $X_1 f \allowbreak{}\ldots X_{r-m} f$ die $(r - m)$-gliedrige integrable Untergruppe der $G_r$: $X_1 f \ldots X_r f$ und $\mathsf{E}_{r-m-1}$ sei die $(r - m - 1)$-fach ausgedehnte ebene Mannigfaltigkeit, durch die die Gruppe: $X_1 f \allowbreak{}\ldots X_{r-m} f$ in dem $R_{r-1}$ der $\infty^{r-1}$ infinitesimalen Transformationen: $\Sigma e_k X_k f$ abgebildet wird. Dann lässt die Untergruppe: $E_1 f \allowbreak{}\ldots E_{r-m} f$ der Adjungirten der $G_r$ die Mannigfaltigkeit $\mathsf{E}_{r-m-1}$ invariant (vgl. \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}}) und transformirt das ebene Bündel der $\infty^{m-1}$ hindurchgehenden $(r - m)$-fach ausgedehnten ebenen Mannigfaltigkeiten des $R_{r-1}$ durch eine isomorphe projective Gruppe $g$. Nun ist die Gruppe: $X_1 f \allowbreak{}\ldots X_{r-m} f$ integrabel, die mit ihr isomorphe Gruppe: $E_1 f \allowbreak{}\ldots E_{r-m} f$ nach \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-5}{Satz~5}} ebenfalls, also ist auch $g$ integrabel und lässt nach \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-7}{Satz~7}} mindestens eine $(r - m)$-fach ausgedehnte ebene Mannigfaltigkeit durch $\mathsf{E}_{r-m-1}$ in Ruhe. Daraus aber folgt nach \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-1}{Satz~1}}, \mbox{\hyperlink{lie-tg-III-de-S-674}{S.~674}}, dass die Gruppe: $X_1 f \allowbreak{}\ldots X_{r-m} f$ wirklich in einer $(r - m + 1)$-gliedrigen Untergruppe der $G_r$ steckt. Der \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-8}{Satz~8}} ist also bewiesen.

Wir erwähnen noch, dass der \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-8}{Satz~8}} das Theorem 106 auf S.~593 von Abschn. I als besonderen Fall umfasst, denn alle eingliedrigen und ebenso alle zweigliedrigen Gruppen sind augenscheinlich integrabel.

Schliesslich wollen wir noch einen Satz aufstellen, der in Abschn. I
\Folio{682}{Kapitel 28}{lie-III-later}{\PrintNumber{682}{682}}nicht besonders formulirt worden ist, obwohl er aus den Entwicklungen des dortigen Kap.~27 unmittelbar folgt. Er lautet so:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{10} \textit{Jede invariante $(r - m)$-gliedrige Untergruppe einer $r$-gliedrigen integrabeln Gruppe ist in mindestens einer $(r - m + 1)$-gliedrigen invarianten Untergruppe der $r$-gliedrigen enthalten.}

Der Beweis ist sehr einfach. Hat nämlich $\mathsf{E}_{r-m-1}$ dieselbe Bedeutung wie oben, so bleibt $\mathsf{E}_{r-m-1}$ bei der adjungirten Gruppe: $E_1 f \ldots E_r f$ der $r$-gliedrigen invariant (s. \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}}) und die $\infty^{m-1}$ durch $\mathsf{E}_{r-m-1}$ gehenden $(r - m)$-fach ausgedehnten ebenen Mannigfaltigkeiten werden bei der Adjungirten durch eine isomorphe projective Gruppe transformirt, die offenbar integrabel ist und daher mindestens eine von ihnen invariant lässt; jede solche invariante Mannigfaltigkeit stellt dann eine $(r - m + 1)$-gliedrige invariante Untergruppe der $r$-gliedrigen dar.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{132}

Im Laufe unsrer Untersuchungen sind uns verschiedene Male Gruppen begegnet, von denen sich herausstellte, dass sie einfach waren (s. Abschn. I, S. 560, Theor. 97; Abschn. II, S. 521 f.; Abschn. III, \mbox{\hyperlink{lie-tg-III-de-S-357}{S.~357}}, Theor. 29). Wir wollen jetzt die verschiedenen Klassen von einfachen Gruppen, zu denen wir auf diese Weise geführt worden sind, zusammenstellen\EDNote{fn118}{682}{*)}{Lie hat schon längst auf das Vorhandensein dieser vier Klassen von einfachen Gruppen hingewiesen (s. Math. Ann. Bd. 25, S. 130 (1885); Norw. Archiv Bd. X, S. 413 (1885); Leipz. Ber. 1889, S.~325.}.

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{54} \gesperrt{\textit{Die einfachen Gruppen, die uns bisher begegnet sind, zerfallen in vier Klassen; jede dieser vier Klassen umfasst unendlich viele verschiedene Zusammensetzungen von einfachen Gruppen und zwar ist die Mannigfaltigkeit der in einer solchen Klasse enthaltenen verschiedenen Zusammensetzungen von derselben Mächtigkeit wie die Mannigfaltigkeit der positiven ganzen Zahlen.}}

\gesperrt{\textit{Jede der}} \textbf{ersten} \gesperrt{\textit{Klasse angehörige einfache Gruppe ist mit der allgemeinen projectiven Gruppe eines bestimmten Raumes gleichzusammengesetzt; ist dieser Raum $n$-fach ausgedehnt, so ist die Gruppe $n(n + 2)$-gliedrig, wo $n$ jede positive ganze Zahl sein kann.}}

\gesperrt{\textit{Der}} \textbf{zweiten} \gesperrt{\textit{Klasse gehört jede Gruppe an, die mit der grössten continuirlichen projectiven Gruppe eines nicht ausgearteten linearen Complexes in einem Raume von ungerader}}
\Folio{683}{Kapitel 28}{lie-III-later}{\PrintNumber{683}{683}}\gesperrt{\textit{Dimensionenzahl gleichzusammengesetzt ist. Ist dieser Raum $(2n - 1)$-fach ausgedehnt, so hat die betreffende Gruppe $n(2n + 1)$ Parameter, wo $n$ ebenfalls jede positive ganze Zahl sein kann.}}

\gesperrt{\textit{Gehört eine einfache Gruppe der}} \textbf{dritten} \gesperrt{\textit{Klasse an, so ist sie gleichzusammengesetzt mit der grössten continuirlichen projectiven Gruppe, die eine nicht ausgeartete Mannigfaltigkeit zweiten Grades in einem Raume von ungerader Dimensionenzahl invariant lässt. Ist dieser Raum $(2n - 1)$-fach ausgedehnt, so hat die Gliederzahl der Gruppe den Werth $n(2n - 1)$, wo $n$ jede positive ganze Zahl sein kann, mit Ausschluss}}\EDNote{fn119}{683}{*)}{Der Werth $n = 1$ braucht nicht ausgeschlossen zu werden, denn nach unsrer Definition der einfachen Gruppen (s. Abschn. I, S. 264) müssen wir auch jede eingliedrige Gruppe als einfach bezeichnen. Allerdings nimmt die eingliedrige Gruppe unter den einfachen Gruppen insofern eine besondere Stellung ein, als sie eine ausgezeichnete infinitesimale Transformation enthält. Man sollte deshalb, wenn man allgemeine Sätze über einfache Gruppen aufstellt, immer ausdrücklich hervorheben, ob sie auch für die eingliedrigen Gruppen gelten oder nicht.} \gesperrt{\textit{des Werthes: $n = 2$.}}

\gesperrt{\textit{Endlich ist jede der}} \textbf{vierten} \gesperrt{\textit{Klasse angehörige einfache Gruppe gleichzusammengesetzt mit der grössten projectiven Gruppe, die eine nicht ausgeartete Mannigfaltigkeit zweiten Grades in einem Raume von gerader Dimensionenzahl invariant lässt. Ist dieser Raum $2n$-fach ausgedehnt, so hat die Gruppe $n(2n + 1)$ Parameter und zwar kann hier $n$ wieder jede positive ganze Zahl sein.}}

Unter den in \mbox{\hyperlink{lie-tg-III-de-Thm-54}{Theorem~54}} aufgezählten Gruppen giebt es allerdings einige, die zwei oder gar drei von unsern vier Klassen angehören. Die erste, zweite und vierte Klasse liefern nämlich für $n = 1$ drei gleichzusammengesetzte Gruppen, ebenso liefern die erste und dritte Klasse für $n = 3$ zwei Gruppen von derselben Zusammensetzung und endlich erhält man für $n = 2$ in der zweiten und vierten Klasse zwei gleichzusammengesetzte Gruppen. Damit sind aber, wie sich zeigen lässt, alle Fälle erschöpft, in denen eine Gruppe zwei verschiedenen unsrer vier Klassen angehören kann; man erhält also lauter verschiedene Zusammensetzungen einfacher Gruppen, wenn man bei der zweiten Klasse den Fall: $n = 1$, bei der dritten den Fall: $n = 3$ und bei der vierten die Fälle: $n = 1$ und $n = 2$ ausschliesst.

Ob es ausser diesen vier Klassen noch andre Klassen von einfachen Gruppen giebt oder ob es überhaupt noch andre einfache Gruppen giebt, das ist eine Frage, die wir an dieser Stelle unberührt lassen.
\Folio{684}{Kapitel 28}{lie-III-later}{\PrintNumber{684}{684}}Wir begnügen uns damit, einige Sätze über solche $r$-gliedrige einfache Gruppen zusammenzustellen, deren grösste Untergruppen entweder $r - 1$ oder $r - 2$ oder $r - 3$ Parameter enthalten.

Alle diese Sätze beruhen auf dem folgenden allgemeinen

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{11} \textit{Enthält eine $r$-gliedrige einfache Gruppe $G_r$ eine Untergruppe mit $r - q$ Parametern, nicht aber eine mit mehr als $r - q$ Parametern, so giebt es in einem Raume von weniger als $q$ Dimensionen niemals eine $r$-gliedrige Gruppe von Punkttransformationen, die mit $G_r$ gleichzusammengesetzt ist; dagegen giebt es in einem Raume von $q$ Dimensionen immer derartige Gruppen und zwar sind alle diese Gruppen primitiv.}

Dieser Satz ist eigentlich nur die Zusammenfassung früherer Resultate. Gäbe es nämlich in einem Raume von $m < q$ Dimensionen eine $r$-gliedrige Gruppe von Punkttransformationen, die mit $G_r$ gleichzusammengesetzt wäre, so müsste $G_r$ nach Abschn. I, S. 206, Satz~3 eine Untergruppe mit mindestens $r - m$ Parametern enthalten, was der Voraussetzung widerspräche. Dass es andrerseits in einem Raume von $q$ Dimensionen $r$-gliedrige Gruppen von Punkttransformationen giebt, die mit $G_r$ gleichzusammengesetzt sind, folgt aus Theor. 81 auf S.~446 f. von Abschn. I, denn, da $G_r$ einfach ist, so kann die $(r - q)$-gliedrige Untergruppe der $G_r$ weder selbst in der $G_r$ invariant sein, noch eine Untergruppe enthalten, die in der $G_r$ invariant ist. Dass endlich eine mit $G_r$ gleichzusammengesetzte Gruppe von Punkttransformationen im $q$-fach ausgedehnten Raume nicht imprimitiv sein kann, sieht man so ein: Wäre sie imprimitiv, so zerfiele der betreffende Raum in $\infty^{q-m}$ $m$-fach ausgedehnte Mannigfaltigkeiten $(0 < m < q)$, die entweder alle einzeln invariant blieben oder durch eine mit $G_r$ gleichzusammengesetzte Gruppe unter einander vertauscht würden. Der zweite Fall ist nach dem Früheren ausgeschlossen; im ersten Falle würden nach Abschn. I, S. 310, Satz~8 die $\infty^{m}$ Punkte jeder invarianten $m$-fach ausgedehnten Mannigfaltigkeit durch eine mit $G_r$ gleichzusammengesetzte Gruppe transformirt werden, also kann auch dieser Fall nicht eintreten.

Will man übrigens im Raume von $q$ Dimensionen eine mit $G_r$ gleichzusammengesetzte Gruppe von Punkttransformationen aufstellen, so kann man folgendermassen verfahren: Die $(r - q)$-gliedrige Untergruppe der $G_r$ wird in dem $R_{r-1}$ der $\infty^{r-1}$ infinitesimalen Transformationen der $G_r$ durch eine $(r - q - 1)$-fach ausgedehnte ebene Mannigfaltigkeit $\mathsf{E}_{r-q-1}$ dargestellt. Da die Untergruppe in keiner grösseren Untergruppe der $G_r$ invariant ist und da die adjungirte
\Folio{685}{Kapitel 28}{lie-III-later}{\PrintNumber{685}{685}}Gruppe der $G_r$ $r$-gliedrig ist, so bleibt $\mathsf{E}_{r-q-1}$ nur bei der $(r - q)$-gliedrigen Untergruppe der Adjungirten invariant, deren Bild sie ist. Demnach nimmt $\mathsf{E}_{r-q-1}$ bei den $\infty^{r}$ endlichen Transformationen der Adjungirten gerade $\infty^{q}$ verschiedene Lagen an (s. Abschn. I, S. 482, Satz~10), die durch eine mit $G_r$ gleichzusammengesetzte Gruppe unter einander vertauscht werden. Führt man diese $\infty^{q}$ Lagen als Punkte in einem $q$-fach ausgedehnten Raume ein, so erhält man in diesem Raume die verlangte mit $G_r$ gleichzusammengesetzte Gruppe von Punkttransformationen. Diese Methode versagt allerdings für $r = 1$.

Kennt man in einem Raume von $q$ Dimensionen alle endlichen continuirlichen primitiven Gruppen von Punkttransformationen, so kann man dem \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-11}{Satze~11}} zufolge sofort die Zusammensetzungen aller $r$-gliedrigen einfachen Gruppen angeben, die eine Untergruppe mit $r - q$, nicht aber eine mit mehr Parametern enthalten; man braucht ja blos unter den betreffenden primitiven Gruppen alle die auszuwählen, die einfach sind. Nun haben wir alle primitiven Gruppen auf der Geraden, in der Ebene und im gewöhnlichen Raume bestimmt (s. \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}}, Theor. 1; \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}}, Theor. 5 und \mbox{\hyperlink{lie-tg-III-de-S-139}{S.~139}}, Theor. 9) und unter diesen giebt es nur folgende, die einfach sind: auf der Geraden die eingliedrige Gruppe der Translationen und die dreigliedrige allgemeine projective Gruppe, in der Ebene die achtgliedrige allgemeine projective Gruppe, im gewöhnlichen Raume endlich die fünfzehngliedrige allgemeine projective Gruppe und ausserdem die conforme Gruppe und die projective Gruppe eines linearen Complexes, die beide zehngliedrig und überdies gleichzusammengesetzt sind (s. \mbox{\hyperlink{lie-tg-III-de-S-140}{S.~140}}, Theor. 10).

Wir wollen diese Ergebnisse wegen ihrer grossen Wichtigkeit in drei verschiedenen Theoremen aussprechen\EDNote{fn120}{685}{*)}{Lie, Ges. d. Wiss. zu Christiania 1883; Math. Ann. Bd. 25, S. 132---134 (1885).}:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{55} \gesperrt{\textit{Enthält eine $r$-gliedrige einfache Gruppe eine Untergruppe mit $r - 1$ Parametern, so ist sie entweder eingliedrig oder sie ist dreigliedrig und mit der allgemeinen projectiven Gruppe auf der Geraden gleichzusammengesetzt.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{56} \gesperrt{\textit{Enthält eine $r$-gliedrige einfache Gruppe eine $(r - 2)$-gliedrige Untergruppe, nicht aber eine $(r - 1)$-gliedrige, so ist sie achtgliedrig und mit der allgemeinen projectiven Gruppe der Ebene gleichzusammengesetzt.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{57} \gesperrt{\textit{Enthält eine $r$-gliedrige einfache Gruppe eine}}
\Folio{686}{Kapitel 28}{lie-III-later}{\PrintNumber{686}{686}}\gesperrt{\textit{Untergruppe mit $r - 3$ Parametern, nicht aber eine mit mehr als $r - 3$, so ist sie entweder fünfzehngliedrig oder zehngliedrig und zwar im ersten Falle gleichzusammengesetzt mit der allgemeinen projectiven Gruppe des gewöhnlichen Raumes, im zweiten Falle gleichzusammengesetzt mit der conformen Gruppe dieses Raumes oder, was auf dasselbe hinauskommt, mit der projectiven Gruppe eines nicht ausgearteten linearen Complexes in diesem Raume.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{133}

Die im vorigen Paragraphen entwickelten Sätze über $r$-gliedrige einfache Gruppen, deren grösste Untergruppen entweder $r - 1$ oder $r - 2$ oder $r - 3$ Parameter enthalten, sind besondere Fälle gewisser Sätze über beliebige $r$-gliedrige Gruppen von dieser Beschaffenheit. Wir müssen aber bei Ableitung dieser allgemeinen Sätze den Fall, dass die grössten Untergruppen einer $r$-gliedrigen Gruppe $(r - 1)$-gliedrig sind, besonders behandeln.

Es sei $G_r$ eine $r$-gliedrige Gruppe, die eine $(r - 1)$-gliedrige nicht invariante Untergruppe $G_{r-1}$ enthält; $\mathsf{E}_{r-2}$ sei die ebene $(r - 2)$-fach ausgedehnte Mannigfaltigkeit, durch die $G_{r-1}$ in dem $R_{r-1}$ der $\infty^{r-1}$ infinitesimalen Transformationen der $G_r$ dargestellt wird. Unter diesen Voraussetzungen bleibt $\mathsf{E}_{r-2}$ nur bei den infinitesimalen Transformationen der adjungirten Gruppe der $G_r$ invariant, die durch die Punkte von $\mathsf{E}_{r-2}$ abgebildet werden, es nimmt daher bei der adjungirten Gruppe $\infty^{1}$ verschiedene Lagen an und diese $\infty^{1}$ Lagen werden von der adjungirten Gruppe durch eine mit $G_r$ isomorphe Gruppe $\gamma$ unter einander vertauscht.

Als Gruppe einer einfach ausgedehnten Mannigfaltigkeit kann $\gamma$ höchstens dreigliedrig sein, folglich enthält $G_r$ eine $(r - q)$-gliedrige invariante Untergruppe $G_{r-q}$, wo $q$ einen der Werthe $1, 2, 3$ besitzt. Ist $\mathsf{E}_{r-q-1}$ das Bild dieser invarianten $G_{r-q}$, so lassen alle infinitesimalen Transformationen der adjungirten Gruppe, die durch Punkte von $\mathsf{E}_{r-q-1}$ abgebildet werden, jede einzelne der $\infty^{1}$ Lagen von $\mathsf{E}_{r-2}$ invariant, mithin ist $\mathsf{E}_{r-q-1}$ in $\mathsf{E}_{r-2}$ und ebenso in jeder der $\infty^{1}$ Lagen von $\mathsf{E}_{r-2}$ enthalten, das heisst die invariante Untergruppe $G_{r-q}$ der $G_r$ ist der Schnitt der $\infty^{1}$ $(r - 1)$-gliedrigen Untergruppen von $G_r$, die innerhalb $G_r$ mit $G_{r-1}$ gleichberechtigt sind.

Da $G_{r-1}$ keine invariante Untergruppe von $G_r$ sein sollte, ergiebt sich hieraus zunächst, dass $q$ niemals den Werth $1$ haben kann. Ist nun $q = 2$, so wird die invariante Untergruppe $G_{r-q}$ im $R_{r-1}$ durch
\Folio{687}{Kapitel 28}{lie-III-later}{\PrintNumber{687}{687}}eine ebene $(r - 3)$-fach ausgedehnte Mannigfaltigkeit $\mathsf{E}_{r-3}$ dargestellt. Durch $\mathsf{E}_{r-3}$ gehen innerhalb des $R_{r-1}$ gerade $\infty^1$ ebene $(r - 2)$-fach ausgedehnte Mannigfaltigkeiten, die ein ebenes Büschel bilden und unter denen natürlich alle die $\infty^1$ Lagen von $\mathsf{E}_{r-2}$ enthalten sind. Da diese $\infty^1$ Lagen bei der adjungirten Gruppe in unserm Falle grade zweigliedrig transformirt werden, so wird das ebene Büschel der $\infty^1$ durch $\mathsf{E}_{r-3}$ gehenden $(r - 2)$-fach ausgedehnten Mannigfaltigkeiten durch eine zweigliedrige projective Gruppe transformirt, es bleibt also (s. Theor. 2, \mbox{\hyperlink{lie-tg-III-de-S-17}{S.~17}}) eine aber auch nur eine Mannigfaltigkeit des Büschels in Ruhe, mit andern Worten: die invariante Untergruppe $G_{r-2}$ der $G_r$ steckt in einer aber auch nur in einer invarianten $(r - 1)$-gliedrigen Untergruppe der $G_r$. Diese invariante $(r - 1)$-gliedrige Untergruppe bildet einen Gränzfall der $\infty^1$ mit $G_{r-1}$ gleichberechtigten Untergruppen.

Wir sehen hieraus, dass im Falle $q = 2$ die Zusammensetzung unsrer $G_r$ durch Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-17}{}
\begin{equation}\tag{17}
\left\{\begin{gathered}
\begin{aligned}
(X_k Y_1) &= \sum_{1}^{r-2}{}^{s} a_{ks} X_s f \\
(X_k Y_2) &= \sum_{1}^{r-2}{}^{s} b_{ks} X_s f \\
(X_k X_j) &= \sum_{1}^{r-2}{}^{s} c_{kjs} X_s f \\
(Y_1 Y_2) &= \omega Y_2 f + \sum_{1}^{r-2}{}^{s} c_s X_s f
\end{aligned} \\
\range{k, j = 1 \ldots r - 2}
\end{gathered}\right.
\end{equation}
dargestellt wird, wo $\omega$ von Null verschieden ist und daher $= 1$ gemacht werden kann. Die $\infty^1$ mit $G_{r-1}$ gleichberechtigten Untergruppen der $G_r$ haben die Form: $X_1 f \allowbreak{}\ldots X_{r-2} f$, $Y_1 f + \lambda Y_2 f$, unter $\lambda$ einen Parameter verstanden; die $(r - 2)$-gliedrige invariante Untergruppe der $G_r$ wird von $X_1 f \allowbreak{}\ldots X_{r-2} f$ und die $(r - 1)$-gliedrige invariante von: $X_1 f \allowbreak{}\ldots X_{r-2} f$, $Y_2 f$ erzeugt.

Ist andrerseits $q = 3$, so werden die $\infty^1$ Lagen von $\mathsf{E}_{r-2}$ bei der adjungirten Gruppe durch eine dreigliedrige Gruppe transformirt, die mit der allgemeinen projectiven Gruppe auf der Geraden gleichzusammengesetzt und mit der $G_r$ isomorph ist. Die Zusammensetzung der $G_r$ lautet daher, wie man leicht sieht, folgendermassen:
\Folio{688}{Kapitel 28}{lie-III-later}{\PrintNumber{688}{688}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-18}{}
\begin{equation}\tag{18}
\left\{\begin{gathered}
\begin{aligned}
(X_k Y_\mu) &= \sum_{1}^{r-3}{}^{s} a_{k\mu s} X_s f \\
(X_k X_j) &= \sum_{1}^{r-3}{}^{s} b_{kjs} X_s f \\
(Y_1 Y_2) &= Y_1 f + \sum_{1}^{r-3}{}^{s} a_s X_s f \\
(Y_1 Y_3) &= 2 Y_2 f + \sum_{1}^{r-3}{}^{s} b_s X_s f \\
(Y_2 Y_3) &= Y_3 f + \sum_{1}^{r}{}^{s} c_s X_s f
\end{aligned} \\
\range{k, j = 1 \ldots r - 3;\; \mu = 1, 2, 3}.
\end{gathered}\right.
\end{equation}

Alles das fassen wir jetzt zusammen in dem

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{58}\EDNote{fn121}{688}{*)}{Lie, Math. Ann. Bd. 25, S. 133, Satz~18.} \gesperrt{\textit{Enthält eine $r$-gliedrige Gruppe $G_r$ eine $(r - 1)$-gliedrige nicht invariante Untergruppe $G_{r-1}$, so enthält sie $\infty^1$ mit $G_{r-1}$ gleichberechtigte Untergruppen, die bei der adjungirten Gruppe der $G_r$ entweder durch eine zweigliedrige oder durch eine dreigliedrige mit $G_r$ isomorphe Gruppe unter einander vertauscht werden. Tritt der erste von diesen beiden Fällen ein, so enthält $G_{r-1}$ eine $(r - 2)$-gliedrige invariante Untergruppe $G_{r-2}$, die zugleich in $G_r$ invariant ist und die überdies in einer $(r - 1)$-gliedrigen invarianten Untergruppe der $G_r$ steckt; die Zusammensetzung der $G_r$ wird in diesem Falle durch Gleichungen von der Form (17) dargestellt, wo $\omega = 1$ gesetzt werden kann. Tritt der zweite Fall ein, so enthält $G_{r-1}$ eine $(r - 3)$-gliedrige invariante Untergruppe $G_{r-3}$, die zugleich in $G_r$ invariant ist; die Zusammensetzung der $G_r$ wird dann durch Gleichungen von der Form (18) dargestellt.}}

Wir wenden uns jetzt zur Untersuchung der $r$-gliedrigen Gruppen, deren grösste Untergruppen weniger als $r - 1$ Parameter enthalten. Bei der Behandlung dieser Gruppen werden wir uns auf das folgende allgemeine Theorem stützen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{59} \gesperrt{\textit{Enthält eine $r$-gliedrige Gruppe $G_r$ eine $(r - m)$-gliedrige Untergruppe $G_{r-m}$, jedoch keine Untergruppe mit}}
\Folio{689}{Kapitel 28}{lie-III-later}{\PrintNumber{689}{689}}\gesperrt{\textit{mehr als $r - m$ Parametern und ist $m > 1$, so giebt es in $G_r$ gerade $\infty^m$ verschiedene $(r - m)$-gliedrige Untergruppen, die innerhalb $G_r$ mit $G_{r-m}$ gleichberechtigt sind und die bei der adjungirten Gruppe der $G_r$ durch eine mit $G_r$ isomorphe Gruppe $\gamma$ unter einander vertauscht werden. Ist diese Gruppe $\gamma$ $q$-gliedrig, so ist $q > m$ und es giebt in $G_r$ eine $(r - q)$-gliedrige invariante Untergruppe, die in $G_{r-m}$ und in allen damit gleichberechtigten Untergruppen von $G_r$ enthalten ist. Ausserdem ist noch zu bemerken, dass $\gamma$ zwar $(q - m)$-gliedrige Untergruppen enthält, aber keine mit mehr als $q - m$ Parametern, woraus insbesondre folgt, dass $\gamma$ die $\infty^m$ mit $G_{r-m}$ gleichberechtigten Untergruppen von $G_r$ primitiv transformirt.}}

Den Beweis dieses Theorems führen wir so:

$G_{r-m}$ steckt unter den gemachten Voraussetzungen in keiner grösseren Untergruppe von $G_r$, es kann daher auch in keiner grösseren Untergruppe von $G_r$ invariant sein. Ebensowenig ist $G_{r-m}$ in $G_r$ selbst invariant, denn dann erzeugte augenscheinlich jede in $G_{r-m}$ nicht enthaltene infinitesimale Transformation von $G_r$ zusammen mit den infinitesimalen Transformationen von $G_{r-m}$ eine $(r - m + 1)$-gliedrige Untergruppe von $G_r$.

Ist nun $\mathsf{E}_{r-m-1}$ die ebene $(r - m - 1)$-fach ausgedehnte Mannigfaltigkeit, durch die $G_{r-m}$ in dem $R_{r-1}$ der $\infty^{r-1}$ infinitesimalen Transformationen von $G_r$ abgebildet wird, so bleibt $\mathsf{E}_{r-m-1}$ wegen der Beschaffenheit von $G_{r-m}$ nur bei den infinitesimalen Transformationen der adjungirten Gruppe von $G_r$ invariant, die den Punkten von $\mathsf{E}_{r-m-1}$ entsprechen. Hieraus folgt, dass die adjungirte Gruppe von $G_r$ gerade $m$ unabhängige infinitesimale Transformationen enthält, die $\mathsf{E}_{r-m-1}$ nicht invariant lassen und aus denen keine infinitesimale Transformation linear ableitbar ist, die $\mathsf{E}_{r-m-1}$ invariant lässt. Demnach (s. Abschn. I, S. 482, Satz~10) nimmt $\mathsf{E}_{r-m-1}$ bei der adjungirten Gruppe der $G_r$ gerade $\infty^m$ verschiedene Lagen an; das aber heisst nichts andres, als dass es in $G_r$ gerade $\infty^m$ verschiedene $(r - m)$-gliedrige Untergruppen giebt, die innerhalb $G_r$ mit $G_{r-m}$ gleichberechtigt sind.

Die $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$, oder, was auf dasselbe hinauskommt, die $\infty^m$ mit $G_{r-m}$ gleichberechtigten Untergruppen von $G_r$ werden bei der adjungirten Gruppe von $G_r$ durch eine mit $G_r$ isomorphe Gruppe $\gamma$ transformirt, deren Gliederzahl den Werth $q$ haben mag. Dann giebt es nothwendig in $G_r$ eine $(r - q)$-gliedrige invariante Untergruppe $G_{r-q}$, deren sämmtlichen Transformationen die identische Transformation entspricht, sobald man $G_r$ und $\gamma$ isomorph auf \Folio{690}{Kapitel 28}{lie-III-later}{\PrintNumber{690}{690}}einander bezieht (s. Abschn. I, S. 300 ff.). Ist daher $\mathsf{E}_{r-q-1}$ das Bild von $G_{r-q}$ im $R_{r-1}$, so lässt jede infinitesimale Transformation der adjungirten Gruppe, die im $R_{r-1}$ durch einen Punkt von $\mathsf{E}_{r-q-1}$ abgebildet wird, jede einzelne der $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ invariant. Hieraus aber folgt wegen der oben angegebenen Eigenschaften von $\mathsf{E}_{r-m-1}$, dass $\mathsf{E}_{r-q-1}$ auf $\mathsf{E}_{r-m-1}$ liegt, dass also die invariante Untergruppe $G_{r-q}$ der $G_r$ in $G_{r-m}$ und natürlich auch in jeder mit $G_{r-m}$ gleichberechtigten Untergruppe von $G_r$ enthalten ist. Da überdies $G_{r-m}$ keine invariante Untergruppe von $G_r$ ist, so muss $r - q < r - m$ sein, also: $q > m$.

Dass $\gamma$ $(q - m)$-gliedrige Untergruppen enthält, liegt auf der Hand, denn $\mathsf{E}_{r-m-1}$ bleibt bei der $(r - m)$-gliedrigen Untergruppe $G_{r-m}$ von $G_r$ invariant und der Untergruppe $G_{r-m}$ entspricht innerhalb $\gamma$ eine $(q - m)$-gliedrige mit $G_{r-m}$ isomorphe Gruppe, weil ja $G_{r-m}$ die invariante $(r - q)$-gliedrige Untergruppe $G_{r-q}$ enthält, die der identischen Transformation entspricht, wenn man $G_r$ und $\gamma$ isomorph auf einander bezieht (a. a. O. S.~302 f.). Aus den Entwicklungen a. a. O. ergiebt sich ferner, dass $\gamma$ keine Untergruppe mit mehr als $q - m$ Parametern enthalten kann, denn träte eine solche Untergruppe auf, so könnte man sofort eine Untergruppe von $G_r$ angeben, die mehr als $r - m$ Parameter enthielte, das aber wäre gegen die Voraussetzung. Endlich ist nunmehr auch klar, dass $\gamma$ die $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ primitiv unter einander vertauscht, denn transformirte es die Schaar dieser $\infty^m$ Lagen imprimitiv, so enthielte es sicher eine Untergruppe mit mehr als $q - m$ Parametern.

Damit ist das \mbox{\hyperlink{lie-tg-III-de-Thm-59}{Theorem~59}} vollständig bewiesen.

Will man die Zusammensetzungen aller $r$-gliedrigen Gruppen $G_r$ bestimmen, die eine $(r - m)$-gliedrige Untergruppe $G_{r-m}$, nicht aber eine Untergruppe mit $r - m + 1$ oder noch mehr Parametern enthalten $(m > 1)$, so ist es nöthig oder doch wenigstens vortheilhaft, in $m$ Veränderlichen alle endlichen continuirlichen primitiven Gruppen von Punkttransformationen zu kennen, deren grösste Untergruppen gerade $m$ Parameter weniger enthalten als die Gruppen selbst. Nach \mbox{\hyperlink{lie-tg-III-de-Thm-59}{Theorem~59}} ist ja die dort definirte Gruppe $\gamma$ immer eine primitive Gruppe des $m$-fach ausgedehnten Raumes, die die eben geschilderte Beschaffenheit hat.

Für die beiden Fälle $m = 2$ und $m = 3$ sind wir nun in der Lage, alle primitiven Gruppen von der geschilderten Beschaffenheit zu kennen. In der Ebene giebt es nur eine $r$-gliedrige primitive Gruppe, die keine $(r - 1)$-gliedrige Untergruppe enthält, nämlich die
\Folio{691}{Kapitel 28}{lie-III-later}{\PrintNumber{691}{691}}achtgliedrige allgemeine projective Gruppe, während die sechsgliedrige allgemeine lineare Gruppe gewisse fünfgliedrige Untergruppen enthält und die fünfgliedrige specielle lineare Gruppe gewisse viergliedrige (s. \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}}, Theor. 5 u. \mbox{\hyperlink{lie-tg-III-de-Kap-5}{Kap.~5}}). Andrerseits giebt es im gewöhnlichen dreifach ausgedehnten Raume nur drei $r$-gliedrige primitive Gruppen, die keine Untergruppen mit mehr als $r - 3$ Parametern enthalten, nämlich die fünfzehngliedrige allgemeine projective Gruppe, die zehngliedrige conforme Gruppe und endlich die mit der letztern gleichzusammengesetzte projective Gruppe eines nicht ausgearteten linearen Complexes (s. \mbox{\hyperlink{lie-tg-III-de-S-139}{S.~139}}, Theor. 9, Abschn. I, S. 569 u. Abschn. II, S. 455). Demnach erhalten wir aus \mbox{\hyperlink{lie-tg-III-de-Thm-59}{Theorem~59}} ohne Weiteres noch die beiden nachstehenden Theoreme\EDNote{fn122}{691}{*)}{\gesperrt{Lie}, Math. Ann. Bd. 25, S. 134, Theor. VI u. VII.}:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{60} \gesperrt{\textit{Enthält eine $r$-gliedrige Gruppe $G_r$ eine $(r - 2)$-gliedrige Untergruppe $G_{r-2}$, nicht aber eine $(r - 1)$-gliedrige Untergruppe, so ist $r \geqq 8$ und es giebt in der $G_{r-2}$ eine $(r - 8)$-gliedrige Untergruppe, die in der $G_r$ invariant ist. Die Zusammensetzung der $G_r$ wird durch Relationen von der Form:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
\begin{aligned}
(Y_\mu Y_\nu) &= \sum_{1}^{r-8}{}^{\tau} a_{\mu\nu\tau} X_\tau f + \sum_{1}^{8}{}^{s} c_{\mu\nu s} Y_s f \\
(Y_\mu X_k) &= \sum_{1}^{r-8}{}^{\tau} b_{\mu k\tau} X_\tau f \\
(X_k X_j) &= \sum_{1}^{r-8}{}^{\tau} h_{kj\tau} X_\tau f
\end{aligned} \\
\range{\mu, \nu = 1 \ldots 8;\; k, j = 1 \ldots r - 8}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{bestimmt, und zwar sind hier die $c_{\mu\nu s}$ so beschaffen, dass die Gleichungen:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-20}{}
\begin{equation}\tag{20}
(\mathfrak{Y}_\mu \mathfrak{Y}_\nu) = \sum_{1}^{8}{}^{s} c_{\mu\nu\tau} \mathfrak{Y}_\tau f \range{\mu, \nu = 1 \ldots 8}
\end{equation}
\gesperrt{\textit{die Zusammensetzung der achtgliedrigen allgemeinen projectiven Gruppe der Ebene darstellen.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{61} \gesperrt{\textit{Enthält eine $r$-gliedrige Gruppe $G_r$ eine $(r - 3)$-gliedrige Untergruppe $G_{r-3}$, nicht aber eine Untergruppe mit mehr als $r - 3$ Parametern, so ist $r$ mindestens gleich $10$. Es können aber zwei Fälle eintreten. Entweder nämlich enthält die $G_{r-3}$ eine $(r - 10)$-gliedrige Untergruppe, die in der $G_r$}}
\Folio{692}{Kapitel 28}{lie-III-later}{\PrintNumber{692}{692}}\gesperrt{\textit{invariant ist, oder sie enthält eine $(r - 15)$-gliedrige Untergruppe, die in der $G_r$ invariant ist. Der zweite Fall kann nur eintreten, wenn $r \geqq 15$ ist. In beiden Fällen wird die Zusammensetzung der $G_r$ durch Relationen von der Form:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-21}{}
\begin{equation}\tag{21}
\left\{\begin{gathered}
\begin{aligned}
(Y_\mu Y_\nu) &= \sum_{1}^{r-n}{}^{\tau} a_{\mu\nu\tau} X_\tau f + \sum_{1}^{n}{}^{s} c_{\mu\nu s} Y_s f \\
(Y_\mu X_k) &= \sum_{1}^{r-n}{}^{\tau} b_{\mu k\tau} X_\tau f \\
(X_k X_j) &= \sum_{1}^{r-n}{}^{\tau} h_{kj\tau} X_\tau f
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; k, j = 1 \ldots r - n}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{bestimmt und zwar ist im ersten Falle $n = 10$ und die Gleichungen:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-22}{}
\begin{equation}\tag{22}
(\mathfrak{Y}_\mu \mathfrak{Y}_\nu) = \sum_{1}^{n}{}^{s} c_{\mu\nu s} \mathfrak{Y}_s f \range{\mu, \nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{stellen die Zusammensetzung der zehngliedrigen projectiven Gruppe eines nicht ausgearteten linearen Complexes im gewöhnlichen Raume dar, im zweiten Falle aber ist $n = 15$ und die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-22}{(22)} stellen die Zusammensetzung der fünfzehngliedrigen allgemeinen projectiven Gruppe des gewöhnlichen Raumes dar.}}

Wir wollen hier noch einen Satz einschalten, der zwar mit den Sätzen dieses Paragraphen in keinem directen Zusammenhange steht, der aber doch insofern etwas mit ihnen gemein hat, als er von einer invarianten Untergruppe einer $r$-gliedrigen Gruppe handelt. Der Satz lautet\EDNote{fn123}{692}{*)}{\gesperrt{Lie} hat ihn zuerst veröffentlicht in Bd. X seines norw. Archivs auf S. 86 ff. Die hier benutzte Beweismethode hat \gesperrt{Lie} in dem Jahrbuche über die Fortschr. d. Math. angegeben (1884, S.~325).}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{12} \textit{Ist: $X_1 f \ldots X_r f$ eine $r$-gliedrige Gruppe von der Zusammensetzung:}
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
\textit{und verschwinden die $r$ Ausdrücke:}
\Folio{693}{Kapitel 28}{lie-III-later}{\PrintNumber{693}{693}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-23}{}
\begin{equation}\tag{23}
\sum_{1}^{r}{}^{s} c_{kss} \range{k = 1 \ldots r}
\end{equation}
\textit{nicht sämmtlich, so erzeugen die $\infty^{r-2}$ infinitesimalen Transformationen: $\Sigma e_k X_k f$, die der Bedingung:}
\hypertarget{lie-tg-III-de-Kap-28-Eq-24}{}
\begin{equation}\tag{24}
\sum_{1}^{r}{}^{k} e_k \sum_{1}^{r}{}^{s} c_{kss} = 0
\end{equation}
\textit{genügen, eine $(r - 1)$-gliedrige invariante Untergruppe der Gruppe: $X_1 f \ldots X_r f$.}

Um diesen Satz zu beweisen, betrachten wir die adjungirte Gruppe:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
der Gruppe: $X_1 f \ldots X_r f$. Die infinitesimalen Transformationen dieser adjungirten Gruppe sind linear und homogen; diejenigen unter ihnen, die der speciellen linearen homogenen Gruppe des Raumes $e_1 \ldots e_r$ angehören, erzeugen daher eine invariante Untergruppe der adjungirten Gruppe (s. Abschn. I, S. 574 f.). Nun aber werden die infinitesimalen Transformationen: $\Sigma u_k E_k f$ der adjungirten Gruppe, die der speciellen linearen homogenen Gruppe angehören, augenscheinlich durch die Gleichung:
\[
\sum_{1}^{r}{}^{s} \sum_{1}^{r}{}^{k} c_{sks} u_k = 0
\]
bestimmt. Da andrerseits diese infinitesimalen Transformationen eine invariante Untergruppe der Adjungirten erzeugen, so ist klar, dass die Gleichung:
\[
\sum_{1}^{r}{}^{s} \sum_{1}^{r}{}^{k} c_{sks} e_k = 0,
\]
die nur eine andre Form der Gleichung \hyperlink{lie-tg-III-de-Kap-28-Eq-24}{(24)} ist, bei der adjungirten Gruppe invariant bleibt. Hieraus endlich geht hervor, dass die Gleichung \hyperlink{lie-tg-III-de-Kap-28-Eq-24}{(24)} eine $(r - 1)$-gliedrige invariante Untergruppe der Gruppe: $X_1 f \;.\;.\; X_r f$
darstellt, es müsste denn sein, dass sie sich auf $0 = 0$ reducirte, was offenbar nur eintritt, wenn die $r$ Ausdrücke (23) sämmtlich verschwinden.

Wir wollen noch erwähnen, dass für eine $r$-gliedrige Gruppe, die keine $(r - 1)$-gliedrige invariante Untergruppe enthält, die $r$ Ausdrücke (23) natürlich alle verschwinden müssen. Hieraus folgt zugleich, \textit{dass eine $r$-gliedrige Gruppe nur dann ihre eigne Derivirte sein kann, wenn die Ausdrücke (23) alle gleich Null sind.}

\par\Needspace{5\baselineskip}
\Folio{694}{Kapitel 28}{lie-III-later}{\PrintNumber{694}{694}}
\LiePar{lie-tg-III-de}{134}

Im vorigen Paragraphen haben wir den Fall betrachtet, dass eine $r$-gliedrige Gruppe vorliegt, deren grösste Untergruppen $(r - m)$-gliedrig sind, und haben gezeigt, dass dann jede solche $(r - m)$-gliedrige Untergruppe eine kleinere Untergruppe enthält, die in der ganzen $r$-gliedrigen Gruppe invariant ist. Wir wollen jetzt die etwas allgemeinere Annahme machen, dass unsre $r$-gliedrige Gruppe eine solche $(r - m)$-gliedrige Untergruppe enthält, die in keiner grösseren Untergruppe der $r$-gliedrigen steckt. Wir werden zeigen, dass dann unter gewissen später anzugebenden Voraussetzungen die betreffende $(r - m)$-gliedrige Untergruppe wieder eine invariante Untergruppe enthält; es bleibt dagegen unentschieden, unter welchen Bedingungen die invariante Untergruppe der $(r - m)$-gliedrigen zugleich auch in der $r$-gliedrigen invariant ist.

Wir behandeln wieder den Fall $m = 1$ zuerst und zwar deshalb, weil er mit ganz elementaren Hülfsmitteln erledigt werden kann. Im Falle $m = 1$ kommen wir nämlich mit der Bildung Jacobischer Identitäten aus, während wir für $m > 1$ einen andern Weg einschlagen müssen.

Für $m = 1$ lautet der zu beweisende Satz wie folgt:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{13} \textit{Enthält eine $r$-gliedrige Gruppe $G_r$ eine nicht invariante $(r - 1)$-gliedrige Untergruppe $G_{r-1}$, so enthält $G_{r-1}$ stets eine invariante $(r - 2)$-gliedrige Untergruppe. Dasselbe gilt von jeder $(r - 1)$-gliedrigen Untergruppe der $G_r$, die innerhalb $G_r$ mit $G_{r-1}$ gleichberechtigt ist.}

In der That, es seien $X_1 f \allowbreak{}\ldots X_{r-1} f$, $Y f$ unabhängige infinitesimale Transformationen der $G_r$ und $X_1 f \allowbreak{}\ldots X_{r-1} f$ sei die nicht invariante $G_{r-1}$. Dann bestehen Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-25}{}
\begin{equation}\tag{25}
(X_i X_k) = \sum_{1}^{r-1}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r - 1}
\end{equation}
und ausserdem sind die $r - 1$ Ausdrücke $(X_i Y)$ nicht alle von $Y f$ frei, wir können uns daher $X_1 f \allowbreak{}\ldots X_{r-1} f$ immer so gewählt denken, dass $(X_1 Y) \ldots (X_{r-2} Y)$ von $Y f$ frei sind:
\hypertarget{lie-tg-III-de-Kap-28-Eq-25p}{}
\begin{equation}\tag{25$'$}
(X_\mu Y) = \sum_{1}^{r-1}{}^{s} a_{\mu s} X_s f \range{\mu = 1 \ldots r - 2},
\end{equation}
während $(X_{r-1} Y)$ das $Y f$ enthält:
\hypertarget{lie-tg-III-de-Kap-28-Eq-25pp}{}
\begin{equation}\tag{25$''$}
(X_{r-1} Y) = Y f + \sum_{1}^{r-1}{}^{s} b_s X_s f.
\end{equation}
\Folio{695}{Kapitel 28}{lie-III-later}{\PrintNumber{695}{695}}Dass hier der Factor von $Y f$ auf der rechten Seite gleich $1$ gesetzt werden darf, wie wir es gethan haben, liegt auf der Hand, denn man kann ja $X_{r-1} f$ mit jedem beliebigen endlichen Factor multipliciren.

Wir bilden jetzt die Identität zwischen $X_\mu f$, $X_\nu f$ und $Y f$ für $\mu,\allowbreak{} \nu = 1 \allowbreak{}\ldots r - 2$:
\[
\bigl((X_\mu X_\nu) Y\bigr) + \bigl((X_\nu Y) X_\mu\bigr) + \bigl((Y X_\mu) X_\nu\bigr) \equiv 0,
\]
berücksichtigen aber nur das Glied mit $Y f$ und finden so:
\[
c_{\mu,\,\nu,\,r-1} = 0 \range{\mu, \nu = 1 \ldots r - 2}.
\]
Demnach erzeugen $X_1 f \allowbreak{}\ldots X_{r-2} f$ eine $(r - 2)$-gliedrige Gruppe. Um nun noch zu beweisen, dass diese $(r - 2)$-gliedrige Gruppe in der $G_{r-1}$: $X_1 f \allowbreak{}\ldots X_{r-2} f$, $X_{r-1} f$ invariant ist, bilden wir für $\mu = 1 \ldots r - 2$ die Identität:
\[
\bigl((X_\mu X_{r-1}) Y\bigr) + \bigl((X_{r-1} Y) X_\mu\bigr) + \bigl((Y X_\mu) X_{r-1}\bigr) \equiv 0.
\]
Hier liefert der Faktor von $Y f$ sofort: $c_{\mu,\,r-1,\,r-1} = 0$, für $\mu = 1 \ldots r - 2$, also ist die Gruppe: $X_1 f \allowbreak{}\ldots X_{r-2} f$ wirklich in der $G_{r-1}$ invariant. Daraus aber folgt, dass auch jede innerhalb $G_r$ mit $G_{r-1}$ gleichberechtigte Untergruppe eine $(r - 2)$-gliedrige invariante Untergruppe enthält; unser Satz ist also bewiesen.

Wir betrachten jetzt den allgemeinen Fall. Es sei $G_r$ eine $r$-gliedrige Gruppe mit einer $(r - m)$-gliedrigen Untergruppe $G_{r-m}$, die in keiner grösseren Untergruppe von $G_r$ steckt. Um den Fall $m = 1$ mitzunehmen, müssen wir noch die Forderung hinzufügen, dass für $m = 1$ die $G_{r-m}$ nicht in der $G_r$ invariant sei. Für $m > 1$ ist das überflüssig, denn es ergiebt sich da genau so wie auf \mbox{\hyperlink{lie-tg-III-de-S-689}{S.~689}}, dass $G_{r-m}$ weder in einer grösseren Untergruppe von $G_r$ noch in $G_r$ selbst invariant sein kann.

Da die $G_{r-m}$ in keiner grösseren Untergruppe der $G_r$ und auch nicht in $G_r$ selbst invariant ist, so nimmt die $(r - m - 1)$-fach ausgedehnte Mannigfaltigkeit $\mathsf{E}_{r-m-1}$, durch die $G_{r-m}$ in dem $R_{r-1}$ der $\infty^{r-1}$ infinitesimalen Transformationen von $G_r$ abgebildet wird, bei der adjungirten Gruppe von $G_r$ gerade $\infty^m$ verschiedene Lagen an (vgl. \mbox{\hyperlink{lie-tg-III-de-S-689}{S.~689}}), es giebt also innerhalb der $G_r$ gerade $\infty^m$ verschiedene mit $G_{r-m}$ gleichberechtigte Untergruppen. Dabei sind aber zwei verschiedene Fälle denkbar. Entweder erfüllen die $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ den ganzen $R_{r-1}$, so dass durch jeden Punkt von allgemeiner Lage in dem $R_{r-1}$ eine discrete Anzahl von den $\infty^m$ Lagen vom $\mathsf{E}_{r-m-1}$
hindurchgeht, oder sie erfüllen den $R_{r-1}$ nicht, sie liegen also sämmtlich auf einer Mannigfaltigkeit von höchstens $r - 2$ Dimensionen.
\Folio{696}{Kapitel 28}{lie-III-later}{\PrintNumber{696}{696}}Allerdings ist zu bemerken, dass hier für $m = 1$ der zweite Fall überhaupt nicht eintreten kann.

Ist zunächst $m = 1$, so schneiden sich je zwei unendlich benachbarte unter den $\infty^1$ Lagen von $\mathsf{E}_{r-2}$ in einer ebenen $(r - 3)$-fach ausgedehnten Mannigfaltigkeit; die $\infty^1$ Lagen von $\mathsf{E}_{r-2}$ besitzen daher ein Umhüllungsgebilde, das von jeder der $\infty^1$ Lagen von $\mathsf{E}_{r-2}$ in einer ebenen $(r - 3)$-fach ausgedehnten Mannigfaltigkeit berührt wird. Da der Inbegriff der $\infty^1$ Lagen von $\mathsf{E}_{r-2}$ bei der adjungirten Gruppe der $G_r$ invariant bleibt, so muss auch dieses Umhüllungsgebilde bei der adjungirten Gruppe invariant bleiben. Betrachten wir nun insbesondere die Untergruppe der Adjungirten, die durch $\mathsf{E}_{r-2}$ abgebildet wird. Diese Untergruppe lässt $\mathsf{E}_{r-2}$ und zugleich das vorhin besprochene Umhüllungsgebilde in Ruhe, folglich lässt sie auch die ebene $(r - 3)$-fach ausgedehnte Mannigfaltigkeit $\mathsf{E}_{r-3}$ in Ruhe, längs der $\mathsf{E}_{r-2}$ das Umhüllungsgebilde berührt. Hieraus aber ergiebt sich sofort, dass $\mathsf{E}_{r-3}$ eine $(r - 2)$-gliedrige invariante Untergruppe von $G_{r-1}$ darstellt. Ebenso giebt es natürlich in jeder der $\infty^1$ Untergruppen von $G_r$, die innerhalb $G_r$ mit $G_{r-1}$ gleichberechtigt sind, eine $(r - 2)$-gliedrige invariante Untergruppe.

Damit sind wir wieder zu dem \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-13}{Satze~13}}, \mbox{\hyperlink{lie-tg-III-de-S-694}{S.~694}} gelangt, wir haben aber jetzt diesen Satz in einer neuen Weise abgeleitet, in einer Weise, die auch für $m > 1$ anwendbar ist.

In der That, gelingt es uns auch für $m > 1$ nachzuweisen, dass die $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ ein Umhüllungsgebilde besitzen, so können wir dieselben Ueberlegungen anstellen wie für $m = 1$. Dieses Umhüllungsgebilde bleibt nämlich bei der adjungirten Gruppe invariant und hat mit jeder der $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ eine krumme oder ebene Mannigfaltigkeit gemein, die mindestens aus einem Punkte besteht und andrerseits höchstens $(r - m - 2)$-fach ausgedehnt ist. Ist diese Mannigfaltigkeit eben, so ergiebt sich wie vorhin, dass jede der $\infty^m$ Untergruppen von $G_r$, die innerhalb $G_r$ mit $G_{r-m}$ gleichberechtigt sind, eine invariante Untergruppe enthält, die höchstens $(r - m - 1)$-gliedrig ist, die aber andrerseits auch nicht blos aus der identischen Transformation besteht.

Es fragt sich jetzt nur noch, unter welchen Bedingungen die $\infty^m$ Lagen unsrer $\mathsf{E}_{r-m-1}$ ein derartiges Umhüllungsgebilde besitzen. Wir werden nachher zeigen, dass sie wenigstens immer dann eines besitzen, wenn der erste der beiden oben unterschiedenen Fälle eintritt, wenn also die $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ den ganzen $R_{r-1}$ erfüllen. Wir wollen daher jetzt gleich das Theorem aussprechen, das sich hieraus durch Verbindung mit den obigen Betrachtungen ergiebt:

\par\Needspace{4\baselineskip}
\Folio{697}{Kapitel 28}{lie-III-later}{\PrintNumber{697}{697}}
\LieTheorem{lie-tg-III-de}{62}\EDNote{fn124}{697}{*)}{Für $m = 1$ geht dieses Theorem in den \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-13}{Satz~13}} auf \mbox{\hyperlink{lie-tg-III-de-S-694}{S.~694}} über, nur stellt es die Existenz einer invarianten Untergruppe der $G_{r-1}$ nicht so unbedingt fest wie jener Satz. Dass wir in das Theorem nicht die Voraussetzung mit aufgenommen haben, die $G_{r-m}$ solle für $m = 1$ nicht in der $G_r$ invariant sein, hat darin seinen Grund, dass diese Voraussetzung durch die später in dem Theoreme gemachten Voraussetzungen vollständig ersetzt wird.} \gesperrt{\textit{Enthält eine $r$-gliedrige Gruppe $G_r$ eine $(r - m)$-gliedrige Untergruppe $G_{r-m}$, die in keiner grösseren Untergruppe der $G_r$ steckt und ist diese Untergruppe ausserdem so beschaffen, dass jede infinitesimale Transformation von allgemeiner Lage der $G_r$ mindestens einer $(r - m)$-gliedrigen Untergruppe von $G_r$ angehört, die innerhalb der $G_r$ mit $G_{r-m}$ gleichberechtigt ist, so enthält $G_r$ eine Schaar von infinitesimalen Transformationen, die bei der adjungirten Gruppe der $G_r$ invariant bleibt und die mit $G_{r-m}$ mindestens eine und höchstens $\infty^{r-m-2}$ infinitesimale Transformationen gemein hat. Bilden die infinitesimalen Transformationen, die $G_{r-m}$ mit dieser Schaar gemein hat, eine ebene Mannigfaltigkeit, so erzeugen sie eine invariante Untergruppe von $G_{r-m}$. Entsprechendes gilt von jeder innerhalb $G_r$ mit $G_{r-m}$ gleichberechtigten Untergruppe.}}

Wir müssen jetzt noch zeigen, dass die $\infty^m$ Lagen von $\mathsf{E}_{r-m-1}$ unter der oben gemachten Voraussetzung wirklich immer ein Umhüllungsgebilde besitzen. Wir thun das, indem wir den folgenden allgemeinen Satz beweisen, der an und für sich von grossem Interesse ist und der in dieser Allgemeinheit neu sein dürfte\EDNote{fn125}{697}{**)}{Dieser Satz ist eine Verallgemeinerung des längst bekannten Satzes, dass im gewöhnlichen dreifach ausgedehnten Raume jede Schar von $\infty^2$ Geraden, die den ganzen Raum erfüllt, eine Brennfigur besitzt, also entweder eine Brennfläche oder eine Brenncurve oder einen Brennpunkt.}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{14} \textit{Hat man in einem $(n + 1)$-fach ausgedehnten Raume $R_{n+1}$ eine Schaar von $\infty^{m+1}$ $(n - m)$-fach ausgedehnten ebenen Mannigfaltigkeiten und ist diese Schaar so beschaffen, dass sie den ganzen Raum erfüllt, dass also durch jeden Punkt von allgemeiner Lage eine discrete Anzahl von Mannigfaltigkeiten hindurchgeht, so besitzt diese Schaar immer ein Umhüllungsgebilde, das mit jeder Mannigfaltigkeit $M$ der Schaar eine krumme oder ebene Mannigfaltigkeit $M'$ gemein hat und das jedesmal von $M$ längs der Mannigfaltigkeit $M'$ in einem gewissen Sinne berührt wird.}

Um diesen Satz zu beweisen, wählen wir $z, x_1 \ldots x_n$ zu rechtwinkligen Coordinaten der Punkte des $R_{n+1}$ und zwar, was immer
\Folio{698}{Kapitel 28}{lie-III-later}{\PrintNumber{698}{698}}möglich ist, derart, dass nicht alle Mannigfaltigkeiten unsrer Schaar der $z$-Axe parallel sind. So wird die Schaar durch Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\begin{aligned}
z &= \sum_{1}^{n-m}{}^{k} a_{m+k} x_{m+k} + c, \\
x_\mu &= \sum_{1}^{n-m}{}^{k} b_{\mu k} x_{m+k} + a_\mu
\end{aligned} \\
\range{\mu = 1 \ldots m}
\end{gathered}\right.
\end{equation}
dargestellt, wo die $a$ und $b$ gewisse Functionen von $m + 1$ Parametern $u_1 \ldots u_{m+1}$ sind und für allgemeine Werthe dieser Parameter endlich bleiben.

Unser Verfahren besteht nun darin, dass wir die Schaar der $(n - m)$-fach ausgedehnten Punktmannigfaltigkeiten (26) als eine Schaar von Elementmannigfaltigkeiten des $R_{n+1}$ auffassen und sie durch eine Berührungstransformation des $R_{n+1}$ in eine Schaar von Elementmannigfaltigkeiten überführen, die aus lauter $n$-fach ausgedehnten Punktmannigfaltigkeiten besteht.

Als Elementmannigfaltigkeit des $R_{n+1}$ aufgefasst wird die Punktmannigfaltigkeit (26) durch die $n + 1$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{gathered}
\begin{aligned}
z &= \sum_{1}^{n-m}{}^{k} a_{m+k} x_{m+k} + c \\
x_\mu &= \sum_{1}^{n-m}{}^{k} b_{\mu k} x_{m+k} + a_\mu \\
p_{m+j} &= a_{m+j} - \sum_{1}^{m}{}^{\nu} b_{\nu j} p_\nu
\end{aligned} \\
\range{\mu = 1 \ldots m;\; j = 1 \ldots n - m}
\end{gathered}\right.
\end{equation}
dargestellt (s. Abschn. II, S. 103 ff.). Führen wir auf diese Elementmannigfaltigkeit die Berührungstransformation:
\hypertarget{lie-tg-III-de-Kap-28-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{gathered}
z' = z - \sum_{1}^{m}{}^{\mu} x_\mu p_\mu \\
x'_\nu = - p_\nu, \quad p'_\nu = x_\nu \\
x'_{m+k} = x_{m+k}, \quad p'_{m+k} = p_{m+k} \\
\range{\nu = 1 \ldots m;\; k = 1 \ldots n - m}
\end{gathered}\right.
\end{equation}
aus (a. a. O. S.~115 f.), so erhalten wir eine Elementmannigfaltigkeit, die als Punktmannigfaltigkeit $n$-fach ausgedehnt ist und durch die Gleichung:
\Folio{699}{Kapitel 28}{lie-III-later}{\PrintNumber{699}{699}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-29}{}
\begin{equation}\tag{29}
z' = \sum_{1}^{m}{}^{\mu} \sum_{1}^{n-m}{}^{k} b_{\mu k} x'_\mu x'_{m+k} + \sum_{1}^{n}{}^{\tau} a_\tau x'_\tau + c
\end{equation}
dargestellt wird. Unsre Berührungstransformation (28) führt also die $\infty^{m+1}$ $(n - m)$-fach ausgedehnten ebenen Mannigfaltigkeiten (26) in $\infty^{m+1}$ $n$-fach ausgedehnte Mannigfaltigkeiten zweiten Grades über.

Von der Schaar (29) lässt sich nun nachweisen, dass sie im Allgemeinen eine im Endlichen liegende Umhüllungsmannigfaltigkeit besitzt. In der That, die Umhüllungsmannigfaltigkeit der Schaar (29) wird erhalten, wenn man $u_1 \ldots u_{m+1}$ aus \hyperlink{lie-tg-III-de-Kap-28-Eq-29}{(29)} mit Hülfe der Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
\sum_{1}^{m}{}^{\mu} \sum_{1}^{n-m}{}^{k} \frac{\partial b_{\mu k}}{\partial u_i} x'_\mu x'_{m+k} + \sum_{1}^{n}{}^{\tau} \frac{\partial a_\tau}{\partial u_i} x'_\tau + \frac{\partial c}{\partial u_i} = 0 \\
\range{i = 1 \ldots m + 1}
\end{gathered}\right.
\end{equation}
wegschafft. Soll daher eine im Endlichen liegende Umhüllungsmannigfaltigkeit vorhanden sein, so ist nothwendig und hinreichend, dass die $m + 1$ Mannigfaltigkeiten zweiten Grades (30) sich für allgemeine Werthe der $u$ in einer im Endlichen liegenden Mannigfaltigkeit schneiden. Das aber tritt dann und nur dann ein, wenn in dem ebenen Bündel von $\infty^m$ Mannigfaltigkeiten zweiten Grades, das durch die $m + 1$ Mannigfaltigkeiten (30) bestimmt wird, die unendlich ferne $n$-fach ausgedehnte Ebene des $R_{n+1}$ nicht doppeltzählend vorkommt, wenn also nicht alle $(m + 1)$-reihigen Determinanten der Matrix:
\hypertarget{lie-tg-III-de-Kap-28-Eq-31}{}
\begin{equation}\tag{31}
\left|\,\begin{gathered}
\begin{matrix}
\dfrac{\partial b_{\mu k}}{\partial u_1} & \cdots & \dfrac{\partial b_{\mu k}}{\partial u_{m+1}} \\[10pt]
\dfrac{\partial a_\tau}{\partial u_1} & \cdots & \dfrac{\partial a_\tau}{\partial u_{m+1}}
\end{matrix} \\[6pt]
{\scriptstyle (k = 1 \, \ldotp\;\ldotp \, n - m;\; \mu = 1 \ldots m;\; \tau = 1 \ldots n)}
\end{gathered}\,\right|
\end{equation}
identisch verschwinden.

Nehmen wir daher an, dass nicht alle $(m + 1)$-reihigen Determinanten dieser Matrix identisch verschwinden, so ist sicher, dass die $\infty^{m+1}$ Mannigfaltigkeiten (29) eine im Endlichen liegende Umhüllungsmannigfaltigkeit besitzen. Es ist zugleich klar, dass diese Umhüllungsmannigfaltigkeit nicht aus lauter Parallelen zur $z$-Axe besteht, dass sie also als Elementmannigfaltigkeit aufgefasst durch die Elementcoordinaten $z',\,\allowbreak{} x'_1 \allowbreak{}\ldots x'_n,\,\allowbreak{} p'_1 \allowbreak{}\ldots p'_n$ darstellbar ist. Führen wir endlich auf diese Umhüllungsmannigfaltigkeit die Berührungstransformation (28) rückwärts aus, so erhalten wir eine im Endlichen gelegene Mannigfaltigkeit, die von allen $\infty^{m+1}$ ebenen Mannigfaltigkeiten (26) umhüllt wird.

\Folio{700}{Kapitel 28}{lie-III-later}{\PrintNumber{700}{700}}
Jetzt bleibt noch der Fall übrig, dass alle $(m + 1)$-reihigen Determinanten der Matrix (31) identisch verschwinden. Tritt dieser Fall ein, so sind die $m + 1$ Parameter $u_1 \ldots u_{m+1}$ in den Coefficienten:
\[
a_\tau,\; b_{\mu k} \range{\tau = 1 \ldots n;\; \mu = 1 \ldots m;\; k = 1 \ldots n - m}
\]
augenscheinlich nicht wesentlich, die Schaar der $\infty^{m+1}$ ebenen Mannigfaltigkeiten (26) schneidet daher auf der unendlich fernen $n$-fach ausgedehnten Ebene des $R_{n+1}$ nicht eine Schaar von $\infty^{m+1}$, sondern höchstens eine Schaar von $\infty^m$ ebenen Mannigfaltigkeiten aus. Hieraus folgt, dass diese unendlich ferne Ebene der Schaar (26) gegenüber keine allgemeine Lage besitzt. Verlegt man daher durch eine geeignete projective Transformation die unendlich ferne $n$-fach ausgedehnte Ebene des $R_{n+1}$ ins Endliche, so kann man immer den hier betrachteten besonderen Fall auf den allgemeinen zurückführen, dass nicht alle $(m + 1)$-reihigen Determinanten der Matrix (31) identisch verschwinden.

Die $\infty^{m+1}$ ebenen Mannigfaltigkeiten (26) besitzen also immer ein Umhüllungsgebilde. Jede Mannigfaltigkeit $M$ der Schaar (26) hat mit diesem Umhüllungsgebilde eine krumme oder ebene Mannigfaltigkeit $M'$ gemein. Fasst man nun $M$ und das Umhüllungsgebilde als Elementmannigfaltigkeiten des $R_{n+1}$ auf, so berührt $M$ das Umhüllungsgebilde längs der Mannigfaltigkeit $M'$, das heisst die beiden Elementmannigfaltigkeiten: $M$ und das Umhüllungsgebilde haben in jedem Punkte von $M'$ mindestens ein Element des $R_{n+1}$ gemein. Dagegen ist nicht nöthig, dass $M$ im althergebrachten Sinne eine Tangentialebene des Umhüllungsgebildes ist.

Unser Satz ist demnach bewiesen. Wir erwähnen noch, dass die bier benutzte Methode auch dann noch anwendbar bleibt, wenn man im $R_{n+1}$ eine Schaar von $\infty^{m+1}$ $(n - m)$-fach ausgedehnten algebraischen Mannigfaltigkeiten hat, die den ganzen Raum erfüllt. Während aber, wenn diese Schaar aus ebenen Mannigfaltigkeiten besteht, immer eine Umhüllungsmannigfaltigkeit existirt, lässt sich, wenn die Schaar aus beliebigen algebraischen Mannigfaltigkeiten besteht, nur zeigen, dass im Allgemeinen eine Umhüllungsmannigfaltigkeit vorhanden ist\EDNote{fn126}{700}{*)}{Man vgl. hierzu die Abhandlung von \gesperrt{Lie} über part. Diffgl. 1. O. in Bd. 9 der Math. Ann. Dort entwickelt \gesperrt{Lie} auf S. 264---268 allgemeine Sätze über die Existenz von Umhüllungsgebilden einer Schaar von Elementmannigfaltigkeiten des $(n + 1)$-fach ausgedehnten Raumes. Unser \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-14}{Satz~14}} geht nur insofern weiter, als er ausspricht, dass unter den darin gemachten Voraussetzungen immer eine Umhüllungsfigur auftritt, während aus den Entwicklungen in Bd. 9 der Ann. nur folgt, dass unter den Voraussetzungen unsers Satzes im Allgemeinen eine solche Umhüllungsfigur vorhanden ist.}.

\par\Needspace{5\baselineskip}
\Folio{701}{Kapitel 28}{lie-III-later}{\PrintNumber{701}{701}}
\LiePar{lie-tg-III-de}{135}

Auf den SS. 300---305 von Abschn. I haben wir untersucht, was für verschiedene Zusammensetzungen eine Gruppe haben kann, die mit einer $r$-gliedrigen Gruppe $G_r$ von bekannter Zusammensetzung meroedrisch isomorph ist\EDNote{fn127}{701}{*)}{Sind die beiden Gruppen: $A$ und $B$ isomorph und sind ebenso die beiden Gruppen: $B$ und $C$ isomorph, so folgt daraus keineswegs, dass auch $A$ und $C$ isomorphe Gruppen sind; ein derartiger Schluss wäre nur dann erlaubt, wenn der Isomorphismus beide Male holoedrisch wäre. Man sieht hieraus, dass der allgemeine Begriff des Isomorphismus kein Gleichheitsbegriff ist, denn es fehlt ihm das wesentliche Merkmal eines solchen, nämlich die Möglichkeit, bei Vergleichung isomorpher Gruppen isomorphe Gruppen durch isomorphe Gruppen zu ersetzen. Um dieser Eigenschaft des Begriffes Isomorphismus gerecht zu werden, muss man in der Ausdrucksweise besonders vorsichtig sein; \textit{man darf daher, wenn man von zwei meroedrisch isomorphen Gruppen spricht, nur sagen, dass die kleinere dieser beiden Gruppen mit der grösseren meroedrisch isomorph ist, nicht aber dass die grössere mit der kleinercn meroedrisch isomorph ist.} Thut man das, so sind Missverständnisse ausgeschlossen. Leider haben wir es bei der Einführung des Begriffes Isomorphismus (s. Abschn. I, S. 292 f.) versäumt, darauf hinzuweisen, doch glauben wir, dass wir uns in allen besondern Fällen, wo isomorphe Gruppen auftreten, in der richtigen Weise ausgedrückt haben.}. Wir fanden, dass es ebensoviele Zusammensetzungen dieser Art giebt, als die $G_r$ invariante Untergruppen enthält, und dass die Zusammensetzung jeder $m$-gliedrigen mit der $G_r$ meroedrisch isomorphen Gruppe dadurch erhalten wird, dass man allen Transformationen einer ganz bestimmten $(r - m)$-gliedrigen invarianten Untergruppe der $G_r$ die identische Transformation entsprechen lässt.

Waren:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
die Gleichungen für die Zusammensetzung der $G_r$ und waren:
\[
\sum_{1}^{r}{}^{k} h_{\mu k} X_k f \range{\mu = 1 \ldots r - m}
\]
unabhängige infinitesimale Transformationen einer $(r - m)$-gliedrigen invarianten Untergruppe der $G_r$, so fand man die durch diese invariante Untergruppe bestimmte Zusammensetzung $m$-gliedriger mit der $G_r$ meroedrisch isomorpher Gruppen folgendermassen: Man drückte vermöge der Gleichungen:
\[
\sum_{1}^{r}{}^{k} h_{\mu k} \mathfrak{X}_k f = 0 \range{\mu = 1 \ldots r - m}
\]
$r - m$ von den infinitesimalen Transformationen: $\mathfrak{X}_1 f \,\allowbreak{} \ldotp\;\ldotp \,\allowbreak{} \mathfrak{X}_r f$ durch
\Folio{702}{Kapitel 28}{lie-III-later}{\PrintNumber{702}{702}}die $m$ übrigen aus und setzte die gefundenen Werthe in die Gleichungen:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \mathfrak{X}_s f \range{i, k = 1 \ldots r}
\]
ein, die so entstehenden Relationen zwischen jenen $m$ der infinitesimalen Transformationen: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ stellten die gewünschte Zusammensetzung dar.

Ist die $r$-gliedrige Gruppe $G_r$ einfach, so giebt es nur eine mit ihr meroedrisch isomorphe Gruppe, die nämlich, die blos aus der identischen Transformation besteht. Ist dagegen $G_r$ \textit{nicht einfach}\EDNote{fn128}{702}{*)}{Wir haben zwar nach dem Vorgange der Substitutionentheorie auf S.~264 von Abschn. I für die nicht einfachen Gruppen die Benennung „zusammengesetzt“ eingeführt, es dürfte jedoch das Beste sein, von dieser Benennung keinen Gebrauch zu machen, sondern sowohl bei continuirlichen als bei discontinuirlichen Gruppen die ausdrucksvollere und überdies kürzere Bezeichnung „nicht einfach“ anzuwenden.}, so giebt es auch Gruppen, die meroedrisch isomorph mit ihr sind, ohne auf die identische Transformation zusammenzuschrumpfen. Es liegt nahe zu fragen, ob eine solche mit der $G_r$ meroedrisch isomorphe Gruppe einfach sein kann und unter welchen Bedingungen sie es ist.

Um diese Frage zu beantworten, wollen wir uns der Einfachheit wegen die infinitesimalen Transformationen unsrer $G_r$ so gewählt denken, dass: $X_{m+1} f \allowbreak{}\ldots X_r f$ eine $(r - m)$-gliedrige invariante Untergruppe erzeugen. Die Gleichungen für die Zusammensetzung der $G_r$ haben dann die Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
\begin{alignedat}{2}
(X_\mu X_\nu) &= \sum_{1}^{m}{}^{s} c_{\mu\nu s} X_s f + {} &&\sum_{1}^{r-m}{}^{\tau} c_{\mu\nu,\, m+\tau} X_{m+\tau} f \\
(X_\mu X_{m+k}) &= &&\sum_{1}^{r-m}{}^{\tau} c_{\mu,\, m+k,\, m+\tau} X_{m+\tau} f \\
(X_{m+k} X_{m+j}) &= &&\sum_{1}^{r-m}{}^{\tau} c_{m+k,\, m+j,\, m+\tau} X_{m+\tau} f
\end{alignedat} \\
\range{\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots, r - m}
\end{gathered}\right.
\end{equation}
und die durch unsre invariante Untergruppe bestimmten $m$-gliedrigen mit der $G_r$ meroedrisch isomorphen Gruppen haben die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-33}{}
\begin{equation}\tag{33}
(\mathfrak{X}_\mu \mathfrak{X}_\nu) = \sum_{1}^{m}{}^{s} c_{\mu\nu s} \mathfrak{X}_s f \range{\mu, \nu = 1 \ldots m}.
\end{equation}
\Folio{703}{Kapitel 28}{lie-III-later}{\PrintNumber{703}{703}}Sind nun die Gruppen von der Zusammensetzung (33) nicht einfach, so enthalten sie invariante Untergruppen, die nicht blos aus der identischen Transformation bestehen, und wir können annehmen, dass: $\mathfrak{X}_{l+1} f \allowbreak{}\ldots \mathfrak{X}_m f$ $(0 < l < m)$ eine solche invariante Untergruppe erzeugen. Dann aber erzeugen offenbar: $X_{l+1} f \allowbreak{}\ldots X_m f$, $X_{m+1} f \allowbreak{}\ldots X_r f$ eine $(r - l)$-gliedrige invariante Untergruppe der $G_r$ und die $(r - m)$-gliedrige invariante Untergruppe: $X_{m+1} f \allowbreak{}\ldots X_r f$ der $G_r$ steckt in dieser $(r - l)$-gliedrigen. Ist andrerseits die invariante Untergruppe: $X_{m+1} f \allowbreak{}\ldots X_r f$ der $G_r$ in einer grösseren invarianten Untergruppe der $G_r$ enthalten, etwa in der $(r - h)$-gliedrigen: $X_{h+1} f \allowbreak{}\ldots X_r f$ $(0 < h < m)$, so erzeugen augenscheinlich: $\mathfrak{X}_{h+1} f \allowbreak{}\ldots \mathfrak{X}_m f$ eine $(m - h)$-gliedrige invariante Untergruppe einer jeden Gruppe von der Zusammensetzung (33) und diese Gruppen sind daher sicher nicht einfach. Hieraus ergiebt sich, dass die Antwort auf die oben gestellte Frage folgende Fassung erhalten kann:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{15} \textit{Eine $m$-gliedrige Gruppe $G_m$, die mit einer gegebenen $r$-gliedrigen Gruppe $G_r$ $(r > m)$ meroedrisch isomorph ist, ist stets dann aber auch nur dann einfach, wenn ihre Zusammensetzung aus der Zusammensetzung der $G_r$ dadurch erhalten wird, dass man einer solchen $(r - m)$-gliedrigen invarianten Untergruppe der $G_r$, die in keiner grösseren invarianten Untergruppe der $G_r$ steckt, die identische Transformation entsprechen lässt.}

Der eben gefundene Satz erlaubt uns aus der Zusammensetzung jeder $r$-gliedrigen Gruppe die Zusammensetzungen einer Reihe von einfachen Gruppen abzuleiten.

In der That ist $G$ eine $r$-gliedrige Gruppe, so können wir uns eine Reihe von Untergruppen: $\mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2,\allowbreak{} \mathfrak{G}_3 \ldots$ der Gruppe $G$ derart ausgewählt denken, dass $\mathfrak{G}_1$ in $G$ invariant ist, aber in keiner grösseren invarianten Untergruppe von $G$ steckt und dass jedes $\mathfrak{G}_{k+1}$ in $\mathfrak{G}_k$ invariant ist, aber in keiner grösseren invarianten Untergruppe von $\mathfrak{G}_k$ steckt. Dann liefert $\mathfrak{G}_1$ die Zusammensetzung einer einfachen mit $G$ isomorphen Gruppe, ferner bestimmt $\mathfrak{G}_2$ die Zusammensetzung einer einfachen mit $\mathfrak{G}_1$ isomorphen Gruppe, und so fort. Kurz wir erhalten wirklich die Zusammensetzungen einer Reihe von einfachen Gruppen; sind die Gliederzahlen der Gruppen: $\mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ der Reihe nach gleich: $\mathfrak{r}_1,\allowbreak{} \mathfrak{r}_2 \ldots$, so haben die Gliederzahlen dieser einfachen Gruppen der Reihe nach die Werthe: $r - \mathfrak{r}_1,\allowbreak{} \mathfrak{r}_1 - \mathfrak{r}_2,\allowbreak{} \mathfrak{r}_2 - \mathfrak{r}_3,\allowbreak{} \ldots$.

Da die Zahl $r$ endlich ist und da jede der Zahlen: $r,\allowbreak{} \mathfrak{r}_1,\allowbreak{} \mathfrak{r}_2 \ldots$ kleiner ist als die vorhergehende, so muss die Reihe der Gruppen $\mathfrak{G}_k$ einmal abbrechen und zwar muss die letzte, etwa $\mathfrak{G}_m$ blos aus der
\Folio{704}{Kapitel 28}{lie-III-later}{\PrintNumber{704}{704}}identischen Transformation bestehen, während die vorletzte, $\mathfrak{G}_{m-1}$ einfach ist. Hieraus folgt, dass auch die Reihe der eben definirten einfachen Gruppen einmal abbricht, man erhält im Ganzen $m$ solche einfache Gruppen, deren Gliederzahlen zusammengenommen gleich der Gliederzahl $r$ von $G$ sind und zwar ist die letzte dieser Gruppen offenbar mit $\mathfrak{G}_{m-1}$ gleichzusammengesetzt. Ist $G$ selbst schon einfach, so hat natürlich $m$ den Werth 1.

Wir wollen die Reihe der Gruppen: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ als eine \textit{Normalreihe von Untergruppen der Gruppe $G$} bezeichnen. Solcher Normalreihen giebt es im Allgemeinen mehrere; denn schon $\mathfrak{G}_1$ braucht nicht die einzige invariante Untergruppe von $G$ zu sein, die in keiner grösseren invarianten Untergruppe von $G$ steckt, Entsprechendes gilt von $\mathfrak{G}_2$ in Bezug auf $\mathfrak{G}_1$, von $\mathfrak{G}_3$ in Bezug auf $\mathfrak{G}_2$ und so weiter. Man sieht also, dass man im Allgemeinen mehrere verschiedene Normalreihen von Untergruppen der Gruppe $G$ herstellen kann.

So verschieden nun auch alle diese Normalreihen von einander sein mögen, so lassen sich doch gewisse Eigenschaften angeben, die allen Normalreihen von Untergruppen der Gruppe $G$ gemeinsam sind. Eine dieser Eigenschaften bildet den Inhalt des nachstehenden Theorems:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{63}\EDNote{fn129}{704}{*)}{In der Substitutionentheorie kennt man das entsprechende Theorem schon längst (s. \gesperrt{Camille Jordan}, traité des substitutions, Paris 1870) und gerade durch den betreffenden \gesperrt{Jordan}schen Satz ist \gesperrt{Lie} auf das \mbox{\hyperlink{lie-tg-III-de-Thm-63}{Theorem~63}} geführt worden; es ist das übrigens der einzige Fall, in dem \gesperrt{Lie} einen Satz über endliche continirliche Gruppen \textit{unmittelbar} durch Uebertragung aus der Substitutionentheorie gefunden hat.\par \gesperrt{Lie} hat den Inhalt des \mbox{\hyperlink{lie-tg-III-de-Thm-63}{Theorems~63}} im August 1888 in den Abhandl. der Leipz. Ges. d. Wiss. ohne Beweis veröffentlicht (Bd. 14, S. 562). Ein ausgeführter Beweis des Theorems ist zuerst auf directe Veranlassung \gesperrt{Lies} von \gesperrt{Vessiot} in seiner Thèse gegeben worden (s. Ann. de l'Ecole Normale, 1892, S.~203---206).} \gesperrt{\textit{Es sei $G$ eine $r$-gliedrige Gruppe und $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ sei eine Normalreihe von Untergruppen von $G$, ausserdem mögen mit $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2,\allowbreak{} \mathfrak{l}_3 \ldots$ gewisse zu dieser Normalreihe gehörige positive ganze Zahlen bezeichnet werden, die folgendermassen definirt sind: $\mathfrak{l}_1$ ist der Unterschied zwischen der Gliederzahl von $G$ und der Gliederzahl einer solchen möglichst grossen in $G$ enthaltenen Untergruppe, in der $\mathfrak{G}_1$ steckt, $\mathfrak{l}_2$ ist der Unterschied zwischen der Gliederzahl von $\mathfrak{G}_1$ und der Gliederzahl einer solchen möglichst grossen in $\mathfrak{G}_1$ enthaltenen Untergruppe, in der $\mathfrak{G}_2$ steckt, und so fort. Unter diesen Voraussetzungen sind die Zahlen: $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$, wenn man von ihrer Reihenfolge absieht, ganz von der Wahl der Normalreihe:}}
\Folio{705}{Kapitel 28}{lie-III-later}{\PrintNumber{705}{705}}\gesperrt{\textit{$G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ unabhängig; mit andern Worten: Ist: $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2,\allowbreak{} \ldots$ irgend eine andre Normalreihe von Untergruppen von $G$ und sind: $\lambda_1,\allowbreak{} \lambda_2 \ldots$ die zu dieser Normalreihe gehörigen ganzen Zahlen, die ebenso definirt sind, wie vorhin: $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$, so kommt jede Zahl der Reihe: $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ auch in der Reihe: $\lambda_1,\allowbreak{} \lambda_2 \ldots$ vor und zwar in beiden Reihen gleich oft.}}

Unser Theorem ist bewiesen, sobald es uns gelingt, seine Richtigkeit für zwei beliebige Normalreihen: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ und: $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ darzuthun. Dabei können wir offenbar voraussetzen, dass die beiden Untergruppen: $\mathfrak{G}_1$ und $\Gamma_1$ von einander verschieden sind.

Wir wollen zunächst den besondern Fall erledigen, dass $\mathfrak{G}_1$ und $\Gamma_1$ keine infinitesimale Transformation gemein haben.

Tritt dieser Fall ein und sind: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{\mathfrak{r}_1} f$ die infinitesimalen Transformationen von $\mathfrak{G}_1$ und: $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_{\varrho_1} f$ die von $\Gamma_1$, so verschwinden nach Abschn. I, S. 264, Satz~11 alle Ausdrücke: $(\mathfrak{Y}_i \Upsilon_j)$ identisch, die $\mathfrak{r}_1 + \varrho_1$ von einander unabhängigen infinitesimalen Transformationen:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1} f,\quad \Upsilon_1 f \ldots \Upsilon_{\varrho_1} f
\]
erzeugen mithin eine $(\mathfrak{r}_1 + \varrho_1)$-gliedrige Untergruppe von $G$, die augenscheinlich in $G$ invariant ist und sowohl $\mathfrak{G}_1$ als $\Gamma_1$ enthält. Da nun aber weder $\mathfrak{G}_1$ noch $\Gamma_1$ in einer grösseren invarianten Untergruppe von $G$ steckt, so muss diese Gruppe mit $G$ zusammenfallen, es muss also $\mathfrak{r}_1 + \varrho_1 = r$ sein. Zugleich ergiebt sich, dass $\mathfrak{G}_1$ und $\Gamma_1$ einfach sind; denn wäre zum Beispiel: $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_h f$ $(0 < h < \varrho_1)$ eine invariante Untergruppe von $\Gamma_1$, so wäre:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1} f,\quad \Upsilon_1 f \ldots \Upsilon_h f
\]
im Widerspruch mit unsern Voraussetzungen eine invariante Untergruppe von $G$, in der $\mathfrak{G}_1$ steckte. Hieraus folgt, dass in unserm Falle $\mathfrak{G}_2$ und $\Gamma_2$ blos aus der identischen Transformation bestehen und dass jede der beiden Zahlenreihen: $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ und: $\lambda_1,\allowbreak{} \lambda_2 \ldots$ blos zwei Zahlen enthält. Wir können sogar schliessen, dass in unserm Falle die beiden Reihen: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2$ und $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2$ die einzigen Normalreihen von Untergruppen von $G$ sind, denn $\mathfrak{G}_1$ und $\Gamma_1$ sind augenscheinlich die einzigen invarianten Untergruppen von $G$, die nicht blos aus der identischen Transformation bestehen.

Ist jetzt: $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_\varkappa f$ $(\varkappa < \varrho_1)$ eine Untergruppe von $\Gamma_1$ mit möglichst vielen Parametern und: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_\mathfrak{k} f$ $(\mathfrak{k} < \mathfrak{r}_1)$ eine Untergruppe von $\mathfrak{G}_1$ mit möglichst vielen Parametern, so ist offenbar:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1} f,\quad \Upsilon_1 f \ldots \Upsilon_\varkappa f
\]
\Folio{706}{Kapitel 28}{lie-III-later}{\PrintNumber{706}{706}}eine möglichst grosse Untergruppe von $G$, in der $\mathfrak{G}_1$ steckt und:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1} f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_\mathfrak{k} f
\]
ist eine möglichst grosse Untergruppe von $G$, in der $\Gamma_1$ steckt. Wir finden daher:
\[
\mathfrak{l}_1 = r - (\mathfrak{r}_1 + \varkappa) = \varrho_1 - \varkappa,\quad \mathfrak{l}_2 = \mathfrak{r}_1 - \mathfrak{k}
\]
und:
\[
\lambda_1 = r - (\varrho_1 + \mathfrak{k}) = \mathfrak{r}_1 - \mathfrak{k},\quad \lambda_2 = \varrho_1 - \varkappa,
\]
damit ist aber offenbar die Richtigkeit unsers Theorems für den betrachteten besondern Fall erwiesen.

Nunmehr wollen wir annehmen, dass $\mathfrak{G}_1$ und $\Gamma_1$ eine gewisse Anzahl, etwa gerade $h$ unabhängige infinitesimale Transformationen gemein haben, so dass also $\mathfrak{G}_1$ auf die Form:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f,\quad Z_1 f \ldots Z_h f
\]
gebracht werden kann und $\Gamma_1$ auf die Form:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad Z_1 f \ldots Z_h f,
\]
wo die $\mathfrak{Y}f$ und $\Upsilon f$ von einander unabhängig sind. Unter diesen Voraussetzungen erzeugen: $Z_1 f \ldots Z_h f$ eine invariante Untergruppe $H$ von $G$ (s. Abschn. I, S. 264, Satz~10). Ausserdem lassen sich alle $(\mathfrak{Y}_i \Upsilon_j)$ aus $Z_1 f \ldots Z_h f$ allein linear ableiten, also erzeugen die $\mathfrak{r}_1 + \varrho_1 - h$ unabhängigen infinitesimalen Transformationen:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f,\quad \Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad Z_1 f \ldots Z_h f
\]
eine Untergruppe von $G$, die augenscheinlich in $G$ invariant ist und also mit $G$ zusammenfallen muss; demnach ist: $r = \mathfrak{r}_1 + \varrho_1 - h$. Endlich ist noch zu bemerken, dass $H$, das natürlich sowohl in $\mathfrak{G}_1$ als in $\Gamma_1$ invariant ist, weder in einer grösseren invarianten Untergruppe von $\mathfrak{G}_1$ noch in einer grösseren invarianten Untergruppe von $\Gamma_1$ stecken kann. Wäre nämlich etwa:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_d f,\quad Z_1 f \ldots Z_h f \range{0 < d < \mathfrak{r}_1 - h}
\]
eine invariante Untergruppe von $\mathfrak{G}_1$, in der $H$ steckte, so wäre:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_d f,\quad Z_1 f \ldots Z_h f
\]
eine invariante Untergruppe von $G$, in der $\Gamma_1$ steckte.

Ist nun: $H,\allowbreak{} H_1,\allowbreak{} H_2 \allowbreak{}\ldots H_q$ eine Normalreihe von Untergruppen von $H$, so sind augenscheinlich: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \allowbreak{}\ldots H_q$ und: $G,\allowbreak{} \Gamma_1,\allowbreak{} H_1 \allowbreak{}\ldots H_q$
zwei neue Normalreihen von Untergruppen von $G$. Wir werden zeigen, dass unser Theorem für diese beiden Normalreihen gültig ist.

In der That, ist:
\[
Z_1 f \ldots Z_h f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_\mathfrak{k} f \range{\mathfrak{k} < \mathfrak{r}_1 - h}
\]
\Folio{707}{Kapitel 28}{lie-III-later}{\PrintNumber{707}{707}}eine möglichst grosse Untergruppe von $\mathfrak{G}_1$, in der $H$ steckt und ist:
\[
Z_1 f \ldots Z_h f,\quad \Upsilon_1 f \ldots \Upsilon_\varkappa f \range{\varkappa < \varrho_1 - h}
\]
eine möglichst grosse Untergruppe von $\Gamma_1$, in der $H$ steckt, so ist:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad Z_1 f \ldots Z_h f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_\mathfrak{k} f
\]
eine $\Gamma_1$ enthaltende Untergruppe von $G$ mit möglichst vielen Parametern und:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f,\quad Z_1 f \ldots Z_h f,\quad \Upsilon_1 f \ldots \Upsilon_\varkappa f
\]
ist eine $\mathfrak{G}_1$ enthaltende Untergruppe von $G$ mit möglichst vielen Parametern. Ist daher: $\mathfrak{h}_1,\allowbreak{} \mathfrak{h}_2 \allowbreak{}\ldots \mathfrak{h}_q$ die Reihe der ganzen Zahlen, die im Sinne unsers Theorems zu der Normalreihe: $H,\allowbreak{} H_1,\allowbreak{} H_2 \allowbreak{}\ldots H_q$ gehört, so lautet die Zahlenreihe, die zu der Normalreihe: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \allowbreak{}\ldots H_q$ gehört, folgendermassen:
\[
r - (\mathfrak{r}_1 + \varkappa) = \varrho_1 - (h + \varkappa),\quad \mathfrak{r}_1 - (h + \mathfrak{k}),\quad \mathfrak{h}_1, \mathfrak{h}_2 \ldots \mathfrak{h}_q,
\]
während die zu: $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \allowbreak{}\ldots H_q$ gehörige Zahlenreihe diese ist:
\[
r - (\varrho_1 + \mathfrak{k}) = \mathfrak{r}_1 - (h + \mathfrak{k}),\quad \varrho_1 - (h + \varkappa),\quad \mathfrak{h}_1, \mathfrak{h}_2 \ldots \mathfrak{h}_q.
\]
Da hier offenbar beide Male genau dieselben ganzen Zahlen auftreten, so ist unser Theorem für die hier betrachteten beiden Normalreihen bewiesen.

Um den Beweis unsers Theorems zum Abschluss zu bringen, brauchen wir jetzt nur noch zu zeigen, dass das Theorem sowohl für die beiden Normalreihen: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ und: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ als für die beiden Normalreihen: $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ und: $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ gültig ist. Das aber kommt offenbar darauf hinaus, die Richtigkeit unsers Theorems für die beiden Gruppen: $\mathfrak{G}_1$ und $\Gamma_1$ zu beweisen. Behandelt man nun jede dieser beiden Gruppen genau in derselben Weise, wie wir $G$ behandelt haben, und wiederholt man dieses Verfahren genügend oft nach einander, so kommt man schliesslich stets entweder auf eine Gruppe, die nur eine einzige Normalreihe von Untergruppen besitzt, oder auf eine Gruppe, bei der der oben erledigte besondere Fall eintritt. Unser Theorem ist somit allgemein bewiesen.

Obwohl wir uns hier auf die Integrationstheorie nicht näher einlassen können, wollen wir doch versuchen dem Leser eine Vorstellung davon zu verschaffen, worin die Bedeutung des eben bewiesenen Theorems für die Integrationstheorie besteht.

Auf \mbox{\hyperlink{lie-tg-III-de-S-665}{S.~665}} erwähnten wir schon das allgemeine Problem, das den Ausgangspunkt von Lies Untersuchungen über Integrationstheorie und über Gruppentheorie gebildet hat, das Problem nämlich, \textit{aus gegebenen infinitesimalen Transformationen, die eine vorgelegte lineare \Folio{708}{Kapitel 28}{lie-III-later}{\PrintNumber{708}{708}}partielle Differentialgleichung erster Ordnung invariant lassen, für die Integration dieser Differentialgleichung möglichst grossen Nutzen zu ziehen.} Dieses allgemeine Problem lässt sich, wie Lie gezeigt hat, auf das folgende Normalproblem zurückführen:

\textit{Eine vorgelegte lineare Differentialgleichung:}
\hypertarget{lie-tg-III-de-Kap-28-Eq-34}{}
\begin{equation}\tag{34}
Af = \sum_{1}^{r+1}{}^{\nu} \alpha_\nu(x_1 \ldots x_{r+1}) \frac{\partial f}{\partial x_\nu} = 0
\end{equation}
\textit{in den $r + 1$ Veränderlichen $x_1 \ldots x_{r+1}$ gestattet $r$ bekannte unabhängige infinitesimale Transformationen:}
\[
X_k f = \sum_{1}^{r+1}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_{r+1}) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r},
\]
\textit{die in den Beziehungen:}
\hypertarget{lie-tg-III-de-Kap-28-Eq-35}{}
\begin{equation}\tag{35}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{stehen und also eine $r$-gliedrige Gruppe erzeugen; überdies besteht zwischen $Af$ und den $X_k f$ keine lineare Identität von der Form:}
\hypertarget{lie-tg-III-de-Kap-28-Eq-36}{}
\begin{equation}\tag{36}
\varphi(x) Af + \sum_{1}^{r}{}^{k} \varphi_k(x) X_k f \equiv 0,
\end{equation}
\textit{in der die Functionen $\varphi,\allowbreak{} \varphi_1 \allowbreak{}\ldots \varphi_r$ nicht sämmtlich verschwinden. Die bekannten infinitesimalen Transformationen: $X_1 f \ldots X_r f$ sollen so viel wie möglich für die Integration der Gleichung \textup{(34)} ausgenutzt werden.}

Wir wollen der Einfachheit wegen zunächst annehmen, dass die Gruppe: $X_1 f \ldots X_r f$ integrabel ist und dass ihre infinitesimalen Transformationen schon so gewählt sind, dass: $X_1 f \ldots X_i f$ für jeden Werth von $i$ eine $i$-gliedrige Gruppe erzeugen, die in der $(i + 1)$-gliedrigen: $X_1 f \allowbreak{}\ldots X_{i+1} f$ invariant ist (s. \mbox{\hyperlink{lie-tg-III-de-Par-131}{\S~131}} u. Abschn. I, \S~75). Dann bilden die $r$ Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-37}{}
\begin{equation}\tag{37}
Af = 0,\quad X_1 f = 0, \ldots, X_{r-1} f = 0
\end{equation}
augenscheinlich ein $r$-gliedriges vollständiges System, das die infinitesimale Transformation $X_r f$ gestattet. Ist daher $v$ die unbekannte Lösung des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-28-Eq-37}{(37)}, so ist: $X_r v = \omega(v)$, wo die Function $\omega(v)$ sicher nicht verschwindet, weil sonst gegen die Voraussetzung eine Identität von der Form (36) bestände. Denkt man sich nun eine geeignete Function von $v$ als neues $v$ eingeführt, so kann man erreichen, dass $X_r v = 1$ wird, und erhält daher für $v$ die Gleichungen:
\Folio{709}{Kapitel 28}{lie-III-later}{\PrintNumber{709}{709}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-38}{}
\begin{equation}\tag{38}
Av = 0,\quad X_1 v = 0, \ldots, X_{r-1} v = 0,\quad X_r v = 1,
\end{equation}
aus denen man die $r + 1$ Differentialquotienten von $v$ als Functionen von $x_1 \ldots x_{r+1}$ berechnen kann; $v$ selbst findet man demnach durch eine Quadratur.

Führt man jetzt $v$ zusammen mit $r$ von den $x$, etwa mit $x_1 \ldots x_r$ an Stelle von $x_1 \ldots x_{r+1}$ als neue Veränderliche ein, so werden $Af$ und $X_1 f \allowbreak{}\ldots X_{r-1} f$ von $v$ frei und man erhält in den $r$ Veränderlichen: $x_1 \ldots x_r$ die lineare partielle Differentialgleichung: $Af = 0$, die bei der $(r - 1)$-gliedrigen integrabeln Gruppe: $X_1 f \allowbreak{}\ldots X_{r-1} f$ invariant bleibt; überdies besteht zwischen $Af$ und $X_1 f \allowbreak{}\ldots X_{r-1} f$ sicher keine lineare Identität. Demnach kann man das eben angewendete Verfahren wieder anwenden. Auf diese Weise ergiebt sich schliesslich, dass man $r$ unabhängige Lösungen der vorgelegten Gleichung \hyperlink{lie-tg-III-de-Kap-28-Eq-34}{(34)} durch $r$ Quadraturen bestimmen kann. Hierin liegt zugleich die Rechtfertigung für den Namen: \textit{integrable Gruppe}.

In dem eben erledigten Falle kamen wir dadurch zum Ziele, dass wir die Integration der Gleichung \hyperlink{lie-tg-III-de-Kap-28-Eq-34}{(34)} auf die Integration einer Reihe von vollständigen Systemen zurückführten. Genau so verfahren wir nun auch dann, wenn die Gruppe: $X_1 f \ldots X_r f$ eine beliebige Zusammensetzung hat, also nicht gerade integrabel ist.

Wir wählen unter den Untergruppen der Gruppe: $X_1 f \ldots X_r f$ eine aus, die möglichst viele Parameter hat, etwa die $m$-gliedrige Untergruppe: $X_1 f \ldots X_m f$, und stellen die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-39}{}
\begin{equation}\tag{39}
Af = 0,\quad X_1 f = 0, \ldots, X_m f = 0
\end{equation}
auf, die augenscheinlich ein $(m + 1)$-gliedriges vollständiges System bilden. Dieses vollständige System gestattet von den infinitesimalen Transformationen der Gruppe: $X_1 f \ldots X_r f$ jedenfalls die $m$: $X_1 f \ldots X_m f$, deren Kenntniss aber augenscheinlich für die Integration unsers vollständigen Systems nutzlos ist. Soll das vollständige System ausser $X_1 f \ldots X_m f$ noch andre infinitesimale Transformationen der $G_r$: $X_1 f \ldots X_r f$ gestatten, so muss offenbar die Untergruppe: $X_1 f \ldots X_m f$ in einer grösseren Untergruppe der $G_r$ invariant sein. Da aber $X_1 f \ldots X_m f$ eine Untergruppe mit möglichst vielen Parametern sein sollte, so kann dieser Fall nur dann eintreten, wenn $m = r - 1$ ist und wenn die Gruppe: $X_1 f \allowbreak{}\ldots X_{r-1} f$ in der $G_r$ invariant ist.

Ist $m = r - 1$ und ist die Gruppe: $X_1 f \allowbreak{}\ldots X_{r-1} f$ in der $G_r$ invariant, so kann wie oben die Integration des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-28-Eq-39}{(39)} durch eine Quadratur geleistet werden. In allen andern Fällen aber kommt man jedenfalls nicht mit einer einzigen Quadratur aus,
\Folio{710}{Kapitel 28}{lie-III-later}{\PrintNumber{710}{710}}weil man da keine infinitesimalen Transformationen kennt, die das vollständige System \hyperlink{lie-tg-III-de-Kap-28-Eq-39}{(39)} invariant lassen und die für die Integration dieses Systems verwerthbar sind. Allerdings kann man auch in diesen Fällen die Integration des vollständigen Systems vereinfachen, weil man nämlich die Kenntniss der infinitesimalen Transformationen: $X_{m+1} f \allowbreak{}\ldots X_r f$ benutzen kann, um das vollständige System \hyperlink{lie-tg-III-de-Kap-28-Eq-39}{(39)} auf ein andres zurückzuführen, das eine gewisse kanonische Form besitzt, aber auf diesen Punkt können wir nicht eingehen\unclear{.}

Wir denken uns jetzt das vollständige System \hyperlink{lie-tg-III-de-Kap-28-Eq-39}{(39)} integrirt, also $r - m$ von einander unabhängige unter seinen Lösungen bestimmt, etwa die Lösungen: $u_1 \ldots u_{r-m}$. Da unser vollständiges System $(m + 1)$-gliedrig ist und $r + 1$ Veränderliche enthält, so ist diese Integrationsoperation gleichbedeutend mit der Integration einer gewöhnlichen Differentialgleichung $(r - m)$-ter Ordnung zwischen zwei Veränderlichen, wir bezeichnen sie daher kurz als eine \textit{Integrationsoperation} von der Ordnung: $r - m$.

Da $u_1 \ldots u_{r-m}$ Lösungen der Differentialgleichung: $Af = 0$ sind und da diese Differentialgleichung die infinitesimalen Transformationen: $X_{m+1} f \allowbreak{}\ldots X_r f$ gestattet, so sind auch die Ausdrücke:
\hypertarget{lie-tg-III-de-Kap-28-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{array}{rcl}
X_{m+k} u_1, & \ldots, & X_{m+k} u_{r-m} \\
X_{m+k} X_{m+j} u_1, & \ldots, & X_{m+k} X_{m+j} u_{r-m} \\
\multicolumn{1}{c}{.} & \ldots & \multicolumn{1}{c}{.}
\end{array}\right.
\end{equation}
Lösungen von $Af = 0$. Ist nun die Untergruppe: $X_1 f \ldots X_m f$ nicht in der $G_r$ invariant, was sie für $m < r - 1$ sicher nicht ist, so erhält man durch Bildung der Ausdrücke (40) nothwendig neue von $u_1 \ldots u_{r-m}$ unabhängige Lösungen von: $Af = 0$ und es lässt sich zeigen, dass man auf diese Weise alle Lösungen des $(l + 1)$-gliedrigen vollständigen Systems:
\hypertarget{lie-tg-III-de-Kap-28-Eq-41}{}
\begin{equation}\tag{41}
Af = 0,\quad X_1 f = 0, \ldots, X_l f = 0
\end{equation}
bekommt, wo $X_1 f \ldots X_l f$ die grösste in der Untergruppe: $X_1 f \ldots X_m f$ enthaltene Gruppe bedeutet, die in der $G_r$ invariant ist. Sollte daher die $G_r$ einfach sein, so würde durch die Integration des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-28-Eq-39}{(39)} zugleich die Integration von: $Af = 0$ vollständig geleistet sein.

Ist die $G_r$: $X_1 f \ldots X_r f$ nicht einfach, so ist, wie sich zeigen lässt, stets $0 < l < m$ und wir kennen jetzt $r - l$ unabhängige Lösungen: $u_1 \ldots u_{r-l}$ von \hyperlink{lie-tg-III-de-Kap-28-Eq-41}{(41)}. Diese Lösungen führen wir zusammen mit $l + 1$ gewissen von den $x$, etwa zusammen mit $x_1 \ldots x_{l+1}$ als neue Veränderliche ein, dann wird:
\[
Af = \overline{A}f,\quad X_1 f = \overline{X}_1 f, \ldots, X_l f = \overline{X}_l f,
\]
\Folio{711}{Kapitel 28}{lie-III-later}{\PrintNumber{711}{711}}wo: $\overline{A}f$, $\overline{X}_1f \allowbreak{}\ldots \overline{X}_lf$ von $u_1 \ldots u_{r-l}$ frei sind und nur noch $x_1 \ldots x_{l+1}$ enthalten. Unser Integrationsproblem ist daher auf das Problem zurückgeführt, die lineare partielle Differentialgleichung: $\overline{A}f = 0$ in den $l + 1$ Veränderlichen: $x_1 \ldots x_{l+1}$ zu integriren, die bei der $l$-gliedrigen Gruppe: $\overline{X}_1f \allowbreak{}\ldots \overline{X}_lf$ in diesen Veränderlichen invariant bleibt, es ist überdies sicher, dass zwischen: $\overline{A}f$ und $\overline{X}_1f \allowbreak{}\ldots \overline{X}_lf$ keine lineare Identität besteht. Allerdings kennen wir ausserdem noch in den $r + 1$ Veränderlichen: $x_1 \ldots x_{l+1}$, $u_1 \ldots u_{r-l}$ die $r - l$ infinitesimalen Transformationen: $X_{l+1}f \ldots X_rf$, die ebenfalls die Gleichung: $\overline{A}f = 0$ invariant lassen, aber aus diesen infinitesimalen Transformationen lässt sich jetzt, wie gezeigt werden kann, kein Nutzen mehr für die Integration von: $\overline{A}f = 0$ ziehen.

Unser ursprüngliches Integrationsproblem ist demnach jetzt auf ein Integrationsproblem von genau derselben Beschaffenheit, aber in weniger Veränderlichen zurückgeführt. Dieses neue Integrationsproblem können wir nun genau so behandeln wie das ursprüngliche und dieses Verfahren können wir wiederholen, so oft es nöthig ist. Wir sehen hieraus, dass die Integration der Gleichung: $Af = 0$ unter den gemachten Voraussetzungen dadurch geleistet werden kann, dass man eine gewisse Anzahl Hülfsgleichungen von verschiedenen Ordnungen nach einander integrirt.

Man kann nun offenbar die Reduction des ganzen Integrationsproblems auf sehr verschiedene Weisen ausführen, denn man hat ja schon in der Wahl der Untergruppe: $X_1f \ldots X_mf$ volle Freiheit, nur dass sie eine Untergruppe mit möglichst vielen Parametern sein soll. Wie man aber auch die Reduction ausführen mag, stets werden die Ordnungen der erforderlichen Integrationsoperationen gerade die ganzen Zahlen, die im Sinne von Theor. 63, \mbox{\hyperlink{lie-tg-III-de-S-704}{S.~704}} zu einer gewissen Normalreihe von Untergruppen der Gruppe: $X_1f \ldots X_rf$ gehören. Da nun für je zwei solche Normalreihen die zugehörigen ganzen Zahlen immer dieselben sind, nur dass sie in verschiedener Reihenfolge auftreten, so ist klar, \textit{dass die Ordnungen der erforderlichen Integrationsoperationen immer dieselben bleiben, wie man auch die Reduction des ganzen Integrationsproblems ausführen mag; durch eine andere Ausführung der Reduction kann man nur die Reihenfolge abändern, in der die Hülfsgleichungen der verschiedenen Ordnungen auftreten, man kann aber nicht erreichen, dass man das eine Mal mit Hülfsgleichungen niedrigerer Ordnung auskommt als das andre Mal.}

Es lässt sich schliesslich noch zeigen, dass die hier gegebene Zurückführung unsers Integrationsproblems auf eine Reihe von Hülfsgleichungen nicht weiter vereinfacht werden kann, so lange die \Folio{712}{Kapitel 28}{lie-III-later}{\PrintNumber{712}{712}}Veränderlichen: $x_1 \ldots x_n$ ganz allgemein gewählt sind, so lange man also von Vereinfachungen, die aus der besonderen Form der Gleichung: $Af = 0$ folgen können, absieht. Weiss man von der Gleichung: $Af = 0$ nichts weiter, als dass sie die $r$-gliedrige Gruppe: $X_1f \ldots X_rf$ gestattet und dass zwischen: $Af$ und $X_1f \ldots X_rf$ keine lineare Identität besteht, so kann die Integration von: $Af = 0$ sicher nicht auf die Integration von Hülfsgleichungen zurückgeführt werden, deren Ordnungen niedriger sind als die Ordnungen der oben erforderlichen Hülfsgleichungen.

Es liegt auf der Hand, dass das besprochene Integrationsproblem vollkommen analog ist der Aufgabe, eine algebraische Gleichung aufzulösen, deren Coefficienten einem gegebenen Rationalitätsbereiche angehören und deren Galoissche Gruppe bekannt ist. Die Zurückführung beider Probleme auf Hülfsgleichungen von möglichst niedriger Ordnung gestaltet sich vollkommen analog.

Wir haben im Vorstehenden verschiedene Sätze benutzt, ohne ihre Beweise mitzutheilen. Wir wollen auch auf diese Beweise nicht näher eingehen, sondern bemerken nur noch Folgendes:

Der erste ohne Beweis angegebene Satz bezog sich darauf, dass man, sobald alle Lösungen des vollständigen Systems \hyperlink{lie-tg-III-de-Kap-28-Eq-39}{(39)} auf \mbox{\hyperlink{lie-tg-III-de-S-709}{S.~709}} gefunden sind, durch Bildung der Ausdrücke:
\[
X_{m+k}\omega_\nu,\quad X_{m+k}X_{m+j}\omega_\nu \ldots,
\]
also durch blose Differentiation alle Lösungen eines gewissen kleineren vollständigen Systems, des Systems \hyperlink{lie-tg-III-de-Kap-28-Eq-41}{(41)} finden kann. Der Beweis für diesen Satz ist äusserst einfach und beruht nur auf dem Begriffe der gleichberechtigten Untergruppen. Einen weniger kurzen Beweis, der aber rein analytisch ist und einen elementareren Charakter besitzt, findet der Leser in Bd. 25 der Math. Ann. auf S. 83---89.

Ferner theilten wir ohne Beweis mit, dass sich die \textit{Ordnungen} der erforderlichen Hülfsgleichungen nicht erniedrigen lassen. Der Beweis für diese Behauptung liegt tiefer; er beruht auf der Invariantentheorie der unendlichen Gruppe aller Punkttransformationen und auf der Verwerthung dieser Theorie für endliche continuirliche Gruppen, eine besonders grosse Rolle spielt dabei die Theorie der Aehnlichkeit.

In einem besonderen Werke, das den Differentialinvarianten und der Integrationstheorie gewidmet sein wird, gedenken wir auf alle diese und auf gewisse andere Punkte näher einzugehen.

In der Mathematik, soweit sie sich mit den Differentialgleichungen beschäftigt, kann man zwei Richtungen unterscheiden. Die eine geht
\Folio{713}{Kapitel 28}{lie-III-later}{\PrintNumber{713}{713}}darauf aus, neue Functionen einzuführen und sucht nach Kriterien dafür, ob sich vorgelegte Differentialgleichungen durch bekannte Klassen von Functionen integriren lassen. Die andere Richtung fragt nach den Kriterien für die Aequivalenz von Differentialgleichungen, insbesondere nach den Kriterien dafür, ob sich vorgelegte Differentialgleichungen auf eine solche Form bringen lassen, \textit{die integrabel ist}. Die betreffenden Kriterien werden ihr durch die Theorie der Differentialinvarianten geliefert und die Zurückführung der vorgelegten Differentialgleichungen auf die integrabeln Formen erfordert, wenn sie überhaupt möglich ist, die Integration gewisser vollständiger Systeme, die bekannte Gruppen gestatten.

Die zweite der besprochenen beiden Richtungen ordnet sich vollständig unter die Theorie der Transformationsgruppen. Dass auch die erste Richtung, soweit sie bisher ausgebildet worden ist, zur Theorie der Transformationsgruppen in genauer Beziehung steht, haben neuere Untersuchungen gezeigt, auf die wir im Schlusskapitel andeutungsweise zurückkommen werden.

Mit diesem Paragraphen sind die allgemeinen Untersuchungen über Zusammensetzung, die wir in dem gegenwärtigen Kapitel bringen wollten, abgeschlossen. Wir wenden uns jetzt zu Untersuchungen von speciellerer Beschaffenheit, nämlich, wie schon auf \mbox{\hyperlink{lie-tg-III-de-S-667}{S.~667}} angekündigt, zu Untersuchungen über die Zusammensetzung der Gruppen mit höchstens sechs Parametern.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{136}

Hier suchen wir alle möglichen Zusammensetzungen der \textit{zwei-} und der \textit{drei}gliedrigen Gruppen.

Die infinitesimalen Transformationen einer \textit{zwei}gliedrigen Gruppe sind entweder vertauschbar oder sie sind es nicht, es giebt daher nur zwei verschiedene Zusammensetzungen zweigliedriger Gruppen, nämlich:
\hypertarget{lie-tg-III-de-Kap-28-Eq-42}{}
\begin{equation}\tag{42}
\boxed{(X_1 X_2) = 0} \qquad \boxed{(X_1 X_2) = X_1 f}
\end{equation}
(vgl. Abschn. I, S. 591 f.). Jede zweigliedrige Gruppe ist demnach integrabel, eine Thatsache, die wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-681}{S.~681}} erwähnt haben.

Ist eine \textit{drei}gliedrige Gruppe: $X_1f$, $X_2f$, $X_3f$ nicht ihre eigne Derivirte, so ist sie sicher integrabel, denn ihre erste Derivirte ist dann höchstens zweigliedrig, ihre zweite infolgedessen höchstens \Folio{714}{Kapitel 28}{lie-III-later}{\PrintNumber{714}{714}}eingliedrig und ihre dritte sicher nullgliedrig. Jede nicht integrable dreigliedrige Gruppe ist daher nothwendig ihre eigne Derivirte. Aber eine dreigliedrige Gruppe, die ihre eigne Derivirte ist, enthält nach Abschn. I, S. 263, Satz~8 niemals eine invariante zweigliedrige Untergruppe, andrerseits enthält sie sicher zweigliedrige nicht invariante Untergruppen, folglich hat sie nach Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}} des jetzigen Abschn. die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-43}{}
\begin{equation}\tag{43}
(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f.
\end{equation}
Demnach ist jede nicht integrable dreigliedrige Gruppe mit der allgemeinen projectiven Gruppe auf der Geraden gleichzusammengesetzt.

Es sei nunmehr: $X_1 f$, $X_2 f$, $X_3 f$ eine dreigliedrige integrable Gruppe, aber eine, die eine zweigliedrige nicht invariante Untergruppe enthält, etwa die Untergruppe: $X_2 f$, $X_3 f$. Dann enthält nach Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}} die Gruppe: $X_2 f$, $X_3 f$ eine eingliedrige Untergruppe, etwa $X_2 f$, die in der ganzen dreigliedrigen invariant ist und die in einer zweigliedrigen invarianten Untergruppe der dreigliedrigen steckt, etwa in der Untergruppe $X_1 f$, $X_2 f$. Demnach wird die Zusammensetzung unsrer dreigliedrigen durch Relationen von der Form:
\[
(X_2 X_3) = \alpha X_2 f,\quad (X_1 X_2) = \beta X_2 f,\quad (X_1 X_3) = X_1 f + \gamma X_2 f
\]
dargestellt. Durch Bildung der Identität zwischen $X_1 f$, $X_2 f$, $X_3 f$ ergiebt sich jetzt sofort: $\beta = 0$. Setzt man ferner:
\[
\overline{X}_1 f = X_1 f + \lambda X_2 f,
\]
so kommt:
\[
(\overline{X}_1 X_3) = \overline{X}_1 f + \{(\alpha - 1)\lambda + \gamma\} X_2 f,\quad (\overline{X}_1 X_2) = 0,
\]
man kann daher, sobald $\alpha \neq 1$ ist, den Coefficienten $\gamma$, wenn er nicht von selbst verschwindet, gleich Null machen. Ist aber $\alpha = 1$ und $\gamma \neq 0$, so führt man $\gamma X_2 f$ als neues $X_2 f$ ein und erreicht dadurch, dass $\gamma = 1$ wird. Es ergeben sich somit die beiden Zusammensetzungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-44}{}
\begin{equation}\tag{44}
(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = c X_2 f
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-28-Eq-45}{}
\begin{equation}\tag{45}
(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = X_1 f + X_2 f,
\end{equation}
wo in der ersten $c$ ein wesentlicher Parameter ist, der nicht weggeschafft werden kann.

Damit sind die Zusammensetzungen aller der dreigliedrigen integrabeln Gruppen gefunden, die eine zweigliedrige nicht invariante Untergruppe enthalten.

Jede noch fehlende dreigliedrige integrable Gruppe $G_3$ enthält nur
\Folio{715}{Kapitel 28}{lie-III-later}{\PrintNumber{715}{715}}invariante zweigliedrige Untergruppen. Wären nun auch alle eingliedrigen Untergruppen in der dreigliedrigen invariant, so wären offenbar alle infinitesimalen Transformationen der Gruppe paarweise vertauschbar und wir hätten die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-46}{}
\begin{equation}\tag{46}
(X_1 X_2) = 0,\quad (X_2 X_3) = 0,\quad (X_3 X_1) = 0.
\end{equation}
Wir können daher annehmen, dass unsre $G_3$ nicht lauter invariante eingliedrige Untergruppen enthält, dass also die adjungirte Gruppe der $G_3$ die infinitesimalen Transformationen der $G_3$ wirklich unter einander vertauscht.

Bilden wir jetzt die $\infty^2$ infinitesimalen Transformationen unsrer $G_3$ als Punkte in einer Ebene ab, so wird jede zweigliedrige Untergruppe der $G_3$ durch eine Gerade abgebildet und diese Gerade bleibt bei der Adjungirten der $G_3$ in Ruhe, denn die Untergruppe ist ja in der $G_3$ invariant. Da nun jede infinitesimale Transformation der $G_3$ einer zweigliedrigen Untergruppe angehört, so muss es eine continuirliche Schaar von solchen Geraden geben, die bei der Adjungirten invariant bleiben. Andrerseits aber transformirt die Adjungirte die Punkte der Ebene wirklich, sie kann also nicht alle Geraden invariant lassen. Demnach muss jene Schaar von invarianten Geraden ein ebenes Büschel bilden, dessen Träger augenscheinlich eine eingliedrige invariante Untergruppe der $G_3$ darstellt.

Wir können annehmen, dass $X_1 f$ die eben besprochene invariante eingliedrige Untergruppe ist und dass: $X_1 f$, $\lambda X_2 f + \mu X_3 f$ die $\infty^1$ zweigliedrigen invarianten Untergruppen sind, denen $X_1 f$ angehört. Dann bestehen Relationen von der Form:
\[
(X_1 X_2) = \alpha X_1 f,\quad (X_1 X_3) = \beta X_1 f,\quad (X_2 X_3) = \gamma X_1 f.
\]
Wären hier $\alpha$ und $\beta$ nicht beide Null, so könnte man:
\[
\overline{X}_2 f = X_2 f + \nu X_1 f,\quad \overline{X}_3 f = X_3 f + \varrho X_1 f
\]
so wählen, dass $(\overline{X}_2 \overline{X}_3) = 0$ würde und es wäre dann: $\overline{X}_2 f$, $\overline{X}_3 f$ eine zweigliedrige nicht invariante Untergruppe unsrer dreigliedrigen Gruppe. Demnach ist: $\alpha = \beta = 0$, und $\gamma$, das natürlich nicht auch verschwinden darf, kann gleich $1$ gemacht werden, somit erhalten wir nur die eine Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-47}{}
\begin{equation}\tag{47}
(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f.
\end{equation}

Da jetzt alle möglichen Zusammensetzungen dreigliedriger Gruppen gefunden sind, so können wir das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{64} \gesperrt{\textit{Ist eine dreigliedrige Gruppe nicht integrabel, so ist sie einfach und hat die Zusammensetzung:}}
\Folio{716}{Kapitel 28}{lie-III-later}{\PrintNumber{716}{716}}
\begin{equation}\tag{43}
\boxed{(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f}
\end{equation}
\gesperrt{\textit{sie ist also gleichzusammengesetzt mit der allgemeinen projectiven Gruppe auf der Geraden. Ist eine dreigliedrige Gruppe integrabel und enthält sie zweigliedrige nicht invariante Untergruppen, so hat sie eine der beiden Zusammensetzungen:}}
\begin{equation}\tag{44}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = c X_2 f}
\end{equation}
\gesperrt{\textit{und:}}
\begin{equation}\tag{45}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = X_1 f + X_2 f}
\end{equation}
\gesperrt{\textit{enthält sie endlich keine nicht invariante zweigliedrige Untergruppe, so hat sie entweder die Zusammensetzung:}}
\begin{equation}\tag{47}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f}
\end{equation}
\gesperrt{\textit{oder ihre infinitesimalen Transformationen sind paarweise vertauschbar, sie hat also die Zusammensetzung:}}
\begin{equation}\tag{46}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = 0}\,.
\end{equation}
\gesperrt{\textit{Der Parameter $c$ in der. Zusammensetzung (44) ist wesentlich und kann nicht weggeschafft werden.}}

Es giebt also im Ganzen fünf Typen von Zusammensetzungen dreigliedriger Gruppen, aber unter diesen Typen enthält einer, nämlich der Typus (44), einen willkürlichen Parameter. Unter den $\infty^1$ Typen, die durch die Zusammensetzung (44) repräsentirt werden, giebt es jedoch zwei, die sich von den übrigen $\infty^1$ sehr wesentlich unterscheiden, es sind das die beiden, die zu den Werthen: $c = 1$ und $c = 0$ gehören. Für $c = 1$ ist es nämlich so, dass je zwei unabhängige infinitesimale Transformationen der Gruppe: $X_1 f$, $X_2 f$, $X_3 f$ eine zweigliedrige Untergruppe erzeugen, und für $c = 0$ enthält die Gruppe: $X_1 f$, $X_2 f$, $X_3 f$ nicht blos die eine zweigliedrige invariante Untergruppe: $X_1 f$, $X_2 f$, sondern $\infty^1$ solche invariante Untergruppen, nämlich: $X_1 f$, $\lambda X_2 f + \mu X_3 f$.

\medskip

Hat man auf irgend eine Weise die Zusammensetzung:
\[
(Y_i Y_k) = \sum_{1}^{3}{}^{s} c_{iks} Y_s f \range{i, k = 1, 2, 3}
\]
\Folio{717}{Kapitel 28}{lie-III-later}{\PrintNumber{717}{717}}einer dreigliedrigen Gruppe: $Y_1 f$, $Y_2 f$, $Y_3 f$ gefunden, so ist es wünschenswerth, möglichst schnell feststellen zu können, welchem unter den in \mbox{\hyperlink{lie-tg-III-de-Thm-64}{Theorem~64}} angegebenen Typen diese Zusammensetzung angehört. Wir wollen kurz angeben, wie man das ausführen kann.

Ist die $G_3$: $Y_1 f$, $Y_2 f$, $Y_3 f$ ihre eigne Derivirte, verschwindet also die Determinante:
\hypertarget{lie-tg-III-de-Kap-28-Eq-48}{}
\begin{equation}\tag{48}
\begin{vmatrix}
c_{121} & c_{122} & c_{123} \\
c_{231} & c_{232} & c_{233} \\
c_{311} & c_{312} & c_{313}
\end{vmatrix}
\end{equation}
nicht, so hat die $G_3$ nothwendig die Zusammensetzung (43). Will man ihre Zusammensetzung auf diese Normalform bringen, so setze man $X_2 f$ gleich irgend einer infinitesimalen Transformation: $e_1 Y_1 f + e_2 Y_2 f + e_3 Y_3 f$ von allgemeiner Lage und bestimme dann eine infinitesimale Transformation: $\Sigma \varepsilon_k Y_k f$ so, dass
\[
(X_2,\; \Sigma \varepsilon_k Y_k) = \omega \mathbin{.} \Sigma \varepsilon_k Y_k f
\]
wird. Für $\omega$ erhält man (s. Abschn. I, S. 590) eine quadratische Gleichung mit zwei nicht verschwindenden Wurzeln: $\omega_1$ und $-\omega_1$, man kann daher $X_1 f$ und $X_3 f$ so wählen, dass:
\[
(X_2 X_3) = \omega_1 X_3 f,\quad (X_2 X_1) = -\omega_1 X_1 f
\]
wird. Setzt man schliesslich noch $\omega_1 X_2 f$ für $X_2 f$, so wird:
\[
(X_1 X_2) = X_1 f,\quad (X_2 X_3) = X_3 f
\]
und aus der Identität zwischen: $X_1 f$, $X_2 f$, $X_3 f$ ergiebt sich: $(X_1 X_3) = \lambda X_2 f$, wo $\lambda \neq 0$ ist und durch geeignete Wahl von $X_1 f$ gleich $2$ gemacht werden kann.

Ist die erste Derivirte der $G_3$ blos zweigliedrig, ist also die Determinante (48) null, ohne dass alle ihre zweireihigen Unterdeterminanten verschwinden, so hat die $G_3$ eine der beiden Zusammensetzungen (44) und (45), jedoch ist im ersten Falle $c \neq 0$. Welcher von beiden Fällen eintritt, das hängt davon ab, ob die $G_3$ zwei verschiedene invariante eingliedrige Untergruppen enthält oder nicht, das aber kann man durch rationale Operationen entscheiden.

Ist endlich die Derivirte der $G_3$ blos eingliedrig, so hat die $G_3$ entweder die Zusammensetzung (44) für $c = 0$ oder die Zusammensetzung (47), welche von beiden, das hängt wiederum davon ab, ob es in der $G_3$ zwei invariante eingliedrige Untergruppen giebt oder nur eine.

Ein sehr anschauliches Bild von den einzelnen Zusammensetzungen erhält man, wenn man die $\infty^2$ infinitesimalen Transformationen der Gruppe: $X_1 f$, $X_2 f$, $X_3 f$ als Punkte einer Ebene deutet und sich nun
\Folio{718}{Kapitel 28}{lie-III-later}{\PrintNumber{718}{718}}für jede einzelne der gefundenen Zusammensetzungen die Figuren aufzeichnet, die durch ihre zweigliedrigen Untergruppen und durch ihre invarianten Untergruppen gebildet werden. Für die Zusammensetzung (43) erhält man da als Bilder der zweigliedrigen Untergruppen die $\infty^1$ Tangenten eines nicht ausgearteten Kegelschnitts, der bei der adjungirten Gruppe invariant bleibt (s. \mbox{\hyperlink{lie-tg-III-de-S-13}{S.~13}} ff.). In den übrigen Fällen werden die zweigliedrigen Untergruppen entweder durch zwei Büschel von Geraden abgebildet (im Falle (44) für $c \neq 1$) oder durch ein Geradenbüschel (im Falle (45) und im Falle (47)) oder es ist endlich jede Gerade der Ebene das Bild einer zweigliedrigen Untergruppe (in den Fällen (44) für $c = 1$ und (47)). Die nähere Ausführung überlassen wir dem Leser.

\medskip

Wir wollen jetzt noch eine zweite Methode angeben, die zur Bestimmung aller möglichen Zusammensetzungen einer dreigliedrigen Gruppe führt.

Ist:
\hypertarget{lie-tg-III-de-Kap-28-Eq-49}{}
\begin{equation}\tag{49}
(\Xi_i \Xi_k) = \sum_{1}^{3}{}^{s} c_{iks} \Xi_s f \range{i, k = 1, 2, 3;\; k \equiv i + 1 \;\mathrm{mod.}\; 3}
\end{equation}
die Zusammensetzung einer dreigliedrigen Gruppe $G_3$ und setzen wir:
\[
\sum x_i \Xi_i f = Xf,\quad \sum y_k \Xi_k f = Yf,
\]
unter den $x$ und $y$ Parameter verstanden, so erhält $(XY)$ die Form: $\Sigma z_s \Xi_s f$, wo:
\hypertarget{lie-tg-III-de-Kap-28-Eq-50}{}
\begin{equation}\tag{50}
z_s = \begin{vmatrix}
c_{12s} & c_{23s} & c_{31s} \\
x_3 & x_1 & x_2 \\
y_3 & y_1 & y_2
\end{vmatrix}
\range{s = 1, 2, 3}
\end{equation}
ist. Deuten wir daher die $x$, $y$, $z$ als homogene Punktcoordinaten einer Ebene, so ist klar, dass die Zusammensetzung unsrer $G_3$ in dieser Ebene eine gewisse Reciprocität bestimmt, denn durch \hyperlink{lie-tg-III-de-Kap-28-Eq-50}{(50)} wird jeder Geraden, die die Liniencoordinaten: $u_1 : u_2 : u_3$ besitzt, der Punkt:
\hypertarget{lie-tg-III-de-Kap-28-Eq-50p}{}
\begin{equation}\tag{50$'$}
z_s = c_{12s} u_3 + c_{23s} u_1 + c_{31s} u_2 \range{s = 1, 2, 3}
\end{equation}
zugeordnet.

Wir können unsre Reciprocität auch durch eine einzige Gleichung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-50pp}{}
\begin{equation}\tag{50$''$}
\sum_{1}^{3}{}^{s} (c_{12s} u_3 + c_{23s} u_1 + c_{31s} u_2) v_s = 0
\end{equation}
zwischen Liniencoordinaten darstellen; diese Gleichung aber können wir in bekannter Weise auf die Form bringen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-50ppp}{}
\begin{equation}\tag{50$'''$}
P + G = 0,
\end{equation}
\Folio{719}{Kapitel 28}{lie-III-later}{\PrintNumber{719}{719}}wo $P = 0$ ein Polarsystem darstellt und $G$ die Reciprocität, die durch eine gewisse Gerade bestimmt wird. In der That ergiebt sich:
\hypertarget{lie-tg-III-de-Kap-28-Eq-51}{}
\begin{equation}\tag{51}
P = \sum \bigl\{ c_{ikj} u_j v_j + \tfrac{1}{2}(c_{kjk} + c_{jii})(u_i v_k + u_k v_i) \bigr\},
\end{equation}
wo $i$, $k$, $j$ irgend eine cyklische Permutation der Zahlen $1$, $2$, $3$ ist. Andrerseits ergiebt sich:
\hypertarget{lie-tg-III-de-Kap-28-Eq-52}{}
\begin{equation}\tag{52}
G = \frac{1}{2} \begin{vmatrix}
c_{122} + c_{133} & c_{233} + c_{211} & c_{311} + c_{322} \\
v_1 & v_2 & v_3 \\
u_1 & u_2 & u_3
\end{vmatrix}.
\end{equation}
Es handelt sich jetzt noch darum, festzustellen, welche besondern Eigenschaften unsre Reciprocität besitzt.

Die Jacobische Identität liefert drei Relationen zwischen den $c_{iks}$, die sich folgendermassen schreiben lassen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-53}{}
\begin{equation}\tag{53}
\left\{\begin{gathered}
c_{12s}(c_{311} + c_{322}) + c_{23s}(c_{122} + c_{133}) + c_{31s}(c_{233} + c_{211}) = 0 \\
\range{s = 1, 2, 3}.
\end{gathered}\right.
\end{equation}
Ist nun zunächst die Determinante (48) nicht gleich Null, so sind diese Gleichungen mit den drei Relationen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-54}{}
\begin{equation}\tag{54}
c_{311} + c_{322} = c_{122} + c_{133} = c_{233} + c_{211} = 0
\end{equation}
äquivalent; die Reciprocität $(50''')$ reducirt sich daher auf das Polarsystem: $P = 0$, das wegen \hyperlink{lie-tg-III-de-Kap-28-Eq-54}{(54)} zur Determinante eben die Determinante (48) hat, das also sicher das Polarsystem einer nicht ausgearteten Curve zweiter Klasse ist. Bringen wir die betreffende Curve zweiter Klasse durch eine lineare homogene Transformation der Liniencoordinaten auf die Form: $u_1 u_3 - u_2^2 = 0$, so erhält unsre Reciprocität die Form:
\[
u_1 v_3 + u_3 v_1 - 2 u_2 v_2 = 0,
\]
woraus sich durch Vergleichung mit $(50'')$ ergiebt, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-49}{(49)} die bekannte Form:
\[
(\Xi_1 \Xi_2) = \Xi_1 f,\quad (\Xi_1 \Xi_3) = 2 \Xi_2 f,\quad (\Xi_2 \Xi_3) = \Xi_3 f
\]
annehmen.

Ist jetzt zweitens die Determinante (48) gleich Null, so ist: $P = 0$ stets das Polarsystem einer ausgearteten Curve zweiter Klasse. Sind nämlich die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-54}{(54)} erfüllt, so ist eben (48) die Determinante des Polarsystems, das Polarsystem ist also sicher ausgeartet. Sind andrerseits die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-54}{(54)} nicht erfüllt, so verschwindet die Gerade:
\hypertarget{lie-tg-III-de-Kap-28-Eq-55}{}
\begin{equation}\tag{55}
u_1 : u_2 : u_3 = c_{122} + c_{133} : c_{233} + c_{211} : c_{311} + c_{322}
\end{equation}
nicht identisch. Aus (53) geht aber hervor, dass dieser Geraden in der Reciprocität $(50'')$ ein identisch verschwindender Punkt entspricht.
\Folio{720}{Kapitel 28}{lie-III-later}{\PrintNumber{720}{720}}Da nun die Gerade (55) $G$ identisch gleich Null macht, so ist klar, dass ihr auch in dem Polarsysteme: $P = 0$ ein identisch verschwindender Punkt entspricht, dass also dieses Polarsystem ausgeartet ist.

Das ausgeartete Polarsystem: $P = 0$ kann durch eine lineare homogene Transformation der Liniencoordinaten entweder auf die Form: $u_1 v_2 + u_2 v_1 = 0$ oder auf die Form: $u_1 v_1 = 0$ gebracht werden, wenn es nicht überhaupt identisch verschwindet. Verschwindet die Gerade (55) nicht identisch, so genügt sie im ersten Falle nothwendig den Gleichungen: $u_1 = u_2 = 0$, im zweiten der Gleichung: $u_1 = 0$, im dritten Falle bleibt sie beliebig. Wir können aber die Liniencoordinaten in jedem Falle so wählen, dass unsre Gerade (55) die Gleichungen: $u_1 = u_2 = 0$ erfüllt. Hieraus ergiebt sich, dass unsre Reciprocität $(50'')$ stets auf eine der vier Formen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-56}{}
\begin{equation}\tag{56}
\left\{\begin{aligned}
u_1 v_2 + u_2 v_1 + c(u_1 v_2 - u_2 v_1) &= 0 \\
u_1 v_1 + c'(u_1 v_2 - u_2 v_1) &= 0 \\
u_1 v_2 - u_2 v_1 &= 0 \\
0 &= 0
\end{aligned}\right.
\end{equation}
gebracht werden kann. Hier ist der Parameter $c$ wesentlich, $c'$ dagegen kann, wenn es nicht verschwindet, durch geeignete Wahl der Liniencoordinaten gleich 1 gemacht werden.

Durch Vergleichung von \hyperlink{lie-tg-III-de-Kap-28-Eq-56}{(56)} mit $(50'')$ erhält man jetzt ohne Weiteres die noch fehlenden Zusammensetzungen dreigliedriger Gruppen und zwar im Wesentlichen in der Form des \mbox{\hyperlink{lie-tg-III-de-Thm-64}{Theorems~64}}.

Endlich wollen wir noch kurz eine dritte Methode besprechen, die zwar weniger elementar, dafür aber um so weittragender ist.

Jede dreigliedrige Gruppe von Punkttransformationen oder Berührungstransformationen lässt sich als eine Gruppe von homogenen Berührungstransformationen schreiben. Ihre infinitesimalen Transformationen sind dann durch ihre charakteristischen Functionen:
\[
H_k(x_1, x_2 \ldots,\; p_1, p_2 \ldots) \range{k = 1, 2, 3}
\]
bestimmt, wo die $H_k$ homogen von erster Ordnung in den $p$ sind und wo die Relationen:
\[
(H_i H_k) = \sum_{1}^{3}{}^{s} c_{iks} H_s \range{i, k = 1, 2, 3}
\]
die Zusammensetzung der Gruppe bestimmen (s. Abschn. II, Kap. 18).

Die drei Functionen: $H_1, H_2, H_3$ bestimmen nun eine homogene Functionengruppe (a. a. O. S.~213), die augenscheinlich höchstens dreigliedrig ist und deren Functionen nicht alle homogen von nullter
\Folio{721}{Kapitel 28}{lie-III-later}{\PrintNumber{721}{721}}Ordnung in den $p$ sind. Eingliedrig kann diese Functionengruppe nicht sein, denn sonst könnte sie nicht drei homogene Functionen erster Ordnung: $H_1, H_2, H_3$ enthalten, zwischen denen keine lineare Relation: $\Sigma c_k H_k = 0$ mit constanten Coefficienten besteht. Ist sie zweigliedrig, so kann sie, wenn man noch die Veränderlichen durch eine homogene Berührungstransformation in geeigneter Weise wählt, auf eine der beiden kanonischen Formen: $p_1, x_1$ und $p_1, x_2$ gebracht werden. Demnach erhalten die charakteristischen Functionen: $H_1, H_2, H_3$ unsrer Gruppe von homogenen Berührungstransformationen in den neuen Veränderlichen entweder die Form:
\[
H_k = \varphi_k(x_1) p_1 \range{k = 1, 2, 3}
\]
oder die Form:
\[
H_k = \varphi_k(x_2) p_1 \range{k = 1, 2, 3},
\]
das aber sind offenbar Gruppen von Punkttransformationen, und zwar die erste auf der Geraden, die zweite in der Ebene.

Bestimmen $H_1, H_2, H_3$ eine dreigliedrige homogene Functionengruppe, so kann die eine der drei kanonischen Formen:
\[
p_1, x_1, p_2;\quad p_1, x_1, x_2;\quad p_1, x_2, x_3
\]
erhalten. Im ersten Falle ist: $H_1, H_2, H_3$ eine dreigliedrige Gruppe von homogenen Berührungstransformationen der Ebene, diese Gruppe ist aber nach Abschn. II, S. 410, Theor. 65 reducibel und kann daher durch eine homogene Berührungstransformation in eine Gruppe von Punkttransformationen der Ebene übergeführt werden. Im zweiten Falle ist: $H_1, H_2, H_3$ schon von selbst eine Gruppe von Punkttransformationen der Ebene. Im dritten Falle endlich sind alle $(H_i H_k) = 0$.

Wir haben daher den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{16} \textit{Jede dreigliedrige Gruppe von homogenen Berührungstransformationen, deren infinitesimale Transformationen nicht paarweise vertauschbar sind, kann durch eine homogene Berührungstransformation entweder in eine Gruppe von Punkttransformationen auf der Geraden oder in eine Gruppe von Punkttransformationen der Ebene übergeführt werden.}

Da wir nun alle dreigliedrigen Gruppen von Punkttransformationen auf der Geraden und in der Ebene kennen (s. \mbox{\hyperlink{lie-tg-III-de-S-6}{S.~6}} und \mbox{\hyperlink{lie-tg-III-de-S-57}{S.~57}}), so können wir sofort alle Zusammensetzungen hinschreiben, die bei dreigliedrigen Gruppen vorkommen. Wir finden natürlich so dieselben Zusammensetzungen wie früher.

Die vorstehenden Entwicklungen leisten übrigens noch mehr, sie zeigen nämlich, dass der folgende Satz gilt:

\par\Needspace{4\baselineskip}
\Folio{722}{Kapitel 28}{lie-III-later}{\PrintNumber{722}{722}}
\LieSatz{lie-tg-III-de}{28}{17} \textit{Ist: $H_1 \ldots H_r$ eine $r$-gliedrige Gruppe von homogenen Berührungstransformationen, deren infinitesimale Transformationen nicht paarweise vertauschbar sind, und ist die Gliederzahl der durch $H_1 \ldots H_r$ bestimmten homogenen Functionengruppe kleiner als vier, so lässt sich die Gruppe: $H_1 \ldots H_r$ durch eine homogene Berührungstransformation in eine Gruppe von homogenen Berührungstransformationen einer Geraden oder einer Ebene überführen.}

Da wir nun früher alle Gruppen von homogenen Berührungstransformationen auf der Geraden und in der Ebene bestimmt haben, so können wir sofort auch alle Zusammensetzungen angeben, die eine $r$-gliedrige Gruppe von der hier besprochenen Beschaffenheit haben kann.

Die Theorie der homogenen Functionengruppen ist überhaupt ein mächtiges Hülfsmittel zur Ableitung derartiger allgemeiner Sätze, doch wollen wir es bei den mitgetheilten bewenden lassen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{137}

Wir wenden uns jetzt zur Bestimmung aller Zusammensetzungen, die eine viergliedrige Gruppe $G_4$ haben kann.

Unsre $G_4$ enthält sicher dreigliedrige Untergruppen. Enthält sie nun insbesondere eine nicht invariante $G_3$: $X_1 f, X_2 f, X_3 f$, so hat sie nach Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}} entweder die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{gathered}
\begin{aligned}
(X_1 X_2) &= X_1 f + \alpha X_4 f \\
(X_1 X_3) &= 2 X_2 f + \beta X_4 f \\
(X_2 X_3) &= X_3 f + \gamma X_4 f \\
(X_i X_4) &= \lambda_i X_4 f
\end{aligned} \\
\range{i = 1, 2, 3}
\end{gathered}\right.
\end{equation}
oder die $G_3$ enthält eine zweigliedrige invariante Untergruppe, die in einer invarianten dreigliedrigen Untergruppe $\Gamma_3$ der $G_4$ steckt. Im zweiten Falle ist die $G_4$ sicher integrabel, denn die dreigliedrige invariante Untergruppe $\Gamma_3$ enthält eine zweigliedrige invariante Untergruppe und ist daher sicher integrabel, also ist es auch die $G_4$ (vgl. \mbox{\hyperlink{lie-tg-III-de-S-680}{S.~680}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-6}{Satz~6}}). Im ersten Falle führen wir zunächst: $X_2 f + \frac{1}{2} \beta X_4 f$ als neues $X_2 f$ ein und erreichen dadurch, dass $\beta = 0$ wird. Sodann bilden wir die Identität zwischen $X_1 f, X_3 f, X_4 f$ und bekommen: $\lambda_2 = 0$. Nunmehr liefern die Identitäten zwischen: $X_1 f, X_2 f, X_4 f$ und zwischen: $X_2 f, X_3 f, X_4 f$ sofort: $\lambda_1 = \lambda_3 = 0$. Endlich führen wir noch: $X_1 f + \alpha X_4 f$ als neues $X_1 f$ und $X_3 f + \gamma X_4 f$ als neues $X_3 f$ ein, dann erhalten wir die Zusammensetzung:
\Folio{723}{Kapitel 28}{lie-III-later}{\PrintNumber{723}{723}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-58}{}
\begin{equation}\tag{58}
\left\{\begin{gathered}
(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f \\
(X_1 X_4) = (X_2 X_4) = (X_3 X_4) = 0.
\end{gathered}\right.
\end{equation}
Es ist das offenbar eine viergliedrige nicht integrable Gruppe.

Wir wissen jetzt, dass jede $G_4$, die eine nicht invariante $G_3$ enthält, entweder integrabel ist oder die Zusammensetzung (58) besitzt. Andrerseits lässt sich leicht zeigen, dass jede $G_4$, die lauter invariante $G_3$ enthält, integrabel ist. In der That, nach Abschn. I, S. 593, Theor. 106 gehört jede eingliedrige Untergruppe der $G_4$ mindestens einer dreigliedrigen Untergruppe der $G_4$ an; die $G_4$ enthält mithin sicher zwei verschiedene dreigliedrige Untergruppen $G_3$ und $\Gamma_3$. Diese beiden Untergruppen sind in unserm Falle in der $G_4$ invariant, die zweigliedrige Untergruppe, die sie gemein haben (a. a. O. S.~211, Satz~7 und S.~264, Satz~10) ist daher ebenfalls in der $G_4$ invariant. Hieraus aber folgt, dass die beiden invarianten Untergruppen $G_3$ und $\Gamma_3$ der $G_4$ integrabel sind, die $G_4$ ist mithin selbst integrabel. Demnach gilt der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{18} \textit{Jede nicht integrable viergliedrige Gruppe hat die Zusammensetzung (58).}

Da die Derivirte einer integrabeln $G_4$ höchstens dreigliedrig ist und da andrerseits die Derivirte einer $G_4$ von der Zusammensetzung (58) gerade dreigliedrig ist, so ergiebt sich zugleich der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{19} \textit{Die erste Derivirte einer viergliedrigen Gruppe ist höchstens dreigliedrig.}

Bevor wir zu den integrabeln viergliedrigen Gruppen übergehen, wollen wir noch einige Betrachtungen einschalten, wir wollen nämlich direct die Zusammensetzungen aller viergliedrigen Gruppen bestimmen, die eine dreigliedrige einfache Gruppe enthalten. Diese Gruppen sind natürlich nicht integrabel, wir finden also auf diesem Wege keine neuen Gruppen, dafür ist aber die Methode, von der wir Gebrauch machen, äusserst fruchtbar; sie kann auch bei der Behandlung der fünf- und der sechsgliedrigen nicht integrabeln Gruppen gute Dienste leisten.

Es sei $G_4$ eine viergliedrige Gruppe, die eine dreigliedrige einfache Gruppe $G_3$ enthält; dann können wir annehmen, dass diese $G_3$ von $X_1 f, X_2 f, X_3 f$ erzeugt ist und dass die Relationen:
\[
(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f
\]
bestehen. Wäre nun die $G_3$ nicht in der $G_4$ invariant, so müsste sie (vgl. \mbox{\hyperlink{lie-tg-III-de-S-694}{S.~694}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-13}{Satz~13}} und \mbox{\hyperlink{lie-tg-III-de-S-696}{S.~696}}) eine zweigliedrige invariante Untergruppe enthalten, was nicht der Fall ist. Die $G_3$ ist somit in der $G_4$ invariant. Bilden wir daher die $\infty^3$ infinitesimalen Transformationen: $\Sigma e_k X_k f$ als Punkte in einem gewöhnlichen dreifach ausgedehnten Raume ab, so bleibt die Ebene: $e_4 = 0$, die das Bild der $G_3$ ist, bei der Adjungirten: $E_1 f \ldots E_4 f$ der $G_4$ invariant.

\Folio{724}{Kapitel 28}{lie-III-later}{\PrintNumber{724}{724}}
\begin{kleindruck}
Nun transformirt die Gruppe: $E_1 f, E_2 f, E_3 f$ die Punkte der Ebene: $e_4 = 0$ durch eine dreigliedrige projective Gruppe, die offenbar mit der Adjungirten der $G_3$ zusammenfällt, sie lässt also in dieser Ebene einen isolirten nicht ausgearteten Kegelschnitt invariant (s. \mbox{\hyperlink{lie-tg-III-de-S-13}{S.~13}} ff.). Andrerseits ist die Gruppe: $E_1 f, E_2 f, E_3 f$ in der Adjungirten der $G_4$ invariant, demnach muss der besprochene Kegelschnitt bei der ganzen Adjungirten der $G_4$, also auch bei $E_4 f$ invariant bleiben (s. Abschn. I, S. 586 f.). Da aber ein nicht ausgearteter Kegelschnitt nicht mehr als drei unabhängige infinitesimale projective Transformationen seiner Ebene gestattet (s. \mbox{\hyperlink{lie-tg-III-de-S-88}{S.~88}}, \mbox{\hyperlink{lie-tg-III-de-Kap-5-Satz-2}{Satz~2}}), so muss es unter den $\infty^3$ infinitesimalen Transformationen: $\Sigma \lambda_k E_k f$ mindestens eine geben, die alle Punkte der Ebene: $e_4 = 0$ in Ruhe lässt. Berücksichtigt man schliesslich, dass: $E_1 f, E_2 f, E_3 f$ die Punkte der Ebene: $e_4 = 0$ dreigliedrig transformiren, so erkennt man, dass sich $X_4 f$ so wählen lässt, dass $E_4 f$ jeden Punkt der Ebene: $e_4 = 0$ in Ruhe lässt.

Ist $X_4 f$ in der angegebenen Weise gewählt, so hat $E_4 f$, das ja auch noch den Punkt: $e_1 = e_2 = e_3 = 0$ invariant lässt (s. \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}}) offenbar die Form:
\[
E_4 f = \varrho \left( e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3} \right),
\]
es bestehen also drei Relationen von der Gestalt:
\[
(X_i X_4) = \varrho X_i f \range{i = 1, 2, 3}.
\]
Die Identität zwischen: $X_1 f, X_2 f, X_4 f$ liefert aber sofort $\varrho = 0$, also ergiebt sich, dass jede viergliedrige Gruppe, die eine dreigliedrige einfache Gruppe enthält, die Zusammensetzung (58) besitzt.

Um alle nicht integrabeln viergliedrigen Gruppen zu finden, müsste man jetzt noch die unter ihnen aufsuchen, die keine dreigliedrige einfache Gruppe enthalten. Man würde natürlich finden, dass es keine Gruppen dieser Art giebt, aber die dazu erforderlichen Ueberlegungen würden auf eine Wiederholung des auf \mbox{\hyperlink{lie-tg-III-de-S-722}{S.~722}} Gesagten hinauskommen, wir gehen daher nicht auf sie ein.
\end{kleindruck}

Wir haben jetzt noch die Zusammensetzungen aller viergliedrigen integrabeln Gruppen zu bestimmen; dabei ist es vortheilhaft, zunächst alle die Gruppen auszuschliessen, die eine dreigliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen enthalten, und diese Gruppen nachher für sich zu behandeln.

\textit{Es sei $G_4$ eine viergliedrige integrable Gruppe, die keine dreigliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen enthält.} Die erste Derivirte der $G_4$ ist dann ebenfalls integrabel und zwar kann sie offenbar nur drei-, zwei- oder eingliedrig sein. Diese drei Fälle müssen wir daher der Reihe nach behandeln.

Ist die erste Derivirte der $G_4$ \textit{dreigliedrig}, so können wir annehmen, dass sie von $X_1 f, X_2 f, X_3 f$ erzeugt wird, und dass ihre Zusammensetzung eine der Normalformen: (44), (45) und (47) des Theorems
\Folio{725}{Kapitel 28}{lie-III-later}{\PrintNumber{725}{725}}64, \mbox{\hyperlink{lie-tg-III-de-S-715}{S.~715}} f. besitzt. Von diesen drei Fällen kann aber, wie sich zeigen lässt, nur der dritte vorkommen.

In der That, tritt einer der beiden ersten Fälle ein, so hat die Gruppe: $X_1 f, X_2 f, X_3 f$ eine Zusammensetzung von der Form:
\[
(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = c \varepsilon X_1 f + c X_2 f,
\]
wo $\varepsilon$ für $c \neq 1$ stets verschwindet und für $c = 1$ entweder $= 0$ oder $= 1$ ist. Für $c \neq 0$ ist hier die Gruppe: $X_1 f, X_2 f$ die zweite Derivirte der $G_4$ und als solche in der $G_4$ invariant. Andrerseits sind für $c = 0$ offenbar $X_1 f$ und $X_2 f$ die beiden einzigen invarianten eingliedrigen Untergruppen der ersten Derivirten der $G_4$, die Gruppe: $X_1 f, X_2 f$ ist demnach auch dann in der $G_4$ invariant. Hieraus folgt, dass unter allen Umständen Relationen von der Form:
\[
(X_1 X_4) = \lambda X_1 f + \mu X_2 f,\quad (X_2 X_4) = \nu X_1 f + \varrho X_2 f
\]
bestehen. Da nun aber die erste Derivirte der $G_4$ dreigliedrig sein soll, so darf $(X_3 X_4)$ nicht von $X_3 f$ frei sein, wir können daher annehmen, dass es die Form:
\[
(X_3 X_4) = X_3 f + \alpha X_1 f + \beta X_2 f
\]
besitzt. Bilden wir jetzt die Identitäten zwischen $X_1 f, X_3 f, X_4 f$ und zwischen $X_2 f, X_3 f, X_4 f$ und berücksichtigen wir das eine Mal blos den Factor von $X_1 f$, das andre Mal blos den von $X_2 f$, so kommt:
\[
- 1 - \mu c \varepsilon = 0,\quad c \varepsilon \mu - c = 0,
\]
zwei Gleichungen, die wegen der Beziehung zwischen $\varepsilon$ und $c$ nicht mit einander verträglich sind. Demnach ist das Eintreten eines der beiden ersten Fälle wirklich ausgeschlossen.

Im dritten Falle hat die Gruppe: $X_1 f, X_2 f, X_3 f$ die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-59}{}
\begin{equation}\tag{59}
(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f,
\end{equation}
also ist $X_1 f$ die zweite Derivirte der $G_4$ und als solche in der $G_4$ invariant, das heisst es ist:
\hypertarget{lie-tg-III-de-Kap-28-Eq-60}{}
\begin{equation}\tag{60}
(X_1 X_4) = c X_1 f.
\end{equation}
Ferner sind die $\infty^1$ zweigliedrigen Gruppen: $X_1 f,\allowbreak{} a X_2 f + b X_3 f$ sämmtlich in der Gruppe: $X_1 f, X_2 f, X_3 f$ invariant, sie werden also bei der adjungirten Gruppe der $G_4$ höchstens eingliedrig transformirt; da sie überdies in dem ebenen Raume der $\infty^3$ infinitesimalen Transformationen der $G_4$ durch ein ebenes Büschel von Geraden abgebildet werden, so ist klar, dass mindestens eine unter ihnen auch in der $G_4$ invariant ist. Wir können uns nun, ohne dass die Relationen \hyperlink{lie-tg-III-de-Kap-28-Eq-59}{(59)} eine Aenderung erleiden, $X_2 f$ und $X_3 f$ so gewählt denken, dass gerade $X_1 f, X_2 f$ eine invariante Untergruppe der $G_4$ wird, und haben jetzt
\Folio{726}{Kapitel 28}{lie-III-later}{\PrintNumber{726}{726}}zur Bestimmung der Zusammensetzung unsrer $G_4$ noch zwei Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-61}{}
\begin{equation}\tag{61}
\left\{\begin{aligned}
(X_2 X_4) &= \alpha X_1 f + \beta X_2 f \\
(X_3 X_4) &= \gamma X_1 f + \delta X_2 f + \varepsilon X_3 f.
\end{aligned}\right.
\end{equation}
Hier darf weder $\beta$ noch $\varepsilon$ verschwinden, weil sonst die erste Derivirte unsrer $G_4$ nicht dreigliedrig wäre.

Da $\beta \neq 0$ ist, können wir es gleich $1$ machen. Ist das geschehen, so führen wir: $X_4 f - \alpha X_3 f + \gamma X_2 f$ als neues $X_4 f$ ein und erreichen so, dass $\alpha = \gamma = 0$ wird. Bilden wir sodann die Identität zwischen $X_2 f, X_3 f, X_4 f$ --- es ist das die einzige, die noch nicht von selbst erfüllt ist --- so kommt: $c - \varepsilon - 1 = 0$, also muss $c \neq 1$ sein und unsre Relationen \hyperlink{lie-tg-III-de-Kap-28-Eq-61}{(61)} haben nunmehr die Form:
\[
(X_2 X_4) = X_2 f,\quad (X_3 X_4) = \delta X_2 f + (c - 1) X_3 f \range{c \neq 1}.
\]
Führen wir endlich hier: $X_3 f + \lambda X_2 f$ als neues $X_3 f$ ein, so können wir, sobald $c \neq 2$ ist, durch geeignete Wahl von $\lambda$ bewirken, dass $\delta$ gleich Null wird. Ist aber $c = 2$ und $\delta \neq 0$, so führen wir $\delta X_2 f$ als neues $X_2 f$ und $\delta X_1 f$ als neues $X_1 f$ ein, wodurch $\delta = 1$ wird.

Wir finden demnach nur die beiden Zusammensetzungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\begin{aligned}
&(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f \\
&(X_1 X_4) = c X_1 f,\quad (X_2 X_4) = X_2 f,\quad (X_3 X_4) = (c - 1) X_3 f
\end{aligned} \\
\range{c \neq 1}
\end{gathered}\right.
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-28-Eq-63}{}
\begin{equation}\tag{63}
\left\{\begin{aligned}
&(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f \\
&(X_1 X_4) = 2 X_1 f,\quad (X_2 X_4) = X_2 f,\quad (X_3 X_4) = X_2 f + X_3 f.
\end{aligned}\right.
\end{equation}

Ist die erste Derivirte unsrer $G_4$ \textit{zweigliedrig}, so können wir annehmen, dass sie von $X_1 f$ und $X_2 f$ erzeugt ist. Sind $X_1 f$ und $X_2 f$ nicht vertauschbar, so ist die erste Derivirte der Gruppe: $X_1 f, X_2 f$ nothwendig in der $G_4$ invariant. Ist andrerseits $(X_1 X_2) = 0$, so wird die Schaar der $\infty^1$ eingliedrigen Gruppen: $a X_1 f + b X_2 f$ bei der Adjungirten der $G_4$ höchstens zweigliedrig transformirt und es bleibt daher mindestens eine von ihnen invariant. Wir können daher unter allen Umständen annehmen, dass $X_1 f$ in der $G_4$ invariant ist, dass also Relationen von der Form:
\begin{gather*}
(X_1 X_2) = \varepsilon X_1 f,\quad (X_1 X_3) = \alpha X_1 f,\quad (X_1 X_4) = \beta X_1 f \\
(X_2 X_3) = \lambda X_1 f + \mu X_2 f,\quad (X_2 X_4) = \lambda' X_1 f + \mu' X_2 f \\
(X_3 X_4) = \nu X_1 f + \varrho X_2 f
\end{gather*}
bestehen.

Wäre nun $\varepsilon \neq 0$, so ergäbe sich aus den Jacobischen Identitäten zwischen: $X_1 f, X_2 f, X_3 f$, zwischen: $X_1 f, X_2 f, X_4 f$ und zwischen:
\Folio{727}{Kapitel 28}{lie-III-later}{\PrintNumber{727}{727}}$X_1 f, X_3 f, X_4 f$ sofort: $\mu = \mu' = \varrho = 0$, die erste Derivirte unsrer $G_4$ wäre daher gegen unsre Voraussetzung blos eingliedrig. Demnach ist $\varepsilon = 0$. Ferner ist eine der infinitesimalen Transformationen: $a X_3 f + b X_4 f$ sicher mit $X_1 f$ vertauschbar, wir können also etwa $\alpha = 0$ setzen.

Verschwänden jetzt $\lambda$ und $\mu$ beide, so wäre $X_1 f, X_2 f, X_3 f$ eine dreigliedrige Untergruppe unsrer $G_4$, deren infinitesimale Transformationen paarweise vertauschbar wären. Diesen Fall haben wir aber vorläufig ausgeschlossen, also sind $\lambda$ und $\mu$ nicht beide gleich Null, wir können daher durch geeignete Wahl von $X_2 f$ und $X_3 f$ erreichen, dass $(X_2 X_3)$ entweder $= X_2 f$ oder $= X_1 f$ wird.

Im ersten Falle führen wir noch: $X_4 f - \mu' X_3 f + \varrho X_2 f$ als neues $X_4 f$ ein und erhalten so die Relationen:
\begin{align*}
(X_1 X_2) &= 0, & (X_1 X_3) &= 0, & (X_2 X_3) &= X_2 f \\
(X_1 X_4) &= \beta X_1 f, & (X_2 X_4) &= \lambda' X_1 f, & (X_3 X_4) &= \nu X_1 f.
\end{align*}
Die Identität zwischen $X_2 f, X_3 f, X_4 f$ --- die einzige, die noch nicht von selbst erfüllt ist --- liefert jetzt: $\lambda' = 0$. In Folge dessen kann $\beta$ nicht verschwinden, weil sonst $X_1 f, X_2 f$ und $X_4 f$ paarweise vertauschbar wären. Wir machen natürlich $\beta = 1$ und indem wir schliesslich noch $X_3 f - \nu X_1 f$ als neues $X_3 f$ einführen, finden wir die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-64}{}
\begin{equation}\tag{64}
\left\{\begin{aligned}
(X_1 X_2) &= 0,\quad & (X_1 X_3) &= 0,\quad & (X_2 X_3) &= X_2 f \\
(X_1 X_4) &= X_1 f,\quad & (X_2 X_4) &= 0,\quad & (X_3 X_4) &= 0.
\end{aligned}\right.
\end{equation}

Im zweiten Falle führen wir: $X_4 f - \lambda' X_3 f + \nu X_2 f$ als neues $X_4 f$ ein und erhalten die Relationen:
\begin{align*}
(X_1 X_2) &= 0, & (X_1 X_3) &= 0, & (X_2 X_3) &= X_1 f \\
(X_1 X_4) &= \beta X_1 f, & (X_2 X_4) &= \mu' X_2 f, & (X_3 X_4) &= \varrho X_2 f.
\end{align*}
Die Identität zwischen: $X_2 f, X_3 f, X_4 f$ liefert hier: $\mu' = \beta$. Natürlich darf $\beta$ nicht verschwinden, weil sonst $X_1 f, X_2 f, X_4 f$ paarweise vertauschbar wären, es kann somit gleich $1$ gemacht werden. Führen wir endlich noch $X_3 f - \varrho X_2 f$ als neues $X_3 f$ ein, so gelangen wir zu der Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-65}{}
\begin{equation}\tag{65}
\left\{\begin{aligned}
(X_1 X_2) &= 0,\quad & (X_1 X_3) &= 0,\quad & (X_2 X_3) &= X_1 f \\
(X_1 X_4) &= X_1 f,\quad & (X_2 X_4) &= X_2 f,\quad & (X_3 X_4) &= 0.
\end{aligned}\right.
\end{equation}

Ist die erste Derivirte unsrer $G_4$ \textit{eingliedrig}, so können wir annehmen, dass sie von $X_1 f$ erzeugt ist. Dann hängen alle sechs Ausdrücke $(X_i X_k)$ nur von $X_1 f$ ab, wir können daher $X_2 f$ und $X_3 f$ so wählen, dass:
\[
(X_1 X_2) = 0,\quad (X_1 X_3) = 0
\]
\Folio{728}{Kapitel 28}{lie-III-later}{\PrintNumber{728}{728}}wird. Offenbar darf jetzt $(X_2 X_3)$ nicht verschwinden, weil sonst $X_1 f, X_2 f, X_3 f$ paarweise vertauschbar wären, wir können daher $(X_2 X_3) = X_1 f$ setzen, während
\[
(X_1 X_4) = \alpha X_1 f,\quad (X_2 X_4) = \beta X_1 f,\quad (X_3 X_4) = \gamma X_1 f
\]
ist. Nunmehr liefert die Identität zwischen $X_2 f, X_3 f, X_4 f$ die Gleichung: $\alpha = 0$ und überdies können wir, indem wir: $X_4 f - \beta X_3 f + \gamma X_2 f$ als neues $X_4 f$ einführen, auch $\beta = \gamma = 0$ machen. Demnach würde unsre $G_4$ die drei paarweise vertauschbaren infinitesimalen Transformationen: $X_1 f, X_2 f, X_4 f$ enthalten, was nicht der Fall sein darf. Wir sehen hieraus, dass unter der gemachten Voraussetzung die erste Derivirte unsrer $G_4$ nicht eingliedrig sein kann.

Nachdem wir die Zusammensetzungen aller integrabeln $G_4$ bestimmt haben, die keine dreigliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen enthalten, brauchen wir nur noch die Zusammensetzungen aller $G_4$ aufzusuchen, die eine derartige Untergruppe enthalten.

Bevor wir diese Gruppen bestimmen, wollen wir einen allgemeinen Satz beweisen, der sich ohne Weiteres auf sie anwenden lässt. Der Satz lautet:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{20} \textit{Enthält eine $r$-gliedrige Gruppe, deren infinitesimale Transformationen nicht alle paarweise vertauschbar sind, eine $(r - 1)$-gliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen, so enthält sie stets auch eine invariante $(r - 1)$-gliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen, überdies ist sie integrabel.}

In der That, es sei: $X_1 f \ldots X_r f$ oder $G_r$ die betreffende $r$-gliedrige Gruppe und: $X_1 f \allowbreak{}\ldots X_{r-1} f$ oder $G_{r-1}$ sei die $(r - 1)$-gliedrige Untergruppe, deren infinitesimale Transformationen paarweise vertauschbar sind, es sei also:
\[
(X_i X_k) = 0 \range{i, k = 1 \ldots r - 1}.
\]
Ist die $G_{r-1}$ nicht schon selbst in der $G_r$ invariant, so giebt es in der $G_r$ $\infty^1$ mit $G_{r-1}$ gleichberechtigte Untergruppen, die von der Adjungirten der $G_r$ entweder zwei- oder dreigliedrig transformirt werden (s. Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}}). Hier aber kann blos der erste dieser beiden Fälle eintreten, da die dreigliedrige allgemeine projective Gruppe einer einfach ausgedehnten Mannigfaltigkeit augenscheinlich nicht mit unsrer $G_r$ isomorph ist. Demnach haben die $\infty^1$ mit $G_{r-1}$ gleichberechtigten Untergruppen der $G_r$ nach dem angeführten Theorem eine in der $G_r$ invariante $(r - 2)$-gliedrige Untergruppe, etwa $X_1 f$
\Folio{729}{Kapitel 28}{lie-III-later}{\PrintNumber{729}{729}}$\ldots X_{r-2} f$ gemein, die ihrerseits in einer $(r - 1)$-gliedrigen invarianten Untergruppe der $G_r$, etwa in: $X_1 f \allowbreak{}\ldots X_{r-2} f,\allowbreak{} X_r f$ steckt. Dann aber lassen sich (s. \mbox{\hyperlink{lie-tg-III-de-S-687}{S.~687}}) die $\infty^1$ mit $G_{r-1}$ gleichberechtigten Untergruppen der $G_r$ in der Form: $X_1 f \allowbreak{}\ldots X_{r-2} f,\allowbreak{} X_{r-1} f + \lambda X_r f$ darstellen und da die alle mit der $G_{r-1}$ gleichzusammengesetzt sind, so ist nothwendig:
\[
(X_1 X_r) = (X_2 X_r) = \cdots = (X_{r-2} X_r) = 0,
\]
das heisst die $G_r$ enthält eine invariante $(r - 1)$-gliedrige Untergruppe: $X_1 f \allowbreak{}\ldots X_{r-2} f,\allowbreak{} X_r f$, deren infinitesimale Transformationen paarweise vertauschbar sind.

Damit ist der erste Theil des \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-20}{Satzes~20}} bewiesen. Der zweite Theil aber, dass die $G_r$ integrabel ist, folgt einfach daraus, dass die infinitesimalen Transformationen der ersten Derivirten der $G_r$ nothwendig paarweise vertauschbar sind.

Wir kehren jetzt wieder zu dem besonderen Falle: $r = 4$ zurück. Auf Grund von \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-20}{Satz~20}} sind wir sicher, dass jede $G_4$ von der verlangten Beschaffenheit eine Zusammensetzung von der folgenden Form besitzt:
\hypertarget{lie-tg-III-de-Kap-28-Eq-66}{}
\begin{equation}\tag{66}
\left\{\begin{gathered}
\begin{aligned}
&(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = 0 \\
&(X_i X_4) = c_{i1} X_1 f + c_{i2} X_2 f + c_{i3} X_3 f
\end{aligned} \\
\range{i = 1, 2, 3}.
\end{gathered}\right.
\end{equation}
Deuten wir nun die $\infty^3$ infinitesimalen Transformationen $\Sigma e_k X_k f$ unsrer $G_4$ als Punkte in einem ebenen $R_3$ und denken wir uns diesen $R_3$ durch die Adjungirte: $E_1 f \ldots E_4 f$ der $G_4$ transformirt, so ist klar, dass die Ebene $e_4 = 0$ invariant bleibt. $E_1 f, E_2 f, E_3 f$ lassen sogar alle Punkte dieser Ebene in Ruhe und höchstens:
\[
E_4 f = \sum_{js}^{1, 2, 3} c_{js} e_j \frac{\partial f}{\partial e_s}
\]
transformirt die Punkte der bewussten Ebene wirklich.

Um die Zusammensetzung (66) auf möglichst einfache Normalformen zu bringen, ist es nur nöthig, als neue $X_1 f, X_2 f, X_3 f$ solche drei unabhängige aus: $X_1 f, X_2 f, X_3 f$ linear abgeleitete infinitesimale Transformationen einzuführen, dass die Ausdrücke $(X_i X_4)$ möglichst einfach werden. Das aber kommt einfach darauf hinaus, die Form von $E_4 f$ durch eine lineare homogene Transformation von $e_1, e_2, e_3$ möglichst zu vereinfachen; denn aus den Coefficienten von $E_4 f$ kann man jederzeit die Form der Ausdrücke $(X_i X_4)$ ablesen. Die Zurückführung von $E_4 f$ auf seine einfachsten Normalformen haben wir aber
\Folio{730}{Kapitel 28}{lie-III-later}{\PrintNumber{730}{730}}schon früher geleistet, als wir alle Typen von linearen homogenen Gruppen in drei Veränderlichen bestimmten. Wir brauchen daher aus der Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-116}{S.~116}} ff. nur alle darin enthaltenen Typen von eingliedrigen Gruppen zu entnehmen, dann können wir sofort alle Typen von $G_4$ von der Zusammensetzung (66) angeben.

Als Normalformen von $E_4 f$ erhalten wir auf diese Weise die folgenden sechs:
\begin{align*}
&e_1 \frac{\partial f}{\partial e_1} + a e_2 \frac{\partial f}{\partial e_2} + c e_3 \frac{\partial f}{\partial e_3}, \\
&e_3 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + c \left(e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3}\right) \\
&e_3 \frac{\partial f}{\partial e_1} + e_1 \frac{\partial f}{\partial e_2} \\
&e_3 \frac{\partial f}{\partial e_1} + e_1 \frac{\partial f}{\partial e_2} + e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3} \\
&e_3 \frac{\partial f}{\partial e_2}, \quad e_3 \frac{\partial f}{\partial e_2} + e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3},
\end{align*}
wo wir, um nicht zu viele Fälle unterscheiden zu müssen, in der ersten Normalform drei, die auf \mbox{\hyperlink{lie-tg-III-de-S-119}{S.~119}} getrennt aufgeführt sind, in eine zusammengezogen haben. Ausserdem ist noch der Fall zu berücksichtigen, dass $E_4 f$ identisch verschwindet. Entsprechend diesen Normalformen von $E_4 f$ ergeben sich nun die folgenden Normalformen der Zusammensetzung (66):
\hypertarget{lie-tg-III-de-Kap-28-Eq-67}{}
\begin{equation}\tag{67}
\boxed{\begin{gathered}
(X_1 X_4) = X_1 f,\quad (X_2 X_4) = a X_2 f,\quad (X_3 X_4) = c X_3 f,\quad (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-de-Kap-28-Eq-68}{}
\begin{equation}\tag{68}
\boxed{\begin{gathered}
(X_1 X_4) = c X_1 f,\; (X_2 X_4) = (1 + c) X_2 f,\; (X_3 X_4) = X_1 f + c X_3 f,\; (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-de-Kap-28-Eq-69}{}
\begin{equation}\tag{69}
\boxed{\begin{gathered}
(X_1 X_4) = X_2 f,\quad (X_2 X_4) = 0,\quad (X_3 X_4) = X_1 f,\quad (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-de-Kap-28-Eq-70}{}
\begin{equation}\tag{70}
\boxed{\begin{gathered}
(X_1 X_4) = X_1 f + X_2 f,\; (X_2 X_4) = X_2 f,\; (X_3 X_4) = X_1 f + X_3 f,\; (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-de-Kap-28-Eq-71}{}
\begin{equation}\tag{71}
\boxed{(X_1 X_4) = 0,\; (X_2 X_4) = 0,\; (X_3 X_4) = X_2 f,\; (X_i X_k) = 0 \range{i,\, k = 1,\, 2,\, 3}}
\end{equation}
\hypertarget{lie-tg-III-de-Kap-28-Eq-72}{}
\begin{equation}\tag{72}
\boxed{\begin{gathered}
(X_1 X_4) = X_1 f,\; (X_2 X_4) = X_2 f,\; (X_3 X_4) = X_2 f + X_3 f,\; (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-de-Kap-28-Eq-73}{}
\begin{equation}\tag{73}
\boxed{(X_1 X_4) = 0,\; (X_2 X_4) = 0,\; (X_3 X_4) = 0,\; (X_i X_k) = 0 \range{i,\, k = 1,\, 2,\, 3}}\,.
\end{equation}

\Folio{731}{Kapitel 28}{lie-III-later}{\PrintNumber{731}{731}}
Es wäre schliesslich noch zu untersuchen, ob etwa eine unter diesen sieben Zusammensetzungen überflüssig ist. Man kann sich aber leicht überzeugen, dass keine überflüssig ist. In der That, eine $G_4$ könnte offenbar nur dann zwei verschiedenen unter unsern sieben Klassen angehören, wenn sie zwei verschiedene invariante dreigliedrige Untergruppen mit paarweise vertauschbaren infinitesimalen Transformationen enthielte, etwa die beiden: $X_1 f, X_2 f, X_3 f$ und: $X_1 f, X_2 f, X_4 f$. In diesem Falle wären aber ausser $(X_3 X_4)$ offenbar alle Klammerausdrücke null und $(X_3 X_4)$ wäre aus $X_1 f$ und $X_2 f$ linear ableitbar, es könnte also, wenn es nicht gleich Null wäre, auf die Form: $(X_3 X_4) = X_2 f$ gebracht werden. Der angenommene Fall kann daher, sobald $X_1 f \ldots X_4 f$ nicht alle paarweise vertauschbar sind, nur dann eintreten, wenn $E_4 f$ die vorletzte der auf \mbox{\hyperlink{lie-tg-III-de-S-730}{S.~730}} angegebenen Normalformen erhalten kann, das heisst die Gruppen (71) und (73) sind die einzigen unter den Gruppen (67) $\ldots$ (73), die zwei verschiedene invariante $G_3$ mit paarweise vertauschbaren Transformationen enthalten.

Die oben aufgezählten sieben Gruppen repräsentiren also sieben verschiedene Typen von Zusammensetzungen. Zwei von diesen Typen enthalten aber willkürliche Parameter und da ist allerdings zu bemerken, dass wenigstens die Relationen \hyperlink{lie-tg-III-de-Kap-28-Eq-67}{(67)} nicht ebensoviele verschiedene Zusammensetzungen darstellen, als es verschiedene Werthsysteme $a, c$ giebt; man erkennt das sofort, wenn man zum Beispiel $a$ mit $c$ vertauscht. Wir brauchen aber auf diesen Punkt nicht näher einzugehen; es genügt zu erwähnen, dass es jedenfalls unmöglich ist, aus \hyperlink{lie-tg-III-de-Kap-28-Eq-67}{(67)} einen der beiden Parameter $a$ und $c$ zu entfernen. Was andrerseits die Zusammensetzung (68) betrifft, so verhält sich die Sache so, dass zwei verschiedenen Werthen von $c$ stets auch zwei verschiedene Zusammensetzungen entsprechen.

Bestimmt man die Gliederzahl der ersten Derivirten für jede einzelne der Gruppen (67)$\ldots$(73), so ergiebt sich Folgendes: Die erste Derivirte ist dreigliedrig im Falle (67), wenn weder $a$ noch $c$ verschwindet, im Falle (68) für $c \neq 0$ und $\neq -1$ und in den Fällen (70) und (72). Zweigliedrig ist sie im Falle (67) für $c = 0$, $a \neq 0$\EDNote{fn130}{731}{*)}{Der Fall $a = 0$, $c \neq 0$ braucht offenbar nicht besonders erwähnt zu werden.}, im Falle (68) für $c = 0$ und $= -1$ und endlich im Falle (69). Eingliedrig ist die erste Derivirte der Gruppe (67), wenn $a = c = 0$, und ebenso die erste Derivirte der Gruppe (71).

Unter den Gruppen (67) nehmen also die, bei denen $a$ und $c$ nicht beide von Null verschieden sind, eine ausgezeichnete Stelle ein. Es giebt aber unter ihnen auch noch andre, die in gewisser Weise
\Folio{732}{Kapitel 28}{lie-III-later}{\PrintNumber{732}{732}}ausgezeichnet sind. Sind nämlich die drei Zahlen $1, a, c$ alle von einander verschieden, so enthält eine Gruppe von der Zusammensetzung (67) blos drei invariante eingliedrige Untergruppen, nämlich: $X_1 f, X_2 f$ und $X_3 f$. Sind dagegen zwei, aber auch nur zwei der Zahlen $1, a, c$ einander gleich --- man kann in diesem Falle offenbar annehmen, dass entweder $a = 1$ und $c \neq 1$ oder $a = c = 0$ ist --- so enthält die Gruppe ausser der invarianten eingliedrigen Untergruppe: $X_1 f$ noch $\infty^1$ verschiedene Untergruppen dieser Art. Ist endlich $a = c = 1$, so ist jede eingliedrige Untergruppe: $e_1 X_1 f + e_2 X_2 f + e_3 X_3 f$ in der $G_4$ invariant und ausserdem erzeugt jede lineare Mannigfaltigkeit von infinitesimalen Transformationen der $G_4$ eine Untergruppe der $G_4$.

Wir stellen jetzt unsre Ergebnisse über die viergliedrigen Gruppen zusammen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{65} \gesperrt{\textit{Ist eine viergliedrige Gruppe nicht integrabel, so enthält sie eine invariante dreigliedrige einfache Gruppe und hat die Zusammensetzung (58) auf \mbox{\hyperlink{lie-tg-III-de-S-723}{S.~723}}. Ist sie integrabel, enthält sie aber keine dreigliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen, so hat sie eine der Zusammensetzungen (62), (63), (64), (65) auf \mbox{\hyperlink{lie-tg-III-de-S-726}{S.~726}} und 727. Ist sie endlich integrabel und enthält sie eine dreigliedrige Untergruppe mit paarweise vertauschbaren infinitesimalen Transformationen, so hat sie eine der Zusammensetzungen (67)$\ldots$(73) auf \mbox{\hyperlink{lie-tg-III-de-S-730}{S.~730}}.}}

Da die Zusammensetzung (65) augenscheinlich aus der Zusammensetzung (62) erhalten wird, wenn man dem Parameter $c$ den dort ausgeschlossenen Werth $c = 1$ ertheilt, so können wir sagen, dass es im Ganzen elf verschiedene Typen von Zusammensetzungen viergliedriger Gruppen giebt. Allerdings enthält einer dieser Typen zwei wesentliche Parameter und zwei Typen enthalten je einen wesentlichen Parameter. Will man sich eine anschauliche Vorstellung von diesen Typen machen, so thut man gut, für jeden einzelnen Typus die 
auftretenden invarianten drei-, zwei- und eingliedrigen Untergruppen zu bestimmen und in der Ebene eine Projection der Figur zu entwerfen, die von diesen Untergruppen in dem $R_3$ der $\infty^3$ infinitesimalen Transformationen der betreffenden Gruppe gebildet wird. Kann man, ohne dass die Figur unübersichtlich wird, auch die nicht invarianten drei- und zweigliedrigen Untergruppen mit andeuten, dann um so besser. Bei den Zusammensetzungen, die wesentliche Parameter enthalten, muss man übrigens für gewisse besondere Werthe dieser Parameter eigne Figuren zeichnen.

\par\Needspace{5\baselineskip}
\Folio{733}{Kapitel 28}{lie-III-later}{\PrintNumber{733}{733}}
\LiePar{lie-tg-III-de}{138}

In diesem Paragraphen suchen wir alle Zusammensetzungen, die eine nicht integrable $G_5$ oder $G_6$ haben kann.

Enthält eine $G_5$ eine dreigliedrige einfache Untergruppe $G_3$ von der Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-74}{}
\begin{equation}\tag{74}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f,
\end{equation}
so ist sie sicher nicht integrabel. Wir betrachten zuerst den Fall, dass die $G_5$ eine solche $G_3$ enthält.

Die $G_3$ ist entweder in keiner viergliedrigen Untergruppe der $G_5$ enthalten oder sie ist in einer solchen enthalten. Im ersten Falle ist die $G_3$ weder in einer viergliedrigen Untergruppe der $G_5$ noch in der $G_5$ selbst invariant, es giebt also in der $G_5$ $\infty^2$ mit $G_3$ gleichberechtigte Untergruppen, die von der Adjungirten der $G_5$ durch eine mit der $G_5$ isomorphe transitive Gruppe $\gamma$ unter einander vertauscht werden. Da die $G_3$ einfach ist und in keiner grösseren Untergruppe der $G_5$ steckt, 
ergiebt sich sofort, dass diese Gruppe $\gamma$ mit $G_5$ holoedrisch isomorph, also fünfgliedrig ist und dass sie die zweifach ausgedehnte Mannigfaltigkeit der $\infty^2$ mit $G_3$ gleichberechtigten Untergruppen primitiv transformirt (s. Abschn. I, S. 483, Theor. 85 und S.~521, Theor. 91). Demnach ist unsre $G_5$ mit einer fünfgliedrigen primitiven Gruppe der Ebene gleichzusammengesetzt, also nach \mbox{\hyperlink{lie-tg-III-de-S-35}{S.~35}}, Theor. 5 mit der speciellen linearen Gruppe: $p,\allowbreak{} q,\allowbreak{} xq,\allowbreak{} xp - yq,\allowbreak{} yp$.

Steckt andrerseits die $G_3$ in einer $G_4$, so können wir annehmen, dass $X_1 f \ldots X_4 f$ diese $G_4$ ist und ausserdem nach \mbox{\hyperlink{lie-tg-III-de-S-722}{S.~722}}, dass die Gleichungen:
\[
(X_1 X_4) = 0, \quad (X_2 X_4) = 0, \quad (X_3 X_4) = 0
\]
bestehen. Ist nun die $G_4$ in der $G_5$ invariant, so ist auch die erste Derivirte der $G_4$, also eben die $G_3$ in der $G_4$ invariant.
Ist dagegen die $G_4$ nicht in der $G_5$ invariant, so enthält sie nach \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}}, Theor. 58 entweder eine zwei- oder eine dreigliedrige invariante Untergruppe, die auch in der $G_5$ invariant ist. Nun aber enthält die $G_4$ nach \mbox{\hyperlink{lie-tg-III-de-S-26}{S.~26}}, Theor. 3 überhaupt keine zweigliedrige invariante Untergruppe und nur eine invariante dreigliedrige, nämlich $G_3$. Also ergiebt sich auch hier, dass die $G_3$ in der $G_5$ invariant ist.

Aus dem Gesagten folgt, dass unter der gemachten Voraussetzung auch: $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_5 f$ eine viergliedrige Untergruppe der $G_5$ ist, wir können daher annehmen, dass auch:
\[
(X_1 X_5) = 0, \quad (X_2 X_5) = 0, \quad (X_3 X_5) = 0
\]
\Folio{734}{Kapitel 28}{lie-III-later}{\PrintNumber{734}{734}}ist. Bilden wir nunmehr die Identitäten zwischen $X_4 f, X_5 f$ und je einer der Transformationen: $X_1 f, X_2 f, X_3 f$, so ergiebt sich:
\[
\bigl((X_4 X_5) X_1\bigr) = \bigl((X_4 X_5) X_2\bigr) = \bigl((X_4 X_5) X_3\bigr) = 0,
\]
folglich muss $(X_4 X_5)$ von $X_1 f, X_2 f, X_3 f$ frei sein. Ist daher $(X_4 X_5) \neq 0$, so können wir durch geeignete Wahl von $X_4 f$ und $X_5 f$ erreichen, dass $(X_4 X_5) = X_4 f$ wird.

Wir können dieses Ergebniss kurz so ausdrücken: Enthält eine $G_5$ eine dreigliedrige einfache Gruppe, die in einer viergliedrigen Untergruppe der $G_5$ steckt, so ist sie entweder mit der fünfgliedrigen Gruppe:
\[
p,\; xp,\; x^2 p,\; q,\; yq
\]
der Ebene oder mit der fünfgliedrigen Gruppe:
\[
p,\; xp,\; x^2 p,\; q,\; r
\]
des Raumes gleichzusammengesetzt.

\medskip

Nunmehr suchen wir alle nicht integrabeln $G_5$, die keine dreigliedrige einfache Untergruppe enthalten; es wird sich aber zeigen, dass es derartige Gruppen überhaupt nicht giebt.

Enthält eine nicht integrable $G_5$ keine $G_3$ von der Zusammensetzung (74), so ist jede ihrer dreigliedrigen Untergruppen integrabel, steckt also nach \mbox{\hyperlink{lie-tg-III-de-S-681}{S.~681}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-8}{Satz~8}} in mindestens einer viergliedrigen Untergruppe der $G_5$. Die viergliedrigen Untergruppen der $G_5$ enthalten natürlich auch keine Untergruppe von der Zusammensetzung (74) und sind daher nach \mbox{\hyperlink{lie-tg-III-de-S-723}{S.~723}} auch integrabel. Unter diesen viergliedrigen Untergruppen der $G_5$ darf aber keine in der $G_5$ invariant sein, weil sonst die $G_5$ selbst integrabel wäre, demnach ergiebt sich aus Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}}, dass die $G_5$ folgende Zusammensetzung hat:
\hypertarget{lie-tg-III-de-Kap-28-Eq-75}{}
\begin{equation}\tag{75}
\begin{gathered}
\left\{\begin{aligned}
(X_1 X_2) &= \phantom{2} X_1 f + \alpha_1 X_4 f + \alpha_2 X_5 f \\
(X_1 X_3) &= 2 X_2 f + \beta_1 X_4 f + \beta_2 X_5 f \\
(X_2 X_3) &= \phantom{2} X_3 f + \gamma_1 X_4 f + \gamma_2 X_5 f \\
(X_i X_{3+\mu}) &= \varrho_{i\mu} X_4 f + \sigma_{i\mu} X_5 f \\
(X_4 X_5) &= a X_4 f + b X_5 f
\end{aligned}\right. \\
{\scriptstyle (i = 1,\, 2,\, 3;\; \mu = 1,\, 2)\,.}
\end{gathered}
\end{equation}

Sind $a$ und $b$ nicht beide null, so können wir annehmen, dass $(X_4 X_5) = X_4 f$ ist; dann ist $X_4 f$ als die erste Derivirte der invarianten Untergruppe: $X_4 f, X_5 f$ unsrer $G_5$ selbst in der $G_5$ invariant, die Ausdrücke $(X_i X_4)$ hängen also nur von $X_4 f$ ab. Setzen wir $X_4 f = 0$, so erhalten wir aus \hyperlink{lie-tg-III-de-Kap-28-Eq-75}{(75)} die Zusammensetzung einer mit der $G_5$ \Folio{735}{Kapitel 28}{lie-III-later}{\PrintNumber{735}{735}}isomorphen $G_4$. Diese $G_4$ enthält nach \mbox{\hyperlink{lie-tg-III-de-S-722}{S.~722}} sicher eine $G_3$ von der Zusammensetzung (74), also können wir schliessen, dass es möglich ist in den Relationen \hyperlink{lie-tg-III-de-Kap-28-Eq-75}{(75)} solche Ausdrücke: $X_i f + \lambda_i X_5 f$ einzuführen, dass $\alpha_2 = \beta_2 = \gamma_2 = 0$ wird, während die Ausdrücke: $(X_i X_4)$ auch nachher nur von $X_4 f$ abhängen. Ist das geschehen, so erzeugen augenscheinlich: $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_4 f$ eine viergliedrige Gruppe, die nach \mbox{\hyperlink{lie-tg-III-de-S-722}{S.~722}} eine $G_3$ von der Zusammensetzung (74) enthält, also enthält auch unsre $G_5$ eine solche $G_3$, wir kommen somit auf einen Widerspruch.

Sind $a$ und $b$ beide null, so wird die invariante zweigliedrige Untergruppe: $X_4 f, X_5 f$ in dem $R_4$ der $\infty^4$ infinitesimalen Transformationen unsrer $G_5$ durch eine Gerade abgebildet, die bei der Adjungirten: $E_1 f \ldots E_5 f$ der $G_5$ invariant bleibt. Da aber $E_4 f$ und $E_5 f$ offenbar alle Punkte dieser Geraden in Ruhe lassen, so ist klar, dass die $\infty^1$ Punkte der Geraden von der Adjungirten der $G_5$ durch eine projective Gruppe $\gamma$ transformirt werden, die mit der $G_3$ von der Zusammensetzung (74) isomorph ist. Wegen der Einfachheit dieser $G_3$ kann daher $\gamma$, wenn es nicht die allgemeine projective Gruppe der Geraden ist, nur nullgliedrig sein.

Ist $\gamma$ nullgliedrig, so ist jede der $\infty^1$ eingliedrigen Gruppen: $\lambda X_4 f + \mu X_5 f$ in der $G_5$ invariant, es ergiebt sich daher genau in derselben Weise wie vorhin, als $(X_4 X_5) = X_4 f$ war, dass die $G_5$ eine dreigliedrige Gruppe von der Zusammensetzung (74) enthält. Da das nicht angeht, so kommt dieser Fall gar nicht in Betracht.

Ist nun andrerseits $\gamma$ die allgemeine projective Gruppe der Geraden, so müssen $E_1 f, E_2 f, E_3 f$ die Punkte der Geraden: $e_1 = e_2 = e_3 = 0$ durch eine dreigliedrige projective Gruppe von der Zusammensetzung (74) transformiren. Demnach müssen die verkürzten infinitesimalen Transformationen: $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$, die angeben, wie $E_1 f, E_2 f, E_3 f$ die Punkte $e_4 : e_5$ dieser Geraden transformiren, eine dreigliedrige lineare homogene Gruppe in den Veränderlichen $e_4, e_5$ erzeugen, die die Zusammensetzung (74) besitzt. Wir können uns daher $X_4 f$ und $X_5 f$ so gewählt denken, dass:
\[
\overline{E}_1 f = e_5 \frac{\partial f}{\partial e_4}, \quad \overline{E}_2 f = \frac{1}{2}\left(e_4 \frac{\partial f}{\partial e_4} - e_5 \frac{\partial f}{\partial e_5}\right), \quad \overline{E}_3 f = - e_4 \frac{\partial f}{\partial e_5}
\]
wird. Nun aber sind $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$ augenscheinlich durch die Coefficienten $\varrho_{i\mu},\allowbreak{} \sigma_{i\mu}$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-75}{(75)} vollkommen bestimmt und diese Coefficienten umgekehrt durch $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$, demnach ergiebt sich, dass die vorletzte Reihe der Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-75}{(75)} nunmehr die Form hat:
\Folio{736}{Kapitel 28}{lie-III-later}{\PrintNumber{736}{736}}
\begin{align*}
(X_1 X_4) &= 0, & (X_2 X_4) &= -\tfrac{1}{2} X_4 f, & (X_3 X_4) &= X_5 f, \\
(X_1 X_5) &= - X_4 f, & (X_2 X_5) &= \phantom{-}\tfrac{1}{2} X_5 f, & (X_3 X_5) &= 0,
\end{align*}
während natürlich $(X_4 X_5) = 0$ ist.

Setzen wir jetzt:
\begin{align*}
\overline{X}_1 f &= X_1 f + \lambda_1 X_4 f + \lambda_2 X_5 f \\
\overline{X}_3 f &= X_3 f + \mu_1 X_4 f + \mu_2 X_5 f,
\end{align*}
so ergiebt sich aus \hyperlink{lie-tg-III-de-Kap-28-Eq-75}{(75)}:
\begin{align*}
(X_1 X_2) &= \overline{X}_1 f + (\alpha_1 - \tfrac{1}{2}\lambda_1) X_4 f + (\alpha_2 - \tfrac{3}{2}\lambda_2) X_5 f \\
(X_2 X_3) &= \overline{X}_3 f + (\beta_1 - \tfrac{3}{2}\mu_1) X_4 f + (\beta_2 - \tfrac{1}{2}\mu_2) X_5 f,
\end{align*}
wir können also die $\lambda$ und $\mu$ so wählen, dass:
\[
(X_1 X_2) = \overline{X}_1 f, \quad (X_2 X_3) = \overline{X}_3 f
\]
wird. Die Identität zwischen $X_1 f,\allowbreak{} X_2 f,\allowbreak{} \overline{X}_3 f$ liefert endlich:
\[
\bigl((X_1 X_3) X_2\bigr) = 0,
\]
was offenbar nur möglich ist, wenn $(\overline{X}_1 \overline{X}_3) = 2 X_2 f$ ist. Demnach enthält unsre $G_5$ auch in dem gegenwärtigen Falle eine $G_3$ von der Zusammensetzung (74).

Damit ist bewiesen, dass es fünfgliedrige nicht integrable Gruppen von der hier angenommenen Beschaffenheit gar nicht giebt. Es gilt also das

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{66} \gesperrt{\textit{Jede nicht integrable fünfgliedrige Gruppe $G_5$ enthält eine einfache dreigliedrige Untergruppe $G_3$. Steckt diese $G_3$ in keiner grösseren Untergruppe der $G_5$, so ist die $G_5$ gleichzusammengesetzt mit der speciellen linearen Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-76}{}
\begin{equation}\tag{76}
\boxed{p,\; q,\; xq,\; xp - yq,\; yp}
\end{equation}
\gesperrt{\textit{einer Ebene. Im entgegengesetzten Falle ist die einfache $G_3$ in der $G_5$ invariant und die $G_5$ ist gleichzusammengesetzt entweder mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-77}{}
\begin{equation}\tag{77}
\boxed{p,\; xp,\; x^2 p,\; q,\; yq}
\end{equation}
\gesperrt{\textit{der Ebene $x, y$, oder mit der Gruppe:}}
\hypertarget{lie-tg-III-de-Kap-28-Eq-78}{}
\begin{equation}\tag{78}
\boxed{p,\; xp,\; x^2 p,\; q,\; r}
\end{equation}
\gesperrt{\textit{des Raumes $x, y, z$.}}

Ist eine $G_5$ integrabel, so ist ihre erste Derivirte höchstens viergliedrig und natürlich auch integrabel. Um alle Zusammensetzungen der
\Folio{737}{Kapitel 28}{lie-III-later}{\PrintNumber{737}{737}}integrabeln fünfgliedrigen Gruppen zu finden, müsste man daher die integrabeln Gruppen mit höchstens vier Parametern einzeln durchgehen und zusehen, von welchen fünfgliedrigen Gruppen sie die ersten Derivirten sein können. Die Ausführung dieses Gedankens würde aber ziemliche Umstände machen, wir unterlassen sie daher, zumal da wir im nächsten Kapitel einen Satz kennen lernen werden, der von vornherein zu beurtheilen erlaubt, ob eine vorgelegte integrable Gruppe die erste Derivirte einer andern integrabeln Gruppe sein kann, und der infolgedessen die Zahl der zu berücksichtigenden Fälle sehr herabdrückt. Wir wenden uns vielmehr jetzt zur Bestimmung aller Zusammensetzungen, die eine sechsgliedrige nicht integrable Gruppe haben kann.

\medskip

Enthält eine \textit{sechsgliedrige} Gruppe $G_6$ eine dreigliedrige einfache Gruppe $G_3$, so ist sie sicher nicht integrabel. Wir wollen daher zunächst die Zusammensetzungen aller $G_6$ bestimmen, die eine solche einfache $G_3$ enthalten.

Die in der $G_6$ enthaltene einfache $G_3$, die selbstverständlich die Zusammensetzung:
\begin{equation}\tag{74}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\end{equation}
besitzt, ist entweder invariant in der $G_6$ oder sie ist nicht invariant.

Im ersten Falle erzeugen $X_1 f, X_2 f, X_3 f$ zusammen mit jeder der drei infinitesimalen Transformationen: $X_4 f, X_5 f, X_6 f$ eine viergliedrige Gruppe, die natürlich die Zusammensetzung (58) auf \mbox{\hyperlink{lie-tg-III-de-S-723}{S.~723}} hat. Wir können uns daher $X_4 f, X_5 f, X_6 f$ so gewählt denken, dass sie alle drei bei der Combination mit $X_1 f, X_2 f, X_3 f$ Null ergeben. Durch Bildung der Identitäten zwischen je einer der Transformationen: $X_1 f, X_2 f, X_3 f$ und je zwei der Transformationen: $X_4 f, X_5 f, X_6 f$ erkennen wir ferner, dass die Klammerausdrücke: $(X_4 X_5),\allowbreak{} (X_4 X_6),\allowbreak{} (X_5 X_6)$ alle von $X_1 f, X_2 f, X_3 f$ frei sind, dass also $X_4 f, X_5 f, X_6 f$ eine dreigliedrige Gruppe erzeugen. Da wir alle Zusammensetzungen von dreigliedrigen Gruppen kennen, ist es nunmehr sehr leicht, anzugeben, welche Zusammensetzungen die $G_6$ in unserm Falle haben kann.

Ist zweitens die $G_3$ nicht in der $G_6$ invariant, so sind drei Fälle zu unterscheiden, entweder nämlich steckt die $G_3$ in keiner grösseren Untergruppe der $G_6$, oder sie steckt in einer $G_4$, die in keiner $G_5$ steckt, oder sie steckt in einer $G_5$.

I) \textit{Die nicht invariante einfache $G_3$ steckt in keiner grösseren Untergruppe der $G_6$.} In diesem Falle ist die $G_6$ nothwendig gleichzusammengesetzt mit einer sechsgliedrigen primitiven Gruppe des dreifach
\Folio{738}{Kapitel 28}{lie-III-later}{\PrintNumber{738}{738}}ausgedehnten Raumes (s. Abschn. I, Theor. 81, S.~446 und Theor. 91, S.~521), also entweder mit der projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades oder mit der Gruppe der Euklidischen Bewegungen dieses Raumes (s. \mbox{\hyperlink{lie-tg-III-de-S-139}{S.~139}}, Theor. 9). Im ersten Falle ist die $G_6$ natürlich auch gleichzusammengesetzt mit der Gruppe: $p,\allowbreak{} xp,\allowbreak{} x^2 p,\allowbreak{} q,\allowbreak{} yq,\allowbreak{} y^2 q$ der Ebene (s. \mbox{\hyperlink{lie-tg-III-de-S-199}{S.~199}}), sie enthält also zwei invariante einfache $G_3$, die betreffende Zusammensetzung muss demnach schon unter den vorhin besprochenen enthalten sein. Im zweiten Falle enthält die $G_6$ sicher keine invariante einfache $G_3$, sie ist übrigens auch da mit einer gewissen Gruppe der Ebene gleichzusammengesetzt, nämlich mit der Gruppe:
\[
q,\; xq,\; x^2 q,\; p,\; xp + yq,\; x^2 p + 2xyq.
\]

II) \textit{Die nicht invariante einfache $G_3$ steckt in einer $G_4$, die ihrerseits in keiner $G_5$ enthalten ist.} Die betreffende $G_4$ hat dann nothwendig die Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-28-Eq-79}{}
\begin{equation}\tag{79}
\left\{\begin{aligned}
(X_1 X_2) &= X_1 f, & (X_1 X_3) &= 2 X_2 f, & (X_2 X_3) &= X_3 f \\
(X_1 X_4) &= 0, & (X_2 X_4) &= 0, & (X_3 X_4) &= 0.
\end{aligned}\right.
\end{equation}
Da die $G_3$ die erste Derivirte dieser $G_4$ ist, so kann die $G_4$ nicht in der $G_6$ invariant sein. Da andrerseits die $G_4$ nur zwei invariante Untergruppen enthält, nämlich die $G_3$, die nicht in der $G_6$ invariant sein soll und die eingliedrige invariante Untergruppe: $X_4 f$, so sind nur zwei Fälle möglich: entweder enthält die $G_4$ gar keine Untergruppe, die in der $G_6$ invariant ist, oder die eingliedrige Untergruppe: $X_4 f$ ist in der $G_6$ invariant. Im ersten Falle ist die $G_6$ gleichzusammengesetzt mit einer sechsgliedrigen primitiven Gruppe der Ebene, also mit der allgemeinen linearen Gruppe:
\[
p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq.
\]
Im zweiten Falle liefert die eingliedrige invariante Untergruppe: $X_4 f$ die Zusammensetzung einer nicht integrabeln mit $G_6$ isomorphen Gruppe $\Gamma_5$. Diese $\Gamma_5$ enthält eine einfache $\Gamma_3$ von der Zusammensetzung (74), die in keiner viergliedrigen Untergruppe der $\Gamma_5$ steckt, weil sonst die $G_4$: $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_4 f$ in einer fünfgliedrigen Untergruppe der $G_6$ stecken würde. Demnach (s. Theor. 66, \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}}) hat die $\Gamma_5$ nothwendig dieselbe Zusammensetzung wie die Gruppe:
\[
xq,\; \tfrac{1}{2}(yq - xp),\; -yp,\; p,\; q
\]
und die Zusammensetzung unsrer $G_6$ wird infolgedessen ausser den Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-79}{(79)} noch durch gewisse von der Form:
\Folio{739}{Kapitel 28}{lie-III-later}{\PrintNumber{739}{739}}\[
\begin{gathered}
\begin{alignedat}{4}
(X_1 X_5) &= - X_6 f &&+ \alpha_1 X_4 f, &\qquad (X_1 X_6) &= && \phantom{+}\beta_1 X_4 f \\
(X_2 X_5) &= \phantom{-}\tfrac{1}{2} X_5 f &&+ \alpha_2 X_4 f, &\qquad (X_2 X_6) &= -\tfrac{1}{2} X_6 f &&+ \beta_2 X_4 f \\
(X_3 X_5) &= && \phantom{+}\alpha_3 X_4 f, &\qquad (X_3 X_6) &= \phantom{-\tfrac{1}{2}} X_5 f &&+ \beta_3 X_4 f \\
(X_4 X_5) &= && \phantom{+}\lambda X_4 f, &\qquad (X_4 X_6) &= && \phantom{+}\mu X_4 f
\end{alignedat} \\
(X_5 X_6) = \nu X_4 f
\end{gathered}
\]
bestimmt. Nun liefern die Identitäten zwischen $X_1 f, X_4 f, X_5 f$ und zwischen $X_3 f, X_4 f, X_6 f$ sofort: $\mu = \lambda = 0$. Führen wir ferner: $X_5 f + 2 \alpha_2 X_4 f$ als neues $X_5 f$ und $X_6 f - 2 \beta_2 X_4 f$ als neues $X_6 f$ ein, so werden $\alpha_2$ und $\beta_2 = 0$. Endlich ergeben noch die Identitäten zwischen je zwei der Transformationen: $X_1 f, X_2 f, X_3 f$ und je einer der Transformationen: $X_5 f, X_6 f$, dass $\alpha_1 = \beta_1 = \alpha_3 = \beta_3 = 0$ ist. Nunmehr sind alle Identitäten von selbst erfüllt, ist daher $\nu \neq 0$, so können wir es gleich $2$ machen. Die beiden Zusammensetzungen, die wir auf diese Weise erhalten, werden durch die beiden sechsgliedrigen Gruppen:
\[
p,\; q,\; r,\; xq,\; xp - yq,\; yp
\]
und:
\[
p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp
\]
des gewöhnlichen Raumes repräsentirt. Unter diesen ist die zweite eine Untergruppe der projectiven Gruppe des linearen Complexes: $dz + x\,dy - y\,dx = 0$, sie lässt sich überdies auf eine solche Form bringen, dass sie als eine irreducible Berührungstransformationsgruppe der Ebene aufgefasst werden kann (s. Abschn. II, S. 445 f.).

III) \textit{Die nicht invariante einfache $G_3$ steckt in einer $G_5$.} Wäre diese $G_5$ nicht in der $G_6$ invariant, so enthielte sie nach Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}} eine invariante dreigliedrige oder viergliedrige Untergruppe, die zugleich in der $G_6$ invariant wäre. Aus Theor. 66, \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}} ergäbe sich daher, dass die $G_5$ entweder die Zusammensetzung (77) oder die Zusammensetzung (78) haben müsste. In beiden Fällen wäre aber augenscheinlich die einfache $G_3$ in der $G_6$ invariant, was nicht sein darf. Demnach muss die $G_5$ in der $G_6$ invariant sein.

Da die $G_5$ in der $G_6$ invariant sein soll, während die in ihr enthaltene einfache $G_3$ das nicht sein darf, so muss die $G_5$ mit der Gruppe (76) auf \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}} gleichzusammengesetzt sein. Demnach können wir annehmen, dass $X_1 f, X_2 f, X_3 f$ die einfache $G_3$ ist, dass $X_1 f \ldots X_5 f$ in denselben Beziehungen stehen, wie die fünf infinitesimalen Transformationen:
\[
xq,\; \tfrac{1}{2}(yq - xp),\; -yp,\; p,\; q,
\]
und dass $(X_1 X_6) \ldots (X_5 X_6)$ von $X_6 f$ frei sind. Da übrigens die einzige invariante Untergruppe der $G_5$, nämlich die Gruppe: $X_4 f, X_5 f$
\Folio{740}{Kapitel 28}{lie-III-later}{\PrintNumber{740}{740}}natürlich auch in der $G_6$ invariant ist, können wir hinzufügen, dass $(X_4 X_6)$ und $(X_5 X_6)$ auch von $X_1 f, X_2 f, X_3 f$ und von $X_6 f$ frei sind.

Die zweigliedrige invariante Untergruppe: $X_4 f, X_5 f$ liefert die Zusammensetzung einer $\Gamma_4$, die mit der $G_6$ meroedrisch isomorph ist und die eine einfache $\Gamma_3$ enthält. Diese $\Gamma_4$ hat nothwendig die Zusammensetzung (58) auf \mbox{\hyperlink{lie-tg-III-de-S-723}{S.~723}}, demnach können wir $X_6 f$ immer so wählen, dass auch: $(X_1 X_6),\allowbreak{} (X_2 X_6),\allowbreak{} (X_3 X_6)$ nur von $X_4 f$ und $X_5 f$ abhängen.

Jetzt erzeugen $X_4 f, X_5 f, X_6 f$ eine dreigliedrige invariante Untergruppe unsrer $G_6$. Diese Untergruppe wird in dem ebenen $R_5$ der $\infty^5$ infinitesimalen Transformationen $\Sigma e_k X_k f$ durch eine zweifach ausgedehnte ebene Mannigfaltigkeit $\mathsf{E}_2$ dargestellt, die natürlich bei der dreigliedrigen Untergruppe: $E_1 f, E_2 f, E_3 f$ der Adjungirten der $G_6$ invariant bleibt. Da nun die Gruppe: $E_1 f, E_2 f, E_3 f$ in der Ebene $\mathsf{E}_2$ die Gerade invariant lässt, die der invarianten Untergruppe: $X_4 f, X_5 f$ der $G_6$ entspricht, und da sie die Punkte dieser Geraden durch eine dreigliedrige einfache projective Gruppe transformirt, so muss sie auch die Punkte von $\mathsf{E}_2$ durch eine dreigliedrige einfache projective Gruppe transformiren, sie muss also, wie die Tabelle der dreigliedrigen projectiven Gruppen einer Ebene zeigt (s. \mbox{\hyperlink{lie-tg-III-de-S-106}{S.~106}}), auf $\mathsf{E}_2$ noch einen Punkt ausserhalb der erwähnten Geraden invariant lassen. Wählen wir $X_6 f$ so, dass es durch diesen invarianten Punkt abgebildet wird, so werden die Ausdrücke: $(X_1 X_6),\allowbreak{} (X_2 X_6),\allowbreak{} (X_3 X_6)$, die nach dem Früheren nur von $X_4 f$ und $X_5 f$ abhängen, alle gleich Null, es erzeugen also: $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_6 f$ eine viergliedrige Untergruppe unsrer $G_6$. Die Zusammensetzung der fünfgliedrigen Gruppe: $X_1 f \ldots X_5 f$ zeigt schliesslich, dass diese viergliedrige Gruppe in keiner fünfgliedrigen Untergruppe der $G_6$ steckt, demnach kommen wir auf den Fall II zurück und erhalten hier keine neue Zusammensetzung.

\medskip

Nachdem wir alle Zusammensetzungen von solchen $G_6$ bestimmt haben, die eine einfache $G_3$ enthalten, müssen wir noch die Zusammensetzungen aller nicht integrabeln $G_6$ aufsuchen, die keine solche $G_3$ enthalten.

Enthält eine $G_6$ keine einfache $G_3$, so sind alle ihre dreigliedrigen Untergruppen, deren sie ja immer welche enthält, integrabel. Hieraus folgt, dass jede dreigliedrige Untergruppe der $G_6$ in einer viergliedrigen Untergruppe steckt. Eine viergliedrige Untergruppe der $G_6$ kann natürlich auch keine einfache $G_3$ enthalten, sie ist daher nach Theor. 65, \mbox{\hyperlink{lie-tg-III-de-S-732}{S.~732}} sicher integrabel und steckt infolgedessen in mindestens einer fünfgliedrigen Untergruppe. Nach Theor. 66, \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}}
\Folio{741}{Kapitel 28}{lie-III-later}{\PrintNumber{741}{741}}sind nun auch die fünfgliedrigen Untergruppen der $G_6$ sämmtlich integrabel. Unsre $G_6$ enthält somit lauter integrable Untergruppen.

Soll nun die $G_6$ nicht integrabel sein, so darf es unter ihren fünfgliedrigen Untergruppen keine geben, die in der $G_6$ invariant ist, wir können daher das Theor. 58 auf \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}} anwenden und schliessen, dass die Zusammensetzung der $G_6$ durch Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-80}{}
\begin{equation}\tag{80}
\left\{\begin{gathered}
\begin{aligned}
(X_1 X_2) &= \phantom{2} X_1 f + a_4 X_4 f + a_5 X_5 f + a_6 X_6 f \\
(X_1 X_3) &= 2 X_2 f + b_4 X_4 f + b_5 X_5 f + b_6 X_6 f \\
(X_2 X_3) &= \phantom{2} X_3 f + c_4 X_4 f + c_5 X_5 f + c_6 X_6 f
\end{aligned} \\
(X_k X_{3+j}) = \sum_{1}^{3}{}^{s} a_{kjs} X_{3+s} f, \quad (X_{3+k} X_{3+j}) = \sum_{1}^{3}{}^{s} b_{kjs} X_{3+s} f \\
\range{k, j = 1, 2, 3}
\end{gathered}\right.
\end{equation}
dargestellt wird. Dass unsre $G_6$, wenn sie diese Zusammensetzung besitzt, nicht integrabel ist, liegt auf der Hand, denn keine ihrer Derivirten besteht blos aus der Identität. Es muss also noch festgestellt werden, ob unsre $G_6$ diese Zusammensetzung haben kann, ohne eine einfache $G_3$ zu enthalten.

Die infinitesimalen Transformationen: $X_4 f, X_5 f, X_6 f$ erzeugen eine dreigliedrige invariante Untergruppe unsrer $G_6$. Diese Untergruppe wird in dem ebenen $R_5$ der $\infty^5$ infinitesimalen Transformationen unsrer $G_6$ durch eine ebene zweifach ausgedehnte Mannigfaltigkeit $\mathsf{E}_2$ dargestellt, die bei der Adjungirten der $G_6$ invariant bleibt. Da nun die Adjungirte der $G_6$ höchstens sechsgliedrig ist, so transformirt sie die Punkte von $\mathsf{E}_2$ durch eine projective Gruppe mit höchstens sechs Parametern und lässt infolgedessen (s. \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}}, Theor. 7) auf $\mathsf{E}_2$ entweder einen Punkt oder eine Gerade oder einen nicht ausgearteten Kegelschnitt in Ruhe.

Bleibt ein Punkt von $\mathsf{E}_2$ in Ruhe, so können wir annehmen, dass er das Bild der Transformation $X_6 f$ ist. Dann ist $X_6 f$ eine invariante eingliedrige Untergruppe unsrer $G_6$ und bestimmt die Zusammensetzung einer fünfgliedrigen mit der $G_6$ isomorphen Gruppe. Diese fünfgliedrige Gruppe ist augenscheinlich nicht integrabel und enthält daher nach Theor. 66, \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}} sicher eine einfache $G_3$, dieser einfachen $G_3$ entspricht aber eine viergliedrige nicht integrable Untergruppe unsrer $G_6$, also kommen wir auf einen Widerspruch, denn wir sahen oben, dass alle Untergruppen von $G_6$ integrabel sein müssen.

Bleibt eine Gerade von $\mathsf{E}_2$ in Ruhe, so stellt die eine zweigliedrige invariante Untergruppe unsrer $G_6$ dar, und wir können annehmen, dass $X_5 f, X_6 f$ diese invariante Untergruppe ist. Die Gruppe
\Folio{742}{Kapitel 28}{lie-III-later}{\PrintNumber{742}{742}}$X_5 f, X_6 f$ bestimmt dann die Zusammensetzung einer viergliedrigen mit $G_6$ isomorphen Gruppe, die augenscheinlich nicht integrabel ist und daher nach Theor. 65, \mbox{\hyperlink{lie-tg-III-de-S-732}{S.~732}} sicher eine einfache $G_3$ enthält. Dieser einfachen $G_3$ entspricht aber in der $G_6$ eine fünfgliedrige nicht integrable Untergruppe der $G_6$, also kommen wir abermals auf einen Widerspruch.

Bleibt bei der Adjungirten der $G_6$ auf $\mathsf{E}_2$ weder ein Punkt noch eine Gerade in Ruhe, so transformirt die Adjungirte der $G_6$ die Punkte von $\mathsf{E}_2$ durch die dreigliedrige projective Gruppe eines nicht ausgearteten Kegelschnitts, ausserdem sind $X_4 f, X_5 f$ und $X_6 f$ paarweise vertauschbar. Das erste folgt unmittelbar aus dem Theor. 7 auf \mbox{\hyperlink{lie-tg-III-de-S-94}{S.~94}}. Das zweite hat darin seinen Grund, dass nach \mbox{\hyperlink{lie-tg-III-de-S-679}{S.~679}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-3}{Satz~3}} die erste Derivirte der invarianten Untergruppe: $X_4 f, X_5 f, X_6 f$ der $G_6$ selbst in der $G_6$ invariant sein muss. Die Gruppe $X_4 f, X_5 f, X_6 f$ ist nämlich nothwendig integrabel, ihre erste Derivirte also höchstens zweigliedrig; wäre daher diese erste Derivirte nicht nullgliedrig, so liesse die Adjungirte der $G_6$ auf $\mathsf{E}_2$ entweder eine Gerade oder einen Punkt invariant.

Da $X_4 f, X_5 f, X_6 f$ paarweise vertauschbar sind, so lassen $E_4 f, E_5 f, E_6 f$ alle Punkte von $\mathsf{E}_2$ in Ruhe und nur $E_1 f, E_2 f, E_3 f$ transformiren diese Punkte wirklich. Die verkürzte Gruppe: $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$ in den Veränderlichen $e_4, e_5, e_6$, die angiebt, wie $E_1 f, E_2 f, E_3 f$ die Punkte von $\mathsf{E}_2$ transformiren, kann, wie man sich leicht überzeugt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-13}{S.~13}} und die Tabelle auf \mbox{\hyperlink{lie-tg-III-de-S-116}{S.~116}} f.), durch eine lineare homogene Transformation der Veränderlichen $e_4, e_5, e_6$ auf die Form:
\begin{gather*}
\overline{E}_1 f = - e_5 \frac{\partial f}{\partial e_4} - 2 e_6 \frac{\partial f}{\partial e_5}, \quad \overline{E}_3 f = 2 e_4 \frac{\partial f}{\partial e_5} + e_5 \frac{\partial f}{\partial e_6} \\
\overline{E}_2 f = e_4 \frac{\partial f}{\partial e_4} - e_6 \frac{\partial f}{\partial e_6}
\end{gather*}
gebracht werden. Demnach lassen sich $X_4 f, X_5 f, X_6 f$ immer so wählen, dass die Ausdrücke $(X_k X_{3+j})$ ${\scriptstyle (k,\allowbreak{} j = 1,\allowbreak{} 2,\allowbreak{} 3)}$ die folgende Gestalt annehmen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-81}{}
\begin{equation}\tag{81}
\left\{\begin{alignedat}{3}
(X_1 X_4) &= 0, & \qquad (X_1 X_5) &= X_4 f, & \qquad (X_1 X_6) &= 2 X_5 f \\
(X_2 X_4) &= - X_4 f, & (X_2 X_5) &= 0, & (X_2 X_6) &= X_6 f \\
(X_3 X_4) &= - 2 X_5 f, & (X_3 X_5) &= - X_6 f, & (X_3 X_6) &= 0.
\end{alignedat}\right.
\end{equation}
Führen wir nunmehr drei Ausdrücke von der Form:
\[
X_i f + \lambda_i X_4 f + \mu_i X_5 f + \nu_i X_6 f \range{i = 1, 2, 3}
\]
als neue $X_1 f, X_2 f, X_3 f$ ein, so können wir durch eine ähnliche Rechnung wie auf \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}} erreichen, dass:
\Folio{743}{Kapitel 28}{lie-III-later}{\PrintNumber{743}{743}}\[
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\]
wird. Also kommen wir auch hier auf einen Widerspruch, denn unsre $G_6$ sollte ja keine einfache $G_3$ enthalten.

Durch das Vorstehende ist bewiesen, dass eine $G_6$, die nicht integrabel ist, immer eine einfache $G_3$ enthält. Da wir nun vorhin alle Zusammensetzungen bestimmt haben, die eine $G_6$ mit einer einfachen $G_3$ haben kann, so sind uns jetzt überhaupt die Zusammensetzungen aller nicht integrabeln $G_6$ bekannt, also können wir das Theorem aussprechen:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-de}{67} \gesperrt{\textit{Ist eine sechsgliedrige Gruppe $G_6$ nicht integrabel, so enthält sie stets eine dreigliedrige einfache Untergruppe $G_3$, die mit der allgemeinen projectiven Gruppe auf der Geraden gleichzusammengesetzt ist. Ist diese $G_3$ in der $G_6$ invariant, so ist die $G_6$ gleichzusammengesetzt mit einer der folgenden Gruppen:}}
\begin{gather*}
[1] \quad \boxed{p,\; xp,\; x^2p,\; q,\; yq,\; y^2q} \qquad
[2] \quad \boxed{p,\; xp,\; x^2p,\; q,\; r,\; yq + czr} \\[4pt]
[3] \quad \boxed{p,\; xp,\; x^2p,\; q,\; r,\; yq + (y + z)r} \qquad
[4] \quad \boxed{p,\; xp,\; x^2p,\; q,\; r,\; yr} \\[4pt]
[5] \quad \boxed{p,\; xp,\; x^2p,\; r,\; yr,\; y^2r}\;.
\end{gather*}
\gesperrt{\textit{Ist die $G_3$ nicht in der $G_6$ invariant, so sind zwei Fälle zu unterscheiden, entweder nämlich ist die $G_3$ überhaupt in keiner grösseren Untergruppe der $G_6$ enthalten oder sie steckt in einer viergliedrigen Untergruppe, die ihrerseits in keiner grösseren Untergruppe der $G_6$ steckt. Im ersten Falle ist die $G_6$ gleichzusammengesetzt entweder mit der continuirlichen projectiven Gruppe einer nicht ausgearteten Fläche zweiten Grades im gewöhnlichen Raume oder mit der Gruppe der Euklidischen Bewegungen dieses Raumes, das heisst sie ist gleichzusammengesetzt entweder mit der Gruppe}} [1] \gesperrt{\textit{oder mit der Gruppe:}}
\[
[6] \quad \boxed{p,\; xp + yq,\; x^2p + 2xyq,\; q,\; xq,\; x^2q}
\]
\gesperrt{\textit{der Ebene. Im zweiten Falle ist die $G_6$ gleichzusammengesetzt entweder mit der allgemeinen linearen Gruppe:}}
\[
[7] \quad \boxed{xq,\; xp - yq,\; yp,\; xp + yq,\; p,\; q}
\]
\gesperrt{\textit{der Ebene oder mit der sechsgliedrigen Untergruppe:}}
\Folio{744}{Kapitel 28}{lie-III-later}{\PrintNumber{744}{744}}\[
[8] \quad \boxed{xq,\; xp - yq,\; yp,\; p - yr,\; q + xr,\; r}
\]
\gesperrt{\textit{der projectiven Gruppe eines gewissen linearen Complexes im gewöhnlichen Raume oder endlich mit der Gruppe:}}
\[
[9] \quad \boxed{xq,\; xp - yq,\; yp,\; p,\; q,\; r}
\]
\gesperrt{\textit{des gewöhnlichen Raumes}}\EDNote{fn131}{744}{*)}{Die Bestimmung \textit{aller} Zusammensetzungen von Gruppen mit weniger als sieben Parametern führte Lie schon im Jahre 1874 vollständig durch. Die hierbei benutzten, theilweise schwerfälligen Methoden vereinfachte er in den Jahren 1883 und 84. Man vergleiche hierüber Math. Ann. Bd. XI, S. 518 f.; Ges. d. Wiss. zu Kristiania 1882---84; Archiv for Math. 1883---84.}\gesperrt{\textit{.}}

Man wird bemerkt haben, dass bei der Bestimmung der Zusammensetzungen aller nicht integrabeln fünf- und sechsgliedrigen Untergruppen gerade der Fall die meiste Mühe macht, der gar nicht eintreten kann, der Fall nämlich, dass die gesuchten nicht integrabeln Gruppen keine dreigliedrigen einfachen Untergruppen enthalten. Wir werden im nächsten Kapitel einen Satz kennen lernen, der von vornherein darüber Aufschluss giebt, dass dieser Fall nicht eintreten kann, und der infolgedessen diese ganze Untersuchung vereinfacht.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{139}

Wir wollen hier noch ein paar Bemerkungen einschalten, die zu wenig ausgeführt sind, um in einem der früheren Paragraphen untergebracht zu werden.

Zunächst wieder einiges, was sich auf die adjungirte Gruppe bezieht.

Es ist leicht einzusehen, dass die Adjungirte: $E_1 f \ldots E_r f$ einer $r$-gliedrigen Gruppe von der Zusammensetzung $c_{iks}$ niemals die infinitesimale Transformation:
\[
E f = \sum_{1}^{r}{}^{k} e_k \frac{\partial f}{\partial e_k}
\]
enthält, dass also niemals eine Identität von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-82}{}
\begin{equation}\tag{82}
E f \equiv \sum_{1}^{r}{}^{j} c_j E_j f
\end{equation}
besteht, in der die $c_j$ Constanten bezeichnen. In der That, die Identität \hyperlink{lie-tg-III-de-Kap-28-Eq-82}{(82)} müsste auch für $e_k = c_k$ bestehen, da aber $\Sigma e_j E_j f \equiv 0$ ist (s. \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}}), so würde sich ergeben: $E f \equiv 0$, was sinnlos ist.

Man kann aber auch zeigen, dass eine Identität von der Form (82) nicht einmal dann bestehen kann, wenn die $c_j$ Functionen von $e_1 \ldots e_r$ sind. Da nun nach \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}} die Adjungirte: $E_1 f \ldots E_r f$ mindestens eine Invariante
\Folio{745}{Kapitel 28}{lie-III-later}{\PrintNumber{745}{745}}besitzt, und da andrerseits die infinitesimalen Transformationen: $E_1 f \ldots E_r f$ sämmtlich mit $E f$ vertauschbar sind, so ergiebt sich sofort der

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{21} \textit{Die Invarianten der adjungirten Gruppe: $E_1 f \ldots E_r f$ einer $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$ sind nicht alle homogen von nullter Ordnung in den $e$, insbesondere besitzt die adjungirte Gruppe stets mindestens eine Invariante, die homogen von erster Ordnung in den $e$ ist.}

Der Beweis für die Unmöglichkeit des Bestehens einer Identität \hyperlink{lie-tg-III-de-Kap-28-Eq-82}{(82)}, in der die $c_j$ Functionen von $e_1 \ldots e_r$ sind, bietet zwar keine besondern Schwierigkeiten, er ist aber bei alleiniger Benutzung der hier entwickelten Hülfsmittel ziemlich lang, wir unterdrücken ihn deshalb, zumal da wir im nächsten Kapitel Hülfsmittel kennen lernen werden, die den Beweis abkürzen. Wir begnügen uns deshalb mit der Mittheilung einiger Folgerungen, die sich aus dem \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-21}{Satze~21}} ziehen lassen.

Die adjungirte Gruppe: $E_1 f \ldots E_r f$ transformirt den $R_r$ der $\infty^r$ endlichen Transformationen: $\Sigma e_k X_k f$ der Gruppe: $X_1 f \ldots X_r f$ derart, dass der Coordinatenanfang: $e_1 = \cdots = e_r = 0$, das heisst die identische Transformation in Ruhe bleibt (s. Abschn. I, S. 278 ff.). Da nun die adjungirte Gruppe nach \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-21}{Satz~21}} mindestens eine Invariante besitzt, die homogen vom ersten Grade ist, so ist klar, dass bei jeder infinitesimalen Transformation der Adjungirten, die eine beliebig gewählte Gerade von allgemeiner Lage durch den Coordinatenanfang in Ruhe lässt, überhaupt alle Punkte der betreffenden Geraden in Ruhe bleiben. Eine Gerade durch den Coordinatenanfang stellt aber eine eingliedrige Untergruppe der Gruppe: $X_1 f \ldots X_r f$ dar, folglich kann dieses Ergebniss auch so ausgesprochen werden (vgl. Abschn. I, S. 259):

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{22} \textit{Ist $Y f$ eine infinitesimale Transformation von allgemeiner Lage in einer $r$-gliedrigen Gruppe und ist $Y f$ in einer zweigliedrigen Untergruppe der $r$-gliedrigen invariant, so besteht diese zweigliedrige Untergruppe aus paarweise vertauschbaren Transformationen.}

Aus diesem Satze ergiebt sich sofort noch der nachstehende:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{28}{23} \textit{Ist $Y f$ eine infinitesimale Transformation von allgemeiner Lage in einer $r$-gliedrigen Gruppe, so sind die endlichen Transformationen der von $Y f$ erzeugten eingliedrigen Gruppe innerhalb der $r$-gliedrigen Gruppe nicht mit einander gleichberechtigt.}

\medskip

Gerade so wie wir von einer ersten, zweiten, \ldots{} Derivirten einer $r$-gliedrigen Gruppe $G_r$ sprechen, können wir auch von einer ersten, zweiten, \ldots{} adjungirten Gruppe der $G_r$ sprechen; unter der ersten Adjungirten ist da natürlich die Adjungirte der $G_r$ zu verstehen, unter der zweiten Adjungirten die Adjungirte der ersten, und so weiter.

Die verschiedenen Adjungirten der $G_r$ bilden eine Reihe von Gruppen, die für die Zusammensetzung der $G_r$ eine ähnliche Bedeutung hat, wie die verschiedenen derivirten Gruppen der $G_r$. Ist die erste Adjungirte der $G_r$ $r$-gliedrig, ist sie also ihre eigne erste Adjungirte, so sind auch alle folgenden Adjungirten der $G_r$ $r$-gliedrig und fallen mit der ersten Adjungirten zusammen. Ist dagegen die erste Adjungirte der $G_r$ nicht $r$-gliedrig, so muss jedenfalls eine der folgenden Adjungirten der $G_r$, etwa die
\Folio{746}{Kapitel 28}{lie-III-later}{\PrintNumber{746}{746}}$q$-te, ihre eigne Adjungirte sein und mit den nach ihr folgenden Adjungirten zusammenfallen. Beachtenswerth ist namentlich der Fall, dass die soundsovielte Adjungirte der $G_r$ blos aus der identischen Transformation besteht; die $r$-gliedrigen Gruppen, bei denen dieser Fall eintritt, bilden offenbar ein Seitenstück zu den integrabeln Gruppen.

Durch Bildung von adjungirten und derivirten Gruppen erhält man noch eine ganze Reihe von andern Zahlen, die alle für die Zusammensetzung der $G_r$ charakteristisch sind und zur Classification der verschiedenen Zusammensetzungen dienen können. Als solche Zahlen nennen wir: die Zahlen der von einander unabhängigen Invarianten der verschiedenen adjungirten Gruppen, die Zahl der Invarianten der $m$-ten Adjungirten, die zu der $q$-ten Derivirten gehört, die Gliederzahl der $m$-ten Adjungirten der $q$-ten Derivirten und so weiter.

\medskip

Auf \mbox{\hyperlink{lie-tg-III-de-S-296}{S.~296}} erwähnten wir, dass die Bezeichnung $m$-fach transitiv etwas missliches hat. Das missliche bestand darin, dass die Bezeichnung auf gewisse Gruppen nicht anwendbar war. Man kann diesen Uebelstand vermeiden, wenn man zur Charakterisirung der Transitivität einer $r$-gliedrigen Gruppe des $R_n$ nicht blos ganze, sondern auch gebrochene Zahlen anwendet. Wir wollen kurz andeuten, wie das auszuführen ist.

Hat man eine $r$-gliedrige Gruppe $G_r$ des $R_n$, so gilt jedenfalls Folgendes: Der $R_n$ wird erst dann intransitiv transformirt, wenn man gerade $m \geqq 0$ Punkte von allgemeiner gegenseitiger Lage festhält, und nach Festhaltung von $m$ solchen Punkten: $P_1 \ldots P_m$ zerfällt der $R_n$ in $\infty^{n-n_1}$ $n_1$-fach ausgedehnte invariante Mannigfaltigkeiten, auf deren jeder die Punkte transitiv transformirt werden. Als erstes Mass für die Transitivität von $G_r$ würde dann die Zahl:
\[
m + \frac{n_1}{n}
\]
dienen können. Hat man $P_1 \ldots P_m$ festgehalten, so wird man noch gerade $m_1$ Punkte: $Q_1 \ldots Q_{m_1}$ von allgemeiner und allgemeiner gegenseitiger Lage festhalten müssen, damit der $R_n$ nicht blos in invariante Mannigfaltigkeiten von $n_1$ Dimensionen, sondern in invariante Mannigfaltigkeiten von $n_2$ Dimensionen zerfällt, wo $n_2$ möglichst gross aber kleiner als $n_1$ ist. In ähnlicher Weise wird man die Zahlen $m_2$ und $n_3$, $m_3$ und $n_4$, \ldots{} definiren und wird als Mass für die Transitivität von $G_r$ die Zahlenreihe:
\[
m + \frac{n_1}{n}, \quad m_1 + \frac{n_2}{n}, \quad m_2 + \frac{n_3}{n}, \cdots
\]
erhalten, die natürlich, da $r$ endlich ist, schliesslich einmal abbricht. Zum Beispiel besteht diese Reihe für die allgemeine projective Gruppe des $R_n$ blos aus einer Zahl, denn $n_1, m_1, n_2 \ldots$ werden alle gleich Null und $m = n + 2$. Für die conforme Gruppe des $R_3$ erhält man die Zahlen:
\[
3 + \frac{1}{3},\; 1,
\]
während die Zahlenreihe:
\[
1 + \frac{2}{3},\; 1 + \frac{1}{3},\; 1
\]
\Folio{747}{Kapitel 28}{lie-III-later}{\PrintNumber{747}{747}}das Mass für die Transitivität der Gruppe der Euklidischen Bewegungen im $R_3$ darstellt.

Die eben definirten ganzen Zahlen $m,\allowbreak{} n_1,\allowbreak{} m_1,\allowbreak{} n_2 \ldots$ stehen in einem einfachen Zusammenhange mit gewissen Zahlen, die wir schon auf S.~218 ff. von Abschn. I kennen gelernt haben. Wir begnügen uns jedoch mit einem Hinweise darauf.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{140}

Wir wollen hier schliesslich noch kurz auf den Zusammenhang der Theorie der höheren complexen Zahlen mit der Gruppentheorie eingehen.

Unter einer höheren complexen Zahl verstehen wir mit \gesperrt{Hamilton} (1843), \gesperrt{Grassmann} (1844) und ihren Nachfolgern einen Ausdruck von der Form:
\[
u = x_1 e_1 + \cdots + x_n e_n,
\]
wo $x_1 \ldots x_n$ gewöhnliche complexe Zahlen von der Form: $\alpha + \beta i$ bedeuten\EDNote{fn132}{747}{*)}{Man kann unter $x_1 \ldots x_n$ natürlich auch reelle Zahlen verstehen.}, während $e_1 \ldots e_n$ keine derartigen Zahlen, sondern Einheiten sind, deren besondere Eigenschaften durch Uebereinkunft festgesetzt werden müssen.

Wir setzen zunächst fest, dass zwei complexe Zahlen: $u = \Sigma x_\nu e_\nu$ und $v = \Sigma y_\nu e_\nu$ dann und nur dann einander gleich sein sollen, wenn die $n$ Gleichungen: $y_\nu = x_\nu$ erfüllt sind; in diesem Falle sagen wir, dass $e_1 \ldots e_n$ ein irreducibles System von Einheiten bilden. Ferner bestimmen wir, dass die Addition und Subtraction nach den gewöhnlichen Regeln ausgeführt werden soll, also:
\[
u \pm v = \sum_{1}^{n}{}^{\nu} x_\nu e_\nu \pm \sum_{1}^{n}{}^{\nu} y_\nu e_\nu = \sum_{1}^{n}{}^{\nu} (x_\nu \pm y_\nu) e_\nu.
\]

Was die Multiplication angeht, so definiren wir das Product aus der gewöhnlichen complexen Zahl $z$ und der höheren complexen Zahl $u$ durch die Gleichung:
\[
z \mathbin{.} u = \sum_{1}^{n}{}^{\nu} z x_\nu \mathbin{.} e_\nu = u \mathbin{.} z,
\]
während wir bei der Bildung des Productes der beiden höheren complexen Zahlen $u$ und $v$ das distributive Gesetz als gültig annehmen, das heisst wir setzen:
\[
u v = \sum_{\mu \nu}^{1 \ldots n} x_\mu y_\nu \mathbin{.} e_\mu e_\nu, \quad v u = \sum_{\mu \nu}^{1 \ldots n} x_\mu y_\nu \mathbin{.} e_\nu e_\mu,
\]
\Folio{748}{Kapitel 28}{lie-III-later}{\PrintNumber{748}{748}}so dass $u v$ und $v u$ im Allgemeinen von einander verschieden sind. In entsprechender Weise definiren wir das Product von drei oder mehr höheren complexen Zahlen.

Der Begriff eines Systems höherer complexer Zahlen, \textit{soweit er hiermit definirt ist}, dürfte in voller Allgemeinheit zuerst von \gesperrt{Grassmann} (1844) aufgestellt worden sein. Aber die bisherigen Festsetzungen sind noch viel zu allgemein; man muss noch solche Bestimmungen treffen, dass die Mannigfaltigkeit der Zahlen, die aus den Zahlen von der Form $\Sigma x_\nu e_\nu$ durch Multiplication ableitbar sind, irgendwie begränzt wird.

\gesperrt{Grassmann} selbst hat einen Weg hierzu angegeben, doch führt dieser Weg nur zu gewissen allerdings sehr interessanten Systemen complexer Zahlen, die sehr schöne Anwendungen auf die projective und die metrische Geometrie zulassen. Dagegen hat \gesperrt{Grassmann} merkwürdigerweise einen andern Weg übersehen, der zu mindestens ebenso interessanten und überdies viel mannigfaltigeren Systemen von complexen Zahlen führt. Wenn \gesperrt{Grassmann} behauptet, dass er alle Arten von Multiplicationen oder wenigstens alle interessanten Arten erschöpft habe, so beruht das auf einer freilich verzeihlichen Selbsttäuschung.

Der zweite Weg besteht in der Einführung des Begriffs eines geschlossenen Zahlensystems, eines Systems, dessen Zahlen mit einander multiplicirt stets wieder Zahlen des Systems ergeben. Wir können da offenbar, ohne die Allgemeinheit der Untersuchung einzuschränken, annehmen, dass schon das System der Zahlen $\Sigma x_\nu e_\nu$ selbst geschlossen ist, was wiederum augenscheinlich dann und nur dann eintritt, wenn Relationen von der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-83}{}
\begin{equation}\tag{83}
e_\mu e_\nu = \sum_{1}^{n}{}^{s} \gamma_{\mu \nu s} e_s \range{\mu, \nu = 1 \ldots n}
\end{equation}
bestehen, unter den $\gamma_{\mu \nu s}$ gewöhnliche complexe Zahlen verstanden.

Aber auch der Begriff des geschlossenen Zahlensystems bedarf noch einer Einschränkung, wenn er praktisch anwendbar sein soll. Man kann zum Beispiel verlangen, dass wenigstens im Allgemeinen die Division ausführbar, dass also bei gegebenen $u$ und $v$ sowohl die Gleichung: $w u = v$, als die Gleichung: $u w = v$ im Allgemeinen nach $w$ auflösbar sei. Diese Forderung führt auf die Bedingung, dass keine der beiden Determinanten:
\hypertarget{lie-tg-III-de-Kap-28-Eq-84}{}
\begin{equation}\tag{84}
\left| \sum_{\mu} \gamma_{\mu \nu s} x_\mu \right| \qquad \left| \sum_{\nu} \gamma_{\mu \nu s} x_\nu \right|
\end{equation}
für alle Werthe von $x_1 \ldots x_n$ identisch verschwinden darf.

\Folio{749}{Kapitel 28}{lie-III-later}{\PrintNumber{749}{749}}
Man kann weiter verlangen, dass für die Multiplication das associative Princip gelte, dass also für drei beliebige Zahlen $u, v, w$ stets:
\hypertarget{lie-tg-III-de-Kap-28-Eq-85}{}
\begin{equation}\tag{85}
(u v) w = u (v w)
\end{equation}
werde. Die Coefficienten $\gamma_{\mu \nu s}$ müssen dann den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-86}{}
\begin{equation}\tag{86}
\left\{\begin{gathered}
\sum_{1}^{n}{}^{s} \gamma_{\mu \nu s} \gamma_{s \pi \tau} = \sum_{1}^{n}{}^{s} \gamma_{\nu \pi s} \gamma_{\mu s \tau} \\
{\scriptstyle (\mu, \nu, \pi, \tau = 1 \ldots n)}
\end{gathered}\right.
\end{equation}
genügen. Dieser Begriff eines höheren Systems von complexen Zahlen findet sich implicite jedenfalls schon bei \gesperrt{Hamilton}\EDNote{fn133}{749}{*)}{Uebrigens hat auch \gesperrt{Gauss} offenbar schon 1831 den allgemeinen Begriff eines solchen Systems gehabt.}, der ja auch in den Quaternionen das Zahlensystem aufgestellt hat, das neben den gewöhnlichen complexen Zahlen bei Weitem das schönste ist. Explicite ist der allgemeine Begriff allerdings wohl erst von \gesperrt{Cayley} und namentlich von \gesperrt{Hankel} aufgestellt worden.

Endlich kann man nun auch noch das commutative Princip als gültig annehmen, also festsetzen, dass:
\hypertarget{lie-tg-III-de-Kap-28-Eq-87}{}
\begin{equation}\tag{87}
u v = v u
\end{equation}
sein soll.

Man kann aber auch auf die Möglichkeit der Division verzichten. Eine äusserst wichtige Gattung von Zahlensystemen erhält man da, wenn man für beliebige Zahlen das Gelten der Gleichungen:
\hypertarget{lie-tg-III-de-Kap-28-Eq-88}{}
\begin{equation}\tag{88}
u v + v u = 0, \quad (u v) w + (v w) u + (w u) v = 0
\end{equation}
verlangt. Die $\gamma_{\mu \nu s}$ bestimmen dann augenscheinlich die Zusammensetzung einer $n$-gliedrigen Gruppe und die infinitesimalen Transformationen dieser Gruppe erscheinen als die complexen Zahlen des Systems. Demnach kann man die Aufgabe, alle Zusammensetzungen von $r$-gliedrigen Gruppen zu bestimmen, auch so aussprechen: \textit{es sollen alle geschlossenen Systeme von complexen Zahlen mit $r$ irreducibeln Einheiten bestimmt werden, bei denen für beliebige Zahlen des Systems die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-88}{(88)} identisch erfüllt sind.}

Hier haben wir schon einen Zusammenhang zwischen den höheren complexen Zahlen und der Gruppentheorie. Ein Zusammenhang von andrer Art besteht zwischen der Gruppentheorie und den Zahlensystemen, bei denen das associative Princip gilt und ausserdem im Allgemeinen Division möglich ist. Diesen letzteren Zusammenhang hat zuerst Herr \gesperrt{Poincaré} bemerkt (1884, C. R. Bd. 99, S. 740 ff.), allerdings ohne hervorzuheben, dass er \textit{nur} für Zahlensysteme besteht, die dem associativen Principe gehorchen.

\Folio{750}{Kapitel 28}{lie-III-later}{\PrintNumber{750}{750}}
Um diesen Zusammenhang klar zu machen, deuten wir die Coefficienten $x_\nu$ einer Zahl von der Form $\Sigma x_\nu e_\nu$ als Punktcoordinaten in einem ebenen $R_n$, so dass jede complexe Zahl unsers Systems einen Punkt dieses $R_n$ darstellt. Die Gleichung: $u' = u v$ sagt dann aus, dass jedem Punkte $u$ ein bestimmter Punkt $u'$ zugeordnet ist, der von dem Werthe der Zahl $v$ abhängt. Ausführlich geschrieben lautet diese Beziehung zwischen den Punkten $u$ und $u'$ so:
\hypertarget{lie-tg-III-de-Kap-28-Eq-89}{}
\begin{equation}\tag{89}
x_s' = \sum_{1}^{n}{}^{\mu} \left( \sum_{1}^{n}{}^{\nu} \gamma_{\mu \nu s} y_\nu \right) x_\mu \range{s = 1 \ldots n}.
\end{equation}
Da nun im Allgemeinen Division möglich sein soll und also die Determinanten (84) beide nicht identisch verschwinden, so sind diese Gleichungen sowohl nach den $x$ als nach den $y$ auflösbar, sie stellen also in den Veränderlichen $x$ eine lineare homogene Transformation dar, die $n$ wesentliche Parameter: $y_1 \ldots y_n$ enthält. Demnach können wir die Productgleichung: $u' = u v$ als den symbolischen Ausdruck einer linearen homogenen Transformation mit $n$ Parametern auffassen, eine Auffassung, die schon seit längerer Zeit von verschiedenen Mathematikern angewendet wird.

Führen wir jetzt zuerst die Transformation: $u' = u v$ und dann die Transformation: $u'' = u' w$ aus, so erhalten wir eine Transformation, die symbolisch durch die Gleichung:
\[
u'' = (u v) w
\]
dargestellt wird. Da sich nun diese Gleichung wegen der Gültigkeit des associativen Princips in der Form:
\[
u'' = u (v w)
\]
schreiben lässt und da $(v w)$ eine Zahl unsers Systems ist, so gehört die betreffende Transformation der Schaar (89) an; folglich bildet diese Schaar eine Gruppe.

Die Gruppe (89) ist $n$-gliedrig und da ihre Gleichungen nach den $n$ Parametern $y_1 \ldots y_n$ auflösbar sind, so ist sie einfach transitiv. Ausserdem kann man genau wie auf S.~20 f. von Abschn. I beweisen, dass sie die identische Transformation enthält und dass alle ihre Transformationen paarweise zn einander invers sind; es ist sogar sicher, dass die Parameter $y_1 \ldots y_n$ für die identische Transformation endliche Werthe besitzen.

Zu unserm Zahlensysteme: $\Sigma x_\nu e_\nu$ gehört also eine einfach trausitive lineare homogene Gruppe, in deren endlichen Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-89}{(89)} die Parameter nur linear auftreten. Diese Gruppe findet sich schon bei Herrn \gesperrt{Poincaré}, nur erwähnt Herr \gesperrt{Poincaré} nicht, dass sie
\Folio{751}{Kapitel 28}{lie-III-later}{\PrintNumber{751}{751}}einfach transitiv ist. \gesperrt{Poincaré} hat aber ausserdem ohne Beweis die Behauptung aufgestellt, dass umgekehrt zu jeder linearen homogenen Gruppe von der Form (89) ein Zahlensystem mit $n$ Einheiten gehöre. Im nächsten Kapitel werden wir einen Beweis für die Richtigkeit dieser Behauptung kennen lernen, hier begnügen wir uns mit einigen gruppentheoretischen Bemerkungen.

Die lineare homogene Gruppe (89), die zu unserm Zahlensysteme gehört, ist augenscheinlich ihre eigne Parametergruppe. Schreibt man daher die Gleichungen \hyperlink{lie-tg-III-de-Kap-28-Eq-89}{(89)} in der Form:
\hypertarget{lie-tg-III-de-Kap-28-Eq-90}{}
\begin{equation}\tag{90}
y_s' = \sum_{1}^{n}{}^{\nu} \left( \sum_{1}^{n}{}^{\mu} \gamma_{\mu \nu s} x_\mu \right) y_\nu \range{s = 1 \ldots n}
\end{equation}
und fasst man jetzt die $x$ als Parameter auf, so erhält man eine neue einfache transitive lineare homogene Gruppe, nämlich die zur Gruppe (89) reciproke einfach transitive Gruppe (s. Abschn. I, S. 428). Also gehören zu jedem Zahlensysteme mit $n$ irreducibeln Einheiten zwei reciproke einfach transitive lineare homogene Gruppen.

Das eben Gesagte ist eine unmittelbare Folge der Theorie der Parametergruppe. Ein andrer wichtiger Schluss lässt sich aus der besonderen Form der Gruppe (89) ziehen. Sind nämlich $y_1^0 \ldots y_n^0$ die Parameter, die zur identischen Transformation gehören, so erhält man die allgemeine infinitesimale Transformation der Gruppe (89), wenn man $y_\nu$ durch $y_\nu^0 + \delta y_\nu$ ersetzt, demnach lauten die Gleichungen dieser allgemeinen infinitesimalen Transformation einfach so:
\hypertarget{lie-tg-III-de-Kap-28-Eq-91}{}
\begin{equation}\tag{91}
x_s' = x_s + \sum_{1}^{n}{}^{\mu} \left( \sum_{1}^{n}{}^{\nu} \gamma_{\mu \nu s} \delta y_\nu \right) x_\mu \range{s = 1 \;\; \ldotp\,\ldotp \, n}.
\end{equation}
Man sieht hieraus, dass sich die endlichen Gleichungen der Gruppe (89) aus den infinitesimalen Transformationen der Gruppe ablesen lassen.

Schliesslich noch eins. Setzt man:
\[
X_\nu f = \sum_{\mu s}^{1 \ldots n} \gamma_{\mu \nu s} x_\mu \frac{\partial f}{\partial x_s} \range{\nu = 1 \ldots n},
\]
so sind: $X_1 f \ldots X_n f$ $n$ unabhängige infinitesimale Transformationen der $n$-gliedrigen Gruppe (89), es bestehen daher Relationen von der Form:
\[
(X_\mu X_\nu) = \sum_{1}^{n}{}^{s} c_{\mu \nu s} X_s f \range{\mu, \nu = 1 \ldots n}.
\]
Hier drücken sich die $c_{\mu \nu s}$ in sehr einfacher Weise durch die $\gamma_{\mu \nu s}$ aus. Berechnet man nämlich die $(X_\mu X_\nu)$ und benutzt man die Relationen
\Folio{752}{Kapitel 28}{lie-III-later}{\PrintNumber{752}{752}}(86), die in Folge des associativen Princips zwischen den $\gamma_{\mu \nu s}$ bestehen, so kommt:
\[
c_{\mu \nu s} = \gamma_{\mu \nu s} - \gamma_{\nu \mu s}.
\]

Dies möge genügen, kommen wir doch in dem nächsten Kapitel noch einmal auf den Zusammenhang zwischen den hier besprochenen Zahlensystemen und der Gruppentheorie zurück. Jedenfalls geht aber aus dem Gesagten hervor, dass die Theorie der höhern complexen Zahlen durch die Verbindung mit der Gruppentheorie einen ganz neuen Inhalt gewinnt und dass sie zu einer merkwürdigen Klasse von projectiven Gruppen führt.

Auch die \gesperrt{Grassmann}schen complexen Zahlen stehen zu gewissen Gruppen in sehr enger Beziehung, aber die Beziehung ist von ganz andrer Art. Allerdings lässt sich auch jede Multiplication der \gesperrt{Grassmann}schen Zahlen mit einer unter ihnen als eine Operation auffassen, die ein gewisses Gebiet transformirt, nämlich das Gebiet, das aus den sämmtlichen ebenen Mannigfaltigkeiten eines bestimmten Raumes besteht, jedoch ist diese Operation keine Transformation im strengen Sinne des Worts.

Zum Schlusse wollen wir einer gewissen Verallgemeinerung gedenken, die man mit dem Begriffe der Systeme von complexen Zahlen vornehmen kann.

Jedes bilineare Symbol (vgl. \mbox{\hyperlink{lie-tg-III-de-S-604}{S.~604}} ff.):
\[
\sum_{i k}^{1 \ldots r} \omega_{i k}(z_1 \ldots z_r) \frac{\partial U}{\partial z_i} \frac{\partial V}{\partial z_k} = |U V|,
\]
für das die Identitäten:
\[
|U V| + |V U| \equiv 0, \quad ||U V|\, W| + ||V W|\, U| + ||W U|\, V| \equiv 0
\]
gelten, kann als eine Multiplicationsoperation aufgefasst werden, wenn man nämlich die Functionen der Veränderlichen $z_1 \ldots z_r$ als die Grössen betrachtet, die mit einander multiplicirt werden. Die Bestimmung aller derartigen Multiplicationen wird durch die Theorie der Functionengruppen geleistet (s. a. a. O.). Freilich gehört zu einer solchen Multiplication keine Addition.

Ist insbesondere:
\[
\omega_{i k}(z_1 \ldots z_r) = \sum_{1}^{r}{}^{s} c_{i k s} z_s
\]
\Folio{753}{Kapitel 29}{lie-III-later}{\PrintNumber{753}{753}}und beschränkt man sich auf die Multiplication linearer homogener Functionen der Veränderlichen, so kommt man wieder auf geschlossene Systeme complexer Zahlen; es sind das die auf \mbox{\hyperlink{lie-tg-III-de-S-749}{S.~749}} besprochenen, deren Theorie mit der Bestimmung aller möglichen Zusammensetzungen von $r$-gliedrigen Gruppen gleichbedeutend ist.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-de}{29}{Die gruppentheoretischen Arbeiten Andrer.}{Kapitel 29. Die gruppentheoretischen Arbeiten Andrer.}

Die gruppentheoretischen Untersuchungen \gesperrt{Lies}, so wie sie in diesem Werke dargestellt sind, waren in allen wesentlichen Punkten schon 1884 zum Abschluss gebracht, also bevor von andrer Seite Beiträge zu der Theorie geliefert wurden\EDNote{fn134}{753}{*)}{Allerdings hat \gesperrt{Picard} schon 1883 in den Comptes Rendus (Bd. 96, S. 1131) eine äusserst wichtige Arbeit veröffentlicht, in der er \gesperrt{Lies} Theorien verwerthete, diese Arbeit kann aber hier nicht mit berücksichtigt werden, weil sie sich nicht mit der Gruppentheorie an sich, sondern mit der Integrationstheorie beschäftigt. In dem Werke über Integrationstheorie gedenken wir näher auf sie einzugehen.}. Da nun diese Untersuchungen ganz auf eignen Füssen stehen und an und für sich ein abgeschlossenes Ganzes bilden, so hatten wir bisher keine Veranlassung auf die gruppentheoretischen Arbeiten Andrer Rücksicht zu nehmen. Da aber die Zahl dieser Arbeiten schon ganz beträchtlich ist und da in ihnen der Ausbau der Theorie nach verschiedenen Seiten hin gefördert worden ist, so wollen wir jetzt einen kurzen Bericht über diese Arbeiten geben. Der Leser wird dadurch wenigstens einen Ueberblick über alles das gewinnen, was ausser den \gesperrt{Lie}schen Untersuchungen für die Gruppentheorie geleistet worden ist.

Wir müssen uns aber dabei einige Beschränkungen auferlegen. Da wir nämlich in den vorliegenden drei Abschnitten nur die Theorie der \textit{endlichen} continuirlichen Gruppen behandelt haben, während wir die Theorie der unendlichen Gruppen, die allgemeine Theorie der Differentialinvarianten und die Integrationstheorie nur gelegentlich streiften, so werden wir auch hier nur solche Arbeiten berücksichtigen, die sich auf die Theorie der endlichen continuirlichen Gruppen beziehen; dagegen werden wir Arbeiten über unendliche continuirliche Gruppen, über Differentialinvarianten und Integrationstheorie höchstens erwähnen, aber nicht auf ihren Inhalt eingehen.

\Folio{754}{Kapitel 29}{lie-III-later}{\PrintNumber{754}{754}}
Wir besprechen der Reihe nach die Untersuchungen von \gesperrt{Engel}, von \gesperrt{Killing}, von \gesperrt{Study}, \gesperrt{Schur} und \gesperrt{Maurer}, bei denen \gesperrt{Studys}, soweit sie sich auf die höheren complexen Zahlen beziehen, werden wir auch die von \gesperrt{Scheffers} berücksichtigen. Alsdann besprechen wir eine Anzahl Arbeiten, die von verschiedenen herrühren und die meistens als Leipziger Dissertationen erschienen sind. Endlich erwähnen wir noch die wichtigsten übrigen Arbeiten, die mit der Theorie der continuirlichen Gruppen in Zusammenhang stehen, die wir aber hier nicht besprechen können, weil ihr Inhalt aus dem Rahmen dieses Werkes heraustritt.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{141}

\begin{center}
\gesperrt{Engel.}
\end{center}

Die erste gruppentheoretische Arbeit \gesperrt{Engels} ist seine Habilitationsschrift von 1885\EDNote{fn135}{754}{*)}{Ueber die Definitionsgleichungen der continuirlichen Transformationsgruppen, Math. Ann. Bd. 27, S. 1---57.}. \gesperrt{Engel} entwickelt darin eine allgemeine Methode, um die Definitionsgleichungen (s. Abschn. I, Kapitel 11) von beliebig vielen continuirlichen Gruppen aufzustellen. Diese Methode beruht aber auf der Betrachtung gewisser unendlicher continuirlicher Gruppen, sie kann also hier nicht besprochen werden. Nur zweierlei sei bemerkt. Erstens führt \gesperrt{Engel} die Aufstellung der Definitionsgleichungen gewisser unendlicher continuirlicher Gruppen auf die Bestimmung der infinitesimalen Transformationen gewisser endlicher continuirlicher Gruppen zurück und stellt auf diese Weise einen merkwürdigen Zusammenhang zwischen den unendlichen und den endlichen continuirlichen Gruppen her. Zweitens hat \gesperrt{Lie} erkannt, dass die \gesperrt{Engel}sche Methode zu den Definitionsgleichungen aller endlichen und unendlichen continuirlichen Gruppen führt und dass sie aus der allgemeinen Theorie der Differentialvarianten in sehr einfacher Weise abgeleitet werden kann. In dem auf \mbox{\hyperlink{lie-tg-III-de-S-712}{S.~712}} angekündigten Werke, das ausser den Differentialinvarianten und der Integrationstheorie auch noch die Theorie der unendlichen Gruppen behandeln soll, wird sich Gelegenheit finden darauf zurückzukommen.

In einer Arbeit aus dem Jahre 1886 (Leipz. Ber. 1886, S.~83---94) beschäftigt sich \gesperrt{Engel} mit der Zusammensetzung der Gruppen. Auf Grund der von \gesperrt{Lie} entwickelten Vorstellungen: Abbildung der infinitesimalen Transformationen einer Gruppe auf die Punkte eines Raumes, Auffassung der Klammeroperation als einer Multiplication von zwei infinitesimalen
\Folio{755}{Kapitel 29}{lie-III-later}{\PrintNumber{755}{755}}Transformationen u. s. w. formulirt er das Problem der Bestimmung aller Zusammensetzungen von $r$-gliedrigen Gruppen invariantentheoretisch. Er führt es zurück auf die invariantentheoretische Untersuchung einer trilinearen Form:
\[
F = \sum_{i k s}^{1 \ldots r} c_{i k s} x_i y_k u_s,
\]
die zwei Reihen: $x_1 \ldots x_r$ und $y_1 \ldots y_r$ von Punktcoordinaten und eine Reihe: $u_1 \ldots u_r$ von Ebenencoordinaten enthält und von der zwei Covarianten, nämlich:
\[
\Phi = \sum_{i k s}^{1 \ldots r} (c_{i k s} + c_{k i s})\, x_i y_k u_s
\]
und:
\[
\Psi = \sum_{i k j s}^{1 \ldots r} C_{i k j s} x_i y_k z_j u_s
\]
identisch verschwinden. Hierbei bedeutet $C_{i k j s}$ die linke Seite der bekannten \gesperrt{Lie}schen Gleichung:
\[
C_{i k j s} = \sum_{1}^{r}{}^{\tau} (c_{i k \tau} c_{\tau j s} + c_{k j \tau} c_{\tau i s} + c_{j i \tau} c_{\tau k s}) = 0,
\]
die von jeder Zusammensetzung $c_{i k s}$ einer $r$-gliedrigen Gruppe erfüllt wird.

Die Betrachtung der Form $F$ führt in einfachster Weise zu der adjungirten Gruppe u. s. w. Zum Beispiel ist:
\[
x_i' = x_i + \frac{\partial F}{\partial u_i}\,\delta t \range{i = 1 \ldots r},
\]
wenn man die $y$ als Parameter auffasst, die allgemeine infinitesimale Transformation der adjungirten Gruppe der Zusammensetzung $c_{i k s}$ und:
\[
u_i' = u_i - \frac{\partial F}{\partial x_i}\,\delta t \range{i = 1 \ldots r}
\]
ist die allgemeine Transformation der zur Adjungirten dualistischen Gruppe; das identische Verschwinden der Covarianten $\Phi$ und $\Psi$ sagt aus, dass die adjungirte Gruppe die Form $F$ invariant lässt.

Die lineare Form:
\[
\sum_{1}^{r}{}^{k} \frac{\partial^2 F}{\partial x_k \partial u_k} = \sum_{1}^{r}{}^{i} x_i \sum_{1}^{r}{}^{k} c_{i k k}
\]
\Folio{756}{Kapitel 29}{lie-III-later}{\PrintNumber{756}{756}}ist eine Covariante von $F$, gleich Null gesetzt stellt sie daher in dem $R_{r-1}$ mit den homogenen Punktcoordinaten $x_1 \ldots x_r$ eine ebene Mannigfaltigkeit dar, die bei der adjungirten Gruppe invariant bleibt und die infolgedessen, wenn sie nicht identisch verschwindet, eine $(r - 1)$-gliedrige invariante Untergruppe der $r$-gliedrigen Gruppe von der Zusammensetzung $c_{i k s}$ darstellt. Andrerseits zeigen die Gleichungen:
\[
\sum_{1}^{r}{}^{s} C_{i k s s} = \sum_{1}^{r}{}^{\tau} c_{i k \tau} \sum_{1}^{r}{}^{s} c_{\tau s s} = 0,
\]
dass jene lineare Form nur dann nicht identisch zu verschwinden braucht, wenn alle $r$-reihigen Determinanten der Matrix:
\[
\left|\begin{array}{c}
c_{i k 1} \cdots c_{i k r} \\[2pt]
{\scriptstyle (i,\, k = 1 \, \ldotp\;\ldotp \, r)}
\end{array}\right|
\]
verschwinden, wenn also die $r$-gliedrige Gruppe von der Zusammensetzung $c_{i k s}$ nicht ihre eigne Derivirte ist. Es ist das eine neue Ableitung der \gesperrt{Lie}schen Sätze auf \mbox{\hyperlink{lie-tg-III-de-S-692}{S.~692}} f. (vgl. auch Abschn. I, S. 576 f.).

Wegen des identischen Verschwindens der Covariante $\Phi$ kann $F$ auch als eine Form mit einer Reihe Linien- und einer Reihe Ebenencoordinaten aufgefasst werden. Die Gleichung: $F = 0$ ordnet dann jeder Geraden des $R_{r-1}$ einen Punkt zu. Liegt dieser Punkt auf der Geraden oder wird er unbestimmt, so ist die Gerade das Bild einer zweigliedrigen Untergruppe der $r$-gliedrigen Gruppe von der Zusammensetzung $c_{i k s}$, wird der Punkt insbesondere unbestimmt, so besteht diese Untergruppe aus vertauschbaren Transformationen. Da nun das Unbestimmtwerden des Punktes $r$ Bedingungen repräsentirt und da es im $R_{r-1}$ $\infty^{2r-4}$ Gerade giebt, so erhält man den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{1} \textit{Jede $r$-gliedrige Gruppe enthält mindestens $\infty^{r-4}$ zweigliedrige Untergruppen mit paarweise vertauschbaren infinitesimalen Transformationen, insbesondere enthält jede viergliedrige Gruppe mindestens eine.}

Diesen Satz, den \gesperrt{Killing} schon vorher, aber ohne Beweis veröffentlicht hatte (Braunsberger Programm von 1884), benutzt \gesperrt{Engel} um zu beweisen, dass jede Gruppe mit mehr als vier Parametern viergliedrige Untergruppen enthält. Der betreffende Beweis, dessen Verfahren dem Beweise \gesperrt{Lies} für die Existenz dreigliedriger Untergruppen nachgebildet ist, kann jetzt kurz so geführt werden: Jede $G_r$ mit mehr als vier Parametern enthält eine $G_2$ mit paarweise vertauschbaren Transformationen. Diese $G_2$ steckt nach Abschn. I, S. 593 Theor. 106 in einer $G_3$, die offenbar integrabel ist (s. \mbox{\hyperlink{lie-tg-III-de-S-715}{S.~715}}, Theor. 64) und die infolgedessen in mindestens einer $G_4$ steckt (dieser Abschn. \mbox{\hyperlink{lie-tg-III-de-S-681}{S.~681}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-8}{Satz~8}}).

\Folio{757}{Kapitel 29}{lie-III-later}{\PrintNumber{757}{757}}
In einer Reihe von „Kleineren Beiträgen zur Gruppentheorie“ hat \gesperrt{Engel} ferner Untersuchungen über verschiedene Theile der Gruppentheorie veröffentlicht\EDNote{fn136}{757}{*)}{I u. II Leipz. Ber. 1887, S.~89 ff., III ebd. 1891, S.~47 ff.; IV ebd. 1891, S.~308 ff.; V ebd. 1891, S.~585 ff.; VI, ebd. 1892, S.~43 ff.; VII, ebd. 1892, S.~292 ff.; VIII, ebd. 1893, S.~360 ff.}.

In Nr. I dieser Beiträge bespricht er den Sinn der speciellen \gesperrt{Jacobi}schen Identität, also der Identität zwischen drei beliebigen infinitesimalen Punkttransformationen; er zeigt, dass diese Identität nichts andres ist als die Substitutionenidentität:
\[
(U^{-1} T U)^{-1}\, U^{-1} S U (U^{-1} T U) \equiv U^{-1} T^{-1} S T U
\]
für den Fall, dass die drei Substitutionen $S, T, U$ infinitesimal werden. Angeregt wurde \gesperrt{Engel} hierzu durch die Deutung, die \gesperrt{Lie} für die allgemeine \gesperrt{Jacobi}sche Identität gefunden hatte (s. Abschn. II, S. 278 ff.).

In Nr. II stellt \gesperrt{Engel} einen wichtigen Satz auf, den wir jetzt folgendermassen aussprechen können:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{2} \textit{Eine $r$-gliedrige Gruppe $G_r$ ist stets dann aber auch nur dann integrabel, wenn sie keine einfache dreigliedrige Untergruppe enthält.}

Allerdings enthält der Beweis \gesperrt{Engels} insofern eine Lücke, als er ohne Weiteres voraussetzt, dass die dreigliedrige einfache Gruppe zu einer $G_r$, die keine dreigliedrige einfache Untergruppe enthält, auch nicht meroedrisch isomorph sein könne. \gesperrt{Engel} bemerkte später diese Lücke und machte in dem Jahrb. über die Fortschr. der Math. Bd. 19, S. 356 darauf aufmerksam. \gesperrt{Killing} leitete dann den \gesperrt{Engel}schen Satz aus seinen allgemeinen Theorien über die Zusammensetzung ab, aber da der Satz auch bei \gesperrt{Killing} nicht streng bewiesen zu sein schien, so sah sich \gesperrt{Engel} veranlasst in Nr. 8 seiner Beiträge die Lücke seines ursprünglichen Beweises auszufüllen.

Wir können hier den Beweis nur andeuten.

Enthält eine $G_r$ keine einfache $G_3$, also keine $G_3$ von der Zusammensetzung:
\hypertarget{lie-tg-III-de-Kap-29-Eq-1}{}
\begin{equation}\tag{1}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\end{equation}
und ist die $G_3$ von dieser Zusammensetzung auch nicht mit $G_r$ meroedrisch isomorph, so gilt nach Theor. 58, \mbox{\hyperlink{lie-tg-III-de-S-688}{S.~688}} zunächst folgendes: Enthält die $G_r$ eine $G_{r-1}$, so enthält sie auch eine invariante $G_{r-1}$. Die $G_r$ enthält nun sicher dreigliedrige Untergruppen, diese sind nicht einfach, sie sind also integrabel und stecken in je einer viergliedrigen
\Folio{758}{Kapitel 29}{lie-III-later}{\PrintNumber{758}{758}}Untergruppe der $G_r$ (s. \mbox{\hyperlink{lie-tg-III-de-S-681}{S.~681}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-8}{Satz~8}}). Diese viergliedrigen Untergruppen sind von derselben Beschaffenheit wie die $G_r$, sie enthalten also je eine dreigliedrige invariante Untergruppe, die natürlich integrabel ist, folglich sind sie auch integrabel (s. \mbox{\hyperlink{lie-tg-III-de-S-680}{S.~680}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-6}{Satz~6}}) und stecken jede in einer fünfgliedrigen Untergruppe der $G_r$. Fährt man in dieser Weise fort, so erkennt man, dass die $G_r$ eine invariante $G_{r-1}$ enthält, die integrabel ist, dass also die $G_r$ selbst integrabel ist.

Jetzt ist noch zu zeigen, dass es keine $G_{r+3}$ giebt, die keine $G_3$ von der Zusammensetzung (1) enthält und mit der die $G_3$ von der Zusammensetzung (1) auch nicht meroedrisch isomorph ist. Gäbe es eine solche $G_{r+3}$, so enthielte sie eine invariante $G_r$. Wir können offenbar voraussetzen, dass die $G_3$ von der Zusammensetzung (1) nicht mit dieser $G_r$ isomorph ist, dass also die $G_r$ integrabel ist. Dieser Fall kann wiederum durch einfache Ueberlegungen auf den zurückgeführt werden, dass die $G_r$ aus paarweise vertauschbaren infinitesimalen Transformationen besteht und keine in der $G_{r+3}$ invariante Untergruppe enthält. Ist die $G_r$ so beschaffen, so transformirt die Adjungirte der $G_{r+3}$ den invarianten ebenen $R_{r-1}$ der $\infty^{r-1}$ infinitesimalen Transformationen von $G_r$ durch eine dreigliedrige projective Gruppe $\gamma$, die keine ebene Mannigfaltigkeit des $R_{r-1}$ stehen lässt. Hieraus folgt, dass $\gamma$ die dreigliedrige projective Gruppe einer möglichst gekrümmten rationalen Curve $(r - 1)$-ter Ordnung des $R_{r-1}$ ist\EDNote{fn137}{758}{*)}{Eine dreigliedrige projective Gruppe des $R_{r-1}$, die keine ebene Mannigfaltigkeit dieses Raumes in Ruhe lässt, ist nothwendig einfach, sie enthält andrerseits eine integrable $G_2$, die einen Punkt in Ruhe lässt, sie lässt also eine Curve in Ruhe, die natürlich möglichst gekrümmt ist. Das Uebrige ergiebt sich aus \mbox{\hyperlink{lie-tg-III-de-Kap-9-Satz-2}{Satz~2}} auf \mbox{\hyperlink{lie-tg-III-de-S-187}{S.~187}}.}, und dass die Zusammensetzung der $G_{r+3}$ die folgende Form erhalten kann:
\hypertarget{lie-tg-III-de-Kap-29-Eq-2}{}
\begin{equation}\tag{2}
\left\{
\begin{gathered}
(Y_1 Y_2) = Y_1 f + \sum_{1}^{r}{}^{k} a_k X_k f, \quad (Y_2 Y_3) = Y_3 f + \sum_{1}^{r}{}^{k} c_k X_k f \\
(Y_1 Y_3) = 2 Y_2 f + \sum_{1}^{r}{}^{k} b_k X_k f \\
(Y_1 X_\mu) = \mu X_{\mu+1} f, \quad (Y_3 X_\mu) = - (r - \mu + 1) X_{\mu-1} f \\
(Y_2 X_\mu) = \frac{r - 2\mu + 1}{2}\, X_\mu f \\
(X_j X_\mu) = 0 \range{j,\, \mu = 1 \ldots r},
\end{gathered}
\right.
\end{equation}
wo natürlich $X_{r+1} f$ und $X_0 f$ gleich Null zu setzen sind. Durch eine ähnliche Rechnung wie auf \mbox{\hyperlink{lie-tg-III-de-S-736}{S.~736}} kann man nunmehr zeigen, dass die $a, b, c$ bei geeigneter Wahl von $Y_1 f, Y_2 f, Y_3 f$ verschwinden, dass
\Folio{759}{Kapitel 29}{lie-III-later}{\PrintNumber{759}{759}}also die $G_{r+3}$ eine $G_3$ von der Zusammensetzung (1) enthält. Man kommt also auf einen Widerspruch und somit ist der \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-2}{Satz~2}} vollständig bewiesen.

Es liegt auf der Hand, dass dieser Satz die Bestimmung aller Zusammensetzungen von nicht integrabeln Gruppen mit 4, 5 und 6 Parametern wesentlich vereinfacht (vgl. \mbox{\hyperlink{lie-tg-III-de-S-744}{S.~744}}).

In Nr. III seiner Beiträge giebt Engel eine sehr einfache Ableitung der Lieschen Sätze über infinitesimale Berührungstransformationen (s. Abschn. II, Kap. 15). Er geht aus von einer endlichen Berührungstransformation $S$, vermöge deren die Gleichung:
\hypertarget{lie-tg-III-de-Kap-29-Eq-3}{}
\begin{equation}\tag{3}
dz' - \sum_{1}^{n}{}^{i} p_{i}' dx_{i}' = \varrho(z, x, p)\left(dz - \sum_{1}^{n}{}^{i} p_{i} dx_{i}\right)
\end{equation}
besteht, und von einer infinitesimalen Berührungstransformation:
\[
Af = \zeta \frac{\partial f}{\partial z} + \sum_{1}^{n}{}^{i} \left(\xi_i \frac{\partial f}{\partial x_i} + \pi_i \frac{\partial f}{\partial p_i}\right).
\]
In (3) kann man nun die $dz$ und $dx_i$ gleich den Zuwachsen setzen, die $z$ und die $x_i$ bei der infinitesimalen Transformation $Af$ erhalten, und es sind dann offenbar die $dz', dx_i'$ die Zuwachse, die $z'$ und die $x_i'$ bei der infinitesimalen Berührungstransformation erhalten, die entsteht, wenn man in $Af$ vermöge $S$ die neuen Veränderlichen $z', x', p'$ einführt. Hieraus ergiebt sich ohne Weiteres, wie sich die charakteristische Function:
\[
U = \sum_{1}^{n}{}^{i} p_i \xi_i - \zeta
\]
von $Af$ bei der endlichen Berührungstransformation $S$ ändert. Lässt man die Berührungstransformation $S$ infinitesimal $= Bf$ werden und $V$ ihre charakteristische Function sein, so geht $Af$ bei Ausführung von $S$ in die infinitesimale Transformation: $Af + \delta t (AB)$ über, deren charakteristische Function man berechnen kann. Man findet daher auch die charakteristische Function von $(AB)$ ausgedrückt durch $U$ und $V$.

Diese Betrachtungen sind besonders deshalb wichtig, weil sie sich auf die Transformationen übertragen lassen, die eine beliebige Pfaffsche Gleichung in $n$ Veränderlichen invariant lassen.

In Nr. IV und V seiner Beiträge beschäftigt sich Engel damit, die von Schur gefundenen Resultate möglichst einfach abzuleiten und
\Folio{760}{Kapitel 29}{lie-III-later}{\PrintNumber{760}{760}}sie mit denen Lies in Verbindung zu bringen. Wir ziehen daher vor, den Inhalt dieser Arbeiten bei der Darstellung der Schurschen Untersuchungen zu verwerthen.

In Nr. VI stellt Engel, anknüpfend an die Schurschen Ergebnisse, einen merkwürdigen Satz über die kanonische Parametergruppe auf. Schur hatte nämlich gezeigt, dass die infinitesimalen Transformationen der (ersten) kanonischen Parametergruppe, die zu einer gegebenen Zusammensetzung $c_{iks}$ von $r$-gliedrigen Gruppen gehört, als Quotienten beständig convergenter Potenzreihen darstellbar sind, die alle denselben Nenner haben. Engel bestimmt nun die Nullstellen dieses Nenners. Wir begnügen uns mit der Mittheilung der betreffenden Formeln.

Setzt man:
\hypertarget{lie-tg-III-de-Kap-29-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{gathered}
E_{sk}^{(0)} = \varepsilon_{sk}, \quad E_{sk}^{(1)} = \sum_{\tau}^{1 \ldots r} c_{k\tau s} e_\tau \\[4pt]
E_{sk}^{(n+1)} = \sum_{\tau_1 \ldots \tau_n}^{1 \ldots r} E_{s\tau_1}^{(1)} E_{\tau_1\tau_2}^{(1)} \cdots E_{\tau_{n-1}\tau_n}^{(1)} E_{\tau_n k}^{(1)} \\[2pt]
{\scriptstyle (s,\; k = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-29-Eq-5}{}
\begin{equation}\tag{5}
\psi_{sk} = \sum_{0}^{\infty}{}^{\nu} \frac{1}{(\nu + 1)!} E_{sk}^{(\nu)},
\end{equation}
wo die $\psi_{sk}$ beständig convergente Potenzreihen sind, so ist der bewusste Nenner einfach die Determinante der $\psi_{sk}$. Durch Benutzung der von Schur bemerkten Relationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-6}{}
\begin{equation}\tag{6}
\sum_{1}^{r}{}^{j} E_{sj}^{(u)} E_{jk}^{(\nu)} = E_{sk}^{(\mu + \nu)} \range{\mu, \nu = 0, 1, 2 \ldots}
\end{equation}
und des Multiplicationssatzes der Determinanten gelingt es nun Engel, die Determinante der $\psi_{sk}$ in ein beständig convergentes unendliches Product von ganzen rationalen Functionen zu zerlegen, sie wird nämlich gleich:
\hypertarget{lie-tg-III-de-Kap-29-Eq-7}{}
\begin{equation}\tag{7}
e^{\frac{1}{2} \sum\limits_{\tau}^{1 \ldots r} E_{\tau\tau}^{(1)}} \cdot \prod_{1}^{\infty}{}^{\nu} \left|\varepsilon_{sk} + \frac{1}{2\nu\pi i} E_{sk}^{(1)}\right| \cdot \left|\varepsilon_{sk} - \frac{1}{2\nu\pi i} E_{sk}^{(1)}\right|.
\end{equation}
Damit sind zugleich alle Nullstellen dieses Nenners angebbar.

In Nr. VII seiner Beiträge behandelt Engel die reellen Berührungstransformationsgruppen, die irreducibel sind, die also nicht durch
\Folio{761}{Kapitel 29}{lie-III-later}{\PrintNumber{761}{761}}reelle Berührungstransformationen in Gruppen von Punkttransformationen übergeführt werden können. Die in dieser Arbeit aufgestellten Sätze sind, soweit sie die Ebene betreffen, schon auf \mbox{\hyperlink{lie-tg-III-de-S-384}{S.~384}} f. mitgetheilt worden, wir begnügen uns daher mit der Angabe, dass die allgemeine projective Gruppe der Ebene durch eine imaginäre Berührungstransformation in eine reelle irreducible Berührungstransformationsgruppe übergeht, deren infinitesimale Transformationen die charakteristischen Functionen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-8}{}
\begin{equation}\tag{8}
\boxed{\begin{gathered}
1,\; x,\; y,\; x^2 + y^2,\; z - \frac{1}{2} xy \\[4pt]
x(x^2 + y^2) - 4y\left(z - \frac{1}{2} xy\right),\; y(x^2 + y^2) + 4x\left(z - \frac{1}{2} xy\right) \\[4pt]
(x^2 + y^2)^2 + 16\left(z - \frac{1}{2} xy\right)^2
\end{gathered}}
\end{equation}
besitzen. Entsprechendes gilt für die allgemeine projective Gruppe jedes beliebigen Raumes $R_n$\unclear{,} und zwar verwandeln sich merkwürdigerweise
alle ebenen Mannigfaltigkeiten des $R_n$ bei der betreffenden imaginären Berührungstransformation in lauter $(n - 1)$-fach ausgedehnte imaginäre Mannigfaltigkeiten zweiten Grades.

Die beiden Arbeiten Engels über die Invariantentheorie der Systeme von Pfaffschen Gleichungen\EDNote{fn138}{761}{*)}{Leipz. Ber. 1889, S.~157 ff. u. 1890, S.~192 ff.} behandeln fast nur Gegenstände, die hier nicht berücksichtigt werden können, blos ein darin enthaltener Satz darf nicht unerwähnt bleiben, es ist dieser:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{3} \textit{Lässt eine Transformation das System der linearen partiellen Differentialgleichungen:}
\hypertarget{lie-tg-III-de-Kap-29-Eq-9}{}
\begin{equation}\tag{9}
X_1 f = 0, \ldots, X_m f = 0
\end{equation}
\textit{invariant, so lässt sie auch das System:}
\hypertarget{lie-tg-III-de-Kap-29-Eq-10}{}
\begin{equation}\tag{10}
X_\mu f = 0, \quad (X_\mu X_\nu) = 0 \range{\mu, \nu = 1 \ldots m}
\end{equation}
\textit{invariant.}

Der Beweis dieses Satzes ergiebt sich sofort aus den Betrachtungen auf S.~84 von Abschn. I. Von grossem Nutzen ist der Satz bei der Untersuchung solcher Gruppen von Punkttransformationen, die ein nicht integrables System von Pfaffschen Gleichungen invariant lassen. Lässt z. B. eine Gruppe $G$ des $R_4$ ein nicht unbeschränkt integrables System von zwei Pfaffschen Gleichungen invariant, so lässt sie auch das entsprechende System: $X_1 f = 0, X_2 f = 0$ von zwei
\Folio{762}{Kapitel 29}{lie-III-later}{\PrintNumber{762}{762}}linearen partiellen Differentialgleichungen invariant (vgl. Abschn. I, S. 102 ff.), diese beiden Gleichungen bilden aber kein zweigliedriges vollständiges System, also lässt $G$ auch das System der drei Gleichungen: $X_1 f = 0,\allowbreak{} X_2 f = 0,\allowbreak{} (X_1 X_2) = 0$ und die diesem Systeme entsprechende Pfaffsche Gleichung invariant. Ist nun diese Pfaffsche Gleichung integrabel, so ist $G$ imprimitiv. Ist sie nicht integrabel, so giebt es, wie aus der Theorie des Pfaffschen Problems bekannt ist, ein mit ihr invariant verknüpftes simultanes System von gewöhnlichen Differentialgleichungen, das natürlich auch bei $G$ invariant bleibt; also ist $G$ auch in diesem Falle imprimitiv. Wir haben somit den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{4} \textit{Jede Gruppe von Punkttransformationen des $R_4$, die ein nicht unbeschränkt integrables System von zwei Pfaffschen Gleichungen invariant lässt, ist imprimitiv.}

Eine andre Arbeit Engels handelt über die Erzeugung der endlichen Transformationen einer projectiven Gruppe durch die infinitesimalen Transformationen der Gruppe\EDNote{fn139}{762}{*)}{Leipz. Ber. 1892, S.~279 ff. (Erste Mittheilung.)}. Sie war veranlasst durch die Bemerkung, dass nicht jede endliche Transformation der speciellen linearen homogenen Gruppe:
\hypertarget{lie-tg-III-de-Kap-29-Eq-11}{}
\begin{equation}\tag{11}
x' = a_1 x + a_2 y, \quad y' = a_3 x + a_4 y \quad (a_1 a_4 - a_2 a_3 = 1)
\end{equation}
von einer infinitesimalen Transformation:
\[
e_1 xq + e_2(xp - yq) + e_3 yp
\]
der Gruppe erzeugt ist. Es lag daher recht nahe, zu untersuchen, bei welchen projectiven Gruppen \textit{jede} endliche Transformation der Gruppe von einer infinitesimalen Transformation der Gruppe erzeugf ist.
Engel zeigt in seiner Arbeit, dass jedenfalls die allgemeine projective Gruppe eines jeden Raumes diese Eigenschaft besitzt. Die von ihm befolgte Methode genügt auch, um dasselbe für die projective Gruppe des linearen Complexes und für die continuirliche projective Gruppe einer nicht ausgearteten Mannigfaltigkeit zweiten Grades zu beweisen, jedoch ist der Beweis für diese beiden Gruppen noch nicht veröffentlicht. Ausserdem ist noch zu bemerken, dass Study schon früher einen Beweis für die besprochene Eigenschaft der allgemeinen projectiven Gruppe besass. Engel wird diesen Studyschen Beweis in der Fortsetzung seiner Arbeit mittheilen.

Die Thatsache, dass nicht jede endliche Transformation der Gruppe (11) von einer infinitesimalen Transformation der Gruppe erzeugt ist,
\Folio{763}{Kapitel 29}{lie-III-later}{\PrintNumber{763}{763}}ist besonders deshalb von Wichtigkeit, weil sie zeigt, dass die Gruppe (11) und die allgemeine projective Gruppe auf der Geraden nicht in ihrer ganzen Ausdehnung, sondern nur in einer gewissen Umgebung der identischen Transformation holoedrisch isomorph sind im Sinne der Substitutionentheorie. Die Betrachtungen des Kap.~21 von Abschn. I beweisen in der That nur, dass beide Gruppen in einer gewissen Umgebung der identischen Transformation holoedrisch isomorph sind im Sinne der Substitutionentheorie, denn bei diesen Betrachtungen wird ebenso wie überall sonst im ersten Abschnitt vorausgesetzt, dass man sich auf gewisse Bereiche beschränkt.

Durch briefliche Mittheilungen Killings hatte Engel erfahren, dass es eine vierzehngliedrige einfache Gruppe gebe, die als Gruppe von Punkttransformationen in keinem Raume von weniger als fünf Dimensionen existiren könne. Da Killing noch keine Gruppe dieser Art aufgestellt hatte, so versuchte Engel eine zu bestimmen und fand eine, die auch als irreducible Berührungstransformationsgruppe des gewöhnlichen Raumes aufgefasst werden kann. Er theilte dieses Ergebniss schon 1888 Killing mit und setzte später seine Untersuchungen über die Gruppe fort, jedoch ohne etwas darüber zu veröffentlichen. Erst 1893 veröffentlichte er einen Theil seiner Resultate\EDNote{fn140}{763}{*)}{C. R. 1893, Bd. 116, S. 786 ff.} und zwar gleichzeitig mit Cartan, der seinerseits einen Theil der Engelschen Resultate über diese Gruppe gefunden hatte.

Die erwähnte vierzehngliedrige Gruppe von Berührungstransformationen hat die charakteristischen Functionen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-12}{}
\begin{equation}\tag{12}
\boxed{\begin{gathered}
1,\; x_1,\; y_1,\; x_2,\; y_2,\; Z,\; S_1,\; S_2,\; S_3 \\[4pt]
x_1 Z + \frac{x_1}{6} S_2 + \frac{y_2}{3\sqrt{3}} S_3, \quad x_2 Z - \frac{x_2}{6} S_2 + \frac{y_2}{3} S_1 \\[4pt]
y_1 Z - \frac{y_1}{6} S_2 - \frac{x_2}{3\sqrt{3}} S_1, \quad y_2 Z + \frac{y_2}{6} S_2 - \frac{x_2}{3} S_3 \\[4pt]
Z^2 - \frac{1}{36} S_2^2 + \frac{1}{9} S_1 S_3
\end{gathered}}
\end{equation}
wo zur Abkürzung gesetzt ist:
\begin{gather*}
x_2^2 + \sqrt{3}\, y_1 y_2 = S_1, \quad x_2 y_2 - 3 x_1 y_1 = S_2, \quad y_2^2 + \sqrt{3}\, x_1 x_2 = S_3 \\
z - \frac{1}{2}(x_1 y_1 + x_2 y_2) = Z.
\end{gather*}
\Folio{764}{Kapitel 29}{lie-III-later}{\PrintNumber{764}{764}}Als Gruppe von Punkttransformationen des $R_5$ ist sie mit einer Gruppe $G_{14}$ ähnlich, die das System der Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-13}{}
\begin{equation}\tag{13}
\left\{\begin{gathered}
dz + x_1 dy_1 - y_1 dx_1 + x_2 dy_2 - y_2 dx_2 = 0 \\
dx_2^2 + \sqrt{3}\, dy_1 dy_2 = 0, \quad dy_2^2 + \sqrt{3}\, dx_1 dx_2 = 0 \\
dx_2 dy_2 - 3 dx_1 dy_1 = 0
\end{gathered}\right.
\end{equation}
invariant lässt. Diese Gruppe $G_{14}$ lässt ferner eine Schaar von $\infty^5$ Geraden invariant, die (13) erfüllt und die durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-14}{}
\begin{equation}\tag{14}
\left\{\begin{aligned}
y_2 &= - x_1 \sqrt{3}\, \mathfrak{x}_1 + \frac{1}{2}\sqrt{3}\, \mathfrak{x}_2 \\
x_2 &= y_2 \mathfrak{x}_1 - \frac{1}{2}\sqrt{3}\, \mathfrak{x}_3 \\
y_1 &= - \frac{x_2}{\sqrt{3}} \mathfrak{x}_1 + \mathfrak{x}_4 \\
z   &= \frac{y_2}{\sqrt{3}} \mathfrak{x}_3 + \frac{x_2}{2\sqrt{3}} \mathfrak{x}_2 + x_1 \mathfrak{x}_4 + \mathfrak{x}_5
\end{aligned}\right.
\end{equation}
dargestellt wird, unter den $\mathfrak{x}$ Parameter verstanden\EDNote{fn141}{764}{*)}{Es sind das alle Geraden eines gewissen linearen Complexes, die einen gewissen Kegel dritter Ordnung treffen.}. Fasst man die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-14}{(14)} als Bestimmungsgleichungen einer Berührungstransformation des $R_5$ auf und führt man die betreffende Berührungstransformation auf $G_{14}$ aus, so erhält man eine neue Gruppe $G_{14}'$ von Punkttransformationen, die das System der drei Pfaffschen Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{aligned}
\Delta_3 &= d\mathfrak{x}_3 + \mathfrak{x}_1 d\mathfrak{x}_2 - \mathfrak{x}_2 d\mathfrak{x}_1 = 0 \\
\Delta_4 &= d\mathfrak{x}_4 + \frac{1}{2}(\mathfrak{x}_3 d\mathfrak{x}_1 - \mathfrak{x}_1 d\mathfrak{x}_3) = 0 \\
\Delta_5 &= d\mathfrak{x}_5 + \frac{1}{2}(\mathfrak{x}_2 d\mathfrak{x}_3 - \mathfrak{x}_3 d\mathfrak{x}_2) = 0
\end{aligned}\right.
\end{equation}
invariant lässt. Dieses System \hyperlink{lie-tg-III-de-Kap-29-Eq-15}{(15)} wird von den $\infty^5$ Geraden befriedigt, die durch \hyperlink{lie-tg-III-de-Kap-29-Eq-14}{(14)} dargestellt werden, wenn man die $z, x, y$ als Parameter auffasst. Ausserdem lässt $G_{14}'$ aber noch das System der beiden Pfaffschen Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-16}{}
\begin{equation}\tag{16}
2\Delta_5 + \mathfrak{x}_2 \Delta_3 = 0, \quad 2\Delta_4 - \mathfrak{x}_1 \Delta_3 = 0
\end{equation}
und die Gleichung:
\hypertarget{lie-tg-III-de-Kap-29-Eq-17}{}
\begin{equation}\tag{17}
d\mathfrak{x}_3 \Delta_3 + 2 d\mathfrak{x}_2 \Delta_4 + 2 d\mathfrak{x}_1 \Delta_5 = d\mathfrak{x}_3^2 + 2 d\mathfrak{x}_2 d\mathfrak{x}_4 + 2 d\mathfrak{x}_1 d\mathfrak{x}_5 = 0
\end{equation}
invariant, man kann daher $G_{14}'$ in eine Untergruppe der conformen Gruppe des $R_5$ überführen.

\Folio{765}{Kapitel 29}{lie-III-later}{\PrintNumber{765}{765}}
Die durch \hyperlink{lie-tg-III-de-Kap-29-Eq-14}{(14)} bestimmte Berührungstransformation ist deshalb sehr merkwürdig, weil sie gewisse Analogien mit der von \gesperrt{Lie} entdeckten Berührungstransformation darbietet, bei der die Geraden des $R_3$ in die Kugeln übergehen.

Auch \gesperrt{Cartan} hat im $R_5$ zwei verschiedene vierzehngliedrige einfache Gruppen von Punkttransformationen aufgestellt, es ist ihm jedoch entgangen, dass sie durch eine Berührungstransformation ähnlich sind. Er hat aber ausserdem noch bemerkt, dass die eine von ihnen als Gruppe von Berührungstransformationen des $R_3$ aufgefasst, eine partielle Differentialgleichung zweiter Ordnung und ein System von zwei solchen Gleichungen invariant lässt.

Die neueste Arbeit von \gesperrt{Engel} über die Differentialquotienten höherer Ordnung\EDNote{fn142}{765}{*)}{Leipz. Ber. 1893, S.~468 ff.} verdient deshalb hier erwähnt zu werden, weil in ihr gezeigt wird, dass die Bestimmung der Differentialinvarianten $n$-ter Ordnung jeder projectiven Gruppe auf die Bestimmung der gewöhnlichen Invarianten einer gleichzusammengesetzten projectiven Gruppe in einem höheren Raume zurückgeführt werden kann.

Wir fügen hier noch einige von \gesperrt{Engel} herrührende Betrachtungen ein, die sich an die Entwicklungen des \mbox{\hyperlink{lie-tg-III-de-Par-135}{§~135}} anschliessen und diese vervollständigen.

In \mbox{\hyperlink{lie-tg-III-de-Par-135}{§~135}} haben wir uns noch gar nicht genauer mit den verschiedenen Reihen von einfachen Gruppen beschäftigt, die nach \mbox{\hyperlink{lie-tg-III-de-S-703}{S.~703}} f. durch die verschiedenen Normalreihen von Untergruppen einer $r$-gliedrigen Gruppe $G$ bestimmt werden. Wir wollen jetzt über diese einfachen Gruppen einen Satz beweisen, von dem das Theor. 63 auf \mbox{\hyperlink{lie-tg-III-de-S-704}{S.~704}} eine unmittelbare Folge ist. Dieser Satz lautet so:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{5}\EDNote{fn143}{765}{**)}{Der entsprechende Satz der Substitutionentheorie ist zuerst von \gesperrt{Hölder} aufgestellt und bewiesen worden (s. Math. Ann. Bd. 34, S. 30---39, 1889).} \textit{Es sei $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ eine Normalreihe von Untergruppen der $r$-gliedrigen Gruppe $G$ und $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$ seien die Zusammensetzungen von einfachen Gruppen, die durch diese Normalreihe bestimmt sind; es sei also $\mathfrak{E}_k$ die Zusammensetzung einer einfachen mit $\mathfrak{G}_{k-1}$ meroedrisch isomorphen Gruppe, die dadurch erhalten wird, dass man in den Relationen für die Zusammensetzung von $\mathfrak{G}_{k-1}$ alle infinitesimalen Transformationen der invarianten Untergruppe $\mathfrak{G}_k$ von $\mathfrak{G}_{k-1}$ gleich Null setzt, unter $\mathfrak{G}_0$ die Gruppe $G$ selbst verstanden. Unter diesen Voraussetzungen ist die Reihe der Zusammensetzungen: $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$, wenn von der Anordnung}
\Folio{766}{Kapitel 29}{lie-III-later}{\PrintNumber{766}{766}}\textit{ihrer Glieder abgesehen wird, ganz von der Wahl der Normalreihe: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ unabhängig; mit andern Worten: Ist $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ irgend eine andre Normalreihe von Untergruppen von $G$ und sind: $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \ldots$ die Zusammensetzungen von einfachen Gruppen, die durch diese Normalreihe bestimmt sind, so kommt jede Zusammensetzung aus der Reihe: $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$ auch in der Reihe: $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \ldots$ vor und zwar in beiden Reihen gleich oft.}

Um nun diesen Satz zu beweisen, nehmen wir wie auf \mbox{\hyperlink{lie-tg-III-de-S-705}{S.~705}} an, dass: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ und: $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ zwei verschiedene Normalreihen von Untergruppen von $G$ sind und dass $\mathfrak{G}_1$ und $\Gamma_1$ nicht zusammenfallen. Wir setzen weiter voraus, dass $\mathfrak{G}_1$ und $\Gamma_1$ gerade $h$ unabhängige infinitesimale Transformationen gemein haben, dass also $\mathfrak{G}_1$ auf die Form: $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f$, $Z_1 f \ldots Z_h f$ gebracht werden kann und $\Gamma_1$ auf die Form: $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_{\varrho_1 - h} f$, $Z_1 f \ldots Z_h f$.

Unter diesen Voraussetzungen hat die Gruppe $G$ selbst, wie wir auf \mbox{\hyperlink{lie-tg-III-de-S-706}{S.~706}} sahen, die Form:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f, \quad \Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f, \quad Z_1 f \ldots Z_h f,
\]
ihre Zusammensetzung wird daher durch Gleichungen von der Gestalt:
\hypertarget{lie-tg-III-de-Kap-29-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
\begin{aligned}
(\mathfrak{Y}_i \mathfrak{Y}_j) &= \sum_{1}^{\mathfrak{r}_1 - h}{}^{s} \mathfrak{a}_{i j s} \mathfrak{Y}_s f + \sum_{1}^{h}{}^{\tau} \mathfrak{b}_{i j \tau} Z_\tau f \\
(\Upsilon_\mu \Upsilon_\nu) &= \sum_{1}^{\varrho_1 - h}{}^{s} \alpha_{\mu \nu s} \Upsilon_s f + \sum_{1}^{h}{}^{\tau} \beta_{\mu \nu \tau} Z_\tau f \\
(\mathfrak{Y}_i Z_\pi) &= \sum_{1}^{h}{}^{\tau} \lambda_{i \pi \tau} Z_\tau f, \quad (\Upsilon_\mu Z_\pi) = \sum_{1}^{h}{}^{\tau} \varrho_{\mu \pi \tau} Z_\tau f \\
(\mathfrak{Y}_i \Upsilon_\mu) &= \sum_{1}^{h}{}^{\tau} \gamma_{i \mu \tau} Z_\tau f, \quad (Z_\pi Z_\sigma) = \sum_{1}^{h}{}^{\tau} c_{\pi \sigma \tau} Z_\tau f
\end{aligned} \\
\range{i, j = 1 \ldots \mathfrak{r}_1 - h;\; \mu, \nu = 1 \ldots \varrho_1 - h;\; \pi, \sigma = 1 \ldots h}
\end{gathered}
\right.
\end{equation}
bestimmt.

Nach \mbox{\hyperlink{lie-tg-III-de-S-706}{S.~706}} erzeugen: $Z_1 f \ldots Z_h f$ eine $h$-gliedrige invariante Untergruppe $H$ von $G$, $\mathfrak{G}_1$ und $\Gamma_1$, die weder in einer grösseren invarianten Untergruppe von $\mathfrak{G}_1$, noch in einer solchen von $\Gamma_1$ steckt. Ist daher: $H, H_1, H_2 \ldots$ eine Normalreihe von Untergruppen von $H$, so sind zugleich: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ und $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ zwei neue Normalreihen von Untergruppen von $G$. Wir werden zeigen, dass unser Satz für diese beiden neuen Normalreihen richtig ist.

Zu diesem Zwecke brauchen wir offenbar nur zu zeigen, dass die beiden Zusammensetzungen von einfachen Gruppen, die durch die Reihe der Gruppen: $G, \mathfrak{G}_1, H$ bestimmt sind, mit den beiden \Folio{767}{Kapitel 29}{lie-III-later}{\PrintNumber{767}{767}}Zusammensetzungen von einfachen Gruppen, die durch: $G, \Gamma_1, H$ bestimmt sind, zusammenfallen. Das aber ist sehr leicht.

In der That, die invariante Untergruppe $\mathfrak{G}_1$ von $G$ liefert die Zusammensetzung einer einfachen mit $G$ isomorphen Gruppe, wenn wir in \hyperlink{lie-tg-III-de-Kap-29-Eq-18}{(18)} alle infinitesimalen Transformationen von $\mathfrak{G}_1$ gleich Null setzen. Die Zusammensetzung dieser einfachen Gruppe wird daher durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-19}{}
\begin{equation}\tag{19}
(\overline{\Upsilon}_\mu \overline{\Upsilon}_\nu) = \sum_{1}^{\varrho_1 - h}{}^{s} \alpha_{\mu \nu s} \overline{\Upsilon}_s f \range{\mu, \nu = 1 \ldots \varrho_1 - h}
\end{equation}
bestimmt. Ferner liefert $H$ die Zusammensetzung einer mit $\mathfrak{G}_1$ isomorphen Gruppe und zwar wird die betreffende Zusammensetzung offenbar durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-20}{}
\begin{equation}\tag{20}
(\overline{\mathfrak{Y}}_i \overline{\mathfrak{Y}}_j) = \sum_{1}^{\mathfrak{r}_1 - h}{}^{s} \mathfrak{a}_{i j s} \overline{\mathfrak{Y}}_s f \range{i, j = 1 \ldots \mathfrak{r}_1 - h}
\end{equation}
bestimmt.

Andrerseits wird die Zusammensetzung der mit $G$ isomorphen einfachen Gruppe, die $\Gamma_1$ liefert, offenbar durch die Relationen \hyperlink{lie-tg-III-de-Kap-29-Eq-20}{(20)} dargestellt und die Zusammensetzung der mit $\Gamma_1$ isomorphen einfachen Gruppe, die $H$ liefert, durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-19}{(19)}. Demnach liegt auf der Hand, dass die beiden Normalreihen: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ und: $G,\allowbreak{} \Gamma_1 H,\allowbreak{} H_1 \ldots$
dieselben Reihen von Zusammensetzungen einfacher Gruppen liefern.

Nunmehr braucht blos noch gezeigt zu werden, dass die beiden Normalreihen: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ und $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ dieselben Reihen von einfachen Gruppen liefern und dass von den beiden Normalreihen: $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ und: $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ das Gleiche gilt. Das aber kommt offenbar darauf hinaus, unsern Satz für die beiden Gruppen: $\mathfrak{G}_1$ und $\Gamma_1$ zu beweisen. Es ist klar, dass hierzu nur eine genügend oft wiederholte Anwendung der eben durchgeführten Betrachtungen erforderlich ist.

Dass endlich das Theor. 63, \mbox{\hyperlink{lie-tg-III-de-S-704}{S.~704}} eine unmittelbare Folge unsers Satzes ist, liegt auf der Hand. Die ganzen Zahlen: $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2,\allowbreak{} \ldots$, die im Sinne von Theor. 63 zu der Normalreihe: $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ gehören, lassen sich nämlich offenbar auch so definiren: $\mathfrak{l}_k$ ist jedesmal die Differenz zwischen der Gliederzahl einer einfachen Gruppe von der Zusammensetzung $\mathfrak{E}_k$ und der Gliederzahl der grössten in ihr enthaltenen Untergruppen. Da nun die beiden Reihen von Zusammensetzungen: $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$ und $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \ldots$ mit einander übereinstimmen, so muss dasselbe auch von den beiden Reihen: $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ und $\lambda_1,\allowbreak{} \lambda_2 \,\allowbreak{} \ldotp\;\ldotp$
von ganzen Zahlen gelten.

\Folio{768}{Kapitel 29}{lie-III-later}{\PrintNumber{768}{768}}
Für die Zwecke der Integrationstheorie besitzt der \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-5}{Satz~5}} gewisse Vorzüge vor dem Theor. 63, doch wollen wir hier nicht darauf eingehen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{142}
\begin{center}\gesperrt{Killing.}\end{center}

Seit Juli 1884 hat \gesperrt{Killing} eine beträchtliche Anzahl von Arbeiten über endliche continuirliche Gruppen veröffentlicht\EDNote{fn144}{768}{*)}{Es sind das die folgenden: Drei Braunsberger Programme: Erweiterung des Raumbegriffs (1884); Zur Theorie der \gesperrt{Lie}schen Transformationsgruppen (1886); Ueber eine gewisse Determinante (1889). Ferner in den Math. Ann.: vier Arbeiten über die Zusammensetzung der stetigen endlichen Transformationsgruppen: Bd. 31, S. 252---290; Bd. 33, S. 1---48; Bd. 34, S. 57---122; Bd. 36, S. 161---189; je eine Arbeit über die Erweiterung des Begriffs der Invarianten und über die grössten Untergruppen endlicher Gruppen: Bd. 35, S. 423---432 und Bd. 36, S. 239---254. Endlich die Arbeit über die Grundlagen der Geometrie, Crelle, Bd. 109.}. Einige dieser Arbeiten sind von sehr untergeordnetem Werthe, die meisten dagegen haben sogar bedeutenden Werth; ihnen allen ist aber gemeinsam, dass die Darstellung sehr viel zu wünschen übrig lässt. Die Beweise sind zum Theil nicht in Ordnung, die Fassung der Sätze ist nicht selten unklar oder unrichtig. Ueberhaupt geht \gesperrt{Killing} nur zu oft wirklichen Schwierigkeiten aus dem Wege und hilft sich bei vielen seiner Behauptungen damit, dass er erklärt: „auf den Beweis glaube ich nicht eingehen zu sollen“.

Als er seine „Erweiterung des Raumbegriffs“ schrieb, kannte \gesperrt{Killing} die gruppentheoretischen Untersuchungen \gesperrt{Lies} noch nicht; nicht einmal das Wort Gruppe gebraucht er, sondern er sagt dafür „Raumform“. In §~3 und 4 dieser Arbeit leitet er, natürlich unter Benutzung andrer Ausdrücke die beiden Sätze ab, dass $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ einer $r$-gliedrigen Gruppe stets in Beziehungen von der Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-21}{}
\begin{equation}\tag{21}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{i k s} X_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen und dass hier die Constanten $c_{iks}$ den bekannten Gleichungen: $c_{iks} + c_{kis} = 0$ u. s. w. genügen. In beiden Fällen unterlässt er aber auf die ungleich schwierigere Umkehrung dieser Sätze einzugehen. Auch in seinen späteren Arbeiten erwähnt er nirgends, dass man erst beweisen muss, dass zu jedem Systeme von $c_{iks}$, das die erwähnten Gleichungen erfüllt, $r$-gliedrige Gruppen von der Zusammensetzung $c_{iks}$ gehören.

\Folio{769}{Kapitel 29}{lie-III-later}{\PrintNumber{769}{769}}
In dem §~3 giebt er ferner einen allerdings ungenügenden Beweis für den Satz, dass die endlichen Transformationen zweier eingliedriger Gruppen: $Xf$ und $Yf$ dann und nur dann mit einander vertauschbar sind, wenn $(XY) \equiv 0$ ist. Dazu fügt er zwei Sätze, die beide falsch sind. Der erste sagt aus, dass jede $n$-gliedrige Gruppe des $R_n$, die aus paarweise vertauschbaren Transformationen besteht und in der keine zwei infinitesimalen Transformationen die Bahncurven gemein haben, mit der Gruppe der Translationen ähnlich sei. Dieser Satz ist für $n > 2$ unrichtig, wie schon die Gruppe:
\[
p_1,\; p_2,\; x_3 p_1 + x_3^2 p_2
\]
zeigt. Der zweite Satz sagt aus, dass für $r > n$ jede $r$-gliedrige Gruppe von vertauschbaren Transformationen des $R_n$ mindestens zwei unabhängige infinitesimale Transformationen mit gemeinsamen Bahncurven enthalte. Auch dieser Satz ist für $n > 2$ falsch, wie man sofort an der Gruppe:
\[
p_1,\; p_2,\; x_3 p_1 + x_3^2 p_2,\; x_3^3 p_1 + x_3 p_2
\]
erkennt. Endlich theilt \gesperrt{Killing} in §~3 noch einen Satz mit, der allerdings neu und richtig ist, er giebt aber keinen Beweis dafür; wir meinen den Satz, dass jede Gruppe mit mehr als drei Parametern immer unabhängige infinitesimale Transformationen enthält, die mit einander vertauschbar sind (vgl. \mbox{\hyperlink{lie-tg-III-de-S-756}{S.~756}}).

In §~5 und 6 folgen einige Betrachtungen über zwei- und dreigliedrige Gruppen, sie enthalten aber nichts nennenswerthes Neues. In §~7 endlich steht ein Satz, der gänzlich in der Luft schwebt:

„Zwei Raumformen, für welche die in den Gleichungen (6) auftretenden Constanten $a$\EDNote{fn145}{769}{*)}{Es sind das die $c_{iks}$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-21}{(21)}.} denselben Werth haben, können stetig so auf einander abgebildet werden, dass diese Beziehung bei jeder Bewegung der einen Raumform bestehen bleibt, wenn gleichzeitig die andere in entsprechender Weise bewegt wird.“

Es hat offenbar keinen Zweck, den Sinn dieser Worte ergründen zu wollen.

In seinem 1886er Programm erkannte \gesperrt{Killing} an, dass „der ganze Inhalt der §§~3 und 4 seiner frühern Arbeit zuvor von Herrn \gesperrt{Lie} gefunden und veröffentlicht worden sei“, später aber (s. Math. Ann. Bd. 34, S. 58 Anm.) glaubte er, dieses Zugeständniss wieder einschränken zu müssen, indem er hervorhob, dass einige der in diesen Paragraphen enthaltenen kleineren Einzelheiten zuerst von ihm angegeben seien. In Wahrheit verhält es sich so: \textit{Mit Ausnahme des unbewiesenen}
\Folio{770}{Kapitel 29}{lie-III-later}{\PrintNumber{770}{770}}\textit{Satzes, dass jede Gruppe mit mehr als drei Parametern vertauschbare infinitesimale Transformationen enthält, gehören die richtigen unter den Sätzen jener Paragraphen Lie, die falschen gehören Killing.}

In dem soeben erwähnten 1886er Programm stellt \gesperrt{Killing} in §~2 ohne Beweis einen beachtenswerthen Satz auf, den wir so aussprechen können:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{6} \textit{Sind $S$ und $T$ zwei endliche Transformationen der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$, so gehört die Transformation: $S T S^{-1} T^{-1}$ stets der ersten Derivirten der Gruppe: $X_1 f \ldots X_r f$ an.}

In §~3 leitet er aus den Relationen zwischen den $c_{iks}$ andre Relationen ab, die er in §~5 benutzt, um die Invarianten der zur Adjungirten dualistischen Gruppe zu untersuchen. Die Sätze, die sich dabei ergeben, sind leider sehr unklar gefasst. In §~6 beweist er den Satz, dass in jeder $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$, die eine dreigliedrige invariante Untergruppe: $X_1 f, X_2 f, X_3 f$ ohne vertauschbare infinitesimale Transformationen enthält, $X_4 f \ldots X_r f$ so wählbar sind, dass sie mit $X_1 f, X_2 f, X_3 f$ vertauschbar werden (vgl. \mbox{\hyperlink{lie-tg-III-de-S-737}{S.~737}} f.). Die übrigen Sätze des §~6 sind zum Theil unrichtig formulirt.

Die Arbeit über die Erweiterung des Begriffs der Invarianten haben wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-296}{S.~296}} erwähnt, sie enthält kein einziges Ergebniss, das zugleich neu und richtig ist.

Den Ausgangspunkt für die gruppentheoretischen Arbeiten \gesperrt{Killings} haben seine Untersuchungen über die Grundlagen der Geometrie gebildet, hauptsächlich im Interesse dieser Untersuchungen hat er sich mit der Gruppentheorie beschäftigt. Um so merkwürdiger ist es, dass er seine wirklich werthvollen gruppentheoretischen Arbeiten, nämlich die über Zusammensetzung, in seinen Untersuchungen über die Grundlagen der Geometrie \textit{fast gar nicht} verwerthet und dass seine neueste grosse Abhandlung über die Grundlagen der Geometrie so ziemlich verfehlt ist. Wir haben über diese letztere Arbeit schon auf \mbox{\hyperlink{lie-tg-III-de-S-532}{S.~532}} ff. gesprochen, wir begnügen uns daher jetzt mit einer kurzen Bemerkung.

\gesperrt{Killing} wiederholt ohne wesentliche Aenderung \gesperrt{Lies} ursprüngliche Begründnng
von \gesperrt{Riemanns} Hauptergebniss, dass nämlich, sobald ein quadratisches Bogenelement und ausserdem freie Beweglichkeit im Infinitesimalen vorhanden ist, nur die Euklidischen und die Nichteuklidischen Bewegungen möglich sind. Er rühmt sodann die Einfachheit seiner Begründung und sagt, dass er aus der \gesperrt{Lie}schen Theorie der Transformationsgruppen nur ein paar Sätze benutzt habe. Er vergisst ganz, dass er sich nicht nur auf \gesperrt{Lies} Theorie der \Folio{771}{Kapitel 29}{lie-III-later}{\PrintNumber{771}{771}}Aehnlichkeit gestützt hat, sondern auch auf das schwierige Theor. 110, S.~614 von Abschn. I.

\gesperrt{Lies} Begründung der \gesperrt{Riemann}schen Resultate ist gewiss nicht einfach, auf dem von \gesperrt{Lipschitz} eingeschlagenen Wege lassen sich diese Resultate in viel elementarerer Weise ableiten; aber das Interesse der \gesperrt{Lie}schen Begründung liegt auch auf ganz andern Gebieten.

In den bisher besprochenen \gesperrt{Killing}schen Arbeiten sind nicht allzuviel Ergebnisse enthalten, die richtig und neu sind. \textit{Bewiesen richtig} und \textit{neu} sind noch viel weniger. Wir halten es daher für unnöthig im Einzelnen nachzuweisen, dass \gesperrt{Killing} vielfach die Beziehungen seiner Untersuchungen zu denen \gesperrt{Lies} unrichtig darstellt.

\medskip
Wir kommen jetzt zu den bei Weitem wichtigsten unter \gesperrt{Killings} Arbeiten, zu seinen allgemeinen Untersuchungen über die Zusammensetzung der endlichen continuirlichen Gruppen. Leider ist auch in diesen Arbeiten die Darstellung unbefriedigend und die Beweise sowie die Sätze sind zum Theil unzuverlässig. Es war deshalb unbedingt nöthig eine Nachprüfung der \gesperrt{Killing}schen Ergebnisse vorzunehmen. Einige Beiträge zu einer solchen Nachprüfung hatte bereits \gesperrt{Engel} geliefert, neuerdings aber hat \gesperrt{Cartan}\EDNote{fn146}{771}{*)}{C. R. 1893, Bd. 116, S. 784 u. 962; Leipz. Ber. 1893.} diese Aufgabe, wie es scheint, mit grossem Erfolge in Angriff genommen und hat die Richtigkeit der wichtigsten Ergebnisse, zu denen \gesperrt{Killing} gelangt war, bestätigt gefunden.

Durch die Relationen:
\begin{equation}\tag{21}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f,
\end{equation}
die zwischen den $r$ unabhängigen infinitesimalen Transformationen einer $r$-gliedrigen Gruppe bestehen, war \gesperrt{Lie} auf den Begriff der Zusammensetzung einer $r$-gliedrigen Gruppe geführt worden. Die Constanten $c_{iks}$, die die Zusammensetzung bestimmten, genügten einmal den Relationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-22}{}
\begin{equation}\tag{22}
c_{iks} + c_{kis} = 0 \range{i, k, s = 1 \ldots r}
\end{equation}
und dann den Relationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-23}{}
\begin{equation}\tag{23}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0 \\
{\scriptstyle (i,\, k,\, j,\, s = 1 \ldots r)}.
\end{gathered}\right.
\end{equation}
Umgekehrt liess sich nachweisen, dass $r^3$ Constanten $c_{iks}$, die den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-22}{(22)} und (23) genügten, stets die Zusammensetzung einer
\Folio{772}{Kapitel 29}{lie-III-later}{\PrintNumber{772}{772}}$r$-gliedrigen Gruppe bestimmten. Demnach war hierdurch die Aufgabe, alle Zusammensetzungen $r$-gliedriger Gruppen zu finden, auf ein \textit{algebraisches} Problem zurückgeführt, nämlich auf das Problem, alle Systeme von $r^3$ Constanten $c_{iks}$ zu finden, die den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-22}{(22)} und (23) genügen, und diese Systeme auf möglichst einfache Normalformen zu bringen (vgl. Abschn. I, S. 289 ff. und S.~297 ff.).

\gesperrt{Lie} selbst hat dieses algebraische Problem nur für kleine Werthe von $r$ (für $r < 7$) behandelt und erledigt, seine allgemeinen Sätze über Zusammensetzung hat er dagegen auf anderm Wege gefunden (vgl. \mbox{\hyperlink{lie-tg-III-de-Kap-28}{Kap.~28}}). Erst \gesperrt{Killing} hat das ganze Problem in voller Allgemeinheit in Angriff genommen und neue Wege zu seiner Behandlung eröffnet. Wenn wir jetzt zur Besprechung dieser \gesperrt{Killing}schen Untersuchungen übergehen, so müssen wir uns allerdings sehr beschränken; schon der Raum erlaubt uns nicht, mehr zu bieten als eine kurze Uebersicht über ihre wichtigsten Ergebnisse.

\gesperrt{Killing} geht aus von der Aufgabe, die \gesperrt{Lie} schon 1876 in Bd. I seines norwegischen Archivs behandelt und erledigt hat, von der Aufgabe nämlich, eine solche zweigliedrige Untergruppe einer $r$-gliedrigen Gruppe zu finden, der eine gegebene eingliedrige Gruppe: $\Sigma e_k X_k f$ angehört (vgl. Abschn. I, S. 590 f.). Setzt man voraus, dass die eingliedrige Gruppe: $\Sigma e_k X_k f$ nicht die erste Derivirte der betreffenden zweigliedrigen ist, was sie offenbar im Allgemeinen nicht sein wird, so kommt diese Aufgabe darauf hinaus, $\lambda_1 \allowbreak{}\ldots \lambda_r$ und $\omega$ so zu bestimmen, dass die Gleichung:
\hypertarget{lie-tg-III-de-Kap-29-Eq-24}{}
\begin{equation}\tag{24}
\left(\sum_{1}^{r}{}^{k} e_k X_k f,\quad \sum_{1}^{r}{}^{j} \lambda_j X_j f\right) = \omega \sum_{1}^{r}{}^{s} \lambda_s X_s f
\end{equation}
besteht, ohne dass die $\lambda_k$ den $e_k$ proportional sind. Die Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-24}{(24)} nun zerlegt sich in die folgenden:
\hypertarget{lie-tg-III-de-Kap-29-Eq-25}{}
\begin{equation}\tag{25}
\sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{k} c_{kjs} e_k = \omega \lambda_s \range{s = 1 \ldots r},
\end{equation}
die nur bestehen können, wenn $\omega$ eine Wurzel der Gleichung $r$-ten Grades:
\hypertarget{lie-tg-III-de-Kap-29-Eq-26}{}
\begin{equation}\tag{26}
\Delta = \left|\,\begin{gathered}
\varepsilon_{js} \omega - \sum_{k}^{1 \ldots r} c_{kjs} e_k \\
{\scriptstyle (j,\, s = 1 \ldots r)}
\end{gathered}\,\right| = 0
\end{equation}
ist. Hat diese Gleichung\EDNote{fn147}{772}{*)}{\gesperrt{Killing} nennt sie die charakteristische Gleichung der Gruppe: $X_1 f \ldots X_r f$, dabei denkt er sich die $e$ als ganz willkürlich. Haben aber die $e_k$ bestimmte Werthe, hat man es also mit einer bestimmten Transformation $\Sigma e_k X_k f$ zu thun, so wird man am Besten sagen: die zur Transformation: $\Sigma e_k X_k f$ gehörige charakteristische Gleichung.} eine von Null verschiedene Wurzel, so
\Folio{773}{Kapitel 29}{lie-III-later}{\PrintNumber{773}{773}}kann man immer durch geeignete Wahl der $\lambda$ die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-25}{(25)} befriedigen, ohne dass die $\lambda_k$ den $e_k$ proportional sind.

Aus dem auf \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}} Gesagten geht hervor, dass $\omega = 0$ immer eine Wurzel der Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-26}{(26)} ist, dass also die Determinante $\Delta$ die Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-27}{}
\begin{equation}\tag{27}
\Delta = \omega^r - \psi_1(e)\omega^{r-1} + \psi_2(e)\omega^{r-2} - \cdots + (-1)^{r-1}\psi_{r-1}(e)\omega
\end{equation}
besitzt, wo $\psi_k$ eine ganze homogene Function $k$-ter Ordnung von den $e$ ist. \gesperrt{Killing} beweist nun, dass die Functionen $\psi_k(e)$ sämmtlich Invarianten\EDNote{fn148}{773}{*)}{In seiner auf \mbox{\hyperlink{lie-tg-III-de-S-768}{S.~768}}, Anm. angeführten Programmarbeit von 1889 theilt \gesperrt{Killing} gewisse einfacher gebildete Invarianten der adjungirten Gruppe mit, die sich ganz und rational durch die $\psi_k$ und durch die sich wiederum die $\psi_k$ ganz und rational ausdrücken lassen.} der adjungirten Gruppe:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
der Gruppe: $X_1 f \ldots X_r f$ sind. Er benutzt dazu gewisse Relationen, die er aus den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-22}{(22)} und (23) für die $c_{iks}$ ableitet, etwas einfacher gestaltet sich aber der Beweis, wenn man mit \gesperrt{Engel} von der Form (26) der Determinante $\Delta$ ausgeht, da lässt sich nämlich (vgl. Math. Ann. Bd. 31, S. 262 Anm.) direct durch Benutzung der Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-22}{(22)} und (23) zeigen, dass $E_k \Delta \equiv 0$ ist. Uebrigens ist auch von vornherein klar, dass das $\omega$ in der Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-24}{(24)} eine irrationale Invariante der adjungirten Gruppe ist und dass infolgedessen die Coefficienten der Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-27}{(27)} rationale Invarianten sind.

Auf die Invarianten $\psi_1(e) \allowbreak{}\ldots \psi_{r-1}(e)$ gründet \gesperrt{Killing} eine bemerkenswerthe Classification der $r$-gliedrigen $\mathfrak{G}$ruppen.
Er sagt nämlich, dass die Gruppe: $X_1 f \ldots X_r f$ den \textit{Rang} $l$ habe, wenn sich unter den $r - 1$ Functionen $\psi_1 \allowbreak{}\ldots \psi_{r-1}$ gerade $l$ von einander unabhängige befinden\EDNote{fn149}{773}{**)}{Zum Beispiel hat die allgemeine projective Gruppe des $R_l$ gerade den Rang $l$; \gesperrt{Killing} giebt sehr einfache Ausdrücke für $l$ unabhängige Invarianten der Adjungirten dieser Gruppe und ebenso für die Invarianten der Adjungirten gewisser andrer Gruppen.}. Verschwinden daher die $\psi_k$ für alle Werthe der $e$ identisch, so hat man es mit einer Gruppe vom Range Null zu thun; eine solche Gruppe enthält offenbar lauter zweigliedrige Untergruppen mit vertauschbaren Transformationen. Natürlich ist der Rang einer Gruppe höchstens so gross, wie die Zahl der von einander unabhängigen
\Folio{774}{Kapitel 29}{lie-III-later}{\PrintNumber{774}{774}}Invarianten der adjungirten Gruppe; wenn daher in der Determinante $\Delta$ für $\omega = 0$ alle $(m + 1)$-reihigen Determinanten verschwinden, nicht aber alle $m$-reihigen, so ist $l \leqq r - m$. Hieraus ergiebt sich, dass $l$ niemals grösser ist als die Anzahl der verschwindenden Wurzeln der Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-26}{(26)}.

Die Invarianteneigenschaft der Functionen $\psi_k(e)$ führt zu einem einfachen Beweise des \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-21}{Satzes~21}}, \mbox{\hyperlink{lie-tg-III-de-S-745}{S.~745}}, den wir damals ohne Beweis mittheilten. Sind nämlich nicht alle $\psi_k(e)$ identisch null, so hat die adjungirte Gruppe offenbar mindestens eine Invariante, die eine homogene Function aber nicht von nullter Ordnung ist; verschwinden andrerseits alle $\psi_k$ identisch, so enthält die Gruppe: $X_1 f \ldots X_r f$ nur zweigliedrige Untergruppen mit vertauschbaren Transformationen, die Invarianten ihrer adjungirten Gruppe können daher ebenfalls nicht alle homogen von nullter Ordnung sein.

\gesperrt{Killing} hat übrigens einen Satz bewiesen, der den eben besprochenen umfasst, er lautet so\EDNote{fn150}{774}{*)}{Einen andern von \gesperrt{Engel} herrührenden Beweis dieses Satzes hat \gesperrt{Umlauf} in seiner Dissertation (Ueber die Zusammensetzung der Gruppen, insbesondre der vom Range Null, Leipzig 1891) mitgetheilt (S.~19 ff.). Es wird da direct gezeigt, dass in einer \textit{endlichen} continuirlichen Gruppe eine infinitesimale Transformation $Xf$ niemals zwei zweigliedrigen Untergruppen: $Xf, Yf$ und $Xf, Zf$ derart angehören kann, dass zu gleicher Zeit: $(XY) = Yf$ und: $(XZ) = Xf$ ist.}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{7} \textit{Besteht zwischen zwei von einander unabhängigen infinitesimalen Transformationen: $\Sigma e_k X_k f$ und $\Sigma \lambda_j X_j f$ einer $r$-gliedrigen Gruppe eine Beziehung von der Form:}
\[
\left(\sum_{1}^{r}{}^{k} e_k X_k f,\quad \sum_{1}^{r}{}^{j} \lambda_j X_j f\right) = \varrho \sum_{1}^{r}{}^{k} e_k X_k f,
\]
\textit{wo $\varrho \neq 0$ ist, so verschwinden alle Wurzeln der charakteristischen Gleichung, die zu der Transformation $\Sigma e_k X_k f$ gehört.}

Ueber die Gruppen vom Range Null hat \gesperrt{Killing} eine Reihe von Sätzen aufgestellt, die aber zum Theil der Berichtigung bedürfen. Wir erwähnen nur die folgenden: Jede $G_r$ vom Range Null ist integrabel, sie enthält mindestens eine ausgezeichnete infinitesimale Transformation und ihre erste Derivirte ist höchstens $(r - 2)$-gliedrig. Die Integrabilität folgt ohne Weiteres daraus, dass jede zweigliedrige Untergruppe von $G_r$ aus paarweise vertauschbaren Transformationen besteht und dass $G_r$ infolgedessen keine dreigliedrige einfache Gruppe enthalten kann (s. \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-2}{Satz~2}}, \mbox{\hyperlink{lie-tg-III-de-S-757}{S.~757}}). Aus der Integrabilität ergiebt sich, dass die $G_r$ mindestens eine invariante eingliedrige Untergruppe enthält, und deren infinitesimale Transformation ist augenscheinlich in
\Folio{775}{Kapitel 29}{lie-III-later}{\PrintNumber{775}{775}}$G_r$ ausgezeichnet. Den Beweis dafür, dass die erste Derivirte der $G_r$ $(r - 2)$-gliedrig ist, lese man in der vorhin angeführten Dissertation von \gesperrt{Umlauf} nach, in der nach einer von \gesperrt{Engel} angegebenen Methode die Zusammensetzungen aller Gruppen vom Range Null mit weniger als zehn Parametern aufgestellt sind.

\gesperrt{Killing} hat ferner die Gruppen untersucht, bei denen die charakteristische Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-26}{(26)} blos eine verschwindende Wurzel besitzt, es sind das offenbar Gruppen vom Range 1. Unter der Voraussetzung, dass die betreffenden Gruppen ihre eignen ersten Derivirten sind und dass die charakteristische Gleichung keine vielfachen Wurzeln besitzt, beweist er, dass die Gliederzahl $r$ ungerade ist und bestimmt die möglichen Zusammensetzungen. Wir können sein Ergebniss so aussprechen: für $r > 3$ ist jede Gruppe von der besprochenen Beschaffenheit gleichzusammengesetzt mit der $(2n + 3)$-gliedrigen projectiven Gruppe eines gewissen $R_{2n}$, bei der die unendlich ferne $(2n - 1)$-fach ausgedehnte Ebene $E_{2n-1}$ des $R_{2n}$, ferner die Volumina und endlich eine möglichst gekrümmte rationale Curve $(2n - 1)$-ter Ordnung auf $E_{2n-1}$ invariant bleibt. Auch den Fall vielfacher Wurzeln hat \gesperrt{Killing} behandelt, jedoch befinden sich da in seinen Entwicklungen einige Lücken, wir gehen deshalb nicht darauf ein.

Wir kommen jetzt zu den allgemeinen Untersuchungen, die \gesperrt{Killing} zur Bestimmung aller Zusammensetzungen von einfachen Gruppen geführt haben. Wir müssen uns leider versagen, diese Untersuchungen genauer zu besprechen und können nur einige Hauptpunkte herausgreifen.

\gesperrt{Killing} beweist zunächst den

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{8} \textit{Hat die charakteristische Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-26}{(26)} der Gruppe: $X_1 f \ldots X_r f$ bei beliebigen Werthen der $e$ gerade $m$ verschwindende Wurzeln, so gehört jede infinitesimale Transformation: $\Sigma e_k X_k f$ von allgemeiner Lage einer $m$-gliedrigen Untergruppe vom Range Null an. Setzt man $\Sigma e_k X_k f = Y_r f$, so kann die Gruppe eine solche Form: $Y_1 f \ldots Y_r f$ erhalten, dass: $Y_r f,\allowbreak{} Y_{r-1} f \allowbreak{}\ldots Y_{r-m+1} f$ diese $m$-gliedrige Untergruppe vom Range Null ist und dass Relationen von der Form:}
\hypertarget{lie-tg-III-de-Kap-29-Eq-28}{}
\begin{equation}\tag{28}
(Y_{r-k} Y_\mu) = \sum_{1}^{r-m}{}^{\nu} c_{k\mu\nu} Y_\nu f \range{k = 0, 1 \ldots m - 1;\; \mu = 1 \ldots r - m}
\end{equation}
\textit{bestehen, wo die Determinante der $(r - m)^2$ Constanten: $c_{0\mu\nu}$ nicht verschwindet.}

\gesperrt{Killing} behauptet auch, dass die hier erwähnte $m$-gliedrige Untergruppe vom Range Null immer dann aus paarweise vertauschbaren Transformationen bestehe, wenn die $r$-gliedrige Gruppe keine
\Folio{776}{Kapitel 29}{lie-III-later}{\PrintNumber{776}{776}}ausgezeichnete infinitesimale Transformation enthalte. In dem Fall, dass alle nicht verschwindenden Wurzeln der zu $\Sigma e_k X_k f$ gehörigen charakteristischen Gleichung von einander verschieden sind, ist das sehr einfach zu beweisen; ob es aber \gesperrt{Killing} auch für den Fall mehrfacher Wurzeln wirklich bewiesen hat, das wagen wir nicht zu entscheiden.

Von der in \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-8}{Satz~8}} angegebenen Normalform der Gruppe: $X_1 f \ldots X_r f$ ausgehend, untersucht \gesperrt{Killing} nun die Beziehungen zwischen den Wurzeln der charakteristischen Gleichung, die zu einer beliebigen Transformation der $m$-gliedrigen Untergruppe vom Range Null: $Y_r f \mathinner{\ldotp\ldotp\ldotp\ldotp} Y_{r-m+1} f$ gehört.
Unter der Voraussetzung, dass die nicht verschwindenden Wurzeln der zu $Y_r f$ gehörigen charakteristischen Gleichung alle von einander verschieden sind, dass ferner die Gruppe: $X_1 f \ldots X_r f$ ihre eigne erste Derivirte\EDNote{fn151}{776}{*)}{\gesperrt{Killing} sagt dafür: sie ist ihre eigne Hauptuntergruppe.} ist und dass sie überdies keine ausgezeichneten infinitesimalen Transformationen enthält, ergeben sich die merkwürdigsten Beziehungen zwischen diesen Wurzeln. Namentlich ist es überraschend, dass zwischen den $r - m$ nicht verschwindenden Wurzeln $m$ lineare homogene Gleichungen mit ganzzahligen Coefficienten bestehen, die sich nach $m$ von den Wurzeln auflösen lassen. Ausserdem zeigt sich, dass $m$ der Rang der Gruppe: $X_1 f \ldots X_r f$ ist.

Die gewonnenen Beziehungen zwischen den Wurzeln setzen nun \gesperrt{Killing} in den Stand, mit Erfolg die Bestimmung aller Zusammensetzungen von einfachen Gruppen in Angriff zu nehmen. Er stützt sich dabei namentlich auf die zuerst von \gesperrt{Lipschitz} aufgestellten Kriterien für die Periodicität einer linearen homogenen ganzzahligen Substitution und macht so diese algebraischen Untersuchungen für die Theorie der continuirlichen Transformationsgruppen nutzbar. Seine von \gesperrt{Cartan} bestätigten Ergebnisse gehen dahin, dass es ausser den vier grossen von \gesperrt{Lie} angegebenen Klassen von einfachen Gruppen (s. \mbox{\hyperlink{lie-tg-III-de-S-682}{S.~682}}) nur noch eine endliche Zahl Zusammensetzungen von einfachen Gruppen giebt, nämlich noch fünf mit den Gliederzahlen: 14, 52, 78, 133, 248\EDNote{fn152}{776}{**)}{\gesperrt{Killing} führt an, dass es zwei verschiedene Gruppen mit je 52 Parametern giebt, \gesperrt{Cartan} hat jedoch bemerkt, dass diese beiden Gruppen gleichzusammengesetzt sind.}. Im allgemeinen giebt es für jeden Werth der Zahl $l$ grade vier einfache Gruppen vom Range $l$, nämlich die vier Gruppen, die den vier \gesperrt{Lie}schen Klassen angehören, für einzelne Werthe von $l$ verhält sich jedoch die Sache anders. Für $l = 1$ enthält die eine der vier Klassen gar keine Gruppe und die drei andern enthalten drei
\Folio{777}{Kapitel 29}{lie-III-later}{\PrintNumber{777}{777}}gleichzusammengesetzte Gruppen. Für $l = 2$ enthält eine der vier Klassen keine einfache Gruppe und die drei andern liefern drei Gruppen, von denen zwei gleichzusammengesetzt sind, dafür giebt es aber noch eine 14-gliedrige einfache Gruppe vom Range 2. Für $l > 3$ liefern die vier Klassen stets lauter verschiedene einfache Gruppen, es kommt aber für $l = 4, 6, 7, 8$ noch je eine singuläre einfache Gruppe hinzu, mit bezüglich 52, 78, 133, 248 Parametern.

Besonderes Interesse haben natürlich die fünf einfachen Gruppen, die für sich allein dastehen und keiner Klasse von unendlich vielen einfachen Gruppen angehören. \gesperrt{Killing} hat die Zusammensetzung der 14-gliedrigen einfachen Gruppe vollständig und die Zusammensetzungen der übrigen wenigstens theilweise berechnet, er selbst aber hat keine Gruppe von derartiger Zusammensetzung aufgestellt. Für die 14-gliedrige einfache Gruppe haben zuerst \gesperrt{Cartan} und \gesperrt{Engel} gleichzeitig zwei Repräsentanten im $R_5$ veröffentlicht (vgl. \mbox{\hyperlink{lie-tg-III-de-S-763}{S.~763}}). \gesperrt{Cartan} hat ferner, wie er in einer demnächst erscheinenden Arbeit\EDNote{fn153}{777}{*)}{Leipz. Ber. 1893, S.~395---420.} mittheilt, auch für die vier übrigen Zusammensetzungen Repräsentanten gefunden, die aber noch der Veröffentlichung harren.

\gesperrt{Killing} hat sich nicht mit der Bestimmung aller Zusammensetzungen von einfachen Gruppen begnügt, sondern auch äusserst wichtige Sätze über die Zusammensetzung beliebiger Gruppen aufgestellt. Obwohl die Beweise dieser Sätze bei \gesperrt{Killing} nicht mit der nöthigen Strenge geführt sind, so sind doch nach \gesperrt{Cartans} Angabe glücklicherweise die Sätze richtig. Wir begnügen uns mit der Mittheilung der nachstehenden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{9} \textit{Enthält die erste Derivirte einer $r$-gliedrige Gruppe keine dreigliedrige einfache Untergruppe, so hat sie den Rang Null\EDNote{fn154}{777}{**)}{Hier verdient auch ein Satz erwähnt zu werden, den \gesperrt{Cartan} allerdings ohne Beweis veröffentlicht hat. Dieser Satz sagt aus, dass die $r$-gliedrige Gruppe: $X_1 f \ldots X_r f$ dann und nur dann integrabel ist, wenn die Function $\psi_2(e)$ für alle Transformationen: $\Sigma e_k X_k f$ der ersten Derivirten der Gruppe verschwindet.}.}

Hieraus folgt, dass die erste Derivirte einer integrabeln Gruppe stets den Rang Null hat. Es ist klar, dass hierdurch die Bestimmung aller $r$-gliedrigen integrabeln Gruppen auf die Bestimmung aller Gruppen vom Range Null mit weniger als $r$ Parametern zurückgeführt ist. Schon für die Bestimmung aller integrabeln Gruppen mit vier Parametern ist das von wesentlichem Nutzen, wieviel mehr, wenn man die integrabeln Gruppen mit fünf und mehr Parametern sucht (vgl. \mbox{\hyperlink{lie-tg-III-de-S-737}{S.~737}}).

\par\Needspace{4\baselineskip}
\Folio{778}{Kapitel 29}{lie-III-later}{\PrintNumber{778}{778}}
\LieSatz{lie-tg-III-de}{29}{10} \textit{Jede endliche continuirliche Gruppe $G$ kann auf die Form:}
\[
J, \mathsf{E}_1 \ldots \mathsf{E}_m
\]
\textit{gebracht werden, wo $J,\allowbreak{} \mathsf{E}_1 \allowbreak{}\ldots \mathsf{E}_m$ Untergruppen sind, von denen keine zwei eine infinitesimale Transformation gemein haben und deren Gliederzahlen zusammen gleich der Gliederzahl von $G$ sind. Man kann es dabei so einrichten, dass $J$ die grösste in $G$ enthaltene invariante integrable Gruppe ist, dass jede der Gruppen $\mathsf{E}_1 \allowbreak{}\ldots \mathsf{E}_m$ einfach und mindestens dreigliedrig ist und dass jedesmal, wenn $i \neq k$ ist, die infinitesimalen Transformationen von $\mathsf{E}_i$ mit denen von $\mathsf{E}_k$ vertauschbar sind.}

Dieser Satz, der wesentlich weiter geht als das Theor. 63, \mbox{\hyperlink{lie-tg-III-de-S-704}{S.~704}} und der \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-5}{Satz~5}}, \mbox{\hyperlink{lie-tg-III-de-S-765}{S.~765}}, ist auch für die Integrationstheorie von sehr grosser Bedeutung.

Endlich hat \gesperrt{Killing} auch Untersuchungen angestellt über die grössten Untergruppen, die in einer einfachen Gruppe enthalten sein können. Er hat dabei nicht blos die später zu erwähnenden \gesperrt{Werner}schen Resultate über die grössten Untergruppen der projectiven Gruppe einer $(n - 1)$-fach ausgedehnten Mannigfaltigkeit zweiten Grades im $R_n$ bestätigt, sondern auch die grössten Untergruppen der projectiven Gruppe des linearen Complexes im $R_{2n-1}$ bestimmt, was \gesperrt{Lie} bisher nur für den $R_3$ ausgeführt hatte.

So kurz unser Bericht über diese \gesperrt{Killing}schen Arbeiten auch ist, so wird der Leser doch daraus erkennen können, dass die Ergebnisse dieser Arbeiten äusserst wichtig sind. Wenn auch die Darstellung und die Beweise \gesperrt{Killings} an vielen Mängeln leiden, so kann doch Niemand leugnen, dass \gesperrt{Killing} neue und fruchtbare Methoden geschaffen hat, die die Erledigung des allgemeinen Problems der Bestimmung aller möglichen Zusammensetzungen ausserordentlich gefördert haben.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{143}
\begin{center}\gesperrt{Study.}\end{center}

\gesperrt{Study} ist der erste, der den Zusammenhang zwischen den höheren complexen Zahlen und den Transformationsgruppen vollständig aufgeklärt und erschöpfend dargestellt hat\EDNote{fn155}{778}{*)}{In der Arbeit: Complexe Zahlen und Transformationsgruppen, Leipz. Ber. 1889, S.~177---228, wieder abgedruckt in den Wiener Monatsheften 1890, S.~312 ff.}.

Ist: $x_1 e_1 + \cdots + x_n e_n$ ein geschlossenes System von complexen Zahlen mit den $n$ Einheiten $e_1 \ldots e_n$, das dem associativen Gesetz gehorcht und für das die Multiplicationsregeln:
\Folio{779}{Kapitel 29}{lie-III-later}{\PrintNumber{779}{779}}
\hypertarget{lie-tg-III-de-Kap-29-Eq-29}{}
\begin{equation}\tag{29}
e_i e_k = \sum_{1}^{n}{}^{s} \gamma_{iks} e_s \range{i, k = 1 \ldots n}
\end{equation}
gelten, so bilden, wie wir auf \mbox{\hyperlink{lie-tg-III-de-S-750}{S.~750}} sahen, die Transformationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-30}{}
\begin{equation}\tag{30}
x_s' = \sum_{1}^{n}{}^{i} \left\{ \sum_{1}^{n}{}^{k} \gamma_{iks} y_k \right\} x_i \range{s = 1 \ldots n}
\end{equation}
mit den $n$ Parametern $y_1 \ldots y_n$ eine einfach transitive lineare homogene Gruppe mit der identischen Transformation und mit paarweise inversen Transformationen. Diese Gruppe ist ihre eigne Parametergruppe, ihre zweite Parametergruppe hat daher die Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-31}{}
\begin{equation}\tag{31}
y_s' = \sum_{1}^{n}{}^{k} \left\{ \sum_{1}^{n}{}^{i} \gamma_{iks} x_i \right\} y_k \range{s = 1 \ldots n},
\end{equation}
wo die $x$ als Parameter aufzufassen sind. Demnach gehören zu jedem derartigen Systeme von $n$ Einheiten zwei reciproke einfach transitive lineare homogene Gruppen, die beide die Parameter in ihren endlichen Gleichungen nur linear und homogen enthalten. Soweit ergab sich alles von selbst, wenn man die ältere Theorie der \textit{Parametergruppen} zu der von \gesperrt{Poincaré} gemachten Bemerkung hinzunahm.

\gesperrt{Study} hat nun gezeigt, dass auch umgekehrt zu jedem Paare von reciproken einfach transitiven linearen homogenen Gruppen in $n$ Veränderlichen ein geschlossenes Zahlensystem mit $n$ Einheiten gehört, das dem associativen Principe gehorcht. Er bewies zunächst den folgenden an und für sich bemerkenswerthen

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{11}\EDNote{fn156}{779}{*)}{Dieser Satz kann natürlich sofort auf die projectiven Gruppen des $R_{n-1}$ übertragen werden, wichtig ist namentlich, dass er über die Form der reciproken einfach transitiven projectiven Gruppen des $R_{n-1}$ Aufschluss giebt. Bei \gesperrt{Study} findet man das näher ausgeführt.} \textit{Ist: $X_1 f \ldots X_r f$ eine $r$-gliedrige lineare homogene Gruppe in den Veränderlichen $x_1 \ldots x_n$ und giebt es in $x_1 \ldots x_n$ gerade $m$ unabhängige lineare homogene infinitesimale Transformationen: $Y_1 f \ldots Y_m f$, die mit allen $X_k f$ vertauschbar sind, so erzeugen: $Y_1 f \ldots Y_m f$ eine $m$-gliedrige lineare homogene Gruppe, deren endliche Gleichungen auf eine solche Form:}
\hypertarget{lie-tg-III-de-Kap-29-Eq-32}{}
\begin{equation}\tag{32}
x_i' = \sum_{1}^{n}{}^{k} \left\{ \sum_{1}^{m}{}^{\mu} \varrho_{i\mu k} a_\mu \right\} x_k \range{i = 1 \ldots n}
\end{equation}
\textit{gebracht werden können, dass die $m$ Parameter $a_1 \ldots a_m$ der Gruppe nur linear und homogen auftreten.}

\Folio{780}{Kapitel 29}{lie-III-later}{\PrintNumber{780}{780}}
Der Beweis dieses Satzes ist sehr einfach. Der Inbegriff aller linearen homogenen Transformationen, die mit allen Transformationen der Gruppe: $X_1 f \ldots X_r f$ vertauschbar sind, bildet nämlich offenbar eine Gruppe. Nun aber werden alle linearen homogenen Transformationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-33}{}
\begin{equation}\tag{33}
x_i' = \sum_{1}^{n}{}^{k} \alpha_{ik} x_k \range{i = 1 \ldots n},
\end{equation}
die mit einer gegebenen linearen homogenen Transformation:
\[
x_i' = \sum_{1}^{n}{}^{k} c_{ik} x_k \range{i = 1 \ldots n}
\]
vertauschbar sind, durch die linearen homogenen Gleichungen:
\[
\sum_{1}^{n}{}^{i} c_{\nu i} \alpha_{ik} = \sum_{1}^{n}{}^{i} \alpha_{\nu i} c_{ik} \range{\nu, k = 1 \ldots n}
\]
zwischen den $\alpha_{ik}$ bestimmt, folglich werden auch alle linearen homogenen Transformationen \hyperlink{lie-tg-III-de-Kap-29-Eq-33}{(33)}, die mit allen Transformationen der linearen homogenen Gruppe: $X_1 f \ldots X_r f$ vertauschbar sind, durch lineare homogene Gleichungen zwischen den $\alpha_{ik}$ bestimmt. Die Gruppe, die von diesen Transformationen gebildet wird, ist demnach continuirlich und wird durch Gleichungen von der Form (32) dargestellt, in denen die Parameter $a_1 \ldots a_m$ der Gruppe nur linear und homogen auftreten. Dass schliesslich diese Gruppe von den im \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-11}{Satze~11}} definirten infinitesimalen Transformationen: $Y_1 f \ldots Y_m f$ erzeugt wird, ist unmittelbar klar.

Aus diesem \gesperrt{Study}schen Satze folgt sofort, dass jede einfach transitive lineare homogene Gruppe in $x_1 \ldots x_n$, deren reciproke einfach transitive Gruppe ebenfalls linear und homogen ist, die Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-34}{}
\begin{equation}\tag{34}
x_i' = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} h_{iks} u_k \right\} x_s \range{i = 1 \ldots n}
\end{equation}
erhalten kann, wo die $h_{iks}$ bestimmte Zahlen sind und die $u_k$ willkürliche Parameter. Die zugehörige reciproke einfach transitive Gruppe kann natürlich auf eine entsprechende Form gebracht werden. Wir werden nun zeigen, dass zu diesen beiden reciproken einfach transitiven Gruppen ein ganz bestimmtes geschlossenes Zahlensystem mit $n$ Einheiten gehört, das dem associativen Principe gehorcht.

Wir können zunächst die Parameter $u_k$ der Gruppe (34) so wählen, dass diese Gruppe ihre eigne Parametergruppe wird. In der That, die Parametergruppe der Gruppe (34) wird durch die Gleichungen:
\Folio{781}{Kapitel 29}{lie-III-later}{\PrintNumber{781}{781}}
\hypertarget{lie-tg-III-de-Kap-29-Eq-35}{}
\begin{equation}\tag{35}
\sum_{1}^{n}{}^{i} h_{\mu i s} u_i' = \sum_{\nu i k}^{1 \ldots n} h_{\mu \nu i} h_{iks} v_\nu u_k \range{\mu, s = 1 \ldots n}
\end{equation}
bestimmt, die natürlich nach den $u_k'$ auflösbar sind und keine von den $u_k'$ freie Relation liefern; sie kann daher auf Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-35p}{}
\begin{equation}\tag{35'}
\mathfrak{u}_i' = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} l_{iks} \mathfrak{v}_k \right\} \mathfrak{u}_s \range{i = 1 \ldots n}
\end{equation}
gebracht werden, wo wir, um Verwechselungen vorzubeugen, für $u$ und $v$ $\mathfrak{u}$ und $\mathfrak{v}$ geschrieben haben. Diese Parametergruppe $(35')$ ist nun einfach transitiv und mit der Gruppe (34) gleichzusammengesetzt, sie ist also auch mit ihr ähnlich (s. Abschn. I, S. 407 und 340). Ferner sind beide Gruppen offenbar holoedrisch isomorph auf einander bezogen, wenn man jeder Transformation \hyperlink{lie-tg-III-de-Kap-29-Eq-34}{(34)} mit den Parametern $u_k$ die Transformation $(35')$ mit den Parametern: $\mathfrak{v}_k = u_k$ zuordnet. Nach Abschn. I, S. 425---428 können wir daher sehr leicht eine Transformation finden, vermöge deren beide Gruppen ähnlich sind. Wir brauchen nämlich blos in dem Raume der Gruppe (34) einen Punkt: $x_1^0 \ldots x_n^0$ von allgemeiner Lage auszuwählen und in dem Raume der Gruppe $(35')$ einen Punkt: $\mathfrak{u}_1^0 \allowbreak{}\ldots \mathfrak{u}_n^0$ von allgemeiner Lage; eine Transformation von der verlangten Beschaffenheit ist dann die, bei der jeder Punkt:
\hypertarget{lie-tg-III-de-Kap-29-Eq-36}{}
\begin{equation}\tag{36}
x_i = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} h_{iks} u_k \right\} x_s^0 \range{i = 1 \ldots n}
\end{equation}
in den Punkt:
\hypertarget{lie-tg-III-de-Kap-29-Eq-37}{}
\begin{equation}\tag{37}
\mathfrak{u}_i = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} l_{iks} u_k \right\} \mathfrak{u}_s^0 \range{i = 1 \ldots n}
\end{equation}
übergeht. Die Gleichungen dieser Transformation erhält man daher, wenn man $u_1 \ldots u_n$ aus \hyperlink{lie-tg-III-de-Kap-29-Eq-36}{(36)} und (37) wegschafft, die Transformation hat somit die Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-38}{}
\begin{equation}\tag{38}
\mathfrak{u}_i = \sum_{1}^{n}{}^{s} \alpha_{is} x_s \range{i = 1 \ldots n},
\end{equation}
das heisst sie ist linear und homogen. Führen wir nunmehr in der Gruppe $(35')$ an Stelle der $\mathfrak{u}_i$ und $\mathfrak{u}_i'$ vermöge \hyperlink{lie-tg-III-de-Kap-29-Eq-38}{(38)} die neuen Veränderlichen $x_i$ und $x_i'$ ein und führen wir ausserdem noch vermöge:
\[
\mathfrak{v}_i = \sum_{1}^{n}{}^{s} \alpha_{is} w_s \range{i = 1 \ldots n}
\]
die neuen Parameter $w_1 \ldots w_n$ ein, so erhalten wir eine lineare homogene Gruppe, die ihre eigne Parametergruppe ist (vgl. Abschn. I,
\Folio{782}{Kapitel 29}{lie-III-later}{\PrintNumber{782}{782}}S.~411). Diese Gruppe ist aber offenbar keine andre als die Gruppe (34), nur dass an Stelle der Parameter $u_1 \ldots u_n$ die neuen Parameter $w_1 \ldots w_n$ getreten sind, die natürlich gewisse lineare homogene Functionen von $u_1 \ldots u_n$ sind.

\textit{Wir können uns also die Parameter $u_1 \ldots u_n$ der Gruppe (34) immer so gewählt denken, dass diese Gruppe ihre eigne Parametergruppe ist.} Thun wir das, so werden offenbar die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-35}{(35)} bei der Substitution:
\[
u_i' = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} h_{iks} v_k \right\} u_s \range{i = 1 \ldots n}
\]
identisch erfüllt, zwischen den $h_{iks}$ bestehen daher die Gleichungen:
\[
\sum_{1}^{n}{}^{i} h_{i\nu k} h_{\mu i s} = \sum_{1}^{n}{}^{i} h_{\mu \nu i} h_{iks} \range{\mu, \nu, k, s = 1 \ldots n},
\]
diese aber sagen aus, dass das System der $n$ Einheiten $e_1 \ldots e_n$ für das die Multiplicationsregeln:
\[
e_i e_k = \sum_{1}^{n}{}^{s} h_{ski} e_s \range{i, k = 1 \ldots n}
\]
gelten, dem associativen Principe gehorcht. Man sieht das am schnellsten ein, wenn man die lineare homogene Gruppe, die nach \mbox{\hyperlink{lie-tg-III-de-S-750}{S.~750}} zu dem Zahlensysteme mit den Multiplicationsregeln:
\[
e_i e_k = \sum_{1}^{n}{}^{s} \gamma_{iks} e_s
\]
gehört, mit der Gruppe (34) vergleicht, beide Gruppen fallen nämlich zusammen, wenn man $h_{iks} = \gamma_{ski}$ setzt. Damit ist nun der folgende wichtige Satz bewiesen, dessen zweite Hälfte vollständig \gesperrt{Studys} Eigenthum ist:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{12} \textit{Zwischen den geschlossenen Zahlensystemen mit $n$ Einheiten, die dem associativen Gesetze gehorchen, und den Paaren von reciproken einfach transitiven linearen homogenen Gruppen in $n$ Veränderlichen besteht eine eindeutig umkehrbare Beziehung: zu jedem derartigen Systeme von Einheiten gehört ein ganz bestimmtes Paar von solchen Gruppen und umgekehrt gehört zu jedem Paare von solchen Gruppen ein ganz bestimmtes derartiges System von Einheiten.}

Mit Recht erblickt \gesperrt{Study} wenn auch nicht den alleinigen, so doch den hauptsächlichsten Nutzen der höhern complexen Zahlen darin, dass sie zur Untersuchung gewisser projectiver Gruppen verwendet werden können; es sind das die einfach transitiven projectiven Gruppen,
\Folio{783}{Kapitel 29}{lie-III-later}{\PrintNumber{783}{783}}die bei geeigneter Wahl der Parameter ihre eignen Parametergruppen werden. Durch Bestimmung aller Systeme von complexen Zahlen mit $n$ Einheiten findet man nämlich nicht blos alle derartigen projectiven Gruppen des $R_{n-1}$ in besonders einfacher Weise, sondern man erhält zugleich für jede dieser Gruppen und für gewisse mit ihr zusammenhängende projective Gruppen eine analytische Darstellung, die an Einfachheit nichts zu wünschen übrig lässt\EDNote{fn157}{783}{*)}{\gesperrt{Study} hat auch gezeigt, wie man die Symbolik der complexen Zahlen benutzen kann, um die \gesperrt{Lie}schen Sätze über reciproke einfach transitive Gruppen in besonders einfacher Weise abzuleiten und darzustellen (s. Leipz. Ber. 1889, S.~177---184).}. Einen ähnlichen, wenn auch minder grossen Vortheil bieten die Systeme von complexen Zahlen bei der Behandlung beliebiger Gruppen, deren beide Parametergruppen bei geeigneter Wahl der Parameter projectiv werden.

Im Zusammenhange hiermit wollen wir noch die merkwürdige Parameterdarstellung erwähnen, die \gesperrt{Study} für die Gruppe der Euklidischen Bewegungen des gewöhnlichen Raumes gegeben hat. Die Parameter dieser Gruppe lassen sich nicht so wählen, dass beide Parametergruppen projectiv werden. Man kann aber, wie \gesperrt{Study} gezeigt hat, durch Einführung von acht homogenen Parametern, zwischen denen eine quadratische Relation besteht, der Gruppe eine solche Form geben, dass die Parameter der Bewegung $ST$, die durch Ausführung der beiden Bewegungen $S$ und $T$ nacheinander entsteht, bilineare Functionen der Parameter von $S$ und $T$ werden, und zwar ist das im Wesentlichen nur auf eine Weise möglich\EDNote{fn158}{783}{**)}{Leipz. Ber. 1890, S.~341 ff.; Math. Ann. Bd. 39, S. 515 ff.}.

\medskip
Die übrigen Untersuchungen \gesperrt{Studys} über höhere complexe Zahlen können hier nicht besprochen werden, da sie keinen gruppentheoretischen Charakter tragen. Dagegen wollen wir noch kurz auf die von \gesperrt{Scheffers} eingehen, soweit sie mit der Gruppentheorie zusammenhängen.

\gesperrt{Scheffers} hat eine Reihe von Arbeiten über höhere complexe Zahlen veröffentlicht\EDNote{fn159}{783}{***)}{Leipz. Ber. 1889, S.~290 ff. u. 1890, S.~400 ff.; Math. Ann. Bd. 39, S. 293 ff.; C. R. 1893, Bd. 116, S. 1114 u. 1242.}. Von diesen lassen wir hier die beiden letzten in den Comptes Rendus unberücksichtigt und erwähnen nur, dass in ihnen eine interessante Verallgemeinerung der Theorie der Functionen gewöhnlicher complexer Zahlen entwickelt wird.

In seiner ersten Arbeit über complexe Zahlen hat \gesperrt{Scheffers} auf \gesperrt{Lies} Veranlassung die Zahlensysteme mit drei Einheiten bestimmt,
\Folio{784}{Kapitel 29}{lie-III-later}{\PrintNumber{784}{784}}indem er sich auf \gesperrt{Lies} Bestimmung aller projectiven Gruppen der Ebene stützte. Weit wichtiger sind die zweite und die dritte, in denen jedoch die Gruppentheorie viel mehr zurücktritt. Ausser den allgemeinen Sätzen über den Zusammenhang der Systeme von complexen Zahlen mit gewissen Gruppen wird eigentlich aus der Gruppentheorie nur die von \gesperrt{Lie} herrührende Eintheilung der Gruppen in integrable und nicht integrable benutzt in Verbindung mit dem \gesperrt{Engel}schen Satze über die nicht integrabeln Gruppen (s. \mbox{\hyperlink{lie-tg-III-de-S-757}{S.~757}}). \gesperrt{Scheffers} erhält dadurch ohne Weiteres eine Eintheilung der Systeme von complexen Zahlen in sogenannte Quaternionsysteme und Nichtquaternionsysteme, jenachdem die zugehörigen Gruppen nicht integrabel oder integrabel sind; er beweist, dass jedes Quaternionsystem mit nicht mehr als acht Einheiten das System der \gesperrt{Hamilton}schen Quaternionen enthält. Durch seine Methoden gelangt \gesperrt{Scheffers} in äusserst einfacher Weise dazu, alle Zahlensysteme in drei, vier und fünf Einheiten aufzustellen, während die von \gesperrt{Study} angegebene Methode nur die Systeme von vier Einheiten noch in bequemer Weise lieferte, für die mit fünf aber sehr weitläufige Rechnungen verlangte. Auf Näheres können wir uns hier nicht einlassen.

Auch die grosse Arbeit\EDNote{fn160}{784}{*)}{Math. Ann. Bd. 41. S.~83 ff.}
von \gesperrt{Molien} über höhere complexe Zahlen können wir hier nicht besprechen. Nur einen Satz, den \gesperrt{Molien} beweist, wollen wir erwähnen. Die $n$-gliedrige Gruppe $G_n$, die zu einem Zahlensystem mit $n$ Einheiten gehört, enthält nämlich, wie aus den Entwicklungen auf \mbox{\hyperlink{lie-tg-III-de-S-750}{S.~750}} f. leicht folgt, immer die infinitesimale Transformation:
\[
\sum_{1}^{n}{}^{\nu} x_\nu \frac{\partial f}{\partial x_\nu}
\]
und infolgedessen zugleich immer eine $(n - 1)$-gliedrige invariante Untergruppe $G_{n-1}$, die der speciellen linearen homogenen Gruppe angehört. Es hat nun, wie schon von \gesperrt{Lie} betont worden ist (Leipz. Ber. 1889, S.~326), besonderes Interesse alle Zahlensysteme zu kennen, für die diese Gruppe $G_{n-1}$ einfach ist. Diese Frage, deren Beantwortung sich für $n < 9$ ohne Weiteres aus den \gesperrt{Lie}schen Sätzen über einfache Gruppen ergiebt, hat \gesperrt{Molien} allgemein beantwortet, indem er gezeigt hat, dass jedes Zahlensystem mit $n$ Einheiten, bei dem die zugehörige Gruppe $G_{n-1}$ einfach ist, gerade $n = m^2$ Einheiten enthält und dass es eine solche Form erhalten kann, dass die zugehörige Gruppe $G_n$ die Parametergruppe der allgemeinen linearen homogenen Gruppe des $R_m$ wird.

\Folio{785}{Kapitel 29}{lie-III-later}{\PrintNumber{785}{785}}
\gesperrt{Lie} hatte schon 1879 in Bd. 16 der Math. Ann. darauf hingewiesen, dass zwischen der gewöhnlichen Invariantentheorie und seiner Gruppentheorie gewisse Beziehungen bestehen; 1884 machte er in Bd. 24 der Ann. auf S. 545 f. einige nähere Andeutungen über den Zusammenhang zwischen beiden Gebieten. \gesperrt{Study} hat sehr bald in seinen Veröffentlichungen diesen Zusammenhang auf das schärfste betont, weil er erkannte, wie viel einfacher sich die Begriffe der Invariantentheorie definiren lassen, wenn man von den in der Gruppentheorie entwickelten Begriffen Gebrauch macht. Er hat diesen Gedanken namentlich in seinem Buche über ternäre Formen (Leipzig 1889 bei Teubner) genauer ausgeführt. Wir wollen jedoch hierauf nicht näher eingehen, sondern wenden uns zur Besprechung gewisser Untersuchungen, die \gesperrt{Study} über projective Gruppen angestellt, die er aber leider, von einigen Andeutungen auf S.~113 seines Buches abgesehen, bisher noch nirgends veröffentlicht hat. Wir benutzen dabei ein von \gesperrt{Study} zur Verfügung gestelltes Manuscript.

\gesperrt{Lie} hat schon längst alle projectiven Gruppen des $R_n$ bestimmt, die mit der allgemeinen projectiven Gruppe auf der Geraden gleichzusammengesetzt sind und keine ebene Punktmannigfaltigkeit des $R_n$ in Ruhe lassen. Es sind das, wie sich aus dem Früheren ergiebt (s. \mbox{\hyperlink{lie-tg-III-de-S-187}{S.~187}}, \mbox{\hyperlink{lie-tg-III-de-Kap-9-Satz-2}{Satz~2}} u. \mbox{\hyperlink{lie-tg-III-de-S-758}{S.~758}}) keine andern als die dreigliedrigen projectiven Gruppen der möglichst gekrümmten rationalen Curven $n$-ter Ordnung. \gesperrt{Study} stellte sich die Aufgabe, überhaupt alle projectiven Gruppen des $R_n$ aufzustellen, die mit der allgemeinen projectiven Gruppe der Geraden gleichzusammengesetzt sind, und fand den schönen Satz, dass bei jeder solchen Gruppe in dem $R_n$ gewisse zu einander windschiefe ebene Mannigfaltigkeiten: $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \allowbreak{}\ldots \mathsf{E}_q$ invariant bleiben, die so beschaffen sind, dass auf keiner von ihnen eine ebene Mannigfaltigkeit von niedrigerer Dimensionenzahl in Ruhe bleibt und dass die Summe ihrer Stufenzahlen gerade gleich der Stufenzahl $n + 1$ des $R_n$ ist. Dieser Satz erlaubt, alle derartigen Gruppen hinzuschreiben; es giebt ihrer offenbar so viel, als es Möglichkeiten giebt, die Zahl $n + 1$ als Summe von positiven ganzen Zahlen $\geqq 0$ darzustellen.
Vollständig bewiesen hat \gesperrt{Study} allerdings den Satz nicht, jedoch hat sich \gesperrt{Engel} durch ähnliche Rechnungen wie die auf \mbox{\hyperlink{lie-tg-III-de-S-758}{S.~758}} f. angedeuteten von der Richtigkeit des Satzes überzeugt. Wir sehen aber von der Mittheilung dieses Beweises ab, theils weil er zu lang ist, theils weil wir hoffen, dass sich ein wesentlich einfacherer Beweis finden lassen wird.

\gesperrt{Study} ist aber hierbei nicht stehen geblieben, er hat sich auch mit den projectiven Gruppen beschäftigt, die mit der allgemeinen \Folio{786}{Kapitel 29}{lie-III-later}{\PrintNumber{786}{786}}projectiven Gruppe eines beliebigen Raumes gleichzusammengesetzt sind. Für diese Gruppen gilt zweifellos ein ähnlicher Satz wie der oben aufgestellte, es wird daher vor allen Dingen darauf ankommen, unter ihnen alle die aufzustellen, die ihren Raum so transformiren, dass keine ebene Mannigfaltigkeit in Ruhe bleibt. In dem oben erwähnten Manuscript behandelt \gesperrt{Study} die projectiven Gruppen, die mit der allgemeinen projectiven Gruppe der Ebene und des Raumes und mit gewissen andern projectiven Gruppen gleichzusammengesetzt sind.

\medskip
Ist eine achtgliedrige projective Gruppe $G_8$ des $R_{N-1}$ mit der allgemeinen projectiven Gruppe $g_8$ der Ebene gleichzusammengesetzt und lässt sie keine ebene Mannigfaltigkeit des $R_{N-1}$ in Ruhe, so ist die kleinste krumme Mannigfaltigkeit, die bei ihr invariant bleibt, entweder zweifach oder dreifach ausgedehnt. In der That, die $G_8$ enthält eine fünfgliedrige integrable Untergruppe $G_5$, die der fünfgliedrigen projectiven Gruppe eines gewissen Linienelements der Ebene entspricht. Diese $G_5$ lässt nach \mbox{\hyperlink{lie-tg-III-de-S-681}{S.~681}}, \mbox{\hyperlink{lie-tg-III-de-Kap-28-Satz-7}{Satz~7}} sicher einen Punkt des $R_{N-1}$ in Ruhe und dieser Punkt nimmt bei der $G_8$ offenbar entweder $\infty^2$ oder $\infty^3$ verschiedene Lagen an, die eine bei der $G_8$ invariante krumme Mannigfaltigkeit bilden.

\gesperrt{Study} erledigt nun den Fall vollständig, wo die $G_8$ durch die kleinste bei ihr invariante krumme Mannigfaltigkeit definirt ist. Wir entnehmen darüber seinem Manuscripte die folgenden Sätze:

Ist eine projective Gruppe $G_8$ des $R_{N-1}$ mit der allgemeinen projectiven Gruppe $g_8$ der Ebene gleichzusammengesetzt und lässt sie eine krumme zweifach ausgedehnte Mannigfaltigkeit $M_2$ invariant, durch die sie definirt ist, so hat die ganze Zahl $N$ die Form $\frac{1}{2} (n + 1)(n + 2)$, wo $n$ eine beliebige positive ganze Zahl $> 0$ sein kann. Die Mannigfaltigkeit $M_2$ ist der Schnitt gewisser $(N - 2)$-fach ausgedehnter Mannigfaltigkeiten zweiten Grades, sie ist eindeutig umkehrbar auf die Ebene abbildbar und eine rationale sogenannte \textit{Normalfläche} von der Ordnung $n^2$. Für $n = 2$ erhält man zum Beispiel im $R_5$ eine Fläche vierter Ordnung, von der die \gesperrt{Steiner}sche Fläche eine Projection ist. Die $G_8$ selbst kann definirt werden als die projective Gruppe, durch die die $\infty^{N-1}$ Curven $n$-ter Ordnung der Ebene bei der allgemeinen projectiven Gruppe der Ebene transformirt werden.

Ist eine projective $G_8$ des $R_{N-1}$ gleichzusammengesetzt mit der allgemeinen projectiven Gruppe der Ebene und lässt sie keine zweifach ausgedehnte Mannigfaltigkeit invariant, wohl aber eine krumme \Folio{787}{Kapitel 29}{lie-III-later}{\PrintNumber{787}{787}}dreifach ausgedehnte Mannigfaltigkeit $M_3$, durch die sie definirt ist, so hat $N$ den Werth:
\[
\frac{1}{2} (m + 1)(n + 1)(m + n + 2) ,
\]
unter $m$ und $n$ von Null verschiedene positive ganze Zahlen verstanden. Die $\infty^3$ Punkte von $M_3$ lassen sich eindeutig umkehrbar auf die $\infty^3$ Linienelemente der Ebene abbilden, ausserdem ist $M_3$ von der Ordnung $3 m n (m + n)$; $M_3$ ist der Schnitt gewisser Mannigfaltigkeiten zweiten Grades und enthält zwei invariante Schaaren von je $\infty^2$ Curven, deren eine aus rationalen Normalcurven $n$-ter, die andre aus Normalcurven $m$-ter Ordnung besteht. Die $G_8$ selbst lässt sich definiren als die projective Gruppe, durch die eine gewisse ebene Mannigfaltigkeit von $\infty^{N-1}$ Connexen der Ebene bei der allgemeinen projectiven Gruppe der Ebene transformirt wird.

In seinem Manuscripte hat \gesperrt{Study} die Beweise dieser Sätze fast vollständig ausgeführt, wir müssen aber hier auf die Wiedergabe seiner Beweise verzichten, dagegen wollen wir noch einige andre Sätze mittheilen, die \gesperrt{Study} aufgestellt hat und die sich ebenso wie die ersten beweisen lassen.

Ist eine projective Gruppe $G_{15}$ des $R_{N-1}$ mit der allgemeinen projectiven Gruppe $g_{15}$ des $R_3$ gleichzusammengesetzt und ist sie durch die kleinste bei ihr invariante Mannigfaltigkeit $M_k$ definirt, so giebt es folgende Möglichkeiten: 1) Die Zahl $k$ hat den Werth 3 und die Punkte von $M_3$ sind eindeutig umkehrbar auf die Punkte des $R_3$ abbildbar (rationale Normalräume). 2) Es ist $k = 4$ und die Punkte von $M_4$ entsprechen eindeutig umkehrbar den Geraden des $R_3$. 3) Es ist $k = 5$ und die Punkte von $M_5$ entsprechen eindeutig umkehrbar entweder den Flächenelementen oder den Linienelementen des $R_3$. 4) Es ist $k = 6$ und die Punkte von $M_6$ entsprechen eindeutig umkehrbar den Figuren des $R_3$, die aus einem Punkte, einer hindurchgehenden Geraden und einer durch beide gehenden Ebene bestehen.

Ist eine projective Gruppe $G_6$ des $R_{N-1}$ mit der projectiven Gruppe $g_6$ einer Fläche zweiten Grades $F_2$ im $R_3$ gleichzusammengesetzt und lässt sie eine krumme zweifach ausgedehnte Mannigfaltigkeit $M_2$ invariant, durch die sie definirt ist, so hat $N$ den Werth $(m + 1)(n + 1)$. Die $M_2$ lässt sich eindeutig umkehrbar auf die $F_2$ abbilden und stimmt überein mit der Fläche, die aus der Theorie gewisser doppelt-binärer Formen entspringt, sie enthält zwei invariante Schaaren von je $\infty^1$ rationalen Curven, die bezüglich die Ordnungen $m$ und $n$ haben.

Sucht man endlich alle projectiven $G_6$ des $R_{N-1}$, die mit der allgemeinen linearen Gruppe $g_6$ der Ebene gleichzusammengesetzt sind
\Folio{788}{Kapitel 29}{lie-III-later}{\PrintNumber{788}{788}}und die eine $M_2$ invariant lassen, durch die sie definirt sind, so kommt man folgendermassen zum Ziele: Man betrachte die projective Gruppe $g_6$ eines Punktes $P$ der Ebene und führe diese Gruppe aus auf die Schaar aller ebenen Curven $n$-ter Ordnung, die in $P$ einen $k$-fachen Punkt haben ($k = 1,\allowbreak{} 2 \allowbreak{}\ldots n - 1$), auf diese Weise entstehen alle Gruppen $G_6$ von der verlangten Beschaffenheit. Die $M_2$ liegt in einem Raume, dessen Stufenzahl $N = k (2n - k + 3)$ ist, und sie besitzt die Ordnung $n^2 - k^2$, sie ist nur „im Allgemeinen“ auf die Ebene eindeutig umkehrbar bezogen, da der Punkt $P$ ein Ausnahmepunkt ist.

Es ist klar, dass alle diese Betrachtungen nach mehreren Richtungen hin verallgemeinert werden können. Hoffentlich wird \gesperrt{Study} bald dazu kommen, sie ausführlich zu veröffentlichen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{144}
\begin{center}\gesperrt{Schur.}\end{center}

Die gruppentheoretischen Arbeiten \gesperrt{Schurs}\EDNote{fn161}{788}{*)}{Zur Theorie der aus $n$ Haupteinheiten gebildeten complexen Zahlen, Math. Ann. Bd. 33, S. 49 ff. Ueber die kanonische Form der Parametergruppe, Leipz. Ber. 1889, S.~229 ff. Neue Begründung u. s. w., Ann. Bd. 35, S. 161 ff. Die Darstellbarkeit der inf. Trff. transitiver Gruppen durch Quotienten beständig convergenter Potenzreihen, Leipz. Ber. 1890, S.~1 ff. Zur Theorie der endlichen Transformationsgruppen, Ann. Bd. 38, S 263 ff. Functionentheoretisches bei Transformationsgruppen, Ann. Bd 41, S.~509 ff.}
beschäftigen sich in der Hauptsache mit den Grundlagen der Theorie und mit der Aufgabe, alle transitiven Gruppen von gegebener Zusammensetzung zu bestimmen; namentlich bei der Behandlung des letzteren Problems ist \gesperrt{Schur} zu schönen Ergebnissen gelangt, die nicht blos ein gruppentheoretisches sondern auch ein functionentheoretisches Interesse haben und die sicher noch zu weitern wichtigen Ergebnissen führen werden. Zu bedauern ist, dass \gesperrt{Schur} die Benutzung des \gesperrt{Lie}schen Symbols für die infinitesimalen Transformationen grundsätzlich vermeidet und dass er sich nicht enger an die in diesem Werke benutzten Bezeichnungen anschliesst.

In seiner ersten Arbeit behandelt \gesperrt{Schur} die aus $n$ Einheiten gebildeten complexen Zahlen, er fasst die Addition und die Multiplication solcher Zahlen als Transformationen eines $n$-fach ausgedehnten Raumes auf und verlangt, dass die Addition dem associativen und dem commutativen Principe gehorche, die Multiplication dem distributiven und associativen. Der gruppentheoretische Theil dieser Arbeit enthält schon gewisse Entwicklungen, die \gesperrt{Schur} in der Abhandlung „Neue Begründung u. s. w.“ wesentlich weiter geführt hat.

\Folio{789}{Kapitel 29}{lie-III-later}{\PrintNumber{789}{789}}
Diese letztere Abhandlung erwähnten wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-564}{S.~564}}. Wir betonten schon damals, dass wir die Voraussetzungen, von denen \gesperrt{Schur} ausgeht, nicht für zweckmässig halten, denn die blose Annahme, dass eine $r$-gliedrige Gruppe die identische Transformation enthält, bedeutet noch keine genügende Vereinfachung. In der That macht \gesperrt{Schur} im Anfange seiner Entwicklungen implicite eine Voraussetzung, die sich zwar, wie er später (Ann. Bd. 41, S. 523. Anm.) hervorhebt, immer durch Einführung neuer Parameter und neuer Veränderlicher erfüllen lässt, deren Beseitigung aber doch die Einfachheit seiner Begründung beeinträchtigt.

Die Hauptergebnisse dieser Arbeit sind die folgenden: \gesperrt{Schur} zeigt, dass die infinitesimalen Transformationen der kanonischen Parametergruppe einer $r$-gliedrigen Gruppe von der Zusammensetzung $c_{iks}$ durch gewisse Potenzreihen mit einem endlichen Convergenzgebiete darstellbar sind; diese Potenzreihen sind ziemlich einfach gebildet und sind durch die $c_{iks}$ vollkommen bestimmt\EDNote{fn162}{789}{*)}{Dieses Ergebniss hatte \gesperrt{Schur} schon vorher in den Leipz. Ber. von 1889 mitgetheilt; in ihm liegt zugleich ein neuer Beweis für den früher von \gesperrt{Lie} aufgestellten und bewiesenen Satz, dass jedes System von $r^3$ Constanten $c_{iks}$, das die bekannten Relationen erfüllt, die Zusammensetzung gewisser $r$-gliedriger Gruppen darstellt (vgl. \mbox{\hyperlink{lie-tg-III-de-S-599}{S.~599}}).}. Ebenso lässt sich überhaupt jede $r$-gliedrige transitive Gruppe von der Zusammensetzung $c_{iks}$ durch Einführung neuer Veränderlicher auf eine solche Form bringen, dass ihre infinitesimalen Transformationen gewisse Potenzreihen werden, deren Coefficienten nur von den $c_{iks}$ abhängen; allerdings sind diese Potenzreihen ganz wesentlich complicirter. Endlich beschäftigt sich \gesperrt{Schur} noch mit den $r$-gliedrigen Gruppen, die die identische Transformation nicht enthalten. Wir müssen jedoch hier darauf verzichten, Genaueres über diese seine Betrachtungen, die entschieden beachtenswerth sind, mitzutheilen.

Durch \gesperrt{Scheibner} war \gesperrt{Schur} darauf hingewiesen worden, dass gewisse Zahlencoefficienten, die in seinen Reihenentwicklungen für die infinitesimalen Transformationen der kanonischen Parametergruppe auftreten, mit den \gesperrt{Bernouilli}schen Zahlen in genauem Zusammenhange stehen. Diese Bemerkung führte ihn zu dem merkwürdigen Satze, dass die infinitesimalen Transformationen der kanonischen Parametergruppe als Quotienten beständig convergenter Potenzreihen darstellbar sind, und auf Grund dieses Satzes konnte er nun zeigen, dass jede $r$-gliedrige transitive Gruppe bei geeigneter Wahl der Veränderlichen eine solche Form erhält, dass ihre infinitesimalen Transformationen Quotienten beständig convergenter Potenzreihen werden. Diese
\Folio{790}{Kapitel 29}{lie-III-later}{\PrintNumber{790}{790}}Ergebnisse, die \gesperrt{Schur} zuerst in den Leipz. Ber. von 1890 veröffentlichte, hat er in seiner Arbeit in Bd. 38 der Ann. noch wesentlich vervollständigt. Er zeigte nämlich, dass man, wenn man die infinitesimalen Transformationen von zwei $r$-gliedrigen reciproken einfach transitiven Gruppen von der Zusammensetzung $c_{iks}$ kennt, ohne Integration die Aufgabe lösen kann, für jeden Typus (s. Abschn. I, S. 434) von transitiven Gruppen von der Zusammensetzung $c_{iks}$ einen Repräsentanten aufzustellen, das heisst die infinitesimalen Transformationen eines solchen Repräsentanten anzugeben. \gesperrt{Lie} hatte vorher diese Aufgabe schon gelöst, aber er brauchte dazu, wenn die betreffenden $r$-gliedrigen Gruppen ausgezeichnete infinitesimale Transformationen enthielten, gewisse Quadraturen, die ihm allerdings auch noch die endlichen Gleichungen der einzelnen Repräsentanten aufzustellen erlaubten (s. \mbox{\hyperlink{lie-tg-III-de-S-664}{S.~664}} f.).

Unsre früheren Entwicklungen setzen uns in den Stand, diese \gesperrt{Schur}schen Sätze wesentlich kürzer abzuleiten, als es auf dem von \gesperrt{Schur} selbst befolgten Wege möglich ist. Bei der Wichtigkeit dieser Sätze wollen wir auch nachher ihre Ableitung mittheilen. Jetzt werden wir aber noch kurz den übrigen Inhalt seiner Arbeiten besprechen.

In der Arbeit von der wir eben sprachen ist noch besonders beachtenswerth ein analytisch sehr eleganter Beweis, den \gesperrt{Schur} für den zweiten Theil des ersten Fundamentalsatzes giebt. Dieser Beweis, den wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-564}{S.~564}} erwähnten, beruht auf folgenden Ueberlegungen:

Bilden die $\infty^r$ Transformationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-39}{}
\begin{equation}\tag{39}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
eine $r$-gliedrige Gruppe, folgen also aus \hyperlink{lie-tg-III-de-Kap-29-Eq-39}{(39)} und: $x_i'' = f_i(x', b)$ die Gleichungen: $x_i'' = f_i(x, c)$, wo die $c_k$ sich in bekannter Weise:
\hypertarget{lie-tg-III-de-Kap-29-Eq-40}{}
\begin{equation}\tag{40}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}
\end{equation}
durch die $a$ und $b$ ausdrücken, so befriedigen die $x_i'$ als Functionen der $a$ betrachtet Differentialgleichungen von der bekannten Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-41}{}
\begin{equation}\tag{41}
\xi_{ji}(x_1' \cdots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \cdots a_r) \frac{\partial x_i'}{\partial a_k} \range{j = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
und die $c_k$ als Functionen der $a$ betrachtet erfüllen Differentialgleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-42}{}
\begin{equation}\tag{42}
\alpha_{j\mu}(c_1 \cdots c_r) = \sum_{1}^{r}{}^{k} \alpha_{jk}(b_1 \cdots b_r) \frac{\partial c_\mu}{\partial b_k} \range{j, \mu = 1 \ldots r},
\end{equation}
\Folio{791}{Kapitel 29}{lie-III-later}{\PrintNumber{791}{791}}wo die Determinante der $\alpha_{jk}$ nicht identisch verschwindet und wo die $r$ Ausdrücke:
\[
\sum_{1}^{n}{}^{i} \xi_{ji}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{j = 1 \ldots r}
\]
ebensoviele unabhängige infinitesimale Transformationen darstellen (s. Abschn. I, S. 33, Theor. 3 u. S.~404 f.).

Hat man nun umgekehrt ein System von Differentialgleichungen (41), in dem die $\xi_{ji}$ und die $\alpha_{jk}$ die eben angegebene Beschaffenheit besitzen, und weiss man, dass dieses System unbeschränkt integrabel ist, so kann man aus \hyperlink{lie-tg-III-de-Kap-29-Eq-41}{(41)} die $x_i'$ derart als Functionen der $a$ und der $x$ bestimmen, dass sich für $a_k = a_k^0$ ergiebt: $x_i' = x_i$, unter $a_1^0 \ldots a_r^0$ ein Werthsystem von allgemeiner Lage verstanden, und zwar ist das nur in einer Weise möglich, wir können daher annehmen, dass die betreffenden Lösungen die Form (39) besitzen. Unter den gemachten Voraussetzungen sind ferner offenbar auch die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-42}{(42)} unbeschränkt integrabel und bestimmen zusammen mit den Anfangsbedingungen: $c_k = a_k$ für $b_k = a_k^0$ die $c_k$ vollständig. Wir nehmen an, dass die betreffenden Lösungen die Form (40) haben.

Setzen wir nun:
\[
x_i'' = f_i(x_1 \ldots x_n;\; c_1 \ldots c_r) \range{i = 1 \ldots n},
\]
so wird:
\[
\xi_{ji}(x_1'' \cdots x_n'') = \sum_{1}^{r}{}^{k} \alpha_{jk}(c_1 \cdots c_r) \frac{\partial x_i''}{\partial c_k},
\]
also wegen \hyperlink{lie-tg-III-de-Kap-29-Eq-42}{(42)}:
\begin{align*}
\xi_{ji}(x_1'' \cdots x_n'') &= \sum_{k \mu}^{1 \ldots r} \alpha_{j\mu}(b_1 \cdots b_r) \frac{\partial c_k}{\partial b_\mu} \frac{\partial x_i''}{\partial c_k} \\
&= \sum_{1}^{r}{}^{\mu} \alpha_{j\mu}(b_1 \cdots b_r) \frac{\partial x_i''}{\partial b_\mu}.
\end{align*}
Da nun $x_i''$ für $b_k = a_k^0$ die Form $f_i(x, a)$ annimmt, ergiebt sich hieraus:
\[
x_i'' = f_i(f_1(x, a) \ldots f_n(x, a);\; b_1 \ldots b_r),
\]
wodurch bewiesen ist, dass die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-39}{(39)} unter den gemachten Voraussetzungen eine Gruppe darstellen.

Der vorstehende Beweis ist entschieden sehr einfach und durchsichtig, er hat aber den Nachtheil, dass er sich auf die Integrationstheorie der Differentialgleichungen von der Form (41) stützt und dass er ausserdem die grundlegenden Differentialgleichungen für die Parametergruppe benutzt, während unser Beweis für den zweiten Theil des ersten \Folio{792}{Kapitel 29}{lie-III-later}{\PrintNumber{792}{792}}Fundamentalsatzes auf wesentlich elementareren Hülfsmitteln beruht. Ausserdem ist zu bemerken, dass durch die \gesperrt{Schur}schen Betrachtungen streng genommen nicht der zweite Theil des ersten Fundamentalsatzes bewiesen wird, sondern ein andrer ihm allerdings sehr nahe stehender Satz.

In seiner neuesten gruppentheoretischen Arbeit (Ann. Bd. 41) beschäftigt sich \gesperrt{Schur} mit der Aufgabe, festzustellen, in wie weit die Fundamentalsätze der Gruppentheorie auch für solche Gruppen gelten, deren endliche Gleichungen nicht durch analytische Functionen dargestellt werden. Namentlich ist sein Ziel, den von \gesperrt{Lie} ohne Beweis aufgestellten Satz zu beweisen, dass jede transitive reelle Gruppe, deren Gleichungen eine gewisse Anzahl von Differentiationen gestatten, mit einer durch analytische Gleichungen darstellbaren Gruppe ähnlich ist\EDNote{fn163}{792}{*)}{Leipz. Ber. 1888, S.~17 und 1890, S.~312.}. Da wir mittlerweile selbst, wenn auch nur kurz auf diese Frage eingegangen sind (s. \mbox{\hyperlink{lie-tg-III-de-S-360}{S.~360}} ff.), so mag hier die Mittheilung genügen, dass \gesperrt{Schur} beweist, dass die $r$-gliedrige transitive reelle Gruppe: $x_i' = f_i(x, a)$ jedenfalls dann immer in eine durch analytische Gleichungen darstellbare Gruppe überführbar ist, wenn die folgenden Voraussetzungen erfüllt sind: die $f_i(x, a)$ besitzen alle Differentialquotienten erster und zweiter Ordnung nach den $a$ und die $\varphi_k(a, b)$ besitzen alle Differentialquotienten erster und zweiter Ordnung nach den $b$, endlich sind die Ausdrücke:
\[
\left[\frac{\partial f_i(x, a)}{\partial a_k}\right]_{a = a^0},
\]
in denen $a_1^0 \ldots a_r^0$ ein Werthsystem von allgemeiner Lage bedeutet, je einmal nach $x_1 \ldots x_n$ differentiirbar. Für den Leser bietet die \gesperrt{Schur}sche Abhandlung eine werthvolle Ergänzung unsrer etwas knapp gehaltenen Auseinandersetzungen in \mbox{\hyperlink{lie-tg-III-de-Kap-19}{Kapitel~19}}.

Wir wollen jetzt das oben gegebene Versprechen einlösen, wir wollen nämlich die \gesperrt{Schur}schen Sätze, die wir bisher ohne Beweis mitgetheilt haben, kurz begründen und sie dadurch in Zusammenhang mit unsern sonstigen Entwicklungen bringen. Wir folgen da zum Theil dem Wege, den \gesperrt{Engel} angegeben hat\EDNote{fn164}{792}{**)}{Leipz. Ber. 1891, S.~308 ff. u. 585 ff.}.

Sind: $X_1 f \ldots X_r f$ $r$ unabhängige infinitesimale Transformationen, die in den bekannten Beziehungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-43}{}
\begin{equation}\tag{43}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\Folio{793}{Kapitel 29}{lie-III-later}{\PrintNumber{793}{793}}stehen und setzt man $\Sigma e_k X_k f = X f$, so ist:
\hypertarget{lie-tg-III-de-Kap-29-Eq-44}{}
\begin{equation}\tag{44}
\left\{\begin{gathered}
x_i' = x_i + X x_i + \frac{1}{1 \mathbin{.} 2} X X x_i + \cdots = f_i(x_1 \cdots x_n;\; e_1 \cdots e_r) \\
\range{i = 1 \ldots n}
\end{gathered}\right.
\end{equation}
die kanonische Form der endlichen Gleichungen der von $X_1 f \ldots X_r f$ erzeugten Gruppe, nach dem ersten Fundamentalsatze bestehen daher vermöge \hyperlink{lie-tg-III-de-Kap-29-Eq-44}{(44)} Differentialgleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-45}{}
\begin{equation}\tag{45}
\frac{\partial x_i'}{\partial e_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(e_1 \cdots e_r) \xi_{ji}(x_1' \cdots x_n').
\end{equation}
Löst man diese Gleichungen nach den $\xi_{ji}$ auf, was immer möglich ist:
\[
\xi_{ji}(x_1' \cdots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(e_1 \cdots e_r) \frac{\partial x_i'}{\partial e_k},
\]
so sind:
\[
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \cdots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\]
$r$ unabhängige infinitesimale Transformationen der ersten kanonischen Parametergruppe. Um diese infinitesimalen Transformationen zu finden braucht man daher nur die Functionen $\psi_{jk}$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-45}{(45)} zu bestimmen.

Zu diesem Zwecke setzen wir: $e_k = \lambda_k t$, so dass (44) die Form erhält:
\hypertarget{lie-tg-III-de-Kap-29-Eq-44p}{}
\begin{equation}\tag{44'}
x_i' = f_i(x_1 \ldots x_n;\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n}.
\end{equation}
Dann genügen die $x_i'$ als Functionen der $\lambda$ den Differentialgleichungen:
\[
\frac{\partial x_i'}{\partial \lambda_k} = \sum_{1}^{r}{}^{j} \Psi_{jk}(\lambda_1 \cdots \lambda_r,\; t) \xi_{ji}(x_1' \cdots x_n'),
\]
wo offenbar:
\hypertarget{lie-tg-III-de-Kap-29-Eq-46}{}
\begin{equation}\tag{46}
\Psi_{jk} = t \psi_{jk}(\lambda_1 t, \ldots, \lambda_r t)
\end{equation}
ist, und als Functionen von $t$ genügen sie den Differentialgleichungen:
\[
\frac{\partial x_i'}{\partial t} = \sum_{1}^{r}{}^{j} \lambda_j \xi_{ji}(x').
\]
Verstehen wir daher unter $F$ eine willkürliche Function von $x_1 \ldots x_n$ und setzen wir: $F(x_1' \allowbreak{}\ldots x_n') = F'$, so ist:
\hypertarget{lie-tg-III-de-Kap-29-Eq-47}{}
\begin{equation}\tag{47}
\frac{\partial F'}{\partial \lambda_k} = \sum_{1}^{r}{}^{j} \Psi_{jk} X_j' F' \range{k = 1 \ldots r}
\end{equation}
und:
\hypertarget{lie-tg-III-de-Kap-29-Eq-48}{}
\begin{equation}\tag{48}
\frac{\partial F'}{\partial t} = \sum_{1}^{r}{}^{j} \lambda_j X_j' F'.
\end{equation}
\Folio{794}{Kapitel 29}{lie-III-later}{\PrintNumber{794}{794}}Differentiiren wir jetzt (47) nach $t$ und (48) nach $\lambda_k$ und vergleichen wir die entstehenden Ausdrücke, so ergiebt sich:\EDNote{fn165}{794}{*)}{Dieses Verfahren ist im Grunde nur eine analytische Einkleidung der Betrachtungen, die in \mbox{\hyperlink{lie-tg-III-de-Par-125}{§~125}} in mehr begrifflicher Fassung dargestellt sind; man kann nämlich die dortigen Betrachtungen so umgestalten, dass die Zurückführung des Ausdrucks: $\Sigma \lambda_k X_k f$ auf eine kanonische Form vermieden wird.}
\[
X_k' F' + \sum_{j \mu}^{1 \ldots r} \lambda_j \Psi_{\mu k}(X_\mu' X_j' F' - X_j' X_\mu' F') = \sum_{1}^{r}{}^{j} \frac{\partial \Psi_{jk}}{\partial t} X_j' F',
\]
eine Gleichung, die wegen \hyperlink{lie-tg-III-de-Kap-29-Eq-43}{(43)} und wegen der Unabhängigkeit der infinitesimalen Transformationen: $X_1 f \ldots X_r f$ in die folgenden zerfällt:
\hypertarget{lie-tg-III-de-Kap-29-Eq-49}{}
\begin{equation}\tag{49}
\frac{\partial \Psi_{sk}}{\partial t} = \varepsilon_{sk} + \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{\mu} c_{\mu j s} \Psi_{\mu k} \range{s, k = 1 \ldots r}.
\end{equation}
Durch diese Differentialgleichungen und durch die aus \hyperlink{lie-tg-III-de-Kap-29-Eq-46}{(46)} folgenden Anfangsbedingungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-50}{}
\begin{equation}\tag{50}
[\Psi_{sk}]_{t = 0} = 0 \range{s, k = 1 \ldots r}
\end{equation}
sind die $\Psi_{sk}$ vollständig bestimmt. Man kann daher auch die $\Psi_{sk}$ sofort berechnen und kann sie entweder nach Auflösung einer algebraischen Gleichung durch Exponentialfunctionen ausdrücken --- so findet man die von \gesperrt{Lie} herrührende Darstellung (s. \mbox{\hyperlink{lie-tg-III-de-Par-125}{§~125}}) --- oder man kann sie durch beständig convergente Potenzreihen darstellen und gelangt so zu den von \gesperrt{Schur} aufgestellten Reihen\EDNote{fn166}{794}{**)}{Die Identität zwischen den \gesperrt{Schur}schen Potenzreihen und den von \gesperrt{Lie} angegebenen endlichen Ausdrücken wurde zuerst von \gesperrt{Engel} bemerkt.}.

Benutzt man die auf \mbox{\hyperlink{lie-tg-III-de-S-760}{S.~760}} eingeführten Abkürzungen, so erhält man für $\psi_{sk}$ die folgende beständig convergente Potenzreihe:
\hypertarget{lie-tg-III-de-Kap-29-Eq-51}{}
\begin{equation}\tag{51}
\psi_{sk} = \sum_{0}^{\infty}{}^{\nu} \frac{1}{(\nu + 1)!} E_{sk}^{(\nu)} \range{s, k = 1 \ldots r}
\end{equation}
und da die $\alpha_{kj}$ mit den $\psi_{sk}$ durch die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-52}{}
\begin{equation}\tag{52}
\sum_{1}^{r}{}^{s} \psi_{sk} \alpha_{sj} = \varepsilon_{kj} \range{k, j = 1 \ldots r}
\end{equation}
verbunden sind, so werden die $\alpha_{sj}$ Quotienten beständig convergenter Potenzreihen. Setzt man die Determinante der $\psi_{sk}$ gleich $\Delta$, so bekommt man:
\hypertarget{lie-tg-III-de-Kap-29-Eq-53}{}
\begin{equation}\tag{53}
A_k f = \sum_{1}^{r}{}^{j} \frac{1}{\Delta} \frac{\partial \Delta}{\partial \psi_{kj}} \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}.
\end{equation}
Aus diesen Quotienten beständig convergenter Potenzreihen kann man endlich mit \gesperrt{Schur} für die $A_k f$ Potenzreihen mit beschränktem \Folio{795}{Kapitel 29}{lie-III-later}{\PrintNumber{795}{795}}Convergenzgebiete herleiten. Beachtet man nämlich, dass die Zahlencoefficienten in der Reihe für $\psi_{sk}$ gerade die Coefficienten der Reihenentwicklung von:
\[
\frac{e^x - 1}{x}
\]
sind und dass
\[
\frac{x}{e^x - 1} = 1 - \frac{x}{2} + \frac{B_1}{2!} x^2 - \frac{B_3}{4!} x^4 + \frac{B_5}{6!} x^6 - \cdots
\]
ist, wo $B_1, B_3, B_5 \ldots$ die \gesperrt{Bernouilli}schen Zahlen sind, und berücksichtigt man endlich die von \gesperrt{Schur} angegebenen Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-6}{(6)} auf \mbox{\hyperlink{lie-tg-III-de-S-760}{S.~760}}, die für die $E_{sk}^{(\nu)}$ gelten, so erhält man für $\alpha_{kf}$ die Reihenentwicklung:
\hypertarget{lie-tg-III-de-Kap-29-Eq-54}{}
\begin{equation}\tag{54}
\alpha_{kj} = \sum_{0}^{\infty}{}^{\nu} \lambda_\nu E_{jk}^{(\nu)} \range{k, j = 1 \ldots r},
\end{equation}
in der die $\lambda_\nu$ durch die Gleichungen:
\[
\lambda_0 = 1,\quad \lambda_1 = -\frac{1}{2},\quad \lambda_{2\nu} = (-1)^{\nu+1} \frac{B_{2\nu-1}}{(2\nu)!},\quad \lambda_{2\nu+1} = 0
\]
definirt sind.

Bisher setzten wir voraus, dass $r$ unabhängige infinitesimale Transformationen: $X_1 f \ldots X_r f$ vorlagen, die in den Beziehungen (43) standen. Jetzt wollen wir die allgemeinere Voraussetzung machen, dass blos $r^3$ Constanten $c_{iks}$ gegeben sind, die den bekannten Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-55}{}
\begin{equation}\tag{55}
\left\{\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0
\end{gathered}\right.
\end{equation}
genügen, und werden zeigen, dass unter dieser Voraussetzung die $r$ infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-29-Eq-53}{(53)}, die offenbar von einander unabhängig sind, in den Beziehungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-56}{}
\begin{equation}\tag{56}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r}
\end{equation}
stehen und also eine $r$-gliedrige einfach transitive Gruppe von der Zusammensetzung $c_{iks}$ erzeugen.

Wir denken uns zunächst die $\Psi_{sk}$ aus den Differentialgleichungen (49) und den Anfangsbedingungen (50) bestimmt. Diese Functionen genügen dann auch noch gewissen andern Differentialgleichungen, nämlich den Integrabilitätsbedingungen, die sich aus \hyperlink{lie-tg-III-de-Kap-29-Eq-47}{(47)} unter \Folio{796}{Kapitel 29}{lie-III-later}{\PrintNumber{796}{796}}Berücksichtigung von \hyperlink{lie-tg-III-de-Kap-29-Eq-43}{(43)} ergeben. In der That, diese Integrabilitätsbedingungen lauten\EDNote{fn167}{796}{*)}{Es sind dies die zuerst von \gesperrt{Maurer} angegebenen Differentialgleichungen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-581}{S.~581}}).}:
\hypertarget{lie-tg-III-de-Kap-29-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{gathered}
\frac{\partial \Psi_{sk}}{\partial \lambda_\mu} - \frac{\partial \Psi_{s\mu}}{\partial \lambda_k} - \sum_{j\tau}^{1 \ldots r} c_{j\tau s} \Psi_{jk} \Psi_{\tau\mu} = 0 \\
{\scriptstyle (s, k, \mu = 1 \ldots r)}.
\end{gathered}\right.
\end{equation}
Setzt man nun die linken Seiten dieser Gleichungen $= V_{sk\mu}$ und berücksichtigt man, dass die $\Psi_{sk}$ den Differentialgleichungen (49) genügen und dass die $c_{iks}$ in den Beziehungen (55) stehen, so findet man durch eine leichte Rechnung, dass:
\[
\frac{\partial V_{sk\mu}}{\partial t} \equiv \sum_{\tau j}^{1 \ldots r} \lambda_\tau c_{j\tau s} V_{jk\mu} \range{s, k, \mu = 1 \ldots r}
\]
ist. Diese Identitäten aber können als Differentialgleichungen für die $V_{sk\mu}$ aufgefasst werden, und da für $t = 0$ offenbar $V_{sk\mu} = 0$ wird, so zeigen sie, dass $V_{sk\mu}$ identisch verschwindet. \textit{Wenn also die $\Psi_{sk}$ den Differentialgleichungen (49) und den Anfangsbedingungen (50) genügen und wenn die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-55}{(55)} bestehen, so erfüllen die $\Psi_{sk}$ auch die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-57}{(57)} identisch.}

Sind daher die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-55}{(55)} erfüllt, so genügen die durch \hyperlink{lie-tg-III-de-Kap-29-Eq-51}{(51)} definirten Functionen $\psi_{sk}$ den Differentialgleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-57p}{}
\begin{equation}\tag{57'}
\frac{\partial \psi_{sk}}{\partial e_\mu} - \frac{\partial \psi_{s\mu}}{\partial e_k} = \sum_{j\tau}^{1 \ldots r} c_{j\tau s} \psi_{jk} \psi_{\tau\mu}.
\end{equation}
Da nun die Determinante der $\psi_{sk}$ nicht identisch verschwindet, so sind durch die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-52}{(52)} $r^2$ Functionen $\alpha_{kj}$ bestimmt, die ausserdem auch noch den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-58}{}
\begin{equation}\tag{58}
\sum_{1}^{r}{}^{s} \psi_{ks} \alpha_{js} = \varepsilon_{kj} \range{k, j = 1 \ldots r}
\end{equation}
genügen. Differentiirt man die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-52}{(52)} und (58) und verbindet man sie mit (57'), so kann man nach dem Vorgange von \gesperrt{Maurer}\EDNote{fn168}{796}{**)}{Münchn. Ber. 1888, S.~118.} durch eine einfache Rechnung zeigen, dass die $\alpha_{kj}$ den Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-59}{}
\begin{equation}\tag{59}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{j} \left(\alpha_{ij} \frac{\partial \alpha_{k\mu}}{\partial e_j} - \alpha_{kj} \frac{\partial \alpha_{i\mu}}{\partial e_j}\right) = \sum_{1}^{r}{}^{s} c_{iks} \alpha_{s\mu} \\
{\scriptstyle (i, k, \mu = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
\Folio{797}{Kapitel 29}{lie-III-later}{\PrintNumber{797}{797}}genügen, dass also die infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-29-Eq-53}{(53)} wirklich in den Beziehungen (56) stehen.

Damit ist bewiesen, dass die von \gesperrt{Schur} angegebenen Ausdrücke (53) wirklich die infinitesimalen Transformationen einer $r$-gliedrigen einfach transitiven Gruppe von der Zusammensetzung $c_{iks}$ darstellen, und zwar ist dabei nur der Umstand benutzt, dass die $c_{iks}$ den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-55}{(55)} genügen. Wir haben also hierin einen neuen Beweis für die zweite Hälfte des dritten Fundamentalsatzes.

Hierzu noch eine kleine Bemerkung. Aus den Differentialgleichungen (49) folgt:
\[
\frac{\partial}{\partial t} \sum_{1}^{r}{}^{k} \lambda_k \Psi_{sk} = \lambda_s + \sum_{j\mu}^{1 \ldots r} \lambda_j c_{\mu j s} \sum_{1}^{r}{}^{k} \lambda_k \Psi_{\mu k},
\]
woraus sich wegen der Anfangsbedingungen (50) sofort ergiebt: $\Sigma \lambda_k \Psi_{sk} = \lambda_s t$. Demnach ist:
\hypertarget{lie-tg-III-de-Kap-29-Eq-60}{}
\begin{equation}\tag{60}
\sum_{1}^{r}{}^{k} e_k \psi_{sk} = e_s \range{s = 1 \ldots r}
\end{equation}
und wegen \hyperlink{lie-tg-III-de-Kap-29-Eq-52}{(52)} wird zugleich:
\hypertarget{lie-tg-III-de-Kap-29-Eq-61}{}
\begin{equation}\tag{61}
\sum_{1}^{r}{}^{s} e_s \alpha_{sj} = e_j \range{j = 1 \ldots r}.
\end{equation}
Die Relationen \hyperlink{lie-tg-III-de-Kap-29-Eq-61}{(61)} waren es, die \gesperrt{Schur} seinerzeit zur Aufstellung der Potenzreihen (54) führten. \gesperrt{Schur} erkannte nämlich, dass die Functionen $\alpha_{js}$ durch die Differentialgleichungen (59), durch die Relationen \hyperlink{lie-tg-III-de-Kap-29-Eq-61}{(61)} und durch die Anfangsbedingungen: $\alpha_{sj} = \varepsilon_{sj}$ für: $e_1 = \ldots = e_r = 0$ vollständig bestimmt sind.

\medskip
Wir kommen jetzt zur Ableitung des wichtigsten der \gesperrt{Schur}schen Ergebnisse, nämlich zu dem

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{13} \textit{Kennt man in $r$ Veränderlichen $x_1 \ldots x_r$ irgend zwei reciproke einfach transitive Gruppen:}
\[
X_k f = \sum_{1}^{r}{}^{i} \xi_{ki}(x_1 \ldots x_r) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{und:}
\[
Z_k f = \sum_{1}^{r}{}^{i} \zeta_{ki}(x_1 \ldots x_r) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{von der Zusammensetzung $c_{iks}$, so kann man ohne Integration blos durch algebraische Operationen für jeden Typus $r$-gliedriger transitiver Gruppen von der Zusammensetzung $c_{iks}$ einen Repräsentanten finden, das heisst}
\Folio{798}{Kapitel 29}{lie-III-later}{\PrintNumber{798}{798}}\textit{die infinitesimalen Transformationen einer $r$-gliedrigen transitiven Gruppe angeben, die dem betreffenden Typus angehört.}

\gesperrt{Schur} hat diesen Satz sozusagen zufällig gefunden, er erkannte nämlich zuerst, dass er gilt, wenn: $X_1 f \ldots X_r f$ und $Z_1 f \ldots Z_r f$ die beiden kanonischen Parametergruppen sind, die zu der Zusammensetzung $c_{iks}$ gehören, erst später bemerkte er, dass seine Formeln auch dann anwendbar blieben, wenn er zwei beliebige reciproke einfach transitive Gruppen benutzte. \gesperrt{Engel} hat dann gezeigt, dass der Satz unmittelbar aus den Entwicklungen des Kap.~22 von Abschn. I abgeleitet werden kann, indem er zeigte, dass die dort erforderlichen Integrationen erspart werden können, wenn man die Theorie der Hauptlösungen eines vollständigen Systems benutzt; er wurde so unmittelbar zu den von \gesperrt{Schur} auf ganz anderm Wege gefundenen Formeln geführt (Leipz. Ber. 1891, S.~585 ff.). Hier wollen wir für den Satz einen andern noch viel einfachern Beweis mittheilen, der von \gesperrt{Lie} herrührt und auf einer Methode beruht, die \gesperrt{Lie} schon 1874 angedeutet und 1884 in den Math. Ann. (Bd. 25, S. 81 f.) angegeben hat.

Es sei:
\[
Y_\mu f = \sum_{1}^{r}{}^{k} \lambda_{\mu k} Z_k f \range{\mu = 1 \ldots r - m}
\]
irgend eine $(r - m)$-gliedrige Untergruppe der Gruppe: $Z_1 f \ldots Z_r f$ und: $u_1(x) \ldots u_m(x)$ seien $m$ unabhängige Invarianten dieser Untergruppe. Aus dem auf \mbox{\hyperlink{lie-tg-III-de-S-662}{S.~662}} f. Gesagten ergiebt sich dann, dass unser Satz bewiesen ist, wenn es uns gelingt, ohne Integration $r$ infinitesimale Transformationen in $m$ Veränderlichen anzugeben, bei denen die $\infty^m$ Punkte des $R_m$ genau so unter einander vertauscht werden, wie die unbekannten $\infty^m$ $(r - m)$-fach ausgedehnten Mannigfaltigkeiten:
\hypertarget{lie-tg-III-de-Kap-29-Eq-62}{}
\begin{equation}\tag{62}
u_1(x_1 \ldots x_r) = \mathrm{const.}, \ldots, \quad u_m(x_1 \ldots x_r) = \mathrm{const.}
\end{equation}
des $R_r$ bei den infinitesimalen Transformationen: $X_1 f \ldots X_r f$ unter einander vertauscht werden. Um $r$ solche infinitesimale Transformationen zu finden, verfahren wir folgendermassen:

Das $(r - m)$-gliedrige vollständige System:
\hypertarget{lie-tg-III-de-Kap-29-Eq-63}{}
\begin{equation}\tag{63}
Y_1 f = 0, \ldots, \quad Y_{r-m} f = 0
\end{equation}
mit den $m$ unabhängigen Lösungen: $u_1 \ldots u_m$ gestattet die $r$ infinitesimalen Transformationen: $X_1 f \ldots X_r f$, es gestattet daher (vgl. Abschn. I, S. 140, Theor. 20) auch jede infinitesimale Transformation von der Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-64}{}
\begin{equation}\tag{64}
X_k f + \sum_{1}^{r-m}{}^{\mu} \chi_{k\mu}(x_1 \ldots x_r) Y_\mu f \range{k = 1 \ldots r},
\end{equation}
\Folio{799}{Kapitel 29}{lie-III-later}{\PrintNumber{799}{799}}welche Functionen der $x$ auch die $\chi_{k\mu}$ sein mögen. Da überdies jede infinitesimale Transformation von der Form: $\Sigma \chi_\mu(x) Y_\mu f$ alle $\infty^m$ Mannigfaltigkeiten (62) in Ruhe lässt, so ist klar, dass die $r$ infinitesimalen Transformationen \hyperlink{lie-tg-III-de-Kap-29-Eq-64}{(64)} diese Mannigfaltigkeiten gerade so transformiren wie: $X_1 f \ldots X_r f$. Wir können nun die $\chi_{k\mu}$ immer so bestimmen, dass aus \hyperlink{lie-tg-III-de-Kap-29-Eq-64}{(64)} $r - m$ der Differentialquotienten von $f$ verschwinden. Denn nehmen wir an, dass die $r - m$ von einander unabhängigen Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-63}{(63)} gerade nach den Differentialquotienten von $f$ nach $x_{m+1} \ldots x_r$ auflösbar sind, so können wir $(r - m)^2$ Functionen $\varrho_{\mu\nu}$ so bestimmen, dass
\hypertarget{lie-tg-III-de-Kap-29-Eq-65}{}
\begin{equation}\tag{65}
\sum_{1}^{r-m}{}^{\nu} \varrho_{\mu\nu}(x) Y_\nu f \equiv \frac{\partial f}{\partial x_{m+\mu}} + \sum_{1}^{m}{}^{\tau} \eta_{\mu\tau}(x_1 \ldots x_r) \frac{\partial f}{\partial x_\tau} \range{\mu = 1 \ldots r - m}
\end{equation}
wird, dann aber enthalten die $r$ infinitesimalen Transformationen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-66}{}
\begin{equation}\tag{66}
\left\{\begin{gathered}
\begin{aligned}
\mathfrak{X}_k f &= X_k f - \sum_{\mu\nu}^{1 \ldots r - m} \xi_{k, m+\mu} \varrho_{\mu\nu} Y_\nu f \\
                 &= \sum_{1}^{m}{}^{\tau} \left\{\xi_{k\tau} - \sum_{1}^{r-m}{}^{\mu} \xi_{k, m+\mu} \eta_{\mu\tau}\right\} \frac{\partial f}{\partial x_\tau}
\end{aligned} \\
{\scriptstyle (k = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
nur noch die Differentialquotienten von $f$ nach $x_1 \ldots x_m$.

Die $r$ infinitesimalen Transformationen: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ vertauschen die $\infty^m$ Mannigfaltigkeiten (62) genau so wie $X_1 f \ldots X_r f$, ausserdem erzeugen sie aber auch noch eine Gruppe. In der That, es ist:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f,
\]
also ergiebt sich, da alle $(X_i Y_\mu)$ identisch verschwinden, dass Relationen von der Form:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \mathfrak{X}_s f + \sum_{1}^{r-m}{}^{\mu} \chi_{ik\mu}(x) Y_\mu f
\]
bestehen. Nun aber sind hier die linken Seiten frei von den Differentialquotienten von $f$ nach $x_{m+1} \ldots x_r$, die rechten müssen es also auch sein, folglich müssen alle $\chi_{ik\mu}$ identisch verschwinden. Demnach bekommen wir die Relationen:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \mathfrak{X}_s f,
\]
die zeigen, dass $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ eine Gruppe erzeugen.

\Folio{800}{Kapitel 29}{lie-III-later}{\PrintNumber{800}{800}}
Die Gruppe: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ transformirt die $\infty^m$ Mannigfaltigkeiten (62) genau so wie die Gruppe: $X_1 f \ldots X_r f$, andrerseits transformirt sie die Veränderlichen $x_{m+1} \ldots x_r$ gar nicht. Ertheilen wir daher in: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ den Veränderlichen $x_{m+1} \ldots x_r$ irgend welche Zahlenwerthe von allgemeiner Lage, so erhalten wir in den $m$ Veränderlichen $x_1 \ldots x_m$ eine Gruppe, die die $\infty^m$ Punkte des $R_m$ geradeso transformirt, wie die $\infty^m$ Mannigfaltigkeiten (62) bei der Gruppe: $X_1 f \ldots X_r f$ transformirt werden. Da wir diese Gruppe ohne Integration gefunden haben, ist somit unser Satz bewiesen.

Wendet man diesen Satz auf den besonderen Fall an, dass die beiden Gruppen $X_k f$ und $Z_k f$ die beiden kanonischen Parametergruppen sind, die zu der Zusammensetzung $c_{iks}$ gehören, und erinnert man sich der auf \mbox{\hyperlink{lie-tg-III-de-S-794}{S.~794}} u. 658 abgeleiteten Darstellung für diese beiden Parametergruppen, so erhält man sogleich noch den zuerst von \gesperrt{Schur} aufgestellten und bewiesenen:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{14} \textit{Jede $r$-gliedrige transitive Gruppe kann durch geeignete Wahl der Veränderlichen auf eine solche Form gebracht werden, dass ihre infinitesimalen Transformationen Quotienten beständig convergenter Potenzreihen werden.}

Für jede einfach transitive Gruppe giebt es eine ausgezeichnete Form dieser Art, nämlich die zu ihr gehörige kanonische Parametergruppe, die bis auf lineare homogene Transformationen der Veränderlichen eindeutig bestimmt ist (s. \mbox{\hyperlink{lie-tg-III-de-S-657}{S.~657}}). Für die $r$-gliedrigen transitiven Gruppen in weniger als $r$ Veränderlichen erhält man dagegen im Allgemeinen mehrere verschiedene Formen. Eine andre Darstellung dieser Gruppen folgt aus Theor. 52, \mbox{\hyperlink{lie-tg-III-de-S-657}{S.~657}}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{145}
\begin{center}\gesperrt{Maurer.}\end{center}

In drei Arbeiten\EDNote{fn169}{800}{*)}{Münch. Ber. 1888, S.~103---150; Crelle Bd. 107, S. 89---116 (1890); Math. Ann. Bd. 39, S. 409---440 (1891).} hat \gesperrt{Maurer} gruppentheoretische Fragen behandelt. Leider wird das Verständniss dieser Arbeiten dadurch recht erschwert, dass \gesperrt{Maurer} ganz neue Bezeichnungen einführt; alles wäre wesentlich kürzer und leichter verständlich geworden, wenn sich \gesperrt{Maurer} der in diesem Werke eingeführten und sehr wohl durchdachten Bezeichnungsweise angeschlossen hätte. So aber muss man sich erst mühsam neue Bezeichnungen aneignen und ist genöthigt, lange vorbereitende Entwicklungen zu studiren, in denen nichts wesentlich Neues enthalten ist, bevor man das wirklich Neue überhaupt nur \Folio{801}{Kapitel 29}{lie-III-later}{\PrintNumber{801}{801}}verstehen kann. Diese Ausstellung richtet sich übrigens nur gegen \gesperrt{Maurers} letzte zwei Arbeiten; die erste ist vor dem Erscheinen des ersten Abschnitts der Transformationsgruppen geschrieben, überdies war \gesperrt{Maurer} damals mit den \gesperrt{Lie}schen Arbeiten noch nicht genauer bekannt.

Die erste der drei \gesperrt{Maurer}schen Arbeiten enthält an neuen gruppentheoretischen Ergebnissen allgemeinerer Natur folgende: Erstens die Aufstellung der auf \mbox{\hyperlink{lie-tg-III-de-S-581}{S.~581}} erwähnten Differentialgleichungen für die $\psi_{kj}$, zweitens den auf \mbox{\hyperlink{lie-tg-III-de-S-796}{S.~796}} erwähnten Uebergang von diesen Differentialgleichungen zu den dortigen Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-59}{(59)} für die infinitesimalen Transformationen der Parametergruppe und drittens eine bemerkenswerthe, wenn auch sehr nahe liegende Umformung der grundlegenden Differentialgleichungen:
\[
\frac{\partial a_i'}{\partial b_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(b) \alpha_{ji}(a') \range{i, k = 1 \ldots r}
\]
der Parametergruppe (s. Abschn. I, S. 404 f.). Wegen der Identitäten:
\[
\sum_{1}^{r}{}^{i} \alpha_{ji}(a) \psi_{si}(a) \equiv \varepsilon_{js}
\]
lassen sich nämlich diese Differentialgleichungen durch das System der Pfaffschen Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-67}{}
\begin{equation}\tag{67}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{i} \psi_{si}(a_1' \ldots a_r') \, da_i' = \sum_{1}^{r}{}^{i} \psi_{si}(b_1 \ldots b_r) \, db_i \\
{\scriptstyle (s = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
ersetzen.

Der Hauptzweck der ganzen Arbeit ist aber die Aufstellung der Bedingungen, unter denen alle Invarianten einer $r$-gliedrigen linearen homogenen Gruppe in $n$ Veränderlichen als Functionen von rationalen Invarianten darstellbar sind. \gesperrt{Maurer} stützt sich dabei auf einen Satz, den er in seiner Dissertation\EDNote{fn170}{801}{*)}{Ueber lineare Substitutionen, Strassburg 1887.} bewiesen hat und der so ausgesprochen werden kann:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{15} \textit{Soll sich der Parameter der eingliedrigen linearen homogenen Gruppe, die von der infinitesimalen linearen homogenen Transformation:}
\[
Xf = \sum_{i\nu}^{1 \ldots n} a_{i\nu} x_\nu \frac{\partial f}{\partial x_i}
\]
\textit{erzeugt wird, so wählen lassen, dass die Coefficienten in den endlichen Gleichungen der Gruppe rationale Functionen dieses Parameters werden,}
\Folio{802}{Kapitel 29}{lie-III-later}{\PrintNumber{802}{802}}\textit{so ist nothwendig und hinreichend, dass entweder alle Wurzeln der Gleichung $n$-ten Grades:}
\hypertarget{lie-tg-III-de-Kap-29-Eq-68}{}
\begin{equation}\tag{68}
\Delta = |a_{i\nu} - \varepsilon_{i\nu}\omega| = 0
\end{equation}
\textit{verschwinden oder dass für jede $m$-fache Wurzel dieser Gleichung stets auch alle $(n - m + 1)$-reihigen Unterdeterminanten der Determinante $\Delta$ gleich Null werden und dass überdies die Quotienten der Wurzeln der Gleichung: $\Delta = 0$ rationale Zahlen sind.}

Auf diesen Satz gestützt beweist \gesperrt{Maurer} den nachstehenden:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{16} \textit{Gestattet eine rationale homogene Function $F(x_1 \ldots x_n)$ der Veränderlichen $x_1 \ldots x_n$ gerade $r$ und nicht mehr unabhängige infinitesimale lineare homogene Transformationen:}
\[
X_k f = \sum_{i\nu}^{1 \ldots n} a_{ki\nu} x_\nu \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r},
\]
\textit{so lassen sich aus diesen $r$ infinitesimalen Transformationen immer $r$ solche von einander unabhängige linear ableiten, die sämmtlich eingliedrige Gruppen von der im vorigen Satze besprochenen Beschaffenheit erzeugen.}

Unter den Voraussetzungen dieses Satzes erzeugen natürlich $X_1 f \ldots X_r f$ eine $r$-gliedrige lineare homogene Gruppe. Diese Gruppe enthält $r$ eingliedrige Gruppen, deren infinitesimale Transformationen von einander unabhängig sind und deren Parameter so gewählt werden können, dass die Coefficienten ihrer endlichen Gleichungen rationale Functionen je eines Parameters werden. Hieraus folgt\EDNote{fn171}{802}{*)}{\gesperrt{Maurer} beweist direct, dass die allgemeinste Transformation der $r$-gliedrigen linearen homogenen Gruppe erhalten wird, wenn man diese $r$ eingliedrigen Untergruppen nach einander ausführt. Viel kürzer lässt sich das aber und zwar für beliebige Gruppen beweisen, wenn man sich auf Abschn. I, S. 65, Satz~4 stützt und in der dort auf S.~76 angegebenen Weise verfährt.}, dass die endlichen Gleichungen der betreffenden $r$-gliedrigen Gruppe in einer solchen Form darstellbar sind, dass ihre Coefficienten rationale Functionen der $r$ Parameter der Gruppe werden. Die $r$-gliedrige Gruppe: $X_1 f \ldots X_r f$ hat demnach offenbar ebensoviele unabhängige rationale Invarianten, als sie überhaupt unabhängige Invarianten besitzt. Dem von \gesperrt{Maurer} herrührenden Satze, der hiermit bewiesen ist, können wir die folgende Fassung geben:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{17} \textit{Soll eine $r$-gliedrige intransitive lineare homogene Gruppe in $n$ Veränderlichen ebenso viele unabhängige rationale Invarianten haben als sie überhaupt unabhängige Invarianten besitzt, so ist nothwendig und hinreichend, dass sie $r$ unabhängige infinitesimale Transformationen enthält, die eingliedrige Gruppen von der in \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-15}{Satz~15}} besprochenen \Folio{803}{Kapitel 29}{lie-III-later}{\PrintNumber{803}{803}}Beschaffenheit erzeugen; die Coefficienten der endlichen Gleichungen der Gruppe lassen sich dann als rationale Functionen von $r$ Parametern darstellen.}

Wir gehen jetzt gleich zu der dritten Arbeit \gesperrt{Maurers} über, weil die mit der eben besprochenen in sehr engem Zusammenhange steht. \gesperrt{Maurer} sucht darin festzustellen, welchen Bedingungen eine gegebene Zusammensetzung $c_{iks}$ genügen muss, damit es $r$-gliedrige Gruppen von der Zusammensetzung $c_{iks}$ giebt, deren endliche Gleichungen sowohl in den Veränderlichen als in den Parametern algebraisch sind; es ist ihm aber nur gelungen, die nothwendigen Bedingungen aufzufinden, sein Beweis, dass die gefundenen nothwendigen Bedingungen auch hinreichend sind, ist unzureichend.

Nach einigen einleitenden Betrachtungen beweist \gesperrt{Maurer} den Satz, dass jede $r$-gliedrige Gruppe $G_r$ dadurch erhalten werden kann, dass man $r$ geeignete ihrer eingliedrigen Untergruppen nach einander ausführt. Dieser Satz ist an und für sich nicht besonders merkwürdig und sein Beweis kann viel kürzer und einfacher geführt werden (vgl. die Anm. auf \mbox{\hyperlink{lie-tg-III-de-S-802}{S.~802}}), sehr sinnreich ist aber das Verfahren, das \gesperrt{Maurer} bei dem Beweise dieses Satzes benutzt, um die infinitesimalen Transformationen der zweiten Parametergruppe der Gruppe $G_r$ zu berechnen. Wir wollen sein Verfahren kurz auseinandersetzen, natürlich mit unsern gewohnten Bezeichnungen.

Es sei: $X_1 f \ldots X_r f$ im $R_n$ eine $r$-gliedrige Gruppe von der Zusammensetzung $c_{iks}$ und:
\hypertarget{lie-tg-III-de-Kap-29-Eq-69}{}
\begin{equation}\tag{69}
x_i^{(\mu)} = f_i^{(\mu)}(x_1^{(\mu-1)} \ldots x_n^{(\mu-1)}; \, u_\mu) \range{i = 1 \ldots n}
\end{equation}
seien die kanonischen endlichen Gleichungen der von $X_\mu f$ erzeugten eingliedrigen Gruppe, ferner seien:
\hypertarget{lie-tg-III-de-Kap-29-Eq-70}{}
\begin{equation}\tag{70}
e_k^{(\mu)} = \sum_{1}^{r}{}^{j} \varrho_{kj}^{(\mu)}(u_\mu) e_j^{(\mu-1)} \range{k = 1 \ldots r}
\end{equation}
die kanonischen endlichen Gleichungen der eingliedrigen Untergruppe: $E_\mu f$ der adjungirten Gruppe. Dann bestehen vermöge \hyperlink{lie-tg-III-de-Kap-29-Eq-69}{(69)} Relationen von der Form:
\[
X_j^{(\mu-1)} f = \sum_{1}^{r}{}^{k} \varrho_{kj}^{(\mu)}(u_\mu) X_k^{(\mu)} f \range{j = 1 \ldots r},
\]
wo wie gewöhnlich:
\[
X_j^{(\mu)} f = \sum_{1}^{n}{}^{i} \xi_{ji}(x_1^{(\mu)} \ldots x_n^{(\mu)}) \frac{\partial f}{\partial x_i^{(\mu)}}
\]
gesetzt ist.

Wir lösen die letzten Gleichungen nach den $X_k^{(\mu)} f$ auf:
\Folio{804}{Kapitel 29}{lie-III-later}{\PrintNumber{804}{804}}
\hypertarget{lie-tg-III-de-Kap-29-Eq-71}{}
\begin{equation}\tag{71}
X_k^{(\mu)} f = \sum_{1}^{r}{}^{j} \varrho_{jk}^{(\mu)}(- u_\mu) X_j^{(\mu-1)} f \range{k = 1 \ldots r},
\end{equation}
setzen $\mu$ der Reihe nach gleich $1, 2 \ldots \mu$ und schaffen $X_j^{(1)} f \allowbreak{}\ldots X_j^{(\mu-1)} f$ weg; dadurch bekommen wir Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-72}{}
\begin{equation}\tag{72}
X_k^{(\mu)} f = \sum_{1}^{r}{}^{j} \Theta_{jk}^{(\mu)}(u_1 \ldots u_\mu) X_j f \range{k = 1 \ldots r}
\end{equation}
wo für $x_i^{(0)}$ kurz $x_i$ geschrieben ist und wo sich die $\Theta$ in sehr einfacher Weise aus den $\varrho_{jk}$ zusammensetzen\EDNote{fn172}{804}{*)}{Man sieht das am Besten ein, wenn man die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-71}{(71)} für $\mu = 1, 2 \ldots$ geradezu als lineare homogene Substitutionen auffasst, die nach einander ausgeführt werden.}.

Die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-72}{(72)} sind eine Folge der Gleichungen, die man aus \hyperlink{lie-tg-III-de-Kap-29-Eq-69}{(69)} erhält, wenn man $\mu$ der Reihe nach $= 1, 2 \ldots \mu$ setzt und dann die $x_i^{(1)} \allowbreak{}\ldots x_i^{(\mu-1)}$ wegschafft. Für $\mu = r$ erhält man aber auf diese Weise aus \hyperlink{lie-tg-III-de-Kap-29-Eq-69}{(69)} gerade die allgemeine Transformation:
\hypertarget{lie-tg-III-de-Kap-29-Eq-73}{}
\begin{equation}\tag{73}
x_i^{(r)} = f_i(x_1 \ldots x_n; \, u_1 \ldots u_r) \range{i = 1 \ldots n}
\end{equation}
der $r$-gliedrigen Gruppe: $X_1 f \ldots X_r f$, also sind die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-72}{(72)} für $\mu = r$ eine Folge der Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-73}{(73)}. Nun aber ist, wie die Entstehung der Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-73}{(73)} zeigt:
\[
\frac{\partial x_i^{(r)}}{\partial u_\mu} = \sum_{1}^{n}{}^{\tau} \frac{\partial x_i^{(r)}}{\partial x_\tau^{(\mu)}} \frac{\partial x_\tau^{(\mu)}}{\partial u_\mu},
\]
also, da (69) die kanonische Form der eingliedrigen Gruppe $X_\mu f$ ist:
\hypertarget{lie-tg-III-de-Kap-29-Eq-74}{}
\begin{equation}\tag{74}
\frac{\partial x_i^{(r)}}{\partial u_\mu} = \sum_{1}^{n}{}^{\tau} \frac{\partial x_i^{(r)}}{\partial x_\tau^{(\mu)}} \xi_{\mu\tau}(x^{(\mu)}),
\end{equation}
andrerseits lassen sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-72}{(72)} in die folgenden zerlegen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-72p}{}
\begin{equation}\tag{72'}
\xi_{k\tau}(x^{(\mu)}) = \sum_{1}^{r}{}^{j} \sum_{1}^{n}{}^{\nu} \Theta_{jk}^{(\mu)}(u_1 \ldots u_\mu) \frac{\partial x_\tau^{(\mu)}}{\partial x_\nu} \xi_{j\nu}(x),
\end{equation}
also ergiebt sich aus \hyperlink{lie-tg-III-de-Kap-29-Eq-74}{(74)}:
\hypertarget{lie-tg-III-de-Kap-29-Eq-75}{}
\begin{equation}\tag{75}
\left\{\begin{gathered}
\frac{\partial x_i^{(r)}}{\partial u_\mu} = \sum_{1}^{r}{}^{j} \sum_{1}^{n}{}^{\nu} \Theta_{j\mu}^{(\mu)}(u_1 \ldots u_\mu) \frac{\partial x_i^{(r)}}{\partial x_\nu} \xi_{j\nu}(x) \\
{\scriptstyle (i = 1 \ldots n; \; \mu = 1 \ldots r)},
\end{gathered}\right.
\end{equation}
das heisst die $x_i^{(r)}$ in den Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-73}{(73)} genügen als Functionen der $x$ und der $u$ betrachtet den Differentialgleichungen (75).

Es ist leicht, die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-75}{(75)} auf eine uns bekannte Form zu bringen; sie zeigen nämlich, dass in \hyperlink{lie-tg-III-de-Kap-29-Eq-73}{(73)} die $x$ als Functionen der $u$ betrachtet den Differentialgleichungen:
\Folio{805}{Kapitel 29}{lie-III-later}{\PrintNumber{805}{805}}\[
\frac{\partial x_\nu}{\partial u_\mu} = - \sum_{1}^{r}{}^{j} \Theta_{j\mu}^{(\mu)}(u_1 \ldots u_\mu) \xi_{j\nu}(x)
\]
genügen, und das sind, wenn man $\Theta_{j\mu}^{(\mu)} = - \vartheta_{j\mu}$ setzt, genau die Differentialgleichungen des Theor. 4 auf S.~43 von Abschn. I. Das eben auseinandergesetzte Verfahren liefert daher in sehr einfacher Weise die Functionen $\vartheta_{jk}$, die zu der Form (73) der endlichen Gleichungen der Gruppe: $X_1 f \ldots X_r f$ gehören, und zwar ausgedrückt durch die Coefficienten in den eingliedrigen Untergruppen (70) der adjungirten Gruppe: $E_1 f \ldots E_r f$. Schliesslich ist noch zu bemerken, dass man aus den $\vartheta_{j\mu}$ sofort die infinitesimalen Transformationen:
\[
B_k f = \sum_{1}^{r}{}^{j} \beta_{kj}(u_1 \ldots u_r) \frac{\partial f}{\partial u_j} \range{k = 1 \ldots r}
\]
der zweiten Parametergruppe der Gruppe (73) berechnen kann, es ist nämlich:
\[
\sum_{1}^{r}{}^{j} \vartheta_{kj} \beta_{sj} = \varepsilon_{ks} \range{k = 1 \ldots r},
\]
woraus man die $\beta_{js}$ durch Auflösung erhält. Den Beweis hierfür überlassen wir dem Leser, er ergiebt sich ohne Schwierigkeit aus den Entwicklungen der §\mbox{\hyperlink{lie-tg-III-de-Par-108}{§~108}} und 122.

Diese von \gesperrt{Maurer} herrührende Darstellung für die infinitesimalen Transformationen der zweiten Parametergruppe\EDNote{fn173}{805}{*)}{\gesperrt{Maurer} sagt, dass \gesperrt{Lie} diese Gruppe die Parametergruppe der Gruppe (73) nenne, das beruht jedoch auf einer Verwechselung; die bei \gesperrt{Maurer} auftretende Gruppe ist nämlich nicht die in Abschn. I als Parametergruppe bezeichnete Gruppe, sondern sie ist die jetzt so genannte \textit{zweite} Parametergruppe.} einer $r$-gliedrigen Gruppe, die durch Nacheinanderausführung von $r$ ihrer eingliedrigen Untergruppen gebildet ist, hat nicht geringes Interesse; sie ist ein Seitenstück zu der in \mbox{\hyperlink{lie-tg-III-de-Par-124}{§~124}} und 125 gegebenen Darstellung der infinitesimalen Transformationen der beiden kanonischen Parametergruppen. Uebrigens ist klar, dass man in ähnlicher Weise auch die infinitesimalen Transformationen der ersten Parametergruppe der Gruppe (73) bilden kann.

\medskip
Nun zu \gesperrt{Maurers} Untersuchungen über algebraische Gruppen.

Die $r$-gliedrige Gruppe: $x_i' = f_i(x, a)$ sei algebraisch, die $f_i$ seien also algebraische Functionen sowohl von den $x$ als von den $a$. Dann sind offenbar auch die infinitesimalen Transformationen der Gruppe algebraisch, bilden wir daher nach Anleitung von Abschn. I, S. 270 f. die endlichen Gleichungen:
\Folio{806}{Kapitel 29}{lie-III-later}{\PrintNumber{806}{806}}
\hypertarget{lie-tg-III-de-Kap-29-Eq-76}{}
\begin{equation}\tag{76}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}(a_1 \ldots a_r) e_j \range{k = 1 \ldots r}
\end{equation}
der zu unsrer Gruppe gehörigen Adjungirten, so werden auch die $\varrho_{kj}(a)$ algebraische Functionen ihrer Argumente. Demnach kann es algebraische Gruppen von einer gegebenen Zusammensetzung $c_{iks}$ nur dann geben, wenn die endlichen Gleichungen der zu der Zusammensetzung $c_{iks}$ gehörigen (vgl. \mbox{\hyperlink{lie-tg-III-de-S-671}{S.~671}}) adjungirten Gruppe:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s}
\]
eine solche Form (76) erhalten können, dass die $\varrho_{kj}$ algebraische Functionen ihrer Argumente werden.

\gesperrt{Maurer} giebt dieser nothwendigen Bedingung noch eine andre Form. Da nämlich die adjungirte Gruppe: $E_1 f \ldots E_r f$ immer intransitiv ist (s. \mbox{\hyperlink{lie-tg-III-de-S-673}{S.~673}}), so gelingt es ihm auf Grund seines \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-17}{Satzes~17}} \mbox{\hyperlink{lie-tg-III-de-S-802}{S.~802}} leicht nachzuweisen, dass die endlichen Gleichungen der adjungirten Gruppe nur dann die erforderliche Form erhalten können, wenn ihre Gliederzahl genau so gross ist, wie die Zahl der in ihr enthaltenen unabhängigen infinitesimalen Transformationen, die den Bedingungen des \mbox{\hyperlink{lie-tg-III-de-Kap-29-Satz-15}{Satzes~15}}, \mbox{\hyperlink{lie-tg-III-de-S-801}{S.~801}} genügen. Die adjungirte Gruppe lässt sich demnach in diesem Falle sogar auf eine solche Form bringen, dass die $\varrho_{kj}$ rationale Functionen ihrer Argumente werden.

Ist nun aber diese nothwendige Bedingung auch hinreichend, giebt es wirklich immer, wenn die adjungirte Gruppe: $E_1 f \ldots E_r f$ die angegebene Beschaffenheit besitzt, $r$-gliedrige algebraische Gruppen von der Zusammensetzung $c_{iks}$? \gesperrt{Maurer} bejaht diese Frage, aber sein Beweis dafür ist nicht stichhaltig.

Er benutzt nämlich\EDNote{fn174}{806}{*)}{Auf diesen Umstand hat \gesperrt{Schur} seinerzeit brieflich aufmerksam gemacht.}, so können wir es ausdrücken, bei seinem Beweise den Satz, dass jede $r$-gliedrige Gruppe, die gerade $m$ unabhängige ausgezeichnete infinitesimale Transformationen enthält, eine solche Form: $X_1 f \ldots X_r f$ erhalten könne, dass $X_1 f \ldots X_m f$ ausgezeichnete infinitesimale Transformationen seien, während $X_{m+1} f \allowbreak{}\ldots X_r f$ eine $(r - m)$-gliedrige Untergruppe erzeugen. Dieser Satz ist aber unrichtig, wie schon die dreigliedrige Gruppe auf S.~295 von Abschn. I zeigt.

In der That enthalten auch die Ueberlegungen, die \gesperrt{Maurer} zu diesem Satze führen, einen Fehler. Auf S.~433 seiner Arbeit sagt er nämlich ohne Weiteres, dass $\overline{P}_{\lambda}{}^{\mu}$ immer dann $= \varepsilon_{\lambda\mu}$ sei, wenn
\Folio{807}{Kapitel 29}{lie-III-later}{\PrintNumber{807}{807}}eine der beiden Zahlen $\lambda$ und $\mu \leqq m - m_1$ sei, während er nur bewiesen hat, dass es für $\mu \leqq m - m_1$ immer $= \varepsilon_{\lambda\mu}$ ist. Die eben erwähnte dreigliedrige Gruppe zeigt auch wirklich sofort, dass $\overline{P}_{\lambda}{}^{\mu}$ für $\lambda \leqq m - m_1$ nicht $= \varepsilon_{\lambda\mu}$ zu sein braucht. Die Schlüsse, die \gesperrt{Maurer} auf S.~438 seiner Arbeit zieht, werden infolgedessen hinfällig.

\medskip
Die im Crelleschen Journal erschienene Arbeit \gesperrt{Maurers} können wir hier nicht besprechen, da uns das zu weit führen würde. Man wird aber auch schon daraus, dass wir auf die beiden andern Arbeiten so ausführlich eingegangen sind, erkennen, dass wir seine Arbeiten schätzen.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{146}
\begin{center}\gesperrt{Verschiedene.}\end{center}

Hier sind zunächst einige Dissertationen zu besprechen, die in Leipzig entstanden sind und Schüler \gesperrt{Lies} zu Verfassern haben. Sie behandeln Aufgaben, die \gesperrt{Lie} gestellt hatte und durch deren Lösung verschiedene wichtige Fragen beantwortet werden sollten.

Um festzustellen, was für $r$-gliedrige einfache Gruppen es giebt, die Untergruppen mit $r - 4$ aber keine mit mehr Parametern enthalten, war es nöthig (vgl. \mbox{\hyperlink{lie-tg-III-de-S-684}{S.~684}} f.) alle endlichen continuirlichen \textit{primitiven} Gruppen des $R_4$ zu bestimmen. Diese Aufgabe wurde \gesperrt{Page} gestellt; ihre Lösung war vorbereitet erstens durch die von \gesperrt{Lie} ausgeführte Bestimmung zweier Klassen von primitiven Gruppen des $R_n$ (s. Abschn. I, Kap. 29 u. III, \mbox{\hyperlink{lie-tg-III-de-Kap-17}{Kap.~17}}) und zweitens durch die Bestimmung aller projectiven Gruppen des $R_3$. Ist nämlich $G_r$ eine primitive Gruppe des $R_4$ und hält man einen Punkt $P$ von allgemeiner Lage fest, so wird der ebene $R_3$ der $\infty^3$ Linienelemente durch $P$ durch eine projective Gruppe transformirt; diese projective Gruppe darf aber jedenfalls kein Linienelement und, wie aus der Theorie des Pfaffschen Problems folgt, auch kein ebenes Bündel von $\infty^2$ Linienelementen in Ruhe lassen, es kommen also von vornherein nur die projectiven Gruppen des $R_3$ in Betracht, die weder einen Punkt noch eine Ebene des $R_3$ in Ruhe lassen (s. \mbox{\hyperlink{lie-tg-III-de-Kap-13}{Kap.~13}}). Demnach konnten für alle noch etwa vorhandenen primitiven Gruppen des $R_4$ sofort die Glieder erster Ordnung in den Reihenentwicklungen der infinitesimalen Transformationen, die einen Punkt von allgemeiner Lage invariant lassen, hingeschrieben werden und es handelte sich nur noch darum, jedesmal die Anfangsglieder der infinitesimalen Transformationen höherer Ordnung zu bestimmen und die Zusammensetzung der Gruppe zu ermitteln, denn dann musste sich entweder herausstellen, dass man es nicht mit
\Folio{808}{Kapitel 29}{lie-III-later}{\PrintNumber{808}{808}}einer primitiven Gruppe zu thun hatte, oder man konnte die Gruppe, wenn sie wirklich primitiv war, auf Grund der in Kap.~28 von Abschn. I entwickelten Sätze auf eine Normalform bringen.

Die hierzu erforderlichen Rechnungen hat \gesperrt{Page}\EDNote{fn175}{808}{*)}{Leipziger Dissertation, Amer. Journal Bd. 10 (1888).} mit Geschick durchgeführt und es stellte sich heraus, dass es im $R_4$ ausser den elf primitiven Gruppen, deren Existenz von vornherein feststand, keine andern endlichen continuirlichen primitiven Gruppen giebt. Da unter diesen elf Gruppen nur eine einfache enthalten war, die als Gruppe von Punkttransformationen in keinem Raume von weniger als vier Dimensionen existirt, so konnte jetzt \gesperrt{Lie} seinen früheren Sätzen über einfache Gruppen (s. \mbox{\hyperlink{lie-tg-III-de-S-685}{S.~685}} f.) diesen hinzufügen (vgl. Leipz. Ber. 1888, S.~18):

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-de}{29}{18} \textit{Enthält eine $r$-gliedrige einfache Gruppe Untergruppen mit $r - 4$ Parametern, aber keine mit mehr als $r - 4$, so ist sie mit der allgemeinen projectiven Gruppe des $R_4$ gleichzusammengesetzt.}

Auch zu den Theoremen auf \mbox{\hyperlink{lie-tg-III-de-S-691}{S.~691}} liess sich ein neues hinzufügen, das wir wohl nicht erst zu formuliren brauchen.

Wie so oft, wenn es sich darum handelt nachzuweisen, dass es etwas nicht giebt, so war es auch hier für \gesperrt{Page} am schwierigsten nachzuweisen, dass es im $R_4$ keine primitiven Gruppen giebt, bei denen mit jedem festgehaltenen Punkte von allgemeiner Lage zugleich ein ebenes Büschel von $\infty^1$ Linienelementen durch den Punkt in Ruhe bleibt. Die weitläufigen Rechnungen, die zur Erledigung dieses Falles nothwendig waren, hat \gesperrt{Page} nur zum Theile veröffentlicht; sie sind auch mittlerweile durch den von \gesperrt{Engel} aufgestellten Satz (s. \mbox{\hyperlink{lie-tg-III-de-S-761}{S.~761}} f.) entbehrlich geworden, denn dieser Satz zeigt unmittelbar, dass eine Gruppe des $R_4$ von der hier betrachteten Beschaffenheit niemals primitiv sein kann. Die Zahl der zu berücksichtigenden Fälle wird dadurch wesentlich verringert, denn unter den projectiven Gruppen des $R_3$, die nach \mbox{\hyperlink{lie-tg-III-de-S-807}{S.~807}} in Frage kommen, sind auch alle die auszuschliessen, die eine Gerade invariant lassen, es bleiben also nur vier Fälle übrig (s. \mbox{\hyperlink{lie-tg-III-de-S-226}{S.~226}}, Theor. 11 u. \mbox{\hyperlink{lie-tg-III-de-S-236}{S.~236}}, \mbox{\hyperlink{lie-tg-III-de-Kap-13-Satz-2}{Satz~2}}), von denen zwei bereits durch \gesperrt{Lie} erledigt waren.

\medskip
In den Math. Ann. Bd. 25, S. 135 hatte \gesperrt{Lie} die Vermuthung aufgestellt, dass es stets, wenn eine einfache $G_r$ eine $G_{r-m}$, aber keine Untergruppe mit mehr als $r - m$ Parametern enthalte, im $R_m$ eine projective mit $G_r$ gleichzusammengesetzte Gruppe gebe. Im Jahre 1886 erklärte er aber (Ges. d. Wiss. zu Kristiania), dass diese Vermuthung
\Folio{809}{Kapitel 29}{lie-III-later}{\PrintNumber{809}{809}}unzutreffend sei, da sie für $n > 5$ bei der projectiven Gruppe einer Mannigfaltigkeit zweiten Grades im $R_n$ unrichtig zu sein scheine. Um diese, namentlich für die Integralrechnung wichtige Frage zu entscheiden, stellte er \gesperrt{Werner} die Aufgabe, die grössten Untergruppen der genannten Gruppe zu bestimmen\EDNote{fn176}{809}{*)}{Für $n \leqq 5$ waren übrigens diese grössten Untergruppen schon längst von \gesperrt{Lie} bestimmt worden.}, und \gesperrt{Werner} hat diese immerhin nicht ganz einfache Aufgabe mit \gesperrt{Lies} Unterstützung vollständig erledigt\EDNote{fn177}{809}{**)}{Leipziger Dissertation 1889, s. Math. Ann. Bd. 35, S. 113---160.}. Seine bald darauf von \gesperrt{Killing} bestätigten Ergebnisse kommen auf Folgendes hinaus:

Die continuirliche projective Gruppe $G_N$ einer nicht ausgearteten Mannigfaltigkeit zweiten Grades im $R_n$ enthält, wenn $n = 4$ oder $> 5$ ist, keine Untergruppen mit mehr als $N - (n - 1)$ Parametern und zwar sind im Allgemeinen alle Untergruppen von $G_N$ mit gerade $N - (n - 1)$ Parametern innerhalb $G_N$ mit einander gleichberechtigt und dadurch gekennzeichnet, dass bei jeder von ihnen ein gewisser Punkt der Mannigfaltigkeit in Ruhe bleibt. Nur in den Fällen $n = 4$ und $n = 7$ giebt es noch einen zweiten Typus von $(N - n + 1)$-gliedrigen Untergruppen der $G_N$; dieser zweite Typus ist dadurch charakterisirt, dass bei jeder ihm angehörigen Untergruppe eine grösste ebene Mannigfaltigkeit auf der Mannigfaltigkeit zweiten Grades in Ruhe bleibt. Ist dagegen $n = 3$ oder $= 5$, so enthält $G_N$ auch noch Untergruppen mit $N - (n - 2)$ Parametern, diese sind alle innerhalb $G_N$ mit einander gleichberechtigt und bei jeder von ihnen behält eine grösste ebene Mannigfaltigkeit auf der Mannigfaltigkeit zweiten Grades ihre Lage.

Die entsprechenden Sätze über die grössten Untergruppen der conformen Gruppe des $R_{n-1}$ (vgl. \mbox{\hyperlink{lie-tg-III-de-S-357}{S.~357}}) übergehen wir.

\medskip
In der Ebene giebt es nur drei Typen von irreducibeln Berührungstransformationsgruppen, im $R_3$ ist aber die Zahl dieser Gruppen beträchtlich grösser. Eine sehr wichtige Klasse von solchen Gruppen hatte \gesperrt{Lie} schon bestimmt (s. Abschn. II, Kap. 25). Um die Erledigung des Problems zu fördern, stellte er \gesperrt{Scheffers} die Aufgabe, im $R_3$ alle irreducibeln Gruppen von Berührungstransformationen zu bestimmen, bei denen eine Schaar von $\infty^1$ partiellen Differentialgleichungen erster Ordnung:
\[
\Phi\left(x, y, z, \frac{\partial z}{\partial x}, \frac{\partial z}{\partial y}\right) = \mathrm{const.}
\]
invariant bleibt. \gesperrt{Scheffers} hat diese Aufgabe nach einer von \gesperrt{Lie}
\Folio{810}{Kapitel 29}{lie-III-later}{\PrintNumber{810}{810}}angegebenen Methode gelöst\EDNote{fn178}{810}{*)}{Leipz. Diss. 1890, s. Acta math. Bd. 14, S. 111---178.}, der ganze Gegenstand liegt aber dem wesentlichen Inhalte dieses Werkes so fern, dass wir auf die werthvolle Arbeit von \gesperrt{Scheffers} hier nicht näher eingehen können.

\medskip
Von Leipziger Dissertationen erwähnen wir ferner die schöne Arbeit von \gesperrt{Żorawski} über Biegungsinvarianten (1891, s. Acta. math. Bd. 16),
die allerdings ganz in das Gebiet der Differentialinvarianten gehört und daher nur kurz berührt werden kann. \gesperrt{Lie} hatte gezeigt, dass die \gesperrt{Gauss-Mindingsche} Theorie der Abwicklung von Flächen als die Invariantentheorie einer unendlichen Gruppe aufgefasst werden kann, und veranlasste nun \gesperrt{Żorawski}, die Zahl der von einander unabhängigen Differentialinvarianten der verschiedenen Ordnungen zu bestimmen. Die hierzu erforderlichen recht grossen Rechnungen hat \gesperrt{Żorawski} mit grossem Geschick durchgeführt. In dem Werke über Differentialinvarianten werden wir bei der Besprechung der bekannten Untersuchungen \gesperrt{Lamés} und namentlich \gesperrt{Beltramis} auch auf die Arbeit von \gesperrt{Żorawski} zurückkommen.

Endlich nennen wir noch die Leipziger Dissertationen von \gesperrt{Umlauf} und \gesperrt{Knothe}. Die erste, die von \gesperrt{Engel} veranlasst worden ist, haben wir schon bei Besprechung der \gesperrt{Killing}schen Arbeiten angeführt. Die zweite ist schon auf \mbox{\hyperlink{lie-tg-III-de-S-258}{S.~258}} Anm. besprochen.

\medskip
Die schöne Thèse von \gesperrt{de Tannenberg}: „Sur les équations aux dérivées partielles du premier ordre à deux variables indépendantes, qui admettent un groupe continu de transformations“ erwähnten wir schon auf \mbox{\hyperlink{lie-tg-III-de-S-128}{S.~128}}; sie erledigt ebenfalls ein Problem, das \gesperrt{Lie} dem Verfasser gestellt hatte.

Ferner hat \gesperrt{Tresse} sehr geschickt die ihm von \gesperrt{Lie} gestellte Aufgabe gelöst, alle Differentialinvarianten der conformen Gruppe des $R_3$ zu berechnen\EDNote{fn179}{810}{**)}{C. R. 1892, Bd. 114, S. 948.}. Dagegen können die übrigen Untersuchungen von \gesperrt{Tresse} hier nicht besprochen werden, weil sie sich auf die unendlichen Gruppen beziehen; sie sind überdies bis jetzt nur in einem sehr knappen Auszuge veröffentlicht.

Von \gesperrt{Cartans} werthvollen Beiträgen zu den \gesperrt{Killing}schen Arbeiten über Zusammensetzung sprachen wir schon; hoffentlich veröffentlicht \gesperrt{Cartan} bald eine vollständige Darstellung seiner Untersuchungen.

\medskip
In dem zweiten Bande seiner Vorlesungen über Geometrie benutzt auch \gesperrt{Lindemann} gruppentheoretische Betrachtungen, seine \Folio{811}{Kapitel 29}{lie-III-later}{\PrintNumber{811}{811}}Ueberlegungen sind aber durchaus nicht einwandfrei. Nachdem er nämlich den Raum als Zahlenmannigfaltigkeit eingeführt hat, definirt er die Bewegungen als eine gewisse Gruppe von projectiven Transformationen. Diese Gruppe bestimmt er näher durch die Forderung, dass die Untergruppe, die eine Gerade in Ruhe lässt, jedesmal die Punkte der Geraden eingliedrig transformire. Hieraus folgt, dass auf jeder festgehaltenen Geraden entweder zwei getrennte oder zwei zusammenfallende Punkte in Ruhe bleiben. \gesperrt{Lindemann} bezeichnet diese Punkte als die unendlich fernen Punkte der betreffenden Geraden, er setzt aber stillschweigend voraus, dass ein Punkt, der in diesem Sinne auf einer Geraden unendlich ferner Punkt ist, auch auf jeder andern durch ihn gehenden Geraden unendlich fern sei.

\medskip
Die Frage, unter welchen Bedingungen die Differentialgleichungen für die geodätischen Linien zweier Flächen in einander überführbar sind, hatte \gesperrt{Tissot} mit wesentlichen Realitätsbeschränkungen, \gesperrt{Lie} aber \textit{ganz} allgemein erledigt (Math. Ann. Bd. 20). \gesperrt{Lie} hatte auch bereits wiederholt auf den Zusammenhang dieses Problems mit der Mechanik hingewiesen. In neuerer Zeit haben \gesperrt{Painlevé}, \gesperrt{Staude} und \gesperrt{Stäckel} Untersuchungen veröffentlicht, die sich hieran anschliessen und die direct darauf ausgehen, die Gruppentheorie auf die Mechanik anzuwenden. Es ist das sicher ein sehr aussichtsreiches Forschungsgebiet, das wir aber natürlich hier nicht betreten können.

\medskip
Endlich sind seit 1885 in zahlreichen englischen Arbeiten specielle Beispiele zu \gesperrt{Lies} allgemeiner Theorie der Differentialinvarianten aufgestellt worden, etwas wirklich Neues ist jedoch in diesen Arbeiten, soweit wir sie kennen, nicht enthalten.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-de}{147}

Eine ganz besonders hervorragende Stellung nimmt die Anwendung der Gruppentheorie ein, die \gesperrt{Picard} auf die Integrationstheorie der linearen Differentialgleichungen gemacht hat und die nachher von \gesperrt{Vessiot} weiter geführt worden ist. Hier können wir aber natürlich auf diese Theorie nicht eingehen, sondern wir müssen uns das für das Werk über Differentialinvarianten und Integrationstheorie vorbehalten. Wie ausserordentlich wichtig jedoch diese Untersuchungen sind, geht schon daraus hervor, \textit{dass durch sie die Integrationstheorie der linearen Differentialgleichungen in jeder Beziehung analog wird der Galoisschen Theorie der algebraischen Gleichungen.}

\Folio{812}{Kapitel 29}{lie-III-later}{\PrintNumber{812}{812}}
Auch auf gewisse Untersuchungen von \gesperrt{Picard}, die mit der Theorie der unendlichen Gruppen zusammenhängen, können wir hier nicht eingehen. Wir bemerken hier nur so viel: \gesperrt{Picard}\EDNote{fn180}{812}{*)}{C. R. Bd. \textbf{112}, S. 1399 ff. (1891) u. Bd. 114, S. 805 ff. Eine besondere Klasse der hier auftretenden unendlichen Gruppen betrachtet \gesperrt{Scheffers} in den auf \mbox{\hyperlink{lie-tg-III-de-S-783}{S.~783}} erwähnten Untersuchungen.}
verallgemeinert die partiellen Differentialgleichungen, die in der Theorie einer Function $u + iv$ der complexen Veränderlichen: $x + iy$ auftreten. Er zeigt, wie man das allgemeinste System von partiellen Differentialgleichungen aufstellen kann, das dieselben charakteristischen Eigenschaften besitzt, und gelangt so im Grunde zur Bestimmung einer ausgedehnten Klasse von unendlichen Gruppen. Besonders überraschend ist, dass hierdurch ähnlich wie bei \gesperrt{Engel} (s. \mbox{\hyperlink{lie-tg-III-de-S-754}{S.~754}}) die Bestimmung dieser unendlichen Gruppen auf die Bestimmung gewisser endlicher continuirlicher Gruppen zurückgeführt wird.

\gesperrt{Picard} ist auch der erste, der allgemeinere Untersuchungen über algebraische Gruppen angestellt hat. In einer Preisschrift\EDNote{fn181}{812}{**)}{Sur la théorie des fonctions algébriques de deux variables, Journal de math. 1889.} bestimmt er zweigliedrige Gruppen von birationalen Transformationen in drei Veränderlichen, bei denen eine algebraische Fläche in sich übergeht. Die Punkte der betreffenden Fläche werden dann durch eine algebraische Gruppe transformirt, deren infinitesimale Transformationen natürlich ebenfalls algebraisch sind.

Ohne auf \gesperrt{Picards} schöne Untersuchungen einzugehen, die selbstverständlich auch verallgemeinert werden können, wollen wir hier noch flüchtig ein allgemeines Problem besprechen, dessen eingehende Behandlung wir als äusserst wünschenswerth bezeichnen müssen. Es ist das folgende:

\textit{Vorgelegt sind die infinitesimalen Transformationen: $X_1 f \ldots X_r f$ einer ganz beliebigen Gruppe in $n$ Veränderlichen, man sucht alle mit dieser Gruppe ähnlichen Gruppen, deren infinitesimale Transformationen:}
\[
Z_k f = \sum_{1}^{n}{}^{i} \xi_{k i}(z_1 \ldots z_n) \frac{\partial f}{\partial z_i} \range{k = 1 \ldots r}
\]
\textit{algebraisch sind.}

Wir begnügen uns mit der Betrachtung zweier Beispiele\EDNote{fn182}{812}{***)}{Die folgenden Betrachtungen rühren von \gesperrt{Lie} her, \gesperrt{Lie} hat aber bisher nur sehr wenig darüber veröffentlicht.}.

\Folio{813}{Kapitel 29}{lie-III-later}{\PrintNumber{813}{813}}
\textit{Erstes Beispiel.} Die Gruppe: $X_1 f \ldots X_r f$ sei die Gruppe aller Transformationen des $R_n$, also:
\[
X_i f = \frac{\partial f}{\partial x_i} \range{i = 1 \ldots n}.
\]
Vermöge einer Transformation: $x_i = \omega_i(z_1 \allowbreak{}\ldots z_n)$ soll nun werden:
\hypertarget{lie-tg-III-de-Kap-29-Eq-77}{}
\begin{equation}\tag{77}
\sum_{1}^{n}{}^{\nu} \xi_{i\nu}(z_1 \ldots z_n) \frac{\partial f}{\partial z_\nu} = \frac{\partial f}{\partial x_i} \range{i = 1 \ldots n},
\end{equation}
wo die $\xi_{i\nu}$ algebraische Functionen ihrer Argumente sind. Hieraus ergiebt sich:
\[
\sum_{1}^{n}{}^{\nu} \xi_{i\nu}(z_1 \ldots z_n) \frac{\partial x_\tau}{\partial z_\nu} = \varepsilon_{i\tau} \range{i, \tau = 1 \ldots n},
\]
also, da die Determinante der $\xi_{i\nu}$ natürlich nicht verschwinden darf:
\hypertarget{lie-tg-III-de-Kap-29-Eq-78}{}
\begin{equation}\tag{78}
\frac{\partial x_\tau}{\partial z_\nu} = \alpha_{\tau\nu}(z_1 \ldots z_n) \range{\tau, \nu = 1 \ldots n},
\end{equation}
wo die $\alpha_{\tau\nu}$ ebenfalls algebraisch sind und den bekannten Integrabilitätsbedingungen genügen müssen. Demnach wird:
\hypertarget{lie-tg-III-de-Kap-29-Eq-79}{}
\begin{equation}\tag{79}
x_\tau = \int \sum_{1}^{n}{}^{\nu} \alpha_{\tau\nu}(z_1 \ldots z_n) dz_\nu \range{\tau = 1 \ldots n}.
\end{equation}
Man erhält also die allgemeinste Lösung der Aufgabe, wenn man $n$ beliebige Integrale\EDNote{fn183}{813}{*)}{Derartige Integrale sind zuerst von \gesperrt{Picard} betrachtet worden.} über algebraische totale Differentialausdrücke auswählt und diese der Reihe nach gleich $x_1 \ldots x_n$ setzt, nur müssen natürlich die betreffenden Integrale in solcher Weise von einander unabhängig sein, dass sich die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-79}{(79)} nach $z_1 \ldots z_n$ auflösen lassen.

\textit{Zweites Beispiel.} Es sei:
\hypertarget{lie-tg-III-de-Kap-29-Eq-80}{}
\begin{equation}\tag{80}
X_k f = x_0^k \frac{\partial f}{\partial x_0} + x_1^k \frac{\partial f}{\partial x_1} + x_2^k \frac{\partial f}{\partial x_2} \range{k = 0, 1, 2},
\end{equation}
es soll werden:
\[
\sum_{0}^{2}{}^{i} x_i^k \frac{\partial f}{\partial x_i} = \sum_{0}^{2}{}^{i} \zeta_{ki}(z_0, z_1, z_2) \frac{\partial f}{\partial z_i} \range{k = 0, 1, 2},
\]
wo die $\zeta_{ki}$ algebraische Functionen sind, deren Determinante natürlich nicht verschwinden darf. Hieraus ergiebt sich, dass $x_0, x_1, x_2$ einer totalen \gesperrt{Riccati}schen Differentialgleichung:
\hypertarget{lie-tg-III-de-Kap-29-Eq-81}{}
\begin{equation}\tag{81}
dx = \sum_{ik}^{0, 1, 2} \alpha_{ik}(z_0, z_1, z_2) x^i dz_k
\end{equation}
\Folio{814}{Kapitel 29}{lie-III-later}{\PrintNumber{814}{814}}genügen, wo die $\alpha_{ik}$ algebraische Functionen sind, deren Determinante nicht verschwindet.

Hat man nun umgekehrt eine beliebige \textit{unbeschränkt integrable} totale \gesperrt{Riccati}sche Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-81}{(81)} von der eben besprochenen Beschaffenheit, und sind:
\hypertarget{lie-tg-III-de-Kap-29-Eq-82}{}
\begin{equation}\tag{82}
x_i = \omega_i(z_0, z_1, z_2) \range{i = 0, 1, 2}
\end{equation}
irgend drei verschiedene particuläre Lösungen dieser Gleichung, so kann zwischen $x_0, x_1, x_2$ keine von den $z$ freie Relation bestehen. Eine solche Relation könnten wir uns nämlich etwa nach $x_0$ aufgelöst und also auf die Form:
\[
x_0 = F(x_1, x_2)
\]
gebracht denken; sie würde nun bei der Substitution (82) identisch erfüllt werden, dasselbe müsste also auch von den Gleichungen:
\[
\frac{\partial x_0}{\partial z_k} = \frac{\partial F_1}{\partial x_1} \frac{\partial x_1}{\partial z_k} + \frac{\partial F}{\partial x_2} \frac{\partial x_2}{\partial z_k} \range{k = 0, 1, 2}
\]
gelten. Diese Gleichungen aber würden durch Benutzung von \hyperlink{lie-tg-III-de-Kap-29-Eq-81}{(81)} die Form:
\[
\sum_{0}^{2}{}^{i} \alpha_{ik} x_0^i = \sum_{0}^{2}{}^{i} \left\{\frac{\partial F}{\partial x_1} x_1^i + \frac{\partial F}{\partial x_2} x_2^i\right\} \alpha_{ik} \range{k = 0, 1, 2}
\]
erhalten, woraus wegen der Beschaffenheit der $\alpha_{ik}$ die Gleichungen:
\[
x_0^i = x_1^i \frac{\partial F}{\partial x_1} + x_2^i \frac{\partial F}{\partial x_2} \range{i = 0, 1, 2}
\]
folgen würden, Gleichungen, die wegen der Verschiedenheit von $x_0, x_1, x_2$ überhaupt nicht bestehen können.

Demnach stellen die Gleichungen \hyperlink{lie-tg-III-de-Kap-29-Eq-82}{(82)} unter der vorhin gemachten Voraussetzung immer eine Transformation dar, bei der die Gruppe (80) wieder in eine Gruppe mit algebraischen infinitesimalen Transformationen übergeht. Die allgemeinste Lösung unsrer Aufgabe erhält man daher, wenn man die allgemeinste unbeschränkt integrable Gleichung \hyperlink{lie-tg-III-de-Kap-29-Eq-81}{(81)} von der oben angegebenen Beschaffenheit aufstellt.

Es ist klar, dass man solche Betrachtungen auch für beliebig viele andre Gruppen durchführen kann.

Bisher verlangten wir nur, dass die \textit{infinitesimalen} Transformationen der Gruppe $Z_1 f \ldots Z_r f$ algebraisch seien. Ebenso interessant aber freilich auch schwieriger ist die Frage, unter welchen Bedingungen auch die endlichen Transformationen dieser Gruppe algebraisch sind.

Bei unserm ersten Beispiele liefert das \gesperrt{Abel}sche Theorem unmittelbar derartige Gruppen. Sind nämlich: $\varphi_1(x) \allowbreak{}\ldots \varphi_p(x)$ $p$ \Folio{815}{Kapitel 29}{lie-III-later}{\PrintNumber{815}{815}}unabhängige \gesperrt{Abel}sche Integrale von der ersten Gattung und vom Geschlechte $p$, so bestimmen die Gleichungen:
\hypertarget{lie-tg-III-de-Kap-29-Eq-83}{}
\begin{equation}\tag{83}
\sum_{1}^{p}{}^{\nu} \varphi_\mu(x_\nu') = \sum_{1}^{p}{}^{\nu} \{\varphi_\mu(x_\nu) + \varphi_\mu(a_\nu)\} \range{\mu = 1 \ldots p}
\end{equation}
augenscheinlich eine $p$-gliedrige Gruppe, die mit der Gruppe der Translationen des $R_p$ ähnlich ist. Nach dem \gesperrt{Abel}schen Theoreme werden hier die $x'$ algebraische Functionen sowohl von den $x$ als von den Parametern $a$. Die Ueberführung dieser Gruppe in die Gruppe der Translationen kommt auf ein \gesperrt{Jacobi}sches Umkehrproblem hinaus\EDNote{fn184}{815}{*)}{S. die Note von \gesperrt{Lie}, C. R. Bd. 114, S. 334 (15. Febr. 1892). Hier möge auch noch eine Dissertation von \gesperrt{Bohlmann} erwähnt werden: Ueber eine gewisse Klasse continuirlicher Gruppen und ihren Zusammenhang mit den Additionstheoremen (Halle 1892). \gesperrt{Bohlmann} ist selbstständig auf die hier betrachteten Gruppen gekommen, die allerdings schon vorher von \gesperrt{Lie} angegeben waren.}.

Während diese Gruppen sich unmittelbar aus dem \gesperrt{Abel}schen Theorem ergeben, hat \gesperrt{Picard} eine andre ganz neue Klasse von derartigen Gruppen entdeckt. In seiner oben angeführten Preisschrift beweist er, dass unter Umständen auch Gleichungen von der Form:
\hypertarget{lie-tg-III-de-Kap-29-Eq-84}{}
\begin{equation}\tag{84}
\left\{
\begin{aligned}
\int\limits_{a_0 b_0}^{x' y'} \{P_1(x, y) dx + Q_1(x, y) dy\} &= \int\limits_{a b}^{x y} (P_1 dx + Q_1 dy) \\
\int\limits_{a_0 b_0}^{x' y'} \{P_2(x, y) dx + Q_2(x, y) dy\} &= \int\limits_{a b}^{x y} (P_2 dx + Q_2 dy),
\end{aligned}
\right.
\end{equation}
eine algebraische Gruppe bestimmen können. Die $P$ und $Q$ sind hier algebraische Functionen, die den Integrabilitätsbedingungen genügen, $a_0$ und $b_0$ sind bestimmte Zahlen und $a$ und $b$ sind Parameter. Eine solche Gruppe ist natürlich mit der Gruppe der Translationen in der Ebene ähnlich, ihre Ueberführung in die Gruppe der Translationen kommt auf ein verallgemeinertes Umkehrproblem hinaus.

\begin{center}
\rule{3cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-de-S-816}]{Subject index}

\begingroup\small\raggedright
\Folio{816}{Subject index}{lie-III-later}{\PrintNumber{816}{816}}
\begin{center}
{\Large Sachregister}\\[6pt]
{\large zu Abschnitt I, II und III.}\\[6pt]
\rule{1.2cm}{0.4pt}
\end{center}

\noindent \gesperrt{\textbf{A}bbildung} s. endl. Trf., infin. Trf. u. adj. Gr., Charakteristiken.

\noindent \gesperrt{Abgeleitet} s. lin. abgel. u. der. Gr.

\noindent \gesperrt{Absolute Inv.} s. Invariante.

\noindent \gesperrt{Abstandsfunction}, Zusammenh. zw. Abstf. u. Bogenelement III, \Go{lie-tg-III-de-S-487}{487} f., \Go{lie-tg-III-de-S-505}{505}. d. Abstandsfct. b. d. Gr. d. Nichteukl. Bew. i. $R_3$ III, \Go{lie-tg-III-de-S-411}{411}. Abstandsfct. b. and. 6-gl. Gr. d. $R_3$: \Go{lie-tg-III-de-S-419}{419}, \Go{lie-tg-III-de-S-421}{421}, \Go{lie-tg-III-de-S-423}{423}, \Go{lie-tg-III-de-S-425}{425}, \Go{lie-tg-III-de-S-432}{432}, b. gew. 3-gl. Gr. d. Ebene \Go{lie-tg-III-de-S-436}{436} f.

\noindent \gesperrt{Adjungirte} Gr. e. $r$-gl. Gr. $G$, ihre Defin.: I, 270 ff., III, \Go{lie-tg-III-de-S-667}{667}---\Go{lie-tg-III-de-S-670}{670}; ihre inf. Trf.: I. 275 dargestellt d. d. Diffqu. e. trilin. Form: III, \Go{lie-tg-III-de-S-755}{755}; ihre Gliederzahl: I, 277, wenn $G$ asyst. ist: I, 510; ihre kanon. Form III, \Go{lie-tg-III-de-S-612}{612}; ihre grundl. Diffgl. III, \Go{lie-tg-III-de-S-616}{616}. D. adj. Gr. transf. d. $R_r$ d. endl. Trf. v. $G$: I, 278 ff., ebenso d. $R_{r-1}$ d. inf. Trf. v. $G$: I, 287. III, \Go{lie-tg-III-de-S-672}{672} ff., d. Punkte d. $R_{r-1}$ stellen inf. Trf. d. Adj. dar: III, \Go{lie-tg-III-de-S-672}{672}, d. $R_r$ trf. sie intrans. III, \Go{lie-tg-III-de-S-673}{673}. Constr. d. Tg. a. d. Bahnc. ihrer inf. Trf. i. $R_{r-1}$ I, 288; d. inv. Mann. i. d. $R_{r-1}$ III, \Go{lie-tg-III-de-S-675}{675} f. D. Adj. hat e. hom. Inv. 1. O. III, \Go{lie-tg-III-de-S-745}{745}, \Go{lie-tg-III-de-S-774}{774}. u. Umst. e. Inv. $(r - 1)$-ten Grades III, \Go{lie-tg-III-de-S-678}{678}. D. adj. Gr., d. z. e. Zuss. gehört III, \Go{lie-tg-III-de-S-671}{671}; d. $q$-te Adj. III, \Go{lie-tg-III-de-S-745}{745} (s. dual., inf. Trf., endl. Trf.; char. Gl.).

\noindent \gesperrt{Aehnlichkeit} v. Gr., Defin.: I, 24. Wann sind zw. $r$-gl. Gr. d. $R_n$ ähnl.: I, Kap. 19. D. Betr. d. inf. Trf. genügt: I. 328 f. Abl. d. nothw. Bedd. I, 330---333. D. Bedd. s. hinr. I, 353. D. Ueberführung erford. d. Int. vollst. Syst. I, 354 f., bes. einf. Fall I, 338. D. Trf., d. d. zw. Gr. ähnl. s., best. zw. ihnen e. hol. isom. Bez. I, 330. Eig. d. Bez. I, 355 ff. Neue Formul. d. nothw. u. hinr. Bedd. f. d. Aehnl. I, 359, Aehnl. b. Gr., d. nicht gleichv. Ver. enth. I, 362. Einf. Krit. f. d. Aehnl. trans. Gr. I, 425. Best. d. Trf., d. d. Aehnl. vermittelt: I, 427 f. Wann s. d. zw. Gr. ähnl., d. d. Lagen transf., d. zw. Mann. $M$ u. $M'$ b. e. Gr. annehmen I, 489 f. Aehnl. v. Gr. v. hom. BT. durch BT. II, 308---312, d. PT. II, 314 ff., wenn d. Gr. nicht gleichv. Ver. enth. II, 313 f.; Aehnl. v. Gr. v. BT. in $z, x, p$ II, 323, v. Gr., d. d. Ausdr. $dz - \Sigma p dx$ inv. lass. II, 325. Aehnl. v. reellen Gr. d. reelle Trf. III, \Go{lie-tg-III-de-S-364}{364} f.

\noindent \gesperrt{Aehnlichkeitstrf.}, d. Gr. d. Bew. u. A. im $R_3$: III, Kap. \Go{lie-tg-III-de-Kap-11}{11}, Tabelle ihr. Ugr. III, \Go{lie-tg-III-de-S-214}{214} ff. d. Gr. i. $R_4$ ist gleichzusg. m. d. proj. Gr. e. Ger. i. $R_3$ III, \Go{lie-tg-III-de-S-247}{247}---\Go{lie-tg-III-de-S-249}{249}. d. Ugr. d. Gr. III, \Go{lie-tg-III-de-S-251}{251}---\Go{lie-tg-III-de-S-258}{258}. d. Gr. i. $R_n$ III, \Go{lie-tg-III-de-S-292}{292}, \Go{lie-tg-III-de-S-334}{334}. ihr. inv. Ug. III, \Go{lie-tg-III-de-S-357}{357}.

\noindent \gesperrt{Aequivalente} Glsyst. II, 36.

\noindent \gesperrt{Algebraische} Gr. Gr. m. algebr. inf. Trf. III, \Go{lie-tg-III-de-S-812}{812}, m. alg. endl. Trf. III, \Go{lie-tg-III-de-S-814}{814}, \Go{lie-tg-III-de-S-805}{805}. Notw. Bed. f. d. Zusammens. e. Gr. m. alg. endl. Trf. III, \Go{lie-tg-III-de-S-806}{806}. Algeb. lin. hom. Gr. III, \Go{lie-tg-III-de-S-801}{801} f.

\noindent \gesperrt{Allgemeine} inf. Trf. e. $r$-gl. Gr. I, 77, sie bewahrt ihre Form b. d. endl. Trf. d. Gr. I, 81. allgemeine Lage s. Punkt.

\noindent \gesperrt{Associatives} Gesetz, d. Trf. d. $R_n$ genügen d. ass. G. I, 402; d. ass. Ges. b. höh. compl. Zahlen III, \Go{lie-tg-III-de-S-749}{749} ff.

\noindent \gesperrt{Asystatische u. systatische} Gr. I, 501, ihre Merkmale I, 502, 510, 519 f., ob e. Gr. syst. ist od. nicht, erk. man a. d. Defingl. I, 508 od. a. d. Reihenentw. d. inf. Trf. i. e. Punkte v. allg. Lage I, 509. Aufstellung d. endl. Trf., d. m. d. Trf. e. syst. Gr. vert. sind I. 510 ff. sind zw. asyst. Gr. ähnl., so kann man sie ohne Int. in ein. überf. I, 516. d. grösste Gr., i. d. e. asyst. Gr. inv. ist, ist endl. I, 517. Best. d. kanon. Form d. endl. Gl. e. asyst. Gr. ohne Integr., wenn d. inf. Trf. d. Gr. geg. sind: I. 517 f., Best. d. Bahnc. ihr. inf. Trf. III, \Go{lie-tg-III-de-S-627}{627}. Best. aller trans. asyst. Gr. v. geg. Zuss. I, 520.

\Folio{817}{Subject index}{lie-III-later}{\PrintNumber{817}{817}}
\noindent \gesperrt{Ausgezeichnete} inf. Trf. e. $r$-gl. Gr. I, 276; s. best. d. Gliederzahl d. adj. Gr. 276 f. Jede Gr. m. ausg. inf. Trf. ist systatisch I, 510.

\noindent \gesperrt{Ausgezeichnete Functionen} e. $r$-gl. Fctgr. II, 187, s. sind d. gemeins. Fct. d. Fctgr. u. ihrer Polargr. II, 189. ihre Bedeutung II, 260 f. Best. ihrer Zahl II, 189---191. Ausgez. Fct. e. hom. Fctgr. II, 218. Zahl d. ausgez. Fct. u. d. ausg. Fct. nullter O. II, 218 f. Bestimmung d. Zahlen, wenn man noch nicht $r$ unabh. Fct. d. Gr. kennt II, 219 f. (s. Fctgr.).

\noindent \gesperrt{Axiome}, d. Helmholtzschen III, \Go{lie-tg-III-de-S-438}{438} f. Folgerungen daraus \Go{lie-tg-III-de-S-440}{440}---\Go{lie-tg-III-de-S-451}{451}, ihre gruppentheor. Formul. \Go{lie-tg-III-de-S-451}{451}---\Go{lie-tg-III-de-S-453}{453}. Kritik d. H.schen Schlüsse u. Rechn. \Go{lie-tg-III-de-S-453}{453}---\Go{lie-tg-III-de-S-460}{460}. Aufst. v. Ax., bei denen die H.schen Rechn. genügen \Go{lie-tg-III-de-S-460}{460}---\Go{lie-tg-III-de-S-464}{464}. Welche Gr. erfüllen d. urspr. H.schen Ax. \Go{lie-tg-III-de-S-465}{465}---\Go{lie-tg-III-de-S-471}{471} (s. Monodromieax.). Zweifel a. d. Deutung d. H.schen Ax. \Go{lie-tg-III-de-S-469}{469} f. Neue Ax. d. zur Charakt. d. Eukl. u. Nickteukl. Bew. genügen 1) s. freie Bewegl. i. Inf. 2) im $R_3$ \Go{lie-tg-III-de-S-506}{506} f., im $R_4$ \Go{lie-tg-III-de-S-515}{515}, im $R_n$ ($n > 2$) \Go{lie-tg-III-de-S-521}{521} f.

\noindent \gesperrt{\textbf{B}ahncurven} e. inf. Trf. u. e. eingl. Gr. I, 59 f. Jede Bahnc. e. eingl. Gr. bleibt b. d. Gr. inv. 106. Kennt man d. endl. Gl. e. $r$-gl. Gr., so findet man d. Bahnc. ihr. eingl. Ugr. d. Quadr. III, \Go{lie-tg-III-de-S-625}{625}.

\noindent \gesperrt{Bereiche} i. denen d. Fct. $x_i' = f_i(x, a)$ u. $c_k = \varphi_k(a,\allowbreak{} b)$ (s. I, 17) definirt sind. Die Bereiche $(x)$ u. $(a)$: I, 14; $x' = f((x)(a))$: I, 15; $((x))$ u. $((a))$ I, 16 f. Aufhebung gewisser Beschränk. d. Ber. III, \Go{lie-tg-III-de-S-552}{552} Anm.

\noindent \gesperrt{Berührungstransformationen} 1) \textit{i. d. Ebene} II, Kap. 1, sie sind spec. Linieneltrf. II, 5 f., andr. Defin. 17, ihre Best. 6---10. Jede Schaar v. $\infty^2$ Curv. best. e. BT. 19. Ausführ. e. BT. a. Curv. u. Punkte 22---25, alle BT. d. jedes Linienel. i. e. parall. überf. 30, d. BT. d. Ebene als PT. d. $R_3$: II, 394. 2) \textit{im $R_3$} II, Kap. 3. Defin. II, 48, 62. Best. 49---54. Ausf. e. BT. 62---70. BT., d. Haupttgc. i. Haupttgc. od. i. Krümmungslin. überf. 76 f., d. d. Geraden i. d. Kugeln überf. III, \Go{lie-tg-III-de-S-138}{138}. 3) \textit{im $R_{n+1}$}. BT. i. $z, x, p$: II, 114, 158, d. BT. d. $R_{n+1}$ bilden e. unendl. Gr. 117 f. D. BT. d. $R_{n+1}$ als PT. d. $R_{2n+1}$ II, 466. charakt. Eigensch. d. BT. 122, 145. BT. i. d. $x, p$ 125---132. BT., d. d. Ausdruck $dz - \Sigma p dx$ u. d. Klammerausdr. $(uv)$ invar. lassen 131 f., homog BT. 135---139, 216, 283. Ableitung der BT. d. $R_{n+1}$ a. d. homog. BT. i. $2n + 2$ Veränd. 139---143. D. BT. d. $R_n$ i. Connexcoord. III, \Go{lie-tg-III-de-S-530}{530}---\Go{lie-tg-III-de-S-532}{532}. Best. aller BT. ohne Integr.: a) d. homog. BT. II, 147---153. b) d. BT. i. $z, x, p$ II, 153---156. Ausführ. e. BT. auf d. Punktmann. d. $R_{n+1}$ 159 ff., 168. d. $n$-fach ausged. Punktmann., d. Dimension erhalten bleibt 161 ff. Wann best. e. Schaar v. $\infty^{n+1}$ Punktmann. d. $R_{n+1}$ e. BT. 166 ff. (vgl. endl. cont. Gr., Functgr., Zusamms.).

\noindent \gesperrt{Beweglichkeit}, s. frei.

\noindent \gesperrt{Bogenelement}, d. Bogenel. b. d. project. Gr. e. Mann. 2. Gr. i. $R_n$ II, 354, d. Bogenel. e. damit ähnl. UG. d. conform. Gr. 355. \gesperrt{Riemann}s Betracht. z. Abl. e. beständig pos. quadr. Bogenel. 486---489. Directe Abl. d. Bogel. a. d. freien Bewegl. i. Inf. 495 ff. (vgl. Abstandsfct.).

\noindent \gesperrt{\textbf{C}ayleysche Linienfläche} 3. O., ihre proj. Gr. III, \Go{lie-tg-III-de-S-193}{193}---\Go{lie-tg-III-de-S-196}{196}.

\noindent \gesperrt{Charakteristiken} e. lin. part. Diffgl. 1. O. I, 100; Abbild. d. Ch. e. nicht lin. part. Diffgl. 1. O. i. $R_3$ auf d. Linienel. d. Ebene III, \Go{lie-tg-III-de-S-126}{126} f. Abbild. d. Ch. e. nichtlin. part. Diffgl. 1. O. i. $R_n$ auf d. $M_{n-2}$-elem. d. $R_{n-1}$ III, \Go{lie-tg-III-de-S-340}{340}---\Go{lie-tg-III-de-S-343}{343}.

\noindent \gesperrt{Charakteristische Function} e. inf. BT. in $z, x, p$ II, 252 f., ihr Nutzen 254. char. Fct. e. inf. BT. i. d. $x, p$ 261, e. inf. hom. BT. 263. Verhalten der char. Fct. e. inf. BT. bei endl. BT.: 1) hom. BT. 267, 2) b. BT., d. d. Ausdr. $dz - \Sigma p dx$ inv. lassen 271, 3) b. BT. i. $z, x, p$ II, 276; III, \Go{lie-tg-III-de-S-759}{759}. D. char. Fct. geht b. e. BT. i. e. ch. Fct. über II, 528. D. char. Fct. d. inf. Trf. e. $r$-gl. Gr. v. BT. II, Kap. 18. Ch. Fct. d. Gr. v. BT. d. $R_{n+1}$, d. als Gr. v. PT. d. $R_{2n+1}$ transitiv sind II, 540. D. char. Fct. $Z = z - \frac{1}{2} \Sigma x y + \ldots$ II, 545 f. Gr. v. BT., d. e. ch. Fct. v. d. Form $Z$ enthalten 549, 554 (vgl. inf. BT. u. Reihenentw.).

\noindent \gesperrt{Charakteristische Gleichung} e. $r$-gliedr. Gr. III, \Go{lie-tg-III-de-S-772}{772}, d. ch. Gl., d. z. e. inf. Trf. d. Gr. gehört \Go{lie-tg-III-de-S-773}{773}, d. Coeff. d. ch. Gl. sind Inv. d. adj. Gr. \Go{lie-tg-III-de-S-773}{773}. Form e. Gr., deren ch. Gl. $m$ verschw. Wurzeln hat \Go{lie-tg-III-de-S-775}{775}.

\noindent \gesperrt{Charakteristische Mannigfaltigkeiten} e. vollst. Systems I, 101.

\noindent \gesperrt{Combination} zweier inf. Trf. d. Klammerop. I, 94, zweier charakt. Fct. II, 463.

\noindent \gesperrt{Complexe Zahlen}, höhere. Begriff III, \Go{lie-tg-III-de-S-747}{747} f., wenn Division möglich sein soll
\Folio{818}{Subject index}{lie-III-later}{\PrintNumber{818}{818}}\noindent \Go{lie-tg-III-de-S-748}{748}, wenn d. assoc. Gesetz gilt \Go{lie-tg-III-de-S-749}{749}, dar. folg. Zush. m. gew. lin. hom. Gr. \Go{lie-tg-III-de-S-750}{750}---\Go{lie-tg-III-de-S-752}{752}. Umkehrbark. d. Zush. \Go{lie-tg-III-de-S-780}{780}---\Go{lie-tg-III-de-S-782}{782}. Syst. v. compl. Z., z. denen e. einf. Gr. gehört \Go{lie-tg-III-de-S-784}{784}.

\noindent \gesperrt{Conforme Gruppe} od. Gr. d. recipr. Radien i. $R_3$ II, 459 f. s. lin. Complex; i. $R_4$ gleichzusges. m. d. allg. proj. Gr. d. $R_3$ III, \Go{lie-tg-III-de-S-281}{281}. conf. Gr. d. $R_n$ III, \Go{lie-tg-III-de-S-334}{334}, \Go{lie-tg-III-de-S-347}{347}---\Go{lie-tg-III-de-S-351}{351}, sie ist gleichzusges. m. d. proj. Gr. e. Mann. \Go{lie-tg-III-de-S-2}{2}. Gr. i. $R_{n+1}$ \Go{lie-tg-III-de-S-357}{357}, sie kann durch PT. nicht i. e. proj. Gr. übergeführt w. \Go{lie-tg-III-de-S-352}{352}; sie ist einfach für $n \neq 3$ III, \Go{lie-tg-III-de-S-357}{357}, \Go{lie-tg-III-de-S-683}{683}. Ihre grösst. Ugr., vgl. proj. Gr.

\noindent \gesperrt{Connexcoordinaten}, d. BT. d. $R_n$ i. Cc. III, \Go{lie-tg-III-de-S-530}{530}---\Go{lie-tg-III-de-S-532}{532}.

\noindent \gesperrt{Continuirliche} Gr., allg. Begr. I, 3.

\noindent \gesperrt{Cremonasche} Trf., Gr. v. Cr. T. enth. d. id. Trf. u. paarw. inv. Trf. I, 20 f.

\noindent \gesperrt{Curven} d. Ebene, d. inf. proj. Trf. gestatten III, \Go{lie-tg-III-de-S-86}{86}---\Go{lie-tg-III-de-S-89}{89}, d. $R_3$, d. inf. proj. Trf. gest. \Go{lie-tg-III-de-S-180}{180}---\Go{lie-tg-III-de-S-190}{190} (s. ration. C.).

\noindent \gesperrt{\textbf{D}efinitionsgleichungen} (Diffgl.) f. d. endl. Trf. e. cont. Gr. I, 5---6. Gr., d. sich nicht d. Diffgl. defin. lassen I, 6. Defingl. f. d. inf. Trf. e. $r$-gl. Gr. 185. Welche Syst. v. lin. hom. Diffgl. sind Defingl. 187, Th. 28. Die Defgl. bestimmen d. Anfangsglieder i. d. Reihenentw. f. d. inf. Trf. e. Gr. i. d. Umgebung e. Punktes 190 ff., sie lassen erkennen, ob e. Gr. transitiv od. intr., asyst. od. syst. ist 217, 508. D. Defingl. d. endl. cont. Gr. a. d. Geraden III, \Go{lie-tg-III-de-S-7}{7}---\Go{lie-tg-III-de-S-11}{11}.

\noindent \gesperrt{Derivirte} (abgeleitete) Gr. e. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-678}{678}, d. $q$-te Derivirte \Go{lie-tg-III-de-S-679}{679}. Satz ü. endl. Trf. e. $r$-gl. Gr., d. d. ersten Deriv. angehören \Go{lie-tg-III-de-S-770}{770}. Ist d. erste Deriv. e. Gr. integrabel, so hat sie den Rang Null \Go{lie-tg-III-de-S-777}{777} (s. invariante Ugr.).

\noindent \gesperrt{Differentiale}: hom. Gl. 2. Gr. i. $dx, dy, dz$ u. ihr Zush. m. e. nicht intgr. Pfaffsch. Gl. i. $x, y, z$ III, \Go{lie-tg-III-de-S-126}{126} f. Gr., d. e. hom. Gl. 2. Grades in $dx_1 \ldots dx_n$ invar. lassen ($n > 2$) u. d. Richt. durch jeden festgehalt. Punkt mögl. allg. trf. III, Kap. \Go{lie-tg-III-de-Kap-17}{17}. Anfangsgl. d. Reihenentw. ihrer inf. Trf. \Go{lie-tg-III-de-S-320}{320} f., es giebt nur \Go{lie-tg-III-de-S-4}{4} solch. Gr. \Go{lie-tg-III-de-S-334}{334}. Die betr. endl. cont. Gr. d. Ebene \Go{lie-tg-III-de-S-335}{335} f. Gr., d. e. hom. nicht lin. Gl. i. $dx_1 \ldots dx_n$ inv. lassen, sind im Allgem. endlich \Go{lie-tg-III-de-S-337}{337}---\Go{lie-tg-III-de-S-346}{346}. Gr. d. $R_n$ ($n > 2$), d. e. \textit{Differentialausdruck} \Go{lie-tg-III-de-S-2}{2}. Gr. invar. lassen u. d. Richt. d. jed. festgeh. P. mögl. allg. trf. \Go{lie-tg-III-de-S-353}{353}. D. reellen Gr. v. dieser Beschaff. \Go{lie-tg-III-de-S-385}{385}---\Go{lie-tg-III-de-S-392}{392}.

\noindent \gesperrt{Differentialgleichungen}, grundlegende s. grundl. --- lin. part. D. 1. O.: eine u. ihr Zush. m. e. simult. Syst. I, 82 f. D. Aufsuch. d. gemeins. Lös. mehrerer kommt a. d. Intgr. e. vollst. Syst. (s.) zurück 83 f. Belieb. Syst. v. lin. part. D. 1. O. u. ihr Zush. m. d. Syst. v. totalen D. (s.) 101---105. Mit jed. Syst. v. lin. part. D. 1. O. ist e. andr. S. d. Art inv. verknüpft III, \Go{lie-tg-III-de-S-761}{761}. $q$ unabh. lin. part. D. i. $n$ Ver., d. $n - q$ unabh. Lös. gem. haben, bilden ein $q$-gl. vollst. Syst. I, 88. Syst. v. part. D. bel. O., deren allg. Lös. nur e. endl. Zahl v. willk. Const. enthalt. I, Kap. 10. Neue Fassung d. Probl. e. gew. D. 1. O. i. $x, y$, e. part. D. 1. O. i. $R_3$ u. e. part. D. 1. O. i. $R_{n+1}$ zu integr. II, 31 f., 71---74, 86 f., 110 f. Lösungen e. solchen Gl. i. $R_{n+1}$ II, 101, Zurückführung auf e. v. $z$ freie Gl. 111 f. Integr. e. Gl. v. d. Form: $u(x, p) = a$: II, 174 f. Syst. v. D., d. e. Gr. v. PT. gestatten I, 549 f., e. Gr. v. BT. gest. II, 388. D. Diffgl. niedrigster O., d. b. d. irred. Gr. v. BT. d. Ebene inv. bleiben II, 439, 452. Jede gew. Diffgl. 2. O. i. $x, y$ kann d. BT. i. jede andr. übergef. werden II, 33 f. (vgl. gestatten, Defingl.).

\noindent \gesperrt{Differentialvarianten} I, 548. Jede endl. cont. Gr. v. PT. u. v. BT. hat D. I, 549, II, 388.

\noindent \gesperrt{Discontinuirliche} Gr. I, 3.

\noindent \gesperrt{Dualistisch}. dual. Trf. II, 268, i. d. Ebene III, \Go{lie-tg-III-de-S-80}{80}, \Go{lie-tg-III-de-S-105}{105}, i. $R_3$ III, \Go{lie-tg-III-de-S-205}{205}, \Go{lie-tg-III-de-S-250}{250}. d. z. e. inf. proj. Trf. dual. II, 268. d. dual. e. lin. hom. Gr. I, 492 ff. e. proj. Gr. II, 307. D. dualistische d. adjung. Gr. I, 493, II, Kap. 19. Ihre directe Def. II, 328 f. ihre inf. Trf. u. ihre Gliederz. 333. d. Glsyst. d. b. dieser Gr. inv. bleiben 338 ff. jedes homog. Glsyst. dieser Art, das keine lin. hom. Rel. nach sich zieht, bestimmt $r$-gl. Gr. v. hom. BT. v. d. Zuss. $c_{iks}$, d. m. ein. ähnlich sind 343. Wann liefern zwei versch. Glsyst. d. Art zwei ähnl. Gr. v. hom. BT.? 355---362. Bedeutung bel. Glsyst., d. d. dual. d. Adj. gestatten 366 f.

\noindent \gesperrt{\textbf{E}bene}. 1) \textit{d. allg. lin. hom. Gr.} d. E. u. ihre Ugr. III, \Go{lie-tg-III-de-S-18}{18}---\Go{lie-tg-III-de-S-28}{28}, d. reellen Ugr. III, \Go{lie-tg-III-de-S-370}{370}.

2) \textit{d. endl. cont. Gr. v. PT.} d. E. a) d. prim. III, \Go{lie-tg-III-de-S-34}{34} f. b) d. imprim. III, \Go{lie-tg-III-de-S-36}{36}---\Go{lie-tg-III-de-S-57}{57}. Klassific. d. impr. III, \Go{lie-tg-III-de-S-61}{61}. Best. d. Schaaren v. $\infty^1$ Curven (gew. Diffgl. 1. O.), b. e. endl. cont. Gr. d. Eb. inv. bleiben III, \Go{lie-tg-III-de-S-61}{61}---\Go{lie-tg-III-de-S-65}{65}, intes. f. die \Folio{819}{Subject index}{lie-III-later}{\PrintNumber{819}{819}}gefundenen Normalf. \Go{lie-tg-III-de-S-65}{65}---\Go{lie-tg-III-de-S-71}{71}. D. inv. Diffgl. 3. O. b. d. Gr. m. $r > 5$ Par. \Go{lie-tg-III-de-S-129}{129}---\Go{lie-tg-III-de-S-134}{134}. Tabelle aller \Go{lie-tg-III-de-S-2}{2}-, \Go{lie-tg-III-de-S-3}{3}- u. 4-gl. Gr. v. PT. d. Eb. \Go{lie-tg-III-de-S-57}{57} f., all. endl. cont. Gr. v. PT. d. Eb. \Go{lie-tg-III-de-S-71}{71}---\Go{lie-tg-III-de-S-73}{73}, aller Gr. v. PT., d. e. gew. Diffgl. 2. O. inv. lassen \Go{lie-tg-III-de-S-76}{76} f., d. reellen endl. cont. Gr. v. PT. III, \Go{lie-tg-III-de-S-370}{370}---\Go{lie-tg-III-de-S-380}{380}.

\textbf{3)} \textit{d. endl. cont. Gr. v. BT.} d. Eb. \textbf{a)} irred. s. irr. \textbf{b)} red. III, \Go{lie-tg-III-de-S-74}{74} ff. D. reellen III, \Go{lie-tg-III-de-S-384}{384} f.

\textbf{4)} \textit{d. proj. Gr. d. Ebene.} d. Typen v. eingl. proj. Gr. III, \Go{lie-tg-III-de-S-81}{81}---\Go{lie-tg-III-de-S-85}{85}, d. grössten proj. Gr. \Go{lie-tg-III-de-S-91}{91} ff. Allg. Satz.
ü. d. proj. Gr. \Go{lie-tg-III-de-S-94}{94}. Best. aller proj. Gr. \Go{lie-tg-III-de-S-94}{94}---\Go{lie-tg-III-de-S-103}{103}. Aufsuchung d. versch. Typen \Go{lie-tg-III-de-S-103}{103}---\Go{lie-tg-III-de-S-105}{105}. Tabelle d. proj. Gr. d. Eb. \Go{lie-tg-III-de-S-106}{106} f., d. grösste proj. Gr., i. d. e. geg. proj. Gr. d. Eb. inv. ist \Go{lie-tg-III-de-S-108}{108} f. D. inf. proj. Trf. d. Eb. hom. geschr. \Go{lie-tg-III-de-S-110}{110}. d. reellen proj. Gr. d. Eb. \Go{lie-tg-III-de-S-380}{380}---\Go{lie-tg-III-de-S-384}{384}.

\noindent \gesperrt{Eigentliche} BT. II, 25, 163.

\noindent \gesperrt{Einfache} Gr. Ihre Defin. I, 264, b. reell. Gr. III, \Go{lie-tg-III-de-S-363}{363}. nicht einf. $=$ zusammengesetzt. Zu e. einf. Gr. giebt es nur e. meroedr. isom. Gr. I, 305. Einf. $r$-gl. Gr., deren grösste Ug. $r - 1$, $r - 2$, $r - 3$ od. $r - 4$ Par. haben III, \Go{lie-tg-III-de-S-685}{685}, \Go{lie-tg-III-de-S-808}{808}. Wann giebt es e. einf. Gr., d. mit e. geg. $r$-gl. Gr. mer. isom. ist III, \Go{lie-tg-III-de-S-703}{703}. Zu jeder $r$-gliedr. Gr. gehört e. ganz best. Reihe v. Zuss. einf. Gr. \Go{lie-tg-III-de-S-703}{703}, \Go{lie-tg-III-de-S-765}{765}. D. \Go{lie-tg-III-de-S-4}{4} grossen Klassen v. einf. Gr. \Go{lie-tg-III-de-S-682}{682} f., ausserdem giebt es nur noch \Go{lie-tg-III-de-S-5}{5} Zuss. v. einf. Gr. \Go{lie-tg-III-de-S-776}{776}. d. 14-gl. einf. Gr. i. $R_5$ \Go{lie-tg-III-de-S-763}{763} f. (vgl. complexe Z.).

\noindent \gesperrt{Einfach transitive} Gr. I, 212. gleichzusammenges. einf. tr. Gr. sind ähnlich I, 340. Z. jed. einf. tr. Gr. geh. e. recipr. (s.) einf. tr. Gr., d. aus all. Trf. best., d. m. d. Trf. d. Gr. vert. sind, u. d. m. ihr gleichzusges. ist 378, 380. Best. aller Zerleg. d. $R_n$, d. b. e. einf. tr. Gr. des $R_n$ inv. bleiben 383---387. Ausdehnung d. Th. auf gew. nicht einf. tr. Gr. 400. Mannigf., d. b. e. Ugr. e. einf. tr. Gr. inv. bleiben 390. Aus d. endl. Gl. e. einf. tr. Gr. kann man ohne Int. d. der recipr. einf. tr. Gr. finden 394. Best. e. einf. trans. Gr. v. geg. Zuss. \textbf{1)} wenn d. endl. Gl. e. Gr. v. dieser Zuss. geg. sind 430 f., 490, \textbf{2)} wenn blos d. inf. Trf. e. solchen Gr. geg. sind 431 f. \textbf{3)} wenn blos d. Zuss. geg. ist \textbf{a)} unter gew. Beschr. 433, \textbf{b)} allg. u. zwar durch Int. gew. Diffgl. II, 296 f., III, \Go{lie-tg-III-de-S-599}{599}---\Go{lie-tg-III-de-S-604}{604}, d. Aufl. e. alg. Gl. u. d. Exponfct. III, \Go{lie-tg-III-de-S-642}{642} ff., d. gew. Potr. III, \Go{lie-tg-III-de-S-795}{795}, d. Quot. best. conv. Potr. III, \Go{lie-tg-III-de-S-794}{794}. Einen Fall, i. d.
man d. endl. Gl. e. einf. trans. Gr. dch. Quadr. a. d. inf. Trf. finden kann s. u. recipr. einf. tr. Gr.

\noindent \gesperrt{Eingliedrige Gruppen}. I, Kap. 3. Jede eingl. Gr. besteht a. vert. Trf. u. ist m. e. Gr. v. Transl. ähnlich I, 49. Allg. (kanon.) Form e. eingl. Gr. m. d. id. Trf. u. m. paarw. inv. Trf. 51. Zu jed. eingl. Gr. gehört e. ganz best. inf. Trf., v. d. sie u. gew. Bed. erzeugt ist 55, Th. 7. Jede eingl. Gr. stellt eine stationäre Bew. e. compress. Flüssigk. dar 59. Bild e. eingliedr. Ugr. i. d. $R_r$ d. $\infty^r$ Trf. e. $r$-gl. Gr. 279. Eingl. Gr. v. BT. II, 255. D. endl. Trf. e. eingl. Ugr. v. allg. Lage i. e. $r$-gl. Gr. sind i. d. $r$-gl. nicht m. e. gleichber. III, \Go{lie-tg-III-de-S-745}{745}, \Go{lie-tg-III-de-S-774}{774}.

\noindent \gesperrt{Element} d. $R_{n+1}$ II, 103 f., d. El. d. $R_{n+1}$ als Punkt e. $R_{2n+1}$ II. 465 f.
D. El. e. Punktmann. d. $R_{n+1}$ II, 104---106. Jedes El. kann d. e. BT. i. e. El. m. d. Coord. $0, 0 \ldots 0$ übergeführt werden i. d. Ebene II, 402 f., im $R_{n+1}$ II, 462. Jedes El. d. $R_n$ definirt e. gew. inf. proj. Trf. d. $R_n$ I, 577. $M_{n-1}$-element d. $R_n$ III, \Go{lie-tg-III-de-S-338}{338}. $M_k$-element d. $R_n$ III, \Go{lie-tg-III-de-S-480}{480} (vgl. Linienel. u. Flächenel.).

\noindent \gesperrt{Elementcoordinaten} i. $R_{n+1}$, nicht homogene II, 104, homogene 109 f. Connexcoord. III, \Go{lie-tg-III-de-S-530}{530}.

\noindent \gesperrt{Elementmannigfaltigkeit} (Verein) \textbf{1)} i. d. Ebene (Element-$M_1$) II, 14, 22, aufgefasst als Curve d. $R_3$ 393 f. \textbf{2)} Elmann. i. $R_3$ II, 55, 66, ihre Bestimmung 55---60, \textbf{3)} im $R_{n+1}$. Jede Element-$M_n$ des $R_{n+1}$ wird d. e. $(n + 1)$-glied. Glsyst. zw. $z,\allowbreak{} x_1 \allowbreak{}\ldots x_n,\allowbreak{} p_1 \allowbreak{}\ldots p_n$ dargest., d. d. Gl. $dz - \Sigma p\,dx = 0$ genügt (s. Pfaffsche Gl.) II, 106, jede Elem.-$M_n$ d. $R_{n+1}$ besteht a. d. El. e. Punktmann. d. $R_{n+1}$ 104---106. Wann gestattet e. Element-$M_n$ d. $R_{n+1}$ e. inf. BT.? II, 258.

\noindent \gesperrt{Elementstreifen} i. $R_3$ II, 59.

\noindent \gesperrt{Endliche continuirliche} Gr. Allg. Begr. I, 3, $r$-gliedrige I, 15, Einführung neuer Par. u. neu. Ver. i. e. $r$-gl. Gr. 23---25. Auffass. d. Gr. als Gr. v. Oper. 25---27. Zu jeder $r$-gl. Gr. gehören $r$ unabh. inf. Trf. I, 67, III, \Go{lie-tg-III-de-S-552}{552}, Eigensch. d. Schaar v. $\infty^{r-1}$ inf. Trf., d. durch diese inf. Trf. best. ist III, \Go{lie-tg-III-de-S-556}{556} f. Jede $r$-gl. Gr. m. d. id. Trf. besteht aus $\infty^{r-1}$ eingl. Gr. und enthält gerade $r$ unabh. inf. Trf., von denen
\Folio{820}{Subject index}{lie-III-later}{\PrintNumber{820}{820}}sie erzeugt ist I, 74 f. Enth. sie $m$ unabh. inf. Trf., so auch jede daraus lin. abgel. I, 77. Ihre allg. inf. Trf. ebd. ihre allg. endl. Trf. wird erhalt., wenn man $r$ geeign. ihrer eingl. Ugr. nach ein. ausführt III, \Go{lie-tg-III-de-S-803}{803}, jede $r$-gl. Gr. m. paarw. inf. Trf.
ist v. inf. Trf. erzeugt I, 169, III, \Go{lie-tg-III-de-S-566}{566}, \Go{lie-tg-III-de-S-582}{582} (s. inf. Trf.). --- Endl. cont. Gr. v. PT. i. mögl. wenig Ver., d. gleichzusgs. sind \textbf{1)} m. d. Gr. d. lin. Compl. i. $R_3$ II, 460, \textbf{2)} m. d. allg. proj. Gr., d. allg. lin. u. d. spec. lin. Gr. d. $R_n$ III, \Go{lie-tg-III-de-S-266}{266}, \Go{lie-tg-III-de-S-269}{269}, \Go{lie-tg-III-de-S-271}{271}. D. Gr. i. $n + 1$ Ver., d. m. d. allg. proj. Gr. d. $R_n$ gleichzusg. s. III, \Go{lie-tg-III-de-S-282}{282}. --- Endl. cont. Gr. v. BT. \textbf{1)} v. hom. BT. II, 300 f. \textbf{2)} v. BT. i. $z, x, p$ II, 321. \textbf{3)} v. Trf., d. d. Ausdr. $dz - \Sigma p\,dx$ inv. lassen II, 324. --- Gr. m. inf. Trf. v. d. Form $(\varphi f)_{xp}$ II, 327. Best. d. inf. Trf. \textit{einer} Gr. v. hom. BT. m. geg. Zusamms., durch Integr. gew. Diffgl. II, 298. Best. all. $r$-gl. Gr. v. hom. BT. m. geg. Zusamms. d. Integr. gew. Diffgl. II, 345 (vgl. Fctgr.). Best. aller Gr. v. BT., d. d. Ausdr. $dz - \Sigma p\,dx$ inv. lass. u. geg. Zusammens. haben II, 365---368. $r$-gl. Gr., deren grösste Ugr. $r - 1$, $r - 2$, $r - 3$ oder $r - 4$ Par. haben III, \Go{lie-tg-III-de-S-686}{686}---\Go{lie-tg-III-de-S-692}{692}, \Go{lie-tg-III-de-S-808}{808} (s. ident. Trf., inf. Trf., endl. Gl., transitiv, Typen, Zusamms., Gerade, Ebene, Raum).

\noindent \gesperrt{Endliche Gleich.} e. $r$-gl. Gr. (s. kan. Form., Bahncurv., asyst.). gew. $r$-gl. Gr., deren endl. Gl. man a. d. inf. Trf. dch. Quadr. bilden kann III, \Go{lie-tg-III-de-S-632}{632} f. Darstell. d. endl. Gl. e. $r$-gl. Gr. durch d. Inv. mehrerer Punkte III, \Go{lie-tg-III-de-S-588}{588} f.

\noindent \gesperrt{Endliche} Trf. e. $r$-gl. Gr., Symbol dafür I, 255, Abbildung d. endl. Trf. e. $r$-gl. Gr. a. d. Punkt. e. $R_r$ I, 279 (vgl. Schaar).

\noindent \gesperrt{Erweiterte} PT. als specielle BT. i. d. Ebene II, 7, i. $R_3$ II, 54, i. $R_{n+1}$ II, 161. erweit. inf. PT. als inf. hom. BT. II, 265.

\noindent \gesperrt{Erweiterung} e. Trf. durch Hinzunahm. v. Diffqu. I, 523. Erw. e. endl. Trf., e. inf. Trf. u. e. $r$-gl. Gr. \textbf{1)} im $R_3$ bis zu Diffqu. 2. O. I, 531---540. \textbf{2)} im $R_n$, wenn d. unabh. Ver. gar nicht trf. wird I, 524---528. \textbf{3)} allgemein: 541---548. Erw. e. BT. II, 378---383, e. Gr. v. BT. II, 383---387.

\noindent \gesperrt{Euklidische} Bew., die reell. Gr. v. Eukl. Bew. i. $R_3$: III, \Go{lie-tg-III-de-S-385}{385}. Alle Curv. d. $R_3$, d. b. d. Gr. d. Euklid. Bew. gerade $\infty^4$ Lagen annehm. III, \Go{lie-tg-III-de-S-222}{222} ff. d. Gr. d. Eukl. Bew. i. $R_n$ III, \Go{lie-tg-III-de-S-292}{292},
\Go{lie-tg-III-de-S-334}{334}, \Go{lie-tg-III-de-S-353}{353}, ihre inv. Ugr. III, \Go{lie-tg-III-de-S-357}{357}. d. reell. Euklid. u. d. Nichteukl. Bew. d. $R_n$ ($n > 2$) sind d. d. freie Bewegl. i. Inf. charakt. III, \Go{lie-tg-III-de-S-479}{479}, \Go{lie-tg-III-de-S-481}{481}, \Go{lie-tg-III-de-S-485}{485} (s. Axiome u. freie Bewegl.).

\noindent \gesperrt{\textbf{Figur}}, I, 487.

\noindent \gesperrt{Flächen} d. $R_3$, d. inf. proj. Trf. gest. III, \Go{lie-tg-III-de-S-190}{190}---\Go{lie-tg-III-de-S-198}{198}.

\noindent \gesperrt{Flächenelement} od. Element i. $R_3$ II, 47, d. Flächenel. e. Fläche, e. Curve u. e. Punktes II, 56, 59, 60.

\noindent \gesperrt{Fortschreitungsrichtung} s. Richtung.

\noindent \gesperrt{Freie Beweglichkeit} im Endl. nach \gesperrt{Helmholtz} III, \Go{lie-tg-III-de-S-452}{452}. Unzulässigkeit d. Uebertr. a. unendl. ben. Punkte III, \Go{lie-tg-III-de-S-454}{454}---\Go{lie-tg-III-de-S-460}{460}. Fr. Bewegl. i. Inf. III, \Go{lie-tg-III-de-S-472}{472}; reelle Gr., d. freie Bewegl. i. Inf. haben: 1) i. d. Ebene III, \Go{lie-tg-III-de-S-476}{476} f. i. $R_3$: \Go{lie-tg-III-de-S-477}{477}, i. $R_n$: \Go{lie-tg-III-de-S-481}{481}, proj. Gr. v. dies. Besch. III, \Go{lie-tg-III-de-S-476}{476} f., \Go{lie-tg-III-de-S-480}{480}, \Go{lie-tg-III-de-S-481}{481}. Fr. Bewegl. d. Figuren b. \gesperrt{Riemann} III, \Go{lie-tg-III-de-S-490}{490}---\Go{lie-tg-III-de-S-493}{493}. d. fr. Bewegl. u. d. Gr-eigensch. ersetzen d. \gesperrt{Riemannschen} Ford. III, \Go{lie-tg-III-de-S-495}{495} (s. Axiome u. Bogenel.).

\noindent \gesperrt{Functionen}, d. auftret. Fct. sind analyt. I, 1; ihr Geltungsbereich I, 14---17, e. Fct. gestattet e. Trf. I, 95, e. BT. II, 283 (s. gestatten, reelle Gr.).

\noindent \gesperrt{Functionengruppen}. Begr. u. Form e. Fctgr. II, 180. Ueberführ. e. Fctgr. i. e. andr. 182. Jede $r$-gl. Fctgr. bestimmt e. $r$-gl. vollst. Syst. 183, e. recipr. Fctgr. (Polargr.) 184 f. (vgl. ausgez. Fct.) u. e. unendl. Gr. v. BT. i. $x, p$ 289. Ist e. Fctgr. dch. e. vollst. Syst. defin., so kann m. ohne Int. d. vollst. Syst. find., d. d. Polargr. def. 192 f. Invar. Eigensch. e. Fctgr. gegüb. BT. i. $x, p$ 204. Wann bleibt e. Fctgr. b. e. BT. i. $x, p$ inv.? 283, wann b. e. inf. BT. (eingl. Gr.) m. d. charakt. Fct. $\varepsilon z + \omega(x,\allowbreak{} p)$ 284. --- \textit{Homogene} Fctgr. Begriff II, 213, analyt. Merkmale u. Best. v. r. unabh.
Fct. d. Gr. 214 f., d. Polargr. e. hom. Fctgr. ist hom. 217. inv. Eigensch. e. hom. Fctgr. gegüb. hom. BT. 227, d. hom. Fctgr., d. durch e. $r$-gl. Gr. v. hom. BT. best. ist 303. Best. d. ausgez. Fctgr. dieser Fctgr. durch ausführb. Opp. 347---352 Verallgem.
d. Theor. d. hom. Fctgr. 285 ff. Anwend. d. Fctgr. a. d. Theor. d. Zusamms. III, \Go{lie-tg-III-de-S-720}{720} ff.

\noindent \gesperrt{Fundamentalsätze}, d. der Grth. III, \Go{lie-tg-III-de-S-545}{545} f., \Go{lie-tg-III-de-S-563}{563}, \Go{lie-tg-III-de-S-590}{590}, \Go{lie-tg-III-de-S-597}{597}.

\noindent \gesperrt{\textbf{G}attung} von Typen transit. Gr. I, 448, intransit. Gr. 457.

\Folio{821}{Subject index}{lie-III-later}{\PrintNumber{821}{821}}
\noindent \gesperrt{Gerade}, d. endl. cont. Gr. auf ihr III, Kap. \Go{lie-tg-III-de-Kap-1}{1}. D. allg. proj. Gr. a. d. Ger. u. ihre Ugr. III, \Go{lie-tg-III-de-S-12}{12}---\Go{lie-tg-III-de-S-17}{17}. Satz über d. m. ihr gleichzusges. Gr. III, \Go{lie-tg-III-de-S-18}{18}, Best. aller trans. m. ihr glchzsg. Gr. v. PT. I, 491 f., all. m. ihr glchzsg. Gr. v. hom. BT. II, 353 ff., d. reellen u. d. reell. proj. Gr. a. d. Geraden III, \Go{lie-tg-III-de-S-369}{369} (vgl. Raum).

\noindent \gesperrt{Gestatten} (zulassen, invar. bleiben). E. Fct. gest. e. Trf. od. e. Gr. I, 95 f., e. inf. Trf. (eingl. Gr.) 96. E. Glsyst. (Mannigf.) gest. e. Trf. 98, 105, e. inf. Trf. (eingl. Gr.) I, 108, 135; II, 37 f.; I, 112 u. 114 Satz 3. begriffl. Deutung I, 135. E. vollst. Syst. gest. e. Trf. I, 137, e. inf. Trf. (eingl. Gr.) 139 ff., begriffl. Deutung 143. E. (lineare) Schaar v. inf. Trf. gest. e. inf. Trf. (eingl. Gr.) I, 249---252. E. Schaar v. Mann. gest. e. Trf. od. e. Gr. I, 459, Kriter. dafür 464, sie gest. e. inf. Trf. (eingl. Gr.) 466---468. Wie viele inf. Trf. e. geg. Gr. gest. e. geg. Schaar v. Mann. 474. E. Syst. v. Pfaffsch. Gl. od. e. Pfaffsch. Ausdr. gest. e. inf. Trf. (eingl. Gr.) 530---531. E. Syst. v. Diffgl. gest. e. Gr. I, 549 f., e. bel. Syst. v. lin. part. Diffgl. gest. e. inf. Trf. (eingl. Gr.) I, 550 f. Gest. e. Fct., Glsyst., Mann., vollst. Syst., Schaar v. inf. Trf. od. v. Mann., Syst. v. Pfaffsch. Gl. u. s. w. d. inf. Trf. $Xf$ und $Yf$, so gest. es auch d. inf. Trf.: $aXf + bYf$ u. $(XY)$: 97, 118, 144, 253, 469, 531.

\noindent \gesperrt{Gleichberechtigte} Ugr. e. $r$-gl. Gr. I, 280, d. gemeins. Trf. aller glber. Ugr. bilden e. inv. Ugr. 281, gleichber. Ugr. abgeb. i. d. $R_r$ d. endl. Trf. I, 280, im $R_{r-1}$ d. inf. Trf. III, \Go{lie-tg-III-de-S-673}{673}.

\noindent \gesperrt{Gleichungensysteme}, $q$-gliedr. II, 35. Vorauss. ü. ihre Form I, 108; II, 35. Best. all. Glsyst., d. e. inf. Trf. gest. I, 115---117, d. $q$ geg. inf. Trf. gest. I, 118---133. Klassific. dieser Glsyst. I, 120 u. 123. Best. all. Glsyst., d. e. $r$-gl. Gr. gest. I, Kap. 14, ohne Integr., wenn d. endl. Gl. d. Gr. bekannt sind I, 226. Sind blos d. inf. Trf. bekannt, so find. m. gew. inv. Glsyst. durch Determbild. I, 228, 239 f., 241 ff. Klassific. aller inv. Glsyst. 230. Best. d. übr. durch Integr. vollst. Syst. 237. Untersch. zw. d. Best. aller Glsyst., d. e. $r$-gl. Gr. gest., u. all. Glsyst., d. $r$ geg. inf. Trf. gest. 243 ff. (s. auch Pfaffsche Gl.).

\noindent \gesperrt{Gleichzusammengesetzt} $=$ holoedr. isom. I, 291, 293, b. Gr. v. BT. II, 302, 322, b. reell. Gr. III, \Go{lie-tg-III-de-S-364}{364}. Zw. gleichzusg. Gr. können stets e. solch. Form.
erh., dass s. d. Pargr. gemein haben
I, 414. Verschied. Defin. d. Glchzusgesetztseins I, 293, Uebereinst. beider Def. I, 418---420, III, \Go{lie-tg-III-de-S-763}{763}.

\noindent \gesperrt{Gliederzahl} e. endl. cont. Gr. I, 15, e. vollst. Syst. I, 85, e. Glsyst. II, 35, e. Fctgr. II, 180.

\noindent \gesperrt{Grundlegende} Diffgl. für e. $r$-gl. cont. Gr. $x'_i = f_i(x, a)$: I, Kap. 2, für d. $x'$ als Fct. d. $a$ I, 33, für d. $x$ als Fct. d. $a$ I, 43, Diffgl. zw. d. $x$ und $x'$ I, 44 f., neue Ableit. d. Diffgl. III, \Go{lie-tg-III-de-S-552}{552}---\Go{lie-tg-III-de-S-557}{557}, ihre begriffl. Deutung III, \Go{lie-tg-III-de-S-554}{554} ff. Gültigkeitsber. d. grundl. Diffgl. I, 40, 43, 45. Eigensch. d. Fct. $\xi_{ji}(x)$, $\psi_{jk}(a)$, $a_{jk}(a)$, $\vartheta_{jk}(a)$ I, 32, 34, 41; III, \Go{lie-tg-III-de-S-581}{581}. Bereiche, wo diese Fct. def. sind I, 35, 39, 40, 42. Integr. d. grundl. Diffgl. I, 67---72, III, \Go{lie-tg-III-de-S-558}{558}---\Go{lie-tg-III-de-S-561}{561}. Eigensch. e. Schaar v. $\infty^r$ Trf., d. d. grundl. Diffgl. genügt I, 72 Th. 9, 160, hinreich. Bed., damit e. solch. Sch. e. $r$-gl. Gr. bild. III, \Go{lie-tg-III-de-S-562}{562} u. \Go{lie-tg-III-de-S-791}{791} (s. adj. Gr. u. Pargr.).

\noindent \gesperrt{Gruppe} v. Trf., allg. Begr. (contin., discont., endl. cont., unendl. cont.) I, 3---6. Gr., d. aus discreten Schaaren von Trf. bestehen I, Kap. 18, III, \Go{lie-tg-III-de-S-575}{575}. D. Inbegriff all. Trf., d. e. Glsyst. (Mann.) od. e. Schaar v. Mann. inv. lassen, bildet e. Gr. I, 208, 465 (vgl. endl. cont. Gr.).

\noindent \gesperrt{\textbf{H}auptlösungen} e. lin. part. Diffgl. I, 83, e. vollst. Syst. I, 90.

\noindent \gesperrt{Hauptsatz} d. Grth. III, \Go{lie-tg-III-de-S-546}{546}, \Go{lie-tg-III-de-S-590}{590}.

\noindent \gesperrt{Helmholtzsche} Axiome s. Ax.

\noindent \gesperrt{Holoedrischer} Isom. s. gleichzusgs.

\noindent \gesperrt{Homogen} heisst e. Fct. v. $x_1 \allowbreak{}\ldots x_n,\allowbreak{} p_1 \allowbreak{}\ldots p_n$, wenn sie in d. $p$ hom. ist II, 213 (vgl. BT. u. Fctgr.).

\noindent \gesperrt{\textbf{I}dentische} Trf., ihre Existenz i. e. Gr. nicht v. vornh. sicher I, 22. Jede $r$-gl. Gr. kann a. e. Gr. m. d. id. Trf. abgeleitet werden I, 163, III, \Go{lie-tg-III-de-S-574}{574}. E. Gr. ohne id. Trf. I, 163 f.

\noindent \gesperrt{Identität} s. Jacobische. Allg. Id. zw. bilin. Symb. $|uv|$ II, 237; d. Id. für d. Symb. $\{uv\}$ b. char. Fct. II, 536. D. allg. hom. bilin. Symb., das e. solche Id. erfüllt III, \Go{lie-tg-III-de-S-604}{604}---\Go{lie-tg-III-de-S-606}{606}.

\noindent \gesperrt{Imprimitiv} s. primitiv.

\noindent \gesperrt{Imprimitivitätszerlegung} s. Zerlegung.

\noindent \gesperrt{Increment} s. Zuwachs.

\noindent \gesperrt{Infinitesimale} Trf., Begriff u. Form I, 53, d. Symb. f. e. inf. Trf. (ist blos bis a. e. const. Factor best.) I, 54. Unabhäng. d. Symb. v. d. Wahl d. Veränd. 56 f. Jede inf. Trf. erz. e. eingl. Gr. 55, s. ordn. jed. Punkt e. unendl.
\Folio{822}{Subject index}{lie-III-later}{\PrintNumber{822}{822}}kl. Strecke u. e. Richt. zu 58, hydrodyn. Deut. 59 f. Unabh. inf. Trf. 61. $r$ unabh. inf. Trf. best. e. Schaar v. $\infty^r$ endl. Trf. 65. Ausführ. e. eingl. Gr. auf e. inf. Trf. 141. Bezieh. zw. d. inf. Trf. e. $r$-gl. Gr. 150, das Bestehen d. Bez. ist nothw. u. hinr., dam. $r$ unabh. inf. Trf. e. $r$-gl. Gr. erz. I, 158, III, \Go{lie-tg-III-de-S-583}{583}---\Go{lie-tg-III-de-S-588}{588}, \Go{lie-tg-III-de-S-590}{590}---\Go{lie-tg-III-de-S-597}{597}, \Go{lie-tg-III-de-S-658}{658}---\Go{lie-tg-III-de-S-661}{661}, d. Const. $c_{iks}$ in diesen Bez. I, 170, III, \Go{lie-tg-III-de-S-598}{598} (s. Zusammens.). Enthält e. $r$-gl. Gr. d. inf. Trf. $Xf$ u. $Yf$, so enth. sie auch $aXf + bYf$ u. $(XY)$: I, 77, 151, III, \Go{lie-tg-III-de-S-576}{576} ff. Neue Ableit. der Bed. f. d. inf. Trf. e. $r$-gl. Gr. a. d. grdl. Dgl. III, \Go{lie-tg-III-de-S-578}{578}---\Go{lie-tg-III-de-S-581}{581}. Wann sind $r$ geg. unabh. inf. Trf. i. e. $r$-gl. G.
enth. III, \Go{lie-tg-III-de-S-583}{583}---\Go{lie-tg-III-de-S-588}{588}. Inf. Trf. versch. O. s. Ordn. Schaaren v. inf. Trf. s. Schaar. Abbild. d. inf. Trf. e. $r$-gl. Gr. a. d. Punkte e. ebenen $R_{r-1}$ I, 287, III, \Go{lie-tg-III-de-S-672}{672} f. \textit{Inf. proj. Trf.} I, 554 f.; i. hom. Form I, 579; d. b. ihn. inv. Fig. I, 580 ff., 585. Reduct. a. e. einfache Form I, 584. \textit{Infinit. BT.} Best. all. inf. BT. d. $R_{n+1}$ II, 250---252 (s. charakt. Fct.), Form ihres Symb. II, 252, unabh. inf. BT. II, 255. D. inf. BT. m. d. char. Fct. $W$ lässt d. Gl. $W = 0$ inv. 256. Infin. BT. i. d. $x, p$ 261, inf. BT., d. d. Ausdr. $dz - \Sigma p\,dx$ inv. lassen 258 ff., inf. hom. BT. 262 f., unabh. inf. hom. BT. 264. Sind $Af$ u. $Bf$ inf. BT. m. geg. char. Fct., so ist d. char. Fct. v. $(AB)$ zu best. \textbf{1)} b. hom. inf. BT. 266. \textbf{2)} b. inf. Trf., d. d. Ausdr. $dz - \Sigma p\,dx$ inv. lass. 270. \textbf{3)} b. inf. BT. i. $z, x, p$ II, 275, III, \Go{lie-tg-III-de-S-759}{759}. \textbf{4)} b. inf. Trf. v. d. Form $(\varphi f)_{xp}$ II, 270. Uebergang v. d. inf. BT. i. $z, x, p$ zu d. inf. hom. BT. u. umgek. II, 273, inf. PT. als inf. hom. BT. II, 265 (vgl. char. Fct., endl. cont. Gr.).

\noindent \gesperrt{Integrable} Gr. Definition III, \Go{lie-tg-III-de-S-679}{679}, Berechtig. d. Namens III, \Go{lie-tg-III-de-S-709}{709}. Krit. f. d. Integrab. III, \Go{lie-tg-III-de-S-680}{680} f. Eigensch. d. integr. Gr. I, 265---270. Integr. proj. Gr. III, \Go{lie-tg-III-de-S-681}{681}, I, 589, Th. 105. Zur Best. all. integr. proj. Gr. d. $R_n$ III, \Go{lie-tg-III-de-S-262}{262}. Charakt. Eigensch. d. nicht integr. Gr. III, \Go{lie-tg-III-de-S-757}{757} (vgl. Untergr.).

\noindent \gesperrt{Integralconoid} e. part. Diffgl. 1. O. III, \Go{lie-tg-III-de-S-341}{341}.

\noindent \gesperrt{Integralcurven} e. sim. Syst. I, 99.

\noindent \gesperrt{Integralfunctionen} e. sim. Syst. I, 83, e. Syst. v. tot. Diffgl. 92.

\noindent \gesperrt{Integralgleichungen}, vollst. Integr.-gl. e. sim. Syst. I, 82, e. unbeschr. integr. Syst. v. tot. Diffgl. 93.

\noindent \gesperrt{Integrationsprobleme} III, \Go{lie-tg-III-de-S-665}{665}, e. lin. part. Diffgl. 1. O., d. e. Gr. gest.
\Go{lie-tg-III-de-S-708}{708}. Reduct. a. d. einfachsten Hülfsgl. \Go{lie-tg-III-de-S-708}{708}---\Go{lie-tg-III-de-S-712}{712}.

\noindent \gesperrt{Intransitiv} s. transitiv. Jede intr. Gr. d. $R_n$ zerlegt d. $R_n$ in invar. Mann. I, 215 f. E. intr. Gr. d. $R_n$ transf. u. Umst. d. einzelnen inv. Mann. d. $R_n$ d. e. hol. isom. Gr. I, 310.

\noindent \gesperrt{Invariant} s. Fct., Glsyst., vollst. Syst., Pfaffsche Gl. Best. aller Trf., d. e. $r$-gl. Gr. inv. lassen I, 360 f. --- Inv. bleiben s. gestatten. --- \textit{Inv. Ugr.} e. $r$-gl. Gr. I, 260 f., 280. Beisp. v. inv. Ugr.: d. derivirten Gr. III, \Go{lie-tg-III-de-S-679}{679}, I, 261, Satz 6. D. Deriv. e. inv. Ugr. I, 262, Satz 7, III, \Go{lie-tg-III-de-S-679}{679}, andr. Beisp. I, 264 f., 307, 309 (s. auch gleichber. u. integr.). Bezieh. zw. zwei inv. Ugr. e. $r$-gl. Gr. I, 264. Wann giebt es e. inv. $(r - 1)$-gl. Ugr. I, 263, 577, III, \Go{lie-tg-III-de-S-692}{692}, \Go{lie-tg-III-de-S-756}{756}. Bild e. inv. Ugr. i. d. $R_r$ d. endl. Trf. I, 280, i. d. $R_{r-1}$ d. inf. Trf. III, \Go{lie-tg-III-de-S-673}{673}. D. inv. Ugr. liefern d. Zuss. aller m. d. $r$-gl. meroedr. isom. Gr. I, 300---305. Verhalten e. Figur, d. b. e. invar. Ugr. inv. bleibt, gegenüb. d. $r$-gl. Gr. I, 586, III, \Go{lie-tg-III-de-S-108}{108}. Allg. Sätze ü. d. Exist. inv. Ugr. III, \Go{lie-tg-III-de-S-688}{688}, \Go{lie-tg-III-de-S-691}{691}, \Go{lie-tg-III-de-S-694}{694}, \Go{lie-tg-III-de-S-697}{697}.

\noindent \gesperrt{Invariante} (absolute) e. Trf. u. e. Gr. I, 95 f., d. Inv. e. eingl. Gr. I, 97. D. Inv. e. $r$-gl. Gr. 215, ihre Best. ohne Integr., wenn d. endl. Gl. d. Gr. geg. sind 218. Invarianten e. Fctsyst. gegüb. BT. II, 178. Invar. mehr. Punkte, s. Punkt.

\noindent \gesperrt{Invariantentheorie} d. BT. II, 176 ff.

\noindent \gesperrt{Inverse}, d. inv. Trf. e. Trf. I, 2. D. z. d. Trf. e. Gr. inv. Trf. bilden e. Gr. I, 19. D. Exist. paarw. inv. Trf. i. e. Gr. nicht v. vornh. sicher 22. D. inv. Trf. d. Trf. e. eingl. Gr. i. d. kan. Form 52 f. (s. endl. cont. Gr.).

\noindent \gesperrt{Involution}, i. Invol. liegen u. Involsyst. II, 97. Eigensch. e. $(n + 1)$-gl. Involsyst. i. $z, x, p$ II, 97 f., jedes solche Involsyst. best. e. BT. 124. Jedes $m$-gl. Involsyst. in $x, p$ best. e. $m$-gl. vollst. Syst. 174. E. Invols. i. $2n$ Ver. $x, p$ ist höchstens $n$-gliedrig 176.

\noindent \gesperrt{Irreducible u. reducible} Gr. v. BT. II, 369. Kriterien für d. Reducib. \textbf{1)} b. Gr. v. hom. BT. II, 371---376. \textbf{2)} b. Gr. v. BT. i. $z, x, p$ 376 f. \textbf{3)} b. Gr., d. d. Ausdr. $dz - \Sigma p\,dx$ inv. lass. 377. \textbf{4)} b. Gr. v. reell. BT. III, \Go{lie-tg-III-de-S-384}{384}. --- Kriterien f. d. Irred. e. Gr. v. BT. d. Eb. II, 390---393, irred. Gr. v. BT. d. Eb. als Gr. v. PT. d. $R_3$ 394 f., d. inf. Trf. 1. O., d. e. solche Gr. enth. 410 f. Es giebt nur 3 solche Gr. 433 Th. 69 (s. Diffgl.). Neue Form d. Gr. (Gr. v. BT., d. Kreise i. Kr. überf.) 440---442. Als Gr. v.
\Folio{823}{Subject index}{lie-III-later}{\PrintNumber{823}{823}}PT. d. $R_3$ ist nur eine v. ihn. prim. 445, d. 10-gl. ist einf. 437. Ihre Ueberf. i. proj. Gr. d. $R_3$ 445 (s. lin. Compl.). Gew. irr. Gr. v. BT. d. $R_{n+1}$ II, Kap. 25, ihre Defin. II. 470 f.,
ihre inf. Trf. 1. O. 475, ihre char. Fct. 479 f., 483. Es giebt nur drei: 513, d. b. ihn. inv. Syst. v. Diffgl. v. niedr. O. 516. Neue Form d. Gr. 517, inv. Schaaren v. Element-$M_n$ b. diesen neuen Gr. 518 f. Nur eine d. gef. Gr. ist einf. u. als Gr. v. PT. d. $R_{2n+1}$ prim. 521, 501, 505, 513. D. Gr. lassen sich i. proj. Gr. d. $R_{2n+1}$ überführen II, 522 (s. lin. Compl.). --- d. allg. proj. Gr. d. Eb. ist dch. imag. BT. m. e. reellen irred. Gr. v. BT. d. Eb. ähnl. III, \Go{lie-tg-III-de-S-384}{384} f., \Go{lie-tg-III-de-S-761}{761}. E. 14-gl. irr. Gr. v. BT. d. $R_3$ III, \Go{lie-tg-III-de-S-763}{763}.

\noindent \gesperrt{Isolirte} Punktfiguren III, \Go{lie-tg-III-de-S-108}{108}.

\noindent \gesperrt{Isomorph} s. Isomorphismus u. gleichzusges. Zw. Gr. sind isom. a. ein. bezog. I, 293. Zu jed. Gr. giebt es eine isom. lin. hom. Gr. I, 294 (vgl. inv. Ugr., primitiv, Mann., Schaar).

\noindent \gesperrt{Isomorphismus} \textbf{1)} holoedr. s. gleichzusges. 2) meroedr. I, 292 f. u. III, \Go{lie-tg-III-de-S-701}{701} Anm. Verschied. Defin. d. meroedr. Is. I, 293. Uebereinst. beid. Defin. I, 420---424, III, \Go{lie-tg-III-de-S-661}{661} f. Best. all. Zuss., d. e. mit e. geg. $r$-gl. Gr. mero. isom. Gr. haben kann I, 300---305. Bezieht m. e. $(r - q)$-gl. Gr. isom. a. e. $r$-gl. isom.,
so entspr. e. gew. inv. Ugr. d. $r$-gl. d. id. Trf. I, 303, jeder (inv.) Ugr. d. $r$-gl. entspr. e. (inv.) Ugr. d. $(r - q)$-gl. I, 302 f.

\noindent \gesperrt{\textbf{J}acobische} Identität, \textbf{1)} d. specielle zw. inf. PT. I, 94, ihre begr. Deutung III, \Go{lie-tg-III-de-S-757}{757}. \textbf{2)} d. allg. zw. Fct. der $x, p$ II, 171 ff., ihr Ursprung i. d. Th. d. inf. BT. II, 270, ihre begr. Deutung II, 278---280. Tragweite d. Jac. Id. III, \Go{lie-tg-III-de-S-604}{604}---\Go{lie-tg-III-de-S-606}{606} (vgl. Ident.).

\noindent \gesperrt{\textbf{K}anonische} Form d. endl. Gl. e. $r$-gl. Gr. I, 171, sie ist eind. best. III, \Go{lie-tg-III-de-S-609}{609}. Red. d. endl. Gl. e. $r$-gl. Gr. a. d. kan. F. III, Kap. \Go{lie-tg-III-de-Kap-26}{26}. D. Probl. kommt a. d. Integr. e. sim. Syst. hinaus III, \Go{lie-tg-III-de-S-611}{611}, v. dem m. gew. Integralgl. kennt \Go{lie-tg-III-de-S-612}{612} f. Wann d. Probl. ohne Integr. lösbar ist \Go{lie-tg-III-de-S-614}{614}. Eigensch. d. bekannt. Integrgl. \Go{lie-tg-III-de-S-614}{614}---\Go{lie-tg-III-de-S-618}{618}, Zurückführ. a. Quadraturen \Go{lie-tg-III-de-S-618}{618}---\Go{lie-tg-III-de-S-624}{624} (vgl. asyst.; adj. Gr.; Pargr.). Kanon. Form e. Fctgr. II, 194. Red. d. Fctgr. a. d. kan. Form II, 194---197. K. F. e. hom. Fctgr. II, 220, Red. a. d. k. F. 221---224.

\noindent \gesperrt{Kanonische} (homogene) Fctgr. II, 198, 224. Jede $r$-gl. k. (hom.) Fctgr.
i. $2n$ Ver. $x, p$ gehört $2n$-gl. k. (hom.) Fctgr. an II, 203, 225 f.

\noindent \gesperrt{Kanonische} Pargr. s. Pargr.

\noindent \gesperrt{Klammersymbol, -operation, -ausdruck} b. inf. PT. I, 94. Unabh. d. Klammausdr. v. d. Wahl d. Veränd. I, 84, d. eckige Kl. $[uv]$ II, 88, das allg. Klammersymb. $(uv)_{xp}$ II, 100. Verhalten v. $[uv]_{zxp}$ b. BT. i. $z, x, p$ II, 123. Verh. v. $(uv)_{xp}$ b. BT. i. $x, p$ II, 131. Uebergang v. $(\ )$ zu $[\ ]$ II, 143 f. D. Symb. $\{uv\}$ II, 320, d. Symb. $|uv|$ II, 235, 335. Klammersymb. als Multiplicationsop. III, \Go{lie-tg-III-de-S-749}{749}, \Go{lie-tg-III-de-S-752}{752}.

\noindent \gesperrt{Kleinste} b. e. Gr. inv. Mann., d. e. Punkt angehört I, 224 f.

\noindent \gesperrt{Krümmungsmass} s. Riemannsches.

\noindent \gesperrt{\textbf{L}agen}, d. e. Mann. b. e. $r$-gl. Gr. annimmt I 480 f.,
d. Trff. d. Gr., d. eine dieser Lagen i. e. andr. überf. 481. Zahl d. Lagen I, 482. D. Inbegr. d. Lag. wird d. e. isom. Gr. trf., deren Gliederzahl zu best. ist I, 483.

\noindent \gesperrt{Linear abgeleitet}, e. inf. Trf. ist aus and. lin. abg. I, 61.

\noindent \gesperrt{Lineare Gruppe}, d. allg. l., d. spec. l., d. allg. l. hom., d. spec. l. hom. I, 556 f., d. inv. Ugr. d. Gr. I, 560---562. Best. d. lin. Gr. i. $R_n$ I, 570 f., d. lin. Gr. d. $R_n$, d. d. unendl. fern. Ebene ebens. trf., wie d. allg. lin. Gr. I, 574, gew. Ugr. d. allg. l. u. d. spec. lin. Gr. d. $R_n$ III, \Go{lie-tg-III-de-S-269}{269}, \Go{lie-tg-III-de-S-271}{271}. Best. d. lin. hom. Gr. d. $R_n$ I, 574 ff. Jede $r$-gl. Gr. d. $R_n$ ordn. jed. P. e. gew. lin. hom. Gr. zu I, 603, Verh. dies. Gr. b. Einf. neu. Ver. 602. Lin. hom. inf. Trf. I, 580 f., Red. a. e. Normalf. 584 f., lin. hom. Gr., d. ebensoviele unabh. alg. Inv. haben als s. unabh. Inv. haben III, \Go{lie-tg-III-de-S-802}{802} (vgl. Ebene, Raum, algebr.).

\noindent \gesperrt{Linearer Complex}, d. proj. Gr. e. lin. Compl. i. $R_3$ II, 446 ff., ihre grösst. Ugr. II, 455, Meth. z. Best. all. ihr. Ugr. III, \Go{lie-tg-III-de-S-258}{258}---\Go{lie-tg-III-de-S-262}{262}. Best. all. ihr. Ugr. III, \Go{lie-tg-III-de-S-810}{810}. Alle Gr. v. PT. i. mögl. wen. Ver., d. m. ihr glchzusg. sind (s. conf. Gr.) II, 460, d. proj. Gr. e. Ger. i. $R_3$ als Ausartung d. Gr. d. lin. Compl. III, \Go{lie-tg-III-de-S-247}{247}. D. proj. Gr. d. lin. C. i. $R_{2n+1}$ II, 522, III, \Go{lie-tg-III-de-S-295}{295}, ihre grösst. Ugr. III, \Go{lie-tg-III-de-S-778}{778}.

\noindent \gesperrt{Linienelement} $=$ Punkt m. zugeordn. Richt. I, 525. Wie d. Linel. d. $R_n$ b. e. Gr. d. $R_n$ trf. werden I, 525, wie die Linel. d. e. festgeh. Punkt trf. w. I, 601. --- Linel. i. d. Ebene II, 4, d. Linel. e.
\Folio{824}{Subject index}{lie-III-later}{\PrintNumber{824}{824}}Punktes od. e. Curve i. d. Eb. II, 12. D. Linel. d. Eb. als Punkte i. $R_3$ II, 393 f. Jedes Linel. d. Eb. best. e. gew. inf. proj. Trf. III, \Go{lie-tg-III-de-S-89}{89} ff.

\noindent \gesperrt{\textbf{M}annigfaltigkeiten}, d. inf. Trf. gest. I, 133---136 (vgl. Glsyst.). Gest. e. Mann. e. $r$-gl. Gr., so werd. ihre Pkt. d. e. isom. Gr. trf., d. endl. u. d. inf. Trf. d. Gr. I, 233 f., 308 (vgl. Lage u. Schaar). Mannigfalt. 2. Gr. s. proj. Gr.

\noindent \gesperrt{Meroedrisch} s. Isomorphismus.

\noindent \gesperrt{Monodromieaxiom}, d. Helmholtzsche III, \Go{lie-tg-III-de-S-439}{439}. e. Gr. d. $R_3$, d. d. Mon. erfüllt, nicht ab. d. übr. Hschen Ax. III, \Go{lie-tg-III-de-S-457}{457} bis \Go{lie-tg-III-de-S-460}{460}, \Go{lie-tg-III-de-S-468}{468}. D. Mon. ist überfl. \Go{lie-tg-III-de-S-469}{469} f. D. Bew. Kleins dafür ist unrichtig \Go{lie-tg-III-de-S-528}{528} f.

\noindent \gesperrt{\textbf{N}ichtanalytische} Gr. s. reelle.

\noindent \gesperrt{Nichteukl.} Bew. s. Eukl. Alle Gr. v. nichteukl. Bew. i. $R_3$ III, Kap. \Go{lie-tg-III-de-Kap-10}{10}. Gruppenth. Charakt. d. beiden Art. v. nichteukl. Bew. i. $R_3$ III, \Go{lie-tg-III-de-S-538}{538}.

\noindent \gesperrt{Normalreihen} v. Ugr. e. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-704}{704}, Sätze über sie \Go{lie-tg-III-de-S-704}{704}, \Go{lie-tg-III-de-S-765}{765}.

\noindent \gesperrt{Normirung} d. inf. Trf. $k$-ter O. e. endl. cont. Gr. I, 610, d. char. Fct. e. Gr. v. BT. II, 547.

\noindent \gesperrt{\textbf{O}perationen}, Gr. v. O. I, 26, III, \Go{lie-tg-III-de-S-671}{671}.

\noindent \gesperrt{Ordnung} e. inf. Trf. i. d. Umg. e. P. I, 191. Maximum d. Ordn. i. e. endl. cont. Gr. I, 191, 606. Wieviele unabh. inf. Trf. 1. u. höh. O. enth. e. endl. cont. Gr. i. d. Umg. e. P. 199 f. D. inf. Trf. $k$-ter u. höherer O. erz. e. Ugr. 205, 263 f., d. inf. Trf. 1. O. best., wie d. Linel. durch e. festgeh. P. trf. werden 601.

\noindent \gesperrt{\textbf{P}arameter}, Einführ. neuer Par. i. e. $r$-gl. Gr. I, 23.

\noindent \gesperrt{Parametergruppe}, d. erste Pargr. e. $r$-gl. Gr. I, 402---404, III, \Go{lie-tg-III-de-S-638}{638} f. Ihre grundl. Diffgl. u. ihre inf. Trf. I, 405 f., s. ist m. d. $r$gl.
Gr. glchzgs. 407. Best. d. endl. Gl. d. Pargr. aus ihren inf. Trf. 411. Wie ändert sich d. Pargr. b. Einf. neuer Par. 411 f. Zwei Gr., d. d. Pargr. gemein haben, könn. d. Einf. neu. Par. glchz. a. d. kan. Form.
gebr. w. u. sind dah. glchzusgs. 417, d. rec. Gr. d. ersten Pargr. ist d. zweite Pargr. I, 428, III, \Go{lie-tg-III-de-S-638}{638} f. Bildung d. inf. Trf. beid. Pargr. a. d. endl. Gl. e. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-639}{639}---\Go{lie-tg-III-de-S-642}{642}. D. Pargr., d. z. d. kan. Form d. endl. Gl
e. $r$-gl. Gr. geh., heissen kan. Pargr. III, \Go{lie-tg-III-de-S-656}{656} f. Berechnung d. inf. Trf. d. beid. kan. Pargr., sie sind d. d. Zuss. d. betr. Gr. best. III, \Go{lie-tg-III-de-S-642}{642}---\Go{lie-tg-III-de-S-655}{655}, Form d. inf. Trf. \Go{lie-tg-III-de-S-651}{651}, \Go{lie-tg-III-de-S-654}{654}, gew. Potr. f.
d. inf. Trf. d. kan. Pargr. III, \Go{lie-tg-III-de-S-795}{795} f., Quot. best. conv. Potr. III, \Go{lie-tg-III-de-S-794}{794} f., d. Nullstellen d. gemeins. Nenn. dieser Quot. III, \Go{lie-tg-III-de-S-760}{760}. Andre Meth. z. Berechn. d. inf. Trf. e. Pargr., d. zu e. $r$-gl. Gr. v. geg. Zuss. geh. III, \Go{lie-tg-III-de-S-803}{803} ff.

\noindent \gesperrt{Pfaffsche} Gl. u. Ausdr. I, 529 (s. gestatten). E. Glsyst. genügt e. Pf. Gl. II, 12 f., 40---44. D. Glsyst., d. der Pf. Gl. $dz - \Sigma p\,dx = 0$ gen. II, 78---83, d. d. Gl. $\Sigma p\,dx = 0$ gen. II, 83 f. Zusammenh. zw. beid. u. begriffl. Deut. d. Zush. 85 f. Eigensch. d. $(n + 1)$-gl. Glsyst. i. $z, x, p$, d. d. Gl. $dz - \Sigma p\,dx = 0$ gen. (Element.-$M_n$
d. $R_{n+1}$) 88---96, Eig. d. $n$-gl. Glsyst., d. d. Gl. $\Sigma p\,dx = 0$ gen. 101. Es giebt nur 1 Pf. Gl., der alle Element-$M_1$ d. Eb. genügen II, 15, entspr. i. $R_3$ u. i. $R_{n+1}$ 61, 157. Infin. Trf., d. d. Gl. $dz - \Sigma p\,dx = 0$, d. Ausdr. $dz - \Sigma p\,dx$ u. d. Ausdr. $\Sigma p\,dx$ inv. lass. s. inf. BT. Geom. Deut. d. Gl. $dz - y\,dx = 0$ i. $R_3$: II, 394, d. Gl. $dz - \Sigma y\,dx = 0$ i. $R_{2n+1}$: 466. Syst. v. 2 Pf. Gl. i. $R_4$ III, \Go{lie-tg-III-de-S-761}{761} f.

\noindent \gesperrt{Poissonsches} Theorem II, 173, Verallg. 281 f.

\noindent \gesperrt{Polargr.} s. recipr. Fctgr.

\noindent \gesperrt{Primitiv u. imprimitiv}, jede impr. Gr. d. $R_n$ best. e. inv. Zerlegung d. $R_n$: I, 220 f. Zu jed. impr. Gr. gehört e. isom. (verkürzt.) Gr. I, 222, 307. Best. all. inv. Zerleg. b. e. trans. Gr., Best. all. prim. Gr. v. geg. Zuss. 522. Primitivität b. Gr. v. hom. BT. II, 305 f., b. Gr. v. BT. i. $z, x, p$ II, 322. Kriterien f. d. Primit. e. Gr. v. PT. d. Ebene III, \Go{lie-tg-III-de-S-30}{30}---\Go{lie-tg-III-de-S-34}{34}. Obere Gränze f. d. Gliederz. d. endl. cont. prim. Gr. d. $R_n$ III, \Go{lie-tg-III-de-S-313}{313}. Prim. u. impr. \textit{reelle} Gr. III, \Go{lie-tg-III-de-S-363}{363}, reell prim. Gr. III, \Go{lie-tg-III-de-S-473}{473}. Satz üb. d. Imprim. gew. Gr. d. $R_4$ III, \Go{lie-tg-III-de-S-762}{762}.

\noindent \gesperrt{Projektive} Gr., d. allg. d. $R_n$ I, 554, ihre inf. Trf. u. ihre Zuss. 555, sie lässt sich hol. isom. auf sich beziehen 555, 569, sie ist einf. 560. Ihre grössten Ugr. I, 569, III, \Go{lie-tg-III-de-S-279}{279}, Th. 16. Darstell. proj. Gr. d. $R_n$ i. homog. Coord. I, 578 ff. Wie entscheidet man, ob e. proj. Gr. dch. nichtproj. Trf. i. e. proj. Gr. übergeh. kann? III, \Go{lie-tg-III-de-S-284}{284}, Anw. a. d. allg. proj. Gr. d. $R_n$ III, \Go{lie-tg-III-de-S-285}{285}---\Go{lie-tg-III-de-S-288}{288}. D. proj. Gr. e. Mann. \Go{lie-tg-III-de-S-2}{2}. Gr. i. $R_n$ (vgl. conf. Gr.) III, \Go{lie-tg-III-de-S-292}{292}, \Go{lie-tg-III-de-S-334}{334}, \Go{lie-tg-III-de-S-353}{353} f., wann sie einf. ist \Go{lie-tg-III-de-S-357}{357}, ihre grösst. Ugr. III, \Go{lie-tg-III-de-S-809}{809}, sie steckt i. kein. gröss. cont. Ugr. d. allg. proj. Gr. \Go{lie-tg-III-de-S-357}{357} f., sie steckt nur i. \Go{lie-tg-III-de-S-2}{2} endl. cont. Gr. d. $R_n$, i. d. allg. proj. u. i. ein., d.
\Folio{825}{Subject index}{lie-III-later}{\PrintNumber{825}{825}}\noindent m. d. conf. Gr. ähnl. ist III, \Go{lie-tg-III-de-S-354}{354}, \Go{lie-tg-III-de-S-359}{359} (vgl. freie Bewegl., Ebene u. Raum). Proj. Gr., i. denen jed. endl. Trf. v. e. inf. Trf. d. Gr. erz. ist \Go{lie-tg-III-de-S-762}{762}. Gr., d. aus all. proj. Trf. best., d. m. d. Trf. e. proj. Gr. vert. sind \Go{lie-tg-III-de-S-779}{779} (s. auch Gerade, Ebene, Raum). Proj. Gr. v. geg. Zusamms. III, \Go{lie-tg-III-de-S-785}{785}---\Go{lie-tg-III-de-S-788}{788}.

\noindent \gesperrt{Pseudogerade} b. gew. Gr. d. $R_4$ III, \Go{lie-tg-III-de-S-518}{518}, d. $R_n$ \Go{lie-tg-III-de-S-522}{522}.

\noindent \gesperrt{Pseudokugeln} b. gew. Gr. d. $R_3$ III, \Go{lie-tg-III-de-S-402}{402}, \Go{lie-tg-III-de-S-507}{507}. d. $R_4$ u. $R_n$ \Go{lie-tg-III-de-S-516}{516}, \Go{lie-tg-III-de-S-521}{521}. Bezieh. zw. d. Punkt. ein. Pseudokugel u. d. Linienel. dch. ihr Mittelp. \Go{lie-tg-III-de-S-459}{459} f., \Go{lie-tg-III-de-S-542}{542} f.

\noindent \gesperrt{Punkt}, nur solch. P. w. betr., i. den. s. alle inf. Trf. d. $r$-gl. Gr. regulär verh. I, 171, dagegen brauch. s. d. Coeff. i. d. aufgel. Defingl. nicht regul. zu verh. 189, 198. Punkte v. allg. Lage gegüb. e. $r$-gl. Gr. 203, 498. Best. all. inf. Trf. e. $r$-gl. Gr., d. e. P. inv. lass. 201---203. Diese inf. Trf. erz. e. Ugr. 205, Satz 2. Invar. e. P. u. mehrerer P. gegüb. e. $r$-gl. Gr. 216, 218---220 (s. wesentl.). B. e. $r$-gl. Gr. v. PT. d. $R_n$ hab. $n + 3$ P. immer e. Invar. III, \Go{lie-tg-III-de-S-301}{301} (vgl. transitiv), ab. alle Inv. v. belieb. viel. P. lassen sich d. d. Inv. v. Syst. v. je $r$ P. ausdr. III, \Go{lie-tg-III-de-S-297}{297}. Gr. v. PT. d. $R_3$, b. den. \Go{lie-tg-III-de-S-2}{2} P. nur \Go{lie-tg-III-de-S-1}{1} Inv. haben u. mehr als \Go{lie-tg-III-de-S-2}{2} P. keine wes. Inv. III, Kap. \Go{lie-tg-III-de-Kap-20}{20}, d. Pseudokugeln e. solch. Gr. III, \Go{lie-tg-III-de-S-402}{402}. Darst. d. endl. Gl. e. solch. Gr. d. d. Inv. v. Ppaaren \Go{lie-tg-III-de-S-404}{404}. Char. Eig. d. Gr. \Go{lie-tg-III-de-S-405}{405}, \Go{lie-tg-III-de-S-408}{408}, \Go{lie-tg-III-de-S-409}{409}. Wann haben \Go{lie-tg-III-de-S-2}{2} P. b. e. sechsgl. Gr. d. $R_3$ \Go{lie-tg-III-de-S-1}{1} u. nur \Go{lie-tg-III-de-S-1}{1} Inv. \Go{lie-tg-III-de-S-406}{406}. D. prim. unt. d. ges. Gr. \Go{lie-tg-III-de-S-410}{410} f. Klassif. d. impr. \Go{lie-tg-III-de-S-411}{411}---\Go{lie-tg-III-de-S-413}{413}, ihre Best. \Go{lie-tg-III-de-S-414}{414}---\Go{lie-tg-III-de-S-425}{425}. Tabelle aller d. Gr. \Go{lie-tg-III-de-S-426}{426}. Erled. d. Probl. f. reelle Gr. d. $R_3$ \Go{lie-tg-III-de-S-427}{427}---\Go{lie-tg-III-de-S-433}{433}. Tab. d. reell. Gr. \Go{lie-tg-III-de-S-433}{433} f. Welche unt. d. Gr. können i. proj. übergeführt w. \Go{lie-tg-III-de-S-426}{426} f., \Go{lie-tg-III-de-S-538}{538}---\Go{lie-tg-III-de-S-542}{542}, d. entspr. Gr. i. d. Ebene \Go{lie-tg-III-de-S-435}{435}---\Go{lie-tg-III-de-S-437}{437}. --- Haben \Go{lie-tg-III-de-S-2}{2} endl. entfernte P. b. e. Gr. v. PT. e. Inv., so auch \Go{lie-tg-III-de-S-2}{2} unendl. benachb. \Go{lie-tg-III-de-S-500}{500}, Kriterium f. d. Existenz e. Inv. v. \Go{lie-tg-III-de-S-2}{2} unendl. benachb. P. \Go{lie-tg-III-de-S-503}{503} f., wenn eine hom. Inv. 1. O. exist. soll \Go{lie-tg-III-de-S-504}{504} f. (vgl. Bogenel.).

\noindent \gesperrt{\textbf{R}ang}, e. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-773}{773}, d. Gr. v. Range Null \Go{lie-tg-III-de-S-774}{774} f.

\noindent \gesperrt{Rationale Raumcurven} 3. O. i. $R_3$. Ihre proj. Gr. als Ugr. d. Gr. d. lin. Compl. II, 451, III, \Go{lie-tg-III-de-S-259}{259}. Eigensch. ihrer proj. Gr. III, \Go{lie-tg-III-de-S-187}{187}---\Go{lie-tg-III-de-S-190}{190}. D. proj. Gr. e. rat. Curve $n$-ter O. i. $R_n$ III, \Go{lie-tg-III-de-S-187}{187}.

\noindent \gesperrt{Raum}, der gewöhnl. 1) \textit{alle lin. hom. Gr. d. $R_3$} III, Kap. \Go{lie-tg-III-de-Kap-6}{6}, Tabelle III, \Go{lie-tg-III-de-S-116}{116}---\Go{lie-tg-III-de-S-119}{119}. 2) \textit{endl. cont. Gr. v. PT.} d. $R_3$. a) d. primit., mögl. Fälle III, \Go{lie-tg-III-de-S-123}{123} f., ihre Best. \Go{lie-tg-III-de-S-124}{124}---\Go{lie-tg-III-de-S-137}{137}, Zusammenst. \Go{lie-tg-III-de-S-139}{139} f., d. einf. unt. ihn. \Go{lie-tg-III-de-S-140}{140}. b) imprim. $\alpha$) Gr. m. e. inv. Schaar v. $\infty^1$ Flächen, d. sich nicht in e. inv. Schaar v. $\infty^2$ Curv. zerlegen lässt \Go{lie-tg-III-de-S-142}{142}---\Go{lie-tg-III-de-S-154}{154}. $\beta$) Gr. m. e. inv. Schaar v. $\infty^2$ Curv., d. sich nicht i. e. inv. Sch. v. $\infty^1$ Fl. anordnen lässt \Go{lie-tg-III-de-S-154}{154}---\Go{lie-tg-III-de-S-170}{170}. $\gamma$) d. übrigen \Go{lie-tg-III-de-S-170}{170}---\Go{lie-tg-III-de-S-178}{178} (vgl. Punkt). 3) \textit{d. proj. Gr. d. $R_3$} a) solche, d. e. Curv. od. e. Fläche inv. lassen u. dad. defin. sind III, Kap. \Go{lie-tg-III-de-Kap-9}{9}. b) d. proj. Gr. d. Fl. \Go{lie-tg-III-de-S-2}{2}. Gr. (Gr. d. nichteukl. Bew.) III, Kap. \Go{lie-tg-III-de-Kap-10}{10}, Tabelle ihr. Ugr. \Go{lie-tg-III-de-S-203}{203} f., d. b. ihr inv. Schaar. v. $\infty^4$ Curv. \Go{lie-tg-III-de-S-206}{206} f., d. Ugr. e. m. ihr zushäng. 7-gl. hom. Gr. d. $R_4$ \Go{lie-tg-III-de-S-207}{207} ff. c) d. Gr. d. Eukl. Bew. u. Aehnltrf. III, Kap. \Go{lie-tg-III-de-Kap-11}{11}, Tabelle ihr. Ugr. \Go{lie-tg-III-de-S-214}{214}---\Go{lie-tg-III-de-S-217}{217}, Curven u. Fl., d. b. ihr gerade $\infty^4$ Lagen ann. \Go{lie-tg-III-de-S-220}{220} ff. Curven, d. b. d. Gr. d. Eukl. Bew. gerade $\infty^4$ Lag. annehmen \Go{lie-tg-III-de-S-223}{223}. d) Best. d. prim. proj. Gr. d. $R_3$ III, \Go{lie-tg-III-de-S-224}{224}---\Go{lie-tg-III-de-S-232}{232}, Zusammst. \Go{lie-tg-III-de-S-226}{226} f., allg. Satz üb. d. proj. Gr. d. $R_3$ \Go{lie-tg-III-de-S-235}{235}. e) d. impr. proj. Gr. d. $R_3$, allg. Eigensch. \Go{lie-tg-III-de-S-232}{232}---\Go{lie-tg-III-de-S-234}{234}, alle, d. keine ebene Mann. inv. lassen \Go{lie-tg-III-de-S-236}{236}, d. e. Ebene od. Gerade inv. lassen \Go{lie-tg-III-de-S-237}{237}---\Go{lie-tg-III-de-S-246}{246}, \Go{lie-tg-III-de-S-247}{247}---\Go{lie-tg-III-de-S-258}{258}.

\noindent \gesperrt{Raum} v. $n$ \gesperrt{Dimens.} Zur Best. all. proj. Gr. d. $R_n$, d. e. eb. Mann. inv. lass. 262 (vgl. proj. Gr., Aehnlichktrf., transitiv).

\noindent \gesperrt{Reciproke} Fctgr. (Polargr.) II, 184 f., b. e. hom. Fctgr. 217. Begriffl. Deut. d. Polargr. 260.

\noindent \gesperrt{Reciproke} einf. trans. Gr. Kennt man d. inf. Trf. zweier solcher Gr., so kann man durch Quadr. d. endl. Gl. beider Gr. i. d. kan. Form finden III, \Go{lie-tg-III-de-S-634}{634}, rec. einf. tr. lin. hom. u. proj. Gr. III, \Go{lie-tg-III-de-S-779}{779} f. (vgl. einf. trans.). \textit{Reciproke Fctgr.} (Polargr.) II, 184 f., b. e. hom. Fctgr. II, 217. Begriffl. Deut. d. Polargr. II, 260 (s. Fctgr.).

\noindent \gesperrt{Reciproke Radien}, d. Gr. d. r. R., s. conforme Gr.

\noindent \gesperrt{Reducibel.} s. irreducibel.

\noindent \gesperrt{Reelle} Gr. 1) analytische III, \Go{lie-tg-III-de-S-360}{360}---\Go{lie-tg-III-de-S-365}{365}. 2) nicht analyt. III, \Go{lie-tg-III-de-S-365}{365}---\Go{lie-tg-III-de-S-368}{368}. Unt. gew. Bed. ist jede trans. reelle nichtan. Gr. m. e. reellen analyt. ähnl. \Go{lie-tg-III-de-S-366}{366}, \Go{lie-tg-III-de-S-792}{792} (vgl. Gerade, Ebene, Raum, proj. Gr., prim., irred.).

\noindent \gesperrt{Reihenentwickelungen} f. d. inf. Trf. e. Gr. I, 189 f. (s. Ordnung). Rechnen m. d. Reihentw.: d. Glieder niedr. O. i. $(XY)$ sind durch d. Gl. niedr. O. i. $Xf$ u. $Yf$ bestimmt I, 193. Verhalten d. Gl. niedr. O. b. Einführ. neu. Ver. 196 f.

\Folio{826}{Subject index}{lie-III-later}{\PrintNumber{826}{826}}
\noindent \gesperrt{Reihenentw.} f. d. char. Fct. inf. BT. i. d. Umgebung v. $z = x_\nu = y_\nu = 0$ II, 524 ff., i. d. Umg. e. bel. Werthsyst. II, 535. D. Gl. niedr. Stufe i. d. char. Fct. $\{uv\}$ sind durch die Gl. niedr. Stufe i. $u$, $v$ best. II, 527. Verh. d. Gl. niedr. Stufe b. Ausf. e. endl. BT. II, 527---531.

\noindent \gesperrt{Repräsentant} e. Typus v. Gr. od. Ugr. I, 435, 281.

\noindent \gesperrt{Richtung}, d. e. einf. Trf. od. e. lin. part. Diffgl. e. Punkt zuordn. I, 58, 101. unabh. Richt. i. e. Punkt 102, 106. $q$ unabh. lin. part. D. best. i. jed. P. e. eb. Bündel von $\infty^{q-1}$ Richt. 102 f. Wieviele unabh. Richt. ordn. e. $r$-gl. Gr. e. Punkt zu 200 ff. D. Zahl dies. unabh. Richt. i. e. Punkte v. allg. Lage entsch. üb. Trans. u. Intrans. 217.

\noindent \gesperrt{Riemannsches} od. \gesperrt{Riemann-Helmholtzsches Problem} III, \Go{lie-tg-III-de-S-397}{397}, \Go{lie-tg-III-de-S-535}{535}. Lösung d. Pr. dch. Axiome im Infin. III, Kap. \Go{lie-tg-III-de-Kap-22}{22}, d. Axiome i. Endl. III, Kap. \Go{lie-tg-III-de-Kap-23}{23} (s. Axiome u. freie Bewegl.). Nutzen d. Erled. d. Probl. III, \Go{lie-tg-III-de-S-536}{536} f. \gesperrt{Riemannsches Krümmungsmass} e. $R_n$ m. beständig pos. quadrat. Bogenel. III, \Go{lie-tg-III-de-S-486}{486}, \Go{lie-tg-III-de-S-489}{489}. Räume m. const. Riem. Krümmungsm. III, \Go{lie-tg-III-de-S-489}{489} f.

\noindent \gesperrt{\textbf{S}chaar} 1) (lineare) \textit{Schaar v. inf. Trf.:} Kriter. f. d. Invarianz d. Schaar $\Sigma e_k X_k f$ b. e. Trf. I, 246, b. e. eingl. Gr. 249---252, b. e. inf. Trf. 250. Best. d. eingl. Gr., durch d. $e_1 \ldots e_r$ trf. werden 253. Gleichz. bleibt auch d. Sch. d. eingl. Gr. $\Sigma e_k X_k f$ inv. 255. Wann bleibt d. Sch. d. endl. Trf. $\Sigma e_k X_k f$ bei jed. ihr angeh. Trf. inv.? 256, d. Sch. bild. d. e. Gr. 257 f. 2) \textit{Schaar v. Mann.}, d. b. e. eingl. Gr. inv. bleibt I, 143 (s. gestatt. u. wesentl.). Gest. e. Sch. v. Mann. e. Gr., so werd. d. Mann. d. Sch. d. e. isom. Gr. vert. 472, Satz 5. Wieviele inf. Trf. d. Gr. gest. e. Mann. v. allg. Lage d. Sch.? 475---479. Best. all. Sch. v. Mann., die b. e. $r$-gl. Gr. inv. bleib. 484 f. Sch. v. ebenen M. s. Umhüllungsfig. 3) \textit{Schaar von $\infty^r$ endl. Trf.} I, 11---14. Bezieh. zw. 2 unendl. benachb. Trf. d. Sch. u. gew. inf. Trf. III, \Go{lie-tg-III-de-S-547}{547} f. Jede Sch. v. $\infty^r$ endl. Trf. ordnet jed. ihr. Trf. \Go{lie-tg-III-de-S-2}{2} (lineare) Sch. v. je $\infty^{r-1}$ inf. Trf. zu III, \Go{lie-tg-III-de-S-549}{549}. Ist d. Sch. e. $r$-gl. Gr., so fallen all. d. Sch. v. inf. Trf. zusammen III, \Go{lie-tg-III-de-S-549}{549}---\Go{lie-tg-III-de-S-552}{552}. Aus jed. Sch. v. $\infty^r$ Trf., d. d. grundl. Diffgl. genügt, lassen sich $r$-gl. Gr. m. paarw. inv. Trf. herstellen \Go{lie-tg-III-de-S-565}{565}. Zw. Sch. von je $\infty^r$ Trf., d. nach ein. ausgef. wied. e. Sch. von $\infty^r$ Trf. erg. III, \Go{lie-tg-III-de-S-566}{566}---\Go{lie-tg-III-de-S-571}{571}. D. beid. Sch. fallen zus. \Go{lie-tg-III-de-S-571}{571} f. E. Sch. v. $\infty^r$ Trf., b. der $m$ Trf. d. Sch. nach ein. ausgef. wied e. Trf. d. Sch. lief. \Go{lie-tg-III-de-S-572}{572}---\Go{lie-tg-III-de-S-574}{574}.

\noindent \gesperrt{Simultane Systeme} v. gew. Diffgl., ihr Zush. mit den lin. part. Diffgl. 1. O. I, 82 f.

\noindent \gesperrt{Speciell} s. linear.

\noindent \gesperrt{Stufe} e. ganzen Fct. v. $z, x_\nu, y_\nu$ II, 525, St. e. char. Fct. II, 526. Eigenschaften u. Bedeut. d. charakt. Fct. 2. Stufe i. e. endl. cont. Gr. v. BT. 532---535, 542. Bezieh. zw. d. St. e. char. Fct. u. d. Ordn. d. zugeh. inf. BT. 532 f.

\noindent \gesperrt{Symbol} s. inf. Trf., endl. Trf., Klammersymb.

\noindent \gesperrt{Systatisch} s. asyst.

\noindent \gesperrt{\textbf{T}otale} Diffgl. s. Pfaffsche Gl., unbeschr. intgr. u. vollst. Syst.

\noindent \gesperrt{Transformation}, Begr. d. T. I, 1.

\noindent \gesperrt{Transformationsprobleme} (s. auch Aehnl.). Wann lassen sich $r$ geg. inf. Trf. i. $r$ andr. überf. I, 366. Allg. Trfspr. i. d. Th. d. BT. II, 176 f. Wann lass. s. $r$ geg. Fct. $U_1 \ldots U_r$ v. d. $x, p$ d. e. (homog.) BT. i. $x, p$ i. $r$ andre überf.? 1) wenn $U_1 \ldots U_r$ e: $r$-gl. (homog.) Fctgr. best. II, 209, 229, 2) allgem. II, 209---212, 230---232. Wann lass. s. $r$ Fct. v. $z, x, p$ d. e. BT. i. $z, x, p$ i. $r$ andr. überf. II, 232 f.

\noindent \gesperrt{Transitiv} u. \gesperrt{Intransitiv.} Begriff I, 212. Kriter. f. d. inf. Trf. d. Gr. 215---217, d. Defingl. genügen zur Entscheid., sogar schon d. Reihententw. d. inf. Trf. i. d. Umgeb. e. P. v. allg. Lage 217. Trans. u. intr. b. Gr. v. hom. BT. II, 305, b. Gr. v. BT. i. $z, x, p$ II, 322. Trans. u. intrans. b. reell. Gr. III, \Go{lie-tg-III-de-S-362}{362} (vgl. reelle Gr.). Rationale Zahlen als Mass f. d. Trans. e. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-746}{746} f. Best. all. trans. Gr. v. geg. Zuss. durch Integr. gew. Diffgl., wenn e. Gr. v. dies. Zus. bekannt ist I, Kap. 22 u. S. 487 ff. Aufzähl. d. versch. Typen v. trans. Gr. v. geg. Zuss., durch algebr. Oper. I, 446, Th. 81. Best. all. $r$-gl. intrans. Gr. I, 455---458, all. intr. Gr. v. geg. Zuss. I, 458. Best. all. trans. Gr. v. geg. Zuss., wenn blos d. Zuss. geg. ist u. zwar d. endl. Gl. u. d. inf. Trf. durch Quadr. III, \Go{lie-tg-III-de-S-662}{662}---\Go{lie-tg-III-de-S-665}{665}, d. inf. Trf. all. dch. ausf. Opp. III, \Go{lie-tg-III-de-S-797}{797} ff. Jede $r$-gl. trans. Gr. kann e. solche F. erh., dass ihre inf. Trf. Quot. best. conv. Potr.
\Folio{827}{Subject index}{lie-III-later}{\PrintNumber{827}{827}}\noindent werden III, \Go{lie-tg-III-de-S-800}{800}. Wann ist e. trans. Gr. asystatisch? I, 520, wann primitiv I, 521. Klassific. d. trans. Gr. d. $R_n$ I, 604 f. Best. all. transit. Gr., für d. man d. Anfangsgl. i. d. Reihenentw. ihr. inf. Trf. i. d. Umg. e. P. v. allg. Lage kennt I, 609---614. Trans. Gr. m. e. inf. Trf. 1. O. v. d. Form: $\Sigma x_\nu p_\nu + \cdots$ I, 618. Best. all. endl. cont. Gr. d. $R_n$, d. im Inf. mögl. trans. sind I, Kap. 29, $m$-fach transitiv: I, 631, III, \Go{lie-tg-III-de-S-296}{296}, \Go{lie-tg-III-de-S-746}{746}. E. endl. cont. Gr. d. $R_n$ ist höchstens $(n + 2)$-fach trans. I, 632, III, Kap. \Go{lie-tg-III-de-Kap-16}{16}, S. \Go{lie-tg-III-de-S-301}{301}. Jede $(n + 2)$-fach trans. Gr. d. $R_n$ ist m. d. allg. proj. Gr. ähnl. III, \Go{lie-tg-III-de-S-308}{308}.

\noindent \gesperrt{Translationen.} D. grösst. Gr. v. PT., i. der d. Gr. d. Transl. inv. ist III, \Go{lie-tg-III-de-S-301}{301}. Bild e. Gr. von Transl. d. $\mathrm{R}_n$ auf d. unendl. fern. Eb. I, 559. Zwei $m$-gl. Gr. v. Trl. d. $R_n$ sind stets innerh. d. allg. lin. (sogar schon inn. d. speciell. lin.) Gr. d. $R_n$ gleichber. I, 558. D. infin. proj. Trf., d. m. d. inf. Trl. gleichber. sind I, 577, insbes. i. d. Ebene III, \Go{lie-tg-III-de-S-89}{89}---\Go{lie-tg-III-de-S-91}{91}, d. Gl. der v. dies. inf. Trf. gebild. Mann. III, \Go{lie-tg-III-de-S-91}{91}.

\noindent \gesperrt{Typen} v. endl. Trf. u. Ugr. e. $r$-gl. Gr. I, 281. Best. all. Typen v. endl. Trf. I, 282, aller Typ. v. eingl. Ugr. u. inf. Trf. 282 ff. Zushang zw. beid. Aufg. I, 284---287. Bild e. Typus v. inf. Trf. i. d. $R_{r-1}$ d. inf. Trf. III, \Go{lie-tg-III-de-S-675}{675}. Best. all. Typ. v. Ugr. e. $r$-gl. Gr. I, 494---496. Typ. v. trans. u. intr. Gr. I, 434, 455. Typengattung s. Gatt. Typ. v. reellen Gr. III, \Go{lie-tg-III-de-S-364}{364}. Typen v. Gr. v. hom. BT. II, 362. Aufzähl. aller solchen Typen v. geg. Zus. ebd. Typ. v. Fctgr. II, 205, v. homog. Fctgr. II, 227. Typen v. Zusammensetz. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-716}{716}, vgl. I, 297 ff.

\noindent \gesperrt{\textbf{U}mhüllungsfigur} e. Schaar v. ebenen Mann. d. $R_{n+1}$ III, \Go{lie-tg-III-de-S-697}{697}---\Go{lie-tg-III-de-S-700}{700}.

\noindent \gesperrt{Unabhängige} inf. Trf. I, 61. Sind $X_1 f \ldots X_r f$ unabh. inf. Trf., so erz. d. $\infty^{r-1}$ inf. Trf. $\Sigma \lambda_k X_k f$ e. Schaar v. $\infty^r$ endl. Trf. I, 65. Aus $r$ unabh. inf. Trf. in $n$ Veränd. kann man $r$ inf. Trf. $W_1 f \ldots W_r f$ in $rn$ Ver. bild., so dass d. $r$ Gl. $W_k f = 0$ v. ein. unabh. sind I, 66. Unabh. Richt. I, 102 (s. Richt.).

\noindent \gesperrt{Unbeschränkt integrable} Syst. v. tot. Diffgl. I, 93, Form d. Lös. e. solch. Syst. 94.

\noindent \gesperrt{Unendliche} cont. Gr., allg. Begriff I, 5 f.

\noindent \gesperrt{Untergruppe} e. $r$-gl. Gr. I, 204. Sätze üb. d. Exist. v. Ugr. I, 205---207, 473. D. inf. Trf. e. $r$-gl. Gr., d. e. Glgsyst. inv. lass., erz. e. Ugr. I, 207 f. D. Best. all. cont. Ugr. e. $r$-gl. Gr. ist e. algebr. Aufg. 210. D. inf. Trf. jed. Ugr. lassen sich durch lin. hom. Gl. defin. 211. D. gemeins. inf. Trf. 2er Ugr. erz. e. Ugr. 211. Ugr. b. e. impr. Gr. 222, inv. Ugr. s. inv.-Bild e. Ugr. i. $R_r$ d. $\infty^r$ endl. Trf. I, 279, i. $R_{r-1}$ d. inf. Trf. III, \Go{lie-tg-III-de-S-673}{673}. Ugr. e. Gr., d. keine inf. Trf. v. best. Form enth. I, 562. Best. all. 2-gl. Ugr., denen e. eingl. Ugr. angehört I, 590, vgl. III, \Go{lie-tg-III-de-S-772}{772} f. Existenz 3-gl. u. 4-gl. Ugr. I, 593, III, \Go{lie-tg-III-de-S-756}{756}. Wann steckt e. $m$-gl. Ugr. i. e. $(m + 1)$-gl. III, \Go{lie-tg-III-de-S-674}{674}. Jede $m$-gl. integr. Ugr. steckt i. e. $(m + 1)$-gl. III, \Go{lie-tg-III-de-S-681}{681}. Ugr. e. $r$-gl. Gr., d. i. kein. gröss. Ugr. stecken III, \Go{lie-tg-III-de-S-694}{694}---\Go{lie-tg-III-de-S-697}{697}. Satz üb. $(r - 1)$-gl. Ugr. e. $r$-gl. Gr. III, \Go{lie-tg-III-de-S-694}{694}, \Go{lie-tg-III-de-S-696}{696}. (s. endl. cont. Gr.). Kennt m. d. endl. Gl. e. $r$-gl. Gr., so kann m. dch. Quadr. d. endl. Gl. jed. Ugr. i. d. kanon. Form aufst. III, \Go{lie-tg-III-de-S-625}{625}.

\noindent \gesperrt{Untergr.} e. Fctgr. II, 181, Form, auf d. e. Fctgr. m. e. bek. Ugr. gebr. werd. kann II, 201, 207.

\noindent \gesperrt{Unvollständige} BT., d. nur f. gew. Elem. d. $R_{n+1}$ gültig sind II, 153.

\noindent \gesperrt{\textbf{V}erein} v. Elem. s. Elementmann.

\noindent \gesperrt{Vereinigt liegende} unendl. benachb. Linienel. i. d. Ebene II, 21, Flächenel. i. $R_3$ II, 65, Elem. d. $R_{n+1}$ II, 107 f. Wann geht e. Elem. d. $R_{n+1}$ b. e. inf. BT. d. $R_{n+1}$ i. e. unendl. benachb. El. üb., d. mit ihm verein. liegt? II, 256.

\noindent \gesperrt{Vertauschbare} endl. Trf. I, 2 f., d. Trf. d. eingl. Gr. $Xf$ u. $Yf$ sind dann u. nur d. vert., wenn $(XY) = 0$ (vert. inf. Trf.) I, 259. Sind d. beid. inf. Trf. $Yf$ u. $Zf$ m. $Xf$ vert., so auch $(YZ)$ I, 369. D. Trf. e. $r$-gl. Gr. sind vert. I, 260. Für $r > 3$ enthält jede $r$-gl. Gr. zweigl. Ugr. v. vert. Trf. III, \Go{lie-tg-III-de-S-756}{756}. In d. einf. ausged. Mann. giebt es keine unabh. vert. inf. Trf. III, \Go{lie-tg-III-de-S-6}{6}. Andrer Satz üb. Ugr. m. vert. Trf. I, 264, Satz 9. Gr. v. vert. Trf., d. m. Gr. v. Transl. ähnlich sind I, 339, Satz 1. Best. all. inf. Trf., d. m. d. Trf. e. $r$-gl. Gr. vert. sind I, Kap. 20, sie erford. d. Int. vollst. Syst. 369---377. Constr. v. endl. Trf., d. m. all. Trf. e. $r$-gl. Gr. vert. sind I, 510---514 (vgl. einf. trans. Gr.). \textit{Vertauschbare inf. hom. BT.} II,
\Folio{828}{Subject index}{lie-III-later}{\PrintNumber{828}{828}}\noindent 267. Gr. v. vert. hom. BT. II, 267 f. Best. all. hom. BT., d. m. all. Trf. e. Gr. v. hom. BT. vert. sind II, 318 f.

\noindent \gesperrt{Vollständige Lösung} e. part. Diffgl. 1. O. II, 101, 111.

\noindent \gesperrt{Vollständige Systeme}, Begriff d. $q$-gl. vollst. S. I, 85, d. Syst. in aufgelöst. Form 86, Zurückf. a. d. Integr. e. Reihe v. lin. part. Diffgl. 1. O. 87---89. Beschaffenheit d. Lösungen (Hauptlös.) 90 f. Zusammh. m. d. unbeschr. integr: Syst. v. tot. Diffgl. 91---94. D. gemeins. Gl. zweier vollst. Syst. bilden e. mit beid. invar. verknüpftes vollst. System 144, ebenso d. lin. part. Diffgl., denen d. gemeins. Lös. beid. genügen 145. Best. all. vollst. Syst., die alle inf. BT. gestatten, b. denen d. Ausdr. $dz - \Sigma p dx$ u. d. Fct. $u(x, p)$ inv. bleiben II, 291 f.

\noindent \gesperrt{\textbf{W}esentliche Invariante} mehrerer P. b. e. $r$-gl. Gr. I, 219, III, \Go{lie-tg-III-de-S-399}{399} (vgl. Punkte).

\noindent \gesperrt{Wesentliche Parameter} e. Schaar v. endl. Trf. I, 12, Kriterien für d. Wesentl. 13. Hinreich. Bed. dafür, dass i. e. Schaar v. Trf. v. d. Form: $x_i' = x_i + \Sigma e_k \xi_{ki}(x) + \cdots$ d. $r$ Par. $e_1 \ldots e_r$ wesentl. sind 65. Neue Methoden zur Best. d. Zahl d. wes. Par. e. Schaar v. Trf. III, \Go{lie-tg-III-de-S-593}{593}, I, 183. Zahl d. wesent. Par. e. Schaar v. Mann. I, 460---463, Zahl d. wesentl. Par. d. Schaar v. Mann., d. aus e. Sch. v. Mann. d. Ausführ. e. $r$-gl. Gr. entsteht I, 484---487.

\noindent \gesperrt{\textbf{Z}ahlenmannigfaltigkeit}, d. Raum als Z. III, \Go{lie-tg-III-de-S-394}{394}.

\noindent \gesperrt{Zerlegung} d. $R_n$. Jedes vollst. Syst. best. e. Zerl. d. $R_n$ u. jede Zerl. lässt sich d. e. vollst. Syst. defin. I, 101. Jed. intr. Gr. best. e. Zerl. d. $R_n$ i. lauter inv. Mann. I, 215 f. E. Zerleg., d. b. e. eingl. Gr. inv. bleibt I, 143. Jede impr. Gr. best. e. inv. Zerl. d. $R_n$ I, 220 f.

\noindent \gesperrt{Zulassen} s. gestatten.

\noindent \gesperrt{Zusammengesetzte} Gr. $=$ nicht einf. Gr., s. einfach.

\noindent \gesperrt{Zusammensetzung} e. $r$-gl. Gr., d. Zss. ist durch die $c_{iks}$ bestimmt I, 289. D. Relat., denen diese $c_{iks}$ genügen I, 170. Wann stellen 2 versch. Syst. v. $c_{iks}$ dieselbe Zuss. dar I, 290 f. Zu jed. Syst. v. $r^3 c_{iks}$, das jene Relat. erfüllt, gehört e. lin. hom. Gr., d. unt. gew. Bed. $r$-gl. ist u. d. Zuss. $c_{iks}$ hat I, 296, II, 334. Zu jedem solch. Syst. v. $c_{iks}$ gehör. ferner stets $r$-gl. Gr. v. d. Zuss. $c_{iks}$ I, 297, Bew. hierfür II, 294---296, unabh. v. d. Th. d. Fctgr. III, \Go{lie-tg-III-de-S-599}{599}---\Go{lie-tg-III-de-S-604}{604}, noch anders III, \Go{lie-tg-III-de-S-795}{795} ff. Betracht. man e. $r$-gl. Gr. blos i. B. auf ihr. Zuss., so erscheint sie als e. Gr. v. Operat. III, \Go{lie-tg-III-de-S-671}{671}. D. Best. aller mögl. Zuss. $r$-gl. Gr. erford. blos. alg. Oper. I, 300. Invariantenth. Formul. d. Probl. III, \Go{lie-tg-III-de-S-755}{755}. D. Probl. d. Best. all. Zuss. als Probl. a. d. Th. d. höh. compl. Zahl. III, \Go{lie-tg-III-de-S-749}{749}. Untersuch. üb. d. Zuss. $r$-gl. Gr. III, Kap. \Go{lie-tg-III-de-Kap-28}{28}. Alle Zuss. v. 2-gl. Gr. III, \Go{lie-tg-III-de-S-713}{713}, v. 3-gl. Gr. III, \Go{lie-tg-III-de-S-713}{713}---\Go{lie-tg-III-de-S-722}{722}, Tabelle \Go{lie-tg-III-de-S-716}{716}, v. 4-gl. Gr. \Go{lie-tg-III-de-S-722}{722}---\Go{lie-tg-III-de-S-733}{733}, Zusammenst. \Go{lie-tg-III-de-S-732}{732}, Zuss. d. 5-gl. u. d. 6-gl. nicht integr. Gr. \Go{lie-tg-III-de-S-733}{733}---\Go{lie-tg-III-de-S-737}{737}, \Go{lie-tg-III-de-S-737}{737}---\Go{lie-tg-III-de-S-744}{744}. Allg. Form für d. Zuss. e. endl. cont. Gr. III, \Go{lie-tg-III-de-S-778}{778} (vgl. einf., endl. cont. Gr., integr. Gr., adj. Gr., trans., prim., asyst.).

\noindent \gesperrt{Zusammensetzung} e. $r$-gl. Fctgr. II, Vorr. Charakt. Eig. d. Zuss. II, 234. $r^2$ Fct. $\omega_{ik}(\varphi_1 \allowbreak{}\ldots \varphi_r)$, d. gew. Bed. genügen, stellen imm. d. Zuss. e. $r$-gl. Fctgr. dar II, 241, Th. 37. Best. e. solchen Fctgr. II, 238---241, anders 243 f., Best. d. Zahl d. ausgez. Fct. d. Fctgr. ohne Integr. 242 f. Sind d. $\omega_{ik}$ hom. v. 1. O. i. d. $\varphi$, so giebt es stets $r$ unabh. hom. Fct. 1. O., d. e. $r$-gl. hom. Fctgr. v. dieser Zuss. best. 244---248. Best. d. Zahl d. ausgez. Fct. u. d. ausgez. Fct. nullt. O. ohne Integr. 249.

\noindent \gesperrt{Zuwachs} (Increment) e. Ver. u. e. Fct. b. e. inf. Trf. I, 53.

\linestop

\par\endgroup

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-de-S-829}]{Index of names}

\begingroup\small\raggedright
\Folio{829}{Index of names}{lie-III-later}{\PrintNumber{829}{829}}
\begin{center}
{\Large Namenregister}\\[4pt]
zu Abschnitt I, II und III.\\[6pt]
\rule{1.5cm}{0.4pt}
\end{center}

\noindent \gesperrt{\textbf{A}bel}: III, \Go{lie-tg-III-de-S-III}{Widm.}

\noindent \gesperrt{Ampère}: II, 114 f., III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Appell}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Aronhold}: I, Vorr.

\noindent \gesperrt{\textbf{B}eltrami}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Bernoulli}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Bohlmann}: III, \Go{lie-tg-III-de-S-815}{815}.

\noindent \gesperrt{Bolyay}: III, \Go{lie-tg-III-de-S-393}{393} f.

\noindent \gesperrt{Boole}: I, 91.

\noindent \gesperrt{Bouquet}: I, 91.

\noindent \gesperrt{Bour}: II, 129.

\noindent \gesperrt{Briot}: I, 91.

\noindent G. \gesperrt{\textbf{C}antor}: III, \Go{lie-tg-III-de-S-395}{395}, \Go{lie-tg-III-de-S-679}{679}.

\noindent \gesperrt{Cartan}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-763}{763}, \Go{lie-tg-III-de-S-765}{765}, \Go{lie-tg-III-de-S-771}{771}, \Go{lie-tg-III-de-S-776}{776} f., \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Cartesius}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Cauchy}: I, Vorr., 1, 91, 585; II, 89; III., \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Cayley}: I, Vorr., 552; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-666}{666}, \Go{lie-tg-III-de-S-749}{749}.

\noindent \gesperrt{Chasles}: II, 447.

\noindent \gesperrt{Christoffel}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-355}{355}, \Go{lie-tg-III-de-S-395}{395}.

\noindent \gesperrt{Clebsch}, I, Vorr., 82, 85, 86; II, 34 f., 99, 148; III, \Go{lie-tg-III-de-S-530}{530}.

\noindent \gesperrt{\textbf{D}arboux}: I, Vorr., 91; II, 144; III, \Go{lie-tg-III-de-S-III}{Widm.}, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-139}{139}, \Go{lie-tg-III-de-S-351}{351}.

\noindent \gesperrt{\textbf{E}ngel}: I, Vorr. u. S. X, 165, 429, 501; II, Vorr., 106, 526, 528; III, \Go{lie-tg-III-de-S-III}{Widm.}, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-325}{325}, \Go{lie-tg-III-de-S-384}{384}, \Go{lie-tg-III-de-S-598}{598}, \Go{lie-tg-III-de-S-754}{754}---\Go{lie-tg-III-de-S-768}{768}, \Go{lie-tg-III-de-S-771}{771}, \Go{lie-tg-III-de-S-774}{774} f., \Go{lie-tg-III-de-S-777}{777}, \Go{lie-tg-III-de-S-785}{785}, \Go{lie-tg-III-de-S-792}{792}, \Go{lie-tg-III-de-S-794}{794}, \Go{lie-tg-III-de-S-798}{798}, \Go{lie-tg-III-de-S-808}{808}.

\noindent \gesperrt{Euklid}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-393}{393}.

\noindent \gesperrt{Euler}, II, 114 f.; III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{\textbf{G}alois}: I, Vorr.; III, \Go{lie-tg-III-de-S-III}{Widm.}, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-666}{666}, \Go{lie-tg-III-de-S-811}{811}.

\noindent \gesperrt{Gauss}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-394}{394}, \Go{lie-tg-III-de-S-489}{489}, \Go{lie-tg-III-de-S-749}{749}, \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Gergonne}, III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Gordan}: I, Vorr.

\noindent \gesperrt{Grassmann}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-534}{534} f., \Go{lie-tg-III-de-S-748}{748}, \Go{lie-tg-III-de-S-752}{752}.

\noindent \gesperrt{\textbf{H}alphen}: I, 553; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-55}{55}.

\noindent \gesperrt{Hamilton}: III, \Go{lie-tg-III-de-S-749}{749}.

\noindent \gesperrt{Hankel}: III, \Go{lie-tg-III-de-S-749}{749}.

\noindent v. \gesperrt{Helmholtz}: I, Vorr.; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-396}{396}---\Go{lie-tg-III-de-S-398}{398}, \Go{lie-tg-III-de-S-437}{437}---\Go{lie-tg-III-de-S-471}{471}, \Go{lie-tg-III-de-S-475}{475}, \Go{lie-tg-III-de-S-486}{486}, \Go{lie-tg-III-de-S-498}{498} f., \Go{lie-tg-III-de-S-508}{508}, \Go{lie-tg-III-de-S-523}{523}, \Go{lie-tg-III-de-S-527}{527} ff.

\noindent \gesperrt{Hermite}: I, Vorr.

\noindent \gesperrt{Hesse}, III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Hindenburg}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Hölder}, III, \Go{lie-tg-III-de-S-765}{765}.

\noindent \gesperrt{\textbf{J}acobi}: I, Vorr., 82; II, 92, 97, 113 f., 129, 148, 171, 173, 175; III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent C. \gesperrt{Jordan}: I, Vorr., 81, 293; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-385}{385}, \Go{lie-tg-III-de-S-666}{666}, \Go{lie-tg-III-de-S-704}{704}.

\noindent \gesperrt{\textbf{K}illing}: I, 261; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-296}{296} f., \Go{lie-tg-III-de-S-325}{325}, \Go{lie-tg-III-de-S-524}{524}, \Go{lie-tg-III-de-S-527}{527}, \Go{lie-tg-III-de-S-532}{532}---\Go{lie-tg-III-de-S-534}{534}, \Go{lie-tg-III-de-S-754}{754}, \Go{lie-tg-III-de-S-756}{756} f., \Go{lie-tg-III-de-S-763}{763}, \Go{lie-tg-III-de-S-768}{768}---\Go{lie-tg-III-de-S-778}{778}, \Go{lie-tg-III-de-S-809}{809}.

\noindent F. \gesperrt{Klein}: I, Vorr., 3, 212; II, 451; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-86}{86}, \Go{lie-tg-III-de-S-139}{139}, \Go{lie-tg-III-de-S-185}{185}, \Go{lie-tg-III-de-S-357}{357}, \Go{lie-tg-III-de-S-397}{397}, \Go{lie-tg-III-de-S-524}{524}, \Go{lie-tg-III-de-S-528}{528} f.

\noindent \gesperrt{Knothe}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-258}{258}, \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Korkine}: II, 187.

\noindent \gesperrt{Kowalewsky}: I, 91.

\noindent \gesperrt{\textbf{L}agrange}: I, Vorr.; II, 18, 129; III, \Go{lie-tg-III-de-S-133}{133}.

\noindent \gesperrt{Laguerre}: III, \Go{lie-tg-III-de-S-V}{Vorr.}; \Go{lie-tg-III-de-S-55}{55}.

\noindent \gesperrt{Lambert}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Lamé}, III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Legendre}: II, 69; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-393}{393}.

\noindent \gesperrt{Lindemann}: II, 34; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-524}{524}, \Go{lie-tg-III-de-S-529}{529} f., \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Liouville}: III, \Go{lie-tg-III-de-S-137}{137}, \Go{lie-tg-III-de-S-351}{351}.

\noindent \gesperrt{Lipschitz}: III, \Go{lie-tg-III-de-S-V}{Vorr.}; \Go{lie-tg-III-de-S-325}{325}, \Go{lie-tg-III-de-S-355}{355}, \Go{lie-tg-III-de-S-395}{395}, \Go{lie-tg-III-de-S-534}{534}, \Go{lie-tg-III-de-S-771}{771}, \Go{lie-tg-III-de-S-776}{776}.

\noindent \gesperrt{Lobatschewski}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-393}{393} f.

\noindent \gesperrt{Loria}: III, \Go{lie-tg-III-de-S-139}{139}.

\noindent \gesperrt{\textbf{M}aurer}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-581}{581}, \Go{lie-tg-III-de-S-754}{754}, \Go{lie-tg-III-de-S-796}{796}, \Go{lie-tg-III-de-S-800}{800} ff.

\noindent A. \gesperrt{Mayer}: I, Vorr., 86, 91; II, Vorr., 99, 122.

\Folio{830}{Index of names}{lie-III-later}{\PrintNumber{830}{830}}
\noindent \gesperrt{Minding}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{Möbius}: II, 447.

\noindent \gesperrt{Molien}, III, \Go{lie-tg-III-de-S-784}{784}.

\noindent \gesperrt{Monge}: I, 100; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-126}{126}.

\noindent \gesperrt{\textbf{N}oether}: III, \Go{lie-tg-III-de-S-138}{138} f.

\noindent \gesperrt{\textbf{P}age}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-807}{807} f.

\noindent \gesperrt{Painlevé}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-811}{811}.

\noindent \gesperrt{Pfaff}: I, Vorr.; II, 89, 148.

\noindent \gesperrt{Picard}: I, Vorr.; III, \Go{lie-tg-III-de-S-III}{Widm.}, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-753}{753}, \Go{lie-tg-III-de-S-811}{811} f., \Go{lie-tg-III-de-S-815}{815}.

\noindent \gesperrt{Plücker}: II, 17 f., 447; III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Poincaré}: I, Vorr.; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-437}{437}, \Go{lie-tg-III-de-S-750}{750} f., \Go{lie-tg-III-de-S-779}{779}.

\noindent \gesperrt{Poisson}: I, Vorr., 545; II, 129, 171, 173.

\noindent \gesperrt{Poncelet}: II, 69; III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{\textbf{R}eye}: III, \Go{lie-tg-III-de-S-139}{139}.

\noindent \gesperrt{Riemann}, I, Vorr.; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-355}{355}, \Go{lie-tg-III-de-S-394}{394}---\Go{lie-tg-III-de-S-397}{397}, \Go{lie-tg-III-de-S-472}{472}, \Go{lie-tg-III-de-S-485}{485}---\Go{lie-tg-III-de-S-499}{499}, \Go{lie-tg-III-de-S-535}{535} f., \Go{lie-tg-III-de-S-770}{770}.

\noindent \gesperrt{\textbf{S}accheri}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent \gesperrt{Scheffers}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-754}{754}, \Go{lie-tg-III-de-S-783}{783} f., \Go{lie-tg-III-de-S-809}{809} f. \Go{lie-tg-III-de-S-812}{812}.

\noindent \gesperrt{Scheibner}: III, \Go{lie-tg-III-de-S-789}{789}.

\noindent \gesperrt{Schur}: II, Vorr.; III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-564}{564}, \Go{lie-tg-III-de-S-599}{599}, \Go{lie-tg-III-de-S-754}{754}, \Go{lie-tg-III-de-S-759}{759} f., \Go{lie-tg-III-de-S-788}{788} ff., \Go{lie-tg-III-de-S-806}{806}.

\noindent \gesperrt{Schwarz}: I, 552 f.; III, \Go{lie-tg-III-de-S-133}{133}.

\noindent \gesperrt{Stäckel}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-811}{811}.

\noindent \gesperrt{Staude}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-811}{811}.

\noindent \gesperrt{Stephanos}: III, \Go{lie-tg-III-de-S-12}{12}.

\noindent \gesperrt{Study}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-754}{754}, \Go{lie-tg-III-de-S-762}{762}, \Go{lie-tg-III-de-S-778}{778} ff.

\noindent \gesperrt{Sylvester}: I, Vorr., 553; III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent de \gesperrt{\textbf{T}annenberg}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-128}{128}, \Go{lie-tg-III-de-S-810}{810}.

\noindent J. \gesperrt{Tannery}: III, \Go{lie-tg-III-de-S-III}{Widm.}

\noindent W. \gesperrt{Thomson}: III, \Go{lie-tg-III-de-S-V}{Vorr.}

\noindent de \gesperrt{Tilly}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-524}{524}---\Go{lie-tg-III-de-S-528}{528}.

\noindent \gesperrt{Tissot}: III, \Go{lie-tg-III-de-S-811}{811}.

\noindent \gesperrt{Tresse}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{\textbf{U}mlauf}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-774}{774} f., \Go{lie-tg-III-de-S-810}{810}.

\noindent \gesperrt{\textbf{V}eronese}: III, \Go{lie-tg-III-de-S-528}{528}.

\noindent \gesperrt{Vessiot}: III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-704}{704}, \Go{lie-tg-III-de-S-811}{811}.

\noindent \gesperrt{\textbf{W}aelsch}: III, \Go{lie-tg-III-de-S-574}{574}.

\noindent H. \gesperrt{Weber}: III, \Go{lie-tg-III-de-S-497}{497}.

\noindent \gesperrt{Weierstrass}: I, Vorr., 1, 91.

\noindent \gesperrt{Werner}, III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-522}{522}, \Go{lie-tg-III-de-S-778}{778}, \Go{lie-tg-III-de-S-809}{809}.

\noindent \gesperrt{\textbf{\.{Z}}orawski}, III, \Go{lie-tg-III-de-S-V}{Vorr.}, \Go{lie-tg-III-de-S-810}{810}.

\linestop

\par\endgroup

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-de-S-[831]}]{Printed corrections}

\Folio{[831]}{Corrections}{lie-III-later}{\PrintNumber{[831]}{[831]}}
\begin{center}
{\large\gesperrt{Berichtigungen.}}
\end{center}

\begin{center}
\gesperrt{Zu Abschnitt I.}
\end{center}

\noindent S.~53, Z.~6 v.~o. lies: anzuwenden.

\noindent S.~125, Z.~3 v.~o. lies: $X_j X_k W_\lambda = 0,\allowbreak{} \ldots$

\noindent S.~143, Z.~5 v.~o. lies: Gruppe $Yf$.

\noindent S.~145, Z.~1. v.~u. lies: er statt es.

\noindent S.~195, Z.~9 v.~o. statt $p_1$ lies: $\dfrac{\partial f}{\partial x_1}$.

\noindent S.~245, Z.~2 v.~u. lies: auf $M$ regulär verhalten.

\noindent S.~292 vgl. Abschn.~III, S.~701, Anm.

\noindent S.~408, Z.~9 v.~o statt: $F_n$ lies $\overline{F}_n$.

\noindent S.~436, Z.~11 v.~u. statt $u^\nu$ lies: $u_\nu$.

\noindent S.~442, Z.~16 v.~u. statt: $Z_1 f \ldots Z_r f$ lies: $Y_1 f \ldots Y_r f$.

\noindent S.~483, Z.~12 v.~u. statt: $m = r$ lies: $m = 0$.

\noindent S.~484, Z.~3 v.~u. statt $a^r$ lies: $a_r$.

\begin{center}
\gesperrt{Zu Abschnitt II.}
\end{center}

\noindent S.~58, Z.~12 v.~u. statt $\Delta$ lies: $D$.

\noindent S.~240 in Gl.~(20) statt: $|P_i P_\varkappa|,\quad |X_i X_\varkappa|$ u.\quad {\footnotesize $i,\allowbreak{} \varkappa = 1 \allowbreak{}\ldots r$}\\
\phantom{S.~240 in Gl.~(20) }\phantom{st}lies: $|P_i P_j|,\quad |X_\pi X_\varkappa|$ u.\quad {\footnotesize $i,\allowbreak{} j = 1 \allowbreak{}\ldots m + q;\; \pi,\allowbreak{} \varkappa = 1 \allowbreak{}\ldots m$}

\noindent S.~433 Z.~17 v.~u. lies: Glieder erster Ordnung.

\noindent S.~440, Z.~6 v.~u. statt: $\mathfrak{z}\sqrt{\mathfrak{y}}$ lies: $\mathfrak{x}\sqrt{\mathfrak{y}}$.

\noindent S.~535 Z.~7 v.~u. lies: $+ V \dfrac{\partial U}{\partial z}$.

\begin{center}
\gesperrt{Zu Abschnitt III.}
\end{center}

\noindent S.~\Go{lie-tg-III-de-S-29}{29}, Z.~2 v.~u. statt: 1885 lies: 1884.

\noindent S.~\Go{lie-tg-III-de-S-52}{52}, Z.~13 f. v.~u. statt: $x_1 = x$, $y_1 = y$ lies: $x_1 = y$, $y_1 = x$.

\noindent S.~\Go{lie-tg-III-de-S-81}{81}, Z.~11 v.~o. statt: 1885 lies: 1884.

\noindent S.~\Go{lie-tg-III-de-S-110}{110}, Z.~13 v.~o. statt: $zr$ lies: $yr$.

\noindent S.~\Go{lie-tg-III-de-S-118}{118} ist unter VI i.~d. ersten Reihe d.~2.~Gr. zu streichen u.~bei d.~1. u.~3. hinzuzufügen: $c \neq 0$.

\noindent S.~\Go{lie-tg-III-de-S-127}{127}, Z.~13 u.~14 v.~u. sind $x, y, z$ mit $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ zu vertauschen.

\noindent S.~\Go{lie-tg-III-de-S-154}{154}, Z.~6 v.~o. statt: $rzr$ lies: $r, zr$.

\noindent S.~\Go{lie-tg-III-de-S-179}{179}, Z.~18 v.~u. lies: Bewegungen und der Aehnlichkeitstransformationen.

\noindent S.~\Go{lie-tg-III-de-S-184}{184}, Z.~14 v.~u. statt: $b_2$ lies: $b_3$.

\noindent S.~\Go{lie-tg-III-de-S-212}{212} unter (2) ist $xp + yq + zr$ zu tilgen.

\noindent S.~\Go{lie-tg-III-de-S-340}{340}, Z.~2 v.~u. lies: jedoch bei andrer Gelegenheit noch einmal \ldots

\noindent S.~\Go{lie-tg-III-de-S-426}{426}, vgl. S.~542.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\ReadEnd
\ReadBegin{24}
\selectlanguage{english}
\SetBookLanguage{lie-tg-III-en}{lie-tg-III-de-S-}{English}{German}{Chapter}{Part}{Proposition}
\bookmark[level=0,dest=Lie-III-bilingual-lie-tg-III-en-S-I]{English AI translation}

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-en-S-I}]{Title}

\Folio{I}{Title}{lie-III-contents}{\PrintNumber{I}{I}}
\begin{center}
{\LARGE THEORY}\\[1.2\baselineskip]
{\small OF}\\[1.2\baselineskip]
{\LARGE TRANSFORMATION GROUPS}\\[1.5\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.2\baselineskip]
{\large THIRD AND FINAL VOLUME}\\[1.2\baselineskip]
\rule{2.5cm}{0.4pt}\\[1.5\baselineskip]
{\normalsize WITH THE COLLABORATION}\\[0.8\baselineskip]
{\footnotesize OF}\\[0.8\baselineskip]
{\normalsize \textsc{Prof.\ Dr.} FRIEDRICH ENGEL}\\[2\baselineskip]
{\small WRITTEN}\\[0.8\baselineskip]
{\footnotesize BY}\\[0.8\baselineskip]
{\large\textbf{SOPHUS LIE,}}\\[0.4\baselineskip]
{\scriptsize PROFESSOR OF GEOMETRY AT THE UNIVERSITY OF LEIPZIG.}\\[3\baselineskip]
{\normalsize LEIPZIG}\\[0.6\baselineskip]
{\footnotesize PRINTED AND PUBLISHED BY B. G. TEUBNER}\\[0.4\baselineskip]
{\small 1893}
\end{center}

\Folio{II}{Title}{lie-III-contents}{\PrintNumber{II}{II}}
\begin{center}
\rule{3cm}{0.4pt}\\[0.8\baselineskip]
{\footnotesize ALL RIGHTS,}\\[0.4\baselineskip]
{\footnotesize INCLUDING THE RIGHT OF TRANSLATION, RESERVED.}\\[0.8\baselineskip]
\rule{3cm}{0.4pt}
\end{center}

\par\Needspace{20\baselineskip}
\Folio{III}{Dedication}{lie-III-contents}{\PrintNumber{III}{III}\,\PrintNumber{[IV]}{[IV]}}
\begin{center}
{\Large Dedication.}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

I developed the new theories presented in this work in the years from 1869 to 1884, when the liberality of my
\begin{center}
\textbf{native country, Norway,}
\end{center}
\noindent allowed me to devote all my energies, undisturbed, to the science which, through Abel's works, has taken first place in the scientific literature of \textit{Norway}.

In carrying out my ideas in detail and presenting them systematically I have enjoyed, since 1884, to the fullest extent the untiring support of \textsc{Professor}
\begin{center}
\textbf{Friedrich Engel,}
\end{center}
\noindent my distinguished colleague at the University of \textit{Leipzig}.

I dedicate the work that has come into being in this way to \textit{France's}
\begin{center}
\textbf{École Normale Supérieure,}
\end{center}
\noindent whose immortal pupil Galois first recognized the significance of the concept of a \textit{discontinuous group}. I owe it to the outstanding teachers of this institution, especially Messrs. G.~Darboux, E.~Picard and J.~Tannery, that the ablest young mathematicians of France, in emulation of a number of young \textit{German} mathematicians, are studying my investigations on \textit{continuous groups}, on \textit{geometry} and on \textit{differential equations}, and are applying them with brilliant success.

\begin{flushright}
\textbf{Sophus Lie.}
\end{flushright}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-en-S-V}]{Preface}

\Folio{V}{Preface}{lie-III-contents}{\PrintNumber{V}{V}}
\begin{center}
{\large\textbf{Preface.}}\\[0.4em]
\rule{1.2cm}{0.4pt}
\end{center}

The present third volume concludes the entire work. It is divided into six Parts, of whose contents a brief account may first be given.

In the \textit{first} Part all finite continuous groups on the straight line and in the plane are determined and classified, as are all projective groups on the straight line and in the plane, and finally all linear homogeneous groups in three variables.

In the \textit{second} Part the finite continuous primitive groups of $R_3$ are determined completely. Among the imprimitive groups, all those are established for which a family of $\infty^1$ surfaces remains invariant and cannot be decomposed into an invariant family of $\infty^2$ curves, and all those for which a family of $\infty^2$ curves remains invariant and cannot be combined into an invariant family of $\infty^1$ surfaces. Finally, the determination of the remaining imprimitive groups of $R_3$ is sketched. I carried out all the calculations necessary for determining these groups as early as 1878, but up to the present I have been unable to arrange these calculations so perspicuously that their complete publication would seem advisable to me.

The \textit{third} Part contains the determination of \textbf{all} primitive projective groups of $R_3$. In addition, the determination of all imprimitive projective groups of $R_3$ is brought substantially to a conclusion in it, even though a few calculations are not carried out quite to the end. Of the special investigations undertaken in this Part I mention in particular the determination of all curves and surfaces of $R_3$ that admit projective groups with more than two parameters, and the establishment of all types of subgroups of the projective group of a conic section and of the projective group of a surface of second degree.

The establishment of all subgroups of the two groups last mentioned evidently settles the problem of determining all subgroups of the group of Euclidean and of the group of non-Euclidean
\Folio{VI}{Preface}{lie-III-contents}{\PrintNumber{VI}{VI}}movements in $R_3$. As is well known, in 1868 Mr Camille Jordan already determined (see Ann.~di~mat. Ser.~2, Vol.~2, p.~167~ff.) all \textit{real} continuous and discontinuous subgroups of the group of Euclidean movements of $R_3$. But he employs a quite different method, and in any case neither the symbol $Xf$ nor the equations $(X_i X_k) = \sum c_{iks} X_s f$ occur in his work. The determination of \textit{all} continuous groups of Euclidean and non-Euclidean movements of $R_3$ was first carried out by me.

Furthermore, the determination of all projective groups of $R_3$ also settles the problem of determining all types of subgroups of the conformal group of $R_4$. This connection is even used explicitly in determining all projective groups of $R_3$ that leave a straight line invariant, for use is made of the fact that the projective group of a straight line of $R_3$ is equally composed with the group of Euclidean movements and similitudes of $R_4$. Such propositions are found in my work as early as 1871 (Ges.~d.~Wiss. zu Christiania and Math.~Ann. Vol.~5).

Finally, at the same time all subgroups of the largest contact transformation group of $R_3$ in which lines of curvature go over into lines of curvature are thereby determined. I feel obliged to emphasize expressly that these important group-theoretic investigations also began in the years 1870---71. A concise account of my invariant theory of contact transformations likewise appeared as early as 1872, giving all the principal results (Ges.~d.~Wiss. zu Christiania 1872).

\medskip
Such determinations of groups as are carried out in the first three Parts under discussion are already in themselves of great value. For how often does one need all the groups or all the projective groups of a space that possess certain properties, and how convenient it is then to be able to give at once the groups that one needs. Here, however, these investigations also serve to apply the general theories of Volume I and to illustrate them by numerous examples. With the mode of presentation chosen here, one admittedly frequently forgoes deriving the individual results by the most elementary means possible. But it is part of the entire plan of this work to derive the particular from the general as far as possible, instead of ascending from the particular to the general.

\Folio{VII}{Preface}{lie-III-contents}{\PrintNumber{VII}{VII}}
Furthermore, here as also frequently elsewhere in this work, the purely analytic developments are in general of outstanding \textit{geometrical} interest. Altogether I hope that my group theory will prove increasingly fruitful for many branches of mathematics and will give them a more or less altered form. I have in mind in particular geometry, the theory of differential equations, mechanics and finally the ordinary invariant theory of \name{Cayley}.

The principles of mechanics have a group-theoretic origin, and the theories of integration in mechanics provide one of the finest examples of my theories. Kinematics and its propositions fall in part under my general propositions as quite special cases. My investigations of geodesic curves and of the general equivalence problem in the theory of differential equations show the principles according to which mechanics can be dealt with successfully. The mathematicians who have taken up this work, Messrs. \name{Painlevé}, \name{Staude} and \name{Stäckel}, will doubtless arrive at the finest results as soon as they have penetrated more deeply into my general theories. Even for optics and mathematical physics in general my ideas appear fruitful.

The ordinary invariant theory of \name{Cayley} is, I believe, reduced by my theories to simpler and more general principles and is at the same time extended to arbitrary groups. Here I mention only my investigations referred to above on curves and surfaces of $R_3$ that admit infinitesimal projective transformations. These investigations, which in general permit \textit{numerous applications}, are of outstanding interest especially for the ordinary theory of invariants.

There one distinguishes between \textit{general} forms and special ones,\,---\,let us say \textit{singular} forms. A form of the $n$th degree $a_x^n$ in $m$ variables is singular if and only if the manifold of $R_{m-1}$ represented by the equation $a_x^n = 0$ admits an infinitesimal projective transformation of $R_{m-1}$, or, what amounts to the same thing, if the form $a_x^n$ itself admits a linear homogeneous infinitesimal transformation. It is now difficult to understand why the invariant theorists did not long ago determine even just all singular quaternary forms, for the invariant theory of these forms is indeed different from that of the general quaternary forms. Perhaps, however, this is because the invariant
\Folio{VIII}{Preface}{lie-III-contents}{\PrintNumber{VIII}{VIII}}theorists, being pure algebraists, had a certain aversion to the transcendental.

To this gap in the theory of forms\EDNote{fn1}{VIII}{*)}{Curiously enough, this gap is often not felt at all. If, incidentally, Mr \name{Maurer} asserts (Münchn. Ber. 1888, p.~104) that Mr \name{Christoffel} has proved rigorously that for the equivalence of two algebraic forms by a linear substitution the equality of their absolute invariants is both necessary and sufficient, it must be remarked that Mr \name{Christoffel} expressly restricts himself to \textit{general} forms in his proof.} there corresponds a quite similar gap in the theory of curvature. In curvature theory the question of the conditions for the congruence of \textit{imaginary} surfaces and curves has hitherto not been treated at all. For example, one has
not yet even developed, for the curves of length zero in ordinary space, the concepts that must be introduced in place of the curvatures that become illusory. All this shows most strikingly how incomplete both the theory of invariants and the theory of curvature hitherto developed are from the group-theoretic point of view.

\medskip
After this digression I return to continuing the account of the contents.

The \textit{fourth} Part deals with a number of particularly important categories of groups. In the first chapter of this Part, for example, all groups in as few variables as possible are established which are equally composed either with the general projective group or with the general linear or with the special linear group of $R_n$. In the second chapter the primitive projective groups of $R_n$ are investigated which are generalizations of the primitive projective groups of $R_3$, and it is shown that none of these groups can be transferred by a non-projective point transformation of $R_n$ into a projective group again.

Already in the first volume all finite continuous groups of $R_n$ were determined which possess the greatest possible transitivity in the infinitesimal, and on this a determination was based of all finite continuous groups of $R_n$ which possess the greatest possible transitivity in the finite. The result then given concerning the latter groups is correct, but it is derived from the proposition proved concerning the former groups by a passage to the limit whose justification is by no means clear a priori. Partly the importance of these results and partly reasons of systematic presentation
\Folio{IX}{Preface}{lie-III-contents}{\PrintNumber{IX}{IX}}therefore made it seem appropriate to furnish a new foundation for the propositions in question, whereby it was also possible to derive other important propositions at the same time. The third chapter of this Part is devoted to this purpose.

The fourth and fifth chapters of the Part deal with the continuous groups of $R_n$ ($n > 2$) for which a differential equation of second degree of the form
\[
\sum_{i\nu}^{1 \ldots n} f_{i\nu}(x_1 \ldots x_n) dx_i dx_\nu = 0
\]
remains invariant and for which, moreover, the greatest possible free mobility in the infinitesimal takes place in a certain sense. A \textit{special} case of this problem has already been dealt with by \name{Riemann}, for \name{Riemann} essentially seeks all such groups for which not only an equation of this kind but also the quadratic form $\Sigma f_{i\nu} dx_i dx_\nu$ itself remains invariant. \name{Riemann} finds the group of Euclidean and the group of non-Euclidean movements in $R_n$. I find in addition the group of similitudes and the group of reciprocal radii. These investigations of mine, which were first published in 1885, thus go considerably further than \name{Riemann}'s, but at the same time they provide a new foundation for the results stated without proof by \name{Riemann}, whose correctness was first confirmed by Messrs. \name{Christoffel} and \name{Lipschitz}. Mr \name{Killing}, who knows my paper on the subject of 1885, has seen fit to reproduce my treatment of the problem without essential alteration.

The last chapter of this Part briefly discusses how the concepts of group theory take shape for \textit{real analytic} groups and to what extent the general propositions of the theory can be extended to \textit{real nonanalytic} groups. The theory of the real nonanalytic groups is governed by the proposition that every \textit{transitive} real nonanalytic group for which certain differential quotients exist can be transferred by a real transformation into a real analytic group. I published this proposition as early as 1888 (Leipz. Ber. 1888, p.~17) and later (ibid. 1890, p.~360 ff.) also indicated the means sufficient for proving it. I would mention further that it is shown in the chapter in question how the theory discussed above, of groups that leave a differential equation of second degree invariant, takes shape when one restricts oneself to real groups.

\Folio{X}{Preface}{lie-III-contents}{\PrintNumber{X}{X}}
The \textit{fifth} Part is concerned with the foundations of geometry.

In the investigations on the foundations of geometry, besides \name{Euclid}, who will always maintain the first place, the names of \name{Lobachevsky} and \name{Riemann} play a particularly great role, but above all the name of \name{Riemann}. There is, however, an essential difference between \name{Lobachevsky} and \name{Riemann}. While \name{Lobachevsky} wished merely to continue the work of \name{Euclid} and to be, as it were, a second \name{Euclid}, \name{Riemann} took a quite different path by conceiving of space as a number manifold and applying all of analysis to this number manifold.

For \name{Euclid} the general concept of number, and hence in particular irrational number, does not exist from the outset. With him geometry has several stages, the first of which is in any case independent of the parallel axiom and of the general concept of magnitude.

At this first stage \name{Euclid} presupposes certain concepts, such as space, surface, curve, point, straight line, plane, and certain properties of these concepts. Furthermore, he postulates inter alia the concept of movement and the concepts of distance and angle, thus certain invariants of the movements. These concepts and their properties that he postulates suffice for constructing the first stage of his geometry. Only now does he introduce the parallel axiom and draw the conclusions that follow from it. Finally, he introduces the general concept of magnitude, and it should be remarked that his introduction of the concepts of magnitude of area and arc length rests essentially on certain axioms.

For a long series of centuries \name{Euclid}'s successors tried to improve \name{Euclid}'s system and in particular to avoid the parallel axiom. Of some interest in particular are certain investigations undertaken in the last century and rediscovered only very recently. Several mathematicians, such as \name{Saccheri} (1733), discovered by Mr \name{Beltrami}, and on the other hand \name{Lambert}, in a paper discovered by Mr \name{Stäckel}\EDNote{fn2}{X}{*)}{Leipziger Magazin für reine und angewandte Mathematik Vol. I, 1786. \name{Lambert}'s paper, which was published by \name{Bernoulli} after \name{Lambert}'s death, was written as early as September 1766.}, had recognized that three possibilities are conceivable a priori. If at the two points
\Folio{XI}{Preface}{lie-III-contents}{\PrintNumber{XI}{XI}}$A$ and $B$ of a straight line one erects two perpendiculars $AC$ and $BD$ of equal length towards the same side, then between the three hypotheses
\[
CD \gtreqless AB
\]
one has the choice. Attempts were then made to draw the consequences from each of these three hypotheses. In particular, \name{Lambert} infers from the first and the third hypotheses that the difference between the sum of the angles of a triangle and two right angles is proportional to the area of the triangle, and he expressly emphasizes that as soon as the first hypothesis is adopted, one has an absolute measure for each segment and there are then no longer any similar figures. \name{Lambert} adds further that the third hypothesis is realized on the sphere and even expresses the conjecture that the first hypothesis occurs on an imaginary spherical surface.

Although according to this \name{Lambert} already essentially possessed \name{Riemann}'s geometry in the plane\EDNote{fn3}{XI}{*)}{This disposes of the remark made on \mbox{\Go{lie-tg-III-en-S-394}{p.~394}}, which was written before we were acquainted with \name{Lambert}'s paper.}, he finally comes, through considerations whose insufficiency was already recognized by \name{Hindenburg}, to the conclusion that only the hypothesis $CD = AB$ is admissible.

\name{Lobachevsky} was apparently the first boldly to \textit{assert} that the hypothesis $CD > AB$ leads to a reasonable, self-contained geometry, both in the plane and in ordinary space. But whether \name{Lobachevsky} supplied a flawless proof of this assertion I do not venture to decide. I am not sufficiently familiar with \name{Lobachevsky}'s investigations for this, especially since these investigations have been published only in part in German or French. In any case his non-Euclidean geometry is correct, as the later investigations of \name{Riemann} and Mr \name{Beltrami} have shown. From them it follows, for example, that the \name{Lobachevsky} geometry of the plane is realized on certain manifolds of Euclidean space.

\name{Riemann} conceives of space as a number manifold, something which \name{Grassmann}, incidentally, had essentially done as early as 1844, but he further presupposes the whole of analysis as known. He considers, even if only implicitly, transformations of this manifold and requires that under these transformations a constantly positive quadratic form of the differentials remain invariant.
\Folio{XII}{Preface}{lie-III-contents}{\PrintNumber{XII}{XII}}Starting from such axioms, which admittedly are not sharply formulated, he arrives at the concept of the geodesic line and is led, by a most ingenious application of \name{Gauss}'s theory of the measure of curvature, to three different geometries, namely to Euclidean geometry, to that ordinarily designated as \name{Lobachevsky}'s, and to a third to which the name \name{Riemann}'s geometry has been given.

\name{Riemann}'s ingenious edifice
exists only in a rather concise sketch and in this form contains gaps as well as other defects. But he has in any case shown that for $n > 1$ there always exist $n$-times extended manifolds which possess constant measure of curvature in \name{Riemann}'s sense and whose measure of curvature has an arbitrary positive or negative value. He also remarked that the existence of $n$-times extended manifolds with constant positive \name{Riemann}ian measure of curvature is assured from the outset by the sphere of $(n + 1)$-times extended Euclidean space.

Mr \name{Beltrami} has given a simple picture of a manifold with constant negative \name{Riemann}ian measure of curvature by showing that for $n = 3$ such a manifold can be mapped to the interior of a real non-ruled surface of second degree in $R_3$. In this connection I also recall \name{Cayley}'s projective determination of metric. As far as I can see, the merit of the related investigations by Mr \name{F. Klein}
on non-Euclidean geometry lies essentially in the fact that the results of his predecessors are \textit{popularized} in them. In doing so \name{Klein} uses the concepts of infinitesimal transformation and one-term group originating with me.

\name{Riemann} conceives, even if only \textit{implicitly}, of the movements of space as transformations which form a group, and attempts, as we may express it, to characterize this group by simple properties. Mr v.~\name{Helmholtz} attempted to go further in this direction, but unfortunately one cannot say that his attempt, which admittedly has much interest, was successful, for his mathematical considerations rest on false assumptions. If I am not mistaken, I have succeeded in completely settling the problem that was implicitly posed by \name{Riemann} and was treated, but not settled, by Mr v.~\name{Helmholtz}. The details will be found in Chapters 21, 22 and 23.

In the investigations on the foundations of geometry undertaken by Messrs. v.~\name{Helmholtz}, de~\name{Tilly}, \name{F. Klein}, \name{Lindemann}
\Folio{XIII}{Preface}{lie-III-contents}{\PrintNumber{XIII}{XIII}}and Killing, a number of gross errors occur which ultimately rest on the fact that the authors of these investigations possessed either no or only very inadequate knowledge of group theory. Since these errors are in part quite instructive, they are gone into in detail in the Part on the foundations of geometry. As regards Mr Lindemann in particular, cf. further the end of \S~146. Admittedly the assessment of all these works is greatly impeded by the lack of precision of expression noticeable in them.

\medskip
The \textit{sixth} and final Part contains a number of extremely important general investigations of finite continuous groups.

Chapter 25 is concerned with the fundamental theorems of group theory. The aim in this is to bring out more sharply the ideas underlying these propositions and their proofs. In addition, further similar general propositions are established which are calculated to throw new light on the fundamental concepts and propositions. The attempt that has been made elsewhere to give a new and simpler foundation for my fundamental theorems is also touched upon.

I cannot concede that Mr Schur has given a truly simpler foundation for my fundamental theorems. Quite apart from the fact that Mr Schur from the outset adopts a much more specialized standpoint than I do, the simplifications that he apparently achieves at some points are also based on his proving only certain parts of my propositions in question. In this way, of course, abridgements of proofs can almost always be achieved. By this I by no means intend to deny that these investigations of Mr Schur have their value as well, quite apart from the truly new results which Mr Schur has found elsewhere and which do not enter into the question here. In all Schur's papers on group theory one finds conscientiousness and seriousness, qualities which unfortunately are absent in too many papers that nevertheless come forward with great pretensions.

\medskip
The 26th chapter shows how one can bring an $r$-term group with known finite equations to the canonical form that is determined by the infinitesimal transformations of the group.
\Folio{XIV}{Preface}{lie-III-contents}{\PrintNumber{XIV}{XIV}}It turns out that, as regards integrations, at most quadratures are necessary for this.

In Chapter 27 the problem of determining all $r$-term transitive groups of given composition is taken up anew, and the solution of this problem given in Vol.~I is completed. It is shown that the integrations that were necessary for settling the problem according to Vol.~I amount in the least favourable case to quadratures.

Chapter 28 deals with the theory of composition. This extremely important theory actually forms the starting point of my general investigations of finite continuous groups, and I have also obtained a large number of important results concerning the theory of composition. These results, which are of the greatest significance especially for the application of group theory, are set out fairly completely in Chapter 28. The considerably further-reaching results obtained elsewhere in more recent times are reported fairly fully in the concluding chapter.

\medskip
My investigations on transformation groups had already been brought to a conclusion in 1884 and were afterwards completed only in details.

Since 1884 a number of group-theoretic investigations have now also been carried out elsewhere. Several of these papers are of a \textit{purely group-theoretic} character and, insofar as they concern \textit{finite} continuous groups, have mostly been carried out by German investigators. Here I mention Engel, Killing, Study, Schur, Scheffers, Maurer, further Page (American), Werner, Umlauf and Knothe, and among Frenchmen de Tannenberg, Tresse and Cartan. These papers are briefly discussed in Chapter 29. Other works by Engel and Żorawski on the one hand and by Picard and Tresse on the other are concerned with infinite continuous groups and therefore cannot be discussed more closely in this work.

Still other, in part extraordinarily important, works apply the theory of \textit{finite} continuous groups to differential equations. Here Messrs. Picard and Vessiot are in the first rank, followed by Appell, Painlevé and many other Frenchmen. All these works, like those just mentioned on infinite groups, can only be taken into account in the separate work that I intend to write, again with Engel's support, on
\Folio{XV}{Preface}{lie-III-contents}{\PrintNumber{XV}{XV}}differential invariants, infinite groups and the theory of integration.

Naturally it is still less possible to go into the numerous but mostly trivial papers in which, since 1885, following Sylvester's example, differential invariants for a number of special groups have been established.

The work concludes with a subject index to all three volumes, which Prof.~Engel has prepared.

\medskip
In concluding so extensive a work as the present one, I feel the need once again to characterize in broad outline the viewpoints which have governed my entire scientific activity, and to open up a few prospects for the future.

The concept of \textit{transformation} arose out of geometry. \textit{Projection} is the oldest transformation. It occurs already among the ancient Greeks, but was first used systematically by the great geometer Poncelet. Only later did analysis take possession of it and create the theory of \textit{projective} and \textit{linear homogeneous transformations}. \textit{Transformation by reciprocal radii}, too, occurs first with the geometers, although admittedly a physicist, W.~Thomson, was the first to recognize its great importance. Geometry further developed the principle of duality and the doctrine of transformation by reciprocal polars. Legendre already used this transformation in the theory of \textit{minimal surfaces}. Poncelet and Gergonne showed its extraordinary scope, while Plücker developed the idea underlying this transformation in its true generality and carried it through consistently.

For me, too, the significance of the concept of \textit{transformation} first became clear in \textit{geometry}. In pursuing Plücker's ideas concerning the change of spatial element, I arrived as early as 1868 at the general concept of contact transformation\EDNote{fn4}{XV}{*)}{Ampère's and Jacobi's fine preliminary works were then still unknown to me. But Ampère considers only a special class of contact transformations and Jacobi's general definition is incorrect.}. Among other things this concept led me to a remarkable connection between projective and metric geometry. It turned out that the investigation of relations \textit{which remain unaltered under projective transformations} is equivalent to the investigation
\Folio{XVI}{Preface}{lie-III-contents}{\PrintNumber{XVI}{XVI}}of relations \textit{which remain invariant under a certain category of contact transformations}, a category which governs metric geometry\EDNote{fn5}{XVI}{*)}{I expressed these ideas distinctly as early as 1871 (Ges.\ d.\ Wiss.\ zu Christiania).}.

Very soon I also recognized the great significance \textit{that the concept of transformation has for analysis}. I noticed (1870---71) that the classical theories of integration up to that time always concern differential equations which admit certain known groups of transformations. In the spring of 1872 I found that the theory of partial differential equations of the first order can be conceived of as a transformation theory. My starting point in this was the introduction of the concept of \textit{infinitesimal contact transformation}. In the same year, 1872, I developed a complete invariant theory of the infinite group of all contact transformations and completely solved the equivalence problem for expressions of the \textit{first} order with respect to this group. But I did not restrict myself to this group, and already in 1872---73 treated certain of its infinite subgroups\,---\,my function groups\,---\,and developed a complete invariant theory for each such group.

On the other hand, in the years 1870---74 I developed the concept of the \textit{finite continuous group} and recognized its far-reaching importance for geometry and the theory of differential equations. Already in 1870---72 I applied the finite continuous groups to the theory of integration, and as early as 1872 I sketched an invariant theory \textit{of the infinite group of all point transformations}.

Thus the concepts of \textit{transformation} and \textit{transformation group} came increasingly into the foreground for me and I gradually developed a general \textit{theory of transformations}\EDNote{fn6}{XVI}{**)}{Descartes was the first to interpret the \textit{equation} $y = f(x)$ as a curve (and the equation $z = f(x, y)$ as a surface). Modern mathematics interprets a \textit{system of equations} such as $x_1 = f(x,\allowbreak{} y),\ y_1 = \varphi(x,\allowbreak{} y)$ as a transformation. Function theory considers the equation $x_1 + iy_1 = f(x + iy)$ as the determining equation of a conformal transformation. The study \textit{of the transformations in themselves} is therefore a step analogous to the step that Descartes took when he introduced the concept of coordinates.}.

F.~Klein, to whom I communicated all these ideas of mine in the course of these years, was thereby led to develop similar viewpoints for \textit{discontinuous} groups. In his Erlangen Programme, where he reports on his ideas and mine, he speaks in addition
\Folio{XVII}{Preface}{lie-III-contents}{\PrintNumber{XVII}{XVII}}of groups that according to my terminology are neither continuous nor discontinuous. For example, he speaks of the group of all Cremona transformations and of the group of distortions. That there is an essential difference between these kinds of groups and the groups called continuous by me, \textit{namely that my continuous groups can be defined by differential equations, whereas this is not the case with those groups}, evidently escaped him completely. Also, almost no trace of the so important concept of the differential invariant is to be found in Klein's programme. Klein has no share in this concept, upon which alone a \textit{general} invariant theory can be founded, and it was only from me that he learned that every group defined by differential equations determines differential invariants which can be found by the integration of complete systems.

I feel obliged to enter into these explanations here because Klein's pupils and friends have repeatedly represented incorrectly the mutual relation between Klein's works and mine, and because on the other hand some remarks with which Klein accompanied the reprints of his interesting programme in four different journals so far\EDNote{fn7}{XVII}{*)}{Annali di matem.; Annales de l'École Normale; Math.\ Ann.; Bulletin of the New York math.\ society.} might be misunderstood. I am no pupil of Klein, nor is the converse the case, even if it might perhaps be nearer to the truth.

In raising all this here I am of course not thinking of criticizing Klein's original production within the theory of algebraic equations and function theory. I esteem Klein's talents highly, and shall never forget the sympathetic interest with which he has always followed my scientific endeavours, but I believe, for example, that he does not sufficiently distinguish between induction and proof, between introducing a concept and making use of it.

\medskip
The present work supplies a purely abstract theory of finite continuous groups. Later two other works are to follow in which the applications of group theory are to come more into the foreground. One of these works, which I intend to prepare again with the support of Prof.~Engel, will give an independent theory of differential invariants and on it
\Folio{XVIII}{Preface}{lie-III-contents}{\PrintNumber{XVIII}{XVIII}}found the theory of infinite continuous groups. In this way a \textit{new} foundation of the theory of finite continuous groups will also result at the same time. In addition, however, this work is to contain the application of group theory to the integration of differential equations. The second work, in whose composition Mr Dr Scheffers will support me, is to be devoted to geometry. In it I intend to give a detailed account of all my geometrical investigations, which likewise often concern group theory, the theory of contact transformations and differential equations.

Here I shall merely indicate briefly the viewpoints which will govern the composition of the first of the two planned works.

First, in this work the theory of differential invariants is to be developed fully, that is, the general invariant theory of arbitrary continuous groups.

Quite a number of such invariant theories have already been developed in the course of time.

The Euler--Monge theory of curvature is nothing other than a theory of differential invariants with respect to the group of all \textit{movements}. This conception, which originates with me, appears probably for the first time in my papers of the year 1883. Soon afterwards, in 1884, I also showed that the Gauss--Minding theory of deformation is the invariant theory of a certain infinite continuous group. These are probably the first two invariant theories of continuous groups\EDNote{fn8}{XVIII}{*)}{For discontinuous groups two invariant theories have been developed, one in the theory of algebraic equations by Lagrange and Galois, the other in number theory by Gauss and his successors.}.

The third invariant theory is that of the linear group, founded by Cayley after it had been prepared by works of Cauchy, Jacobi, Eisenstein, Hesse and Boole. In it, too, differential invariants play a role, for all the operations of differentiation by which, for example, one obtains new invariants from invariants are nothing other than differential invariants with respect to certain groups which can be formed very simply from the linear homogeneous group.

The investigations of Riemann and those of Christoffel and Lipschitz (1870) connected with them are an extension of the Gauss--Minding invariant theory to $n$ dimensions.

The fourth invariant theory is my
\Folio{XIX}{Preface}{lie-III-contents}{\PrintNumber{XIX}{XIX}}invariant theory of the infinite group of all contact transformations and of certain infinite subgroups contained in it, published in 1870---1874.

The fifth is the invariant theory of the infinite groups of all point transformations which I sketched in the years 1872---1878. In this I am thinking chiefly of my theory of the similarity of finite continuous groups and of my theory of integration of a complete system with known infinitesimal transformations.

In the years 1879---83 \name{Laguerre} and \name{Halphen}\EDNote{fn9}{XIX}{*)}{\name{Halphen} has made the attempt to establish a concept of group which differs from mine, but his concept of group is trivial and has not yet been applied anywhere. \,---\, Already in the years 1870---74 I repeatedly drew attention to differential equations which admit groups, and among other things developed a series of fundamental propositions concerning \textit{the differential equations that remain invariant under a finite continuous group of the plane.} The investigations of \name{Halphen} on the differential invariants of the projective group attach to this as \textit{developments} for special groups.} developed an extremely important theory of ordinary linear differential equations which can be conceived of as the invariant theory of a certain infinite group, the sixth in the series.

Finally, in the years 1883---84 I developed a general invariant theory for all groups that can be defined by differential equations. On this occasion I also showed that the concept of \textit{differential parameter}, which \name{Lamé} and \name{Beltrami} had introduced in special cases, \textit{can be extended to all continuous groups}, and that every differential parameter is a differential invariant of a certain prolonged group.

It is clear that this invariant theory of mine for all continuous groups embraces all the invariant theories discussed previously. The task in the planned work will therefore be to develop this theory fully and in the greatest generality. In connection with it, at the same time a comprehensive theory of all continuous groups that can be defined by differential equations will be given, a theory in which the finite and infinite continuous groups appear to be essentially on an equal footing. To this a complete settlement of the equivalence problem for all these continuous groups will be appended.

\medskip
It now remains for me to show in what sense the theory of differential equations is to be treated in the planned work.

\Folio{XX}{Preface}{lie-III-contents}{\PrintNumber{XX}{XX}}
The principal task of mathematics is to determine unknown things from known properties. These properties can \textit{mostly} be expressed by equations in which either only the unknown quantities themselves or also their differential quotients occur.

In the first case one has the problem of solving equations, among others that of solving an \textit{algebraic} equation with one unknown. In the second case one has the problem of integrating differential equations.

\name{Galois} was the first to recognize quite clearly how extraordinarily important the concepts of a \textit{group of substitutions} and of an \textit{invariant of a discontinuous group} are for treating problems of the former kind. The significance of the concept of a \textit{continuous group} for the theory of differential equations and the connection of this concept with the concepts of \textit{invariant}, \textit{differential invariant} and \textit{differential parameter} were discovered by me.

The theory of differential equations rests in the first place on function theory. The latter furnishes the proofs for the existence of solutions and investigates the simplest dependencies defined by the differential equations. For example, it studies the functions arising by integration of algebraic functions and by inversion of these integrals.

In this way one arrives at classes of functions. If one now wishes, say, to integrate an ordinary differential equation of the $n$th order between $x$ and $y$, one can ask whether $y$ as a function of $x$ belongs to one of the classes of functions thus obtained. That is the purely function-theoretic mode of treatment. But one can also ask whether it is possible to introduce, in place of $x$ and $y$, new variables $x$ and $y$ such that the given differential equation acquires a form which one can integrate with the aid of known classes of functions. It is this question that has been decisive in my investigations of differential equations.

For example, for me the theory of integration of a partial differential equation of the first order
\[
f(z, x_1 \ldots x_n, p_1 \ldots p_n) = 0
\]
rests simply on the proposition that every such equation can acquire the form $p_1 = 0$ through a contact transformation.

Furthermore, I noticed that \name{Monge}'s original theory of integration of partial differential equations of the second order leads to the goal only for equations which can be brought by a contact transformation either to the form $r = 0$ or to the form $s = 0$. On this observation I founded new and fine
\Folio{XXI}{Preface}{lie-III-contents}{\PrintNumber{XXI}{XXI}}theories of integration, in that I first asked whether the given equation could perhaps acquire the form $s = 0$. If this was possible, it was advantageous to seek the transformation in question.

Thus, for example, in the theory of partial differential equations of the second order one must in general first seek integrable forms, secondly determine the criteria by which one can recognize whether given differential equations can be reduced to integrable forms, and finally, thirdly, if they can, develop general methods for this reduction.

In \textit{seeking the criteria discussed}, which incidentally are furnished by the theory of differential invariants, the question is in the first place whether or not the integrable form in question admits a continuous group. Hence in general one must determine all differential equations which admit continuous groups, and bring them to canonical forms. This is a highly interesting problem, which, for example, I have completely settled for ordinary differential equations between two variables. I have also devoted much work to settling the problem for partial differential equations of the second order, although I have published comparatively little on the subject.

Also \textit{in reducing a differential equation to a canonical form}, it is essential whether or not the equation admits a continuous group. If it admits none, the reduction is no problem of integration at all.

A large number of the problems of integration to which one arrives on the path indicated can be reduced to the problem of integrating a complete system that admits known infinitesimal transformations. The new work will therefore bring an exhaustive account of the rational theory of integration, originating with me, of this last problem, and it will further show that many fundamental problems can be reduced precisely to this problem.

The mode of regarding the theory of differential equations just indicated falls entirely under group theory. Recent investigations by \name{Picard} and \name{Vessiot} have shown that the other, purely function-theoretic mode of treating differential equations can also be connected with group theory, at least for the present as far as the theory of linear ordinary differential equations is concerned. Of course these investigations also will receive detailed consideration.

\Folio{XXII}{Preface}{lie-III-contents}{\PrintNumber{XXII}{XXII}}
I have already emphasized the significance my group theory possesses for geometry, differential equations and invariant theory. I now wish briefly to indicate also what significance it has for the elements of mathematics.

If, rightly or wrongly, one regards geometry as an empirical science, while conceiving mathematics and \textit{analysis} in general as a purely abstract science, it is natural to use analysis \textit{in its full extent} for the construction of geometry. Then it is natural, with \name{Riemann}, to place at the head of geometry the axiom that space is a number manifold, and in general to take the path followed in Part 5 of the present volume. Without going into a repetition of what was said earlier, I would only remark that the foundation of geometry given by \name{Riemann} and me possesses certain points of contact with the considerations which \name{Grassmann} undertook as early as 1844, but which admittedly are by far less \textit{general} and less precise. I believe that the starting point in \name{Grassmann}'s considerations, which admittedly appear vague to me, is the same as in \name{Riemann}, namely the number manifold, and that these considerations in a certain sense are also to be conceived as group-theoretic.

My group theory also sheds light on the elements of arithmetic. The concept \textit{of a bounded number system with associative multiplication}, originating with \name{Hamilton} and his successors, falls under my concept of group, as \name{Poincaré} and \name{Study} have shown, and thereby receives a quite new illumination. That the general concept of a bounded number system already has great interest in itself is shown in a most remarkable way by my concept of infinitesimal transformation and by my conception of the \name{Poisson} bracket expression as a \textit{multiplication} of infinitesimal transformations. Finally, calculation with \name{Grassmann}'s complex numbers can also be conceived as a group-theoretic calculus.

That group theory is also of great importance for the elements and principles of mechanics was already mentioned above.

Group theory thus sheds new light in all directions.

\medskip
In conclusion, a few personal remarks.

As a young student in 1863 I attended a short course of lectures by my distinguished countryman \name{L.~Sylow} on \name{Galois}'s
\Folio{XXIII}{Preface}{lie-III-contents}{\PrintNumber{XXIII}{XXIII}}theory of algebraic equations. Although I only conceived the idea of appearing as an author in mathematics much later (1868), there can be no doubt that these lectures exerted an influence on me. I recall further with gratitude the interest shown by \name{Clebsch} and by Messrs. \name{Cremona}, \name{Felix Klein}, \name{Adolph Mayer} and especially \name{Camille Jordan} in my very first investigations of partial differential equations and of \textit{differential equations admitting infinitesimal transformations}. Although I am not conscious of having received direct stimulus from those named to any greater extent than is evident from the indications given in this work, I must nevertheless acknowledge that the sympathetic interest I found among them was and still is of the greatest value to me.

I feel particularly indebted to Mr \name{G.~Darboux}, who has always shown the greatest interest in my \textit{geometrical} investigations in particular. It was of inestimable significance for my scientific career that \name{Darboux}, in his brilliant lectures, continually drew his pupils' attention to my investigations.

Mr \name{E.~Picard} is the first mathematician who recognized the importance of my \textit{group-theoretic} investigations and both acknowledged it publicly and demonstrated it by works of his own. Here I need not enter again into the various new and \textit{immensely valuable} applications of my theories that \name{Picard} has made since 1883. But I should like to thank him for having strongly emphasized the importance of my group theory on so many occasions.

I owe thanks to many others as well. Mr \name{Poincaré}, who, following \name{Cauchy}'s example, works in all fields of mathematics, has repeatedly made interesting applications of my group theory. I am especially grateful to him for having taken my side in my dispute over the foundations of geometry, as \name{Picard} did later, while my opponents tried to leave my works on this subject unnoticed.

I also have to thank the Royal Saxon Ministry of Public Education, which has opened up a wider sphere of activity for me at the venerable University of \textit{Leipzig}.

To Mr \name{Jules Tannery}, who with outstanding skill and great success directs the mathematical and scientific division of the \textit{École Normale Supérieure} in \textit{Paris}, I owe an
\Folio{XXIV}{Preface}{lie-III-contents}{\PrintNumber{XXIV}{XXIV}}inestimable addition to the pupils I have found in \textit{Leipzig}. For a number of years he has prevailed upon the ablest young mathematicians of this institution to come to me at \textit{Leipzig} to study my theories with me myself. I have attempted to give expression in the dedication of this work to my gratitude for the outstanding pupils who have been allotted to me in this way. Although from the outset I expected the best from the works of these young men who combine great talent with outstanding knowledge, I can already say that my expectations have been completely fulfilled.

Professor \name{Engel} occupies a quite special position in relation to me. At the instigation of \name{F.~Klein} and \name{A.~Mayer}, he went to Christiania in 1884 to support me in elaborating a coherent account of my theories. He has undertaken this task, whose extent we did not yet suspect at the time, with perseverance and ability which are hard to equal. In this time he has also developed a number of important independent ideas, but has most unselfishly forgone presenting them in detail and systematically. Instead, he has contented himself with brief communications about them which have appeared in the Mathematischen Annalen and especially in the Leipziger Berichten, and he has devoted his talents and all the free time left to him by his lectures unceasingly to the task of presenting my theories as thoroughly and completely, as systematically, but especially as \textit{exactly} as can possibly be done. By this selfless activity, which now extends already over a period of nine years, he has put me and, I believe, the whole scientific world under the greatest obligation. Personally, I have also to thank him for the support that my teaching activity at the University of \textit{Leipzig} has received from his lectures.

Much trouble as we both, \name{Engel} and I, have expended on the present work, it nevertheless lies in the nature of the matter that a few minor oversights may have occurred. Such possible oversights are sufficiently excused by the extent of the work and by the novelty of the theories presented in it. On the other hand, individual subjects could only be touched on, and in that case it is self-evident that the corresponding expositions sometimes still need completion. Here I recall only the representation of contact transformations in connex coordinates (III, 530---532). There the problem is solved completely of establishing all
\Folio{XXV}{Preface}{lie-III-contents}{\PrintNumber{XXV}{XXV}}transformations that leave the three expressions $\Sigma u_\nu x_\nu$, $\Sigma u_\nu dx_\nu$, $\Sigma x_\nu du_\nu$ invariant. On the other hand, it is also clear that every such transformation represents a contact transformation, but remarkably, individual contact transformations, for example duality, elude this representation. I reserve the right to develop all these relations in detail on another occasion. \,---\,

Nor can I leave unmentioned here the activity of Mr Dr Scheffers in Leipzig. Already as a student Scheffers supported my teaching activity at the University of \textit{Leipzig} through the careful elaborations of my lectures that he provided. Now detailed expositions of these lectures of mine by his hand are available in two different volumes and I do not hesitate to characterize these expositions of his as extremely meritorious achievements. If the lectures now appearing as an introduction to group theory seem somewhat too extensive, this is because these lectures are intended and suited to introduce not only \textit{each individual} one of the three volumes of the present work, but also the two works on invariant theory and on geometry which I intend to prepare with the support of Engel and of Scheffers.

I cannot conclude without recalling the publishing house of B. G. Teubner, which from the beginning has rendered such inestimable services to the mathematical sciences. It lies in the nature of the matter that such extensive works dealing with such a new subject do not hold out to the publisher any assured profit. All the more highly must I esteem the fact that the publishing house has at all times responded with the greatest willingness to all the wishes expressed by me and my collaborators Engel and Scheffers.

\medskip
September 1893.
\begin{flushright}
\textbf{Sophus Lie.}
\end{flushright}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-en-S-XXVI}]{Printed contents}

\Folio{XXVI}{Printed contents}{lie-III-contents}{\PrintNumber{XXVI}{XXVI}}
\begin{center}
{\Large Table of Contents.}

\medskip
\rule{2cm}{0.4pt}

\medskip
{\large\textbf{Third and Final Volume.}}
\end{center}

\medskip
\begin{center}
\hyperlink{lie-tg-III-en-Abth-I}{\textbf{Part I.}}
\end{center}
\noindent\hfill{\small Page}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Abth-I}{\makebox[2.2cm][l]{}\emphasis{The Finite Continuous Groups of the Straight Line and the Plane}}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-1}{1}---\hyperlink{lie-tg-III-en-S-121}{121}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-1}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{1.}}Determination of All Finite Continuous Transformation Groups of the Simply Extended Manifold}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-1}{1}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-2}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{2.}}Determination of All Subgroups of the General Projective Group on the Straight Line and of the General Linear Homogeneous Group in the Plane}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-12}{12}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-3}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{3.}}Determination of All Finite Continuous Groups of Point Transformations of the Plane}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-28}{28}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-4}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{4.}}Classification of the Finite Continuous Groups of Point Transformations of the Plane.}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-58}{58}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-5}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{5.}}Determination and Classification of All Projective Groups of the Plane}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-78}{78}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-6}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{6.}}Determination of All Linear Homogeneous Groups in Three Variables}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-109}{109}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-en-Abth-II}{\textbf{Part II.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Abth-II}{\makebox[2.2cm][l]{}\emphasis{The Finite Continuous Groups of Ordinary Space}}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-122}{122}---\hyperlink{lie-tg-III-en-S-178}{178}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-7}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{7.}}Determination of All Primitive Groups of Triply Extended Space}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-122}{122}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-8}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{8.}}Determination of Certain Imprimitive Groups of Triply Extended Space}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-141}{141}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-en-Abth-III}{\textbf{Part III.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Abth-III}{\makebox[2.2cm][l]{}\emphasis{The Projective Groups of Ordinary Space}}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-179}{179}---\hyperlink{lie-tg-III-en-S-262}{262}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-9}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{9.}}Curves and Surfaces of Ordinary Space Which Admit Projective Groups}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-180}{180}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-10}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{10.}}The Projective Group of a Surface of Second Degree in Ordinary Space}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-198}{198}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-11}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{11.}}The Group of Euclidean Movements and Similitudes.}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-210}{210}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-12}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{12.}}The Primitive Projective Groups of Ordinary Space}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-224}{224}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-13}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{13.}}The Imprimitive Projective Groups of Ordinary Space}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-232}{232}}

\par\Needspace{5\baselineskip}
\Folio{XXVII}{Printed contents}{lie-III-contents}{\vtop{\offinterlineskip\hbox to 32pt{\hfil \PrintNumber{XXVII}{XXVII}}\vskip3pt\hbox to 32pt{\hfil \PrintNumber{[XXVIII]}{[XXVIII]}}}}
\begin{center}
\hyperlink{lie-tg-III-en-Abth-IV}{\textbf{Part IV.}}
\end{center}
\noindent\hfill{\small Page}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Abth-IV}{\makebox[2.2cm][l]{}\emphasis{Investigations on Various Kinds of Groups of $n$-Times Extended Space}}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-263}{263}---\hyperlink{lie-tg-III-en-S-392}{392}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-14}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{14.}}Groups Equally Composed with Certain Projective Groups}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-264}{264}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-15}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{15.}}General Observations on Certain Primitive Projective Groups of $n$-Times Extended Space}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-283}{283}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-16}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{16.}}Determination of All Finite Continuous Groups of the $R_n$ Which Are as Transitive as Possible}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-296}{296}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-17}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{17.}}Groups of the $R_n$ with an Invariant Equation of the Form:\\$\displaystyle\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0.$}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-314}{314}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-18}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{18.}}Some Properties of the Groups Found in the Preceding Chapter}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-346}{346}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-19}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{19.}}The Real Groups}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-360}{360}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-en-Abth-V}{\textbf{Part V.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Abth-V}{\makebox[2.2cm][l]{}\emphasis{Investigations on the Foundations of Geometry}}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-393}{393}---\hyperlink{lie-tg-III-en-S-543}{543}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-20}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{20.}}Determination of All Groups of $R_3$ for Which Two Points Have One and Only One Invariant, Whereas More Than Two Points Have No Essential Invariant}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-399}{399}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-21}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{21.}}Critique of Helmholtz's Investigations}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-437}{437}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-22}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{22.}}First Solution of the Riemann-Helmholtz Problem}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-471}{471}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-23}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{23.}}Second Solution of the Riemann-Helmholtz Problem.}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-498}{498}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-24}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{24.}}Critique of Some Recent Investigations on the Foundations of Geometry}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-524}{524}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-S-535}{\makebox[2.2cm][l]{}Concluding Remarks on Part V}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-535}{535}}

\medskip
\begin{center}
\hyperlink{lie-tg-III-en-Abth-VI}{\textbf{Part VI.}}
\end{center}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Abth-VI}{\makebox[2.2cm][l]{}\emphasis{General Considerations on Finite Continuous Groups}}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-544}{544}---\hyperlink{lie-tg-III-en-S-815}{815}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-25}{\makebox[2.2cm][l]{\makebox[1.0cm][l]{Chap.}\makebox[0.8cm][r]{25.}}The Fundamental Theorems of Group Theory}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-545}{545}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-26}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{26.}}The Transformation of the Finite Equations of an $r$-Term Group into Their Canonical Form.}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-607}{607}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-27}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{27.}}The Determination of All Transitive $r$-Term Groups of Given Composition.}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-635}{635}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-28}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{28.}}General Considerations on the Composition of $r$-Term Groups.}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-665}{665}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-Kap-29}{\makebox[2.2cm][l]{\makebox[1.0cm][c]{,,}\makebox[0.8cm][r]{29.}}The Group-Theoretic Work of Others}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-753}{753}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-S-816}{\makebox[2.2cm][l]{}Subject Index to Volumes I, II and III}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-816}{816}}

\noindent\hangindent=2.2cm\hyperlink{lie-tg-III-en-S-829}{\makebox[2.2cm][l]{}Index of Names to Volumes I, II and III}~\dotfill~\mbox{\hyperlink{lie-tg-III-en-S-829}{829}}

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{14\baselineskip}
\Folio{1}{Chapter 1}{lie-III-contents}{\PrintNumber{1}{1}}
\LieAbtheilung{lie-tg-III-en}{I}{The Finite Continuous Groups of the Straight Line and the Plane.}{Part I. The Finite Continuous Groups of the Straight Line and the Plane.}

The present first Part contains the determination of all finite continuous groups of point transformations on the straight line and in the plane (Chapters 1, 3, 4). Furthermore, it contains the determination of all projective groups on the straight line and in the plane (\mbox{\Go{lie-tg-III-en-Kap-2}{Chap.~2}}, \mbox{\Go{lie-tg-III-en-Par-4}{§~4}} and \mbox{\Go{lie-tg-III-en-Kap-5}{Chap.~5}}). In connection with these investigations all linear homogeneous groups in two and three variables are also established (\mbox{\Go{lie-tg-III-en-Kap-2}{Chap.~2}}, \mbox{\Go{lie-tg-III-en-Par-5}{§~5}} and \mbox{\Go{lie-tg-III-en-Kap-6}{Chap.~6}}). It should further be mentioned that by the developments of Chaps.~3 and 4 in conjunction with Chap.~23 of Volume II the determination of all finite continuous groups of contact transformations of a plane is also accomplished (see \mbox{\Go{lie-tg-III-en-Kap-4}{Chap.~4}}, \mbox{\Go{lie-tg-III-en-Par-19}{§~19}}).

The results of the first Part have been characterized in general by what has been said. In particular, what emerges concerning the form of the groups determined may be emphasized. Namely, it turns out that the finite continuous groups of the straight line are all similar to projective groups. Admittedly this no longer holds for the plane, but in the plane too the infinitesimal transformations of every finite continuous group can be brought to a very simple form. In the transitive groups only exponential functions occur in this form besides entire rational functions, while in the intransitive groups arbitrary functions occur. Lie published these important results on the form of the groups on the straight line and in the plane as early as 1874 in no.~22 of the Gött. Nachr.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{1}{Determination of All Finite Continuous Transformation Groups of the Simply Extended Manifold.}{Chapter 1. Determination of All Finite Continuous Transformation Groups of the Simply Extended Manifold.}

We first develop two different methods that give us without difficulty all the transformation groups of the simply extended
\Folio{2}{Chapter 1}{lie-III-contents}{\PrintNumber{2}{2}}manifold. Then we show that the determination of these groups already follows almost immediately from the results of Chap.~29 in Volume I.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{1}

An $r$-term group of the simply extended manifold $x$ is represented by an equation of the form:
\[
x' = f(x, a_1 \ldots a_r)
\]
with $r$ parameters $a_1 \ldots a_r$. It is generated by $r$ independent infinitesimal transformations:
\[
X_1 f = \xi_1(x)\frac{df}{dx},\ \ldots X_r f = \xi_r(x)\frac{df}{dx},
\]
which in pairs satisfy relations of the form:
\begin{gather*}
(X_i X_k) = \left(\xi_i \frac{d\xi_k}{dx} - \xi_k \frac{d\xi_i}{dx}\right)\frac{df}{dx} = \sum_{1}^{r}{}^{s} c_{iks} X_s f \\
\range{i, k = 1 \ldots r}
\end{gather*}

The general infinitesimal transformation of our group reads:
\[
Xf = \sum_{1}^{r}{}^{k} e_k \xi_k(x) \cdot \frac{df}{dx} = \xi(x)\frac{df}{dx},
\]
where $e_1 \cdots e_r$ denote arbitrary constants. Now since $X_1 f \cdots X_r f$ are independent infinitesimal transformations and since, consequently, $\xi_1 \ldots \xi_r$ satisfy no linear relation:
\[
a_1 \xi_1 + \cdots + a_r \xi_r = 0
\]
with constant coefficients, the function:
\[
\xi = e_1 \xi_1 + \cdots + e_r \xi_r
\]
with the $r$ arbitrary constants $e_1 \ldots e_r$ is the general solution of a linear differential equation of the $r^{\text{th}}$ order:
\[
\frac{d^r \xi}{dx^r} + \alpha_1(x) \cdot \frac{d^{r-1} \xi}{dx^{r-1}} + \cdots + \alpha_{r-1}(x)\frac{d\xi}{dx} + \alpha_r(x) \mathbin{.} \xi = 0,
\]
which in turn completely determines the general infinitesimal transformation of our group and with it the group itself. We therefore see that \textit{the defining equations \deutsch{Definitionsgleichungen} \textup{(cf. Vol.~I, Chap.~11)} of an $r$-term transformation group of the simply extended manifold consist of a linear ordinary differential equation of the $r^{\text{th}}$ order.}

We now imagine the infinitesimal transformations of our group expanded in powers of $x$ in the neighbourhood of a point in general position which we choose as the origin of coordinates.
\Folio{3}{Chapter 1}{lie-III-contents}{\PrintNumber{3}{3}}The defining equation, which has been resolved with respect to the differential quotient of the $r^{\mathrm{th}}$ order of $\xi$, shows (loc. cit., p.~188~ff.) that in our group no infinitesimal transformation of the $r^{\mathrm{th}}$ or higher order in $x$ is present, that is, no infinitesimal transformation whose series expansion in $x$ begins with terms of the $r^{\mathrm{th}}$ or higher order. On the other hand, we may always imagine $r$ independent infinitesimal transformations of the group chosen in such a way that one each is of order zero, first, $\ldots (r - 1)^{\mathrm{th}}$ in $x$:
\hypertarget{lie-tg-III-en-Kap-1-Eq-1}{}
\begin{equation}\tag{1}
\left\{
\begin{array}{@{}l@{\;}l@{}}
X_0 f &= (1 + a_0 x + \cdots) \frac{df}{dx} \\[4pt]
X_1 f &= (x + a_1 x^2 + \cdots) \frac{df}{dx} \\[4pt]
\multicolumn{2}{c}{.\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .\quad .} \\[4pt]
X_{r-1} f &= (x^{r-1} + a_{r-1} x^r + \cdots) \frac{df}{dx} .
\end{array}
\right.
\end{equation}
These $r$ independent infinitesimal transformations can of course be used in place of those originally chosen: $X_1 f \cdots X_r f$.

We now recall that two infinitesimal transformations of the $i^{\mathrm{th}}$ and $k^{\mathrm{th}}$ orders respectively give, by combination, a transformation of the $(i + k - 1)^{\mathrm{th}}$ or higher order (loc. cit., p.~193, Theor.~30). In our case we find:
\hypertarget{lie-tg-III-en-Kap-1-Eq-2}{}
\begin{equation}\tag{2}
\left((x^i + \cdots) \frac{df}{dx}, \quad (x^k + \cdots) \frac{df}{dx}\right) = \bigl((k - i) x^{i+k-1} + \cdots\bigr) \frac{df}{dx},
\end{equation}
where on the right-hand side the term of the $(i + k - 1)^{\mathrm{th}}$ order can evidently never vanish if $i$ and $k$ differ from one another. But we have just seen that our $r$-term group contains no infinitesimal transformation of the $r^{\mathrm{th}}$ or higher order. Consequently we can conclude that in our group the numbers $i, k$ and $i + k - 1$ must always be less than $r$. Hence, if for $i$ we choose the greatest possible value $i = r - 1$, and for $k \neq i$ likewise the greatest possible value $k = r - 2$, we obtain for the number of terms $r$ of our group the condition:
\[
r - 1 + r - 2 - 1 < r,
\]
that is: $r < 4$.

\plainstatement{In the simply extended manifold there is thus no finite continuous group with more than three parameters.}

We now treat the three possible cases $r = 1, 2, 3$ in succession.

If $r = 1$, then the group contains only one infinitesimal transformation of the form:
\[
X_0 f = (1 + \cdots) \frac{df}{dx} .
\]
\Folio{4}{Chapter 1}{lie-III-contents}{\PrintNumber{4}{4}}We now introduce:
\[
x_1 = \int_0^x \frac{dx}{1 + \cdots}
\]
as a new variable in place of $x$. We may do so, for $x_1$ becomes an ordinary power series in $x$ which vanishes for $x = 0$, and likewise $x$ becomes an ordinary power series in $x_1$ which vanishes for $x_1 = 0$. In the new variable $x_1$, $X_0 f$ takes the form:
\[
X_0 f = \frac{df}{dx_1} .
\]
This infinitesimal transformation generates a one-term group\deutsch{eingliedrige Gruppe} whose finite transformations read $x_1' = x_1 + a$. This is the group of all translations of the simply extended manifold.

In the case $r = 2$ we have two infinitesimal transformations:
\[
X_0 f = (1 + \cdots) \frac{df}{dx}, \quad X_1 f = (x + \cdots) \frac{df}{dx},
\]
which give by combination:
\[
(X_0 X_1) = (1 + \cdots) \frac{df}{dx},
\]
there is thus a relation of the form:
\[
(X_0 X_1) = X_0 f + \lambda \mathbin{.} X_1 f,
\]
or, if we introduce $X_0 f + \lambda X_1 f$ as the new $X_0 f$:
\hypertarget{lie-tg-III-en-Kap-1-Eq-3}{}
\begin{equation}\tag{3}
(X_0 X_1) = X_0 f.
\end{equation}
If, as in the first case, we now choose the variable $x_1$ so that $X_0 f$ takes the form $\frac{df}{dx_1}$, then $X_1 f = \xi_1 \frac{df}{dx_1}$, and by virtue of the relation (3):
\[
\frac{d\xi_1}{dx_1} = 1, \quad \xi_1 = x_1 + \mathrm{Const.},
\]
where, incidentally, the integration constant vanishes because the infinitesimal transformation $X_1 f$ must be of the first order in the new variable $x_1$ also (Vol.~I, p.~197, Prop.~1).

The two infinitesimal transformations:
\[
X_0 f = \frac{df}{dx_1}, \quad X_1 f = x_1 \frac{df}{dx_1}
\]
generate a two-term group with the finite transformations $x_1' = a_1 x_1 + a_2$. This is the general linear group of the simply extended manifold.

Finally, if $r = 3$, then the group contains three infinitesimal transformations of the form:
\Folio{5}{Chapter 1}{lie-III-contents}{\PrintNumber{5}{5}}\[
X_0 f = (1 + \cdots) \frac{df}{dx}, \quad X_1 f = (x + \cdots) \frac{df}{dx}, \quad X_2 f = (x^2 + \cdots) \frac{df}{dx},
\]
there are therefore relations of the following form:
\begin{align*}
(X_0 X_1) &= X_0 f + \lambda_1 X_1 f + \lambda_2 X_2 f, \\
(X_0 X_2) &= 2 X_1 f + \mu X_2 f, \\
(X_1 X_2) &= X_2 f.
\end{align*}
If we set:
\[
\overline{X}_0 f = X_0 f + \alpha_1 X_1 f + \alpha_2 X_2,
\]
then we obtain:
\begin{align*}
(\overline{X}_0 X_1) &= \overline{X}_0 f + (\lambda_1 - \alpha_1) X_1 f + (\lambda_2 - 2\alpha_2) X_2 f, \\
(\overline{X}_0 X_2) &= 2 X_1 f + (\alpha_1 + \mu) X_2 f,
\end{align*}
or, if we choose $\alpha_1 = \lambda_1$ and $2\alpha_2 = \lambda_2$:
\[
(\overline{X}_0 X_1) = \overline{X}_0 f, \quad (\overline{X}_0 X_2) = 2 X_1 f + (\lambda_1 + \mu) X_2 f.
\]
From the Jacobi identity:
\[
\bigl((\overline{X}_0 X_1) X_2\bigr) + \bigl((X_1 X_2) \overline{X}_0\bigr) + \bigl((X_2 \overline{X}_0) X_1\bigr) = 0
\]
it finally follows:
\[
(\overline{X}_0 X_2) + (X_2 \overline{X}_0) + (\lambda_1 + \mu) X_2 f = 0,
\]
thus $\lambda_1 + \mu = 0$, and we have:
\hypertarget{lie-tg-III-en-Kap-1-Eq-4}{}
\begin{equation}\tag{4}
(\overline{X}_0 X_1) = \overline{X}_0, \quad (\overline{X}_0 X_2) = 2 X_1, \quad (X_1 X_2) = X_2.
\end{equation}

The infinitesimal transformations $\overline{X}_0 f$ and $X_1 f$ evidently generate by themselves a two-term group, which belongs to the preceding case and can therefore by a suitable choice of the variable $x$ be brought to the form:
\[
\overline{X}_0 f = \frac{df}{dx}, \quad X_1 f = x \frac{df}{dx}
\]
At the same time $X_2 f$ takes a certain new form $\xi_2 \frac{df}{dx}$, where $\xi_2$ must satisfy, by virtue of relations (4), the equations:
\[
\frac{d\xi_2}{dx} = 2x, \quad x \frac{d\xi_2}{dx} - \xi_2 = \xi_2
\]
and is consequently simply equal to $x^2$. Thus we have:
\[
\overline{X}_0 f = \frac{df}{dx}, \quad X_1 f = x \frac{df}{dx}, \quad X_2 f = x^2 \frac{df}{dx} .
\]
The finite equations of the three-term group generated by these infinitesimal transformations read:
\[
x' = \frac{a_1 + a_2 x}{1 + a_3 x},
\]
\Folio{6}{Chapter 1}{lie-III-contents}{\PrintNumber{6}{6}}this is the general projective group of the simply extended manifold.

We have thereby obtained the important theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{1}\EDNote{fn10}{6}{*)}{Lie, Gött. Nachr. Dec. 1874 and Math. Ann. Vol.~16. At the second place the method of the text is used.} \emphasis{\textit{Every finite continuous group of the simply extended manifold has at most three parameters. It is similar either to the one-term group:}}
\[
x' = x + a
\]
\emphasis{\textit{of all translations or to the two-term general linear group:}}
\[
x' = a_1 + a_2 x,
\]
\emphasis{\textit{or, finally, to the three-term general projective group:}}
\[
x' = \frac{a_1 + a_2 x}{1 + a_3 x} .
\]

We have seen that every two-term group of the simply extended manifold can be brought to the form:
\hypertarget{lie-tg-III-en-Kap-1-Eq-5}{}
\begin{equation}\tag{5}
\frac{df}{dx}, \quad x \frac{df}{dx}
\end{equation}
From this it may be concluded that two independent infinitesimal transformations:
\[
X_1 f = \xi_1 \frac{df}{dx}, \quad X_2 f = \xi_2 \frac{df}{dx}
\]
of the simply extended manifold can never be interchangeable. For if they were, they would generate a two-term group which would not be equally composed with the group (5) and hence would not be similar to it either. Incidentally, from the condition of interchangeability:
\[
(X_1 X_2) = \left(\xi_1 \frac{d\xi_2}{dx} - \xi_2 \frac{d\xi_1}{dx}\right) \frac{df}{dx} = 0
\]
one also finds immediately that $\xi_2$ and $\xi_1$ differ only by a constant factor, and thus that $X_1 f$ and $X_2 f$, if they are to be interchangeable, cannot be independent of one another. We accordingly obtain the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{1}{1} \textit{Two independent infinitesimal transformations of the simply extended manifold are never interchangeable.}

Note that the groups of the simply extended manifold are all transitive. If one wishes, one can even say that they are primitive.

\par\Needspace{5\baselineskip}
\Folio{7}{Chapter 1}{lie-III-contents}{\PrintNumber{7}{7}}
\LiePar{lie-tg-III-en}{2}

At the beginning of \mbox{\Go{lie-tg-III-en-Par-1}{§~1}} we saw that to every $r$-term group of the simply extended manifold there belongs a linear ordinary differential equation of the $r^{\mathrm{th}}$ order:
\[
\frac{d^r \xi}{dx^r} + \alpha_1(x) \frac{d^{r-1} \xi}{dx^{r-1}} + \cdots + \alpha_r(x) \xi = 0
\]
by which it is completely defined, the defining equation of the group in question. Now one can also determine the groups of the simply extended manifold by seeking every differential equation which is a defining equation of a group. We now wish to carry this out\EDNote{fn11}{7}{*)}{Lie determined the groups on the straight line in this way as early as the seventies or in any case in 1882. At that time he was concerned with reducing the differential equation $\xi''' + 2\alpha\xi' + \alpha'\xi = 0$ to the form $\xi''' = 0$. From his general theory of integration it follows at once that a Riccati equation of the first order must suffice for this.}.

If the linear differential equation of the $r^{\mathrm{th}}$ order:
\hypertarget{lie-tg-III-en-Kap-1-Eq-6}{}
\begin{equation}\tag{6}
\xi^{(r)} + \alpha_1(x) \xi^{(r-1)} + \cdots + \alpha_{r-1}(x) \xi' + \alpha_r(x) \xi = 0
\end{equation}
is to be the defining equation of an $r$-term group, then according to Vol.~I, Theor.~28, p.~187, the following is necessary and sufficient. If $\xi(x)$ and $\eta(x)$ are any two solutions of differential equation (6), then $\xi \eta' - \xi' \eta$ must always be a solution of this equation also.

To find the conditions which thereby result for the functions $\alpha_1(x) \allowbreak{}\ldots \alpha_r(x)$, we form the equation:
\hypertarget{lie-tg-III-en-Kap-1-Eq-7}{}
\begin{equation}\tag{7}
\frac{d^r(\xi \eta' - \xi' \eta)}{dx^r} + \alpha_1 \cdot \frac{d^{r-1}(\xi \eta' - \xi' \eta)}{dx^{r-1}} + \cdots + \alpha_r (\xi \eta' - \xi' \eta) = 0,
\end{equation}
and in it, by virtue of (6) and:
\hypertarget{lie-tg-III-en-Kap-1-Eq-6p}{}
\begin{equation}\tag{6'}
\eta^{(r)} + \alpha_1(x) \eta^{(r-1)} + \cdots + \alpha_{r-1}(x) \eta' + \alpha_r(x) \eta = 0
\end{equation}
we express the $r^{\mathrm{th}}$ and $(r + 1)^{\mathrm{th}}$ derivatives of $\xi$ and $\eta$ in terms of:
\hypertarget{lie-tg-III-en-Kap-1-Eq-8}{}
\begin{equation}\tag{8}
\xi, \ \xi' \ldots \xi^{(r-1)}, \ \eta, \ \eta' \ldots \eta^{(r-1)}
\end{equation}
In this way we obtain between the quantities (8) an equation of the form:
\hypertarget{lie-tg-III-en-Kap-1-Eq-9}{}
\begin{equation}\tag{9}
\sum_{i,\, k}^{0 \ldots r-1} \lambda_{ik} (\xi^{(i)} \eta^{(k)} - \xi^{(k)} \eta^{(i)}) = 0,
\end{equation}
and this equation must be identically satisfied, whatever solutions of the differential equation (6) of the $r^{\mathrm{th}}$ order $\xi$ and $\eta$ may be. It follows at once that (9) must hold identically for all values of the quantities (8),
\Folio{8}{Chapter 1}{lie-III-contents}{\PrintNumber{8}{8}}so that the coefficient of every individual expression $\xi^{(i)} \eta^{(k)} - \xi^{(k)} \eta^{(i)}$ must be zero.

Let us first consider the two cases $r = 1$ and $r = 2$.

If $r = 1$, then the differential equation (6) has the form:
\hypertarget{lie-tg-III-en-Kap-1-Eq-10}{}
\begin{equation}\tag{10}
\xi' + \alpha(x) \xi = 0.
\end{equation}
If $\xi(x)$ and $\eta(x)$ are any two solutions of this equation, then the expression $\xi \eta' - \xi' \eta$ evidently vanishes identically and is therefore in turn a solution of (10). Consequently the function $\alpha(x)$ is subject to no restriction at all.

In the case $r = 2$, (6) has the form:
\hypertarget{lie-tg-III-en-Kap-1-Eq-11}{}
\begin{equation}\tag{11}
\xi'' + \alpha_1(x) \xi' + \alpha_2(x) \xi = 0.
\end{equation}
Now:
\[
\frac{d(\xi \eta' - \xi' \eta)}{dx} = \xi \eta'' - \xi'' \eta, \qquad \frac{d^2(\xi \eta' - \xi' \eta)}{dx^2} = \xi \eta''' - \xi''' \eta + \xi' \eta'' - \xi'' \eta',
\]
hence (7) takes the form:
\[
\xi(\eta''' + \alpha_1 \eta'' + \alpha_2 \eta') - \eta(\xi''' + \alpha_1 \xi'' + \alpha_2 \xi') + \xi' \eta'' - \xi'' \eta' = 0,
\]
if therefore one expresses $\xi'',\allowbreak{} \eta'',\allowbreak{} \xi''',\allowbreak{} \eta'''$ in terms of $\xi,\allowbreak{} \eta,\allowbreak{} \xi',\allowbreak{} \eta'$, then one obtains:
\[
(-\alpha_1' + \alpha_2)(\xi \eta' - \xi' \eta) = 0,
\]
this is the equation (9) discussed above for our case. The factor of $\xi \eta' - \xi' \eta$ must vanish here. We therefore find $\alpha_1' = \alpha_2$ and recognize that equation (11) is the defining equation of a two-term group if and only if it has the form:
\[
\xi'' + \alpha(x) \xi' + \alpha'(x) \xi = 0.
\]
The function $\alpha(x)$ itself is subject to no restriction.

We come to the case $r > 2$.

As one sees easily, we have:
\begin{align*}
\frac{d^m(\xi \eta' - \xi' \eta)}{dx^m} &= \xi \eta^{(m+1)} - \xi^{(m+1)} \eta + (m - 1) (\xi' \eta^{(m)} - \xi^{(m)} \eta') + \\
&\quad + \frac{m(m - 3)}{1 \mathbin{.} 2} (\xi'' \eta^{(m-1)} - \xi^{(m-1)} \eta'') + \cdots,
\end{align*}
a series which ends with the $\frac{1}{2}(m + 1)^{\mathrm{th}}$ or the $\frac{1}{2}(m + 2)^{\mathrm{th}}$ term, according as the integer $m$ is odd or even. Hence, taking account of only all the terms in which derivatives of at least the $(r - 1)^{\mathrm{th}}$ order occur, we can write equation (7) as follows:
\Folio{9}{Chapter 1}{lie-III-contents}{\PrintNumber{9}{9}}
\begin{align*}
&\xi\eta^{(r+1)} - \xi^{(r+1)}\eta + (r - 1)(\xi'\eta^{(r)} - \xi^{(r)}\eta') + \frac{r(r - 3)}{1 \mathbin{.} 2}(\xi''\eta^{(r-1)} - \xi^{(r-1)}\eta'') + {} \\
&\qquad + \alpha_1\{\xi\eta^{(r)} - \xi^{(r)}\eta + (r - 2)(\xi'\eta^{(r-1)} - \xi^{(r-1)}\eta')\} + {} \\
&\qquad + \alpha_2(\xi\eta^{(r-1)} - \xi^{(r-1)}\eta) + \cdots = 0.
\end{align*}
We transform this equation by using the relations:
\begin{align*}
&\xi^{(r)} + \alpha_1 \xi^{(r-1)} + \cdots = 0, \\
&\xi^{(r+1)} + \alpha_1 \xi^{(r)} + (\alpha_1' + \alpha_2) \xi^{(r-1)} + \cdots = 0
\end{align*}
and the corresponding relations for $\eta$, and find that equation (9) has the form:
\begin{align*}
&-\alpha_1'(\xi\eta^{(r-1)} - \xi^{(r-1)}\eta) - \alpha_1(\xi'\eta^{(r-1)} - \xi^{(r-1)}\eta') + {} \\
&\qquad + \frac{r(r - 3)}{1 \mathbin{.} 2}(\xi''\eta^{(r-1)} - \xi^{(r-1)}\eta'') + \cdots = 0,
\end{align*}
where the omitted terms contain only derivatives of order below the $(r - 1)^{\mathrm{th}}$. Setting the coefficients of the individual expressions $\xi^{(i)}\eta^{(k)} - \xi^{(k)}\eta^{(i)}$ equal to zero, we now obtain $r(r - 3) = 0$ and $\alpha_1 = \alpha_1' = 0$. Thus it turns out that $r$ can be greater than 2 only if it equals 3, and that for $r = 3$ our differential equation (6) must possess the form:
\hypertarget{lie-tg-III-en-Kap-1-Eq-12}{}
\begin{equation}
\xi''' + \alpha_2(x)\xi' + \alpha_3(x)\xi = 0. \tag{12}
\end{equation}

To determine the functions $\alpha_2$ and $\alpha_3$ more closely, we form the equation:
\[
\frac{d^3(\xi\eta' - \xi'\eta)}{dx^3} + \alpha_2 \frac{d(\xi\eta' - \xi'\eta)}{dx} + \alpha_3(\xi\eta' - \xi'\eta) = 0
\]
and find:
\[
\xi\eta^{(4)} - \xi^{(4)}\eta + 2(\xi'\eta''' - \xi'''\eta') + \alpha_2(\xi\eta'' - \xi''\eta) + \alpha_3(\xi\eta' - \xi'\eta) = 0,
\]
hence, taking account of equations (12) and:
\[
\xi^{(4)} + \alpha_2\xi'' + (\alpha_2' + \alpha_3)\xi' + \alpha_3'\xi = 0
\]
and of the corresponding equations for $\eta$:
\[
(-\alpha_2' + 2\alpha_3)(\xi\eta' - \xi'\eta) = 0.
\]
Accordingly we must have $\alpha_2' = 2\alpha_3$, but this is the only condition that $\alpha_2$ and $\alpha_3$ have to satisfy.

If we set $\alpha_2(x) = 2\alpha(x)$, then the defining equation of the most general three-term group of the simply extended manifold appears in the form:
\[
\xi''' + 2\alpha(x)\xi' + \alpha'(x)\xi = 0.
\]

With this all groups of the simply extended manifold are determined and we have the

\par\Needspace{4\baselineskip}
\Folio{10}{Chapter 1}{lie-III-contents}{\PrintNumber{10}{10}}
\LieSatz{lie-tg-III-en}{1}{2} \textit{The defining equation of a finite continuous group of the simply extended manifold always has one of the three forms:}
\hypertarget{lie-tg-III-en-Kap-1-Eq-13}{}
\begin{equation}
\left\{\begin{alignedat}{4}
&\xi'   &&+ {}&&\alpha(x)\xi                  &&= 0, \\
&\xi''  &&+ {}&&\alpha(x)\xi'  + \alpha'(x)\xi &&= 0, \\
&\xi''' &&+ {}&&2\alpha(x)\xi' + \alpha'(x)\xi &&= 0;
\end{alignedat}\right. \tag{13}
\end{equation}
\textit{here the function $\alpha(x)$ is subject to no restriction.}

In the foregoing we have found all the groups of the simply extended manifold, and among the groups found are evidently also contained the three types to which we were led in the previous paragraph. For if we set $\alpha = 0$, we obtain the three defining equations:
\hypertarget{lie-tg-III-en-Kap-1-Eq-14}{}
\begin{equation}
\xi' = 0, \quad \xi'' = 0, \quad \xi''' = 0, \tag{14}
\end{equation}
which in succession furnish the three groups:
\[
\frac{df}{dx}; \quad \frac{df}{dx}, \; x\frac{df}{dx}; \quad \frac{df}{dx}, \; x\frac{df}{dx}, \; x^2\frac{df}{dx}
\]
It therefore remains to show that it is possible, by introducing a new variable, to transform the defining equations (13) so that they acquire the simple forms (14).

To supply this demonstration, we imagine $x_1 = F(x)$ introduced as a new variable in place of $x$. In doing so the infinitesimal transformation:
\[
Xf = \xi(x)\frac{df}{dx}
\]
takes the form:
\[
Xf = \xi(x)\frac{df}{dx} = \xi(x) \cdot F'(x) \cdot \frac{df}{dx_1} = \xi_1(x_1)\frac{df}{dx_1},
\]
thus we have:
\[
\xi = \frac{\xi_1}{F'}.
\]
Furthermore:
\begin{align*}
\xi' &= \xi_1' - \frac{\xi_1 F''}{F'^2}, \\
\xi'' &= \xi_1'' F' - \xi_1' \frac{F''}{F'} - \xi_1 \frac{F' F''' - 2F''^2}{F'^3}, \\
\xi''' &= \xi_1''' F'^2 - \xi_1' \frac{2F' F''' - 3F''^2}{F'^2} - \xi_1 \frac{d}{dx} \frac{F' F''' - 2F''^2}{F'^3},
\end{align*}
where for brevity $\xi_1^{(\nu)}$ has been written for $\frac{d^\nu \xi_1}{dx_1^\nu}$.

If we now introduce the new variable $x_1$ into equations (13), these take the following forms:
\Folio{11}{Chapter 1}{lie-III-contents}{\PrintNumber{11}{11}}
\begin{align*}
\xi_1'   &+ \phantom{2}\left(\frac{\alpha}{F'} - \frac{F''}{F'^2}\right)\xi_1 = 0, \\
\xi_1''  &+ \phantom{2}\left(\frac{\alpha}{F'} - \frac{F''}{F'^2}\right)\xi_1' + \frac{1}{F'} \frac{d}{dx}\left(\frac{\alpha}{F'} - \frac{F''}{F'^2}\right)\xi_1 = 0, \\
\xi_1''' &+ 2\left(\frac{\alpha}{F'^2} - \frac{F' F''' - \frac{3}{2} F''^2}{F'^4}\right)\xi_1' + \frac{1}{F'} \frac{d}{dx}\left(\frac{\alpha}{F'^2} - \frac{F' F''' - \frac{3}{2} F''^2}{F'^4}\right)\xi_1 = 0,
\end{align*}
But if these equations are to take the simple form (14), we need only substitute in the first two cases for $F$ a solution of the differential equation:
\[
F'' = \alpha F'
\]
, and in the last case a solution of the equation:
\[
F' F''' - \frac{3}{2} F''^2 = \alpha F'^2.
\]

With this the required proof has been supplied.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{3}

Hitherto we have determined the groups of the simply extended manifold directly, using from the theories of the first volume only some general propositions from the first chapters. But it must not go unmentioned that the determination of all groups of the simply extended manifold follows almost immediately from the results of Chap.~29 in Volume I.

As we saw at the beginning of §~1, each $r$-term group of the simply extended manifold contains in the neighbourhood of a point $x = 0$ in general position one infinitesimal transformation of order zero in $x$, then one each of the first, the second, \ldots $(r - 1)^{\mathrm{th}}$ orders, but none of the $r^{\mathrm{th}}$ or higher order.

If now we consider the cases $r = 1$, $r = 2$, $r > 2$ somewhat more closely, we recognize at once that they correspond exactly to the three cases distinguished loc. cit. on p.~625, if only we set $n = 1$ there. For if $r = 1$, then our $r$-term group contains in the neighbourhood of $x = 0$ just $n = 1$ infinitesimal transformations of order zero, $n^2 - 1 = 0$ of the first and none of higher order. If secondly $r = 2$, then the group contains just $n$ transformations of order zero, $n^2 = 1$ of the first, but none of higher order. Finally if $r > 2$, the group contains $n = 1$ transformations of order zero, $n^2 = 1$ of the first, and in addition certain ones of higher order. From this it follows that we can apply the result obtained in Chap.~29 of Vol.~I at once to our case. If we do so, we obtain immediately the result enunciated in Theorem 1 on page~6. In particular, it turns out then,
\Folio{12}{Chapter 2}{lie-III-contents}{\PrintNumber{12}{12}}that the special linear group of an $n$-times extended space passes for $n = 1$ into the group of all translations of the simply extended manifold.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{2}{Determination of All Subgroups of the General Projective Group on the Straight Line and of the General Linear Homogeneous Group in the Plane.}{Chapter 2. Determination of All Subgroups of the General Projective Group on the Straight Line and of the General Linear Homogeneous Group in the Plane.}

Knowledge of all the subgroups of the two groups named in the heading is indispensable for the later general investigations of the groups of the plane\EDNote{fn12}{12}{*)}{The continuous subgroups of the general linear homogeneous group $xp, yp, xq, yq$ in two variables $x, y$ were determined for the first time in the Norwegischen Archiv in 1878, cf. also Math. Ann. Vol.~16. The variables $x, y$ were interpreted as Cartesian coordinates in the plane and also as homogeneous coordinates in the pencil of rays. Later \name{Stephanos} undertook interesting investigations of the group named.}. In determining these subgroups we of course obtain at the same time a determination of all subgroups of every group equally composed with either of the two groups designated in the heading (see Vol.~I, Theorem 33, p.~210).

For convenience we shall henceforth write briefly, in the infinitesimal transformations in one variable $x$:
\[
\frac{df}{dx} = p
\]
and likewise we shall use the abbreviations in the infinitesimal transformations in two variables $x, y$:
\[
\frac{\partial f}{\partial x} = p, \quad \frac{\partial f}{\partial y} = q.
\]
We have indeed already used similar notations earlier (see, e.g., Vol.~I, p.~555).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{4}

The general projective group of the simply extended manifold $x$ has three terms, and in the present paragraph it will therefore be called briefly “the $G_3$”.

Our $G_3$ contains the $\infty^3$ finite transformations:
\[
x' = \frac{a_1 x + a_2}{a_3 x + 1},
\]
\Folio{13}{Chapter 2}{lie-III-contents}{\PrintNumber{13}{13}}it is generated by the three independent infinitesimal transformations:
\[
X_1 f = p, \quad X_2 f = xp, \quad X_3 f = x^2 p
\]
(see \mbox{\Go{lie-tg-III-en-Kap-1}{Chap.~1}} or Vol.~I, p.~554~f.). Its general infinitesimal transformation therefore has the form:
\[
Xf = (e_1 + e_2 x + e_3 x^2)p,
\]
where $e_1, e_2, e_3$ denote arbitrary constants.

The $G_3$ is transitive, indeed even triply transitive (Vol.~I, p.~631~f.), that is, it always contains a transformation by virtue of which any three distinct points of the manifold $x$ can be transferred into any three others. The infinitely far point makes no difference whatever in this.

The equations:
\hypertarget{lie-tg-III-en-Kap-2-Eq-1}{}
\begin{equation}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f \tag{1}
\end{equation}
determine the composition\deutsch{Zusammensetzung} (Vol.~I, Chap.~17) of the $G_3$. Its adjoint group\deutsch{adjungirte Gruppe} (loc. cit., Chap.~16) accordingly reads as follows:
\begin{alignat*}{4}
E_1 f &= - &&c_2 \frac{\partial f}{\partial e_1} &&- 2e_3 \frac{\partial f}{\partial e_2}, && \\
E_2 f &=   &&e_1 \frac{\partial f}{\partial e_1} &&                        &&- e_3 \frac{\partial f}{\partial e_3}, \\
E_3 f &=   &&                                    &&\phantom{-{}}2e_1 \frac{\partial f}{\partial e_2} &&+ e_2 \frac{\partial f}{\partial e_3}.
\end{alignat*}
Since the $G_3$ contains no excellent infinitesimal transformation\deutsch{ausgezeichnete infinitesimale Transformation}, this adjoint group is a three-term group.

First we wish to investigate what types of one-term subgroups are contained in our $G_3$, or, what amounts to the same thing, we wish to determine all the types of infinitesimal transformations present in it. For this purpose we use the conceptions and methods developed in Vol.~I, pp.~278---287.

In the general infinitesimal transformation $Xf$ of our $G_3$ we interpret the quantities $e_1, e_2, e_3$ as homogeneous point coordinates of a plane. Then every infinitesimal transformation and hence also every one-term subgroup of the $G_3$ is represented by a point of this plane, and conversely every point of the plane is the image of an infinitesimal transformation and thus at the same time of a one-term subgroup of the $G_3$.

We now imagine the points of the plane $e_1, e_2, e_3$ transformed by the adjoint group $E_1 f, E_2 f, E_3 f$ of our $G_3$ and seek all the smallest invariant manifolds\deutsch{kleinste invariante Mannigfaltigkeiten} that
\Folio{14}{Chapter 2}{lie-III-contents}{\PrintNumber{14}{14}}occur in the plane (see Vol.~I, p.~225), that is, all invariant manifolds whose points are transformed by the adjoint group so that every point in general position on such a manifold goes over into all the other such points of the manifold. Every such smallest invariant manifold then represents a type of infinitesimal transformations and hence also a type of one-term subgroups of the $G_3$. In the manner indicated we obtain all such types, for two one-term subgroups belong to the same type if they are conjugate\deutsch{gleichberechtigt} within the $G_3$. This happens precisely when the image-point of the one can be transferred into the image-point of the other by a transformation of the adjoint group, that is, when the image-points of the two lie on the same smallest invariant manifold.

What is now sought are therefore all the manifolds of the plane $e_1, e_2, e_3$ which remain invariant under the adjoint group. Since $e_1, e_2, e_3$ are homogeneous point coordinates, the manifolds in question are represented by homogeneous systems of equations in $e_1, e_2, e_3$, that is, by systems of equations which admit the infinitesimal transformation:
\[
Ef = e_1 \frac{\partial f}{\partial e_1} + c_2 \frac{\partial f}{\partial e_2} + c_3 \frac{\partial f}{\partial e_3}
\]
Our problem therefore amounts to determining in $e_1, e_2, e_3$ all systems of equations that remain invariant under the four-term group $E_1 f,\allowbreak{} E_2 f,\allowbreak{} E_3 f,\allowbreak{} Ef$. We carry out this determination as directed in Vol.~I, Theorem 42, p.~237. We therefore form the matrix:
\hypertarget{lie-tg-III-en-Kap-2-Eq-2}{}
\begin{equation}
\begin{vmatrix}
-e_2 & -2e_3 & 0 \\
e_1 & 0 & -c_3 \\
0 & 2e_1 & e_2 \\
e_1 & e_2 & e_3
\end{vmatrix}. \tag{2}
\end{equation}
Since not all three-row determinants of this matrix vanish identically, we set all three-row determinants equal to zero and thus, apart from the geometrically meaningless system of equations $e_1 = e_2 = e_3 = 0$, obtain the equation:
\hypertarget{lie-tg-III-en-Kap-2-Eq-3}{}
\begin{equation}
e_2^2 - 4e_1 e_3 = 0, \tag{3}
\end{equation}
which certainly represents a manifold of the required constitution. If we note further that by virtue of (3) not all the two-row determinants of the matrix (2) vanish, and that by setting
\Folio{15}{Chapter 2}{lie-III-contents}{\PrintNumber{15}{15}}all two-row determinants equal to zero we obtain only the unusable system of equations $e_1 = e_2 = e_3 = 0$, we recognize that the adjoint group leaves no point figure of the plane $e_1, e_2, e_3$ invariant except the conic section (3).

With this all types of one-term subgroups of the $G_3$ have been found. There are two of them. The subgroups of the first type are represented by all points of the plane that do not lie on the conic section (3), those of the second by the points of this conic section. Two one-term subgroups of the $G_3$ are therefore conjugate within the $G_3$ if and only if their image-points either both lie outside the conic section (3) or both lie on it.

If we wish to have a representative for each of the two types of one-term subgroups, we need only choose any two points of the plane, one of which does not lie on the conic section while the other does. Two such points are $e_1 = e_3 = 0$ and $e_2 = e_3 = 0$, hence the one-term subgroup $xp$ is a representative of the first and the one-term subgroup $p$ one of the second type.

The two types found can be characterized in a very simple manner.

For if one seeks all the points of the simply extended manifold $x$ which remain invariant under the one-term group:
\[
Xf = (e_1 + e_2 x + e_3 x^2) p
\]
one has only to solve the equation of second degree:
\hypertarget{lie-tg-III-en-Kap-2-Eq-4}{}
\begin{equation}\tag{4}
e_3 x^2 + e_2 x + e_1 = 0
\end{equation}
the roots of this equation are the abscissae of the invariant points sought. Now if $e_2^2 - 4 e_1 e_3 \neq 0$, so that $Xf$ belongs to the first type, then equation (4) has two different roots, one of which admittedly may be infinitely large. Consequently $Xf$ in this case leaves two separate points invariant, one of which may also lie at infinity. If on the other hand $e_2^2 - 4 e_1 e_3 = 0$, then equation (4) has two coincident roots which may also be infinitely large. Hence $Xf$ in this case leaves a point counted twice\deutsch{doppelt zählend} invariant, which may lie at a finite distance or at infinity. One sees easily that in each of the two cases discussed the one-term subgroup $Xf$ is completely determined by the points it leaves invariant.

Let:
\[
Xf = e_1 X_1 f + e_2 X_2 f + e_3 X_3 f, \quad Yf = \varepsilon_1 X_1 f + \varepsilon_2 X_2 f + \varepsilon_3 X_3 f
\]
\Folio{16}{Chapter 2}{lie-III-contents}{\PrintNumber{16}{16}}be any two independent infinitesimal transformations of our $G_3$; thus not all the two-row determinants of the matrix:
\[
\begin{vmatrix}
e_1 & e_2 & e_3 \\
\varepsilon_1 & \varepsilon_2 & \varepsilon_3
\end{vmatrix}
\]
are to vanish. By combination of $Xf$ with $Yf$ we obtain the infinitesimal transformation:
\hypertarget{lie-tg-III-en-Kap-2-Eq-5}{}
\begin{equation}\tag{5}
(XY) = (e_1 \varepsilon_2 - e_2 \varepsilon_1) X_1 f + 2(e_1 \varepsilon_3 - e_3 \varepsilon_1) X_2 f + (e_2 \varepsilon_3 - e_3 \varepsilon_2) X_3 f.
\end{equation}

Under the assumption made, $Xf$ and $Yf$ are represented in the plane $e_1, e_2, e_3$ by two different points, and likewise $(XY)$ by a point with the homogeneous coordinates:
\[
\eta_1 = e_1 \varepsilon_2 - e_2 \varepsilon_1, \quad \eta_2 = 2(e_1 \varepsilon_3 - e_3 \varepsilon_1), \quad \eta_3 = e_2 \varepsilon_3 - e_3 \varepsilon_2.
\]
This point can be defined geometrically in a very simple manner, for it evidently satisfies the two equations:
\[
e_2 \eta_2 - 2 e_1 \eta_3 - 2 e_3 \eta_1 = 0, \quad \varepsilon_2 \eta_2 - 2 \varepsilon_1 \eta_3 - 2 \varepsilon_3 \eta_1 = 0,
\]
It therefore lies both on the polar of $e_1, e_2, e_3$ with respect to the conic section (3) and on the polar of $\varepsilon_1,\allowbreak{} \varepsilon_2,\allowbreak{} \varepsilon_3$. In other words:

\plainstatement{If $Xf$ and $Yf$ are any two independent infinitesimal transformations of our $G_3$, then one finds the image-point of the infinitesimal transformation $(XY)$ by joining the image-points of $Xf$ and $Yf$ by a straight line and seeking the pole of this straight line with respect to the conic section $e_2^2 - 4 e_1 e_3 = 0$.}

This geometrical construction of the image-point of $(XY)$ from the image-points of $Xf$ and $Yf$ shows clearly that two independent infinitesimal transformations of our $G_3$ are never interchangeable (cf. \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}). For if $Xf$ and $Yf$ are independent of one another, then their image-points are distinct and the joining line of their image-points always has a quite definite pole. Thus the expression $(XY)$ can never vanish identically.

It is now very easy to give all the two-term subgroups of the $G_3$.

If $Xf$ and $Yf$ are two independent infinitesimal transformations of such a subgroup, then its general infinitesimal transformation reads $\lambda Xf + \mu Yf$, so the subgroup is represented in the plane $e_1, e_2, e_3$ by a straight line. But in order that $Xf$ and $Yf$ really generate a two-term subgroup, it is further necessary and sufficient that an equation of the form:
\[
(XY) = c_1 Xf + c_2 Yf
\]
hold. In other words, a straight line of the plane $e_1, e_2, e_3$ represents a two-term subgroup of the $G_3$ only if it contains its
\Folio{17}{Chapter 2}{lie-III-contents}{\PrintNumber{17}{17}}pole with respect to the conic section (3), that is, if it is a tangent to this conic section. Thus:

\plainstatement{The two-term subgroups of the $G_3$ are represented in the plane $e_1, e_2, e_3$ by the tangents to the conic section $e_2^2 - 4 e_1 e_3 = 0$.}

It is clear that by virtue of the adjoint group $E_1 f, E_2 f, E_3 f$ any tangent of the conic section can be transferred into any other. Accordingly the two-term subgroups of our $G_3$ are all conjugate to one another within the $G_3$. There is only one type of two-term subgroup in the $G_3$. As representative of this type we may choose the tangent at the point $e_2 = e_3 = 0$. The equation of this tangent reads $e_3 = 0$, and accordingly we find as representative the subgroup $p, xp$. This is the largest subgroup contained in the $G_3$ which leaves the infinitely far point invariant. Since now by virtue of our $G_3$ every point $x$, even the infinitely far point, can be transferred into every other, it follows that every two-term subgroup of our $G_3$ leaves a point at a finite distance or at infinity fixed and is completely determined by the specification of this invariant point.

We now summarize the results obtained:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{2} \emphasis{\textit{Every subgroup of the general projective group $p, xp, x^2 p$ of the simply extended manifold $x$ is conjugate within this group to one of the three subgroups:}}
\[
\boxed{p,\; xp} \qquad \boxed{xp} \qquad \boxed{p}
\]
\emphasis{\textit{In the first of these three possible cases it leaves one point invariant, in the second it leaves two separate points, in the third it leaves two coincident points invariant, and each time it is completely determined by specification of its invariant points.}}

It goes without saying that the preceding developments, insofar as they depend only on the composition of the group $p, xp, x^2 p$, apply generally to every three-term group $X_1 f, X_2 f, X_3 f$ of the composition:
\begin{equation}\tag{1}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\end{equation}
In particular, it follows at once that every subgroup of such a group is conjugate within the group to one of the three subgroups:
\[
\boxed{X_1 f,\; X_2 f} \qquad \boxed{X_2 f} \qquad \boxed{X_1 f}
\]

\Folio{18}{Chapter 2}{lie-III-contents}{\PrintNumber{18}{18}}
We now wish to derive a noteworthy proposition which will later be of use to us.

Let:
\[
Y_i f = \alpha_{i1} X_1 f + \alpha_{i2} X_2 f + \alpha_{i3} X_3 f \range{i = 1, 2, 3}
\]
be any three infinitesimal transformations of a three-term group $X_1 f, X_2 f, X_3 f$, which we assume to have the composition (1). If now, as above, we interpret the $\infty^2$ infinitesimal transformations $e_1 X_1 f + e_2 X_2 f + e_3 X_3 f$ as points of a plane by conceiving $e_1, e_2, e_3$ as homogeneous point coordinates, then $Y_1 f, Y_2 f, Y_3 f$ are represented by three points, furthermore $(Y_1 Y_2)$ is the pole of the straight line between the points $Y_1 f$ and $Y_2 f$ with respect to the conic section $e_2^2 - 4 e_1 e_3 = 0$, and $(Y_1 Y_3)$ is the pole of the straight line between $Y_1 f$ and $Y_3 f$. It follows that $Y_1 f$ is the pole of the straight line which joins the two points $(Y_1 Y_2)$ and $(Y_1 Y_3)$,
so there must be a relation of the form:
\[
\bigl((Y_1 Y_2),\; (Y_1 Y_3)\bigr) = \varrho \mathbin{.} Y_1 f
\]
where $\varrho$ denotes a constant. By calculation one finds $\varrho$ very easily and thereby the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{2}{1} \textit{If $X_1 f, X_2 f, X_3 f$ is a three-term group of the composition:}
\begin{equation}\tag{1}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f,
\end{equation}
\textit{and if:}
\[
Y_i f = \alpha_{i1} X_1 f + \alpha_{i2} X_2 f + \alpha_{i3} X_3 f \range{i = 1, 2, 3}
\]
\textit{are any three infinitesimal transformations of this group, then there exists a relation of the form:}
\hypertarget{lie-tg-III-en-Kap-2-Eq-6}{}
\begin{equation}\tag{6}
\bigl((Y_1 Y_2),\; (Y_1 Y_3)\bigr) = 2 \begin{vmatrix}
\alpha_{11} & \alpha_{12} & \alpha_{13} \\
\alpha_{21} & \alpha_{22} & \alpha_{23} \\
\alpha_{31} & \alpha_{32} & \alpha_{33}
\end{vmatrix} \cdot Y_1 f.
\end{equation}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{5}

We turn to the consideration of the general linear homogeneous group:
\hypertarget{lie-tg-III-en-Kap-2-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{aligned}
x' &= a_1 x + a_2 y \\
y' &= a_3 x + a_4 y
\end{aligned}\right.
\end{equation}
of a doubly extended manifold $x, y$.

This group has four terms, and it will therefore be called briefly “the $G_4$” in the present paragraph. It is generated by the four independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-2-Eq-8}{}
\begin{equation}\tag{8}
xp,\; yp,\; xq,\; yq.
\end{equation}

\Folio{19}{Chapter 2}{lie-III-contents}{\PrintNumber{19}{19}}
From Vol.~I, Theorem 98, p.~561 it follows that our $G_4$ contains only two invariant subgroups, namely the special linear homogeneous group:
\hypertarget{lie-tg-III-en-Kap-2-Eq-9}{}
\begin{equation}\tag{9}
xq,\; xp - yq,\; yp,
\end{equation}
which has three terms, and besides this a one-term group which is generated by the excellent infinitesimal transformation:
\[
xp + yq
\]
The three-term group (9) is especially important, for it is holoedrically isomorphic\deutsch{holoedrisch isomorph} (Vol.~I, Theorem 96, p.~558) to the general projective group of the simply extended manifold. If one chooses the variable $\mathfrak{x}$ as point coordinate of the simply extended manifold and associates with the infinitesimal transformations (9) in succession the transformations:
\hypertarget{lie-tg-III-en-Kap-2-Eq-10}{}
\begin{equation}\tag{10}
+\mathfrak{p}, \quad -2\mathfrak{x}\mathfrak{p}, \quad -\mathfrak{x}^2\mathfrak{p}
\end{equation}
then the holoedric isomorphism of the two groups (9) and (10) is immediately apparent.

Since it is advisable to make the presence of the two invariant subgroups of our $G_4$ visible, from now on we replace the four independent infinitesimal transformations (8) of our $G_4$ by the following four:
\begin{gather*}
X_1 f = xq, \quad X_2 f = xp - yq, \quad X_3 f = yp, \\
X_4 f = xp + yq.
\end{gather*}
The composition of our $G_4$ is then represented by the equations:
\begin{gather*}
(X_1 X_2) = -2 X_1 f, \quad (X_1 X_3) = X_2 f, \quad (X_2 X_3) = -2 X_3 f \\
(X_1 X_4) = (X_2 X_4) = (X_3 X_4) = 0
\end{gather*}

First we again determine all types of one-term subgroups present in the $G_4$. For this purpose we interpret in the general infinitesimal transformation:
\[
e_1 xq + e_2 (xp - yq) + e_3 yp + e_4 (xp + yq)
\]
of our $G_4$ the quantities $e_1 \ldots e_4$ as homogeneous point coordinates of a triply extended space. Then we imagine this space transformed by the adjoint group:
\begin{alignat*}{4}
E_1 f &= \phantom{-}2 e_2 \frac{\partial f}{\partial e_1} &&{}- e_3 \frac{\partial f}{\partial e_2} && \\
E_2 f &= -2 e_1 \frac{\partial f}{\partial e_1} && &&{}+ 2 e_3 \frac{\partial f}{\partial e_3} \\
E_3 f &= && \phantom{{}-{}} e_1 \frac{\partial f}{\partial e_2} &&{}- 2 e_2 \frac{\partial f}{\partial e_3} \\
E_4 f &= 0 && &&
\end{alignat*}
\Folio{20}{Chapter 2}{lie-III-contents}{\PrintNumber{20}{20}}of our $G_4$ and seek all the smallest manifolds invariant under the adjoint group. In other words, we seek in the variables $e_1 \ldots e_4$ all systems of equations which admit the infinitesimal transformations $E_1 f \ldots E_4 f$ and in addition the transformation:
\[
Ef = e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3} + e_4 \frac{\partial f}{\partial e_4}
\]
We can, of course, from the outset omit in this the identically vanishing transformation $E_4 f$.

The transformations $E_1 f,\allowbreak{} E_2 f,\allowbreak{} E_3 f,\allowbreak{} Ef$ generate a four-term group whose determinant:
\hypertarget{lie-tg-III-en-Kap-2-Eq-11}{}
\begin{equation}\tag{11}
\begin{vmatrix}
2 e_2 & -e_3 & 0 & 0 \\
-2 e_1 & 0 & 2 e_3 & 0 \\
0 & e_1 & -2 e_2 & 0 \\
e_1 & e_2 & e_3 & e_4
\end{vmatrix}
\end{equation}
vanishes identically, while its three-row minors are not all identically zero. The four equations:
\[
E_1 f = 0, \quad E_2 f = 0, \quad E_3 f = 0, \quad Ef = 0
\]
therefore have a common solution which, set equal to an arbitrary constant, furnishes a family of $\infty^1$ invariant surfaces, namely the family of surfaces of second degree:
\hypertarget{lie-tg-III-en-Kap-2-Eq-12}{}
\begin{equation}\tag{12}
\frac{e_2^2 + e_1 e_3}{e_4^2} = \mathrm{const.},
\end{equation}
among which, as limiting cases, a cone $e_2^2 + e_1 e_3 = 0$ and a plane counted twice $e_4^2 = 0$ are contained.

To find the remaining invariant manifolds, we must set the three-row and two-row minors of (11) equal to zero. By setting the three-row minors equal to zero we obtain first the system of equations:
\hypertarget{lie-tg-III-en-Kap-2-Eq-13}{}
\begin{equation}\tag{13}
e_2^2 + e_1 e_3 = 0, \quad e_4 = 0,
\end{equation}
thus an invariant conic section, the curve of intersection of the invariant cone $e_2^2 + e_1 e_3 = 0$ with the invariant plane $e_4 = 0$. Secondly we obtain:
\hypertarget{lie-tg-III-en-Kap-2-Eq-14}{}
\begin{equation}\tag{14}
e_1 = e_2 = e_3 = 0,
\end{equation}
thus an invariant point, the vertex of the invariant cone $e_2^2 + e_1 e_3 = 0$. This is the image-point of the excellent infinitesimal transformation of our $G_4$, the transformation $xp + yq$. By setting all two-row minors equal to zero we obtain only the system of equations (14), thus nothing new.

\Folio{21}{Chapter 2}{lie-III-contents}{\PrintNumber{21}{21}}
With this all the invariant manifolds under the group $E_1f \ldots E_4f$ of the space $e_1 \ldots e_4$ have been found, for the conic section (13) evidently contains no smaller invariant manifold. Incidentally we could have foreseen the occurrence of the plane $e_4 = 0$ and of the conic section (13) lying in it, for the three-term invariant subgroup (9) of our $G_4$ is represented in the space $e_1 \ldots e_4$ precisely by the plane $e_4 = 0$. On the other hand, the points of the plane $e_4 = 0$ are evidently transformed under the adjoint group $E_1f \ldots E_4f$ in exactly the same way as under the adjoint group $E_1f, E_2f, E_3f$ of the three-term group (9), for $E_4f$ leaves all points of the space and hence also all the points of the plane $e_4 = 0$ fixed. From the developments of the preceding paragraph it now follows at once that in the plane $e_4 = 0$ no other invariant manifold occurs except a certain conic section.

It may further be mentioned that the group $E_1f, E_2f, E_3f$ is only another form of a very well-known group. For if one imagines the homogeneous system of coordinates in the space $e_1 \ldots e_4$ chosen so that the plane $e_4 = 0$ passes into the infinitely far plane and the conic section (13) into the imaginary spherical circle, then our group is none other than the group of all rotations about the point $e_1 = e_2 = e_3 = 0$. The $\infty^1$ surfaces of second degree (12) become simply the $\infty^1$ spheres with the centre $e_1 = e_2 = e_3 = 0$.

Having found all the manifolds invariant under the group $E_1f \ldots E_4f$, we can at once give all types of infinitesimal transformations or, what amounts to the same thing, all types of one-term subgroups of our $G_4$. Every such type is represented in the space $e_1 \ldots e_4$ by a manifold invariant under the adjoint group $E_1f \ldots E_4f$, namely by a so-called smallest invariant manifold (see \mbox{\Go{lie-tg-III-en-S-14}{p.~14}}). In this way we obtain the following:

1) Every nondegenerate surface among the $\infty^1$ surfaces of second degree (12) represents a type, only all the points of the conic section (13) must each time be excluded from the surface. Thus there are $\infty^1$ different types.

2) The cone $e_2^2 + e_1 e_3 = 0$ represents a type when one omits the vertex and the conic section (13).

The remaining types are:

3) The plane $e_4 = 0$ with the exclusion of the conic section (13).

4) The conic section (13).

5) The vertex $e_1 = e_2 = e_3 = 0$ of the cone $e_2^2 + e_1 e_3 = 0$.

If we wish to have a representative for each of the types found,
\Folio{22}{Chapter 2}{lie-III-contents}{\PrintNumber{22}{22}}we must in each case choose a point on the smallest invariant manifold in question. In the first case, for example, the invariant manifold is represented by an equation of the form:
\[
e_4^2 = c^2(e_2^2 + e_1 e_3)
\]
where $c$ denotes a finite constant different from zero and where $e_1 \ldots e_4$ can take all values which do not satisfy equations (13). We may therefore choose:
\[
e_1 = e_3 = 0, \quad e_2 = 1
\]
and, say, $e_4 = c$. For the $\infty^1$ types of the first kind we then obtain the $\infty^1$ representatives:
\[
1) \qquad xp - yq + c(xp + yq) \qquad (c \neq 0).
\]
It should be remarked here that two opposite values of $c$ always give two infinitesimal transformations lying on the same surface of second degree and hence conjugate within the $G_4$. This is because equation $e_4^2 = c^2$ is satisfied both by $e_4 = c$ and by $e_4 = -c$.

Similarly, we may choose the following one-term groups as representatives of the remaining types:
\[
2)\; xq + xp + yq, \qquad 3)\; xp - yq, \qquad 4)\; xq, \qquad 5)\; xp + yq.
\]

Now all the two-term and all the three-term subgroups of our $G_4$ remain to be determined.

Let:
\[
Y_i f = \alpha_i xq + \beta_i(xp - yq) + \gamma_i yp + \delta_i(xp + yq) \range{i = 1, 2}
\]
be two independent infinitesimal transformations of our $G_4$. If we leave out of them the terms with $xp + yq$, then we obtain the two reduced infinitesimal transformations:
\[
\overline{Y}_i f = \alpha_i xq + \beta_i(xp - yq) + \gamma_i yp \range{i = 1, 2}.
\]
Admittedly these reduced transformations need no longer be independent of each other, but in any case:
\hypertarget{lie-tg-III-en-Kap-2-Eq-15}{}
\begin{equation}\tag{15}
(Y_1 Y_2) = (\overline{Y}_1 \overline{Y}_2),
\end{equation}
since $xp + yq$ is interchangeable with all infinitesimal transformations of the $G_4$.

Equation (15) leads us to a very simple construction of the image-point of $(Y_1 Y_2)$ from the image-points of $Y_1 f$ and $Y_2 f$.

For the reduced infinitesimal transformations $\overline{Y}_1 f$ and $\overline{Y}_2 f$ evidently belong to the special linear homogeneous group:
\Folio{23}{Chapter 2}{lie-III-contents}{\PrintNumber{23}{23}}$xq, xp - yq, yp$ and are therefore represented by points in the plane $e_4 = 0$. The image-points of $\overline{Y}_1 f$ and $\overline{Y}_2 f$ are obtained by joining the image-points of $Y_1 f$ and $Y_2 f$ to the point $xp + yq$, thus to the vertex of the cone $e_2^2 + e_1 e_3 = 0$, by straight lines and seeking the points of intersection of these straight lines with the plane $e_4 = 0$, or more briefly by projecting the points $Y_1 f$ and $Y_2 f$ from the point $xp + yq$ onto the plane $e_4 = 0$. Hence the point $(Y_1 Y_2) = (\overline{Y}_1 \overline{Y}_2)$ is found by seeking in the plane $e_4 = 0$ the pole, with respect to the conic section (13), of the line joining the two points $\overline{Y}_1 f,\allowbreak{} \overline{Y}_2 f$.

The indicated construction for the point $(Y_1 Y_2)$ in general always furnishes a quite definite point of the plane $e_4 = 0$. It fails to furnish a definite point only if the joining line of the points $Y_1 f$ and $Y_2 f$ passes through the point $xp + yq$. For then either the two points $\overline{Y}_1 f$ and $\overline{Y}_2 f$ coincide and $(Y_1 Y_2) = (\overline{Y}_1 \overline{Y}_2) = 0$, or one of the points $Y_1 f$ and $Y_2 f$ coincides with the point $xp + yq$ and $(Y_1 Y_2) = 0$. It follows \textit{that two independent infinitesimal transformations of our $G_4$ are interchangeable if and only if the line joining their image-points passes through the point $xp + yq$.}

With this all two-term subgroups of our $G_4$ whose infinitesimal transformations are interchangeable have been found. Every such subgroup is represented by a straight line which contains the point $xp + yq$. Now under the adjoint group of our $G_4$ every straight line through the point $xp + yq$ which is not a generatrix of the cone $e_2^2 + e_1 e_3 = 0$ can evidently go over into every other straight line of the same constitution, and likewise every generatrix of this cone can go over into every other. In other words:

In our $G_4$ there are two types of two-term subgroups with interchangeable infinitesimal transformations. The subgroups of the first type are represented by the straight lines of the space $e_1 \ldots e_4$ which contain the point $xp + yq$ but are not generatrices of the cone $e_2^2 + e_1 e_3 = 0$. Those of the second type are the generatrices of this cone. As representatives of both types we may choose the two-term subgroups:
\[
xp - yq,\; xp + yq \quad \text{and} \quad xq,\; xp + yq
\]

Every remaining two-term subgroup of the $G_4$ is represented by a straight line which does not meet the point $xp + yq$. This straight line either lies wholly in the plane $e_4 = 0$ or has only one point in common with this plane. In the first case we
\Folio{24}{Chapter 2}{lie-III-contents}{\PrintNumber{24}{24}}evidently have to deal with a subgroup of the special linear homogeneous group $xq, xp - yq, yp$, so the subgroup in question is necessarily represented by a tangent of the conic section (13). In the second case let $Y_1 f$ and $Y_2 f$ be two independent infinitesimal transformations of the subgroup. Then the point $(Y_1 Y_2)$, which is a quite definite point of the plane $e_4 = 0$, must lie on the straight line between $Y_1 f$ and $Y_2 f$, and thus $(Y_1 Y_2)$ must be precisely the point that the line joining $Y_1 f$ and $Y_2 f$ has in common with the plane $e_4 = 0$. One easily recognizes from this that the point $(Y_1 Y_2)$ must lie on the conic section (13) and that the straight line between $Y_1 f$ and $Y_2 f$ must be contained in a tangent plane of the cone $e_2^2 + e_1 e_3 = 0$. Conversely, every straight line which meets the conic section (13) and lies in a tangent plane of the cone $e_2^2 + e_1 e_3 = 0$ really represents a two-term subgroup.

With this all two-term subgroups of the $G_4$ whose infinitesimal transformations are not interchangeable have been found. They are first all the tangents to the conic section (13) in the plane $e_4 = 0$, and secondly all the tangents to the cone $e_2^2 + e_1 e_3 = 0$ which meet the conic section (13) but neither pass through the point $xp + yq$ nor lie in the plane $e_4 = 0$.

The subgroups of the first category are all conjugate within the $G_4$ and form a type by themselves, as whose representative we may choose the group:
\[
xq,\; xp - yq
\]

As regards the subgroups of the second category, note that the nondegenerate surfaces among the surfaces of second degree (12) all touch the cone $e_2^2 + e_1 e_3 = 0$ along the conic section (13), so that the generatrices of these surfaces of second degree all lie on the tangent planes of the cone $e_2^2 + e_1 e_3 = 0$. The subgroups of the second category are therefore represented in the space $e_1 \ldots e_4$ by the generatrices of the nondegenerate surfaces among the surfaces of second degree (12). Now under the adjoint group every point of such a surface of second degree that does not lie on the cone (13) goes over into every other. Hence every generatrix of the surface can also be transferred into every other generatrix of the same family on the surface, whereas under the adjoint group such a generatrix can never pass into a generatrix of another surface of second degree, nor into a generatrix of the other family on the same surface. The latter follows from the fact that the adjoint group is continuous. Accordingly the two-term
\Folio{25}{Chapter 2}{lie-III-contents}{\PrintNumber{25}{25}}subgroups of the second category fall into infinitely many types. Every nondegenerate surface among the surfaces of second degree (12) furnishes two such types, the one represented by the first family of generatrices of the surface, and the other by the second family. In order to have a representative for every such type, we need only give, in any tangent plane of the cone $e_2^2 + e_1 e_3 = 0$, all tangents of this cone which meet the conic section (13) but neither lie in the plane $e_4 = 0$ nor pass through the point $xp + yq$, for every tangent plane of the cone goes over into every other under the adjoint group. If, for example, we choose the tangent plane of the cone which contains the point $xq$, then we obtain for our infinitely many types the representatives:
\[
xq,\; xp - yq + c(xp + yq),
\]
where $c$ denotes a finite constant different from $0$. Here opposite values of $c$ always furnish subgroups represented by two generatrices of the same surface of second degree, but these generatrices belong to different families, hence the two subgroups in question are not conjugate to each other within the $G_4$.

Finally, the three-term subgroups of our $G_4$ remain to be determined.

A three-term subgroup $g_3$ of the $G_4$ is represented in the space $e_1 \ldots e_4$ by a plane. If this plane coincides with the plane $e_4 = 0$, then the $g_3$ is none other than the three-term invariant subgroup:
\begin{equation}\tag{9}
xq,\; xp - yq,\; yp
\end{equation}
of the $G_4$. In every other case the image plane of $g_3$ intersects the plane $e_4 = 0$ in a straight line which necessarily represents a two-term subgroup of the $G_4$ and simultaneously a subgroup of the group (9). It follows that the straight line in question is a tangent of the conic section (13) and that the image plane of the subgroup $g_3$ touches this conic section. Now if $Y_1 f$ and $Y_2 f$ are any two independent infinitesimal transformations of $g_3$ and $Y_1 f$ has its image-point on the mentioned tangent of the conic section, while the image-point of $Y_2 f$ does not lie on this tangent, then the infinitesimal transformation $(Y_1 Y_2)$ must either vanish identically or have its image-point on that tangent. The first occurs only if the three points $Y_1 f, Y_2 f$ and $xp + yq$ lie in a straight line, the second only if the plane which is determined by $Y_2 f$ and the tangent
\Folio{26}{Chapter 2}{lie-III-contents}{\PrintNumber{26}{26}}also contains the point $xp + yq$. Consequently the image plane of $g_3$, if it does not coincide with the plane $e_4 = 0$, must pass through the point $xp + yq$. It must be a tangent plane of the cone $e_2^2 + e_1 e_3 = 0$. Indeed, as one easily verifies, every tangent plane of this cone represents a three-term subgroup of the $G_4$. All these subgroups are conjugate to each other within the $G_4$, for under the adjoint group of the $G_4$ every tangent plane of the cone goes over into every other.

There are accordingly two types of three-term subgroups of our $G_4$. The first type is formed solely by the invariant subgroup:
\[
xq,\; xp - yq,\; yp
\]
the groups of the second type are represented in the space $e_1 \ldots e_4$ by the tangent planes of the cone $e_2^2 + e_1 e_3 = 0$. A representative of this type is the group:
\[
xq,\; xp - yq,\quad xp + yq.
\]

Let us now summarize the results obtained:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{3} \emphasis{\textit{If a subgroup of the general linear homogeneous group $G_4$:}}
\[
xq,\; xp - yq,\; yp,\; xp + yq
\]
\emphasis{\textit{of the plane $x, y$}} \textbf{has three terms}\emphasis{\textit{, then either it is the invariant subgroup:}}
\begin{equation}\tag*{1}
\boxed{xq,\; xp - yq,\; yp}
\end{equation}
\emphasis{\textit{or it is conjugate within the general linear homogeneous group to the subgroup:}}
\begin{equation}\tag*{2}
\boxed{xq,\; xp - yq,\; xp + yq}
\end{equation}
\emphasis{\textit{Every}} \textbf{two-term} \emphasis{\textit{subgroup of the $G_4$ is conjugate within the $G_4$ to one of the subgroups:}}
\[
\begin{array}{lc@{\qquad}lc}
3 & \boxed{xq,\; xp - yq + c(xp + yq) \quad {\scriptstyle c \neq 0}} & 4 & \boxed{xq,\; xp - yq} \\[4pt]
5 & \boxed{xp - yq,\; xp + yq} & 6 & \boxed{xq,\; xp + yq}
\end{array}
\]
\emphasis{\textit{Finally, every}} \textbf{one-term} \emphasis{\textit{subgroup of the $G_4$ is either conjugate to one of the subgroups:}}
\[
\begin{array}{lc@{\qquad}lc}
7 & \boxed{xp - yq + c(xp + yq) \quad {\scriptstyle c \neq 0}} & 8 & \boxed{xp - yq} \\[4pt]
9 & \boxed{xq + xp + yq} & 10 & \boxed{xq}
\end{array}
\]
\Folio{27}{Chapter 2}{lie-III-contents}{\PrintNumber{27}{27}}\emphasis{\textit{or it is generated by the excellent infinitesimal transformation:}}
\begin{equation}\tag*{11}
\boxed{xp + yq}
\end{equation}
\emphasis{\textit{of the $G_4$. The arbitrary constant $c$ occurring in two cases is an essential parameter, that is, to different values of $c$ there correspond subgroups which are not in general conjugate within the $G_4$.}}

It goes without saying that by virtue of the preceding developments we can at once give for every four-term group equally composed with the general linear homogeneous group of the plane $x, y$ all types of subgroups and all the individual subgroups.

Whereas hitherto we have only been concerned with the composition of the $G_4$:
\[
xq,\; xp - yq,\; yp,\; xp + yq
\]
we wish in conclusion to make a few remarks concerning the $G_4$ in its capacity as a group of the plane $x, y$.

The $G_4$ leaves the point $x = y = 0$ invariant and permutes among themselves the $\infty^1$ straight lines passing through this point. Among the infinitesimal transformations of the $G_4$ there is one, but only one, which leaves fixed every straight line through the point $x = y = 0$. This is the excellent infinitesimal transformation $xp + yq$ of the group. Consequently the $\infty^1$ straight lines through the point $x = y = 0$ are transformed under our $G_4$ by a three-term group which is projective and meroedrically isomorphic\deutsch{meroedrisch isomorph} with the $G_4$. This three-term group is evidently none other than the general projective group of the simply extended manifold. One can easily convince oneself of this directly. For the variables $x, y$ can be conceived of as homogeneous coordinates of the $\infty^1$ straight lines through the point $x = y = 0$. If now one replaces these two homogeneous coordinates by one nonhomogeneous coordinate:
\[
x_1 = \frac{x}{y}
\]
and determines how $x_1$ is transformed by the infinitesimal transformations of the $G_4$, one finds that it is transformed precisely by the general projective group $p_1,\allowbreak{} x_1 p_1,\allowbreak{} x_1^2 p_1$ of the simply extended manifold. For this calculation see Vol.~I, p.~579, cf. also ibid. p.~558, Theorem 96.

From what has been said it follows that every $r$-term subgroup of our $G_4$ transforms the $\infty^1$ straight lines through the point $x = y = 0$ either
\Folio{28}{Chapter 3}{lie-III-contents}{\PrintNumber{28}{28}}in $r$ terms or in $(r - 1)$ terms. The first case occurs if the infinitesimal transformation $xp + yq$ is absent from the subgroup, the second if $xp + yq$ is contained in the subgroup. The only subgroup of the $G_4$ which, like the $G_4$, transforms those straight lines in three terms is the invariant subgroup $xq, xp - yq, yp$. Combining with this the results of the previous paragraph, according to which every subgroup of the general projective group of the simply extended manifold leaves invariant either one point or two separate points or two coincident points, we obtain the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{2}{2} \textit{The general linear homogeneous group $G_4$:}
\[
xq,\; xp - yq,\; yp,\; xp + yq
\]
\textit{of the plane $x, y$ contains only one subgroup which, like the $G_4$, leaves fixed no straight line through the invariant point $x = y = 0$. This is the three-term invariant subgroup:}
\[
xq,\; xp - yq,\; yp
\]
\textit{of the $G_4$. Every other subgroup of the $G_4$ leaves at least one straight line through the point $x = y = 0$ at rest.}

If a subgroup of the $G_4$ leaves only \textit{one} straight line through the point $x = y = 0$ invariant, then it either has three terms and belongs to type 2 of the theorem, or has two terms and belongs to one of types 3 and 4. If it leaves two separate straight lines through the point fixed, then it either has two terms and is of type 5, or has one term and is of one of types 7 and 8. If it leaves two coincident straight lines fixed, then it has two terms and is of type 6, or has one term and is of one of types 9 and 10. Only the one-term subgroup $xp + yq$ remains, under which every straight line through the point $x = y = 0$ keeps its position.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{3}{Determination of All Finite Continuous Groups of Point Transformations of the Plane.}{Chapter 3. Determination of All Finite Continuous Groups of Point Transformations of the Plane.}

When it is said in the heading that all\EDNote{fn13}{28}{*)}{The determination of all groups of the plane was sketched by \name{Lie} as early as 1874 in the Göttinger Nachrichten. He gave a detailed foundation in 1878 in the Norwegischen Archiv and later in the Math. Ann. Vol.~16. The simple procedure used in the text for determining all the \emphasis{imprimitive} groups of the plane was first given by \name{Lie} in 1885 in his Archiv and since 1886 in his lectures at the University of Leipzig.} finite continuous groups of point transformations of the plane are to be determined,
\Folio{29}{Chapter 3}{lie-III-contents}{\PrintNumber{29}{29}}this is not to be understood as meaning that we really wish to write them all down. It is by no means our intention to do so. We proceed instead as in Vol.~I, Chap.~22, p.~434~f., in determining all $r$-term transitive groups of given composition. We divide the finite continuous groups of point transformations of the plane into types by counting two of these groups as belonging to the same type precisely when the one is similar to the other by a point transformation of the plane. In this way every group sought belongs to one and only one type. Conversely, all groups belonging to a definite type can be given at once if one knows one among them, and this one group can be regarded as a representative of the whole type. Accordingly we may replace the problem designated in the heading by the following:

\plainstatement{For every type of finite continuous groups of point transformations of the plane one and only one representative is to be given.}

Once this problem is solved, we essentially know all finite continuous groups of point transformations of the plane, for each of these groups is similar, by a point transformation of the plane, to a single one of the representatives found.

According to Vol.~I, p.~220~f., the groups of the plane fall into two distinct categories, the first of which embraces all the primitive, the second all the imprimitive groups. Moreover, it is clear that two groups of the plane belonging to the same type are always either both primitive or both imprimitive. Consequently we can solve the problem, to whose settlement we have reduced the problem posed in the chapter heading, first for the primitive groups and then for the imprimitive groups in succession. Before proceeding to this, however, we must first recall how one can recognize whether a given finite continuous group of point transformations of the plane is primitive or imprimitive. We therefore preface a paragraph in which we transfer the general developments of Volume I concerning primitivity and imprimitivity to the groups of the plane and, insofar as necessary for this special case, complete them.

\par\Needspace{5\baselineskip}
\Folio{30}{Chapter 3}{lie-III-contents}{\PrintNumber{30}{30}}
\LiePar{lie-tg-III-en}{6}

According to Volume I, p.~220~f., an $r$-term group:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
of the plane $x, y$ is imprimitive if and only if it leaves a family of $\infty^1$ curves $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant. If therefore the group $X_1 f \ldots X_r f$ is intransitive, it is imprimitive at the same time, for an intransitive group of the plane decomposes the plane into $\infty^1$ curves $\psi(x,\allowbreak{} y) = \mathrm{const.}$, all of which remain invariant. It therefore simultaneously leaves the whole family of curves $\psi(x,\allowbreak{} y) = \mathrm{const.}$ invariant.

The necessary and sufficient condition stated for the imprimitivity of the group $X_1 f \ldots X_r f$ can now take different forms. In the first place it amounts to a certain linear partial differential equation:
\[
Af = \alpha(x, y)\frac{\partial f}{\partial x} + \beta(x, y)\frac{\partial f}{\partial y} = 0
\]
remaining invariant under the group in question (loc. cit., p.~221). If, however, we consider that with the linear partial differential equation $Af = 0$ the ordinary differential equation:
\hypertarget{lie-tg-III-en-Kap-3-Eq-1}{}
\begin{equation}\tag{1}
\alpha(x, y) \mathbin{.} dy - \beta(x, y) \mathbin{.} dx = 0
\end{equation}
is invariantly linked, we recognize at once that we may also say:

\plainstatement{The $r$-term group $X_1 f \ldots X_r f$ of the plane $x, y$ is imprimitive if and only if it leaves invariant an ordinary differential equation of the first order of the form} (1).

We now recall that by $dx : dy$ a certain direction of progress is determined at every point of the plane $x, y$, and that consequently $x, y, dx : dy$ can be conceived of as coordinates of the $\infty^3$ line elements\deutsch{Linienelemente} of the plane. If therefore we wish to know whether our group $X_1 f \ldots X_r f$ leaves an ordinary differential equation of the form (1) invariant, we must initially investigate in what way it transforms the line elements of the plane $x, y$ and in particular establish whether it leaves a family of $\infty^2$ line elements invariant which is represented by an equation of the special form (1).

For this purpose we consider, as in Vol.~I, p.~524~ff., the variables $x, y$ as functions of an auxiliary variable $t$, and prolong the infinitesimal transformations $X_k f$ by including the differential quotients:
\[
\frac{dx}{dt} = x', \quad \frac{dy}{dt} = y'.
\]

\Folio{31}{Chapter 3}{lie-III-contents}{\PrintNumber{31}{31}}
We thus obtain in the variables $x, y, x', y'$ the prolonged group\deutsch{erweiterte Gruppe}:
\[
X_k' f = \xi_k p + \eta_k q + \xi_k' p' + \eta_k' q' \range{k = 1 \ldots r},
\]
where the abbreviations:
\begin{alignat*}{2}
x' \frac{\partial \xi_k}{\partial x} + y' \frac{\partial \xi_k}{\partial y} &= \xi_k', &\quad \frac{\partial f}{\partial x'} &= p' \\
x' \frac{\partial \eta_k}{\partial x} + y' \frac{\partial \eta_k}{\partial y} &= \eta_k', &\quad \frac{\partial f}{\partial y'} &= q'
\end{alignat*}
have been used. Now since $x, y, x' : y'$ as well as $x, y, dx : dy$ can evidently be used as coordinates of the $\infty^3$ line elements of the plane $x, y$, the prolonged group $X_1' f \ldots X_r' f$ specifies how the line elements are transformed under the group $X_1 f \ldots X_r f$. The task therefore now is to ascertain whether the group $X_1' f \ldots X_r' f$ leaves an equation of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-1p}{}
\begin{equation}\tag{1'}
\alpha(x, y) \mathbin{.} y' - \beta(x, y) \mathbin{.} x' = 0
\end{equation}
invariant or not.

In the group $X_1 f \ldots X_r f$ there are a certain number, say precisely $r - m$, of independent infinitesimal transformations which leave an arbitrarily chosen point $x_0, y_0$ in general position fixed. The number $m$ here has the value 2 or the value 1, according as the group $X_1 f \ldots X_r f$ is transitive or intransitive. These $r - m$ infinitesimal transformations of course generate an $(r - m)$-term subgroup of the group $X_1 f \ldots X_r f$ (see Vol.~I, p.~205, Prop.~2). Their series expansions in powers of $x - x_0, y - y_0$ are free of terms of order zero and therefore have the form:
\begin{gather*}
Y_k f = \{\lambda_k(x - x_0) + \mu_k(y - y_0) + \cdots\} p + \{\nu_k(x - x_0) + \varrho_k(y - y_0) + \cdots\} q \\
\range{k = 1 \ldots r - m},
\end{gather*}
at the same time, under the assumptions made,
\[
e_1 Y_1 f + \cdots + e_{r-m} Y_{r-m} f
\]
is the most general infinitesimal transformation of the group $X_1 f \ldots X_r f$ which contains no terms of order zero in $x - x_0, y - y_0$. If we prolong the $Y_k f$ just as we did the $X_k f$ earlier, we obtain in the variables $x, y, x', y'$ $r - m$ independent infinitesimal transformations of the form:
\begin{gather*}
Y_k' f = Y_k f + \{(\lambda_k + \cdots)x' + (\mu_k + \cdots)y'\} p' + \{(\nu_k + \cdots)x' + (\varrho_k + \cdots)y'\} q' \\
\range{k = 1 \ldots r - m},
\end{gather*}
which in turn generate an $(r - m)$-term subgroup of the group $X_1' f \ldots X_r' f$, namely the largest subgroup contained in this group which leaves the system of equations $x = x_0, y = y_0$ invariant.

\Folio{32}{Chapter 3}{lie-III-contents}{\PrintNumber{32}{32}}
Now if an equation of the form (1') remains invariant under the group $X_1' f \ldots X_r' f$, then under the group $Y_1' f \allowbreak{}\ldots Y_{r-m}' f$ evidently the system of equations:
\[
x = x_0,\; y = y_0,\; \alpha(x, y)y' - \beta(x, y)x' = 0
\]
remains invariant, or, what amounts to the same thing, the system of equations:
\hypertarget{lie-tg-III-en-Kap-3-Eq-2}{}
\begin{equation}\tag{2}
x = x_0,\; y = y_0,\; \alpha(x_0, y_0)y' - \beta(x_0, y_0)x' = 0,
\end{equation}
where the coefficients of $x'$ and $y'$ in any case do not both vanish, since $x_0, y_0$ is indeed a point in general position. Recalling therefore that a system of equations of the form (2) represents a line element passing through the point $x_0, y_0$, we may say that if the group $X_1 f \ldots X_r f$ is imprimitive, then the group $Y_1' f \allowbreak{}\ldots Y_{r-m}' f$ leaves not only the point $x_0, y_0$ but also a line element passing through it invariant.

But the converse also holds. If the group $Y_1' f \allowbreak{}\ldots Y_{r-m}' f$ leaves invariant together with the point $x_0, y_0$ in general position a line element $x_0,\allowbreak{} y_0,\allowbreak{} \alpha_0 y' - \beta_0 x' = 0$ passing through it, then the group $X_1 f \ldots X_r f$ is imprimitive. Indeed, let the group $X_1 f \ldots X_r f$ first be transitive, so that the number $m$ has the value 2. Then the line element in question through the point $x_0, y_0$ admits precisely $r - 2$ independent infinitesimal transformations of the $r$-term group $X_1' f \ldots X_r' f$, so it takes precisely $\infty^2$ different positions under this group, the totality of which remains invariant under the group (see Vol.~I, p.~483, Theorem 85). Considering furthermore that the point $x_0, y_0$ also takes precisely $\infty^2$ different positions under the group $X_1' f \ldots X_r' f$, we recognize that the family of $\infty^2$ line elements invariant under the group $X_1' f \ldots X_r' f$ is represented by an equation of the form (1'), so that under the assumption made the group $X_1 f \ldots X_r f$ is really imprimitive. There remains the case in which the group $X_1 f \ldots X_r f$ is intransitive. But in this case its imprimitivity is certain from the outset. The assertion made above is accordingly completely proved.

\plainstatement{If, therefore, one wishes to establish whether a given $r$-term continuous group $X_1 f \ldots X_r f$ of the plane $x, y$ is imprimitive or primitive, one has to proceed as follows. Establish the largest subgroup contained in the group $X_1 f \ldots X_r f$ which leaves an arbitrarily chosen point $x_0, y_0$ in general position invariant, and investigate how this subgroup transforms the $\infty^1$ line elements of the plane $x, y$ passing through the point $x_0, y_0$. If the subgroup leaves one of the $\infty^1$ line elements in question fixed, the group $X_1 f \ldots X_r f$ is imprimitive; if it leaves none fixed, the group $X_1 f \ldots X_r f$ is primitive.}

\Folio{33}{Chapter 3}{lie-III-contents}{\PrintNumber{33}{33}}
It still remains for us to express the criterion just found in a convenient analytic form.

Everything depends on whether or not the group $Y_1'f \allowbreak{}\ldots Y_{r-m}'f$ defined on \mbox{\Go{lie-tg-III-en-S-31}{p.~31}} leaves fixed a line element through the invariant point $x_0, y_0$. But to clear up this matter we do not need the whole group $Y_1'f \allowbreak{}\ldots Y_{r-m}'f$. We need only ascertain how this group transforms the $\infty^{1}$ line elements through the point $x_0, y_0$, and that we can do very easily according to Vol.~I, pp.~232--234. Namely, from the $Y_k'f$ we omit the terms with $p$ and $q$ and set $x = x_0$, $y = y_0$ in the remaining terms. Then we obtain in the variables $x', y'$ a linear homogeneous group:
\begin{gather*}
\mathfrak{Y}_k f = (\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \\
\range{k = 1 \ldots r - m},
\end{gather*}
which is isomorphic with the group $Y_1'f \allowbreak{}\ldots Y_{r-m}'f$ and transforms the line elements through the point $x_0, y_0$ in just the same way as this group.

It now remains to investigate whether the linear homogeneous group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ leaves a line element $\alpha_0 y' - \beta_0 x' = 0$ fixed, or, what amounts to the same thing, whether regarded as a group of a plane $x', y'$ it leaves a straight line through the point $x' = y' = 0$ fixed. But we can answer this question according to \mbox{\Go{lie-tg-III-en-S-28}{p.~28}}. We therefore obtain

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{4} \emphasis{\textit{Whether a given $r$-term group:}}
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
\emphasis{\textit{of the plane $x, y$ is primitive or not can be decided as follows. First determine the number $r - m$ of independent infinitesimal transformations $e_1 X_1 f + \cdots + e_r X_r f$ which leave an arbitrarily chosen point $x_0, y_0$ in general position invariant. Then choose any $r - m$ independent infinitesimal transformations of this constitution, say $Y_1 f \allowbreak{}\ldots Y_{r-m} f$, and write down their series expansions in powers of $x - x_0$, $y - y_0$, omitting all terms of second and higher orders. If these series expansions read as follows:}}
\begin{gather*}
Y_k f = \{ \lambda_k(x - x_0) + \mu_k(y - y_0) + \cdots \} p + \{ \nu_k(x - x_0) + \varrho_k(y - y_0) + \cdots \} q \\
\range{k = 1 \ldots r - m},
\end{gather*}
\emphasis{\textit{then finally form in the variables $x', y'$ the infinitesimal transformations:}}
\Folio{34}{Chapter 3}{lie-III-contents}{\PrintNumber{34}{34}}
\begin{gather*}
\mathfrak{Y}_k f = (\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \\
\range{k = 1 \ldots r - m},
\end{gather*}
\emphasis{\textit{which generate a linear homogeneous group. If then the group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ has one of the two forms:}}
\hypertarget{lie-tg-III-en-Kap-3-Eq-3}{}
\begin{equation}
\tag{3}
\left\{
\begin{gathered}
x'q', \ x'p' - y'q', \ y'p, \ x'p + y'q', \\
x'q', \ x'p' - y'q', \ y'p'
\end{gathered}
\right.
\end{equation}
\emphasis{\textit{the given group $X_1 f \ldots X_r f$ is primitive. In every other case it is imprimitive.}}

From this theorem it follows that, in order to be able to decide on the primitivity or imprimitivity of the group $X_1 f \ldots X_r f$, one does not at all need to know the infinitesimal transformations $X_1 f \ldots X_r f$ themselves, but rather the defining equations (Vol.~I, Chap.~11) of the group $X_1 f \ldots X_r f$ already suffice for this. For if one knows these defining equations, one can determine in the series expansions of the $Y_k f$ the terms of the first order in $x - x_0$ and $y - y_0$ and can therefore also establish the linear homogeneous group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$.

On the other hand, it follows that an $r$-term group $X_1 f \ldots X_r f$ of the plane $x, y$ is always imprimitive if its number of terms $r$ is less than five. For if the group in question is transitive\,---\,evidently we need prove our assertion for this case only\,---\,then $m = 2$ and hence $r - m < 3$, and so the associated linear homogeneous group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ certainly has neither of the two forms (3).

We can now tackle the problem enunciated on \mbox{\Go{lie-tg-III-en-S-29}{p.~29}}. As already announced, we settle it first for the primitive and then for the imprimitive groups.

\par\Needspace{10\baselineskip}
\begin{center}\textbf{I. The Primitive Groups of the Plane.}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{7}

If an $r$-term group $X_1 f \ldots X_r f$ or briefly $G_r$ of the plane $x, y$ is to be primitive, then it must above all be transitive, and furthermore the associated linear homogeneous group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$, which we defined in the preceding paragraph, must possess one of the two forms (3). Conversely, according to the developments of the preceding paragraph, every group $G_r$ for which both conditions are fulfilled is certainly primitive.

If we imagine the infinitesimal transformations of the $G_r$ expanded in powers of $x - x_0$, $y - y_0$ in the neighbourhood of a point $x_0, y_0$ in general position, we obtain the following:

\Folio{35}{Chapter 3}{lie-III-contents}{\PrintNumber{35}{35}}
An $r$-term group $G_r$ of the plane $x, y$ is primitive if and only if it contains in the neighbourhood of a point $x_0, y_0$ in general position the following infinitesimal transformations:

\textit{First}, two infinitesimal transformations of order zero in $x - x_0$, $y - y_0$, from which no transformation of the first or higher order can be linearly deduced, in other words two infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-4}{}
\begin{equation}
\tag{4}
p + \cdots, \qquad q + \cdots,
\end{equation}
where the omitted terms in $x - x_0$, $y - y_0$ are of the first or higher order. This requirement is equivalent to that of transitivity of the $G_r$.

\textit{Secondly}, either four or three infinitesimal transformations of the first order, from which no transformation of the second or higher order in $x - x_0$, $y - y_0$ can be linearly deduced, and these infinitesimal transformations of the first order must either possess the form:
\begin{gather*}
(x - x_0)q + \cdots, \ (x - x_0)p - (y - y_0)q + \cdots, \ (y - y_0)p + \cdots \\
(x - x_0)p + (y - y_0)q + \cdots
\end{gather*}
or the form:
\[
(x - x_0)q + \cdots, \ (x - x_0)p - (y - y_0)q + \cdots, \ (y - y_0)p + \cdots,
\]
where in both cases the omitted terms must be of the second or higher order in $x - x_0$, $y - y_0$. This form of the infinitesimal transformations of the first order follows at once from the circumstance that the linear homogeneous group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ discussed earlier must possess one of the two forms (3).

But now we have already determined all finite continuous groups whose infinitesimal transformations of order zero and of the first order possess the form just given in Volume I, namely in Chapter 29. We need only give the number $n$ the value $2$ there. Accordingly we may say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{5} \emphasis{\textit{If a finite continuous group of point transformations of the plane $x, y$ is primitive, so that it leaves no family of curves $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant, then it has either five, six or eight parameters and accordingly is similar either to the special linear group:}}
\[
p, \ q, \ xq, \ xp - yq, \ yp,
\]
\emphasis{\textit{or to the general linear group:}}
\Folio{36}{Chapter 3}{lie-III-contents}{\PrintNumber{36}{36}}\[
p, \ q, \ xq, \ xp - yq, \ yp, \ xp + yq
\]
\emphasis{\textit{or finally to the general projective group:}}
\[
p, \ q, \ xq, \ xp - yq, \ yp, \ xp + yq, \ x^2 p + xyq, \ xyp + y^2 q.
\]

With this we have found all types of primitive groups of the plane and at the same time a representative for each of these types. There are, as one sees, only three types of primitive groups in the plane. Note, incidentally, that the developments of Chap.~29 in Vol.~I, when applied to the doubly extended manifold, still furnish all types of primitive groups of this manifold, whereas on the other hand they furnish all the group types whatsoever of the simply extended manifold (see \mbox{\Go{lie-tg-III-en-Kap-1}{Chap.~1}}, \mbox{\Go{lie-tg-III-en-S-11}{p.~11}}).

\begin{center}\textbf{II. The Imprimitive Groups of the Plane.}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{8}

If $X_1 f \ldots X_r f$ is an $r$-term imprimitive group of the plane and $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ is any family of curves invariant under this group, then there are relations of the form (cf. Volume I, p.~139, Prop.~1):
\[
X_k \varphi = \omega_k(\varphi) \range{k = 1 \ldots r}.
\]
If therefore we introduce $\varphi$ as the new $x$, our group takes the form:
\[
X_k f = \xi_k(x)p + \eta_k(x, y)q \range{k = 1 \ldots r},
\]
where we have again used the customary letters $\xi$ and $\eta$. As one sees, under the group $X_1 f \ldots X_r f$ the variable $x$ is now transformed by itself, and indeed (Vol.~I, p.~222) likewise by a group which is generated by the reduced infinitesimal transformations:
\[
\overline{X}_k f = \xi_k(x)p \range{k = 1 \ldots r}
\]
This new group is isomorphic with the group $X_1 f \ldots X_r f$, for from the relations:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
there evidently follows:
\[
(\overline{X}_i \overline{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \overline{X}_s f \range{i, k = 1 \ldots r}
\]
(cf. also Vol.~I, p.~307, Prop.~4), but in general the isomorphism will be meroedric, for the independence of the infinitesimal transformations $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ by no means follows from that of the transformations $X_1 f \ldots X_r f$.

\Folio{37}{Chapter 3}{lie-III-contents}{\PrintNumber{37}{37}}
According to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$, as a group of the simply extended manifold, cannot have more than three parameters. It therefore has either three, two or one term, or finally zero terms, that is, it reduces to the identity transformation. This last case occurs if all $\overline{X}_k f$ vanish identically. Accordingly the group $X_1 f \ldots X_r f$ transforms the curves $x = \mathrm{const.}$ with either three, two or one term, or finally zero terms, that is, it does not transform them at all. We thus have four cases to distinguish, which we now wish to go through in succession, beginning with the last.

\textit{First.} The curves $x = \mathrm{const.}$ are transformed with zero terms, so all $\overline{X}_k f$ vanish. In this case the group $X_1 f \ldots X_r f$ contains $r$ independent infinitesimal transformations of the form:
\[
\Phi_1(x, y)q, \quad \ldots \quad \Phi_r(x, y)q.
\]

\textit{Secondly.} The curves $x = \mathrm{const.}$ are transformed with one term. Since the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ in this case has one term, one can, according to the theorem cited above, choose the variable $x$ so that each $\overline{X}_k f$ takes the form $a_k p$ and accordingly each $X_k f$ takes the form $a_k p + \eta_k(x,\allowbreak{} y)q$, where of course the $r$ constants $a_1 \ldots a_r$ must not all vanish. It follows that for the choice of $x$ in question the group $X_1 f \ldots X_r f$ contains $r$ independent infinitesimal transformations of the form:
\[
\Phi_1(x, y)q, \quad \ldots \quad \Phi_{r-1}(x, y)q, \quad p + \eta(x, y)q
\]

\textit{Thirdly.} The curves $x = \mathrm{const.}$ are transformed with two terms. In this case one can, according to the theorem mentioned, choose the variable $x$ so that each $\overline{X}_k f$ takes the form $(a_k + b_k x)p$, and here the expressions $a_k b_j - a_j b_k$ cannot all vanish, since the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_r f$ has two terms and must therefore contain two independent infinitesimal transformations. One now sees at once that for the choice of $x$ in question the group $X_1 f \ldots X_r f$ contains $r$ independent infinitesimal transformations of the form:
\[
\Phi_1(x, y)q, \ \ldots \ \Phi_{r-2}(x, y)q, \ p + \eta_0(x, y)q, \ xp + \eta_1(x, y)q
\]

\textit{Fourthly.} The curves $x = \mathrm{const.}$ are transformed with three terms. In this case one can always choose the variable $x$ so that in the group $X_1 f \ldots X_r f$ there are $r$ independent infinitesimal transformations of the form:
\Folio{38}{Chapter 3}{lie-III-contents}{\PrintNumber{38}{38}}
\begin{gather*}
\Phi_1(x, y)q, \ \ldots \ \Phi_{r-3}(x, y)q, \ p + \eta_0(x, y)q, \ xp + \eta_1(x, y)q, \\
x^2 p + \eta_2(x, y)q
\end{gather*}

With this four categories of imprimitive groups of the plane have been found. Every imprimitive group of the plane, for a suitable choice of the variables $x, y$, belongs to one of these categories. Therefore, to find all imprimitive groups, we need only determine all groups contained in each individual one of the four categories.

The solution of the problem to which we have thus been led is substantially facilitated if we note the following. First, that under every transformation of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-5}{}
\begin{equation}
\tag{5}
x_1 = \mathrm{const.}\, x, \qquad y_1 = \Omega(x, y)
\end{equation}
each group belonging to one of our four categories passes into a group belonging to the same category, and secondly that every $r$-term group from one of the last three categories contains an $(r - 1)$-term subgroup belonging to the preceding category. We can therefore proceed as follows:

First we determine all groups of the form:
\[
\Phi_1(x, y)q, \ \ldots \ \Phi_r(x, y)q,
\]
and reduce them by transformations of the form (5) to a series of normal forms. Then to each of the normal forms obtained we add, in the most general manner, such an infinitesimal transformation $p + \eta(x, y)q$ that a group results again. We thus find all groups of the second category and bring them by transformations of the form (5) to simple normal forms. To each of these normal forms we again add, in the most general manner, a transformation of the form $xp + \eta_1(x, y)q$ and thus obtain the groups of the third category and finally, from these by adding a transformation $x^2 p + \eta_2(x,\allowbreak{} y)q$, the groups of the fourth category.

We now wish to carry out in detail the general programme hereby established.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{9}

\begin{center}\emphasis{The curves $x = \mathrm{const.}$ are transformed with zero terms.}\end{center}

The task here is to determine all $r$-term groups of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-6}{}
\begin{equation}
\tag{6}
X_k f = \Phi_k(x, y)q \range{k = 1 \ldots r}.
\end{equation}

\Folio{39}{Chapter 3}{lie-III-contents}{\PrintNumber{39}{39}}
As one sees, the group $X_1f \ldots X_rf$ transforms only the variable $y$, while it does not transform $x$ at all. If we therefore assign to $x$ any constant value $a$, we obtain in place of the $X_kf$ certain infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-3-Eq-6p}{}
\begin{equation}\tag{6'}
\mathfrak{X}_kf = \Phi_k(a, y)q \range{k = 1 \ldots r},
\end{equation}
which generate a group in the variable $y$ alone, isomorphic with the group (6). Now as long as the constant $a$ does not take special values, evidently none of the infinitesimal transformations $\mathfrak{X}_kf$ can vanish identically, so the group $(6')$ certainly does not reduce to the identity transformation. On the other hand, according to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, this group cannot contain more than three parameters. Accordingly all groups (6) fall into three classes, and a group of the form (6) belongs to the first, second or third class according as the group $(6')$ has one, two or three terms for a general value of $a$.

We now determine in succession the groups of each of these three classes.

If the group $(6')$ has one term, then according to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, by suitable choice of $y$ it can take the form $q$. In other words, if one introduces in the $\mathfrak{X}_kf$ a suitable function $\Omega(a, y)$ of $y$ and of the constant $a$ as the new $y$, then all the $\mathfrak{X}_kf$ take the form:
\[
\mathfrak{X}_kf = F_k(a) \mathbin{.} q \range{k = 1 \ldots r}.
\]
If therefore one introduces the function $\Omega(x, y)$ as the new $y$ into the group (6)\,---\,this is a transformation of the form (5)\,---\,then this group takes the form:
\[
X_kf = F_k(x) \mathbin{.} q \range{k = 1 \ldots r}.
\]
On the other hand, it is clear that $r$ infinitesimal transformations of the form:
\[
[1] \qquad \boxed{F_1(x)q, \; F_2(x)q, \ldots F_r(x)q}
\]
always generate an $r$-term group, whatever functions of $x$ the $F$ may be, provided only that there exists no relation:
\[
c_1F_1(x) + \cdots + c_rF_r(x) = 0
\]
with constant coefficients. We have thus hereby brought all groups belonging to our first class to suitable normal forms by transformations of the form (5).

Secondly, let the group $(6')$ have two terms and hence $r$ in any case $> 1$. Then according to the repeatedly cited theorem,
\Folio{40}{Chapter 3}{lie-III-contents}{\PrintNumber{40}{40}}by a suitable choice of $y$ it can take the form $q, yq$. Transferred to (6), this means that the group (6), when a suitably chosen function $\Omega(x, y)$ is introduced as the new $y$, acquires the form:
\[
X_kf = \{F_k(x) + G_k(x) \mathbin{.} y\}q \range{k = 1 \ldots r}.
\]
Now, however, we find by combination:
\[
(X_i X_k) = (F_i G_k - F_k G_i)q = \Omega_{ik}(x) \mathbin{.} q,
\]
where $\Omega_{ik}$ in any case does not always vanish, for if $X_if$ and $X_kf$ for all values of $i$ and $k$ were linked by a relation of the form $\alpha_{ik}(x)X_if + \beta_{ik}(x)X_kf = 0$, then the group $(6')$, contrary to our assumption, would have only one term. Now for arbitrary $j$ we obtain:
\[
(\Omega_{ik}q, \; X_jf) = G_j\Omega_{ik}q
\]
and if in this equation on the left we substitute $G_j\Omega_{ik}q$ in place of $\Omega_{ik}q$, we obtain $G_j^2\Omega_{ik}q$, etc., in short, in general $G_j^m \mathbin{.} \Omega_{ik}q$, where the integer $m$ can be made arbitrarily large. From this it follows that the $G_j$ must all be free of $x$, for otherwise the infinitely many infinitesimal transformations:
\[
\Omega_{ik}q, \; G_j\Omega_{ik}q, \; G_j^2\Omega_{ik}q \ldots,
\]
which are all independent of each other, would have to belong to the group $X_1f \ldots X_rf$, and this is impossible because the group is finite. Thus the $G_j$ are constant and the infinitesimal transformations of our group have the form:
\[
X_kf = \{c_ky + F_k(x)\}q \range{k = 1 \ldots r},
\]
where of course the $c_k$ do not all vanish. If therefore, say, $c_r$ is not equal to zero, we introduce $c_ry + F_r(x)$ as the new $y$. Then $X_rf = c_ryq$, and our group contains $r$ independent infinitesimal transformations of the form:
\[
[2] \qquad \boxed{\begin{gathered}
F_1(x)q, \ldots F_{r-1}(x)q, \; yq \\
{\scriptstyle (r > 1)}
\end{gathered}}.
\]

Finally, thirdly, let the group $(6')$ have three terms, so that according to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, by suitable choice of $y$ it can take the form $q, yq, y^2q$. Then it is always possible to introduce a function $\Omega(x, y)$ as the new $y$ such that the group (6) appears in the form:
\[
X_kf = \{\varphi_k(x) + y \mathbin{.} \chi_k(x) + y^2 \mathbin{.} \psi_k(x)\}q \range{k = 1 \ldots r}
\]
Now considering that in combining two infinitesimal transformations $X_if$ and $X_kf$ the variable $x$ plays only the role of a constant, and that $q, yq, y^2q$ stand in the relations:
\Folio{41}{Chapter 3}{lie-III-contents}{\PrintNumber{41}{41}}\[
(q, yq) = q, \quad (q, y^2q) = 2yq, \quad (yq, y^2q) = y^2q
\]
we recognize that Prop.~1, \mbox{\Go{lie-tg-III-en-S-18}{p.~18}}, is applicable to every three of the infinitesimal transformations $X_kf$, and thus that between $X_if$, $X_kf$ and $X_jf$ the identity:
\[
((X_i X_k), \; (X_i X_j)) = 2 \begin{vmatrix}
\varphi_i & \chi_i & \psi_i \\
\varphi_k & \chi_k & \psi_k \\
\varphi_j & \chi_j & \psi_j
\end{vmatrix} X_if = 2\Delta_{ikj}X_if
\]
holds. If in this identity one substitutes $\Delta_{ikj}X_if$ for $X_if$, one obtains $\Delta_{ikj}^2X_if$. In a corresponding manner one obtains $\Delta_{ikj}^3X_if$, etc., all infinitesimal transformations belonging to the group $X_1f \ldots X_rf$. Consequently the $\Delta_{ikj}$ must be \textit{constant}: $\Delta_{ikj} = C_{ikj}$, and from the identity:
\[
\begin{vmatrix}
X_if & \varphi_i & \chi_i & \psi_i \\
X_kf & \varphi_k & \chi_k & \psi_k \\
X_jf & \varphi_j & \chi_j & \psi_j \\
X_sf & \varphi_s & \chi_s & \psi_s
\end{vmatrix} = 0
\]
it follows moreover that between any four of the infinitesimal transformations $X_1f \ldots X_rf$ there is a relation of the form:
\[
C_{kjs}X_if - C_{ijs}X_kf + C_{iks}X_jf - C_{ikj}X_sf = 0
\]
Now the $\Delta_{ikj}$ cannot possibly all vanish, because otherwise the group $(6')$ would not have three terms. We may therefore assume that, say, $\Delta_{123} = C_{123}$ is not zero. With this assumption, however, the last equation shows immediately that the $X_4f \ldots X_rf$ can be deduced linearly with \textit{constant} coefficients from $X_1f, X_2f, X_3f$, and that thus the group $X_1f \ldots X_rf$, just like the associated group $(6')$, contains only three independent infinitesimal transformations. The possibility $r > 3$ is thus excluded, and only $r = 3$ remains.

Thus we now have to bring the three-term group:
\[
X_kf = (\varphi_k(x) + y\chi_k(x) + y^2\psi_k(x))q \range{k = 1, 2, 3}
\]
by a transformation of the form (5) to as simple a normal form as possible. For this purpose we recall that, according to Vol.~I, p.~591, Prop.~5, our group certainly contains two-term subgroups. For simplicity we shall assume that $X_1f, X_2f$ generate such a subgroup.

Now since, as we saw above, the determinant $\Sigma \pm \varphi_1\chi_2\psi_3$ does not vanish, evidently the two infinitesimal transformations also:
\[
X_kf = \{\varphi_k(a) + y\chi_k(a) + y^2\psi_k(a)\}q \range{k = 1, 2}
\]
\Folio{42}{Chapter 3}{lie-III-contents}{\PrintNumber{42}{42}}be independent of each other and generate a two-term group. But this group $X_1f, X_2f$ is projective and therefore within the general projective group of the simply extended manifold $y$ is conjugate to the group $q, yq$ (see \mbox{\Go{lie-tg-III-en-Thm-2}{Theorem~2}}, \mbox{\Go{lie-tg-III-en-S-17}{p.~17}}). It follows that the group $X_1f, X_2f$, if one introduces a suitable function of the form:
\[
\frac{\alpha(x)y + \beta(x)}{\gamma(x)y + \delta(x)}
\]
as the new $y$, takes the form:
\[
X_1f = \{F_1(x) + yG_1(x)\}q, \quad X_2f = \{F_2(x) + yG_2(x)\}q
\]
Here one recognizes, as above (\mbox{\Go{lie-tg-III-en-S-40}{p.~40}}), that $G_1$ and $G_2$ are constant and that by suitable choice of $y$ the group can take the form $F_1(x)q, yq$. By finally introducing $\frac{1}{F_1(x)}y$ as the new $y$ one achieves that $F_1(x)$ equals 1. In the new variables $x, y$ the group $X_1f, X_2f, X_3f$ now has the form:
\[
q, \; yq, \; X_3f = \{\varphi(x) + y\chi(x) + y^2\psi(x)\}q,
\]
for all transformations we have applied possess the form:
\[
x_1 = x, \qquad y_1 = \frac{\lambda(x)y + \mu(x)}{\nu(x)y + \varrho(x)},
\]
thus in the original expression for $X_3f$ they change only the form of the functions $\varphi_3,\allowbreak{} \psi_3,\allowbreak{} \chi_3$. Accordingly:
\begin{align*}
(q, X_3f) &= (\chi(x) + 2y\psi(x))q \\
(q, (q, X_3f)) &= 2\psi(x)q,
\end{align*}
hence $\psi(x)$ and $\chi(x)$ must be constant. From the equation:
\[
(yq, X_3f) = -\varphi(x)q + y^2 \mathbin{.} \psi(x)q
\]
it finally follows that $\varphi(x)$ too is a constant.

It is thereby proved that every group belonging to our third class can be brought by a transformation (5) to the form:
\[
[3] \qquad \boxed{q, \; yq, \; y^2q}
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{10}
\begin{center}\emphasis{The curves $x = \mathrm{const.}$ are transformed with one term.}\end{center}

According to the programme established on \mbox{\Go{lie-tg-III-en-S-38}{p.~38}}, we need only add to each group found in the preceding paragraph the transformation $p + \eta(x, y)q$ and determine $\eta$ in the most general manner so that a group results.

\Folio{43}{Chapter 3}{lie-III-contents}{\PrintNumber{43}{43}}
We first seek to bring all $r$-term groups of the form:
\[
F_1(x)q, \ldots F_{r-1}(x)q, \quad p + \eta(x, y)q
\]
to simple normal forms.

If $r = 1$, we introduce a solution $\omega(x, y)$ of the differential equation:
\[
\frac{\partial \omega}{\partial x} + \eta \frac{\partial \omega}{\partial y} = 0
\]
as the new $y$ and obtain the group:
\[
[4] \qquad \boxed{p}.
\]

If $r > 1$, then there must be an equation of the form:
\[
(p + \eta q, \; F_iq) = \sum_{1}^{r-1}{}^{k} c_{ik} F_k \mathbin{.} q
\]
for the left-hand side is free of $p$. Consequently we have:
\[
F_i'(x) - F_i \frac{\partial \eta}{\partial y} = \sum_{1}^{r-1}{}^{k} c_{ik} F_k,
\]
so that $\eta$ is linear in $y$:
\[
\eta = y\varphi(x) + \chi(x).
\]
But if we set:
\[
x_1 = x, \quad y_1 = y\alpha(x) + \beta(x),
\]
then it follows that:
\[
p + \eta q = p_1 + (y\alpha'(x) + \beta'(x) + \alpha \mathbin{.} \eta)q_1;
\]
if therefore we choose $\alpha$ and $\beta$ so that:
\[
\alpha' + \alpha\varphi = 0, \qquad \beta' + \alpha\chi = 0
\]
as is always possible, then we obtain simply $p + \eta q = p_1$. Since furthermore the remaining infinitesimal transformations of the group retain essentially their form under the change of variables made, the group now appears in the form:
\[
F_1(x)q, \ldots F_{r-1}(x)q, \; p.
\]
Finally, the equation $(p, F_iq) = F_i'q$ now shows that the $F_i$ must satisfy a system of ordinary differential equations of the form:
\[
\frac{dF_i}{dx} = \sum_{1}^{r-1}{}^{k} c_{ik} F_k \range{i = 1 \ldots r - 1}
\]
The constants $c_{ik}$ here are completely arbitrary, for the Jacobi identity, applied to the infinitesimal transformations of our group, furnishes no relations among the $c_{ik}$.

\Folio{44}{Chapter 3}{lie-III-contents}{\PrintNumber{44}{44}}
According to known propositions, $F_1 \ldots F_{r-1}$ all satisfy a certain linear homogeneous differential equation of the $(r - 1)^{\mathrm{th}}$ order with constant coefficients:
\[
\frac{d^{r-1}F}{dx^{r-1}} + C_{r-2}\frac{d^{r-2}F}{dx^{r-2}} + \cdots + C_1\frac{dF}{dx} + C_0F = 0;
\]
we can therefore replace $F_1 \ldots F_{r-1}$ by particular integrals of this differential equation. These particular integrals in general fall into several, say $l > 0$, systems of the form:
\[
\begin{array}{c@{\quad}c@{\;}c@{\;}c}
e^{\alpha_1 x}, & xe^{\alpha_1 x}, & \ldots & x^{m_1}e^{\alpha_1 x} \\
e^{\alpha_2 x}, & xe^{\alpha_2 x}, & \ldots & x^{m_2}e^{\alpha_2 x} \\
\cdot & \cdot & \cdots & \cdot \\
e^{\alpha_l x}, & xe^{\alpha_l x}, & \ldots & x^{m_l}e^{\alpha_l x},
\end{array}
\]
where $\alpha_1 \allowbreak{}\ldots \alpha_l$ denote constants which all differ from one another, and where $m_1 \ldots m_l$ are integers $\geqq 0$ whose sum has the value $r - 1 - l$. Our group thus has the form:
\[
[5] \qquad \boxed{\begin{gathered}
e^{\alpha_k x}q, \quad xe^{\alpha_k x}q, \quad x^2e^{\alpha_k x}q, \ldots x^{m_k}e^{\alpha_k x}q, \; p \\
{\scriptstyle (k = 1, 2 \ldots l;\; l > 0)}
\end{gathered}}.
\]

We turn to the groups:
\[
F_1(x)q, \ldots F_r(x)q, \; yq, \; p + \eta(x, y)q,
\]
where, according to \mbox{\Go{lie-tg-III-en-S-40}{p.~40}}, we must assume the number $r > 0$.

There exists an equation of the form:
\[
(p + \eta q, \; yq) = \left(\eta - y\frac{\partial \eta}{\partial y}\right)q = cyq + \sum_{1}^{r}{}^{k} c_k F_k q
\]
and likewise:
\[
(p + \eta q, \; F_iq) = \left(F_i'(x) - F_i\frac{\partial \eta}{\partial y}\right)q = C_iyq + \sum_{1}^{r}{}^{k} C_{ik} F_k q.
\]
The latter equation shows that $\eta$ possesses the form $\alpha(x) + y\beta(x) + y^2\gamma(x)$, but if this expression is substituted in the first equation, one obtains immediately:
\[
\gamma(x) = 0, \quad c = 0, \quad \alpha(x) = \sum_{1}^{r}{}^{k} c_k F_k(x).
\]
Consequently we replace the infinitesimal transformation $p + \eta q$ by:
\[
p + \left(\eta - \sum_{1}^{r}{}^{k} c_k F_k\right)q = p + y\beta(x)q;
\]
\Folio{45}{Chapter 3}{lie-III-contents}{\PrintNumber{45}{45}}then we introduce a new $y$: $y_1 = y \mathbin{.} \psi(x)$ and obtain:
\[
p + y\beta q = p + \frac{y_1(\psi' + \beta\psi)}{\psi} q_1,
\]
hence, if we make $\psi' + \beta\psi = 0$, simply $p$. Since the remaining infinitesimal transformations do not essentially change under the change of variables made, our group now has the form:
\[
F_1(x)q, \ldots F_r(x)q, \; p, \; yq.
\]
The first $r + 1$ infinitesimal transformations evidently generate here a subgroup having, according to the foregoing, the form [5]. We accordingly obtain the group:
\[
\text{[6]} \quad \boxed{\begin{gathered}
e^{\alpha_k x} q, \quad x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q, \; yq, \; p \\
{\scriptstyle (k = 1, 2 \ldots l;\ l > 0)}
\end{gathered}} \;.
\]

Now to the groups:
\[
q, \; yq, \; y^2 q, \; p + \eta(x, y) q.
\]
We obtain:
\begin{gather*}
(q, \; p + \eta q) = \frac{\partial \eta}{\partial y} q = (a + 2by + 3cy^2) q \\
(yq, \; p + \eta q) = \left(y \frac{\partial \eta}{\partial y} - \eta\right) q = (\alpha + \beta y + \gamma y^2) q,
\end{gather*}
where $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ are constants. If we substitute in the second equation the value following from the first:
\[
\eta = \varphi(x) + ay + by^2 + cy^3
\]
we obtain $c = 0$, $\varphi(x) = \mathrm{const.}$. Hence our group is generated by the four independent infinitesimal transformations:
\[
\text{[7]} \quad \boxed{q, \; yq, \; y^2 q, \; p}
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{11}

\begin{center}
\emphasis{The curves $x = \mathrm{const.}$ are transformed with two terms.}
\end{center}

We have here to add to each group of \mbox{\Go{lie-tg-III-en-Par-10}{§~10}} an infinitesimal transformation of the form $xp + \eta(x, y) q$.

First we consider the group:
\[
p, \; xp + \eta(x, y) q
\]
and find:
\[
(p, \; xp + \eta q) = p + \frac{\partial \eta}{\partial x} q,
\]
hence $\frac{\partial \eta}{\partial x} = 0$ or $\eta = \varphi(y)$. Accordingly two cases are to be distinguished. Either $\varphi = 0$, which gives the group:
\Folio{46}{Chapter 3}{lie-III-contents}{\PrintNumber{46}{46}}\[
\text{[8]} \quad \boxed{p, \; xp} \;.
\]
or $\varphi \neq 0$. In the latter case we introduce $y_1 = \psi(y)$ in place of $y$ and obtain:
\[
xp + \varphi(y) q = xp + \varphi \mathbin{.} \psi' \mathbin{.} q_1;
\]
if therefore we choose $\psi$ so that $\varphi \psi' = 1$, then we obtain the group:
\[
\text{[9]} \quad \boxed{p, \; xp + q} \;.
\]

Further, the groups:
\[
\begin{gathered}
e^{\alpha_k x} q, \; x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q, \; p, \; xp + \eta(x, y) q \\
{\scriptstyle (k = 1, 2 \ldots)}
\end{gathered}
\]
or, as we wish to write them for brevity, the groups:
\[
F_1(x) q, \ldots F_r(x) q, \; p, \; xp + \eta q \quad (r > 0)
\]
are to be determined.

The relations:
\begin{gather*}
(p, \; xp + \eta q) = p + \frac{\partial \eta}{\partial x} q = p + \sum_{1}^{r}{}^{k} a_k F_k q \\
(xp + \eta q, \; F_i q) = \left(x F_i'(x) - F_i \frac{\partial \eta}{\partial y}\right) q = \sum_{1}^{r}{}^{k} b_{ik} F_k q
\end{gather*}
give:
\[
\frac{\partial \eta}{\partial x} = \varphi'(x), \quad \frac{\partial \eta}{\partial y} = \psi(x)
\]
hence $\psi'(x) = 0$ and:
\[
\eta = cy + \varphi(x), \quad \varphi'(x) = \sum_{1}^{r}{}^{k} a_k F_k(x).
\]
But if in the transformation $(x F_i' - c F_i) q$ we substitute for $F_i$ the expression $x^{m_k} e^{\alpha_k x}$, we obtain the transformation:
\[
\alpha_k x^{m_k + 1} e^{\alpha_k x} q + (m_k - c) x^{m_k} e^{\alpha_k x} q,
\]
which can only be contained in our group if $\alpha_k$ vanishes. Consequently the $r$ infinitesimal transformations $F_k q$ have the simple form:
\[
q, \; xq, \; x^2 q, \ldots x^{r-1} q
\]
and we have:
\[
\eta = cy + \sum_{0}^{r-1}{}^{k} \frac{a_{k+1}}{k+1} x^{k+1} + \mathrm{const.}
\]
or, because by virtue of the $F_k q$ we can remove all the remaining terms, simply:
\Folio{47}{Chapter 3}{lie-III-contents}{\PrintNumber{47}{47}}\[
\eta = cy + h x^r.
\]
If we now set:
\[
x_1 = x, \quad y_1 = y + \alpha x^r,
\]
then the totality of all infinitesimal transformations linearly deducible from $q,\allowbreak{} xq,\allowbreak{} \allowbreak{}\ldots x^{r-1}q,\allowbreak{} p$ remains completely unchanged, but we obtain:
\begin{align*}
xp + \eta q &= xp_1 + \{cy + (\alpha r + h) x^r\} q_1 \\
&= x_1 p_1 + \{c y_1 + (h + \alpha r - \alpha c) x_1^r\} q_1.
\end{align*}
If therefore $c \neq r$, then by suitable choice of $\alpha$ we can satisfy the equation $h + \alpha(r - c) = 0$ and obtain the group:
\[
\text{[10]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + cyq \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]
If on the other hand $c = r$, then we may in any case presuppose that $h$ does not vanish, because otherwise we would come back to the group just found. We therefore introduce $x \sqrt[r]{h}$ as the new $x$ and find the group:
\[
\text{[11]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + (ry + x^r) q \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]

Now the groups:
\[
\begin{gathered}
e^{\alpha_k x} q, \; x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q, \; yq, \; p, \; xp + \eta(x, y) q \\
{\scriptstyle (k = 1, 2 \ldots)}
\end{gathered}
\]
or written more briefly:
\[
F_1(x) q, \ldots F_r(x) q, \; yq, \; p, \; xp + \eta q \quad (r > 0).
\]

One obtains:
\begin{gather*}
(yq, \; xp + \eta q) = \left(y \frac{\partial \eta}{\partial y} - \eta\right) q = ayq + \sum_{1}^{r}{}^{k} a_k F_k q \\
(F_i q, \; xp + \eta q) = \left(F_i \frac{\partial \eta}{\partial y} - x F_i'(x)\right) q = byq + \sum_{1}^{r}{}^{k} b_{ik} F_k q
\end{gather*}
and from this without difficulty:
\[
a = 0, \quad \eta = y \alpha(x) - \sum_{1}^{r}{}^{k} a_k F_k(x).
\]
If one replaces, as is evidently permissible, $xp + \eta q$ by the transformation $xp + y \alpha(x) q$, then one finds:
\begin{align*}
(p, \; xp + y \alpha q) &= p + y \alpha_x q \\
&= p + cyq + \sum_{1}^{r}{}^{k} c_k F_k(x) q,
\end{align*}
\Folio{48}{Chapter 3}{lie-III-contents}{\PrintNumber{48}{48}}hence all the $c_k$ vanish and $\alpha = cx + \mathrm{const.}$, where the integration constant can be omitted at once. Let one now introduce in place of $y$ and $x$ the variables $y_1 = y e^{-cx}$ and $x_1 = x$, and one then obtains:
\begin{align*}
p &= p_1 - c y e^{-cx} q_1 = p_1 - c y_1 q_1, \\
q &= e^{-cx} q_1 = e^{-c x_1} q_1, \quad yq = y_1 q_1,
\end{align*}
thus the transformations $F_i q, yq$ essentially retain their form, while:
\[
xp + \eta q = xp + cxyq
\]
goes over into $x_1 p_1$. As in the preceding case one now sees further that $F_1 q, \ldots F_r q$ must have the form $q,\allowbreak{} xq,\allowbreak{} \allowbreak{}\ldots x^{r-1} q$. One thus arrives at the group:
\[
\text{[12]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; yq, \; p, \; xp \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]

Finally, there still remain the groups:
\[
q, \; yq, \; y^2 q, \; p, \; xp + \eta(x, y) q.
\]
Of the equations:
\begin{gather*}
(q, \; xp + \eta q) = \frac{\partial \eta}{\partial y} q = (a + 2by + 3cy^2) q \\
(yq, \; xp + \eta q) = \left(y \frac{\partial \eta}{\partial y} - \eta\right) q = (\alpha + \beta y + \gamma y^2) q
\end{gather*}
the first gives:
\[
\eta = \varphi(x) + ay + by^2 + cy^3
\]
and the second $c = 0$, $\varphi = \mathrm{const.}$. Consequently $\eta$ may be set equal to zero and our group has the form:
\[
\text{[13]} \quad \boxed{q, \; yq, \; y^2 q, \; p, \; xp} \;.
\]

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{12}

\begin{center}
\emphasis{The curves $x = \mathrm{const.}$ are transformed with three terms.}
\end{center}

We have now to add to the groups found in \mbox{\Go{lie-tg-III-en-Par-11}{§~11}} a transformation of the form $x^2 p + \eta(x, y) q$.

For the groups:
\[
p, \; xp, \; x^2 p + \eta(x, y) q
\]
the equations result:
\begin{gather*}
(p, \; x^2 p + \eta q) = 2xp + \frac{\partial \eta}{\partial x} q = 2xp, \\
(xp, \; x^2 p + \eta q) = x^2 p + x \frac{\partial \eta}{\partial x} q = x^2 p + \eta q,
\end{gather*}
\Folio{49}{Chapter 3}{lie-III-contents}{\PrintNumber{49}{49}}hence both $\frac{\partial \eta}{\partial x}$ and $\eta$ themselves vanish, thus only the group remains:
\[
\text{[14]} \quad \boxed{p, \; xp, \; x^2 p} \;.
\]

For $p, xp + q$ we may write $p, xp + yq$ by introducing $e^y$ as the new $y$. The groups of the form:
\[
p, \; xp + yq, \quad x^2 p + \eta(x, y) q
\]
are therefore to be determined. We find:
\begin{gather*}
(p, \; x^2 p + \eta q) = 2xp + \frac{\partial \eta}{\partial x} q \\
(xp + yq, \; x^2 p + \eta q) = x^2 p + \left(x \frac{\partial \eta}{\partial x} + y \frac{\partial \eta}{\partial y} - \eta\right) q,
\end{gather*}
hence:
\[
\frac{\partial \eta}{\partial x} = 2y, \quad x \frac{\partial \eta}{\partial x} + y \frac{\partial \eta}{\partial y} = 2\eta,
\]
that is, $\eta$ must possess the form $2xy + \varphi(y)$ and at the same time be homogeneous of the second degree in $x$ and $y$: $\eta = 2xy + cy^2$. If now $c$ vanishes, we introduce $\sqrt{y}$ as the new $y$ and find the group:
\[
\text{[15]} \quad \boxed{p, \; 2xp + yq, \quad x^2 p + xyq} \;.
\]
If on the other hand $c$ does not vanish, we introduce $by$ as the new $y$. Thereby $yq$ retains its form and $y^2 q$ goes over into $\frac{1}{b} y^2 q$, so we need only choose $b = c$ and obtain:
\[
\text{[16]} \quad \boxed{p, \; xp + yq, \quad x^2 p + (2xy + y^2) q} \;.
\]

To find all groups of the form:
\[
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + cyq, \; x^2 p + \eta(x, y) q \quad (r > 0)
\]
we form the equations:
\begin{align*}
(q, \; x^2 p + \eta q) &= \frac{\partial \eta}{\partial y} q = \sum_{0}^{r-1}{}^{k} a_k x^k q \\
(p, \; x^2 p + \eta q) &= 2xp + \frac{\partial \eta}{\partial x} q = 2xp + \left(2cy + \sum_{0}^{r-1}{}^{k} b_k x^k\right) q,
\end{align*}
from which it follows:
\begin{align*}
\eta &= \varphi(x) + y \sum_{0}^{r-1}{}^{k} a_k x^k \\
&= \psi(y) + 2cxy + \sum_{0}^{r-1}{}^{k} \frac{b_k}{k+1} x^{k+1}.
\end{align*}
\Folio{50}{Chapter 3}{lie-III-contents}{\PrintNumber{50}{50}}By comparing these two expressions we obtain:
\[
\eta = a_0 y + 2cxy + \sum_{0}^{r}{}^{k} g_k x^k
\]
or, since $g_0,\allowbreak{} g_1 \allowbreak{}\ldots g_{r-1}$ may be set to zero at once:
\[
\eta = a_0 y + 2cxy + g x^r.
\]
Now we obtain:
\begin{align*}
(xp + cyq, \; x^2 p + \eta q) &= x^2 p + \{2cxy + g(r - c) x^r\} q \\
&= x^2 p + \eta q + \sum_{0}^{r-1}{}^{k} h_k x^k q,
\end{align*}
hence:
\[
a_0 = 0, \quad g(r - c - 1) = 0.
\]
On the other hand, however:
\begin{align*}
(x^{r-1} q, \; x^2 p + \eta q) &= \{(1 - r) x^r + 2c x^r\} q \\
&= \sum_{0}^{r-1}{}^{k} l_k x^k q,
\end{align*}
consequently $r - 1 = 2c$, that is, as soon as $r > 1$, $r - c - 1$ cannot vanish and $g = 0$. Combining now the two cases $r > 1$ and $r = 1, g = 0$, we obtain the group:
\[
\text{[17]} \quad \boxed{\begin{gathered}
q, \; xq, \ldots x^{r-1}q, \; p, \; 2xp + (r - 1)yq, \; x^2 p + (r - 1)xyq \\
{\scriptstyle (r > 0)}
\end{gathered}} \;.
\]
In the case $r = 1, g \neq 0$, on the other hand, we obtain the group:
\[
q, \; p, \; xp, \; x^2 p + gxq
\]
or, if we introduce $e^{\frac{y}{g}}$ as the new $y$, the group:
\[
\text{[18]} \quad \boxed{yq, \; p, \; xp, \; x^2 p + xyq} \;.
\]

For the determination of all groups:
\[
q, \; xq, \ldots x^{r-1}q, \; p, \; xp + (ry + x^r) q, \; x^2 p + \eta(x, y) q \quad (r > 0)
\]
we establish the equations:
\begin{align*}
(p, \; x^2 p + \eta q) &= 2xp + \frac{\partial \eta}{\partial x} q = 2xp + 2(ry + x^r) q + \sum_{0}^{r-1}{}^{k} a_k x^k q \\
(q, \; x^2 p + \eta q) &= \phantom{2xp + {}}\frac{\partial \eta}{\partial y} q = \sum_{0}^{r-1}{}^{k} b_k x^k q.
\end{align*}
\Folio{51}{Chapter 3}{lie-III-contents}{\PrintNumber{51}{51}}From these it follows:
\begin{align*}
\eta &= \varphi(x) + y \sum_{0}^{r-1}{}^{k} b_k x^k \\
     &= \psi(y) + 2\left(rxy + \frac{x^{r+1}}{r+1}\right) + \sum_{0}^{r-1}{}^{k} \frac{a_k}{k+1} x^{k+1}
\end{align*}
or by comparing the two expressions:
\[
\eta = b_0 y + 2rxy + ax^r + \frac{2x^{r+1}}{r+1},
\]
where for brevity we imagine that the superfluous terms with $x^0,\; x^1,\allowbreak{} \allowbreak{}\ldots x^{r-1}$ have been removed. Furthermore we form the equation:
\[
(xp + \{ry + x^r\}q,\; x^2p + \eta q) = x^2p + \left(2rxy + b_0 x^r + \frac{r^2 + r + 2}{r + 1} x^{r+1}\right)q,
\]
whose right-hand side evidently must take the form $x^2p + \eta q$. Hence we obtain:
\[
b_0 = a = 0, \quad \frac{r^2 + r}{r + 1} = r = 0.
\]
But this is impossible, because we must have $r > 0$. Accordingly there exist no groups at all of the kind demanded here.

Now to the groups:
\[
q,\; xq, \ldots x^{r-1}q,\; yq,\; p,\; xp,\; x^2p + \eta(x, y)q \quad (r > 0).
\]
The equations:
\begin{alignat*}{2}
(p,\; x^2p + \eta q) &= 2xp + \frac{\partial\eta}{\partial x} q &&= 2xp + \sum_{0}^{r-1}{}^{k} a_k x^k q + \alpha yq \\
(q,\; x^2p + \eta q) &= \phantom{2xp +{}} \frac{\partial\eta}{\partial y} q &&= \phantom{2xp +{}} \sum_{0}^{r-1}{}^{k} b_k x^k q + \beta yq \\
(yq,\; x^2p + \eta q) &= \left(y\frac{\partial\eta}{\partial y} - \eta\right) q &&= \phantom{2xp +{}} \sum_{0}^{r-1}{}^{k} c_k x^k q + \gamma yq
\end{alignat*}
show that $\eta$, after removal of the superfluous terms of the form $\sum g_k x^k + hy$, takes the form $\eta = \alpha xy$. One finds further:
\[
(x^{r-1}q,\; x^2p + \alpha xyq) = (1 - r) x^r q + \alpha x^r q
\]
and this expression must vanish, because the group contains no transformation $x^r q$, hence $\alpha = r - 1$. We thus have the group:
\begin{equation}\tag*{[19]}
\boxed{\begin{gathered}
q,\; xq, \ldots x^{r-1}q,\; yq,\; p,\; xp,\; x^2p + (r - 1)xyq \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}\;.
\end{equation}

\Folio{52}{Chapter 3}{lie-III-contents}{\PrintNumber{52}{52}}
Finally, the groups of the form:
\[
q,\; yq,\; y^2q,\; p,\; xp,\; x^2p + \eta(x, y)q
\]
are still to be found. We obtain:
\begin{alignat*}{2}
(q,\; x^2p + \eta q) &= \frac{\partial\eta}{\partial y} q &&= (a + 2by + 3cy^2)q \\
(yq,\; x^2p + \eta q) &= \left(y\frac{\partial\eta}{\partial y} - \eta\right) q &&= (\alpha + \beta y + \gamma y^2)q.
\end{alignat*}
Of these equations the first shows that $\eta$ possesses the form $\varphi(x) + ay + by^2 + cy^3$, the second that $c$ vanishes and $\varphi(x)$ is a constant. Thus the group results:
\begin{equation}\tag*{[20]}
\boxed{q,\; yq,\; y^2q,\; p,\; xp,\; x^2p}\;.
\end{equation}

With this all finite imprimitive transformation groups of the plane have been reduced to certain normal forms.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{13}

Now we have also advanced the determination of all imprimitive groups of the plane so far that we can say that every imprimitive group of the plane is similar by a point transformation of the plane to one of the groups found in \S\S~9---12. But the goal we set ourselves on \mbox{\Go{lie-tg-III-en-S-29}{p.~29}} has not yet been reached for the imprimitive groups. The point for us was to have one and only one representative for each type of imprimitive group of the plane, and it is easy to see that in \S\S~9---12 quite a number of group types are represented by more than one representative.

Thus, for example, the group [14] goes over into the group [3] by the transformation $x_1 = x$, $y_1 = y$. Hence the two groups represent the same type. Likewise, under the transformation mentioned the group [4] is transformed into one of the groups [1], the group [8] into one of the groups [2], and so on.

Furthermore, it can be shown that the arbitrary elements occurring in our groups can in part be removed, so that the number of different group types is smaller than appears from the number of these arbitrary elements.

Let us first consider the groups [1], \mbox{\Go{lie-tg-III-en-S-39}{p.~39}}, and seek to establish what different group types are contained among them.

For this purpose we must above all determine all
\Folio{53}{Chapter 3}{lie-III-contents}{\PrintNumber{53}{53}}point transformations $x_1 = \alpha(x, y)$, $y_1 = \beta(x, y)$ under which the totality of all groups [1] remains invariant, under which therefore every $r$-term group of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-A}{}
\begin{equation}\tag{A}
F_1(x)q, \ldots F_r(x)q
\end{equation}
goes over into one of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-B}{}
\begin{equation}\tag{B}
\mathfrak{F}_1(x_1)q_1, \ldots \mathfrak{F}_r(x_1)q_1
\end{equation}
Now the group (A) is transformed upon introduction of the new variables $x_1, y_1$ into the following:
\hypertarget{lie-tg-III-en-Kap-3-Eq-Ap}{}
\begin{equation}\tag{A$'$}
F_k(x)\frac{\partial\alpha}{\partial y} p_1 + F_k(x)\frac{\partial\beta}{\partial y} q_1 \range{k = 1 \ldots r},
\end{equation}
where one has to imagine the coefficients of $p_1$ and $q_1$ expressed in terms of $x_1$ and $y_1$. But the group (A$'$) possesses the form (B) if and only if, first, $\alpha_y$ vanishes identically and, secondly, $\beta_y$ is a function of $x$ alone. Accordingly the most general point transformation which leaves the totality of all groups [1] invariant reads as follows:
\hypertarget{lie-tg-III-en-Kap-3-Eq-C}{}
\begin{equation}\tag{C}
x_1 = \varphi(x), \quad y_1 = y\chi(x) + \psi(x)
\end{equation}
and under this transformation the group (A) takes the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-App}{}
\begin{equation}\tag{A$''$}
F_1(x)\chi(x)q_1, \ldots F_r(x)\chi(x)q_1,
\end{equation}
where $x$ is still to be expressed in terms of $x_1$ by virtue of the equation $x_1 = \varphi(x)$. From this one sees that the function $\psi(x)$ in the transformation (C) has no influence whatsoever on the form of the transformed group (A$''$). We therefore need not take account of all the transformations (C), but only those in which $\psi(x)$ equals zero.

We now imagine two arbitrary $r$-term groups of the form [1] given, say (A) and (B). If these two groups are to belong to the same type, then it is necessary and sufficient that the one be similar to the other by a transformation of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-Cp}{}
\begin{equation}\tag{C$'$}
x_1 = \varphi(x), \quad y_1 = y\chi(x)
\end{equation}
that is, that the group (A$''$), in which one naturally still has to imagine $x$ expressed in terms of $x_1$, coincide with the group (B) by suitable choice of $\varphi(x)$ and $\chi(x)$. This occurs if and only if by virtue of (C$'$) $r$ relations of the form:
\[
\mathfrak{F}_k(x_1) q_1 = \sum_{1}^{r}{}^{j} c_{kj} F_j(x)\chi(x) q_1 \range{k = 1 \ldots r}
\]
hold identically, where the $c_{kj}$ denote constants whose determinant does not vanish. The question whether the two groups (A) and (B)
\Folio{54}{Chapter 3}{lie-III-contents}{\PrintNumber{54}{54}}belong to the same type accordingly amounts to deciding whether the $r$ equations:
\hypertarget{lie-tg-III-en-Kap-3-Eq-D}{}
\begin{equation}\tag{D}
\mathfrak{F}_k(x_1) = \chi(x) \sum_{1}^{r}{}^{j} c_{kj} F_j(x) \range{k = 1 \ldots r}
\end{equation}
can be satisfied identically by substituting for $x_1$ and $\chi$ certain functions of $x$ and choosing the constants $c_{kj}$ so that their determinant does not vanish. Naturally $x_1$ must thereby become an actual function of $x$, while $\chi$ can also reduce to a constant different from zero.

The settlement of the question whether equations (D) can be satisfied in the indicated manner offers no difficulties theoretically, but in practice quite great ones in general, particularly owing to the occurrence of the $r^2$ unknown constants $c_{kj}$. It is therefore not superfluous to develop another method which likewise enables one to decide whether the two groups (A) and (B) belong to the same type, but which leads to the goal without introducing the constants $c_{kj}$.

First we remark that the general infinitesimal transformation:
\[
\sum_{1}^{r}{}^{k} e_k F_k(x) q = F(x) q
\]
of the group (A) can be defined by an ordinary differential equation of the $r^{\mathrm{th}}$ order, for $F(x)$ is evidently the most general solution of a linear homogeneous differential equation of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-E}{}
\begin{equation}\tag{E}
\frac{d^r F}{dx^r} + \alpha_1(x)\frac{d^{r-1} F}{dx^{r-1}} + \cdots + \alpha_{r-1}(x)\frac{dF}{dx} + \alpha_r(x) F = 0.
\end{equation}
Likewise, in the general infinitesimal transformation:
\[
\sum_{1}^{r}{}^{k} \mathfrak{e}_k \mathfrak{F}_k(x_1) q_1 = \mathfrak{F}(x_1) q_1
\]
of the group (B), the function $\mathfrak{F}(x_1)$ is the most general solution of a differential equation of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-G}{}
\begin{equation}\tag{G}
\frac{d^r \mathfrak{F}}{{dx_1}^r} + \mathfrak{a}_1(x_1)\frac{d^{r-1} \mathfrak{F}}{{dx_1}^{r-1}} + \cdots + \mathfrak{a}_{r-1}(x_1)\frac{d\mathfrak{F}}{dx_1} + \mathfrak{a}_r(x_1)\mathfrak{F} = 0.
\end{equation}
Now the general infinitesimal transformation $F(x)q$ takes the form $F(x)\chi(x)q_1$ on execution of the transformation (C$'$), and everything depends on whether this is the general infinitesimal transformation of the group (B), that is, whether $F(x)\chi(x)$, expressed as a function of $x_1$, is the general solution of the differential equation
\Folio{55}{Chapter 3}{lie-III-contents}{\PrintNumber{55}{55}}(G). Accordingly the two groups (A) and (B) will belong to the same type if and only if there exists a transformation of the form:
\hypertarget{lie-tg-III-en-Kap-3-Eq-H}{}
\begin{equation}\tag{H}
x_1 = \varphi(x), \quad \mathfrak{F} = F \mathbin{.} \chi(x)
\end{equation}
by virtue of which differential equation (E) passes into (G)\EDNote{fn14}{55}{*)}{The first who concerned himself with the question under what conditions the differential equation (E) can be transferred into (G) by a transformation of the form (H) is \name{Laguerre}. After him several mathematicians, particularly \name{Halphen}, dealt with the invariant theory of the linear differential equation (E) with respect to all transformations (H). This theory has many points of contact with the general theory of finite and infinite transformation groups.}. Whether such a transformation exists is theoretically not difficult to decide once the groups (E) and (G) are given.
For if one executes the transformation (H) on the differential equation (E) and requires that the resulting equation possess the form (G), one obtains for $\varphi(x)$ and $\chi(x)$ a series of ordinary differential equations concerning which one can always establish whether they are compatible with one another or not and whether they can be satisfied without $\varphi$ reducing to a constant.

By what has been said, the question of all the different types of $r$-term groups of the form [1] is now also reduced to another problem, namely that of investigating what invariant properties the linear differential equation (E) of the $r^{\mathrm{th}}$ order possesses with respect to all transformations of the form (H). We do not wish to tackle this problem, since it would lead us too far, and remark only that in settling it the question plays a great role whether the differential equation (E) admits an infinitesimal transformation of the form $\delta x = \xi(x)\delta t$, $\delta F = F \mathbin{.} \Omega(x)\delta t$ in which $\xi$ is different from zero.

We do not, on the other hand, wish to suppress another remark. The most general $r$-term group of the form [1] contains $r$ arbitrary functions, whereas in the transformation (C$'$) we have altogether only two arbitrary functions at our disposal to simplify the form of this group. It is therefore clear from the outset that of the $r$ arbitrary functions of the group:
\begin{equation}\tag{A}
F_1(x)q, \ldots F_r(x)q
\end{equation}
we can remove two, but only two. Indeed, if we introduce $\frac{1}{F_1(x)} y$ as the new $y$, then the group (A) goes over into:
\Folio{56}{Chapter 3}{lie-III-contents}{\PrintNumber{56}{56}}\[
q,\; \frac{F_2(x)}{F_1(x)} q, \cdots \frac{F_r(x)}{F_1(x)} q,
\]
if furthermore $r > 1$, then we can introduce $\frac{F_2(x)}{F_1(x)}$, which is certainly not a mere constant, as the new $x$ and obtain a group of the form:
\[
q,\; xq,\; \Phi_1(x)q, \ldots \Phi_{r-2}(x)q \range{r \geqq 2}.
\]
We can therefore replace the groups [1] by the following:
\begin{equation}\tag*{[1$'$]}
\boxed{q} \qquad \boxed{q,\; xq,\; \Phi_1(x)q, \ldots \Phi_{r-2}(x)q, \range{r \geqq 2}}\;.
\end{equation}
Here the $r - 2$ arbitrary functions $\Phi$ are essential in a certain sense, that is, none of them can be removed by introducing new variables.

The results obtained for the groups [1] can be transferred directly to the groups [2], \mbox{\Go{lie-tg-III-en-S-40}{p.~40}}, for the totality of these groups likewise remains invariant under all transformations of the form (C$'$). We therefore need not dwell on the question of the different types represented among the groups [2]. It need only be further remarked that we can replace the groups [2] by the following:
\begin{equation}\tag*{[2$'$]}
\boxed{q,\; yq} \qquad \boxed{q,\; xq,\; \Phi_1(x)q, \ldots \Phi_{r-2}(x)q,\; yq, \range{r \geqq 2}}
\end{equation}
where the $r - 2$ arbitrary functions $\Phi$ are essential in the sense stated above.

The form of the groups [6], \mbox{\Go{lie-tg-III-en-S-45}{p.~45}}, is still capable of a simplification also. For one can always arrange that a constant $\alpha_k$ vanishes. Indeed, let all $\alpha_k \neq 0$, then we introduce $ye^{-\alpha_1 x}$ as the new $y$. In this way:
\[
e^{\alpha_1 x} q,\; xe^{\alpha_1 x} q, \ldots x^{m_1} e^{\alpha_1 x} q,\; x^{\nu} e^{\alpha_k x} q
\]
go over into:
\[
q,\; xq, \ldots x^{m_1} q,\; x^{\nu} e^{(\alpha_k - \alpha_1)x} q,
\]
while $yq$ remains unaltered and $p$ takes the form $p - \alpha_1 yq$. Accordingly we may replace the groups [6] by these:
\begin{equation}\tag*{[6$'$]}
\boxed{\begin{gathered}
q,\; xq, \ldots x^m q,\; e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; yq,\; p \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots l;\; l \geqq 0)}
\end{gathered}}
\end{equation}

\Folio{57}{Chapter 3}{lie-III-contents}{\PrintNumber{57}{57}}
Finally, it may further be remarked that in the groups [5], \mbox{\Go{lie-tg-III-en-S-44}{p.~44}}, and
likewise in the groups [6$'$] one can always make one of the nonvanishing coefficients $\alpha_k$ equal to $1$, for if, for example, $\alpha_1 \neq 0$, one need only introduce $\alpha_1 x$ as the new $x$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{14}

In the next chapter we shall investigate systematically which among the groups of §\mbox{\Go{lie-tg-III-en-Par-9}{§~9}}---13 belong to different types and shall then be in a position to establish a table containing one and only one representative for each group type. For now we shall content ourselves with assembling, taking account of the remarks made in \mbox{\Go{lie-tg-III-en-Par-13}{§~13}}, the different types of one-, two-, three- and four-term groups. Here they are:

I. \textit{One-term groups.} \quad $\boxed{q}\ .$

II. \textit{Two-term groups.}

\qquad a. transitive: \quad $\boxed{p,\allowbreak{} q} \qquad \boxed{p,\allowbreak{} xp + yq}$

\qquad b. intransitive: \quad $\boxed{q,\allowbreak{} xq} \qquad \boxed{q,\allowbreak{} yq}\ .$

III. \textit{Three-term groups.}

\qquad a. transitive:
\begin{gather*}
\boxed{\begin{gathered}
e^x q, e^{\alpha x} q, p \\
{\scriptstyle (\alpha \neq 1, 0)}
\end{gathered}} \quad
\boxed{e^x q, xe^x q, p} \quad
\boxed{q, e^x q, p} \quad
\boxed{q, xq, p} \\[4pt]
\boxed{q, p, xp + cyq} \qquad \boxed{q, p, xp + (x + y)q} \\[4pt]
\boxed{p, 2xp + yq, x^2 p + xyq} \qquad \boxed{p, xp + yq, x^2 p + (2xy + y^2)q}
\end{gather*}

\qquad b. intransitive:
\[
\boxed{q, xq, F(x)q} \qquad \boxed{q, xq, yq} \qquad \boxed{q, yq, y^2 q}\ .
\]

IV. \textit{Four-term groups.}

\qquad a. transitive:
\begin{gather*}
\boxed{\begin{gathered}
e^x q, e^{\alpha x} q, e^{\beta x} q, p \\
{\scriptstyle (\alpha, \beta \neq 0, 1;\; \alpha \neq \beta)}
\end{gathered}} \quad
\boxed{\begin{gathered}
e^x q, xe^x q, e^{\alpha x} q, p \\
{\scriptstyle (\alpha \neq 0, 1)}
\end{gathered}} \quad
\boxed{e^x q, xe^x q, x^2 e^x q, p} \\[4pt]
\boxed{\begin{gathered}
q, e^x q, e^{\alpha x} q, p \\
{\scriptstyle (\alpha \neq 0, 1)}
\end{gathered}} \quad
\boxed{q, e^x q, xe^x q, p} \quad
\boxed{q, xq, e^x q, p} \quad
\boxed{q, xq, x^2 q, p}
\end{gather*}
\Folio{58}{Chapter 4}{lie-III-contents}{\PrintNumber{58}{58}}
\begin{gather*}
\boxed{q, e^x q, yq, p} \qquad \boxed{q, xq, yq, p} \qquad \boxed{q, yq, y^2 q, p} \\[4pt]
\boxed{q, xq, p, xp + cyq} \qquad \boxed{q, xq, p, xp + (2y + x^2)q} \\[4pt]
\boxed{q, yq, p, xp} \qquad \boxed{yq, p, xp, x^2 p + xyq}
\end{gather*}

\qquad b. intransitive:
\[
\boxed{q, xq, F_1(x)q, F_2(x)q} \qquad \boxed{q, xq, F(x)q, yq}\ .
\]

The arbitrary constants and arbitrary functions that have remained in this table cannot be removed. One can easily convince oneself of this in each individual case. Accordingly in our table each type of one-, two-, three- and four-term group of the plane is represented essentially by a single representative.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{4}{Classification of the Finite Continuous Groups of Point Transformations of the Plane.}{Chapter 4. Classification of the Finite Continuous Groups of Point Transformations of the Plane.}

In the preceding chapter we first separated the primitive groups of the plane from the imprimitive ones. We demonstrated that there are only three different types of primitive groups and established a representative for each of these types. On the other hand, we have not yet succeeded in deciding how many types of imprimitive groups there are. We know only that we have at least one representative for every type of imprimitive group. This is because in the preceding chapter we did not use a real classification of the imprimitive groups, but only a division of these groups into categories chosen so that an imprimitive group may very well belong to two of our categories at the same time.

Indeed, we started from the fact that every imprimitive group of the plane in any case leaves a family of $\infty^1$ curves invariant. We then selected any one among the families of $\infty^1$ curves invariant under the group and counted the group in the first, second, third or fourth category according as it transformed the curves of the family in question with zero, one, two or three terms. But if now an imprimitive group leaves two different families of $\infty^1$
\Folio{59}{Chapter 4}{lie-III-contents}{\PrintNumber{59}{59}}curves each invariant, then it may very well happen that, for example, it transforms the curves of one family with one term and those of the other with two terms, and therefore belongs to both the second and the third categories.

We must therefore look for a principle of division enabling us to divide the imprimitive groups of the plane into classes in such a way that each imprimitive group belongs to one and only one of these classes. Such a principle of division presents itself in the number of invariant families of $\infty^1$ curves each belonging to the group. Let us therefore first investigate how many families of $\infty^1$ curves each can remain invariant under an imprimitive group of the plane.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{15}

Let:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
be an $r$-term imprimitive group and let $x_0, y_0$ be a point in general position. We form the linear homogeneous group defined on \mbox{\Go{lie-tg-III-en-S-33}{p.~33}}:
\[
\mathfrak{Y}_k f = (\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \range{k = 1 \ldots r - m},
\]
which indicates in what manner the $\infty^1$ line elements $x' : y'$ through the point $x_0, y_0$ are transformed if one includes only such transformations of the group $X_1 f \ldots X_r f$ as leave this point fixed.

Since we have presupposed the group $X_1 f \ldots X_r f$ to be imprimitive, the linear homogeneous group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ leaves at least one line element $x' : y'$ through the point $x_0, y_0$ at rest (cf. \mbox{\Go{lie-tg-III-en-S-32}{p.~32}}~f.). But according to the developments on pp.~27~f. several cases are still conceivable. Namely the group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ can leave fixed either just a single line element, or two separate ones, or finally each of the $\infty^1$ line elements through the point $x_0, y_0$. If there is only one invariant line element, the case can in particular still occur that this line element is counted twice, and thus consists of two coincident line elements.

Transferring these different possibilities conceivable for the group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ to the group $X_1 f \ldots X_r f$, we obtain the following:

If the group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ leaves fixed only one line element through the point $x_0, y_0$, then the group $X_1 f \ldots X_r f$ leaves only one ordinary differential equation of the first order:
\[
\alpha(x, y)dy - \beta(x, y)dx = 0
\]
\Folio{60}{Chapter 4}{lie-III-contents}{\PrintNumber{60}{60}}invariant and accordingly also only a single family of $\infty^1$ curves $\varphi(x,\allowbreak{} y) = \mathrm{const.}$. If in particular that invariant line element counts twice, then the invariant differential equation and the invariant family of curves must also count twice. The group $X_1 f \ldots X_r f$ then leaves at rest two coincident or, if one wishes, two infinitely neighbouring families of $\infty^1$ curves each.

If the group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ keeps fixed two and only two separate line elements through the point $x_0, y_0$, then the group $X_1 f \ldots X_r f$ leaves precisely two different ordinary differential equations of the first order invariant, and hence also precisely two different families of $\infty^1$ curves each.

Finally, if the group $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{r-m} f$ leaves fixed each individual line element which passes through the point $x_0, y_0$, then two cases are to be distinguished according as the group $X_1 f \ldots X_r f$ is transitive or not. In the first case each of the $\infty^1$ invariant line elements takes under the prolonged group $X_1' f \ldots X_r' f$ (see \mbox{\Go{lie-tg-III-en-S-31}{p.~31}}) precisely $\infty^2$ positions, the totality of which evidently determines a differential equation of the first order $\alpha(x,\allowbreak{} y)dy - \beta(x,\allowbreak{} y)dx = 0$ invariant under the group $X_1 f \ldots X_r f$. There are therefore altogether $\infty^1$ invariant differential equations of the first order under the group $X_1 f \ldots X_r f$:
\[
\Phi\left(x, y, \frac{dy}{dx}\right) = \mathrm{const.},
\]
and consequently precisely $\infty^1$ different invariant families of $\infty^1$ curves each. In the second case, however, each of the $\infty^1$ invariant line elements takes under the group $X_1' f \ldots X_r' f$ only $\infty^1$ different positions. The $\infty^3$ line elements of the plane are therefore arranged into $\infty^2$ invariant families, which are represented by two equations of the form:
\[
\chi\left(x, y, \frac{y'}{x'}\right) = \mathrm{const.}, \quad \psi\left(x, y, \frac{y'}{x'}\right) = \mathrm{const.}
\]
the functions $\chi$ and $\psi$ here certainly are not both free of $\frac{y'}{x'}$, since otherwise the group $X_1 f \ldots X_r f$ would have to leave every point of the plane fixed. In this case there are $\infty^\infty$ different differential equations of the first order invariant under the group $X_1 f \ldots X_r f$ and hence $\infty^\infty$ different invariant families of $\infty^1$ curves each. The invariant differential equations in question, as one easily sees, are represented by an equation of the form:
\[
\Omega\biggl(\chi\left(x, y, \frac{dy}{dx}\right), \quad \psi\left(x, y, \frac{dy}{dx}\right)\biggr) = 0
\]
\Folio{61}{Chapter 4}{lie-III-contents}{\PrintNumber{61}{61}}where the function $\Omega$ is completely arbitrary and is to be chosen only so that it does not become free of $\frac{dy}{dx}$.

Herewith all possible cases are exhausted. Accordingly there are four different classes of imprimitive groups of the plane, and of these four the first still falls into two subclasses. They are the following:
\begin{itemize}
\item[I)] A single invariant family of $\infty^1$ curves.
\begin{itemize}
\item[a.] This family of curves counts once.
\item[b.] This family of curves counts twice.
\end{itemize}
\item[II)] Two different invariant families of $\infty^1$ curves each.
\item[III)] $\infty^1$ different invariant families of $\infty^1$ curves each.
\item[IV)] $\infty^\infty$ different invariant families of $\infty^1$ curves each.
\end{itemize}

We do not yet wish to proceed immediately to applying the classification obtained of the imprimitive groups of the plane to the groups found in the preceding chapter. We prefer to settle again, this time in a purely analytic way, the question of the families of $\infty^1$ curves each which can remain invariant under a group of the plane. We do this because the settlement of this question given in the foregoing rested on conceptual considerations which may perhaps be too tersely expressed for some readers, but also because on the new path we can actually write down the differential equations of the first order which these families of curves satisfy, and this is desirable in itself.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{16}

We imagine an $r$-term group:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots r}
\]
of the plane given and ask for all families of $\infty^1$ curves each invariant under this group, or, what amounts to the same thing (see \mbox{\Go{lie-tg-III-en-S-30}{p.~30}}), for all equations of the form $\alpha(x,\allowbreak{} y)y' - \beta(x,\allowbreak{} y)x' = 0$ which under the prolonged group:
\[
X_k' f = \xi_k p + \eta_k q + \xi_k' p' + \eta_k' q' \range{k = 1 \ldots r}
\]
remain invariant.

Every one of the equations sought evidently admits, besides the infinitesimal transformations $X_k' f$, also this one:
\[
Uf = x' p' + y' q'.
\]
Now, as one easily verifies, the expressions $(X_k' U)$ all vanish identically, while $Uf$ certainly cannot be deduced from $X_1' f \ldots$
\Folio{62}{Chapter 4}{lie-III-contents}{\PrintNumber{62}{62}}$X_r' f$ linearly, for then it would have to have arisen from an infinitesimal point transformation $\xi(x,\allowbreak{} y)p + \eta(x,\allowbreak{} y)q$ by prolongation, which evidently is not the case. Accordingly the $r + 1$ infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-4-Eq-1}{}
\begin{equation}\tag{1}
X_1' f \ldots X_r' f, \; Uf
\end{equation}
are independent of each other and generate an $(r + 1)$-term group in the variables $x, y, x', y'$. But our problem of determining all equations of the form $\alpha(x,\allowbreak{} y)y' - \beta(x,\allowbreak{} y)x' = 0$ which remain invariant under the group $X_1' f \ldots X_r' f$ can now also be stated thus: in the variables $x, y, x', y'$ all equations not free of $x'$ and $y'$ are to be determined which admit the group (1). In this new form our problem can be settled without difficulty on the basis of the developments of Chap.~14 in Vol.~I.

We begin with consideration of the case that the $(r + 1)$-term group (1) is transitive in the variables $x, y, x', y'$. According to the rules of the cited chapter we have here to investigate whether all the four-row determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-4-Eq-2}{}
\begin{equation}\tag{2}
\begin{vmatrix}
\xi_1 & \eta_1 & \xi_1' & \eta_1' \\
\cdot & \cdot & \cdot & \cdot \\
\cdot & \cdot & \cdot & \cdot \\
\xi_r & \eta_r & \xi_r' & \eta_r' \\
0 & 0 & x' & y'
\end{vmatrix}
\end{equation}
can vanish by virtue of an equation among $x, y, x', y'$ not free of $x'$ and $y'$. Now the four-row determinants in question are all entire homogeneous functions of second degree of $x'$ and $y'$. Therefore the question is merely to establish whether these entire homogeneous functions possess a common factor not free of $x'$ and $y'$. If such a common factor is not present, then the group $X_1 f \ldots X_r f$ leaves no family of $\infty^1$ curves invariant, and it is primitive. If, on the other hand, such a common factor exists, different cases are to be distinguished. First, it may happen that this common factor is merely linear in $x'$ and $y'$. Then the group $X_1 f \ldots X_r f$ leaves invariant only one family of $\infty^1$ curves, counted once. Secondly, however, the common factor may be of second degree in $x'$ and $y'$. If it is then divisible by the square of a linear homogeneous function of $x'$ and $y'$, the group $X_1 f \ldots X_r f$ leaves invariant only one family of $\infty^1$ curves, but counted twice. If on the other hand it is
\Folio{63}{Chapter 4}{lie-III-contents}{\PrintNumber{63}{63}}not divisible by such a square, the group $X_1 f \ldots X_r f$ leaves two different families of $\infty^1$ curves each invariant.

To illustrate these developments by an example, we wish to apply them to the group [15], \mbox{\Go{lie-tg-III-en-S-49}{p.~49}}:
\hypertarget{lie-tg-III-en-Kap-4-Eq-3}{}
\begin{equation}\tag{3}
p,\; 2xp + yq,\; x^2 p + xyq
\end{equation}
For this group the matrix (2) goes over into the determinant:
\[
\begin{vmatrix}
1 & 0 & 0 & 0 \\
2x & y & 2x' & y' \\
x^2 & xy & 2xx' & xy' + x'y \\
0 & 0 & x' & y'
\end{vmatrix} = - y^2 x'^2
\]
hence $x' = 0$ is the only invariant equation of the required constitution and $x = \mathrm{const.}$ is the only family of $\infty^1$ curves invariant under the group (3), but this family is evidently counted twice.

We come to the case that the group (1) is intransitive in the variables $x, y, x', y'$, so that the $r + 1$ equations:
\hypertarget{lie-tg-III-en-Kap-4-Eq-4}{}
\begin{equation}\tag{4}
X_1' f = 0, \ldots X_r' f = 0,\; Uf = 0
\end{equation}
possess at least one common solution.

First, let at least the group $X_1 f \ldots X_r f$ in the variables $x, y$ be transitive. Then the equations $X_1' f = 0,\allowbreak{} \ldots,\allowbreak{} X_r' f = 0$ can be resolved with respect to $p$ and $q$. Equations (4) are hence resolvable with respect to three of the differential quotients $p, q, p', q'$ and possess only one common solution, which necessarily has the form $\chi\left(x,\allowbreak{} y,\allowbreak{} \frac{y'}{x'}\right)$ and cannot be free of $\frac{y'}{x'}$. Accordingly the $\infty^1$ differential equations of the first order:
\[
\chi\left(x, y, \frac{dy}{dx}\right) = \mathrm{const.}
\]
all remain invariant under the group $X_1 f \ldots X_r f$, but at the same time they are the only ones that remain invariant.

Secondly, let the group $X_1 f \ldots X_r f$ in the variables $x, y$ indeed be intransitive, but let the number $r$ be greater than 1. Then there are relations of the form:
\[
X_k f = \varrho_k(x, y) \mathbin{.} X_1 f \range{k = 2, 3 \ldots r},
\]
hence we obtain:
\begin{gather*}
X_k' f = \varrho_k X_1' f + \left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right)(\xi_1 p' + \eta_1 q') \\
\range{k = 2, 3 \ldots r}.
\end{gather*}
Now since none of the expressions:
\Folio{64}{Chapter 4}{lie-III-contents}{\PrintNumber{64}{64}}\[
x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y} \range{k = 2 \ldots r}
\]
can vanish identically\,---\,for otherwise the infinitesimal transformations $X_1 f \ldots X_r f$ would not be independent of each other at all\,---\,the $r + 1$ equations (4) can be replaced by the three independent equations:
\[
X_1' f = 0,\; \xi_1 p' + \eta_1 q' = 0,\; x' p' + y' q' = 0
\]
these in turn, because the expression $\xi_1 y' - \eta_1 x'$ is not identically zero, are equivalent to the equations:
\[
X_1 f = 0,\; p' = 0,\; q' = 0
\]
In other words, under the assumptions made, equations (4) have in common only one solution, but a solution $\varphi(x, y)$ free of $x'$ and $y'$, which is none other than the invariant of the intransitive group $X_1 f \ldots X_r f$ in $x, y$. It follows that every equation not free of $x'$ and $y'$ which admits the group $X_1' f \ldots X_r' f$, $Uf$ must be obtained by setting all three-row determinants of the matrix (2) equal to zero. If one considers further that under the assumptions made there are relations of the form:
\begin{gather*}
\xi_k = \varrho_k \mathbin{.} \xi_1,\quad \xi_k' = \varrho_k \xi_1' + \xi_1\left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right) \\
\eta_k = \varrho_k \mathbin{.} \eta_1,\quad \eta_k' = \varrho_k \eta_1' + \eta_1\left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right) \\
\range{k = 2 \ldots r}
\end{gather*}
one recognizes that setting the three-row determinants of the matrix (2) equal to zero gives the following equations:
\[
(\xi_1 y' - \eta_1 x')\left(x' \frac{\partial \varrho_k}{\partial x} + y' \frac{\partial \varrho_k}{\partial y}\right) = 0 \range{k = 2, 3 \ldots r};
\]
here nonvanishing factors depending only on $x$ and $y$ have already been omitted. A differential equation of the first order invariant under the group $X_1 f \ldots X_r f$ is accordingly:
\[
\xi_1 dy - \eta_1 dx = 0;
\]
the $\infty^1$ integral curves of this differential equation are evidently represented by the equation $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ and all remain invariant. Whether there is now yet a second invariant differential equation depends on the behaviour of the matrix:
\hypertarget{lie-tg-III-en-Kap-4-Eq-5}{}
\begin{equation}\tag{5}
\begin{vmatrix}
\frac{\partial \varrho_2}{\partial x} & \cdot & \cdot & \frac{\partial \varrho_r}{\partial x} \\[6pt]
\frac{\partial \varrho_2}{\partial y} & \cdot & \cdot & \frac{\partial \varrho_r}{\partial y}
\end{vmatrix}
\end{equation}
\Folio{65}{Chapter 4}{lie-III-contents}{\PrintNumber{65}{65}}If not all the two-row determinants of this matrix vanish identically, then $\xi_1 dy - \eta_1 dx = 0$ is the only differential equation invariant under the group $X_1 f \ldots X_r f$, and indeed this differential equation counts once. If, on the other hand, the two-row determinants in question all vanish, two cases can occur. Namely, either there is besides $\xi_1 dy - \eta_1 dx = 0$ a second invariant differential equation of the first order, distinct from it, namely this one:
\[
\frac{\partial \varrho_2}{\partial x}\, dx + \frac{\partial \varrho_2}{\partial y}\, dy = 0,
\]
or the invariant differential equation $\xi_1 dy - \eta_1 dx = 0$ is to be counted twice.

Finally, the case $r = 1$ remains to be settled. Here equations (4) evidently have two independent solutions in common, as one of which we may choose the invariant $\varphi(x, y)$ of the one-term group $X_1 f$ itself, while the other cannot be free of $x'$ and $y'$ and therefore possesses the form $\chi\left(x,\allowbreak{} y,\allowbreak{} \frac{y'}{x'}\right)$. All differential equations of the first order invariant under the one-term group $X_1 f$ are therefore represented by an equation of the form:
\[
\chi\left(x, y, \frac{dy}{dx}\right) = \Omega(\varphi(x, y))
\]
where $\Omega$ denotes an arbitrary function.

With this all results we obtained by conceptual considerations in the preceding paragraph have been derived analytically and at the same time have been completed in a substantial way.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{17}

We now proceed to determine for each of the imprimitive groups found in the preceding chapter the families of $\infty^1$ curves each that remain invariant under it. We could use here the general method just developed, since it furnishes all invariant differential equations of the first order under a given group and accordingly, by integration, also all invariant families of $\infty^1$ curves each. But since all the groups we have to consider are given in simple normal forms, we prefer to take another somewhat shorter path.

If the family of curves $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ admits an infinitesimal transformation $Xf$, this can happen in two essentially different ways. Either each individual curve of the family remains invariant, so that the expression $X\varphi$ vanishes identically, or the
\Folio{66}{Chapter 4}{lie-III-contents}{\PrintNumber{66}{66}}curves of the family are permuted among themselves, so that $X\varphi = \Omega(\varphi)$, where the function $\omega$ is not identically zero. In the second case, by introducing:
\[
\int \frac{d\varphi}{\Omega(\varphi)}
\]
as the new $\varphi$, one can arrange that $X\varphi$ acquires the value 1.

From this it follows that every family of curves $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ which remains invariant under the infinitesimal transformation $q$ satisfies either the equation $\varphi'(y) = 0$ or the equation $\varphi'(y) = 1$. Hence besides the family $x = \mathrm{const.}$ every family of the form $y + \omega(x) = \mathrm{const.}$ also admits the infinitesimal transformation $q$, $\omega(x)$ being understood to be an arbitrary function of $x$. But with this all families of $\infty^1$ curves each invariant under $q$ have been found.

If a family of curves distinct from the family $x = \mathrm{const.}$ is to admit besides $q$ also a transformation of the form $F(x)q$, then it must have the form $y + \omega(x) = \mathrm{const.}$ and furthermore the expression:
\[
F(x) \cdot \frac{\partial}{\partial y} (y + \omega(x)) = F(x)
\]
must be a function of $y + \omega(x)$ alone. Since this is impossible, $x = \mathrm{const.}$ is the only family of $\infty^1$ curves which admits simultaneously the two infinitesimal transformations $q, F(x)q$, and more generally the only one which admits two independent infinitesimal transformations of the form $F_1(x)q, F_2(x)q$.

The infinitesimal transformations $q$ and $yq$ both leave the family of curves $x = \mathrm{const.}$ invariant. Every other family invariant under them both must possess the form $y + \omega(x) = \mathrm{const.}$, and besides:
\[
y \cdot \frac{\partial}{\partial y} (y + \omega(x)) = y
\]
must be a function of $y + \omega(x)$ alone. Accordingly $\omega(x)$ is a constant and $x = \mathrm{const.}$, $y = \mathrm{const.}$ are the only families of $\infty^1$ curves each invariant simultaneously under $q$ and $yq$. Likewise, besides $x = \mathrm{const.}$, only the family $\frac{y}{F(x)} = \mathrm{const.}$ remains invariant under the two transformations $F(x)q, yq$.

If the family $y + \omega(x) = \mathrm{const.}$ is to admit the infinitesimal transformation $p$, then $\omega'(x)$ must be a function of $y + \omega(x)$ alone and therefore a constant. The equation:
\[
ax + by = \mathrm{const.}
\]
with the arbitrary parameter $a : b$ accordingly represents all families of $\infty^1$ curves each invariant under $p$ and $q$.

\Folio{67}{Chapter 4}{lie-III-contents}{\PrintNumber{67}{67}}
Finally, a point still remains to be settled. All imprimitive groups of the preceding chapter leave the family of curves $x = \mathrm{const.}$ invariant. If now for a given group $X_1 f \ldots X_r f$ there exists no other invariant family of curves except the family $x = \mathrm{const.}$, the question still remains open whether the family $x = \mathrm{const.}$ counts once or twice. How does one decide this?

Let therefore $x = \mathrm{const.}$ be the only family of $\infty^1$ curves which remains invariant under the given $r$-term group $X_1 f \ldots X_r f$. Then all transformations of this group that leave a point $x_0, y_0$ in general position invariant transform the $\infty^1$ line elements through this point in such a way that only the line element $x' = 0$ and no other remains invariant. If now in particular the family of curves $x = \mathrm{const.}$ is to remain invariant counted twice, then it is necessary and sufficient that the line element $x' = 0$ remain invariant counted twice, but this occurs (cf. \mbox{\Go{lie-tg-III-en-Kap-2}{Chap.~2}}, \mbox{\Go{lie-tg-III-en-S-28}{p.~28}}) if and only if the linear homogeneous group defined on \mbox{\Go{lie-tg-III-en-S-33}{p.~33}}:
\[
(\lambda_k x' + \mu_k y')p' + (\nu_k x' + \varrho_k y')q' \range{k = 1 \ldots r - m},
\]
which is associated to the group $X_1 f \ldots X_r f$, has one of the two forms:
\[
x' q' + \alpha(x' p' + y' q'); \qquad x' q',\; x' p' + y' q',
\]
where $\alpha$ denotes an arbitrary finite constant. Accordingly the group $X_1 f \ldots X_r f$ will leave the family $x = \mathrm{const.}$ invariant counted twice if and only if all its infinitesimal transformations whose series expansions in powers of $x - x_0$ and $y - y_0$ start with terms of the first order can be linearly deduced either from one of the form:
\[
(x - x_0)q + \alpha\{(x - x_0)p + (y - y_0)q\} + \cdots
\]
or from two of the form:
\[
(x - x_0)q + \cdots,\quad (x - x_0)p + (y - y_0)q + \cdots
\]
here, the form of the terms of second and higher orders occurring in these infinitesimal transformations is wholly disregarded.

After these preliminary remarks we wish to go through individually the imprimitive groups found in the preceding chapter and determine the families of $\infty^1$ curves invariant under them. In doing so we also make use of the simplifications introduced in \mbox{\Go{lie-tg-III-en-Par-13}{§~13}}.

As regards first the groups [1$'$], \mbox{\Go{lie-tg-III-en-S-56}{p.~56}}, the one-term group:
\[
q
\]
leaves invariant $\infty^\infty$ different families of curves, namely besides the family:
\Folio{68}{Chapter 4}{lie-III-contents}{\PrintNumber{68}{68}}$x = \mathrm{const.}$ every one of the form $y + \omega(x) = \mathrm{const.}$. On the other hand the groups:
\[
q,\; xq,\; F_1(x)q, \ldots F_r(x)q \range{r \geqq 0}
\]
leave invariant only the one family $x = \mathrm{const.}$, but this one, as one easily sees, is counted twice.

Among the groups [2$'$], \mbox{\Go{lie-tg-III-en-S-56}{p.~56}}, the two-term group:
\[
q,\; yq
\]
leaves two families invariant, namely $x = \mathrm{const.}$ and $y = \mathrm{const.}$. The remaining groups, however:
\[
q,\; xq,\; F_1(x)q, \ldots F_r(x)q,\; yq \range{r \geqq 0}
\]
leave invariant only the family $x = \mathrm{const.}$, and indeed counted once.

For the group [3], \mbox{\Go{lie-tg-III-en-S-42}{p.~42}}:
\[
q,\; yq,\; y^2 q
\]
only the two invariant families of curves:
\[
x = \mathrm{const.} \quad \text{and} \quad y = \mathrm{const.}
\]
occur.

The one-term group $p$ on \mbox{\Go{lie-tg-III-en-S-43}{p.~43}} is similar to the group $q$ and therefore need not be taken into account separately.

We come to the groups [5], \mbox{\Go{lie-tg-III-en-S-44}{p.~44}}, which have the form:
\begin{gather*}
e^{\alpha_k x} q,\; x e^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; p \\
\range{k = 1, 2 \ldots l}.
\end{gather*}
If such a group has more than two parameters, then it leaves only the family $x = \mathrm{const.}$ invariant, but this one counted twice. If on the other hand it has only two parameters, then the matter is different. For the group has then the form $e^{\alpha x} q, p$, where $\alpha$ either vanishes or can be set equal to 1 (cf. \mbox{\Go{lie-tg-III-en-S-57}{p.~57}}). In the first case we have the group:
\[
p,\; q
\]
with the $\infty^1$ invariant families of curves $ax + by = \mathrm{const.}$. In the second case we have the group $e^x q, p$. By introducing $y e^{-x}$ as the new $y$, we initially bring it to the form $q, p - yq$. Finally we introduce $e^{-x}$ as the new $x$ and obtain the group:
\[
q,\; xp + yq.
\]
For this new group the invariant family of curves $x = \mathrm{const.}$ appears first. Every other invariant family must have the form $y + \omega(x) = \mathrm{const.}$, and indeed:
\[
x \frac{\partial}{\partial x} (y + \omega) + y \frac{\partial}{\partial y} (y + \omega) = y + x\omega'(x)
\]
must be a function of $y + \omega(x)$ alone. Accordingly $\omega(x)$ has the form:
\Folio{69}{Chapter 4}{lie-III-contents}{\PrintNumber{69}{69}}$\omega(x) = ax + c$, and thus here also every one of the $\infty^1$ families of curves $ax + by = \mathrm{const.}$ remains invariant.

If the group [6$'$], \mbox{\Go{lie-tg-III-en-S-56}{p.~56}}:
\begin{gather*}
q,\; xq, \ldots x^m q,\; e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; yq,\; p \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots l;\; l \geqq 0)}
\end{gather*}
has more than three parameters, then there exists only the one invariant family $x = \mathrm{const.}$, which moreover counts only once. If on the other hand it has only three parameters, then it possesses the form:
\[
q,\; yq,\; p
\]
and leaves both families $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant.

The group [7], \mbox{\Go{lie-tg-III-en-S-45}{p.~45}}:
\[
q,\; yq,\; y^2 q,\; p
\]
leaves only the two families $x = \mathrm{const.}$ and $y = \mathrm{const.}$ invariant.

The groups $p, xp$ and $p, xp + q$ ([8] and [9] on \mbox{\Go{lie-tg-III-en-S-46}{p.~46}}) can be left out of account, for the first is similar to the group $q, yq$ and the second to the group $q, xp + yq$.

If $r > 0$, then except $x = \mathrm{const.}$ there exists no family of curves that remains invariant under the group [10], \mbox{\Go{lie-tg-III-en-S-47}{p.~47}}:
\[
q,\; xq, \ldots x^r q,\; p,\; xp + cyq
\]
and indeed the family $x = \mathrm{const.}$ is to be counted once if $c \neq 1$, and twice in the case $c = 1$. If $r = 0$, then we have the group:
\[
q,\; p,\; xp + cyq,
\]
for which, owing to the presence of $p$ and $q$, invariant families can occur only of the form $ax + by = \mathrm{const.}$. Which of these families really remain invariant follows from the condition that:
\[
x \frac{\partial}{\partial x} (ax + by) + cy \frac{\partial}{\partial y} (ax + by) = ax + cby
\]
must become a function of $ax + by$ alone. One immediately recognizes that in the case $c = 1$ each of the $\infty^1$ families $ax + by = \mathrm{const.}$ remains invariant, whereas in the case $c \neq 1$ only the two invariant families $x = \mathrm{const}$ and $y = \mathrm{const.}$ exist.

For the group [11], \mbox{\Go{lie-tg-III-en-S-47}{p.~47}}:
\[
q,\; xq, \ldots x^{r-1} q,\; p,\; xp + (ry + x^r)q \range{r > 0}
\]
only the family $x = \mathrm{const.}$ remains invariant and indeed counted twice if $r = 1$, otherwise counted only once.

\Folio{70}{Chapter 4}{lie-III-contents}{\PrintNumber{70}{70}}
The group [12], \mbox{\Go{lie-tg-III-en-S-48}{p.~48}}:
\[
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp
\]
leaves, if $r > 0$, only the family $x = \mathrm{const.}$ invariant. But if $r = 0$, then we have the group:
\[
q,\; yq,\; p,\; xp,
\]
for which in addition the family $y = \mathrm{const.}$ remains invariant.

The group [13], \mbox{\Go{lie-tg-III-en-S-48}{p.~48}}:
\[
q,\; yq,\; y^2 q,\; p,\; xp
\]
gives only the two families $x = \mathrm{const.}$ and $y = \mathrm{const.}$.

The group [14] $p, xp, x^2 p$ is similar to the group $q, yq, y^2 q$ and is therefore omitted.

Concerning the group [15], \mbox{\Go{lie-tg-III-en-S-49}{p.~49}}:
\[
p,\; 2xp + yq,\; x^2 p + xyq
\]
we saw already on \mbox{\Go{lie-tg-III-en-S-63}{p.~63}} that it leaves only the family $x = \mathrm{const.}$ invariant, but this one counted twice.

For the group [16], \mbox{\Go{lie-tg-III-en-S-49}{p.~49}}:
\[
p,\; xp + yq,\; x^2 p + (2xy + y^2)q
\]
only families of curves of the form $ax + by = \mathrm{const.}$ can remain invariant, for the subgroup $p, xp + yq$ leaves all these families of curves, but only them, invariant (cf. \mbox{\Go{lie-tg-III-en-S-68}{p.~68}}). Furthermore, the expression:
\[
x^2 \frac{\partial}{\partial x} (ax + by) + (2xy + y^2) \frac{\partial}{\partial y} (ax + by) = ax^2 + 2bxy + by^2
\]
must become a function of $ax + by$ alone, which occurs only if either $b = 0$ or $a = b$. The only two families of curves invariant under our group are accordingly $x = \mathrm{const.}$ and $x + y = \mathrm{const.}$. By further introducing $x + y$ as the new $y$ we obtain from our group the following:
\[
p + q,\; xp + yq,\; x^2 p + y^2 q,
\]
with the two invariant families of curves $x = \mathrm{const.}$ and $y = \mathrm{const.}$.

The group [17], \mbox{\Go{lie-tg-III-en-S-50}{p.~50}}:
\[
q,\; xq, \ldots x^r q,\; p,\; 2xp + ryq,\; x^2 p + rxyq
\]
gives, if $r > 0$, only the family $x = \mathrm{const.}$, counted twice in the case $r = 2$, otherwise counted once. If on the other hand $r = 0$, then the group is similar to the group $q, yq, y^2 q, p$ and therefore is omitted.

To the group [18], \mbox{\Go{lie-tg-III-en-S-50}{p.~50}}:
\[
yq,\; p,\; xp,\; x^2 p + xyq
\]
\Folio{71}{Chapter 4}{lie-III-contents}{\PrintNumber{71}{71}}there belongs only the one invariant family $x = \mathrm{const.}$, for owing to the presence of $p$ and $xp$ only the family $y = \mathrm{const.}$ could still be in question, but it does not admit the infinitesimal transformation $x^2 p + xyq$. The only invariant family $x = \mathrm{const.}$ is counted once.

The group [19], \mbox{\Go{lie-tg-III-en-S-51}{p.~51}}:
\[
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp,\; x^2 p + rxyq
\]
gives, if $r > 0$, only the one invariant family $x = \mathrm{const.}$, which counts once. If $r = 0$, then we have the group $q, yq, p, xp, x^2 p$, which is similar to the group $q, yq, y^2 q, p, xp$ and is thus not to be taken into account.

To the group [20], \mbox{\Go{lie-tg-III-en-S-52}{p.~52}}:
\[
q,\; yq,\; y^2 q,\; p,\; xp,\; x^2 p
\]
finally belong the two invariant families $x = \mathrm{const.}$ and $y = \mathrm{const.}$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{18}

We can now at last proceed to establish the table for the individual groups of the plane. For the imprimitive groups we of course apply the classification established in \mbox{\Go{lie-tg-III-en-Par-15}{§~15}}. Thus we obtain the

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{6} \emphasis{\textit{Every finite continuous group of point transformations of the plane $x, y$ is similar by a point transformation to one and in general only to one of the groups listed below:}}

\begin{center}\textbf{A) Primitive Groups:}\end{center}
\[
\boxed{p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq,\; x^2 p + xyq,\; xyp + y^2 q}
\]
\[
\boxed{p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq}
\]
\[
\boxed{p,\; q,\; xq,\; xp - yq,\; yp}
\]

\begin{center}\textbf{B) Imprimitive Groups:}\end{center}
\begin{center}\emphasis{I) Groups with a single invariant family of $\infty^1$ curves.}\end{center}
\begin{center}\emphasis{a) The invariant family counts only once.}\end{center}
\[
\boxed{q,\; xq,\; p,\; 2xp + yq,\; x^2 p + xyq}
\]
\Folio{72}{Chapter 4}{lie-III-contents}{\PrintNumber{72}{72}}\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; p,\; 2xp + ryq,\; x^2 p + rxyq \\[-2pt]
{\scriptstyle (r > 2)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp,\; x^2 p + rxyq \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}
\]
\[
\boxed{yq,\; p,\; xp,\; x^2 p + xyq}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; yq,\; p,\; xp \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; p,\; xp + cyq \\[-2pt]
{\scriptstyle (r > 0;\; c \neq 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^{r-1} q,\; p,\; xp + (ry + x^r)q \\[-2pt]
{\scriptstyle (r > 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^m q,\; e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; yq,\; p \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots l;\; l \geqq 0;\; l + m + m_1 + \cdots + m_l > 0;\; \alpha_1 = 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq,\; F_1(x)q, \ldots F_r(x)q,\; yq \\[-2pt]
{\scriptstyle (r \geqq 0)}
\end{gathered}}
\]

\begin{center}\emphasis{b) The invariant family counts twice.}\end{center}
\[
\boxed{q,\; xq,\; x^2 q,\; p,\; xp + yq,\; x^2 p + 2xyq}
\]
\[
\boxed{p,\; 2xp + yq,\; x^2 p + xyq}
\]
\[
\boxed{\begin{gathered}
q,\; xq, \ldots x^r q,\; p,\; xp + yq \\[-2pt]
{\scriptstyle (r > 0)}
\end{gathered}}
\]
\[
\boxed{q,\; p,\; xp + (x + y)q}
\]
\Folio{73}{Chapter 4}{lie-III-contents}{\PrintNumber{73}{73}}\[
\boxed{\begin{gathered}
e^{\alpha_k x} q,\; xe^{\alpha_k x} q, \ldots x^{m_k} e^{\alpha_k x} q,\; p \\[-2pt]
{\scriptstyle (\alpha_1(\alpha_1 - 1) = 0,\; k = 1, 2 \ldots l;\; l > 0;\; l + m_1 + \cdots + m_l > 1)}
\end{gathered}}
\]
\[
\boxed{\begin{gathered}
q,\; xq,\; F_1(x)q, \ldots F_r(x)q \\[-2pt]
{\scriptstyle (r \geqq 0)}
\end{gathered}}\;.
\]

\begin{center}\emphasis{II) Groups with two invariant families of $\infty^1$ curves each.}\end{center}
\begin{gather*}
\boxed{q,\; yq,\; y^2 q,\; p,\; xp,\; x^2 p} \qquad \boxed{p + q,\; xp + yq,\; x^2 p + y^2 q} \\[6pt]
\boxed{q,\; yq,\; y^2 q,\; p,\; xp} \qquad \boxed{q,\; yq,\; y^2 q,\; p} \qquad \boxed{q,\; yq,\; y^2 q} \\[6pt]
\boxed{q,\; yq,\; p,\; xp} \quad \boxed{q,\; p,\; xp + cyq \range{c \neq 0, 1}} \quad \boxed{q,\; yq,\; p} \quad \boxed{q,\; yq}
\end{gather*}

\begin{center}\emphasis{III) Groups with $\infty^1$ invariant families of $\infty^1$ curves each.}\end{center}
\[
\boxed{p,\; q,\; xp + yq} \qquad \boxed{q,\; xp + yq} \qquad \boxed{p,\; q}
\]

\begin{center}\emphasis{IV) Groups with $\infty^\infty$ invariant families of $\infty^1$ curves each.}\end{center}
\[
\boxed{q}\;.
\]

In this table the groups leaving only one family of curves invariant are ordered so that all groups which transform the invariant family of curves with three terms stand first, followed by those which transform this family with two terms, and so on. The arrangement of the groups leaving two families of curves invariant is similar.

None of the arbitrary parameters occurring in our table can be removed, for one easily verifies that in every individual case the composition of the group in question already contains these parameters and that they cannot be removed from the composition. Nor can any of the arbitrary functions occurring be eliminated. Accordingly in our table every type of group of the plane is represented essentially by a single representative.

\par\Needspace{5\baselineskip}
\Folio{74}{Chapter 4}{lie-III-contents}{\PrintNumber{74}{74}}
\LiePar{lie-tg-III-en}{19}

Every finite continuous group of point transformations of the plane $x, y$ can also be conceived of as a group of contact transformations of this plane, and indeed it is a reducible group of contact transformations. Conversely, every reducible group of contact transformations of the plane $x, y$ can always be transferred by a contact transformation into a group of point transformations of this plane (cf. Vol.~II, p.~390). Through our establishment of all finite continuous groups of point transformations of the plane $x, y$ the determination of all finite continuous reducible groups of contact transformations of this plane has accordingly been accomplished simultaneously. If finally we recall that the irreducible groups of contact transformations of the plane were already established in Volume II (see there Theor.~69, p.~433), we remark that all finite continuous groups of contact transformations of the plane are now known to us. There still remains something to be done, however.

Our table of the groups of point transformations of the plane certainly contains a representative for every type of reducible contact transformation group of this plane, but it is conceivable that one and the same type of contact transformation group is represented in our table by two or more representatives. In other words, it may well happen that certain among the groups enumerated in our table are similar to one another by contact transformations, even though they are certainly not similar to one another by point transformations.

When can two groups of point transformations of a plane, which are not similar to each other by point transformation, nevertheless be similar by a contact transformation? Evidently only when each of them leaves at least one family of $\infty^2$ curves of the plane invariant. For under every genuine contact transformation of the plane the family of the $\infty^2$ points of this plane passes into a family of $\infty^2$ curves, and conversely every family of $\infty^2$ curves of the plane can always be transferred by a contact transformation into the family of the $\infty^2$ points (see Vol.~II, p.~33~f.).

Accordingly we must first seek among the groups collected on pp.~71~ff. all those under which a family of $\infty^2$ curves remains invariant. These groups are the only ones among which
\Folio{75}{Chapter 4}{lie-III-contents}{\PrintNumber{75}{75}}there can possibly be ones which are similar to each other by contact transformations.

We remark first that a group of point transformations which contains three independent infinitesimal transformations of the form:
\[
F_1(x)q, \quad F_2(x)q, \quad F_3(x)q
\]
never leaves a family of $\infty^2$ curves invariant, for under the three-term subgroup generated by these three infinitesimal transformations any arbitrary curve $y = f(x)$ takes the $\infty^3$ different positions:
\[
y + a_1 F_1(x) + a_2 F_2(x) + a_3 F_3(x) = f(x).
\]
Something corresponding holds for all groups which contain three infinitesimal transformations of the form $q, yq, y^2 q$, for under the three-term group $q, yq, y^2 q$ every curve $y = f(x)$ is transferred into the $\infty^3$ different positions:
\[
\frac{b_1 y + b_2}{y + b_3} = f(x)
\]
Finally, we draw attention to the fact that all groups which are subgroups of the general projective group:
\[
p,\; q,\; xp,\; yp,\; xq,\; yq,\; x^2 p + xyq,\; xyp + y^2 q
\]
leave invariant the family of the $\infty^2$ straight lines.

On the basis of the remarks just made one can decide for almost all the groups on pp.~71---73 whether they leave a family of $\infty^2$ curves invariant or not. This remains doubtful only for the six groups:
\hypertarget{lie-tg-III-en-Kap-4-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{array}{@{}l@{\qquad}l@{}}
q,\; xq,\; p,\; xp + (2y + x^2) q & (\mathrm{B},\; \mathrm{I},\; \mathrm{a},\; 7 \text{ for } r = 2) \\[3pt]
q,\; e^x q,\; yq,\; p & (\mathrm{B},\; \mathrm{I},\; \mathrm{a},\; 8 \text{ for } l = 1;\; m = m_1 = 0) \\[3pt]
\begin{array}{@{}l@{}}
q,\; e^x q,\; p;\; e^x q,\; x e^x q,\; p \\[3pt]
\quad e^x q,\; e^{\alpha x} q,\; p \range{\alpha \neq 0, 1}
\end{array}
& (\mathrm{B},\; \mathrm{I},\; \mathrm{b},\; 5 \text{ for } l = 1, 2) \\[12pt]
\quad p + q,\; xp + yq,\; x^2 p + y^2 q, &
\end{array}
\right.
\end{equation}
because they are not given in projective form.

Among these groups the first leaves no family of $\infty^2$ curves invariant. For every family of $\infty^2$ curves invariant under the three-term subgroup $q, xq, p$ has the form:
\[
y = a + bx + Cx^2,
\]
where $a$ and $b$ are the two parameters of the family, while the value of the parameter $C$ determines the individual invariant family. But of these $\infty^1$ families, as one easily verifies (cf. Vol.~I, p.~467), not a single one remains invariant under the infinitesimal transformation:
\Folio{76}{Chapter 4}{lie-III-contents}{\PrintNumber{76}{76}}\[
xp + (2y + x^2) q
\]

Each of the five remaining groups (6), on the other hand, leaves at least one family of $\infty^2$ curves invariant, for all these groups can be transferred into projective groups.

Indeed, if one introduces $e^x$ as the new $x$, then the group $q, e^x q, yq, p$ is transformed into the projective group $q, xq, yq, xp$. Under the same transformation the group $q, e^x q, p$ simultaneously goes over into the projective group $q, xq, xp$. Furthermore the group $e^x q, x e^x q, p$ under the transformation $x_1 = -x,\allowbreak{} y_1 = y \mathbin{.} e^{-x}$ takes the projective form $q_1,\allowbreak{} x_1 q_1,\allowbreak{} p_1 + y_1 q_1$, and likewise the group $e^x q,\allowbreak{} e^{\alpha x} q,\allowbreak{} p$ $(\alpha \neq 0, 1)$ under the transformation:
\[
x_1 = e^{(\alpha - 1) x}, \quad y_1 = e^{-x} \mathbin{.} y
\]
takes the projective form:
\[
q_1,\; x_1 q_1,\; (\alpha - 1) x_1 p_1 - y_1 q_1 \quad (\alpha \neq 0, 1).
\]
Finally, the group $p + q,\allowbreak{} xp + yq,\allowbreak{} x^2 p + y^2 q$ is by the transformation:
\[
x_1 = \frac{x + y}{2}, \quad y_1 = \frac{xy}{2}
\]
similar to the projective group:
\[
p_1 + x_1 q_1, \quad x_1 p_1 + 2 y_1 q_1, \quad (x_1^2 - y_1) p_1 + x_1 y_1 q_1
\]

First we enunciate the following noteworthy proposition, which follows from the preceding developments:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{4}{1} \textit{Every finite continuous group of point transformations of the plane $x, y$ that leaves a family of $\infty^2$ curves of this plane invariant can, by suitable choice of the variables $x, y$, be transferred into a projective group.}

Then we assemble all the groups of the plane which leave a family of $\infty^2$ curves invariant. Ordered by the number of terms they are the following:
\hypertarget{lie-tg-III-en-Kap-4-Eq-mathfrakA}{}
\begin{align}
&p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq,\; x^2 p + xyq,\; xyp + y^2 q \tag{$\mathfrak{A}$} \\
&\left\{\begin{aligned}
&p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq \\
&q,\; xq,\; yq,\; p,\; xp,\; x^2 p + xyq
\end{aligned}\right. \tag{$\mathfrak{B}$} \\
&\left\{\begin{aligned}
&p,\; q,\; xq,\; xp - yq,\; yp \\
&q,\; xq,\; p,\; 2xp + yq,\; x^2 p + xyq \\
&q,\; xq,\; yq,\; p,\; xp
\end{aligned}\right. \tag{$\mathfrak{C}$}
\end{align}
\Folio{77}{Chapter 4}{lie-III-contents}{\PrintNumber{77}{77}}
\hypertarget{lie-tg-III-en-Kap-4-Eq-mathfrakD}{}
\begin{align}
&\left\{\begin{aligned}
&yq,\; p,\; xp,\; x^2 p + xyq \\
&q,\; xq,\; p,\; xp + cyq \\
&q,\; xq,\; yq,\; p \\
&q,\; e^x q,\; yq,\; p \equiv q,\; xq,\; yq,\; xp \\
&q,\; yq,\; p,\; xp
\end{aligned}\right. \tag{$\mathfrak{D}$} \\
&\left\{\begin{aligned}
&p,\; 2xp + yq,\; x^2 p + xyq \\
&p + q,\; xp + yq,\; x^2 p + y^2 q \equiv \\
&\qquad \equiv p + xq,\; xp + 2yq,\; (x^2 - y) p + xyq \\
&q,\; p,\; xp + (x + y) q \\
&q,\; p,\; xp + cyq \range{c \neq 0, 1} \\
&q,\; p,\; yq \\
&q,\; p,\; xp + yq \\
&q,\; xq,\; p \\
&q,\; e^x q,\; p \equiv q,\; xq,\; xp \\
&e^x q,\; x e^x q,\; p \equiv q,\; xq,\; p + yq \\
&e^x q,\; e^{\alpha x} q,\; p \equiv q,\; xq,\; (\alpha - 1) xp - yq \range{\alpha \neq 0, 1} \\
&q,\; xq,\; yq
\end{aligned}\right. \tag{$\mathfrak{E}$} \\
&\left\{\begin{aligned}
&q,\; p;\; q,\; xq \\
&q,\; xp + yq;\; q,\; yq
\end{aligned}\right. \tag{$\mathfrak{F}$} \\
&q. \tag{$\mathfrak{G}$}
\end{align}

In the case of the non-projective groups, projective groups similar to them have been added here in each instance.

We can now at last settle the problem from which we started. For according to what was said on \mbox{\Go{lie-tg-III-en-S-74}{p.~74}} it is clear that any two of the groups enumerated in \mbox{\Go{lie-tg-III-en-Thm-6}{Theorem~6}} can only be similar to each other by a contact transformation if they belong to the groups ($\mathfrak{A}$) through ($\mathfrak{G}$). It therefore remains only to investigate whether two among these groups can be similar to each other by a contact transformation.

We do not wish to carry out this investigation in detail, since using Theorem~52 on Vol.~II, p.~311 it presents no difficulty. We communicate only its result.

The two groups $\mathfrak{B}, 1$ and $\mathfrak{B}, 2$ are similar to each other by a contact transformation, namely by a dualistic transformation. Likewise the group $\mathfrak{C}, 1$ is similar to the group $\mathfrak{C}, 2$ by a dualistic transformation, furthermore the group $\mathfrak{D}, 4$ to the group $\mathfrak{D}, 5$, the groups $\mathfrak{E}, 4$ to the groups $\mathfrak{E}, 10$,
\Folio{78}{Chapter 5}{lie-III-contents}{\PrintNumber{78}{78}}as are $\mathfrak{E}, 5$ to $\mathfrak{E}, 8$ and $\mathfrak{E}, 6$ to $\mathfrak{E}, 11$, besides the groups $\mathfrak{E}, 3$ to $\mathfrak{E}, 9$, and finally $\mathfrak{F}, 1$ to $\mathfrak{F}, 2$ and $\mathfrak{F}, 3$ to $\mathfrak{F}, 4$. Added to this is that the group $\mathfrak{E}, 1$ is similar to the group $\mathfrak{E}, 2$ by a non-dualistic contact transformation (see Vol.~II, p.~312).

Our table on pp.~71~ff. accordingly furnishes for every type of reducible contact transformation group of the plane $x, y$ one and in general only one representative, if one omits the groups $\mathfrak{B},\allowbreak{} 2;\; \mathfrak{C},\allowbreak{} 2;\; \mathfrak{D},\allowbreak{} 4;\; \mathfrak{E},\allowbreak{} 2,\allowbreak{} 3,\allowbreak{} 8,\allowbreak{} 10,\allowbreak{} 11;\; \mathfrak{F},\allowbreak{} 2,\allowbreak{} 4$.

With this the determination of all finite continuous contact transformation groups of a plane is completed also.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{5}{Determination and Classification of All Projective Groups of the Plane.}{Chapter 5. Determination and Classification of All Projective Groups of the Plane.}

The projective groups of the plane $x, y$ are the subgroups of the general projective group:
\hypertarget{lie-tg-III-en-Kap-5-Eq-1}{}
\begin{equation}\tag{1}
p,\; q,\; xp,\; yp,\; xq,\; yq,\; x^2 p + xyq,\; xyp + y^2 q
\end{equation}
of this plane. Just as in general all finite continuous groups of the plane, so too we divide the projective groups into types, but we count two projective groups as belonging to the same type only if they are similar to one another by a projective transformation, that is, if they are conjugate to each other within the general projective group. Since now every type of projective group is completely determined by a single group belonging to it and is represented by this group, we can state the problem designated in the heading more sharply as follows:

\plainstatement{For every type of projective groups of the plane one and only one representative is to be given.}

In solving this problem it is necessary, and at the same time advantageous in many respects, to take into account also the dualistic transformations of the plane. For the general projective group of the plane passes into itself under every dualistic transformation of the plane, and is, as one is accustomed to express it, dualistic with itself. From this it follows first that every $r$-term projective group of the plane, upon execution of a dualistic transformation, is always transformed again into an $r$-term projective group. If one considers further that the most general dualistic
\Folio{79}{Chapter 5}{lie-III-contents}{\PrintNumber{79}{79}}transformation of the plane is obtained by executing first the most general projective transformation and then any dualistic transformation, one recognizes that the types of projective groups of the plane fall into two different kinds. Every type of the first kind remains invariant under all dualistic transformations of the plane, while the groups belonging to it are permuted among themselves. On the other hand, the types of the second kind are arranged into pairs in such a way that the two types forming a pair are interchanged under every dualistic transformation. If a projective group belongs to a type of the first kind, then evidently a dualistic transformation can always be given under which the group passes into itself, and the group is therefore dualistic with itself. The groups that belong to types of the second kind are of course not dualistic with themselves, but their determination is simplified to a substantial degree. For in each pair of associated types of the second kind one need seek a representative for only one of the two types. One then obtains a representative of the other type by an arbitrary dualistic transformation.

For what follows it is useful to know a dualistic transformation and to know how the infinitesimal projective transformations change under it. We wish therefore to establish the corresponding formulae for the dualistic transformation which is defined by the equation:
\[
xx_1 + yy_1 + 1 = 0
\]
and which thus transforms every point into its polar with respect to the conic section $x^2 + y^2 + 1 = 0$ and every straight line into its pole with respect to this conic section.

The dualistic transformation in question is a contact transformation of the plane. If we imagine it written as a homogeneous contact transformation, then according to Vol.~II, Theor.~15, p.~150 its equations are obtained from:
\begin{gather*}
\Omega = xx_1 + yy_1 + 1 = 0 \\
p - \lambda \frac{\partial \Omega}{\partial x} = 0, \quad q - \lambda \frac{\partial \Omega}{\partial y} = 0 \\
p_1 + \lambda \frac{\partial \Omega}{\partial x_1} = 0, \quad q_1 + \lambda \frac{\partial \Omega}{\partial y_1} = 0
\end{gather*}
by removal of $\lambda$ and resolution with respect to $x_1, y_1, p_1, q_1$. The transformation therefore reads:
\Folio{80}{Chapter 5}{lie-III-contents}{\PrintNumber{80}{80}}
\hypertarget{lie-tg-III-en-Kap-5-Eq-2}{}
\begin{equation}\tag{2}
\left\{\begin{aligned}
x_1 &= - \frac{p}{xp + yq}, &\quad y_1 &= - \frac{q}{xp + yq} \\
p_1 &= x(xp + yq), &\quad q_1 &= y(xp + yq).
\end{aligned}\right.
\end{equation}
Now to find the new form which the infinitesimal projective transformations (1) take under our contact transformation, we must bear in mind that expressions (1) can also be conceived as the characteristic functions of certain homogeneous infinitesimal contact transformations (loc. cit., p.~265). Accordingly we need only introduce into expressions (1), by virtue of (2), the new variables $x_1, y_1, p_1, q_1$ in place of $x, y, p, q$ (loc. cit., p.~267, Prop.~2). In this way we obtain the table:
\hypertarget{lie-tg-III-en-Kap-5-Eq-3}{}
\begin{equation}\tag{3}
\left\{\begin{gathered}
p = x_1^2 p_1 + x_1 y_1 q_1, \quad q = x_1 y_1 p_1 + y_1^2 q_1 \\
xp = - x_1 p_1, \quad yp = - x_1 q_1, \quad xq = - y_1 p_1, \quad yq = - y_1 q_1 \\
x^2 p + xyq = p_1, \quad xyp + y^2 q = q_1
\end{gathered}\right.
\end{equation}
with whose aid one can at once write down for each projective group of the plane the dualistic group into which it passes under our dualistic transformation.

It is worth further remarking that the general projective group (1) is related isomorphically to itself by our dualistic transformation, and indeed exactly in the way already encountered in Vol.~I on p.~555.

The importance of the problem to whose settlement the present chapter is devoted makes it appear desirable to keep the treatment of this problem as independent as possible of the preceding discussion. Therefore we shall here make no use of the determination of all finite continuous groups of point transformations of the plane carried out in Chaps.~3 and 4.

\begin{kleindruck}
That it is possible to make use of it is shown by the following consideration. The projective groups of the plane can also be defined as the continuous groups of the plane under which the family of all the $\infty^2$ straight lines or, what amounts to the same thing, the ordinary differential equation of the second order $y'' = 0$ remains invariant. If therefore one knows all types of finite continuous groups of the plane, one will first select among these all those whose representatives leave at least one ordinary differential equation of the second order invariant, for only such groups can possibly be transferred into projective groups. If $G$ is the representative of one of the selected types, determine all the differential equations of the second order invariant under $G$ and for each of these differential equations determine a point transformation of the plane under which it passes into the equation $y'' = 0$,
\Folio{81}{Chapter 5}{lie-III-contents}{\PrintNumber{81}{81}}provided naturally that there exists such a transformation. Thereby one obtains a series of point transformations by virtue of which $G$ passes into projective groups, and, in establishing these projective groups, one obtains representatives for all types of projective groups which are similar to $G$ by point transformation. By carrying out the indicated calculation for all those selected types of groups of the plane one arrives at all types of projective groups of the plane.

By applying the method described Lie has actually established all types of projective groups with more than two parameters (in his Archiv Vol.~X, pp.~90---101, Kristiania 1885). For projective groups of two and one terms the method is not readily applicable. The method used in \mbox{\Go{lie-tg-III-en-Par-20}{§~20}}~ff. is essentially found loc. cit., p.~102~ff.
\end{kleindruck}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{20}

It is expedient to establish first the different types of one-term projective groups or, what amounts to the same thing, the different types of infinitesimal projective transformations.

According to Vol.~I, p.~585, Prop.~2, every infinitesimal projective transformation of the plane leaves at least one point and a straight line passing through it invariant. Imagine now that the invariant straight line is sent to infinity by a projective transformation. Then the infinitesimal projective transformation in question becomes linear and therefore acquires the form:
\[
(\alpha x + \beta y + \gamma)p + (\alpha' x + \beta' y + \gamma')q.
\]
If furthermore we imagine the invariant point on the infinitely far straight line transferred by a linear transformation into the infinitely far point of the $y$-axis, we obtain an infinitesimal projective transformation which leaves the family of straight lines $x = \mathrm{const.}$ invariant and which therefore possesses the form:
\hypertarget{lie-tg-III-en-Kap-5-Eq-4}{}
\begin{equation}
(\alpha x + \gamma)p + (\alpha' x + \beta' y + \gamma')q \tag{4}
\end{equation}
We therefore need only investigate the infinitesimal projective transformations of the form (4) and establish what different types of such transformations there are in the general projective group (1).

First let $\alpha$ and $\gamma$ both equal zero. If then also $\alpha'$ and $\beta'$ vanish, we simply have the infinitesimal transformation $q$. Otherwise by a linear transformation of the form:
\[
x = x_1 + a, \quad y = y_1 + b x_1 + c
\]
we introduce new variables and thus obtain the transformation:
\Folio{82}{Chapter 5}{lie-III-contents}{\PrintNumber{82}{82}}\[
\{(\alpha' + b\beta')x_1 + \beta' y_1 + (a\alpha' + c\beta' + \gamma')\}q_1,
\]
which by suitable choice of $a$, $b$ and $c$ can always be brought to one of the two forms $x_1 q_1,\; y_1 q_1$. But now $x_1 q_1$ goes over by the projective transformation:
\[
x_2 = \frac{1}{x_1}, \quad y_2 = \frac{y_1}{x_1}
\]
into $q_2$, hence in the present case only the two infinitesimal transformations:
\[
\boxed{q} \qquad \boxed{yq}
\]
come into consideration. They really do represent two different types, for $q$ is an infinitesimal translation and leaves all points of the infinitely far straight line, as well as all straight lines through the infinitely far point of the $y$-axis, at rest. On the other hand $yq$ is an infinitesimal perspective transformation under which all points of the straight line $y = 0$ and all straight lines through the infinitely far point of the $y$-axis remain at rest. Now since the infinitely far point of the $y$-axis does not lie on the straight line $y = 0$, it is evident that the two infinitesimal transformations $q$ and $yq$ are not conjugate to each other within the general projective group.

Secondly, let in the infinitesimal transformation (4) $\alpha = 0$ but not $\gamma$, so that we may choose $\gamma = 1$. We now introduce new variables by the linear transformation:
\[
x_1 = \lambda x, \quad y_1 = y + \mu x + \nu
\]
then our transformation:
\[
p + (\alpha' x + \beta' y + \gamma')q
\]
takes the form:
\[
\lambda p_1 + \left\{\frac{\alpha' - \mu\beta'}{\lambda} x_1 + \beta' y_1 + \gamma' + \mu - \nu\beta'\right\}q_1.
\]
If $\beta'$ does not vanish, then we choose:
\[
\alpha' - \mu\beta' = 0, \quad \gamma' + \mu - \nu\beta' = 0, \quad \lambda = \beta'
\]
and find the transformation $p_1 + y_1 q_1$. If on the other hand $\beta' = 0$, then by suitable choice of $\lambda$ and $\mu$ we can always attain one of the two forms $p_1 + x_1 q_1,\; p_1$. Of the transformations found, the last $p_1$ is conjugate to $q$ and therefore need not be taken into account. But the two transformations:
\[
\boxed{p + yq} \qquad \boxed{p + xq}
\]
represent two new types distinct from the ones obtained above. For the transformation $p + yq$ leaves invariant, among points, only the two infinitely
\Folio{83}{Chapter 5}{lie-III-contents}{\PrintNumber{83}{83}}far points on the coordinate axes and among straight lines, besides the infinitely far line, only the straight line $y = 0$. On the other hand, $p + xq$ leaves no other straight line fixed than the infinitely far one and no other point than the infinitely far point of the $y$-axis.

Finally, thirdly, let $\alpha$ in the infinitesimal transformation (4) be different from zero or, as we may assume without restricting generality, let $\alpha = 1$. By introducing a new $x$ we can then first make $\gamma$ equal to zero. Into the transformation $xp + (\alpha' x + \beta' y + \gamma')q$ we next introduce the new variables:
\[
x_1 = x, \quad y_1 = \mu x + \nu y + \varrho
\]
and obtain:
\[
x_1 p_1 + \{(\mu + \nu\alpha' - \mu\beta')x_1 + \beta' y_1 + \nu\gamma' - \varrho\beta'\}q_1.
\]
If $\beta'$ is equal neither to zero nor to $1$, then we choose:
\[
\mu(1 - \beta') + \nu\alpha' = 0, \quad \nu\gamma' - \varrho\beta' = 0,
\]
which furnishes the transformation $x_1 p_1 + \beta' y_1 q_1$. If $\beta' = 1$, then we make $\nu\gamma' - \varrho = 0$ and in addition, if $\alpha'$ does not vanish, also $\nu\alpha' = 1$, and thus find the two transformations $x_1 p_1 + (x_1 + y_1)q_1,\; x_1 p_1 + y_1 q_1$. If $\beta' = 0$, then we make $\mu + \nu\alpha' = 0$ and, as soon as $\gamma'$ does not vanish, also $\nu\gamma' = 1$, whereby we are led to the two transformations $x_1 p_1 + q_1,\; x_1 p_1$.

Of the five transformations so found the last two are respectively conjugate to $p + yq$ and $yq$ and therefore furnish no new types. The same is the case with the second and third of these five transformations, for in executing the projective transformation:
\[
x_2 = \frac{1}{x_1}, \quad y_2 = -\frac{y_1}{x_1}
\]
one obtains:
\[
x_1 p_1 + (x_1 + y_1)q_1 = -(x_2 p_2 + q_2), \quad x_1 p_1 + y_1 q_1 = -x_2 p_2.
\]
Accordingly the transformations of the form:
\hypertarget{lie-tg-III-en-Kap-5-Eq-5}{}
\begin{equation}
\boxed{xp + cyq \range{c \neq 0, 1}} \tag{5}
\end{equation}
are the only ones which can possibly represent new types different from those obtained hitherto.

Every transformation of the form (5) leaves three points fixed, namely the origin of coordinates and the two infinitely far points of the coordinate axes. At the same time it naturally leaves at rest the sides of the triangle determined by these points. From this it follows first that the transformations (5) represent quite new types different from those
\Folio{84}{Chapter 5}{lie-III-contents}{\PrintNumber{84}{84}}found up to now. But it remains to investigate whether the parameter $c$ cannot perhaps be removed.

If two infinitesimal transformations of the form (5) are to be conjugate within the general projective group, this can evidently happen only by virtue of a projective transformation which leaves the triangle just described invariant. But the projective transformations of this constitution are easily given. For they form a group which consists of several separate families of transformations (cf. Vol.~I, p.~310~ff.). One of these families is formed by all transformations which leave each individual side of the triangle fixed, and it evidently has the form:
\hypertarget{lie-tg-III-en-Kap-5-Eq-6}{}
\begin{equation}
x_1 = \lambda x, \quad y_1 = \mu y, \tag{6}
\end{equation}
where $\lambda$ and $\mu$ are arbitrary parameters. The transformations of the remaining families permute the sides of the triangle among themselves. They are obtained, as one easily verifies, by executing first the general transformation of the family (6) and then the two transformations:
\hypertarget{lie-tg-III-en-Kap-5-Eq-7}{}
\begin{equation}
x_1 = y, \quad y_1 = x; \quad x_1 = \frac{1}{x}, \quad y_1 = \frac{y}{x} \tag{7}
\end{equation}
once or several times in suitable order. Now under the transformations (6) each individual one of the transformations (5) remains invariant, whereas under the transformations (7) the infinitesimal transformation $xp + cyq$ passes respectively into $xp + \frac{1}{c} yq$ and $xp + (1 - c)yq$. Accordingly two infinitesimal transformations of the form (5) having respectively the parameters $c$ and $c_1$ will be conjugate within the general projective group only if $c_1$ possesses one of the six values:
\[
c, \quad \frac{1}{c}, \quad 1 - c, \quad \frac{1}{1 - c}, \quad \frac{c - 1}{c}, \quad \frac{c}{c - 1}
\]
or, as is known from the theory of the cross-ratio of four points, if the equation holds:
\[
\frac{(c_1^2 - c_1 + 1)^3}{c_1^2 (c_1 - 1)^2} = \frac{(c^2 - c + 1)^3}{c^2 (c - 1)^2}.
\]

With this it has been proved that two infinitesimal transformations of the form (5) are conjugate to each other only exceptionally, that thus the parameter $c$ cannot be eliminated and is essential. Consequently the transformations (5) represent infinitely many different types.

\Folio{85}{Chapter 5}{lie-III-contents}{\PrintNumber{85}{85}}
Altogether, then, within the general projective group of the plane there are the following different types of infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-5-Eq-8}{}
\begin{equation}
\left\{\begin{gathered}
\boxed{xp + cyq \range{c \neq 0, 1}} \\[4pt]
\boxed{p + yq} \qquad \boxed{p + xq} \qquad \boxed{yq} \qquad \boxed{q}\,.
\end{gathered}\right. \tag{8}
\end{equation}
The points and straight lines that remain at rest under these infinitesimal transformations form in succession the following figures:
\begin{center}
\begin{tikzpicture}[line width=0.5pt]
  \begin{scope}[shift={(0,0)}]
    \coordinate (A) at (0,0.46);
    \coordinate (B) at (-0.42,-0.28);
    \coordinate (C) at (0.42,-0.28);
    \draw (-0.54,-0.28) -- (0.54,-0.28);
    \draw (-0.48,-0.385) -- (0.06,0.565);
    \draw (0.48,-0.385) -- (-0.06,0.565);
    \foreach \P in {A,B,C} {
      \filldraw[fill=white] (\P) circle (2.3pt);
    }
  \end{scope}
  \begin{scope}[shift={(2.4,0)}]
    \draw (-0.56,-0.28) -- (0.56,-0.28);
    \draw (0,-0.44) -- (0,0.58);
    \filldraw[fill=white] (0,-0.28) circle (2.3pt);
    \filldraw[fill=white] (0,0.44) circle (2.3pt);
  \end{scope}
  \begin{scope}[shift={(4.6,0)}]
    \draw (0,-0.44) -- (0,0.58);
    \filldraw[fill=white] (0,0.08) circle (2.3pt);
  \end{scope}
  \begin{scope}[shift={(7.0,0)}]
    \coordinate (V) at (0,0.44);
    \foreach \k in {-3,3} {
      \draw ({-\k*0.025},{0.44+0.10}) -- ({\k*0.17},-0.24);
    }
    \foreach \k in {-2,-1,0,1,2} {
      \draw ({-\k*0.025},{0.44+0.10}) -- ({\k*0.23},-0.48);
    }
    \foreach \k in {-3,-2,-1,0,1,2,3} {
      \filldraw[fill=white] ({\k*0.17},-0.24) circle (0.085cm);
    }
    \filldraw[fill=white] (V) circle (0.09cm);
  \end{scope}
  \begin{scope}[shift={(9.7,0)}]
    \foreach \ang in {0,22.5,45,67.5,-22.5,-45,-67.5} {
      \draw (\ang:0.58) ++(0,0.08) -- ++({\ang+180}:1.16);
    }
    \foreach \k in {-3,-2,-1,0,1,2,3} {
      \filldraw[fill=white] (0,{0.08+\k*0.17}) circle (0.085cm);
    }
  \end{scope}
\end{tikzpicture}
\end{center}
Here the infinitely far straight line is always transferred to a finite position. It is to be noted further that whenever three distinct points on a straight line or three distinct straight lines through a point remain invariant, all the points of the straight line in question and all the straight lines through the point in question always retain their position.

As one sees, to every type of infinitesimal projective transformations of the plane there belongs a quite definite figure formed by the invariant points and straight lines. Therefore, if any infinitesimal projective transformation $Xf$ is given and one knows all the points and straight lines invariant under $Xf$, then one can say immediately to what type $Xf$ belongs. Only if $Xf$ leaves a nondegenerate triangle invariant can the type not be given with such definiteness, for one knows then only that $Xf$ is conjugate to an infinitesimal projective transformation of the form:
\[
xp + cyq \range{c \neq 0, 1}
\]
it must therefore still be investigated separately what value the parameter $c$ possesses for the given transformation $Xf$.

If one imagines the figures corresponding by duality to the figures drawn above, one obtains in every individual case figures with exactly the same distribution of points and straight lines. It follows at once that the four types whose representatives:
\[
p + yq,\; p + xq,\; yq,\; q
\]
are, pass into themselves under every dualistic transformation. Accordingly every infinitesimal projective transformation belonging to one of these types is dualistic with itself (cf. \mbox{\Go{lie-tg-III-en-S-79}{p.~79}}). On the other hand
\Folio{86}{Chapter 5}{lie-III-contents}{\PrintNumber{86}{86}}the infinitesimal transformation $xp + cyq$ under the dualistic transformation (2) goes over into $-(x_1 p_1 + c y_1 q_1)$, and is thus likewise dualistic with itself. We therefore have the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{5}{1} \textit{Every infinitesimal projective transformation of the plane is dualistic with itself, that is, there always exist dualistic transformations under which the infinitesimal transformation in question passes into itself.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{21}

We wish to use the results obtained to determine all curves of the plane which admit one or more infinitesimal projective transformations\EDNote{fn15}{86}{*)}{The question of all curves of this constitution is settled for the first time in a paper by \name{Klein} and \name{Lie} in the Mathematischen Annalen, Vol.~4, p.~50~ff., cf. also the Comptes Rendus of 1870, Vol.~70, p.~1222~ff.}. Knowledge of these curves will later be of great use to us.

If a curve of the plane admits an infinitesimal projective transformation, then it must be possible to transfer it by a projective transformation into a curve that remains invariant under one of the infinitesimal transformations (8). Accordingly it suffices to give all the curves of this latter constitution.

Under the infinitesimal transformations (8) the corresponding integral curves\deutsch{Bahncurven} first of all remain invariant. They are represented in succession by the following equations:
\[
y = a \mathbin{.} x^c; \quad y = a \mathbin{.} e^x; \quad y - \frac{1}{2} x^2 = a; \quad x = a; \quad x = a,
\]
in which $a$ denotes an arbitrary constant. Admittedly it must be added that to the integral curves in the first case there also belongs the straight line $x = 0$ and in the first four cases also the infinitely far straight line. Every curve that remains invariant under one of the infinitesimal transformations (8) and that is not an integral curve must, according to Vol.~I, Theor.~15, p.~117, remain invariant in such a way that each of its points retains its position. But this case occurs only for the infinitesimal transformations $yq$ and $q$, of which the first leaves fixed all the points of the straight line $y = 0$ and the second all the points of the infinitely far straight line.

Now one can always transfer the curve $y - \frac{1}{2} x^2 = a$ by a projective transformation into the curve $y = \frac{1}{2} x^2$, which belongs to the curves of the form $y = a x^c$. Furthermore in the equations:
\[
y = a x^c; \quad y = a e^x
\]
\Folio{87}{Chapter 5}{lie-III-contents}{\PrintNumber{87}{87}}one can always make the constant $a$, if it is different from zero, equal to $1$ by a projective transformation, so we may say:

\plainstatement{If a plane curve admits an infinitesimal projective transformation, then it is either a straight line or it can by a projective transformation be brought to one of the two forms:}
\[
y = x^c; \quad y = e^x
\]
\textit{where the parameter $c$ possesses a value different from $0$ and $1$.}

The question now is whether there are curves admitting more than one infinitesimal projective transformation.

First it is clear that every straight line admits precisely six independent infinitesimal projective transformations, for we can send every straight line to infinity by projective transformation, but the infinitely far straight line admits the six infinitesimal transformations:
\[
p,\; q,\; xq,\; xp - yq,\; yp,\; xq + yq,
\]
which generate the general linear group, but no infinitesimal projective transformation independent of these six.

Further, if the curve $y = x^c$ is to admit the infinitesimal projective transformation:
\begin{gather*}
Xf = e_1 p + e_2 q + e_3 xp + e_4 yp + e_5 xq + e_6 yq + e_7 (x^2 p + xyq) + \\
+ e_8 (xyp + y^2 q)
\end{gather*}
then according to Vol.~I, p.~109 it is necessary and sufficient that the expression $X(y - x^c)$ vanish identically under the substitution $y = x^c$. Thus the constants $e_1 \ldots e_8$ must be such that the equation:
\hypertarget{lie-tg-III-en-Kap-5-Eq-9}{}
\begin{equation}
\left\{\begin{gathered}
e_2 + e_5 x - c e_1 x^{c-1} + (e_6 - c e_3) x^c + (1 - c) e_7 x^{c+1} - \\
- c e_4 x^{2c-1} + (1 - c) e_8 x^{2c} = 0
\end{gathered}\right. \tag{9}
\end{equation}
holds identically for all values of $x$. Since the values $c = 0$ and $c = 1$ are excluded, seven powers of $x$ occur in this equation, whose exponents read as follows:
\hypertarget{lie-tg-III-en-Kap-5-Eq-9p}{}
\begin{equation}
0,\; 1,\; c - 1,\; c,\; c + 1,\; 2c - 1,\; 2c. \tag{9'}
\end{equation}
In general these exponents are all different from each other. In general therefore equation (9) can hold only if $e_2,\allowbreak{} e_5,\allowbreak{} e_1,\allowbreak{} e_7,\allowbreak{} e_4,\allowbreak{} e_8$ vanish and $e_6 = c e_3$, that is, if the infinitesimal transformation $Xf$ has the known form $xp + cyq$. But there are also values of $c$ for which the seven exponents (9') are no longer distinct from one another. The
\Folio{88}{Chapter 5}{lie-III-contents}{\PrintNumber{88}{88}}only values of $c$ differing from $0$ and $1$ for which this case occurs are:
\[
c = 2, \quad c = \frac{1}{2}, \quad c = -1
\]
and indeed for these values of $c$ there are each time only five distinct ones among the exponents (9'), so that equation (9) furnishes only five independent relations among $e_1 \ldots e_8$.

Herewith it has been proved that among the curves of the form:
\[
y = x^c \range{c \neq 0, 1}
\]
there are only three which admit more than one infinitesimal projective transformation. They are the three conic sections:
\[
y = x^2, \quad y = x^{\frac{1}{2}}, \quad y = \frac{1}{x},
\]
each of which admits precisely three independent infinitesimal projective transformations. Since, incidentally, the last two of these conic sections go over into the first by the projective transformations (7) on \mbox{\Go{lie-tg-III-en-S-84}{p.~84}}, taking into account what was said earlier, we have hereby proved also the known proposition that every nondegenerate conic section can go over into every other by projective transformation.

In quite a similar manner one recognizes that the curve $y = e^x$ admits no infinitesimal projective transformation other than the one already known $p + yq$. The calculation need scarcely be carried out.

Accordingly we have the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{5}{2} \textit{If a curve of the plane admits more than one infinitesimal projective transformation of this plane, then it admits either six or three independent infinitesimal transformations of this kind. In the first case it is a straight line, in the second a nondegenerate conic section. If a curve admits only one infinitesimal projective transformation, then its equation can take by projective transformation either the form $y = x^c$ or the form $y = e^x$, and in the first case the constant $c$ possesses a value different from $0$, $\frac{1}{2}$, $1$, $2$ and $-1$.}

The three independent infinitesimal projective transformations that leave a nondegenerate conic section invariant naturally generate a three-term projective group, which we also designate briefly as the group of the conic section in question. Now since every nondegenerate conic section can be transferred into every other by a projective transformation, the groups of all nondegenerate conic sections belong to one and the same
\Folio{89}{Chapter 5}{lie-III-contents}{\PrintNumber{89}{89}}type. As representative of this type we choose the group of the conic section $y - \frac{1}{2} x^2 = 0$, which reads as follows (cf. \mbox{\Go{lie-tg-III-en-S-76}{p.~76}}):
\hypertarget{lie-tg-III-en-Kap-5-Eq-10}{}
\begin{equation}
\boxed{p + xq,\; xp + 2yq,\; (x^2 - y)p + xyq}\,. \tag{10}
\end{equation}
Since every nondegenerate conic section is dualistic with itself, so too is this group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{22}

Among all infinitesimal projective transformations those which are conjugate to the infinitesimal translation $q$ are the simplest and at the same time the most important for what follows.

The infinitesimal translation $q$ leaves at rest all points of the infinitely far straight line, as well as all straight lines $x = \mathrm{const.}$, thus all straight lines through the infinitely far point of the $y$-axis. Moreover, as one easily verifies, it is the only infinitesimal projective transformation that does this, and is therefore completely defined by the points and straight lines invariant under it. Corresponding things must of course hold for the infinitesimal projective transformations conjugate to $q$. Every such transformation leaves all the points of a definite straight line and all the straight lines through a definite point of this line at rest, and is completely defined by these invariant points and straight lines. If therefore we recall the concept of “line element”\deutsch{Linienelement} introduced in Vol.~II on p.~4\,---\,for we designated as a line element the totality of a point and a straight line passing through it\,---\,we can say:

\plainstatement{To each infinitesimal projective transformation conjugate to an infinitesimal translation there belongs a quite definite line element of the plane, and conversely to each line element there belongs a quite definite infinitesimal projective transformation conjugate to an infinitesimal translation.}

There are accordingly altogether $\infty^3$ infinitesimal projective transformations conjugate to an infinitesimal translation.

To arrive at an analytic representation of these $\infty^3$ transformations, let us consider any line element. Let its point be represented by the equations:
\hypertarget{lie-tg-III-en-Kap-5-Eq-11}{}
\begin{equation}
cx - a = 0, \quad cy - b = 0 \tag{11}
\end{equation}
and its straight line by the equation:
\hypertarget{lie-tg-III-en-Kap-5-Eq-12}{}
\begin{equation}
\lambda x + \mu y + \nu = 0. \tag{12}
\end{equation}
\Folio{90}{Chapter 5}{lie-III-contents}{\PrintNumber{90}{90}}Between the homogeneous parameters $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \lambda,\allowbreak{} \mu,\allowbreak{} \nu$ the relation must hold here:
\hypertarget{lie-tg-III-en-Kap-5-Eq-13}{}
\begin{equation}
\lambda a + \mu b + \nu c = 0 \tag{13}
\end{equation}
since the straight line of the line element indeed passes through its point. Now if an infinitesimal projective transformation:
\hypertarget{lie-tg-III-en-Kap-5-Eq-14}{}
\begin{equation}
\left\{\begin{gathered}
e_1 p + e_2 q + e_3 xp + e_4 yp + e_5 xq + e_6 yq + e_7 (x^2 p + xyq) + \\
+ e_8 (xyp + y^2 q)
\end{gathered}\right. \tag{14}
\end{equation}
is to leave all points of the straight line (12) fixed, then the coefficients of $p$ and $q$ must be divisible by $\lambda x + \mu y + \nu$. Thus the transformation must have the form:
\[
(\lambda x + \mu y + \nu)\bigl((\alpha x + \beta)p + (\alpha y + \gamma)q\bigr),
\]
if furthermore all straight lines through the point (11) are to retain their position, then $\alpha : \beta : \gamma$ must be in the ratio $c : -a : -b$. Accordingly the most general infinitesimal projective transformation conjugate to a translation reads as follows:
\hypertarget{lie-tg-III-en-Kap-5-Eq-15}{}
\begin{equation}
(\lambda x + \mu y + \nu)\{(cx - a)p + (cy - b)q\}, \quad \lambda a + \mu b + \nu c = 0, \tag{15}
\end{equation}
it depends therefore on six homogeneous parameters which are linked by the relation (13) of second degree.

If one compares the expression (15) with the general form (14) of an infinitesimal projective transformation, one obtains the parameters $e_1 \ldots e_8$ which belong to the most general infinitesimal transformation (15) represented as bilinear functions of the six homogeneous parameters $a,\allowbreak{} b,\allowbreak{} c,\allowbreak{} \lambda,\allowbreak{} \mu,\allowbreak{} \nu$:
\hypertarget{lie-tg-III-en-Kap-5-Eq-16}{}
\begin{equation}
\left\{\begin{gathered}
e_1 = -\nu a,\quad e_2 = -\nu b \\
e_3 = \nu c - \lambda a,\quad e_4 = -\mu a,\quad e_5 = -\lambda b,\quad e_6 = \nu c - \mu b \\
e_7 = \lambda c,\quad e_8 = \mu c \\
\lambda a + \mu b + \nu c = 0.
\end{gathered}\right. \tag{16}
\end{equation}
If one finally eliminates from these equations the parameters $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} a,\allowbreak{} b,\allowbreak{} c$, then one obtains a system of four independent, homogeneous, algebraic equations:
\hypertarget{lie-tg-III-en-Kap-5-Eq-17}{}
\begin{equation}
\Omega_i\left(\frac{e_1}{e_8},\; \cdots \frac{e_7}{e_8}\right) = 0 \range{i = 1 \ldots 4} \tag{17}
\end{equation}
between $e_1 \ldots e_8$ alone, which in turn likewise defines the totality of all the infinitesimal projective transformations conjugate to infinitesimal translations.

Strictly speaking, it is not possible to replace the system of equations (16) by a system of merely four equations between $e_1 \ldots e_8$ alone, just as, for example, it is not possible to represent a curve of the third order of ordinary space by merely two equations of second
\Folio{91}{Chapter 5}{lie-III-contents}{\PrintNumber{91}{91}}degree between four homogeneous coordinates. If one imagines the equations (16) resolved with respect to the nine quantities:
\[
\lambda a,\; \lambda b,\; \lambda c,\; \mu a,\; \mu b,\; \mu c,\; \nu a,\; \nu b,\; \nu c
\]
and then eliminates $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} a,\allowbreak{} b,\allowbreak{} c$, one obtains the following nine equations of second degree:
\hypertarget{lie-tg-III-en-Kap-5-Eq-18}{}
\begin{equation}
\left\{\begin{gathered}
\begin{alignedat}{2}
&3 e_1 e_5 - 2 e_2 e_3 + e_2 e_6 = 0, &\qquad &3 e_2 e_4 - 2 e_1 e_6 + e_1 e_3 = 0 \\
&9 e_1 e_7 - 2 e_3^2 - e_3 e_6 + e_6^2 = 0, &\qquad &9 e_2 e_8 + e_3^2 - e_3 e_6 - 2 e_6^2 = 0 \\
&3 e_1 e_8 - e_3 e_4 - e_4 e_6 = 0, &\qquad &3 e_2 e_7 - e_3 e_5 - e_5 e_6 = 0 \\
&3 e_4 e_7 - 2 e_3 e_8 + e_6 e_8 = 0, &\qquad &3 e_5 e_8 + e_3 e_7 - 2 e_6 e_7 = 0
\end{alignedat} \\
9 e_4 e_5 + 2 e_3^2 - 5 e_3 e_6 + 2 e_6^2 = 0,
\end{gathered}\right. \tag{18}
\end{equation}
among which admittedly there are only four independent of each other. Whether equations (18) in their totality replace the system of equations (16) completely is to remain undiscussed here.

It is of great importance that no linear homogeneous relation between $e_1 \ldots e_8$ alone can be deduced from equations (16). One verifies this very easily. Incidentally, one can also recognize it from the fact that it is possible to give eight infinitesimal transformations of the form (15) which are independent of each other. Such infinitesimal transformations are for example:
\begin{gather*}
p,\; q,\; xq,\; yp,\; x^2 p + xyq,\; xyp + y^2 q, \\
(x + 1)^2 p + (x + 1)yq,\; x(y + 1)p + (y + 1)^2 q.
\end{gather*}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{23}

According to Vol.~I, p.~211, Prop.~6, every $(8 - m)$-term projective group of the plane can be defined by $m$ independent linear homogeneous relations:
\hypertarget{lie-tg-III-en-Kap-5-Eq-19}{}
\begin{equation}
\sum_{1}^{8}{}^{k} c_{ik} e_k = 0 \range{i = 1, 2 \ldots m} \tag{19}
\end{equation}
between $e_1 \ldots e_8$. These relations determine the most general infinitesimal projective transformation (14) contained in the group. If one wishes to know whether there exist in the group infinitesimal transformations of form (15), then one need only investigate whether the system of equations resulting from the union of (19) and (17) can be satisfied without $e_1 \ldots e_8$ all vanishing. Accordingly there follows directly the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{5}{3} \textit{If a projective group of the plane has five or more parameters, then it contains at least one infinitesimal transformation which within}
\Folio{92}{Chapter 5}{lie-III-contents}{\PrintNumber{92}{92}}\textit{the general projective group of the plane is conjugate to an infinitesimal translation.}

For a projective group with fewer than five parameters, on the other hand, it may very well occur that it contains no infinitesimal transformation of the form (15). For example, this case occurs for the three-term projective group (see \mbox{\Go{lie-tg-III-en-S-89}{p.~89}}):
\[
p + xq,\; xp + 2yq,\; (x^2 - y)p + xyq
\]
of the conic section $y - \frac{1}{2} x^2 = 0$.

If in a projective group $g$ there are a number of infinitesimal transformations of the form (15), then the totality of these infinitesimal transformations must remain invariant under all transformations of the group, for an infinitesimal transformation of the form (15) must go over into one of the form (15) under every transformation of the group. If therefore we imagine drawn, for each infinitesimal transformation of the form (15) contained in $g$, the line element belonging to it according to \mbox{\Go{lie-tg-III-en-S-89}{p.~89}}, we obtain a figure of line elements which likewise remains invariant under $g$. From this the following results:

If the group $g$ contains only a number of isolated infinitesimal transformations (15), then it leaves a line element at rest in any case.

If $g$ contains $\infty^1$ different transformations (15), then two cases are to be distinguished, for either the corresponding $\infty^1$ line elements form an element manifold (see Vol.~II, p.~14) or they do not. In the first case the $\infty^1$ line elements envelope either a curve invariant under $g$ or an invariant point. In the second case the points of the $\infty^1$ line elements form an invariant curve and their straight lines envelope an invariant curve or an invariant point.

If $\infty^2$ infinitesimal transformations (15) occur in $g$, then the associated $\infty^2$ line elements determine an invariant family of $\infty^1$ element manifolds (see Vol.~II, p.~31), thus either an invariant family of $\infty^1$ curves or an invariant family of $\infty^1$ points, that is, an invariant curve.

Finally, if the group $g$ contains all $\infty^3$ infinitesimal transformations (15), then it is the general projective group itself, for, as we saw on \mbox{\Go{lie-tg-III-en-S-91}{p.~91}}, eight independent infinitesimal projective transformations can be given which possess the form (15). The same also follows, incidentally, from the fact that the infinitesimal transformations:
\Folio{93}{Chapter 5}{lie-III-contents}{\PrintNumber{93}{93}}\[
p, \; q, \; x^2 p + xyq, \; xyp + y^2 q,
\]
which belong to the family (15), furnish by pairwise combination the transformations:
\begin{align*}
(p, \; x^2 p + xyq) &= 2xp + yq, & (q, \; x^2 p + xyq) &= xq \\
(p, \; xyp + y^2 p) &= yp, & (q, \; xyp + y^2 q) &= xp + 2yq.
\end{align*}

The considerations developed enable us first to determine the largest subgroups of the general projective group and then to establish a general proposition substantially facilitating the determination of all projective groups of the plane.

A seven-term projective group $g_7$ would necessarily have to contain $\infty^2$ infinitesimal transformations (15). The $\infty^2$ line elements belonging to these transformations would therefore determine either a family of $\infty^1$ curves invariant under $g_7$ or an individual invariant curve. The second case is excluded, since according to Prop.~2, \mbox{\Go{lie-tg-III-en-S-88}{p.~88}}, no curve of the plane admits more than six infinitesimal projective transformations. In the first case each curve of the family would have to admit a six-term projective group. Hence the family would consist solely of straight lines which would envelope a curve or a point invariant under $g_7$. This also is impossible. \textit{Accordingly the general projective group of the plane contains no seven-term subgroup at all.}

A six-term projective group contains either $\infty^2$ or $\infty^1$, but at least $\infty^1$ infinitesimal transformations (15). In the first case the associated $\infty^2$ line elements determine either an invariant curve\,---\,naturally a straight line\,---\,or an invariant family of curves which must necessarily consist of straight lines and must envelope an invariant point. In the second case it follows likewise that either an invariant straight line or an invariant point must be present. \textit{Consequently every six-term projective group of the plane consists either of the $\infty^6$ projective transformations which leave a definite straight line invariant, or of the $\infty^6$ which leave a definite point invariant.}

If a projective group of the plane has five parameters, it contains either only a finite number of isolated transformations (15) and then leaves a line element at rest in any case, or it contains $\infty^1$ or $\infty^2$ transformations (15). Just as before, one then recognizes that the group leaves either a point or a straight line invariant.

\Folio{94}{Chapter 5}{lie-III-contents}{\PrintNumber{94}{94}}
A projective group with four or three parameters is always imprimitive (see \mbox{\Go{lie-tg-III-en-S-34}{p.~34}}) and therefore leaves a family of $\infty^1$ curves invariant. The individual curves of this family each admit at least two independent infinitesimal transformations and are therefore either straight lines or conic sections. The invariant enveloping figure of the family is consequently either a point or a straight line or a conic section. However, it can only be a conic section if the group has merely three terms.

Finally, every two-term or one-term projective group of the plane leaves at least one point and a straight line passing through it invariant. For the one-term ones this follows from Vol.~I, p.~585, Prop.~2, and for the two-term ones from Prop.~4, p.~589 ibid., for every two-term projective group contains two independent infinitesimal transformations $X_1 f$ and $X_2 f$ standing in the relation:
\[
(X_1 X_2) = \varepsilon \mathbin{.} X_1 f
\]
it thus has the special composition of which the proposition last cited speaks.

If we now summarize all that has been said, we obtain the

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{7} \emphasis{\textit{Every subgroup of the general projective group of the plane either leaves a point or a straight line invariant, or is the three-term projective group of a nondegenerate conic section.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{24}

By the investigations of the preceding paragraph the determination of all projective groups of the plane is substantially simplified, for now the task is merely to find all the projective groups of the plane which in any case leave either a straight line or a point invariant. Besides these, there are indeed only two other kinds of projective groups, namely first the general projective group itself and secondly the type whose representative is the three-term projective group of any nondegenerate conic section.

We first seek all projective groups of the plane which leave a straight line invariant but no point situated on it. From these groups we then find by dualistic transformation all those which leave a point invariant but no straight line passing through it. Once both these things have been accomplished, we need only determine all projective groups under which a point and a straight line passing through it, in other words a line element, remain invariant.

\Folio{95}{Chapter 5}{lie-III-contents}{\PrintNumber{95}{95}}
If a projective group leaves a straight line invariant, we imagine this straight line sent to infinity and obtain a subgroup of the general linear group:
\[
\text{[1]} \quad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq} \;.
\]

According to the programme established earlier we must therefore now seek out all linear groups under which no point of the infinitely far straight line remains at rest or, what amounts to the same thing, all linear groups under which the points of the infinitely far straight line are transformed with three terms, for if the points of this straight line were transformed with two or fewer terms, then according to \mbox{\Go{lie-tg-III-en-S-17}{p.~17}} at least one of them would remain invariant. But all groups of the required constitution can be written down at once on the basis of Vol.~I, pp.~572---574. There are only four kinds of them. These are first the general linear group [1] itself, secondly its five-term invariant subgroup:
\[
\text{[2]} \quad \boxed{p, \; q, \; xq, \; xp - yq, \; yp}
\]
and in addition all subgroups of [1] which within [1] are conjugate to one of the two groups:
\[
\text{[3]} \quad \boxed{xp, \; yp, \; xq, \; yq} \qquad \text{[4]} \quad \boxed{xq, \; xp - yq, \; yp}
\]

Since evidently no two of the groups [1] \ldots\ [4] are conjugate within the general projective group, four different types of projective groups are represented by them. Every projective group which leaves a straight line, but no point situated on it, invariant is conjugate within the general projective group to one of the groups [1] \ldots\ [4].

Incidentally, we are now also in a position to give the types of primitive projective groups there are in the plane. For according to \mbox{\Go{lie-tg-III-en-Thm-7}{Theorem~7}}, \mbox{\Go{lie-tg-III-en-S-94}{p.~94}}, every projective group of the plane, if it does not coincide with the general projective group, either leaves a straight line or a point invariant, or is the three-term projective group of a conic section. Now every three-term group of the plane is certainly imprimitive, and likewise every projective group that leaves a point invariant is imprimitive. Hence besides the general projective group only those projective groups which leave a straight line but no point invariant can be primitive.
\Folio{96}{Chapter 5}{lie-III-contents}{\PrintNumber{96}{96}}The only two groups of this constitution are [1] and [2], and according to \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}, these really are primitive. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{8} \emphasis{\textit{If a subgroup of the general projective group of the plane is primitive, then it is conjugate within this group either to the general linear group:}}
\[
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq
\]
\emphasis{\textit{or to the special linear group:}}
\[
p, \; q, \; xq, \; xp - yq, \; yp
\]

Now we must establish the groups dualistic to [1] \ldots\ [4]. But in doing so we need take account only of the groups [1] and [2], for [3] and [4] do not furnish representatives of new types upon execution of a dualistic transformation, both being dualistic with themselves. This follows from the fact that besides the infinitely far straight line these two groups also leave invariant the point $x = y = 0$ situated at a finite distance, but one recognizes it immediately also by applying the dualistic transformation (2), \mbox{\Go{lie-tg-III-en-S-80}{p.~80}}. The groups now which are dualistic to [1] and [2] each leave a point invariant. If as invariant point we choose the infinitely far point of the $y$-axis and take into account that together with this point the family of straight lines $x = \mathrm{const.}$ remains invariant, then we obtain the group dualistic to [1] in the form:
\[
\text{[5]} \quad \boxed{p, \; q, \; xq, \; xp, \; yq, \; x^2 p + xyq} \;;
\]
the one dualistic to [2] becomes the five-term invariant subgroup of [5], namely:
\[
\text{[6]} \quad \boxed{p, \; q, \; xq, \; 2xp + yq, \; x^2 p + xyq} \;.
\]

With this all projective groups which leave a point invariant but no straight line passing through it have been found. Every such group is conjugate within the general projective group to one of the groups [5], [6], [3], [4].

Now only the projective groups which leave a line element invariant remain to be determined. We naturally imagine the straight line of this line element sent to infinity and its point transferred into the infinitely far point of the $y$-axis, so our problem amounts to seeking all the subgroups of the five-term group:
\[
\text{[7]} \quad \boxed{p, \; q, \; xq, \; xp, \; yq}
\]
\Folio{97}{Chapter 5}{lie-III-contents}{\PrintNumber{97}{97}}This group is evidently dualistic with itself\deutsch{mit sich dualistisch}, for it is indeed the most general projective group which leaves a definite line element invariant. We wish to call it briefly the $G_5$.

We determine the subgroups of the $G_5$ in such a way that we bring each such subgroup to a simple normal form by a suitable finite transformation:
\hypertarget{lie-tg-III-en-Kap-5-Eq-20}{}
\begin{equation}\tag{20}
x_1 = \lambda x + \mu, \quad y_1 = \nu x + \mu y + \varrho
\end{equation}
of the $G_5$, and in doing so establish always only one normal form for all subgroups which are conjugate to each other within the $G_5$. When this is done, we must still establish whether among the groups found there are some which, although not conjugate within the $G_5$, nevertheless are so within the general projective group. Of two or more groups conjugate to each other within the general projective group, of course only one is to be retained each time. Having thus eliminated all superfluous groups, we are sure of having one and only one representative for every type of such projective groups as leave a line element invariant.

As regards the subgroups of the $G_5$, we have to distinguish three cases, for such a subgroup can transform the straight lines $x = \mathrm{const.}$ either with zero terms, one term or two terms. In \mbox{\Go{lie-tg-III-en-Par-25}{§~25}} we treat these cases in succession.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{25}

\begin{center}
\emphasis{I) The straight lines $x = \mathrm{const.}$ are transformed with zero terms.}
\end{center}

The most general subgroup of this constitution is the $G_3$ invariant in the $G_5$:
\[
\text{[8]} \quad \boxed{q, \; xq, \; yq}
\]
every other group belonging here is contained in this $G_3$.

If a \textit{two-term} subgroup of the $G_3$ contains the transformation $q$, it has the form:
\[
q, \; (\gamma x + \delta y) q.
\]
If $\delta$ does not vanish here, then we introduce $\gamma x + \delta y$ as the new $y$. We thus obtain the two normal forms:
\[
\text{[9]} \quad \boxed{q, \; xq} \qquad \text{[10]} \quad \boxed{q, \; yq} \;.
\]

Every two-term subgroup of the $G_3$ in which $q$ does not occur has the form:
\Folio{98}{Chapter 5}{lie-III-contents}{\PrintNumber{98}{98}}\[
(x + \alpha) q, \; (y + \beta) q
\]
or by suitable choice of $x$ and $y$:
\[
\text{[11]} \quad \boxed{xq, \; yq} \;.
\]

A \textit{one-term} subgroup $(\gamma x + \delta y + \varepsilon) q$ of the $G_3$ can always be brought to one of the three forms:
\[
\text{[12]} \quad \boxed{q} \qquad \boxed{xq} \qquad \boxed{yq}
\]
as we have already seen on pp.~81~f.

\begin{center}
\emphasis{II) The straight lines $x = \mathrm{const.}$ are transformed with one term.}
\end{center}

Every $r$-term subgroup of the $G_5$ belonging here contains, if $r > 1$, an $(r - 1)$-term subgroup which transforms the straight lines $x = \mathrm{const.}$ with zero terms and can therefore be brought to one of the forms found under I). Accordingly we have to add to each of the groups [8] \ldots\ [12] in the most general manner an infinitesimal transformation:
\[
(\alpha x + \beta) p + (\gamma x + \delta y + \varepsilon) q
\]
\textit{in which $\alpha$ and $\beta$ do not both vanish}, have to determine in every individual case the constants $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \delta,\allowbreak{} \varepsilon$ so that a group results, and then have to bring the groups found to normal forms by suitable transformations (20).

First we find \textit{four-term} groups of the form:
\[
q, \; xq, \; yq, \; (\alpha x + \beta) p.
\]
If here $\alpha$ is not equal to zero, we introduce $\alpha x + \beta$ as the new $x$, hence there result altogether two group forms:
\[
\text{[13]} \quad \boxed{q, \; xq, \; yq, \; p} \qquad \text{[14]} \quad \boxed{q, \; xq, \; yq, \; xp} \;.
\]

Now to the \textit{three-term} groups:
\[
q, \; xq, \; (\alpha x + \beta) p + \delta yq.
\]
If $\alpha$ vanishes, but $\delta$ does not, then we introduce $\frac{\delta x}{\beta}$ as the new $x$. We therefore obtain, if $\alpha$ equals zero, the two groups:
\[
\text{[15]} \quad \boxed{q, \; xq, \; p} \qquad \text{[16]} \quad \boxed{q, \; xq, \; p + yq} \;.
\]
If on the other hand $\alpha \neq 0$, then we can make $\beta$ equal to zero. This furnishes the group:
\[
\text{[17]} \quad \boxed{q, \; xq, \; xp + cyq} \;.
\]
\Folio{99}{Chapter 5}{lie-III-contents}{\PrintNumber{99}{99}}The arbitrary parameter $c$ occurring in it cannot be removed by the finite transformations (20) of the $G_5$.

For the three-term groups of the form:
\[
q, \; yq, \; (\alpha x + \beta) p + \gamma x q
\]
the relation shows:
\[
(yq, \; (\alpha x + \beta) p + \gamma x q) = -\gamma x q,
\]
that $\gamma$ vanishes, so we find in the known way the two normal forms:
\[
\text{[18]} \quad \boxed{q, \; yq, \; p} \qquad \text{[19]} \quad \boxed{q, \; yq, \; xp} \;.
\]
Finally, we come to the groups:
\[
xq, \; yq, \; (\alpha x + \beta) p + \varepsilon q.
\]
Here it follows from the relations:
\[
((\alpha x + \beta) p + \varepsilon q, \; yq) = \varepsilon q, \quad ((\alpha x + \beta) p + \varepsilon q, \; xq) = (\alpha x + \beta) q,
\]
that we must have $\varepsilon = \beta = 0$, so only the group remains:
\[
\text{[20]} \quad \boxed{xq, \; yq, \; xp} \;.
\]

We turn to the \textit{two-term} subgroups of our $G_5$ under which the straight lines $x = \mathrm{const.}$ are transformed with one term.

In the groups:
\[
q, \; (\alpha x + \beta) p + (\gamma x + \delta y) q
\]
we can always make $\beta$ equal to zero if $\alpha$ does not vanish. We therefore have two principal forms to distinguish:
\hypertarget{lie-tg-III-en-Kap-5-Eq-21}{}
\begin{equation}\tag{21}
q, \; p + (\gamma x + \delta y) q; \quad q, \; xp + (\gamma x + \delta y) q.
\end{equation}
If $\lambda x + \mu y$ is introduced as the new $y$, we obtain in the first case:
\[
q, \; p + \{(\mu\gamma - \lambda\delta) x + \delta y + \lambda\} q.
\]
If $\delta \neq 0$ here, then we make $\mu\gamma - \lambda\delta = 0$ and in addition introduce $\delta x$ as the new $x$. This gives the group:
\[
\text{[21]} \quad \boxed{q, \; p + yq} \;.
\]
If $\delta$ vanishes but $\gamma$ does not, then we make $\mu\gamma = 1$. We therefore have in addition the two groups:
\[
\text{[22]} \quad \boxed{q, \; p + xq} \qquad \text{[23]} \quad \boxed{q, \; p} \;.
\]
In the second of the two cases (21) the previously applied change of variables yields:
\[
q, \; xp + \{(\mu\gamma - \lambda\delta + \lambda) x + \delta y\} q.
\]
\Folio{100}{Chapter 5}{lie-III-contents}{\PrintNumber{100}{100}}If therefore $\delta$ has a value different from 1, then we make $\lambda(\delta - 1) = \mu\gamma$. If $\delta = 1$ and $\gamma \neq 0$, we make $\mu\gamma = 1$. Finally, the case $\delta = 1,\allowbreak{} \gamma = 0$ can still occur. Thus we obtain two group forms:
\[
\text{[24]} \quad \boxed{q, \; xp + cyq} \qquad \text{[25]} \quad \boxed{q, \; xp + (x + y) q}
\]
where the parameter $c$ can now also take the value 1. This parameter, incidentally, cannot be eliminated by transformations of the form (20).

In the two-term groups of the form:
\[
xq, \; (\alpha x + \beta) p + (\delta y + \varepsilon) q
\]
we obtain by combination $(\delta - \alpha) xq - \beta q$, hence $\beta$ vanishes and $\alpha$ may be set equal to 1. If $\delta \neq 0$, then we introduce $\delta y + \varepsilon$ as the new $y$. If on the other hand $\delta = 0$, then we make $\varepsilon = 1$ if it does not vanish. Thus the two group forms result:
\[
\text{[26]} \quad \boxed{xq, \; xp + cyq} \qquad \text{[27]} \quad \boxed{xq, \; xp + q} \;.
\]

Finally, the two-term groups:
\[
yq, \; (\alpha x + \beta) p + (\gamma x + \varepsilon) q
\]
still remain to be treated. By combination we obtain here $(\gamma x + \varepsilon) q$. Hence $\gamma$ and $\varepsilon$ both vanish and we find the groups in the known manner:
\[
\text{[28]} \quad \boxed{yq, \; p} \qquad \text{[29]} \quad \boxed{yq, \; xp} \;.
\]

The \textit{one-term} groups:
\[
(\alpha x + \beta) p + (\gamma x + \delta y + \varepsilon) q,
\]
which transform the straight lines $x = \mathrm{const.}$ with one term can according to pp.~82~f. always acquire one of the six forms:
\[
\text{[30]} \quad \left\{
\begin{array}{c@{\qquad}c@{\qquad}c}
\boxed{p} & \boxed{p + yq} & \boxed{p + xq} \\[4pt]
\boxed{xp + q} & \boxed{xp + (x + y) q} & \boxed{xp + cyq}
\end{array}
\right.
\]
of which no two are conjugate within the $G_5$.

\begin{center}
\emphasis{III) The straight lines $x = \mathrm{const.}$ are transformed with two terms.}
\end{center}

Every $r$-term subgroup $g$ of the $G_5$ belonging here contains two independent infinitesimal transformations of the form:
\Folio{101}{Chapter 5}{lie-III-contents}{\PrintNumber{101}{101}}\[
p + (\gamma x + \delta y + \varepsilon) q, \quad xp + (\gamma' x + \delta' y + \varepsilon') q.
\]
It is therefore evident that the transformation:
\hypertarget{lie-tg-III-en-Kap-5-Eq-22}{}
\begin{equation}\tag{22}
p + (\gamma x + \delta y + \varepsilon) q
\end{equation}
together with the infinitesimal transformations of the form $(\gamma'' x + \delta'' y + \varepsilon'') q$ contained in $g$, generates an $(r - 1)$-term invariant subgroup of $g$ under which $x$ is transformed with one term. Of the groups determined under II) we therefore need choose only those that contain a transformation of the form (22), and we must then add to each such group in the most general way a transformation:
\[
xp + (\gamma' x + \delta' y + \varepsilon') q
\]
so that again a group arises.

Besides the $G_5$ itself we thus obtain first from the group [15] the \textit{four-term} group:
\[
\text{[31]} \quad \boxed{q, \; xq, \; p, \; xp + cyq}
\]
from which the parameter $c$ cannot be removed.

A four-term group of the form:
\[
q, \; xq, \; p + yq, \; xp + \delta yq
\]
does not exist, for it would also have to contain the infinitesimal transformation:
\[
(p + yq, \; xp + \delta yq) = p
\]
which is impossible. In what follows we would encounter this contradiction everywhere the transformation $p + yq$ occurs without $p$ and $yq$ being present individually. Accordingly we need not take account at all of the group [21] and of the second of the groups [30].

The group [18] furnishes us with four-term groups of the form:
\[
q, \; yq, \; p, \; xp + \gamma xq,
\]
but because by combination we obtain:
\[
(yq, \; xp + \gamma xq) = -\gamma xq,
\]
$\gamma$ vanishes and only the group remains:
\[
\text{[32]} \quad \boxed{q, \; yq, \; p, \; xp} \;.
\]

The groups [22], [23] and [28] lead to \textit{three-term} groups. In the first case we obtain groups of the form:
\[
q, \; p + xq, \; xp + (\gamma x + \delta y) q,
\]
but by combination of the last two transformations we obtain:
\Folio{102}{Chapter 5}{lie-III-contents}{\PrintNumber{102}{102}}\[
p + \gamma q + (\delta - 1) xq,
\]
hence $\delta$ must have the value 2. If we further introduce $y + \gamma x$ as the new $y$, then we obtain:
\[
\text{[33]} \quad \boxed{q, \; p + xq, \; xp + 2yq} \;.
\]
In the second case we have to deal with groups of the form:
\[
q, \; p, \; xp + (\gamma x + \delta y) q;
\]
by introducing here $\lambda x + \mu y$ as the new $y$, we recognize as on pp.~99~f. that these groups can be reduced to the two forms:
\[
\text{[34]} \quad \boxed{q, \; p, \; xp + cyq} \qquad \text{[35]} \quad \boxed{q, \; p, \; xp + (x + y) q}
\]
In the third case, for the groups of the form:
\[
yq, \; p, \; xp + (\gamma x + \varepsilon) q
\]
there results, by combination of the first transformation with the last, $(\gamma x + \varepsilon) q$. Hence $\gamma$ and $\varepsilon$ must both vanish and only the group remains:
\[
\text{[36]} \quad \boxed{yq, \; p, \; xp} \;.
\]

All the \textit{two-term} subgroups of the $G_5$ which transform $x$ with two terms remain to be determined.

Here only the two possibilities:
\[
p, \; xp + (\gamma x + \delta y + \varepsilon) q; \quad p + xq, \; xp + (\gamma x + \delta y + \varepsilon) q
\]
come into consideration. In the first case it follows by combination that $\gamma$ must vanish. If $\delta$ is different from zero, then $\varepsilon$ can be made equal to zero. If finally $\delta = 0$ but $\varepsilon \neq 0$, then $\varepsilon$ can be made equal to 1. In the second case there results by combination:
\[
p + \{(\delta - 1) x + \gamma\} q,
\]
hence we must have $\delta = 2$ and $\gamma$ must vanish. $\varepsilon$ becomes equal to zero if one introduces $y + \frac{1}{2}\varepsilon$ as the new $y$. We accordingly obtain only three two-term groups:
\begin{gather*}
\text{[37]} \quad \boxed{p, \; xp + cyq} \qquad \text{[38]} \quad \boxed{p, \; xp + q} \\
\text{[39]} \quad \boxed{p + xq, \; xp + 2yq} \;.
\end{gather*}

With this all subgroups of the $G_5$ have been found, that is, every subgroup of the $G_5$ is conjugate within the $G_5$ to one of the groups [8] \ldots\ [39]. On the other hand, there are no ones among these groups which would be conjugate to each other within the $G_5$.
\Folio{103}{Chapter 5}{lie-III-contents}{\PrintNumber{103}{103}}For that none of the groups under I) can be conjugate to one of the groups under II) or III) is clear in itself, and that on the other hand in none of the divisions I), II), III) are there two conjugate to each other within the $G_5$, is seen very easily in every individual case.

Two things still remain for us to do. First we must investigate which of the groups [8] \ldots\ [39] are conjugate within the general projective group, and secondly we must establish which among these groups are dualistic with each other. The next paragraph is devoted to settling these two problems. Naturally we do not need to treat the one-term groups again in doing so.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{26}

The $G_5$:
\[
p, \; q, \; xq, \; xp, \; yq
\]
is the largest projective group under which a certain line element remains invariant, namely the line element $L$ which consists of the infinitely far straight line and the infinitely far point of the $y$-axis. If therefore two subgroups $g_1$ and $g_2$ of the $G_5$ which are not conjugate within the $G_5$ nevertheless are so within the general projective group, then they must be similar to each other by a projective transformation under which the line element $L$ does not remain invariant. But this case can occur only if each of the two groups $g_1$ and $g_2$ leaves invariant at least one other line element besides the line element $L$. From this it follows how one has to proceed in order to establish which among the groups [8] \ldots\ [39] are conjugate to each other within the general projective group.

If $g$ is any of the groups [8] \ldots\ [39], let one determine all points and all straight lines which remain invariant under $g$, and one can then at once give all the line elements $L_1, L_2 \ldots$ invariant under $g$. Determine further for each of these line elements such a projective transformation under which it passes into the line element $L$ discussed above, and execute the projective transformations obtained on the group $g$. In this way one obtains a number of subgroups $g_1, g_2, \ldots$ of the $G_5$ which are all conjugate to $g$ within the general projective group. If one now finally seeks out those among the groups [8] \ldots\ [39] which within the $G_5$ are conjugate to one of the groups $g_1, g_2 \ldots$, then one obtains at the same time all the
\Folio{104}{Chapter 5}{lie-III-contents}{\PrintNumber{104}{104}}groups contained in the series [8] \ldots\ [39] which are conjugate to $g$ within the general projective group.

Among the groups [8] \ldots\ [39] there are a number which leave no line element other than the one discussed above $L$ invariant. Apart from one one-term group, these are the following:
\[
\text{[13]}, \; \text{[15]}, \; \text{[16]}, \; \text{[22]}, \; \text{[31]}, \; \text{[33]}, \; \text{[35]}, \; \text{[39]}.
\]
Of these groups, evidently none is conjugate within the general projective group to one of the remaining groups [8] \ldots\ [39].

We should now properly go through all the other groups in succession and carry out for each individual one the investigation indicated above. But since this would take up too much space, we wish only to assemble the results of the corresponding investigations for the still remaining groups.

Of the groups [8], [9], [14], [23], [29], [32], none is conjugate within the general projective group to another of the groups [8] \ldots\ [39].

Each of the groups [10], [11], [24], [26], [28], [37] is conjugate to one of the $\infty^1$ groups:
\[
\text{[40]} \quad \boxed{q, \; axp + cyq}
\]
on the other hand, among the groups [40] there are no two which are conjugate to one another within the general projective group.

If one adds the group [8] to the groups [17], one obtains the following family of $\infty^1$ groups:
\[
\text{[41]} \quad \boxed{q, \; xq, \; axp + cyq} \;.
\]
But these groups are conjugate to one another in pairs, for by executing the projective transformation:
\[
x_1 = \frac{1}{x}, \quad y_1 = \frac{y}{x}
\]
one obtains from (41) the group:
\[
q_1, \; x_1 q_1, \; a x_1 p_1 + (a - c) y_1 q_1.
\]

Something similar holds for the family of the $\infty^1$ groups:
\[
\text{[42]} \quad \boxed{q, \; p, \; axp + cyq} \;,
\]
which one obtains by adding the group [18] to the groups [34]. The groups [42] likewise arrange themselves into $\infty^1$ pairs of
\Folio{105}{Chapter 5}{lie-III-contents}{\PrintNumber{105}{105}}conjugate groups. One sees this by interchanging the variables $x$ and $y$ in [42].

The group [19] is conjugate within the general projective group to both groups [20] and [36], likewise the group [21] to [38], and [25] to [27].

We now know quite exactly which among the groups [8] $\ldots$ [39] represent the same types of projective groups. We are therefore in a position to give one and only one representative for every type of such projective groups as leave a line element invariant. Only one thing remains. We must still establish which among the groups found can be transferred into one another by dualistic transformation.

For this purpose it is desirable to possess a dualistic transformation under which the group [7] passes into itself or, what amounts to the same thing, a dualistic transformation under which the line element $L$ defined on \mbox{\Go{lie-tg-III-en-S-103}{p.~103}} remains invariant. But such a dualistic transformation is defined by the equation:
\[
y + y_1 - xx_1 = 0
\]
for under this transformation every point passes into its polar with respect to the conic section $y - \frac{1}{2}x^2 = 0$, and every straight line into its pole with respect to this conic section. The line element $L$ therefore really remains invariant. The equations of the transformation in question read (cf. \mbox{\Go{lie-tg-III-en-S-79}{p.~79}}):
\hypertarget{lie-tg-III-en-Kap-5-Eq-23}{}
\begin{equation}\tag{23}
x_1 = -\frac{p}{q}, \quad y_1 = -\frac{xp}{q} - y, \quad p_1 = xq, \quad q_1 = -q.
\end{equation}

Now under the dualistic transformation (23) the infinitesimal transformations $q, p, xq, xp, yq$ go over into:
\[
q = -q_1, \quad p = x_1 q_1, \quad xq = p_1, \quad xp = -x_1 p_1, \quad yq = x_1 p_1 + y_1 q_1,
\]
one can accordingly transfer each of the groups found at once into one dualistic to it and in particular establish whether the group is dualistic with itself.

We suppress the detailed execution of these considerations.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{27}

Finally we are far enough along to establish a table containing one and only one representative for every type of projective group. In this table we enclose every projective group which is dualistic with itself in a heavy border,
\Folio{106}{Chapter 5}{lie-III-contents}{\PrintNumber{106}{106}}and place two groups which are dualistic with each other side by side, joining them by the sign $\sim$.

The table reads as follows:

\begin{center}\textbf{Table of All Projective Groups of the Plane.}\end{center}

\begin{center}I)\ \emphasis{Eight-term groups.}\end{center}
\[
{\setlength{\fboxrule}{1.2pt}\boxed{p, q, xp, yp, xq, yq, x^2 p + xyq, xyp + y^2 q}}\,.
\]

\begin{center}II)\ \emphasis{Six-term groups.}\end{center}
\[
\boxed{p, q, xp, yp, xq, yq} \;\sim\; \boxed{p, q, xq, xp, yq, x^2 p + xyq}\,.
\]

\begin{center}III)\ \emphasis{Five-term groups.}\end{center}
\begin{gather*}
\boxed{p, q, xq, xp - yq, yp} \;\sim\; \boxed{p, q, xq, 2xp + yq, x^2 p + xyq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{p, q, xq, xp, yq}}\,.
\end{gather*}

\begin{center}IV)\ \emphasis{Four-term groups.}\end{center}
\begin{gather*}
\boxed{q, yq, p, xp} \;\sim\; \boxed{q, xq, xp, yq} \\[4pt]
\boxed{q, p, xq, axp + cyq} \;\sim\; \boxed{q, xq, p, (c - a)xp + cyq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{xp, yp, xq, yq}}\,.
\end{gather*}

\begin{center}V)\ \emphasis{Three-term groups.}\end{center}
\begin{gather*}
{\setlength{\fboxrule}{1.2pt}\boxed{p + xq, xp + 2yq, (x^2 - y)p + xyq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{xq, xp - yq, yp}} \\[4pt]
\boxed{q, p, axp + cyq} \;\sim\; \boxed{q, xq, (c - a)xp + cyq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{q, yq, xp}} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{q, xq, p}} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{q, p + xq, xp + 2yq}} \\[4pt]
\boxed{q, xq, p + yq} \;\sim\; \boxed{q, p, xp + (x + y)q}\,.
\end{gather*}

\Folio{107}{Chapter 5}{lie-III-contents}{\PrintNumber{107}{107}}
\begin{center}VI)\ \emphasis{Two-term groups.}\end{center}

\begin{center}A)\ \emphasis{With non-interchangeable infinitesimal transformations.}\end{center}
\begin{gather*}
\boxed{\begin{gathered} q, axp + cyq \\[-2pt] {\scriptstyle (c \neq 0)} \end{gathered}} \;\sim\; \boxed{\begin{gathered} q, (c - a)xp + cyq \\[-2pt] {\scriptstyle (c \neq 0)} \end{gathered}} \\[4pt]
\boxed{q, p + yq} \;\sim\; \boxed{q, xp + (x + y)q} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{p + xq, xp + 2yq}}\,.
\end{gather*}

\begin{center}B)\ \emphasis{With interchangeable infinitesimal transformations.}\end{center}
\[
\boxed{q, p} \;\sim\; \boxed{q, xq} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{q, p + xq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{q, xp}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{xp, yq}}\,.
\]

\begin{center}VII)\ \emphasis{One-term groups.}\end{center}
\[
{\setlength{\fboxrule}{1.2pt}\boxed{xp + cyq \quad {\scriptstyle (c \neq 0, 1)}}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{p + yq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{p + xq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{yq}} \quad {\setlength{\fboxrule}{1.2pt}\boxed{q}}\,.
\]

In this table the groups of the form:
\[
q, p, xq, axp + cyq
\]
and those of the form:
\[
q, axp + cyq
\]
are listed twice because the groups of these two families are associated in pairs as dualistic. Furthermore, it should be remarked that in the cases in which an arbitrary parameter $a : c$ occurs, two different values of this parameter may nevertheless correspond to two groups conjugate to each other. When this is the case can be learnt from the following supplementary table:
\begin{gather*}
\boxed{q, p, axp + cyq} \;\equiv\; \boxed{p, q, cxp + ayq} \\[4pt]
\boxed{q, xq, (c - a)xp + cyq} \;\equiv\; \boxed{q, xq, (a - c)xp + ayq} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{xp + cyq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{cxp + yq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{xp + (1 - c)yq}} \;\equiv \\[4pt]
\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{(1 - c)xp + yq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{cxp + (c - 1)yq}} \;\equiv\; {\setlength{\fboxrule}{1.2pt}\boxed{(c - 1)xp + cyq}}\,.
\end{gather*}
Here the sign $\equiv$ means that the two groups between which it stands are conjugate to each other within the general projective group.

\par\Needspace{5\baselineskip}
\Folio{108}{Chapter 5}{lie-III-contents}{\PrintNumber{108}{108}}
\LiePar{lie-tg-III-en}{28}

Not infrequently one encounters the situation that a projective group $g$ of the plane is given and one needs the largest projective group in which $g$ is contained as an invariant subgroup. If only the largest \textit{continuous} projective group in which $g$ is invariant is in question, then one easily reaches the goal with the aid of the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{5}{4} \textit{If a finite continuous group leaves an isolated point figure invariant, then this figure retains its position under every finite continuous group in which the group in question is contained as an invariant subgroup.}

The proof of this proposition follows immediately from Prop.~3 on p.~586 of Vol.~I. For if the point figure $M$ considered there, invariant under the group $G_{r-m}$, is isolated, that is, if it belongs to no continuous family of such point figures all of which remain invariant under the $G_{r-m}$, then under the transformations of the $G_r$ it cannot take new positions, but must remain invariant under the $G_r$ also.

To apply our proposition to the present case, we imagine all points and straight lines invariant under the group $g$ determined which lie isolated. These points and straight lines form an isolated point figure $F$ invariant under $g$. We thus need only seek the largest continuous projective group $G$ under which $F$ retains its position and then determine the largest continuous subgroup $\mathfrak{G}$ of $G$ in which $g$ is contained as an invariant subgroup. $\mathfrak{G}$ is then the largest continuous projective group in which $g$ is invariant.

An example will demonstrate the utility of this method.

Under the one-term group $p + xq$ only one straight line and only one point remain invariant, namely the infinitely far straight line and the infinitely far point of the $y$-axis. The line element $L$ described on \mbox{\Go{lie-tg-III-en-S-103}{p.~103}} is accordingly the only point figure invariant under the group $p + xq$ that consists of isolated points and straight lines. The largest continuous projective group under which $L$ remains invariant is the known $G_5$:
\[
p, q, xq, xp, yq,
\]
we therefore still have to seek the largest subgroup of the $G_5$ in which $p + xq$ is contained as an invariant subgroup.

For this purpose we seek the most general infinitesimal transformation:
\[
Xf = e_1 p + e_2 q + e_3 xq + e_4 xp + e_5 yq,
\]
\Folio{109}{Chapter 6}{lie-III-contents}{\PrintNumber{109}{109}}which is constituted in such a way that the expression:
\[
(p + xq, Xf) = (e_3 - e_1)q + e_4 p + (e_5 - e_4)xq
\]
takes the form: $\lambda(p + xq)$. We find that $e_3 = e_1$ and $e_4 = e_5 - e_4$ must hold, consequently:
\[
p + xq, \; q, \; xp + 2yq
\]
is the largest continuous projective group in which $p + xq$ is contained as an invariant subgroup; it is the group that stands seventh under V.

In this way one can readily set up, for each of the groups enumerated in the preceding paragraph, the largest continuous projective group in which it is invariant. For instance, it turns out that the following groups:
\[
\text{I, 1;\enspace II, 1 and II, 2;\enspace III, 3;\enspace IV, 1, 2, 5;\enspace V, 1, 5, 7;\enspace VI, A 5 and B 5}
\]
are the only ones which are not contained in larger continuous projective groups as invariant subgroups.

Once we have the largest continuous projective group $G$ in which a given projective group $g$ is contained as an invariant subgroup, we can also readily specify the largest non-continuous projective group in which $g$ is invariant\,---\,if indeed there is a non-continuous group of this kind. We shall, however, not enter into the considerations required for this purpose.

\begin{center}
\rule{2cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{6}{Determination of All Linear Homogeneous Groups in Three Variables.}{Chapter 6. Determination of All Linear Homogeneous Groups in Three Variables.}

The general linear homogeneous group in the three variables $x, y, z$ is a nine-term group and will therefore be referred to briefly in what follows as “the $G_9$”. It has the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
x' = a_{11} x + a_{12} y + a_{13} z, \quad y' = a_{21} x + a_{22} y + a_{23} z, \\
z' = a_{31} x + a_{32} y + a_{33} z
\end{gathered}\right.
\end{equation}
and is generated by the nine independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-6-Eq-2}{}
\begin{equation}\tag{2}
xp, \; yp, \; zp, \; xq, \; yq, \; zq, \; xr, \; yr, \; zr
\end{equation}
where, in accordance with our usual notation, $r$ is written for $\frac{\partial f}{\partial z}$.

We wish to determine all subgroups of the $G_9$. For this purpose, as usual, we divide the subgroups of the $G_9$ into types,
\Folio{110}{Chapter 6}{lie-III-contents}{\PrintNumber{110}{110}}assigning two subgroups to the same type if and only if they are conjugate within the $G_9$. Our task then amounts to setting up, for each type of subgroups of the $G_9$, a single group belonging to it, that is, \textit{one} representative.

The settlement of this problem is, according to Vol.~I, Chap.~28, of great importance for the classification and determination of all groups of point transformations of triply extended space.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{29}

According to Vol.~I, Theorem 98, p.~561, our $G_9$ contains only two invariant subgroups, namely, first, the eight-term special linear homogeneous group:
\hypertarget{lie-tg-III-en-Kap-6-Eq-3}{}
\begin{equation}\tag{3}
zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp - zr, \; xr, \; zr
\end{equation}
and second, a one-term group generated by the excellent infinitesimal transformation:
\[
xp + yq + zr = U
\]
of the $G_9$.

The first of these two invariant subgroups is holoedrically isomorphic with the general projective group of the plane (loc. cit., p.~558, Theorem 96); indeed, it is simply the general projective group of the plane, only written in three homogeneous variables $x, y, z$. For if we interpret $x, y, z$ as rectangular coordinates in triply extended space, we can at the same time regard them as homogeneous coordinates of the $\infty^2$ straight lines through the point: $x = y = z = 0$; these $\infty^2$ straight lines are evidently permuted among themselves by group (3), and specifically by the general projective group of the doubly extended manifold. If we wish to follow the connection between group (3) and the general projective group of the plane more closely, we need only set:
\[
\frac{x}{z} = \mathfrak{x}, \quad \frac{y}{z} = \mathfrak{y}
\]
and calculate how $\mathfrak{x}$ and $\mathfrak{y}$ are transformed under the infinitesimal transformations (3); in this way we obtain (loc. cit., p.~579) the following table:
\hypertarget{lie-tg-III-en-Kap-6-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{gathered}
zp \equiv \mathfrak{p}, \quad zq \equiv \mathfrak{q}, \quad xq \equiv \mathfrak{x}\mathfrak{q}, \quad yp \equiv \mathfrak{y}\mathfrak{p} \\
xp - yq \equiv \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q}, \quad xp - zr \equiv 2\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}, \quad yq - zr \equiv \mathfrak{x}\mathfrak{p} + 2\mathfrak{y}\mathfrak{q} \\
3xp - (xp + yq + zr) = 3\mathfrak{x}\mathfrak{p}, \quad 3yq - (xp + yq + zr) = 3\mathfrak{y}\mathfrak{q} \\
xr \equiv -(\mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q}), \quad yr \equiv -(\mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q}),
\end{gathered}\right.
\end{equation}
\Folio{111}{Chapter 6}{lie-III-contents}{\PrintNumber{111}{111}}with whose help one can immediately write every infinitesimal projective transformation of the plane given in the non-homogeneous variables $\mathfrak{x},\allowbreak{} \mathfrak{y}$ in the homogeneous variables $x, y, z$, and conversely.

Just as group (3) is equally composed with the general projective group:
\hypertarget{lie-tg-III-en-Kap-6-Eq-5}{}
\begin{equation}\tag{5}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q}
\end{equation}
of the plane, so the $G_9$ is visibly equally composed with the nine-term group:
\hypertarget{lie-tg-III-en-Kap-6-Eq-6}{}
\begin{equation}\tag{6}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q},\; \mathfrak{r}
\end{equation}
in the three variables $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$. We can therefore first determine all subgroups of group (6), and this presents no difficulty at all, since in the preceding chapter we found all subgroups of group (5). But as soon as we know all subgroups of (6), we also know all subgroups of the $G_9$; for to obtain them we need only use table (4) to replace each infinitesimal transformation in $\mathfrak{x},\allowbreak{} \mathfrak{y}$ in the subgroups of (6) by the corresponding one in $x, y, z$, and in addition write for $\mathfrak{r}$: $xp + yq + zr$.

The subgroups of group (6) fall into two distinct categories, namely those subgroups which contain the infinitesimal transformation $\mathfrak{r}$ and those which do not contain $\mathfrak{r}$. Every subgroup belonging to the first category has the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-7}{}
\begin{equation}\tag{7}
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r},
\end{equation}
every one belonging to the second has the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-8}{}
\begin{equation}\tag{8}
\mathfrak{X}_1 f + \alpha_1 \mathfrak{r},\; \ldots,\; \mathfrak{X}_m f + \alpha_m \mathfrak{r},
\end{equation}
where in both cases $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ is an $m$-term subgroup of group (5), while $\alpha_1 \allowbreak{}\ldots \alpha_r$ denote constants.

Now group (6) contains an excellent infinitesimal transformation, namely $\mathfrak{r}$; its adjoint group is therefore only eight-term and coincides with the adjoint group of (5). It follows that two subgroups $g_1$ and $g_2$ of (6) are conjugate within this group if and only if one can pass into the other by a transformation of group (5); it also follows that $g_1$ and $g_2$ can in any case be conjugate within group (6) only if, first, they both have form (7) or both have form (8), and if, second, the group belonging to $g_1$: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ is conjugate within group (5) with the group belonging to $g_2$: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$.

\Folio{112}{Chapter 6}{lie-III-contents}{\PrintNumber{112}{112}}
This circumstance very substantially facilitates the determination of all subgroups of (6). In (7) and (8) we can in fact from the outset bring the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, by means of a transformation of group (5), to one of the forms given in \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}. If now $\mathfrak{g}_1$ and $\mathfrak{g}_2$ are two distinct groups among those of \mbox{\Go{lie-tg-III-en-Par-27}{§~27}} and as the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ we choose $\mathfrak{g}_1$ on one occasion and $\mathfrak{g}_2$ on the other, we obtain two groups of form (7) which are certainly not conjugate within (6), and likewise two groups of form (8) which are not conjugate to each other. To find all subgroups of (6), we must accordingly proceed as follows.

In (7) and (8) we substitute in succession for $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ the groups of \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}. The groups of the form:
\begin{equation}\tag{7}
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r}
\end{equation}
are then certainly incapable of any further simplification. On the other hand, with every group of the form:
\begin{equation}\tag{8}
\mathfrak{X}_1 f + \alpha_1 \mathfrak{r},\; \ldots,\; \mathfrak{X}_m f + \alpha_m \mathfrak{r}
\end{equation}
we must still investigate separately what values the parameters $\alpha_1 \allowbreak{}\ldots \alpha_m$ can have and whether it is possible to eliminate those among the parameters which remain arbitrary; in eliminating these parameters we need use only those transformations which belong to group (5) and in addition leave invariant the group: $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$.

Thus let $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ be one of the groups of \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}. Then relations of the following form hold:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{m}{}^{\mu} c_{ik\mu} \mathfrak{X}_\mu f \range{i, k = 1 \ldots m}.
\]
On the other hand, we obtain:
\[
(\mathfrak{X}_i f + \alpha_i \mathfrak{r},\; \mathfrak{X}_k f + \alpha_k \mathfrak{r}) = (\mathfrak{X}_i \mathfrak{X}_k),
\]
consequently the infinitesimal transformations (8) will likewise generate an $m$-term group if and only if $\alpha_1 \allowbreak{}\ldots \alpha_m$ satisfy the conditions:
\hypertarget{lie-tg-III-en-Kap-6-Eq-9}{}
\begin{equation}\tag{9}
\sum_{1}^{m}{}^{\mu} c_{ik\mu} \alpha_\mu = 0 \range{i, k = 1 \ldots m}
\end{equation}
If therefore $l$ is the number of mutually independent equations among equations (9), $m - l$ of the $\alpha$ remain completely arbitrary, while the remaining $l$ can be represented as linear homogeneous functions of these $m - l$.

\Folio{113}{Chapter 6}{lie-III-contents}{\PrintNumber{113}{113}}
In particular, one can always arrange matters so that $l$ of the $\alpha$ become zero, while the remaining $m - l$ remain arbitrary. For under the assumptions made, $l$ is also the number of mutually independent infinitesimal transformations among: $(\mathfrak{X}_i \mathfrak{X}_k)$. One can therefore choose $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ so that all $(\mathfrak{X}_i \mathfrak{X}_k)$ can already be linearly deduced from $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_l f$:
\hypertarget{lie-tg-III-en-Kap-6-Eq-10}{}
\begin{equation}\tag{10}
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{l}{}^{\mu} c_{ik\mu} \mathfrak{X}_\mu f \range{i, k = 1 \ldots m},
\end{equation}
but so that the $l$-rowed determinants of the matrix:
\[
\left| \begin{array}{c}
c_{ik1} \ldots c_{ikl} \\
{\scriptstyle (i, k = 1 \ldots m)}
\end{array} \right|
\]
do not all vanish identically. If one does this, it follows from equations (9) that $\alpha_1 \allowbreak{}\ldots \alpha_l$ must all be zero, while $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ remain arbitrary.

In the groups enumerated in \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}, the infinitesimal transformations have always already been chosen in the manner just described.

We now have a group of the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-8p}{}
\begin{equation}\tag{8'}
\mathfrak{X}_1 f \ldots \mathfrak{X}_l f,\; \mathfrak{X}_{l+1} f + \alpha_{l+1} \mathfrak{r},\; \ldots,\; \mathfrak{X}_m f + \alpha_m \mathfrak{r},
\end{equation}
where $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ stand in relations (10), and we still have to investigate how the arbitrary parameters $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ change when one executes upon group $(8')$ the most general transformation contained in (5) under which the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ remains invariant. We wish to explain in detail how this problem can be settled, because the method in question is applicable generally in all similar investigations. In itself, the development of such a general method would not be necessary in the present case, because the circumstances are still very simple here.

First let $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ be the largest continuous subgroup of (5) in which the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ is contained as an invariant subgroup. Under this assumption, according to Vol.~I, p.~262, Proposition 7, the group generated by all $(\mathfrak{X}_\mu \mathfrak{X}_\nu)$, thus in our case the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_l f$, is also invariant in the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$; hence relations of the following form hold:
\hypertarget{lie-tg-III-en-Kap-6-Eq-11}{}
\begin{equation}\tag{11}
(\mathfrak{X}_\lambda \mathfrak{Z}_i) = \sum_{1}^{l}{}^{s} \beta_{\lambda i s} \mathfrak{X}_s f \range{\lambda = 1 \ldots l;\; i = 1 \ldots h}.
\end{equation}
On the other hand, the $(\mathfrak{X}_{l+\mu},\allowbreak{} \mathfrak{Z}_i)$ can be expressed in the following manner:
\Folio{114}{Chapter 6}{lie-III-contents}{\PrintNumber{114}{114}}
\hypertarget{lie-tg-III-en-Kap-6-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{gathered}
(\mathfrak{X}_{l+\mu}, \mathfrak{Z}_i) = \sum_{1}^{l}{}^{s} \beta_{l+\mu,\, i,\, s} \mathfrak{X}_s f + \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \mathfrak{X}_{l+\nu} f \\
\range{\mu = 1 \ldots m - l;\; i = 1 \ldots h}.
\end{gathered}
\right.
\end{equation}
where the $\gamma$ certainly do not all vanish.

Now if we execute upon group $(8')$ one of the infinitesimal transformations $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, each infinitesimal transformation of group $(8')$ passes into an infinitely neighbouring infinitesimal transformation of that group, but the group $(8')$ itself remains invariant. It is otherwise if we execute upon group $(8')$ one of the infinitesimal transformations $\mathfrak{Z}_i f$: in this case group $(8')$ is indeed transformed into a group of the same form, but its parameters $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ undergo infinitely small changes. For if we execute upon $\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r}$ the infinitesimal transformation $\mathfrak{Z}_i f$, according to Vol.~I, p.~141 we obtain an infinitesimal transformation of the form:
\[
\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r} + \delta t\, (\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r},\; \mathfrak{Z}_i f),
\]
which, on omitting the terms dependent on $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_l f$, reads as follows:
\[
\mathfrak{X}_{l+\mu} f + \alpha_{l+\mu} \mathfrak{r} + \delta t \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \mathfrak{X}_{l+\nu} f.
\]
Consequently group $(8')$, upon the execution of $\mathfrak{Z}_i f$, is transformed into an infinitely neighbouring group of the same form, and this new group is generated by the infinitesimal transformations:
\[
\mathfrak{X}_1 f \ldots \mathfrak{X}_l f,\; \mathfrak{X}_{l+\mu} f + (\alpha_{l+\mu} + \delta \alpha_{l+\mu})\mathfrak{r} \range{\mu = 1 \ldots m - l}
\]
where $\delta \alpha_{l+\mu}$ has the following value:
\[
\delta \alpha_{l+\mu} = - \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \alpha_{l+\nu} \mathbin{.} \delta t \range{\mu = 1 \ldots m - l}.
\]
In other words: if we execute upon group $(8')$ the infinitesimal transformation $\mathfrak{Z}_i f$, this has the same effect as if upon the parameters $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ the infinitesimal transformation:
\[
\mathsf{A}_i f = - \sum_{1}^{m-l}{}^{\mu} \left\{ \sum_{1}^{m-l}{}^{\nu} \gamma_{l+\mu,\, i,\, \nu} \alpha_{l+\nu} \right\} \frac{\partial f}{\partial \alpha_{l+\mu}}
\]
were executed.

It is self-evident that the $h$ infinitesimal transformations $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ generate a group. This group indicates in what manner the parameters $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ are transformed when one executes upon group $(8')$ the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$; it is therefore visibly meroedrically isomorphic with this latter group.

\Folio{115}{Chapter 6}{lie-III-contents}{\PrintNumber{115}{115}}
It is now easy to decide under what conditions two groups of form $(8')$ are similar to each other by a transformation of the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$.

In order to be able to express ourselves more conveniently, we interpret $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$ as rectangular coordinates in an $(m - l)$-times extended space $R_{m-l}$, so that each group $(8')$ is represented by a point of this space, and conversely each point of the $R_{m-l}$ lying at a finite distance is the image of a group of form $(8')$. We imagine the points of the $R_{m-l}$ transformed by the group $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$, and imagine all the smallest manifolds invariant under this group determined (see Vol.~I, p.~225); only executable operations are required for this, since the group $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ is linear and homogeneous. Two groups of form $(8')$ are now evidently similar under a transformation of the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ if and only if their image-points in the $R_{m-l}$ lie on one and the same smallest invariant manifold.

If one wishes to make a selection among groups $(8')$ so that of all groups $(8')$ which are similar to one another by transformations of the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f,\; \mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ only one is given on each occasion as a representative, one can now also do this without difficulty. One need only choose a point on every smallest invariant manifold of the $R_{m-l}$ which does not lie entirely at infinity; the groups $(8')$ whose images are these points then fulfil the stated requirement.

Lastly, the case must still be mentioned in which the largest subgroup of (5) containing the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ as an invariant subgroup is not continuous but consists of several discrete families of transformations. If this case arises, it may very well happen that some of the groups $(8')$ selected according to the instructions just given are similar by transformations of group (5). One will have to investigate separately in each case whether anything of the sort occurs.

In order to illustrate the above general developments by an example, we choose as group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ the group VI, B, 1 of \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}. The question is which of the groups of the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-13}{}
\begin{equation}\tag{13}
\mathfrak{p} + \alpha_1 \mathfrak{r},\; \mathfrak{q} + \alpha_2 \mathfrak{r}
\end{equation}
are conjugate within group (6).

\Folio{116}{Chapter 6}{lie-III-contents}{\PrintNumber{116}{116}}
The infinitesimal transformations (13) always generate a two-term group, whatever values the parameters $\alpha_1$ and $\alpha_2$ may have.

According to the rules laid down above, we now first have to seek the largest subgroup of (5) in which the group $\mathfrak{p},\allowbreak{} \mathfrak{q}$ is invariant; this subgroup is six-term and reads as follows:
\[
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}.
\]
Next, we have to set up in $\alpha_1$ and $\alpha_2$ the group $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$; in our case this is four-term and has the form:
\[
-\alpha_2 \frac{\partial f}{\partial \alpha_1},\; -\alpha_1 \frac{\partial f}{\partial \alpha_1} + \alpha_2 \frac{\partial f}{\partial \alpha_2},\; -\alpha_1 \frac{\partial f}{\partial \alpha_2},\; -\alpha_1 \frac{\partial f}{\partial \alpha_1} - \alpha_2 \frac{\partial f}{\partial \alpha_2},
\]
it leaves the point $\alpha_1 = \alpha_2 = 0$ invariant, but no other point figure lying at a finite distance.
Accordingly, every group of form (13) is conjugate within group (6) either with the group $\mathfrak{p},\allowbreak{} \mathfrak{q}$ or with the group $\mathfrak{p},\allowbreak{} \mathfrak{q} + \mathfrak{r}$.

In this way we can now determine all subgroups of group (6) and bring them to simple normal forms. We suppress the calculations required for this, which present no difficulty whatsoever, and in the following paragraph collect at once the linear homogeneous groups in $x, y, z$, which according to \mbox{\Go{lie-tg-III-en-S-111}{p.~111}} can be written down immediately as soon as all subgroups of group (6) are known. In doing so we use for $xp + yq + zr$ the abbreviation introduced on \mbox{\Go{lie-tg-III-en-S-110}{p.~110}}: $U$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{30}

\begin{center}\emphasis{Table of All Linear Homogeneous Groups in Three Variables.}\end{center}

\begin{center}I.\end{center}
\begin{gather*}
\boxed{zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; xr,\; yr,\; zr} \\[4pt]
\boxed{zp,\; zq,\; xq,\; xp - yq,\; yp,\; xr,\; yr,\; xp - zr}\ .
\end{gather*}

\begin{center}II.\end{center}
\begin{gather*}
\boxed{zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp + yq + \alpha U} \quad \boxed{zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; zr} \\[4pt]
\boxed{zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + \alpha U} \quad \boxed{zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr}\ .
\end{gather*}

\Folio{117}{Chapter 6}{lie-III-contents}{\PrintNumber{117}{117}}
\begin{center}
III.
\end{center}
\begin{gather*}
\boxed{zp, zq, xq, xp - yq, yp} \qquad \boxed{zp, zq, xq, xp - yq, yp, U} \\[4pt]
\boxed{zp, zq, xq, xr, xp - zr} \qquad \boxed{zp, zq, xq, xr, xp - zr, U} \\[4pt]
\boxed{zp, zq, xq, xp + \alpha U, yq + \beta U} \qquad \boxed{zp, zq, xq, xp, yq, zr}\ .
\end{gather*}

\begin{center}
IV.
\end{center}
\begin{gather*}
\boxed{zp, zq, xp + \alpha U, yq + \beta U} \qquad \boxed{zp, zq, xp, yq, zr} \\[4pt]
\boxed{zq, xq, xp + \alpha U, yq + \beta U} \qquad \boxed{zq, xq, xp, yq, zr} \\[4pt]
\boxed{zp, zq, xq, axp + cyq + \alpha U} \qquad \boxed{zp, zq, xq + U, xp + yq + \alpha U} \\[4pt]
\boxed{zp + U, zq, xq, yq + \alpha U} \qquad \boxed{zp, zq, xq, axp + cyq, U} \\[4pt]
\boxed{xq, xp - yq, yp, xp + yq + \alpha U} \qquad \boxed{xq, yp, xp, yq, zr}\ .
\end{gather*}

\begin{center}
V.
\end{center}
\begin{gather*}
\boxed{zp + xq, yq - zr, xr + yp} \qquad \boxed{zp + xq, yq - zr, xr + yp, U} \\[4pt]
\boxed{xq, xp - yq, yp} \qquad \boxed{xq, xp - yq, yp, U} \\[4pt]
\boxed{zp, zq, axp + cyq + \alpha U} \qquad \boxed{zp, zq + U, xp + \alpha U} \\[4pt]
\boxed{zp, zq, axp + cyq, U} \\[4pt]
\boxed{zq, xq, axp + cyq + \alpha U} \qquad \boxed{zq, xq + U, xp + yq + \alpha U} \\[4pt]
\boxed{zq, xq, axp + cyq, U} \\[4pt]
\boxed{zq, xp + \alpha U, yq + \beta U} \qquad \boxed{zq, xp, yq, zr} \\[4pt]
\boxed{zq, xq, zp} \qquad \boxed{zq, xq + U, zp + U} \qquad \boxed{zq, xq + U, zp}
\end{gather*}
\Folio{118}{Chapter 6}{lie-III-contents}{\PrintNumber{118}{118}}
\begin{gather*}
\boxed{zq, xq, zp + U} \qquad \boxed{zq, xq, zp, U} \\[4pt]
\boxed{zq, zp + xq, yq - zr + \alpha U} \qquad \boxed{zq, zp + xq, yq - zr, U} \\[4pt]
\boxed{zq, xq, zp + yq + \alpha U} \qquad \boxed{zq, xq, zp + yq, U} \\[4pt]
\boxed{zp, zq, xp + (x + y)q + \alpha U} \qquad \boxed{zp, zq, xp + (x + y)q, U}\ .
\end{gather*}

\begin{center}
VI.
\end{center}
\begin{gather*}
\boxed{zq, axp + cyq + \alpha U} \quad \boxed{zq + U, xp + \alpha U} \quad \boxed{zq, axp + cyq, U} \\[4pt]
\boxed{zq, zp + yq + \alpha U} \qquad \boxed{zq, zp + yq, U} \\[4pt]
\boxed{zq, xp + (x + y)q + \alpha U} \qquad \boxed{zq, xp + (x + y)q, U} \\[4pt]
\boxed{zp + xq, yq - zr + \alpha U} \qquad \boxed{zp + xq, yq - zr, U}
\end{gather*}

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\begin{gather*}
\boxed{zp, zq} \qquad \boxed{zp, zq + U} \qquad \boxed{zp, zq, U} \\[4pt]
\boxed{zq, xq} \qquad \boxed{zq, xq + U} \qquad \boxed{zq, xq, U} \\[4pt]
\boxed{zq, zp + xq} \quad \boxed{zq + U, zp + xq + \alpha U} \quad \boxed{zq, zp + xq + U} \\[4pt]
\boxed{zq, zp + xq, U} \\[4pt]
\boxed{zq, xp + \alpha U} \qquad \boxed{zq + U, xp + \alpha U} \\[4pt]
\boxed{zq, xp, U} \\[4pt]
\boxed{xp + \alpha U, yq + \beta U} \qquad \boxed{xp, yq, zr}\ .
\end{gather*}

\Folio{119}{Chapter 6}{lie-III-contents}{\PrintNumber{119}{119}}
\begin{center}
VII.
\end{center}
\begin{gather*}
\boxed{\begin{gathered}
xp + cyq + \alpha U \\[-2pt]
{\scriptstyle (c \neq 0, 1)}
\end{gathered}} \quad
\boxed{\begin{gathered}
xp + cyq, U \\[-2pt]
{\scriptstyle (c \neq 0, 1)}
\end{gathered}} \quad
\boxed{zp + yq + \alpha U} \quad
\boxed{zp + yq, U} \\[4pt]
\boxed{zp + xq} \quad \boxed{zp + xq + U} \quad \boxed{zp + xq, U} \quad \boxed{yq + \alpha U} \quad \boxed{yq, U} \\[4pt]
\boxed{zq} \qquad \boxed{zq + U} \qquad \boxed{zq, U}\ .
\end{gather*}

\begin{center}
VIII.
\end{center}
\[
\boxed{U}\ .
\]

In this table it is to be noted that the two parameters $a$ and $c$, which occur in several groups, may never vanish simultaneously, for it is always only the ratio of these two parameters that matters, and not their absolute numerical values.

Further, note that we have not arranged the linear homogeneous groups according to their number of terms; instead, the arrangement is such that under each number all those linear homogeneous groups are collected which transform the $\infty^2$ straight lines through the point $x = y = z = 0$ by a projective group with the same number of terms. This arrangement recommends itself for various reasons, notably with regard to the possible use of the linear homogeneous groups for the classification of the groups of the space $x, y, z$ (see Vol.~I, Chap.~28).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{31}

We wish still to mention in a few words another method by which all subgroups of the group:
\begin{equation}\tag{6}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{h}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q},\; \mathfrak{r}
\end{equation}
are determined.

For one can also divide the subgroups of (6) into such as are at the same time subgroups of the group:
\begin{equation}\tag{5}
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{y}\mathfrak{p},\; \mathfrak{x}\mathfrak{q},\; \mathfrak{y}\mathfrak{q},\; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{y}\mathfrak{p} + \mathfrak{y}^2\mathfrak{q}
\end{equation}
and such as are not. We know all subgroups of the first kind from \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}, hence only those of the second kind remain to be determined.

If $g_{m+1}$ is an $(m + 1)$-term subgroup of (6), $g_{m+1}$ contains $m + 1$ independent infinitesimal transformations of the form:
\Folio{120}{Chapter 6}{lie-III-contents}{\PrintNumber{120}{120}}\[
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r} + \mathfrak{Z}f,
\]
where $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}f$ belong to group (5). Now one sees immediately that $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ themselves generate an $m$-term subgroup of (5), and specifically one which is contained in $g_{m+1}$ as an invariant subgroup. If we therefore again understand by $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ the largest subgroup of (5) in which the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ is invariant, $g_{m+1}$ necessarily has the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-14}{}
\begin{equation}\tag{14}
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\; \mathfrak{r} + \alpha_1 \mathfrak{Z}_1 f + \cdots + \alpha_h \mathfrak{Z}_h f,
\end{equation}
where the $\alpha$ denote parameters.

We may now evidently assume from the outset that the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ already possesses one of the forms of \mbox{\Go{lie-tg-III-en-Par-27}{§~27}}. The question then is only to go through these various forms of the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$ in succession and in each individual case to eliminate as many as possible of the parameters $\alpha_1 \allowbreak{}\ldots \alpha_h$ by transformations of the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$.

If we execute the infinitesimal transformation $\mathfrak{Z}_k f$ upon group (14), it takes the form:
\hypertarget{lie-tg-III-en-Kap-6-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
\mathfrak{X}_\mu f + \delta t(\mathfrak{X}_\mu \mathfrak{Z}_k),\quad \mathfrak{r} + \sum_{1}^{h}{}^{i} \alpha_i \mathfrak{Z}_i f + \delta t \left(\mathfrak{r} + \sum_{1}^{h}{}^{i} \alpha_i \mathfrak{Z}_i f,\; \mathfrak{Z}_k f\right) \\
\range{\mu = 1 \ldots m}.
\end{gathered}
\right.
\end{equation}
Under the assumptions made, however, relations of the following form hold:
\begin{align*}
(\mathfrak{X}_\mu \mathfrak{Z}_k) &= \sum_{1}^{m}{}^{\nu} \varrho_{\mu k \nu} \mathfrak{X}_\nu f \\
(\mathfrak{Z}_i \mathfrak{Z}_k) &= \sum_{1}^{h}{}^{s} \gamma_{iks} \mathfrak{Z}_s f + \sum_{1}^{m}{}^{\nu} \beta_{ik\nu} \mathfrak{X}_\nu f,
\end{align*}
thus group (15) reads as follows:
\[
\mathfrak{X}_1 f \ldots \mathfrak{X}_m f,\quad \mathfrak{r} + \sum_{1}^{h}{}^{i} \left\{\alpha_i + \delta t \sum_{1}^{h}{}^{s} \gamma_{ski} \alpha_s\right\} \mathfrak{Z}_i f;
\]
it has the same form as group (14), but its parameters differ from those of group (14) by the infinitely small quantities:
\[
\delta \alpha_i = \delta t \mathbin{.} \sum_{1}^{h}{}^{s} \gamma_{ski} \alpha_s \range{i = 1 \ldots h}.
\]
From this we conclude as follows:

If the most general transformation of the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$ is executed upon group (14), the parameters $\alpha_1 \allowbreak{}\ldots \alpha_h$ are transformed by the group:
\Folio{121}{Chapter 6}{lie-III-contents}{\PrintNumber{121}{121}}\[
\mathsf{A}_k f = \sum_{1}^{h}{}^{i} \left\{\sum_{1}^{h}{}^{s} \gamma_{ski} \alpha_s\right\} \frac{\partial f}{\partial \alpha_i} \range{k = 1 \ldots h}
\]
which is meroedrically isomorphic with the group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_m f$, $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_h f$.

The question of how many of the parameters $\alpha_1 \allowbreak{}\ldots \alpha_h$ can be eliminated from group (14) is thereby reduced to the determination of all smallest manifolds which the group $\mathsf{A}_1 f \allowbreak{}\ldots \mathsf{A}_h f$ leaves invariant in the $h$-times extended space $\alpha_1 \allowbreak{}\ldots \alpha_h$.

We shall content ourselves with these indications. It should still be mentioned that the method just explained for determining all subgroups of group (6) yields these subgroups arranged according to their number of terms. In general this new method is less convenient than that of \mbox{\Go{lie-tg-III-en-Par-29}{§~29}}; it is particularly inconvenient when the number $m$ has the value $1$.

The two methods explained here for determining all linear homogeneous groups in three variables were already given by \name{Lie} in his Archive in 1884\EDNote{fn16}{121}{*)}{The memoir in question, already cited on pp.~29 and 81, is in the first issue of the tenth volume, which appeared at the end of 1884. The year 1885 given on pp.~29 and 81 is to be corrected accordingly.}.

\begin{center}\rule{2cm}{0.4pt}\end{center}

\par\Needspace{14\baselineskip}
\Folio{122}{Chapter 7}{lie-III-contents}{\PrintNumber{122}{122}}
\LieAbtheilung{lie-tg-III-en}{II}{The Finite Continuous Groups of Ordinary Space.}{Part II. The Finite Continuous Groups of Ordinary Space.}

If we wished to determine all finite continuous groups of ordinary triply extended space in the same manner as for the plane, we would require quite a disproportionate amount of space. We shall therefore set up all the primitive groups of ordinary space, for knowledge of these is visibly of the greatest importance; the imprimitive groups, on the other hand, we divide into three categories, of which we treat the first two exhaustively, while with the third we only briefly indicate how the groups belonging to it can be found.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{7}{Determination of All Primitive Groups of Triply Extended Space.}{Chapter 7. Determination of All Primitive Groups of Triply Extended Space.}

Some of the groups designated in the heading can be specified immediately on the basis of developments in the first two volumes; only a few of the primitive groups of triply extended space require new investigations to determine them. In these investigations, contrary to our usual practice, we shall assume that \name{Monge}'s theory of integration of partial differential equations of the first order in three variables is known at least in part. We do so for two reasons, first because the method developed with the help of Monge's theory is in itself extremely instructive and second because we wish to avoid repetitions. For in a later chapter we shall carry out certain investigations for $n$-times extended space which in the case $n = 3$ yield immediately the primitive groups of triply extended space under consideration here; we shall then use the method developed in Chap.~28 of Vol.~I
\Folio{123}{Chapter 7}{lie-III-contents}{\PrintNumber{123}{123}}and therefore now prefer a different method\EDNote{fn17}{123}{*)}{Lie has already set forth the substance of the developments of the present chapter in Vol.~X of his Norwegian Archive, on pp.~124 ff. (Kristiania 1884).}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{32}

If the $m$-term group $G_m$ of the space $x, y, z$ is primitive, it is according to Vol.~I, p.~221, also transitive; it therefore contains exactly $m - 3$ independent infinitesimal transformations which leave an arbitrarily chosen point $x_0, y_0, z_0$ in general position invariant. These $m - 3$ infinitesimal transformations generate an $(m - 3)$-term subgroup $G_{m-3}$ of the $G_m$ (loc. cit., p.~205, Proposition 2)
and have the form:
\begin{gather*}
\begin{aligned}
Y_k f ={} &\{\lambda_{k1}(x - x_0) + \lambda_{k2}(y - y_0) + \lambda_{k3}(z - z_0)\} p +{} \\
&+ \{\mu_{k1}(x - x_0) + \mu_{k2}(y - y_0) + \mu_{k3}(z - z_0)\} q +{} \\
&+ \{\nu_{k1}(x - x_0) + \nu_{k2}(y - y_0) + \nu_{k3}(z - z_0)\} r + \cdots
\end{aligned} \\
\range{k = 1 \ldots m - 3},
\end{gather*}
where the omitted terms in $x - x_0$, $y - y_0$, $z - z_0$ are of the second and higher orders.

As we saw in Vol.~I, pp.~599 ff., the $m - 3$ infinitesimal transformations:
\begin{gather*}
\mathfrak{Y}_k f = (\lambda_{k1} x' + \lambda_{k2} y' + \lambda_{k3} z') p' + (\mu_{k1} x' + \mu_{k2} y' + \mu_{k3} z') q' +{} \\
+ (\nu_{k1} x' + \nu_{k2} y' + \nu_{k3} z') r' \\
\range{k = 1 \ldots m - 3}
\end{gather*}
in the variables $x', y'\; z'$ also generate a group $\mathfrak{G}$.
This group, which is linear and homogeneous and isomorphic with the $G_{m-3}$, has a very simple meaning. For we can regard (loc. cit., p.~600) $x', y', z'$ as homogeneous coordinates of the $\infty^2$ directions through the point $x_0, y_0, z_0$; group $\mathfrak{G}$ then indicates in what manner these $\infty^2$ directions are transformed under group $G_{m-3}$. We wish further to emphasize particularly that $\mathfrak{G}$ is completely determined by the terms of the first order in the series expansions of $Y_1 f \allowbreak{}\ldots Y_{m-3} f$, and that conversely one can immediately write down the terms of the first order in the series expansion of the general infinitesimal transformation of $G_{m-3}$ if one knows the infinitesimal transformations of $\mathfrak{G}$.

The group $\mathfrak{G}$ transforms the doubly extended manifold of directions through the point $x_0, y_0, z_0$ projectively, so according to \mbox{\Go{lie-tg-III-en-Thm-7}{Theorem~7}}, \mbox{\Go{lie-tg-III-en-S-94}{p.~94}}, four cases are conceivable:

\Folio{124}{Chapter 7}{lie-III-contents}{\PrintNumber{124}{124}}
1) $\mathfrak{G}$ transforms the $\infty^2$ directions in question in the most general manner, that is, by an eight-term group.

2) $\mathfrak{G}$ transforms these directions by a three-term group, specifically the most general group which leaves invariant a certain nondegenerate cone of directions of the second degree.

3) $\mathfrak{G}$ leaves at rest a plane pencil of $\infty^1$ directions through the point $x_0, y_0, z_0$, but no individual direction through this point.

4) $\mathfrak{G}$ leaves at least one direction through the point $x_0, y_0, z_0$ at rest.

The last case is excluded here. For if $\mathfrak{G}$ left a direction through the point $x_0, y_0, z_0$ invariant, there would evidently be a simultaneous system of ordinary differential equations:
\[
\frac{dx}{\alpha(x, y, z)} = \frac{dy}{\beta(x, y, z)} = \frac{dz}{\gamma(x, y, z)},
\]
which would remain invariant under our $G_m$; the $G_m$ would therefore, contrary to our assumption, be imprimitive.

Of the remaining three cases, the first is settled by the developments of Chap.~29 in Vol.~I. For if $\mathfrak{G}$ transforms the $\infty^2$ directions through the point $x_0, y_0, z_0$ in the most general manner, then according to the chapter cited the group $G_m$ is similar by a point transformation either to the general projective group:
\[
\text{[1]} \quad \boxed{\begin{gathered}
p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr \\
x^2 p + xyq + xzr,\; xyp + y^2 q + yzr,\; xzp + yzq + z^2 r
\end{gathered}}
\]
or to the general linear group:
\[
\text{[2]} \quad \boxed{p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr;\; yr,\; zr}
\]
or, finally, to the special linear group:
\[
\text{[3]} \quad \boxed{p,\; q,\; r,\; xq,\; xp - yq,\; yp,\; zp,\; zq,\; xp - zr,\; xr,\; yr}
\]
of the space $x, y, z$.

We come to the third case, in which $\mathfrak{G}$ leaves invariant a plane pencil of $\infty^1$ directions through the point $x_0, y_0, z_0$. Since $x_0, y_0, z_0$ is a point in general position, we can conclude that under group $G_m$ in this case, generally, a plane pencil of $\infty^1$ directions passing through each point in general position is invariantly linked to that point; consequently there exists a certain Pfaffian equation:
\Folio{125}{Chapter 7}{lie-III-contents}{\PrintNumber{125}{125}}
\hypertarget{lie-tg-III-en-Kap-7-Eq-1}{}
\begin{equation}\tag{1}
\alpha(x, y, z)\, dx + \beta(x, y, z)\, dy + \gamma(x, y, z)\, dz = 0,
\end{equation}
which remains invariant under our $G_m$. This total equation must not be integrable, for if it possessed an integral $\varphi(x, y, z)$, the family of $\infty^1$ surfaces $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ would remain invariant under the $G_m$; our $G_m$ would thus be imprimitive. But if equation (1) is not integrable, then, as we may presumably assume to be known, it can be brought by introducing new variables $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ to the form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-2}{}
\begin{equation}\tag{2}
d\mathfrak{z} - \mathfrak{y}\, d\mathfrak{x} = 0
\end{equation}
upon introducing these new variables $G_m$ then passes into a group $\mathfrak{G}_m$ which leaves (2) invariant and can consequently also be regarded as an $r$-term group of contact transformations of the
plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. The problem now, therefore, is to find all contact transformation groups of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ which as groups of point transformations of the space $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ are primitive.

According to Vol.~II, p.~394, every reducible group of contact transformations of the plane yields an imprimitive group of space. On the other hand (loc. cit., Theorem 73, p.~445), among the irreducible contact transformation groups of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ only the ten-term ones are primitive as groups of space $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$, whereas the six- and seven-term ones are also imprimitive. Now since every ten-term irreducible contact transformation group of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ as a group of space $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{y}$ can be transferred by a point transformation of this space into the ten-term projective group of a linear complex (loc. cit., Theorem 74, p.~449), the following result is obtained:

If an $m$-term group of the space $x, y, z$ is primitive and if furthermore, when a point in general position is fixed, the $\infty^2$ directions through that point are transformed in such a way that a plane pencil of $\infty^1$ directions remains invariant, then $m = 10$ and the group in question is similar by a point transformation to the ten-term projective group:
\[
\text{[4]} \quad \boxed{\begin{gathered}
p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp,\; xp + yq + 2zr \\
zp - y(xp + yq + zr),\; zq + x(xp + yq + zr) \\
z(xp + yq + zr)
\end{gathered}}
\]
which leaves the linear complex:
\[
dz + x\, dy - y\, dx = 0
\]
invariant.

\par\Needspace{5\baselineskip}
\Folio{126}{Chapter 7}{lie-III-contents}{\PrintNumber{126}{126}}
\LiePar{lie-tg-III-en}{33}

We still have to settle the second of the four cases distinguished above. Thus we now seek all primitive groups of the space $x, y, z$ with the property that when a point in general position is fixed, the $\infty^2$ directions through this point are transformed by a three-term group, specifically the most general group which leaves a certain nondegenerate cone of the second degree invariant.

A group $G_m$ of the constitution required here visibly contains at least six parameters and in addition leaves an equation of the second degree of the form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-3}{}
\begin{equation}\tag{3}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\, dy + 2\alpha_{13} dx\, dz + 2\alpha_{23} dy\, dz = 0
\end{equation}
invariant, where the nine coefficients $\alpha_{ik} = \alpha_{ki}$ are functions of $x, y, z$ whose determinant certainly does not vanish identically. Together with equation (3), a partial differential equation of the first order and second degree also remains invariant under our $G_m$, namely the following:
\hypertarget{lie-tg-III-en-Kap-7-Eq-4}{}
\begin{equation}\tag{4}
\begin{vmatrix}
0 & \frac{\partial z}{\partial x} & \frac{\partial z}{\partial y} & -1 \\[6pt]
\frac{\partial z}{\partial x} & \alpha_{11} & \alpha_{12} & a_{13} \\[6pt]
\frac{\partial z}{\partial y} & \alpha_{21} & \alpha_{22} & \alpha_{23} \\[6pt]
-1 & \alpha_{31} & \alpha_{32} & \alpha_{33}
\end{vmatrix} = 0;
\end{equation}
it is obtained by seeking the locus of all surface elements:
\[
x,\; y,\; z,\; \frac{\partial z}{\partial x},\; \frac{\partial z}{\partial y}
\]
of the space $x, y, z$ whose plane touches the cone of directions of the second degree associated with their point (cf. Vol.~II, pp.~71 ff.).

We now assume Monge's theory of integration of partial differential equations of the first order to be known.

According to Monge, $\infty^3$ curves, its characteristics, belong to the partial differential equation (4) of the first order. Through each point of space there pass $\infty^1$ of these characteristics, which associate with the point exactly the same cone of directions of the second degree as does equation (3). The totality of all $\infty^3$ characteristics remains invariant together with (4) and hence, like (4), admits group $G_m$.

\Folio{127}{Chapter 7}{lie-III-contents}{\PrintNumber{127}{127}}
If we represent the $\infty^3$ characteristics as points in a new space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ of three dimensions, we obtain in this new space a group $\mathfrak{G}_m$ holoedrically isomorphic with $G_m$, which indicates how the $\infty^3$ characteristics of (4) are permuted among themselves under the $G_m$. The reason why $\mathfrak{G}_m$ is holoedrically isomorphic with $G_m$ is that every point transformation of the space $x, y, z$ which leaves all $\infty^3$ characteristics at rest must at the same time leave all points $x, y, z$ fixed, and thus coincides with the identity transformation. Under this $\mathfrak{G}_m$ a certain non-integrable Pfaffian equation:
\hypertarget{lie-tg-III-en-Kap-7-Eq-5}{}
\begin{equation}\tag{5}
\lambda(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\, d\mathfrak{x} + \mu(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\, d\mathfrak{y} + \nu(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\, d\mathfrak{z} = 0
\end{equation}
remains invariant, expressing that the two infinitely neighbouring characteristics $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ and $\mathfrak{x} + d\mathfrak{x},\allowbreak{} \mathfrak{y} + d\mathfrak{y},\allowbreak{} \mathfrak{z} + d\mathfrak{z}$ of differential equation (4) intersect in one point. Now since through every point of the space $x, y, z$ there pass $\infty^1$ characteristics, there evidently correspond to the $\infty^3$ points of the space $x, y, z$, in the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$, $\infty^3$ curves, which all satisfy Pfaffian equation (5) and whose totality likewise remains invariant under the $\mathfrak{G}_m$.

For simplicity we wish from the outset to imagine the variables $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ chosen in such a way that Pfaffian equation (5) takes the form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-6}{}
\begin{equation}\tag{6}
d\mathfrak{z} - \mathfrak{y}\, d\mathfrak{x} = 0
\end{equation}
\,---\,which is always possible. The group $\mathfrak{G}_m$ can then also be regarded as a group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. Similarly, the $\infty^3$ curves of the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ which correspond to the $\infty^3$ points of the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$
can be regarded as curves of the plane, for to every curve of the space $x, y, z$ which satisfies Pfaffian equation (6)
there corresponds a quite definite element-$M_1$ of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ (see Vol.~II, pp.~393 f.); hence the aforementioned $\infty^3$ curves of the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ correspond to $\infty^3$ element-$M_1$ and accordingly to $\infty^3$ curves of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. We see from this that our $\mathfrak{G}_m$, regarded as a group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$, leaves invariant a family of $\infty^3$ plane curves:
\hypertarget{lie-tg-III-en-Kap-7-Eq-7}{}
\begin{equation}\tag{7}
\Omega(\mathfrak{x}, \mathfrak{z};\; x, y, z) = 0
\end{equation}
we call the three parameters of this family of curves $x, y, z$, because with each point of the space $x, y, z$ there is associated a curve of family (7). Finally, it should still be mentioned that equation (3) has a very simple meaning for family (7); for it is evidently the condition that the two
\Folio{128}{Chapter 7}{lie-III-contents}{\PrintNumber{128}{128}}infinitely neighbouring curves $x, y, z$ and $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ of family (7) touch each other.

The considerations just carried out immediately yield a method for determining all primitive groups of the space $x, y, z$ which leave invariant an equation (3) with nonvanishing determinant\EDNote{fn18}{128}{*)}{Incidentally, the method explained here can also be used to determine all non-linear partial differential equations of the first order:
\[
V\left(x, y, z, \frac{\partial z}{\partial x}, \frac{\partial z}{\partial y}\right) = 0
\]
which admit a finite continuous group of point transformations of space. Every finite continuous group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ which leaves an ordinary differential equation of the third order between $\mathfrak{x}$ and $\mathfrak{z}$ invariant yields such a group of the space $x, y, z$, and in this way one finds them all, as Lie has shown in his Archive (Vol.~X). Since Lie had determined not only all groups of the plane, but also all associated invariant differential equations, carrying out this idea required only certain calculations. These were carried out at Lie's suggestion by de Tannenberg in his thesis (see Ann. de la Fac. de Toulouse 1891). It turned out that there are seven different types of non-linear partial differential equations of the first order which admit a group of point transformations with at least four parameters. M. de Tannenberg, whose work is distinguished by its excellent exposition, obtained in this connection the beautiful result that with a suitable choice of the variables the tangents to the characteristics of the differential equations in question form line complexes.}.

For, as we have seen, to every $m$-term group $G_m$ of the constitution required there corresponds a certain $m$-term group $\mathfrak{G}_m$ of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$, and this group $\mathfrak{G}_m$ leaves invariant a family of $\infty^3$ curves of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. Now since group $G_m$ contains at least six parameters according to \mbox{\Go{lie-tg-III-en-S-126}{p.~126}}, we have to proceed as follows:

We first determine all groups of contact transformations of the plane which have at least six parameters and leave at least one family of $\infty^3$ curves of this plane invariant. If $\mathfrak{G}$ is one of the groups in question and if:
\hypertarget{lie-tg-III-en-Kap-7-Eq-8}{}
\begin{equation}\tag{8}
\Phi(\mathfrak{x}, \mathfrak{z};\; x, y, z) = 0
\end{equation}
with the three parameters $x, y, z$ is a family of $\infty^3$ curves invariant under $\mathfrak{G}$, we set up the condition:
\hypertarget{lie-tg-III-en-Kap-7-Eq-9}{}
\begin{equation}\tag{9}
\Psi(x, y, z, dx, dy, dz) = 0
\end{equation}
for two infinitely neighbouring curves of family (8) to touch each other. If condition (9) does not have form (3), i.e. if $\Psi$ cannot be so chosen that it becomes an entire homogeneous function of the second
\Folio{129}{Chapter 7}{lie-III-contents}{\PrintNumber{129}{129}}degree in $dx, dy, dz$, the family of curves (8) certainly leads to no group of the desired constitution. If, on the other hand, (9) possesses form (3), we determine, following the instructions of Vol.~I, Chap.~23, the group $G$ by which the parameters $x, y, z$ of family (8) are transformed under group $\mathfrak{G}$. $G$ is then a group of the desired constitution if it is primitive\,---\,but that can easily be decided.

In this way we treat in succession every group $\mathfrak{G}$ of contact transformations of the constitution defined above and every family of $\infty^3$ curves invariant under such a group; the primitive ones among the groups $G$ which we thereby find are then the only primitive groups of the space $x, y, z$ which leave an equation of the form (3) invariant.

We wish now actually to carry out the method just described; first we settle the case in which group $\mathfrak{G}$ is reducible, and then the case in which it is irreducible.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{34}

According to Vol.~II, p.~376, every reducible group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ can be transferred by a contact transformation into a group of point transformations of this plane. But we have enumerated on pp.~71 ff. all groups of point transformations of the plane. We must therefore first seek among these groups all those which leave a family of $\infty^3$ curves of the plane invariant while containing at least six parameters.

The general projective group of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ leaves no family of $\infty^3$ curves invariant, for every curve of such a family would have to admit $\infty^5$ collineations and thus (see \mbox{\Go{lie-tg-III-en-S-88}{p.~88}}, Proposition 2) be a straight line, but there are altogether only $\infty^2$ straight lines.

Nor does the general linear group:
\[
\mathfrak{p}, \; \mathfrak{r}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{z}\mathfrak{p}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}
\]
of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ leave any family of $\infty^3$ curves invariant. For every curve of such a family would have to admit $\infty^3$ collineations under which the infinitely far straight line would remain invariant at the same time; the family could therefore certainly not consist of conic sections, but only of straight lines, and this, as has just been shown, is excluded.

In the same way it turns out that the group:
\[
\mathfrak{p}, \; \mathfrak{r}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{p} + \mathfrak{x}\mathfrak{z}\mathfrak{r}
\]
\Folio{130}{Chapter 7}{lie-III-contents}{\PrintNumber{130}{130}}likewise leaves no family of $\infty^3$ curves invariant, for this group consists of all collineations under which the infinitely far point of the $\mathfrak{x}$-axis remains at rest.

Finally, it is still to be noted that a family of $\infty^3$ curves of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ can never admit four independent infinitesimal transformations of the form:
\[
\Phi_1(\mathfrak{x})\mathfrak{r}, \quad \Phi_2(\mathfrak{x})\mathfrak{r}, \quad \Phi_3(\mathfrak{x})\mathfrak{r}, \quad \Phi_4(\mathfrak{x})\mathfrak{r}
\]
For if a family of curves which remains invariant under these four infinitesimal transformations contains the curve $\mathfrak{z} = f(\mathfrak{x})$, it at the same time contains the $\infty^4$ curves:
\[
\mathfrak{z} = f(\mathfrak{x}) + a_1 \Phi_1(\mathfrak{x}) + a_2 \Phi_2(\mathfrak{x}) + a_3 \Phi_3(\mathfrak{x}) + a_4 \Phi_4(\mathfrak{x}),
\]
where the $a$ denote arbitrary constants.

Among the groups enumerated on pp.~71 ff., only four now remain which contain more than five parameters, namely the following:
\hypertarget{lie-tg-III-en-Kap-7-Eq-A}{}
\begin{gather}
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p} \tag{A} \\
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p} + \mathfrak{z}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{p} + 2\mathfrak{x}\mathfrak{z}\mathfrak{r} \tag{B} \\
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{p} + 2\mathfrak{x}\mathfrak{z}\mathfrak{r} \tag{C} \\
\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{z}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}^2\mathfrak{p}. \tag{D}
\end{gather}

We first seek all families of $\infty^3$ curves which remain invariant under one of the first three groups.

If $\mathfrak{z} = f(\mathfrak{x})$ is any definite curve belonging to such an invariant family, then there necessarily belong to the family also all curves which one obtains from $\mathfrak{z} = f(\mathfrak{x})$ by executing the one-term groups $\mathfrak{r},\allowbreak{} \mathfrak{x}\mathfrak{r},\allowbreak{} \mathfrak{x}^2\mathfrak{r}$; the family in question therefore has the form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-10}{}
\begin{equation}\tag{10}
\mathfrak{z} = f(\mathfrak{x}) + a + b\mathfrak{x} + c\mathfrak{x}^2,
\end{equation}
where $a, b, c$ are arbitrary parameters which naturally do not occur in the function $f(\mathfrak{x})$. Now our family must still also admit the infinitesimal transformation $\mathfrak{p}$; therefore with curve (10) the infinitely neighbouring curve:
\[
\mathfrak{z} = f(\mathfrak{x}) + a + b\mathfrak{x} + c\mathfrak{x}^2 + \delta t \{f'(\mathfrak{x}) + b + 2c\mathfrak{x}\}
\]
must always belong to the family. Accordingly:
\[
f'(\mathfrak{x}) = \mu + 2\nu\mathfrak{x} + 3\varrho\mathfrak{x}^2
\]
and:
\[
f(\mathfrak{x}) = \lambda + \mu\mathfrak{x} + \nu\mathfrak{x}^2 + \varrho\mathfrak{x}^3,
\]
where $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \varrho$ are constants which do not depend on the parameters $a, b, c$. From this it follows that every family of $\infty^3$ curves which remains invariant under one of the groups (A), (B), (C) has the form:
\Folio{131}{Chapter 7}{lie-III-contents}{\PrintNumber{131}{131}}
\hypertarget{lie-tg-III-en-Kap-7-Eq-11}{}
\begin{equation}\tag{11}
\mathfrak{z} = a + b\mathfrak{x} + c\mathfrak{x}^2 + \varrho\mathfrak{x}^3
\end{equation}
where $\varrho$ is understood to be a definite number.

To determine the possible values of the number $\varrho$, we start from the fact that each of the three groups A, B, C contains the infinitesimal transformation $\mathfrak{x}\mathfrak{p} + \mathfrak{z}\mathfrak{r}$, so that family (11) must also admit the one-term group $\mathfrak{x}\mathfrak{p} + \mathfrak{z}\mathfrak{r}$. Now the family of $\infty^3$ curves (11), when this one-term group is executed, passes into:
\[
\mathfrak{z} = \frac{a}{t} + b\mathfrak{x} + ct \mathbin{.} \mathfrak{x}^2 + \varrho t^2 \mathbin{.} \mathfrak{x}^3,
\]
so it remains invariant only if the equation:
\[
\varrho t^2 = \varrho
\]
holds for every value of $t$, that is, if $\varrho$ vanishes.

It is thereby proved that the family:
\hypertarget{lie-tg-III-en-Kap-7-Eq-12}{}
\begin{equation}\tag{12}
\mathfrak{z} = x + 2y\mathfrak{x} + z\mathfrak{x}^2
\end{equation}
with the three parameters $x, y, z$ is the only family of $\infty^3$ curves which possibly remains invariant under one of the three groups A, B, C. Lastly, one easily convinces oneself that this family actually remains invariant under each individual one of the groups A, B, C.

The condition for the two infinitely neighbouring curves of family (12) to touch has form (3), for it reads:
\hypertarget{lie-tg-III-en-Kap-7-Eq-13}{}
\begin{equation}\tag{13}
dy^2 - dx\,dz = 0.
\end{equation}
According to the explanations on \mbox{\Go{lie-tg-III-en-S-129}{p.~129}}, we need therefore only set up the groups by which the parameters $x, y, z$ of family (12) are transformed under groups A, B, C, and then investigate whether these groups in $x, y, z$ are primitive or not.

In setting up the groups specified we rely on the developments of Chap.~23 of Vol.~I. For if:
\[
\mathfrak{X}f = \mathfrak{a}(\mathfrak{x}, \mathfrak{z})\mathfrak{p} + \mathfrak{c}(\mathfrak{x}, \mathfrak{z})\mathfrak{r}
\]
is an infinitesimal transformation in $\mathfrak{x},\allowbreak{} \mathfrak{z}$ under which family (12) remains invariant, then $\mathfrak{X}f$ transforms the parameters $x, y, z$ by an infinitesimal transformation:
\[
Xf = \xi(x, y, z)p + \eta(x, y, z)q + \zeta(x, y, z)r.
\]
One finds this $Xf$ by determining $\xi, \eta, \zeta$ as functions of $x, y, z$ alone in such a way that equation (12) in the five variables $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} x,\allowbreak{} y,\allowbreak{} z$ admits the infinitesimal transformation:
\[
\mathfrak{X}f + Xf
\]
In particular, it turns out that under the infinitesimal transformations:
\Folio{132}{Chapter 7}{lie-III-contents}{\PrintNumber{132}{132}}\[
\mathfrak{r}, \; \mathfrak{x}\mathfrak{r}, \; \mathfrak{x}^2\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}^2\mathfrak{p} + 2\mathfrak{x}\mathfrak{z}\mathfrak{r}
\]
the parameters $x, y, z$ are transformed in succession by the following infinitesimal transformations:
\[
p, \; \tfrac{1}{2}q, \; r, \; xp + yq + zr, \; -(2yp + zq), \; -(yq + 2zr), \; xq + 2yr.
\]
We can therefore now immediately give, for the three groups A, B, C, the corresponding groups A$'$, B$'$, C$'$ by which the parameters $x, y, z$ of family (12) are transformed.

We need not even write down group A$'$. For since $\mathfrak{r}$ is a one-term invariant subgroup of A, $p$ is a one-term invariant subgroup of A$'$. Group A$'$ therefore leaves the linear partial differential equation:
\[
\frac{\partial f}{\partial x} = 0
\]
invariant and is consequently certainly imprimitive.

The groups B$'$ and C$'$ read as follows:
\hypertarget{lie-tg-III-en-Kap-7-Eq-Bp}{}
\begin{gather}
p, \; q, \; r, \; 2yp + zq, \; xp - zr, \; xq + 2yr \tag{B$'$} \\
p, \; q, \; r, \; 2yp + zq, \; xp - zr, \; xq + 2yr, \; xp + yq + zr, \tag{C$'$}
\end{gather}
both naturally leave equation (13) invariant. If one fixes a point in general position, under both groups the $\infty^2$ directions $dx : dy : dz$ through this point are transformed by the most general projective group which leaves invariant the cone of the second degree $dy^2 - dx\,dz = 0$; thus both groups are primitive.

If we introduce $\frac{x - z}{2}$ as the new $x$ and $\frac{x + z}{2i}$ as the new $z$, equation (13) is transformed into:
\hypertarget{lie-tg-III-en-Kap-7-Eq-14}{}
\begin{equation}\tag{14}
dx^2 + dy^2 + dz^2 = 0,
\end{equation}
and at the same time groups B$'$ and C$'$ pass into:
\[
\text{[5]} \quad \boxed{p, \; q, \; r, \; yp - xq, \; zq - yr, \; xr - zp}
\]
\[
\text{[6]} \quad \boxed{p, \; q, \; r, \; yp - xq, \; zq - yr, \; xr - zp, \; xp + yq + zr} \;.
\]
These new groups both leave equation (14) invariant; the first of them is visibly the group of all movements of Euclidean space, and the second consists of all Euclidean movements and similitudes.

We now come to group:
\hypertarget{lie-tg-III-en-Kap-7-Eq-D}{}
\begin{equation}\tag{D}
\mathfrak{r}, \; \mathfrak{z}\mathfrak{r}, \; \mathfrak{z}^2\mathfrak{r}, \; \mathfrak{p}, \; \mathfrak{x}\mathfrak{p}, \; \mathfrak{x}^2\mathfrak{p}
\end{equation}
\Folio{133}{Chapter 7}{lie-III-contents}{\PrintNumber{133}{133}}and again seek first all families of $\infty^3$ curves invariant under it.

If $\mathfrak{z} = f(\mathfrak{x})$ is a curve belonging to such a family, this family at the same time contains all curves which arise from $\mathfrak{z} = f(\mathfrak{x})$ by the transformations of the three-term group $\mathfrak{r},\allowbreak{} \mathfrak{z}\mathfrak{r},\allowbreak{} \mathfrak{z}^2\mathfrak{r}$; the family thus consists of the $\infty^3$ curves:
\hypertarget{lie-tg-III-en-Kap-7-Eq-15}{}
\begin{equation}\tag{15}
\mathfrak{z} = \frac{af(\mathfrak{x}) + b}{f(\mathfrak{x}) + c}.
\end{equation}
We differentiate this equation three times with respect to $\mathfrak{x}$:
\begin{gather*}
\mathfrak{z}' = \frac{ac - b}{\{f(\mathfrak{x}) + c\}^2} f'(\mathfrak{x}), \quad \mathfrak{z}'' = -\frac{2(ac - b)}{\{f(\mathfrak{x}) + c\}^3} \{f'(\mathfrak{x})\}^2 + \frac{ac - b}{\{f(\mathfrak{x}) + c\}^2} f''(\mathfrak{x}) \\
\mathfrak{z}''' = \frac{6(ac - b)}{\{f(\mathfrak{x}) + c\}^4} \{f'(\mathfrak{x})\}^3 - \frac{6(ac - b)}{\{f(\mathfrak{x}) + c\}^3} f'(\mathfrak{x})f''(\mathfrak{x}) + \frac{ac - b}{\{f(\mathfrak{x}) + c\}^2} f'''(\mathfrak{x})
\end{gather*}
and by eliminating $a, b, c$ obtain a differential equation of the third order of the Lagrange--Schwarz form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-16}{}
\begin{equation}\tag{16}
\frac{\mathfrak{z}'\mathfrak{z}''' - \frac{3}{2}\mathfrak{z}''^2}{\mathfrak{z}'^2} - F(\mathfrak{x}) = 0.
\end{equation}
Since (16) has the curves of family (15) as integral curves, it admits the infinitesimal transformations $\mathfrak{r},\allowbreak{} \mathfrak{z}\mathfrak{r},\allowbreak{} \mathfrak{z}^2\mathfrak{r}$, and consequently all that remains is to determine the function $F(\mathfrak{x})$ in the most general manner so that (16) also admits the infinitesimal transformations $\mathfrak{p},\allowbreak{} \mathfrak{x}\mathfrak{p},\allowbreak{} \mathfrak{x}^2\mathfrak{p}$.

If differential equation (16) is to admit the infinitesimal transformation $\mathfrak{p}$, necessarily $F'(\mathfrak{x}) = 0$, hence $F(\mathfrak{x}) = \mathrm{const.} = \mathsf{A}$. If in addition it is also to admit $\mathfrak{x}\mathfrak{p}$, the equation:
\hypertarget{lie-tg-III-en-Kap-7-Eq-17}{}
\begin{equation}\tag{17}
\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2 - \mathsf{A}\mathfrak{z}'^2 = 0
\end{equation}
in the variables $\mathfrak{x},\allowbreak{} \mathfrak{z},\allowbreak{} \mathfrak{z}',\allowbreak{} \mathfrak{z}'',\allowbreak{} \mathfrak{z}'''$ must admit the infinitesimal transformation:
\[
Uf = \mathfrak{x}\frac{\partial f}{\partial \mathfrak{x}} - \mathfrak{z}'\frac{\partial f}{\partial \mathfrak{z}'} - 2\mathfrak{z}''\frac{\partial f}{\partial \mathfrak{z}''} - 3\mathfrak{z}'''\frac{\partial f}{\partial \mathfrak{z}'''}
\]
which arises from $\mathfrak{x}\mathfrak{p}$ by prolongation (see Vol.~I, § 132, pp.~549 f.). For this it is necessary and sufficient that the expression:
\[
U\bigl(\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2 - \mathsf{A}\mathfrak{z}'^2\bigr) = -\mathfrak{z}'\mathfrak{z}''' + 2\mathsf{A}\mathfrak{z}'^2 + 6\mathfrak{z}''^2 - 3\mathfrak{z}'\mathfrak{z}'''
\]
vanish by virtue of (17); thus $\mathsf{A}$ must equal zero. Finally, we still have to investigate whether the equation:
\hypertarget{lie-tg-III-en-Kap-7-Eq-18}{}
\begin{equation}\tag{18}
\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2 = 0
\end{equation}
admits the infinitesimal transformation $\mathfrak{x}^2\mathfrak{p}$. We find that it actually does, for from $\mathfrak{x}^2\mathfrak{p}$ there results by prolongation the transformation:
\Folio{134}{Chapter 7}{lie-III-contents}{\PrintNumber{134}{134}}\[
Vf = \mathfrak{x}^2\frac{\partial f}{\partial \mathfrak{x}} - 2\mathfrak{x}\mathfrak{z}'\frac{\partial f}{\partial \mathfrak{z}'} - (4\mathfrak{x}\mathfrak{z}'' + 2\mathfrak{z}')\frac{\partial f}{\partial \mathfrak{z}''} - (6\mathfrak{x}\mathfrak{z}''' + 6\mathfrak{z}'')\frac{\partial f}{\partial \mathfrak{z}'''}
\]
and the expression:
\[
V\bigl(\mathfrak{z}'\mathfrak{z}''' - \tfrac{3}{2}\mathfrak{z}''^2\bigr) = -2\mathfrak{x}\mathfrak{z}'\mathfrak{z}''' + 12\mathfrak{x}\mathfrak{z}''^2 + 6\mathfrak{z}'\mathfrak{z}'' - 6\mathfrak{x}\mathfrak{z}'\mathfrak{z}''' - 6\mathfrak{z}'\mathfrak{z}''
\]
vanishes by virtue of (18).

This proves\EDNote{fn19}{134}{*)}{The theory of differential invariants (see Vol.~I, Chap.~25) leads in a simpler manner to the determination of all differential equations which remain invariant under a given group of point transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. This will also be carried out in greater detail later, but here we did not yet wish to make use of the theory of differential invariants.} that (18) is the only differential equation of the third order which remains invariant under group D; the $\infty^3$ integral curves:
\hypertarget{lie-tg-III-en-Kap-7-Eq-19}{}
\begin{equation}\tag{19}
\mathfrak{z} = \frac{a\mathfrak{x} + b}{\mathfrak{x} + c}
\end{equation}
of (18) therefore form the only family of $\infty^3$ curves invariant under group D.

We write family (19) as follows:
\hypertarget{lie-tg-III-en-Kap-7-Eq-20}{}
\begin{equation}\tag{20}
\mathfrak{x}\mathfrak{z} + x\mathfrak{x} + y\mathfrak{z} + z = 0,
\end{equation}
calling, as before, the three parameters of the family $x, y, z$. The condition for two infinitely neighbouring curves of our family to touch one another then appears in the form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-21}{}
\begin{equation}\tag{21}
dz^2 + y^2 dx^2 + x^2 dy^2 + (4z - 2xy)dx\,dy - 2x\,dy\,dz - 2y\,dz\,dx = 0,
\end{equation}
thus it has form (3) and its determinant:
\[
\begin{vmatrix}
y^2 & 2z - xy & -y \\
2z - xy & x^2 & -x \\
-y & -x & 1
\end{vmatrix}
= -4(z - xy)^2
\]
also does not vanish identically. We now seek group D$'$ by which the parameters $x, y, z$ of family (20) are transformed under group D, and find in the manner explained on \mbox{\Go{lie-tg-III-en-S-131}{p.~131}} that D$'$ has the form:
\[
\text{[7]} \quad \boxed{\begin{gathered}
q + xr, \; yq + zr, \; (xy - z)p + y^2 q + yzr \\
p + yr, \; xp + zr, \; x^2 p + (xy - z)q + xzr
\end{gathered}} \;.
\]
This group naturally leaves equation (21) invariant; in addition it also leaves the surface of second degree $z - xy = 0$ invariant; indeed, it is even the largest projective group of the space $x, y, z$ under which this surface passes into itself. From this it follows immediately that
\Folio{135}{Chapter 7}{lie-III-contents}{\PrintNumber{135}{135}}group [7] is primitive; one can, however, also recognize this by investigating how the directions through a fixed point in general position are transformed; a point in general position here is any point which does not lie on the surface $z - xy = 0$.

The case in which the group denoted on pp.~128 f. by $\mathfrak{G}$ is reducible is thereby settled, and from now on we therefore wish to assume that $\mathfrak{G}$ is irreducible.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{35}

According to Vol.~II, Theorem 69, p.~433, every irreducible group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ is either six-, seven- or ten-term, and can always be brought by a suitable contact transformation to one of the three forms:
\hypertarget{lie-tg-III-en-Kap-7-Eq-E}{}
\begin{gather}
\mathfrak{p},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r} \tag{E} \\
\mathfrak{p},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q} + 2\mathfrak{z}\mathfrak{r} \tag{F} \\
\left\{
\begin{gathered}
\mathfrak{p},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r} \\
\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q} + 2\mathfrak{z}\mathfrak{r},\; (\mathfrak{z} - \mathfrak{x}\mathfrak{y})\mathfrak{p} - \frac{1}{2}\mathfrak{y}^2\mathfrak{q} - \frac{1}{2}\mathfrak{x}\mathfrak{y}^2\mathfrak{r},\; \frac{1}{2}\mathfrak{x}^2\mathfrak{p} + \mathfrak{z}\mathfrak{q} + \mathfrak{x}\mathfrak{z}\mathfrak{r} \\
(\mathfrak{x}\mathfrak{z} - \frac{1}{2}\mathfrak{x}^2\mathfrak{y})\mathfrak{p} + (\mathfrak{y}\mathfrak{z} - \frac{1}{2}\mathfrak{x}\mathfrak{y}^2)\mathfrak{q} + (\mathfrak{z}^2 - \frac{1}{4}\mathfrak{x}^2\mathfrak{y}^2)\mathfrak{r}
\end{gathered}
\right. \tag{H}
\end{gather}
where $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ are the coordinates of the line elements in the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$.

We know further (loc. cit., Theorem 71, p.~439) that every irreducible group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ leaves only one family of $\infty^3$ curves invariant, and that for groups E, F, H this family possesses the form already familiar to us:
\hypertarget{lie-tg-III-en-Kap-7-Eq-22}{}
\begin{equation}\tag{22}
\mathfrak{z} = x + 2y\mathfrak{x} + z\mathfrak{x}^2
\end{equation}
We must therefore now set up the groups E$'$, F$'$ and H$'$ by which the parameters $x, y, z$ of family (22) are transformed under groups E, F, H, and must investigate whether E$'$, F$'$, H$'$ are primitive or not.

We need not set up groups E$'$ and F$'$ at all, for we can see even without this that they are imprimitive. Indeed, groups E and F both contain a one-term invariant subgroup, namely $\mathfrak{r}$, but from this it follows, as on \mbox{\Go{lie-tg-III-en-S-132}{p.~132}}, that groups E$'$ and F$'$ in the variables $x, y, z$ both leave the linear partial differential equation:
\[
\frac{\partial f}{\partial x} = 0
\]
invariant, so they are indeed both imprimitive.

\Folio{136}{Chapter 7}{lie-III-contents}{\PrintNumber{136}{136}}
To find group H$'$, we first observe that among the infinitesimal transformations of H the following six:
\hypertarget{lie-tg-III-en-Kap-7-Eq-23}{}
\begin{equation}\tag{23}
\mathfrak{r},\; \mathfrak{q} + \mathfrak{x}\mathfrak{r},\; \mathfrak{x}\mathfrak{q} + \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{p},\; \mathfrak{x}\mathfrak{p} - \mathfrak{y}\mathfrak{q},\; \mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q} + 2\mathfrak{z}\mathfrak{r}
\end{equation}
have arisen from the infinitesimal point transformations:
\[
\mathfrak{r},\; \mathfrak{x}\mathfrak{r},\; \frac{1}{2}\mathfrak{x}^2\mathfrak{r},\; \mathfrak{p},\; \mathfrak{x}\mathfrak{p},\; \mathfrak{x}\mathfrak{p} + 2\mathfrak{z}\mathfrak{r}
\]
of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ by prolongation. On the basis of pp.~131 f. we can therefore specify immediately the infinitesimal transformations by which the parameters $x, y, z$ of family (22) are transformed under transformations (23); they read as follows:
\hypertarget{lie-tg-III-en-Kap-7-Eq-24}{}
\begin{equation}\tag{24}
p,\; \frac{1}{2}q,\; \frac{1}{2}r,\; -(2yp + zq),\; -(yq + 2zr),\; 2xp + yq.
\end{equation}

On the other hand, let:
\[
\mathfrak{X}f = \mathfrak{a}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\mathfrak{p} + \mathfrak{b}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\mathfrak{q} + \mathfrak{c}(\mathfrak{x}, \mathfrak{y}, \mathfrak{z})\mathfrak{r}
\]
be an actual infinitesimal contact transformation belonging to group H which has not arisen by prolongation of an infinitesimal point transformation of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$. In order to find the infinitesimal transformation:
\[
Xf = \xi(x, y, z)p + \eta(x, y, z)q + \zeta(x, y, z)r
\]
by which the parameters of family (22) are transformed under $\mathfrak{X}f$, we write the family of curves (22) as a family of $\infty^3$ element-$M_1$ of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$, thus as follows (see Vol.~II, pp.~12 ff.):
\hypertarget{lie-tg-III-en-Kap-7-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{alignedat}{2}
\mathfrak{z} &= x +{} & 2y\mathfrak{x} &+ z\mathfrak{x}^2 \\
\mathfrak{y} &= & 2y\phantom{\mathfrak{x}} &+ 2z\mathfrak{x};
\end{alignedat}
\right.
\end{equation}
we then determine $\xi, \eta, \zeta$ as functions of $x, y, z$ alone in such a way that by the system of equations (25) in the six variables $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z},\allowbreak{} x,\allowbreak{} y,\allowbreak{} z$ the infinitesimal transformation:
\[
\mathfrak{X}f + Xf
\]
is admitted.

If we choose, for example, $\mathfrak{X}f = \mathfrak{y}\mathfrak{p} + \frac{1}{2}\mathfrak{y}^2\mathfrak{r}$, then $\xi, \eta, \zeta$ must be such functions of $x, y, z$ alone that the two equations:
\begin{align*}
\frac{1}{2}\mathfrak{y}^2 &= 2y\mathfrak{y} + 2z\mathfrak{x}\mathfrak{y} + \xi + 2\eta\mathfrak{x} + \zeta\mathfrak{x}^2 \\
0 &= 2z\mathfrak{y} + 2\eta + 2\zeta\mathfrak{x}
\end{align*}
become identities by virtue of (25); we obtain therefore:
\[
Xf = -2(y^2 p + yzq + z^2 r).
\]
In the same way we find, if
\[
\mathfrak{X}f = \frac{1}{2}\mathfrak{x}^2\mathfrak{p} + \mathfrak{z}\mathfrak{q} + \mathfrak{x}\mathfrak{z}\mathfrak{r}
\]
is chosen:
\[
Xf = \frac{1}{2}(xq + 2yr).
\]
\Folio{137}{Chapter 7}{lie-III-contents}{\PrintNumber{137}{137}}The two infinitesimal transformations of H$'$ still missing need not be calculated in this way, for we can obtain them from the transformations already known by bracket operation, just as in Vol.~II, on p.~432, we found the last two infinitesimal transformations of group H.

Finally, we recognize that group H$'$ has the following form:
\hypertarget{lie-tg-III-en-Kap-7-Eq-Hp}{}
\begin{equation}\tag{H$'$}
\left\{
\begin{gathered}
p,\; q,\; r,\; 2yp + zq,\; xp - zr,\; xq + 2yr,\; xp + yq + zr, \\
x^2 p + xyq + y^2 r,\; y^2 p + yzq + z^2 r \\
2xyp + (y^2 + xz)q + 2yzr;
\end{gathered}
\right.
\end{equation}
that it is primitive follows already from its containing both primitive groups (B$'$) and (C$'$) as subgroups.

Group H$'$ naturally leaves the familiar equation:
\begin{equation}\tag{13}
dy^2 - dx\,dz = 0
\end{equation}
invariant. If therefore, as on \mbox{\Go{lie-tg-III-en-S-132}{p.~132}}, we introduce $\frac{x - z}{2}$ as the new $x$ and $\frac{x + z}{2i}$ as the new $z$, we obtain from H$'$ a new ten-term group under which the equation:
\begin{equation}\tag{14}
dx^2 + dy^2 + dz^2 = 0
\end{equation}
remains invariant. This new group reads:
\[
[8] \qquad \boxed{\begin{gathered}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr,\; U \\
2xU - Sp,\; 2yU - Sq,\; 2zU - Sr \\
U = xp + yq + zr,\; S = x^2 + y^2 + z^2
\end{gathered}}
\]
it consists of all Euclidean movements, all similitudes and finally all transformations by reciprocal radii, or, what amounts to the same thing\EDNote{fn20}{137}{*)}{\emphasis{Liouville} first showed that the most general conformal transformation of space $x, y, z$ can be composed of the transformations named.}, it consists of all conformal point transformations of space $x, y, z$; for that reason we call it the \textit{conformal group}\deutsch{conforme Gruppe} of this space.

Incidentally, we could also have arrived directly at group [8], without first setting up group H$'$; we have already explained a procedure for this in Vol.~II, pp.~458 ff.

In the foregoing we regarded group H as a group of contact transformations of the plane $\mathfrak{x},\allowbreak{} \mathfrak{z}$ and arrived at group H$'$ by investigating in what way H permutes among themselves the $\infty^3$ curves of the invariant family (22). But we
\Folio{138}{Chapter 7}{lie-III-contents}{\PrintNumber{138}{138}}can also interpret H as a group of point transformations of the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$. If we take this interpretation as a basis, the system of equations (25) represents a family of $\infty^3$ curves of the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ which remains invariant under group H; from group H we arrive at H$'$ by introducing the $\infty^3$ curves of the space $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ as points in a new triply extended space $x, y, z$. From this it follows that the two groups H and H$'$ are similar to each other by a contact transformation between the two spaces $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$ and $x, y, z$, specifically by the contact transformation which is defined by the system of equations:
\begin{equation}\tag{25}
\left\{
\begin{alignedat}{2}
\mathfrak{z} &= x +{} & 2y\mathfrak{x} &+ z\mathfrak{x}^2 \\
\mathfrak{y} &= & 2y\phantom{\mathfrak{x}} &+ 2z\mathfrak{x}
\end{alignedat}
\right.
\end{equation}
(see Vol.~II, pp.~52 f.).

Now upon introducing the new variables:
\[
\mathfrak{x}_1 = \mathfrak{x},\; \mathfrak{z}_1 = \mathfrak{z} - \frac{1}{2}\mathfrak{x}\mathfrak{y},\; \mathfrak{y}_1 = \frac{1}{2}\mathfrak{y}
\]
group H passes into the ten-term projective group of the linear complex:
\hypertarget{lie-tg-III-en-Kap-7-Eq-26}{}
\begin{equation}\tag{26}
d\mathfrak{z}_1 + \mathfrak{x}_1\,d\mathfrak{y}_1 - \mathfrak{y}_1\,d\mathfrak{x}_1 = 0
\end{equation}
(loc. cit., pp.~445 f.). On the other hand, as we saw before, group H$'$ is transformed upon introducing the new variables:
\[
x_1 = \frac{x - z}{2},\; y_1 = y,\; z_1 = \frac{x + z}{2i}
\]
into the conformal group of the space $x_1, y_1, z_1$. From this it follows that the group [4] of the linear complex and the conformal group [8] are likewise similar to each other by a contact transformation of triply extended space. This contact transformation is defined by the system of equations:
\hypertarget{lie-tg-III-en-Kap-7-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{aligned}
\mathfrak{z}_1 &= x_1 + i z_1 + y_1 \mathfrak{x}_1 \\
\mathfrak{y}_1 &= y_1 - (x_1 - i z_1)\mathfrak{x}_1
\end{aligned}
\right.
\end{equation}
where $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ is the space of the linear complex and $x_1, y_1, z_1$ the space of the conformal group; it transforms the points of the space $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ into the straight lines of the space $x_1, y_1, z_1$ which meet the spherical circle; conversely, it transforms the lines of the complex of the space $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ into the points of the space $x_1, y_1, z_1$. But this contact transformation is particularly important because it transfers the straight lines of space $\mathfrak{x}_1,\allowbreak{} \mathfrak{y}_1,\allowbreak{} \mathfrak{z}_1$ into the spheres of space $x_1, y_1, z_1$ and in this way transforms Plücker's line geometry into a sphere geometry\EDNote{fn21}{138}{*)}{The contact transformation mentioned in the text was discovered by \emphasis{Lie} in 1870, and on it he founded a sphere geometry and a remarkable connection between line and sphere geometry, and between projective and metric geometry. Since some authors present these important discoveries as developments of ideas of Mr. \emphasis{Noether}, the actual connection is to be given here. At the beginning of 1869 \emphasis{Lie} published in the Verh. d. G. d. W. zu Christiania a representation of the imaginary in plane geometry. Its application to duality led him to the representation of certain line complexes on point space. In a continuation published in the autumn of 1869 \emphasis{Lie} dealt in detail, among other things, with that representation which corresponded to symmetric duality (i.e. the theory of reciprocal polars). In a continuation announced at the time he wished to investigate the representations corresponding to non-symmetric duality; among these representations is the representation of the linear complex on point space, which was thus actually published by \emphasis{Lie} in February, even if only implicitly. Mr. \emphasis{Noether} later in the course of the same year established, quite incidentally, essentially the same equations for the representation of the linear complex; his note, however, does not indicate a single application of this representation. This is the historically accurate account of the facts (see Math. Ann., Vol.~V, pp.~165 and 166). The statements at variance with this on p.~251, lines 6--15 from the top, ibid., are false and were added during proofreading as a consequence of a misunderstanding.\par Important contributions to the sphere geometry founded in 1870 by \emphasis{Lie} were later made by \emphasis{Klein} and especially by \emphasis{Darboux} in the notes added subsequently (1873) to his prize essay submitted in 1869. Mr. \emphasis{Reye}'s detailed investigations on this subject contain hardly anything essentially new, but have contributed to the dissemination of these theories. Among later authors in this field Mr. \emphasis{Loria} deserves special mention.}.

\par\Needspace{5\baselineskip}
\Folio{139}{Chapter 7}{lie-III-contents}{\PrintNumber{139}{139}}
\LiePar{lie-tg-III-en}{36}

We now know all primitive groups of triply extended space and may therefore enunciate the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{9} \emphasis{\textit{If a finite continuous group of triply extended space is primitive, it is similar by a point transformation of this space to one of eight particular groups; these eight groups are:}}

1) \emphasis{\textit{the fifteen-term general projective group of triply extended space}} ([1] on \mbox{\Go{lie-tg-III-en-S-124}{p.~124}});

2) \emphasis{\textit{the twelve-term general linear group of this space}} ([2] on \mbox{\Go{lie-tg-III-en-S-124}{p.~124}});

3) \emphasis{\textit{the eleven-term special linear group}} ([3] on \mbox{\Go{lie-tg-III-en-S-124}{p.~124}});

4) \emphasis{\textit{the ten-term projective group of a nondegenerate linear complex}} ([4] on \mbox{\Go{lie-tg-III-en-S-125}{p.~125}});

5) \emphasis{\textit{the six-term projective group of a nondegenerate surface of second degree or, what amounts to the same, the group of all movements of non-Euclidean space}} ([7] on \mbox{\Go{lie-tg-III-en-S-134}{p.~134}});

6) \emphasis{\textit{the six-term group of all Euclidean movements}} ([5] on \mbox{\Go{lie-tg-III-en-S-132}{p.~132}});

\Folio{140}{Chapter 7}{lie-III-contents}{\PrintNumber{140}{140}}
7) \emphasis{\textit{the seven-term group of all Euclidean movements and all similitudes}} ([6] on \mbox{\Go{lie-tg-III-en-S-132}{p.~132}});

8) \emphasis{\textit{the ten-term group of all transformations by reciprocal radii}} ([8] on \mbox{\Go{lie-tg-III-en-S-137}{p.~137}}).

Of the eight groups enumerated in this theorem, four, namely the second, third, sixth and seventh, contain the group:
\[
p,\; q,\; r
\]
of all translations as an invariant subgroup. The fifth contains two reciprocal simply transitive groups as invariant subgroups, namely the two groups:
\[
\boxed{q + xr,\; yq + zr,\; (xy - z)p + y^2 q + yzr}
\]
and:
\[
\boxed{p + yr,\; xp + zr,\; x^2 p + (xy - z)q + xzr}
\]
of which the first leaves at rest all generatrices $x = a$, $z = ay$ and the second all generatrices $y = b$, $z = bx$ of the surface $z - xy = 0$.

Among our eight groups there are only three simple ones, namely the first (see Vol.~I, Theorem 97, p.~560), the fourth (see Vol.~II, Theorem 70, p.~437) and the eighth, which is similar to the fourth by a contact transformation of the space $x, y, z$ and therefore is also equally composed with it.

On the basis of the results obtained, we also arrive without difficulty at the following

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{10} \emphasis{\textit{In triply extended space there are only three kinds of simple groups of point transformations which are not equally composed with any group of point transformations of the plane or of the straight line. They are:}}

1) \emphasis{\textit{the general projective group,}}

2) \emphasis{\textit{the ten-term projective group of a linear complex,}}

3) \emphasis{\textit{the ten-term group of reciprocal radii, and all groups similar to these three by point transformations.}}

\emphasis{\textit{Among the three groups named the last two are equally composed with one another and in addition are similar by a contact transformation of triply extended space.}}

\par\Needspace{10\baselineskip}
\Folio{141}{Chapter 8}{lie-III-contents}{\PrintNumber{141}{141}}
\LieKapitel{lie-tg-III-en}{8}{Determination of Certain Imprimitive Groups of Triply Extended Space.}{Chapter 8. Determination of Certain Imprimitive Groups of Triply Extended Space.}

In ordinary space $x, y, z$ one can distinguish altogether three kinds of imprimitive groups. They are the following:

I. Groups under which a family of $\infty^1$ surfaces $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ remains invariant, which cannot be decomposed into an invariant family of $\infty^2$ curves; thus under such a group no family of curves of the form:
\[
\varphi(x, y, z) = \mathrm{const.}, \quad \psi(x, y, z) = \mathrm{const.}
\]
may remain invariant.

II. Groups under which a family of $\infty^2$ curves:
\[
\varphi(x, y, z) = \mathrm{const.}, \quad \psi(x, y, z) = \mathrm{const.}
\]
remains invariant, which cannot be arranged into an invariant family of $\infty^1$ surfaces; under such a group no family of surfaces of the form:
\[
\Omega(\varphi(x, y, z), \; \psi(x, y, z)) = \mathrm{const.}
\]
may remain invariant.

III. Groups which leave a family of $\infty^2$ curves invariant and transform the curves of this family imprimitively; thus under each such group a family of curves $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ remains invariant and at the same time also at least one family of surfaces of the form $\Omega(\varphi,\allowbreak{} \psi) = \mathrm{const.}$.

Every imprimitive group of the space $x, y, z$ necessarily belongs to one of these three kinds; however, it can also happen that one and the same group belongs to two different kinds among our three at the same time, for example we shall find that a group of the first kind may under certain circumstances also belong to the second. Thus an actual classification of the imprimitive groups of triply extended space has not been achieved by our distinction of the three kinds.

We shall content ourselves with determining all groups of the first and second kinds. The setting up of all groups of the third kind indeed presents no difficulties of principle, but requires rather extensive calculations; we shall therefore not dwell on determining these groups, but confine ourselves to certain general remarks upon them.

\Folio{142}{Chapter 8}{lie-III-contents}{\PrintNumber{142}{142}}
\begin{center}\textbf{I. Groups which leave invariant a family of surfaces $\varphi = \mathrm{const.}$, but no family of curves of the form $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$.}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{37}

First of all we introduce the function $\varphi(x, y, z)$ as the new $z$; our problem then amounts to determining all groups of the space $x, y, z$ under which the family of planes $z = \mathrm{const.}$ remains invariant, whereas no family of curves of the form $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ remains invariant.

If $G_m$ is an $m$-term group of this constitution, the variable $z$ is transformed under $G_m$ by itself, and indeed (see \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}) by at most a three-term group; at the same time one can always choose $z$ so that for the infinitesimal transformations of $G_m$ the form:
\[
\xi_k(x, y, z)p + \eta_k(x, y, z)q + (a_k + b_k z + c_k z^2)r \range{k = 1 \ldots m}
\]
can be attained.

We first consider the largest subgroup contained in $G_m$ under which all the planes $z = \mathrm{const.}$ remain at rest. Let this subgroup, which according to Vol.~I, p.~307, Proposition 5, is invariant in the $G_m$, be $m_1$-term and be called $G_{m_1}$. We assert that under the $G_{m_1}$ also, no family of curves $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ remains invariant. This naturally needs to be proved only if $m > m_1$.

Indeed, if there were an isolated family of curves $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ which remained invariant under the $G_{m_1}$, this family would have to pass under each transformation of the $G_m$ into another one invariant under the $G_{m_1}$ (see Vol.~I, p.~586, Proposition 3); hence, since it is isolated, it would necessarily remain invariant under the $G_m$ as well; the $G_m$ would thus not be a group of the constitution required at all.

If on the other hand infinitely many families of curves of the form $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ remained invariant under the $G_{m_1}$, then at the same time in each plane $z = a$ infinitely many families of $\infty^1$ curves each would remain invariant; hence (cf. pp.~59 ff.) the $\infty^{m_1 - 2}$ or $\infty^{m_1 - 1}$ transformations of the $G_{m_1}$ which keep a point $x_0, y_0, z_0$ in general position fixed would at the same time leave fixed each of the $\infty^1$ directions through $x_0, y_0, z_0$ lying in the plane $z = z_0$. Now $m - m_1 \leqq 3$ and the $G_m$ is certainly transitive; it therefore contains at most $\infty^{m_1}$ transformations leaving $x_0, y_0, z_0$ invariant. Under the assumption made these transformations would transform the $\infty^1$ directions through the point $x_0, y_0, z_0$ just discussed by at most a two-term group and consequently (see \mbox{\Go{lie-tg-III-en-S-28}{p.~28}}) would leave at least one of these directions
\Folio{143}{Chapter 8}{lie-III-contents}{\PrintNumber{143}{143}}at rest; but then there would be a family of curves of the form $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant under the $G_m$, which cannot be allowed.

Our assertion is thereby proved, and in addition a way is opened up for us to set up all groups of the required constitution:

We first determine all groups of the required constitution under which the planes $z = \mathrm{const.}$ all remain invariant or, as we express it, are transformed by a zero-term group. If $G_m$ is one of the groups found, we add in the most general manner an infinitesimal transformation:
\[
\xi(x, y, z)p + \eta(x, y, z)q + r
\]
such that an $(m + 1)$-term group results in which the $G_m$ is contained as an invariant subgroup; in this way we obtain all groups of the desired constitution under which the planes $z = \mathrm{const.}$ are transformed by a one-term group, and so forth.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{38}

\begin{center}\emphasis{The Planes $z = \mathrm{const.}$ Are Transformed by a Zero-Term Group.}\end{center}

Every $m$-term group $G_m$ of the kind sought here has the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-1}{}
\begin{equation}\tag{1}
\xi_k(x, y, z)p + \eta_k(x, y, z)q \range{k = 1 \ldots m}.
\end{equation}
Since it must not leave invariant any family of curves $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, it must transform the points of each plane $z = a$ in general position primitively, that is, the infinitesimal transformations (1) must generate, when $z$ is regarded as a constant, a primitive group in the two variables $x$ and $y$. Now according to \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}, every primitive group in two variables is either eight-, six- or five-term, and accordingly similar either to the general projective group or to the general linear or the special linear group; consequently our $G_m$ in the three variables $x, y, z$ can be brought by a suitable transformation of the form:
\[
x_1 = \alpha(x, y, z), \; y_1 = \beta(x, y, z), \; z_1 = z
\]
either to the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-A}{}
\begin{equation}\tag{A}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xp + Z_{k4} yp + Z_{k5} xq + Z_{k6} yq + {} \\
{} + Z_{k7}(x^2 p + xyq) + Z_{k8}(xyp + y^2 q) \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
or to the form:
\Folio{144}{Chapter 8}{lie-III-contents}{\PrintNumber{144}{144}}
\hypertarget{lie-tg-III-en-Kap-8-Eq-B}{}
\begin{equation}\tag{B}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xp + Z_{k4} yp + Z_{k5} xq + Z_{k6} yq \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
or finally to the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-C}{}
\begin{equation}\tag{C}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xq + Z_{k4}(xp - yq) + Z_{k5} yp \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
Here the index has again been omitted from the new variables; the $Z$ are functions of $z$ alone, and in case (A) the eight-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-8-Eq-2}{}
\begin{equation}\tag{2}
\left|\,\begin{gathered}
Z_{k1} \ldots Z_{k8} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|
\end{equation}
must not all vanish, in case (B) the six-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-8-Eq-3}{}
\begin{equation}\tag{3}
\left|\,\begin{gathered}
Z_{k1} \ldots Z_{k6} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|
\end{equation}
must not all vanish, and in case (C) the five-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-8-Eq-4}{}
\begin{equation}\tag{4}
\left|\,\begin{gathered}
Z_{k1} \ldots Z_{k5} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|.
\end{equation}

First let $G_m$ be an $m$-term group of form (A).

Among the transformations of $G_m$ we select all those under which all the points of a particular plane $z = z_1$ in general position remain invariant. These transformations form an $(m - 8)$-term group $G_{m-8}$ which under every transformation of $G_m$ passes into a group of the same constitution; now since the plane $z = z_1$ remains invariant under $G_m$, it follows that $G_{m-8}$ is an invariant subgroup of $G_m$.

Let us now consider any other plane $z = z_2$ in general position. The points of this plane are transformed under the $G_m$ by an eight-term group $g_8$ which is isomorphic with the $G_m$; under group $G_{m-8}$ they are transformed by a group $\gamma$ isomorphic with $G_{m-8}$. Since $G_{m-8}$ is invariant in the $G_m$, $\gamma$ must be invariant in the $g_8$; if in addition we take into account that the $g_8$, as the general projective group of the plane $z = z_2$, is simple, we recognize that $\gamma$ either coincides with the $g_8$ or consists only of the identity transformation. At the same time it follows that the $G_{m-8}$ either contains only the identity transformation or transforms the points of every plane $z = a$ in general position by an eight-term group, naturally by the general projective group of this plane; in the second case the $G_{m-8}$ is therefore a group of the same constitution as the $G_m$.

\Folio{145}{Chapter 8}{lie-III-contents}{\PrintNumber{145}{145}}
By applying the above considerations to the $G_{m-8}$ and continuing in the same manner, we find that the $G_m$ contains a series of invariant subgroups:
\[
G_{m-8}, \; G_{m-2\mathbin{.}8}, \; G_{m-3\mathbin{.}8} \cdots
\]
The last of these subgroups consists merely of the identity transformation, so that $m$ is an integral multiple of eight; each of the remaining subgroups is invariant in all those preceding it and transforms the points of each plane $z = a$ in general position by an eight-term group, the general projective group of this plane.

Among the subgroups mentioned there is an eight-term one $G_8$ which is holoedrically isomorphic with the group:
\hypertarget{lie-tg-III-en-Kap-8-Eq-5}{}
\begin{equation}\tag{5}
p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q
\end{equation}
and transforms the points of each plane $z = a$ in general position by the general projective group of that plane. If we now fix a point in the plane $z = z_0$, the points of every other plane $z = a$ are transformed by a six-term group $G_6$ which according to \mbox{\Go{lie-tg-III-en-S-93}{p.~93}} leaves either a point or a straight line invariant. Since continuity must be preserved, it follows that the $G_6$ always leaves a point invariant; thus to each point of the plane $z = z_0$ a point in each plane $z = a$ is associated in a uniquely invertible way. If we now imagine the associated point in each plane $z = a$ constructed for one point of the plane $z = z_0$, we obtain a curve, and if we imagine the same thing done for all $\infty^2$ points of the plane $z = z_0$, we obtain a family of $\infty^2$ curves which evidently remains invariant under our $G_8$. This family of curves is represented by two equations of the form:
\[
\lambda(x, z) = \mathrm{const.}, \quad \mu(y, z) = \mathrm{const.}
\]
which can be resolved with respect to $x$ and with respect to $y$; we can therefore introduce $\lambda$ as the new $x$ and $\mu$ as the new $y$. If we do so, the $G_8$ is transformed into a group $G_8'$ which now contains only the variables $x$ and $y$, and $z$ no longer at all; finally, group $G_8'$, as an eight-term primitive group in two variables, is similar to group (5) by a point transformation; thus for our $G_8$ by a suitable choice of the variables $x, y, z$ the form:
\[
[1] \qquad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q}
\]
can be attained.

\Folio{146}{Chapter 8}{lie-III-contents}{\PrintNumber{146}{146}}
If we introduce the new variables $x, y, z$ in which the $G_8$ has obtained form [1] into the $G_m$, then the infinitesimal transformations of this group must again take form (A), for the $G_m$ transforms the points of each plane $z = a$ just like the $G_8$. Now since the $G_8$ is invariant in the $G_m$, we still have to seek all groups of form (A) in which [1] is contained as an invariant subgroup. However, by combining the infinitesimal transformations [1] with those of form (A) we find immediately that [1] is invariant in a group of form (A) only if all $Z_{ki}$ are constants, thus if group (A) coincides with [1].

This proves that every group of form (A) which leaves no family of curves $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant is similar by a point transformation of the space $x, y, z$ to group [1].

We now seek all groups of the form:
\begin{equation}\tag{C}
\left\{\begin{gathered}
X_k f = Z_{k1} p + Z_{k2} q + Z_{k3} xq + Z_{k4}(xp - yq) + Z_{k5} yp \\
{\scriptstyle (k = 1 \ldots m),}
\end{gathered}\right.
\end{equation}
we shall very easily find those of form (B) afterwards.

It is evident that together with the $X_k f$ the reduced infinitesimal transformations:
\[
\overline{X}_k f = Z_{k3} xq + Z_{k4}(xp - yq) + Z_{k5} yp \range{k = 1 \ldots m}
\]
also generate a group; certainly this latter need not always be $m$-term, but since according to \mbox{\Go{lie-tg-III-en-S-144}{p.~144}} the five-rowed determinants of matrix (4) do not all vanish, it is in any case certain that the three-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-8-Eq-6}{}
\begin{equation}\tag{6}
\left|\,\begin{gathered}
Z_{k3} \quad Z_{k4} \quad Z_{k5} \\
{\scriptstyle (k = 1 \ldots m)}
\end{gathered}\,\right|
\end{equation}
are not all zero. Now the group $xq,\allowbreak{} \; xp - yq,\allowbreak{} \; yp$ is holoedrically isomorphic with the general projective group $\mathfrak{p},\allowbreak{} \; -2\mathfrak{x}\mathfrak{p},\allowbreak{} \; -\mathfrak{x}^2\mathfrak{p}$ of the simply extended manifold $\mathfrak{x}$ (cf. \mbox{\Go{lie-tg-III-en-S-19}{p.~19}}); on the other hand, we saw in \mbox{\Go{lie-tg-III-en-Kap-3}{Chap.~3}}, pp.~40 ff., that every group of the form:
\[
\overline{\mathfrak{X}}_k f = Z_{k3}\mathfrak{p} - 2Z_{k4}\mathfrak{x}\mathfrak{p} - Z_{k5}\mathfrak{x}^2\mathfrak{p} \range{k = 1 \ldots m},
\]
for which the three-rowed determinants of matrix (6) do not all vanish is only three-term and can by a transformation of the form:
\[
\mathfrak{x}_1 = \frac{\gamma(z) + \mathfrak{x}\varepsilon(z)}{\alpha(z) + \mathfrak{x}\beta(z)}
\]
\Folio{147}{Chapter 8}{lie-III-contents}{\PrintNumber{147}{147}}be transferred into the group $\mathfrak{p}_1,\allowbreak{} \mathfrak{x}_1 \mathfrak{p}_1,\allowbreak{} \mathfrak{x}_1^2 \mathfrak{p}_1$. It follows therefore in exactly the same way that the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_m f$ is also only three-term and by a transformation of the form:
\[
x_1 = \alpha(z)x + \beta(z)y; \quad y_1 = \gamma(z)x + \varepsilon(z)y
\]
can be brought to the form $x_1 q_1,\allowbreak{} x_1 p_1 - y_1 q_1,\allowbreak{} y_1 p_1$.

If we introduce the new variables $x_1, y_1$ into group (C) and then omit the index, this group takes the form:
\begin{gather*}
xq + Z_{11}p + Z_{12}q, \; xp - yq + Z_{21}p + Z_{22}q, \; yp + Z_{31}p + Z_{32}q \\
Z_{k1}p + Z_{k2}q \range{k = 4 \ldots m}.
\end{gather*}
Here we introduce $x + Z_{21}$ as the new $x$ and $y - Z_{22}$ as the new $y$, whereby the second infinitesimal transformation of our group acquires the simple form $xp - yq$, while the other transformations either do not change their form at all or at least not essentially. Further, by bracket operation we obtain:
\begin{align*}
(xp - yq, \;\; xq + Z_{11}p + Z_{12}q) &= 2xq - Z_{11}p + Z_{12}q \\
(xp - yq, \; 2xq - Z_{11}p + Z_{12}q) &= 4xq + Z_{11}p + Z_{12}q,
\end{align*}
thus our group also contains the transformation $xq$ and naturally likewise $yp$. Furthermore:
\[
(Z_{k1}p + Z_{k2}q, \; xp - yq) = Z_{k1}p - Z_{k2}q,
\]
hence $Z_{k1}p$ and $Z_{k2}q$ occur separately; finally we obtain:
\[
(Z_{k1}p, \; xq) = Z_{k1}q, \quad (Z_{k2}q, \; yp) = Z_{k2}p,
\]
consequently our group has the form:
\[
[2] \qquad \boxed{xq, \; xp - yq, \; yp, \; Z_1 p, \ldots Z_l p, \; Z_1 q, \ldots Z_l q}\;.
\]
Here $Z_1 \ldots Z_l$ denote functions of $z$ which are entirely arbitrary, except that no linear homogeneous relation:
\[
a_1 Z_1 + \cdots + a_l Z_l = 0
\]
with constant coefficients may hold between them. The number $l$ must of course be greater than zero, for the number of terms $m = 2l + 3$ of our group must be at least five.

It is noteworthy that one can set one of the $l$ functions $Z_1 \ldots Z_l$ equal to $1$; for if one introduces $\frac{x}{Z_1}$ as the new $x$ and $\frac{y}{Z_1}$ as the new $y$, there results the group:
\[
xq, \; xp - yq, \; yp, \; p, \; \frac{Z_2}{Z_1} p, \ldots \frac{Z_l}{Z_1} p, \; q, \; \frac{Z_2}{Z_1} q, \ldots \frac{Z_l}{Z_1} q.
\]

\Folio{148}{Chapter 8}{lie-III-contents}{\PrintNumber{148}{148}}
Having found all groups of form (C), we still seek all those of the form:
\begin{equation}\tag{B}
\left\{\begin{gathered}
X_k f = Z_{k1}p + Z_{k2}q + Z_{k3}xp + Z_{k4}yp + Z_{k5}xq + Z_{k6}yq \\
{\scriptstyle (k = 1 \ldots m).}
\end{gathered}\right.
\end{equation}

From Vol.~I, p.~261, Proposition 6, we know that the totality of all infinitesimal transformations $(X_i X_k)$ generates a group which is invariant in group (B). This new group visibly has form (C) and also transforms the points of each individual plane $z = z_0$ by a five-term group; hence, as we have just shown, it can by a suitable choice of the variables be brought to the form:
\begin{equation}\tag*{[1]}
xq, \; xp - yq, \; yp, \; Z_1 p \ldots Z_l p, \; Z_1 q \ldots Z_l q
\end{equation}
Group (B) itself has preserved its form essentially upon the introduction of the new variables, hence it is obtained by adding to group [1] one or more infinitesimal transformations of the form:
\[
Xf = \mathfrak{A}p + \mathfrak{B}q + \mathfrak{C}xq + \mathfrak{D}(xp - yq) + \mathfrak{E}yp + \mathfrak{F}(xp + yq)
\]
where $\mathfrak{A},\allowbreak{} \mathfrak{B} \allowbreak{}\ldots \mathfrak{F}$ are understood to be functions of $z$.

To determine the form of functions $\mathfrak{A} \allowbreak{}\ldots \mathfrak{F}$, we form the transformation:
\[
(Xf, \; xp - yq) = \mathfrak{A}p - \mathfrak{B}q - 2\mathfrak{C}xq + 2\mathfrak{E}yp.
\]
Since this must belong to group [1], we can conclude that all four transformations:
\[
\mathfrak{A}p, \; \mathfrak{B}q, \; \mathfrak{C}xq, \; \mathfrak{E}yp
\]
belong to group [1] and we may consequently set the coefficients $\mathfrak{A},\allowbreak{} \mathfrak{B},\allowbreak{} \mathfrak{C},\allowbreak{} \mathfrak{E}$ in transformation $Xf$ equal to zero. Having done so, we form the transformation:
\[
(Xf, \; xq) = 2\mathfrak{D}xq
\]
and recognize in the same way that we may also set $\mathfrak{D}$ equal to zero. Finally the transformation:
\[
(Z_k p, \; \mathfrak{F}(xp + yq)) = Z_k \mathfrak{F}p
\]
must also belong to group [1], and further the transformation:
\[
(Z_k \mathfrak{F}p, \; \mathfrak{F}(xp + yq)) = Z_k \mathfrak{F}^2 p,
\]
the transformation $Z_k \mathfrak{F}^3 p$, and so on; but since group [1] cannot contain infinitely many independent infinitesimal transformations, it follows that $\mathfrak{F}$ is a mere constant.

We see from this that any group of form (B) can by a suitable choice of the variables acquire the form:
\Folio{149}{Chapter 8}{lie-III-contents}{\PrintNumber{149}{149}}\[
[3] \qquad \boxed{xq, \; xp - yq, \; yp, \; xp + yq, \; Z_1 p \ldots Z_l p, \; Z_1 q \ldots Z_l q}
\]
it is self-evident that here too one may set one of the $l$ functions $Z_1 \ldots Z_l$ equal to $1$.

The groups specified in the heading of the present paragraph have now all been found, so we have the following

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{8}{1} \textit{If a group of point transformations of the space $x, y, z$ leaves all planes of the family $z = \mathrm{const.}$ at rest, but leaves no family of curves of the form $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ invariant, it can be brought by a point transformation of the space $x, y, z$ to one of the three forms \textup{[1], p.~145, [2], p.~147, [3], p.~149}.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{39}
\begin{center}
\emphasis{The Planes $z = \mathrm{const.}$ Are Transformed by a One-Term Group.}
\end{center}

In agreement with what was said on \mbox{\Go{lie-tg-III-en-S-143}{p.~143}}, we first add to the group:
\[
[1] \quad p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q
\]
in the most general manner such an infinitesimal transformation:
\[
Xf = r + \xi(x, y, z)p + \eta(x, y, z)q
\]
that a nine-term group results in which [1] is contained as an invariant subgroup.

The infinitesimal transformations:
\begin{align*}
(p, \; Xf) &= \xi_x p + \eta_x q \\
(xp, \; Xf) &= (x\xi_x - \xi)p + x\eta_x q
\end{align*}
must belong to group [1], so $\xi$ must be free of $z$; likewise it follows that $\eta$ does not contain the variable $z$. If one actually determines $\xi$ and $\eta$, which presents no difficulty whatsoever, one finds that $\xi p + \eta q$ is an infinitesimal transformation of group [1]. Consequently our nine-term group has the form:
\[
[4] \qquad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q, \; r}\;.
\]

Secondly, to the group:
\[
[2] \quad xq, \; xp - yq, \; yp, \; Z_1 p \ldots Z_l p, \; Z_1 q \ldots Z_l q
\]
an infinitesimal transformation of the form:
\[
Xf = r + \xi(x, y, z)p + \eta(x, y, z)q
\]
we add.

Since the infinitesimal transformations:
\Folio{150}{Chapter 8}{lie-III-contents}{\PrintNumber{150}{150}}
\begin{align*}
(Z_1 q, \; Xf) &= Z_1 \xi_y p + (Z_1 \eta_y - Z_1')q \\
(xq, \; Xf) &= x\xi_y p + (x\eta_y - \xi)q
\end{align*}
must belong to group [2], it follows that:
\begin{align*}
Z_1 \xi_y &= ax + by + \sum_{1}^{l}{}^{k} c_k Z_k \\
x\xi_y &= a'x + b'y + \sum_{1}^{l}{}^{k} c_k' Z_k,
\end{align*}
hence:
\[
x\left(ax + by + \sum_{1}^{l}{}^{k} c_k Z_k\right) = Z_1\left(a'x + b'y + \sum_{1}^{l}{}^{k} c_k' Z_k\right),
\]
from which it follows that $a' = c_1$, while all the remaining constants vanish. We now have $\xi_y = c_1$ and $\xi = c_1 y + \varphi(x,\allowbreak{} z)$; however, here we may without further ado set $c_1$ equal to zero, because our group contains the infinitesimal transformation $yp$. Consequently $\xi$ is free of $y$ and naturally $\eta$ is likewise free of $x$.

By forming the transformations:
\[
(Z_1 p, \; Xf), \quad (xp - yq, \; Xf)
\]
we now recognize that equations of the form:
\begin{align*}
Z_1 \xi_x - Z_1' &= \mathfrak{a}x + \sum_{1}^{l}{}^{k} \mathfrak{c}_k Z_k \\
x\xi_x - \xi &= \mathfrak{a}'x + \sum_{1}^{l}{}^{k} \mathfrak{c}_k' Z_k
\end{align*}
hold. By combining these equations it follows that $\mathfrak{a}$ is zero and that $\xi$ has the form:
\[
\xi = \alpha(z)x + \beta(z)
\]
in the same manner we obtain for $\eta$ the form:
\[
\eta = \gamma(z)y + \varepsilon(z).
\]
Further, the transformation:
\[
(xq, \; Xf) = \{\gamma(z)x - \alpha(z)x - \beta(z)\}q
\]
must also belong to group [2], thus $\gamma(z) - \alpha(z)$ must equal a constant, while $\beta(z)$ and likewise $\varepsilon(z)$ must have the following form:
\[
\sum_{1}^{l}{}^{k} C_k Z_k
\]
We can consequently without further ado write $Xf$ in the form:
\[
Xf = r + \alpha(z)\{xp + yq\}
\]
\Folio{151}{Chapter 8}{lie-III-contents}{\PrintNumber{151}{151}}Here finally we introduce $f(z)x$ as the new $x$ and $f(z)y$ as the new $y$, determining $f(z)$ from the differential equation:
\[
f'(z) + \alpha(z) \mathbin{.} f(z) = 0
\]
whereby $Xf$ becomes simply $= r$.

The group sought now has the shape:
\[
xq, \; xp - yq, \; yp, \; Z_1 p \ldots Z_l p, \; Z_1 q \cdots Z_l q, \; r,
\]
where the functions $Z_1 \ldots Z_l$ still have to be determined. For this purpose we form the infinitesimal transformation:
\[
(r, \; Z_k p) = Z_k' p
\]
which must necessarily possess the form:
\[
\sum_{1}^{l}{}^{\nu} b_{k\nu} Z_\nu p,
\]
From this it follows that the $Z_k$ satisfy the $l$ differential equations:
\[
Z_k' = \sum_{1}^{l}{}^{\nu} b_{k\nu} Z_\nu \range{k = 1 \ldots l}
\]
But we have already encountered differential equations of this form on \mbox{\Go{lie-tg-III-en-S-43}{p.~43}}; we find therefore that the group sought possesses the form:
\[
[5] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; r \\
e^{\lambda_k z} p, \; ze^{\lambda_k z} p, \ldots z^{m_k} e^{\lambda_k z} p \\
e^{\lambda_k z} q, \; ze^{\lambda_k z} q, \ldots z^{m_k} e^{\lambda_k z} q \\
{\scriptstyle (k = 1, 2 \ldots h;\; h > 0)}
\end{gathered}}
\]
Here $m_1, m_2 \ldots m_h$ are positive integers whose sum must equal $l - h$, whereas $\lambda_1,\allowbreak{} \lambda_2 \allowbreak{}\ldots \lambda_h$ are entirely arbitrary numbers, except that no two of them may be equal.

Thirdly, to the group:
\[
[3] \quad xq, \; xp - yq, \; yp, \; xp + yq, \; Z_1 p, \ldots Z_l p, \; Z_1 q, \ldots Z_l q
\]
we have to add an infinitesimal transformation of the form:
\[
r + \xi(x, y, z)p + \eta(x, y, z)q
\]
By exactly the same calculations as in the second case we find the group:
\[
[6] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; xp + yq, \; r \\
e^{\lambda_k z} p, \; ze^{\lambda_k z} p, \ldots z^{m_k} e^{\lambda_k z} p \\
e^{\lambda_k z} q, \; ze^{\lambda_k z} q, \ldots z^{m_k} e^{\lambda_k z} q \\
{\scriptstyle (k = 1, 2 \ldots h;\; h > 0)}
\end{gathered}}\;.
\]

\Folio{152}{Chapter 8}{lie-III-contents}{\PrintNumber{152}{152}}
All groups have thereby been found under which the invariant family of planes $z = \mathrm{const.}$ is transformed by a one-term group and under which no family of curves of the form $z = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ remains invariant.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{40}
\begin{center}
\emphasis{The Planes $z = \mathrm{const.}$ Are Transformed by a Two- or Three-Term Group.}
\end{center}

First to each of groups [4], [5], [6] an infinitesimal transformation:
\[
X_1 f = zr + \xi(x, y, z)p + \eta(x, y, z)q
\]
must be added.

In this way there follows without difficulty from group [4] the group:
\[
[7] \qquad \boxed{p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q, \; r, \; zr}\;.
\]

Secondly, if a group is to arise from group [5] by adding $X_1 f$, we can in any case assume $X_1 f$ in the form:
\[
X_1 f = zr + \alpha(z)(xp + yq)
\]
this follows exactly as in \mbox{\Go{lie-tg-III-en-Par-39}{§~39}}. We obtain further:
\[
(r, \; X_1 f) = r + \alpha'(z)(xp + yq),
\]
hence $\alpha'(z)$ must vanish and $\alpha(z)$ be free of $z$:
\[
X_1 f = zr + a(xp + yq).
\]
We now have:
\[
(z^{m_k} \mathbin{.} c^{\lambda_k z} p, \; X_1 f) = \{(a - m_k) z^{m_k} e^{\lambda_k z} - \lambda_k z^{m_k + 1} e^{\lambda_k z}\} p
\]
and this transformation must belong to group [5], which is evidently the case only when $\lambda_k$ vanishes.

We therefore obtain the group:
\[
[8] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; r, \; zr + a(xp + yq) \\
p, \; zp, \; z^2 p, \ldots z^m p \\
q, \; zq, \; z^2 q, \ldots z^m q
\end{gathered}}\;.
\]
The arbitrary parameter $a$ cannot be eliminated here.

Thirdly, if a group is to arise from group [6] by adding $X_1 f$, we can again assume that $X_1 f$ has the form:
\[
X_1 f = zr + \alpha(z)(xp + yq).
\]
\Folio{153}{Chapter 8}{lie-III-contents}{\PrintNumber{153}{153}}But now from the equation:
\[
(r, \; X_1 f) = r + \alpha'(z)(xp + yq)
\]
it can be concluded only that $\alpha'(z)$ is a constant and that $\alpha(z)$ possesses the form $az + b$, where $b$ can without further ado be set equal to zero. Now:
\[
X_1 f = zr + az(xp + yq),
\]
we thus obtain:
\[
(z^{m_k} e^{\lambda_k z} p, \; X_1 f) = (a - \lambda_k) z^{m_k + 1} e^{\lambda_k z} p - m_k z^{m_k} e^{\lambda_k z} p.
\]
This transformation must belong to group [6]; therefore all $\lambda_k$ must equal $a$, so that the group sought has the form:
\begin{gather*}
xq, \; xp - yq, \; yp, \; xp + yq, \; r, \; zr + az(xp + yq) \\
e^{az} p, \; ze^{az} p, \ldots z^m e^{az} p, \; e^{az} q, \; ze^{az} q, \ldots z^m e^{az} q.
\end{gather*}
Here finally we introduce $xe^{-az}$ as the new $x$ and $ye^{-az}$ as the new $y$, and obtain the group:
\[
[9] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; xp + yq, \; r, \; zr \\
p, \; zp, \; z^2 p \ldots z^m p \\
q, \; zq, \; z^2 q \ldots z^m q
\end{gathered}}\;.
\]

All that now remains is to add to groups [7], [8], [9] a transformation:
\[
X_1 f = z^2 r + \xi(x, y, z)p + \eta(x, y, z)q
\]
each.

From group [7] we obtain the following one:
\[
[10] \qquad \boxed{\begin{gathered}
p, \; q, \; xp, \; yp, \; xq, \; yq, \; x^2 p + xyq, \; xyp + y^2 q \\
r, \; zr, \; z^2 r
\end{gathered}}\;.
\]
Secondly, if we add transformation $X_2 f$ to group [8], we first recognize, as in \mbox{\Go{lie-tg-III-en-Par-39}{§~39}}, that we may assume $X_2 f$ in the form:
\[
X_2 f = z^2 r + \alpha(z)(xp + yq)
\]
Furthermore, we obtain:
\[
(r, \; X_2 f) = 2zr + \alpha'(z)(xp + yq),
\]
hence $\alpha'(z) = 2a$ and $\alpha(z) = 2az + b$. It now follows that:
\[
(z^m p, \; X_2 f) = bz^m p + (2a - m) z^{m+1} p,
\]
thus $2a = m$ must hold; further:
\[
\left(zr + \frac{m}{2}(xp + yq), \; X_2 f\right) = z^2 r + mz(xp + yq)
\]
and since $xp + yq$ must not occur, $b$ has the value zero.
\Folio{154}{Chapter 8}{lie-III-contents}{\PrintNumber{154}{154}}Consequently the group we seek can take the following form:
\[
[11] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; r, \; 2zr + m(xp + yq), \; z^2 r + mz(xp + yq) \\
p, \; zp, \ldots z^m p, \; q, \; zq, \ldots z^m q,
\end{gathered}}\;.
\]
Likewise, from group [9] there follows the group:
\[
[12] \qquad \boxed{\begin{gathered}
xq, \; xp - yq, \; yp, \; xp + yq, \; rzr, \; z^2 r + mz(xp + yq) \\
p, \; zp, \ldots z^m p, \; q, \; zq, \ldots z^m q
\end{gathered}}\;.
\]

The problem posed in \mbox{\Go{lie-tg-III-en-Par-37}{§~37}} is thereby settled, and we can enunciate the proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{8}{2} \textit{If a finite continuous group of the space $x, y, z$ leaves invariant a family of $\infty^1$ surfaces $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, but no family of curves of the form $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\psi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, it can always be brought by a point transformation to one of the twelve forms \textup{[1]} $\ldots$ \textup{[12]}.}

We turn now to the determination of all groups belonging to the second of our three kinds distinguished on \mbox{\Go{lie-tg-III-en-S-141}{p.~141}}.

\begin{center}\textbf{II. Groups Which Leave Invariant a Family of Curves $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ but No Family of Surfaces of the Form $\Omega(\varphi,\allowbreak{} \psi) = \mathrm{const.}$}\end{center}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{41}

Let $G_m$ be an $m$-term group under which the family of curves $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ remains invariant; if we choose $\varphi$ as the new $x$ and $\psi$ as the new $y$, this group appears in the form:
\begin{gather*}
X_k f = \xi_k(x, y)p + \eta_k(x, y)q + \zeta_k(x, y, z)r \\
{\scriptstyle (k = 1, \ldots m).}
\end{gather*}
Now if the $G_m$ is in particular to be a group of the desired constitution, it must not leave invariant any family of surfaces of the form $\Omega(x,\allowbreak{} y) = \mathrm{const.}$; it must therefore transform the $\infty^2$ curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ primitively or, what amounts to the same thing, the reduced group (see Vol.~I, p.~307, Proposition~4):
\[
\overline{X}_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots m}
\]
in the variables $x, y$ must be primitive. This condition is necessary and at the same time sufficient, for the reduced group indicates in what manner the $\infty^2$ curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ are transformed under the $G_m$.

Since the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_m f$ must be primitive, it is (see \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}) either a five-, six- or
\Folio{155}{Chapter 8}{lie-III-contents}{\PrintNumber{155}{155}}eight-term group and can by a suitable choice of the variables $x, y$ be brought to one of the three forms:
\hypertarget{lie-tg-III-en-Kap-8-Eq-mathfrakA}{}
\begin{gather}
p, \; q, \; xq, \; xp - yq, \; yp \tag{$\mathfrak{A}$} \\
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq \tag{$\mathfrak{B}$} \\
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq, \; x^2 p + xyq, \; xyp + y^2 q \tag{$\mathfrak{C}$}
\end{gather}
Thus if by $h$ we understand any one of the three numbers five, six, eight, and by:
\[
\overline{X}_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots h}
\]
the $h$-term group of the three groups $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$, then:
\begin{gather*}
\overline{X}_1 f + \zeta_1(x, y, z)r, \ldots, \overline{X}_h f + \zeta_h(x, y, z)r \\
F_1(x, y, z)r, \ldots, F_{m-h}(x, y, z)r
\end{gather*}
is the general form of an $m$-term group $G_m$ of the desired constitution.

Among the infinitesimal transformations of our $G_m$ there are $m - h$ independent ones which leave each individual straight line of the family $x = \mathrm{const.}$, $y = \mathrm{const.}$ at rest. These $m - h$ transformations have the form:
\[
F_1(x, y, z)r, \ldots F_{m-h}(x, y, z)r,
\]
according to Vol.~I, p.~307, Proposition~5, they generate an $(m - h)$-term invariant subgroup $G_{m-h}$ of our $G_m$. First we must investigate what different forms this $G_{m-h}$ can have.

The $G_{m-h}$ leaves each straight line $x = x_0$, $y = y_0$ invariant, but transforms the $\infty^1$ points of the straight line, and indeed (see \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}) by a zero-, one-, two- or three-term group. The first case occurs only when the $G_{m-h}$ shrinks to the identity transformation, thus when $h = m$. In the three remaining cases exactly the same method leads to the goal as we used on pp.~38 ff. in the plane to determine all $m$-term groups of the form:
\[
\Phi_1(x, y)q, \ldots \Phi_m(x, y)q
\]
For it follows that in the second case one can always bring the $G_{m-h}$ to the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-mathfrakD}{}
\begin{equation}\tag{$\mathfrak{D}$}
F_1(x, y)r, \ldots F_{m-h}(x, y)r
\end{equation}
by introducing a suitable function of $x, y, z$ as the new $z$. In the third case the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-mathfrakE}{}
\begin{equation}\tag{$\mathfrak{E}$}
F_1(x, y)r, \ldots F_{m-h-1}(x, y)r, \; zr
\end{equation}
can be attained. Finally, in the fourth case the $G_{m-h}$ is always three-term, and the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-mathfrakF}{}
\begin{equation}\tag{$\mathfrak{F}$}
r, \; zr, \; z^2 r
\end{equation}
can be obtained.

\Folio{156}{Chapter 8}{lie-III-contents}{\PrintNumber{156}{156}}
It is now evident how we must proceed to find all $m$-term groups $G_m$ of the desired constitution.

We begin by determining all groups $G_m$ under which the curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ are transformed by a five-term group, under which therefore the number $h = 5$ and the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_h f$ possesses form ($\mathfrak{A}$). Among these groups we first seek the five-term ones whose invariant subgroup $G_{m-h}$ consists merely of the identity transformation, then we seek in succession all those whose invariant subgroup possesses one of the forms $\mathfrak{D}$, $\mathfrak{E}$, $\mathfrak{F}$.

If we have determined in this way all groups $G_m$ under which the curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ are transformed by a five-term group, we add to each of the groups found in the most general manner an infinitesimal transformation:
\[
xp + yq + \zeta(x, y, z)r
\]
such that a group results again. Finally, to the groups thus obtained we add two further infinitesimal transformations:
\begin{gather*}
x^2 p + xyq + \zeta_1(x, y, z)r \\
xyp + y^2 q + \zeta_2(x, y, z)r
\end{gather*}
and we determine $\zeta_1$ and $\zeta_2$ in the most general manner such that we obtain a group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{42}
\begin{center}
\emphasis{The Curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ Are Transformed by a Five-Term Group.}
\end{center}

First all five-term groups of the form:
\[
p + \alpha r, \; q + \beta r, \; xq + \zeta_1 r, \; xp - yq + \zeta_2 r, \; yp + \zeta_3 r
\]
are to be determined, where $\alpha,\allowbreak{} \beta,\allowbreak{} \zeta_1,\allowbreak{} \zeta_2,\allowbreak{} \zeta_3$ are understood as functions of $x, y, z$.

The expression:
\[
(p + \alpha r, \; q + \beta r) = (\beta_x + \alpha \beta_z - \alpha_y - \beta \alpha_z)r
\]
must vanish identically, since an infinitesimal transformation of this form must not occur in the group; the two differential equations:
\[
\frac{\partial f}{\partial x} + \alpha \frac{\partial f}{\partial z} = 0, \quad \frac{\partial f}{\partial y} + \beta \frac{\partial f}{\partial z} = 0
\]
thus have a common solution which is certainly not free of $z$ (see Vol.~I, p.~91, Theorem~12). If we introduce this solution as the new $z$, $\alpha$ and $\beta$ become zero, while the remaining infinitesimal transformations of our group do not essentially change their form.

\Folio{157}{Chapter 8}{lie-III-contents}{\PrintNumber{157}{157}}
Furthermore, we obtain:
\[
(p, \; xq + \zeta_1 r) = q + \frac{\partial \zeta_1}{\partial x} r, \quad (q, \; xq + \zeta_1 r) = \frac{\partial \zeta_1}{\partial y} r,
\]
thus $\zeta_1$ and likewise $\zeta_2$ and $\zeta_3$ must be free of $x$ and $y$ and be functions of $z$ alone. If now $\zeta_1 \neq 0$, then by introducing a new $z$ we bring the transformation $xq + \zeta_1 r$ to the form $xq + r$; then it follows that:
\[
(xq + r, \; xp - yq + \zeta_2 r) = -2xq + \frac{\partial \zeta_2}{\partial z} \cdot r,
\]
hence:
\[
\frac{\partial \zeta_2}{\partial z} = -2, \quad \zeta_2 = -2z + a,
\]
where the constant $a$ can without further ado be set equal to zero. Finally we also find $\zeta_3 = -z^2$ and thus have the group:
\[
[13] \qquad \boxed{p, \; q, \; xq + r, \; xp - yq - 2zr, \; yp - z^2 r}\;.
\]
On the other hand, if $\zeta_1 = 0$, we recognize by combination that $\zeta_2$ and $\zeta_3$ also vanish, and thus obtain the group:
\[
[14] \qquad \boxed{p \; q, \; xq, \; xp - yq, \; yp}
\]
which incidentally is already contained among the groups [2] found on \mbox{\Go{lie-tg-III-en-S-147}{p.~147}}.

We turn now to the groups of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p + \zeta_1 r, \; q + \zeta_2 r, \; xq + \zeta_3 r, \; xp - yq + \zeta_4 r, \; yp + \zeta_5 r \\
F_1(x, y)r, \ldots F_l(x, y)r;
\end{gathered}\right.
\end{equation}
these are those under whose invariant subgroup:
\[
F_1(x, y)r, \ldots F_l(x, y)r
\]
the points of each straight line $x = y_0$, $y = y_0$ are transformed by a one-term group.

First let $l = 1$.

We introduce a new $z$ so that the transformation $F_1 r$ takes the simple form $r$. Our group then appears in the shape:
\hypertarget{lie-tg-III-en-Kap-8-Eq-8}{}
\begin{equation}\tag{8}
r, \; p + \zeta_1 r, \; q + \zeta_2 r, \; xq + \zeta_3 r, \; xp - yq + \zeta_4 r, \; yp + \zeta_5 r.
\end{equation}
By combination with $r$ we now find that $\zeta_k$ has the form:
\[
\zeta_k = a_k z + \varrho_k(x, y) \range{k = 1 \ldots 5},
\]
but:
\[
(p + (a_1 z + \varrho_1)r, \; xp - yq + (a_4 z + \varrho_4)r) = p + \psi(x, y)r,
\]
hence $a_1$ must vanish, and in the same manner it can be seen that $a_2 \ldots a_5$ are also zero. If we now introduce $z - \int \varrho_1 dx$ as
\Folio{158}{Chapter 8}{lie-III-contents}{\PrintNumber{158}{158}}the new $z$, the infinitesimal transformation $p + \varrho_1 r$ passes into $p$ and the transformation $q + \beta_2 r$ consequently takes the form:
\[
q + (Cx + \chi(y))r,
\]
where, however, function $\chi(y)$ can without further ado be set equal to zero; for this purpose we need only introduce $z - \int \chi dy$ as the new $z$. Group (8) therefore now reads:
\hypertarget{lie-tg-III-en-Kap-8-Eq-8p}{}
\begin{equation}\tag{8'}
r, \; p, \; q + Cxr, \; xq + \varrho_3(x, y)r, \; xp - yq + \varrho_4(x, y)r, \; yp + \varrho_5(x, y)r.
\end{equation}

By combination with $p$ we recognize that $\varrho_4$ has the form:
\[
\varrho_4 = ax + \varphi(y),
\]
on the other hand we obtain:
\[
(q + Cxr, \; xp - yq + (ax + \varphi)r) = -q + (\varphi'(y) - Cx)r,
\]
thus $\varphi'(y)$ is constant $= b$ and $\varphi(y) = by$, if we disregard the integration constant which is superfluous here. If we further introduce $z - ax + by$ as the new $z$, we obtain simply the transformation $xp - yq$, while $r$, $p$ and $q + Cxr$ do not essentially change. Further:
\[
(p, \; xq + \varrho_3 r) = q + \frac{\partial \varrho_3}{\partial x} r, \quad (q + Cxr, \; xq + \varrho_3 r) = \frac{\partial \varrho_3}{\partial y} r,
\]
hence, apart from a superfluous integration constant:
\[
\varrho_3 = \frac{1}{2} Cx^2 + ky;
\]
from the equation:
\[
\left(xp - yq, \; xq + \left(\frac{1}{2} Cx^2 + ky\right)r\right) = 2xq + (Cx^2 - ky)r
\]
it moreover follows that the constant $k$ vanishes. Finally we find in quite a similar manner that $\varrho_5 = \frac{1}{2} Cy^2$.

We have now reached our goal. For either $C = 0$, and then we have the group:
\[
[15] \qquad \boxed{r, \; p, \; q, \; xq, \; xp - yq, \; yp}
\]
or $C \neq 0$, and then we introduce $\frac{1}{C} z$ as the new $z$ and find the group:
\[
[16] \qquad \boxed{r, \; p, \; q + xr, \; xq + \frac{1}{2} x^2 r, \; xp - yq, \; yp + \frac{1}{2} y^2 r}\;.
\]

Of these two groups the first is contained among groups [5] on \mbox{\Go{lie-tg-III-en-S-151}{p.~151}}, and the second is already known to us from Vol.~II, pp.~419 f., specifically as an irreducible group of contact transformations of the plane $x, z$.

In group (7) let now $l > 1$.

\Folio{159}{Chapter 8}{lie-III-contents}{\PrintNumber{159}{159}}
We combine transformation $F_1(x, y) r$ with $p + \zeta_1 r$ and obtain:
\[
\left(F_1 \frac{\partial \zeta_1}{\partial z} - \frac{\partial F_1}{\partial x}\right) r\,;
\]
here the factor of $r$ must be a function of $x$ and $y$ alone, hence it follows that:
\[
\zeta_1 = \alpha_1(x, y) z + \beta_1(x, y)
\]
and in the same manner generally:
\[
\zeta_k = \alpha_k(x, y) z + \beta_k(x, y) \range{k = 1 \ldots 5}.
\]
In place of $z$ we now introduce the new variable:
\[
z_1 = \varphi(x, y) z + \psi(x, y)
\]
whereupon:
\[
p + (\alpha_1 z + \beta_1) r = p + \{(\varphi_x + \alpha_1 \varphi) z + \psi_x + \beta_1 \varphi\} r_1,
\]
we can therefore dispose of $\varphi$ and $\psi$ so that the coefficient of $r_1$ vanishes; in other words, we may assume $\zeta_1 = 0$ from the outset in group (7).

We obtain further:
\[
(p, \; q + (\alpha_2 z + \beta_2) r) = \left(\frac{\partial \alpha_2}{\partial x} z + \frac{\partial \beta_2}{\partial x}\right) r
\]
and conclude from this that $\alpha_2$ is free of $x$; by still introducing $\chi(y) z$ as the new $z$ and choosing $\chi'(y) + \alpha_2 \chi = 0$ we moreover achieve the disappearance of $\alpha_2$.

By combining $p$ and $q + \beta_2(x, y) r$ with:
\hypertarget{lie-tg-III-en-Kap-8-Eq-9}{}
\begin{equation}\tag{9}
\left\{\begin{gathered}
xq + (\alpha_3 z + \beta_3) r, \quad yp + (\alpha_5 z + \beta_5) r \\
xp - yq + (\alpha_4 z + \beta_4) r
\end{gathered}\right.
\end{equation}
we recognize that $\alpha_3$, $\alpha_4$ and $\alpha_5$ are constants, and then, by combining transformations (9) in pairs, that these constants vanish. Our group (7) therefore now has the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-7p}{}
\begin{equation}\tag{7'}
\left\{\begin{gathered}
p, \; q + \beta_2(x, y) r \\
xq + \beta_3(x, y) r, \quad xp - yq + \beta_4(x, y) r, \quad yp + \beta_5(x, y) r \\
F_1(x, y) r, \ldots F_l(x, y) r.
\end{gathered}\right.
\end{equation}

To determine functions $F_1 \ldots F_l$, we form the transformation:
\[
(p, \; F_k r) = \frac{\partial F_k}{\partial x} r,
\]
which shows that $F_k$ satisfies a differential equation of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-10}{}
\begin{equation}\tag{10}
\frac{\partial F_k}{\partial x} = \sum_{1}^{l}{}^{\nu} c_{k\nu} F_\nu
\end{equation}
\Folio{160}{Chapter 8}{lie-III-contents}{\PrintNumber{160}{160}}where the $c_{k\nu}$ are constants. By combination with $yp + \beta_5 r$ we likewise obtain an equation of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-10p}{}
\begin{equation}\tag{10'}
y \frac{\partial F_k}{\partial x} = \sum_{1}^{l}{}^{\nu} c'_{k\nu} F_\nu.
\end{equation}
By combining equations (10) and (10') one now sees easily that each of the $l + 1$ expressions:
\[
\frac{\partial^l F_k}{\partial x^l}, \quad y \frac{\partial^l F_k}{\partial x^l}, \quad y^2 \frac{\partial^l F_k}{\partial x^l}, \ldots y^l \frac{\partial^l F_k}{\partial x^l}
\]
can be represented in the form $C_1 F_1 + \cdots + C_l F_l$ with constant coefficients $C$; consequently an equation of the form:
\[
(a_0 + a_1 y + \cdots + a_l y^l) \frac{\partial^l F_k}{\partial x^l} = 0
\]
must hold, in which the constants $a$ do not all vanish. But from this it follows that $F_k$ is an entire function of $x$, at most of the $(l - 1)^{\mathrm{th}}$ degree. In exactly the same way, by combination with $q + \beta_2 r$ and with $xq + \beta_3 r$, it follows that $F_k$ is also an entire function of $y$, likewise at most of the $(l - 1)^{\mathrm{th}}$ degree.

Let us denote by $h$ the degree\,---\,different from zero\,---\,which the function $e_1 F_1 + \cdots + e_l F_l$, with the $l$ arbitrary parameters $e_1 \ldots e_l$, possesses in $x$ and $y$ taken together; then $\Sigma e_k F_k$ in any case has the form:
\[
\sum_{1}^{l}{}^{k} e_k F_k = \lambda_0 x^h + \lambda_1 x^{h-1} y + \cdots + \lambda_{h-1} x y^{h-1} + \lambda_h y^h + \cdots,
\]
where the omitted terms are of the $(h - 1)^{\mathrm{th}}$ and of lower order and where the constants $\lambda_0 \allowbreak{}\ldots \lambda_h$ certainly do not all vanish. Now if we combine the transformation:
\[
\sum_{1}^{l}{}^{k} e_k F_k \mathbin{.} r
\]
a sufficient number of times with $xq + \beta_3 r$ and with $yp + \beta_5 r$, we recognize that our group contains a transformation of the form:
\[
x^\varrho y^\sigma r
\]
where $\varrho$ and $\sigma$ are positive integers whose sum has the value $h$. By repeated combination with:
\[
xq + \beta_3 r, \; yp + \beta_5 r, \; p, \; q + \beta_2 r
\]
\Folio{161}{Chapter 8}{lie-III-contents}{\PrintNumber{161}{161}}it follows finally that every transformation of the form:
\[
x^\varrho y^\sigma \range{\varrho + \sigma \leqq h}
\]
is contained in our group; thus $\Sigma e_k F_k$ is the most general entire function of the $h^{\mathrm{th}}$ degree in $x$ and $y$.

We have thereby arrived at the following form of our group (7):
\hypertarget{lie-tg-III-en-Kap-8-Eq-7pp}{}
\begin{equation}\tag{7''}
\left\{\begin{gathered}
r, \; xr, \; yr, \; x^2 r, \; xyr, \; y^2 r, \ldots \\
\ldots x^h r, \; x^{h-1} yr, \ldots y^h r \range{h > 0} \\
p, \; q + \beta_2(x, y) r \\
xq + \beta_3(x, y) r, \quad xp - yq + \beta_4(x, y) r, \quad yp + \beta_5(x, y) r.
\end{gathered}\right.
\end{equation}

By combination with $p$ it appears that $q + \beta_2 r$ has the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-11}{}
\begin{equation}\tag{11}
q + (\mathfrak{a}_0 x^{h+1} + \mathfrak{a}_1 x^h y + \cdots + \mathfrak{a}_h x y^h + Y) r\,;
\end{equation}
here in the coefficient of $r$ all terms of $h^{\mathrm{th}}$ and lower order in $x$ and $y$ have been omitted, because they are superfluous. $Y$ is a function of $y$ alone, but it can without further ado be set equal to zero; for if one introduces $z - \int Y dy$ as the new $z$, then $Y$ vanishes and the remaining transformations of our group change either not at all or only inessentially.

We find further that $xq + \beta_3 r$ after omission of superfluous terms possesses the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{gathered}
xq + \Bigl\{\mathfrak{a}_0 \frac{x^{h+2}}{h+2} + \mathfrak{a}_1 \frac{x^{h+1}}{h+1} y + \cdots + \mathfrak{a}_h \frac{x^2}{2} y^h + \Phi(y) + {} \\
{} + \mathfrak{b}_0 x^{h+1} + \mathfrak{b}_1 x^h y + \cdots + \mathfrak{b}_h x y^h\Bigr\} r.
\end{gathered}\right.
\end{equation}
Here the constants $\mathfrak{b}$ may all be set equal to zero; to see this one need only introduce:
\[
z - \mathfrak{b}_0 x^h y - \mathfrak{b}_1 x^{h-1} \frac{y^2}{2} - \cdots - \mathfrak{b}_h \frac{y^{h+1}}{h+1}
\]
as the new $z$, whereby the remaining infinitesimal transformations of the group do not essentially change their shape.

If we now combine the two transformations (11) and (12) with one another, having previously set $Y$ and the $\mathfrak{b}$ equal to zero, we obtain a transformation of the shape:
\begin{gather*}
\Bigl\{\mathfrak{a}_1 \left(\frac{1}{h+1} - 1\right) x^{h+1} + 2\mathfrak{a}_2 \left(\frac{1}{h} - 1\right) x^h y + \cdots + {} \\
{} + h\mathfrak{a}_h \left(\tfrac{1}{2} - 1\right) x^2 y^{h-1} + \Phi'(y)\Bigr\} r,
\end{gather*}
which must belong to our group. Now since $h > 0$, we can conclude that $\mathfrak{a}_1 \allowbreak{}\ldots \mathfrak{a}_h$ vanish; furthermore $\Phi'(y)$ must be an entire
\Folio{162}{Chapter 8}{lie-III-contents}{\PrintNumber{162}{162}}function of the $h^{\mathrm{th}}$ degree in $y$; we may therefore, omitting the terms of $h^{\mathrm{th}}$ and lower order, set $\Phi(y) = \mathfrak{b} y^{h+1}$.

Transformations (11) and (12) now read:
\[
q + \mathfrak{a}_0 x^{h+1} r, \quad xq + \left(\mathfrak{a}_0 \frac{x^{h+2}}{h+2} + \mathfrak{b} y^{h+1}\right) r\,;
\]
combining them with $xp - yq + \beta_4(x,\allowbreak{} y) r$ we find the transformations:
\begin{align*}
&- q + \left(\frac{\partial \beta_4}{\partial y} - (h + 1) \mathfrak{a}_0 x^{h+1}\right) r \\
&- 2xq + \left(x \frac{\partial \beta_4}{\partial y} - \mathfrak{a}_0 x^{h+2} + (h + 1) \mathfrak{b} y^{h+1}\right) r,
\end{align*}
equations of the form:
\begin{align*}
\frac{\partial \beta_4}{\partial y} - (h + 1) \mathfrak{a}_0 x^{h+1} &= - \mathfrak{a}_0 x^{h+1} + G_h(x, y) \\
x \frac{\partial \beta_4}{\partial y} - \mathfrak{a}_0 x^{h+2} + (h + 1) \mathfrak{b} y^{h+1} &= - 2\mathfrak{a}_0 \frac{x^{h+2}}{h+2} - 2\mathfrak{b} y^{h+1} + \mathfrak{G}_h(x, y)
\end{align*}
must therefore hold, where $G_h$ and $\mathfrak{G}_h$ are understood as entire functions of the $h^{\mathrm{th}}$ degree in $x$ and $y$. These equations show first that $\mathfrak{b}$ vanishes and that $\mathfrak{G}_h$ is divisible by $x$; further they show that $\mathfrak{a}_0$ also has the value zero and that $G_h$ contains the variables $x$ and $y$ at most in the $(h - 1)^{\mathrm{th}}$ degree. From this in turn it follows that $\beta_4$, if superfluous terms are disregarded, is a function of $x$ alone; by combination with $p$ it further appears that we can set $\beta_4 = c x^{h+1}$. If finally we introduce $z - c \frac{x^{h+1}}{h+1}$ as the new $z$, $c$ also becomes zero.

In order to determine the remaining transformation $yp + \beta_5(x, y) r$, we combine it with:
\[
p, \; q, \; xq, \; xp - yq
\]
and convince ourselves first that:
\[
\frac{\partial \beta_5}{\partial x}, \quad \frac{\partial \beta_5}{\partial y}, \quad x \frac{\partial \beta_5}{\partial y}, \quad x \frac{\partial \beta_5}{\partial x} - y \frac{\partial \beta_5}{\partial y} + 2\beta_5
\]
are all entire functions of $x$, $y$ and at most of the degree $h$. But this is evidently only possible when the differential quotients:
\[
\frac{\partial \beta_5}{\partial x}, \quad \frac{\partial \beta_5}{\partial y}
\]
are at most of the $(h - 1)^{\mathrm{th}}$ degree, thus when $\beta_5$ itself does not exceed the $h^{\mathrm{th}}$ degree. Consequently we can without further ado set $\beta_5$ equal to zero and obtain for our group (7) the simple form:
\Folio{163}{Chapter 8}{lie-III-contents}{\PrintNumber{163}{163}}\[
[17] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; x^\varrho y^\sigma r \\
{\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}\;.
\]
Here indeed the positive integer $h$ is initially to be $> 0$, but also in the case $h = 0$ we obtain a group, namely the previously established [15].

We come to groups of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-13}{}
\begin{equation}\tag{13}
\left\{\begin{gathered}
p + \zeta_1 r, \; q + \zeta_2 r, \; xq + \zeta_3 r, \; xp - yq + \zeta_4 r, \; yp + \zeta_5 r \\
F_1(x, y) r, \ldots F_l(x, y) r, \; zr,
\end{gathered}\right.
\end{equation}
thus to those whose invariant subgroup:
\[
F_1(x, y) r, \ldots F_l(x, y) r, \; zr
\]
transforms the points of each straight line $x = x_0$, $y = y_0$ by a two-term group.

By combination with $F_1(x, y) r$ we obtain equations of the form:
\[
\begin{gathered}
F_1(x, y) \frac{\partial \zeta_k}{\partial z} - \chi_k(x, y) = a_k z + \sum_{1}^{l}{}^{\nu} c_{k\nu} F_\nu(x, y) \\
{\scriptstyle (k = 1 \ldots 5),}
\end{gathered}
\]
hence:
\[
\zeta_k = \alpha_k(x, y) z^2 + \beta_k(x, y) z + \gamma_k(x, y)\,;
\]
on the other hand, by combination with $zr$ we obtain:
\[
z \frac{\partial \zeta_k}{\partial z} - \zeta_k = a'_k z + \sum_{1}^{l}{}^{\nu} c'_{k\nu} F_\nu(x, y),
\]
consequently the $\alpha_k$ vanish, whereas the $\gamma_k$ have the form:
\[
\gamma_k = - \sum_{1}^{l}{}^{\nu} c'_{k\nu} F_\nu(x, y)
\]
and can accordingly be set equal to zero.

Now the six infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-8-Eq-14}{}
\begin{equation}\tag{14}
\left\{\begin{gathered}
zr, \; p + \beta_1(x, y) zr, \; q + \beta_2(x, y) zr \\
xq + \beta_3(x, y) zr, \quad xp - yq + \beta_4(x, y) zr, \quad yp + \beta_5(x, y) zr
\end{gathered}\right.
\end{equation}
visibly generate a six-term subgroup of group (13). If one introduces $z_1 = lz$ in place of $z$, this subgroup takes form (8) on \mbox{\Go{lie-tg-III-en-S-157}{p.~157}}; we can therefore transfer the explanations given there about group (8) immediately to group (14) and can conclude that group (14) can be brought to the form:
\begin{gather*}
zr, \; p, \; q + Cxzr, \; xp - yq \\
xq + \tfrac{1}{2} C x^2 zr, \; yp + \tfrac{1}{2} C y^2 zr
\end{gather*}
\Folio{164}{Chapter 8}{lie-III-contents}{\PrintNumber{164}{164}}if one introduces a suitable expression $z\varphi(x, y)$ as the new $z$. The remaining infinitesimal transformations:
\[
F_1(x, y) r \ldots F_l(x, y) r
\]
of group (13) do not thereby essentially change their form.

The determination of the functions $F_1 \ldots F_l$ would be very simple if the constant $C = 0$, and indeed\,---\,it can be demonstrated that $C$ cannot have a value different from zero.

For if we combine $F_k r$ with $p$ and with $yp + \tfrac{1}{2} C y^2 zr$, there result equations of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{gathered}
\frac{\partial F_k}{\partial x} = \sum_{1}^{l}{}^{\nu} \mathfrak{a}_{k\nu} F_\nu \\
y \frac{\partial F_k}{\partial x} - \tfrac{1}{2} C y^2 F_k = \sum_{1}^{l}{}^{\nu} \mathfrak{b}_{k\nu} F_\nu,
\end{gathered}\right.
\end{equation}
where the $\mathfrak{a}$ and $\mathfrak{b}$ are constants; from this it follows at once:
\[
\tfrac{1}{2} C y^2 F_k = y \sum_{1}^{l}{}^{\nu} \mathfrak{a}_{k\nu} F_\nu - \sum_{1}^{l}{}^{\nu} \mathfrak{b}_{k\nu} F_\nu.
\]
If $C \neq 0$, then in general for every positive integer $\tau > 1$, $l$ relations of the form:
\[
y^\tau F_k = y \sum_{1}^{l}{}^{\nu} \mathfrak{a}_{\tau k\nu} F_\nu + \sum_{1}^{l}{}^{\nu} \mathfrak{b}_{\tau k\nu} F_\nu \range{k = 1 \ldots l}
\]
would hold, but this is possible only if $F_1 \ldots F_l$ all vanish, which is excluded. Thus $C = 0$ must hold.

Since $C$ vanishes, we recognize from equations (15), just as on pp.~159 f., that the $F_k$ are entire functions of $x$; in fact the development given there for determining the $F_k$ can be applied word for word to the present case. In short, we find that our group (13) takes the form:
\[
[18] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; zr, \; x^\varrho y^\sigma r \\
{\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
where $h$ denotes a positive integer $\geqq 0$. If in particular $h = 0$, group [18] belongs to the groups [8] found on \mbox{\Go{lie-tg-III-en-S-152}{p.~152}}; it is obtained by setting $a$ and $m$ there equal to zero.

All that remains are the groups of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-16}{}
\begin{equation}\tag{16}
\left\{\begin{gathered}
p + \zeta_1 r, \; q + \zeta_2 r \\
xq + \zeta_3 r, \quad xp - yq + \zeta_4 r, \quad yp + \zeta_5 r \\
r, \; zr, \; z^2 r,
\end{gathered}\right.
\end{equation}
\Folio{165}{Chapter 8}{lie-III-contents}{\PrintNumber{165}{165}}whose invariant subgroup $r$, $zr$, $z^2 r$ transforms the points of each straight line $x = x_0$, $y = y_0$ by a three-term group.

To determine $\zeta_1 \allowbreak{}\ldots \zeta_5$ we combine with $r$ and $zr$ and obtain relations of the form:
\begin{align*}
\frac{\partial \zeta_k}{\partial z} &= a_k + b_k z + c_k z^2 \\
z \frac{\partial \zeta_k}{\partial z} - \zeta_k &= a'_k + b'_k z + c'_k z^2,
\end{align*}
but from this it follows immediately that $\zeta_k$ is free of $x$ and $y$ and is an entire function of the second degree in $z$; we can therefore set all $\zeta_k = 0$ and obtain the group:
\[
[19] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; r, \; zr, \; z^2 r}
\]
thus group [11] on \mbox{\Go{lie-tg-III-en-S-154}{p.~154}} for $m = 0$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{43}
\begin{center}
\emphasis{The Curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ Are Transformed by a Six-Term Group.}
\end{center}

We must now add to each of groups [13] \ldots\ [19] in the most general manner an infinitesimal transformation:
\[
Xf = xp + yq + \zeta(x, y, z) r
\]
such that a group results.

If $Xf$ is to be added to group [13], $\zeta$ must be a mere constant, as follows when one combines $Xf$ in succession with $p$, $q$ and $xq + r$. Furthermore:
\[
(xp - yq - 2zr, \; Xf) = 2\zeta r,
\]
hence $\zeta = 0$ must hold and we obtain the group:
\[
[20] \qquad \boxed{p, \; q, \; xq + r, \; xp - yq - 2zr, \; yp - z^2 r, \; xp + yq}\;.
\]

In the case of group [14], we recognize by combination with $p$ and $q$ that $\zeta$ is a function of $z$ alone. If $\zeta$ vanishes, we have the group:
\[
[21] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq}
\]
if on the other hand $\zeta \neq 0$, we can by a suitable choice of $z$ arrange that the group sought takes the form:
\[
[22] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + r}
\]
\Folio{166}{Chapter 8}{lie-III-contents}{\PrintNumber{166}{166}}Of these two groups we have already found the first once before, for it belongs to groups [3] on \mbox{\Go{lie-tg-III-en-S-149}{p.~149}}.

We need not treat group [15] separately, because it is contained among the groups of form [17]. We therefore immediately add transformation $Xf$ to [17].

By combination with $p$, $q$, $xq$ and $yp$, it follows that:
\[
\frac{\partial \zeta}{\partial x}, \; \frac{\partial \zeta}{\partial y}, \; x \frac{\partial \zeta}{\partial y}, \; y \frac{\partial \zeta}{\partial x}
\]
are entire functions of $x$ and $y$ of at most the degree $h$; consequently $\zeta$ has the form:
\[
\zeta = \varphi(z) + \sum_{i, k}^{i + k \leqq h} a_{ik} x^i y^k,
\]
where the $a_{ik}$ can without further ado be set equal to zero. To determine $\varphi(z)$ we combine with $r$ and find that $\varphi$ is a linear function of $z$. The group sought therefore reads as follows:
\[
[23] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + azr, \; x^\varrho y^\sigma r \\
{\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}\;.
\]
The arbitrary parameter $a$ cannot be eliminated; if this parameter in particular is zero and furthermore $h$ vanishes, group [23] belongs among those of form [6] on \mbox{\Go{lie-tg-III-en-S-151}{p.~151}}. But if $a \neq 0$ is $h = 0$, group [23] is contained among those of form [8] on \mbox{\Go{lie-tg-III-en-S-152}{p.~152}}.

If a group is to arise from group [16] by adding $Xf$, then $\zeta$ must possess the form $2z + ax + by$\,---\,as appears when $Xf$ is combined in succession with $p$, $r$, $q + xr$; by combination with $xp - yq$, however, one recognizes at once that $a$ and $b$ are zero. Thus one arrives at the group:
\[
[24] \qquad \boxed{r, \; p, \; q + xr, \; xq + \tfrac{1}{2} x^2 r, \; xp - yq, \; yp + \tfrac{1}{2} y^2 r, \; xp + yq + 2zr}
\]
which we already encountered in Vol.~II, p.~425, as an irreducible group of contact transformations of the plane $x$, $z$.

From group [18] we very readily obtain the following:
\[
[25] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp \\
xp + yq, \; zr, \; x^\varrho y^\sigma r \\
{\scriptstyle (\sigma + \varrho = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
which, as soon as $h$ has the value zero, belongs to groups [9] on \mbox{\Go{lie-tg-III-en-S-153}{p.~153}}. Finally, from group [19] there results:
\Folio{167}{Chapter 8}{lie-III-contents}{\PrintNumber{167}{167}}\[
[26] \qquad \boxed{\begin{gathered}
p, \; q, \; xp - yq, \; yp, \; xp + yq \\
r, \; zr, \; z^2 r
\end{gathered}}
\]
which coincides with group [12] on \mbox{\Go{lie-tg-III-en-S-154}{p.~154}} when $m = 0$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{44}
\begin{center}
\emphasis{The Curves $x = \mathrm{const.}$, $y = \mathrm{const.}$ Are Transformed by an Eight-Term Group.}
\end{center}

To each of groups [20] \ldots\ [26] two infinitesimal transformations of the shape:
\begin{alignat*}{3}
X_1 f &= x^2 p &&{}+ xyq   &&{}+ \zeta_1(x, y, z) r \\
X_2 f &= xyp   &&{}+ y^2 q &&{}+ \zeta_2(x, y, z) r
\end{alignat*}
must now still be added.

With group [20] we obtain:
\[
(p, \; X_1 f) = 2xp + yq + \frac{\partial \zeta_1}{\partial x} r
\]
and this expression must possess the form:
\[
\tfrac{3}{2}(xp + yq) + \tfrac{1}{2}(xp - yq - 2zr)
\]
hence:
\[
\frac{\partial \zeta_1}{\partial x} = - z.
\]
On the other hand, by combination with $q$ it follows:
\[
\frac{\partial \zeta_1}{\partial y} = 1,
\]
so that we find:
\[
X_1 f = x^2 p + xyq + \bigl(y - xz + \psi(z)\bigr) r.
\]
But now:
\[
(xp + yq, \; X_1 f) = x^2 p + xyq + (y - xz) r,
\]
consequently $\psi$ vanishes; finally we obtain:
\begin{align*}
(yp - z^2 r, \; X_1 f) &= xyp + y^2 q + z(y - xz) r \\
                       &= X_2 f.
\end{align*}
The group sought reads as follows:
\[
[27] \qquad \boxed{\begin{gathered}
p, \; q, \; xq + r, \; xp - yq - 2zr, \; yp - z^2 r, \; xp + yq \\
x^2 p + xyq + (y - xz) r, \; xyp + y^2 q + z(y - xz) r
\end{gathered}}\;.
\]

From groups [21] and [22] we obtain without difficulty, by combining $X_1 f$ in succession with $p$, $q$, $xp - yq$ and $yp$, the following two:
\[
[28] \qquad \boxed{p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq, \; x^2 p + xyq, \; xyp + y^2 q}
\]
\[
[29] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + r \\
x^2 p + xyq + \tfrac{3}{2} xr, \; xyp + y^2 q + \tfrac{3}{2} yr
\end{gathered}}
\]
the first of which is none other than group [1] on \mbox{\Go{lie-tg-III-en-S-145}{p.~145}}.

\Folio{168}{Chapter 8}{lie-III-contents}{\PrintNumber{168}{168}}
To find the group which arises from group [23] by adding $X_1 f$ and $X_2 f$, we combine $X_1 f$ first with $x^h r$ and with $y^h r$. This yields two equations of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-17}{}
\begin{equation}\tag{17}
x^h \frac{\partial \zeta_1}{\partial z} - hx^{h+1} = G_1(x, y), \quad y^h \frac{\partial \zeta_1}{\partial z} - hxy^h = G_2(x, y),
\end{equation}
where $G_1$ and $G_2$ are entire functions of degree $h^{\mathrm{th}}$ or lower in $x$ and $y$. By combining these two equations we recognize that:
\hypertarget{lie-tg-III-en-Kap-8-Eq-18}{}
\begin{equation}\tag{18}
\frac{\partial \zeta_1}{\partial z} = hx + b
\end{equation}
where $b$ denotes a constant.

Now we combine $X_1 f$ in succession with $p$, $q$ and $xq$ and obtain equations of the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
\frac{\partial \zeta_1}{\partial x} = \frac{3a}{2} z + G_3(x, y), \quad \frac{\partial \zeta_1}{\partial y} = G_4(x, y) \\
x \frac{\partial \zeta_1}{\partial y} = G_5(x, y),
\end{gathered}\right.
\end{equation}
where $G_3$, $G_4$, $G_5$ are again understood as entire functions of degree $h^{\mathrm{th}}$ or lower in $x$ and $y$. From (19) it immediately follows that $G_4$ is of at most the $(h - 1)^{\mathrm{th}}$ degree in $x$ and $y$ and that $G_3$ possesses the form:
\[
G_3(x, y) = cx^h + \sum_{i, k}^{i + k < h} c_{ik} x^i y^k.
\]
From (18) and (19) taken together it follows further that $a = \frac{2}{3} h$ and:
\[
\zeta_1 = hxz + bz + c \frac{x^{h+1}}{h+1},
\]
where the terms of $h^{\mathrm{th}}$ and lower order in $x$ and $y$ are omitted as superfluous.

Finally we combine $X_1 f$ with $xp - yq$ and obtain:
\[
x \frac{\partial \zeta_1}{\partial x} - y \frac{\partial \zeta_1}{\partial y} = \zeta_1 + \sum_{i, k}^{i + k \leqq h} d_{ik} x^i y^k;
\]
if here we substitute for $\zeta_1$ the value found earlier, we recognize that $b$ vanishes and that $X_1 f$ has the form:
\[
X_1 f = x^2 p + xyq + hxzr + cxr,
\]
where $c$ is always $= 0$ if $h \neq 0$; at the same time:
\[
(yp, \; X_1 f) = xyp + y^2 q + hyzr + cyr = X_2 f.
\]
If $h \neq 0$ or $h = 0$ and $c = 0$, we have the group:
\[
[30] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq + \frac{2h}{3} zr \\
x^2 p + xyq + hxzr, \; xyp + y^2 q + hyzr \\
x^\varrho y^\sigma r \qquad {\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
\Folio{169}{Chapter 8}{lie-III-contents}{\PrintNumber{169}{169}}which for $h = 0$ coincides with group [4], \mbox{\Go{lie-tg-III-en-S-149}{p.~149}}. But if $h = 0$ and $c \neq 0$, we introduce $e^{\frac{z}{c}}$ as the new $z$ and obtain the group:
\[
[31] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq, \; zr \\
x^2 p + xyq + xzr, \; xyp + y^2 q + yzr
\end{gathered}}\;.
\]

No group can arise from group [24] by adding $X_1 f$ and $X_2 f$, for by combining $X_1 f$ with $p$ and $r$ it appears that $\zeta_1$ would have to satisfy two differential equations of the form:
\[
\frac{\partial \zeta_1}{\partial x} = 3z + a, \quad \frac{\partial \zeta_1}{\partial z} = b
\]
which is evidently impossible.

If we add $X_1 f$ and $X_2 f$ to group [25], there result by combination of $X_1 f$ with $x^h r$ and $y^h r$ two equations of the form:
\begin{alignat*}{2}
&x^h \frac{\partial \zeta_1}{\partial z} - hx^{h+1} &&= G_1(x, y) + a_1 z \\
&y^h \frac{\partial \zeta_1}{\partial z} - hxy^h    &&= G_2(x, y) + a_2 z,
\end{alignat*}
where $G_1$ and $G_2$ have the same meaning as in equations (17) on \mbox{\Go{lie-tg-III-en-S-168}{p.~168}}. We conclude from this that $a_1$ and $a_2$ vanish and that the following holds:
\[
\frac{\partial \zeta_1}{\partial z} = hx + b
\]
Further, by combination with $zr$ we obtain an equation:
\[
z \frac{\partial \zeta_1}{\partial z} - \zeta_1 = \sum_{i, k}^{i + k \leqq h} a_{ik} x^i y^k + a_3 z,
\]
so that:
\[
\zeta_1 = hxz + bz - a_3 z - \sum_{i, k}^{i + k \leqq h} a_{ik} x^i y^k,
\]
where however the constants $b$, $a_3$ and $a_{ik}$ can without further ado be set equal to zero. Finally:
\[
(yp, \; X_1 f) = xyp + y^2 q + hyzr,
\]
thus there results the group:
\[
[32] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq \\
x^2 p + xyq + hxzr, \; xyp + y^2 q + hyzr \\
zr, \; x^\varrho y^\sigma r \qquad {\scriptstyle (\varrho + \sigma = 0, 1, 2 \ldots h)}
\end{gathered}}
\]
which for $h = 0$ coincides with group [7] on \mbox{\Go{lie-tg-III-en-S-152}{p.~152}}.

\Folio{170}{Chapter 8}{lie-III-contents}{\PrintNumber{170}{170}}
Finally, we still have to add $X_1 f$ and $X_2 f$ to group [26]; by combination with $r$ and $zr$ we immediately find that $\zeta_1$ and $\zeta_2$ must be free of $x$ and $y$ and must be entire functions of the second degree in $z$. The group thus obtained:
\[
[33] \qquad \boxed{\begin{gathered}
p, \; q, \; xq, \; xp - yq, \; yp, \; xp + yq \\
x^2 p + xyq, \; xyp + y^2 q \\
r, \; zr, \; z^2 r
\end{gathered}}
\]
we have already encountered on \mbox{\Go{lie-tg-III-en-S-153}{p.~153}} as group [10].

The problem we posed for ourselves in \mbox{\Go{lie-tg-III-en-Par-41}{§~41}} is now settled. The following holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{8}{3} \textit{If a finite continuous group of the space $x$, $y$, $z$ leaves a family of curves:}
\[
\varphi(x, y, z) = \mathrm{const.}, \quad \psi(x, y, z) = \mathrm{const.}
\]
\textit{invariant, but no family of surfaces of the form:}
\[
\Omega\bigl(\varphi(x, y, z), \; \psi(x, y, z)\bigr) = \mathrm{const.},
\]
\textit{then it is similar by a point transformation of the space $x$, $y$, $z$ to one of the groups:} [13] \ldots\ [33].

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{45}
\begin{center}
\emphasis{General Remarks on the Remaining Imprimitive Groups of the Space $x$, $y$, $z$.}
\end{center}

There remain now all groups of space under which a family of curves $\varphi = \mathrm{const.}$, $\psi = \mathrm{const.}$ remains invariant, whose curves can be collected into an invariant family of $\infty^1$ surfaces $\Omega(\varphi,\allowbreak{} \psi) = \mathrm{const.}$. If we choose the variables $x$, $y$, $z$ so that the invariant family of surfaces takes form $x = \mathrm{const.}$ and the invariant family of curves form $x = \mathrm{const.}$, $y = \mathrm{const.}$, the infinitesimal transformations of every $m$-term group $G_m$ of the kind in question read as follows:
\hypertarget{lie-tg-III-en-Kap-8-Eq-20}{}
\begin{equation}\tag{20}
\left\{\begin{gathered}
X_k f = \xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r \\
{\scriptstyle (k = 1 \ldots m)\,.}
\end{gathered}\right.
\end{equation}
The problem would thus be to determine all groups of this form.

We content ourselves, as already announced on \mbox{\Go{lie-tg-III-en-S-141}{p.~141}}, with some indications.

To group $G_m$ there belongs a certain reduced group in the
\Folio{171}{Chapter 8}{lie-III-contents}{\PrintNumber{171}{171}}two variables $x$ and $y$. This reduced group is generated by the $m$ reduced infinitesimal transformations:
\[
\overline{X}_k f = \xi_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots m}
\]
it is isomorphic with the $G_m$ and indicates how the $\infty^2$ straight lines $x = \mathrm{const.}$, $y = \mathrm{const.}$ are transformed under the $G_m$; it is moreover visibly imprimitive. In particular it can even occur that the reduced group shrinks to the identity transformation.

In Chapters 3 and 4 we have reduced all imprimitive groups in two variables to certain normal forms; we can therefore from the outset imagine the variables $x$ and $y$ chosen so that the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_m f$ acquires one of the normal forms found then. If we do so, and assume say that the reduced group is $l$-term, the infinitesimal transformations of the $G_m$ can be written as follows:
\hypertarget{lie-tg-III-en-Kap-8-Eq-21}{}
\begin{equation}\tag{21}
\left\{\begin{alignedat}{3}
X_k f &= \xi_k(x) p + \eta_k(x, y) q + {} && \zeta_k(x, y, z) r && \range{k = 1 \ldots l} \\
X_{l+j} f &= && F_j(x, y, z) r && \range{j = 1 \ldots m - l},
\end{alignedat}\right.
\end{equation}
where now the $l$ reduced infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-8-Eq-22}{}
\begin{equation}\tag{22}
\overline{X}_k f = \xi_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots l}
\end{equation}
in the variables $x$ and $y$ are mutually independent and generate an $l$-term imprimitive group which possesses one of the normal forms given on pp.~71 ff.

It is clear from the foregoing considerations that the problem of determining all groups of form (20) falls into a series of separate problems; for to find all these groups one must put in succession all the imprimitive groups in $x$ and $y$ collected on pp.~71 ff. in place of the reduced group (22), and each time group (22) has been chosen one must seek all groups of form (21).

The question now remains how to find all groups of form (21) when the reduced group (22) has been chosen in a definite manner.

To answer this question we start from the fact that the $m - l$ independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-8-Eq-23}{}
\begin{equation}\tag{23}
X_{l+j} f = F_j(x, y, z) r \range{j = 1 \ldots m - l}
\end{equation}
generate an $(m - l)$-term invariant subgroup of group (21), namely the largest subgroup of this group under which all $\infty^2$ straight lines $x = \mathrm{const.}$, $y = \mathrm{const.}$ remain at rest. We have already encountered groups of form (23) on \mbox{\Go{lie-tg-III-en-S-155}{p.~155}} and at that time
\Folio{172}{Chapter 8}{lie-III-contents}{\PrintNumber{172}{172}}showed that four cases are to be distinguished. First, namely, group (23) may consist merely of the identity transformation; this occurs if $m - l$ has the value zero. In the remaining three cases, one can always bring group (23) to a certain simple form by introducing a suitable function of $x, y, z$ as the new $z$, and one can always attain in the second case the form:
\[
F_1(x, y) r, \ldots F_{m-l}(x, y) r \range{m - l > 0}
\]
in the third case the form:
\[
F_1(x, y) r, \ldots F_{m-l-1}(x, y) r, \; zr \range{m - l > 1},
\]
and finally in the fourth case the form:
\[
r, \; zr, \; z^2 r.
\]

Corresponding to these four cases we must also distinguish four cases with group (21) when the reduced group (22) is given. In the first case group (21) has the following shape:
\hypertarget{lie-tg-III-en-Kap-8-Eq-24}{}
\begin{equation}\tag{24}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r \range{k = 1 \ldots l}
\end{equation}
in the second this one:
\hypertarget{lie-tg-III-en-Kap-8-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{array}{cl}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r & \range{k = 1 \ldots l} \\[2pt]
F_j(x, y) r & \range{j = 1 \ldots h}
\end{array}\right.
\end{equation}
where $h > 0$; in the third case this:
\hypertarget{lie-tg-III-en-Kap-8-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{array}{cl}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r & \range{k = 1 \ldots l} \\[2pt]
zr, \; F_j(x, y) r & \range{j = 1 \ldots h},
\end{array}\right.
\end{equation}
where likewise $h > 0$ must hold; finally, in the fourth case group (21) reads as follows:
\hypertarget{lie-tg-III-en-Kap-8-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{array}{cl}
\xi_k(x) p + \eta_k(x, y) q + \zeta_k(x, y, z) r & \range{k = 1 \ldots l} \\[2pt]
r, \; zr, \; z^2 r. &
\end{array}\right.
\end{equation}

Everything therefore now depends on determining the functions $\zeta_1 \allowbreak{}\ldots \zeta_l$ and $F_1 \ldots F_h$ in each case in the most general manner so that a group results, and then bringing this group by a suitable choice of the variables $z$ to as simple a form as possible.

The calculations required for this present no difficulties of principle. For example, we can write down all groups of form (27) at once; for in this case it follows by combination with $r$ and $zr$ that $\zeta_1 \allowbreak{}\ldots \zeta_l$ are free of $x$ and $y$ and are entire functions of the second degree in $z$; we may therefore set $\zeta_1 \allowbreak{}\ldots \zeta_l$ equal to zero and find that to each reduced group (22) there belongs only one group of form (27), namely this one:
\Folio{173}{Chapter 8}{lie-III-contents}{\PrintNumber{173}{173}}
\begin{gather*}
\xi_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots l} \\
r, \; zr, \; z^2 r.
\end{gather*}
The calculations become more extensive in the remaining cases, but they can always actually be carried out.

One can also apply another method to determine the groups discussed here.

If $\mathfrak{G}_m$ is an $m$-term group of the desired constitution, there is at least one family of $\infty^1$ surfaces invariant under $\mathfrak{G}_m$. If we bring this family of surfaces to form $z = \mathrm{const.}$ and then introduce a suitable function of $z$ as the new $z$, $\mathfrak{G}_m$ appears in the form:
\begin{gather*}
\alpha_k(x, y, z) p + \beta_k(x, y, z) q + (a_k + b_k z + c_k z^2) r \\
{\scriptstyle (k = 1 \ldots m).}
\end{gather*}

Our $\mathfrak{G}_m$ contains an invariant subgroup:
\hypertarget{lie-tg-III-en-Kap-8-Eq-28}{}
\begin{equation}\tag{28}
X_j f = \xi_j(x, y, z) p + \eta_j(x, y, z) q \range{j = 1 \ldots l},
\end{equation}
under which each of the $\infty^1$ planes $z = \mathrm{const.}$ remains invariant and whose number of parameters $l$ is at least equal to $m - 3$. Since in addition the $\mathfrak{G}_m$ leaves at least one family of curves of the form $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant, it is clear that group (28) transforms each of the $\infty^1$ planes $z = \mathrm{const.}$ imprimitively. Conversely, from the considerations on pp.~142 f. it follows that the $\mathfrak{G}_m$ leaves a family of curves of the form $z = \mathrm{const.}$, $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant only if its invariant subgroup (28) transforms each of the $\infty^1$ planes $z = \mathrm{const.}$ imprimitively. Consequently it follows that the following procedure must also lead to the determination of the groups sought here:

One first seeks all groups of form (28) under which each of the $\infty^1$ planes $z = \mathrm{const.}$ is transformed imprimitively, and brings them by suitable transformations of the shape:
\hypertarget{lie-tg-III-en-Kap-8-Eq-29}{}
\begin{equation}\tag{29}
x_1 = \chi(x, y, z), \quad y_1 = \psi(x, y, z), \quad z_1 = z
\end{equation}
to as simple normal forms as possible. To each of the groups found one adds in the most general manner an infinitesimal transformation of the form:
\[
r + \alpha_0(x, y, z) p + \beta_0(x, y, z) q
\]
such that a group results again, and brings this group to normal forms by transformations (29). To the groups thus found one again adds a transformation:
\[
zr + \alpha_1(x, y, z) p + \beta_1(x, y, z) q
\]
and finally a third transformation:
\[
z^2 r + \alpha_2(x, y, z) p + \beta_2(x, y, z) q
\]
\Folio{174}{Chapter 8}{lie-III-contents}{\PrintNumber{174}{174}}is added. Incidentally, one must not forget here the case in which group (28) shrinks to the identity transformation.

But how does one find groups of form (28)?

Since group (28) transforms each of the $\infty^1$ planes $z = \mathrm{const.}$ imprimitively, it is transformed, when one gives $z$ a constant value $c$, into an imprimitive group:
\hypertarget{lie-tg-III-en-Kap-8-Eq-30}{}
\begin{equation}\tag{30}
\mathfrak{X}_j f = \xi_j(x, y, c) p + \eta_j(x, y, c) q \range{j = 1 \ldots l}
\end{equation}
in the two variables $x, y$, and indeed group (30) is visibly isomorphic with group (28). Group (30) can now by a suitable choice of $x$ and $y$ be transferred into one of the imprimitive groups collected on pp.~71--73. If we therefore understand by:
\[
U_k f = u_k(x) p + v_k(x, y) q \range{k = 1 \ldots h}
\]
a certain one of the imprimitive groups on pp.~71 ff., it is evident that group (28) can always be brought by a transformation (29) to the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-28p}{}
\begin{equation}\tag{28'}
X_j f = \sum_{1}^{h}{}^{\tau} Z_{j\tau} U_\tau f \range{j = 1 \ldots l}
\end{equation}
where the $Z_{j\tau}$ are understood as functions of $z$ alone.

Thus, to find all groups of form (28) under which each plane $z = \mathrm{const.}$ is transformed imprimitively, one must substitute in succession for $U_1 f \ldots U_h f$ in (28') each individual one of the imprimitive groups on pp.~71--73, then in each individual case determine the $Z_{j\tau}$ in the most general manner as functions of $z$ alone such that a group results whose number of terms is at least $h$; finally one must bring group (28') by transformations of form (29) to as simple normal forms as possible. However, one may only use those transformations of form (29) which are so constituted that the group $U_1 f \ldots U_h f$ remains invariant under the transformation:
\hypertarget{lie-tg-III-en-Kap-8-Eq-29p}{}
\begin{equation}\tag{29'}
x_1 = \chi(x, y, c), \quad y_1 = \psi(x, y, c)
\end{equation}
with the arbitrary parameter $c$.

These calculations too can always be carried out; they become particularly simple when the group $U_1 f \ldots U_h f$ of the plane $x, y$ transforms the $\infty^1$ curves $x = \mathrm{const.}$ by a three-term group. We wish therefore to enter into this case somewhat more closely.

If the group $U_1 f \ldots U_h f$ transforms the curves $x = \mathrm{const.}$ by a three-term group, it has the form:
\Folio{175}{Chapter 8}{lie-III-contents}{\PrintNumber{175}{175}}
\hypertarget{lie-tg-III-en-Kap-8-Eq-31}{}
\begin{equation}\tag{31}
\left\{\begin{gathered}
V_1 f = p + w_1(x, y) q, \quad V_2 f = xp + w_2(x, y) q \\
V_3 f = x^2 p + w_3(x, y) q \\
W_\tau f = w_{3+\tau}(x, y) q \\
{\scriptstyle (\tau = 1 \ldots h - 3).}
\end{gathered}\right.
\end{equation}
Here $W_1 f \allowbreak{}\ldots W_{h-3} f$ generate an $(h - 3)$-term invariant subgroup of the whole group; in addition, as is easy to recognize, one can always arrange matters so that by $V_1 f, V_2 f, V_3 f$ alone a three-term subgroup of the known composition (see \mbox{\Go{lie-tg-III-en-S-13}{p.~13}}):
\[
(V_1 V_2) = V_1 f, \quad (V_1 V_3) = 2 V_2 f, \quad (V_2 V_3) = V_3 f
\]
is generated.

Group (28') in our case takes the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
X_j f = Z_{j1} V_1 f + Z_{j2} V_2 f + Z_{j3} V_3 f + \sum_{1}^{h-3}{}^{\tau} Z_{j,\, 3+\tau} W_\tau f \\
{\scriptstyle (j = 1 \ldots l),}
\end{gathered}\right.
\end{equation}
where the $Z$ are such functions of $z$ alone that the $h$-rowed determinants of the matrix:
\[
\begin{vmatrix}
Z_{j1} \ldots Z_{jl} \\
{\scriptstyle (j = 1 \ldots h)}
\end{vmatrix}
\]
do not all vanish.

To simplify the form of group (32), we note that the $l$ reduced infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-8-Eq-33}{}
\begin{equation}\tag{33}
\overline{X}_j f = Z_{j1} V_1 f + Z_{j2} V_2 f + Z_{j3} V_3 f \range{j = 1 \ldots l}
\end{equation}
generate a group isomorphic with group (32). To this reduced group we can apply the considerations on pp.~40 f., and thus recognize\EDNote{fn22}{175}{*)}{One arrives at the same result by considerations such as we applied on pp.~144 f.} that it is three-term. If we consider further that under the assumptions made the infinitesimal transformations:
\[
Z_{j1} p + Z_{j2} xp + Z_{j3} x^2 p \range{j = 1 \ldots l}
\]
also generate a three-term group and that this (see pp.~41 ff.) can by a transformation of the form:
\[
x_1 = \frac{\lambda(z) x + \mu(z)}{\nu(z) x + \varrho(z)}, \quad z_1 = z
\]
be brought to the form $p_1,\allowbreak{} x_1 p_1,\allowbreak{} x_1^2 p_1$, we recognize immediately that group (33) can by a transformation of the shape:
\hypertarget{lie-tg-III-en-Kap-8-Eq-34}{}
\begin{equation}\tag{34}
x_1 = \frac{\lambda(z) x + \mu(z)}{\nu(z) x + \varrho(z)}, \quad y_1 = \Phi(x, y, \lambda, \mu, \nu, \varrho), \quad z_1 = z
\end{equation}
\Folio{176}{Chapter 8}{lie-III-contents}{\PrintNumber{176}{176}}acquire the form $V_1 f, V_2 f, V_3 f$; evidently one finds this transformation (34) when in the most general finite transformation:
\[
x_1 = \frac{\lambda x + \mu}{\nu x + \varrho}, \quad y_1 = \Phi(x, y, \lambda, \mu, \nu, \varrho)
\]
of the group $V_1 f, V_2 f, V_3 f$ one determines the parameters $\lambda,\allowbreak{} \mu,\allowbreak{} \nu,\allowbreak{} \varrho$ in a suitable manner as functions of $z$.

If we now apply transformation (34) to group (32), the latter takes the form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-32p}{}
\begin{equation}\tag{32'}
\left\{\begin{gathered}
V_k f + \sum_{1}^{h-3}{}^{\tau} Z'_{k\tau} W_\tau f \\
\sum_{1}^{h-3}{}^{\tau} Z_{\nu\tau} W_\tau f \\
{\scriptstyle (k = 1, 2, 3;\; \nu = 1 \ldots l - 3),}
\end{gathered}\right.
\end{equation}
where the $Z'$ and $Z$ are again functions of $z$ alone. Here, however, one recognizes readily in every individual case that the $Z'$ can all be made zero, thus that group (32') can acquire the simple form:
\hypertarget{lie-tg-III-en-Kap-8-Eq-32pp}{}
\begin{equation}\tag{32''}
V_1 f, \; V_2 f, \; V_3 f, \; \sum_{1}^{h-3}{}^{\tau} Z_{\nu\tau} W_\tau f \range{\nu = 1 \ldots l - 3}.
\end{equation}
Finally, by combining these transformations in pairs one readily determines the $Z$ in the most general manner so that a group with at least $h$ parameters results.

For example, if group $U_1 f \ldots U_h f$ has the form:
\[
yq, \; p, \; xp, \; x^2 p + xyq
\]
(the third group on \mbox{\Go{lie-tg-III-en-S-72}{p.~72}}), we set:
\begin{gather*}
V_1 f = p, \quad V_2 f = 2xp + yq, \quad V_3 f = x^2 p + xyq \\
W_1 f = yq.
\end{gather*}
The foregoing considerations then show that group (32), under a suitable transformation of form (34), takes the shape:
\hypertarget{lie-tg-III-en-Kap-8-Eq-35}{}
\begin{equation}\tag{35}
\left\{\begin{gathered}
p, \; 2xp + yq, \; x^2 p + xyq \\
Z_1 yq, \ldots Z_{l-3} yq
\end{gathered}\right.
\end{equation}
Here $l > 3$ must hold; the $Z$ are quite arbitrary functions of $z$ satisfying no relation:
\[
C_1 Z_1 + \cdots + C_{l-3} Z_{l-3} = 0
\]
with constant coefficients.

\Folio{177}{Chapter 8}{lie-III-contents}{\PrintNumber{177}{177}}
The calculations are somewhat more involved if group $U_1 f \ldots U_h f$ does not transform the curves $x = \mathrm{const.}$ by a three-term group, yet even then they can always be carried out.

Naturally, in view of the large number of groups to be determined, one will apply not merely one of the two methods developed here for their determination, but carry out the calculation by each of the two methods, in order to be sure of having overlooked no group.

We shall occupy ourselves no further with these calculations. We wish to mention only one thing. It turns out, namely, \textit{that every \textup{transitive} group of the space $x, y, z$ can be brought to such a form that the coefficients of $p, q$ and $r$ become entire functions of $x, y, z$ and of certain exponential expressions $e^{\lambda_1},\allowbreak{} e^{\lambda_2},\allowbreak{} \ldots$, where $\lambda_1,\allowbreak{} \lambda_2 \ldots$ are understood as linear functions of $x, y, z$}\EDNote{fn23}{177}{*)}{Lie carried out the determination of all imprimitive groups of the space $x, y, z$, admittedly by extraordinarily extensive calculations, as early as the years 1878 and 1879, and in doing so found the stated proposition about transitive groups. By the methods developed here, which Lie found only in the course of these calculations, the determination of all imprimitive groups of the space $x, y; z$ is immensely facilitated, for by these methods the whole problem is divided into a large number of separate problems, each of which can be settled by itself without requiring the others to have been settled beforehand. By the developments of the text the reader is put in a position to determine without difficulty every category of imprimitive groups of the space $x, y, z$ whose knowledge he may desire.}. It is highly probable that a similar law also holds for the \textit{transitive} groups of the space of $n$ dimensions.

\medskip

Finally, it may still be mentioned that the calculations of §\mbox{\Go{lie-tg-III-en-Par-37}{§~37}}--44 can readily be extended to spaces of arbitrarily many dimensions.

For if $G$ is a finite continuous group of the space $x_1 \ldots x_n$ which leaves invariant a family of $\infty^1$ plane $(n - 1)$-times extended manifolds, say the family $x_{n+1} = \mathrm{const.}$, and if $g$ is the invariant subgroup of $G$ which keeps each individual manifold $x_{n+1} = \mathrm{const.}$ fixed, $G$ can always be reduced to certain simple normal forms if $g$ transforms the points of each manifold $x_{n+1} = \mathrm{const.}$ either by the general projective group or by the general linear or by the special linear group in $n - 1$ variables. The normal forms in question are generalizations of groups [1] $\ldots$ [12] on
\Folio{178}{Chapter 8}{lie-III-contents}{\PrintNumber{178}{178}}pp.~145--154 and are found by exactly the same calculations as these. Similar calculations lead to the goal when $g$ transforms the points of each manifold by any other \textit{primitive} group in $n - 1$ variables.

On the other hand, if $\mathfrak{G}$ is a finite continuous group of the $R_n$ under which the family of $\infty^{n-1}$ straight lines:
\hypertarget{lie-tg-III-en-Kap-8-Eq-36}{}
\begin{equation}\tag{36}
x_1 = \mathrm{const.}, \ldots, x_{n-1} = \mathrm{const.}
\end{equation}
remains invariant, $\mathfrak{G}$ can always be reduced to simple normal forms if it transforms these $\infty^{n-1}$ straight lines either by the general projective or by the general linear or by the special linear group of the $R_{n-1}$. The normal forms in question correspond to groups [13] $\ldots$ [33] on pp.~157--170 and follow from the same calculations\EDNote{fn24}{178}{*)}{Note that in the case $n = 2$ these calculations agree with those of §\mbox{\Go{lie-tg-III-en-Par-10}{§~10}}--12 (pp.~42 ff.), and thus for $n = 2$ yield all \textit{transitive} imprimitive groups of the plane.}. Something similar holds if $\mathfrak{G}$ transforms the $\infty^{n-1}$ straight lines (36) by any other \textit{primitive} group of the $R_{n-1}$.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{179}{Chapter 8}{lie-III-contents}{\PrintNumber{179}{179}}
\LieAbtheilung{lie-tg-III-en}{III}{The Projective Groups of Ordinary Space.}{Part III. The Projective Groups of Ordinary Space.}

It is not our intention to treat the projective groups of ordinary triply extended space as exhaustively as those of the plane. We shall indeed set up all the primitive ones, but carry the determination of the imprimitive ones only so far that one sees how those still missing among them can be found; what then remains to be done if one actually wishes to set up all projective groups of space is slight and merely a matter of patience.

As regards the course of the investigation, the following is to be noted. We first seek all curves and surfaces of space which admit as many independent infinitesimal projective transformations as possible (\mbox{\Go{lie-tg-III-en-Kap-9}{Chap.~9}}). Among the projective groups to which we thus arrive, we consider two more closely, namely the group of the surface of second degree and the group of Euclidean movements; we determine in particular all subgroups of these two groups (Chaps.~10 and 11). We now turn to setting up all primitive projective groups of space, and carry this out in \mbox{\Go{lie-tg-III-en-Kap-12}{Chapter~12}} using the results of Chapters 9 to 11. Finally, in \mbox{\Go{lie-tg-III-en-Kap-13}{Chapter~13}}, we develop two methods for determining all imprimitive projective groups and actually give a large number of these groups.

One can incidentally also determine the primitive projective groups of space directly, without relying on the investigations of Chapters 9--11. For on the basis of what was said on pp.~123 f., one can from the outset give more precise indications concerning the form of the infinitesimal transformations of the primitive projective groups; by simple calculations one then succeeds in bringing the groups in question to normal forms. Nevertheless we prefer the procedure chosen here, in order to avoid repetitions, for we shall later carry out very similar calculations in $n$ variables, where, incidentally, they take a much more convenient form.

\par\Needspace{10\baselineskip}
\Folio{180}{Chapter 9}{lie-III-contents}{\PrintNumber{180}{180}}
\LieKapitel{lie-tg-III-en}{9}{Curves and Surfaces of Ordinary Space Which Admit Projective Groups.}{Chapter 9. Curves and Surfaces of Ordinary Space Which Admit Projective Groups.}

Every curve or surface which admits a continuous family of projective transformations at all defines a quite definite projective group, namely the group formed by the totality of all projective transformations under which the curve or surface in question remains invariant. This group need not indeed be continuous, since it may consist of a number of separate families of transformations; but according to Vol.~I, Chap.~18, among these families there is always one and only one which by itself forms a continuous group. This is then the largest continuous projective group under which the curve or surface in question retains its position; it too is evidently completely defined by the curve or surface.

Particularly important is the case in which the invariant curve or surface by which the projective group is defined lies isolated, and thus is contained in no continuous family of curves or surfaces also invariant under the group; for the definition of the group by stating the invariant curve or surface then has something distinguished about it as compared with all other possible definitions, which is evidently not the case when infinitely many curves or surfaces simultaneously retain their positions under the group.

In the present chapter we shall now set up all projective groups of space which are defined by the fact that they leave an isolated curve or surface invariant; at the same time we shall determine all curves and surfaces which admit more than two independent infinitesimal projective transformations. We first treat the groups under which a curve remains invariant, and then those under which a surface remains invariant.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{46}

The curves of space fall into three classes, one formed by straight lines, the second consisting of plane curved lines, the third of twisted curves. We go through these three classes in succession.

Each of the $\infty^4$ straight lines of space remains invariant under an eleven-term projective group which is completely defined by specification of the straight line in question.

\Folio{181}{Chapter 9}{lie-III-contents}{\PrintNumber{181}{181}}
Let us further consider any plane but curved line. Every projective group which leaves this curve invariant must at the same time leave the plane of the curve at rest; if therefore we imagine this plane moved to infinity, the group is transformed into a subgroup of the general linear group:
\[
p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr.
\]
Now the latter contains precisely four independent infinitesimal transformations:
\[
p,\; q,\; r,\; xp + yq + zr,
\]
which leave all points of the infinitely far plane fixed, and these infinitesimal transformations generate a four-term group. We thus see that every curved plane curve admits a four-term projective group under which indeed all points of the curve and generally all curves of the corresponding plane remain invariant.

Let $G$ now be the largest projective group under which a given plane but curved line $C$ remains invariant; let the plane of the curve as before be moved to infinity. Under these assumptions the points of the infinitely far plane are transformed under $G$ by a meroedrically isomorphic group $g$ which contains exactly four fewer parameters than $G$ and is evidently the largest projective group of the plane under which the curve $C$ remains invariant. Now we know (\mbox{\Go{lie-tg-III-en-S-88}{p.~88}}, Proposition 2) that a curved line in the plane which admits any infinitesimal projective transformation admits either only one or exactly three independent transformations of this kind; thus it follows that $G$, if it does not coincide with group $p,\allowbreak{} q,\allowbreak{} r,\allowbreak{} xp + yq + zr$, is either five- or seven-term.

It is now easy to give certain normal forms to which $G$ can be brought, according as it is five- or seven-term. For $G$ contains either one or three independent infinitesimal transformations which belong to the special linear homogeneous group:
\[
zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp - zr,\; xr,\; yr
\]
and which, taken by themselves, generate a group $g'$ holoedrically isomorphic with the group $g$ defined above. If one observes that $x, y, z$ can also be regarded as homogeneous coordinates of the points of the infinitely far plane, one recognizes that $g'$ is none other than group $g$, only written in the three homogeneous variables $x, y, z$. To find normal forms for $G$, therefore, one need only write the different normal forms of $g$, which are known from \mbox{\Go{lie-tg-III-en-Kap-5}{Chap.~5}}, in three homogeneous variables and in each
\Folio{182}{Chapter 9}{lie-III-contents}{\PrintNumber{182}{182}}case add the four infinitesimal transformations $p,\allowbreak{} q,\allowbreak{} r,\allowbreak{} xp + yq + zr$.

If $g$ is one-term, then according to pp.~86--88, when written in two nonhomogeneous variables $\mathfrak{x},\allowbreak{} \mathfrak{y}$, it can take one of the two forms:
\[
\mathfrak{x}\mathfrak{p} + c\mathfrak{y}\mathfrak{q}; \quad \mathfrak{p} + \mathfrak{y}\mathfrak{q}
\]
where the parameter $c$ must not take any of the values $0,\allowbreak{} \pm 1,\allowbreak{} +2,\allowbreak{} +\frac{1}{2}$, for otherwise $g$ would leave invariant only straight lines or conic sections and would be defined by none of its invariant curves. Accordingly, every five-term projective group $G$ of space which leaves a plane curved line invariant and is defined by this circumstance can be brought to one of the two forms:
\begin{gather*}
p,\; q,\; r,\; xp + yq + zr,\; xp + cyq \\[-2pt]
{\scriptstyle (c \neq 0,\; \pm 1,\; +2,\; +\frac{1}{2})}
\end{gather*}
and:
\[
p,\; q,\; r,\; xp + yq + zr,\; zp + yq
\]
(cf. pp.~110 f.).

In both cases $G$ leaves $\infty^1$ different curves of the infinitely far plane invariant, among which there are either three or two straight lines, but no conic section; by each of the curved lines invariant under $G$ the group is completely defined.

There remains the case in which $g$ is three-term and thus consists of all projective transformations of the plane which leave a nondegenerate conic section invariant. If we choose this conic section so that in homogeneous coordinates it takes the equation:
\[
x^2 + y^2 + z^2 = 0
\]
then $G$ takes the form:
\[
p,\; q,\; r,\; xp + yq + zr,\quad xq - yp,\; yr - zq,\; zp - xr.
\]
This is the seven-term group of all projective transformations of space which leave the spherical circle invariant, in other words the group of all Euclidean movements and similitudes.

The group just found is the only projective group of space which is defined by leaving an isolated plane curved line invariant.

\medskip
We come to the twisted curves which admit infinitesimal projective transformations.

If we had already reduced the infinitesimal projective transformations of space to different types, as previously those of the plane (see \mbox{\Go{lie-tg-III-en-S-85}{p.~85}}), it would be very easy to give all
\Folio{183}{Chapter 9}{lie-III-contents}{\PrintNumber{183}{183}}twisted curves which admit at least one infinitesimal projective transformation; we would then only have to seek among the types in question all those which leave twisted curves invariant and determine the curves in question. But here we wish to content ourselves with determining all twisted curves which admit at least two independent infinitesimal projective transformations, for we can carry that out without first setting up those different types.

It is clear from the outset that an infinitesimal projective transformation of space which leaves a twisted curve invariant can never leave all points of this curve fixed. For if all points of a twisted curve remain at rest there are certainly five fixed points of which no four ever lie in a plane, but this case occurs with no projective transformation of space other than the identity. From this it follows first that every $m$-term projective group which leaves a twisted curve invariant also transforms the points of the curve by an $m$-term group; since however these points form a simply extended manifold, it follows further according to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, that $m$ can at most equal three and that the group in question never contains two independent infinitesimal transformations which are interchangeable. Every twisted curve of the desired constitution therefore certainly admits two independent infinitesimal projective transformations $X_1f$ and $X_2f$ which generate a two-term group of the composition:
\[
(X_1 X_2) = X_1f
\]
This group $X_1f, X_2f$ then leaves invariant (see Vol.~I, p.~589, Proposition 4) at least one point $\Pi$, a straight line $\Gamma$ passing through it and a plane $\mathsf{E}$ passing through both.

Let further $\Pi'$ be a point in general position on our invariant curve, i.e. one which does not remain invariant under group $X_1f, X_2f$, and in whose neighbourhood the equations of the curve can be represented in the form in which two of the variables $x, y, z$ are expressed by the third by means of ordinary power series. Under this assumption group $X_1f, X_2f$ certainly contains one and only one infinitesimal transformation $c_1 X_1f + c_2 X_2f$ which leaves the point $\Pi'$ at rest.

The transformation $c_1 X_1f + c_2 X_2f$ just defined naturally leaves invariant together with $\Pi'$ the associated tangent $\Gamma'$ and associated osculating plane $\mathsf{E}'$ of our curve; in addition it leaves from the outset the point $\Pi$, the straight line $\Gamma$ and the plane $\mathsf{E}$ at rest.
\Folio{184}{Chapter 9}{lie-III-contents}{\PrintNumber{184}{184}}From this it follows, as we shall show, that under $c_1 X_1f + c_2 X_2f$ a nondegenerate tetrahedron retains its position.

Indeed, under the assumptions made the point $\Pi'$ certainly does not coincide with $\Pi$; in addition as a point in general position of a twisted curve it certainly does not lie on the plane $\mathsf{E}$. Furthermore the tangents of a twisted curve can never all intersect one fixed straight line, so the tangent $\Gamma'$ of the curve certainly does not meet the straight line $\Gamma$; finally, the osculating planes of a twisted curve cannot all pass through one point, so the plane $\mathsf{E}'$ certainly does not pass through the point $\Pi$. From this it follows that the planes $\mathsf{E}$ and $\mathsf{E}'$, together with the two planes determined by $\Pi$ and $\Gamma'$ and by $\Pi'$ and $\Gamma$, do indeed form a nondegenerate tetrahedron which remains invariant under the infinitesimal transformation $c_1 X_1f + c_2 X_2f$.

We choose the tetrahedron just found as coordinate tetrahedron, in such a way that $\Pi'$ takes the coordinates $x = y = z = 0$, that the equations of the tangent $\Gamma'$ and the osculating plane $\mathsf{E}'$ become respectively $y = z = 0$ and $z = 0$, while $\mathsf{E}$ coincides with the infinitely far plane and $\Gamma$ and $\Pi$ on $\mathsf{E}$ are cut out by the plane $x = 0$ and by the straight line $x = y = 0$.

Under these assumptions the equations of our curve appear first in the form:
\hypertarget{lie-tg-III-en-Kap-9-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{aligned}
y &= a_2 x^2 + a_3 x^3 + \cdots \\
z &= b_3 x^3 + b_4 x^4 + \cdots,
\end{aligned}\right.
\end{equation}
where the right-hand sides are ordinary power series in $x$ and where the constants $a_2$ and $b_2$ certainly do not vanish, for $x = y = z = 0$ was to be a point in general position on the curve.
Further, the infinitesimal transformation $c_1 X_1f + c_2 X_2f$, because it must leave the coordinate tetrahedron invariant, takes the form:
\[
c_1 X_1f + c_2 X_2f = \alpha x p + \beta y q + \gamma z r,
\]
where none of the constants $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ and none of the differences $\alpha - \beta,\allowbreak{} \alpha - \gamma,\allowbreak{} \beta - \gamma$ may vanish, for otherwise:
\[
c_1 X_1f + c_2 X_2f
\]
would leave invariant not twisted curves at all but only plane curves.

We must now also take into account that our curve (1) is to admit the infinitesimal transformation $c_1 X_1f + c_2 X_2f$. Analytically this requirement amounts to the two equations:
\begin{align*}
\beta y &= 2 a_2 \alpha x^2 + 3 a_3 \alpha x^3 + \cdots \\
\gamma z &= 3 b_3 \alpha x^3 + 4 b_4 \alpha x^4 + \cdots
\end{align*}
\Folio{185}{Chapter 9}{lie-III-contents}{\PrintNumber{185}{185}}having to hold by virtue of (1). But since $a_2$ and $b_3$ are both different from zero, this is possible only if $\beta = 2\alpha$ and $\gamma = 3\alpha$, and if in addition equations (1) possess the simple form:
\hypertarget{lie-tg-III-en-Kap-9-Eq-2}{}
\begin{equation}\tag{2}
y = a_2 x^2,\; z = b_3 x^3
\end{equation}
Here finally we may without further ado set $a_2$ and $b_3$ equal to $1$, for under the projective transformation:
\[
x_1 = x, \quad y_1 = \frac{1}{a_2} y, \quad z_1 = \frac{1}{b_3} z
\]
our coordinate tetrahedron remains invariant, while for equations (2) the form:
\[
y_1 = x_1^2, \quad z_1 = x_1^3
\]
is obtained.

Thus if there is at all a twisted curve which admits two independent infinitesimal projective transformations of space, it is necessarily a rational space curve of the third order whose equations can by a suitable projective transformation acquire the shape:
\hypertarget{lie-tg-III-en-Kap-9-Eq-3}{}
\begin{equation}\tag{3}
y = x^2, \quad z = x^3
\end{equation}
(cf. Klein and Lie, Comptes Rendus 1870).

We already know one infinitesimal projective transformation under which curve (3) remains invariant, namely $xp + 2yq + 3zr$; we must now investigate what other infinitesimal transformations of this constitution occur.

One could carry out the determination of these infinitesimal transformations similarly to the determination on \mbox{\Go{lie-tg-III-en-S-87}{p.~87}} of all infinitesimal projective transformations of the plane under which the curve $y = x^c$ remains invariant; one would then have to write down the general infinitesimal projective transformation:
\[
a_1 p + a_2 q + a_3 r + a_4 x p + \cdots + a_{15} (xzp + yzq + z^2 r)
\]
of the space $x, y, z$ and determine the coefficients $a_1 \ldots a_{15}$ in the most general manner so that equation (3) remains invariant.
The following procedure, however, is more convenient:

If curve (3) is to remain invariant under the infinitesimal projective transformation:
\[
Xf = \xi(x, y, z) \frac{\partial f}{\partial x} + \eta(x, y, z) \frac{\partial f}{\partial y} + \zeta(x, y, z) \frac{\partial f}{\partial z}
\]
there must be a function $\omega(u)$ of such a constitution that the system of equations:
\hypertarget{lie-tg-III-en-Kap-9-Eq-3p}{}
\begin{equation}\tag{3$'$}
x = u,\; y = u^2,\; z = u^3
\end{equation}
in the four variables $x, y, z, u$ admits the infinitesimal transformation:
\[
Xf + \omega(u) \frac{\partial f}{\partial u}
\]
\Folio{186}{Chapter 9}{lie-III-contents}{\PrintNumber{186}{186}}this condition is necessary, but evidently also sufficient. The function $\omega(u)$ which belongs to each individual infinitesimal transformation $Xf$ of the constitution in question is determined by the fact that the equations:
\[
\xi(x, y, z) = \omega(u),\; \eta(x, y, z) = 2u\omega(u),\; \zeta(x, y, z) = 3u^2\omega(u)
\]
must become identities under substitution (3$'$); now since $\xi, \eta, \zeta$ are entire functions of $x, y, z$, $\omega(u)$ is necessarily an entire function of $u$; for $Xf = xp + 2yq + 3zr$ one finds in particular $\omega(u) = u$.

Let us now try whether $\omega(u)$ cannot also take the two values $1$ and $u^2$.

If $\omega(u) = 1$ is to hold, the equations:
\[
\xi(x, y, z) = 1,\; \eta(x, y, z) = 2u,\; \zeta(x, y, z) = 3u^2
\]
must become identities under substitution (3$'$), hence $\xi = 1$, $\eta = 2x$ and $\zeta = 3y$; for since $Xf$ is an infinitesimal projective transformation, $\zeta$ cannot contain a term with $x^2$. Indeed, the infinitesimal projective transformation $p + 2xq + 3yr$ also leaves curve (3) invariant.

If $\omega(u) = u^2$ is to hold, the equations:
\[
\xi(x, y, z) = u^2,\; \eta(x, y, z) = 2u^3,\; \zeta(x, y, z) = 3u^4
\]
must become identities by virtue of (3$'$); if one further takes account of the fact that $Xf$ is to be an infinitesimal projective transformation, one recognizes that:
\[
\xi(x, y, z) = a x^2 + by,\; \eta(x, y, z) = axy + cz,\; \zeta(x, y, z) = axz
\]
where $a, b, c$ must satisfy the conditions $a + b = 1$, $a + c = 2$, $a = 3$. From this it follows that $b = -2$, $c = -1$, and indeed under the infinitesimal projective transformation:
\[
3x(xp + yq + zr) - 2yp - zq
\]
curve (3) remains invariant.

We have thus found three independent infinitesimal projective transformations under which curve (3) remains invariant, namely the following:
\hypertarget{lie-tg-III-en-Kap-9-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{aligned}
X_1 f &= \phantom{x}p + 2xq + 3yr \\
X_2 f &= xp + 2yq + 3zr \\
X_3 f &= 3(x^2 p + xyq + xzr) - 2yp - zq.
\end{aligned}\right.
\end{equation}
Since moreover, according to \mbox{\Go{lie-tg-III-en-S-183}{p.~183}}, a twisted curve of the space $x, y, z$ certainly admits no more than three independent infinitesimal projective transformations, it is evident that $X_1f, X_2f, X_3f$ generate a
\Folio{187}{Chapter 9}{lie-III-contents}{\PrintNumber{187}{187}}three-term group, the largest projective group under which curve (3) remains invariant. The following proposition therefore holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{1} \textit{If a twisted curve of the space $x, y, z$ admits two independent infinitesimal projective transformations of this space, it admits precisely three independent ones and is a rational twisted curve of the third order.}

The considerations of pp.~183 to 186 can be transferred to the space of $n$ dimensions; since this transfer presents not the slightest difficulty, we communicate its result now in order not to have to return to it later. The result reads:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{2} \textit{If a maximally curved curve of the $n$-times extended space $R_n$ admits two independent infinitesimal projective transformations of this space, then it admits precisely three independent ones and is a maximally curved rational curve of the $n^{\textit{ter}}$ order.}

By a maximally curved curve of the $R_n$ we understand here a curve which lies in no plane $(n - 1)$-times extended space.

If one imagines the coordinate system chosen so that the rational curve of the $n^{\mathrm{th}}$ order is represented by the equations:
\[
x_2 = x_1^2,\; x_3 = x_1^3,\; \ldots,\; x_n = x_1^n
\]
the curve admits the three independent infinitesimal projective transformations:
\begin{gather*}
p_1 + 2x_1 p_2 + 3x_2 p_3 + \cdots + n x_{n-1} p_n \\
x_1 p_1 + 2x_2 p_2 + 3x_3 p_3 + \cdots + n x_n p_n \\
(n - 1) x_2 p_1 + (n - 2) x_3 p_2 + \cdots + x_n p_{n-1} - n x_1 (x_1 p_1 + \cdots + x_n p_n),
\end{gather*}
these naturally generate a three-term group, the largest projective group of the space $x_1 \ldots x_n$ under which the curve in question remains invariant.

We wish now to investigate group (4) somewhat more closely; namely we wish first to determine all point figures invariant under it and second to consider the subgroups it contains.

To include what lies at infinity from the outset, we first write our group (4) in four homogeneous variables (see Vol.~I, p.~579). The group then reads as follows:
\hypertarget{lie-tg-III-en-Kap-9-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{alignedat}{4}
X_1 f &= \phantom{2} x_4 p_1 &&+ 2 x_1 p_2 &&+ 3 x_2 p_3 && \\
-2 X_2 f &= \phantom{2} x_1 p_1 &&- \phantom{2} x_2 p_2 &&- 3 x_3 p_3 &&+ 3 x_4 p_4 \\
- X_3 f &= 2 x_2 p_1 &&+ \phantom{2} x_3 p_2 && &&+ 3 x_1 p_4;
\end{alignedat}\right.
\end{equation}
all point figures invariant under it are now represented by those systems of equations in $x_1 \ldots x_4$ which admit the three infinitesimal transformations $X_1f, X_2f, X_3f$ and furthermore the fourth:
\[
X_4 f = x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4
\]
\Folio{188}{Chapter 9}{lie-III-contents}{\PrintNumber{188}{188}}Thus we need simply determine according to the rules of Vol.~I, Chap.~14 all systems of equations invariant under the four-term group $X_1f \ldots X_4f$.

We obtain an invariant equation by setting the determinant of $X_1f \,\allowbreak{} \ldotp\;\ldotp \,\allowbreak{} X_4f$ equal to zero, namely:
\hypertarget{lie-tg-III-en-Kap-9-Eq-6}{}
\begin{equation}\tag{6}
\Delta = \begin{vmatrix}
x_4 & 2x_1 & 3x_2 & 0 \\
x_1 & -x_2 & -3x_3 & 3x_4 \\
2x_2 & x_3 & 0 & 3x_1 \\
x_1 & x_2 & x_3 & x_4
\end{vmatrix} = 0.
\end{equation}
This equation represents an invariant surface of the fourth order, evidently the developable of our curve of third order (3); since furthermore by virtue of $\Delta = 0$ the three-rowed minors of $\Delta$ do not all vanish, it is clear that the points of this developable are transformed transitively under our group.

The $16$ three-rowed minors of $\Delta$ can all vanish simultaneously only when either $x_1 \ldots x_4$ are all zero, which has no geometrical meaning, or when the equations:
\hypertarget{lie-tg-III-en-Kap-9-Eq-7}{}
\begin{equation}\tag{7}
x_2 x_4 - x_1^2 = 0,\; x_1 x_2 - x_3 x_4 = 0,\; x_2^2 - x_1 x_3 = 0
\end{equation}
hold. This is an invariant system of equations which represents our invariant curve of third order (3) as the intersection of three surfaces of second degree. It is thereby proved that our group leaves invariant no other curve of space besides the curve of the third order, and thus that the invariant curve of the third order is isolated.

The two-rowed minors of $\Delta$ vanish only when $x_1 = x_2 = x_3 = x_4 = 0$ all vanish, thus our group certainly leaves no point of space fixed.

All point figures which remain invariant under our group (4) have thereby been found; we can thus turn to the discussion of the subgroups of this group.

It is clear in itself that group (4) is equally composed with the general projective group of the simply extended manifold; indeed the composition of group (4) is also determined by the relations:
\hypertarget{lie-tg-III-en-Kap-9-Eq-8}{}
\begin{equation}\tag{8}
(X_1 X_2) = X_1 f,\; (X_1 X_3) = 2 X_2 f,\; (X_2 X_3) = X_3 f
\end{equation}
From \mbox{\Go{lie-tg-III-en-Kap-2}{Chap.~2}}, \mbox{\Go{lie-tg-III-en-S-17}{p.~17}}, it therefore follows that in our group there is only one type of two-term subgroups and only two types of one-term subgroups, and that as representatives of these types we can choose in succession the subgroups $X_1f, X_2f;\; X_2f$ and $X_1f$.

\Folio{189}{Chapter 9}{lie-III-contents}{\PrintNumber{189}{189}}
The two-term and therefore intransitive group $X_1 f, X_2 f$ leaves invariant a family of $\infty^1$ surfaces, which is found by integrating the three-term complete system:
\[
X_1 f = 0, \quad X_2 f = 0, \quad X_4 f = 0
\]
in the variables $x_1 \ldots x_4$. The equation of this family of surfaces reads:
\hypertarget{lie-tg-III-en-Kap-9-Eq-9}{}
\begin{equation}\tag{9}
a(x_3 x_4^2 - 3 x_1 x_2 x_4 + 2 x_1^3)^2 + b(x_2 x_4 - x_1^2)^3 = 0.
\end{equation}
To find the remaining invariant point figures belonging to the group, we write down the matrix:
\hypertarget{lie-tg-III-en-Kap-9-Eq-10}{}
\begin{equation}\tag{10}
\begin{vmatrix}
x_4 & 2 x_1 & 3 x_2 & 0 \\
x_1 & -x_2 & -3 x_3 & 3 x_4 \\
x_1 & x_2 & x_3 & x_4
\end{vmatrix}
\end{equation}
and set first its three-rowed, second its two-rowed determinants all equal to zero. The two-rowed ones yield only the invariant point $x_1 = x_2 = x_4 = 0$; the three-rowed ones yield, in addition to the curve of the third order itself, also its tangent $x_1 = x_4 = 0$ at the point $x_1 = x_2 = x_4 = 0$ and finally in the osculating plane $x_4 = 0$ of this point the invariant conic section:
\hypertarget{lie-tg-III-en-Kap-9-Eq-11}{}
\begin{equation}\tag{11}
x_4 = 0, \quad 3 x_2^2 - 4 x_1 x_3 = 0.
\end{equation}

Since for the invariant plane $x_4 = 0$ the three-rowed determinants of matrix (10) do not all vanish, this plane must be contained in the family of surfaces (9). This is indeed the case, specifically for $b = 4a$, for then the factor $x_4^2$ separates out on the left-hand side of (9), and when this is omitted there remains an equation of the fourth order which evidently represents the developable (6) of our curve of the third order. With this developable the plane $x_4 = 0$ has in common the straight line $x_1 = x_4 = 0$ counted twice and the conic section (11), but with the remaining surfaces of family (10)
the plane $x_4 = 0$ has in common merely the straight line $x_1 = x_4 = 0$ counted six times, and nothing else. It follows that in family (10)
no nondegenerate surface of second degree is contained, whereas indeed the case $a = 0$ yields the cone of second degree $x_2 x_4 - x_1^2 = 0$ counted three times.

We have hereby obtained the not unimportant result that there is no two-term projective group under which a nondegenerate surface of second degree and a twisted curve of the third order simultaneously retain their positions. Equally there is no two-term projective group which leaves two different twisted curves
\Folio{190}{Chapter 9}{lie-III-contents}{\PrintNumber{190}{190}}of the third order at rest, or leaves at rest a curve of the third order and a straight line not touching it.

Of one-term subgroups, as was said, there are two types in our group (4), one of which is represented by $X_2 f$, the other by $X_1 f$.

The integral curves of $X_2 f$ are found by integration of the two-term complete system $X_2 f = 0,\allowbreak{} \; X_4 f = 0$ in $x_1 \ldots x_4$. They are represented by the equations:
\hypertarget{lie-tg-III-en-Kap-9-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{gathered}
\lambda x_1^2 + \mu x_2 x_4 = 0, \quad \nu x_2^2 + \varrho x_1 x_3 = 0 \\
\lambda \nu x_1 x_2 - \mu \varrho x_3 x_4 = 0
\end{gathered}\right.
\end{equation}
with the two pairs of homogeneous parameters $\lambda, \mu$ and $\nu, \varrho$ and are in general curves of the third order which are osculated by curve (3) at the two points $x_1 = x_2 = x_3 = 0$ and $x_1 = x_2 = x_4 = 0$.

For the integral curves of $X_1 f$, the equations found in the same manner are:
\hypertarget{lie-tg-III-en-Kap-9-Eq-13}{}
\begin{equation}\tag{13}
\left\{\begin{alignedat}{2}
&c(x_2 x_4 - x_1^2) &&= a x_4^2 \\
&c(x_3 x_4 - x_1 x_2) &&= 2 a x_1 x_4 + b x_4^2 \\
&c(x_2^2 - x_1 x_3) &&= a(x_2 x_4 - 2 x_1^2) - b x_1 x_4
\end{alignedat}\right.
\end{equation}
with the three homogeneous parameters $a, b, c$. These integral curves too are curves of the third order; they are osculated by curve (3) at the point $x_1 = x_2 = x_4 = 0$.

We hereby close our investigations concerning the curves of space which admit projective transformations and enunciate only the following proposition, which follows from the results obtained:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{3} \textit{If a projective group of space is defined by the fact that it leaves an isolated curve invariant, it consists either of the $\infty^{11}$ collineations which leave a straight line invariant, or of the $\infty^7$ which leave a nondegenerate conic section invariant, or of the $\infty^3$ which leave a twisted curve of the third order invariant.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{47}

We ask now about the projective groups which are defined by the fact that they leave a surface invariant; in the main we restrict ourselves to groups containing at least three parameters, and in a special paragraph we shall then also indicate how one can find all curved surfaces which admit exactly two and no more independent infinitesimal projective transformations.

\Folio{191}{Chapter 9}{lie-III-contents}{\PrintNumber{191}{191}}
Each plane of space remains invariant under a twelve-term projective group which is completely determined by the plane in question.

The case of a curved developable surface can also be settled very simply. For if we execute a dualistic transformation upon the projective group under which such a surface remains invariant, we obtain a projective group which leaves a curved line invariant; thus we come back to a problem settled in the preceding paragraph.

If the developable surface is not a cone, under the dualistic transformation it passes into a twisted curve; if therefore the surface admits two independent infinitesimal projective transformations, it admits just three independent ones and is of the third class, that is, it is the developable of a space curve of the third order. The group which is defined by such a surface is consequently conjugate within the general projective group with group (4) on \mbox{\Go{lie-tg-III-en-S-186}{p.~186}}, and the equation of the surface can be brought by a projective transformation to form (6), \mbox{\Go{lie-tg-III-en-S-188}{p.~188}}.

If on the other hand the invariant surface is a cone, several cases must be distinguished, of which we can easily gain a view with the help of what was said in \mbox{\Go{lie-tg-III-en-Par-46}{§~46}}.

Each of the groups belonging here contains a four-term invariant subgroup which leaves all straight lines through the vertex of the cone fixed. If the infinitely far centre of the bundle of straight lines $x = \mathrm{const.},\allowbreak{} \; y = \mathrm{const.}$ is chosen as the vertex of the cone, this four-term group appears in the shape:
\hypertarget{lie-tg-III-en-Kap-9-Eq-14}{}
\begin{equation}\tag{14}
r, \; xr, \; yr, \; zr;
\end{equation}
the cone itself becomes a cylinder and its equation is free of $z$.

Group (14) leaves each cylinder $\Phi(x, y) = 0$ invariant. If the cylinder is to admit a projective group with more than four parameters, two cases are conceivable: either its generatrices are transformed by a one-term group or they are transformed by a three-term group.

In the first case the cylinder is not of the second degree, and an infinitesimal transformation of the group under which its generatrices are actually transformed can take one of the two forms:
\[
xp + cyq \quad (c \neq 0, \; \pm 1, \; \tfrac{1}{2}, \; 2); \quad p + yq
\]
We thus arrive at the two five-term groups:
\hypertarget{lie-tg-III-en-Kap-9-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{aligned}
&r, \; xr, \; yr, \; zr, \; xp + cyq \quad (c \neq 0, \; \pm 1, \; \tfrac{1}{2}, \; 2) \\
&r, \; xr, \; yr, \; zr, \; p + yq;
\end{aligned}\right.
\end{equation}
\Folio{192}{Chapter 9}{lie-III-contents}{\PrintNumber{192}{192}}each of these two groups leaves $\infty^1$ different cylinders invariant, and is completely defined by each of the cylinders in question which does not degenerate into a plane.

There remains the case of a cylinder of second degree. If $y - \frac{1}{2} x^2 = 0$ is the equation of this cylinder, the group defined by it reads:
\[
r, \; xr, \; yr, \; zr, \; p + xq, \; xp + 2yq, \; x^2 p + xyq + xzr - yp.
\]

We thus have the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{4} \textit{If a projective group of space is defined by the fact that it leaves an isolated developable surface invariant, then it consists either of the $\infty^{12}$ collineations which leave a plane invariant, or of the $\infty^7$ which leave a nondegenerate cone of second degree invariant, or finally of the $\infty^3$ which transfer the developable of a twisted curve of the third order into itself.}

We now seek all \textit{non-developable} surfaces which admit $r \geqq 3$ independent infinitesimal projective transformations.

First let $r > 3$; every asymptotic curve of the surface then admits at least three independent infinitesimal projective transformations. There are therefore only two possibilities for each of the two families of asymptotic curves on the surface: either the family consists of twisted curves of the third order or of straight lines, for a family of curved plane asymptotic curves cannot occur in a non-developable surface. Both families of asymptotic curves cannot be curves of the third order, for two such curves would then pass through each point in general position on the surface and would remain invariant under a projective group with at least two parameters; but according to pp.~189 f. that is impossible. Nor can one family of asymptotic curves consist of straight lines and the other of curves of the third order, for then a curve of the third order and a straight line not touching it would pass through each point in general position on the surface, and the totality of both would have to admit at least two independent infinitesimal projective transformations, which according to pp.~189 f. is also excluded. Accordingly both families of asymptotic curves consist of straight lines and the surface is of the second degree. Since there are $\infty^9$ different nondegenerate surfaces of second degree, the following holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{5} \textit{The nondegenerate surface of second degree is the only non-developable surface of space which admits more than three independent infinitesimal projective transformations; it admits precisely}
\Folio{193}{Chapter 9}{lie-III-contents}{\PrintNumber{193}{193}}\textit{six independent ones, which generate a six-term projective group, and this group is completely defined by the surface in question.}

We shall discuss this group in detail later.

Let secondly $r$ be precisely $= 3$; our problem now is thus to find all non-developable surfaces which admit exactly three and no more independent infinitesimal projective transformations. Here we are certain from the outset that the surfaces sought cannot be of the second degree.

If $X_1 f, X_2 f, X_3 f$ are three independent infinitesimal projective transformations under which a surface of the desired constitution remains invariant, then each asymptotic curve of the surface admits at least two independent infinitesimal transformations of the three-term group generated by $X_1 f, X_2 f, X_3 f$. From this it follows as above that each of the two families of asymptotic curves on our surface can only consist of straight lines or of twisted curves of the third order.

If both families of asymptotic curves consisted of curves of the third order, then to every point in general position on the surface there would belong at least one one-term group:
\[
c_1 X_1 f + c_2 X_2 f + c_3 X_3 f,
\]
under which the point in question and at the same time the two asymptotic curves passing through it would remain invariant. On \mbox{\Go{lie-tg-III-en-S-190}{p.~190}}, however, we saw that two twisted curves of the third order which remain invariant under one and the same infinitesimal projective transformation have two or at least one point in common and at the same time the associated tangents. Accordingly the associated two asymptotic curves would touch each other at every point in general position on our surface; the surface would thus be developable, which is excluded.

If on the other hand both families of asymptotic curves consisted of straight lines, the surface would be of the second degree, which is also impermissible; thus all that remains is to treat the case in which one family of asymptotic curves is formed by straight lines, the other by curves of the third order. We shall see that a surface of the desired constitution really corresponds to this case.

The three-term group sought $X_1 f, X_2 f, X_3 f$ evidently contains a two-term subgroup under which a twisted curve of the third order remains invariant; we shall assume that $X_1 f, X_2 f$ is such a subgroup. Now in the projective group of a curve of the third order there are only $\infty^1$ two-term subgroups, which are all conjugate to each other; we can therefore choose as group
\Folio{194}{Chapter 9}{lie-III-contents}{\PrintNumber{194}{194}}$X_1 f, X_2 f$ any one of these $\infty^1$ and set, for example:
\begin{align*}
X_1 f &= p + 2xq + 3yr \\
X_2 f &= xp + 2yq + 3zr.
\end{align*}

This two-term group leaves invariant on the curve of the third order $y = x^2, \; z = x^3$ only one single, infinitely far point $P$, whereas each of its $\infty^1$ one-term subgroups:
\[
X_2 f - \lambda X_1 f = (x - \lambda)p + 2(y - \lambda x)q + 3(z - \lambda y)r
\]
leaves invariant a second point $\Pi$ of the curve situated at a finite distance, whose coordinates evidently have the values:
\[
x = \lambda, \quad y = \lambda^2, \quad z = \lambda^3
\]
Naturally under $X_2 f - \lambda X_1 f$ together with $\Pi$ the rectilinear asymptotic curve of the desired surface which passes through it also remains at rest. As an asymptotic curve this straight line must lie in the osculating plane of the curve of the third order belonging to $\Pi$; it must not however be the tangent, since otherwise our surface would coincide with the developable of the space curve of the third order.

To find the rectilinear asymptotic curve which passes through $\Pi$ actually, we first determine all straight lines through $\Pi$ which remain invariant under $X_2 f - \lambda X_1 f$, for the asymptotic curve sought must be contained among them.

The equations of an arbitrary straight line passing through $\Pi$ have the form:
\hypertarget{lie-tg-III-en-Kap-9-Eq-A}{}
\begin{equation}\tag{A}
x - \lambda : y - \lambda^2 : z - \lambda^3 = a : b : c;
\end{equation}
if this straight line is to remain invariant under $X_2 f - \lambda X_1 f$, the equations:
\[
x - \lambda : 2(y - \lambda x) : 3(z - \lambda y) = a : b : c
\]
must hold by virtue of (A), hence $a, b, c$ must satisfy the equations:
\[
a : 2(b - \lambda a) : 3(c - \lambda b) = a : b : c
\]
From these three possibilities result, namely:
\begin{gather*}
a = 0, \; b = 0; \quad a = 0, \; c - 3\lambda b = 0 \\
b - 2\lambda a = 0, \; 2c - 3\lambda b = 0,
\end{gather*}
thus the only straight lines invariant under $X_2 f - \lambda X_1 f$ through $\Pi$ are the following three:
\begin{align*}
&x - \lambda = 0, \quad y - \lambda^2 = 0 \\
&x - \lambda = 0, \quad z - 3\lambda y + 2\lambda^3 = 0 \\
&y - \lambda^2 = 2\lambda(x - \lambda), \quad z - \lambda^3 = 3\lambda^2(x - \lambda).
\end{align*}
\Folio{195}{Chapter 9}{lie-III-contents}{\PrintNumber{195}{195}}Of these the first is unusable for our purpose, for it joins the two invariant points $\Pi$ and $P$ of our curve of the third order and therefore certainly does not lie in the osculating plane associated with $\Pi$:
\[
3\lambda^2 x - 3\lambda y + z - \lambda^3 = 0
\]
of the curve. The third straight line is the tangent at $\Pi$, so it does not come into consideration either, but the second lies in the osculating plane of $\Pi$ and does not coincide with the tangent; thus it is the rectilinear asymptotic curve of the desired surface passing through $\Pi$.

If we now let, in the equations:
\[
x - \lambda = 0, \quad z - 3\lambda y + 2\lambda^3 = 0
\]
$\lambda$ assume all possible values, we obtain all rectilinear asymptotic curves of our desired surface; by eliminating $\lambda$ we therefore obtain the equation of this surface itself, which reads:
\hypertarget{lie-tg-III-en-Kap-9-Eq-16}{}
\begin{equation}
z - 3xy + 2x^3 = 0. \tag{16}
\end{equation}
This is a surface of the third order and third class, known by the name “\emphasis{Cayley}'s ruled surface”.

Finally one easily convinces oneself that surface (16), besides the two infinitesimal projective transformations $X_1 f$ and $X_2 f$, also admits the following:
\[
X_3 f = q + 3xr
\]
That it admits no infinitesimal projective transformation independent of $X_1 f, X_2 f, X_3 f$ is clear from what preceded, so:
\hypertarget{lie-tg-III-en-Kap-9-Eq-17}{}
\begin{equation}
\left\{\begin{aligned}
X_1 f &= p + 2xq + 3yr \\
X_2 f &= xp + 2yq + 3zr \\
X_3 f &= q + 3xr
\end{aligned}\right. \tag{17}
\end{equation}
generate a three-term projective group which is completely defined by surface (16). By the relations:
\hypertarget{lie-tg-III-en-Kap-9-Eq-18}{}
\begin{equation}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 0, \quad (X_2 X_3) = -2 X_3 f \tag{18}
\end{equation}
the composition of this visibly transitive group is determined.

To determine all point figures invariant under group (17), we write the group in four homogeneous variables:
\begin{alignat*}{4}
X_1 f &= x_4 p_1 &&+ 2 x_1 p_2 &&+ 3 x_2 p_3 && \\
-2 X_2 f &= x_1 p_1 &&- x_2 p_2 &&- 3 x_3 p_3 &&+ 3 x_4 p_4 \\
X_3 f &= && \phantom{{}-{}} x_4 p_2 &&+ 3 x_1 p_3 &&
\end{alignat*}
\Folio{196}{Chapter 9}{lie-III-contents}{\PrintNumber{196}{196}}and further the transformation:
\[
X_4 f = x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4
\]
is added.

By setting the determinant:
\hypertarget{lie-tg-III-en-Kap-9-Eq-19}{}
\begin{equation}
\begin{vmatrix}
x_4 & 2 x_1 & 3 x_2 & 0 \\
x_1 & - x_2 & - 3 x_3 & 3 x_4 \\
0 & x_4 & 3 x_1 & 0 \\
x_1 & x_2 & x_3 & x_4
\end{vmatrix} \tag{19}
\end{equation}
equal to zero we obtain two invariant surfaces, namely Cayley's ruled surface:
\hypertarget{lie-tg-III-en-Kap-9-Eq-20}{}
\begin{equation}
x_3 x_4^2 - 3 x_1 x_2 x_4 + 2 x_1^3 = 0 \tag{20}
\end{equation}
and the plane $x_4 = 0$. The three-rowed minors of (19), set equal to zero, yield the invariant straight line $x_4 = 0$, $x_1^3 = 0$ along which \emphasis{Cayley}'s ruled surface is intersected by the plane $x_4 = 0$. Finally, the two-rowed minors of (19), set equal to zero, yield the invariant point $x_4 = 0$, $x_1^2 = 0$, $x_2^2 = 0$, which lies on the straight line just mentioned.

We close the paragraph by enunciating one further proposition which follows directly from the developments given:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{6} \textit{If a surface of space admits more than two independent infinitesimal projective transformations, then it is either a plane or a cone or the developable of a twisted curve of the third order or a surface of second degree or finally Cayley's ruled surface of the third order.}

The surface of second degree and \emphasis{Cayley}'s ruled surface are thus the only non-developable surfaces which satisfy the condition of this proposition.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{48}

In accordance with our promise on \mbox{\Go{lie-tg-III-en-S-190}{p.~190}}, we wish now to indicate briefly how one can find all curved surfaces of space which admit precisely two and no more independent infinitesimal projective transformations.

If a curved surface admits only two independent infinitesimal projective transformations, say $X_1 f$ and $X_2 f$, these generate a two-term projective group $G$ under which the points of the surface are also transformed by a two-term group $g$, for among the infinitesimal transformations $c_1 X_1 f + c_2 X_2 f$ there can be none which leaves all points of the surface fixed, because otherwise all points of space would remain at rest. If we imagine
\Folio{197}{Chapter 9}{lie-III-contents}{\PrintNumber{197}{197}}now the points on the surface determined by two coordinates $\mathfrak{x}$ and $\mathfrak{y}$, then $g$ becomes a two-term group in $\mathfrak{x}$ and $\mathfrak{y}$ which, by a suitable choice of these variables, can in any case take one of the four forms:
\[
\mathfrak{q},\ \mathfrak{x}\mathfrak{q}; \quad \mathfrak{q},\ \mathfrak{y}\mathfrak{q}; \quad \mathfrak{p},\ \mathfrak{x}\mathfrak{p} + \mathfrak{q}; \quad \mathfrak{p},\ \mathfrak{q}
\]
(see \mbox{\Go{lie-tg-III-en-Kap-3}{Chap.~3}}, \mbox{\Go{lie-tg-III-en-S-57}{p.~57}}).

We note further that our surface is certainly not developable, for (see \mbox{\Go{lie-tg-III-en-S-191}{p.~191}}) every developable surface admits either none or one or at least three independent infinitesimal projective transformations. There are therefore on our surface two distinct families of asymptotic curves, both of which naturally remain invariant under group $G$. But from this it follows that group $g$ in $\mathfrak{x},\allowbreak{} \mathfrak{y}$ must leave invariant at least two distinct families of $\infty^1$ curves each.

This excludes from the outset the possibility that $g$ belongs to the group type represented by $\mathfrak{q},\allowbreak{} \mathfrak{x}\mathfrak{q}$, for according to \mbox{\Go{lie-tg-III-en-S-66}{p.~66}}, $\mathfrak{q},\allowbreak{} \mathfrak{x}\mathfrak{q}$ leaves invariant only one family of $\infty^1$ curves, namely the family $\mathfrak{x} = \mathrm{const.}$. For other reasons it is impossible that $g$ belongs to the type represented by $\mathfrak{q},\allowbreak{} \mathfrak{y}\mathfrak{q}$. For the two families of asymptotic curves of our surface would in this case be represented by the two equations $\mathfrak{x} = \mathrm{const.}$ and $\mathfrak{y} = \mathrm{const.}$, and under $G$ each individual curve of the family $\mathfrak{x} = \mathrm{const.}$ would remain at rest. From this it would follow immediately that the asymptotic curves $\mathfrak{x} = \mathrm{const.}$ would be either twisted curves of the third order or straight lines, for curved plane curves they could not be, since our surface is not developable. But neither could they be curves of the third order, since according to pp.~189 f. group $G$ certainly does not leave $\infty^1$ twisted curves of the third order at rest simultaneously; hence the curves $\mathfrak{x} = \mathrm{const.}$ would necessarily be straight lines. Further, there would always exist in group $G$ an infinitesimal transformation $c_1 X_1 f + c_2 X_2 f$ under which any chosen one of the curves $\mathfrak{y} = \mathrm{const.}$ would retain its position; since all curves $\mathfrak{x} = \mathrm{const.}$ remain at rest from the outset, all points of the curve $\mathfrak{y} = \mathrm{const.}$ in question would at the same time retain their positions under $c_1 X_1 f + c_2 X_2 f$, hence this curve too would be a straight line. Both families of asymptotic curves of our surface would therefore under the assumption made be straight lines; that is, the surface would be of the second order, which however is excluded since it is to admit no more than two independent infinitesimal projective transformations.

From what has been said it follows that group $G$ must belong either to the type represented by $\mathfrak{p},\allowbreak{} \mathfrak{x}\mathfrak{p} + \mathfrak{q}$ or to that represented by $\mathfrak{p},\allowbreak{} \mathfrak{q}$,
\Folio{198}{Chapter 10}{lie-III-contents}{\PrintNumber{198}{198}}thus we recognize that $G$ transforms the points of the invariant surface transitively. Finally, it follows from this that between $X_1 f$ and $X_2 f$ no identity of the form:
\[
\varphi_1(x, y, z) X_1 f + \varphi_2(x, y, z) X_2 f \equiv 0
\]
can hold. We thus arrive at the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{9}{7} \textit{If a curved surface of the space $x, y, z$ admits exactly two and no more independent infinitesimal projective transformations of space, say $X_1 f$ and $X_2 f$, then between $X_1 f$ and $X_2 f$ no identity of the form:}
\hypertarget{lie-tg-III-en-Kap-9-Eq-21}{}
\begin{equation}
\varphi_1(x, y, z) X_1 f + \varphi_2(x, y, z) X_2 f \equiv 0 \tag{21}
\end{equation}
\textit{can hold. The surface is certainly not developable and is also no surface of second degree.}

If one wishes actually to set up all surfaces of the constitution investigated here, one must first seek all two-term projective groups of space between whose infinitesimal transformations $X_1 f$ and $X_2 f$ no identity (21) holds. Each of these groups leaves $\infty^1$ surfaces invariant whose equations can be determined by executable operations, but which indeed under certain circumstances can also all be developable or of the second degree. One therefore finally still has to select among the surfaces found all those which are neither developable nor of the second degree.

If $X_1 f$ and $X_2 f$ are not interchangeable, the number of possible cases is comparatively small. It is larger when $X_1 f$ and $X_2 f$ are interchangeable. Here the simplest case is when $X_1 f$ and $X_2 f$ leave the same nondegenerate tetrahedron invariant; if one chooses this tetrahedron as the coordinate tetrahedron, the equations of the surfaces in question read:
\[
x_1^{\lambda_1} x_2^{\lambda_2} x_3^{\lambda_3} x_4^{\lambda_4} = \mathrm{const.} \quad (\lambda_1 + \lambda_2 + \lambda_3 + \lambda_4 = 0).
\]
In general a surface of this form really admits only two independent infinitesimal projective transformations.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{10}{The Projective Group of a Surface of Second Degree in Ordinary Space.}{Chapter 10. The Projective Group of a Surface of Second Degree in Ordinary Space.}

Every nondegenerate surface of second degree in ordinary space admits precisely six independent infinitesimal projective
\Folio{199}{Chapter 10}{lie-III-contents}{\PrintNumber{199}{199}}transformations, which generate a six-term projective group. If we choose the coordinate system so that the surface of second degree is represented by the equation:
\hypertarget{lie-tg-III-en-Kap-10-Eq-1}{}
\begin{equation}
z - xy = 0 \tag{1}
\end{equation}
this six-term group reads as follows (cf. \mbox{\Go{lie-tg-III-en-S-134}{p.~134}}):
\hypertarget{lie-tg-III-en-Kap-10-Eq-2}{}
\begin{equation}
\left\{\begin{gathered}
X_1 f = p + yr, \quad X_2 f = xp + zr \\
X_3 f = x(xp + yq + zr) - zq \\
X_4 f = q + xr, \quad X_5 f = yq + zr \\
X_6 f = y(xp + yq + zr) - zp,
\end{gathered}\right. \tag{2}
\end{equation}
it is the largest continuous projective group under which surface (1) remains invariant and hence is completely defined by that surface.

We now determine first in \mbox{\Go{lie-tg-III-en-Par-49}{§~49}} all subgroups of group (2), that is, we divide these subgroups into types in the familiar way (see Vol.~I, p.~281) and then set up a representative for each type of subgroups. In §~50 we seek all families of $\infty^4$ curves invariant under group (2); knowledge of these families of curves will be useful to us in determining all primitive projective groups of space. Finally in \mbox{\Go{lie-tg-III-en-Par-51}{§~51}} we determine all subgroups of a certain seven-term group which stands in a very close connection with group (2).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{49}

Group (2) transforms the points of surface (1) by an isomorphic group which can be specified readily. For if we choose $x$ and $y$ as coordinates of the points on surface (1), according to Vol.~I, pp.~233 f., we obtain the infinitesimal transformations of the group in question by omitting the terms with $r$ in (2) and setting $z = xy$ in the remaining terms. Thus:
\hypertarget{lie-tg-III-en-Kap-10-Eq-3}{}
\begin{equation}
p,\ xp,\ x^2 p,\ q,\ yq,\ y^2 q \tag{3}
\end{equation}
is the group by which the points of (1) are transformed under group (2).

Group (3) is six-term and equally composed with (2); hence, instead of determining the subgroups of (2) directly, we can seek those of (3) and then obtain those of (2) without further ado from the subgroups of (3) by replacing infinitesimal transformations (3) in succession by $X_1 f \ldots X_6 f$.

\Folio{200}{Chapter 10}{lie-III-contents}{\PrintNumber{200}{200}}
To bring the subgroups of group (3) to simple normal forms we may use all finite transformations:
\hypertarget{lie-tg-III-en-Kap-10-Eq-4}{}
\begin{equation}
x_1 = \frac{x + a_1}{a_2 x + a_3}, \quad y = \frac{y + a_4}{a_5 y + a_6} \tag{4}
\end{equation}
of this group. In addition, however, in order to diminish the number of normal forms to be listed, we wish also to make use of the transformation:
\hypertarget{lie-tg-III-en-Kap-10-Eq-5}{}
\begin{equation}
x_1 = y, \quad y_1 = x \tag{5}
\end{equation}
that is, we wish to allow the permutation of $x$ and $y$; since the two equations $x = \mathrm{const.}$ and $y = \mathrm{const.}$ evidently determine on surface (1) the two families of generatrices, this amounts to our regarding the two families of generatrices of the surface as conjugate. We may do so, since there are projective transformations of space which leave surface (1) invariant and in so doing permute its two families of generatrices.

One easily convinces oneself that group (3), which we shall call $G_6$ briefly, contains only two invariant subgroups, namely the $g_3$: $p, xp, x^2 p$ and the $\gamma_3$: $q, yq, y^2 q$. On this a natural division of the subgroups of the $G_6$ can be based, and indeed we distinguish two kinds of subgroups: to the first kind we assign all those which have an infinitesimal transformation in common neither with $\gamma_3$ nor with $g_3$; it is clear that each subgroup of this kind can contain at most three parameters. To the second kind belong all the remaining subgroups of the $G_6$; each of these has at least with one of the two groups $g_3$ and $\gamma_3$ one or more infinitesimal transformations in common, which then generate a subgroup by themselves (see Vol.~I, p.~211, Proposition~7).

The one-term subgroups of the first kind are generated by an infinitesimal transformation:
\[
(\alpha_1 + \alpha_2 x + \alpha_3 x^2) p + (\beta_1 + \beta_2 y + \beta_3 y^2) q
\]
in which neither all three $\alpha$ nor all three $\beta$ may vanish. On the basis of \mbox{\Go{lie-tg-III-en-S-17}{p.~17}}, we can by means of a suitable transformation (4) bring this infinitesimal transformation to a normal form which turns out differently according as there are two, one or no nonzero ones among the two expressions $\alpha_2^2 - 4\alpha_1 \alpha_3$ and $\beta_2^2 - 4\beta_1 \beta_3$. To these three cases correspond the four different normal forms:
\[
xp + cyq\ (c \neq 0); \quad p + yq; \quad xp + q; \quad p + q,
\]
\Folio{201}{Chapter 10}{lie-III-contents}{\PrintNumber{201}{201}}but since we permit the permutation of $x$ and $y$, $p + yq$ and $xp + q$ are not to be regarded as different; in our first class we therefore need consider only three different types of one-term subgroups, whose representatives are:
\hypertarget{lie-tg-III-en-Kap-10-Eq-6}{}
\begin{equation}\tag{6}
p + q;\quad p + yq;\quad xp + cyq\ (c \neq 0).
\end{equation}

Every two-term subgroup of the first kind has the form:
\[
\Xi_1 f + \mathsf{H}_1 f, \quad \Xi_2 f + \mathsf{H}_2 f,
\]
where $\Xi_1 f, \Xi_2 f$ necessarily generate a two-term subgroup of the $g_3$ and $\mathsf{H}_1 f,\allowbreak{} \mathsf{H}_2 f$ a two-term subgroup of the $\gamma_3$. From this it follows that the infinitesimal transformations of our group are not interchangeable and can thus be chosen so that the equation:
\[
(\Xi_1 f + \mathsf{H}_1 f,\; \Xi_2 f + \mathsf{H}_2 f) = \Xi_1 f + \mathsf{H}_1 f
\]
holds, which immediately decomposes into the two:
\[
(\Xi_1 \Xi_2) = \Xi_1 f, \quad (\mathsf{H}_1 \mathsf{H}_2) = \mathsf{H}_1 f
\]
On the basis of \mbox{\Go{lie-tg-III-en-S-17}{p.~17}} we can therefore choose the variables $x$ and $y$ so that the following holds:
\[
\Xi_1 f = p, \quad \Xi_2 f = xp, \quad \mathsf{H}_1 f = q, \quad \mathsf{H}_2 f = yq
\]
The following form for our group:
\hypertarget{lie-tg-III-en-Kap-10-Eq-7}{}
\begin{equation}\tag{7}
p + q, \quad xp + yq
\end{equation}
can accordingly always be attained.

Every three-term subgroup of the first kind certainly contains according to Vol.~I, p.~591, Proposition~5 a two-term subgroup which naturally is also of the first kind and hence can take the form $p + q, xp + yq$. In addition, there is in the group
one more infinitesimal transformation, which we can imagine brought to the form:
\[
Xf = (\alpha_1 + \alpha_2 x + \alpha_3 x^2) p + y^2 q
\]
where $\alpha_1,\allowbreak{} \alpha_2,\allowbreak{} \alpha_3$ must not all vanish. By twice repeated combination of $Xf$ with $xp + yq$ there now result the transformations:
\begin{align*}
&- \alpha_1 p + \alpha_3 x^2 p + y^2 q \\
&+ \alpha_1 p + \alpha_3 x^2 p + y^2 q,
\end{align*}
which likewise belong to our three-term group; since however $p$ and $xp$ must not both occur, $\alpha_1$ and $\alpha_2$ must vanish. If finally we combine $p + q$ with $\alpha_3 x^2 p + y^2 q$, we find:
\[
2\alpha_3 xp + 2yq,
\]
so that therefore $\alpha_3 = 1$ must hold. We accordingly arrive at the group:
\hypertarget{lie-tg-III-en-Kap-10-Eq-8}{}
\begin{equation}\tag{8}
p + q, \quad xp + yq, \quad x^2 p + y^2 q.
\end{equation}

\Folio{202}{Chapter 10}{lie-III-contents}{\PrintNumber{202}{202}}
Now to the subgroups of the second kind.

If $g$ is such a subgroup, we can assume that $g$ has at least one infinitesimal transformation in common with $g_3$ and in any case no more transformations with $\gamma_3$ than with $g_3$; if this assumption were not fulfilled from the outset, we would only need to interchange $x$ and $y$. The infinitesimal transformations of $g_3$ contained in $g$ now generate a subgroup of $g_3$ for which by a suitable choice of $x$ one of the four forms:
\[
p, xp, x^2 p;\quad p, xp;\quad p;\quad xp
\]
can be attained. In each of these four cases there may still occur in $g$ other infinitesimal transformations of the $G_6$ which then naturally must not belong to the $g_3$. If these additional transformations can be chosen so that they all belong to the $\gamma_3$, the normal forms of the groups in question can be given readily, provided one ensures that no more infinitesimal transformations of $\gamma_3$ occur than of $g_3$. We collect these subgroups as follows:
\hypertarget{lie-tg-III-en-Kap-10-Eq-9}{}
\begin{equation}\tag{9}
\left\{
\begin{array}{@{}l@{\qquad}l@{}}
p, xp, x^2 p, q, yq & p, xp, q, yq \\
p, xp, x^2 p, q & p, xp, q \\
p, xp, x^2 p, yq & p, xp, yq \\
p, xp, x^2 p & p, xp \\
\multicolumn{2}{@{}l@{}}{p, q;\quad p, yq;\quad p;\quad xp, q;\quad xp, yq;\quad xp,}
\end{array}
\right.
\end{equation}
here however group $xp, q$ must be omitted because it passes by interchanging $x$ and $y$ into the group $p, yq$.

Every one of the groups still missing contains first certain, and indeed at most two, independent infinitesimal transformations of $g_3$, which generate a certain group $\mathfrak{g}$; secondly it contains at least one infinitesimal transformation:
\[
\Xi f + \mathsf{H} f,
\]
which belongs neither to $g_3$ nor to $\gamma_3$, and finally thirdly there may be additional infinitesimal transformations of $\gamma_3$. It is clear that the infinitesimal transformations of $\mathfrak{g}$ together with each $\Xi f$ generate a subgroup contained in $g_3$, of which $\mathfrak{g}$ is an invariant subgroup. But since in group $p, xp, x^2 p$ only the one-term subgroups of type $p$ are invariant in a larger subgroup, specifically $p$ itself in subgroup $p, xp$, it follows that $\mathfrak{g}$ can by a suitable choice of $x$ be brought to the form $p$ and that in doing so the groups still missing take the form:
\Folio{203}{Chapter 10}{lie-III-contents}{\PrintNumber{203}{203}}\[
p,\; xp + (\beta_1 + \beta_2 y + \beta_3 y^2)q
\]
to which indeed certain transformations of the form $(\gamma_1 + \gamma_2 y + \gamma_3 y^2)q$ may possibly still be added.

Since $\beta_1,\allowbreak{} \beta_2,\allowbreak{} \beta_3$ must not all vanish, we can by a suitable choice of $y$ attain one of the two normal forms:
\[
p, xp + q;\quad p, xp + cyq \range{c \neq 0}
\]
and the question now is only what further infinitesimal transformations $(\gamma_1 + \gamma_2 y + \gamma_3 y^2)q$ can be added. In the first case $\gamma_1 = \gamma_2 = \gamma_3 = 0$ follows immediately, since $q$ must not occur by itself. In the second case one finds by combination that either $q$ or $y^2 q$ can also be present; but under the transformation $y_1 y = 1$, $y^2 q$ passes into $-q_1$ and at the same time $xp + cyq$ into $xp - cy_1 q_1$, while $p$ remains unchanged, so altogether only the three groups remain:
\hypertarget{lie-tg-III-en-Kap-10-Eq-10}{}
\begin{equation}\tag{10}
p, xp + q;\quad p, xp + cyq;\quad p, xp + cyq, q \range{c \neq 0}.
\end{equation}

The subgroups of the $G_6$ have all been found thereby, and we have only to collect groups (6) to (10) in a table:

\begin{center}\emphasis{All Types of Subgroups of the Group:}\end{center}
\begin{equation}\tag{3}
\boxed{p, xp, x^2 p, q, yq, y^2 q}
\end{equation}
\begin{center}\emphasis{when $x$ and $y$ are regarded as conjugate:}\end{center}

\begin{center}I)\ \emphasis{Five-Term:}\end{center}
\[
\boxed{p, xp, x^2 p, q, yq}\,.
\]

\begin{center}II)\ \emphasis{Four-Term:}\end{center}
\[
\boxed{p, xp, x^2 p, q} \qquad \boxed{p, xp, x^2 p, yq} \qquad \boxed{p, xp, q, yq}\,.
\]

\begin{center}III)\ \emphasis{Three-Term:}\end{center}
\begin{gather*}
\boxed{p, xp, x^2 p} \qquad \boxed{p, xp, q} \qquad \boxed{p, xp, yq} \\[4pt]
\boxed{p + q, xp + yq, x^2 p + y^2 q} \qquad \boxed{p, xp + cyq, q \quad {\scriptstyle(c \neq 0)}}\,.
\end{gather*}

\begin{center}IV)\ \emphasis{Two-Term:}\end{center}
\begin{gather*}
\boxed{p, xp} \qquad \boxed{p, xp + q} \qquad \boxed{p + q, xp + yq} \\[4pt]
\boxed{p, xp + cyq \quad {\scriptstyle(c \neq 0)}} \qquad \boxed{p, q} \qquad \boxed{p, yq} \qquad \boxed{xp, yq}\,.
\end{gather*}

\Folio{204}{Chapter 10}{lie-III-contents}{\PrintNumber{204}{204}}
\begin{center}V)\ \emphasis{One-Term:}\end{center}
\[
\boxed{p} \qquad \boxed{p + q} \qquad \boxed{p + yq} \qquad \boxed{xp} \qquad \boxed{xp + cyq \quad {\scriptstyle(c \neq 0)}}\,.
\]

By these subgroups all types of subgroups of our $G_6$ are represented, and in general two different ones among the subgroups given always represent two different types; an exception is made only by the groups containing an arbitrary parameter. For with groups III, 5 the two parameter values $c$ and $\frac{1}{c}$ always yield two conjugate subgroups of the $G_6$; with groups IV, 4 likewise the two parameter values $c$ and $-c$; finally, with groups V, 5, to the parameter values $c$, $-c$, $\frac{1}{c}$, $-\frac{1}{c}$ there correspond four conjugate subgroups of the $G_6$. The reason for this lies partly in the interchangeability of $x$ and $y$, and partly in the fact that one can introduce $\frac{1}{y}$ as the new $y$.

From the table above one can now immediately deduce all subgroups of the projective group (2). One has only to substitute everywhere for $p,\allowbreak{} xp,\allowbreak{} x^2 p,\allowbreak{} q,\allowbreak{} yq,\allowbreak{} y^2 q$ the following infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-10-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{aligned}
p &\equiv p + yr, \quad xp \equiv xp + zr \\
x^2 p &\equiv x(xp + yq + zr) - zq \\
q &\equiv q + xr, \quad yq \equiv yq + zr \\
y^2 q &\equiv y(xp + yq + zr) - zp\,.
\end{aligned}
\right.
\end{equation}
We refrain from actually writing down the subgroups of (2), and make only a few more general remarks about them.

On the surface $z - xy = 0$ there are two families of generatrices; each of these families forms a projective simply extended manifold which is transformed projectively under group (2) and all its subgroups. If one now considers that the two families of generatrices on the surface are represented respectively by the equations $x = \mathrm{const.}$ and $y = \mathrm{const.}$, one easily recognizes that in group (2) there is only one type of such subgroups as transform both families of generatrices by three-term groups; the representative of this type is the group:
\hypertarget{lie-tg-III-en-Kap-10-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{gathered}
p + q + (x + y)r \\
xp + yq + 2zr \\
(x + y)(xp + yq + zr) - z(p + q),
\end{gathered}
\right.
\end{equation}
\Folio{205}{Chapter 10}{lie-III-contents}{\PrintNumber{205}{205}}which corresponds to group $p + q,\allowbreak{} xp + yq,\allowbreak{} x^2 p + y^2 q$ in the table on pp.~203 f. All remaining subgroups transform in any case one of the two families of generatrices by at most a two-term group and therefore certainly leave a generatrix of the surface fixed. Group (12) leaves no generatrix fixed, but does leave fixed the plane $x - y = 0$ and its pole with respect to the surface of second degree $z - xy = 0$; it is evidently the largest subgroup of (2) under which this plane remains invariant. Consequently the following holds:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{10}{1} \textit{Every subgroup of the six-term projective group of a nondegenerate surface of second degree either leaves a generatrix of the surface fixed, or is the three-term group under which a point not lying on the surface, together with its polar plane with respect to the surface, remains invariant.}

Furthermore, it is to be noted that every subgroup of group (2) is dualistic with itself. Indeed, by the polar system:
\[
z + z_1 - (xy_1 + x_1 y) = 0
\]
of the surface $z - xy = 0$ a dualistic transformation is determined under which the surface $z - xy = 0$ and naturally its projective group (2) also remain invariant. If we write this dualistic transformation as a homogeneous contact transformation of the space $x, y, z$ according to the instructions of Vol.~II, Theorem~15, p.~150, we obtain its equations in the form:
\hypertarget{lie-tg-III-en-Kap-10-Eq-13}{}
\begin{equation}\tag{13}
\left\{
\begin{aligned}
x_1 &= -\frac{q}{r}, & y_1 &= -\frac{p}{r}, & z_1 &= -\frac{xp + yq + zr}{r} \\
p_1 &= yr, & q_1 &= xr, & r_1 &= -r.
\end{aligned}
\right.
\end{equation}
Under the homogeneous contact transformation (13), however, each infinitesimal transformation of group (2) evidently passes into itself; thus really every subgroup of (2) is dualistic with itself, specifically by virtue of transformation (13).

Once one has set up a representative for each type of subgroups of group (2), one can still ask whether these representatives represent exclusively distinct types within the general projective group of space. We wish at least to mention that this question in general is to be answered in the affirmative; it is immediately clear for all subgroups of (2) which leave invariant only the surface $z - xy = 0$ and no other surface of second degree.

Finally, we may still mention the fact that a projective group which leaves two different surfaces of second degree invariant always leaves at rest all surfaces of the pencil of
\Folio{206}{Chapter 10}{lie-III-contents}{\PrintNumber{206}{206}}surfaces of second degree determined by them both. One recognizes this by determining for each subgroup of (2) the corresponding invariant surfaces of second degree.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{50}

We seek here all fourfold infinite families of curves of space which remain invariant under the six-term projective group $\mathfrak{G}_6$ of a nondegenerate surface of second degree.

If a family of $\infty^4$ curves remains invariant under the $\mathfrak{G}_6$ mentioned, every curve of the family admits at least two independent infinitesimal transformations of the $\mathfrak{G}_6$ and is therefore according to \mbox{\Go{lie-tg-III-en-Par-46}{§~46}} either plane or a twisted curve of the third order. The second case cannot arise, since a nondegenerate surface of second degree and a twisted curve of the third order can never remain invariant simultaneously under a projective group with more than one parameter (see \mbox{\Go{lie-tg-III-en-S-189}{p.~189}}); it follows therefore that the whole family consists entirely of plane curves.

Now two cases are conceivable: either the $\infty^4$ curves of the family are in general curved plane curves, or they are all straight lines. In the second case we do indeed have a family of $\infty^4$ curves invariant under our $\mathfrak{G}_6$, for there are precisely $\infty^4$ straight lines and their totality remains invariant under the $\mathfrak{G}_6$. The first case, however, as one easily convinces oneself, cannot arise at all.

Indeed, let us assume that the first case occurs, and let $C$ be any one of the $\infty^4$ curved plane curves and $g$ the largest subgroup contained in $\mathfrak{G}_6$ under which $C$ remains invariant. Under $g$ the points of the plane of $C$ are then transformed by a projective group $\gamma$ which leaves $C$ invariant. This group $\gamma$ is necessarily holoedrically isomorphic with $g$, for besides the identity transformation there is at most one other projective transformation that leaves a nondegenerate surface of second degree and at the same time all points of a plane at rest. Accordingly $\gamma$ is at least two-term and the curved plane curve $C$ is a nondegenerate conic section, so that our invariant family of $\infty^4$ curves consists of $\infty^4$ conic sections. The planes of these conic sections cannot all be tangent planes of the invariant surface of second degree, for otherwise together with each conic section the two generatrices of the surface which lie in its plane would remain invariant; but from this it would follow that group $\gamma$ belonging to the conic section would be merely one-term, which is a contradiction. If on the other hand the
\Folio{207}{Chapter 10}{lie-III-contents}{\PrintNumber{207}{207}}planes of our $\infty^4$ conic sections generally met the surface of second degree in nondegenerate conic sections, all $\infty^4$ conic sections would have to lie on the surface, for otherwise together with each of our $\infty^4$ conic sections still another nondegenerate conic section of the same plane would remain invariant and $\gamma$ would again be merely one-term. On the surface of second degree, however, there are altogether only $\infty^3$ conic sections, so that we arrive once more at a contradiction. Thus the first case mentioned above really cannot arise.

We have thereby the

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{10}{2} \textit{The family of all straight lines is the only family of $\infty^4$ curves which remains invariant under the six-term projective group of a nondegenerate surface of second degree.}

From this proposition it follows in particular that the straight line is the only curve of space which takes precisely $\infty^4$ different positions under the projective group of a nondegenerate surface of second degree.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{51}

If one writes the projective group (2) of the surface $z - xy = 0$ in four homogeneous variables $x_1 \ldots x_4$ and adds the infinitesimal transformation $x_1 p_1 + \cdots + x_4 p_4$, one obtains a seven-term group:
\hypertarget{lie-tg-III-en-Kap-10-Eq-14}{}
\begin{equation}\tag{14}
\left\{\begin{array}{lrl}
x_4 p_1 + x_2 p_3, & x_1 p_1 - x_2 p_2 + x_3 p_3 - x_4 p_4, & x_3 p_2 + x_1 p_4 \\
x_4 p_2 + x_1 p_3, & - x_1 p_1 + x_2 p_2 + x_3 p_3 - x_4 p_4, & x_3 p_1 + x_2 p_4 \\
& \multicolumn{1}{c}{x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4,} &
\end{array}\right.
\end{equation}
the largest continuous linear homogeneous group in $x_1 \ldots x_4$ under which the equation $x_3 x_4 - x_1 x_2 = 0$ remains invariant. This group, which plays a role in the transformation theory of four-times extended space, is equally composed with the group:
\hypertarget{lie-tg-III-en-Kap-10-Eq-15}{}
\begin{equation}\tag{15}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q,\; r
\end{equation}
of ordinary space. We can therefore immediately write down all subgroups of (14) when we know all subgroups of (15). We wish now still to set up these subgroups; it will be useful to us in \mbox{\Go{lie-tg-III-en-Kap-13}{Chapter~13}} in determining all imprimitive projective groups of space.

Since group (15) contains an excellent infinitesimal transformation, namely $r$, and furthermore a six-term invariant subgroup, namely the $G_6$: $p,\allowbreak{} xp,\allowbreak{} x^2 p,\allowbreak{} q,\allowbreak{} yq,\allowbreak{} y^2 q$, of which we
\Folio{208}{Chapter 10}{lie-III-contents}{\PrintNumber{208}{208}}already know the subgroups, it is very easy to find all subgroups of (15).

Indeed, if a subgroup of (15) contains the infinitesimal transformation $r$, it arises from a subgroup of the $G_6$ by mere addition of $r$, and one can imagine this subgroup of the $G_6$ brought to one of the normal forms of pp.~203 f. from the outset. If on the other hand a subgroup of (15) does not contain the transformation $r$, it has the form:
\[
Z_1 f + \alpha_1 r,\; \ldots,\; Z_m f + \alpha_m r,
\]
where $Z_1 f \ldots Z_m f$ generate an $m$-term subgroup of the $G_6$, which we can likewise assume in one of the forms on pp.~203 f. If we suppose in particular that among the infinitesimal transformations $(Z_i Z_k)$ there are exactly $l \leqq m$ mutually independent ones and that all $(Z_i Z_k)$ can be linearly deduced from $Z_1 f \ldots Z_l f$ alone, it follows without further ado that $\alpha_1 \allowbreak{}\ldots \alpha_l$ vanish and that our subgroup has the form:
\hypertarget{lie-tg-III-en-Kap-10-Eq-16}{}
\begin{equation}\tag{16}
Z_1 f \ldots Z_l f,\; Z_{l+1} f + \alpha_{l+1} r,\; \ldots,\; Z_m f + \alpha_m r.
\end{equation}
Of the remaining parameters $\alpha_{l+1} \allowbreak{}\ldots \alpha_m$, which are quite arbitrary, in general we can still make one or more equal to 1 by transforming group (16) by means of the largest subgroup of the $G_6$ in which group $Z_1 f \ldots Z_m f$ is invariant.

Only two examples. In the group:
\[
p + \alpha_1 r,\; q + \alpha_2 r,\; xp + \alpha_3 r,\; yq + \alpha_4 r
\]
$\alpha_1$ and $\alpha_2$ vanish, while $\alpha_3$ and $\alpha_4$ remain arbitrary and cannot be made equal to 1 either. In the group:
\[
p + \alpha_1 r,\; q + \alpha_2 r
\]
one can make $\alpha_1$, if it does not vanish, equal to 1 by introducing a new $x$; a corresponding statement holds for $\alpha_2$. Since $x$ and $y$ can be interchanged, we obtain accordingly the following three groups:
\[
p,\; q;\; p,\; q + r;\; p + r,\; q + r,
\]
which represent just as many types of subgroups of group (15).

We now collect the subgroups of (15), arranging them according to the number of parameters in the group by which $x$ and $y$ are transformed under each of them.

\Folio{209}{Chapter 10}{lie-III-contents}{\PrintNumber{209}{209}}
\begin{center}\emphasis{The Subgroups of the Group:}\end{center}
\begin{equation}\tag{15}
\boxed{p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q,\; r}
\end{equation}
\begin{center}\emphasis{when $x$ and $y$ are regarded as conjugate.}\end{center}

\begin{center}I)\ \emphasis{$x$ and $y$ transformed by a six-term group:}\end{center}
\[
\boxed{p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q}\,.
\]

\begin{center}II)\ \emphasis{$x$ and $y$ by a five-term group:}\end{center}
\[
\boxed{p,\; xp,\; x^2 p,\; q,\; yq + ar} \qquad \boxed{p,\; xp,\; x^2 p,\; q,\; yq,\; r}\,.
\]

\begin{center}III)\ \emphasis{$x$ and $y$ by a four-term group:}\end{center}
\begin{gather*}
\boxed{p,\; xp,\; x^2 p,\; q} \qquad \boxed{p,\; xp,\; x^2 p,\; q + r} \qquad \boxed{p,\; xp,\; x^2 p,\; q,\; r} \\[4pt]
\boxed{p,\; xp,\; x^2 p,\; yq + ar} \qquad \boxed{p,\; xp,\; x^2 p,\; yq,\; r} \\[4pt]
\boxed{p,\; xp + ar,\; q,\; yq + br} \qquad \boxed{p,\; xp,\; q,\; yq,\; r}\,.
\end{gather*}

\begin{center}IV)\ \emphasis{$x$ and $y$ by a three-term group:}\end{center}
\begin{gather*}
\boxed{p,\; xp,\; x^2 p} \qquad \boxed{p,\; xp,\; x^2 p,\; r} \\[4pt]
\boxed{p,\; xp + ar,\; q} \qquad \boxed{p,\; xp + ar,\; q + r} \qquad \boxed{p,\; xp,\; q,\; r} \\[4pt]
\boxed{p,\; xp + ar,\; yq + br} \qquad \boxed{p,\; xp,\; yq,\; r} \\[4pt]
\boxed{p,\; xp + cyq + ar,\; q \quad {\scriptstyle (c \neq 0)}} \qquad \boxed{p,\; xp + cyq,\; q,\; r \quad {\scriptstyle (c \neq 0)}} \\[4pt]
\boxed{p + q,\; xp + yq,\; x^2 p + y^2 q} \qquad \boxed{p + q,\; xp + yq,\; x^2 p + y^2 q,\; r}\,.
\end{gather*}

\begin{center}V)\ \emphasis{$x$ and $y$ by a two-term group:}\end{center}
\begin{gather*}
\boxed{p,\; xp + ar} \qquad \boxed{p,\; xp,\; r} \\[4pt]
\boxed{p,\; xp + q + ar} \qquad \boxed{p,\; xp + q,\; r} \\[4pt]
\boxed{p,\; xp + cyq + ar \quad {\scriptstyle (c \neq 0)}} \qquad \boxed{p,\; xp + cyq,\; r \quad {\scriptstyle (c \neq 0)}} \\[4pt]
\boxed{p + q,\; xp + yq + ar} \qquad \boxed{p + q,\; xp + yq,\; r}
\end{gather*}

\Folio{210}{Chapter 11}{lie-III-contents}{\PrintNumber{210}{210}}
\begin{gather*}
\boxed{p,\; q} \qquad \boxed{p,\; q + r} \qquad \boxed{p + r,\; q + r} \qquad \boxed{p,\; q,\; r} \\[4pt]
\boxed{p,\; yq + ar} \qquad \boxed{p + r,\; yq + ar} \qquad \boxed{p,\; yq,\; r} \\[4pt]
\boxed{xp + ar,\; yq + br} \qquad \boxed{xp,\; yq,\; r}\,.
\end{gather*}

\begin{center}VI)\ \emphasis{$x$ and $y$ by a one-term group:}\end{center}
\begin{gather*}
\boxed{p} \qquad \boxed{p + r} \qquad \boxed{p,\; r} \\[4pt]
\boxed{p + q} \qquad \boxed{p + q + r} \qquad \boxed{p + q,\; r} \\[4pt]
\boxed{p + yq + ar} \qquad \boxed{p + yq,\; r} \\[4pt]
\boxed{xp + ar} \qquad \boxed{xp,\; r} \\[4pt]
\boxed{xp + cyq + ar \quad {\scriptstyle (c \neq 0)}} \qquad \boxed{xp + cyq,\; r \quad {\scriptstyle (c \neq 0)}}\,.
\end{gather*}

\begin{center}VII)\ \emphasis{$x$ and $y$ by a zero-term group:}\end{center}
\[
\boxed{r}\,.
\]

There are visibly only six invariant subgroups of (15), namely:
\begin{gather*}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q;\quad p,\; xp,\; x^2 p,\; r;\quad q,\; yq,\; y^2 q,\; r; \\
p,\; xp,\; x^2 p;\quad q,\; yq,\; y^2 q;\quad r
\end{gather*}
of these, two are not listed in the preceding table, since $x$ and $y$ are regarded as conjugate.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{11}{The Group of Euclidean Movements and Similitudes.}{Chapter 11. The Group of Euclidean Movements and Similitudes.}

Here we treat the group named in the heading in a way similar to the treatment in the preceding chapter of the group of a nondegenerate surface of second degree.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{52}

The seven-term group of Euclidean movements and similitudes is the group of all projective
\Folio{211}{Chapter 11}{lie-III-contents}{\PrintNumber{211}{211}}transformations which leave invariant a certain conic section of the infinitely far plane $t = 0$. If we choose the coordinate system so that this conic section is represented by equations $t = 0$, $xy - z^2 = 0$, our group takes the form:
\hypertarget{lie-tg-III-en-Kap-11-Eq-1}{}
\begin{equation}\tag{1}
\left\{\begin{gathered}
p,\; q,\; r,\; xp + yq + zr \\
2zp + yr,\; xp - yq,\; 2zq + xr,
\end{gathered}\right.
\end{equation}
for which the abbreviated form:
\[
p,\; q,\; r,\; U,\; S_1,\; S_2,\; S_3
\]
will be used.

If by $X_1 f \ldots X_m f$ we understand a certain $m$-term subgroup of the group $S_1, S_2, S_3, U$, then every subgroup $\gamma$ of (1) has the form:
\[
X_k f + \alpha_k p + \beta_k q + \gamma_k r \range{k = 1 \ldots m},
\]
to which certain “free” translations $\lambda p + \mu q + \nu r$ may still be added. Since the group $p, q, r$ of all translations remains invariant under all transformations of the $G_4$: $S_1, S_2, S_3, U$, we can here bring group $X_1 f \ldots X_m f$ from the outset to a normal form by a suitable transformation of the $G_4$.

The possible normal forms of group $X_1 f \ldots X_m f$ can be taken from \mbox{\Go{lie-tg-III-en-Kap-2}{Chapter~2}}, because the group $S_1, S_2, S_3, U$ is equally composed with the group treated there:
\[
xq,\; \tfrac{1}{2}(yq - xp),\; yp,\; xp + yq
\]
The question therefore only remains what free translations $\lambda p + \mu q + \nu r$ can occur in subgroup $\gamma$.

Every infinitesimal translation is completely determined by a certain point of the infinitely far plane and every two-term group of translations by a certain straight line of this plane (see Vol.~I, p.~559). Now since the free translations present in $\gamma$ generate an invariant subgroup of $\gamma$, the figure of the infinitely far plane by which this group of translations is determined must remain invariant under $\gamma$ and at the same time also under the group $X_1 f \ldots X_m f$. Accordingly, in $\gamma$ all translations may indeed occur freely, or free translations may be altogether absent; but a single one or two independent infinitesimal translations may also occur freely, according as group $X_1 f \ldots X_m f$ leaves a point or a straight line of the infinitely far plane invariant. Two points and likewise two straight lines of the infinitely far plane, however, are to be regarded as conjugate when
\Folio{212}{Chapter 11}{lie-III-contents}{\PrintNumber{212}{212}}they can be transferred into each other by such a transformation of the $G_4$ under which group $X_1 f \ldots X_m f$ remains invariant.

First we collect the different types of groups $X_1 f \ldots X_m f$ (see \mbox{\Go{lie-tg-III-en-S-26}{p.~26}}) and add in each case the translations which can occur freely in the corresponding groups $\gamma$.

1) The points of the conic section are transformed by a three-term group. Group $X_1 f \ldots X_m f$: $S_1, S_2, S_3$; $S_1, S_2, S_3, U$; free translations: none or all.

2) The points of the conic section by a two-term group. Group $X_1 f \ldots X_m f$: $S_1, S_2 + cU$; $S_1, S_2, U$; free translations: none: $p$; $p, r$; all.

3) The points of the conic section by a one-term group:

A) Group $X_1 f \ldots X_m f$: $S_1$; $S_1 + U$; $S_1, U$; free translations: none; $p$; $p, r$; all.

B) Group $X_1 f \ldots X_m f$: $S_2 + cU$; $S_2, U$; free translations: none; $p$; $r$; $p, r$; $p, q$; all.

4) The points of the conic section by a zero-term group. Group $X_1 f \ldots X_m f$: either simply the identity transformation or $U$; free translations: $p$; $r$; $p, r$; $p, q$; all.

We wish to treat only the two cases 1) and 2) completely and then immediately set up a table of all subgroups of group (1).

If \textit{in the first case} all the translations occur freely, we obtain, besides group (1) itself, also the six-term subgroup:
\hypertarget{lie-tg-III-en-Kap-11-Eq-2}{}
\begin{equation}\tag{2}
p,\; q,\; r,\; 2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr.
\end{equation}
If no translations occur freely, we have a group of the form:
\[
S_i + \alpha_i p + \beta_i q + \gamma_i r \range{i = 1, 2, 3},
\]
to which the following may still be added:
\[
U + \alpha_4 p + \beta_4 q + \gamma_4 r
\]
If transformation $U + \cdots$ is present, by introducing $x + \alpha_4$, $y + \beta_4$, $z + \gamma_4$ as new $x, y, z$ we immediately obtain $U$ itself and then recognize by combination that all remaining $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ vanish; we thus find the group:
\hypertarget{lie-tg-III-en-Kap-11-Eq-3}{}
\begin{equation}\tag{3}
2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr.
\end{equation}
If $U + \cdots$ does not occur, then by introducing new $x, y, z$ we make quantities $\alpha_2,\allowbreak{} \beta_2,\allowbreak{} \alpha_1$ vanish; by combination of $S_1 + \cdots$, $S_2 + \cdots$ there results then $\beta_1 = \gamma_1 = \gamma_2 = 0$, and by combination of $S_1$ and $S_2$ with $S_3 + \cdots$ also $\beta_3 = \alpha_3 = \gamma_3 = 0$. We thus obtain the group:
\Folio{213}{Chapter 11}{lie-III-contents}{\PrintNumber{213}{213}}
\hypertarget{lie-tg-III-en-Kap-11-Eq-4}{}
\begin{equation}\tag{4}
2zp + yr,\; xp - yq,\; 2zq + xr.
\end{equation}

\textit{In the second case} we have two transformations:
\begin{gather*}
S_1 + \alpha_1 p + \beta_1 q + \gamma_1 r \\
S_2 + cU + \alpha_2 p + \beta_2 q + \gamma_2 r,
\end{gather*}
to which $U + \cdots$ can still be added; we need not however enter into this case.

a) \textit{No free translations.} A new $y$ and a new $z$ yield $\alpha_1 = \gamma_1 = 0$. By combination we further obtain the transformation:
\[
S_1 + \beta_1(c - 1)q - 2\gamma_2 p - \beta_2 r,
\]
hence $\beta_2 = \gamma_2 = 0$, and $\beta_1$ also vanishes unless $c$ has the value $2$. Finally, $\alpha_2$ can be made equal to zero by introducing a new $x$, except if $c = -1$. If $c$ has the value $2$ and $\beta_1 \neq 0$, we can bring the group in question:
\[
S_1 + \beta_1 q,\; S_2 + 2U
\]
by the substitution:
\[
x_1 = \beta_1^2 \mathbin{.} x,\quad y_1 = y,\quad z_1 = \beta_1 z
\]
to a simpler form. If on the other hand $c = -1$ and $\alpha_2 \neq 0$, we apply the transformation:
\[
x_1 = -\frac{1}{\alpha_2} x,\quad y_1 = -\alpha_2 y,\quad z_1 = z
\]
Both transformations belong to group $S_1, S_2, S_3, U$ and leave each individual one of the $\infty^1$ groups $S_1, S_2 + cU$ invariant.

We thereby have the groups:
\hypertarget{lie-tg-III-en-Kap-11-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr \\
&2zp + yr + q,\quad 3xp + yq + 2zr \\
&2zp + yr,\quad\phantom{+ q,}\; 2yq + zr + p,
\end{aligned}\right.
\end{equation}
to which, if a transformation $U + \cdots$ occurs, this one is still added:
\[
2zp + yr,\; xp - yq,\; xp + yq + zr.
\]

b) \textit{The translation $p$ occurs freely.} A new $y$ yields $\gamma_1 = 0$, by combination one finds that $\beta_2$ is zero and that $\beta_1$ vanishes if $c \neq 2$. Finally $\gamma_2$ can be made to vanish by introducing a new $z$, as long as $c \neq 0$. In this way there result the groups:
\hypertarget{lie-tg-III-en-Kap-11-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p \\
&2zp + yr + q,\quad 3xp + yq + 2zr,\; p \\
&2zp + yr,\quad\phantom{+ q,}\; xp - yq + r,\; p,
\end{aligned}\right.
\end{equation}
to which also the transformation:
\Folio{214}{Chapter 11}{lie-III-contents}{\PrintNumber{214}{214}}
\hypertarget{lie-tg-III-en-Kap-11-Eq-7}{}
\begin{equation}\tag{7}
2zp + yr,\; xp - yq,\; xp + yq + zr,\; p
\end{equation}
is added.

c) \textit{The translations $p, r$ occur freely.} We obtain $\beta_1 = 0$ so long as $c \neq 2$, $\beta_2$ can be made zero so long as $c \neq 1$, hence:
\hypertarget{lie-tg-III-en-Kap-11-Eq-8}{}
\begin{equation}\tag{8}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; r \\
&2zp + yr + q,\quad 3xp + yq + 2zr,\; p,\; r \\
&2zp + yr,\quad\phantom{+ q,}\; 2xp + zr + q,\; p,\; r
\end{aligned}\right.
\end{equation}
and in addition:
\hypertarget{lie-tg-III-en-Kap-11-Eq-9}{}
\begin{equation}\tag{9}
2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; r.
\end{equation}

d) \textit{All translations free:}
\hypertarget{lie-tg-III-en-Kap-11-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{aligned}
&2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; q,\; r \\
&2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; q,\; r.
\end{aligned}\right.
\end{equation}

One continues thus and finally obtains the following table:

\begin{center}
\emphasis{The Subgroups of the Seven-Term Group:}
\end{center}
\begin{equation}\tag{1}
\boxed{p,\; q,\; r,\; 2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr}
\end{equation}
\begin{center}
\emphasis{which leaves the infinitely far conic section} $t = 0,\; xy - z^2 = 0$ \emphasis{invariant.}
\end{center}

\begin{center}
I) \emphasis{The points of the conic section are transformed by a three-term group:}
\end{center}
\begin{gather*}
\boxed{2zp + yr,\; xp - yq,\; 2zq + xr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; 2zq + xr} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr}\ .
\end{gather*}

\begin{center}
II) \emphasis{The points of the conic section by a two-term group:}
\end{center}
\begin{gather*}
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p,\; r} \\[4pt]
\boxed{2zp + yr + q,\; 3xp + yq + 2zr,\; p,\; r}
\end{gather*}
\Folio{215}{Chapter 11}{lie-III-contents}{\PrintNumber{215}{215}}
\begin{gather*}
\boxed{2zp + yr,\; 2xp + zr + q,\; p,\; r} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr,\; p} \\[4pt]
\boxed{2zp + yr + q,\; 3xp + yq + 2zr,\; p} \\[4pt]
\boxed{2zp + yr,\; xp - yq + r,\; p} \\[4pt]
\boxed{2zp + yr,\; xp - yq,\; xp + yq + zr,\; p} \\[4pt]
\boxed{2zp + yr,\; (c + 1)xp + (c - 1)yq + czr} \\[4pt]
\boxed{2zp + yr + q,\; 3xp + yq + 2zr} \\[4pt]
\boxed{2zp + yr,\; 2yq + zr + p} \qquad \boxed{2zp + yr,\; xp - yq,\; xp + yq + zr}\ .
\end{gather*}

\begin{center}
III) \emphasis{The points of the conic section by a one-term group:}\\[4pt]
A) \emphasis{One point of the conic section counted twice is fixed:}
\end{center}
\begin{gather*}
\boxed{2zp + yr,\; p,\; q,\; r} \qquad \boxed{2zp + yr + xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{2zp + yr,\; p,\; r} \qquad \boxed{2zp + yr + q,\; p,\; r} \\[4pt]
\boxed{2zp + yr + xp + yq + zr,\; p,\; r} \qquad \boxed{2zp + yr,\; xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{2zp + yr,\; p} \qquad \boxed{2zp + yr + q,\; p} \\[4pt]
\boxed{2zp + yr + xp + yq + zr,\; p} \qquad \boxed{2zp + yr,\; xp + yq + zr,\; p} \\[4pt]
\boxed{2zp + yr} \qquad \boxed{2zp + yr + q} \\[4pt]
\boxed{2zp + yr + xp + yq + zr} \qquad \boxed{2zp + yr,\; xp + yq + zr}\ .
\end{gather*}

\Folio{216}{Chapter 11}{lie-III-contents}{\PrintNumber{216}{216}}
\begin{center}
B) \emphasis{Two distinct points of the conic section fixed:}
\end{center}
\begin{gather*}
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p,\; q,\; r} \quad \boxed{xp - yq,\; xp + yq + zr,\; p,\; q,\; r} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p,\; q} \qquad \boxed{xp - yq + r,\; p,\; q} \\[4pt]
\boxed{xp - yq,\; xp + yq + zr,\; p,\; q} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p,\; r} \qquad \boxed{2xp + zr + q,\; p,\; r} \\[4pt]
\boxed{xp - yq,\; xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; p} \qquad \boxed{xp - yq + r,\; p} \\[4pt]
\boxed{2xp + zr + q,\; p} \qquad \boxed{xp - yq,\; xp + yq + zr,\; p} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr,\; r} \qquad \boxed{2xp + zr + q,\; r} \\[4pt]
\boxed{xp - yq,\; xp + yq + zr,\; r} \\[4pt]
\boxed{(c + 1)xp + (c - 1)yq + czr} \qquad \boxed{xp - yq + r} \\[4pt]
\boxed{2xp + zr + q} \qquad \boxed{xp - yq,\; xp + yq + zr}\ .
\end{gather*}

\begin{center}
IV) \emphasis{The points of the conic section by a zero-term group:}
\end{center}
\begin{gather*}
\boxed{p,\; q,\; r} \qquad \boxed{p,\; q} \qquad \boxed{p,\; r} \qquad \boxed{p} \qquad \boxed{r} \\[4pt]
\boxed{xp + yq + zr,\; p,\; q,\; r} \quad \boxed{xp + yq + zr,\; p,\; q} \quad \boxed{xp + yq + zr,\; p,\; r} \\[4pt]
\boxed{xp + yq + zr,\; p} \qquad \boxed{xp + yq + zr,\; r} \qquad \boxed{xp + yq + zr}\ .
\end{gather*}

It is to be noted that in groups III, B, 1, 3, 13, 16 the parameter values $c$ and $-c$ are conjugate, since in the group $S_1, S_2, S_3, U$ the transformation:
\[
x_1 = y,\quad y_1 = x,\quad z_1 = z
\]
is contained. Further, it should be mentioned that groups I, 1; IV, 1, 6 are the only invariant subgroups of group (1). Since
\Folio{217}{Chapter 11}{lie-III-contents}{\PrintNumber{217}{217}}moreover it is sometimes desirable to have together all subgroups with the same number of parameters, we give a further table in which the subgroups are arranged according to their number of terms:
\begin{center}
\begin{tabular}{r@{\ }l@{\quad}l}
2 & \textit{Six-term:} & I, 1; II, 2. \\
4 & \textit{Five-term:} & II, 1, 6; III, A, 3, B, 2. \\
12 & \textit{Four-term:} & I, 3; II, 3, 4, 5, 10; III, A, 1, 2, 7, B, 1, 5, 8; \\
   & & \quad IV, 6. \\
18 & \textit{Three-term:} & I, 2; II, 7, 8, 9, 14; III, A, 4, 5, 6, 11, B, 3, \\
   & & \quad 4, 6, 7, 12, 15; IV, 1, 7, 8. \\
17 & \textit{Two-term:} & II, 11, 12, 13; III, A, 8, 9, 10, 15, B, 9, 10, 11, \\
   & & \quad 13, 14, 19; IV, 2, 3, 9, 10. \\
9 & \textit{One-term:} & III, A, 12, 13, 14, B, 16, 17, 18; IV, 4, 5, 11.
\end{tabular}
\end{center}

The groups collected in the preceding table represent exclusively different types of subgroups of group (1), but among them there may be some which are conjugate to each other within the general projective group of space. Naturally this is possible only for such groups as leave invariant yet another conic section besides the conic section $t = 0$, $xy - z^2 = 0$.

Since a translation never leaves invariant a conic section lying at a finite distance, one readily recognizes that among all the groups listed there are only a few under which a conic section not lying in the infinitely far plane remains invariant; they are only groups II, 11 for $c = 1$, further III, A, 12 and finally III, B, 16 for $c = 0,\allowbreak{} \frac{1}{2},\allowbreak{} 1,\allowbreak{} 2,\allowbreak{} 3$. We need not specially list the values $c = -1,\allowbreak{} -\frac{1}{2},\allowbreak{} -2,\allowbreak{} -3$ here because they already within group (1) yield the same types as respectively $c = +1,\allowbreak{} +\frac{1}{2},\allowbreak{} +2,\allowbreak{} +3$ (see above \mbox{\Go{lie-tg-III-en-S-216}{p.~216}}). But even of these groups only those belonging to $c = \frac{1}{2}$ and $c = 3$ are conjugate to each other within the general projective group.

On the other hand, groups III, A all leave the $\infty^1$ conic sections:
\[
t = 0,\; xy - z^2 + ay^2 = 0
\]
invariant, groups III, B likewise the $\infty^1$ conic sections:
\[
t = 0,\; xy - az^2 = 0,
\]
and finally groups IV all infinitely far conic sections generally. Nevertheless, among groups III, A and III, B there is none which is conjugate within the general projective group to one of the remaining groups; whereas indeed groups IV, 2, 4, 7, 9
\Folio{218}{Chapter 11}{lie-III-contents}{\PrintNumber{218}{218}}are similar respectively to groups IV, 3, 5, 8, 10 by projective transformations.

If one therefore omits groups IV, 3, 5, 8, 10, one obtains essentially only groups which also represent different types of subgroups within the general projective group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{53}

In the investigations thus far concerning the group to which this chapter is devoted, we chose the coordinate system so that the invariant conic section belonging to the group became real. In this way we obtained group (1) and had the advantage that the subgroups of this group appeared in very simple forms. From now on we wish to take as basis the usual representation of our group; we therefore wish to make the invariant conic section coincide with the infinitely far imaginary spherical circle:
\[
t = 0,\; x^2 + y^2 + z^2 = 0
\]
so that the group of Euclidean movements and similitudes takes the shape:
\hypertarget{lie-tg-III-en-Kap-11-Eq-11}{}
\begin{equation}\tag{11}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr,\; xp + yq + zr
\end{equation}
The six-term invariant subgroup of (11):
\hypertarget{lie-tg-III-en-Kap-11-Eq-12}{}
\begin{equation}\tag{12}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr
\end{equation}
is then none other than the group of all Euclidean movements.

We first set ourselves the problem of determining all surfaces which under group (11) of all Euclidean movements and similitudes take precisely $\infty^4$ different positions.

Since group (11) is seven-term, every surface of the desired constitution admits precisely three independent infinitesimal transformations of (11) (see Vol.~I, p.~482, Proposition 10); these infinitesimal transformations generate a three-term subgroup of (11), and moreover are projective, so according to \mbox{\Go{lie-tg-III-en-S-196}{p.~196}}, Proposition 6, the surface is either a plane or the developable of a twisted curve of the third order or Cayley's ruled surface or a surface of second degree or finally a cone.

There are altogether only $\infty^3$ different planes, so these are excluded from the outset. The developable of a twisted curve of the third order and Cayley's ruled surface do indeed each admit three independent infinitesimal projective transformations, but neither of the three-term groups generated by these transformations leaves a conic section
\Folio{219}{Chapter 11}{lie-III-contents}{\PrintNumber{219}{219}}invariant (see pp.~186 ff. and pp.~195 f.); hence these surfaces too do not come into consideration.

If a three-term projective group $\mathfrak{g}_3$ leaves invariant a nondegenerate surface of second degree besides the spherical circle, then it must transform the points of the infinitely far plane by a three-term group, for the largest continuous subgroup of $\mathfrak{g}_3$ under which all infinitely far points remain at rest leaves at the same time all points of the surface and hence all points of space invariant and accordingly coincides with the identity transformation. From this it follows that our three-term group leaves no other point figure on the infinitely far plane at rest besides the spherical circle; the surface of second degree must thus intersect the infinitely far plane precisely in the spherical circle, so must be a \textit{sphere}. Indeed, every sphere also admits precisely $\infty^3$ transformations of group (11), namely the $\infty^3$ rotations about its centre.

There remain now to be determined only the cones which admit exactly three independent infinitesimal transformations of group (11).

If the vertex of such a cone lies at a finite distance, it takes precisely $\infty^3$ different positions under group (11); now since the cone as a whole is to take $\infty^4$ positions, its curve of intersection on the infinitely far plane must take exactly $\infty^1$ different positions and accordingly admit exactly $\infty^2$ of the $\infty^3$ collineations of the infinitely far plane which leave the spherical circle invariant. But the only curves of this constitution are the tangents of the spherical circle, for under every two-term projective group of the plane which leaves a conic section invariant, besides the conic section only one of its tangents and no other curve of the plane remains invariant. Our cone is accordingly a degenerate cone and not a genuine one.

Let us therefore assume that the vertex of our cone lies on the infinitely far plane, and first outside the spherical circle at the point $P$. This point takes $\infty^2$ different positions under group (11); if we therefore fix $P$, the cone itself must still be able to take $\infty^2$ different positions. Now group (11) contains altogether $\infty^5$ transformations which leave $P$ invariant, among which there are however again $\infty^1$ which in fact leave fixed all straight lines through $P$, namely the $\infty^1$ translations directed towards $P$. When $P$ is fixed, the $\infty^2$ straight lines through $P$ are accordingly transformed only by a four-term group $g_4$ which leaves at rest, besides the plane of the spherical circle, also the two tangents drawn from $P$ to the spherical circle. The question is
\Folio{220}{Chapter 11}{lie-III-contents}{\PrintNumber{220}{220}}therefore: is there a cone with $P$ as vertex which under group $g_4$ takes exactly $\infty^2$ different positions or, what amounts to the same thing, admits precisely $\infty^2$ transformations of $g_4$? To answer this question we put it in another form. For the $\infty^2$ straight lines through $P$ form a plane bundle which is transformed projectively under $g_4$; if we replace the straight lines of this bundle by the points of a plane, the infinitely far plane passes into a straight line and the two tangents from $P$ to the spherical circle are transformed into two points on this straight line. Our question is thus equivalent to the following: what curve of the plane admits $\infty^2$ projective transformations under which a straight line with two points lying on it remains invariant? The only curve of this constitution is evidently the straight line; thus every cone of the constitution required above consists merely of a plane through $P$, that is, again it is no genuine cone.

Finally, let vertex $S$ of our cone be situated on the spherical circle itself.

If one keeps the vertex $S$ fixed, the cone itself must still take $\infty^3$ different positions. In group (11), however, there are $\infty^6$ different transformations which leave $S$ at rest, and among them again exactly $\infty^1$ which leave all straight lines through $S$ fixed; thus with $S$ kept fixed the $\infty^2$ straight lines through $S$ are transformed by a five-term group $g_5$ which leaves invariant, besides $S$ itself, the infinitely far plane and the tangent of the spherical circle at the point $S$. Is there now in the bundle of straight lines through $S$ a genuine cone which under $g_5$ takes precisely $\infty^3$ different positions and thus admits $\infty^2$ transformations of the $g_5$? We again put this question in another form by replacing the bundle of straight lines whose centre is $S$ by the points of a plane. The question then reads: is there a curved line in the plane which admits $\infty^2$ collineations under which, in addition, a straight line and a point lying on it retain their positions? The only curved line of this constitution is evidently a conic section which touches the straight line in question at the point in question. Thus the only cone of the desired constitution is a nondegenerate cone of second degree whose vertex lies on the spherical circle, while it touches the infinitely far plane along the tangent of the spherical circle belonging to its vertex.

We have thereby obtained the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{11}{1} \textit{The only surfaces which under the seven-term group:}
\begin{equation}\tag{11}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr,\; xp + yq + zr
\end{equation}
\Folio{221}{Chapter 11}{lie-III-contents}{\PrintNumber{221}{221}}\textit{of Euclidean movements and similitudes take exactly $\infty^4$ different positions are first the spheres, and second all the nondegenerate cones of second degree which have a point of the spherical circle as their vertex and in addition touch the infinitely far plane along the tangent to the spherical circle belonging to the point in question.}

The spheres are thus the only \textit{real} surfaces which take exactly $\infty^4$ different positions under group (11).

Now we similarly seek all curves which under group (11) take exactly $\infty^4$ different positions.

Each such curve is according to \mbox{\Go{lie-tg-III-en-Par-46}{§~46}} either plane or a twisted curve of the third order, for it admits exactly $\infty^3$ distinct transformations of group (11). These $\infty^3$ transformations form a group $\gamma_3$ which on the infinitely far plane certainly leaves some other point figure invariant besides the spherical circle, and which therefore certainly does not transform the points of the infinitely far plane by a three-term group. From this it follows that $\gamma_3$ contains at least one infinitesimal transformation under which all points of the infinitely far plane remain at rest. Now, however, all infinitesimal transformations of this kind contained in group (11) have the form:
\[
a_1 p + a_2 q + a_3 r + a_4 (xp + yq + zr)
\]
and their integral curves, as one easily convinces oneself, are all straight lines; thus the curves in question, if they lie at a finite distance, can only be straight lines, but they cannot lie at infinity since every curve of the infinitely far plane takes merely $\infty^3$ different positions under group (11). Indeed, each straight line in general position admits $\infty^3$ transformations of group (11); if it intersects the spherical circle, it even admits $\infty^4$ of them. Thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{11}{2} \textit{Straight lines are the only curves of space which take exactly $\infty^4$ different positions under the seven-term group of Euclidean movements and similitudes.}

If one combines this proposition with Proposition 1, one recognizes that Plücker's line geometry and the more recent sphere geometry occupy a distinguished position among all possible visualizations of a four-times extended space. Indeed a geometry could also be founded on the $\infty^4$ cones which occur in Proposition 1, but this would be imaginary and therefore cannot be considered.

\Folio{222}{Chapter 11}{lie-III-contents}{\PrintNumber{222}{222}}
Now we wish to determine all curves which under the six-term group:
\begin{equation}\tag{12}
p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr
\end{equation}
of Euclidean movements take precisely $\infty^4$ different positions.

Every curve of this kind admits $\infty^2$ transformations of group (12); if it is therefore not a straight line, it must be either a twisted curve of the third order or a curved plane curve.

A twisted curve of the third order can certainly admit no more than $\infty^2$ movements. On the other hand, we have seen that there is only one kind of two-term projective groups which leave a curve of the third order invariant. Every such group (see \mbox{\Go{lie-tg-III-en-S-189}{p.~189}}) kept fixed a point of the curve and in addition, in the osculating plane belonging to this point, a nondegenerate conic section which lay on the developable surface of the curve. If therefore we transfer the conic section in question to the spherical circle, we obtain the most general twisted curve of the third order which admits $\infty^2$ movements; it is characterized by the fact that its developable contains the spherical circle. Every such curve evidently takes $\infty^4$ different positions under group (12), and one also readily convinces oneself that there are altogether only $\infty^4$ such curves.

If a curved plane curve is to take $\infty^4$ different positions under the group of movements, it must not lie in the infinitely far plane, for then it would remain invariant under all translations and take merely $\infty^3$ different positions. The two-term group $g_2$ of movements under which our curve remains invariant therefore leaves invariant another plane $E$ besides the infinitely far plane, and the invariant curve lies in that plane. Further, it is certain that $g_2$ transforms both the points of the infinitely far plane and those of $E$ by two-term groups, for the largest continuous subgroup of $g_2$ which leaves all points of either of these two planes at rest keeps fixed in the other plane all tangents to the curve lying in it and thus all points of that plane too and indeed all points of space; it accordingly coincides with the identity transformation. Since under $g_2$ the points of $E$ too are transformed by a two-term group, the invariant curve lying in $E$ is a nondegenerate conic section. On this conic section as on the spherical circle only one point can remain invariant, consequently the conic section must touch the spherical circle. Finally, from this it follows that the common developable of the two conic sections, which naturally remains invariant under the $g_2$ as well, is a cone of second degree whose vertex lies at a finite distance. Thereby we encounter
\Folio{223}{Chapter 11}{lie-III-contents}{\PrintNumber{223}{223}}however, a contradiction, for our $g_2$ would evidently have to consist of $\infty^2$ rotations about the vertex of the cone, and would therefore also leave the $\infty^1$ spheres about the vertex of the cone invariant, and these spheres would intersect the plane $E$ in $\infty^1$ invariant conic sections; thus, contrary to what was shown above, the points of $E$ would be transformed under $g_2$ by merely a one-term group.

Accordingly there is no curved plane curve which takes $\infty^4$ different positions under the group of all movements, and we have the following

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{11}{3} \textit{The $\infty^4$ straight lines and the $\infty^4$ twisted curves of the third order whose developable surfaces contain the spherical circle are the only curves of space which take exactly $\infty^4$ different positions under the group of all Euclidean movements.}

The foregoing puts us in a position to give all families of $\infty^4$ curves which remain invariant under the group of all Euclidean movements. For each curve of such a family admits at least $\infty^2$ movements; the family therefore consists either of the $\infty^4$ straight lines, or of the $\infty^4$ curves of the third order designated in Proposition 3, or finally it consists of $\infty^4$ plane curves all lying in the infinitely far plane. It would be easy to determine these last families of curves also more precisely, but we do not wish to dwell on this and shall only add a further remark.

For the family of the $\infty^4$ straight lines in rectangular coordinates $x, y, z$ the two ordinary differential equations of the second order:
\[
\frac{d^2 y}{dx^2} = 0, \quad \frac{d^2 z}{dx^2} = 0
\]
are defining equations. The family of the $\infty^4$ curves of the third order, on the other hand, which are mentioned in Proposition 3, satisfies a differential equation of the first order, for all tangents of these curves meet the spherical circle; the differential equation in question reads:
\[
1 + \left(\frac{dy}{dx}\right)^2 + \left(\frac{dz}{dx}\right)^2 = 0.
\]
Finally, every other family of $\infty^4$ curves which remains invariant under the group of movements satisfies the finite equation:
\[
t = 0,
\]
since it consists exclusively of curves of the infinitely far plane $t = 0$. From this there follows

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{11}{4} \textit{If a system of two ordinary differential equations of the second order of the form:}
\Folio{224}{Chapter 12}{lie-III-contents}{\PrintNumber{224}{224}}
\begin{align*}
\frac{d^2 y}{dx^2} &= \alpha\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right) \\
\frac{d^2 z}{dx^2} &= \beta\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right)
\end{align*}
\textit{remains invariant under the group of all Euclidean movements, then it has the form:}
\[
\frac{d^2 y}{dx^2} = 0, \quad \frac{d^2 z}{dx^2} = 0
\]
\textit{and its integral curves are the $\infty^4$ straight lines of space.}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{12}{The Primitive Projective Groups of Ordinary Space.}{Chapter 12. The Primitive Projective Groups of Ordinary Space.}

To determine the groups named in the heading, we start from the fact that in \mbox{\Go{lie-tg-III-en-Kap-7}{Chap.~7}} we have already set up all types of primitive groups of space. By making use of the results obtained in Chapters 9--11, we shall arrive without difficulty also at all the types of primitive projective groups of space. In a second paragraph we shall then still consider separately two special categories of primitive projective groups of space and develop a new, more direct method for determining the groups in question.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{54}

Every primitive projective group of space is necessarily similar to one of the eight primitive groups collected in \mbox{\Go{lie-tg-III-en-Thm-9}{Theorem~9}} on \mbox{\Go{lie-tg-III-en-S-139}{p.~139}}. If therefore we wish to find all primitive projective groups, we must go through these eight groups in succession and establish for each individual one among them whether it is similar to a projective group. If this case arises, we must still investigate whether the group in question can be similar to several projective groups which are not conjugate to each other within the general projective group of space.

But how does one decide whether an arbitrary given group of space is similar to a projective group?

Every projective group is recognizable as such by the fact that it leaves invariant the family of all $\infty^4$ straight lines or, what amounts to the same thing, the system of the two ordinary differential equations of the second order:
\Folio{225}{Chapter 12}{lie-III-contents}{\PrintNumber{225}{225}}\[
\frac{d^2 y}{dx^2} = 0, \quad \frac{d^2 z}{dx^2} = 0,
\]
for which we shall write more briefly $y'' = 0$, $z'' = 0$. Thus, if any group $G$ of space is to be similar to a projective group, it must first leave invariant at least one system of differential equations of the second order of the form:
\hypertarget{lie-tg-III-en-Kap-12-Eq-1}{}
\begin{equation}\tag{1}
y'' = \alpha(x, y, z, y', z'), \quad z'' = \beta(x, y, z, y', z')
\end{equation}
and secondly among the systems of form (1) invariant under $G$ there must be at least one which by introducing new variables $x, y, z$ can acquire the form:
\hypertarget{lie-tg-III-en-Kap-12-Eq-2}{}
\begin{equation}\tag{2}
y'' = 0, \quad z'' = 0
\end{equation}
These conditions are evidently necessary and sufficient.

Let us now go through the eight primitive groups on pp.~139 f. in succession.

Five of these groups we can settle at one stroke, namely the general projective group, the general linear group, the special linear group, the group of Euclidean movements and similitudes, and finally the group of Euclidean movements itself. All these groups already occur in projective form and contain the group of Euclidean movements. Since we have shown of this latter group (see pp.~223 f.) that besides the system $y'' = z'' = 0$ it leaves invariant no other system of differential equations of form (1), it follows that every transformation which transfers one of the groups named into a projective group again must itself be projective; thus every projective group similar to one of the groups named is conjugate to it within the general projective group itself.

The ten-term conformal group also presents no difficulties; for it likewise embraces the group of Euclidean movements, and since in addition it contains certain non-projective infinitesimal transformations, it does not even leave system (2) invariant. Accordingly there is no system of form (1) at all which remains invariant under the conformal group; that is to say, this group is not similar to any projective group at all.

The six-term group of a nondegenerate surface of second degree is already projective, and according to \mbox{\Go{lie-tg-III-en-S-207}{p.~207}}, Proposition 2, it leaves invariant no other family of $\infty^4$ curves of space than the family of $\infty^4$ straight lines. From this it follows that this group can always be similar to a
\Folio{226}{Chapter 12}{lie-III-contents}{\PrintNumber{226}{226}}projective group only by a projective transformation.

We have now only to investigate the ten-term projective group of a linear complex.

What families of $\infty^4$ curves remain invariant under this group, which we shall call $G_{10}$ briefly? Each curve of such a family admits at least six independent infinitesimal projective transformations; hence according to \mbox{\Go{lie-tg-III-en-Par-46}{§~46}} it is either a straight line or a nondegenerate conic section. Since the family of all straight lines remains invariant under the group in any case, the question is merely whether an invariant family of $\infty^4$ conic sections can occur.

Let us assume that there is such a family. If we then fix an arbitrary conic section of the family, at the same time the pole of its plane with respect to the linear complex remains at rest; but since the conic section admits at least $\infty^6$ transformations of our $G_{10}$, this pole must lie on the conic section, and it follows at the same time that the conic section admits merely $\infty^6$ transformations of the $G_{10}$, which naturally form a six-term projective $G_6$. If we now imagine the associated complex planes drawn through all points of the conic section, which all pass through the pole of the plane of the conic section, we obtain $\infty^1$ planes which envelop a nondegenerate cone of second degree. This cone also must necessarily remain invariant under the $G_6$. Now, however, the figure consisting of a conic section and a point on it itself admits only $\infty^6$ projective transformations of space, and these $\infty^6$ transformations leave no cone of second degree invariant; thus we arrive at a contradiction, that is, there exists no family of $\infty^4$ conic sections which remains invariant under our $G_{10}$.

Accordingly the ten-term projective group of a linear complex leaves only one family of $\infty^4$ curves invariant, namely that of the $\infty^4$ straight lines; thus the system $y'' = 0$, $z'' = 0$ is also the only system of differential equations of form (1) invariant under the group. By this it is proved that this group too can be similar to a projective group only by a projective transformation.

The determination of all primitive projective groups is hereby completed and we can enunciate the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{11} \emphasis{\textit{In triply extended space there are only seven different types of primitive projective groups; representatives of these seven types are the following seven groups:}}

\Folio{227}{Chapter 12}{lie-III-contents}{\PrintNumber{227}{227}}
1) \emphasis{\textit{the fifteen-term general projective group itself}} (see \mbox{\Go{lie-tg-III-en-S-124}{p.~124}}, [1]),

2) \emphasis{\textit{the twelve-term general linear group}} (see \mbox{\Go{lie-tg-III-en-S-124}{p.~124}}, [2]),

3) \emphasis{\textit{the eleven-term special linear group}} (see \mbox{\Go{lie-tg-III-en-S-124}{p.~124}}, [3]),

4) \emphasis{\textit{the seven-term group of Euclidean movements and similitudes}} (see \mbox{\Go{lie-tg-III-en-S-132}{p.~132}}, [6]),

5) \emphasis{\textit{the six-term group of Euclidean movements}} (see \mbox{\Go{lie-tg-III-en-S-132}{p.~132}}, [5]),

6) \emphasis{\textit{the six-term projective group of a nondegenerate surface of second degree}} (see \mbox{\Go{lie-tg-III-en-S-134}{p.~134}}, [7]),

7) \emphasis{\textit{the ten-term projective group of a nondegenerate linear complex}} (see \mbox{\Go{lie-tg-III-en-S-125}{p.~125}}, [4]).

\emphasis{\textit{Every primitive projective group of space is similar to one of these seven groups by a projective group, and moreover can never be transferred again into a projective group by a non-projective transformation.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{55}

We now develop the second method announced in the introduction to this chapter for determining certain primitive projective groups of space.

If $G$ is a primitive projective group of space and $g$ is the largest subgroup of $G$ under which a point $P$ in general position remains invariant, then $g$ can transform the $\infty^2$ directions through the point $P$ in only three different ways, namely either in the most general manner or so that a plane pencil of $\infty^1$ directions retains its position or finally so that a nondegenerate cone of directions of second degree remains invariant (cf. pp.~123 f.). If we disregard the first case, which leads only to the general projective group, the general linear group and the special linear group, only two possibilities remain: either $G$ leaves a Pfaffian equation:
\hypertarget{lie-tg-III-en-Kap-12-Eq-3}{}
\begin{equation}\tag{3}
\alpha(x, y, z) dx + \beta(x, y, z) dy + \gamma(x, y, z) dz = 0
\end{equation}
invariant, which naturally must not be integrable, or an equation of second degree of the form:
\hypertarget{lie-tg-III-en-Kap-12-Eq-4}{}
\begin{equation}\tag{4}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\,dy + 2\alpha_{23} dy\,dz + 2\alpha_{31} dz\,dx = 0
\end{equation}
with nonvanishing determinant. We wish now to treat these two cases by a new method and determine the primitive projective groups which fall under them.

\Folio{228}{Chapter 12}{lie-III-contents}{\PrintNumber{228}{228}}
First let $G$ be a primitive projective group under which the non-integrable Pfaffian equation (3) remains invariant.

We regard $x, y, z$ as functions of an auxiliary variable $t$ which is not transformed at all under the group $G$ sought, and set:
\[
\frac{dx}{dt} = x', \quad \frac{d^2 x}{dt^2} = x'', \quad \frac{dy}{dt} = y', \ldots,
\]
then:
\hypertarget{lie-tg-III-en-Kap-12-Eq-5}{}
\begin{equation}\tag{5}
\alpha(x, y, z) x' + \beta(x, y, z) y' + \gamma(x, y, z) z' = 0
\end{equation}
is an ordinary differential equation of the first order which remains invariant under $G$. In addition, $G$ as a projective group still leaves invariant a system of two differential equations of the second order, namely:
\hypertarget{lie-tg-III-en-Kap-12-Eq-6}{}
\begin{equation}\tag{6}
x' : y' : z' = x'' : y'' : z'',
\end{equation}
for by this is evidently defined the family of $\infty^4$ straight lines of space.

If we differentiate (5) with respect to $t$, the equation obtained together with (5) must form a system invariant under $G$; also if we add equations (6) to this system, we must obtain an invariant system. Accordingly the four equations (5), (6) and:
\hypertarget{lie-tg-III-en-Kap-12-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
\alpha_x x'^2 + \beta_y y'^2 + \gamma_z z'^2 + (\alpha_y + \beta_x) x' y' + (\beta_z + \gamma_y) y' z' + {} \\
{} + (\gamma_x + \alpha_z) z' x' = 0
\end{gathered}\right.
\end{equation}
represent a system of equations invariant under $G$. Now it is clear that the first-order equations contained in this system, namely (5) and (7), must also by themselves form a system of equations invariant under $G$; but since $G$ is to be primitive, this system of equations (5) and (7) cannot consist of two independent equations, for otherwise it would determine a decomposition of the space $x, y, z$ into $\infty^2$ curves invariant under $G$. Accordingly equation (7) must be a consequence of (5), or, as we can also express it, by equation (5) in the six variables $x, y, z, x', y', z'$ the infinitesimal transformation:
\[
Wf = x' \frac{\partial f}{\partial x} + y' \frac{\partial f}{\partial y} + z' \frac{\partial f}{\partial z}
\]
must be admitted.

With consideration of Vol.~I, Theorem 15, p.~117, it now follows that equation (5) can be brought to the form of a relation among the solutions of the differential equation $Wf = 0$. If therefore, to attain as much symmetry as possible, we select the following six among the solutions of $Wf = 0$:
\Folio{229}{Chapter 12}{lie-III-contents}{\PrintNumber{229}{229}}
\hypertarget{lie-tg-III-en-Kap-12-Eq-8}{}
\begin{equation}\tag{8}
x',\; y',\; z', \quad yz' - zy' = u, \quad zx' - xz' = v, \quad xy' - yx' = w,
\end{equation}
between which the relation:
\hypertarget{lie-tg-III-en-Kap-12-Eq-9}{}
\begin{equation}\tag{9}
x' u + y' v + z' w = 0
\end{equation}
holds, then in place of equation (5) a system of two equations of the form:
\hypertarget{lie-tg-III-en-Kap-12-Eq-10}{}
\begin{equation}\tag{10}
\Omega(x', y', z', u, v, w) = 0, \quad x' u + y' v + z' w = 0
\end{equation}
can be substituted. Since furthermore equation (5) also admits the infinitesimal transformation:
\[
x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} + z' \frac{\partial f}{\partial z'}
\]
the system of equations (10) in its turn must admit the infinitesimal transformation:
\[
x' \frac{\partial f}{\partial x'} + y' \frac{\partial f}{\partial y'} + z' \frac{\partial f}{\partial z'} + u \frac{\partial f}{\partial u} + v \frac{\partial f}{\partial v} + w \frac{\partial f}{\partial w}
\]
we can therefore assume that $\Omega$ is a homogeneous function of its arguments.

Evidently the six variables $x', y', z', u, v, w$, between which relation (9) holds, are none other than the homogeneous coordinates of the straight lines of the space $x, y, z$; the system of equations (10) equivalent to equation (5) accordingly represents a family of $\infty^3$ straight lines, a so-called line complex. This complex of course remains invariant under our projective group $G$.

From equation (5) it follows that through each point $x, y, z$ in general position there pass $\infty^1$ lines of the complex and that these $\infty^1$ straight lines form a plane pencil. If now $P_1$ and $P_2$ are any two points in general position, the planes of the associated pencils of lines of the complex intersect in a straight line $\gamma$ which is certainly skew to the straight line $P_1 P_2$; evidently there belong to our complex all the $\infty^2$ straight lines which meet both straight lines $P_1 P_2$ and $\gamma$. If further $\mathfrak{g}$ is any one of the remaining lines of the complex, thus one which in any case does not meet both $P_1 P_2$ and $\gamma$, one can first find for every point of $\mathfrak{g}$, but then generally for every point of the space $x, y, z$, the associated plane pencil of lines of the complex; we presumably need not carry this out more closely. Thus by the selected lines of the complex our complex is completely determined, and indeed is a linear complex, as its construction shows; the system of equations (10) by which it is represented can therefore be brought to the form:
\Folio{230}{Chapter 12}{lie-III-contents}{\PrintNumber{230}{230}}
\hypertarget{lie-tg-III-en-Kap-12-Eq-11}{}
\begin{equation}\tag{11}
\left\{\begin{gathered}
a_1 x' + a_2 y' + a_3 z' + b_1 u + b_2 v + b_3 w = 0 \\
x' u + y' v + z' w = 0
\end{gathered}\right.
\end{equation}
where the $a$ and $b$ are constants.

Finally, it is still to be noted that our linear complex (11) must not be degenerate, thus it must not consist of all $\infty^3$ straight lines which intersect one fixed straight line. For if this case occurred, the $\infty^1$ planes through the fixed straight line would all be integral surfaces of Pfaffian equation (3); this equation would thus be integrable contrary to our assumption. Analytically, the fact that complex (11) must not be degenerate amounts to the expression $a_1 b_1 + a_2 b_2 + a_3 b_3$ having to be different from zero.

It is hereby proved that every primitive projective group of the space $x, y, z$ which leaves a non-integrable Pfaffian equation (3) invariant transfers a nondegenerate linear complex into itself. The Pfaffian equation in question, by which the linear complex is completely determined, has the form:
\hypertarget{lie-tg-III-en-Kap-12-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{gathered}
a_1 dx + a_2 dy + a_3 dz + {} \\
{} + b_1(y\,dz - z\,dy) + b_2(z\,dx - x\,dz) + b_3(x\,dy - y\,dx) = 0,
\end{gathered}\right.
\end{equation}
where the constants $a, b$ must satisfy the condition $a_1 b_1 + a_2 b_2 + a_3 b_3 \neq 0$.

According to a proposition of line geometry, every nondegenerate linear complex can be transferred by a projective transformation into any other one; we can therefore imagine Pfaffian equation (12) brought from the outset to the form already familiar to us:
\hypertarget{lie-tg-III-en-Kap-12-Eq-13}{}
\begin{equation}\tag{13}
dz + x\,dy - y\,dx = 0
\end{equation}
(cf. \mbox{\Go{lie-tg-III-en-S-125}{p.~125}}). It is now easy to see that there is only one primitive projective group under which Pfaffian equation (13) remains invariant, namely the ten-term projective group of the nondegenerate complex determined by (13). But we shall not dwell on proving this.

Let now secondly $G$ be a primitive projective group under which an equation of second degree:
\begin{equation}\tag{4}
\left\{\begin{gathered}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\,dy + 2\alpha_{23} dy\,dz + {} \\
{} + 2\alpha_{31} dz\,dx = 0
\end{gathered}\right.
\end{equation}
with nonvanishing determinant remains invariant.

We again regard $x, y, z$ as functions of an auxiliary variable $t$ and form the differential equation:
\hypertarget{lie-tg-III-en-Kap-12-Eq-14}{}
\begin{equation}\tag{14}
\alpha_{11} x'^2 + \alpha_{22} y'^2 + \alpha_{33} z'^2 + 2\alpha_{12} x' y' + 2\alpha_{23} y' z' + 2\alpha_{31} z' x' = 0,
\end{equation}
\Folio{231}{Chapter 12}{lie-III-contents}{\PrintNumber{231}{231}}which likewise remains invariant under $G$. In exactly the same way as above we now recognize that equation (14) in the six variables $x, y, z, x', y', z'$ admits the infinitesimal transformation:
\[
Wf = x'\frac{\partial f}{\partial x} + y'\frac{\partial f}{\partial y} + z'\frac{\partial f}{\partial z}
\]
so that it can be replaced by a system of two equations of the form:
\hypertarget{lie-tg-III-en-Kap-12-Eq-15}{}
\begin{equation}
\omega(x', y', z', u, v, w) = 0, \quad x'u + y'v + z'w = 0 \tag{15}
\end{equation}
where $\omega$ is a homogeneous function of its arguments.

The system of equations (15) evidently represents a line complex, whose $\infty^3$ straight lines are all integral curves of equation (4). Through every point $x, y, z$ in general position there pass $\infty^1$ lines of the complex which form a nondegenerate cone of second degree. From this it can be concluded that we are dealing with a complex of second degree, so that $\omega$ can be set equal to an entire homogeneous function of the second degree in $x', y', z', u, v, w$. We suppress the more detailed justification of this conclusion, as it is in any case a matter of line geometry.

Thus it is now established that every primitive projective group $G$ which leaves an equation of form (4) invariant transfers a line complex of second degree into itself. This complex has a singularity surface which naturally likewise remains invariant under $G$. Now however it follows from \mbox{\Go{lie-tg-III-en-S-196}{p.~196}}, Proposition 6, that among the projective groups which leave a curved surface invariant there is only one primitive group, namely the six-term projective group of a nondegenerate surface of second degree; on the other hand all projective groups which leave two or more distinct planes invariant are certainly imprimitive. Thus it follows that the singularity surface of our complex cannot be a general surface of the fourth order; rather it must split up, either into a genuine surface of second degree counted twice or into a plane counted four times. In the first case the complex consists of the $\infty^3$ tangents of the surface of second degree; in the second case there must evidently lie on the plane counted four times a conic section which remains invariant under $G$; the complex then consists of the $\infty^3$ straight lines which meet this conic section.

In this way we recognize that there are only three types of primitive projective groups under which an equation (4) with nonvanishing determinant remains invariant. The representatives of these three types are the six-term projective group
\Folio{232}{Chapter 13}{lie-III-contents}{\PrintNumber{232}{232}}of a nondegenerate surface of second degree, the seven-term group of Euclidean movements and similitudes, and finally the six-term group of Euclidean movements.

The aim of the present paragraph is thereby attained.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{13}{The Imprimitive Projective Groups of Ordinary Space.}{Chapter 13. The Imprimitive Projective Groups of Ordinary Space.}

We have seen that almost every primitive projective group of space leaves a surface or a curved line invariant, and thus in general a point figure; the only exceptions were the general projective group itself and the ten-term projective group of a linear complex. We shall now first show that the same holds of the imprimitive projective groups of space, only without exception: every imprimitive projective group leaves at least one point figure invariant, that is, either a surface or a curve or a point.

Furthermore, on the basis of the developments of \mbox{\Go{lie-tg-III-en-Kap-9}{Chapter~9}} we shall be able without any difficulty to give all imprimitive projective groups which leave no plane point figure invariant, thus no point, no straight line and no plane either. To find all remaining imprimitive groups there are then two different routes, both of which are to be discussed in detail. In doing so we shall go so far that to set up actually all types of imprimitive projective groups of space there will only be required certain calculations whose scope can be fully surveyed, which present no difficulty other than requiring some patience and persistence.

Finally, in the last paragraph of the chapter we also explain briefly how one can determine all types of subgroups of the ten-term projective group of the linear complex.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{56}

If an imprimitive projective group of space is intransitive, it leaves even infinitely many surfaces or curves invariant. But it can be shown that every imprimitive projective group which is transitive also leaves at least one point figure at rest.

Let us first assume that our imprimitive but transitive
\Folio{233}{Chapter 13}{lie-III-contents}{\PrintNumber{233}{233}}projective group $G$ is three-term, in other words simply transitive.

To prove that $G$ leaves at least one point figure invariant, we write the infinitesimal transformations $X_1f, X_2f, X_3f$ of $G$ in four homogeneous variables $x_1 \ldots x_4$ (see Vol.~I, pp.~578 f.) and add the infinitesimal transformation:
\[
X_4f = x_1p_1 + x_2p_2 + x_3p_3 + x_4p_4
\]
which together with $X_1f, X_2f, X_3f$ generates a four-term linear homogeneous group in $x_1 \ldots x_4$. The determinant $\Delta$ of the four infinitesimal transformations $X_1f \ldots X_4f$ cannot vanish identically, for otherwise the four equations:
\[
X_1f = 0, \ldots, X_4f = 0
\]
would have a solution $\omega\left(\frac{x_1}{x_4},\allowbreak{} \frac{x_2}{x_4},\allowbreak{} \frac{x_3}{x_4}\right)$ in common and the $\infty^1$ surfaces:
\[
\omega\left(\frac{x_1}{x_4},\; \frac{x_2}{x_4},\; \frac{x_3}{x_4}\right) = \mathrm{const.}
\]
would therefore remain invariant under our group $G$, which is excluded on account of the transitivity of $G$. Accordingly $\Delta = 0$ is an equation which remains invariant under the group $X_1f \ldots X_4f$ and thus also under $G$, that is to say, there is in any case a surface which retains its position under $G$.

We come to the imprimitive projective groups of space which are transitive but contain more than three, say $m$, parameters.

If $g$ is a group of this kind, we must distinguish whether a family of $\infty^1$ surfaces $\varphi(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ remains invariant under $g$, or whether there is no such family of surfaces but only an invariant family of $\infty^2$ curves $\alpha(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\beta(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$.

In the first case each of the $\infty^1$ surfaces admits $m - 1$, thus at least three, independent infinitesimal transformations of $g$; it is therefore (see \mbox{\Go{lie-tg-III-en-S-196}{p.~196}}, Proposition 6) either a plane or a surface of second degree or a cone or the developable of a twisted curve of the third order or finally \emphasis{Cayley}'s ruled surface of the third order. From this it follows that the invariant family of surfaces always possesses an enveloping figure\,---\,surface, curve or point\,---\,which naturally likewise remains invariant under $g$. If the family consists in particular of $\infty^1$ cones, then the $\infty^1$ cone vertices form an invariant curve which under certain circumstances can also shrink to an invariant point. The situation is similar with an invariant family of $\infty^1$ \emphasis{Cayley}'s ruled surfaces, for on every such surface
\Folio{234}{Chapter 13}{lie-III-contents}{\PrintNumber{234}{234}}there is a distinguished point which plays for it the same role as its vertex does for the cone (cf. \mbox{\Go{lie-tg-III-en-S-196}{p.~196}}).

There remains now to settle the second case, namely that our $m$-term group $g$ leaves indeed no family of $\infty^1$ surfaces invariant, but does leave invariant a family of $\infty^2$ curves $\alpha(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\beta(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$. It is then certain that these $\infty^2$ curves cannot be arranged into an invariant family of $\infty^1$ surfaces; in other words, there is no such function $\omega(\alpha,\allowbreak{} \beta)$ that the family of $\infty^1$ surfaces $\omega(\alpha,\allowbreak{} \beta) = \mathrm{const.}$ remains invariant under $g$.

We introduce $\alpha(x, y, z)$, $\beta(x, y, z)$ and a third suitable function $\gamma$ of $x, y, z$ as new independent variables; thereby the infinitesimal transformations of $g$ take the shape:
\[
X_kf = \varphi_k(\alpha, \beta)\frac{\partial f}{\partial \alpha} + \chi_k(\alpha, \beta)\frac{\partial f}{\partial \beta} + \psi_k(\alpha, \beta, \gamma)\frac{\partial f}{\partial \gamma} \range{k = 1 \ldots m}.
\]
According to Vol.~I, p.~307, Proposition 4, the $m$ reduced infinitesimal transformations:
\[
\overline{X}_kf = \varphi_k(\alpha, \beta)\frac{\partial f}{\partial \alpha} + \chi_k(\alpha, \beta)\frac{\partial f}{\partial \beta} \range{k = 1 \ldots m}
\]
in the two variables $\alpha, \beta$ themselves generate a group $\overline{g}$ which is isomorphic with $g$ and which indicates in what manner the $\infty^2$ curves $\alpha(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$, $\beta(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$ are permuted among themselves under $g$. This group $\overline{g}$ is evidently primitive in our case; hence it is at least five-term and in addition similar to a projective group of the plane. Now since every projective group of the plane leaves the family of $\infty^2$ straight lines invariant, it follows that under $\overline{g}$ a family of $\infty^2$ curves $\Pi(\alpha,\allowbreak{} \beta; a,\allowbreak{} b) = 0$ remains invariant; but from this it follows that under $g$ itself
a family of $\infty^2$ surfaces remains invariant, namely this one:
\[
\Pi(\alpha(x, y, z),\; \beta(x, y, z);\, a, b) = 0.
\]
Since $g$ like $\overline{g}$ is at least five-term, each surface of this invariant family admits at least three independent infinitesimal transformations of $g$ and belongs consequently to one of the five kinds of surfaces named in the first case. Finally we can conclude from this that the $\infty^2$ surfaces $\Pi = 0$ under all circumstances possess an enveloping figure\,---\,surface, curve or point\,---\,which naturally also remains invariant under $g$.

We have hereby obtained the proposition announced earlier:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{13}{1} \textit{Every imprimitive projective group of ordinary space leaves either a surface or a curve or a point invariant.}

\Folio{235}{Chapter 13}{lie-III-contents}{\PrintNumber{235}{235}}
If we wish to include the primitive groups as well, we can express ourselves as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{12} \emphasis{\textit{In ordinary space there are only two projective groups which leave invariant neither a surface nor a curve nor a point; these are, first, the fifteen-term general projective group and, secondly, the ten-term projective group of a nondegenerate linear complex}}\EDNote{fn25}{235}{*)}{\emphasis{Lie}, Archiv for Math. Vol.~10, 1884.}\emphasis{\textit{.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{57}

On the basis of Proposition 1 we can divide the imprimitive projective groups of space into two classes: to the first we assign all groups of this kind which leave a point, a straight line or a plane, thus in short a \textit{plane point figure}, invariant; to the second all groups which leave no plane point figure invariant but either a curved surface or a twisted curve. Since the groups belonging to the second class are presumably much less numerous than those belonging to the first, they shall be determined first.

One- and two-term projective groups cannot occur among them, for according to Vol.~I, pp.~585 and 589, these always leave invariant at least one point, a straight line passing through it and a plane passing through both. Thus only groups with at least three parameters can come into question.

If a curved surface remains invariant under such a group, this can only be a nondegenerate surface of second degree or the developable of a twisted curve of the third order; that cones and the \emphasis{Cayley}'s ruled surface must be excluded is clear, for in both cases a point would remain at rest at the same time. If on the other hand a twisted curve remains invariant under the group, this can only be one of the third order.

Now, however, the six-term projective group of a nondegenerate surface of second degree is primitive and thus does not belong here; furthermore every subgroup of this group leaves invariant either a generatrix of the surface or a plane together with its pole with respect to the surface (see \mbox{\Go{lie-tg-III-en-S-205}{p.~205}}). Accordingly there remains one and only one group, the three-term projective group of a twisted curve of the third order:

\par\Needspace{4\baselineskip}
\Folio{236}{Chapter 13}{lie-III-contents}{\PrintNumber{236}{236}}
\LieSatz{lie-tg-III-en}{13}{2} \textit{The three-term projective group of a twisted curve of the third order is the only imprimitive projective group of ordinary space which leaves invariant neither a point, nor a straight line, nor a plane}\EDNote{fn26}{236}{*)}{\emphasis{Lie}, Archiv for Math. Vol.~10, 1884.}\textit{.}

Now there still remain to be determined all imprimitive projective groups under which a point or a straight line or a plane remains invariant. If for the sake of simplicity we regard groups which are dualistic to one another as not different from one another, we can restrict ourselves to groups which leave either a plane or a straight line at rest.

The projective groups under which a straight line retains its position are all imprimitive; this is not so for those under which a plane remains at rest. For among the latter there are evidently four types of primitive groups, whose representatives are the following four groups: the general linear group, the special linear group, the group of Euclidean movements and similitudes, and finally the group of Euclidean movements itself. On the other hand, it should be noted that these four groups also yield imprimitive groups under dualistic transformation.

The number of imprimitive groups still missing is quite large; it therefore seems advisable to develop at once two different methods for determining them, for only by applying both and comparing their results does one obtain certainty that one has not forgotten any group. Two such methods now present themselves quite immediately here. For first one can begin by seeking all projective groups which leave a plane fixed; once one has found them, one obtains by dualistic transformation all those under which a point remains at rest, and then the only groups missing are the few which leave a straight line invariant but neither a point nor a plane. Secondly, however, one can proceed by first seeking all projective groups which keep a straight line fixed; these already arrange themselves in pairs as dualistic; to these one has still to add all groups which leave no straight line fixed but either a plane or a point. Both times one naturally has to omit the four primitive groups listed above.

In itself hardly one of these two methods deserves preference over the other, and it is, as already said, advisable to apply them both in order to have a touchstone for the correctness of the
\Folio{237}{Chapter 13}{lie-III-contents}{\PrintNumber{237}{237}}calculation. We shall therefore discuss both methods in detail and explain precisely what calculations are required for carrying them out. We shall, on the other hand, carry out these calculations themselves only as far as necessary for a complete understanding of the methods; we waive the actual setting up of all imprimitive projective groups of space.

We first show how one can find all projective groups of space which leave a plane or a point invariant, then how one determines all those which keep a straight line fixed\EDNote{fn27}{237}{*)}{In the work already cited, Archiv for Math. Vol.~X, 1884, \emphasis{Lie} has already set up all projective groups of space which leave the infinitely far plane invariant and transform its points by an eight-, six- or five-term group.}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{58}

\begin{center}\emphasis{The Projective Groups of Space Which Leave a Plane or a Point Invariant.}\end{center}

For the present we ask only about all groups which leave a plane invariant. We transfer the invariant plane to infinity by a projective transformation; then the question concerns the subgroups of the $G_{12}$:
\hypertarget{lie-tg-III-en-Kap-13-Eq-1}{}
\begin{equation}\tag{1}
p,\; q,\; r,\; xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr,
\end{equation}
the so-called general linear group.

It is now very useful to us that in \mbox{\Go{lie-tg-III-en-Kap-6}{Chapter~6}}, all subgroups of the $G_9$:
\hypertarget{lie-tg-III-en-Kap-13-Eq-2}{}
\begin{equation}\tag{2}
xp,\; yp,\; zp,\; xq,\; yq,\; zq,\; xr,\; yr,\; zr
\end{equation}
have been determined.

For according to Vol.~I, pp.~570 f., the determination of all subgroups of our $G_{12}$ can be reduced to the determination of all subgroups of the general linear homogeneous group (2). Now since in \mbox{\Go{lie-tg-III-en-Kap-6}{Chapter~6}} we have already set up all subgroups of the $G_9$, we need only explain how from the subgroups of the $G_9$ one can find those of the $G_{12}$. This shall now be done.

Every subgroup $g$ of the $G_{12}$ contains a certain number, say $m$, of independent infinitesimal transformations from which no infinitesimal translation $\lambda p + \mu q + \nu r$ can be linearly deduced; these infinitesimal transformations have the form:
\hypertarget{lie-tg-III-en-Kap-13-Eq-3}{}
\begin{equation}\tag{3}
X_k f + \alpha_k p + \beta_k q + \gamma_k r \range{k = 1 \ldots m},
\end{equation}
\Folio{238}{Chapter 13}{lie-III-contents}{\PrintNumber{238}{238}}where $X_1 f \ldots X_m f$ are independent infinitesimal transformations of the $G_9$, which themselves generate a subgroup of the $G_9$. Besides, $g$ still contains a certain number, say $l$, of independent infinitesimal translations:
\hypertarget{lie-tg-III-en-Kap-13-Eq-4}{}
\begin{equation}\tag{4}
\lambda_k p + \mu_k q + \nu_k r \range{k = 1 \ldots l},
\end{equation}
which we designate briefly as \textit{free} translations. Now the group of translations $p, q, r$ is invariant in group $G_{12}$, and thus also remains invariant under all transformations of the $G_9$. Accordingly we can imagine the group $X_1 f \ldots X_m f$, and with it the subgroup $g$ of the $G_{12}$ in question, brought from the outset to one of the normal forms collected on pp.~116 ff. Then in each individual case only the determination of the constants $\alpha_k,\allowbreak{} \beta_k,\allowbreak{} \gamma_k$ and of any free translations (4) present is necessary.

If $g$ contains free translations at all, but not all three $p, q, r$, the question is what translations can occur freely. This question can be answered in exactly the same way as on pp.~211 f. For the free translations (4) of $g$ generate a one- or two-term invariant subgroup $\mathfrak{g}$ of $g$, and this subgroup $\mathfrak{g}$ is represented on the infinitely far plane either by a point or by a straight line. The image of $\mathfrak{g}$ naturally remains invariant under $g$ and thus also under the group $X_1 f \ldots X_m f$. Accordingly, one must first determine all straight lines and all points of the infinitely far plane which remain invariant under $X_1 f \ldots X_m f$. If there is no invariant straight line and no invariant point either, $g$ either contains no free translations at all or contains all three $p, q, r$. Every invariant point, however, indicates that the translation whose image it is can occur freely, and a corresponding statement holds for every invariant straight line. Yet one need not always take into account all invariant points and all invariant straight lines. For if for example group $X_1 f \ldots X_m f$ leaves two different points invariant, these are to be regarded as conjugate if there exists in the $G_9$ a transformation which permutes them among themselves and at the same time transfers group $X_1 f \ldots X_m f$ into itself; this transformation of the $G_9$ then also permutes among themselves the two translations which are represented by the two invariant points.

Once one has determined the translations which can occur freely in $g$, one still has to ascertain the possible values of the constants $\alpha_k,\allowbreak{} \beta_k,\allowbreak{} \gamma_k$. In general, when applying the bracket operation one will find that some of these constants must be zero and that others are linked by relations. Of those then
\Folio{239}{Chapter 13}{lie-III-contents}{\PrintNumber{239}{239}}remaining, one can make some equal to zero or equal to 1 by suitable transformations of the $G_{12}$. In doing this one may first use all translations:
\[
x' = x + a, \quad y' = y + b, \quad z' = z + c
\]
and secondly all transformations of the $G_9$ under which both the group $X_1 f \ldots X_m f$ and the group of free translations remain invariant.

We now collect the translations which can occur freely in group $g$ when one substitutes in succession as group $X_1 f \ldots X_m f$ the individual groups of the table on pp.~116 ff.
\begin{longtable}{r@{\ }l@{\,}c@{\ }l}
I, & 1, 2 & : & free translations: none; all. \\*
II, & 1, 2 & : & free translations: none; $p, q$; all. \\*
II, & 3, 4 & : & none; $q$; all. \\*
III, & 1, 2 & : & none; $p, q$; all. \\*
III, & 3, 4 & : & none; $q$; all. \\*
III, & 5, 6 & : & none; $q$; $p, q$; all. \\
IV, & 1, 2 & : & none; $q$; $p, q$; all. \\*
IV, & 3, 4 & : & none; $q$; $p, q$; all. \\*
IV, & 5, 6, 7, 8 & : & none; $q$; $p, q$; all. \\*
IV, & 9, 10 & : & none; $r$; $p, q$; all. \\
V, & 1, 2 & : & none; all. \\*
V, & 3, 4 & : & none; $r$; $p, q$; all. \\*
V, & 5, 6, 7 & : & none; $p$; $q$; $p, q$; all. \\*
V, & 8, 9, 10 & : & none; $q$; $p, q$; $q, r$; all. \\*
V, & 11, 12 & : & none; $p$; $q$; $p, q$; $q, r$; all. \\*
V, & 13---17 & : & none; $q$; $p, q$; all. \\*
V, & 18, 19 & : & none; $q$; $p, q$; all. \\*
V, & 20, 21 & : & none; $q$; $p, q$; all. \\*
V, & 22, 23 & : & none; $q$; $p, q$; all. \\
VI, & 1, 2, 3 & : & none; $p$; $q$; $p, q$; $q, r$; all. \\*
VI, & 4, 5 & : & none; $p$; $q$; $p, q$; all. \\*
VI, & 6, 7 & : & none; $q$; $p, q$; $q, r$; all. \\*
VI, & 8, 9 & : & none; $q$; $p, q$; all. \\*
VI, & 10, 11, 12 & : & none; $q$; $p, q$; all, with VI, 11 also: $p$. \\*
VI, & 13, 14, 15 & : & none; $q$; $p, q$; all, with VI, 14 also: $q, r$. \\*
VI, & 16---19 & : & none; $q$; $p, q$; all. \\*
VI, & 20---22 & : & none; $q$; $p$; $p, q$; $q, r$; all. \\*
VI, & 23, 24 & : & none; $q$; $p, q$; all. \\*
VII, & 1, 2 & : & none; $q$; $p, q$; all. \\*
VII, & 3, 4 & : & none; $p$; $q$; $p, q$; $p, r$; all.
\end{longtable}

\Folio{240}{Chapter 13}{lie-III-contents}{\PrintNumber{240}{240}}
\begin{center}
\begin{tabular}{r@{\ }l@{\,}c@{\ }l}
VII, & 5, 6, 7 & : & none; $q$; $p, q$; all. \\
VII, & 8, 9 & : & none; $p$; $q$; $p, q$; $p, r$; all. \\
VII, & 10, 11, 12 & : & none; $p$; $q$; $p, q$; $q, r$; all. \\
VIII, & 1 & : & none; $p$; $p, q$; all.
\end{tabular}
\end{center}

Finally, $g$ can also consist entirely of translations, when the group $X_1 f \ldots X_m f$ reduces to the identity transformation. In this case $g$ can take one of the three forms $p$; $p, q$; $p, q, r$.

Everything is thereby prepared so far that by simple calculations one can find all projective groups which leave a plane invariant. But here we shall content ourselves with setting up among the groups in question first those under which no straight line remains invariant and secondly those under which no point retains its position.

If a projective group of space leaves a plane invariant but no straight line, then it either transforms the points of the invariant plane in the most general manner, or leaves at rest on the plane one point and no other point figure, or transfers a conic section of the plane into itself; it thus transforms the points of the invariant plane by an eight-, six-, five- or three-term group. For naturally on the possible invariant conic section no point may remain at rest, since otherwise the associated tangent would also retain its position.

From Vol.~I, Theorem 102, p.~574, we can infer that there are only four types of projective groups which leave a plane invariant and transform the points of this plane in the most general manner, i.e. by an eight-term group. If we transfer the invariant plane to infinity, we obtain as representatives of these four types the four groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-5}{}
\begin{align}
&\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp - zr,\; xr,\; yr \\
&zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; xr,\; yr,\; zr
\end{aligned}\right. \tag{5} \\
&\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xp - yq,\; yp,\; xp - zr,\; xr,\; yr,\; p,\; q,\; r \\
&zp,\; zq,\; xp,\; yp,\; xq,\; yq,\; xr,\; yr,\; zr,\; p,\; q,\; r.
\end{aligned}\right. \tag{6}
\end{align}

Similarly there are only four types of projective groups which leave a conic section in the infinitely far plane invariant and transform its points by a three-term group. From the table on \mbox{\Go{lie-tg-III-en-S-214}{p.~214}} we take the following representatives of these four types:
\Folio{241}{Chapter 13}{lie-III-contents}{\PrintNumber{241}{241}}
\hypertarget{lie-tg-III-en-Kap-13-Eq-7}{}
\begin{align}
&\left\{\begin{aligned}
&2zp + yr,\; xp - yq,\; 2zq + xr \\
&2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr
\end{aligned}\right. \tag{7} \\
&\left\{\begin{aligned}
&2zp + yr,\; xp - yq,\; 2zq + xr,\; p,\; q,\; r \\
&2zp + yr,\; xp - yq,\; 2zq + xr,\; xp + yq + zr,\; p,\; q,\; r.
\end{aligned}\right. \tag{8}
\end{align}

There still remain to be determined the groups which leave only one point of the infinitely far plane at rest.

Let us assume that $g$ is such a group and that $g$ transforms the points of the infinitely far plane by a six-term group; then the group $X_1 f \ldots X_m f$ belonging to $g$ has one of the two forms:
\begin{align*}
&zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr \\
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr)
\end{align*}
(see \mbox{\Go{lie-tg-III-en-S-116}{p.~116}}, II, 4 and 3); accordingly $g$ itself, if free translations are disregarded, has one of the two forms:
\hypertarget{lie-tg-III-en-Kap-13-Eq-A}{}
\begin{align}
&\left\{\begin{array}{@{}c@{}c@{}c@{}c@{}c@{}c@{}c@{}}
zp &{}+{}& \alpha_1 p &{}+{}& \beta_1 q &{}+{}& \gamma_1 r \\
.  &     & .          &     & .         &     & . \\
zr &{}+{}& \alpha_7 p &{}+{}& \beta_7 q &{}+{}& \gamma_7 r
\end{array}\right. \tag{A} \\
&\left\{\begin{array}{@{}c@{}c@{}c@{}c@{}c@{}c@{}c@{}l@{}}
zp &{}+{}& \alpha_1 p &{}+{}& \beta_1 q &{}+{}& \gamma_1 r & \\
.  &     & .          &     & .         &     & .          & \\
\multicolumn{8}{@{}l@{}}{yq + c(xp + yq + zr) + \alpha_6 p + \beta_6 q + \gamma_6 r.}
\end{array}\right. \tag{B}
\end{align}
Free translations either do not occur at all in $g$, or only $q$ occurs, or all three $p, q, r$ are present.

In case (A) one brings the transformation certainly present in $g$:
\hypertarget{lie-tg-III-en-Kap-13-Eq-9}{}
\begin{equation}\tag{9}
xp + yq + zr + \alpha p + \beta q + \gamma r
\end{equation}
to the form $xp + yq + zr$ by introducing $x + \alpha,\allowbreak{} y + \beta,\allowbreak{} z + \gamma$ as new $x, y, z$. By combination one then recognizes that all $\alpha_k,\allowbreak{} \beta_k,\allowbreak{} \gamma_k$ vanish. Incidentally the calculation is always so simple when a transformation (9) occurs, whether or not free translations are present. In case (A) we accordingly obtain the three groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-10}{}
\begin{gather}
\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr \\
&zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr,\; q
\end{aligned}\right. \tag{10} \\
zp,\; zq,\; xq,\; xr,\; xp,\; yq,\; zr,\; p,\; q,\; r, \tag{11}
\end{gather}
of these, however, the first two do not come into consideration here, since they leave the straight line $x = z = 0$ invariant.

If no translations at all occur freely in (B), one obtains
\Folio{242}{Chapter 13}{lie-III-contents}{\PrintNumber{242}{242}}first, by introducing $x + \alpha_5$ and $z - \gamma_5$ as the new $x$ and $z$, the transformation:
\[
xp - zr + \beta_5 q.
\]
If one combines this with the remaining ones, one recognizes that:
\[
\alpha_1,\; \beta_1,\; \gamma_1,\; \beta_2,\; \gamma_2,\; \alpha_3,\; \beta_3,\; \alpha_4,\; \beta_4,\; \gamma_4,\; \alpha_6,\; \gamma_6
\]
all vanish. By forming the expressions:
\[
(zp,\; xq + \gamma_3 r),\; (zp,\; xr),\; (xq + \gamma_3 r,\; zq + \alpha_2 p)
\]
it further follows that $\gamma_3 = 0$, $\beta_5 = 0$ and $\alpha_2 = \gamma_3 = 0$.
Finally, one can, if $c \neq -1$, also make $\beta_6$ equal to zero by introducing a new $y$; but if $c = -1$ and $\beta_6 \neq 0$, one can make $\beta_6$ equal to $-1$ by introducing a new $z$.
One accordingly finds the two groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-12}{}
\begin{equation}\tag{12}
\left\{\begin{aligned}
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr) \\
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; xp + zr + q,
\end{aligned}\right.
\end{equation}
which indeed both leave the straight line $x = z = 0$ invariant.

If in case (B) only translation $q$ occurs freely, one introduces new $x$ and $z$ in such a way that $\alpha_5$ and $\gamma_5$ vanish; then it is immediately apparent by combination that $\alpha_1,\allowbreak{} \gamma_1,\allowbreak{} \gamma_2,\allowbreak{} \alpha_3,\allowbreak{} \alpha_4,\allowbreak{} \gamma_4,\allowbreak{} \alpha_6,\allowbreak{} \gamma_6$ all become zero and that $\gamma_3 = -\alpha_2$. If $c$ has a value different from 1, then also $\alpha_2 = 0$, but if $c = 1$, $\alpha_2 = -\gamma_3$ can take the value 1 by the introduction of a new $z$. Thus there result the two groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-13}{}
\begin{gather}
zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr),\; q \tag{13} \\
zp,\; zq + p,\; xq - r,\; xr,\; xp - zr,\; xp + 2yq + zr,\; q, \tag{14}
\end{gather}
the first of which again leaves the straight line $x = z = 0$ invariant; the second leaves invariant the linear complex which is represented by the equation $dy - x\,dz + z\,dx = 0$.

Finally, if in case (B) all translations $p, q, r$ occur, we have the group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-15}{}
\begin{equation}\tag{15}
zp,\; zq,\; xq,\; xr,\; xp - zr,\; yq + c(xp + yq + zr),\; p,\; q,\; r.
\end{equation}

Now all the groups still to be determined are those under which the infinitely far plane and a point on it remain invariant while the points of the infinitely far plane are transformed by a five-term group. The group $X_1 f \ldots X_m f$ which belongs to such a group $g$ can have one of the two forms:
\begin{align*}
&zp,\; zq,\; xq,\; xr,\; xp - zr \\
&zp,\; zq,\; xq,\; xr,\; xp - zr,\; xp + yq + zr
\end{align*}
(see \mbox{\Go{lie-tg-III-en-S-117}{p.~117}}, III, 3 and 4); free translations either do not occur, or $q$ is present, or all three $p, q, r$.

\Folio{243}{Chapter 13}{lie-III-contents}{\PrintNumber{243}{243}}
Since the calculation which leads to the determination of these groups amounts almost to a repetition of the calculations made before, we shall content ourselves with collecting the groups which result.
They are the following:
\hypertarget{lie-tg-III-en-Kap-13-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; xp + yq + zr \\
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; xp + yq + zr, \; q \\
& zp, \; zq, \; xq, \; xr, \; xp - zr \\
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; q.
\end{aligned}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; xp + yq + zr, \; p, \; q, \; r \\
& zp, \; zq + p, \; xq - r, \; xr, \; xp - zr, \; q \\
& zp, \; zq, \; xq, \; xr, \; xp - zr, \; p, \; q, \; r.
\end{aligned}
\right.
\end{equation}
Groups (16) again leave the straight line $x = z = 0$ invariant.

All projective groups of space which leave a plane but no straight line at rest have thereby been found; altogether there are only fourteen types, whose representatives are groups (5), (6), (7), (8), (11), (14), (15) and (17). It is to be noted that two of these groups contain one essential parameter each; strictly speaking therefore we are dealing here in each case with $\infty^1$ different types or with two kinds of types (cf. Vol.~I, pp.~447 f.). Finally, we mention that among the fourteen groups named there are four primitive groups, namely groups (6) and (8); all the rest are imprimitive, and indeed each of them leaves at least one family of $\infty^2$ straight lines invariant, while in general there is no invariant family of $\infty^1$ planes.

If a projective group $G$ leaves the infinitely far plane fixed, but no point of space, then it transforms the points of the infinitely far plane by an eight-, six-, five- or three-term group. In the first case $G$ evidently has one of the two forms (6) on \mbox{\Go{lie-tg-III-en-S-240}{p.~240}}, for groups (5) both leave the point $x = y = z = 0$ at rest. In the fourth case $G$ leaves a conic section on the infinitely far plane fixed and can therefore be brought to one of the two forms (8), for groups (7) keep the point $x = y = z = 0$ fixed. There remain therefore only the second and third cases, in both of which a straight line of the infinitely far plane retains its position.

If $G$ leaves a straight line of the infinitely far plane fixed and transforms the points of the plane by a six-term group, the group $X_1 f \ldots X_m f$ belonging to $G$ can be brought to one of the two forms:
\Folio{244}{Chapter 13}{lie-III-contents}{\PrintNumber{244}{244}}
\begin{align*}
& zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr)
\end{align*}
(see under II on \mbox{\Go{lie-tg-III-en-S-116}{p.~116}}). From this it follows that $G$, apart from the free translations, has one of the two forms:
\hypertarget{lie-tg-III-en-Kap-13-Eq-C}{}
\begin{equation}\tag{C}
\left\{
\begin{array}{@{}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{\;}c@{}}
zp & + & \alpha_1 p & + & \beta_1 q & + & \gamma_1 r \\
\cdot & & \cdot & & \cdot & & \cdot \\
zr & + & \alpha_7 p & + & \beta_7 q & + & \gamma_7 r
\end{array}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-D}{}
\begin{equation}\tag{D}
\left\{
\begin{array}{@{}l@{}}
zp + \alpha_1 p + \beta_1 q + \gamma_1 r \\
\phantom{z}\cdot \qquad\;\; \cdot \qquad\;\; \cdot \qquad\;\; \cdot \\
xp + yq + c(xp + yq + zr) + \alpha_6 p + \beta_6 q + \gamma_6 r.
\end{array}
\right.
\end{equation}
Free translations either do not occur at all or only $p$ and $q$ occur, or finally all three $p, q, r$.

In case (C) we obtain without further ado the groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-18}{}
\begin{equation}\tag{18}
zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-19}{}
\begin{equation}\tag{19}
\left\{
\begin{aligned}
& zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr, \; p, \; q \\
& zp, \; zq, \; xp, \; yp, \; xq, \; yq, \; zr, \; p, \; q, \; r,
\end{aligned}
\right.
\end{equation}
the first of which indeed leaves the point $x = y = z = 0$ fixed.

If in case (D) no translations occur at all, then we introduce $x + \alpha_4$, $y - \beta_4$, $z + \alpha_1$ respectively as new $x$, $y$, $z$; then $\alpha_4$, $\beta_4$, $\alpha_1$ become zero, and by combination one recognizes that all $\alpha$, $\beta$, $\gamma$ vanish. We thus find the group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-20}{}
\begin{equation}\tag{20}
zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr),
\end{equation}
which indeed leaves the point $x = y = z = 0$ fixed.

If $p$ and $q$ occur, one recognizes by combination that $\gamma_1 \allowbreak{}\ldots \gamma_5$ are zero; if $c \neq 0$, then by introducing a new $z$ one can also make $\gamma_6 = 0$; if $c = 0$, $\gamma_6$ can take one of the two values $0$ or $1$. Accordingly we have the two groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-21}{}
\begin{equation}\tag{21}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr), \; p, \; q \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + r, \; p, \; q.
\end{aligned}
\right.
\end{equation}
Finally, to these is still added, when $p$, $q$ and $r$ all occur, the group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-22}{}
\begin{equation}\tag{22}
zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + c(xp + yq + zr), \; p, \; q, \; r.
\end{equation}

If $G$ transforms the points of the infinitely far plane by only a five-term group, then the associated group $X_1 f \ldots X_m f$ can take one of the two forms:
\begin{align*}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr \\
& zp, \; zq, \; xq, \; xp - yq, \; yp
\end{align*}
\Folio{245}{Chapter 13}{lie-III-contents}{\PrintNumber{245}{245}}(see under III on \mbox{\Go{lie-tg-III-en-S-117}{p.~117}}). From this one easily obtains for $G$ itself the forms:
\hypertarget{lie-tg-III-en-Kap-13-Eq-23}{}
\begin{equation}\tag{23}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr \\
& zp, \; zq, \; xq, \; xp - yq, \; yp
\end{aligned}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{aligned}
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr, \; p, \; q \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; xp + yq + zr, \; p, \; q, \; r \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; p, \; q \\
& zp, \; zq, \; xq, \; xp - yq, \; yp, \; p, \; q, \; r.
\end{aligned}
\right.
\end{equation}

Thereby all projective groups of the space $x, y, z$ which leave a plane but no point invariant have been found; there are thirteen types of them, represented by groups (6), (8), (19), (21), (22), (24). Two of these types contain one essential parameter each.

Let us assume that we had completed for all cases the calculation carried out in the foregoing in some examples. Then indeed we would have all projective groups which leave a plane invariant, but our problem would thereby not yet have been brought to a conclusion. For although the groups set up by us would represent exclusively different types of subgroups within the general linear group (1) on \mbox{\Go{lie-tg-III-en-S-237}{p.~237}}, it would still have to be established whether among them there are not such as are conjugate to each other within the general projective group; such groups would then naturally represent one and the same type within the general projective group, so in each instance we would have only one of them to consider and would omit the others as superfluous.

If two subgroups of group (1) which are not conjugate within this group are nevertheless to be conjugate within the general projective group, they must evidently leave another plane at rest besides the infinitely far plane. Thus in order to eliminate the superfluous ones among the subgroups found of group (1), we must still go through these groups individually and investigate with each one whether it perhaps leaves a plane lying at a finite distance fixed; we must then transfer the plane in question to infinity by a projective transformation and see whether we thereby obtain a subgroup of (1) which within this group is conjugate with one of the other subgroups of (1) found by us. Once we have in this way removed all superfluous
\Folio{246}{Chapter 13}{lie-III-contents}{\PrintNumber{246}{246}}subgroups of (1), we can say that we possess one and only one representative for each type of such projective groups as leave a plane invariant.

All that now remains to be determined are the projective groups which leave a point invariant; but these we find immediately from those which leave a plane invariant by dualistic transformation. Evidently in doing so we obtain new types of projective groups only from those subgroups of (1) which leave no point fixed. Thus once we have determined all subgroups of (1), we know at the same time all projective groups which leave a point invariant, if to groups (6), (8), (19), (21), (22), (24) we only add their dualistic groups.

A dualistic transformation suitable for this purpose is that given on \mbox{\Go{lie-tg-III-en-S-205}{p.~205}} under (13), which is determined by the polar system of the surface of second degree $z - xy = 0$; for this transformation transfers the infinitely far plane into the infinitely far point of the straight line $x = \mathrm{const.}$, $y = \mathrm{const.}$. If we apply it to the groups named, we obtain the groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-6p}{}
\begin{equation}\tag{6'}
\left\{
\begin{gathered}
p, \; q, \; r, \; xp + 2yq + zr, \; yp, \; xq, \; xp - yq, \; xr, \; yr, \\
x(xp + yq + zr), \; y(xp + yq + zr) \\
p, \; q, \; r, \; xp, \; yp, \; xq, \; yq, \; xr, \; yr, \; zr, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-8p}{}
\begin{equation}\tag{8'}
\left\{
\begin{gathered}
r, \; xr, \; yr, \; p - 2y(xp + yq + zr), \; xp - yq, \\
q - 2x(xp + yq + zr) \\
r, \; xr, \; yr, \; zr, \; p - 2y(xp + yq + zr), \; xp - yq, \\
q - 2x(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-19p}{}
\begin{equation}\tag{19'}
\left\{
\begin{gathered}
xr, \; yr, \; xp, \; yp, \; xq, \; yq, \; zr, \; x(xp + yq + zr), \\
y(xp + yq + zr) \\
r, \; xr, \; yr, \; xp, \; yp, \; xq, \; yq, \; zr, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-21p}{}
\begin{equation}\tag{21'}
\left\{
\begin{gathered}
xr, \; yr, \; xq, \; xp - yq, \; yp, \; xp + yq - czr, \; x(xp + yq + zr), \\
y(xp + yq + zr) \\
xr, \; yr, \; xq, \; xp - yq, \; yp, \; xp + yq + r, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-13-Eq-22p}{}
\begin{equation}\tag{22'}
\left\{
\begin{gathered}
r, \; xr, \; yr, \; xq, \; xp - yq, \; yp, \; xp + yq - czr, \; x(xp + yq + zr), \\
y(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
\Folio{247}{Chapter 13}{lie-III-contents}{\PrintNumber{247}{247}}
\hypertarget{lie-tg-III-en-Kap-13-Eq-24p}{}
\begin{equation}\tag{24'}
\left\{
\begin{aligned}
& xr, \; yr, \; xq, \; xp - yq, \; yp, \; zr, \; x(xp + yq + zr), \; y(xp + yq + zr) \\
& r, \; xr, \; yr, \; xq, \; xp - yq, \; yp, \; zr, \; x(xp + yq + zr), \; y(xp + yq + zr) \\
& xr, \; yr, \; xq, \; xp - yq, \; yp, \; x(xp + yq + zr), \; y(xp + yq + zr) \\
& r, \; xr, \; yr, \; xq, \; xp - yq, \; yp, \; x(xp + yq + zr), \; y(xp + yq + zr).
\end{aligned}
\right.
\end{equation}
These are the representatives of all types of projective groups under which a point but no plane remains invariant.

Groups $(8')$ leave the cylinder $4xy - 1 = 0$ invariant; they take a somewhat simpler form if one chooses $y - \frac{1}{2}x^2 = 0$ as the invariant cylinder (cf. \mbox{\Go{lie-tg-III-en-S-192}{p.~192}}).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{59}
\begin{center}\emphasis{The Projective Groups of Space Which Leave a Straight Line Invariant.}\end{center}

Each of the $\infty^4$ straight lines of space admits an eleven-term projective group; if we transfer the straight line by a projective transformation in such a manner that it passes into the axis of the pencil of planes $z = \mathrm{const.}$, the corresponding eleven-term projective group takes the shape:
\hypertarget{lie-tg-III-en-Kap-13-Eq-25}{}
\begin{equation}\tag{25}
p, \; q, \; r, \; xp, \; yp, \; zp, \; xq, \; yq, \; zq, \; zr, \; z(xp + yq + zr).
\end{equation}
The question now is therefore to determine the subgroups of group (25).

Instead of determining the subgroups of group (25) itself, we first seek the subgroups of a certain equally composed group of four-times extended space $R_4$. We arrive at this group of the $R_4$ as follows:

The straight line of the space $x, y, z$ can also be regarded as a degenerate linear complex of this space, for the $\infty^3$ straight lines which intersect a fixed straight line form a degenerate linear complex.
For example, the equation:
\hypertarget{lie-tg-III-en-Kap-13-Eq-26}{}
\begin{equation}\tag{26}
dz + \lambda(x\,dy - y\,dx) = 0
\end{equation}
represents a nondegenerate complex so long as $\lambda \neq 0$; if, however, $\lambda = 0$, it represents the degenerate complex of all straight lines which meet the axis of the pencil of planes $z = \mathrm{const.}$. Correspondingly, the ten-term projective group of the linear complex (26) (cf. \mbox{\Go{lie-tg-III-en-S-125}{p.~125}}) passes for $\lambda = 0$ into a ten-term group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-27}{}
\begin{equation}\tag{27}
\left\{
\begin{gathered}
p, \; q, \; r, \; xq, \; xp - yq, \; yp, \; xp + yq + 2zr, \; zp, \; zq, \\
z(xp + yq + zr)
\end{gathered}
\right.
\end{equation}
which is contained in group (25) as an invariant subgroup.

\Folio{248}{Chapter 13}{lie-III-contents}{\PrintNumber{248}{248}}
Now the ten-term group of a nondegenerate linear complex is according to \mbox{\Go{lie-tg-III-en-S-140}{p.~140}} equally composed with the group of all conformal transformations of the space $x, y, z$; this latter group in turn is equally composed with the projective group of a nondegenerate surface of second degree in the $R_4$, or, what amounts to the same thing, with the group of non-Euclidean movements of the $R_4$; we shall later return to this connection (in \mbox{\Go{lie-tg-III-en-Kap-18}{Chap.~18}}). Accordingly the group of a nondegenerate complex in the $R_3$ is also equally composed with the group of non-Euclidean movements in the $R_4$. It is therefore quite natural to conjecture that group (27), as a degeneration of the group of the linear complex, is equally composed with the group of Euclidean movements in the $R_4$, for this latter group is indeed a degeneration of the group of non-Euclidean movements. Group (25) itself will then be equally composed with the group of Euclidean movements and similitudes in the $R_4$.

Indeed, this is the case. The group of Euclidean movements and similitudes in the $R_4$ consists of all projective transformations of the $R_4$ under which the infinitely far plane triply extended manifold $M_3$ of the $R_4$ and in this $M_3$ a nondegenerate surface of second degree remain at rest. If $x_1, x_2, x_3, x_4$ are rectangular coordinates of the $R_4$, if further $t = 0$ is the equation of the infinitely far plane $M_3$, and if finally:
\hypertarget{lie-tg-III-en-Kap-13-Eq-28}{}
\begin{equation}\tag{28}
t = 0, \quad x_1 x_2 - x_3 x_4 = 0
\end{equation}
are the equations of the invariant surface of second degree in this $M_3$, then the named group of the $R_4$ has the following shape\EDNote{fn28}{248}{*)}{In Vol.~5 of Math. Annalen \emphasis{Lie} showed that the general projective group of triply extended space is isomorphic with the group of all contact transformations which transfer lines of curvature into lines of curvature; at the same time he remarked that the first-named group is equally composed with the group of all conformal transformations of four-times extended space. He further showed that the largest projective group of the $R_3$ which leaves a straight line invariant is equally composed with the group of all similitudes of the $R_4$. In Vol.~10 of the Norwegian Archive he then reduced the determination of all projective groups of the $R_3$ which leave a straight line invariant to the determination of all groups of similitudes of the $R_4$.}:
\hypertarget{lie-tg-III-en-Kap-13-Eq-29}{}
\begin{equation}\tag{29}
\left\{
\begin{gathered}
p_1, \; p_2, \; p_3, \; p_4, \quad x_1 p_1 + x_2 p_2 + x_3 p_3 + x_4 p_4 = U \\
x_4 p_1 + x_2 p_3 = S_1, \qquad x_3 p_1 + x_2 p_4 = T_1 \\
x_1 p_1 - x_2 p_2 + x_3 p_3 - x_4 p_4 = S_2, \quad x_1 p_1 - x_2 p_2 - x_3 p_3 + x_4 p_4 = T_2 \\
x_3 p_2 + x_1 p_4 = S_3, \qquad x_4 p_2 + x_1 p_3 = T_3.
\end{gathered}
\right.
\end{equation}
\Folio{249}{Chapter 13}{lie-III-contents}{\PrintNumber{249}{249}}This group really is equally composed with group (25). One recognizes this at once by associating the infinitesimal transformations of the two groups with one another in the manner indicated by the following table:
\hypertarget{lie-tg-III-en-Kap-13-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
\begin{alignedat}{3}
S_1 &\equiv xq, &\quad S_2 &\equiv yq - xp, &\quad S_3 &\equiv yp \\
T_1 &\equiv r, &\quad T_2 &\equiv xp + yq + 2zr, &\quad T_3 &\equiv -z(xp + yq + zr) \\
p_1 &\equiv q, &\quad p_2 &\equiv -zp,\quad p_3 \equiv -zq, &\quad p_4 &\equiv p
\end{alignedat} \\
U \equiv xp + yq.
\end{gathered}\right.
\end{equation}

The relation between the two groups becomes still clearer if one observes the following. The transformations $S_1, S_2, S_3$ leave the $\infty^1$ generatrices:
\hypertarget{lie-tg-III-en-Kap-13-Eq-31}{}
\begin{equation}\tag{31}
t = 0,\quad \lambda x_1 - \mu x_3 = 0,\quad \mu x_2 - \lambda x_4 = 0
\end{equation}
of surface (28) invariant\,---\,under their corresponding transformations of group (25), all planes of the pencil $z = \mathrm{const.}$ remain at rest. On the other hand, transformations $T_1, T_2, T_3$ leave all $\infty^1$ generatrices:
\hypertarget{lie-tg-III-en-Kap-13-Eq-32}{}
\begin{equation}\tag{32}
t = 0,\quad \lambda x_1 - \mu x_4 = 0,\quad \mu x_2 - \lambda x_3 = 0
\end{equation}
of surface (28) fixed\,---\,the corresponding transformations of (25) keep all points on the axis of the pencil of planes $z = \mathrm{const.}$ fixed. Finally under transformations $p_1,\allowbreak{} p_2,\allowbreak{} p_3,\allowbreak{} p_4,\allowbreak{} U$ all points of the infinitely far plane $M_3$, thus also all generatrices of surface (28), remain at rest\,---\,the corresponding transformations of (25) keep all planes $z = \mathrm{const.}$ and all points on the axis of this pencil of planes fixed.

We see from this that to the $\infty^1$ planes through the straight line which remains invariant under group (25) there correspond the $\infty^1$ generatrices (31) of surface (28), and to the $\infty^1$ points of the straight line named the $\infty^1$ generatrices (32) of surface (28).

We wish first to make use of the connection between the two groups (25) and (29) to set up a dualistic transformation of the space $x, y, z$ under which group (25) remains invariant.

For under the transformation:
\hypertarget{lie-tg-III-en-Kap-13-Eq-33}{}
\begin{equation}\tag{33}
x_1' = x_1,\quad x_2' = x_2,\quad x_3' = x_4,\quad x_4' = x_3
\end{equation}
surface (28) remains invariant, but its two families of generatrices are interchanged; at the same time group (29) remains invariant, but its infinitesimal transformations are permuted among themselves. Now in space $x, y, z$ there corresponds to transformation (33) a certain transformation under which the planes $z = \mathrm{const.}$ with the points of their axis
\Folio{250}{Chapter 13}{lie-III-contents}{\PrintNumber{250}{250}}are interchanged. We obtain this transformation if we associate the infinitesimal transformations of group (25) with each other in the way the corresponding infinitesimal transformations (29) are associated with each other by transformation (33). In this manner we obtain for the desired transformation of the space $x, y, z$ the equations:
\begin{alignat*}{2}
x'q' &= r, &\quad &y'q' - x'p' = xp + yq + 2zr \\
r' &= xq, &\quad &x'p' + y'q' + 2z'r' = yq - xp
\end{alignat*}
and the transformation itself becomes:
\hypertarget{lie-tg-III-en-Kap-13-Eq-34}{}
\begin{equation}\tag{34}
\left\{\begin{aligned}
x' &= \frac{r}{q}, & y' &= \frac{xp + yq + zr}{q}, & z' &= -\frac{p}{q} \\
p' &= -zq, & q' &= q, & r' &= xq.
\end{aligned}\right.
\end{equation}
It is a homogeneous contact transformation which is deduced from the equation:
\hypertarget{lie-tg-III-en-Kap-13-Eq-35}{}
\begin{equation}\tag{35}
y' - y + xz' - x'z = 0
\end{equation}
(cf. Vol.~II, Theorem 15, p.~150). Since now equation (35) visibly determines a linear complex, transformation (34) is evidently nothing other than the dualistic transformation which belongs to this linear complex.

Thereby a dualistic transformation of the space $x, y, z$ under which group (25) remains invariant has actually been found.

We now pass to determining the subgroups of the $G_{11}$ (29); once we have found these, by means of table (30) we can immediately write down all subgroups of (25).

The investigation of the $G_{11}$ (29) is substantially facilitated for us by the fact that the infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-13-Eq-36}{}
\begin{equation}\tag{36}
S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; T_3,\; U
\end{equation}
generate a seven-term subgroup $G_7$ of (29) which is equally composed with the group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-37}{}
\begin{equation}\tag{37}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q,\; r
\end{equation}
for we have determined all subgroups of this latter group on pp.~207 ff. It is true that at that time we considered $x$ and $y$ in group (37) as conjugate, but that does no harm, for it amounts to the same thing as considering the two families of generatrices of surface (28) as conjugate, and that in turn is equivalent to executing the dualistic transformation (34).

Similar considerations to those on \mbox{\Go{lie-tg-III-en-S-211}{p.~211}} and on pp.~237 f. now lead us to determine all subgroups of the $G_{11}$ (29). We can therefore be brief.

\Folio{251}{Chapter 13}{lie-III-contents}{\PrintNumber{251}{251}}
Every subgroup $g$ of the $G_{11}$ contains, first, certain, say $m$, independent infinitesimal transformations:
\[
X_k f + \alpha_{k1} p_1 + \alpha_{k2} p_2 + \alpha_{k3} p_3 + \alpha_{k4} p_4 \range{k = 1 \ldots m},
\]
where $X_1 f \ldots X_m f$ generate an $m$-term subgroup of the $G_7$ (36), and secondly certain free translations:
\[
\beta_{j1} p_1 + \beta_{j2} p_2 + \beta_{j3} p_3 + \beta_{j4} p_4 \range{j = 1 \ldots l},
\]
which by themselves generate an invariant subgroup of $g$. Here we can assume that group $X_1 f \ldots X_m f$ possesses one of the normal forms listed in the table on pp.~209 f.

To decide what free translations can occur in $g$, one must investigate what plane manifolds group $X_1 f \ldots X_m f$ leaves invariant on the infinitely far plane $M_3$ of the $R_4$. To every such manifold there corresponds a certain group of translations which can be generated by the free translations of group $g$. But in many cases one need not take account of all the manifolds in question, for there can be transformations in group (36) under which group $X_1 f \ldots X_m f$ remains invariant while the manifolds in question are permuted among themselves; moreover, it is not to be forgotten that the two families of generatrices of the $F_2$ (28) are regarded as conjugate.

If among the different groups of free translations which can occur in $g$ one has chosen one, say group $\gamma$, one must still determine all groups $g$ which freely contain precisely the translations of $\gamma$. By combination one finds first that certain of the constants $\alpha_{k1},\allowbreak{} \alpha_{k2},\allowbreak{} \alpha_{k3},\allowbreak{} \alpha_{k4}$ vanish; those still remaining one can at least partly eliminate by suitable transformations of the $G_{11}$ (29), but one may in doing so use only those transformations of the $G_{11}$ under which both group $\gamma$ and the $(m + 4)$-term group:
\[
X_1 f \ldots X_m f,\quad p_1 \ldots p_4
\]
remain invariant.

Now we wish still to give in a table for each of the different normal forms of group $X_1 f \ldots X_m f$ which free translations can occur. We specify in each case how group $X_1 f \ldots X_m f$ transforms the $F_2$ (28).

I. \textit{The $F_2$ is transformed by a six-term group:}
\[
S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; T_3;\quad S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; T_3,\; U;
\]
free translations: none; all.

\Folio{252}{Chapter 13}{lie-III-contents}{\PrintNumber{252}{252}}
II. \textit{The $F_2$ by a five-term group}, one generatrix of one family remains fixed:
\[
S_1,\; S_2,\; S_3,\; T_1,\; T_2 + aU;\quad S_1,\; S_2,\; S_3,\; T_1,\; T_2,\; U;
\]
free translations: none; $p_1, p_4$; all.

III. \textit{The $F_2$ by a four-term group:}

A) One generatrix of one family counted twice remains fixed:
\[
S_1,\; S_2,\; S_3,\; T_1;\quad S_1,\; S_2,\; S_3,\; T_1 + U;\quad S_1,\; S_2,\; S_3,\; T_1,\; U;
\]
free translations: none; $p_1, p_4$; all.

B) Two generatrices of one family fixed:
\[
S_1,\; S_2,\; S_3,\; T_2 + aU;\quad S_1,\; S_2,\; S_3,\; T_2,\; U;
\]
translations: none; $p_1, p_4$; all.

C) One generatrix of each family:
\[
S_1,\; S_2 + aU,\; T_1,\; T_2 + bU;\quad S_1,\; S_2,\; T_1,\; T_2,\; U;
\]
translations: none; $p_1$; $p_1, p_4$; $p_1, p_3, p_4$; all.

IV. \textit{The $F_2$ by a three-term group:}

A) All generatrices of one family:
\[
S_1,\; S_2,\; S_3;\quad S_1,\; S_2,\; S_3,\; U.
\]
translations: none; $p_1, p_4$; all.

B) One generatrix of one family, one counted twice of the other:
\[
S_1,\; S_2 + aU,\; T_1;\quad S_1,\; S_2 + aU,\; T_1 + U;\quad S_1,\; S_2,\; T_1,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; all.

C) One generatrix of one family, two of the other:
\[
S_1,\; S_2 + aU,\; T_2 + bU;\quad S_1,\; S_2,\; T_2,\; U;
\]
translations: none; $p_1$; $p_1, p_4$; $p_1, p_{\unclear{3}}$; $p_1, p_3, p_4$; all.

D) One generatrix of each family:
\[
S_1,\; S_2 + cT_2 + aU,\; T_1\;(c \neq 0);\quad S_1,\; S_2 + cT_2,\; T_1,\; U\;(c \neq 0);
\]
translations: none; $p_1$; $p_1, p_4$; $p_1, p_3, p_4$; all. If $c = 1$, $\infty^1$ tangents of the $F_2$ still remain at rest; hence the translations $p_1, p_3 + p_4$ can also occur freely.

E) A point outside the surface together with its polar plane:
\[
S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3;\quad S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U;
\]
translations: none; $p_3 - p_4$; $p_1, p_2, p_3 + p_4$; all.

V. \textit{The $F_2$ by a two-term group.}

A) One of the generatrices of one family, all of the other:
\[
S_1,\; S_2 + aU;\quad S_1,\; S_2,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1 p_4$; $p_1, p_3, p_4$; all.

\Folio{253}{Chapter 13}{lie-III-contents}{\PrintNumber{253}{253}}
B) One generatrix of one family, one counted twice of the other:
\[
S_1,\; S_2 + T_1 + aU;\quad S_1,\; S_2 + T_1,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; all.

C) One generatrix of one family, two of the other:
\[
S_1,\; S_2 + cT_2 + aU\;(c \neq 0);\quad S_1,\; S_2 + cT_2,\; U\;(c \neq 0);
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; all; if $c = 1$, the case $p_1, p_3 + p_4$ is also added.

D) One generatrix of each family, and in the tangent plane thereby determined also a point outside the $F_2$:
\[
S_1 + T_1,\; S_2 + T_2 + aU;\quad S_1 + T_1,\; S_2 + T_2,\; U;
\]
translations: none; $p_1$; $p_3 - p_4$; $p_1,\allowbreak{} p_3 + \lambda p_4$; $p_1, p_3, p_4$; $p_1, p_2, p_3 + p_4$; all.

E) One generatrix counted twice of each family:
\[
S_1,\; T_1;\quad S_1,\; T_1 + U;\quad S_1 + U,\; T_1 + U;\quad S_1,\; T_1,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_3 + p_4$; $p_1, p_3, p_4$; all.

F) One generatrix counted twice of one family, two of the other:
\[
S_1,\; T_2 + aU;\quad S_1 + U,\; T_2 + aU;\quad S_1,\; T_2,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; all.

G) Two of each family:
\[
S_2 + aU,\; T_2 + bU;\quad S_2,\; T_2,\; U;
\]
translations: none; $p_1$; $p_1, p_2$; $p_1, p_4$; $p_1, p_3, p_4$; all.

VI. \textit{The $F_2$ by a one-term group:}

A) One generatrix counted twice of one family, all of the other:
\[
S_1;\quad S_1 + U;\quad S_1,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3 + p_4$; $p_1, p_3, p_4$; all.

B) One counted twice of each family:
\[
S_1 + T_1;\quad S_1 + T_1 + U;\quad S_1 + T_1,\; U;
\]
translations: none; $p_1$; $p_3 - p_4$; $p_1,\allowbreak{} p_3 + \lambda p_4$; $p_1, p_3, p_4$; $p_1, p_2, p_3 + p_4$; all.

C) One counted twice of one family, two of the other:
\[
S_1 + T_2 + aU;\quad S_1 + T_2,\; U;
\]
translations: none; $p_1$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; all.

\Folio{254}{Chapter 13}{lie-III-contents}{\PrintNumber{254}{254}}
D) Two of one family, all of the other:
\[
S_2 + aU;\quad S_2,\; U;
\]
translations: none; $p_1$; $p_1, p_2$; $p_1, p_3$; $p_1, p_4$; $p_1, p_3, p_4$; all.

E) Two of each family:
\[
S_2 + cT_2 + aU\;(c \neq 0);\quad S_2 + cT_2,\; U\;(c \neq 0);
\]
translations: none; $p_1$; $p_1, p_2$; $p_1, p_4$; $p_1, p_3, p_4$; all. If $c = 1$, the case $p_1, p_3 + p_4$ is still added.

VII. \textit{The $F_2$ by a zero-term group:}

Group $X_1 f \ldots X_m f$ here either has the form $U$ or shrinks to the identity transformation.

Free translations: none; $p_1$; $p_3 - p_4$; $p_1, p_4$; $p_1, p_3 + p_4$; $p_1, p_2$; $p_1, p_3, p_4$; $p_1, p_2, p_3 + p_4$; all.

Everything has thereby been prepared so far that by fairly simple calculations one can bring all subgroups of the $G_{11}$ (29) to normal forms. When one has done this, one immediately finds by means of table (30) on \mbox{\Go{lie-tg-III-en-S-249}{p.~249}} normal forms for the subgroups of group (25). However, one must not forget that in determining all subgroups of (29) the two families of generatrices of the surface were regarded as conjugate; therefore to the subgroups of (25) that one obtains one must still add the dualistic ones, best by making use of the dualistic transformation (34). Incidentally, it is by no means necessary to add the dualistic ones to all subgroups of (25); in a number of cases dualistic transformation (34) yields no new groups.

In this way one finds normal forms for all subgroups of group (25) and thereby representatives for all types of those projective groups of the space $x, y, z$ which leave a straight line invariant. But in general one obtains several representatives for each such type. For although the groups that one finds are not conjugate to each other within group (25), among them there may be such as are conjugate to each other within the fifteen-term general projective group. One has therefore to investigate with each individual group found whether it leaves a straight line other than the axis of the pencil of planes $z = \mathrm{const.}$ invariant. If it does not, it is conjugate within the general projective group to none of the other groups found; if it does, one transfers
\Folio{255}{Chapter 13}{lie-III-contents}{\PrintNumber{255}{255}}the straight line in question by a projective transformation into the axis of the pencil of planes $z = \mathrm{const.}$ and then readily recognizes whether by a suitable choice of this transformation the subgroup can be transformed into another one of the subgroups found.

We have now shown how one can find all projective groups which leave a straight line invariant, and even given the means for obtaining one and only one representative for each type of such groups. We refrain from actually carrying out the calculations required and content ourselves with setting up all projective groups which leave a straight line, but neither a plane nor a point, at rest.

If a subgroup of (25) is not to leave any point or plane invariant, then the corresponding subgroup of (29) must in no case leave a generatrix of the $F_2$ (28) invariant; only the two cases I and IV, E therefore come into consideration.

In the first case the subgroup in question contains in any case six infinitesimal transformations of the form:
\begin{gather*}
S_i + \alpha_{i1} p_1 + \cdots + \alpha_{i4} p_4, \quad T_i + \beta_{i1} p_1 + \cdots + \beta_{i4} p_4 \\
\range{i = 1, 2, 3}
\end{gather*}
and in addition possibly still one of the form:
\[
U + \alpha_1 p_1 + \cdots + \alpha_4 p_4.
\]
Free translations either do not occur at all or all occur.

If all translations occur freely, we have the two groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-38}{}
\begin{equation}\tag{38}
\left\{\begin{aligned}
&S_1, S_2, S_3, T_1, T_2, T_3,\; p_1, p_2, p_3, p_4 \\
&S_1, S_2, S_3, T_1, T_2, T_3, U, p_1, p_2, p_3, p_4.
\end{aligned}\right.
\end{equation}
If no free translation occurs and $U + \cdots$ does not occur, one makes $\alpha_{21} \allowbreak{}\ldots \alpha_{24}$ equal to zero by introducing new $x_1 \ldots x_4$ and then recognizes by combination that all $\alpha$ and $\beta$ vanish; if transformation $U + \cdots$ occurs, one first brings it to the form $U$ by introducing new $x_1 \ldots x_4$ and afterwards finds by combination that all $\alpha$ and $\beta$ become zero. This gives the two groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-39}{}
\begin{equation}\tag{39}
\left\{\begin{aligned}
&S_1, S_2, S_3, T_1, T_2, T_3 \\
&S_1, S_2, S_3, T_1, T_2, T_3, U.
\end{aligned}\right.
\end{equation}

In the second case the subgroup of (29) in question contains in any case three transformations of the form:
\Folio{256}{Chapter 13}{lie-III-contents}{\PrintNumber{256}{256}}\[
S_l + T_i + \alpha_{i1} p_1 + \cdots + \alpha_{i4} p_4 \range{i = 1, 2, 3},
\]
to which also one of the form:
\[
U + \alpha_1 p_1 + \cdots + \alpha_4 p_4
\]
can be added. According to \mbox{\Go{lie-tg-III-en-S-252}{p.~252}}, free translations either do not occur or $p_3 - p_4$ occurs, or $p_1, p_2, p_3 + p_4$ or finally all $p_1, p_2, p_3, p_4$.

If $U + \cdots$ occurs, we obtain without further ado the groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{aligned}
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U,\; p_3 - p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U,\; p_1,\; p_2,\; p_3 + p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; U,\; p_1,\; p_2,\; p_3,\; p_4.
\end{aligned}\right.
\end{equation}
If $U + \cdots$ does not occur, a little calculation is required.

First let there be no free translations. By introducing new $x_1$ and $x_2$ one makes $\alpha_{21}$ and $\alpha_{22}$ equal to zero. If one then combines $S_1 + T_1 + \cdots$ and $S_3 + T_3 + \cdots$ with $S_2 + T_2 + \cdots$, one obtains:
\begin{align*}
&2(S_1 + T_1) + 2\alpha_{11} p_1 - 2\alpha_{12} p_2 - (\alpha_{23} + \alpha_{24}) p_1 \\
&2(S_3 + T_3) - 2\alpha_{31} p_1 + 2\alpha_{32} p_2 + (\alpha_{23} + \alpha_{24}) p_2,
\end{align*}
thus it follows that:
\[
\alpha_{12} = \alpha_{13} = \alpha_{14} = \alpha_{31} = \alpha_{33} = \alpha_{34} = 0, \quad \alpha_{23} + \alpha_{24} = 0.
\]
Furthermore:
\[
(S_1 + T_1 + \alpha_{11} p_1,\; S_3 + T_3 + \alpha_{32} p_2) = -(S_2 + T_2) + (\alpha_{11} - \alpha_{32})(p_3 + p_4),
\]
accordingly $\alpha_{23} = \alpha_{24} = 0$ must hold and $\alpha_{11} = \alpha_{32}$. By introducing a new $x_4$ there finally becomes $\alpha_{11}$ and thereby also $\alpha_{32} = 0$, and we find the group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-41}{}
\begin{equation}\tag{41}
S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3.
\end{equation}
In the remaining cases there result in exactly the same way the groups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-42}{}
\begin{equation}\tag{42}
\left\{\begin{aligned}
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; p_3 - p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; p_1,\; p_2,\; p_3 + p_4 \\
&S_1 + T_1,\; S_2 + T_2,\; S_3 + T_3,\; p_1,\; p_2,\; p_3,\; p_4.
\end{aligned}\right.
\end{equation}
Thereby all subgroups of the $G_{11}$ (29) which leave no generatrix of surface (28) at rest have been found.

The subgroups of (25) which correspond to groups (38) to (42) read as follows:
\Folio{257}{Chapter 13}{lie-III-contents}{\PrintNumber{257}{257}}
\hypertarget{lie-tg-III-en-Kap-13-Eq-43}{}
\begin{equation}\tag{43}
\left\{\begin{aligned}
&xq, xp - yq, yp, r, xp + yq + 2zr, z(xp + yq + zr) \\
&xq, xp - yq, yp, r, xp + yq + 2zr, z(xp + yq + zr), xp + yq \\
&xq, xp - yq, yp, r, xp + yq + 2zr, z(xp + yq + zr), p, q, zp, zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr) \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), p + zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq, p + zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), q, zp, p - zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq, q, zp, p - zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), p, q, zp, zq \\
&xq + r, yq + zr, yp - z(xp + yq + zr), xp + yq, p, q, zp, zq.
\end{aligned}\right.
\end{equation}
Together with group (25) itself these are the representatives of all types of projective groups under which a straight line, but neither a point nor a plane, remains invariant.

In conclusion we wish still to determine all invariant subgroups of group (29) in order to be able to specify the invariant subgroups of (25).

Group (29) leaves no plane manifold invariant on the infinitely far plane $M_3$; each of its invariant subgroups therefore contains either all translations $p_1 \;.\;.\; p_4$
or none at all. If it contained none, all its infinitesimal transformations would have the form:
\[
\alpha_1 S_1 + \alpha_2 S_2 + \alpha_3 S_3 + \beta_1 T_1 + \beta_2 T_2 + \beta_3 T_3 + \sum_{1}^{4}{}^{i} \gamma_i p_i,
\]
where the $\alpha, \beta$ must not all vanish, but by combination with $p_1 \ldots p_4$ one would immediately arrive at a contradiction; thus it must contain all translations.

The translations $p_1 \ldots p_4$ generate, taken by themselves, an invariant subgroup of (29). Now if an invariant subgroup of (29) embraces other infinitesimal transformations in addition to $p_1 \ldots p_4$, these can always be chosen so that they generate an invariant subgroup of the $G_7$ (36), but according to \mbox{\Go{lie-tg-III-en-S-210}{p.~210}}, we can immediately write down the invariant subgroups of this $G_7$. Accordingly it follows that our $G_{11}$ (29) contains the following invariant subgroups:
\hypertarget{lie-tg-III-en-Kap-13-Eq-44}{}
\begin{equation}\tag{44}
\left\{\begin{aligned}
&p_1, p_2, p_3, p_4;\ p_1, p_2, p_3, p_4, U \\
&p_1, p_2, p_3, p_4,\; S_1, S_2, S_3;\ p_1, p_2, p_3, p_4, S_1, S_2, S_3, U \\
&p_1, p_2, p_3, p_4,\; T_1, T_2, T_3;\ p_1, p_2, p_3, p_4, T_1, T_2, T_3, U \\
&p_1, p_2, p_3, p_4,\; S_1, S_2, S_3,\; T_1, T_2, T_3.
\end{aligned}\right.
\end{equation}
\Folio{258}{Chapter 13}{lie-III-contents}{\PrintNumber{258}{258}}The invariant subgroups of (25) have thereby been found also, but we need presumably not write them down specifically.

The methods for determining all projective groups of the space $x, y, z$ which leave either a point or a straight line or a plane invariant have hereby been discussed sufficiently. In conclusion we draw attention once again to the fact that the developments of the present and the preceding paragraph enable an effective check of the results of the calculations, but on the other hand also complement one another. For in \mbox{\Go{lie-tg-III-en-Par-58}{§~58}} we determined all projective groups which leave a point or a plane, but no straight line, invariant\,---\,these groups naturally had to escape us in the present paragraph. Conversely the groups under which a straight line, but no point and no plane either, remains invariant could not be taken into account in \mbox{\Go{lie-tg-III-en-Par-58}{§~58}}\,---\,they have instead been set up in the present one.

Once one has determined all projective groups of the space $x, y, z$, one can also find without difficulty all linear homogeneous groups in four variables; one need only apply for this purpose the methods developed in \mbox{\Go{lie-tg-III-en-Kap-6}{Chapter~6}}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{60}

The only primitive projective group of the space $x, y, z$ whose subgroups we have not yet investigated more closely is the ten-term projective group of a nondegenerate linear complex\EDNote{fn29}{258}{*)}{In his dissertation (Archiv for Math. og Naturv. Vol.~15, 1892), Mr. \emphasis{Knothe} has supplied a careful determination of all subgroups of the group named. The methods he uses there originate with \emphasis{Lie}, who had communicated to Mr. \emphasis{Knothe} the treatment of this problem explained below.}. We wish to indicate very briefly how its subgroups can be readily found.

If the linear complex is represented by the equation:
\hypertarget{lie-tg-III-en-Kap-13-Eq-45}{}
\begin{equation}\tag{45}
dz + x\,dy - y\,dx = 0
\end{equation}
then according to \mbox{\Go{lie-tg-III-en-S-125}{p.~125}} its ten-term projective group reads as follows:
\hypertarget{lie-tg-III-en-Kap-13-Eq-46}{}
\begin{equation}\tag{46}
\left\{\begin{gathered}
p - yr,\; q + xr,\; r \\
xq,\; xp - yq,\; yp,\; xp + yq + 2zr \\
zp - y(xp + yq + zr),\; zq + x(xp + yq + zr) \\
z(xp + yq + zr).
\end{gathered}\right.
\end{equation}

\Folio{259}{Chapter 13}{lie-III-contents}{\PrintNumber{259}{259}}
How does one now decide what types of subgroups this group (46) contains, and how does one find a representative for each type?

Among the primitive projective groups of the space $x, y, z$ (see pp.~226 f.) there is evidently none which can be contained in the group of a linear complex; accordingly every subgroup of (46) is imprimitive and therefore according to \mbox{\Go{lie-tg-III-en-S-236}{p.~236}} leaves invariant either a twisted curve of the third order or a straight line or a point together with the complex plane passing through it.

If neither a straight line nor a point remains invariant under a subgroup of (46), it is necessarily the three-term projective group of a twisted curve of the third order. This curve must belong to the complex. Now since, as is well known, each of the $\infty^7$ curves of the third order of the complex can be transferred into every other by a projective transformation which leaves the complex invariant, the three-term subgroups of (46) in question are all conjugate to each other within (46) and form only one type of subgroups. As a representative of this type we choose the group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-47}{}
\begin{equation}\tag{47}
\left\{\begin{gathered}
p + 2xq - yr,\; xp + 2yq + 3zr \\
zq + x(xp + yq + zr) - \frac{2}{3} yp
\end{gathered}\right.
\end{equation}
under which the curve of the third order belonging to complex (45):
\hypertarget{lie-tg-III-en-Kap-13-Eq-48}{}
\begin{equation}\tag{48}
y = x^2, \quad z = -\frac{x^3}{3}
\end{equation}
remains invariant (cf. \mbox{\Go{lie-tg-III-en-S-186}{p.~186}}).

If a subgroup of (46) leaves a straight line invariant, then it is either a line not in the complex or a line of the complex.

The largest subgroup of (46) under which a line not in the complex remains invariant is six-term and can take the form:
\hypertarget{lie-tg-III-en-Kap-13-Eq-49}{}
\begin{equation}\tag{49}
\left\{\begin{gathered}
xq,\; xp - yq,\; yp \\
r,\; xp + yq + 2zr,\; z(xp + yq + zr)
\end{gathered}\right.
\end{equation}
if we choose as invariant straight line the axis of the pencil of planes $z = \mathrm{const.}$. Group (49), however, is visibly equally composed with the six-term projective group of a nondegenerate surface of second degree; its subgroups can therefore be specified immediately according to pp.~203 f., and the only question still to be investigated is whether among the subgroups of (49) so obtained there are such as are conjugate to each other within (46).

The largest subgroup of (46) under which a line of the complex remains invariant is seven-term and has the form:
\Folio{260}{Chapter 13}{lie-III-contents}{\PrintNumber{260}{260}}
\hypertarget{lie-tg-III-en-Kap-13-Eq-50}{}
\begin{equation}\tag{50}
\left\{\begin{gathered}
p - yr,\; q + xr,\; xq,\; yq + zr \\
r,\; xp + zr,\; zq + x(xp + yq + zr),
\end{gathered}\right.
\end{equation}
if as the invariant line of the complex we choose the axis of the pencil of planes $x = \mathrm{const.}$. Now group (50) is equally composed with the seven-term group of Euclidean movements and similitudes (see \mbox{\Go{lie-tg-III-en-S-211}{p.~211}}). One recognizes this from the table:
\hypertarget{lie-tg-III-en-Kap-13-Eq-51}{}
\begin{equation}\tag{51}
\left\{\begin{gathered}
r \equiv p,\; q + xr \equiv -r,\; xq \equiv q \\
xp + zr \equiv xp - yq,\; yq + zr \equiv xp + yq + zr \\
p - yr \equiv 2zp + yr,\; zq + x(xp + yq + zr) \equiv -(2zq + xr)
\end{gathered}\right.
\end{equation}
in which both groups are related to one another holoedrically isomorphically. On the basis of the developments on pp.~211 ff., therefore, we can without further ado write down all subgroups of (50), and only the question remains again whether certain ones among the subgroups of (50) so obtained are conjugate to each other within group (46).

Now the only subgroups of (46) missing are those which leave a point together with its polar plane invariant, but no straight line.

If we choose as invariant point the pole of the infinitely far plane with respect to our complex, then the largest subgroup of (46) under which our point remains invariant has the form:
\hypertarget{lie-tg-III-en-Kap-13-Eq-52}{}
\begin{equation}\tag{52}
\left\{\begin{gathered}
p - yr,\; q + xr,\; r, \\
xq,\; xp - yq,\; yp,\; xp + yq + 2zr.
\end{gathered}\right.
\end{equation}
We therefore still have to determine all subgroups of (52) which leave no straight line invariant.

Group (52) contains a one-term invariant subgroup, namely $r$; the six-term group:
\hypertarget{lie-tg-III-en-Kap-13-Eq-53}{}
\begin{equation}\tag{53}
p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq
\end{equation}
is therefore visibly meroedrically isomorphic with it. Moreover, one recognizes readily that (53), regarded as a projective group of a plane $x, y$, transforms the infinitely far points of this plane exactly as (52) transforms the $\infty^1$ lines of the complex of the infinitely far plane of the space $x, y, z$. Furthermore from every subgroup $g$ of (52) by omitting all terms with $r$ one obtains a reduced group $\gamma$ which is holoedrically or meroedrically isomorphic with $g$ and is itself contained in group (53). If $g$ and $g'$ are two conjugate subgroups of (52), then evidently the corresponding groups $\gamma$ and $\gamma'$ are conjugate to each other within (53).

\Folio{261}{Chapter 13}{lie-III-contents}{\PrintNumber{261}{261}}
Now if a subgroup $g$ of (52) is to leave no straight line invariant, it must in any case not keep fixed any line of the complex of the infinitely far plane; the corresponding reduced group $\gamma$ must therefore, regarded as a group of the plane $x, y$, transform the infinitely far points of this plane by a three-term group. But from this it follows (cf. \mbox{\Go{lie-tg-III-en-S-95}{p.~95}}) that $\gamma$ can acquire by suitable transformations of group (53) one of the four forms:
\hypertarget{lie-tg-III-en-Kap-13-Eq-54}{}
\begin{equation}
\left\{\begin{aligned}
&xq,\; xp - yq,\; yp \\
&xq,\; xp - yq,\; yp,\; xp + yq \\
&xq,\; xp - yq,\; yp,\; p,\; q \\
&xq,\; xp - yq,\; yp,\; xp + yq,\; p,\; q
\end{aligned}\right. \tag{54}
\end{equation}
If therefore $g$ contains transformation $r$, it must be possible to bring it to one of the forms:
\hypertarget{lie-tg-III-en-Kap-13-Eq-55}{}
\begin{align}
&\left\{\begin{aligned}
&xq,\; xp - yq,\; yp,\; r \\
&xq,\; xp - yq,\; yp,\; xp + yq + 2zr,\; r
\end{aligned}\right. \tag{55} \\
&\left\{\begin{aligned}
&xq,\; xp - yq,\; yp,\; p - yr,\; q + xr,\; r \\
&xq,\; xp - yq,\; yp,\; xp + yq + 2zr,\; p - yr,\; q + xr,\; r
\end{aligned}\right. \tag{55'}
\end{align}
If on the other hand it does not contain $r$, the corresponding reduced group $\gamma$ can in any case not have the third or fourth among forms (54), for otherwise $g$ would contain two transformations of the form:
\[
p - yr + \alpha r,\; q + xr + \beta r
\]
and by combination transformation $r$ would result, contrary to the assumption made. But if $\gamma$ has one of the first two among forms (54), $g$ can, as one easily sees, be brought to one of the two forms:
\begin{align*}
&xq,\; xp - yq,\; yp \\
&xq,\; xp - yq,\; yp,\; xp + yq
\end{align*}
but these groups, just like groups (55), leave the straight line $x = y = 0$ invariant; they thus do not belong here.

We see from this that every subgroup of (46) which leaves no straight line invariant is conjugate within (46) either to one of the two groups (55') or to group (47) on \mbox{\Go{lie-tg-III-en-S-259}{p.~259}}.

Finally we wish still to show that every subgroup of the group of a linear complex is dualistic with itself.

If the equation of the linear complex (45) is written in the form:
\hypertarget{lie-tg-III-en-Kap-13-Eq-56}{}
\begin{equation}
z' - z + xy' - yx' = 0 \tag{56}
\end{equation}
\Folio{262}{Chapter 13}{lie-III-contents}{\PrintNumber{262}{262}}it determines a dualistic transformation which, represented as a homogeneous contact transformation, reads as follows:
\hypertarget{lie-tg-III-en-Kap-13-Eq-57}{}
\begin{equation}
\left\{\begin{gathered}
x' = \frac{q}{r},\quad y' = -\frac{p}{r},\quad z' = \frac{xp + yq + zr}{r} \\
p' = -yr,\quad q' = xr,\quad r' = r.
\end{gathered}\right. \tag{57}
\end{equation}
Since this dualistic transformation leaves every individual infinitesimal transformation of group (46) invariant, it evidently transfers each subgroup of (46) into itself as well.

\medskip
Here some further remarks may follow which relate to the determination of the projective groups of the $R_n$.

The largest projective group of the $R_n$ which leaves a plane $q$-times extended manifold $M_q$ invariant has the form:
\hypertarget{lie-tg-III-en-Kap-13-Eq-58}{}
\begin{equation}
\left\{\begin{gathered}
P_1 \ldots P_{(n-q)(q+1)},\; U \\
S_1 \ldots S_{q(q+2)},\; T_1 \ldots T_{(n-q-1)(n-q+1)}.
\end{gathered}\right. \tag{58}
\end{equation}
Here the $P$ are interchangeable in pairs and generate an invariant subgroup; the $S$ generate a group which is equally composed with the general projective group of the $R_q$, the $T$ one equally composed with the general projective group of the $R_{n-q-1}$; finally each $S$ is interchangeable with each $T$, and $U$ with all $S$ and $T$. If one now knows all projective groups of the $R_q$ and of the $R_{n-q-1}$, then similarly to \mbox{\Go{lie-tg-III-en-Kap-10}{Chapter~10}} one can find all subgroups of group $U,\allowbreak{} S_1 \ldots,\allowbreak{} T_1 \ldots$ and then by considerations such as those in \mbox{\Go{lie-tg-III-en-Par-59}{§~59}} all subgroups of (58), thus all projective groups of the $R_n$ which leave a plane $M_q$ invariant.

Particularly simple is the determination of all \textit{integrable}\deutsch{integrabel}\EDNote{fn30}{262}{*)}{For reasons to be given later we call every group of the composition defined in Vol.~I on p.~265 integrable.} projective groups of the $R_n$. For every such group according to Vol.~I, p.~589, leaves at least one plane $M_{n-1}$ invariant and transforms its points by an integrable projective group. If therefore one knows all integrable projective groups of the $R_{n-1}$, determining all such groups of the $R_n$ requires only the solution of \textit{linear} equations.

The considerations of \mbox{\Go{lie-tg-III-en-Par-55}{§~55}} can also be utilized for determining certain projective groups of the $R_n$.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{263}{Chapter 13}{lie-III-later}{\PrintNumber{263}{263}}
\LieAbtheilung{lie-tg-III-en}{IV}{Investigations on Various Kinds of Groups of $n$-Times Extended Space.}{Part IV. Investigations on Various Kinds of Groups of n-Times Extended Space.}

We set up all finite continuous groups of the plane in Part I. Of the finite continuous groups of ordinary space we determined a large number in Part II; the determination of all of them was omitted only because it would require too much space, and not because of particular difficulties.

The situation is different in the space of arbitrarily many, say $n$, dimensions. For the time being we have no prospect at all of being able to set up all groups of this space; indeed we are not even in a position to give all primitive groups of $n$-times extended space. We therefore content ourselves here with certain investigations concerning several particular groups of the $R_n$, and these are all groups which we have already encountered in the cases $n = 2$ and $n = 3$ and which are obtained from the groups discussed then by generalization to the space of $n$ dimensions.

One chapter\,---\,the last of the part\,---\,is devoted to the consideration of real groups. Hitherto we have always imagined the variables and the parameters of a group as complex quantities; in this chapter, on the other hand, we assume that the variables and parameters are restricted to the domain of real numbers. We devote a whole chapter to this, because the questions which present themselves on restriction to the real are in themselves extremely attractive, and also because in the next part, in the investigations on the foundations of geometry, we shall need certain propositions on real groups.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{264}{Chapter 14}{lie-III-later}{\PrintNumber{264}{264}}
\LieKapitel{lie-tg-III-en}{14}{Groups Equally Composed with Certain Projective Groups.}{Chapter 14. Groups Equally Composed with Certain Projective Groups.}

Here we seek all groups in as few variables as possible that are equally composed with certain projective groups of the $R_n$, namely either with the general projective group of the $R_n$, or with the general linear group, or, finally, with the special linear group of this space. In the case of the general projective group of the $R_n$ we go a step further by also setting up all groups equally composed with it in $n + 1$ variables.

It lies in the nature of the matter that many other problems of this kind can be solved in a similar manner.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{61}

The general projective group of the $R_n$ contains, as we know, exactly $n(n + 2) = N$ parameters. Let it therefore be called $G_N$ for short.

Now let $\mathfrak{G}_N$ be a group equally composed with $G_N$ in $m$ variables $x_1 \ldots x_m$, and let the number $m$ be as small as possible. Then $m$ is necessarily just equal to $n$, for if $m < n$, then $\mathfrak{G}_N$ would contain subgroups with at least $N - m > N - n$ parameters, whereas in $G_N$ there is no subgroup with more than $N - n$ parameters (see Vol.~I, p.~206, Proposition 3 and Theorem 101, p.~569). For the same reason it is clear that the group $\mathfrak{G}_N$ must be transitive in the $n$ variables $x_1 \ldots x_n$.

In order to determine the possible forms of $\mathfrak{G}_N$, we imagine its infinitesimal transformations expanded in the neighbourhood of a point $x_1^0 \ldots x_n^0$ in general position in powers of $x_1 - x_1^0,\allowbreak{} \ldots,\allowbreak{} x_n - x_n^0$.

Since $\mathfrak{G}_N$ is transitive, it contains exactly $N - n = n(n + 1)$ independent infinitesimal transformations of first or higher order in the $x_\nu - x_\nu^0$ (see Vol.~I, p.~217). These infinitesimal transformations generate an $n(n + 1)$-term subgroup $\mathfrak{g}'$ of $\mathfrak{G}_N$ that is equally composed with the general linear group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-1}{}
\begin{equation}
p_k,\; x_k p_\nu \range{k, \nu = 1 \ldots n} \tag{1}
\end{equation}
of the $R_n$ (loc. cit., p.~205, Proposition 2 and p.~569). Among the infinitesimal transformations of $\mathfrak{G}_N$ there may, furthermore, be certain ones of second and higher order in the $x_\nu - x_\nu^0$. These then generate a subgroup $\mathfrak{g}''$ of $\mathfrak{G}_N$ which is contained in $\mathfrak{g}'$
\Folio{265}{Chapter 14}{lie-III-later}{\PrintNumber{265}{265}}as an invariant subgroup. In the same way, the infinitesimal transformations of third and higher order, if any exist, determine a subgroup $\mathfrak{g}'''$ which is invariant both in $\mathfrak{g}''$ and in $\mathfrak{g}'$, and so on. Finally, if we understand by $s$ the highest order of an infinitesimal transformation occurring in $\mathfrak{G}_N$, then all infinitesimal transformations of $s^{\mathrm{th}}$ order of $\mathfrak{G}_N$ likewise generate a certain subgroup $\mathfrak{g}^{(s)}$ which is invariant in each of the groups $\mathfrak{g}',\allowbreak{} \mathfrak{g}'' \allowbreak{}\ldots \mathfrak{g}^{(s-1)}$.

Now, in the neighbourhood of the point $x_1^0 \ldots x_n^0$, there are altogether no more than $nn$ such independent infinitesimal transformations of first order in the $x_\nu - x_\nu^0$ from which no infinitesimal transformation of second or higher order can be linearly deduced. Our group $\mathfrak{G}_N$ must therefore in any case contain certain infinitesimal transformations of second order in the $x_\nu - x_\nu^0$. From this it follows that the number defined above satisfies $s > 1$. At the same time it follows that the infinitesimal transformations of $\mathfrak{g}^{(s)}$ are interchangeable by pairs (loc. cit., p.~264, Proposition 9).

On the other hand, the group $\mathfrak{g}^{(s)}$ is an invariant subgroup of $\mathfrak{g}'$ and $\mathfrak{g}'$ is equally composed with the general linear group (1) of the $R_n$. But of this group (1) we know (loc. cit., Theorem 99, p.~562) that it contains only three invariant subgroups, namely these:
\hypertarget{lie-tg-III-en-Kap-14-Eq-2}{}
\begin{equation}
\left\{\begin{gathered}
p_1 \ldots p_n;\quad p_1 \ldots p_n,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
p_k,\; x_k p_\nu,\; x_k p_k - x_\nu p_\nu \range{k, \nu = 1 \ldots n;\; k \neq \nu}.
\end{gathered}\right. \tag{2}
\end{equation}
Since of the groups (2) only one consists entirely of interchangeable transformations, namely the $n$-term group $p_1 \ldots p_n$, we can conclude that $\mathfrak{g}^{(s)}$ is $n$-term.

If $s > 2$, the infinitesimal transformations of $\mathfrak{g}^{(s)}$ would still be interchangeable with those of $\mathfrak{g}^{(s-1)}$, for by combining an infinitesimal transformation of $\mathfrak{g}^{(s)}$ with one of $\mathfrak{g}^{(s-1)}$ we should obtain a transformation of at least $(2s - 2)^{\mathrm{th}}$ order, and because of $2s - 2 > s$ it would have to vanish identically. Moreover, $\mathfrak{g}^{(s-1)}$, as an invariant subgroup of $\mathfrak{g}'$, would have to be equally composed with one of the two remaining groups among (2). Now, since the group $p_1 \ldots p_n$ stands to neither of the other two groups (2) in the relationship in which $\mathfrak{g}^{(s)}$ would have to stand to $\mathfrak{g}^{(s-1)}$, we should encounter a contradiction. That is, $s$ cannot be greater than $2$ but must in fact be exactly $= 2$.

Consequently our group $\mathfrak{G}_N$ contains, in the neighbourhood of the point
\Folio{266}{Chapter 14}{lie-III-later}{\PrintNumber{266}{266}}$x_1^0 \ldots x_n^0$ in general position, only infinitesimal transformations of order zero, of first order and of second order, namely $n$ independent ones of second order and furthermore $nn$ independent ones of first order from which none of second or higher order can be deduced. We can thus apply to $\mathfrak{G}_N$ directly the developments of Chap.~29 of Vol.~I (pp.~625 and 627---629) and so obtain

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{13} \gesperrt{\textit{In fewer than $n$ variables there are no groups equally composed with the general projective group of the $R_n$. In $n$ variables all groups of this composition are similar to the general projective group of the $R_n$.}}

One arrives at the determination of $\mathfrak{G}_N$ considerably more quickly if one relies on Theorem 81, p.~446 of Vol.~I.

It is indeed known that the general projective group of the $R_n$ contains only two types of subgroups with exactly $N - n$ parameters and that the two groups:
\begin{gather*}
p_k,\; x_k p_\nu \range{k, \nu = 1 \ldots n} \\
x_k p_\nu,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \range{k, \nu = 1 \ldots n}
\end{gather*}
can be chosen as representatives of these two types (Vol.~I, Theorem 101, p.~569). Further, it is known that the general projective group of the $R_n$ can be related to itself in a holoedrically isomorphic manner in such a way that the two groups mentioned correspond to one another (loc. cit., Proposition 4). Theorem 81 cited above therefore shows that all transitive groups in $n$ variables having the same composition as the general projective group of the $R_n$ are similar to one another and thus also to the general projective group of the $R_n$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{62}

Now for the determination of all groups that are equally composed with the general linear group:
\begin{equation}
p_k,\; x_k p_\nu \range{k, \nu = 1 \ldots n} \tag{1}
\end{equation}
of the $R_n$ and at the same time contain as few variables as possible, hence certainly no more than $n$ variables.

It can be shown that the groups sought are all transitive.

Indeed, let $m$ be a number such that in $m$ variables there still exist groups equally composed with the group (1)
\Folio{267}{Chapter 14}{lie-III-later}{\PrintNumber{267}{267}}whereas in fewer than $m$ variables no groups of this kind are possible. Now, if:
\[
X_k f = \sum_{1}^{m}{}^{\mu} \xi_{k\mu}(x_1 \ldots x_m) \frac{\partial f}{\partial x_\mu} \range{k = 1 \ldots n(n + 1)}
\]
were an intransitive group equally composed with (1), then the space $x_1 \ldots x_m$ would be decomposed into $\infty^l$ manifolds $(m - l)$-times extended, each of which would remain invariant individually under the group $X_1 f \ldots$. Since the group (1) contains only three invariant subgroups, the group $X_1 f \ldots$ would have to transform the points of each such $(m - l)$-times extended manifold by a holoedrically isomorphic group (see Vol.~I, p.~310, Proposition 8). Thus in $m - l < m$ variables there would already be a group equally composed with (1). But that would contradict our assumption about the number $m$.

Since it has hereby been proved that all the groups sought are transitive, we can rely on Chap.~22 of Vol.~I to set them up. We need only first determine the largest subgroups of (1) that are neither invariant in (1) itself nor contain an invariant subgroup of (1).

If $g$ is one of the subgroups of (1) just defined, the number of parameters of $g$ has the value $n(n + 1) - m$, where $m$ is certainly no greater than $n$. Moreover, it is evident that $g$ cannot contain all $n$ translations $p_1 \ldots p_n$, for these generate an invariant subgroup of (1). We may therefore assume that $g$ contains exactly $q < n$ independent infinitesimal translations and no more. Since all $q$-term groups of translations are conjugate to one another within the general linear group (1) (see Vol.~I, p.~558, Proposition 1), we can arrange in particular for $g$ to contain precisely the translations $p_1 \ldots p_q$.

Under the assumption made, in any event there occurs in $g$ none of the $(n - q)(q + 1)$ independent infinitesimal transformations:
\[
p_{q+\nu},\; x_1 p_{q+\nu}, \ldots, x_q p_{q+\nu} \range{\nu = 1 \ldots n - q}
\]
nor does any transformation linearly deduced from them, for otherwise combination with $p_1 \ldots p_q$ would yield one of the excluded translations. Consequently we can conclude that the number $m$ is at least as large as $(n - q)(q + 1)$. On the other hand, $m \leqq n$, so it follows that:
\[
(n - q)(q + 1) \leqq m \leqq n
\]
or:
\[
(n - q - 1)q \leqq 0.
\]
\Folio{268}{Chapter 14}{lie-III-later}{\PrintNumber{268}{268}}Because $q < n$, this condition is satisfied only for $q = 0$ and $q = n - 1$. Consequently $m = n$, that is, the subgroups of (1) in question have exactly $n(n + 1) - n = nn$ parameters. Moreover, it follows that they contain either no independent infinitesimal translations at all or exactly $n - 1$ of them. For $n = 1$ this distinction naturally disappears.

If an $nn$-term subgroup of (1) contains no translations at all, it is generated by $nn$ independent infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-14-Eq-3}{}
\begin{equation}\tag{3}
x_k p_\nu + \sum_{1}^{n}{}^{\tau} \alpha_{k\nu\tau} p_\tau \range{k, \nu = 1 \ldots n}
\end{equation}
thus it contains in any case an infinitesimal transformation of the form:
\[
\sum_{1}^{n}{}^{\tau} (x_\tau + \alpha_\tau) p_\tau.
\]
If we introduce each $x_\tau + \alpha_\tau$ as the new $x_\tau$, the transformation last mentioned takes the simple form:
\[
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau,
\]
and if we combine it with the transformations (3), we find that all the $\alpha_{k\nu\tau}$ vanish. Thus we obtain the group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-4}{}
\begin{equation}\tag{4}
x_k p_\nu \range{k, \nu = 1 \ldots n},
\end{equation}
that is the largest subgroup of (1) leaving the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ invariant.

If, on the other hand, an $nn$-term subgroup of (1) contains the $n - 1$ translations $p_1 \ldots p_{n-1}$ and no other translations, then in none of its infinitesimal transformations can an expression of the form:
\[
\lambda_1 x_1 p_n + \cdots + \lambda_{n-1} x_{n-1} p_n
\]
occur, for otherwise combination with one of the transformations $p_1 \ldots p_{n-1}$ would yield the excluded translation $p_n$. Consequently the subgroup in question is generated by $nn$ independent infinitesimal transformations of the form:
\begin{gather*}
p_\nu,\; x_\nu p_k + \alpha_{\nu k} p_n,\; x_n p_k + \alpha_k p_n,\; x_n p_n + \alpha p_n \\
{\scriptstyle (\nu, k = 1 \ldots n - 1)}
\end{gather*}
(cf. Vol.~I, p.~562). If here one introduces $x_n + \alpha$ as the new $x_n$ and then combines $x_n p_n$ with the remaining transformations, one recognizes that the subgroup has taken the simple form:
\Folio{269}{Chapter 14}{lie-III-later}{\PrintNumber{269}{269}}
\hypertarget{lie-tg-III-en-Kap-14-Eq-5}{}
\begin{equation}\tag{5}
p_\nu,\; x_\nu p_k,\; x_n p_k,\; x_n p_n \range{\nu, k = 1 \ldots n - 1}
\end{equation}
Evidently this is the largest subgroup of (1) under which the $(n - 1)$-times extended plane manifold $x_n = 0$ remains invariant.

Herewith the subgroups of (1) defined above have been found. To record the result obtained, we formulate it in a proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{14}{1} \textit{If a subgroup of the general linear group:}
\begin{equation}\tag{1}
p_\mu,\; x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
\textit{of the $R_n$ contains no group invariant in the general linear group, it has at most $nn$ parameters. If it has exactly $nn$ parameters, within the general linear group either the group:}
\begin{equation}\tag{4}
x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
\textit{or the group:}
\begin{equation}\tag{5}
p_k,\; x_k p_j,\; x_n p_j,\; x_n p_n \range{k, j = 1 \ldots n - 1}
\end{equation}
\textit{is conjugate to it.}

If $n = 1$, the two groups (4) and (5) evidently coincide. But if $n > 1$, they are essentially different from one another, for the group (4), as one easily convinces oneself, is contained in no larger subgroup of (1), whereas the $(nn + 1)$-term group:
\[
p_k,\; x_k p_j,\; x_n p_j,\; p_n,\; x_n p_n \range{k, j = 1 \ldots n - 1}
\]
contains (5).

We can now apply the developments of Chap.~22 of Vol.~I without further ado. In this way we find that in fewer than $n$ variables there is no transitive group equally composed with (1) and that in $n$ variables there are only two types of transitive groups of this composition. One type is determined by the subgroup (4), consists entirely of primitive groups and is represented by the group (1) itself. The second type, determined by the subgroup (5), consists of imprimitive groups (cf. Vol.~I, Theorem 91, p.~521). For it too we can easily give a representative, for we know that in the $R_n$ there is an imprimitive projective group equally composed with the general linear group (1) (loc. cit., p.~569).

Finally, we state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{14} \gesperrt{\textit{In fewer than $n$ variables there is no group which is equally composed with the general linear group:}}
\Folio{270}{Chapter 14}{lie-III-later}{\PrintNumber{270}{270}}
\begin{equation}\tag{1}
p_\mu,\; x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{of the $R_n$. In $n$ variables there are only two types of groups of this composition: the representative of one type is the general linear group (1) itself, while the imprimitive group:}}
\hypertarget{lie-tg-III-en-Kap-14-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_n p_n,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1)}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{can serve as a representative of the other type. It consists of all projective transformations of the $R_n$ under which a certain infinitely far point remains invariant. If $n = 1$, the two types coincide.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{63}

What we accomplished in the preceding paragraph for the general linear group of the $R_n$ is now also to be carried out for the special linear group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-7}{}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu)}
\end{gathered}\right.
\end{equation}

Since the group (7) contains no invariant subgroup besides the group $p_1 \ldots p_n$, it follows at first, exactly as on \mbox{\Go{lie-tg-III-en-S-266}{p.~266}} f., that every group equally composed with (7) in as few variables as possible is necessarily transitive. But in order to set up these transitive groups, we evidently first have to determine all subgroups of (7) that have as many parameters as possible without containing all $n$ translations $p_1 \ldots p_n$.

As in the preceding paragraph, one sees that each of the subgroups just defined has exactly $n^2 + n - 1 - n = n^2 - 1$ parameters and that it contains either no infinitesimal translations at all or exactly $n - 1$ independent ones. In the latter case we can assume it contains $p_1 \ldots p_{n-1}$.

If no translations occur, the subgroup in question is generated by $n^2 - 1$ independent infinitesimal transformations of the form:
\begin{gather*}
x_\mu p_\nu + \sum_{1}^{n}{}^{\tau} \alpha_{\mu\nu\tau} p_\tau,\; x_j p_j - x_n p_n + \sum_{1}^{n} \beta_{j\tau} p_\tau \\
{\scriptstyle (\mu, \nu = 1\,\ldotp\;\ldotp\, n;\; \mu \neq \nu;\; j = 1 \ldots n - 1)}
\end{gather*}
By combining the last $n - 1$ among these transformations by pairs, one recognizes that all the $\beta_{jn}$ are equal to one another and
\Folio{271}{Chapter 14}{lie-III-later}{\PrintNumber{271}{271}}that all the remaining $\beta_{j\tau}$ vanish with the exception of the $\beta_{jj}$. Hence if one introduces $x_j + \beta_{jj}$ as the new $x_j$ and $x_n - \beta_{1n}$ as the new $x_n$, our subgroup takes the form:
\begin{gather*}
x_\mu p_\nu + \sum_{1}^{n}{}^{\tau} \alpha'_{\mu\nu\tau} p_\tau,\; x_j p_j - x_n p_n \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu;\; j = 1 \ldots n - 1),}
\end{gather*}
by applying the bracket operation it finally follows that all the $\alpha'_{\mu\nu\tau}$ vanish.

If the $n - 1$ translations $p_1 \ldots p_{n-1}$ occur, the subgroup in question contains besides them $n^2 - 1 - (n - 1)$ independent infinitesimal transformations of the form:
\begin{gather*}
x_j p_j - x_n p_n + \alpha_j p_n,\; x_n p_j + \beta_j p_n \\
x_j p_k + \alpha_{jk} p_n \\
{\scriptstyle (j, k = 1 \ldots n - 1;\; j \neq k);}
\end{gather*}
But if one introduces here $x_n - \alpha_1$ as the new $x_n$ and then combines $x_1 p_1 - x_n p_n$ with the remaining infinitesimal transformations, one finds that the simple form:
\begin{gather*}
p_j,\; x_j p_j - x_n p_n,\; x_n p_j,\; x_j p_k \\
{\scriptstyle (j, k = 1 \ldots n - 1;\; j \neq k)}
\end{gather*}
is acquired by the subgroup.

We thus have the following

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{14}{2} \textit{If a subgroup of the special linear group:}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu)}
\end{gathered}\right.
\end{equation}
\textit{of the $R_n$ contains no group invariant in the special linear group, it has at most $nn - 1$ parameters. If it has exactly $nn - 1$ parameters, then within the special linear group either the group:}
\hypertarget{lie-tg-III-en-Kap-14-Eq-8}{}
\begin{equation}\tag{8}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
\textit{or the group:}
\hypertarget{lie-tg-III-en-Kap-14-Eq-9}{}
\begin{equation}\tag{9}
\left\{\begin{gathered}
p_j,\; x_j p_j - x_n p_n,\; x_n p_j,\; x_j p_k \\
{\scriptstyle (j, k = 1 \ldots n - 1;\; j \neq k)}
\end{gathered}\right.
\end{equation}
\textit{is conjugate to it.}

Similarly to the preceding paragraph, from this follows

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{15} \gesperrt{\textit{In fewer than $n$ variables there is no group which is equally composed with the special linear group}}
\begin{equation}\tag{7}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
\gesperrt{\textit{of the $R_n$. In $n$ variables there are only two types of groups of this composition:}}
\Folio{272}{Chapter 14}{lie-III-later}{\PrintNumber{272}{272}}\gesperrt{\textit{the representative of one type is the special linear group (7) itself, while the imprimitive group:}}
\hypertarget{lie-tg-III-en-Kap-14-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_k p_k + \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1;\; \nu \neq k)}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{can serve as a representative of the other type. It is the largest invariant subgroup of the most general projective group of the $R_n$ which leaves a certain infinitely far point invariant. If $n = 1$, the two types coincide.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{64}

Now we still have to determine all groups in $n + 1$ variables that are equally composed with the general projective group of the $R_n$.

It is very easy to give the intransitive groups of the required constitution. For if $\gamma$ is such an intransitive group, we imagine the variables $x_1 \ldots x_{n+1}$ chosen so that the most general invariant of $\gamma$ becomes an arbitrary function of $x_{m+1} \allowbreak{}\ldots x_{n+1}$. If now in $\gamma$ we consider the variables $x_{m+1} \allowbreak{}\ldots x_{n+1}$ as constant, we obtain a transitive group $\gamma'$ in the $m \leqq n$ variables $x_1 \ldots x_m$, and since $\gamma$ is simple, this group $\gamma'$ must be holoedrically isomorphic with $\gamma$ (see Vol.~I, p.~310, Proposition 8). From Theorem 13, \mbox{\Go{lie-tg-III-en-S-266}{p.~266}}, it thus follows that $m = n$ and that $\gamma'$ can be transferred by a point transformation in the $n$ variables $x_1 \ldots x_n$ into the general projective group of the $R_n$. But herewith it has at the same time been proved that $\gamma$ itself is similar by a point transformation of the space $x_1 \ldots x_{n+1}$ to the group:
\[
p_\mu,\; x_\mu p_\nu,\; x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \range{\mu, \nu = 1 \ldots n}
\]

Setting up all transitive groups of the $R_{n+1}$ equally composed with the general projective group of the $R_n$ requires somewhat more preparation. To be able to set them up, we must first determine all projective groups of the $R_n$ having exactly $N - (n + 1) = n^2 + n - 1$ parameters. This will now be done.

It is advisable, among the projective groups sought of the
\Folio{273}{Chapter 14}{lie-III-later}{\PrintNumber{273}{273}}$R_n$, first to set up all those contained in the general linear group:
\begin{equation}\tag{1}
p_\mu,\; x_\mu p_\nu \range{\mu, \nu = 1 \ldots n}
\end{equation}

If an $(n^2 + n - 1)$-term subgroup $g$ of (1) contains no infinitesimal transformation of the form:
\hypertarget{lie-tg-III-en-Kap-14-Eq-11}{}
\begin{equation}\tag{11}
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \sum_{1}^{n}{}^{\nu} \alpha_\nu p_\nu = U + \sum_{1}^{n}{}^{\nu} \alpha_\nu p_\nu,
\end{equation}
then it certainly contains $n^2 + n - 1$ independent infinitesimal transformations of the form:
\begin{gather*}
p_\mu,\; x_\mu p_\nu + \alpha_{\mu\nu} U,\; x_j p_j - x_n p_n + \beta_j U \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu;\; j = 1 \ldots n - 1),}
\end{gather*}
But by combination it follows at once that all the $\alpha_{\mu\nu}$ and $\beta_\nu$ vanish, so that $g$ coincides with the special linear group:
\begin{equation}\tag{7}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}

If, on the other hand, $g$ contains a transformation of the form (11), we introduce $x_\tau + \alpha_\tau$ as the new $x_\tau$ and obtain in place of $g$ a subgroup $g'$ of (1) that contains $U$. Now if $n = 1$, then $g'$ would consist only of the transformation:
\hypertarget{lie-tg-III-en-Kap-14-Eq-12}{}
\begin{equation}\tag{12}
x_1 p_1;
\end{equation}
we can therefore assume $n > 1$. For $n > 1$, we also have $n^2 + n - 1 > n^2$, so $g'$ certainly contains certain translations. If it contained fewer than $n$ independent infinitesimal translations, it would necessarily contain $n^2$ transformations of the form:
\[
x_\mu p_\nu + \sum_{1}^{n} \alpha_{\mu\nu\tau} p_\tau \range{\mu, \nu = 1 \ldots n},
\]
But combination with the existing translations would lead to a contradiction, so besides $U$ all $n$ translations $p_1 \ldots p_n$ also occur in $g'$. If we now recall that $g'$ is to be $(n^2 + n - 1)$-term, we recognize that $g'$ has in common with the special linear homogeneous group:
\begin{equation}\tag{8}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
exactly $n^2 - 2$ independent infinitesimal transformations which of course generate an $(n^2 - 2)$-term subgroup. But the group (8) just mentioned is equally composed with the general projective group of the $R_{n-1}$ and therefore contains no subgroups with more than $(n - 1)(n + 1) - (n - 1) = n^2 - n$ parameters (see Vol.~
\Folio{274}{Chapter 14}{lie-III-later}{\PrintNumber{274}{274}}I, pp.~558 and 569). Accordingly it contains an $(n^2 - 2)$-term subgroup only if $n = 2$. We see from this that a subgroup $g'$ containing $U$ and all the translations can occur only in the case $n = 2$. Since furthermore the special linear homogeneous group of the $R_2$ contains only one type of $(2^2 - 2)$-term subgroups, and since the group $x_1 p_2,\allowbreak{} x_1 p_1 - x_2 p_2$ can be taken as a representative of this type (see \mbox{\Go{lie-tg-III-en-S-19}{p.~19}} and \mbox{\Go{lie-tg-III-en-Thm-2}{Theorem~2}}, \mbox{\Go{lie-tg-III-en-S-17}{p.~17}}), the group $g'$ occurring in the case $n = 2$ can be brought to the form:
\hypertarget{lie-tg-III-en-Kap-14-Eq-13}{}
\begin{equation}\tag{13}
p_1,\; p_2,\; x_1 p_2,\; x_1 p_1 - x_2 p_2,\; x_1 p_1 + x_2 p_2
\end{equation}
This is the largest projective group of the $R_2$ under which the infinitely far straight line and the infinitely far point of the straight line $x_1 = 0$ remain at rest, hence the projective group of a certain line element of the plane $x_1, x_2$ (cf. \mbox{\Go{lie-tg-III-en-S-96}{p.~96}}).

With this we have found all $(n^2 + n - 1)$-term projective groups of the $R_n$ that belong to the general linear group (1).

We recall further that the general projective group $G_N$ of the $R_n$ can be related holoedrically isomorphically to itself in such a way that to the infinitesimal transformations:
\[
p_\mu,\; x_\mu p_\nu,\; U,\; x_\mu U
\]
there correspond in order the following ones:
\[
x_\mu U,\; - x_\nu p_\mu,\; - U,\; p_\mu
\]
(see Vol.~I, p.~555). If we imagine $G_N$ related holoedrically isomorphically to itself in this manner, then to the subgroups of the general linear group (1) just set up correspond certain $(n^2 + n - 1)$-term subgroups of the group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-14}{}
\begin{equation}\tag{14}
x_\mu p_\nu,\; x_\mu U \range{\mu, \nu = 1 \ldots n},
\end{equation}
we wish also to determine these subgroups.

To the group (7) corresponds the largest invariant subgroup of (14), namely:
\hypertarget{lie-tg-III-en-Kap-14-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{gathered}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu,\; x_\mu U \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu);}
\end{gathered}\right.
\end{equation}
Now, since (14) is the largest projective group of the $R_n$ leaving the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ invariant, it is clear that (15) can be transferred by a projective transformation of the $R_n$ into the group mentioned earlier:
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_k p_k + U,\; x_k U \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1;\; \nu \neq k)}
\end{gathered}\right.
\end{equation}

To the group (12) the group (12) again corresponds. Finally, to the group (13) corresponds the group:
\Folio{275}{Chapter 14}{lie-III-later}{\PrintNumber{275}{275}}
\hypertarget{lie-tg-III-en-Kap-14-Eq-16}{}
\begin{equation}\tag{16}
x_2 p_1,\; x_1 p_1,\; x_2 p_2,\; x_1 (x_1 p_1 + x_2 p_2),\; x_2 (x_1 p_1 + x_2 p_2),
\end{equation}
that is, the largest projective group of the plane $x_1, x_2$ that leaves the point $x_1 = x_2 = 0$ and the straight line $x_2 = 0$ invariant. It is clear that this group (16) is similar to the group (13) by a projective transformation of the plane $x_1, x_2$.

If we collect the results obtained, we can say: if an $(n^2 + n - 1)$-term projective group of the $R_n$ is contained in one of the two groups (1) or (14), then it is conjugate within the general projective group of the $R_n$ to one of the following groups. If $n > 2$, to either (7) or (10); if $n = 2$, to either (7), (10) or (13); if $n = 1$, to either (7) or (12). For $n = 1$, the two groups (7) and (10) coincide.

After these preparations, we take up in full generality the problem of determining all $(n^2 + n - 1)$-term projective groups of the $R_n$, and we divide these groups into two classes. To the first class we reckon all those containing a nondegenerate perspective transformation, hence a transformation which within the general projective group of the $R_n$ is conjugate to $x_1 p_1 + \cdots + x_n p_n$. To the second class we reckon all those that contain no such transformation.

We first seek all groups belonging to the first class. Their determination clearly comes down to determining all $(n^2 + n - 1)$-term projective groups containing $U$.

Let $G$ be such a group and let:
\[
S = \sum_{\mu}^{1 \ldots n} \alpha_\mu p_\mu + \sum_{\mu\nu}^{1 \ldots n} \beta_{\mu\nu} x_\mu p_\nu + \sum_{\mu}^{1 \ldots n} \gamma_\mu x_\mu U
\]
be any infinitesimal transformation of $G$. Then the transformations:
\begin{align*}
(S U) &= \sum_{1}^{n}{}^{\mu} \alpha_\mu p_\mu - \sum_{1}^{n}{}^{\mu} \gamma_\mu x_\mu U \\
\bigl((S U) U\bigr) &= \sum_{1}^{n}{}^{\mu} \alpha_\mu p_\mu + \sum_{1}^{n}{}^{\mu} \gamma_\mu x_\mu U
\end{align*}
also belong to the group $G$. Consequently $n^2 + n - 1$ independent infinitesimal transformations can be chosen in $G$ so that each of them has one of the three forms:
\Folio{276}{Chapter 14}{lie-III-later}{\PrintNumber{276}{276}}\[
\sum_{\mu}^{1 \ldots n} \alpha_\mu p_\mu,\; \sum_{\mu\nu}^{1 \ldots n} \beta_{\mu\nu} x_\mu p_\nu,\; \sum_{1}^{n}{}^{\mu} \gamma_\mu x_\mu U
\]

We may assume $n > 1$, for if $n = 1$, $G$ coincides with the group $x_1 p_1$ mentioned above. Now if $n > 1$, all the transformations of $G$ cannot possibly have the form $\Sigma \beta_{\mu\nu} x_\mu p_\nu$, but there must also occur transformations having one of the other two forms. Accordingly, a series of cases must be distinguished, according as $G$ contains none, some or all of the translations, and none, some or all of the transformations $\Sigma \gamma_\mu x_\mu U$. However, it should be observed at the outset that all the translations and all the transformations $\Sigma \gamma_\mu x_\mu U$ can never occur simultaneously, for otherwise it would follow by combination that $G$ coincides with the general projective group itself.

Two of the possible cases have already been settled, namely the one where $G$ contains no transformation of the form $\Sigma \gamma_\mu x_\mu U$ and the one where it contains no translation. In the first case $G$ is a subgroup of the general linear group (1), and in the second case a subgroup of (14).

The treatment of the remaining cases is considerably simplified by the fact that to each group $G$ of the required constitution there corresponds a group $G'$ of the same constitution as soon as one relates the general projective group of the $R_n$ holoedrically isomorphically to itself in the manner indicated on \mbox{\Go{lie-tg-III-en-S-274}{p.~274}}. Consequently, the only case we really need to investigate is that $G$ contains certain, possibly all, of the transformations $\Sigma \gamma_\mu x_\mu U$ and certain, but not all, translations. Once we have settled this case, we need only add to each group $G$ found the corresponding group $G'$.

In the case still to be investigated, $G$ will contain a certain number, say $q$ ($0 < q < n$), of independent infinitesimal translations. We can assume that $p_1 \ldots p_q$ are these translations. It follows that in $G$ there occurs no infinitesimal transformation that is linearly deducible from the $(n - q)(q + 1)$ following ones:
\[
p_{q+j},\; x_1 p_{q+j}, \ldots, x_q p_{q+j} \range{j = 1 \ldots n - q}
\]
But since $G$ is to be $(n^2 + n - 1)$-term, this is possible only if:
\[
(n - q)(q + 1) \leqq n + 1
\]
or:
\[
q (n - q - 1) \leqq 1.
\]
\Folio{277}{Chapter 14}{lie-III-later}{\PrintNumber{277}{277}}Because $q < n$, here the left-hand side is never negative, and thus only two possibilities come into consideration:
\[
q (n - q - 1) = 0,\quad q (n - q - 1) = 1;
\]
the first gives $q = n - 1$, since $q$ cannot vanish, and the second yields:
\[
n = q + 1 + \frac{1}{q},
\]
which is possible only if $q = 1$ and at the same time $n = 3$.

If $q = 1$ and $n = 3$, then $G$ contains no transformation of the form:
\[
\alpha_2 p_2 + \alpha_3 p_3 + \beta_2 x_1 p_2 + \beta_3 x_1 p_3,
\]
A term of this form cannot even occur additively in an infinitesimal transformation of $G$, otherwise one would encounter a contradiction by combination with $p_1$ or with $U$. Consequently $G$ can have only the form:
\hypertarget{lie-tg-III-en-Kap-14-Eq-17}{}
\begin{equation}\tag{17}
\left\{\begin{gathered}
p_1,\; x_1 p_1,\; x_2 p_1,\; x_3 p_1,\; x_2 p_2,\; x_3 p_2,\; x_2 p_3,\; x_3 p_3 \\
x_1 U,\; x_2 U,\; x_3 U.
\end{gathered}\right.
\end{equation}
This really is a group with $3^2 + 3 - 1 = 11$ parameters, namely the largest projective group of the space $x_1, x_2, x_3$ under which the straight line $x_2 = x_3 = 0$ remains invariant. The eleven-term group $G'$ corresponding to this group (14) likewise leaves a straight line invariant, hence it is similar to (14) by a projective transformation of the $R_3$ and thus need not be given.

If, on the other hand, $q = n - 1$, then $G$ contains the infinitesimal transformations $p_1 \allowbreak{}\ldots p_{n-1},\allowbreak{} U$ but no transformation of the form:
\[
\alpha p_n + \sum_{1}^{n-1}{}^{j} \beta_j x_j p_n,
\]
indeed, not even one with an additive term of this form. If therefore we introduce:
\[
\frac{x_1}{x_n}, \cdots \frac{x_{n-1}}{x_n},\; \frac{1}{x_n}
\]
as new variables in place of $x_1 \ldots x_n$, then $G$ is converted into a group $\overline{G}$ containing no transformation with an additive term of the form:
\[
- \alpha x_n U - \sum_{1}^{n-1}{}^{j} \beta_j x_j U
\]
(cf. Vol.~I, pp.~566 f.), hence into a subgroup of the general linear group (1). But all $(n^2 + n - 1)$-term subgroups of (1)
\Folio{278}{Chapter 14}{lie-III-later}{\PrintNumber{278}{278}}are already known to us, so this case yields nothing new. The group $G'$ corresponding to $G$ is likewise similar to one of the groups already set up by a projective transformation of the $R_n$.

Now all $(n^2 + n - 1)$-term projective groups belonging to our first class (see \mbox{\Go{lie-tg-III-en-S-275}{p.~275}}) have been found, so only those of the second class, which contain no infinitesimal transformation conjugate to $U$, remain to be found. Let $\mathfrak{G}$ be one of these groups.

We shall first assume that $\mathfrak{G}$ contains no translation either. Since $U$ certainly does not occur, $\mathfrak{G}$ in this case will contain $n^2 + n - 1$ independent infinitesimal transformations of the form:
\begin{gather*}
x_\mu p_\nu + \alpha_{\mu\nu} U + \sum_{1}^{n}{}^{\tau} \beta_{\mu\nu\tau} p_\tau \\
x_j p_j - x_n p_n + \alpha_j U + \sum_{1}^{n}{}^{\tau} \beta_{j\tau} p_\tau \\
x_\nu U + \gamma_\nu U + \sum_{1}^{n}{}^{\tau} \gamma_{\nu\tau} p_\tau \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu;\; j = 1 \ldots n - 1)}
\end{gather*}
First of all, the $\alpha_{\mu\nu}$ and $\alpha_j$ are here all equal to zero, as one can easily convince oneself by combination. Moreover, just as on \mbox{\Go{lie-tg-III-en-S-270}{p.~270}}, one can arrange that all the $\beta_{\mu\nu\tau}$ and $\beta_{j\tau}$ become zero, whereupon $\mathfrak{G}$ takes the form:
\begin{gather*}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
S_\nu = x_\nu U + \gamma'_\nu U + \sum_{1}^{n}{}^{\tau} \gamma'_{\nu\tau} p_\tau \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu).}
\end{gather*}
Now:
\begin{gather*}
(x_\mu p_\nu,\; S_\nu) = x_\mu U - \gamma'_{\nu\mu} p_\nu \\
(x_\nu p_\mu,\; x_\mu U - \gamma'_{\nu\mu} p_\nu) = x_\nu U + \gamma'_{\nu\mu} p_\mu
\end{gather*}
and finally:
\[
(x_\mu U - \gamma'_{\nu\mu} p_\nu,\; x_\nu U + \gamma'_{\nu\mu} p_\mu) = -\gamma'_{\nu\mu} (2 U + x_\mu p_\mu + x_\nu p_\nu),
\]
If therefore $\gamma'_{\nu\mu} \neq 0$, then $\mathfrak{G}$ would contain the transformation $2 U + x_\mu p_\mu + x_\nu p_\nu$ and consequently also $U$ itself, which is excluded. Thus $\gamma'_{\nu\mu} = 0$ and $\mathfrak{G}$ is a subgroup of the group (14). But we already know all of its $(n^2 + n - 1)$-term subgroups, so we find nothing new here.

It is to be noted that the foregoing considerations apply only for $n > 1$. But that does no harm, since already in \mbox{\Go{lie-tg-III-en-Kap-2}{Chap.~2}} we determined all the projective groups in one variable.
\Folio{279}{Chapter 14}{lie-III-later}{\PrintNumber{279}{279}}It is further to be noted that the foregoing considerations settle at the same time the case where $\mathfrak{G}$ contains no transformations of the form $\Sigma \gamma_\mu x_\mu U$.

Now we need investigate only one more case, namely that $\mathfrak{G}$ contains certain, indeed possibly all, of the transformations $\Sigma \gamma_\mu x_\mu U$ and certain but not all translations. The possibility that all the translations occur can evidently be reduced to this case.

Let $\mathfrak{G}$ therefore contain $q$ ($0 < q < n$) independent infinitesimal translations, say $p_1 \ldots p_q$. Since $U$ may not occur, nor may any transformation conjugate to $U$, $\mathfrak{G}$ contains no infinitesimal transformation that can be linearly deduced from the following $(n - q)(q + 1) + 1$:
\[
U,\; p_{q+j},\; x_1 p_{q+j},\; \ldots,\; x_q p_{q+j} \range{j = 1 \ldots n - q}
\]
On the other hand, $\mathfrak{G}$ is $(n^2 + n - 1)$-term, so it follows that:
\[
(n - q)(q + 1) + 1 \leqq n + 1
\]
or $q(n - q - 1) \leq 0$, and thus $q = n - 1$. Since $x_n p_n + \alpha p_n$ is a nondegenerate perspective transformation, $\mathfrak{G}$ must not contain any transformation of the form $x_n p_n + \alpha p_n$ either, hence no infinitesimal transformation at all that can be linearly deduced from the $n + 1$:
\[
x_n p_n,\; p_n,\; x_1 p_n,\; \ldots x_{n-1} p_n
\]
If therefore we introduce:
\[
\frac{x_1}{x_n},\; \cdots \frac{x_{n-1}}{x_n},\; \frac{1}{x_n}
\]
as new variables in place of $x_1 \ldots x_n$, then $\mathfrak{G}$ is converted into a group $\overline{\mathfrak{G}}$ containing no transformation of the form:
\[
\lambda U + \sum_{1}^{n}{}^{\nu} \gamma_\tau x_\tau U
\]
The groups of this constitution, however, we have already dealt with above. Consequently it follows that there is nothing new here either.

In this way all $(n^2 + n - 1)$-term projective groups of the $R_n$ have been found:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{16} \gesperrt{\textit{As soon as $n > 3$, the general projective group of the $R_n$ contains only two types of $(n^2 + n - 1)$-term subgroups. The representative of one type is the special linear group:}}
\begin{equation}\tag{7}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \mu \neq \nu),}
\end{gathered}\right.
\end{equation}
\Folio{280}{Chapter 14}{lie-III-later}{\PrintNumber{280}{280}}\gesperrt{\textit{the representative of the other type is the group:}}
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_\nu,\; x_k p_\nu,\; x_k p_k + \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
{\scriptstyle (\nu = 1 \ldots n;\; k = 1 \ldots n - 1;\; \nu \neq k),}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{Moreover, the general projective group of the $R_n$ can be related holoedrically isomorphically to itself so that to each subgroup of the first type there corresponds, in a uniquely reversible manner, one of the second type. If $n = 3$, then to the two types of $(n^2 + n - 1)$-term subgroups mentioned a third is added, represented by the group:}}
\begin{equation}\tag{17}
\left\{\begin{gathered}
p_1,\; x_1 p_1,\; x_2 p_1,\; x_3 p_1,\; x_2 p_2,\; x_3 p_2,\; x_2 p_3,\; x_3 p_3 \\
x_1 \sum_{1}^{3}{}^{\tau} x_\tau p_\tau,\; x_2 \sum_{1}^{3}{}^{\tau} x_\tau p_\tau,\; x_3 \sum_{1}^{3}{}^{\tau} x_\tau p_\tau
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{If $n = 2$, likewise a third type is added, whose representative is the group:}}
\begin{equation}\tag{13}
p_1,\; p_2,\; x_1 p_1,\; x_1 p_2,\; x_2 p_2
\end{equation}
\gesperrt{\textit{Finally, for $n = 1$, the two types first mentioned coincide, but there appears in addition a type which the group}}
\begin{equation}\tag{12}
x_1 p_1
\end{equation}
\gesperrt{\textit{represents.}}

We have now reached the point where we can also give all transitive groups in $n + 1$ variables equally composed with the $N$-term general projective group of the $R_n$. In doing so we rely on Chapter~22 of Vol.~I.

The two types of subgroups represented by (7) and (10) yield only one type of $N$-term transitive groups in $n + 1$ variables, and all groups of this type are \textit{systatic}, since the group (7) is invariant in the general linear group (1) (see Vol.~I, p.~520, Proposition 9). The type in question is represented by the special linear homogeneous group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-18}{}
\begin{equation}\tag{18}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n + 1;\; \mu \neq \nu}
\end{equation}
in $n + 1$ variables.

The group (17) is the largest projective group of the $R_3$ under which a certain straight line of this space remains invariant, it is contained in no larger subgroup of the general projective group $G_{15}$ of the $R_3$ and therefore yields in four variables a type of \textit{primitive} groups equally composed with this $G_{15}$ (see loc. cit.,
\Folio{281}{Chapter 14}{lie-III-later}{\PrintNumber{281}{281}}Theorem 91, p.~521). To obtain a representative for the type in question, we imagine the $\infty^4$ straight lines of the $R_3$ mapped onto the points of an $R_4$ and then set up the group of this $R_4$ which indicates the manner in which the $\infty^4$ straight lines of the $R_3$ are permuted among one another by $G_{15}$. We find in this manner as representative of our type the fifteen-term group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{4}{}^{\tau} x_\tau p_\tau \\
2 x_\mu \sum_{1}^{4}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{4}{}^{\tau} x_\tau^2 \\
{\scriptstyle (\mu, \nu = 1 \ldots 4)}
\end{gathered}\right.
\end{equation}
of all conformal transformations of the $R_4$. Indeed it is known that the $\infty^5$ linear complexes of the $R_3$ form a plane five-times extended $R_5$ in which the $\infty^4$ straight lines of the $R_3$ are represented by a nondegenerate manifold of second degree $F_2$. Further, it is known from a remark by F.~Klein that the $\infty^5$ linear complexes of the $R_3$ are transformed by the general projective group $G_{15}$ of this space in just the same manner as the points of the $R_5$ by the largest projective group $\Gamma_{15}$ of this space leaving that $F_2$ invariant. Consequently $G_{15}$ transforms the $\infty^4$ straight lines of the $R_3$ in just the same manner as $\Gamma_{15}$ transforms the $\infty^4$ points of the $F_2$ in question. But in its turn, $\Gamma_{15}$ transforms the $\infty^4$ points of the $F_2$, when the coordinates of these points are chosen in a suitable manner, by the group of all conformal transformations of the $R_4$.

The group (13) is the largest projective group of the plane that leaves a certain line element of this plane invariant. But it is contained in the general linear group of the plane and therefore yields in three variables a type of \textit{imprimitive} groups equally composed with the general projective group $G_8$ of the plane. One obtains a representative of this type by imagining the $\infty^3$ line elements of the plane transformed by $G_8$ and then mapping them onto the points of an $R_3$. For this purpose one need only prolong the general projective group $G_8$ of the plane by regarding $x_2$ as a function of $x_1$ and including the first differential quotient:
\[
\frac{dx_2}{dx_1} = x_3
\]
(cf. Vol.~II, p.~5, Proposition 1). In this way we obtain the group:
\Folio{282}{Chapter 14}{lie-III-later}{\PrintNumber{282}{282}}
\hypertarget{lie-tg-III-en-Kap-14-Eq-20}{}
\begin{equation}\tag{20}
\left\{\begin{gathered}
p_1,\; p_2,\; x_1 p_1 - x_3 p_3,\; x_2 p_2 + x_3 p_3 \\
x_2 p_1 - x_3^2 p_3,\; x_1 p_2 + p_3 \\
x_1^2 p_1 + x_1 x_2 p_2 + (x_2 - x_1 x_3) p_3 \\
x_1 x_2 p_1 + x_2^2 p_2 + (x_2 x_3 - x_1 x_3^2) p_3,
\end{gathered}\right.
\end{equation}
that we have already encountered on \mbox{\Go{lie-tg-III-en-S-167}{p.~167}}.

Finally the group (12) yields in two variables a type of imprimitive groups equally composed with the general projective group of the $R_1$. A representative of this type is the group:
\hypertarget{lie-tg-III-en-Kap-14-Eq-21}{}
\begin{equation}\tag{21}
p_1 + p_2,\; x_1 p_1 + x_2 p_2,\; x_1^2 p_1 + x_2^2 p_2
\end{equation}
or else the group similar to it:
\hypertarget{lie-tg-III-en-Kap-14-Eq-22}{}
\begin{equation}\tag{22}
p_1 + x_1 p_2,\; x_1 p_1 + 2 x_2 p_2,\; (x_1^2 - x_2) p_1 + x_1 x_2 p_2,
\end{equation}
the largest projective group of the plane $x_1, x_2$ under which the conic section $x_2 - \frac{1}{2} x_1^2 = 0$ remains invariant (cf. \mbox{\Go{lie-tg-III-en-S-76}{p.~76}}).

We can now collect our results:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{17} \gesperrt{\textit{If $n > 3$, then in $n + 1$ variables there is only one type of such transitive groups as are equally composed with the general projective group of the $R_n$. The representative of this type is the special linear homogeneous group:}}
\begin{equation}\tag{18}
x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n + 1;\; \mu \neq \nu}
\end{equation}
\gesperrt{\textit{in $n + 1$ variables. If $n \leqq 3$, then in $n + 1$ variables besides the type just mentioned there is in each case one further type, and only one, of transitive groups of the composition in question. This type is represented for $n = 3$ by the group (19) of all conformal transformations of the $R_4$, for $n = 2$ by the group (20) obtained by prolonging the general projective group of the plane, and for $n = 1$ by the largest projective group of the plane that leaves a nondegenerate conic section invariant. Whatever value $n$ may have, however, there is in $n + 1$ variables always only one type of intransitive groups equally composed with the general projective group of the $R_n$. One obtains a representative of this type by adding to the general projective group of the $R_n$ also an $(n + 1)^{\textit{th}}$ variable $x_{n+1}$ which is not transformed.}}

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{283}{Chapter 15}{lie-III-later}{\PrintNumber{283}{283}}
\LieKapitel{lie-tg-III-en}{15}{General Observations on Certain Primitive Projective Groups of $n$-Times Extended Space.}{Chapter 15. General Observations on Certain Primitive Projective Groups of n-Times Extended Space.}

From the developments of \mbox{\Go{lie-tg-III-en-Kap-12}{Chapter~12}} there follows, among other things, the proposition: a primitive projective group of three-times extended space can never be transferred again into a projective group by a nonprojective point transformation. It must remain undecided whether this proposition holds also for all primitive projective groups of the $R_n$, but we shall show that it holds in any case for certain ones among them, namely those which are generalizations of the primitive projective groups of the $R_3$. In doing so we use methods entirely different from those in \mbox{\Go{lie-tg-III-en-Kap-12}{Chapter~12}} and therefore at the same time obtain a new proof of part of the results of that chapter.

This designates the problem to the settlement of which the present chapter is devoted\EDNote{fn31}{283}{*)}{Lie already applied the method used in this chapter in the Leipziger Berichten of 1890 and thereby proved a number of propositions which are reproduced and completed in Theorems 18 and 19 (loc. cit., p.~313, Proposition 13; p.~316, Proposition 14; p.~300, Propositions 4 and 5; p.~318, Proposition 15).}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{65}

To simplify the following investigation, let us first imagine an arbitrary projective group $G$ of the $R_n$ given to us and ask whether there exists a nonprojective transformation under which $G$ goes over into a projective group again. We shall reduce this question to another whose answer is considerably easier in every individual case.

The generality of our investigation is evidently unaffected if we imagine $G$ brought at the outset by a projective transformation to a form such that the point $x_1 = \cdots = x_n = 0$ is a point in general position relative to the group. We shall therefore make this assumption from now on.

Now if $T$ is a nonprojective transformation under which $G$ goes over into a projective group again, and if $S$ and $S'$ are any two projective transformations, then $T' = STS'$ is always likewise a nonprojective transformation that transfers $G$ into a projective group. If in particular we imagine the projective transformations $S$ and $S'$ suitably chosen, we can always arrange for $T'$ to leave the point $x_1 = \cdots = x_n = 0$ invariant and to behave regularly in the neighbourhood
\Folio{284}{Chapter 15}{lie-III-later}{\PrintNumber{284}{284}}of this point. Thus we can always arrange for $T'$ to have the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-1}{}
\begin{equation}\tag{1}
y_i = \sum_{1}^{n}{}^{\nu} a_{i\nu} x_\nu + \cdots \range{i = 1 \ldots n},
\end{equation}
where the terms left out are of higher than first order in $x_1 \ldots x_n$ and where the determinant of the $a_{i\nu}$ does not vanish. Consequently a nonprojective transformation of the indicated constitution exists if and only if there exists a nonprojective transformation of the form (1) under which $G$ is converted into a projective group again.

But the transformations of the form (1) can still be replaced by simpler ones. For since the determinant of the $a_{i\nu}$ does not vanish, the equations:
\hypertarget{lie-tg-III-en-Kap-15-Eq-2}{}
\begin{equation}\tag{2}
y_i = \sum_{1}^{n}{}^{\nu} a_{i\nu} x'_\nu \range{i = 1 \ldots n}
\end{equation}
represent a projective transformation of the $R_n$. Moreover, it is evident that one can obtain every nonprojective transformation of the form (1) by first executing a certain nonprojective transformation of the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-3}{}
\begin{equation}\tag{3}
x'_i = x_i + \cdots \range{i = 1 \ldots n}
\end{equation}
and then the projective transformation (2). Consequently a nonprojective transformation $T$ of the required constitution exists if and only if there exists a nonprojective transformation of the form (3) under which $G$ goes over into a projective group again.

\textit{If one therefore wishes to decide whether a given projective group $G$ of the $R_n$ can be transferred into a projective group by a nonprojective point transformation of this space, one has to proceed as follows: first bring $G$ by a suitable projective transformation to a form $\mathfrak{G}$ such that the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ is a point in general position relative to the group $\mathfrak{G}$. Once this is done, one needs only investigate whether there exists a nonprojective transformation of the form:}
\begin{equation}\tag{3}
x'_i = x_i + \cdots \range{i = 1 \ldots n}
\end{equation}
\textit{under which $\mathfrak{G}$ goes over into a projective group again.}

Let us now apply the rule thus obtained to the primitive projective groups of the $R_n$ that are obtained from the primitive projective groups of the $R_3$ (see \mbox{\Go{lie-tg-III-en-Thm-11}{Theorem~11}}, \mbox{\Go{lie-tg-III-en-S-226}{p.~226}}) by generalization to $n$ dimensions.

\par\Needspace{5\baselineskip}
\Folio{285}{Chapter 15}{lie-III-later}{\PrintNumber{285}{285}}
\LiePar{lie-tg-III-en}{66}

In this paragraph we investigate the general projective, the general linear and the special linear group of the $R_n$.

Since the special linear group:
\hypertarget{lie-tg-III-en-Kap-15-Eq-4}{}
\begin{equation}\tag{4}
p_\mu,\; x_\mu p_\nu,\; x_\mu p_\mu - x_\nu p_\nu \range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{equation}
of the $R_n$ is contained both in the general linear and in the general projective group, it is natural to start with the special linear group. For if we succeed in showing that it can be transferred into a projective group again only by a projective transformation, then the same has evidently been proved at the same time for the other two groups.

Relative to the group (4), the point $x_1 = \cdots = x_n = 0$ is already a point in general position, so we can apply our rule deduced above without further ado and accordingly have to determine the most general transformation of the form (3) under which the group (4) goes over into a projective group.

If (4) is converted again into a projective group by the transformation (3), one recognizes at once, taking account of Vol.~I, pp.~196 f., that by virtue of (3) equations of the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-5}{}
\begin{equation}\tag{5}
\left\{
\begin{gathered}
\begin{aligned}
p_\mu &= p_\mu' + \sum_{ik}^{1 \ldots n} \alpha_{\mu i k} x_i' p_k' + \sum_{\tau}^{1 \ldots n} \beta_{\mu \tau} x_\tau' U' \\
x_\mu p_\nu &= x_\mu' p_\nu' + \sum_{\tau}^{1 \ldots n} \gamma_{\mu \nu \tau} x_\tau' U' \\
x_\mu p_\mu - x_\nu p_\nu &= x_\mu' p_\mu' - x_\nu' p_\nu' + \sum_{\tau}^{1 \ldots n} \delta_{\mu \nu \tau} x_\tau' U'
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{gathered}
\right.
\end{equation}
hold, where $U'$ is written as an abbreviation for $x_1' p_1' + \cdots + x_n' p_n'$ and where $\delta_{\mu \nu \tau}$ changes sign on interchanging $\mu$ and $\nu$.

First we shall assume that $n > 1$.

In this case it follows by combination:
\begin{align*}
(x_\mu p_\nu,\; x_\nu p_\mu) &= x_\mu p_\mu - x_\nu p_\nu \\
&= x_\mu' p_\mu' - x_\nu' p_\nu' + \gamma_{\nu \mu \nu} x_\mu' U' - \gamma_{\mu \nu \mu} x_\nu' U',
\end{align*}
Thus the $\delta_{\mu \nu \tau}$ are completely determined by the $\gamma_{\mu \nu \tau}$. Furthermore we have:
\begin{align*}
(x_\mu p_\mu - x_\nu p_\nu,\; x_\mu p_\nu) &= 2 x_\mu p_\nu \\
&= 2 x_\mu' p_\nu' + 2 \gamma_{\mu \nu \mu} x_\mu' U' - \gamma_{\mu \nu \nu} x_\nu' U' \\
(x_\nu p_\mu,\; x_\mu p_\mu - x_\nu p_\nu) &= 2 x_\nu p_\mu \\
&= 2 x_\nu' p_\mu' - \gamma_{\nu \mu \mu} x_\mu' U' + 2 \gamma_{\nu \mu \nu} x_\nu' U',
\end{align*}
\Folio{286}{Chapter 15}{lie-III-later}{\PrintNumber{286}{286}}hence all the $\gamma_{\mu \nu \tau}$ vanish with the sole exceptions of the $\gamma_{\mu \nu \mu}$ and of the $\gamma_{\nu \mu \nu}$, and we have simply:
\hypertarget{lie-tg-III-en-Kap-15-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{gathered}
\begin{aligned}
x_\mu p_\nu &= x_\mu' p_\nu' + \gamma_{\mu \nu \mu} x_\mu' U' \\
x_\nu p_\mu &= x_\nu' p_\mu' + \gamma_{\nu \mu \nu} x_\nu' U' \\
x_\mu p_\mu - x_\nu p_\nu &= x_\mu' p_\mu' - x_\nu' p_\nu' + \gamma_{\nu \mu \nu} x_\mu' U' - \gamma_{\mu \nu \mu} x_\nu' U'
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}.
\end{gathered}
\right.
\end{equation}

If $n = 2$, each $\gamma_{\mu \nu \mu}$ is completely determined by $\nu$ alone, since then for each $\nu$ there exists only one $\mu$ satisfying the condition $\mu \neq \nu$. If, on the other hand, $n > 2$ and $\tau \neq \mu$ and $\neq \nu$, we obtain:
\[
(x_\mu p_\tau,\; x_\tau p_\nu) = x_\mu p_\nu = x_\mu' p_\nu' + \gamma_{\tau \nu \tau} x_\mu' U',
\]
hence we always have $\gamma_{\tau \nu \tau} = \gamma_{\mu \nu \mu}$, that is, for $n > 2$ also every $\gamma_{\mu \nu \mu}$ depends only on $\nu$. We can therefore simply write $\gamma_\nu$ for $\gamma_{\mu \nu \mu}$ and correspondingly $\gamma_\mu$ for $\gamma_{\nu \mu \nu}$, so that the equations (6) appear in the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-6p}{}
\begin{equation}\tag{6'}
\left\{
\begin{gathered}
\begin{aligned}
x_\mu p_\nu &= x_\mu' p_\nu' + \gamma_\nu x_\mu' U' \\
x_\mu p_\mu - x_\nu p_\nu &= x_\mu' p_\mu' - x_\nu' p_\nu' + \gamma_\mu x_\mu' U' - \gamma_\nu x_\nu' U'
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}
\end{gathered}
\right.
\end{equation}
In order to simplify these equations still further, we make use of the fact that the infinitesimal transformations on the right-hand side all leave the $(n - 1)$-times extended plane manifold:
\[
\sum_{1}^{n}{}^{\tau} \gamma_\tau x_\tau' + 1 = 0
\]
invariant. Namely, by the projective transformation:
\hypertarget{lie-tg-III-en-Kap-15-Eq-7}{}
\begin{equation}\tag{7}
x_\nu'' = \frac{x_\nu'}{1 + \displaystyle\sum_{1}^{n}{}^{\tau} \gamma_\tau x_\tau'} \range{\nu = 1 \ldots n}
\end{equation}
we send this manifold to infinity and so obtain in place of equations $(6')$ the following:
\hypertarget{lie-tg-III-en-Kap-15-Eq-6pp}{}
\begin{equation}\tag{6''}
\left\{
\begin{gathered}
x_\mu p_\nu = x_\mu'' p_\nu'',\quad x_\mu p_\mu - x_\nu p_\nu = x_\mu'' p_\mu'' - x_\nu'' p_\nu'' \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}.
\end{gathered}
\right.
\end{equation}
Here it should be particularly emphasized that the projective transformation (7) possesses the form $x_\nu'' = x_\nu' + \cdots$, where the terms left out are of second and higher order in the $x'$.

It now only remains for us to determine the most general
\Folio{287}{Chapter 15}{lie-III-later}{\PrintNumber{287}{287}}transformation of the form $x_i'' = x_i + \cdots$ under which the group (4) goes over into a projective group again and by virtue of which in particular the relations $(6'')$ hold. We shall find that this transformation is completely determined already by equations $(6'')$.

From $(6'')$ one obtains:
\[
p_\nu'' = \frac{x_\mu p_\nu}{x_\mu''},\quad p_\mu'' = \frac{x_\nu p_\mu}{x_\nu''}
\]
and thus:
\[
x_\mu'' p_\mu'' - x_\nu'' p_\nu'' = \frac{x_\mu'' x_\nu}{x_\nu''}\, p_\mu - \frac{x_\nu'' x_\mu}{x_\mu''}\, p_\nu;
\]
Since this expression must be equal to $x_\mu p_\mu - x_\nu p_\nu$, it further follows that:
\[
x_\nu'' = \frac{x_\mu'' x_\nu}{x_\mu},
\]
which is possible only if the transformation $x_i'' = x_i + \cdots$ has the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-8}{}
\begin{equation}\tag{8}
x_i'' = x_i \mathbin{.} \varrho(x_1 \ldots x_n) \range{i = 1 \ldots n},
\end{equation}
where by $\varrho$ is understood an ordinary power series of the form $1 + \cdots$. But now it follows from (8):
\[
x_\mu p_\nu = x_\mu \mathbin{.} \varrho \mathbin{.} p_\nu'' + \sum_{1}^{n}{}^{\tau} x_\mu x_\tau \frac{\partial \varrho}{\partial x_\nu}\, p_\tau''
\]
and here the right-hand side must have the form:
\[
x_\mu'' p_\nu'' = x_\mu \mathbin{.} \varrho \mathbin{.} p_\nu''
\]
Consequently all $n$ differential quotients of $\varrho$ must vanish and $\varrho$ must be equal to $1$. Hence the identity transformation $x_i'' = x_i$ is the only transformation of the form $x_i'' = x_i + \cdots$ by virtue of which equations $(6'')$ hold.

If we combine this result with what was said earlier, we recognize that every transformation $x_i' = x_i + \cdots$ under which the group (4) goes over into a projective group again is projective and has the form:
\[
x_i' = \frac{x_i}{1 - \displaystyle\sum_{1}^{n}{}^{\tau} \gamma_\tau x_\tau} \range{i = 1 \, \ldotp\;\ldotp \, n}
\]
Thus, by \mbox{\Go{lie-tg-III-en-Par-65}{\S~65}}, it has at the same time been proved that the special linear group (4) in the case $n > 1$ can never be transferred into a projective group again by a nonprojective transformation. Finally, as we already mentioned on \mbox{\Go{lie-tg-III-en-S-285}{p.~285}}, it follows
\Folio{288}{Chapter 15}{lie-III-later}{\PrintNumber{288}{288}}from this that for $n > 1$ the general projective and the general linear group of the $R_n$ likewise go over into projective groups again only under projective transformations.

If $n = 1$, the special linear group (4) consists solely of the translation $p$, and there do indeed exist nonprojective transformations under which this group goes over into a projective group again. There is no difficulty in determining all nonprojective transformations of this sort, and we shall therefore leave this to the reader to carry out. By contrast, for the general linear group $p, xp$ and for the general projective group $p, xp, x^2 p$ the proposition still holds in this case that they can go over into projective groups only under projective transformations.

Indeed, if the general linear group $p, xp$ of the $R_1$ goes over into a projective group again by a transformation of the form $x' = x + \cdots$, then by virtue of this transformation equations of the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-9}{}
\begin{equation}\tag{9}
\left\{
\begin{aligned}
p &= p' + \alpha x' p' + \beta x'^2 p' \\
xp &= x' p' + \gamma x'^2 p'.
\end{aligned}
\right.
\end{equation}
hold. From this it follows by combination:
\[
(p, xp) = p = p' + 2\gamma x' p' + (\alpha\gamma - \beta) x'^2 p',
\]
thus we have $\alpha = 2\gamma$ and $\alpha\gamma - \beta = \beta$, and consequently:
\[
p = (1 + \gamma x')^2 p'.
\]
If one combines this equation with the second of equations (9), one finds:
\[
x = \frac{x'}{1 + \gamma x'},
\]
thus the transformation $x' = x + \cdots$ is projective. It is thereby proved that the group $p, xp$ really can be transferred into a projective group again only by a projective transformation. At the same time it is clear that the same holds for the group $p, xp, x^2 p$.

Let us now collect the results obtained in a theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{18} \gesperrt{\textit{The general projective and the general linear group of the $R_n$ can never be transferred into projective groups again by a nonprojective point transformation of the $R_n$. If $n > 1$, the same holds for the special linear group of the $R_n$.}}

The part of this theorem that relates to the general projective group can of course also be expressed thus: \textit{the projective}
\Folio{289}{Chapter 15}{lie-III-later}{\PrintNumber{289}{289}}\textit{transformations are the only point transformations of the $R_n$ under which the general projective group of this space goes over into itself.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{67}

We shall now show for three other primitive projective groups of the $R_n$ that they likewise can be transferred into projective groups again only by projective transformations. These are first the group:
\hypertarget{lie-tg-III-en-Kap-15-Eq-10}{}
\begin{equation}\tag{10}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
of Euclidean movements, secondly the group:
\hypertarget{lie-tg-III-en-Kap-15-Eq-11}{}
\begin{equation}\tag{11}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu,\; U \range{\mu, \nu = 1 \ldots n}
\end{equation}
of Euclidean movements and similitudes, and finally, thirdly, the largest continuous projective group of the $R_n$ under which a nondegenerate $(n - 1)$-times extended manifold of second degree remains invariant. If we imagine the manifold in question brought by a projective transformation to the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-12}{}
\begin{equation}\tag{12}
\sum_{1}^{n}{}^{\tau} x_\tau^2 + 1 = 0
\end{equation}
then the group last mentioned will appear in the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-13}{}
\begin{equation}\tag{13}
p_\mu + x_\mu U,\; x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
Here we restrict ourselves at the outset to the case $n > 1$, since the case $n = 1$ is of too little interest.

Since the group (11) contains the group (10) as a subgroup, we evidently need only prove for the two groups (10) and (13) that they can never be transferred into projective groups by nonprojective transformations. But we need not treat the groups (10) and (13) separately either. Rather, we can settle both at one stroke by considering the more general group:
\hypertarget{lie-tg-III-en-Kap-15-Eq-14}{}
\begin{equation}\tag{14}
p_\mu + c \mathbin{.} x_\mu U,\; x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
of which they are both special cases.

The group (14) already has such a form that the point $x_1 = \cdots = x_n = 0$ is a point in general position. According to \mbox{\Go{lie-tg-III-en-S-284}{p.~284}}, therefore, we need only investigate which transformations of the form $x_i' = x_i + \cdots$ there exist under which (14) goes over into a projective group again.

If $x_i' = x_i + \cdots$ is a transformation of the constitution just defined, then by virtue of this transformation equations of the form:
\Folio{290}{Chapter 15}{lie-III-later}{\PrintNumber{290}{290}}
\hypertarget{lie-tg-III-en-Kap-15-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
p_\mu + c x_\mu U = p_\mu' + \sum_{kj}^{1 \ldots n} \alpha_{\mu k j} x_k' p_j' + \sum_{k}^{1 \ldots n} \beta_{\mu k} x_k' U' \\
S_{\mu \nu} = S_{\mu \nu}' + \sum_{k}^{1 \ldots n} \gamma_{\mu \nu k} x_k' U' \\
\range{\mu, \nu = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
hold, where for short $S_{\mu \nu}$ is written for $x_\mu p_\nu - x_\nu p_\mu$ and $S_{\mu \nu}'$ for $x_\mu' p_\nu' - x_\nu' p_\mu'$ and where of course each $\gamma_{\mu \nu k} = - \gamma_{\nu \mu k}$ must hold.

Now let first $n > 2$ and let $\mu, \nu, \tau$ be any three different numbers among $1 \ldots n$. Then it follows:
\begin{align*}
(S_{\mu \nu},\; S_{\nu \tau}) &= S_{\mu \tau} \\
&= S_{\mu \tau}' + \gamma_{\nu \tau \nu} x_\mu' U' - (\gamma_{\nu \tau \mu} + \gamma_{\mu \nu \tau}) x_\nu' U' + \gamma_{\mu \nu \nu} x_\tau' U'
\end{align*}
and thus:
\hypertarget{lie-tg-III-en-Kap-15-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
\gamma_{\mu \tau \mu} = \gamma_{\nu \tau \nu},\quad \gamma_{\mu \tau \tau} = \gamma_{\mu \nu \nu} \\
\gamma_{\mu \tau \nu} + \gamma_{\nu \tau \mu} + \gamma_{\mu \nu \tau} = 0.
\end{gathered}
\right.
\end{equation}
The last of these equations yields, when $\nu$ and $\tau$ are interchanged:
\[
\gamma_{\mu \nu \tau} + \gamma_{\tau \nu \mu} + \gamma_{\mu \tau \nu} = 0,
\]
hence, taking into account $\gamma_{\tau \nu \mu} = - \gamma_{\nu \tau \mu}$, it follows simply that $\gamma_{\nu \tau \mu} = 0$, that is, all the $\gamma_{\mu \nu k}$ with three distinct indices are zero. On the other hand, it follows from the first of equations (16) that every $\gamma_{\mu \tau \mu} = - \gamma_{\tau \mu \mu}$ depends only on $\tau$ and not on $\mu$, so that we can set $\gamma_{\mu \tau \mu} = \gamma_\tau$ and correspondingly $\gamma_{\mu \tau \tau} = - \gamma_\mu$. Hence the second series of equations (15) has the simple form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
S_{\mu \nu} = S_{\mu \nu}' + \gamma_\nu x_\mu' U' - \gamma_\mu x_\nu' U' \\
\range{\mu, \nu = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
Finally it is to be noted that in the case hitherto excluded, $n = 2$, the corresponding equations among (15) can be written in the form (17) from the outset. We can therefore now drop the assumption $n > 2$ again.

As one easily convinces oneself, the $(n - 1)$-times extended plane manifold:
\[
\sum_{1}^{n}{}^{k} \gamma_k x_k' + 1 = 0
\]
remains invariant under all the infinitesimal transformations on the right-hand side of (17). Therefore, in exactly the same way as in the preceding paragraph, we send this manifold by the projective transformation:
\Folio{291}{Chapter 15}{lie-III-later}{\PrintNumber{291}{291}}
\hypertarget{lie-tg-III-en-Kap-15-Eq-18}{}
\begin{equation}\tag{18}
x_i'' = \frac{x_i'}{1 + \sum\limits_{1}^{n}{}^{k} \gamma_k x_k'} \range{i = 1 \ldots n}
\end{equation}
to infinity and obtain in place of equations (17) the following:
\hypertarget{lie-tg-III-en-Kap-15-Eq-17p}{}
\begin{equation}\tag{17'}
\left\{\begin{gathered}
x_\mu p_\nu - x_\nu p_\mu = x_\mu'' p_\nu'' - x_\nu'' p_\mu'' \\
\range{\mu, \nu = 1 \ldots n},
\end{gathered}\right.
\end{equation}
whereas for the first series of equations (15) the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
p_\mu + c x_\mu U = p_\mu'' + \sum_{kj}^{1 \ldots n} \alpha'_{\mu k j} x_k'' p_j'' + \sum_{k}^{1 \ldots n} \beta'_{\mu k} x_k'' U'' \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
results.

If one combines $p_\mu + c x_\mu U$ with $x_\mu p_\nu - x_\nu p_\mu$ ($\nu \neq \mu$), then by virtue of (19) and (17') it follows that:
\begin{align*}
p_\nu + c x_\nu U = p_\nu'' &+ \sum_{1}^{n}{}^{k} x_k'' \{ \alpha'_{\mu k \mu} p_\nu'' - \alpha'_{\mu k \nu} p_\mu'' \} - {} \\
&- \sum_{1}^{n}{}^{j} \{ \alpha'_{\mu \nu j} x_\mu'' - \alpha'_{\mu \mu j} x_\nu'' \} p_j'' - {} \\
&- \beta'_{\mu \nu} x_\mu'' U'' + \beta'_{\mu \mu} x_\nu'' U'';
\end{align*}
Consequently $\beta'_{\nu\nu} = \beta'_{\mu\mu}$ and one can put $\beta'$ for both. On the other hand, we obtain $\beta'_{\nu\mu} = -\beta'_{\mu\nu}$, but this quantity is always equal to zero in the case $n > 2$, for with $n > 2$ there is no number $\mu$ in the series $1 \ldots n$ different from $\nu$ which is distinguished relative to $\nu$. If further one combines the expression just found for $p_\nu + c x_\nu U$ with $x_\nu p_\mu - x_\mu p_\nu = x_\nu'' p_\mu'' - x_\mu'' p_\nu''$, it follows that:
\begin{align*}
p_\mu + c x_\mu U = p_\mu'' &+ \sum_{1}^{n}{}^{k} x_k'' \{ \alpha'_{\mu k \mu} p_\mu'' + \alpha'_{\mu k \nu} p_\nu'' \} + {} \\
&+ \sum_{1}^{n}{}^{j} \{ \alpha'_{\mu \nu j} x_\nu'' + \alpha'_{\mu \mu j} x_\mu'' \} p_j'' - {} \\
&- 2 \alpha'_{\mu \nu \nu} x_\mu'' p_\mu'' - 2 \alpha'_{\mu \mu \mu} x_\nu'' p_\nu'' + {} \\
&+ 2 \alpha'_{\mu \nu \mu} x_\mu'' p_\nu'' + 2 \alpha'_{\mu \mu \nu} x_\nu'' p_\mu'' + {} \\
&+ \beta' x_\mu'' U'' + \beta'_{\mu \nu} x_\nu'' U''.
\end{align*}
If one compares this with (19), one recognizes that all the $\alpha'_{\mu k j}$ in which neither of the numbers $k, j$ is equal to $\mu$ or $\nu$ vanish and that moreover the $\alpha'_{\mu\nu\nu},\allowbreak{} \alpha'_{\mu\mu\mu},\allowbreak{} \alpha'_{\mu\nu\mu},\allowbreak{} \alpha'_{\mu\mu\nu}$ are also equal to zero. But since $\mu$ and $\nu$ are any two numbers of the series $1 \ldots n$, it follows
\Folio{292}{Chapter 15}{lie-III-later}{\PrintNumber{292}{292}}from this that all the $\alpha'_{\mu k j}$ vanish without exception and that equations (19) have the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-19p}{}
\begin{equation}\tag{19'}
\left\{\begin{gathered}
\begin{aligned}
p_\mu + c x_\mu U &= p_\mu'' + \beta' x_\mu'' U'' + \beta'_{\mu\nu} x_\nu'' U'' \\
p_\nu + c x_\nu U &= p_\nu'' + \beta' x_\nu'' U'' - \beta'_{\mu\nu} x_\mu'' U''
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; \mu \neq \nu}.
\end{gathered}\right.
\end{equation}
Here, as we saw above, for $n > 2$ the $\beta'_{\mu\nu}$ is always equal to zero.

Now by combining $p_\mu + c x_\mu U$ and $p_\nu + c x_\nu U$ we obtain:
\begin{align*}
c(x_\nu p_\mu - x_\mu p_\nu) = {} &\beta'(x_\nu'' p_\mu'' - x_\mu'' p_\nu'') - {} \\
&- \beta'_{\mu\nu} \{ x_\mu'' p_\mu'' + x_\nu'' p_\nu'' + 2 U'' \},
\end{align*}
so, taking (17') into account, $\beta' = c$ and $\beta'_{\mu\nu} = 0$ even in the case $n = 2$. Consequently equations (19') can be replaced by the following:
\hypertarget{lie-tg-III-en-Kap-15-Eq-19pp}{}
\begin{equation}\tag{19''}
\left\{\begin{gathered}
p_\mu + c x_\mu U = p_\mu'' + c x_\mu'' U'' \\
\range{\mu = 1 \ldots n}.
\end{gathered}\right.
\end{equation}
If finally we combine these equations with equations (17'), which can also be written:
\begin{gather*}
x_\mu(p_\nu + c x_\nu U) - x_\nu(p_\mu + c x_\mu U) = \\
= x_\mu''(p_\nu'' + c x_\nu'' U'') - x_\nu''(p_\mu'' + c x_\mu'' U''),
\end{gather*}
we recognize that $x_\mu'' = x_\mu$.

According to what preceded, it has hereby been proved that the projective transformation:
\[
x_i' = \frac{x_i}{1 - \sum\limits_{1}^{n}{}^{\tau} \gamma_\tau x_\tau} \range{i = 1 \ldots n}
\]
is the most general transformation of the form $x_i' = x_i + \cdots$ under which the group (14) goes over into a projective group again. Consequently we obtain the following:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{19} \gesperrt{\textit{If $n > 1$, the group of Euclidean movements of the $R_n$ can be transferred into a projective group again only by a projective transformation of this space. The same holds for the group consisting of Euclidean movements and similitudes, and moreover for the largest continuous projective group of the $R_n$ under which a nondegenerate $(n - 1)$-times extended manifold of second degree remains invariant.}}

\par\Needspace{5\baselineskip}
\Folio{293}{Chapter 15}{lie-III-later}{\PrintNumber{293}{293}}
\LiePar{lie-tg-III-en}{68}

Since in spaces of even dimension there exist only degenerate linear complexes, only in spaces of odd dimension can a primitive projective group correspond to the projective group of a nondegenerate linear complex of the $R_3$. We have already become acquainted with the group in question earlier (see Vol.~II, pp.~521 f.). We found that the linear complex:
\hypertarget{lie-tg-III-en-Kap-15-Eq-20}{}
\begin{equation}\tag{20}
dz + \sum_{1}^{n}{}^{\nu} (x_\nu \, dy_\nu - y_\nu \, dx_\nu) = 0
\end{equation}
of the space $z,\allowbreak{} x_1 \allowbreak{}\ldots x_n,\allowbreak{} y_1 \allowbreak{}\ldots y_n$ remains invariant under the projective group:
\hypertarget{lie-tg-III-en-Kap-15-Eq-21}{}
\begin{equation}\tag{21}
\left\{\begin{gathered}
p_\mu - y_\mu r,\; q_\mu + x_\mu r,\; r,\; U + zr \\
x_\mu q_\nu + x_\nu q_\mu,\; x_\mu p_\nu - y_\nu q_\mu,\; y_\mu p_\nu + y_\nu p_\mu \\
z p_\mu - y_\mu U,\; z q_\mu + x_\mu U,\; z U \\
\range{\mu, \nu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
here we have now made use of the abbreviation:
\[
\sum_{1}^{n}{}^{\mu} (x_\mu p_\mu + y_\mu q_\mu) + zr = U
\]

Since the point $x_\mu = y_\mu = z = 0$ is a point in general position, according to \mbox{\Go{lie-tg-III-en-S-284}{p.~284}} we need only determine all transformations of the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-22}{}
\begin{equation}\tag{22}
\left\{\begin{gathered}
x_\mu' = x_\mu + \cdots,\quad y_\mu' = y_\mu + \cdots,\quad z' = z + \cdots \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
under which the group (21) goes over into a projective group again.

If (22) is a transformation of the constitution just defined, then by virtue of (22) a relation of the following form holds in any case:
\hypertarget{lie-tg-III-en-Kap-15-Eq-23}{}
\begin{equation}\tag{23}
U + zr = U' + z' r' + \sum_{1}^{n}{}^{\nu} \{ \alpha_\nu x_\nu' U' + \beta_\nu y_\nu' U' \} + \gamma z' U'.
\end{equation}
Here the infinitesimal transformation on the right-hand side leaves the plane manifold:
\[
1 + \sum_{1}^{n}{}^{\nu} (\alpha_\nu x_\nu' + \beta_\nu y_\nu') + \tfrac{1}{2} \gamma z' = F' = 0
\]
invariant. If therefore we send this manifold by the projective transformation:
\Folio{294}{Chapter 15}{lie-III-later}{\PrintNumber{294}{294}}
\hypertarget{lie-tg-III-en-Kap-15-Eq-24}{}
\begin{equation}\tag{24}
\left\{\begin{gathered}
x_\mu'' = \frac{x_\mu'}{F'},\quad y_\mu'' = \frac{y_\mu'}{F'},\quad z'' = \frac{z'}{F'} \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
to infinity, we obtain in place of (23) the simple equation:
\hypertarget{lie-tg-III-en-Kap-15-Eq-23p}{}
\begin{equation}\tag{23'}
U + zr = U'' + z'' r''.
\end{equation}
Moreover, it is clear that we now need only seek the most general transformation of the form:
\hypertarget{lie-tg-III-en-Kap-15-Eq-22p}{}
\begin{equation}\tag{22'}
\left\{\begin{gathered}
x_\mu'' = x_\mu + \cdots,\quad y_\mu'' = y_\mu + \cdots,\quad z'' = z + \cdots \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
by virtue of which the group (21) goes over into a projective group again and by virtue of which equation (23') holds.

Under the assumptions made, the transformation (22') also entails equations of the form:
\begin{align*}
x_\mu q_\nu + x_\nu q_\mu &= x_\mu'' q_\nu'' + x_\nu'' q_\mu'' + \cdots \\
x_\mu p_\nu - y_\nu q_\mu &= x_\mu'' p_\nu'' - y_\nu'' q_\mu'' + \cdots \\
y_\mu p_\nu + y_\nu p_\mu &= y_\mu'' p_\nu'' + y_\nu'' p_\mu'' + \cdots
\end{align*}
where the terms left out on the right-hand side are everywhere linearly deduced from the infinitesimal transformations:
\[
z'' U'',\; x_\nu'' U'',\; y_\nu'' U'' \range{\nu = 1 \ldots n}
\]
But by combination with $U + zr = U'' + z'' r''$ one recognizes immediately that all these terms not written out vanish and thus has:
\hypertarget{lie-tg-III-en-Kap-15-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
\begin{aligned}
x_\mu q_\nu + x_\nu q_\mu &= x_\mu'' q_\nu'' + x_\nu'' q_\mu'' \\
x_\mu p_\nu - y_\nu q_\mu &= x_\mu'' p_\nu'' - y_\nu'' q_\mu'' \\
y_\mu p_\nu + y_\nu p_\mu &= y_\mu'' p_\nu'' + y_\nu'' p_\mu''
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n}.
\end{gathered}\right.
\end{equation}
From this it follows first:
\[
x_\mu \frac{\partial z''}{\partial y_\nu} + x_\nu \frac{\partial z''}{\partial y_\mu} = 0, \quad y_\mu \frac{\partial z''}{\partial x_\nu} + y_\nu \frac{\partial z''}{\partial x_\mu} = 0 \range{\mu, \nu = 1 \ldots n},
\]
Thus $z''$ is free of the $x_\nu$ and $y_\nu$ and is a function of $z$ alone. But on the other hand one obtains:
\[
2z \frac{\partial z''}{\partial z} = 2z'',
\]
thus we have $z'' = z$. Furthermore:
\[
x_\mu q_\mu = x_\mu'' q_\mu'', \quad y_\mu p_\mu = y_\mu'' p_\mu'',
\]
Hence it follows:
\Folio{295}{Chapter 15}{lie-III-later}{\PrintNumber{295}{295}}
\begin{alignat*}{2}
x_\mu p_\nu - y_\nu q_\mu &= x_\mu \cdot \frac{y_\nu'' p_\nu''}{y_\nu} &&- y_\nu \cdot \frac{x_\mu'' q_\mu''}{x_\mu} \\
&= x_\mu'' p_\nu'' &&- y_\nu'' q_\mu''
\end{alignat*}
that is:
\[
x_\mu y_\nu'' = x_\mu'' y_\nu \range{\mu, \nu = 1 \ldots n}
\]
or:
\begin{gather*}
\begin{aligned}
x_\mu'' &= x_\mu \mathbin{.} \varrho(x_1 \ldots x_n, \; y_1 \ldots y_n, \; z) \\
y_\mu'' &= y_\mu \mathbin{.} \varrho(x_1 \ldots x_n, \; y_1 \ldots y_n, \; z)
\end{aligned} \\
\range{\mu = 1 \ldots n}.
\end{gather*}
But now we obtain:
\begin{align*}
x_\mu q_\mu &= x_\mu \varrho q_\mu'' + \sum_{1}^{n}{}^{\tau} x_\mu \left\{ x_\tau \frac{\partial \varrho}{\partial y_\mu} p_\tau'' + y_\tau \frac{\partial \varrho}{\partial y_\mu} q_\tau'' \right\} \\
y_\mu p_\mu &= y_\mu \varrho p_\mu'' + \sum_{1}^{n}{}^{\tau} y_\mu \left\{ x_\tau \frac{\partial \varrho}{\partial x_\mu} p_\tau'' + y_\tau \frac{\partial \varrho}{\partial x_\mu} q_\tau'' \right\}
\end{align*}
and these expressions must agree with $x_\mu'' q_\mu''$ and $y_\mu'' p_\mu''$ respectively. Consequently all differential quotients of $\varrho$ with respect to the $x_\mu$ and $y_\mu$ vanish, that is, $\varrho$ is at most a function of $z$ alone. Finally it follows from (23'):
\begin{align*}
U + zr &= \left(\varrho + 2z \frac{\partial \varrho}{\partial z}\right) \sum_{1}^{n}{}^{\nu} (x_\nu p_\nu'' + y_\nu q_\nu'') + 2 z r'' \\
&= U'' + z'' r'',
\end{align*}
hence also $\frac{\partial \varrho}{\partial z} = 0$, in other words, $\varrho$ is a constant and evidently has the value $1$.

The only transformation (22') of the constitution defined above is therefore the identity transformation. From this, however, it follows immediately that the most general transformation (22) under which the group (21) goes over into a projective group again is projective and possesses the form:
\begin{gather*}
x_\mu' = \frac{x_\mu}{F}, \quad y_\mu' = \frac{y_\mu}{F}, \quad z' = \frac{z}{F} \\
\range{\mu = 1 \ldots n}
\end{gather*}
where by $F$ is understood an expression of the form:
\[
F = 1 - \sum_{1}^{n}{}^{\nu} (\alpha_\nu x_\nu + \beta_\nu y_\nu) - \tfrac{1}{2} \gamma z
\]
Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{20} \gesperrt{\textit{The projective group of a nondegenerate linear complex in space of $2n + 1$ dimensions can be transferred into a projective group again only by a projective transformation of this space.}}

\Folio{296}{Chapter 16}{lie-III-later}{\PrintNumber{296}{296}}
Herewith the problem which we set ourselves in the introduction to the present chapter is completely settled.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{16}{Determination of All Finite Continuous Groups of the $R_n$ Which Are as Transitive as Possible.}{Chapter 16. Determination of All Finite Continuous Groups of the R n Which Are as Transitive as Possible.}

In accordance with the terminology of the theory of substitutions, we call an $r$-term group of the $R_n$ $m$-fold transitive\EDNote{fn32}{296}{*)}{This terminology, which we already applied in Vol.~I on p.~631, is to be sure somewhat awkward insofar as, for example, according to it one would have to call every transitive group of the $R_n$ containing fewer than $2n$ parameters simply transitive, whereas we are accustomed to designate only the $n$-term transitive groups of the $R_n$ as simply transitive (see Vol.~I, p.~212). However, since the notion $m$-fold transitive plays a role only in the present chapter, we believe we may retain the designation ``$m$-fold transitive'' without having to fear misunderstandings.} if it contains at least one transformation under which $m$ given points in general relative position go over into $m$ arbitrarily chosen points of this kind, while it contains no transformation under which $m + 1$ given points in general relative position are transferred into $m + 1$ arbitrarily chosen points of this kind.

If with an $m$-fold transitive group of the $R_n$ one keeps $l$ points in general relative position fixed, the points of the $R_n$ are always still transformed transitively if $l < m$, and intransitively if $l \geqq m$. From this it follows that under an $m$-fold transitive group of the $R_n$ $l \leqq m$ points still have no invariant, whereas $m + 1$ points have at least one invariant\EDNote{fn33}{296}{**)}{In his paper ``Erweiterung des Invariantenbegriffs (Math. Ann. Vol.~35, pp.~423 ff.), Mr.~Killing deals with the invariants of several points relative to a finite continuous group and deduces a series of propositions about these invariants. However, all these propositions are already contained in the developments on pp.~218---220 of Vol.~I. The proposition that every group is completely determined when one knows the invariants of sufficiently many points relative to the group is no exception to this, for it follows immediately from the remark made in the passage cited on p.~220 that one always comes to a number $\varrho_m$ which vanishes, while at the same time all the numbers $\varrho_{m+1},\allowbreak{} \varrho_{m+2} \ldots$ are also equal to zero. Moreover, Mr.~Killing has overlooked the fact that the finite equations of the group are in general not uniquely determined by the invariants. Namely, they are so determined only when one chooses as invariants the general solutions\deutsch{Hauptlösungen} of the complete system defining the invariants. \,---\, A remark not expressly made in Vol.~I may still be mentioned here. It consists in the fact that the invariants of arbitrarily many points relative to an $r$-term group can in the least favourable case be expressed by the invariants of $r$ points. This remark, which escaped Mr.~Killing, follows without further ado from Vol.~I, p.~66, Proposition 5. Lie first pointed it out in the Leipziger Berichten of 1889, p.~288.}. One
\Folio{297}{Chapter 16}{lie-III-later}{\PrintNumber{297}{297}}therefore readily recognizes that one can also say: \textit{An $r$-term group of the $R_n$ is $m$-fold transitive if and only if it is only with $m + 1$ points that there is an invariant under it, whereas $m$ or fewer points still have no invariant} (cf. Vol.~I, pp.~218 ff.).
In Vol.~I on p.~632 we have already set up two propositions about groups with the greatest possible transitivity. The first of these two propositions states that the number $m$ can have at most the value $n + 2$, and the second that every $(n + 2)$-fold transitive group of the $R_n$ is similar to the general projective group of this space. However, we find ourselves obliged to return here to these propositions.

For the proofs given then of both propositions contain a gap\EDNote{fn34}{297}{*)}{Lie already called attention to this in his seminar in the winter half-year 91---92 and at the same time communicated the new proofs of both propositions which follow here.}, for in these proofs it is assumed as self-evident that under an $m$-fold transitive group of the $R_n$ the $\infty^{n-1}$ line elements through each fixed point in general position are transformed $(m - 1)$-fold transitively. Thus, as we may express it, from transitivity of the group in the finite an immediate inference is made to transitivity of the group in the infinitesimal. This inference is, however, inadmissible in general and, even if it is correct in the present case, it still requires closer justification.

We shall therefore now prove anew the propositions set up at that time, but by a quite different route. The following is accordingly less a filling of the gap previously left than a completely new deduction of those propositions. This deduction is for the greater part of a fairly elementary character, for at least in the proof of the first of the two propositions it makes no use at all of the difficult concept of transitivity in the infinitesimal.

The determination of the finite continuous groups of greatest possible transitivity will occupy us in the first two paragraphs of the present chapter. In the third paragraph we shall then give certain investigations which have a quite similar purpose
\Folio{298}{Chapter 16}{lie-III-later}{\PrintNumber{298}{298}}in view. Namely, we show there that for the primitive groups of the $R_n$ one can give an upper bound depending only on the number $n$ which can certainly never be exceeded by the numbers of terms of these groups. These investigations are, however, to be regarded only as preliminary, for the bound at which we arrive is still much too high. It must remain for later work to reduce this upper bound to its lowest value.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{69}

We prove first the proposition that a finite continuous group of the $R_n$ can be at most $(n + 2)$-fold transitive.

For $n = 1$ this proposition is certainly correct, for first there is no finite continuous group with more than three parameters on the simply extended manifold (see \mbox{\Go{lie-tg-III-en-S-3}{p.~3}}), and second every three-term group of the simply extended manifold is necessarily $(1 + 2)$-fold transitive. That there actually exist three-term groups is shown by the general projective group of the manifold in question.

Now in order to prove the proposition generally, we assume that it is correct for space of $n$ dimensions and for all spaces of fewer dimensions, and show that under this assumption it holds also in space of $n + 1$ dimensions. Since it is certainly correct for $n = 1$, it is then proved for every $n$.

We therefore take as proved that in no space of $m < n + 1$ dimensions does there exist a finite continuous group whose transitivity is greater than $(m + 2)$-fold. Under this assumption we shall prove that in space of $n + 1$ dimensions there exists no finite continuous group whose transitivity is greater than $(n + 3)$-fold.

Let $G$ be a finite continuous group of the $R_{n+1}$ that is as transitive as possible. Since the general projective group of the $R_{n+1}$ is already $(n + 3)$-fold transitive, $G$ then must also be at least $(n + 3)$-fold transitive. At the same time it is clear that if $G$ is $r$-term, $r$ must have at least the value $(n + 1)(n + 3)$.

First we show that $G$ is necessarily primitive.

Indeed, if $G$ were imprimitive, it would decompose the $R_{n+1}$ into an invariant family of $\infty^m$ manifolds $(n + 1 - m)$-times extended $\mathsf{M}_{n+1-m}$ $(0 < m < n + 1)$. Through each point in general position there would pass one and only one such manifold, and it would always remain at rest along with the point as soon as the point in question was kept fixed. Under
\Folio{299}{Chapter 16}{lie-III-later}{\PrintNumber{299}{299}}$G$ the $\infty$
manifolds of the family in question would then be permuted among themselves by an isomorphic group $\mathfrak{G}$, and this group $\mathfrak{G}$, as a finite continuous group in $m < n + 1$ variables, could be at most $(m + 2)$-fold transitive, that is, as soon as one kept fixed $m + 2$ distinct $\mathsf{M}_{n+1-m}$ in general relative position, the $\infty^m$ $\mathsf{M}_{n+1-m}$ could no longer be transformed transitively. Now if one kept fixed one point in general position on each of $m + 2$ distinct $\mathsf{M}_{n+1-m}$ in general relative position, the $\mathsf{M}_{n+1-m}$ in question would all remain at rest, and therefore the $\infty^m$ $\mathsf{M}_{n+1-m}$ would no longer be transformed transitively. But then evidently the points of the $R_{n+1}$ would also no longer be transformed transitively, that is, $G$ would be altogether only $(m + 2)$-fold transitive, hence in the most favourable case, namely if $m$ had the value $n$, exactly $(n + 2)$-fold transitive, whereas it was to be at least $(n + 3)$-fold transitive. This is a contradiction, hence $G$ must be primitive.

Let us now imagine the infinitesimal transformations of $G$ expanded in the neighbourhood of a point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in general position in powers of $x_1 - x_1^0,\allowbreak{} \ldots,\allowbreak{} x_{n+1} - x_{n+1}^0$.

As a primitive group, the $r$-term group $G$ is at the same time transitive and therefore contains in the neighbourhood of $x_1^0 \ldots x_n^0$
exactly $r - n - 1$ independent infinitesimal transformations of first or higher order in the $x_\nu - x_\nu^0$. These infinitesimal transformations generate an $(r - n - 1)$-term subgroup $g$ of $G$ (see Vol.~I, p.~205, Proposition 1). Among the infinitesimal transformations of $g$ there can be at most $(n + 1)^2$ such ones which are of first order in the $x_\nu - x_\nu^0$ and from which none of second or higher order can be linearly deduced. But now $r$ is at least equal to $(n + 1)(n + 3)$, and thus $r - n - 1$ is at least equal to $(n + 1)(n + 2)$. Consequently $g$ contains at least $(n + 1)(n + 2) - (n + 1)^2 = n + 1$ independent infinitesimal transformations which are of second or higher order in the $x_\nu - x_\nu^0$.

According to Vol.~I, Theorem 29, p.~192, associated to $g$ is a finite positive integer $s$ such that $g$ still contains infinitesimal transformations of $s^{\mathrm{th}}$ order in the $x_\nu - x_\nu^0$, but none of $(s + 1)^{\mathrm{th}}$ or higher order. In our case this number $s$ is at least equal to $2$. If we therefore assume that $g$ contains exactly $l$ independent infinitesimal transformations of $s^{\mathrm{th}}$ order, say:
\[
Z_j f = \sum_{1}^{n+1}{}^{\nu} \xi_{j\nu}(x_1 \ldots x_{n+1}) \frac{\partial f}{\partial x_\nu} \range{j = 1 \ldots l},
\]
\Folio{300}{Chapter 16}{lie-III-later}{\PrintNumber{300}{300}}then it follows from Vol.~I, pp.~263 f., that $Z_1 f \ldots Z_l f$ are interchangeable by pairs and generate an invariant subgroup of $g$.

If the group $Z_1 f \ldots Z_l f$ is intransitive, the equations:
\[
Z_1 f = 0, \ldots, Z_l f = 0
\]
determine a complete system invariant under $g$ which possesses at least one solution. Thus $g$ is imprimitive and consequently, as the developments on \mbox{\Go{lie-tg-III-en-S-298}{p.~298}} f. show, at most $(n + 2)$-fold transitive. From this it follows immediately that $G$ itself in this case can be at most $(n + 3)$-fold transitive.

If, on the other hand, the group $Z_1 f \ldots Z_l f$ is transitive, then it contains $n + 1$ independent infinitesimal transformations $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_{n+1} f$ which are not connected by any relation:
\[
\sum_{1}^{n+1}{}^{\nu} \varphi_\nu(x_1 \ldots x_{n+1}) \mathfrak{Z}_\nu f = 0
\]
Now since all $Zf$ are interchangeable by pairs, so are the $\mathfrak{Z}f$, and $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_{n+1} f$ therefore generate an $(n + 1)$-term simply transitive group of interchangeable transformations. According to Vol.~I, Theorem 64, p.~340, this group is similar by a point transformation of the $R_{n+1}$ to the group:
\hypertarget{lie-tg-III-en-Kap-16-Eq-1}{}
\begin{equation}\tag{1}
\frac{\partial f}{\partial y_1},\ \frac{\partial f}{\partial y_2}, \cdots, \frac{\partial f}{\partial y_{n+1}}
\end{equation}
If we bear in mind moreover that every infinitesimal transformation in $y_1 \ldots y_{n+1}$ which is interchangeable with all infinitesimal transformations (1) can be linearly deduced from transformations (1), we recognize that the group $Z_1 f \ldots Z_l f$ coincides with the group $\mathfrak{Z}_1 f \allowbreak{}\ldots \mathfrak{Z}_{n+1} f$ and hence is itself similar to the group (1). Finally it is still to be observed that $Z_1 f \ldots Z_l f$ is an invariant subgroup of $g$. Thus when the new variables $y_1 \ldots y_{n+1}$ are introduced, $g$ must be converted into a group $\gamma$ in which (1) is contained as an invariant subgroup. But now it is easy to see that
every transformation under which group (1) remains invariant belongs to the general linear group of the $R_{n+1}$, and since this general
linear group has only $(n + 1)(n + 2)$ parameters, we can conclude that $g$ in the present case contains at most $(n + 1)(n + 2)$ parameters. If therefore we return to $G$, we find that $G$ can be at most $(n + 1)(n + 3)$-term, and with this it is proved that $G$ in the case considered here too is at most $(n + 3)$-fold transitive.

The foregoing explanations have shown that
\Folio{301}{Chapter 16}{lie-III-later}{\PrintNumber{301}{301}}our proposition really is correct also for space of $n + 1$ dimensions, as soon as it holds in every space of fewer dimensions. And since it is certainly correct in space of one dimension, it has now, as we emphasized earlier, been proved generally. Thus we can say:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{21} \gesperrt{\textit{In space of $n$ dimensions there is no finite continuous group whose transitivity is greater than $(n + 2)$-fold, in other words, under every finite continuous group of the $R_n$, $n + 3$ points have at least one invariant}}\EDNote{fn35}{301}{*)}{It goes without saying that no such upper bound can be given for the transitivity of infinite continuous groups. This is shown already by the infinite group of all point transformations, which is evidently infinitely transitive.}\gesperrt{\textit{.}}

Besides this, the developments thus far also yield the following

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{16}{1} \textit{If a finite continuous group of the $R_n$ is $(n + 2)$-fold transitive, so that under it $n + 2$ points still have no invariant, then this group is certainly primitive. If, on the other hand, an imprimitive finite continuous group of the $R_n$ decomposes this space into an invariant family of $\infty^m$ manifolds $(n - m)$-times extended, it is at most $(m + 2)$-fold transitive, that is, under it $m + 3$ points in any event have an invariant.}

Here we shall still expressly formulate the two propositions:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{16}{2} \textit{If the infinitesimal transformations of a \textup{transitive} group of the $R_n$ are interchangeable by pairs, the group is simply transitive and by a point transformation of the $R_n$ is similar to the group $p_1 \ldots p_n$ of all translations of this space.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{16}{3} \textit{In the $R_n$ there is no infinite group of point transformations in which the group $p_1 \ldots p_n$ of all translations of the $R_n$ would be contained as an invariant subgroup. The largest finite group of the $R_n$ containing the group $p_1 \ldots p_n$ of all translations as an invariant subgroup is the general linear group of this space.}

These two propositions are contained in the considerations made on \mbox{\Go{lie-tg-III-en-S-300}{p.~300}}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{70}

Now we still have to prove the proposition that every $(n + 2)$-fold transitive group of the $R_n$ is exactly $n(n + 2)$-term and can be transferred by a point transformation into the general projective group of this space.

\Folio{302}{Chapter 16}{lie-III-later}{\PrintNumber{302}{302}}
This proposition too is certainly correct for $n = 1$, for in the simply extended manifold, as we know, there are no groups with more than three parameters and every three-term group is similar to the general projective group of this manifold (see \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}). We therefore proceed as in the previous paragraph, that is, we assume that our proposition is correct in every space of $n$ and fewer dimensions, and show that it then holds also in space of $n + 1$ dimensions.

We assume therefore that for $n \geqq 1$ it has been proved in every space of $m < n + 1$ dimensions that all the $(m + 2)$-fold transitive groups of the space in question are similar to the general projective group of this space. Under this assumption we seek all $(n + 3)$-fold transitive groups of the $R_{n+1}$.

If $G$ is a group of the required constitution, it has at least $(n + 1)(n + 3)$ parameters and is certainly primitive. As in the preceding paragraph, we now consider in the neighbourhood of a point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in general position all infinitesimal transformations of $G$ that are of first or higher order in the $x_\nu - x_\nu^0$. We again call the subgroup generated by these infinitesimal transformations $g$. Of $g$ we then know the following: $g$ has at least $(n + 1)(n + 2)$ parameters and is exactly $(n + 2)$-fold transitive. Furthermore it contains in any case certain infinitesimal transformations of second order in the $x_\nu - x_\nu^0$. If, finally, $s > 1$ is the highest order that an infinitesimal transformation occurring in $g$ can have, then all infinitesimal transformations of $s^{\mathrm{th}}$ order:
\[
\mathfrak{X}_j^{(s)} f = \sum_{1}^{n+1}{}^{\nu} \xi_{j\nu}(x_1 \ldots x_{n+1}) \frac{\partial f}{\partial x_\nu} \range{j = 1 \ldots l}
\]
of $g$ are interchangeable by pairs and generate an invariant subgroup of $g$.

Here two cases are now to be distinguished, for the group $\mathfrak{X}_1^{(s)} f \allowbreak{}\ldots \mathfrak{X}_l^{(s)} f$ can be either transitive or intransitive. We must treat these two cases separately.

If the group $\mathfrak{X}_1^{(s)} f \allowbreak{}\ldots \mathfrak{X}_l^{(s)} f$ is transitive, then, as we saw in the previous paragraph, it is simply transitive and similar to the group:
\begin{equation}\tag{1}
\frac{\partial f}{\partial y_1},\ \frac{\partial f}{\partial y_2}, \cdots, \frac{\partial f}{\partial y_{n+1}}
\end{equation}
\Folio{303}{Chapter 16}{lie-III-later}{\PrintNumber{303}{303}}by a point transformation. Moreover, on introducing the variables $y_1 \ldots y_{n+1}$, $g$ is converted into a group $g'$ of linear transformations. But now $g$, and thus also $g'$, has at least $(n + 1)(n + 2)$ parameters, while on the other hand the most general linear transformation of the $R_{n+1}$ depends on exactly $(n + 1)(n + 2)$ parameters. Consequently $g$ and $g'$ must both have exactly $(n + 1)(n + 2)$ parameters and in particular $g'$ must coincide with the general linear group of the $R_{n+1}$.

It can be shown that one is thereby led to a contradiction.

Indeed, the general linear group $g'$ of the $R_{n+1}$ is primitive and transforms the $\infty^n$ line elements through every fixed point in general position in the most general manner. Naturally the same must hold for the group $g$ similar to $g'$, and since $g$ is a subgroup of $G$, $G$ must likewise transform the $\infty^n$ line elements through each point in general position in the most general manner. If we bear in mind, therefore, that $G$ is a finite continuous group and that it contains at least $(n + 1)(n + 3)$ parameters, then we recognize from Vol.~I, Theorem 112, p.~631, that $G$ is exactly $(n + 1)(n + 3)$-term and that for a suitable choice of the variables $x_1 \ldots x_{n+1}$ it coincides with the general projective group of the $R_{n+1}$. But under this choice of the variables $g$ becomes the largest projective group of the $R_{n+1}$ under which a point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in general position remains invariant. Thus $g$ becomes imprimitive, whereas it was to be primitive. This is a contradiction, hence the case where the group $\mathfrak{X}_1^{(s)}f \allowbreak{}\ldots \mathfrak{X}_l^{(s)}f$ discussed above is transitive cannot occur at all here.

Let us now consider the second still possible case, that the group $\mathfrak{X}_1^{(s)}f \allowbreak{}\ldots \mathfrak{X}_l^{(s)}f$ is intransitive.

In this case the group $g$, as we saw already in the preceding paragraph, is imprimitive, and thus decomposes the $R_{n+1}$ into an invariant family of $\infty^m$ manifolds $(n + 1 - m)$-times extended, where $m$ is one of the numbers $1, 2, \ldots n$. But now according to \mbox{\Go{lie-tg-III-en-S-301}{p.~301}}, Proposition 1, a finite continuous group of the $R_{n+1}$ which decomposes space in this way can be at most $(m + 2)$-fold transitive. On the other hand, $g$ is to be exactly $(n + 2)$-fold transitive. Consequently it follows that $m = n$ and that $g$ decomposes the $R_{n+1}$ into an invariant family of $\infty^n$ curves.

In order to determine $g$ more closely, we imagine in place of $x_1 \ldots x_{n+1}$
\Folio{304}{Chapter 16}{lie-III-later}{\PrintNumber{304}{304}}such new variables $y_1 \ldots y_{n+1}$ introduced that the $\infty^n$ curves just mentioned are represented by the equations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-2}{}
\begin{equation}\tag{2}
y_1 = \mathrm{const.}, \ldots, y_n = \mathrm{const.}
\end{equation}
On introducing these new variables $g$ takes the form:
\begin{gather*}
\sum_{1}^{n}{}^{\nu} \eta_{k\nu}(y_1 \ldots y_n) q_\nu + \eta_{k,\, n+1}(y_1 \ldots y_{n+1}) q_{n+1} \\
{\scriptstyle (k = 1, 2 \ldots).}
\end{gather*}
The curves (2) in their turn are transformed under $g$ by the reduced group isomorphic with $g$:
\hypertarget{lie-tg-III-en-Kap-16-Eq-3}{}
\begin{equation}\tag{3}
\sum_{1}^{n}{}^{\nu} \eta_{k\nu}(y_1 \ldots y_n) q_\nu \range{k = 1, 2 \ldots}
\end{equation}
But now since $g$ is $(n + 2)$-fold transitive, it must evidently also transform the $\infty^n$ curves (2) $(n + 2)$-fold transitively. Therefore the group (3) isomorphic with $g$ in the $n$ variables $y_1 \ldots y_n$ must likewise be $(n + 2)$-fold transitive. Under the assumptions made, this group (3) is thus similar by a point transformation of the $R_n$ to the general projective group of this space, that is, with a suitable choice of $y_1 \ldots y_n$ it can take the form:
\[
q_k,\; y_\nu q_k,\; y_\nu \sum_{1}^{n}{}^{\tau} y_\tau q_\tau \range{k, \nu = 1 \ldots n}
\]
The group $g$ itself acquires under this choice of the variables $y$ such a form that it contains first $n(n + 2)$ independent infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-16-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{gathered}
q_k + \alpha_k(y_1 \ldots y_{n+1}) q_{n+1} \\
y_\nu q_k + \beta_{\nu k}(y_1 \ldots y_{n+1}) q_{n+1} \\
y_\nu \sum_{1}^{n}{}^{\tau} y_\tau q_\tau + \gamma_\nu(y_1 \ldots y_{n+1}) q_{n+1} \\
{\scriptstyle (k, \nu = 1 \ldots n)}
\end{gathered}\right.
\end{equation}
and secondly also a certain number, say $h$, of independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-5}{}
\begin{equation}\tag{5}
F_1(y_1 \ldots y_{n+1}) q_{n+1}, \ldots, F_h(y_1 \ldots y_{n+1}) q_{n+1},
\end{equation}
under which each individual one of the $\infty^n$ curves (2) remains invariant. The infinitesimal transformations (5) here generate an $h$-term invariant subgroup of $g$ (see Vol.~I, p.~307, Proposition 5). The number $h$ of these infinitesimal transformations (5) is at least equal to $n + 2$, for the group $g$ must contain at least $(n + 1)(n + 2)$ parameters.

\Folio{305}{Chapter 16}{lie-III-later}{\PrintNumber{305}{305}}
Since the invariant subgroup (5) of $g$ cannot shrink down to the identity substitution, it transforms the points of each straight line (2) in general position at least by a one-term group, and hence it can always be brought (cf. \mbox{\Go{lie-tg-III-en-S-155}{p.~155}}), if one introduces a suitable function of $y_1 \ldots y_{n+1}$ as the new $y_{n+1}$, to one of the three forms:
\hypertarget{lie-tg-III-en-Kap-16-Eq-5p}{}
\begin{gather}
F_1(y_1 \ldots y_n) q_{n+1}, \ldots, F_h(y_1 \ldots y_n) q_{n+1} \tag{5$'$} \\
F_1(y_1 \ldots y_n) q_{n+1}, \ldots, F_{h-1}(y_1 \;.\;.\; y_n) q_{n+1},\; y_{n+1} q_{n+1} \tag{5$''$} \\
q_{n+1},\; y_{n+1} q_{n+1},\; y_{n+1}^2 q_{n+1} \tag{5$'''$}
\end{gather}
without essentially changing the infinitesimal transformations (4) in the process. But the third of these forms can in any case occur only if $n = 1$, for only in this case is the number of terms of the group $(5''')$ equal to $n + 2$, which is indeed the smallest value this number of terms can have.

Now to be able to make use of the results we have obtained about the group $g$ for determining the group $G$, let us recall in what relationship the groups $g$ and $G$ stand.

We arrived at $g$ by keeping fixed in the $(n + 1)$-times extended space of the group $G$ a point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in general position. $g$ is nothing other than the largest continuous subgroup of $G$ under which this point remains invariant. Now our whole purpose is simply to prove that $G$ is similar to the general projective group of the $R_{n+1}$, and this purpose is attained if we succeed in proving that the largest continuous subgroup $g$ of $G$ that leaves the point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ fixed transforms the $\infty^n$ line elements through this point in the most general manner, that is, by an $n(n + 2)$-term group. For if $g$ has this property, then $G$ as a finite continuous group with at least $(n + 1)(n + 3)$ parameters is certainly similar to the general projective group of the $R_{n+1}$ (see Vol.~I, Theorem 112, p.~631).

Let us therefore try whether from the properties of the group $g$ hitherto found one can conclude how this group transforms the $\infty^n$ line elements through the invariant point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$.

It is clear that the $\infty^n$ line elements through the point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ are transformed under $g$ by a group $\mathfrak{g}$ isomorphic to $g$ and that this group $\mathfrak{g}$ is projective.

$\mathfrak{g}$ cannot be holoedrically isomorphic with $g$, for $g$ contains at least $(n + 1)(n + 2)$ parameters, whereas $\mathfrak{g}$, as a projective group of space of $n$ dimensions, contains at most $n(n + 2)$ parameters.
\Folio{306}{Chapter 16}{lie-III-later}{\PrintNumber{306}{306}}Hence $\mathfrak{g}$ is certainly only meroedrically isomorphic with $g$. On the other hand, $\mathfrak{g}$ must not consist solely of interchangeable transformations, nor be an \textit{integrable} group\deutsch{integrable Gruppe} at all (cf. \mbox{\Go{lie-tg-III-en-S-262}{p.~262}}). For if $\mathfrak{g}$ were integrable, it would, according to Vol.~I, p.~589, Proposition 4, leave at rest at least one line element through the point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$. Under $G$ therefore a line element passing through every point in general position would be invariantly linked to that point. But from this it would follow that $G$ leaves a simultaneous system of ordinary differential equations invariant, that is, $G$ would be imprimitive, whereas, as we know, it must be primitive.

On the basis of these remarks we shall now easily arrive at the determination of the number of terms of $\mathfrak{g}$.

According to Vol.~I, p.~305, one can give at once the composition of all groups isomorphic with $g$ as soon as one knows all the invariant subgroups of $g$. Now we saw that by introducing certain new variables $y_1 \ldots y_{n+1}$, $g$ can be brought either to the form (4), $(5')$, or to the form (4), $(5'')$, or finally to the form (4), $(5''')$, though in any event to the last form only if $n$ has the value $1$. We must therefore go through these three possible forms of $g$ in succession and determine the invariant subgroups that occur for each form. Each such invariant subgroup yields the composition of a group isomorphic with $g$ if $g$ can be brought to the form in question. Finally, among the compositions thus found we must exclude all those that are integrable, for $\mathfrak{g}$ must not be integrable. The remaining compositions are the only ones which $\mathfrak{g}$ can possibly have. But in this we must still take account of the fact that $\mathfrak{g}$ can be at most $n(n + 2)$-term.

If $g$ can be brought to the form (4), $(5')$, then as regards the invariant subgroups of $g$ two cases must be distinguished. For each invariant subgroup of the group (4), $(5')$ contains either only infinitesimal transformations of the form $(5')$ or also at least one infinitesimal transformation that cannot be linearly deduced from those of the form $(5')$.

The first case yields only such groups isomorphic with the group (4), $(5')$ as contain at least $n(n + 2)$ parameters. The second case, however, does not come into consideration here at all. For if an invariant subgroup of the group (4), $(5')$ contains even just one infinitesimal transformation of the form:
\Folio{307}{Chapter 16}{lie-III-later}{\PrintNumber{307}{307}}
\hypertarget{lie-tg-III-en-Kap-16-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{aligned}
&\phantom{{}+{}} \sum_{\nu}^{1 \ldots n} a_\nu q_\nu + \sum_{k\nu}^{1 \ldots n} b_{k\nu} y_k q_\nu + {} \\
&{} + \sum_{\nu}^{1 \ldots n} c_\nu y_\nu \sum_{\tau}^{1 \ldots n} y_\tau q_\tau + \varphi(y_1 \ldots y_{n+1}) q_{n+1},
\end{aligned}\right.
\end{equation}
in which the $a_\nu$, $b_{k\nu}$ and $c_\nu$ do not all vanish, then it contains $n(n + 2)$ infinitesimal transformations of the form (4) in all (cf. Vol.~I, p.~560), and therefore yields a group isomorphic with the group (4), $(5')$ whose infinitesimal transformations are interchangeable by pairs. Above, however, we saw that the transformations of $\mathfrak{g}$ must not be interchangeable by pairs.

If, on the other hand, $g$ can be brought to the form (4), $(5'')$, something quite similar follows concerning the invariant subgroups. For if an invariant subgroup of the group (4), $(5'')$ contains only infinitesimal transformations of the form $(5'')$, it yields a group isomorphic with the group (4), $(5'')$ which has at least $n(n + 2)$ parameters. If, on the other hand, an invariant subgroup of the group (4), $(5'')$ contains even just one infinitesimal transformation of the form (6) in which not all the $a_\nu$, $b_{k\nu}$, $c_\nu$ vanish, then it contains $n(n + 2)$ infinitesimal transformations of the form (4) in all and yields a group isomorphic with the group (4), $(5'')$ which at the same time is isomorphic with the group $(5'')$ and consequently is integrable.

We see from this the following: if $g$ can acquire the form (4), $(5')$ or the form (4), $(5'')$, then $\mathfrak{g}$ must contain at least $n(n + 2)$ parameters. Now since $\mathfrak{g}$ cannot contain more than $n(n + 2)$ parameters, in both cases it contains exactly $n(n + 2)$ of them and is the general projective group of the $R_n$.

By the foregoing considerations the question about the number of terms of $\mathfrak{g}$ has been completely settled as soon as $n > 1$. But if $n = 1$, we must still take account of the fact that $g$ can possibly acquire the form (4), $(5''')$, in other words the form:
\hypertarget{lie-tg-III-en-Kap-16-Eq-7}{}
\begin{equation}\tag{7}
q_1,\; y_1 q_1,\; y_1^2 q_1,\; q_2,\; y_2 q_2,\; y_2^2 q_2
\end{equation}

Should this case occur, $\mathfrak{g}$ would have to be isomorphic with the group (7), indeed meroedrically isomorphic, since as a projective group of the simply extended manifold it can be at most three-term. But now the group (7) contains only two invariant subgroups, namely $q_1,\allowbreak{} y_1 q_1,\allowbreak{} y_1^2 q_1$ and $q_2,\allowbreak{} y_2 q_2,\allowbreak{} y_2^2 q_2$. Every group meroedrically isomorphic with (7) which does not reduce to the identity
\Folio{308}{Chapter 16}{lie-III-later}{\PrintNumber{308}{308}}transformation, a possibility indeed excluded for $\mathfrak{g}$, is therefore three-term and equally composed with the group $q_1,\allowbreak{} y_1 q_1,\allowbreak{} y_1^2 q_1$. Herewith it is proved that $\mathfrak{g}$ also in this case is identical with the general projective group of the $R_n$. Incidentally, let it be mentioned that the case considered here, in which $g$ can be brought to the form (7), can never actually occur\EDNote{fn36}{308}{*)}{This follows already from our enumeration of all finite groups of the plane (\mbox{\Go{lie-tg-III-en-S-71}{p.~71}}---\mbox{\Go{lie-tg-III-en-S-73}{p.~73}}).}. But this is irrelevant here, for it is enough for us to know that $\mathfrak{g}$ would have to have the requisite number of terms if the case actually did occur.

Now it has been proved that the group $\mathfrak{g}$ under all circumstances coincides with the general projective group of the $R_n$, hence under the assumptions made $g$ transforms the $\infty^n$ directions through the invariant point $x_1^0 \allowbreak{}\ldots x_{n+1}^0$ in the most general manner. But from this it follows, as we already emphasized on \mbox{\Go{lie-tg-III-en-S-305}{p.~305}}, that $G$ is similar by a point transformation of the $R_{n+1}$ to the general projective group of this space. Thus the proposition we undertook to prove has been proved generally according to \mbox{\Go{lie-tg-III-en-S-302}{p.~302}}.

We state this proposition as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{22} \gesperrt{\textit{If a finite continuous group of $n$-times extended space is $(n + 2)$-fold transitive, so that $n + 2$ points still possess no invariant relative to the group, whereas $n + 3$ points have at least one invariant, then this group is exactly $n(n + 2)$-term and similar by a point transformation of the $R_n$ to the general projective group of this space.}}

In proving the foregoing proposition we made use of Theorem 112 of Vol.~I which relates to finite continuous groups with the greatest possible transitivity in the infinitesimal. It is not without interest that one can reach the goal even without using this theorem, hence that also in the proof of the preceding theorem one can avoid the concept of transitivity in the infinitesimal. For this purpose one would proceed as follows:

One first determines all groups of the form (4), $(5')$; (4), $(5'')$; and (4), $(5''')$ and brings them to certain normal forms by a suitable choice of $y_{n+1}$. The calculations required for this
\Folio{309}{Chapter 16}{lie-III-later}{\PrintNumber{309}{309}}are, as we already mentioned on \mbox{\Go{lie-tg-III-en-S-178}{p.~178}}, not difficult and quite similar to those carried out on \mbox{\Go{lie-tg-III-en-S-155}{p.~155}}---\mbox{\Go{lie-tg-III-en-S-170}{p.~170}}. Once one has determined these groups, one must still ascertain which of them are $(n + 2)$-fold transitive and which of the $(n + 2)$-fold transitive among them are contained in an $(n + 3)$-fold transitive group. This investigation too presents not the least difficulty.

Finally, let it still be mentioned that by similar considerations one can also find all $(n + 1)$-fold transitive groups of the $R_n$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{71}

In \mbox{\Go{lie-tg-III-en-Par-69}{\S~69}} we showed that an upper bound can be given for the transitivity of the finite continuous groups of the $R_n$, for such a group, as it turned out, can be at most $(n + 2)$-fold transitive. In \mbox{\Go{lie-tg-III-en-Par-70}{\S~70}} we then found an upper bound for the number of terms of the $(n + 2)$-fold transitive groups of the $R_n$ by proving that such a group cannot contain more than $n(n + 2)$ parameters. This quite naturally leads us to the question whether one can also give similar upper bounds for the numbers of terms of other categories of groups of the $R_n$.

The number of terms of the transitive groups of the $R_n$, as soon as $n > 1$, has no upper bound, for already in the plane there are transitive groups with arbitrarily many parameters (see \mbox{\Go{lie-tg-III-en-S-71}{p.~71}} ff.). On the other hand, it is very natural to conjecture that such an upper bound exists for the number of terms of the primitive groups of the $R_n$, for we know that every primitive group of the plane contains at most eight parameters and every primitive group of ordinary space at most 15.

Indeed, we shall now show that an upper bound can be given for the number of terms of the primitive groups of the $R_n$.

Let $G$ be a finite continuous \textit{primitive} group of the $R_n$, and let the origin of coordinates be a point in general position relative to this group, as we can assume without restricting generality. In the neighbourhood of the origin of coordinates the group then contains $n$ independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-8}{}
\begin{equation}\tag{8}
p_1 + \cdots,\; p_2 + \cdots,\; \cdots,\; p_n + \cdots
\end{equation}
of order zero in the $x$, furthermore $\lambda_1$ independent infinitesimal transformations of first order from which none of second or higher order can be linearly deduced, and finally, in general, $\lambda_k$ independent infinitesimal transformations of $k^{\mathrm{th}}$ order from which
\Folio{310}{Chapter 16}{lie-III-later}{\PrintNumber{310}{310}}none of $(k + 1)^{\mathrm{th}}$ or higher order can be linearly deduced. Since the group is finite, there exists moreover a finite positive integer $s \geqq 1$ such that the group still contains infinitesimal transformations of $s^{\mathrm{th}}$ order but none of $(s + 1)^{\mathrm{th}}$ or higher order (see Vol.~I, Chap.~11).

Now if we succeed in showing that the number $s$ for no primitive group of the $R_n$ can exceed an upper bound depending only upon the number $n$, it has at the same time been proved that the numbers of terms of the primitive groups of the $R_n$ cannot exceed an upper bound depending only upon the number $n$. For a group of the $R_n$ for which the number $s$ is no greater than the finite positive integer $m$ evidently contains at most as many parameters as the most general entire function of $m^{\mathrm{th}}$ degree in $n$ variables.

To arrive now at such an upper bound for the number $s$, let us first consider the infinitesimal transformations of $s^{\mathrm{th}}$ order:
\hypertarget{lie-tg-III-en-Kap-16-Eq-9}{}
\begin{equation}\tag{9}
X_1^{(s)}f \ldots X_{\lambda_s}^{(s)}f
\end{equation}
of the group. Since we can evidently assume that $s$ is greater than 1, these infinitesimal transformations are interchangeable by pairs and generate a $\lambda_s$-term invariant subgroup of the group:
\hypertarget{lie-tg-III-en-Kap-16-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{array}{lcl}
X_1^{(1)}f & \ldots & X_{\lambda_1}^{(1)}f \\[2pt]
X_1^{(2)}f & \ldots & X_{\lambda_2}^{(2)}f \\[2pt]
\multicolumn{1}{c}{.} & \ldots & \multicolumn{1}{c}{.} \\[2pt]
X_1^{(s-1)}f & \ldots & X_{\lambda_{s-1}}^{(s-1)}f \\[2pt]
X_1^{(s)}f & \ldots & X_{\lambda_s}^{(s)}f,
\end{array}
\right.
\end{equation}
which is generated by all infinitesimal transformations of first through $s^{\mathrm{th}}$ order of $G$ (see Vol.~I, p.~263 and p.~264, Proposition 9).

If the group (9) were transitive, then according to \mbox{\Go{lie-tg-III-en-S-301}{p.~301}}, Proposition 2, it would be simply transitive and similar to the group:
\[
q_1 \ldots q_n
\]
of all translations of the $R_n$. At the same time the group (10), in which (9) is contained as an invariant subgroup, would be converted into a linear group of the $R_n$ when the new variables $y_1 \ldots y_n$ were introduced. From this it would first follow that the group (10) contains at most $n(n + 1)$ parameters and consequently $G$ itself at most $n(n + 2)$ parameters. Moreover, it would follow that $s$ has the value 2. For if $s > 2$, the infinitesimal transformations of $s^{\mathrm{th}}$ and $(s - 1)^{\mathrm{th}}$ order of the group (10) would be
\Folio{311}{Chapter 16}{lie-III-later}{\PrintNumber{311}{311}}interchangeable by pairs, so the group (10) would contain at least one infinitesimal transformation independent of the transformations (9) and interchangeable with all of them. But that is impossible, for in the $R_n$ there is no linear infinitesimal transformation interchangeable with all translations of this space without itself being a translation.

Consequently the case where the group (9) is transitive need not be taken into further account at all.

If the group (9) is intransitive, then among the $\lambda_s$ equations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-11}{}
\begin{equation}\tag{11}
X_1^{(s)}f = 0, \ldots,\; X_{\lambda_s}^{(s)}f = 0
\end{equation}
there are fewer than $n$, say exactly $m$, mutually independent ones. Consequently equations (11) determine an $m$-term complete system, and since the group (9) is invariant in the group (10), this complete system evidently remains invariant under the group (10). Further it is clear that the infinitesimal transformations of $s^{\mathrm{th}}$ and $(s - 1)^{\mathrm{th}}$ order of (10) again generate an invariant subgroup of (10); it follows therefore that the equations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{array}{l @{\;} l @{\,} c @{\;} l @{\;} l}
X_1^{(s)}f & {}= 0, & \ldots, & X_{\lambda_s}^{(s)}f & {}= 0 \\[2pt]
X_1^{(s-1)}f & {}= 0, & \ldots, & X_{\lambda_{s-1}}^{(s-1)}f & {}= 0
\end{array}
\right.
\end{equation}
likewise determine a complete system invariant under the group (10). Now if the complete system (12) also were only $m$-term, so that the equations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-13}{}
\begin{equation}\tag{13}
X_1^{(s-1)}f = 0, \ldots,\; X_{\lambda_{s-1}}^{(s-1)}f = 0
\end{equation}
were all a consequence of equations (11), then the expressions:
\begin{gather*}
(p_\nu + \cdots,\; X_1^{(s)}f) \cdots (p_\nu + \cdots,\; X_{\lambda_s}^{(s)}f) \\
\range{\nu = 1 \ldots n},
\end{gather*}
which evidently can be linearly deduced from the infinitesimal transformations:
\[
X_i^{(s)}f,\quad X_k^{(s-1)}f \range{i = 1 \ldots \lambda_s;\; k = 1 \ldots \lambda_{s-1}}
\]
would all vanish by virtue of (11). The $m$-term complete system (11) would therefore admit not only the infinitesimal transformations (10) but also transformations (8), that is, it would admit the whole group $G$. Consequently the group $G$ would be imprimitive, contrary to our assumption.

If therefore among equations (11) there are exactly $m < n$ mutually independent ones, then among equations (12) there are at least $m + 1$ mutually independent ones.

\Folio{312}{Chapter 16}{lie-III-later}{\PrintNumber{312}{312}}
If the complete system (12) is not yet $n$-term and if $s > 2$, one can proceed still further. For in this case the equations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-14}{}
\begin{equation}\tag{14}
\left\{
\begin{gathered}
X_i^{(s)}f = 0,\quad X_k^{(s-1)}f = 0,\quad X_j^{(s-2)}f = 0 \\
\range{i = 1 \ldots \lambda_s;\; k = 1 \ldots \lambda_{s-1};\; j = 1 \ldots \lambda_{s-2}}
\end{gathered}
\right.
\end{equation}
again determine a complete system that remains invariant under the group (10). Now if equations (14) were all a consequence of (12), then the expressions:
\begin{gather*}
(p_\nu + \cdots,\; X_i^{(s)}f),\quad (p_\nu + \cdots,\; X_k^{(s-1)}f) \\
\range{i = 1 \ldots \lambda_s;\; k = 1 \ldots \lambda_{s-1}}
\end{gather*}
would all have to vanish by virtue of (12). The complete system (12) would therefore remain invariant under the whole group $G$, so $G$ would again be imprimitive, contrary to our assumption. Consequently we can conclude that among equations (14) there is at least one that is not a consequence of (12).

If one continues in this way, one finally finds the following: if the number $s$ belonging to the primitive group $G$ is greater than $n$, then among equations:
\hypertarget{lie-tg-III-en-Kap-16-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{array}{l @{\;} l @{\,} c @{\;} l @{\;} l}
X_1^{(s)}f & {}= 0, & \ldots, & X_{\lambda_s}^{(s)}f & {}= 0 \\[2pt]
X_1^{(s-1)}f & {}= 0, & \ldots, & X_{\lambda_{s-1}}^{(s-1)}f & {}= 0 \\[2pt]
\multicolumn{1}{c}{.} & & \ldots & \multicolumn{1}{c}{.} & \\[2pt]
X_1^{(s-n+1)}f & {}= 0, & \ldots, & X_{\lambda_{s-n+1}}^{(s-n+1)}f & {}= 0
\end{array}
\right.
\end{equation}
there are always $n$ mutually independent ones.

It is now easy to give an upper bound which the number $s$ certainly does not exceed. The bound we have in mind is the value $s = 2n + 1$.

For if $s > 2n + 1$, we would have $2(s - n) - 1 > s$, so according to Vol.~I, p.~264, Proposition 9 the infinitesimal transformations of $(s - n)^{\mathrm{th}}$ and higher order of the group (10) would be interchangeable by pairs and generate a group. Since there exist at least $n + 1$ mutually independent infinitesimal transformations of this sort, this group would be at least $(n + 1)$-term. On the other hand it would have to be transitive because, as was shown above, among equations (15) there would already be exactly $n$ mutually independent ones. But that is impossible, for according to Proposition 2, \mbox{\Go{lie-tg-III-en-S-301}{p.~301}}, a transitive group of the $R_n$ whose transformations are interchangeable by pairs is exactly $n$-term. Consequently $s$ can never be $> 2n + 1$.

\Folio{313}{Chapter 16}{lie-III-later}{\PrintNumber{313}{313}}
We state this result in a theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{23} \gesperrt{\textit{A finite continuous primitive group of the $R_n$ never contains in the neighbourhood of a point $x_1^0 \ldots x_n^0$ in general position infinitesimal transformations whose order in the $x_\nu - x_\nu^0$ is greater than $2n + 1$. The group therefore certainly has no more parameters than the most general entire function of $(2n + 1)^{\textit{th}}$ degree in $n$ variables.}}

One could deduce several other propositions from the developments just carried out. For example, it is easy to see that whenever there are exactly $n - m$ mutually independent equations among equations (11), the number $s$ cannot be greater than $2m + 3$. But we shall be satisfied with \mbox{\Go{lie-tg-III-en-Thm-23}{Theorem~23}}, for this theorem shows at least that the numbers of terms of the primitive groups of the $R_n$ cannot exceed a certain bound, and this is enough for the present. But only for the present, for it is obvious that the upper bound we have given for the numbers of terms in question is still much too high. It is not the true bound even for $n = 1$. With time we shall undoubtedly succeed in giving the true bound for arbitrary $n$ also, and it will then in all probability turn out that a primitive group of the $R_n$ can never contain more than $n(n + 2)$ parameters and that the associated number $s$ is at most equal to 2.

Since we have embarked on making conjectures, another conjecture may be expressed here as well.

We saw that every primitive group of a space of $n \leqq 3$ dimensions can be brought to such a form that its infinitesimal transformations impart to the variables only such increments as are entire rational functions of the variables. It is to be conjectured that this law is not restricted merely to the spaces mentioned but holds in general for spaces of arbitrarily many dimensions. In the case $n = 4$ this conjecture has already been confirmed.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{314}{Chapter 17}{lie-III-later}{\PrintNumber{314}{314}}
\LieKapitel{lie-tg-III-en}{17}{Groups of the $R_n$ with an Invariant Equation of the Form:}{Chapter 17. Groups of the R n with an Invariant Equation of the Form:}
\[
\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0.
\]

If a group of the $R_n$ leaves a differential equation of second degree:
\hypertarget{lie-tg-III-en-Kap-17-Eq-1}{}
\begin{equation}\tag{1}
\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0 \qquad (f_{k\nu} = f_{\nu k})
\end{equation}
with determinant that does not vanish identically invariant, then it evidently has the following property: if one keeps fixed a point $x_1^0 \ldots x_n^0$ in general position, the $\infty^{n-1}$ directions $x_1' : x_2' : \cdots : x_n'$ through this point are transformed by the remaining transformations of the group in such a way that the equation of second degree:
\hypertarget{lie-tg-III-en-Kap-17-Eq-2}{}
\begin{equation}\tag{2}
\sum_{k\nu}^{1\ldots n} f_{k\nu}(x_1^0 \ldots x_n^0)\, x_k' x_\nu' = 0
\end{equation}
remains invariant (cf. Vol.~I, Chap.~28). Here the determinant:
\[
\sum \pm f_{11}(x^0) \ldots f_{nn}(x^0)
\]
naturally has a value different from zero.

In the present chapter we shall investigate a certain category of groups of this kind. Namely, we shall determine all continuous groups of point transformations of the $R_n$ that leave invariant a differential equation of the form (1) and at the same time are so constituted that the $\infty^{n-1}$ directions $x_1' : \cdots : x_n'$ through every fixed point $x_1^0 \ldots x_n^0$ in general position are transformed in as general a manner as possible, that is, in as general a manner as the invariance of equation (2) permits\EDNote{fn37}{314}{*)}{The problem here designated was first posed and settled by \gesperrt{Lie}, specifically by the route explained in what follows (see Arch. for Math. og Naturvid. Vol.~X, pp.~389 ff., Kristiania 1885). We shall discuss later the connection of this problem with \gesperrt{Riemann}'s famous proposition on differential expressions of the second degree.}. We shall see that for $n > 2$ all continuous groups of this constitution are finite and can be brought to certain simple normal forms.

\Folio{315}{Chapter 17}{lie-III-later}{\PrintNumber{315}{315}}
The first part of this result, namely the proposition that the groups in question are all finite, is a special case of a general proposition that we shall deduce in the concluding paragraph of the chapter. For in \mbox{\Go{lie-tg-III-en-Par-77}{\S~77}} we show that in general every continuous group of point transformations of the $R_n$ that leaves an equation homogeneous in the $dx_\nu$ of the form:
\[
F(x_1 \ldots x_n,\; dx_1 \ldots dx_n) = 0
\]
invariant generally depends on only a finite number of parameters as soon as the equation is nonlinear in the $dx_\nu$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{72}

We therefore now seek first all continuous groups of the $R_n$ that leave an equation of the form (1) invariant and have the properties indicated above.

For simplicity we assume as usual that $x_1 = x_2 = \cdots = x_n = 0$ is a point in general position. Besides this, however, we shall further assume that equation (2) belonging to the point $x_1^0 = \cdots = x_n^0 = 0$ has the simple form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-3}{}
\begin{equation}\tag{3}
x_1^{\prime 2} + \cdots + x_n^{\prime 2} = 0
\end{equation}
We can realize this assumption by introducing, by a linear homogeneous transformation:
\hypertarget{lie-tg-III-en-Kap-17-Eq-4}{}
\begin{equation}\tag{4}
\overline{x}_k = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu \range{k = 1 \ldots n}
\end{equation}
in place of the $x_k$ the new variables $\overline{x}_k$. The $x_k'$ are then replaced by the quantities:
\[
\overline{x}_k' = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu' \range{k = 1 \ldots n},
\]
hence by a suitable choice of transformation (4) we can always arrange that the equation:
\[
\sum_{k\nu}^{1 \ldots n} f_{\nu k}(0 \ldots 0)\, x_k' x_\nu' = 0
\]
takes the form (3).

According to Vol.~I, Theorem 109, p.~603, each of the groups sought associates to the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ a certain linear homogeneous group in the variables $x_1' \ldots x_n'$, and this linear group indicates the manner in which the $\infty^{n-1}$ directions $x_1' : \cdots : x_n'$ through the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ are transformed as soon as the point in question is kept fixed. First of all, therefore, we must
\Folio{316}{Chapter 17}{lie-III-later}{\PrintNumber{316}{316}}investigate what linear homogeneous groups can occur in the present case.

The most general linear homogeneous group under which equation (3) remains invariant is generated by the $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-5}{}
\begin{equation}\tag{5}
x_\nu' p_k' - x_k' p_\nu', \quad x_1' p_1' + \cdots + x_n' p_n' \range{\nu, k = 1 \ldots n}
\end{equation}
Among its infinitesimal transformations there is one, and only one, under which all the $\infty^{n-1}$ directions $x_1' : \cdots : x_n'$ remain at rest. Consequently it is clear that the group mentioned transforms the $\infty^{n-1}$ directions through the point $x_1 = \cdots = x_n = 0$ by an $\frac{n(n - 1)}{1 \mathbin{.} 2}$-term group.

Now the linear homogeneous group associated to the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ is to be so constituted that it leaves equation (3) invariant and at the same time transforms the directions $x_1' : \cdots : x_n'$ in as general a manner as possible, that is, by an $\frac{n(n - 1)}{1 \mathbin{.} 2}$-term group. Consequently two cases are conceivable: either the linear homogeneous group in question is identical with the group (5), or it is an $\frac{n(n - 1)}{1 \mathbin{.} 2}$-term subgroup of (5).

In the second case the linear homogeneous group associated to the point $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ must naturally not contain the infinitesimal transformation $x_1' p_1' + \cdots + x_n' p_n'$. Hence it is generated by $\frac{n(n - 1)}{1 \mathbin{.} 2}$ independent infinitesimal transformations of the form:
\begin{gather*}
x_\nu' p_k' - x_k' p_\nu' + a_{\nu k}(x_1' p_1' + \cdots + x_n' p_n') \\
{\scriptstyle (k, \nu = 1 \ldots n)}
\end{gather*}
where $a_{\nu k} = - a_{k\nu}$ denotes a constant. If $n > 2$, one recognizes at once by combination that all the $a_{\nu k}$ vanish. If on the other hand $n = 2$, the constant $a_{1,2}$ need not vanish, but can have any arbitrary value. In other respects too a very essential difference exists between $n = 2$ and $n > 2$. For whereas with $n > 2$ all groups of the $R_n$ of the constitution here required are finite, with $n = 2$ there are also infinite groups satisfying our requirement.

We shall therefore exclude the case $n = 2$ for the present, but in a special paragraph we shall also set up the finite continuous groups falling under this case. We can do so very easily, since we have already determined all finite continuous groups of the plane (see \mbox{\Go{lie-tg-III-en-Kap-4}{Chap.~4}}). By contrast, we shall
\Folio{317}{Chapter 17}{lie-III-later}{\PrintNumber{317}{317}}become acquainted with the infinite continuous groups occurring in the case $n = 2$ only later, when we set up all infinite continuous groups of the plane.

If we assume $n$ greater than $2$, as we shall do from now on until further notice, then according to what precedes there are only two linear homogeneous groups that can be associated with the point $x_1 = \cdots = x_n = 0$, namely first the group:
\hypertarget{lie-tg-III-en-Kap-17-Eq-6}{}
\begin{equation}\tag{6}
x_\nu' p_k' - x_k' p_\nu' \range{\nu, k = 1 \ldots n}
\end{equation}
and secondly the group:
\begin{equation}\tag{5}
x_\nu' p_k' - x_k' p_\nu', \quad x_1' p_1' + \cdots + x_n' p_n' \range{\nu, k = 1 \ldots n}.
\end{equation}
Accordingly we can now assert the following regarding the constitution of the groups sought:

Each of these groups contains either exactly $\frac{n(n - 1)}{1 \mathbin{.} 2}$ or exactly $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ such independent infinitesimal transformations of first order in $x_1 \cdots x_n$ from which no infinitesimal transformation of second or higher order can be linearly deduced. In both cases $\frac{n(n - 1)}{1 \mathbin{.} 2}$ infinitesimal transformations of first order of the form:
\[
x_k p_\nu - x_\nu p_k + \cdots = S_{k\nu} \range{\nu, k = 1 \ldots n;\; k < \nu}
\]
occur, in the first case these alone, but in the second case the infinitesimal transformation:
\[
x_1 p_1 + \cdots + x_n p_n + \cdots = U
\]
is added as well. The terms left out here are each of second or still higher order in $x_1 \ldots x_n$.

Since $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$ is a point in general position, in any event there also occurs an infinitesimal transformation of order zero in $x_1 \ldots x_n$, say:
\[
\lambda_1 p_1 + \cdots + \lambda_n p_n + \cdots,
\]
where of course the $\lambda_1 \allowbreak{}\ldots \lambda_n$ must not all vanish and where the terms left out are of first or higher order in $x_1 \ldots x_n$. However, by combination with the $S_{ik}$ one recognizes quite easily that $n$ independent infinitesimal transformations of order zero of the form:
\[
p_\nu + \cdots = P_\nu \range{\nu = 1 \ldots n}
\]
occur. Hence according to Vol.~I, p.~217, Proposition 5, all the groups sought are without exception transitive.

We are now clear about the infinitesimal transformations of order zero and of first
\Folio{318}{Chapter 17}{lie-III-later}{\PrintNumber{318}{318}}order which can occur. It remains to investigate what form the infinitesimal transformations of second and higher order, if any occur, have.

If one of the groups sought contains the infinitesimal transformation of second order:
\[
W = \sum_{\tau k j}^{1 \ldots n} b_{\tau k j} x_\tau x_k p_j + \cdots \qquad (b_{\tau k j} = b_{k \tau j})
\]
then it must also contain the transformation of first order:
\hypertarget{lie-tg-III-en-Kap-17-Eq-7}{}
\begin{equation}\tag{7}
(P_\nu W) = 2 \sum_{k j}^{1 \ldots n} b_{\nu k j} x_k p_j + \cdots
\end{equation}
Consequently the terms of first order in (7) must either be linearly deducible from the terms of first order of the $S_{ik}$ alone or from the terms of first order of the transformations $S_{ik}$ and $U$. From this it follows that relations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-8}{}
\begin{equation}\tag{8}
b_{\nu k j} + b_{\nu j k} = 0 \range{k \neq j}
\end{equation}
must hold and besides these ones of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-9}{}
\begin{equation}\tag{9}
b_{\nu k k} = b_{\nu\nu\nu},
\end{equation}
where of course the coefficients $b_{\nu k k}$ all vanish if $U$ does not occur in the group.

If the numbers $\nu, k, j$ are all three distinct from one another, then by interchanging the indices it follows from (8):
\begin{align*}
b_{\nu k j} &= - b_{\nu j k} = - b_{j \nu k} = b_{j k \nu} = \\
&= \phantom{-} b_{k j \nu} = - b_{k \nu j} = - b_{\nu k j},
\end{align*}
thus $b_{\nu k j} = 0$. Consequently the only coefficients among the $b_{\nu k j}$ that need not vanish are those with at least two equal indices, namely:
\[
b_{\nu k k},\; b_{k \nu k},\; b_{k k \nu}.
\]
Here as we know $b_{\nu k k} = b_{k \nu k}$, and moreover by virtue of (8) and (9) the equations:
\[
b_{k k \nu} = - b_{k \nu k} = - b_{\nu k k} = - b_{\nu\nu\nu} \range{\nu \neq k},
\]
hold, so that now all the possibly nonvanishing coefficients $b_{\nu k j}$ are expressed by the $b_{\nu\nu\nu}$.

If the group sought does not contain the transformation $U$, then by what precedes all $b_{\nu\nu\nu} = 0$, and consequently all the $b_{\nu k j}$ vanish. In this case the group contains no infinitesimal transformation at all
\Folio{319}{Chapter 17}{lie-III-later}{\PrintNumber{319}{319}}of second order in the $x$ nor any of higher order, that is, it contains only the
\[
n + \frac{n(n - 1)}{1 \mathbin{.} 2} = \frac{n(n + 1)}{1 \mathbin{.} 2}
\]
independent infinitesimal transformations $P_\nu, S_{\nu k}$.

If, on the other hand, $U$ occurs in the group, infinitesimal transformations of second order can occur, and every such transformation has the form:
\[
\sum_{1}^{n}{}^{\nu} b_\nu \Bigl\{ 2 x_\nu \sum_{1}^{n}{}^{k} x_k p_k - \sum_{1}^{n}{}^{k} x_k^2 \mathbin{.} p_\nu \Bigr\} + \cdots = \sum_{1}^{n}{}^{\nu} b_\nu v_\nu + \cdots,
\]
where the terms left out are of third and higher order in $x_1 \ldots x_n$. But now if $\tau, k, j$ are three different numbers, one obtains:
\begin{align*}
&\Bigl(S_{\tau k},\; \sum_{1}^{n}{}^{\nu} b_\nu v_\nu + \cdots\Bigr) = b_k v_\tau - b_\tau v_k + \cdots, \\
&(S_{k j},\; b_k v_\tau - b_\tau v_k + \cdots) = b_\tau v_j + \cdots,
\end{align*}
If therefore any one of the required groups contains an infinitesimal transformation of second order at all, then all the $n$ transformations:
\[
V_\nu = 2 x_\nu \sum_{1}^{n}{}^{k} x_k p_k - \sum_{1}^{n}{}^{k} x_k^2 \mathbin{.} p_\nu + \cdots \range{\nu = 1 \ldots n}
\]
occur in it. In every other infinitesimal transformation of second order belonging to the group, the terms of second order can be linearly deduced from the terms of second order of $V_1 \ldots V_n$.

By combination of $V_1 \ldots V_n$ in pairs, no infinitesimal transformations of third order result, for the terms of third order in the series expansion of $(V_\nu V_k)$ vanish identically. Nevertheless it would be conceivable that infinitesimal transformations of third order also occur in one of the groups sought.

Let:
\[
\sum_{1}^{n}{}^{\nu} \xi_\nu^{(3)} p_\nu + \cdots
\]
be such an infinitesimal transformation of third order, and let $\xi_1^{(3)} \allowbreak{}\ldots \xi_n^{(3)}$ be the terms of third order present in it. By combination with $p_\tau + \cdots$ an infinitesimal transformation of second order results that likewise belongs to the group. Consequently the $\xi_\nu^{(3)}$ must satisfy a condition of the form:
\Folio{320}{Chapter 17}{lie-III-later}{\PrintNumber{320}{320}}\[
\sum_{1}^{n}{}^{\nu} \frac{\partial \xi_\nu^{(3)}}{\partial x_\tau}\, p_\nu = \sum_{1}^{n}{}^{k} \alpha_{\tau k} \Bigl\{ 2 x_k \sum_{1}^{n}{}^{\nu} x_\nu p_\nu - \sum_{1}^{n}{}^{\nu} x_\nu^2 p_k \Bigr\}
\]
If we differentiate this equation with respect to $x_j$, we obtain:
\[
\sum_{1}^{n}{}^{\nu} \frac{\partial^2 \xi_\nu^{(3)}}{\partial x_\tau \partial x_j}\, p_\nu = 2 \sum_{1}^{n}{}^{k} \alpha_{\tau k}(x_k p_j - x_j p_k) + 2 \alpha_{\tau j} \sum_{1}^{n}{}^{\nu} x_\nu p_\nu;
\]
If we interchange $\tau$ and $j$, which we shall assume to be different from one another, nothing may change, so it follows:
\[
\alpha_{\tau k} = \alpha_{j k} = 0 \quad {\scriptstyle(k \neq \tau, j)}, \qquad \alpha_{\tau\tau} + \alpha_{j j} = 0
\]
That is, all the coefficients $\alpha$ vanish without exception, for $\tau$ and $j$ can be replaced by any two of the numbers $1 \ldots n$.

It is hereby proved that all differential quotients of the $\xi_\nu^{(3)}$ vanish. Therefore, by virtue of the relation:
\[
\sum_{1}^{n}{}^{\tau} x_\tau \frac{\partial \xi_\nu^{(3)}}{\partial x_\tau} = 3 \xi_\nu^{(3)}
\]
the $\xi_\nu^{(3)}$ themselves vanish as well. In short, the groups sought never contain infinitesimal transformations of third order, nor any of higher order.

If we collect the results thus far, we can say:

\textit{If a continuous group of $n$-times extended space $(n > 2)$ leaves a differential equation of the form:}
\begin{equation}\tag{1}
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0
\end{equation}
\textit{with nonvanishing determinant invariant, and if in addition it is so constituted that the directions through every fixed point in general position are transformed in as general a manner as possible, then one can always arrange by a suitable choice of the variables $x_1 \ldots x_n$ that the group contains the following infinitesimal transformations in the neighbourhood of the point $x_1 = 0,\allowbreak{} \allowbreak{}\ldots x_n = 0$ in general position:}

\textit{\textup{Firstly} $n$ independent infinitesimal transformations of order zero of the form:}
\[
P_\nu = p_\nu + \cdots \range{\nu = 1 \ldots n},
\]

\textit{\textup{Secondly} either $\frac{n(n - 1)}{1 \mathbin{.} 2}$ infinitesimal transformations of the form:}
\[
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots \range{k, \nu = 1 \ldots n;\; k < \nu}
\]
\textit{or $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ such ones of the form:}
\Folio{321}{Chapter 17}{lie-III-later}{\PrintNumber{321}{321}}
\begin{gather*}
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots, \quad U = x_1 p_1 + \cdots + x_n p_n + \cdots \\
\range{k, \nu = 1 \ldots n; \; k < \nu}.
\end{gather*}

\textit{If the first of these two cases occurs, the group contains no infinitesimal transformation of second or higher order. If, on the other hand, the second case occurs, the group either contains no infinitesimal transformations of second order, or it contains exactly $n$ independent ones of the form:}
\[
V_\nu = 2 x_\nu \sum_{1}^{n}{}^{k} x_k p_k - \sum_{1}^{n}{}^{k} x_k^2 \mathbin{.} p_\nu + \cdots \range{\nu = 1 \ldots n}.
\]
\textit{Infinitesimal transformations of third or still higher order cannot occur here either.}

Incidentally the restriction that in $S_{k\nu}$ the $k$ is always to be $< \nu$ may also be dropped, only then one must always set $S_{\nu k} = - S_{k\nu}$ and hence $S_{kk} = 0$, which we shall do in what follows.

From what was said above it follows that only three different cases are to be distinguished: every group of the constitution required is generated by either $n + \frac{n(n - 1)}{1 \mathbin{.} 2}$ or $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ or $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1 + n$ independent infinitesimal transformations. \textit{Consequently, as soon as $n > 2$, there certainly exists no \textup{infinite} continuous group satisfying our requirements.} This in itself is already a noteworthy result.

We shall now treat individually the three cases to which we have been led.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{73}

First we seek all groups that are generated by exactly $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ independent infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-10}{}
\begin{equation}\tag{10}
\left\{
\begin{gathered}
P_\mu = p_\mu + \cdots, \quad U = \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots \\
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots \\
\range{\mu, k, \nu = 1 \ldots n; \; S_{k\nu} + S_{\nu k} = 0}
\end{gathered}
\right.
\end{equation}

Between the $S_{k\nu}$ and $U$ there evidently hold relations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
(S_{k\nu} U) = 0, \quad (S_{k\nu} S_{j\mu}) = \varepsilon_{\nu j} S_{k\mu} - \varepsilon_{\nu\mu} S_{kj} - \varepsilon_{kj} S_{\nu\mu} + \varepsilon_{k\mu} S_{\nu j} \\
\range{k, \nu, j, \mu = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
where $\varepsilon_{\nu j}$ has the value $1$ for $\nu = j$ and the value $0$ for $\nu \neq j$. Further we have:
\Folio{322}{Chapter 17}{lie-III-later}{\PrintNumber{322}{322}}\[
(P_\mu U) = P_\mu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \alpha_{k\nu}^{(\mu)} S_{k\nu},
\]
hence, if we introduce the right-hand side as the new $P_\mu$:
\hypertarget{lie-tg-III-en-Kap-17-Eq-12}{}
\begin{equation}\tag{12}
(P_\mu U) = P_\mu \range{\mu = 1 \ldots n}.
\end{equation}

In order now to determine the coefficients $\beta_{k\nu}$ and $\beta$ in the equation:
\[
(P_\mu S_{j\tau}) = \varepsilon_{\mu j} P_\tau - \varepsilon_{\mu\tau} P_j + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \beta_{k\nu} S_{k\nu} + \beta U
\]
we form the identity:
\[
\bigl((P_\mu S_{j\tau}) U\bigr) + \bigl((S_{j\tau} U) P_\mu\bigr) + \bigl((U P_\mu) S_{j\tau}\bigr) = 0,
\]
which by virtue of (11) and (12) takes the form:
\[
\bigl((P_\mu S_{j\tau}) U\bigr) = (P_\mu S_{j\tau})
\]
Consequently all the $\beta_{k\nu}, \beta$ are equal to zero and we have simply:
\hypertarget{lie-tg-III-en-Kap-17-Eq-13}{}
\begin{equation}\tag{13}
(P_\mu S_{j\tau}) = \varepsilon_{\mu j} P_\tau - \varepsilon_{\mu\tau} P_j \range{\mu, j, \tau = 1 \ldots n}.
\end{equation}

Now we still have to calculate the expressions:
\[
(P_\mu P_j) = \sum_{1}^{n}{}^{\nu} \gamma_\nu P_\nu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \gamma_{k\nu} S_{k\nu} + \gamma U
\]
For this purpose we form the identity:
\[
\bigl((P_\mu P_j) U\bigr) + \bigl((P_j U) P_\mu\bigr) + \bigl((U P_\mu) P_j\bigr) = 0
\]
or:
\[
\bigl((P_\mu P_j) U\bigr) = 2(P_\mu P_j)
\]
and thus find:
\hypertarget{lie-tg-III-en-Kap-17-Eq-14}{}
\begin{equation}\tag{14}
(P_\mu P_j) = 0 \range{\mu, j = 1 \ldots n}.
\end{equation}

It has hereby been proved that every group of the form (10) contains $\frac{n(n + 1)}{1 \mathbin{.} 2} + 1$ infinitesimal transformations $P_\mu, S_{k\nu}, U$ connected by relations (11) $\ldots$ (14), hence by exactly the same relations as the infinitesimal transformations of the group:
\hypertarget{lie-tg-III-en-Kap-17-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{gathered}
p_\mu, \quad x_k p_\nu - x_\nu p_k, \quad \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
\range{\mu, k, \nu = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
which consists of the Euclidean movements and the similitudes of the $R_n$. On the basis of Theorem 110, p.~614 of Vol.~I, we can therefore conclude that every group of the form (10) is similar to the group (15) by a point transformation of the space $x_1 \ldots x_n$.

Incidentally, we could have obtained the same result even without the calculations just
\Folio{323}{Chapter 17}{lie-III-later}{\PrintNumber{323}{323}}carried out. For since among the infinitesimal transformations (10) there occurs one of the form:
\[
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots
\]
we could have applied Theorem 111, Vol.~I, p.~618 without further ado.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{74}

Now we seek all groups generated by exactly $n + \frac{n(n - 1)}{1 \mathbin{.} 2} + 1 + n$ infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
P_\mu = p_\mu + \cdots, \quad U = \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots \\
S_{k\nu} = x_k p_\nu - x_\nu p_k + \cdots \\
V_\mu = 2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 + \cdots \\
\range{\mu, k, \nu = 1 \ldots n; \; S_{k\nu} + S_{\nu k} = 0}
\end{gathered}
\right.
\end{equation}

Between the $V_\mu$ and the $S_{k\nu}$ and $U$ there evidently hold relations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
(V_\mu V_k) = 0, \quad (U V_\mu) = V_\mu, \quad (S_{jk} V_\mu) = \varepsilon_{k\mu} V_j - \varepsilon_{j\mu} V_k \\
\range{\mu, k, j = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
Further we have:
\[
(U S_{k\nu}) = \alpha_{k\nu 1} V_1 + \cdots + \alpha_{k\nu n} V_n,
\]
hence if we introduce $S_{k\nu} - \alpha_{k\nu 1} V_1 - \cdots - \alpha_{k\nu n} V_n$ as the new $S_{k\nu}$:
\hypertarget{lie-tg-III-en-Kap-17-Eq-18}{}
\begin{equation}\tag{18}
(U S_{k\nu}) = 0 \range{k, \nu = \ldots n}.
\end{equation}

In order to determine the coefficients $\beta_\tau$ in the equations:
\[
(S_{kj} S_{\mu\nu}) = \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{j\nu} S_{k\mu} - \varepsilon_{k\mu} S_{j\nu} + \varepsilon_{k\nu} S_{j\mu} + \sum_{1}^{n}{}^{\tau} \beta_\tau V_\tau
\]
we form the identity:
\[
\bigl((S_{kj} S_{\mu\nu}) U\bigr) + \bigl((S_{\mu\nu} U) S_{kj}\bigr) + \bigl((U S_{kj}) S_{\mu\nu}\bigr) = 0,
\]
whose second and third terms become zero. We find that all the $\beta_\tau$ are zero, and thus have simply:
\hypertarget{lie-tg-III-en-Kap-17-Eq-19}{}
\begin{equation}\tag{19}
\left\{
\begin{gathered}
(S_{kj} S_{\mu\nu}) = \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{j\nu} S_{k\mu} - \varepsilon_{k\mu} S_{j\nu} + \varepsilon_{k\nu} S_{j\mu} \\
\range{k, j, \mu, \nu = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}

Now we still have to normalize the $P_\mu$ in such a way that the remaining relations take as simple a form as possible.

\Folio{324}{Chapter 17}{lie-III-later}{\PrintNumber{324}{324}}
We have:
\[
(P_\mu U) = P_\mu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \gamma_{k\nu} S_{k\nu} + \gamma U + \sum_{1}^{n}{}^{\tau} \gamma_\tau V_\tau,
\]
hence if we introduce:
\[
P_\mu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{\nu} \gamma_{k\nu} S_{k\nu} + \gamma U + \tfrac{1}{2} \sum_{1}^{n}{}^{\tau} \gamma_\tau V_\tau
\]
as the new $P_\mu$, we obtain:
\hypertarget{lie-tg-III-en-Kap-17-Eq-20}{}
\begin{equation}\tag{20}
(P_\mu U) = P_\mu \range{\mu = 1 \ldots n}.
\end{equation}
Further we form the identity:
\[
\bigl((P_k S_{\mu\nu}) U\bigr) + \bigl((S_{\mu\nu} U) P_k\bigr) + \bigl((U P_k) S_{\mu\nu}\bigr) = 0,
\]
which by virtue of (18) and (20) reduces to:
\[
\bigl((P_k S_{\mu\nu}) U\bigr) = (P_k S_{\mu\nu})
\]
from it follows immediately:
\hypertarget{lie-tg-III-en-Kap-17-Eq-21}{}
\begin{equation}\tag{21}
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu \range{k, \mu, \nu = 1 \ldots n}.
\end{equation}
In the same way the identity:
\[
\bigl((P_k V_\nu) U\bigr) + \bigl((V_\nu U) P_k\bigr) + \bigl((U P_k) V_\nu\bigr) = 0,
\]
whose last two terms cancel, yields the relation:
\hypertarget{lie-tg-III-en-Kap-17-Eq-22}{}
\begin{equation}\tag{22}
(P_k V_\nu) = 2 \varepsilon_{k\nu} U + 2 S_{\nu k} \range{k, \nu = 1 \ldots n}
\end{equation}
Finally, the identity:
\[
\bigl((P_k P_\nu) U\bigr) + (P_\nu P_k) - (P_k P_\nu) = 0,
\]
shows that the equations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-23}{}
\begin{equation}\tag{23}
(P_k P_\nu) = 0 \range{k, \nu = 1 \ldots n}
\end{equation}
hold.

Every group of the form (16) consequently contains $\frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}$ infinitesimal transformations $P_\mu,\allowbreak{} S_{k\nu},\allowbreak{} U,\allowbreak{} V_j$ which stand in the relationships (17) $\ldots$ (23). But the infinitesimal transformations of the group:
\hypertarget{lie-tg-III-en-Kap-17-Eq-24}{}
\begin{equation}\tag{24}
\left\{
\begin{gathered}
p_\mu, \quad x_k p_\nu - x_\nu p_k, \quad \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
2 x_j \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_j \sum_{1}^{n}{}^{\tau} x_\tau^2,
\end{gathered}
\right.
\end{equation}
stand in exactly the same relationships. Hence from Theorem 110 on p.~614 of Vol.~I which was already used above, it follows that every group of the form (16) is similar to the group (24) by a point transformation of the space $x_1 \ldots x_n$.

\Folio{325}{Chapter 17}{lie-III-later}{\PrintNumber{325}{325}}
Had we wished to make use of Theorem 111, Vol.~I, p.~618, we should have arrived at this result without any calculation.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{75}

Finally we still have to determine all groups generated by exactly $n + \frac{n(n - 1)}{1 \mathbin{.} 2}$ independent infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-25}{}
\begin{equation}\tag{25}
\left\{
\begin{gathered}
\begin{aligned}
P_\nu &= p_\nu + \cdots \\
S_{k\nu} &= x_k p_\nu - x_\nu p_k + \cdots
\end{aligned} \\
\range{k, \nu = 1 \ldots n; \; S_{k\nu} + S_{\nu k} = 0}
\end{gathered}
\right.
\end{equation}
\EDNote{fn38}{325}{*)}{In treating this case (in the Norwegian Archive, Vol.~X, pp.~399 ff., 1885), \gesperrt{Lie} found himself obliged to distinguish between even and odd $n$. Soon afterwards (1886), \gesperrt{Engel} found that this distinction is unnecessary and can be avoided by the route followed in the text, a route that \gesperrt{Lie} then also used in his seminar lectures at the University of Leipzig. More recently \gesperrt{Killing} has also settled the problem without introducing the distinction between even and odd $n$, but strangely enough he makes no mention at all of \gesperrt{Lie's} much older solution of the problem (see Crelles Journal, Vol.~109, pp.~179 ff., 1892). \,---\, In the cited paper Mr.~\gesperrt{Killing} gives three justifications of \gesperrt{Riemann}'s theory of the foundations of geometry. These three treatments are, however, very little original, since they rely on \gesperrt{Lipschitz}'s investigations and on \gesperrt{Lie}'s investigations to a still greater extent. Mr.~\gesperrt{Killing}'s treatment of the \gesperrt{Riemann-Helmholtz} problem contains several gross errors. \,---\, Incidentally we shall not leave unmentioned that the following calculations lead to the determination of all groups of the form (25) also for $n = 2$.}. The number $n$ is assumed to be $> 2$.

It is clear at once that between the $S_{k\nu}$ there hold relations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-26}{}
\begin{equation}\tag{26}
\left\{
\begin{gathered}
(S_{jk} S_{\mu\nu}) = \varepsilon_{k\mu} S_{j\nu} - \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{k\nu} S_{j\mu} + \varepsilon_{j\nu} S_{k\mu} \\
\range{j, k, \mu, \nu = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
where $\varepsilon_{k\mu}$ vanishes or is equal to one, according as $k$ and $\mu$ are different or equal. Among these relations we note the following in particular:
\hypertarget{lie-tg-III-en-Kap-17-Eq-26p}{}
\begin{equation}\tag{26$'$}
(S_{1k} S_{1,2}) = S_{2k}, \quad (S_{2k} S_{1,2}) = - S_{1k}, \quad (S_{1k} S_{k2}) = S_{1,2},
\end{equation}
where $k$ must naturally be greater than $2$. Moreover it should be observed that $S_{jk}$, combined with two different $S$, always yields different results, unless the result is zero each time.

Our aim must now be to bring to as simple a form as possible the relations by which each $P_\nu$ is linked with the $S_{jk}$ and with the other $P_\nu$. We shall achieve this by
\Folio{326}{Chapter 17}{lie-III-later}{\PrintNumber{326}{326}}normalizing the $P_\nu$ in a suitable manner, that is, by introducing in place of each $P_\nu$ a suitable expression of the form:
\[
P_\nu + \sum_{\mu\tau}^{1 \ldots n} h_{\nu\mu\tau} S_{\mu\tau} \quad (h_{\nu\mu\tau} + h_{\nu\tau\mu} = 0)
\]
as the new $P_\nu$ (cf. Vol.~I, p.~610).

Relations of the form:
\begin{align*}
(P_1 S_{12}) &= \phantom{-} P_2 + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} \alpha_{kj} S_{kj} \\
(P_2 S_{12}) &= - P_1 - \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} \beta_{kj} S_{kj};
\end{align*}
hold. If in these we introduce:
\begin{align*}
P_1 &+ \beta_{1,2} S_{1,2} + \sum_{3}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} \beta_{kj} S_{kj} \\
P_2 &+ \alpha_{1,2} S_{1,2} + \sum_{3}^{n-1}{}^{j} \sum_{k+1}^{n}{}^{j} \alpha_{kj} S_{kj}
\end{align*}
as the new $P_1$ and $P_2$, we obtain:
\begin{align*}
(P_1 S_{1,2}) &= \phantom{-} P_2 + \sum_{3}^{n}{}^{j} \{\alpha_{1j} S_{1j} + \alpha_{2j} S_{2j}\} \\
(P_2 S_{1,2}) &= - P_1 - \sum_{3}^{n}{}^{j} \{\beta_{1j} S_{1j} + \beta_{2j} S_{2j}\}.
\end{align*}
To achieve a still greater simplification, we set:
\begin{align*}
P_1' &= P_1 + \sum_{3}^{n}{}^{j} \{\lambda_{1j} S_{1j} + \lambda_{2j} S_{2j}\} \\
P_2' &= P_2 + \sum_{3}^{n}{}^{j} \{\mu_{1j} S_{1j} + \mu_{2j} S_{2j}\}
\end{align*}
and obtain:
\begin{align*}
(P_1' S_{1,2}) &= \phantom{-} P_2' + \sum_{3}^{n}{}^{j} \{(\alpha_{1j} - \lambda_{2j} - \mu_{1j}) S_{1j} +{} \\
&\phantom{= \phantom{-} P_2' + \sum_{3}^{n}{}^{j} \{} + (\alpha_{2j} + \lambda_{1j} - \mu_{2j}) S_{2j}\} \\
(P_2' S_{1,2}) &= - P_1' - \sum_{3}^{n}{}^{j} \{(\beta_{1j} - \lambda_{1j} + \mu_{2j}) S_{1j} +{} \\
&\phantom{= - P_1' - \sum_{3}^{n}{}^{j} \{} + (\beta_{2j} - \lambda_{2j} - \mu_{1j}) S_{2j}\}.
\end{align*}
\Folio{327}{Chapter 17}{lie-III-later}{\PrintNumber{327}{327}}Evidently we cannot make all the coefficients vanish here. We therefore choose the $\lambda$ and $\mu$ in such a way that the equations:
\[
\lambda_{2j} + \mu_{1j} = \alpha_{1j}, \quad \mu_{2j} - \lambda_{1j} = \alpha_{2j} \range{j = 3 \ldots n}
\]
are satisfied. In this way at least we obtain $(P'_1 S_{1,2}) = P'_2$. If now we leave out the primes and imagine furthermore $P_3 \ldots P_n$ determined by equations $(P_1 S_{1k}) = P_k$, then we have the relations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{aligned}
(P_1 S_{1,2}) &= P_2, \quad (P_1 S_{1k}) = P_k \range{k = 3 \ldots n} \\
(P_2 S_{1,2}) &= - P_1 - \sum_{3}^{n}{}^{j} (\beta'_{1j} S_{1j} + \beta'_{2j} S_{2j}).
\end{aligned}\right.
\end{equation}

By the procedure applied all the $P$ have been normalized to such an extent that only $2(n - 2)$ arbitrary parameters are still at our disposal. Namely, if we set:
\[
\overline{P}_1 = P_1 + \sum_{3}^{n}{}^{j} (\varrho_{1j} S_{1j} + \varrho_{2j} S_{2j})
\]
and therefore in accordance with relations (27):
\begin{gather*}
\begin{aligned}
\overline{P}_2 &= (\overline{P}_1 S_{1,2}) = P_2 - \sum_{3}^{n}{}^{j} (\varrho_{2j} S_{1j} - \varrho_{1j} S_{2j}) \\
\overline{P}_k &= (\overline{P}_1 S_{1k}) = P_k + \varrho_{2k} S_{1,2} + \sum_{3}^{n}{}^{j} \varrho_{1j} S_{kj}
\end{aligned} \\
\range{k = 3 \ldots n},
\end{gather*}
we obtain:
\[
(\overline{P}_2 S_{1,2}) = - \overline{P}_1 - \sum_{3}^{n}{}^{j} (\beta'_{1j} S_{1j} + \beta'_{2j} S_{2j}),
\]
that is, equations (27) retain their form upon introducing $\overline{P}_1 \allowbreak{}\ldots \overline{P}_n$ whatever values the parameters $\varrho_{1j}$, $\varrho_{2j}$ may have.

To make use of the $\varrho_{1j}$, we use the $n - 2$ equations:
\[
(P_1 S_{2k}) = \sum_{1}^{n-1}{}^{i} \sum_{i+1}^{n}{}^{j} \alpha_{ij}^{(k)} S_{ij} \range{k > 2},
\]
from which it follows:
\[
(\overline{P}_1 S_{2k}) = (P_1 S_{2k}) - \varrho_{1k} S_{1,2} + \sum_{3}^{n}{}^{j} \varrho_{2j} S_{kj};
\]
by setting $\varrho_{1k} = \alpha_{1,2}^{(k)}$ we arrange for the $n - 2$ expressions $(\overline{P}_1 S_{2k})$ to become free of $S_{1,2}$.

\Folio{328}{Chapter 17}{lie-III-later}{\PrintNumber{328}{328}}
The $\varrho_{2k}$ are less readily utilized. If $n > 3$, we can indeed use them to simplify the expressions $(\overline{P}_1 S_{2k})$, but if $n = 3$, this cannot be done. For in this case we have:
\[
(\overline{P}_1 S_{2,3}) = (P_1 S_{2,3}) - \varrho_{1,3} S_{1,2},
\]
thus the expression $(\overline{P}_1 S_{2,3})$ does not depend on $\varrho_{2,3}$ at all. Indeed, one can even easily convince oneself that for $n = 3$ all nine expressions $(\overline{P}_k S_{\mu\nu})$ become free of $\varrho_{2,3}$. Therefore, if we wish to settle the case $n = 3$ at the same time as the case $n > 3$, we must use the $\varrho_{2j}$ for the simplification of the $(P_k P_\nu)$ instead of the simplification of the $(\overline{P}_k S_{\mu\nu})$.

A relation of the form:
\[
(P_1 P_2) = \sum_{1}^{n}{}^{\nu} a_\nu P_\nu + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} b_{kj} S_{kj};
\]
holds. On introducing the $\overline{P}$ it takes the form:
\[
(P_1 \overline{P}_2) = \sum_{1}^{n}{}^{\nu} a_\nu \overline{P}_\nu - 2 \sum_{3}^{n}{}^{j} \varrho_{2j} \overline{P}_j + \sum_{1}^{n-1}{}^{k} \sum_{k+1}^{n}{}^{j} b'_{kj} S_{kj},
\]
thus by a suitable choice of the $\varrho_{2j}$ we can arrange that $(\overline{P}_1 \overline{P}_2)$ becomes free of $\overline{P}_3 \allowbreak{}\ldots \overline{P}_n$. For this it is quite immaterial whether $n = 3$ or $> 3$.

Having disposed of all the available parameters in this manner, we omit the marks over the $P_\nu$. Between $P_1 \ldots P_n$ and $S_{1,2},\allowbreak{} S_{1,3},\allowbreak{} \allowbreak{}\ldots S_{1n}$ we then have relations (27), and moreover we know that all the $(P_1 S_{2k})$ $(k > 2)$ are free of $S_{1,2}$ and that $(P_1 P_2)$ in any event does not contain $P_3 \ldots P_n$. Since all the $P_\nu$ have been completely normalized, we must now obtain the remaining relations between the $\frac{n(n+1)}{1 \mathbin{.} 2}$ infinitesimal transformations $P_\nu, S_{kj}$ by forming Jacobi identities.

First we form for $k > 2$ the two identities:
\hypertarget{lie-tg-III-en-Kap-17-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{aligned}
&\bigl((P_1 S_{2k}) S_{1,2}\bigr) + P_k - (P_2 S_{2k}) = 0 \\
&\bigl((P_2 S_{1k}) S_{1,2}\bigr) - (P_2 S_{2k}) + P_k + {} \\
&\qquad\qquad\qquad {} + \sum_{3}^{n}{}^{j} \beta'_{1j} S_{kj} + \beta'_{2k} S_{1,2}.
\end{aligned}\right.
\end{equation}
Of these the first shows that $(P_2 S_{2k})$ has the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-29}{}
\begin{equation}\tag{29}
(P_2 S_{2k}) = P_k + \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{1j} + \gamma_{2j} S_{2j}),
\end{equation}
\Folio{329}{Chapter 17}{lie-III-later}{\PrintNumber{329}{329}}for the expression $\bigl((P_1 S_{2k}) S_{12}\bigr)$ is free of the $P_\nu$ and contains at most such $S_{\mu\nu}$ for which one index is equal to 1 or to 2, whereas it does not contain $S_{1,2}$. Since the same holds of the expression $\bigl((P_2 S_{1k}) S_{1,2}\bigr)$, the second of identities (28) shows that all the $\beta'_{2k}$ are zero and that in the case $n > 3$ at the same time all the $\beta'_{1j}$ vanish. Consequently the expression for $(P_2 S_{1,2})$ has the simple form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-27p}{}
\begin{equation}\tag{27'}
(P_2 S_{1,2}) = - P_1 - \beta S_{1,3},
\end{equation}
where $\beta$ is in any case equal to zero when $n > 3$, and at the same time relations (28) take the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-28p}{}
\begin{equation}\tag{28'}
\bigl((P_1 S_{2k}) S_{1,2}\bigr) = \bigl((P_2 S_{1k}) S_{1,2}\bigr) = (P_2 S_{2k}) - P_k.
\end{equation}

To determine the $\gamma_{1j}$ and $\gamma_{2j}$, we form the two identities between $P_1, S_{1k}, S_{1,2}$ and between $P_2, S_{2k}, S_{1,2}$. They read:
\hypertarget{lie-tg-III-en-Kap-17-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{aligned}
&(P_k S_{1,2}) - (P_1 S_{2k}) - (P_2 S_{1k}) = 0 \\
&\bigl((P_2 S_{2k}) S_{1,2}\bigr) + (P_2 S_{1k}) + (P_1 S_{2k}) - \beta \mathbin{.} \varepsilon_{k3} S_{1,2} = 0.
\end{aligned}\right.
\end{equation}
Now, in consequence of (29):
\[
\bigl((P_2 S_{2k}) S_{1,2}\bigr) = (P_k S_{1,2}) + \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{2j} - \gamma_{2j} S_{1j}),
\]
thus it follows from (30):
\begin{align*}
(P_k S_{1,2}) &= (P_1 S_{2k}) + (P_2 S_{1k}) \\
&= \frac{1}{2} \beta \mathbin{.} \varepsilon_{k3} S_{1,2} + \frac{1}{2} \sum_{3}^{n}{}^{j} (\gamma_{2j} S_{1j} - \gamma_{1j} S_{2j}).
\end{align*}
From this follows:
\[
\bigl((P_1 S_{2k}) S_{1,2}\bigr) + \bigl((P_2 S_{1k}) S_{1,2}\bigr) = \frac{1}{2} \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{1j} + \gamma_{2j} S_{2j}),
\]
But according to $(28')$ and (29) the left-hand side of this equation has the value:
\[
2(P_2 S_{2k}) - 2 P_k = 2 \sum_{3}^{n}{}^{j} (\gamma_{1j} S_{1j} + \gamma_{2j} S_{2j}),
\]
Hence the $\gamma_{1j}$ and $\gamma_{2j}$ all vanish and we have:
\hypertarget{lie-tg-III-en-Kap-17-Eq-31}{}
\begin{equation}\tag{31}
\left\{\begin{gathered}
(P_2 S_{2k}) = P_k \\
(P_1 S_{2k}) + (P_2 S_{1k}) = (P_k S_{1,2}) = \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} \\
\range{k > 2}.
\end{gathered}\right.
\end{equation}

Now we form the following identities:
\hypertarget{lie-tg-III-en-Kap-17-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{aligned}
&\bigl((P_k S_{1k}) S_{1,2}\bigr) - (P_k S_{2k}) + \frac{1}{2} \beta \varepsilon_{k3} S_{2k} = 0 \\
&\bigl((P_k S_{2k}) S_{1,2}\bigr) + (P_k S_{1k}) - \frac{1}{2} \beta \varepsilon_{k3} S_{1k} = 0
\end{aligned}\right.
\end{equation}
\Folio{330}{Chapter 17}{lie-III-later}{\PrintNumber{330}{330}}
\hypertarget{lie-tg-III-en-Kap-17-Eq-33}{}
\begin{equation}\tag{33}
\left\{\begin{aligned}
&\bigl((P_1 S_{2k}) S_{1k}\bigr) - P_2 &&{} - (P_k S_{2k}) = 0 \\
&\bigl((P_2 S_{1k}) S_{2k}\bigr) - P_1 - \beta S_{1,3} &&{} - (P_k S_{1k}) = 0
\end{aligned}\right.
\end{equation}
\hypertarget{lie-tg-III-en-Kap-17-Eq-34}{}
\begin{equation}\tag{34}
\bigl((P_k S_{1k}) S_{2k}\bigr) + \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} - \bigl((P_k S_{2k}) S_{1k}\bigr) = 0,
\end{equation}
in which $k > 2$ is of course assumed.

From the first of identities (32) it follows that $(P_k S_{2k})$ has the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-35}{}
\begin{equation}\tag{35}
(P_k S_{2k}) = - P_2 + \sum_{3}^{n}{}^{j} (h_{1j}^{(k)} S_{1j} + h_{2j}^{(k)} S_{2j}),
\end{equation}
Here, however, $h_{2k}^{(k)}$ is in any event equal to zero. Namely, since $(P_1 S_{2k})$ is free of $S_{1,2}$, $\bigl((P_1 S_{2k}) S_{1k}\bigr)$ is free of $S_{2k}$. Consequently the first of identities (33) shows that $(P_k S_{2k})$ too does not contain $S_{2k}$.

If the value of $(P_k S_{2k})$ is inserted into the second of identities (32), we obtain:
\hypertarget{lie-tg-III-en-Kap-17-Eq-36}{}
\begin{equation}\tag{36}
\left\{\begin{aligned}
(P_k S_{1k}) &= - P_1 - \beta S_{1,3} + \frac{1}{2} \beta \varepsilon_{k3} S_{1k} + {} \\
&\qquad\qquad {} + \sum_{3}^{n}{}^{j} (h_{2j}^{(k)} S_{1j} - h_{1j}^{(k)} S_{2j});
\end{aligned}\right.
\end{equation}
If finally the values of $(P_k S_{1k})$ and $(P_k S_{2k})$ are inserted in (34), the result is:
\begin{gather*}
- (P_1 S_{2k}) + \beta \varepsilon_{k3} S_{1,2} - \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj} + {} \\
{} + \frac{1}{2} \beta \varepsilon_{k3} S_{1,2} + (P_2 S_{1k}) - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj} = 0,
\end{gather*}
for $h_{2k}^{(k)}$ is equal to zero. Thus we find:
\[
(P_1 S_{2k}) - (P_2 S_{1k}) = \beta \varepsilon_{k3} S_{1,2} - 2 \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj},
\]
hence making use of (31):
\[
(P_1 S_{2k}) = \frac{3}{4} \beta \varepsilon_{k3} S_{1,2} - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj};
\]
but since $(P_1 S_{2k})$ is free of $S_{1,2}$, even in the case $n = 3$, $\beta$ must vanish also in the case $n = 3$, and we obtain:
\hypertarget{lie-tg-III-en-Kap-17-Eq-37}{}
\begin{equation}\tag{37}
\left\{\begin{aligned}
&(P_1 S_{2k}) = - (P_2 S_{1k}) = - \sum_{3}^{n}{}^{j} h_{1j}^{(k)} S_{kj} \\
&(P_2 S_{12}) = - P_{1j}, \quad (P_k S_{12}) = 0 \range{k > 3}.
\end{aligned}\right.
\end{equation}
From (33) we also obtain:
\Folio{331}{Chapter 17}{lie-III-later}{\PrintNumber{331}{331}}
\begin{align*}
(P_k S_{1k}) &= - P_1 - \sum_{1}^{n}{}^{j} (1 - \varepsilon_{kj}) h_{1j}^{(k)} S_{2j} \\
(P_k S_{2k}) &= - P_2 + \sum_{1}^{n}{}^{j} (1 - \varepsilon_{kj}) h_{1j}^{(k)} S_{1j},
\end{align*}
which when compared with (35) and (36) shows that all the $h_{2j}^{(k)}$ and all the $h_{1k}^{(k)}$ vanish.

That all the $h_{1j}^{(k)}$ in which $k$ and $j$ have different values are also zero is not difficult to prove. This is of course necessary only for $n > 3$.

To give the proof we form the identities:
\begin{gather*}
\bigl((P_1 S_{2k}) S_{2\mu}\bigr) + (P_1 S_{k\mu}) - \bigl((P_1 S_{2\mu}) S_{2k}\bigr) = 0 \\
\bigl((P_2 S_{1k}) S_{1\mu}\bigr) + (P_2 S_{k\mu}) - \bigl((P_2 S_{1\mu}) S_{1k}\bigr) = 0,
\end{gather*}
in which $k$ and $\mu$ denote two numbers distinct from one another, both greater than 2. We find:
\begin{align*}
(P_1 S_{k\mu}) &= h_{1\mu}^{(k)} S_{2k} - h_{1k}^{(\mu)} S_{2\mu} \\
(P_2 S_{k\mu}) &= h_{1k}^{(\mu)} S_{1\mu} - h_{1\mu}^{(k)} S_{1k}
\end{align*}
and insert these values into the identity between $P_1, P_2, S_{k\mu}$, which, taking account of (27) and (31), yields:
\[
\bigl((P_1 P_2) S_{k\mu}\bigr) + 2 h_{1\mu}^{(k)} P_k - 2 h_{1k}^{(u)} P_\mu = 0;
\]
but since $(P_1 P_2)$ is free of $P_3 \ldots P_n$, the expression $\bigl((P_1 P_2) S_{k\mu}\bigr)$ contains no terms at all with $P_1 \ldots P_n$. Hence we obtain:
\[
h_{1\mu}^{(k)} = h_{1k}^{(\mu)} = 0.
\]
Consequently we really do have all $h_{1j}^{(k)} = 0$, that is, there hold relations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-38}{}
\begin{equation}\tag{38}
\left\{\begin{gathered}
(P_1 S_{1,2}) = \phantom{-} P_2, \quad (P_1 S_{1k}) = P_k, \quad (P_1 S_{2k}) = 0 \\
(P_2 S_{1,2}) = - P_1, \quad (P_2 S_{2k}) = P_k, \quad (P_2 S_{1k}) = 0 \\
(P_1 S_{k\mu}) = (P_2 S_{k\mu}) = (P_k S_{1,2}) = 0 \\
(P_k S_{1k}) = - P_1, \quad (P_k S_{2k}) = - P_2 \\
\range{k, \mu > 2;\; k \neq \mu}.
\end{gathered}\right.
\end{equation}

For the case $n = 3$ all relations between one $P_\nu$ and one $S_{k\mu}$ are already contained herein. To obtain all these relations also for $n > 3$, we form the identities:
\begin{alignat*}{3}
&\bigl((P_1 S_{1k}) S_{\mu\nu}\bigr) &&{} + 0     &&{} + 0 = 0 \\
&\bigl((P_1 S_{1k}) S_{k\nu}\bigr)   &&{} - P_\nu &&{} + 0 = 0,
\end{alignat*}
\Folio{332}{Chapter 17}{lie-III-later}{\PrintNumber{332}{332}}in which $k, \mu, \nu$ denote any three numbers different from one another and from 1. By virtue of (38), from this we obtain:
\[
(P_k S_{\mu\nu}) = 0, \quad (P_k S_{k\nu}) = P_\nu.
\]
All the desired relations have thus been determined for $n > 3$ also. Evidently the single equation:
\hypertarget{lie-tg-III-en-Kap-17-Eq-39}{}
\begin{equation}\tag{39}
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu \range{k, \mu, \nu = 1 \ldots n}
\end{equation}
sums them up.

Now we still have only to calculate the expressions $(P_k P_\nu)$.

The identity:
\[
\bigl((P_1 P_2) S_{1,2}\bigr) + 0 + 0 = 0
\]
shows that $(P_1 P_2)$ is also free of $P_1$ and $P_2$, so that it contains no $P$ at all. At the same time it is clear that in $(P_1 P_2)$ no $S_{kj}$ with an index 1 or 2 can occur, with the sole exception of $S_{1,2}$. If therefore $n = 3$, we have $(P_1 P_2) = a S_{1,2}$.

If $n > 3$, we form the identity:
\[
\bigl((P_1 P_2) S_{\mu\nu}\bigr) = 0 \range{\mu, \nu > 2;\; \mu \neq \nu}.
\]
If $n > 4$, it would immediately follow from this that $(P_1 P_2) = a S_{1,2}$. In the case $n = 4$, however, it follows merely that
\hypertarget{lie-tg-III-en-Kap-17-Eq-40}{}
\begin{equation}\tag{40}
(P_1 P_2) = a S_{1,2} + b S_{3,4}
\end{equation}
must hold. All possible cases are therefore combined in this equation, if we only bear in mind that $b$ is always zero for $n = 3$ and $n > 4$.

From the identities:
\begin{gather*}
\bigl((P_1 P_2) S_{1,3}\bigr) + (P_2 P_3) = 0 \\
\bigl((P_1 P_2) S_{2,3}\bigr) + (P_3 P_1) = 0
\end{gather*}
it now follows:
\begin{align*}
(P_2 P_3) &= a S_{2,3} + b S_{1,4} \\
(P_3 P_1) &= a S_{3,1} + b S_{2,4}
\end{align*}
and consequently:
\[
0 = \bigl((P_1 P_2) P_3\bigr) + \bigl((P_2 P_3) P_1\bigr) + \bigl((P_3 P_1) P_2\bigr) = - 3 b P_4,
\]
that is, $b$ vanishes also for $n = 4$.

Hence $(P_1 P_2) = a S_{1,2}$. Finally, the identities:
\begin{gather*}
\bigl((P_1 P_2) S_{2k}\bigr) - (P_1 P_k) = 0 \\
\bigl((P_k P_1) S_{1\nu}\bigr) - (P_k P_\nu) = 0,
\end{gather*}
show that the equations:
\[
(P_1 P_k) = a S_{1k}, \quad (P_k P_\nu) = a S_{k\nu}
\]
hold. In the equations:
\Folio{333}{Chapter 17}{lie-III-later}{\PrintNumber{333}{333}}
\hypertarget{lie-tg-III-en-Kap-17-Eq-41}{}
\begin{equation}\tag{41}
(P_k P_\nu) = a S_{k\nu} \range{k, \nu = 1 \ldots n}
\end{equation}
therefore all relations between every two of the $P_\nu$ are contained.

The quantity $a$ can vanish, but it need not do so.

If $a = 0$, then the $\frac{n(n + 1)}{1 \mathbin{.} 2}$ infinitesimal transformations $P_\nu, P_{k\mu}$
are connected by the simple relations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-42}{}
\begin{equation}\tag{42}
\begin{gathered}
\left\{
\begin{gathered}
(S_{jk} S_{\mu\nu}) = \varepsilon_{k\mu} S_{j\nu} - \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{k\nu} S_{j\mu} + \varepsilon_{j\nu} S_{k\mu} \\
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu, \quad (P_k P_\nu) = 0
\end{gathered}
\right. \\
\range{j, k, \mu, \nu = 1 \ldots n}
\end{gathered}
\end{equation}
hence by exactly the same relations as the infinitesimal transformations of the group:
\hypertarget{lie-tg-III-en-Kap-17-Eq-43}{}
\begin{equation}\tag{43}
p_\nu,\; x_k p_\nu - x_\nu p_k \range{\nu, k = 1 \ldots n}
\end{equation}
of all Euclidean movements of the $R_n$. According to Theorem 110 on p.~614 of Vol.~I, in this case therefore the group $P_\nu, S_{k\mu}$ is similar to the group (43) by a point transformation of the space $x_1 \ldots x_n$.

If on the other hand $a \neq 0$, we introduce $\frac{1}{\sqrt{a}} P_\nu$ as the new $P_\nu$ and then have between the $\frac{n(n + 1)}{1 \mathbin{.} 2}$ infinitesimal transformations $P_\nu, S_{k\mu}$ the relations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{gathered}
(S_{jk} S_{\mu\nu}) = \varepsilon_{k\mu} S_{j\nu} - \varepsilon_{j\mu} S_{k\nu} - \varepsilon_{k\nu} S_{j\mu} + \varepsilon_{j\nu} S_{k\mu} \\
(P_k S_{\mu\nu}) = \varepsilon_{k\mu} P_\nu - \varepsilon_{k\nu} P_\mu, \quad (P_k P_\nu) = S_{k\nu} \\
\range{j, k, \mu, \nu = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
But precisely the same relations hold between the infinitesimal transformations of a group already mentioned on \mbox{\Go{lie-tg-III-en-S-289}{p.~289}}, namely between the $\frac{n(n + 1)}{1 \mathbin{.} 2}$ independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-45}{}
\begin{equation}\tag{45}
p_\nu - x_\nu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_k p_\nu - x_\nu p_k \range{k, \nu = 1 \ldots n},
\end{equation}
of the largest continuous projective group of the $R_n$ under which the $(n - 1)$-times extended manifold of second degree:
\hypertarget{lie-tg-III-en-Kap-17-Eq-46}{}
\begin{equation}\tag{46}
x_1^2 + \cdots + x_n^2 = 1
\end{equation}
remains invariant. According to the theorem used above, therefore, for $a \neq 0$ the group $P_k, S_{\mu\nu}$ is similar to the group (45) by a point transformation of the space $x_1 \ldots x_n$.

Herewith the problem posed at the beginning of the chapter is completely settled for $n > 2$. We can therefore state the theorem:

\par\Needspace{4\baselineskip}
\Folio{334}{Chapter 17}{lie-III-later}{\PrintNumber{334}{334}}
\LieTheorem{lie-tg-III-en}{24} \gesperrt{\textit{If a continuous group of a space $x_1 \ldots x_n$ of more than two dimensions leaves a differential equation of second degree:}}
\[
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0
\]
\gesperrt{\textit{invariant, whose determinant does not vanish identically, and if moreover it transforms the directions through each fixed point in general position in as general a manner as possible, that is, by an exactly $\frac{n(n - 1)}{1 \mathbin{.} 2}$-term group, then this group is always finite and has either $\frac{n(n + 1)}{1 \mathbin{.} 2}$ or $\frac{n(n + 1)}{1 \mathbin{.} 2} + 1$ or $\frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}$ parameters. In the first case it is similar by a point transformation of the space $x_1 \ldots x_n$ either to the group:}}
\hypertarget{lie-tg-III-en-Kap-17-Eq-I}{}
\begin{equation}\tag{I}
\boxed{p_k,\; x_\mu p_\nu - x_\nu p_\mu \range{k, \mu, \nu = 1 \ldots n}}
\end{equation}
\gesperrt{\textit{or to the group:}}
\hypertarget{lie-tg-III-en-Kap-17-Eq-II}{}
\begin{equation}\tag{II}
\boxed{\begin{gathered}
p_k - x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau,\; x_\mu p_\nu - x_\nu p_\mu \\[-2pt]
{\scriptstyle (k, \mu, \nu = 1 \ldots n)}
\end{gathered}}
\end{equation}
\gesperrt{\textit{in the second case it is similar to the group:}}
\hypertarget{lie-tg-III-en-Kap-17-Eq-III}{}
\begin{equation}\tag{III}
\boxed{\begin{gathered}
p_k,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\[-2pt]
{\scriptstyle (k, \mu, \nu = 1 \ldots n)}
\end{gathered}}
\end{equation}
\gesperrt{\textit{in the third to the group:}}
\hypertarget{lie-tg-III-en-Kap-17-Eq-IV}{}
\begin{equation}\tag{IV}
\boxed{\begin{gathered}
p_k,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
2 x_k \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_k \sum_{1}^{n}{}^{\tau} x_\tau^2 \\[-2pt]
{\scriptstyle (k, \mu, \nu = 1 \ldots n)}
\end{gathered}}
\end{equation}
\gesperrt{\textit{and in each case likewise by a point transformation of the space $x_1 \ldots x_n$.}}

\Folio{335}{Chapter 17}{lie-III-later}{\PrintNumber{335}{335}}
Evidently each of the groups (I) \ldots{} (IV) is primitive. For if one keeps fixed the point in general position $x_1 = 0,\allowbreak{} \ldots,\allowbreak{} x_n = 0$, then each time in the space of the $\infty^{n-1}$ directions $x_1' : \cdots : x_n'$ through this point only the manifold of second degree $x_1'^2 + \cdots + x_n'^2 = 0$ remains invariant, whereas no plane manifold of directions does so. Now since our theorem has been proved for $n > 2$ and hence in particular also for $n = 3$, the preceding developments yield at the same time a new foundation for certain results of \mbox{\Go{lie-tg-III-en-Kap-7}{Chapter~7}} (cf. \mbox{\Go{lie-tg-III-en-S-122}{p.~122}} and \mbox{\Go{lie-tg-III-en-S-126}{p.~126}}---\mbox{\Go{lie-tg-III-en-S-137}{p.~137}}).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{76}

We now turn to the case hitherto excluded, $n = 2$, but as announced earlier, we shall be satisfied with setting up all finite continuous groups of the $R_2$ that possess the properties here required.

The problem then is to set up in two variables $x_1, x_2$ all finite continuous groups leaving invariant an equation of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-47}{}
\begin{equation}\tag{47}
\alpha(x_1, x_2)\, dx_1^2 + 2 \beta(x_1, x_2)\, dx_1 dx_2 + \gamma(x_1, x_2)\, dx_2^2 = 0
\end{equation}
with non-identically vanishing determinant $\beta^2 - \alpha\gamma$ and which also transform the $\infty^1$ directions $dx_1 : dx_2$ through each fixed point in general position in as general a manner as possible.

If we keep fixed a point $x_1^0, x_2^0$ in general position, then evidently among the $\infty^1$ directions $dx_1 : dx_2$ through this point those two in any case remain at rest that are determined by the equation:
\[
\alpha(x_1^0, x_2^0)\, dx_1^2 + 2 \beta(x_1^0, x_2^0)\, dx_1 dx_2 + \gamma(x_1^0, x_2^0)\, dx_2^2 = 0
\]
If therefore these $\infty^1$ directions are to be transformed in as general a manner as possible, they must necessarily be transformed by a one-term group. On the other hand, it follows from the invariance of the two directions just defined that each of the groups sought leaves invariant two different families of $\infty^1$ curves each of the plane $x_1, x_2$ (see \mbox{\Go{lie-tg-III-en-S-60}{p.~60}}). Now since we know all finite continuous groups of the plane leaving invariant two different families of $\infty^1$ curves each (see \mbox{\Go{lie-tg-III-en-S-73}{p.~73}}), we need only seek among these all those under which the $\infty^1$ directions through each fixed point in general position are transformed by an exactly one-term group.

In this manner it follows that every finite continuous
\Folio{336}{Chapter 17}{lie-III-later}{\PrintNumber{336}{336}}group of the plane of the constitution here required can take one of the following forms with an appropriate choice of the variables:
\hypertarget{lie-tg-III-en-Kap-17-Eq-48}{}
\begin{align}
&p_1,\; p_2,\; x_1 p_1 + c x_2 p_2 \range{c \neq 1} \tag{48} \\
&p_1,\; p_2,\; x_1 p_1,\; x_2 p_2 \tag{49} \\
&p_1 + p_2,\; x_1 p_1 + x_2 p_2,\; x_1^2 p_1 + x_2^2 p_2 \tag{50} \\
&p_1,\; x_1 p_1,\; x_1^2 p_1;\; p_1,\; x_1 p_1 \tag{51} \\
&p_1,\; p_2,\; x_1 p_1,\; x_1^2 p_1;\; p_1,\; p_2,\; x_1 p_1,\; x_2 p_2,\; x_1^2 p_1 \tag{52} \\
&p_1,\; p_2,\; x_1 p_1,\; x_2 p_2,\; x_1^2 p_1,\; x_2^2 p_2. \tag{53}
\end{align}
Whereas therefore for $n > 2$ there are only four different types of such groups, for $n = 2$ we obtain eight types, of which two are intransitive and one contains an essential parameter.

We leave aside the groups (51) and (52), since for $n > 2$ there are no groups corresponding to them. The remaining groups can, however, be brought to forms in which the analogy with spaces of more than two dimensions clearly emerges. Indeed, the group (50) (cf. \mbox{\Go{lie-tg-III-en-S-76}{p.~76}} and \mbox{\Go{lie-tg-III-en-S-88}{p.~88}}) is similar by a point transformation of the plane $x_1, x_2$ to the three-term projective group:
\hypertarget{lie-tg-III-en-Kap-17-Eq-50p}{}
\begin{equation}\tag{50$'$}
\left\{
\begin{gathered}
p_1 - x_1(x_1 p_1 + x_2 p_2), \quad p_2 - x_2(x_1 p_1 + x_2 p_2) \\
x_1 p_2 - x_2 p_1
\end{gathered}
\right.
\end{equation}
of the conic section:
\[
x_1^2 + x_2^2 - 1 = 0.
\]
On the other hand, the groups (48), (49) and (53) are converted by the point transformation:
\hypertarget{lie-tg-III-en-Kap-17-Eq-54}{}
\begin{equation}\tag{54}
x_1 = x_1' + i x_2', \quad x_2 = x_1' - i x_2'
\end{equation}
in succession into the groups:
\hypertarget{lie-tg-III-en-Kap-17-Eq-48p}{}
\begin{gather}
p_1',\; p_2',\; x_1' p_2' - x_2' p_1' + c'(x_1' p_1' + x_2' p_2') \tag{48$'$} \\
p_1',\; p_2',\; x_1' p_2' - x_2' p_1',\; x_1' p_1' + x_2' p_2' \tag{49$'$} \\
\left\{
\begin{aligned}
&p_1',\; p_2',\; x_1' p_2' - x_2' p_1',\; x_1' p_1' + x_2' p_2' \\
&2 x_1'(x_1' p_1' + x_2' p_2') - p_1'(x_1'^2 + x_2'^2) \\
&2 x_2'(x_1' p_1' + x_2' p_2') - p_2'(x_1'^2 + x_2'),
\end{aligned}
\right. \tag{53$'$}
\end{gather}
where $c'$ is defined by the equation:
\[
c' = \frac{i(1 + c)}{1 - c} \range{c \neq 1}
\]
and can therefore assume any finite value.

As one sees, the groups (50$'$), (49$'$), (53$'$) correspond exactly
\Folio{337}{Chapter 17}{lie-III-later}{\PrintNumber{337}{337}}to those found earlier for $n > 2$. The group (48$'$), however, has an analogue for $n > 2$ only when $c'$ vanishes.

\ParHead{lie-tg-III-en}{77}{\EDMark{fn39}{*)}}\PrintNote{fn39}{337\,*)}{Since the developments of the later chapters are entirely independent of those of \mbox{\Go{lie-tg-III-en-Par-77}{\S~77}}, the reader may skip this paragraph at first.}

We have seen that there exist no infinite, but only finite continuous groups which leave invariant an equation of the form:
\begin{equation}\tag{1}
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0
\end{equation}
with nonvanishing determinant and transform the $\infty^{n-1}$ line elements through each fixed point in general position in as general a manner as possible. But this by no means proves that every continuous group leaving invariant an equation (1) with nonvanishing determinant is finite. A special investigation is still needed if one wishes to establish whether this is the case. Instead of carrying out this investigation for equations of the form (1) alone, however, as was announced above on \mbox{\Go{lie-tg-III-en-S-315}{p.~315}}, we would rather consider at once an arbitrary equation homogeneous in the $dx_\nu$:
\begin{equation}\tag{54}
\Omega(x_1 \ldots x_n,\; dx_1 \ldots dx_n) = 0
\end{equation}
We shall see that the largest continuous group of point transformations under which such an equation remains invariant is always finite under certain assumptions.

If equation (54) were linear in the $dx_\nu$, hence a Pfaffian equation, it would certainly admit an infinite continuous group of point transformations. We must therefore exclude at the outset the case where equation (54) is linear. Moreover, we can assume without restricting generality that equation (54), considered as an equation in the $dx_\nu$, is irreducible, so that it does not decompose into several equations for $dx_1 \ldots dx_n$. This assumption will always be satisfied if we imagine (54) resolved from the outset with respect to one of the $dx_\nu$, say in the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-54p}{}
\begin{equation}\tag{54$'$}
dx_n = dx_{n-1}\,\omega\left(x_1 \ldots x_n,\; \frac{dx_1}{dx_{n-1}} \cdots \frac{dx_{n-2}}{dx_{n-1}}\right),
\end{equation}
where $\omega$ is expanded in an ordinary power series in the neighbourhood of any system of values of its arguments in general position.
\Folio{338}{Chapter 17}{lie-III-later}{\PrintNumber{338}{338}}Naturally the product $dx_{n-1}\omega$ may here not be a linear function of $dx_1 \ldots dx_{n-1}$.

Since each system of values $x_\nu, dx_\nu$ determines a line element of the $R_n$, equation (54$'$) associates to every point $x_1 \ldots x_n$ in general position a family of $\infty^{n-2}$ line elements passing through it, and under the assumptions made this family forms a curved, irreducible manifold in the space of the $\infty^{n-1}$ line elements passing through the point. Now if we imagine constructed at every point of the $R_n$ all plane $(n - 1)$-times extended manifolds:
\hypertarget{lie-tg-III-en-Kap-17-Eq-55}{}
\begin{equation}\tag{55}
\mathfrak{x}_n - x_n = p_1(\mathfrak{x}_1 - x_1) + \cdots + p_{n-1}(\mathfrak{x}_{n-1} - x_{n-1})
\end{equation}
passing through it and touching the family of $\infty^{n-2}$ line elements just discussed, we obtain at every point a family of infinitely many manifolds (55) passing through it. If we take account then of the fact that every point $x_1 \ldots x_n$ together with a plane manifold (55) passing through it determines an $M_{n-1}$-element\EDNote{fn40}{338}{*)}{See Vol.~II, pp.~103 f. There to be sure only the designation ``element of the $R_n$'' is introduced, and in the whole second volume only ``elements'' are spoken of. Here, however, where we also speak of line elements of the $R_n$, to prevent confusion we use the expression ``element of an $(n - 1)$-times extended manifold of the $R_n$'' or more briefly ``$M_{n-1}$-element of the $R_n$''. This terminology is not only readily understandable, but also accords with our earlier usage in the plane and in ordinary space, for we also called the elements of the plane line elements and the elements of space surface elements (see Vol.~II, pp.~4 and 47).} of the $R_n$, we recognize that equation (54$'$) gives at the same time a certain family of $M_{n-1}$-elements of the $R_n$.

The equations of this family of $M_{n-1}$-elements are easily determined.

First it is clear that the plane manifold (55) passes through the line element $x_1 \allowbreak{}\ldots x_n,\; dx_1 \allowbreak{}\ldots dx_n$ if and only if $p_1 \ldots p_n$
satisfy the equation:
\hypertarget{lie-tg-III-en-Kap-17-Eq-56}{}
\begin{equation}\tag{56}
dx_n - \sum_{1}^{n-1}{}^{k} p_k\, dx_k = 0
\end{equation}
If now we set:
\[
\frac{dx_1}{dx_{n-1}} = x_1', \cdots, \frac{dx_{n-2}}{dx_{n-1}} = x_{n-2}'
\]
and:
\[
\omega(x_1 \ldots x_n,\; x_1' \ldots x_{n-2}') = \omega',
\]
we find at once that the manifold (55) touches the family associated to the point
\Folio{339}{Chapter 17}{lie-III-later}{\PrintNumber{339}{339}}$x_1 \ldots x_n$ of $\infty^{n-2}$ line elements if and only if the equations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{aligned}
p_1 &= \frac{\partial \omega'}{\partial x'_1}, \ldots, p_{n-2} = \frac{\partial \omega'}{\partial x'_{n-2}} \\
p_{n-1} &= \omega' - \sum_{1}^{n-2}{}^{\nu} x'_\nu \frac{\partial \omega'}{\partial x'_\nu}
\end{aligned}\right.
\end{equation}
hold. The equations of the family of $M_{n-1}$-elements of the $R_n$ defined above are therefore obtained by eliminating $x'_1 \ldots x'_{n-2}$ from (57).

How many equations free of $x'_1 \ldots x'_{n-2}$ result from (57) depends on the constitution of the determinant:
\hypertarget{lie-tg-III-en-Kap-17-Eq-58}{}
\begin{equation}\tag{58}
\sum \pm \frac{\partial^2 \omega'}{\partial x_1^{\prime 2}} \cdots \frac{\partial^2 \omega'}{\partial x_{n-2}^{\prime 2}}
\end{equation}
If this determinant does not vanish identically, by eliminating the $x'$ from (57) one obtains only one equation:
\hypertarget{lie-tg-III-en-Kap-17-Eq-59}{}
\begin{equation}\tag{59}
F(x_1 \ldots x_n, \; p_1 \ldots p_{n-1}) = 0
\end{equation}
between $x_1 \ldots x_n$ and $p_1 \ldots p_{n-1}$ alone. If, on the other hand, the determinant vanishes identically, from (57) one obtains a system of at least two independent equations between $x_1 \ldots x_n$ and $p_1 \ldots p_{n-1}$.

We shall restrict ourselves to the case where the determinant (58) does not vanish identically. In other words, we shall assume that the family of $\infty^{n-2}$ line elements associated to the point $x_1 \ldots x_n$ by equation $(54')$ possesses $\infty^{n-2}$ different $(n-1)$-times extended tangent planes passing through this point, or, which amounts to the same thing, that this family of $\infty^{n-2}$ line elements constitutes a nondevelopable manifold in the $(n-1)$-times extended space of all the $\infty^{n-1}$ line elements through the point $x_1 \ldots x_n$. On introducing this restriction, we shall succeed without difficulty in showing that the largest continuous group of point transformations of the $R_n$ under which equation $(54')$ remains invariant depends on only a finite number of parameters.

We leave entirely aside the case where the determinant (58) vanishes identically, because it cannot be settled so generally.

We thus assume that the determinant (58) is different from zero and that the equation between $x_1 \ldots x_n$ and $p_1 \ldots p_{n-1}$ that results from (57) on eliminating the $x'$ has the form (59).

\Folio{340}{Chapter 17}{lie-III-later}{\PrintNumber{340}{340}}
The quantities $p_1 \ldots p_{n-1}$ are originally nothing other than the coordinates of the $(n-1)$-times extended planes (55) passing through an arbitrary point $x_1 \ldots x_n$. Equation (59), according to its deduction, is therefore at bottom only another analytical representation of the geometrical configuration defined by equation $(54')$. But now equation (56) shows that $p_1 \ldots p_{n-1}$ can also be regarded as the partial differential quotients of a function $x_n$ of the variables $x_1 \ldots x_{n-1}$. Equation (59) can therefore also be conceived as a partial differential equation of the first order with the unknown function $x_n$.

We shall make this conception of equation (59) the basis of what follows. For since equation (59) is in a certain sense only another form of equation $(54')$, it is clear that these two equations are invariantly linked to one another relative to all point transformations of the $R_n$. But from this it follows that the totality of all point transformations of the $R_n$ leaving $(54')$ invariant is identical with the totality of all point transformations under which the partial differential equation of the first order (59) remains invariant. If therefore we have proved that the largest continuous group of point transformations of the $R_n$ leaving (59) invariant is only finite, then the same has also been proved for equation $(54')$.

We must now presuppose as known certain facts from the theory of integration of partial differential equations of the first order\EDNote{fn41}{340}{*)}{The propositions from the theory of integration of these differential equations used here are generally known. In Vol.~II they were not developed along with the rest, because it was not our intention there to give a complete theory of partial differential equations of the first order at all. In the present volume, however, we shall return once more to this theory of integration.}.

The partial differential equation (59) singles out among the $\infty^{2n-1}$ $M_{n-1}$-elements of the $R_n$ a family of $\infty^{2n-2}$ elements. As is known from the theory of integration of partial differential equations of the first order, these $\infty^{2n-2}$ elements can be arranged in a perfectly definite manner into $\infty^{2n-3}$ element manifolds of such a kind that each of these element manifolds contains exactly $\infty^1$ elements and that every element in general position satisfying equation (59) belongs to one and only one such element manifold. These $\infty^{2n-3}$ element manifolds are designated as the characteristics of differential equation (59).

Now in our case equation (59) associates to each point
\Folio{341}{Chapter 17}{lie-III-later}{\PrintNumber{341}{341}}in general position such a family of $\infty^{n-2}$ $M_{n-1}$-elements passing through it as envelops a cone of $\infty^{n-2}$ line elements passing through the point, namely the cone associated to the point by equation $(54')$. Consequently the $\infty^{2n-3}$ characteristics of (59), conceived as point figures of the $R_n$, determine a family of $\infty^{2n-3}$ curves of this space, and exactly $\infty^{n-2}$ such curves pass through each point of the $R_n$. If one imagines drawn through each point of the space the $\infty^{n-2}$ characteristics passing through it, one obtains $\infty^n$ different $(n-1)$-times extended point manifolds, all of which are integral manifolds of differential equation (59), the so-called integral conoids\deutsch{Integralconoide} of (59). Since every characteristic contains $\infty^1$ different points, evidently exactly $\infty^1$ such integral conoids also pass through it.

The characteristics and the integral conoids are important to us because every point transformation of the $R_n$ under which differential equation (59) remains invariant leaves invariant at the same time the family of its $\infty^{2n-3}$ characteristics and the family of its $\infty^n$ integral conoids.

Let us now imagine the $\infty^{2n-3}$ characteristics of (59) intersected with an $(n-1)$-times extended plane manifold $E$ in general position. In general every characteristic of (59) meets $E$ at only one point, and the $M_{n-1}$-element of the characteristic belonging to this point determines on $E$ a point with an $(n-2)$-times extended plane manifold passing through it. In other words, it determines a certain $M_{n-2}$-element of $E$. In this way to every characteristic of (59) there is associated a certain $M_{n-2}$-element of $E$. On the other hand, it is clear that through each $M_{n-2}$-element of $E$ there always pass a certain, but necessarily discrete, number of such $M_{n-1}$-elements of the $R_n$ as satisfy equation (59). Consequently every $M_{n-2}$-element of $E$ determines a certain discrete number of characteristics of differential equation (59).

From this it follows that there exists between the $\infty^{2n-3}$ characteristics of (59) and the $\infty^{2n-3}$ $M_{n-2}$-elements of $E$ a correspondence which in any case is uniquely reversible within a certain region of characteristics and a certain region of $M_{n-2}$-elements. We can therefore imagine the $\infty^{2n-3}$ characteristics of (59) simply mapped onto the $\infty^{2n-3}$ $M_{n-2}$-elements of $E$.

In the mapping thus defined it is evident that two infinitely neighbouring characteristics of (59) having a point in common are
\Folio{342}{Chapter 17}{lie-III-later}{\PrintNumber{342}{342}}represented by two infinitely neighbouring $M_{n-2}$-elements of $E$ lying in united position. To the $\infty^{n-2}$ characteristics of an arbitrary integral conoid of (59) there therefore correspond within $E$ $\infty^{n-2}$ $M_{n-2}$-elements of which any two infinitely neighbouring ones lie in united position, in other words, $\infty^{n-2}$ $M_{n-2}$-elements of $E$ constituting an element manifold. Consequently the $\infty^n$ integral conoids of (59) are represented on $E$ by $\infty^n$ element manifolds $(n-2)$-times extended. Moreover, since the $\infty^{n-2}$ characteristics lying on an integral conoid meet $E$ in general at $\infty^{n-2}$ different points, it is clear that the $\infty^n$ element manifolds of $E$ corresponding to the $\infty^n$ integral conoids of (59), as point manifolds, are in general $(n-2)$-times extended. Finally, let it still be observed that through each $M_{n-2}$-element of $E$ there pass exactly $\infty^1$ of the $\infty^n$ $(n-2)$-times extended point manifolds just discussed. This follows from the fact that through each characteristic of (59) there pass exactly $\infty^1$ integral conoids of (59)\EDNote{fn42}{342}{*)}{With the mapping here described of the characteristics of (59) onto the $M_{n-2}$-elements of an $(n-1)$-times extended space we became acquainted already for the case $n = 3$ on \mbox{\Go{lie-tg-III-en-S-126}{p.~126}} ff., except that there we produced it in a somewhat different manner.}.

If therefore we choose $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$ for the coordinates of the points of $E$ and $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ for the coordinates of the $M_{n-2}$-elements of $E$, then within a certain region to every characteristic of (59) there corresponds in a uniquely reversible manner an element $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$. To the $\infty^n$ integral conoids of (59) there correspond $\infty^n$ element manifolds of $E$ which as point figures are $(n-2)$-times extended and consequently are represented by equations of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-60}{}
\begin{equation}\tag{60}
\left\{\begin{gathered}
\mathfrak{z} = \varphi(\mathfrak{x}_1 \ldots \mathfrak{x}_{n-2}; \; x_1 \ldots x_n), \quad \mathfrak{p}_\mu = \frac{\partial \varphi}{\partial \mathfrak{x}_\mu} \\
\range{\mu = 1 \ldots n - 2}
\end{gathered}\right.
\end{equation}
we call the parameters of this family $x_1 \ldots x_n$, because each integral conoid of (59) is determined by a certain point $x_1 \ldots x_n$ of the $R_n$. Lastly, we know also that through each element $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ there pass exactly $\infty^1$ manifolds of the family (60). This implies that from (60) exactly $\frac{1}{2}(n-2)(n-1) - 1$ independent relations free of $x_1 \ldots x_n$ between the $\frac{1}{2}(n-2)(n-1)$ partial differential quotients of second order:
\hypertarget{lie-tg-III-en-Kap-17-Eq-61}{}
\begin{equation}\tag{61}
\frac{\partial^2 \mathfrak{z}}{\partial \mathfrak{x}_\mu \, \partial \mathfrak{x}_\nu} = \mathfrak{p}_{\mu\nu} \range{\mu, \nu = 1 \ldots n - 2}
\end{equation}
\Folio{343}{Chapter 17}{lie-III-later}{\PrintNumber{343}{343}}of $\mathfrak{z}$ result, and that all differential quotients of second and higher order of $\mathfrak{z}$ can be expressed by $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ and by one of the differential quotients (61), say $\mathfrak{p}_{ik}$. Consequently each manifold of the family (60) is completely determined when an element $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ belonging to it and, in addition, the value of a certain one among the differential quotients (61), say the value of $\mathfrak{p}_{ik}$, is given.

We shall now assume that $G$ is the largest continuous group of point transformations under which equation $(54')$, or, which amounts to the same thing, equation (59), remains invariant.

The group $G$, as we already mentioned, permutes the $\infty^{2n-3}$ characteristics of (59) among one another, naturally by a certain isomorphic group $\mathfrak{G}$. Since every transformation of $G$ under which all the characteristics of (59) remain at rest necessarily coincides with the identity transformation, it is moreover clear that $\mathfrak{G}$ is holoedrically isomorphic with $G$.

If now we map the $\infty^{2n-3}$ characteristics of (59) in the manner described above onto the $\infty^{2n-3}$ $M_{n-2}$-elements of $E$, then $\mathfrak{G}$ is converted into a group $\mathfrak{G}'$ in the variables $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$ which is holoedrically isomorphic with $G$. Now $G$ always transfers two infinitely neighbouring characteristics of (59) which intersect into two characteristics of the same constitution. But on the other hand to two infinitely neighbouring characteristics of this kind there correspond two infinitely neighbouring elements $\mathfrak{z},\allowbreak{} \mathfrak{x}_\nu,\allowbreak{} \mathfrak{p}_\nu$ and $\mathfrak{z} + d\mathfrak{z},\allowbreak{} \mathfrak{x}_\nu + d\mathfrak{x}_\nu,\allowbreak{} \mathfrak{p}_\nu + d\mathfrak{p}_\nu$ which lie in united position. Consequently it follows that the group $\mathfrak{G}'$ is nothing other than a certain group of contact transformations of the space $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$. If finally we recall that $G$ must leave invariant the family of the $\infty^n$ integral conoids of (59) and that these integral conoids are represented in the space $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$ by the $\infty^n$ element manifolds (60), we recognize that the group $\mathfrak{G}'$ must leave invariant the family of the $\infty^n$ element manifolds (60).

If $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_1^0 \allowbreak{}\ldots \mathfrak{x}_{n-2}^0,\allowbreak{} \mathfrak{p}_1^0 \allowbreak{}\ldots \mathfrak{p}_{n-2}^0$ is any element in general position in the space $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2}$, then according to what precedes there pass through this element exactly $\infty^1$ of the element manifolds (60), and each of these element manifolds is completely determined when the value of the differential quotient of second order $\mathfrak{p}_{ik}$ belonging to the element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ is given. The contact transformations contained in $\mathfrak{G}'$ under which the element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ remains
\Folio{344}{Chapter 17}{lie-III-later}{\PrintNumber{344}{344}}at rest naturally permute the $\infty^1$ element manifolds discussed among one another by a group, and it can be shown that this group is at most three-term.

Indeed, the contact transformations just defined evidently transform the $\infty^1$ element manifolds discussed in exactly the same way as they transform the differential quotient $\mathfrak{p}_{ik}$ as soon as in their equations one has replaced everywhere $\mathfrak{z},\allowbreak{} \mathfrak{x}_\nu,\allowbreak{} \mathfrak{p}_\nu$ by $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ and expressed all differential quotients of second order of $\mathfrak{z}$ by $\mathfrak{p}_{ik}$. But if:
\hypertarget{lie-tg-III-en-Kap-17-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\mathfrak{z}' = Z(\mathfrak{z}, \mathfrak{x}, \mathfrak{p}), \quad \mathfrak{x}'_\nu = \Xi_\nu(\mathfrak{z}, \mathfrak{x}, \mathfrak{p}), \quad \mathfrak{p}'_\nu = \Pi_\nu(\mathfrak{z}, \mathfrak{x}, \mathfrak{p}) \\
\range{\nu = 1 \ldots n - 2}
\end{gathered}\right.
\end{equation}
is the most general contact transformation of $\mathfrak{G}'$ under which the element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ remains at rest, then the differential quotients of second order $\mathfrak{p}'_{\mu\nu}$ of $\mathfrak{z}'$ evidently become rational functions of the $\mathfrak{p}_{\mu\nu}$ with coefficients that are functions of $\mathfrak{z},\allowbreak{} \mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_{n-2},\allowbreak{} \mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_{n-2}$. If therefore one sets $\mathfrak{z} = \mathfrak{z}^0$, $\mathfrak{x}_\nu = \mathfrak{x}_\nu^0$, $\mathfrak{p}_\nu = \mathfrak{p}_\nu^0$ and expresses all the $\mathfrak{p}_{\mu\nu}$ by $\mathfrak{p}_{ik}$, one obtains an equation of the form:
\hypertarget{lie-tg-III-en-Kap-17-Eq-63}{}
\begin{equation}\tag{63}
\mathfrak{p}'_{ik} = W(\mathfrak{p}_{ik}),
\end{equation}
where the function $W$ contains only a finite number of parameters. Now since equation (63) indicates in what manner the $\infty^1$ manifolds (60) passing through $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ are transformed, it is clear that these manifolds are transformed by a finite continuous group of the simply extended manifold. From Theorem I, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, it follows finally that the group in question can be at most three-term.

It is hereby proved that the transformations of $\mathfrak{G}'$ leaving invariant an element $\mathfrak{z}^0,\allowbreak{} \mathfrak{x}_\nu^0,\allowbreak{} \mathfrak{p}_\nu^0$ in general position transform the $\infty^1$ manifolds (60) passing through this element by an at most three-term group. If therefore we return to the group $G$, we find that the transformations of $G$ leaving invariant a characteristic of (59) transform the $\infty^1$ integral conoids of (59) passing through this characteristic by an at most three-term group.

Now there is no further difficulty in proving that $G$ is finite.

For if we keep fixed one of the $\infty^{2n-3}$ characteristics of (59), the $\infty^1$ integral conoids passing through it are transformed by an at most three-term group. Thus if not merely the characteristic but also every integral conoid passing through it is to remain at rest, at most $2n - 3 + 3 = 2n$ conditions are to be satisfied. Now the $\infty^1$ integral conoids passing through a characteristic of (59) fill
\Folio{345}{Chapter 17}{lie-III-later}{\PrintNumber{345}{345}}the whole $R_n$ exactly once, that is, through every point in general position in the $R_n$ there passes one and only one of these $\infty^1$ integral conoids. On the other hand, it is clear that there exists no linear partial differential equation of the first order that all the $\infty^n$ integral conoids of (59) would satisfy, for every element of the nonlinear partial differential equation (59) belongs even to $\infty^1$ different ones of the $\infty^n$ integral conoids. Accordingly, if we keep fixed $n$ different characteristics in general relative position and moreover for each of these characteristics all the $\infty^1$ integral conoids passing through it, then through every point in general position there pass $n$ fixed integral conoids that intersect only at this point. Thus every point in general position, and hence every point of space generally, remains at rest. Now since keeping fixed the $n$ characteristics and the integral conoids passing through them represents at most $2nn$ conditions, it is evident that $G$ certainly cannot contain more than $2nn$ parameters, and hence is finite.

Our problem is thus settled and we have the following

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{25} \gesperrt{\textit{If the equation:}}
\[
F(x_1 \ldots x_n,\; dx_1 \ldots dx_n) = 0
\]
\gesperrt{\textit{is homogeneous in the $dx$ and irreducible considered as an equation in $dx_1 \ldots dx_n$, and if moreover it associates to each point $x_1 \ldots x_n$ in general position such a cone of $\infty^{n-2}$ line elements $dx_1 \ldots dx_n$ as possesses $\infty^{n-2}$ different $(n - 1)$-times extended tangent planes passing through the point $x_1 \ldots x_n$, then the largest continuous group of point transformations of the $R_n$ under which the equation $F = 0$ remains invariant is necessarily finite and certainly contains no more than $2nn$ parameters.}}

Evidently this theorem can also be formulated thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{26} \gesperrt{\textit{If the partial differential equation of the first order:}}
\[
\Omega(x_1 \ldots x_n,\; p_1 \ldots p_{n-1}) = 0 \qquad \left(p_\nu = \frac{\partial x_n}{\partial x_\nu}\right)
\]
\gesperrt{\textit{is so constituted that the $\infty^{n-2}$ $(n - 1)$-times extended planes:}}
\[
\mathfrak{x}_n - x_n = p_1(\mathfrak{x}_1 - x_1) + \cdots + p_{n-1}(\mathfrak{x}_{n-1} - x_{n-1}),
\]
\gesperrt{\textit{which it associates to each point $x_1 \ldots x_n$ in general position envelop a cone of $n$ dimensions passing through the point $x_1 \ldots x_n$, then the largest continuous group of point transformations of the $R_n$ under which the equation $\Omega = 0$}}
\Folio{346}{Chapter 18}{lie-III-later}{\PrintNumber{346}{346}}\gesperrt{\textit{remains invariant is finite and certainly contains no more than $2nn$ parameters.}}

The methods we employed in the foregoing under certain circumstances reach the goal also when a system of $m < n - 1$ equations independent of one another with respect to the $dx$:
\hypertarget{lie-tg-III-en-Kap-17-Eq-64}{}
\begin{equation}\tag{64}
F_\mu\left(x_1 \ldots x_n,\; \frac{dx_1}{dx_n} \cdots \frac{dx_{n-1}}{dx_n}\right) = 0 \range{\mu = 1 \ldots m}
\end{equation}
is given. Without embarking on carrying out the considerations required for this, we shall only communicate that the largest continuous group of point transformations under which the system (64) remains invariant is finite in any case when the following conditions are satisfied. First the system of partial differential equations of the first order which is invariantly linked to system (64) must consist of exactly $m$ equations:
\hypertarget{lie-tg-III-en-Kap-17-Eq-65}{}
\begin{equation}\tag{65}
\Omega_\mu(x_1 \ldots x_n,\; p_1 \ldots p_{n-1}) = 0 \range{\mu = 1 \ldots m}
\end{equation}
which are independent of one another and nonlinear with respect to $p_1 \ldots p_{n-1}$, and second the system (65) must be unrestrictedly integrable, that is, the expressions:
\[
[\Omega_\mu \Omega_\nu] = \sum_{1}^{n-1}{}^{\tau} \left\{ \frac{\partial \Omega_\mu}{\partial p_\tau}\left(\frac{\partial \Omega_\nu}{\partial x_\tau} + p_\tau \frac{\partial \Omega_\nu}{\partial x_n}\right) - \frac{\partial \Omega_\nu}{\partial p_\tau}\left(\frac{\partial \Omega_\mu}{\partial x_\tau} + p_\tau \frac{\partial \Omega_\mu}{\partial x_n}\right) \right\}
\]
must all vanish by virtue of (65).

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{18}{Some Properties of the Groups Found in the Preceding Chapter.}{Chapter 18. Some Properties of the Groups Found in the Preceding Chapter.}

We have already seen what the groups (I), (II) and (III) on \mbox{\Go{lie-tg-III-en-S-334}{p.~334}} signify. (I) is the group of all Euclidean movements of the $R_n$, (III) is the group of Euclidean movements and similitudes, and finally (II) is the projective group of a nondegenerate $(n - 1)$-times extended manifold of second degree and can therefore also be designated for short as a group of non-Euclidean movements of the $R_n$.

Consequently it remains only to establish the significance of the group (IV), which will be done in the next paragraph. Following this there is a paragraph about certain characteristic properties which the groups (I) and (II) have in common, and further a paragraph on
\Folio{347}{Chapter 18}{lie-III-later}{\PrintNumber{347}{347}}the composition of the groups (I) $\ldots$ (IV). In a fourth paragraph two important propositions about the group (II) are then still proved.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{78}

Among the infinitesimal transformations of the group:
\hypertarget{lie-tg-III-en-Kap-18-Eq-IV}{}
\begin{equation}\tag{IV}
\left\{\begin{gathered}
p_\mu,\; x_\mu p_\nu - x_\nu p_\mu,\; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\[4pt]
2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 \\
\range{\mu, \nu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
those standing in the first row are Euclidean movements and similitudes of the $R_n$ and all of these therefore leave the equation:
\hypertarget{lie-tg-III-en-Kap-18-Eq-1}{}
\begin{equation}\tag{1}
dx_1^2 + \cdots + dx_n^2 = 0
\end{equation}
invariant. One convinces oneself further by a simple calculation, which it is hardly necessary to carry out here, that the infinitesimal transformations in the second row of (IV) also leave equation (1) invariant. From this it follows that the whole group (IV) leaves equation (1) invariant.

We maintain that for $n > 2$ the group (IV) is altogether the largest continuous group of point transformations of the $R_n$ under which equation (1) remains invariant.

Indeed, let $G$ be the largest continuous group in question. Then $G$ must in any event contain the group (IV) as a subgroup. But on the other hand, under $G$ the $\infty^{n-1}$ directions $dx_1 : \cdots : dx_n$ through each fixed point in general position must be transformed in such a way that equation (1) remains invariant. Consequently these directions must be transformed in as general a manner as possible insofar as the invariance of equation (1) permits. If we therefore call to our aid also our \mbox{\Go{lie-tg-III-en-Thm-24}{Theorem~24}} on \mbox{\Go{lie-tg-III-en-S-334}{p.~334}}, we recognize that $G$ cannot contain more parameters than the group (IV), that is, that $G$ coincides with the group (IV).

Now it is usual to designate every point transformation of the $R_n$ under which equation (1) remains invariant as a \textit{conformal} transformation\deutsch{conforme Transformation} of this space. Consequently we can also say: \textit{In every space of $n > 2$ dimensions the group} (IV) \textit{is the largest continuous group of conformal transformations.}

One can use this result to determine for $n > 2$ all conformal transformations of the $R_n$ generally.

\Folio{348}{Chapter 18}{lie-III-later}{\PrintNumber{348}{348}}
Under each conformal transformation of the $R_n$, the group (IV), as the largest continuous group of conformal transformations of this space, must evidently remain invariant. Conversely, every transformation of the $R_n$ under which the group (IV) remains invariant is necessarily a conformal transformation, for the group (IV) leaves invariant no other equation of this form besides equation (1). If therefore we wish to determine the most general conformal transformation of the $R_n$, we have only to seek the most general point transformation of the $R_n$ under which the group (IV) goes over into itself. This will now be done\EDNote{fn43}{348}{*)}{In Vol.~I, pp.~360 f., a general method is indicated which can be used to solve the problem posed here. The method explained here is at bottom only a modification of that general method adapted to the present case.}.

Every transformation under which group (IV) goes over into itself has the form:
\[
x_\nu' = x_\nu'{}^0 + \sum_{1}^{n}{}^{\mu} \alpha_{\nu\mu}(x_\mu - x_\mu^0) + \cdots \range{\nu = 1 \ldots n},
\]
where $x_\mu^0$ and $x_\nu'{}^0$ are two points in general position, where further the terms left out on the right-hand side are of second and higher order in the $x_\mu - x_\mu^0$, and where finally the determinant of the $\alpha_{\nu\mu}$ does not vanish. But since the group (IV) contains all $n$ translations $p_1 \ldots p_n$, we can introduce here $x_\mu - x_\mu^0$ as the new $x_\mu$ and $x_\nu' - x_\nu'{}^0$ as the new $x_\nu'$ and can restrict ourselves to seeking all the transformations of the form:
\hypertarget{lie-tg-III-en-Kap-18-Eq-2}{}
\begin{equation}\tag{2}
x_\nu' = \sum_{1}^{n}{}^{\mu} \alpha_{\nu\mu} x_\mu + \cdots \range{\nu = 1 \ldots n}
\end{equation}
under which the group (IV) goes over into itself.

Every transformation (2) of the required constitution leaves equation (1) invariant, hence the reduced transformation:
\hypertarget{lie-tg-III-en-Kap-18-Eq-3}{}
\begin{equation}\tag{3}
x_\nu' = \sum_{1}^{n}{}^{\mu} \alpha_{\nu\mu} x_\mu'' \range{\nu = 1 \ldots n}
\end{equation}
must also leave this equation invariant and thus also transfer the group (IV) into itself. Consequently we can obtain transformation (2) by first executing a transformation of the form:
\hypertarget{lie-tg-III-en-Kap-18-Eq-4}{}
\begin{equation}\tag{4}
x_\mu'' = x_\mu + \cdots \range{\mu = 1 \ldots n}
\end{equation}
under which the group (IV) goes over into itself, and then the
\Folio{349}{Chapter 18}{lie-III-later}{\PrintNumber{349}{349}}transformation (3). Let us therefore first seek all transformations of the form (4) under which the group (IV) goes over into itself.

Under the assumptions made, by virtue of transformation (4) there hold relations of the form:
\hypertarget{lie-tg-III-en-Kap-18-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{gathered}
U = U'' + \sum_{1}^{n}{}^{k} \gamma_k V_k'', \quad V_\mu = V_\mu'' \\
x_\mu p_\nu - x_\nu p_\mu = x_\mu'' p_\nu'' - x_\nu'' p_\mu'' + \sum_{1}^{n}{}^{k} \beta_{\mu\nu k} V_k'' \\
p_\mu = p_\mu'' + \sum_{ik}^{1 \ldots n} \alpha_{\mu i k}(x_i'' p_k'' - x_k'' p_i'') + \sum_{k}^{1 \ldots n} \beta_{\mu k} V_k'',
\end{gathered}\right.
\end{equation}
where we have made use of the abbreviations:
\begin{gather*}
\sum_{1}^{n}{}^{\tau} x_\tau p_\tau = U \\
2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 = V_\mu
\end{gather*}
In order to simplify these relations, we start from the fact that $U''$ and the $V_\mu''$ stand in the relationships:
\[
(U'' V_\mu'') = V_\mu'', \quad (V_\mu'' V_\nu'') = 0
\]
so that under the finite transformations of the one-term group:
\[
\sum_{1}^{n}{}^{\mu} \lambda_\mu V_\mu'' = W'' f
\]
first the whole family of the $\infty^n$ infinitesimal transformations $e_0 U'' + e_1 V_1'' + \cdots + e_n V_n''$ and in addition each individual one of the infinitesimal transformations $V_\nu''$ remains invariant (see Vol.~I, p.~252, Theorem 43 and pp.~258 f.). We therefore try to eliminate the $\gamma_k$ by a transformation of such a one-term group.

Under the finite transformation:
\begin{gather*}
x_\nu''' = x_\nu'' + \frac{t}{1}\, W'' x_\nu'' + \frac{t^2}{1 \mathbin{.} 2}\, W'' W'' x_\nu'' + \cdots \\
\range{\nu = 1 \ldots n}
\end{gather*}
of the one-term group $W'' f$ it follows:
\[
V_\nu'' = V_\nu''' \range{\nu = 1 \ldots n}
\]
and in addition:
\[
U'' = \varrho U''' + \sum_{1}^{n}{}^{k} \varrho_k V_k''',
\]
\Folio{350}{Chapter 18}{lie-III-later}{\PrintNumber{350}{350}}where $\varrho$ and the $\varrho_k$ are certain functions of $t$ which are determined from the differential equations:
\[
\frac{d\varrho}{dt} = 0, \quad \frac{d\varrho_k}{dt} = \lambda_k
\]
and the initial conditions $[\varrho]_{t=0} = 1$, $[\varrho_k]_{t=0} = 0$ (loc. cit., Theorem~43), hence we obtain:
\[
U'' = U''' + \sum_{1}^{n}{}^{k} \lambda_k t V_k''',
\]
that is, if we choose $\lambda_k t = -\gamma_k$, equations (5), on introducing the $x_\nu'''$, take the simple form:
\hypertarget{lie-tg-III-en-Kap-18-Eq-5p}{}
\begin{equation}\tag{5'}
\left\{\begin{gathered}
U = U''', \quad V_\nu = V_\nu''' \range{\nu = 1 \ldots \nu} \\
x_\mu p_\nu - x_\nu p_\mu = x_\mu''' p_\nu''' - x_\nu''' p_\mu''' + \sum_{1}^{n}{}^{k} \beta'_{\mu\nu k} V_k''' \\
p_\mu = p_\mu''' + \sum_{ik}^{1 \ldots n} \alpha'_{\mu i k}(x_i''' p_k''' - x_k''' p_i''') + \sum_{k}^{1 \ldots n} \beta'_{\mu k} V_k'''.
\end{gathered}\right.
\end{equation}
By combination with the equation $U = U'''$ it further follows here that the $\beta'_{\mu\nu k}$, $\alpha'_{\mu i\nu}$, $\beta'_{\mu k}$ all vanish, and from the relations $U = U'''$, $p_\mu = p_\mu'''$ it then finally follows that $x_\mu = x_\mu'''$.

It is hereby proved that the finite transformations of the one-term group:
\[
\sum_{1}^{n}{}^{k} \gamma_k V_k
\]
are the most general transformations of the form (4) under which the group (IV) goes over into itself. We mention still that these finite transformations have the form:
\hypertarget{lie-tg-III-en-Kap-18-Eq-6}{}
\begin{equation}\tag{6}
\left\{\begin{gathered}
x_\mu'' = \frac{\displaystyle x_\mu - \gamma_\mu t \sum_{1}^{n}{}^{\tau} x_\tau^2}{\displaystyle 1 - 2t \sum_{\nu}^{1 \ldots n} \gamma_\nu x_\nu + t^2 \sum_{\nu\tau}^{1 \ldots n} \gamma_\nu^2 x_\tau^2} \\
\range{\mu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
as one easily convinces oneself by integration.

If we collect what has been said, we recognize that every transformation under which the group (IV) remains invariant is representable in the form $STS_1$, where $S$ and $S_1$ are transformations of the group (IV) itself, whereas $T$ denotes a transformation of the form (3) under which equation (1) remains invariant.

\Folio{351}{Chapter 18}{lie-III-later}{\PrintNumber{351}{351}}
Now it is known from the theory of quadratic forms that in the case of odd $n$ the transformations (3) under which equation (1) remains invariant always constitute a continuous group. This group evidently coincides with that generated by the infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-18-Eq-7}{}
\begin{equation}\tag{7}
p_\mu, \; x_\mu p_\nu - x_\nu p_\mu, \; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \range{\mu, \nu = 1 \ldots n}
\end{equation}
hence it is contained in the group (IV). Consequently for odd $n$ the group (IV) is altogether the largest group of conformal transformations of the $R_n$.

If, on the other hand, $n$ is even, the totality of all transformations (3) under which (1) remains invariant decomposes into two separate families. One of these constitutes a continuous group generated by the infinitesimal transformations (7), whereas the other is obtained by first executing the most general transformation of the group (7) and then a suitable reflection\deutsch{Umlegung} of the $R_n$, say this one:
\hypertarget{lie-tg-III-en-Kap-18-Eq-8}{}
\begin{equation}\tag{8}
x_1' = x_1, \ldots, x_{n-1}' = x_{n-1}, \; x_n' = - x_n,
\end{equation}
under which every point figure goes over into a figure symmetric to it. Now since transformation (8) in its turn leaves group (IV) invariant, it follows that for even $n$ the most general conformal transformation of the $R_n$ decomposes into two families, one of which is the group (IV), whereas the other is obtained by combining the group (IV) with transformation (8).

The foregoing considerations yield for us still another noteworthy result.

For it is known that the Euclidean movements, reflections, similitudes and transformations by reciprocal radii in the $R_n$ are all conformal transformations, and further it is known that these transformations together determine a group\,---\,the so-called ``group of reciprocal radii''\,---\,which contains exactly $\frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}$ parameters, hence just as many as the group (IV). From this we can conclude \textit{that in every space of more than two dimensions the group of all conformal transformations coincides with the group of reciprocal radii}\EDNote{fn44}{351}{*)}{This proposition was first stated and proved for $n = 3$ by \gesperrt{Liouville}. For $n > 3$ it was first stated by \gesperrt{Lie} (1871, see Math. Ann. Vol.~5, p.~186 note). A proof for arbitrary $n > 2$ was first published by \gesperrt{Darboux}.}\textit{.}

\Folio{352}{Chapter 18}{lie-III-later}{\PrintNumber{352}{352}}
Finally we shall also prove the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{27}\EDNote{fn45}{352}{*)}{See \gesperrt{Lie}, Leipz. Ber. 1890, p.~312.} \gesperrt{\textit{If $n > 1$, then the group:}}
\begin{equation}\tag{IV}
\left\{\begin{gathered}
p_\mu, \; x_\mu p_\nu - x_\nu p_\mu, \; \sum_{1}^{n}{}^{\tau} x_\tau p_\tau \\
x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2 \\
\range{\mu, \nu = 1 \ldots n}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{can never be transferred into a projective group by a point transformation.}}

For $n > 1$ the group (IV) is evidently not projective, since it contains $n$ non-projective infinitesimal transformations of second order in $x_1 \ldots x_n$. Now if the group (IV) could be transferred by a point transformation:
\hypertarget{lie-tg-III-en-Kap-18-Eq-9}{}
\begin{equation}\tag{9}
y_\nu = y_\nu^0 + \sum_{1}^{n}{}^{k} \alpha_{\nu k} (x_k - x_k^0) + \cdots \range{\nu = 1 \ldots n}
\end{equation}
into a projective group $G$, then $G$ would have to contain $n$ infinitesimal transformations of second order in the $y_\nu - y_\nu^0$ which, because $G$ would be projective, would have the form:
\[
(y_\nu - y_\nu^0) \sum_{1}^{n}{}^{\tau} (y_\tau - y_\tau^0) q_\tau \range{\nu = 1 \ldots n}.
\]
But now these infinitesimal transformations, when transformation (9) is executed backwards, take the form:
\[
\sum_{1}^{n}{}^{k} \alpha_{\nu k} (x_k - x_k^0) \sum_{1}^{n}{}^{\tau} (x_\tau - x_\tau^0) p_\tau + \cdots \range{\nu = 1 \ldots n},
\]
where the terms left out are of third and higher order in the $x_k - x_k^0$. However, infinitesimal transformations of this form are evidently not contained in the group (IV). Thus we arrive at a contradiction and our theorem is proved.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{79}

In the preceding chapter we considered groups under which an equation:
\[
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0
\]
\Folio{353}{Chapter 18}{lie-III-later}{\PrintNumber{353}{353}}with nonvanishing determinant remains invariant. But one can also require that not merely such an equation but even an expression of the form:
\hypertarget{lie-tg-III-en-Kap-18-Eq-10}{}
\begin{equation}\tag{10}
\sum_{k\nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu
\end{equation}
with nonvanishing determinant remain invariant.

If a continuous group is to leave invariant an expression of the form (10) and in addition is to transform the $\infty^{n-1}$ line elements through every point in general position in as general a manner as possible, then one can always arrange (cf. \mbox{\Go{lie-tg-III-en-S-315}{p.~315}}) that in the neighbourhood of a point $x_1^0 \ldots x_n^0$ in general position it contains $n$ infinitesimal transformations:
\[
p_1 + \cdots, \; \cdots, \; p_n + \cdots
\]
of order zero and $\frac{1}{2} n(n - 1)$ transformations:
\[
(x_\nu - x_\nu^0) p_k - (x_k - x_k^0) p_\nu + \cdots \range{k, \nu = 1 \ldots n}
\]
of first order, whereas it can contain no transformation of first order of the form:
\[
\sum_{1}^{n}{}^{\tau} (x_\tau - x_\tau^0) p_\tau + \cdots
\]
and hence, according to \mbox{\Go{lie-tg-III-en-S-320}{p.~320}} f., no transformation of second or higher order either. The developments of the preceding chapter therefore show directly that the following theorem holds:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{28} \gesperrt{\textit{If a continuous group of point transformations of the $R_n$ leaves a differential expression of the second degree:}}
\begin{equation}\tag{10}
\sum_{k, \nu}^{1 \ldots n} f_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu
\end{equation}
\gesperrt{\textit{with nonvanishing determinant invariant, and if moreover it transforms the $\infty^{n-1}$ line elements through each fixed point in general position in as general a manner as possible, then it contains exactly $\frac{1}{2} n(n + 1)$ parameters and is similar by a point transformation of the $R_n$ either to the group:}}
\hypertarget{lie-tg-III-en-Kap-18-Eq-I}{}
\begin{equation}\tag{I}
p_\nu, \; x_k p_\nu - x_\nu p_k \range{\nu, k = 1 \ldots n}
\end{equation}
\gesperrt{\textit{of Euclidean movements or to the projective group:}}
\Folio{354}{Chapter 18}{lie-III-later}{\PrintNumber{354}{354}}
\hypertarget{lie-tg-III-en-Kap-18-Eq-II}{}
\begin{equation}\tag{II}
p_\nu - x_\nu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau, \; x_k p_\nu - x_\nu p_k \range{k, \nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{of the manifold of second degree:}}
\[
\sum_{1}^{n}{}^{\tau} x_\tau^2 - 1 = 0
\]

Indeed the group (I) also leaves the differential expression:
\hypertarget{lie-tg-III-en-Kap-18-Eq-11}{}
\begin{equation}\tag{11}
dx_1^2 + \cdots + dx_n^2
\end{equation}
invariant, and the group (II) the differential expression:
\hypertarget{lie-tg-III-en-Kap-18-Eq-12}{}
\begin{equation}\tag{12}
\left\{\frac{\displaystyle\sum_{1}^{n}{}^{\tau} dx_\tau^2 \left\{1 - \sum_{1}^{n}{}^{\varrho} x_\varrho^2\right\} + \left\{\sum_{1}^{n}{}^{\tau} x_\tau\, dx_\tau\right\}^2}{\displaystyle\left\{1 - \sum_{1}^{n}{}^{\tau} x_\tau^2\right\}^2}.\right.
\end{equation}
At the same time each of these two groups is evidently the largest continuous group of point transformations under which the differential expression in question remains invariant.

It is noteworthy that one can bring the group (II) to another form in which the corresponding invariant differential expression is essentially simpler. One arrives at this new form of the group (II) as follows:

The conformal group (IV), \mbox{\Go{lie-tg-III-en-S-334}{p.~334}}, leaves the equation $\Sigma dx_\nu^2 = 0$ invariant and contains the group (I) as a subgroup. It is therefore natural to conjecture that the group (IV) also contains a subgroup similar to the group (II). This subgroup will then leave a differential expression of the form:
\[
\varrho(x_1 \cdots x_n)(dx_1^2 + \cdots + dx_n^2)
\]
invariant. One indeed easily finds that the group:
\hypertarget{lie-tg-III-en-Kap-18-Eq-IIp}{}
\begin{equation}\tag{II$'$}
\left\{\begin{gathered}
p_\mu - \tfrac{1}{4}\left\{2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - p_\mu \sum_{1}^{n}{}^{\tau} x_\tau^2\right\}, \; x_\mu p_\nu - x_\nu p_\mu \\
\range{\mu, \nu = 1 \ldots n},
\end{gathered}\right.
\end{equation}
which is certainly a subgroup of (IV), has the same composition as the group (II), and from this one can conclude according to Vol.~I, Theorem 110, p.~614 that the two groups are similar by a point transformation of the $R_n$. The invariant differential expression belonging to the group (II$'$) reads:
\Folio{355}{Chapter 18}{lie-III-later}{\PrintNumber{355}{355}}
\hypertarget{lie-tg-III-en-Kap-18-Eq-13}{}
\begin{equation}\tag{13}
\left\{\frac{\displaystyle\sum_{1}^{n}{}^{\tau} dx_\tau^2}{\displaystyle\left(1 - \tfrac{1}{4}\sum_{1}^{n}{}^{\tau} x_\tau^2\right)^2},\right.
\end{equation}
so that it indeed has the conjectured form.

The form (13) is of particular interest because it agrees with the one that \gesperrt{Riemann} gave in his habilitation lecture\EDNote{fn46}{355}{*)}{\gesperrt{Riemann}'s collected works pp.~254---269. The differential expression in question is found on p.~264. Incidentally, \gesperrt{Riemann} communicates his proposition without carrying out the proof. Only later did \gesperrt{Lipschitz} and \gesperrt{Christoffel} supply the complete proof.}. One sees from this that the content of \mbox{\Go{lie-tg-III-en-Thm-28}{Theorem~28}} stands in a certain relationship to the proposition on differential expressions of the second degree formulated by \gesperrt{Riemann}\EDNote{fn47}{355}{**)}{\gesperrt{Lie} already pointed out this relationship in Vol.~X of his Archive on p.~411 (Kristiania 1885).}.
Admittedly, \gesperrt{Riemann}'s starting point differs from ours, even if one disregards the fact that \gesperrt{Riemann} considers only real values of the variables $x_1 \ldots x_n$. For \gesperrt{Riemann} imagines the line element of the $R_n$ to be determined by an expression of the form (10) and requires that a certain covariant of expression (10), which he designates the measure of curvature of the $R_n$, have the same value at all points of space. Under this assumption he shows that expression (10) can be brought by a point transformation of the $R_n$ to the form:
\[
\frac{\displaystyle\sum_{1}^{n}{}^{\tau} dx_\tau^2}{\displaystyle\left(1 + \frac{\alpha}{4}\sum_{1}^{n}{}^{\tau} x_\tau^2\right)^2}
\]
Nevertheless one can say that our \mbox{\Go{lie-tg-III-en-Thm-28}{Theorem~28}} coincides in a certain sense with \gesperrt{Riemann}'s proposition. For \gesperrt{Riemann} says on p.~264 of his treatise: ``The common character of these manifolds, whose measure of curvature is constant, can also be expressed by saying that figures in them can move without stretching.
For evidently figures would not be displaceable and rotatable at will in them if the measure of curvature were not the same at every point in all directions.'' This implies that \gesperrt{Riemann}'s requirement that the measure of
\Folio{356}{Chapter 18}{lie-III-later}{\PrintNumber{356}{356}}curvature be constant is equivalent to the requirement that all figures can move without stretching. The latter requirement, however, as we shall not explain more closely here, comes down to the assumption of our \mbox{\Go{lie-tg-III-en-Thm-28}{Theorem~28}} that under the group of transformations sought the line elements through each fixed point in general position are transformed in as general a manner as possible.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{80}

We now turn to the investigation of the composition of the groups (I) \ldots{} (IV).

The group (IV) is simple as soon as $n > 2$. For if $\Gamma$ were an invariant subgroup of (IV), and
\begin{gather*}
W = \sum_{\nu}^{1 \ldots n} \alpha_\nu p_\nu + \sum_{k\nu}^{1 \ldots n} \beta_{k\nu}(x_k p_\nu - x_\nu p_k) + \beta \sum_{\nu}^{1 \ldots n} x_\nu p_\nu + {} \\
{} + \sum_{\nu}^{1 \ldots n} \gamma_\nu \left\{2 x_\nu \sum_{k}^{1 \ldots n} x_k p_k - p_\nu \sum_{k}^{1 \ldots n} x_k^2\right\}
\end{gather*}
were an infinitesimal transformation of $\Gamma$, then $\Gamma$ would also have to contain the infinitesimal transformations:
\[
(p_k W) \quad \bigl(p_j (p_k W)\bigr)
\]
There would therefore certainly be in $\Gamma$ an infinitesimal transformation of the form:
\[
\lambda_1 p_1 + \cdots + \lambda_n p_n,
\]
in which $\lambda_1 \allowbreak{}\ldots \lambda_n$ would not all vanish. By combination of this transformation with the $x_k p_\nu - x_\nu p_k$ it would follow, since $n > 2$, that $\Gamma$ contains all the $p_k$, and further by combination of the $p_k$ with the transformations:
\hypertarget{lie-tg-III-en-Kap-18-Eq-14}{}
\begin{equation}\tag{14}
2 x_\nu \sum_{\tau}^{1 \ldots n} x_\tau p_\tau - p_\nu \sum_{\tau}^{1 \ldots n} x_\tau^2 \range{\nu = 1 \ldots n},
\end{equation}
that $x_1 p_1 + \cdots + x_n p_n$ as well as all the $x_k p_\nu - x_\nu p_k$ also occur in $\Gamma$. Finally, by combining $x_1 p_1 + \cdots + x_n p_n$ with transformations (14) one would recognize that $\Gamma$ also contains all $n$ transformations (14). Thus $\Gamma$ would be identical with the group (IV). Consequently the group (IV) really is simple.

As regards the group (II), \mbox{\Go{lie-tg-III-en-S-334}{p.~334}}, it is clear that it is not simple in the case $n = 3$, for the six-term projective group
\Folio{357}{Chapter 18}{lie-III-later}{\PrintNumber{357}{357}}of a nondegenerate surface of second degree in three-times extended space contains two three-term invariant subgroups (see \mbox{\Go{lie-tg-III-en-S-199}{p.~199}} f.). The case $n > 3$ is settled by the fact that the projective group (II) of a nondegenerate surface of second degree in the $R_n$ is equally composed with the group of reciprocal radii in the $R_{n-1}$. For according to a remark by \gesperrt{F.~Klein}\EDNote{fn48}{357}{*)}{Math. Ann. Vol.~5, p.~267 (1871).}, the group last mentioned can be obtained from the one first mentioned by stereographic projection. Since now the group of reciprocal radii of the $R_{n-1}$ for $n - 1 > 2$ is always simple, as we showed above, the group (II) is likewise always simple for $n > 3$.

We have therefore the following

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{29}\EDNote{fn49}{357}{**)}{This theorem was first formulated and proved by \gesperrt{Lie} (see Archiv for Math. Vol.~X, p.~413, Kristiania 1885).} \gesperrt{\textit{The continuous group of reciprocal radii in $n$-times extended space is always simple for $n > 2$. The continuous projective group of a nondegenerate $(n - 1)$-times extended manifold of second degree in space of $n$ dimensions is always simple for $n > 3$.}}

The groups (I) and (III), \mbox{\Go{lie-tg-III-en-S-334}{p.~334}}, would still remain to be investigated. They are evidently not simple, since both contain the group of all translations as an invariant subgroup. But we shall be satisfied with the following remarks:

If $n = 3$ or $> 4$, the group (I) contains no other invariant subgroup besides the one already mentioned, $p_1 \ldots p_n$, and the group (III), besides $p_1 \ldots p_n$, contains only the group $p_1,\allowbreak{} \allowbreak{}\ldots p_n,\allowbreak{} x_1 p_1 + \cdots + x_n p_n$ and the group (I) as invariant subgroups. If, on the other hand, $n = 4$, in group (I) two and in group (III) four other invariant subgroups still occur. This is due to the fact that the group:
\hypertarget{lie-tg-III-en-Kap-18-Eq-15}{}
\begin{equation}\tag{15}
x_k p_\nu - x_\nu p_k \range{k, \nu = 1 \ldots n}
\end{equation}
is simple for $n = 3$ and $n > 4$ but contains two three-term invariant subgroups for $n = 4$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{81}

We now prove also the two propositions announced in the introduction to this chapter about the projective group of a manifold of second degree in the $R_n$. The first of them reads as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{30}\EDNote{fn50}{357}{***)}{First formulated and proved by \gesperrt{Lie}, Leipz. Ber. 1890, pp.~319 f.} \gesperrt{\textit{The largest continuous projective group}}
\Folio{358}{Chapter 18}{lie-III-later}{\PrintNumber{358}{358}}\gesperrt{\textit{of a nondegenerate manifold of second degree of the $R_n$, if $n > 1$, is contained in no larger continuous subgroup of the general projective group of this space.}}

For $n = 2$ this theorem is correct, for according to \mbox{\Go{lie-tg-III-en-S-94}{p.~94}}, \mbox{\Go{lie-tg-III-en-Thm-7}{Theorem~7}}, every continuous subgroup of the general projective group of the plane leaves either a straight line or a point or a conic section invariant. Now since the three-term projective group of a nondegenerate conic section leaves neither a straight line nor a point invariant, it is contained in no larger continuous subgroup of the general projective group of the plane. From this it follows that to prove our theorem we need only show the following: as soon as it holds for space of $n - 1 \geqq 2$ dimensions, it holds also for that of $n$ dimensions.

We therefore assume that our theorem is correct for space of $n - 1$ dimensions and consider now in the $R_n$ the largest continuous projective group $G$ of a nondegenerate manifold of second degree. We shall show that any larger continuous projective group $\mathfrak{G}$ of the $R_n$ containing $G$ coincides with the general projective group of this space.

If $P$ is a point in general position in the $R_n$, all the infinitesimal transformations of $G$ leaving $P$ invariant generate a continuous group under which the $\infty^{n-1}$ directions $dx_1 : \cdots : dx_n$ through the point $P$ are transformed by a continuous projective group $g$, and $g$ is evidently the largest continuous projective group of a certain nondegenerate manifold of second degree in the $R_{n-1}$ of those $\infty^{n-1}$ directions. On the other hand, all the infinitesimal transformations of $\mathfrak{G}$ leaving $P$ invariant generate a continuous subgroup of $\mathfrak{G}$ under which the $\infty^{n-1}$ directions discussed are transformed by a certain projective group $\mathfrak{g}$.

It is clear that $g$ is contained in $\mathfrak{g}$. Now under the assumptions made $g$ is contained in no larger continuous subgroup of the general projective group of the $R_{n-1}$. It thus follows that $\mathfrak{g}$ coincides either with $g$ or with the general projective group of the space of those $\infty^{n-1}$ directions.

If $\mathfrak{g}$ were identical with $g$, then according to \mbox{\Go{lie-tg-III-en-Thm-24}{Theorem~24}}, \mbox{\Go{lie-tg-III-en-S-334}{p.~334}}, $\mathfrak{G}$ would be similar by a point transformation of the $R_n$ either to the group of reciprocal radii of the $R_n$ or to the group of Euclidean movements and similitudes. The first is excluded, because the group of reciprocal radii cannot be transferred by any point transformation into a projective group
\Folio{359}{Chapter 18}{lie-III-later}{\PrintNumber{359}{359}}(see \mbox{\Go{lie-tg-III-en-Thm-27}{Theorem~27}}, \mbox{\Go{lie-tg-III-en-S-352}{p.~352}}). But the second case also cannot occur, for then according to \mbox{\Go{lie-tg-III-en-Thm-19}{Theorem~19}}, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, $\mathfrak{G}$ would be similar to the group of similitudes by a projective transformation and consequently would leave invariant a plane $(n - 1)$-times extended manifold, whereas $G$ leaves no such plane manifold at rest and hence cannot be contained in any projective group which does so.

Now only the assumption remains that $\mathfrak{g}$ coincides with the general projective group of the $R_{n-1}$. On this assumption, according to Vol.~I, Theorem 112, p.~631, $\mathfrak{G}$ is similar either to the general projective or to the general linear or finally to the special linear group of the $R_n$, and indeed by a projective transformation of this space (see \mbox{\Go{lie-tg-III-en-Thm-18}{Theorem~18}}, \mbox{\Go{lie-tg-III-en-S-288}{p.~288}}). But the two groups last mentioned do not come into consideration at all, since both leave invariant a plane $(n - 1)$-times extended manifold. So it follows that under the assumptions made the general projective group of the $R_n$ is the only larger continuous projective group of the $R_n$ in which $G$ is contained.

Herewith our theorem is proved generally. Incidentally one can also generalize it further and state the proposition: \textit{The largest projective group of a nondegenerate manifold of second degree of the $R_n$ is contained in no larger subgroup of the general projective group of this space.} To prove this proposition one would have to rely on Chap.~18 of Vol.~I.

The second of the two propositions announced in the introduction to this chapter reads thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{18}{1} \textit{If $n > 1$, the largest continuous projective group of a nondegenerate manifold of second degree of the $R_n$ is contained, apart from the general projective group, in no other finite continuous group of the $R_n$ under which the $\infty^{n-1}$ line elements through each fixed point in general position are transformed in the most general manner, that is, by an exactly $(n^2 - 1)$-term group.}

Let $h$ be the largest continuous projective group of a nondegenerate manifold of second degree in the $R_n$ and let $H$ be a finite continuous group of the $R_n$ containing $h$ as a subgroup and under which the $\infty^{n-1}$ line elements through every fixed point in general position are transformed in as general a manner as possible. Our proposition then asserts that $H$ is the general projective group of the $R_n$.

Indeed, according to Vol.~I, Theorem 112, p.~631, $H$ is similar by a
\Folio{360}{Chapter 19}{lie-III-later}{\PrintNumber{360}{360}}point transformation of the $R_n$ either to the general projective or to the general linear or to the special linear group of the $R_n$. Under this point transformation $h$ is evidently converted into a projective group again. According to \mbox{\Go{lie-tg-III-en-Thm-19}{Theorem~19}}, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, the point transformation in question is therefore necessarily projective and consequently $H$ is itself a projective group. \mbox{\Go{lie-tg-III-en-Thm-30}{Theorem~30}}, \mbox{\Go{lie-tg-III-en-S-357}{p.~357}}, now shows that $H$ coincides with the general projective group of the $R_n$.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{19}{The Real Groups.}{Chapter 19. The Real Groups.}

Whereas in all the investigations thus far we have considered the variables and parameters occurring as complex quantities, we shall now imagine both the variables and the parameters restricted to real values and consider only groups with real transformations. We first develop, admittedly only very briefly\EDNote{fn51}{360}{*)}{It is not difficult to make clear to oneself for the individual theories of Vols.~I and II to what extent they can be transferred without change to real groups and where they must be modified to be applicable to real groups. Here we discuss only some of the most important points (cf. Vol.~I, p.~1).}, the general theory of real groups. We then complete the investigations of the first Part to the extent that we can give all finite real groups and all real projective groups on the straight line and in the plane. Finally we also settle the problem treated in \mbox{\Go{lie-tg-III-en-Kap-17}{Chapter~17}} specifically for real groups.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{82}

Let:
\hypertarget{lie-tg-III-en-Kap-19-Eq-1}{}
\begin{equation}\tag{1}
x_\nu' = f_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
be an $r$-term group of real transformations. Let the transformations of the group be inverse to one another by pairs. Let the functions $f_1 \ldots f_n$ be for the present analytic functions of their arguments in the Weierstrassian sense. That is, understanding by $x_1^0 \ldots x_n^0$, $a_1^0 \ldots a_r^0$ a real system of values in general position, we imagine them given as ordinary, but naturally real, power series of the $x_\nu - x_\nu^0$, $a_k - a_k^0$.

\Folio{361}{Chapter 19}{lie-III-later}{\PrintNumber{361}{361}}
Under these assumptions the developments of Chapters 2, 4 and 9 of Vol.~I show directly that the group (1) contains $r$ independent infinitesimal transformations:
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
which stand in pairs in relationships of the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-2}{}
\begin{equation}\tag{2}
(X_k X_j) = \sum_{1}^{r}{}^{s} c_{kjs} X_s f \range{k, j = 1 \ldots r}
\end{equation}
Here the $\xi_{kj}$ are ordinary real power series
in $x_1 - x_1^0,\allowbreak{} \ldots,\allowbreak{} x_n - x_n^0$, and the $c_{kjs}$ are real constants.

If now, on the other hand, any infinitesimal transformation:
\[
Zf = \sum_{1}^{n}{}^{\nu} \xi_\nu(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu}
\]
is given in which the $\zeta$ are ordinary real power series, it is evident that the equations:
\begin{gather*}
x_\nu' = x_\nu + \frac{t}{1} Zx_\nu + \frac{t^2}{1 \mathbin{.} 2} ZZx_\nu + \cdots \\
\range{\nu = 1 \ldots n}
\end{gather*}
with the real parameter $t$ represent a one-term group of real transformations, a one-term group of which we of course say that it is generated by the real infinitesimal transformation $Zf$. Hence if by $e_1 \ldots e_r$ we understand arbitrary real parameters, the expression:
\hypertarget{lie-tg-III-en-Kap-19-Eq-3}{}
\begin{equation}\tag{3}
e_1 X_1 f + \cdots + e_r X_r f
\end{equation}
represents $\infty^{r-1}$ different real infinitesimal transformations generating just as many real one-term groups, and under the assumptions made above it is clear that the totality of these $\infty^{r-1}$ one-term groups constitutes precisely the group (1). Consequently we can say: \textit{Every $r$-term real group (1) with inverse transformations by pairs is generated by $r$ independent real infinitesimal transformations $X_1 f \ldots X_r f$ which stand in pairs in relationships of the form (2), where by the $c_{kjs}$ are understood real numbers.}

But from the developments of Chapter~9 of Vol.~I it emerges at the same time that the converse also holds: \textit{If the $r$ independent real infinitesimal transformations $X_1 f \ldots X_r f$ stand in pairs in relationships of the form (2), where the $c_{kjs}$ denote real numbers, then they generate an $r$-term real group with inverse transformations by pairs.}

\Folio{362}{Chapter 19}{lie-III-later}{\PrintNumber{362}{362}}
Since the functions in equations (1) are analytic functions of their arguments, equations (1) still retain a meaning if one conceives $x_1 \ldots x_n$, $a_1 \ldots a_r$ as complex functions of their arguments.
On the other hand, it is clear that the conditions from whose satisfaction the group property of equations (1) for real values of $x_1 \ldots x_n$, $a_1 \ldots a_r$ follows are also automatically satisfied for the complex values of these quantities. Under the assumptions made, therefore, equations (1) also determine an $r$-term group when one conceives the $x$ and $a$ as complex quantities, naturally a group of complex transformations. Expression (3) evidently represents the general infinitesimal transformation of this latter group as soon as one considers in it the $x_\nu$ as complex variables and the $e_k$ as complex parameters. Thus:

\textit{To every $r$-term real group $g_r$ in $n$ real variables represented by analytic equations there belongs a perfectly definite $r$-term group $G_r$ of complex transformations. This group $G_r$ is obtained by conceiving the variables and the parameters of $g_r$ as complex quantities.}

The close relationship in which the group $G_r$ stands to $g_r$ makes it natural, in investigating $g_r$, always to take $G_r$ into consideration too. It is therefore desirable to make clear in general which properties the two groups have in common and in what they can differ. We shall therefore now go through the concepts introduced in the first volume: transitivity, intransitivity, primitivity, and so on, in succession and examine how $g_r$ and $G_r$ behave with regard to these concepts.

We naturally call $g_r$ \textit{transitive} if every real point $x_1 \ldots x_n$ in general position under $g_r$ assumes exactly $\infty^n$ different real positions. In the opposite case we call $g_r$ \textit{intransitive}. From this it follows that $g_r$ is transitive or intransitive according as among the $r$ equations:
\hypertarget{lie-tg-III-en-Kap-19-Eq-4}{}
\begin{equation}\tag{4}
X_1 f = 0, \ldots, X_r f = 0
\end{equation}
there are exactly $n$ or fewer mutually independent ones. In other words, $G_r$ and $g_r$ are always at the same time transitive, and likewise at the same time intransitive. If in particular $g_r$ is intransitive, then equations (4) have in common a certain number, say $m < n$, of independent solutions which evidently can always be chosen as real functions of $x_1 \ldots x_n$. If these solutions are set equal to arbitrary
\Folio{363}{Chapter 19}{lie-III-later}{\PrintNumber{363}{363}}real constants, one obtains a decomposition of the real space $x_1 \ldots x_n$ into $\infty^m$ real manifolds $(n - m)$-times extended, all of which remain invariant under $g_r$.

We call $g_r$ \textit{imprimitive} if there exists a decomposition, invariant under $g_r$, of the real space $x_1 \ldots x_n$ into $\infty^m$ real manifolds $(n - m)$-times extended, or, which amounts to the same thing, if $g_r$ leaves an $(n - m)$-term real complete system:
\[
Y_k f = \sum_{1}^{n}{}^{\nu} \eta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} = 0 \range{k = 1 \ldots n - m;\; 0 < m < n}
\]
invariant. In the opposite case we call $g_r$ \textit{primitive}.

Here evidently the case can arise where $g_r$ is primitive but $G_r$ is imprimitive, for it is conceivable that $g_r$ leaves no real complete system invariant, whereas under $G_r$ a complete system remains invariant whose coefficients are imaginary functions of $x_1 \ldots x_n$. If this case arises, then $G_r$ evidently must also leave invariant the complex conjugate complete system. In general it is clear that whenever under $G_r$ only \textit{one} $(n - m)$-term complete system remains invariant, this system can take a real form and remains invariant also under $g_r$, but that several complete systems invariant under $G_r$, insofar as they cannot be represented by real equations, must be arranged in pairs as complex conjugates.

We call the group $g_r$ \textit{simple} when it contains no real invariant subgroup. If $g_r$ is simple, then $G_r$ can nevertheless be compound. In this case the invariant subgroups of $G_r$ must merely be arranged in pairs as complex conjugates. This case occurs for example in the projective group of the surface of second degree $x^2 + y^2 + z^2 + 1 = 0$. For the group of all real and complex transformations under which this surface of second degree remains invariant contains two three-term invariant subgroups which are complex conjugates, corresponding to the two complex conjugate families of generatrices of the surface (cf. \mbox{\Go{lie-tg-III-en-Kap-10}{Chap.~10}}). In contrast, the group of all real projective transformations under which the surface goes over into itself contains no real invariant subgroup and is therefore simple.

It should still be mentioned that every $l$-term invariant subgroup of $G_r$ which is unique in its kind within $G_r$ necessarily contains $l$ independent
\Folio{364}{Chapter 19}{lie-III-later}{\PrintNumber{364}{364}}real infinitesimal transformations generating a real invariant subgroup of $g_r$.

If $\mathfrak{g}_r$ is a second real $r$-term group in $m$ real variables $y_1 \ldots y_m$, we say that $g_r$ and $\mathfrak{g}_r$ are \textit{equally composed}\deutsch{gleichzusammengesetzt} if $\mathfrak{g}_r$ contains $r$ independent real infinitesimal transformations $Y_1 f \ldots Y_r f$ linked by relationships of the form:
\[
(Y_k Y_j) = \sum_{1}^{r}{}^{s} c_{kjs} Y_s f \range{k, j = 1 \ldots r}
\]
with the same real constants $c_{kjs}$ as in (2). If $g_r$ and $\mathfrak{g}_r$ are equally composed in this sense, then naturally the corresponding groups $G_r$ and $\mathfrak{G}_r$ of complex transformations are also equally composed in the sense of Vol.~I, p.~291. In contrast, from the fact that $G_r$ and $\mathfrak{G}_r$ are equally composed it by no means follows that $g_r$ and $\mathfrak{g}_r$ are so, for it is conceivable that $\mathfrak{G}_r$ and $G_r$ can be related holoedrically isomorphically to one another only in an imaginary manner. An example of this is provided by the two groups $p, xp, x^2 p$ and $xq - yp,\; yr - zq,\; zp - xr$, which considered as groups of complex transformations are equally composed, but not as groups of real transformations, for the first of them contains real two-term subgroups, and the second does not.

We reckon two $r$-term real groups $g_r$ and $\mathfrak{g}_r$ in the real variables $x_1 \ldots x_n$ to the same \textit{type of groups}\deutsch{Gruppentypus} if they are similar to one another by a real point transformation in $x_1 \ldots x_n$. Should $g_r$ and $\mathfrak{g}_r$ not be similar to one another by a real point transformation, the case could still arise that the corresponding groups $G_r$ and $\mathfrak{G}_r$ of complex transformations were similar to one another by an imaginary point transformation.

If one wishes to decide whether two $r$-term real \textit{transitive} groups $g_r$ and $\mathfrak{g}_r$ in the real variables $x_1 \ldots x_n$ are similar by a real point transformation, one must first establish whether they are equally composed in the indicated sense. If so, then Theorem 76 on p.~425 of Vol.~I suffices to decide the question of similarity. One need only add the two requirements that the holoedrically isomorphic relationship of the two groups to one another called for in this theorem be possible in a real manner and that for $x_1^0 \ldots x_n^0$ and $y_1^0 \ldots y_n^0$ one be able to choose two real points in general position. Indeed, loc. cit., on p.~427 a transformation $\mathsf{T}$ is set up,
\Folio{365}{Chapter 19}{lie-III-later}{\PrintNumber{365}{365}}by virtue of which the two groups $X_1 f \ldots X_r f$ and $Z_1 f \ldots Z_r f$ are similar to one another under the assumptions made in Theorem 76. Now it is clear that from the special requirements we have just added to these assumptions it follows directly that this transformation $\mathsf{T}$ becomes real.

In the foregoing we have restricted ourselves to such real groups as are represented by analytic equations. What now can be said about the real groups whose transformation equations are not analytic and therefore are defined only for real values of the variables and the parameters?

We shall be satisfied with a few brief remarks about these groups.

Let the equations:
\hypertarget{lie-tg-III-en-Kap-19-Eq-5}{}
\begin{equation}\tag{5}
x_\nu' = F_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n},
\end{equation}
in which the $F_\nu$ are real nonanalytic functions of their real arguments, represent an $r$-term group with inverse transformations by pairs. If the methods developed in the first volume are to be applicable to this group, then the $F_\nu$ must in any case possess certain differential quotients with respect to the $n + r$ quantities $x_1 \ldots x_n$, $a_1 \ldots a_r$. We shall not linger over establishing the smallest number of required differential quotients, but shall be satisfied with communicating the fact that the existence of all differential quotients of first order, and a certain number of differential quotients of second order, suffices to prove the principal propositions of Chapters 2, 4 and 9 of Vol.~I also for groups of the constitution here considered. By relying for example on the investigations of Cauchy and Lipschitz on the existence of solutions of \textit{real} nonanalytic differential equations, one can prove in particular the following two theorems:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{31} \gesperrt{\textit{If the equations:}}
\begin{equation}\tag{5}
x_\nu' = F_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{represent an $r$-term real group whose transformations can be arranged in inverse pairs, and if the functions $F_\nu$ possess all differential quotients of first order and a certain number (not to be determined more precisely here) of differential quotients of second order with respect to $x_1 \ldots x_n$, $a_1 \ldots a_r$, then the group in question is generated by $r$ independent real infinitesimal transformations:}}
\Folio{366}{Chapter 19}{lie-III-later}{\PrintNumber{366}{366}}\[
Z_k f = \sum_{1}^{n}{}^{\nu} \zeta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
\gesperrt{\textit{in which the $\zeta_{k\nu}$ are once differentiable with respect to each of the variables $x_1 \ldots x_n$. These infinitesimal transformations $Z_k f$ moreover stand in pairs in relationships of the form:}}
\hypertarget{lie-tg-III-en-Kap-19-Eq-6}{}
\begin{equation}\tag{6}
(Z_k Z_j) = \sum_{1}^{r}{}^{s} c_{kjs} Z_s f \range{k, j = 1 \ldots r},
\end{equation}
\gesperrt{\textit{where by the $c_{kjs}$ are understood real numbers.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{32} \gesperrt{\textit{If the $r$ real infinitesimal transformations:}}
\[
Z_k f = \sum_{1}^{n}{}^{\nu} \zeta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
\gesperrt{\textit{are independent of one another, if further the $rn$ real functions $\zeta_{k\nu}$ are once differentiable with respect to each of the $n$ variables $x_1 \ldots x_n$, and if finally there hold relationships of the form:}}
\begin{equation}\tag{6}
(Z_k Z_j) = \sum_{1}^{r}{}^{s} c_{kjs} Z_s f \range{k, j = 1 \ldots r},
\end{equation}
\gesperrt{\textit{where by the $c_{kjs}$ are understood real numbers, then $Z_1 f \ldots Z_r f$ generate an $r$-term real transformation group with inverse transformations by pairs.}}

Further, of great importance is the following

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{33} \gesperrt{\textit{If the transformations:}}
\begin{equation}\tag{5}
x_\nu' = F_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{of an $r$-term real group are inverse to one another by pairs, and if further the $F_\nu$ possess all differential quotients of first order with respect to $x_1 \ldots x_n$, $a_1 \ldots a_r$ and a certain number (not to be determined more precisely here) of differential quotients of second order, then the group in question, if it is}} \textbf{transitive}, \gesperrt{\textit{can always be brought by introducing new variables $y_1 \ldots y_n$ and new parameters $l_1 \ldots l_r$ to such a form:}}
\[
y_\nu' = f_\nu(y_1 \ldots y_n;\; l_1 \ldots l_r) \range{\nu = 1 \ldots n}
\]
\gesperrt{\textit{that the $f_\nu$ are}} \textbf{analytic} \gesperrt{\textit{functions of their arguments}}\EDNote{fn52}{366}{*)}{Lie first stated this proposition in the Leipziger Berichten of 1888, p.~17.}\gesperrt{\textit{.}}

\Folio{367}{Chapter 19}{lie-III-later}{\PrintNumber{367}{367}}
The importance of this theorem rests on the fact that it enables us \textit{in determining real transitive groups to restrict ourselves from the outset to such groups as are represented by real analytic equations, that is, in other words, to such groups in whose infinitesimal transformations:}
\[
\sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1, 2 \ldots}
\]
\textit{the $\xi_{k\nu}$ are analytic functions of $x_1 \ldots x_n$.}

We shall only indicate the proof of \mbox{\Go{lie-tg-III-en-Thm-33}{Theorem~33}}.

Let:
\[
Z_k f = \sum_{1}^{n}{}^{\nu} \zeta_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
be $r$ independent infinitesimal transformations by which the transitive group (5) is generated. Then there certainly hold relations of the form:
\begin{equation}\tag{6}
(Z_k Z_j) = \sum_{1}^{r}{}^{s} c_{kjs} Z_s f \range{k, j = 1 \ldots r},
\end{equation}
in which the $c_{kjs}$ are real numbers. From this it first follows, as in Vol.~I, Chap.~16, that to the group (5) belongs an adjoint group generated by the infinitesimal transformations:
\[
E_k f = \sum_{\nu s}^{1 \ldots r} c_{\nu k s} e_\nu \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
On the other hand one can easily prove that $E_1 f \ldots E_r f$ stand precisely in the relationships:
\[
(E_k E_j) = \sum_{1}^{r}{}^{s} c_{kjs} E_s f \range{k, j = 1 \ldots r}
\]
so that the $c_{kjs}$ satisfy the known equations:
\begin{gather*}
\sum_{1}^{r}{}^{\nu} \{ c_{kj\nu} c_{\nu hs} + c_{jh\nu} c_{\nu ks} + c_{hk\nu} c_{\nu js} \} = 0 \\
\range{k, j, h, s = 1 \ldots r}
\end{gather*}
\EDNote{fn53}{367}{*)}{From equations (6) one cannot directly infer that these relations hold between the $c_{kjs}$, because one does not know whether the $\zeta_{k\nu}$ possess second differential quotients and because consequently one cannot apply the \gesperrt{Jacobi} identity.} Following the guidance of Vol.~II, pp.~294 ff., one can now set up an $r$-term real simply transitive group which
\Folio{368}{Chapter 19}{lie-III-later}{\PrintNumber{368}{368}}is equally composed with the group (5) and in whose infinitesimal transformations:
\[
U_k f = \sum_{1}^{r}{}^{\nu} \omega_{k\nu}(u_1 \ldots u_r) \frac{\partial f}{\partial u_\nu} \range{k = 1 \ldots r}
\]
the $\omega_{k\nu}$ are real analytic functions of their arguments. Since, on the other hand, the parameter group of the group (5) is likewise real, simply transitive and equally composed with the group (5), it is clear that this parameter group is similar by a real point transformation to the group $U_1 f \ldots U_r f$ (cf. Vol.~I, Theorem 64, p.~340). If finally one takes into consideration the developments of Chapter 22 of Vol.~I and what was said on pp.~427 f. of the same volume, one readily recognizes that the group (5) itself can also be transferred into a real \textit{analytic} group by a real point transformation.

\mbox{\Go{lie-tg-III-en-Thm-33}{Theorem~33}} is restricted to \textit{transitive} real groups. That a similar theorem cannot hold for \textit{intransitive} real groups follows already by considering the intransitive groups of the plane. For example, the three infinitesimal transformations:
\[
X_1 f = q, \quad X_2 f = xq, \quad X_3 f = F(x)q
\]
always generate a three-term intransitive group of the plane, whatever nonlinear function of $x$ $F$ may be (cf. \mbox{\Go{lie-tg-III-en-S-39}{p.~39}}), hence also when $F$ is a real nonanalytic function of $x$. If this case arises, the group $X_1 f, X_2 f, X_3 f$ certainly cannot be transferred into an analytic group by a suitable choice of the variables, for if, say:
\[
X_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1, 2, 3}
\]
were an analytic form of the group, two identities of the form:
\[
X_2 f \equiv \varrho_2(x, y) X_1 f, \quad X_3 f \equiv \varrho_3(x, y) X_1 f
\]
would have to hold, where $\varrho_2$ and $\varrho_3$ would be analytic functions which in their turn would satisfy the identity:
\[
\varrho_3(x, y) \equiv F\bigl(\varrho_2(x, y)\bigr)
\]
but this is evidently impossible as soon as $F$ is not an analytic function of its argument.

We shall now illustrate the foregoing general considerations by a few examples. In particular we shall modify the investigations of Chapters $1 \ldots 5$ with regard to the determination
\Folio{369}{Chapter 19}{lie-III-later}{\PrintNumber{369}{369}}of the real groups. We shall see that we need add only little to the developments given then.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{83}

\begin{center}\gesperrt{Determination of All Real Finite and All Real Projective Groups on the Straight Line and in the Plane.}\end{center}

The finite continuous groups on the straight line are all transitive. We can therefore, according to \mbox{\Go{lie-tg-III-en-S-366}{p.~366}} f., imagine the real ones among them brought at the outset to such a form that the functions occurring are real analytic functions. From this it follows that the developments on \mbox{\Go{lie-tg-III-en-S-2}{p.~2}}---\mbox{\Go{lie-tg-III-en-S-6}{p.~6}} lead without further ado to the determination of the real groups on the straight line also. One must only naturally take as real the point in general position that is chosen on \mbox{\Go{lie-tg-III-en-S-2}{p.~2}} as the origin of coordinates. \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}} on \mbox{\Go{lie-tg-III-en-S-6}{p.~6}} therefore also remains valid when one says: Every \textit{real} finite continuous group of a \textit{real} simply extended manifold is similar by a \textit{real} point transformation, and so on. Incidentally, one arrives at the same result also on the basis of \mbox{\Go{lie-tg-III-en-Par-2}{\S~2}}, \mbox{\Go{lie-tg-III-en-S-7}{p.~7}} ff., for evidently it makes no difference to the final result if one prescribes a real form for defining equation (6) on \mbox{\Go{lie-tg-III-en-S-7}{p.~7}}.

It is different with the \textit{real} projective groups of the straight line. Here the explanations of \mbox{\Go{lie-tg-III-en-Par-4}{\S~4}}, \mbox{\Go{lie-tg-III-en-S-12}{p.~12}} ff., require a small supplement if one wishes to settle the problem completely for the real groups.

If $g$ is a real subgroup of the three-term real general projective group on the straight line, then the corresponding group $G$ of complex transformations (cf. \mbox{\Go{lie-tg-III-en-S-362}{p.~362}}) according to \mbox{\Go{lie-tg-III-en-Thm-2}{Theorem~2}}, \mbox{\Go{lie-tg-III-en-S-17}{p.~17}}, leaves either two different points invariant or just one, which can of course count twice. If only one point remains invariant, it is necessarily real and can be sent to infinity by a real projective transformation. In this case therefore $g$ can be brought by real projective transformations to one of the two forms:
\hypertarget{lie-tg-III-en-Kap-19-Eq-7}{}
\begin{equation}\tag{7}
\boxed{p,\; xp} \qquad \boxed{p}
\end{equation}
If, on the other hand, two different points remain invariant under $G$, then both are real or both are imaginary and indeed complex conjugates. If they are real, one can by a
\Folio{370}{Chapter 19}{lie-III-later}{\PrintNumber{370}{370}}real projective transformation transfer them into the points $0$ and $\infty$, and if they are imaginary, into the two points $+ i, - i$. Consequently $g$ can then be transferred by real projective transformations into one of the two forms:
\hypertarget{lie-tg-III-en-Kap-19-Eq-8}{}
\begin{equation}\tag{8}
\boxed{xp} \qquad \boxed{(x^2 + 1)p}
\end{equation}
Thus for each type of real subgroups of the real projective group $p, xp, x^2 p$ a representative has been found.

\textit{The real linear homogeneous groups in two variables} have almost all been enumerated already in \mbox{\Go{lie-tg-III-en-Thm-3}{Theorem~3}}, \mbox{\Go{lie-tg-III-en-S-26}{p.~26}}. The only ones missing are those keeping two complex conjugate straight lines through the point $x = y = 0$ fixed. Since one can transfer every pair of such straight lines by a real linear homogeneous transformation into the pair of straight lines $(x + iy)(x - iy) = 0$, it is clear that one need only add to the groups of \mbox{\Go{lie-tg-III-en-Thm-3}{Theorem~3}} the two groups:
\hypertarget{lie-tg-III-en-Kap-19-Eq-9}{}
\begin{equation}\tag{9}
\boxed{xq - yp,\; xp + yq} \qquad \boxed{xq - yp + c(xp + yq)}
\end{equation}
Here $c$ naturally denotes a real constant which, incidentally, one can subject to the condition $c \geqq 0$, since by interchanging $x$ with $y$ one obtains a group of the same form with the parameter $- c$. Incidentally, in group 7 of \mbox{\Go{lie-tg-III-en-Thm-3}{Theorem~3}} one can now also restrict $c$ to the values which are $> 0$.

We come to the \textit{real finite groups of the plane}\EDNote{fn54}{370}{*)}{Lie already indicated the determination of the real groups of the plane in the Leipziger Berichten of 1889, p.~156.}.

If $g_r$ is an $r$-term group of this kind and if $g_r$ is \textit{primitive} in the sense of \mbox{\Go{lie-tg-III-en-S-363}{p.~363}}, then it is necessarily transitive at the same time and can therefore according to \mbox{\Go{lie-tg-III-en-S-366}{p.~366}} be brought to such a form that only analytic functions occur. If we assume $g_r$ already has such a form, two cases are still conceivable: namely, either the corresponding $r$-term group $G_r$ of complex transformations (see \mbox{\Go{lie-tg-III-en-S-362}{p.~362}}) is likewise primitive or it is imprimitive.

In the first case, under $g_r$ the $\infty^1$ real line elements through every fixed real point in general position are evidently transformed by a three-term real projective group, hence in as general a manner as possible. If therefore we observe that the developments of Chap.~29 in Vol.~I still remain valid
\Folio{371}{Chapter 19}{lie-III-later}{\PrintNumber{371}{371}}when one restricts oneself to real values of $x_1 \ldots x_n$ and to real analytic transformations (cf. also \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f.), we arrive at the result that in this case $g_r$ is always similar by a real point transformation of the plane to one of the three groups of \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}.

In the second case $G_r$ leaves at least one family of $\infty^1$ curves of the plane invariant. If it left just one such family invariant, then according to \mbox{\Go{lie-tg-III-en-S-363}{p.~363}} this family would consist of the characteristics of a real linear partial differential equation and hence would contain $\infty^1$ real curves, the totality of which would naturally remain invariant under $g_r$. Thus $g_r$ would be imprimitive, contrary to our assumption. If, on the other hand, $G_r$ left invariant infinitely many families, each of $\infty^1$ curves, then together with every fixed real point in general position all line elements passing through it would remain at rest, and hence likewise all real line elements passing through it. Consequently there would be even infinitely many real families, each of $\infty^1$ curves, invariant under $g_r$. Consequently (cf. \mbox{\Go{lie-tg-III-en-S-61}{p.~61}}), $G_r$ must necessarily leave invariant two and only two families, each of $\infty^1$ curves, and these two families must be complex conjugates, that is, they must be represented by two equations of the form:
\[
\varphi(x, y) + i\psi(x, y) = \mathrm{const.}; \quad \varphi(x, y) - i\psi(x, y) = \mathrm{const.}
\]
where $\varphi$ and $\psi$ are mutually independent real functions. Moreover, it is clear that $G_r$, if it transforms one of the two families by an exactly $l$-term group, must also transform the other by an $l$-term group. For $G_r$ contains $r$ independent real infinitesimal transformations and these transformations evidently are unaltered if one interchanges $+ i$ with $- i$.

Now we know all finite continuous groups of the plane under which two and only two families, each of $\infty^1$ curves, remain invariant (see \mbox{\Go{lie-tg-III-en-S-73}{p.~73}}), and among these groups there are only four types of groups under which both invariant families are transformed by groups of the same number of terms. These are the types represented by the four groups:
\hypertarget{lie-tg-III-en-Kap-19-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{gathered}
p_1,\; x_1 p_1,\; x_1^2 p_1,\; q_1,\; y_1 q_1,\; y_1^2 q_1 \\
p_1,\; x_1 p_1,\; q_1,\; y_1 q_1 \\
p_1 + q_1,\; x_1 p_1 + y_1 q_1,\; x_1^2 p_1 + y_1^2 q_1 \\
p_1,\; q_1,\; x_1 p_1 + c_1 y_1 q_1 \range{c_1 \neq 0, 1}
\end{gathered}\right.
\end{equation}
Since the two invariant families of curves belonging to these groups, $x_1 = \mathrm{const.}$ and $y_1 = \mathrm{const.}$, are real,
\Folio{372}{Chapter 19}{lie-III-later}{\PrintNumber{372}{372}}evidently every group $G_r$ of the constitution considered must be similar by an imaginary transformation to one of groups (10).

If the number of terms $r$ of $G_r$ is equal to six, then $G_r$ is similar by an imaginary transformation to the first among groups (10). This transformation\EDNote{fn55}{372}{*)}{The procedure employed here for the six- and four-term groups $G_r$ was already applied by Lie in the Leipziger Berichten of 1890 on pp.~406 ff.} necessarily has the form:
\[
x_1 = \alpha(x, y) + i\beta(x, y), \quad y_1 = \varphi(\alpha - i\beta),
\]
where $\alpha$ and $\beta$ are two mutually independent real functions, whereas $\varphi$ is a real or imaginary function of $\alpha - i\beta$. For under the transformation in question the $\infty^1$ curves $x_1 = \mathrm{const.}$ must go over into $\infty^1$ imaginary curves and the curves $y_1 = \mathrm{const.}$ into the $\infty^1$ complex conjugate curves. If therefore in $G_r$ we introduce the real functions $\alpha$ and $\beta$ as the new $x$ and $y$, then $G_r$ takes a new form that can replace the original one, and the transformation in question takes the shape:
\[
x_1 = x + iy, \quad y_1 = \varphi(x - iy).
\]
By resolving we find from this:
\hypertarget{lie-tg-III-en-Kap-19-Eq-11}{}
\begin{equation}\tag{11}
x = \frac{x_1 + \omega(y_1)}{2}, \quad y = \frac{x_1 - \omega(y_1)}{2i},
\end{equation}
where $\omega$ denotes a real or imaginary function. Accordingly the new form of $G_r$ must result if in the first of groups (10) we introduce in place of $x_1, y_1$ the new variables $x, y$.

Now by virtue of (11) we obtain:
\begin{align*}
p_1 &= \frac{1}{2i}(ip + q) \\
x_1 p_1 &= \frac{x + iy}{2i}(ip + q) \\
x_1^2 p_1 &= \frac{(x + iy)^2}{2i}(ip + q),
\end{align*}
thus:
\begin{gather*}
ip + q, \quad xq - yp + i(xp + yq) \\
- 2xyp + (x^2 - y^2)q + i\{(x^2 - y^2)p + 2xyq\}
\end{gather*}
are three imaginary infinitesimal transformations occurring in the new form of $G_r$. But since $G_r$ is six-term and contains six independent real infinitesimal transformations, besides those just written it must also contain the corresponding complex conjugate transformations, that is, it must be generated by the six real infinitesimal transformations:
\Folio{373}{Chapter 19}{lie-III-later}{\PrintNumber{373}{373}}
\hypertarget{lie-tg-III-en-Kap-19-Eq-12}{}
\begin{equation}\tag{12}
\boxed{\begin{gathered}
p,\; q,\; xq - yp,\; xp + yq \\
(x^2 - y^2)p + 2xyq,\; 2xyp + (y^2 - x^2)q
\end{gathered}}
\end{equation}
Since these transformations really generate a six-term real group, every six-term group $G_r$ of the constitution here considered is similar by a real point transformation of the plane to the group (12).

The group (12) is the largest finite continuous group of the plane under which the two families of curves $x + iy = \mathrm{const.}$, $x - iy = \mathrm{const.}$ remain invariant. We already encountered it on \mbox{\Go{lie-tg-III-en-S-336}{p.~336}}. We then obtained it from the first of groups (10) by the transformation:
\hypertarget{lie-tg-III-en-Kap-19-Eq-13}{}
\begin{equation}\tag{13}
x = \frac{x_1 + y_1}{2}, \quad y = \frac{x_1 - y_1}{2i}.
\end{equation}

If $G_r$ is four-term, it is similar by an imaginary transformation to the second of groups (10). The considerations just made therefore show that it is similar by a real point transformation of the plane to the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-14}{}
\begin{equation}\tag{14}
\boxed{p,\; q,\; xq - yp,\; xp + yq}
\end{equation}

The group $p_1,\allowbreak{} q_1,\allowbreak{} x_1 p_1 + c_1 y_1 q_1$ $(c_1 \neq 0, 1)$ contains only one two-term invariant subgroup, namely $p_1, q_1$. If therefore $G_r$ is three-term and similar to the group mentioned by an imaginary point transformation, it contains a two-term invariant subgroup similar to the group $p_1, q_1$ by an imaginary point transformation and in which according to \mbox{\Go{lie-tg-III-en-S-363}{p.~363}} f. there are certainly two independent real infinitesimal transformations. From this it follows that the invariant subgroup in question can be brought to the form $p, q$ by a real point transformation and that $G_r$ takes at the same time the form:
\[
p,\; q,\; (a_1 x + a_2 y)p + (a_3 x + a_4 y)q
\]
where the $a$ are real constants. If finally one takes account of the fact that $G_r$ is to leave invariant two and only two complex conjugate families, each of $\infty^1$ curves, then on the basis of \mbox{\Go{lie-tg-III-en-S-370}{p.~370}} one easily finds that $G_r$ can be transferred by a real point transformation into the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-15}{}
\begin{equation}\tag{15}
\boxed{p,\; q,\; yp - xq + c(xp + yq)}
\end{equation}

\Folio{374}{Chapter 19}{lie-III-later}{\PrintNumber{374}{374}}
Finally we must still settle the case where $G_r$ is three-term and similar to the group $p_1 + q_1,\allowbreak{} x_1 p_1 + y_1 q_1,\allowbreak{} x_1^2 p_1 + y_1^2 q_1$ by an imaginary point transformation. In this case we reach the goal by considering the adjoint group belonging to the group $G_3$.

If $X_1 f, X_2 f, X_3 f$ are any three real independent infinitesimal transformations of the three-term group $G_3$ sought, then there hold relations of the form:
\[
(X_k X_j) = \sum_{1}^{3}{}^{s} c_{kjs} X_s f \range{k, j = 1, 2, 3},
\]
where the $c_{kjs}$ denote real numbers. Consequently the adjoint group of $G_3$ is generated by three independent real linear homogeneous infinitesimal transformations $E_1 f, E_2 f, E_3 f$ in the three variables $e_1, e_2, e_3$, between which hold the relationships:
\[
(E_k E_j) = \sum_{1}^{3}{}^{s} c_{kjs} E_s f \range{k, j = 1, 2, 3}
\]
with the same constants $c_{kjs}$. If we interpret $e_1, e_2, e_3$ as homogeneous coordinates of the points of a plane, then $E_1 f, E_2 f, E_3 f$ determine a three-term real projective group $\Gamma$ of this plane, and $\Gamma$ is transitive and leaves invariant a certain nondegenerate conic section (cf. \mbox{\Go{lie-tg-III-en-S-13}{p.~13}} ff.) which is evidently represented by a real equation. Now every real point in general position in the plane of $G_3$ admits one and only one real infinitesimal transformation $\mathfrak{e}_1 X_1 f + \mathfrak{e}_2 X_2 f + \mathfrak{e}_3 X_3 f$ of $G_3$, and on the other hand the real point $\mathfrak{e}_1 : \mathfrak{e}_2 : \mathfrak{e}_3$ in the plane of $\Gamma$ admits only the infinitesimal transformation $\mathfrak{e}_1 E_1 f + \mathfrak{e}_2 E_2 f + \mathfrak{e}_3 E_3 f$ of $\Gamma$. Consequently the two real transitive groups $G_3$ and $\Gamma$ are similar to one another by a real point transformation (cf. \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f.).

It is hereby proved that $G_3$ can be transferred by a real point transformation into the three-term real projective group of a conic section with real equation. Now since every such conic section can take by a real projective transformation either the form $x^2 + y^2 - 1 = 0$ or the form $x^2 + y^2 + 1 = 0$, it follows that every real group $G_3$ of the constitution here considered is similar by a real point transformation either to the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-16}{}
\begin{equation}\tag{16}
\boxed{p - x(xp + yq),\; q - y(xp + yq),\; yp - xq}
\end{equation}
or to the group:
\Folio{375}{Chapter 19}{lie-III-later}{\PrintNumber{375}{375}}
\hypertarget{lie-tg-III-en-Kap-19-Eq-17}{}
\begin{equation}\tag{17}
\boxed{p + x(xp + yq),\; q + y(xp + yq),\; yp - xq}
\end{equation}

We now know all finite continuous real groups of point transformations of the plane that as groups of real transformations are primitive, but as groups of complex transformations are imprimitive. We shall, however, now determine the three-term groups among these groups once again, and indeed by a direct route. In the process we shall arrive at two further noteworthy forms of groups (16) and (17).

If $G_3$ is a three-term real group of the required constitution, we imagine the infinitesimal transformations of $G_3$ expanded in power series in the neighbourhood of a real point in general position. If we send the point in question to the origin of coordinates by a real point transformation, then $G_3$, since it is transitive, contains in the neighbourhood of $x = y = 0$ two real infinitesimal transformations of order zero in the $x, y$, say:
\[
P = p + \cdots, \quad Q = q + \cdots
\]
and besides this one of first order, which we can assume in the form:
\[
S = yp - xq + c(xp + yq) + \cdots
\]
where by $c$ is understood a real number. For together with the point $x = y = 0$ two complex conjugate line elements passing through it remain invariant, and we can always transfer these by a real linear homogeneous transformation into the two line elements $dx + i\,dy = 0$, $dx - i\,dy = 0$ (cf. \mbox{\Go{lie-tg-III-en-S-370}{p.~370}}). It is still to be noted that in $P$ and $Q$ the terms left out are all of first and higher order in the $x, y$, but in $S$ all of second and higher order.

Since $P, Q, S$ are real independent infinitesimal transformations of a three-term group, there hold relations of the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-18}{}
\begin{equation}\tag{18}
\left\{\begin{gathered}
(PS) = - Q + cP + \alpha S, \quad (QS) = P + cQ + \beta S \\
(PQ) = \lambda P + \mu Q + \gamma S,
\end{gathered}\right.
\end{equation}
where $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma,\allowbreak{} \lambda,\allowbreak{} \mu$ are real constants. If therefore we set:
\[
P' = P + aS, \quad Q' = Q + bS,
\]
we obtain:
\begin{align*}
(P'S) &= - Q' + cP' + (b - ca + \alpha)S \\
(Q'S) &= \phantom{-} P' + cQ' - (a + cb - \beta)S.
\end{align*}
\Folio{376}{Chapter 19}{lie-III-later}{\PrintNumber{376}{376}}Here, since $c$ is real, we can always find two such finite real numbers that the terms with $S$ on the right vanish. Thus in equations (18) we can set $\alpha$ and $\beta$ equal to zero. By forming the \gesperrt{Jacobi} identity between $P, Q, S$ it then follows:
\[
\lambda(- Q + cP) + \mu(P + cQ) - 2c(PQ) = 0
\]
and consequently:
\[
\mu - \lambda c = 0, \quad \mu c + \lambda = 0, \quad c\gamma = 0,
\]
hence, since $c$ is real, $\lambda = \mu = 0$, whereas $\gamma$ can in any case differ from zero only when $c$ vanishes.

If $\gamma = 0$, our group has the composition:
\hypertarget{lie-tg-III-en-Kap-19-Eq-19}{}
\begin{equation}\tag{19}
(P, Q) = 0, \quad (PS) = - Q + cP, \quad (QS) = P + cQ.
\end{equation}
A real group of this composition is:
\begin{equation}\tag{15}
\boxed{p,\; q,\; yp - xq + c(xp + yq)}\;,
\end{equation}
Now since the point $x = y = 0$ is a point in general position relative to this group too, it follows, taking into account what was said on \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f., that every real group $P, Q, S$ of composition (19) is similar to the group (15) by a real point transformation. Moreover, in group (15) one can still subject the real parameter $c$ to the restriction $c \geqq 0$, since the groups of the form (15) are similar to one another by pairs under the transformation $x_1 = y$, $y_1 = x$.

As we already saw on \mbox{\Go{lie-tg-III-en-S-336}{p.~336}}, the group (15) is obtained from the last of groups (10) by transformation (13), and between the parameters $c$ and $c_1$ there hold the relationships:
\[
c = i \cdot \frac{c_1 + 1}{c_1 - 1}, \quad c_1 = \frac{c + i}{c - i} = \frac{c^2 - 1 + 2ci}{c^2 + 1},
\]
the group $p_1,\allowbreak{} q_1,\allowbreak{} x_1 p_1 + c_1 y_1 q_1$ ($c_1 \neq 0, 1$) is therefore converted under transformation (13) into a real group only when the absolute value of $c_1$ has the value 1.

If the real constant $\gamma \neq 0$ occurring above is different from zero, then $c = 0$ and our $G_3$ has the composition:
\[
(PQ) = \gamma S, \quad (PS) = - Q, \quad (QS) = P.
\]
Now according as $\gamma > 0$ or $< 0$, we introduce either:
\[
\frac{2P}{\sqrt{\gamma}}, \quad \frac{2Q}{\sqrt{\gamma}} \quad \text{or:} \quad \frac{2P}{\sqrt{-\gamma}}, \quad \frac{2Q}{\sqrt{-\gamma}}
\]
as the new $P$ and $Q$, and thereby arrange that $\gamma$ takes one of the two values $+4, -4$. We therefore have either the composition:
\Folio{377}{Chapter 19}{lie-III-later}{\PrintNumber{377}{377}}
\hypertarget{lie-tg-III-en-Kap-19-Eq-19p}{}
\begin{equation}\tag{19$'$}
(PQ) = 4S, \quad (PS) = - Q, \quad (QS) = P
\end{equation}
or this one:
\hypertarget{lie-tg-III-en-Kap-19-Eq-19pp}{}
\begin{equation}\tag{19$''$}
(PQ) = - 4S, \quad (PS) = - Q, \quad (QS) = P.
\end{equation}
It is now natural to ask whether group (12) contains two real subgroups of such composition, and indeed one easily finds that the real subgroup:
\hypertarget{lie-tg-III-en-Kap-19-Eq-20}{}
\begin{equation}\tag{20}
\boxed{p + (x^2 - y^2)p + 2xyq,\; q + 2xyp + (y^2 - x^2)q,\; yp - xq}
\end{equation}
of (12) has composition (19$'$), whereas the subgroup:
\hypertarget{lie-tg-III-en-Kap-19-Eq-21}{}
\begin{equation}\tag{21}
\boxed{p - (x^2 - y^2)p - 2xyq,\; q - 2xyp - (y^2 - x^2)q,\; yp - xq}
\end{equation}
possesses composition (19$''$). On the basis of what was said on \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f. we can therefore conclude that every three-term real group of the form $P, Q, S$ possessing one of the two compositions (19$'$), (19$''$) is similar by a real point transformation to whichever of groups (20), (21) has the same composition.

It is clear at once that the two groups (20) and (21) are similar to the third of groups (10) by an imaginary point transformation. But since in this last group the point $x_1 = y_1 = 0$ is not a point in general position, it is advisable first to introduce in it such new variables that the origin of coordinates becomes a point in general position. We achieve this by the transformation:
\[
x_2 = x_1, \quad y_2 = - \frac{1}{y_1},
\]
under which the group $p_1 + q_1,\allowbreak{} \; x_1 p_1 + y_1 q_1,\allowbreak{} \; x_1^2 p_1 + y_1^2 q_1$ takes the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-22}{}
\begin{equation}\tag{22}
p_2 + y_2^2 q_2, \quad q_2 + x_2^2 p_2, \quad x_2 p_2 - y_2 q_2
\end{equation}
One now sees at once that this group is similar by the transformation:
\hypertarget{lie-tg-III-en-Kap-19-Eq-23}{}
\begin{equation}\tag{23}
x = \frac{x_2 + y_2}{2}, \quad y = \frac{x_2 - y_2}{2i}
\end{equation}
to group (20) and by the transformation:
\hypertarget{lie-tg-III-en-Kap-19-Eq-24}{}
\begin{equation}\tag{24}
x = \frac{x_2 - y_2}{2}, \quad y = \frac{x_2 + y_2}{2i}
\end{equation}
to group (21).

With this the new determination announced on \mbox{\Go{lie-tg-III-en-S-375}{p.~375}} of the three-term groups among those sought is completed. We mention still only that groups (20) and (21) are, by real point transformations, similar respectively to groups (17) and (16) on \mbox{\Go{lie-tg-III-en-S-374}{p.~374}} f.
\Folio{378}{Chapter 19}{lie-III-later}{\PrintNumber{378}{378}}Now whereas the two real groups (20) and (21) are primitive throughout the real plane, of the two real groups (16) and (17) only the second is primitive throughout the real plane. The first is indeed primitive inside the conic section $x^2 + y^2 - 1 = 0$ which it leaves invariant, but in the remaining part of the real plane it is imprimitive, since it leaves invariant the family of real tangents to this conic section.

We now state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{34} \gesperrt{\textit{If a real finite continuous group of the plane is primitive, so that it leaves invariant no family of $\infty^1$ real curves, then it is similar by a real point transformation of the plane either to the general projective group, or to the general linear or to the special linear group, or to one of the groups: (12), (14), (15) on \mbox{\Go{lie-tg-III-en-S-373}{p.~373}}, (20) and (21) on \mbox{\Go{lie-tg-III-en-S-377}{p.~377}}.}}

We still have now to determine the real imprimitive groups of the plane, hence those under which at least one family of $\infty^1$ real curves remains invariant.

If $X_1 f \ldots X_r f$ are $r$ independent real infinitesimal transformations of such a group and $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ is a real family of curves invariant under the group, then there hold equations of the form:
\[
X_k(\varphi) = \omega_k(\varphi) \range{k = 1 \ldots r},
\]
where the $\omega_k$ are real functions of $\varphi$. If therefore we introduce by a real point transformation $\varphi$ as the new $x$, our group takes the real form:
\[
X_k f = \omega_k(x) p + \eta_k(x, y) q \range{k = 1 \ldots r}
\]
and the reduced real infinitesimal transformations:
\[
\overline{X}_k f = \omega_k(x) p \range{k = 1 \ldots r}
\]
generate a real group of the simply extended manifold isomorphic with the group $X_1 f \ldots X_r f$. Now since according to \mbox{\Go{lie-tg-III-en-S-369}{p.~369}} every real finite continuous group of the simply extended manifold is similar by a real point transformation to one of the groups:
\[
p,\; xp,\; x^2 p;\quad p,\; xp;\quad p
\]
the considerations of \mbox{\Go{lie-tg-III-en-Par-8}{\S~8}} (\mbox{\Go{lie-tg-III-en-S-36}{p.~36}} ff.) can now be applied without further ado, and the programme set up on \mbox{\Go{lie-tg-III-en-S-38}{p.~38}} remains decisive in this case also. One must only, of course, from the
\Folio{379}{Chapter 19}{lie-III-later}{\PrintNumber{379}{379}}outset restrict oneself to real transformations of the form (5), \mbox{\Go{lie-tg-III-en-S-38}{p.~38}}, if one wishes to bring the individual groups to normal forms.

The developments of \mbox{\Go{lie-tg-III-en-Par-9}{\S~9}} (\mbox{\Go{lie-tg-III-en-S-38}{p.~38}} ff.) now yield all real intransitive groups of the plane. The normal forms of these groups remain the old ones, [1], [2], [3], but the functions $F_k(x)$ now need no longer be analytic functions of $x$. Instead they are quite arbitrary real functions which need be \textit{neither differentiable nor integrable}.

Likewise the calculations carried out in \S\S~10, 11 and 12 (\mbox{\Go{lie-tg-III-en-S-42}{p.~42}} ff.) yield without further ado also all real transitive groups of the plane leaving a real family of $\infty^1$ curves invariant. For the changes of variables used there are so chosen that they turn out real as soon as the group treated is real. Only once, namely on \mbox{\Go{lie-tg-III-en-S-47}{p.~47}}, is there used a change of variables which under certain circumstances is not real, for the constant $h$ is eliminated by introducing $x\sqrt[r]{h}$ as the new $x$. One notices immediately, however, that one reaches the same goal if one introduces $\frac{1}{h} y$ as the new $y$, and this change of variables is always real if the group in question is real.

Consequently every real group of the plane leaving invariant a real family of $\infty^1$ curves can be brought by a real point transformation to one of the forms [1] \ldots\ [20] of \mbox{\Go{lie-tg-III-en-Kap-3}{Chapter~3}}. Only for the two forms [5] and [6] on \mbox{\Go{lie-tg-III-en-S-44}{p.~44}} f. does a small change become necessary through the restriction to real groups. For the constants $\alpha_1 \allowbreak{}\ldots \alpha_l$ which occur there need not all be real, even if the group is real, but can also be complex conjugates in pairs. If therefore one wishes, as is fitting, to give only real infinitesimal transformations of the real groups in question, one must choose the following instead of the normal forms [5] and [6]:
\begin{equation}\tag*{[5$''$]}
\boxed{\begin{gathered}
\begin{aligned}
&e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \\
&e^{\alpha_k x} \sin \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \sin \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \sin \beta_k x \mathbin{.} q,
\end{aligned} \;\; p \\
{\scriptstyle (k = 1,\; 2 \ldots l;\; l > 0)}
\end{gathered}}
\end{equation}
\begin{equation}\tag*{[6$''$]}
\boxed{\begin{gathered}
\begin{aligned}
&e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; yq \\
&e^{\alpha_k x} \sin \beta_k x \mathbin{.} q,\; x e^{\alpha_k x} \cos \beta_k x \mathbin{.} q, \ldots x^{m_k} e^{\alpha_k x} \cos \beta_k x \mathbin{.} q,\; p
\end{aligned} \\
{\scriptstyle (k = 1,\; 2 \ldots l;\; l > 0)}
\end{gathered}}
\end{equation}
where the $\alpha_k$ and $\beta_k$ are real constants.

\Folio{380}{Chapter 19}{lie-III-later}{\PrintNumber{380}{380}}
The developments of \mbox{\Go{lie-tg-III-en-Par-13}{\S~13}}, \mbox{\Go{lie-tg-III-en-S-52}{p.~52}} ff., insofar as they concern intransitive groups, can be applied immediately to the case of real groups. The conclusion of \mbox{\Go{lie-tg-III-en-Par-13}{\S~13}}, however, requires a small modification for real groups, since there one must start from the normal forms [5$''$] and [6$''$]. It easily follows that in groups of the form [6$''$] one can always make one of the nonvanishing constants $\alpha_k, \beta_k$ equal to 1 by introducing a new $x$. On the other hand, in groups of the form [6$''$] one can always arrange by a real transformation that one of the $\alpha_k$ becomes equal to zero and that one of the constants $\alpha_k, \beta_k$ then still different from zero acquires the value 1. In contrast, if all the $\alpha_k$ vanish and all the $\beta_k$ are different from zero, one can never arrange by a real transformation that one of the $\beta_k$ becomes equal to zero.

Finally, the investigations of \mbox{\Go{lie-tg-III-en-Par-17}{\S~17}} (\mbox{\Go{lie-tg-III-en-S-65}{p.~65}} ff.) also retain their validity for real groups.

We can now indicate how the table on \mbox{\Go{lie-tg-III-en-S-71}{p.~71}}--\mbox{\Go{lie-tg-III-en-S-73}{p.~73}} must be completed if one wishes to have one and only one representative for each type (see \mbox{\Go{lie-tg-III-en-S-364}{p.~364}}) of finite continuous \textit{real} groups of the plane. One must add to the primitive groups still the five groups:
\hypertarget{lie-tg-III-en-Kap-19-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
\boxed{p,\; q,\; xq - yp,\; xp + yq,\; (x^2 - y^2)p + 2xyq,\; 2xyp + (y^2 - x^2)q} \\[4pt]
\boxed{p,\; q,\; xq - yp,\; xp + yq} \quad \boxed{p,\; q,\; xq - yp + c(xp + yq) \range{c \geqq 0}} \\[4pt]
\boxed{p + (x^2 - y^2)p + 2xyq,\; q + 2xyp + (y^2 - x^2)q,\; xq - yp} \\[4pt]
\boxed{p - (x^2 - y^2)p - 2xyq,\; q - 2xyp - (y^2 - x^2)q,\; xq - yp}
\end{gathered}\right.
\end{equation}
(see \mbox{\Go{lie-tg-III-en-Thm-34}{Theorem~34}}, \mbox{\Go{lie-tg-III-en-S-378}{p.~378}}) and moreover one must replace the seventh group on \mbox{\Go{lie-tg-III-en-S-72}{p.~72}} by the group [6$''$], \mbox{\Go{lie-tg-III-en-S-379}{p.~379}}, and the first group on \mbox{\Go{lie-tg-III-en-S-73}{p.~73}} by the group [5$''$]. It is still to be noted that the group [6$''$] must have at least four and the group [5$''$] at least three parameters.

Finally we come to the determination of all \textit{real projective groups} of the plane.

If $g_r$ is an $r$-term real projective group of the plane, then the corresponding group $G_r$ of complex transformations (see \mbox{\Go{lie-tg-III-en-S-362}{p.~362}}) is likewise an $r$-term projective group. If therefore $r < 8$, then according to \mbox{\Go{lie-tg-III-en-Thm-7}{Theorem~7}}, \mbox{\Go{lie-tg-III-en-S-94}{p.~94}}, $G_r$ leaves either a point or a straight line
\Folio{381}{Chapter 19}{lie-III-later}{\PrintNumber{381}{381}}invariant, or it is the three-term projective group of a nondegenerate conic section.

If the last case occurs, then the conic section in question must evidently be represented by a real equation of second degree between $x$ and $y$. Since now, as is known, every such conic section can be brought by a real projective transformation to one of the two forms:
\[
x^2 + y^2 + 1 = 0, \quad x^2 + y^2 - 1 = 0
\]
$g_r$ is necessarily similar by a real projective transformation to one of the two groups already mentioned on \mbox{\Go{lie-tg-III-en-S-374}{p.~374}} f.:
\hypertarget{lie-tg-III-en-Kap-19-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\boxed{p + x^2p + xyq, \; q + xyp + y^2q, \; yp - xq} \\[4pt]
\boxed{p - x^2p - xyq, \; q - xyp - y^2q, \; yp - xq}
\end{gathered}\right.
\end{equation}

If, on the other hand, $G_r$ leaves a point invariant and this point is imaginary, then it must in each case also keep fixed the complex conjugate point and thus also the real line joining the two points. If on the other hand it leaves an imaginary straight line invariant, it must evidently also leave at rest the complex conjugate line and the real point of intersection of the two. In other words, whenever under $G_r$ an imaginary point or an imaginary straight line remains invariant, at the same time an imaginary line element remains at rest, of which however either the straight line or the point is real.

Consequently we can divide the real projective groups $g_r$ under whose corresponding groups $G_r$ at least one point or one straight line remains invariant into three classes. We reckon $g_r$ to the first class if $G_r$ leaves no line element invariant at all, to the second if $G_r$ leaves at least one real line element invariant, and to the third if $G_r$ leaves no real line elements invariant but only imaginary ones.

If $g_r$ belongs to the first class, then $G_r$ leaves invariant either a real straight line but no point lying on it, or a real point but no straight line passing through it. According to \mbox{\Go{lie-tg-III-en-Par-24}{\S~24}}, \mbox{\Go{lie-tg-III-en-S-94}{p.~94}} ff., $G_r$ is therefore similar by a projective transformation of the plane to one of the groups [1] \ldots\ [6] on \mbox{\Go{lie-tg-III-en-S-95}{p.~95}} and \mbox{\Go{lie-tg-III-en-S-96}{p.~96}}. It is obvious that then $g_r$ too is similar by a real projective transformation to one of these groups.

If $g_r$ belongs to the second class, then it can be transferred by a real projective transformation into a real subgroup of the five-term real group:
\Folio{382}{Chapter 19}{lie-III-later}{\PrintNumber{382}{382}}
\begin{equation}\tag*{[7]}
p, \; q, \; xq, \; xp, \; yq
\end{equation}
(cf. \mbox{\Go{lie-tg-III-en-S-96}{p.~96}}). Thus we need only determine all real subgroups of [7].

Since every real subgroup of [7] evidently transforms the $\infty^1$ real straight lines $x = \mathrm{const.}$ by either a zero-, one- or two-term group, we can determine these subgroups in exactly the same way as was done in \mbox{\Go{lie-tg-III-en-Par-25}{\S~25}}, \mbox{\Go{lie-tg-III-en-S-97}{p.~97}} ff., making use of the results of \mbox{\Go{lie-tg-III-en-Par-20}{\S~20}}, \mbox{\Go{lie-tg-III-en-S-81}{p.~81}} ff. That we now restrict ourselves to real groups makes no difference at all, since at that time we used only such finite transformations of the group [7] as are real when the subgroup of [7] considered is real\EDNote{fn56}{382}{*)}{An exception to this occurs only on \mbox{\Go{lie-tg-III-en-S-82}{p.~82}}, for there the infinitesimal transformation $p + (\alpha' x + \beta' y + \gamma')q$ can be brought by \textit{real} transformations of the form used only to one of the four forms $p_1 + y_1 q_1$; $p_1 + x_1 q_1$; $p_1 - x_1 q_1$; $p_1$. But evidently $p_1 - x_1 q_1$ goes over into $p_2 + x_2 q_2$ when one applies the real finite transformation $x_2 = x_1$, $y_2 = -y_1$ of the group [7].}. It follows from this that every real subgroup of the group [7] can be brought by a real transformation of this group to one of the forms [8] \ldots\ [39] (see \mbox{\Go{lie-tg-III-en-S-97}{p.~97}} ff.). The investigations of \mbox{\Go{lie-tg-III-en-Par-26}{\S~26}}, \mbox{\Go{lie-tg-III-en-S-103}{p.~103}} ff., finally show which among the groups found are conjugate within the real general projective group. In this way one convinces oneself that in the table on \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} f. all real projective groups that leave a real line element invariant are represented.

If finally $g_r$ belongs to our third class, then $G_r$ leaves invariant either a real straight line with two complex conjugate points on it or a real point and two complex conjugate straight lines passing through it. In the first case we transfer the two invariant points by a real projective transformation into the imaginary circular points. Then $g_r$ becomes a real subgroup of the four-term real group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-27}{}
\begin{equation}\tag{27}
\boxed{p, \; q, \; yp - xq, \; xp + yq}\,.
\end{equation}
In the second case we transfer the two invariant straight lines into the two $x + iy = 0$, $x - iy = 0$ and thereby $g_r$ into a real subgroup of the four-term real group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-28}{}
\begin{equation}\tag{28}
\boxed{yp - xq, \; xp + yq, \; x^2p + xyq, \; xyp + y^2q}\,,
\end{equation}
which evidently is equally composed with the group (27) and is dualistic to it.
\Folio{383}{Chapter 19}{lie-III-later}{\PrintNumber{383}{383}}We need, however, consider only such subgroups of these two groups as leave no real line element fixed.

If a real subgroup of (27) contains no infinitesimal translation, it has one of the three forms:
\begin{gather*}
yp - xq + \alpha p + \beta q, \; xp + yq + \lambda p + \mu q \\
yp - xq + c(xp + yq) + \alpha p + \beta q, \\
xp + yq + \alpha p + \beta q.
\end{gather*}
Of these forms the third need not be taken into account, since under it infinitely many real line elements remain invariant. In the first two cases one can always attain by a real transformation:
\[
x_1 = x + a, \quad y_1 = y + b
\]
the two forms:
\hypertarget{lie-tg-III-en-Kap-19-Eq-29}{}
\begin{equation}\tag{29}
\boxed{yp - xq, \; xp + yq} \qquad \boxed{yp - xq + c(xp + yq)}
\end{equation}
where the real constant $c$, by virtue of the interchangeability of $x$ and $y$, can be restricted to the values $c \geqq 0$.

If a real subgroup $\gamma$ of (27) contained only one infinitesimal real translation $\alpha p + \beta q$, then this would generate a one-term invariant subgroup of $\gamma$, and thus $\gamma$, as one sees at once, would have one of the two forms:
\[
\alpha p + \beta q; \quad \alpha p + \beta q, \; xp + yq + \lambda p + \mu q
\]
and would therefore leave infinitely many real line elements at rest.

If finally a real subgroup of (27) leaving no real line element fixed contains both $p$ and $q$, then it has the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-30}{}
\begin{equation}\tag{30}
\boxed{p, \; q, \; yp - xq + c(xp + yq)}\,,
\end{equation}
where one can assume $c \geqq 0$.

In similar manner one recognizes that every real subgroup of (28) that leaves no real line element invariant can be brought by a real projective transformation to one of the forms (29) and:
\hypertarget{lie-tg-III-en-Kap-19-Eq-31}{}
\begin{equation}\tag{31}
\boxed{yp - xq + c(xp + yq), \; x^2p + xyq, \; xyp + y^2q}
\end{equation}

Now all the real projective groups of the plane have hereby been determined. Since the second of groups (26), \mbox{\Go{lie-tg-III-en-S-381}{p.~381}}, is evidently similar by a real projective transformation to the group:
\[
p + xq, \; xp + 2yq, \; (x^2 - y)p + xyq
\]
\Folio{384}{Chapter 19}{lie-III-later}{\PrintNumber{384}{384}}of the real conic section $y - \frac{1}{2} x^2 = 0$, it follows that one need only add to the groups on \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} f. the groups:
\hypertarget{lie-tg-III-en-Kap-19-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
{\setlength{\fboxrule}{1.2pt}\boxed{p + x^2p + xyq, \; q + xyp + y^2q, \; yp - xq}} \\[4pt]
\boxed{p, \; q, \; yp - xq, \; xp + yq} \;\sim\; \boxed{x^2p + xyq, \; xyp + y^2q, \; yp - xq, \; xp + yq} \\[4pt]
\boxed{\begin{gathered}
p, \; q, \; yp - xq + c(xp + yq) \\[-2pt]
{\scriptstyle (c \geqq 0)}
\end{gathered}} \;\sim\; \boxed{\begin{gathered}
x^2p + xyq, \; xyp + y^2q, \; yp - xq - c(xp + yq) \\[-2pt]
{\scriptstyle (c \geqq 0)}
\end{gathered}} \\[4pt]
{\setlength{\fboxrule}{1.2pt}\boxed{yp - xq, \; xp + yq}} \qquad {\setlength{\fboxrule}{1.2pt}\boxed{yp - xq + c(xp + yq) \quad {\scriptstyle (c \geqq 0)}}}
\end{gathered}\right.
\end{equation}
to have one and only one representative also for each type of real projective group of the plane. It should still be mentioned that all groups designated here or on \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} f. as dualistic to one another are so by a \textit{real} dualistic transformation.

Just as we have determined all real groups of point transformations of the plane, one can of course also seek all real finite contact transformation groups of the plane. We shall not carry out the determination of these groups, but instead shall restrict ourselves to a few remarks about the irreducible ones among them.

A real group $G$ of contact transformations of the plane is irreducible if it leaves no real family of $\infty^2$ curves invariant. If now $G$ is irreducible also as a group of complex contact transformations, hence leaves no imaginary family of $\infty^2$ curves invariant either, then, as one can readily convince oneself, it is either ten-, or seven-, or six-term and similar by a real contact transformation to one of the three groups given in Vol.~II on pp.~432, 425 and 419. If on the other hand $G$ is reducible as a group of complex contact transformations, then it leaves invariant two complex conjugate families, each of $\infty^2$ curves, and, as Engel remarked, can be brought by a real contact transformation to such a form that these two invariant families of curves are defined by the ordinary differential equation of the second order:
\[
\left(\frac{d^2 y}{dx^2}\right)^2 + 1 = 0
\]
\Folio{385}{Chapter 19}{lie-III-later}{\PrintNumber{385}{385}}In this case $G$ is similar by an imaginary contact transformation either to the general projective group of the plane or to certain subgroups of this group.

Finally still a few words on the real groups of Euclidean movements in ordinary space.

All these groups are real subgroups of the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-33}{}
\begin{equation}\tag{33}
\boxed{p, \; q, \; r, \; xq - yp, \; yr - zq, \; zp - xr}
\end{equation}
their determination can be carried out according to the method explained in \mbox{\Go{lie-tg-III-en-Kap-11}{Chapter~11}}. Now since the group:
\[
xq - yp, \; yr - zq, \; zp - xr
\]
evidently contains no real two-term subgroups, one finds without difficulty that every such group which does not coincide with the group (33) can be brought by a real transformation of the group (33) to one of the forms:
\hypertarget{lie-tg-III-en-Kap-19-Eq-34}{}
\begin{equation}\tag{34}
\left\{\begin{gathered}
\boxed{xq - yp, \; yr - zq, \; zp - xr} \qquad \boxed{xq - yp, \; p, \; q, \; r} \\[4pt]
\boxed{xq - yp + cr} \qquad \boxed{xq - yp, \; r} \qquad \boxed{xq - yp + cr, \; p, \; q} \\[4pt]
\boxed{p} \qquad \boxed{p, \; q} \qquad \boxed{p, \; q, \; r}
\end{gathered}\right.
\end{equation}
\EDNote{fn57}{385}{*)}{The real groups of movements were first set up by C.~Jordan (1868 in the Annali di Matematica), the nonreal ones do not occur in his work.}. Here $c$ naturally denotes a real parameter.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{84}
\begin{center}\gesperrt{Real Groups of the $R_n$ with a Real Invariant Equation:}\end{center}
\[
\sum \mathfrak{f}_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0.
\]

We now take up the problem of \mbox{\Go{lie-tg-III-en-Kap-17}{Chapter~17}} again, but restrict ourselves to real groups. Thus we seek all \textit{real} groups in the $n$ \textit{real} variables $x_1 \ldots x_n$ under which a \textit{real} equation of the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-35}{}
\begin{equation}\tag{35}
\sum_{k, \nu}^{1 \ldots n} \mathfrak{f}_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu = 0
\end{equation}
\Folio{386}{Chapter 19}{lie-III-later}{\PrintNumber{386}{386}}with nonvanishing determinant remains invariant and under which the $\infty^{n-1}$ \textit{real} line elements $dx_1 \ldots dx_n$ through every fixed \textit{real} point in general position are transformed in as general a manner as possible. \textit{Here we assume at first the number $n$ to be greater than 2.}

If among the groups sought there were an intransitive one, then under this group space would decompose into $\infty^q$ real $(n - q)$-times extended manifolds, all of which would remain invariant and where $q$ would have one of the values $1, 2 \ldots n - 1$. But then together with each fixed real point in general position a plane bundle of $\infty^{n-q-1}$ real line elements passing through it would remain invariant; hence the real line elements through the fixed point would certainly not be transformed in as general a manner as is consistent with the invariance of equation (35). Consequently the groups sought are all transitive. On the basis of \mbox{\Go{lie-tg-III-en-Thm-33}{Theorem~33}}, \mbox{\Go{lie-tg-III-en-S-366}{p.~366}}, we can thus restrict ourselves from the outset to such groups as have only analytic functions occurring in their transformation equations.

Now let $x_1^0 \ldots x_n^0$ be a real point in general position. By a real translation we can then first transfer this point to the origin of coordinates. We may thus assume without further ado $x_1^0 = \cdots = x_n^0 = 0$. Further, as follows from the known theory of real quadratic forms, by a real linear homogeneous transformation in the $x$ we can always arrange that the equation:
\[
\sum_{k, \nu}^{1 \ldots n} \mathfrak{f}_{k\nu}(0 \ldots 0)\, dx_k\, dx_\nu = 0
\]
takes the simple form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-36}{}
\begin{equation}\tag{36}
dx_1^2 + dx_2^2 + \cdots + dx_m^2 - (dx_{m+1}^2 + \cdots + dx_n^2) = 0
\end{equation}
where the positive integer $m$ satisfies the condition $\frac{1}{2} n \leqq m \leqq n$.

Now since $n > 2$ is assumed, it follows in the same manner as on \mbox{\Go{lie-tg-III-en-S-316}{p.~316}} ff. that every group of the required constitution contains in the neighbourhood of the point $x_1 = \cdots = x_n = 0$ in general position the following infinitesimal transformations:

\textit{Firstly} $n$ real infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-19-Eq-37}{}
\begin{equation}\tag{37}
p_1 + \cdots, \; \cdots, \; p_n + \cdots
\end{equation}
of order zero in the $x$.

\textit{Secondly} either $\frac{n(n - 1)}{1 \mathbin{.} 2}$ or $\frac{n(n - 1)}{1 \mathbin{.} 2} + 1$ independent real
\Folio{387}{Chapter 19}{lie-III-later}{\PrintNumber{387}{387}}infinitesimal transformations of first order from which no transformation of second or higher order can be linearly deduced. In the first case these transformations have the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-38}{}
\begin{equation}\tag{38}
\left\{\begin{gathered}
x_\mu p_\nu - x_\nu p_\mu + \cdots, \quad x_\mu p_{m+k} + x_{m+k} p_\mu + \cdots \\
x_{m+k} p_{m+j} - x_{m+j} p_{m+k} + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m),}
\end{gathered}\right.
\end{equation}
In the second a real transformation of the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-39}{}
\begin{equation}\tag{39}
\sum_{1}^{n}{}^{\nu} x_\nu p_\nu + \cdots
\end{equation}
is added to those just written.

Infinitesimal transformations of higher order either do not occur at all, or there occur $n$ such ones of second order, namely:
\hypertarget{lie-tg-III-en-Kap-19-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{gathered}
2 x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau - \left(\sum_{1}^{m}{}^{\nu} x_\nu^2 - \sum_{1}^{n-m}{}^{k} x_{m+k}^2\right) p_\mu + \cdots \\
2 x_{m+j} \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \left(\sum_{1}^{m}{}^{\nu} x_\nu^2 - \sum_{1}^{n-m}{}^{k} x_{m+k}^2\right) p_{m+k} + \cdots \\
{\scriptstyle (\mu = 1 \ldots m;\; j = 1 \ldots n - m).}
\end{gathered}\right.
\end{equation}

These transformations, which naturally must be real, can however occur only when a transformation of the form (39) is present. Infinitesimal transformations of third and higher order are excluded.

If therefore a group of the required constitution contains a transformation of the form (39), then only two cases are conceivable. Either it is generated by $\frac{n(n+1)}{1 \mathbin{.} 2} + 1$ infinitesimal transformations of the form (37), (38), (39), or by $\frac{(n+1)(n+2)}{1 \mathbin{.} 2}$ transformations of the form (37) $\ldots$ (40). In the first case one recognizes, by combining what was said on \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f. with the developments in Vol.~I, pp.~616---618, that the group is similar by a real point transformation of the $R_n$ to the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-41}{}
\begin{equation}\tag{41}
\boxed{\begin{gathered}
p_1 \cdots p_n,\; x_1 p_1 + \cdots + x_n p_n,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
In the second case it follows similarly that by a real point transformation the group acquires the form:
\Folio{388}{Chapter 19}{lie-III-later}{\PrintNumber{388}{388}}
\hypertarget{lie-tg-III-en-Kap-19-Eq-42}{}
\begin{equation}\tag{42}
\boxed{\begin{gathered}
p_1 \ldots p_n,\; U,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
2 x_\mu U - \left(\sum_{1}^{m}{}^{\tau} x_\tau^2 - \sum_{1}^{n-m}{}^{s} x_{m+s}^2\right) p_\mu \\
2 x_{m+k} U + \left(\sum_{1}^{m}{}^{\tau} x_\tau^2 - \sum_{1}^{n-m}{}^{s} x_{m+s}^2\right) p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
where $x_1 p_1 + \cdots + x_n p_n = U$ is set as an abbreviation.

Now only the real groups of the $R_n$ generated by $\frac{n(n+1)}{1 \mathbin{.} 2}$ independent infinitesimal transformations of the form (37), (38) remain to be found.

Let $g$ be such a group and let $G$ be the group of complex transformations belonging to it according to \mbox{\Go{lie-tg-III-en-S-362}{p.~362}}. If we imagine introduced in $G$ in place of $x_1 \ldots x_n$ the new variables:
\[
x_1' = x_1, \ldots, x_m' = x_m,\; x_{m+1}' = i x_{m+1}. \ldots,\; x_n' = i x_n
\]
then we obtain a group generated by $\frac{n(n+1)}{1 \mathbin{.} 2}$ infinitesimal transformations of the form:
\[
p_\mu' + \cdots,\; x_\mu' p_\nu' - x_\nu' p_\mu' + \cdots \range{\mu, \nu = 1 \ldots n}
\]
which according to \mbox{\Go{lie-tg-III-en-S-333}{p.~333}} can be transferred by a point transformation of the form:
\[
\mathfrak{x}_1 = x_1' + \cdots,\; \cdots,\; \mathfrak{x}_n = x_n' + \cdots
\]
either into the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-43}{}
\begin{equation}\tag{43}
\mathfrak{p}_\mu,\; \mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
of all Euclidean movements or into the projective group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-44}{}
\begin{equation}\tag{44}
\mathfrak{p}_\mu - \mathfrak{x}_\mu \mathfrak{U},\quad \mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu \range{\mu, \nu = 1 \ldots n}
\end{equation}
of the manifold of second degree $\mathfrak{x}_1^2 + \cdots + \mathfrak{x}_n^2 - 1 = 0$. We can therefore conclude that $G$ in any case is similar by a real or imaginary point transformation to one of the two groups (43), (44), and indeed by a point transformation behaving regularly in the neighbourhood of the origin of coordinates.

First we consider the case where $G$ is similar to the group (43).

Of the group (43) of Euclidean movements we know (see \mbox{\Go{lie-tg-III-en-S-357}{p.~357}}) that it contains only \textit{one} $n$-term invariant subgroup with
\Folio{389}{Chapter 19}{lie-III-later}{\PrintNumber{389}{389}}infinitesimal transformations interchangeable by pairs, namely the group $\mathfrak{p}_1 \allowbreak{}\ldots \mathfrak{p}_n$ of all translations. Of course the corresponding fact holds for the group $G$ similar to it. This group too can contain only \textit{one} $n$-term invariant subgroup whose transformations are interchangeable by pairs. This invariant subgroup $\gamma$ of G
must according to \mbox{\Go{lie-tg-III-en-S-363}{p.~363}} f. contain $n$ independent \textit{real} infinitesimal transformations which, as one easily convinces oneself, are all of order zero in $x_1 \ldots x_n$ and thus have the form:
\[
p_1 + \cdots,\; \cdots,\; p_n + \cdots
\]
On the basis of \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f. we can therefore conclude that $\gamma$ is similar by a real point transformation of the form:
\[
\bar{x}_\nu = x_\nu + \cdots \range{\nu = 1 \ldots n}
\]
to the group $\bar{p}_1 \allowbreak{}\ldots \bar{p}_n$ of all translations. If we execute this transformation upon $G$, then $G$ takes the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-45}{}
\begin{equation}\tag{45}
\left\{\begin{gathered}
\bar{p}_1 \cdots \bar{p}_n,\; \bar{x}_\mu \bar{p}_\nu - \bar{x}_\nu \bar{p}_\mu + \cdots,\; \bar{x}_\mu \bar{p}_{m+k} + \bar{x}_{m+k} \bar{p}_\mu + \cdots \\
\bar{x}_{m+k} \bar{p}_{m+j} - \bar{x}_{m+j} \bar{p}_{m+k} + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}\right.
\end{equation}
and in this new group $\bar{p}_1 \allowbreak{}\ldots \bar{p}_n$ must, of course, be an invariant subgroup. From this it follows immediately that in the infinitesimal transformations (45) the terms left out of second and higher order vanish.

If therefore the group $G$ is similar by a real or imaginary point transformation to the group (43) of Euclidean movements, then it is similar by a real point transformation to the group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-46}{}
\begin{equation}\tag{46}
\boxed{\begin{gathered}
p_1 \ldots p_n,\; x_\mu p_\nu - x_\nu p_\mu,\; x_\mu p_{m+k} + x_{m+k} p_\mu \\
x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
Of course the same holds for the real group $g$ to which $G$ belongs.

Secondly, let $G$ be similar to the group (44) by a real or imaginary point transformation.

According to \mbox{\Go{lie-tg-III-en-S-359}{p.~359}}, Proposition 1, the group (44) is contained in only one finite continuous group under which the $\infty^{n-1}$ line elements through every fixed point in general position are transformed in the most general manner, that is, by an $(n^2 - 1)$-term group, namely only in the $n(n+2)$-term general projective group:
\hypertarget{lie-tg-III-en-Kap-19-Eq-47}{}
\begin{equation}\tag{47}
\mathfrak{p}_\mu,\; \mathfrak{x}_\mu \mathfrak{p}_\nu,\; \mathfrak{x}_\mu \mathfrak{U} \range{\mu, \nu = 1 \ldots n}
\end{equation}
\Folio{390}{Chapter 19}{lie-III-later}{\PrintNumber{390}{390}}of the space $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$. The group $G$ which is similar to the group (44) by a point transformation regular in the neighbourhood of the origin of coordinates can therefore in any case be contained in only one finite continuous group $\Gamma$ under which the line elements through the origin of coordinates, as soon as the latter is kept fixed, are transformed in the most general manner. This group $\Gamma$ is $n(n+2)$-term and, since it is unique in its kind, contains $n(n+2)$ independent \textit{real} infinitesimal transformations which according to Vol.~I, Chap.~29 have the form:
\begin{gather*}
p_\mu + \cdots,\; x_\mu p_\nu + \cdots,\; x_\mu \sum_{1}^{n}{}^{\tau} x_\tau p_\tau + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots n).}
\end{gather*}
From this it follows first that $\Gamma$ is similar by a real transformation of the form:
\[
\mathfrak{x}_1 = x_1 + \cdots,\quad \mathfrak{x}_n = x_n + \cdots
\]
to the group (47) (cf. \mbox{\Go{lie-tg-III-en-S-364}{p.~364}} f.). At the same time, however, it follows that under this transformation the group $G$ goes over into a \textit{projective} group of the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-48}{}
\begin{equation}\tag{48}
\left\{\begin{gathered}
\mathfrak{p}_1 + \cdots,\; \cdots,\; \mathfrak{p}_n + \cdots \\
\mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu + \cdots,\; \mathfrak{x}_\mu \mathfrak{p}_{m+k} + \mathfrak{x}_{m+k} \mathfrak{p}_\mu + \cdots \\
\mathfrak{x}_{m+k} \mathfrak{p}_{m+j} - \mathfrak{x}_{m+j} \mathfrak{p}_{m+k} + \cdots \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}\right.
\end{equation}
whose infinitesimal transformations are all real.

Since the group (48) is projective and similar to the group (44), it is itself, according to \mbox{\Go{lie-tg-III-en-Thm-19}{Theorem~19}}, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, the projective group of a nondegenerate manifold of second degree. In our case the equation of this manifold is evidently real. Consequently the $(n - 1)$-times extended polar plane belonging to the origin of coordinates is also real. Since moreover the origin of coordinates is a point in general position and therefore does not lie on its polar plane, we can send its polar plane to infinity by a real projective transformation of the form $\mathfrak{x}_\nu' = \mathfrak{x}_\nu + \cdots$. In this process the group (48) will assume the simple form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-48p}{}
\begin{equation}\tag{48'}
\left\{\begin{gathered}
\mathfrak{p}_1 + \cdots,\; \cdots,\; \mathfrak{p}_n + \cdots \\
\mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu,\quad \mathfrak{x}_\mu \mathfrak{p}_{m+k} + \mathfrak{x}_{m+k} \mathfrak{p}_\mu \\
\mathfrak{x}_{m+k} \mathfrak{p}_{m+j} - \mathfrak{x}_{m+j} \mathfrak{p}_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}\right.
\end{equation}
But now the $\infty^1$ manifolds:
\[
\mathfrak{x}_1^2 + \cdots + \mathfrak{x}_m^2 - (\mathfrak{x}_{m+1}^2 + \cdots + \mathfrak{x}_n^2) = \frac{1}{a}
\]
\Folio{391}{Chapter 19}{lie-III-later}{\PrintNumber{391}{391}}are evidently the only nondegenerate manifolds of second degree remaining invariant under the $\frac{n(n-1)}{1 \mathbin{.} 2}$ infinitesimal transformations:
\begin{gather*}
\mathfrak{x}_\mu \mathfrak{p}_\nu - \mathfrak{x}_\nu \mathfrak{p}_\mu,\; \mathfrak{x}_\mu \mathfrak{p}_{m+k} + \mathfrak{x}_{m+k} \mathfrak{p}_\mu \\
\mathfrak{x}_{m+k} \mathfrak{p}_{m+j} - \mathfrak{x}_{m+j} \mathfrak{p}_{m+k}
\end{gather*}
Consequently the infinitesimal transformations of order zero among transformations $(48')$ can be brought to the form:
\begin{gather*}
\mathfrak{p}_\mu - a \mathfrak{x}_\mu \mathfrak{U},\; \mathfrak{p}_{m+k} + a \mathfrak{x}_{m+k} \mathfrak{U} \\
{\scriptstyle (\mu = 1 \ldots m;\; k = 1 \ldots n - m),}
\end{gather*}
where $a$ must be a real constant different from zero. Finally, by a real projective transformation one can make $a$ equal either to $-1$ or to $+1$.

If therefore $G$ is similar to the group (44) by a real or imaginary point transformation, there always exists a real point transformation under which $G$ and hence also $g$ takes either the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-49}{}
\begin{equation}\tag{49}
\boxed{\begin{gathered}
p_\mu + x_\mu U,\; p_{m+k} - x_{m+k} U,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
or the form:
\hypertarget{lie-tg-III-en-Kap-19-Eq-50}{}
\begin{equation}\tag{50}
\boxed{\begin{gathered}
p_\mu - x_\mu U,\; p_{m+k} + x_{m+k} U,\; x_\mu p_\nu - x_\nu p_\mu \\
x_\mu p_{m+k} + x_{m+k} p_\mu,\; x_{m+k} p_{m+j} - x_{m+j} p_{m+k} \\
{\scriptstyle (\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots n - m)}
\end{gathered}}
\end{equation}
If in particular $n = 2m$, the real projective transformation:
\[
x_\mu' = x_{m+\mu},\; x_{m+\mu}' = x_\mu \range{\mu = 1 \ldots m}
\]
evidently makes these two forms similar to one another.

With this all real groups of the form (37), (38) have also been found, and the problem we had set ourselves is settled. We obtain the following

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{35} \gesperrt{\textit{If a real continuous group in $n > 2$ real variables $x_1 \ldots x_n$ leaves a real equation:}}
\[
\sum_{k\nu}^{1 \ldots n} \mathfrak{f}_{k\nu}(x_1 \ldots x_n)\, dx_k dx_\nu = 0
\]
\gesperrt{\textit{with non-identically vanishing determinant invariant, and if moreover it is so constituted that the $\infty^{n-1}$ real}}
\Folio{392}{Chapter 19}{lie-III-later}{\PrintNumber{392}{392}}\gesperrt{\textit{line elements through every fixed point in general position are transformed in as general a manner as possible, then it has either $\frac{(n+1)(n+2)}{1 \mathbin{.} 2}$ or $\frac{n(n+1)}{1 \mathbin{.} 2} + 1$ or $\frac{n(n+1)}{1 \mathbin{.} 2}$ parameters. In the first case it is similar by a real point transformation of the $R_n$ to a group of the form (42), \mbox{\Go{lie-tg-III-en-S-388}{p.~388}}, where $m$ is one of the integers satisfying the condition $\frac{1}{2} n \leqq m \leqq n$. In the second case it is similar by a real point transformation to a group of the form (41). In the third case it can be transferred by a real point transformation either into a group of the form (46), \mbox{\Go{lie-tg-III-en-S-389}{p.~389}}, or into the real projective group of such a nondegenerate manifold of second degree as is represented by a real equation between $x_1 \ldots x_n$.}}

As regards finally the case $n = 2$, we can be very brief.

If a real group of the plane leaves a real equation:
\[
\alpha(x, y)\, dx^2 + 2\beta(x, y)\, dx\, dy + \gamma(x, y)\, dy^2 = 0
\]
with non-identically vanishing determinant $\beta^2 - \alpha\gamma$ invariant, one can first arrange by a real point transformation that the equation takes one of the two forms:
\[
dx^2 + dy^2 = 0,\quad dx\, dy = 0
\]
In addition, the requirement is still to be added that the $\infty^1$ real line elements through every fixed real point in general position be transformed in as general a manner as possible, hence by a one-term group. The different forms to which such a group can be brought, if it is finite, result at once if one makes use of the developments on \mbox{\Go{lie-tg-III-en-S-370}{p.~370}}---\mbox{\Go{lie-tg-III-en-S-380}{p.~380}}.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{393}{Chapter 19}{lie-III-later}{\PrintNumber{393}{393}}
\LieAbtheilung{lie-tg-III-en}{V}{Investigations on the Foundations of Geometry.}{Part V. Investigations on the Foundations of Geometry.}

Starting from a number of simple fundamental concepts and axioms, \gesperrt{Euclid} developed geometry purely geometrically, without using analytic aids. Admirable though his edifice of theorems is, nevertheless, if one considers the foundations used in it, it still leaves something to be desired.

For first, it is not apparent whether the system of Euclidean fundamental concepts and axioms is really complete. Moreover, it is now probably generally acknowledged that \gesperrt{Euclid} in the course of the development tacitly introduced assumptions which should have been formulated as axioms. For example, the introduction of the concept of area by \gesperrt{Euclid} rests on an actual axiom which he did not state.

But secondly, it is conceivable that certain of the Euclidean axioms are superfluous, that is, that they can be proved on the basis of the earlier definitions and axioms.

At bottom it is \textit{in the first instance} much more important to obtain certainty as to whether one possesses a completely sufficient system of fundamental concepts and axioms than to inquire about possibly superfluous axioms. Nevertheless, the question of the extent to which the Euclidean system of axioms must be completed still awaits its definitive settlement. The second question has been pursued all the more eagerly, for the more recent investigations on the foundations of geometry were actually prompted only by the question of the provability or unprovability of the eleventh Euclidean axiom, the parallel axiom.

\medskip

After several mathematicians, particularly \gesperrt{Legendre}, had made numerous unsuccessful attempts to prove the parallel axiom, first \gesperrt{Lobachevsky} (1829) and shortly afterwards \gesperrt{Bolyai} (1832) succeeded in showing indirectly the unprovability of the axiom,
\Folio{394}{Chapter 19}{lie-III-later}{\PrintNumber{394}{394}}for they showed that a geometry can be constructed in which the parallel axiom is not used at all. From older letters by \gesperrt{Gauss}, which were, to be sure, published only much later, it appears that \gesperrt{Gauss} had already arrived at similar results long before.

Today one must actually be astonished that mathematicians first had to be enlightened in this roundabout way on the necessity of the parallel axiom, whereas a single glance at the surface of the sphere might have shown them that without the parallel axiom too a contradiction-free geometry is possible which in any case within a suitably chosen region satisfies the preceding axioms of \gesperrt{Euclid}.

\gesperrt{Lobachevsky} and \gesperrt{Bolyai} had developed their geometry entirely in \gesperrt{Euclid}'s manner, hence purely geometrically. \gesperrt{Riemann} was the first to apply analytic aids in order to obtain insight into the foundations of geometry. Unfortunately we possess no detailed account of his investigations from his hand, but are left to rely on the very brief and therefore often hard-to-understand explanations in his habilitation lecture given in 1854\EDNote{fn58}{394}{*)}{Abh. d. Gött. Akad. Vol.~13, 1867. \gesperrt{Riemann}'s collected works, 1st ed., pp.~254 ff.}.

\gesperrt{Riemann} places at the head of his investigation the proposition that space is a number manifold, that is, that the points of space can be determined by coordinates. He then asks which properties must be attributed to this number manifold in order that Euclidean geometry or a similar geometry may hold in it. The answering of this question is evidently a purely analytic problem that can be solved on its own.

Admittedly, in \gesperrt{Riemann}'s account the true significance of the proposition that space is a number manifold does not emerge. \gesperrt{Riemann} seeks to prove this proposition, but his proof cannot be regarded as sound. If one really wishes to prove that space is a number manifold, one must undoubtedly first set up no small number of axioms, and \gesperrt{Riemann} does not seem to have been aware of this. However, one must also bear in mind that \gesperrt{Riemann}'s aim was to give the problem a purely analytic formulation by introducing the number manifold, and that to him the assumptions under which the introduction of the number manifold becomes possible were of secondary importance. In addition, his treatise was a trial lecture
\Folio{395}{Chapter 19}{lie-III-later}{\PrintNumber{395}{395}}and was not intended for publication. Had he come to publish it himself, he would certainly have done many things differently.

Incidentally, the introduction of the number manifold into the investigations on the foundations of geometry is by no means an arbitrary act, but is grounded in the nature of the matter. For in constructing geometry different stages are to be distinguished. One stage is independent of the parallel axiom as well as of the concepts of area and irrational number. But there are also higher stages, among others one in which the concept of irrational number cannot be avoided and in which it must be introduced as an axiom that at least the straight line is a number manifold. Mr.~\gesperrt{G.~Cantor}
is the first who pointed out the necessity of introducing an axiom of this kind if one wishes to bring the edifice of geometry to completion.

\gesperrt{Riemann} bases the geometry of the number manifold on the concept of the arc element, from which the concept of the length of a finite line is obtained by integration. He requires that the square of the arc element be an entire homogeneous function of the second degree of the differentials of the coordinates. By adding, among other things, the requirement that every line can be moved arbitrarily without alteration of its length, he arrives at the result that besides Euclidean geometry two other geometries are possible. Of these, one coincides with the geometry established by \gesperrt{Lobachevsky}, the other corresponds to the geometry on the surface of the sphere.

\gesperrt{Riemann}'s investigations on the arc element, which, to be sure, \gesperrt{Riemann} himself only sketched, are of the greatest interest above all from the standpoint of analysis. Among other things they were probably the occasion for Messrs.~\gesperrt{Lipschitz} and \gesperrt{Christoffel} later (from 1870 onwards) developing the theory of differential expressions of the second degree, for in any case Mr.~\gesperrt{Lipschitz}, in developing his theory, also pursued the aim of deciding whether the assertions made by \gesperrt{Riemann} were correct. On the other hand, one cannot deny that the considerations of \gesperrt{Riemann} give little insight into the actual object of the investigation, namely the foundations of geometry. For \gesperrt{Riemann}'s axioms all relate to the arc element, hence only to properties of space in the infinitesimal. If one wishes to infer from them the constitution of space within a finite region, one must first carry out an integration. Now since axioms which are to serve for a purely
\Folio{396}{Chapter 19}{lie-III-later}{\PrintNumber{396}{396}}geometric construction of geometry must be elementary, and since neither arc element nor integration is an elementary concept, it is clear that the axioms of \gesperrt{Riemann} are unusable for such a purpose.

The deficiency of \gesperrt{Riemann}'s axioms just discussed was avoided by Mr.~v.~\gesperrt{Helmholtz} in his well-known paper\EDNote{fn59}{396}{*)}{``Ueber die Thatsachen, die der Geometrie zu Grunde liegen'', Gött. Nachr. 1868, pp.~193---221; see also his collected scientific papers, Vol.~II, pp.~618---639.} of 1868, though perhaps unconsciously, in that he set up certain axioms which related to points at finite distance from one another and attempted to deduce from them \gesperrt{Riemann}'s axiom concerning the arc element.

From the outset Mr.~v.~\gesperrt{Helmholtz} expressly formulates as an axiom that space is a number manifold. In this lies an advance over \gesperrt{Riemann}, although undoubtedly Mr.~v.~\gesperrt{Helmholtz} too decidedly underestimates the import of this axiom when at the conclusion of his paper (on p.~221) he asserts that the axioms he has established ``assume less than the geometrical proofs ordinarily given presuppose.'' This assertion is quite certainly incorrect, especially since the remaining axioms of \gesperrt{Helmholtz} contain certain superfluous assumptions.

A further advance in comparison with \gesperrt{Riemann} consists in the fact that Mr.~v.~\gesperrt{Helmholtz} operates directly with the family of movements of space by conceiving them as a family of transformations of the number manifold concerned. He even \textit{on one occasion} executes two such movements one after the other and makes use of the circumstance that these two movements taken together can be replaced by a third movement. Thus in a certain sense he makes use of the group property of the movements, though without knowing the general concept of group.

But even if \gesperrt{Helmholtz}'s paper marks a certain advance in its assumptions over the older investigations of \gesperrt{Riemann}, one should not overlook that in mathematical value it falls short of \gesperrt{Riemann}'s work. For whereas it has turned out that the method sketched by \gesperrt{Riemann} really leads to the proof of the propositions he established, we shall see later that the analytic aids which Mr.~v.~\gesperrt{Helmholtz} uses do not suffice to reach the goal and that Mr.~v.~\gesperrt{Helmholtz} in the course of his investigation introduces \textit{a series of incorrect assumptions}.

\Folio{397}{Chapter 19}{lie-III-later}{\PrintNumber{397}{397}}
If we collect the ideas underlying the work of \gesperrt{Riemann} and Mr.~v.~\gesperrt{Helmholtz}, we can say that the two investigators, even if only implicitly, posed a new problem which we shall designate as the \gesperrt{Riemann-Helmholtz} problem\EDNote{fn60}{397}{*)}{At bottom the problem probably originates properly from \gesperrt{Riemann} already. We believe, however, that our designation of the problem is also quite justified, for Mr.~v.~\gesperrt{Helmholtz} first recognized that by \gesperrt{Riemann}'s theory the problem is not yet settled. Neither of the two gave an actual formulation of the problem.}, and which can be stated briefly as follows: \textit{Such properties are to be found as belong both to the family of Euclidean and to the two families of non-Euclidean movements, and by which these three families are distinguished above all other possible families of movements of a number manifold.}

\medskip

When in 1869 \gesperrt{Lie} had communicated his first investigations on continuous groups to his friend \gesperrt{F.~Klein}, \gesperrt{Klein} very soon directed \gesperrt{Lie}'s attention to the investigations of \gesperrt{Riemann} and \gesperrt{Helmholtz} and emphasized that in them the concept of the continuous group played a role implicitly (cf. \gesperrt{Lie}'s article in Math. Ann. Vol.~16, p.~527). But it was only in 1884, at repeated prompting from \gesperrt{Klein}, that \gesperrt{Lie} undertook to examine the developments of \gesperrt{Helmholtz} closely and to give a detailed group-theoretic treatment of the \gesperrt{Riemann-Helmholtz} problem in ordinary three-times extended space. For \gesperrt{Lie} this presented no difficulty, since by then he had long since determined all finite continuous groups of this space. \gesperrt{Lie} first made the results of this investigation known in 1886 in the Leipziger Berichten without communicating the calculations required for their derivation. In two longer papers of the year 1890, likewise in the Leipziger Berichten, he then gave not merely a detailed critique of the developments of \gesperrt{Helmholtz}, but also, and this was the chief purpose of these works, several new solutions of the \gesperrt{Riemann-Helmholtz} problem.

The following chapters are a reworking and partly a supplement of the papers mentioned which \gesperrt{Lie} has published on the subject.

\medskip

Chapter 20 contains certain theories best presented on their own before one enters upon the discussion of \gesperrt{Helmholtz}'s
\Folio{398}{Chapter 19}{lie-III-later}{\PrintNumber{398}{398}}developments. For a part of the axioms formulated by Mr.~v.~\gesperrt{Helmholtz} can, as we shall see, be formulated thus: the family of movements constitutes a group, and under this group two points have one and only one invariant, and all invariants of more than two points can be expressed by the invariants of pairs of points. If now one wishes to examine the import of \gesperrt{Helmholtz}'s axioms, it is necessary to know from the outset all groups that satisfy the requirements just formulated, and since the problem, already important in itself, of determining these groups cannot be accomplished without some effort of calculation, it appears advisable to carry out this determination separately.

\mbox{\Go{lie-tg-III-en-Kap-21}{Chapter~21}} gives a detailed critique of the developments and axioms of \gesperrt{Helmholtz}, and then in Chapters 22 and 23 various solutions of the \gesperrt{Riemann-Helmholtz} problem in ordinary space and in $n$-times extended space are explained. Finally, in \mbox{\Go{lie-tg-III-en-Kap-24}{Chapter~24}} some more recent investigations on the foundations of geometry are discussed and criticized.

We cannot conclude these preliminary remarks without expressly emphasizing that the following investigations lay no claim to being philosophical speculations on the foundations of geometry; they wish to be no more than a careful group-theoretic treatment of the group-theoretic problem which we have designated as the \gesperrt{Riemann-Helmholtz} problem. At the end of the Part we shall in a few words discuss the benefit which settling this problem can afford for the construction of a system of geometry. Even if we make no attempt at this here, we shall nevertheless express as our conviction the view that it is by no means impossible to formulate a system of geometrical axioms which is sufficient and at the same time contains nothing superfluous. Unfortunately, it is beyond doubt that there are only very few investigations which have really advanced the problem of the foundations of geometry.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{399}{Chapter 20}{lie-III-later}{\PrintNumber{399}{399}}
\LieKapitel{lie-tg-III-en}{20}{Determination of All Groups of $R_3$ for Which Two Points Have One and Only One Invariant, Whereas More Than Two Points Have No Essential Invariant}{Chapter 20. Determination of All Groups of R 3 for Which Two Points Have One and Only One Invariant, Whereas More Than Two Points Have No Essential Invariant}

The developments of the present chapter follow on from §~59 of Volume I (pp.~218 ff.). We then introduced the concept of an “invariant of several points”. Now we wish to determine all finite continuous groups of $R_3$ which fulfil certain requirements with regard to the invariants of any number of points. With respect to each such group, two points are to have one and only one invariant, whereas all invariants of $s > 2$ points are always to be expressible in terms of the invariants of the pairs of points contained among these $s$ points. If accordingly, in agreement with Vol.~I, p.~219, we call an invariant of $s$ points \terminology{essential}\deutsch{wesentlich} when it cannot be expressed in terms of the invariants of systems of $s - 1$ or still fewer points each, then, as was already done in the title of the chapter, we can also formulate our problem as follows:

\textit{All finite continuous groups of $R_3$ are to be determined for which two points have one and only one invariant, whereas more than two points never have an essential invariant.}

We will first solve this problem without regard to reality conditions, thus seeking first all groups of complex transformations having the stated properties. Only afterwards will we solve the problem also for groups of real transformations\EDNote{fn61}{399}{*)}{Lie already indicated the results to which the present chapter leads in 1886 in the Leipziger Berichten, pp.~337 ff.; he first gave detailed proofs in 1890 (ibid. pp.~355--418). What follows is a revision of the last-mentioned article.}.

We have already expressed ourselves on \mbox{\Go{lie-tg-III-en-S-397}{p.~397}} f. concerning the reasons which have induced us to place the present chapter before proceeding to the actual investigations on the foundations of geometry.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{85}
\begin{center}\emphasis{Characteristic Properties of the Groups Sought.}\end{center}

Let
\begin{gather*}
X_k f = \xi_k(x, y, z)\, p + \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r \\
\range{k = 1 \ldots m}.
\end{gather*}
\Folio{400}{Chapter 20}{lie-III-later}{\PrintNumber{400}{400}}be an $m$-term group of the required nature. If
\hypertarget{lie-tg-III-en-Kap-20-Eq-1}{}
\begin{equation}\tag{1}
x_1, y_1, z_1;\; x_2, y_2, z_2;\; \ldots;\; x_s, y_s, z_s
\end{equation}
are any $s$ arbitrary points of $R_3$ and we put:
\[
\xi_k(x_\nu, y_\nu, z_\nu)\, p_\nu + \eta_k(x_\nu, y_\nu, z_\nu)\, q_\nu + \zeta_k(x_\nu, y_\nu, z_\nu)\, r_\nu = X_k^{(\nu)} f,
\]
then, first, the $r$ linear partial differential equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-2}{}
\begin{equation}\tag{2}
X_k^{(1)} f + X_k^{(2)} f = 0 \range{k = 1 \ldots m}
\end{equation}
in the 6 variables $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$ must have one and only one solution:
\hypertarget{lie-tg-III-en-Kap-20-Eq-3}{}
\begin{equation}\tag{3}
J(x_1, y_1, z_1;\; x_2, y_2, z_2)
\end{equation}
in common. Secondly, if $s > 2$, all the joint solutions of the $m$ equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-4}{}
\begin{equation}\tag{4}
X_k^{(1)} f + X_k^{(2)} f + \cdots + X_k^{(s)} f = 0 \range{k = 1 \ldots m}
\end{equation}
in the $3s$ variables $x_k, y_k, z_k$ in terms of the $\frac{s(s - 1)}{1 \mathbin{.} 2}$ functions:
\hypertarget{lie-tg-III-en-Kap-20-Eq-5}{}
\begin{equation}\tag{5}
J(x_\lambda, y_\lambda, z_\lambda;\; x_\mu, y_\mu, z_\mu) \range{\lambda = 1 \ldots s - 1;\; \mu = \lambda + 1, \ldots s}
\end{equation}
must be expressible.

First of all it should be noted that every group of the required nature must be transitive. Indeed, if the group $X_1 f \ldots X_m f$ were intransitive, then the equations:
\[
X_k f = 0 \range{k = 1 \ldots m}
\]
would in any case already have one solution in common, and the equations (2) would therefore possess at least two independent joint solutions, in contradiction with our requirements.

To find further properties of the groups sought, we recall that the $m$ infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-6}{}
\begin{equation}\tag{6}
X_k^{(1)} f + X_k^{(2)} f + \cdots + X_k^{(s)} f \range{k = 1 \ldots m}
\end{equation}
generate an $r$-term group in the $3s$ variables (1), which indicates how the system of the $s$ points (1) of $R_3$ is transformed under the group $X_1 f \ldots X_m f$.
Further, we will assume that the $s$ points (1) with respect to the group $X_1 f \ldots X_m f$ are points in general position and also in general \textit{mutual} position, so that the system of values (1) is a system of values in general position with respect to the group (6).

Under these assumptions one can easily see which new positions the system of the $s$ points (1) can assume under the transformations of the group (6). Indeed, according to Vol.~I, p.~216, the mobility of this point system is in general subject only to the condition that each invariant of the
\Folio{401}{Chapter 20}{lie-III-later}{\PrintNumber{401}{401}}group (6) must have the same numerical value for all positions of the point system. Thus, if we denote the position of the point $x_k, y_k, z_k$ after an arbitrary transformation of the group $X_1 f \ldots X_m f$ by $x_k', y_k', z_k'$ and recall that all the invariants of the group (6) are to be expressible in terms of the invariants (5), we recognise that the $s$ points (1) can pass into all points $x_k', y_k', z_k'$ $(k = 1 \ldots s)$ which satisfy the equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-7}{}
\begin{equation}\tag{7}
\left\{
\begin{gathered}
J(x_\lambda', y_\lambda', z_\lambda';\; x_\mu', y_\mu', z_\mu') = J(x_\lambda, y_\lambda, z_\lambda;\; x_\mu, y_\mu, z_\mu) \\
\range{\lambda = 1 \ldots, s - 1;\; \mu = \lambda + 1, \ldots s}
\end{gathered}
\right.
\end{equation}
and are such that the system of values:
\hypertarget{lie-tg-III-en-Kap-20-Eq-1p}{}
\begin{equation}\tag{1'}
x_1', y_1', z_1';\; x_2', y_2', z_2';\; \ldots;\; x_s', y_s', z_s'
\end{equation}
lies in a certain neighbourhood of the system of values (1).

If we now keep fixed the first $s - 1$ of the points (1), we have:
\[
x_k' = x_k,\quad y_k' = y_k,\quad z_k' = z_k \range{k = 1 \ldots s - 1},
\]
hence among the conditions (7) all those in which $\lambda$ and $\mu$ are both $< s$ are satisfied automatically, and only the $s - 1$ conditions:
\hypertarget{lie-tg-III-en-Kap-20-Eq-8}{}
\begin{equation}\tag{8}
\left\{
\begin{gathered}
J(x_\lambda, y_\lambda, z_\lambda;\; x_s', y_s', z_s') = J(x_\lambda, y_\lambda, z_\lambda;\; x_s, y_s, z_s) \\
\range{\lambda = 1, 2 \ldots, s - 1}
\end{gathered}
\right.
\end{equation}
remain, that is, after those $s - 1$ points have been kept fixed, the point $x_s, y_s, z_s$ can still pass into all points $x_s', y_s', z_s'$ which satisfy equations (8) and lie in a certain neighbourhood of $x_s, y_s, z_s$. But since the group $X_1 f \ldots X_m f$ is finite, when a sufficient number of points in general mutual position have been kept fixed there must eventually arise the case in which absolutely all points remain at rest. The equations (8) must accordingly be such that, if $s$ is large enough, they are no longer satisfied by a continuous family of systems of values $x_s', y_s', z_s'$, but entail the equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-9}{}
\begin{equation}\tag{9}
x_s' = x_s,\quad y_s' = y_s,\quad z_s' = z_s
\end{equation}
. According to Vol.~I, pp.~490 f., this case occurs at the latest for $s = m + 1$, but we shall see that under the assumptions made here it occurs already for a smaller value of $s$.

If we keep fixed only one point in general position, say $x_1, y_1, z_1$, then every other point $x_2, y_2, z_2$ in general position can still pass into the $\infty^2$ points $x_2', y_2', z_2'$ which satisfy the equation:
\[
J(x_1, y_1, z_1;\; x_2', y_2', z_2') = J(x_1, y_1, z_1;\; x_2, y_2, z_2)
\]
\Folio{402}{Chapter 20}{lie-III-later}{\PrintNumber{402}{402}}. Since our group $X_1 f \ldots X_m f$ is transitive, and in consequence by keeping fixed one point in general position just three conditions are imposed on the parameters of the group, the point $x_2, y_2, z_2$ can evidently still assume $\infty^2$ positions only if at least two arbitrary parameters remain. Our group is therefore at least five-term.

It is clear that after the point $x_1, y_1, z_1$ is kept fixed, the $\infty^3$ points of space arrange themselves into $\infty^1$ invariant surfaces:
\hypertarget{lie-tg-III-en-Kap-20-Eq-10}{}
\begin{equation}\tag{10}
J(x_1, y_1, z_1;\; x, y, z) = \mathrm{const.}
\end{equation}
. In the case of the six-term group of Euclidean movements, which evidently fulfils all the requirements imposed on \mbox{\Go{lie-tg-III-en-S-399}{p.~399}}, these $\infty^1$ surfaces (10) are simply the $\infty^1$ spheres with centre $x_1, y_1, z_1$. To express ourselves briefly, therefore, we will designate the $\infty^1$ surfaces (10) simply as “the \terminology{pseudospheres}\deutsch{Pseudokugeln} belonging to the group $X_1 f \ldots X_m f$ with centre $x_1, y_1, z_1$”. We may then also say: if a point $x_1, y_1, z_1$ in general position is kept fixed under the group $X_1 f \ldots X_m f$, every other point can in general move freely on the pseudosphere passing through it with centre $x_1, y_1, z_1$. The totality of all the existing pseudospheres naturally forms a family of surfaces invariant under the group $X_1 f \ldots X_m f$. It should also be mentioned that the $\infty^1$ pseudospheres (10) can be defined by an integrable Pfaffian equation of the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-11}{}
\begin{equation}\tag{11}
\alpha(x_1, y_1, z_1;\; x, y, z)\, dx + \beta\, dy + \gamma\, dz = 0
\end{equation}
which is obtained from (10) by differentiation and in which $x_1, y_1, z_1$ play the role of constants.

Now we suppose two points $x_1, y_1, z_1$ and $x_2, y_2, z_2$ kept fixed, then, as we know, every third point $x_3, y_3, z_3$ in general position can still assume all positions $x_3', y_3', z_3'$ which satisfy the two equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{aligned}
J(x_1, y_1, z_1;\; x_3', y_3', z_3') &= J(x_1, y_1, z_1;\; x_3, y_3, z_3) \\
J(x_2, y_2, z_2;\; x_3', y_3', z_3') &= J(x_2, y_2, z_2;\; x_3, y_3, z_3)
\end{aligned}
\right.
\end{equation}
and lie in a certain neighbourhood of $x_3, y_3, z_3$, hence it can still assume at least $\infty^1$ positions. Now since five conditions are imposed on the parameters of the group when the two points are kept fixed, the number of terms in the group cannot in any case be less than six.

If the two equations (12) were dependent on each other with respect to $x_3', y_3', z_3'$, so that the second equation were a
\Folio{403}{Chapter 20}{lie-III-later}{\PrintNumber{403}{403}}consequence of the first, then evidently all the $s - 1$ equations (8) would likewise be a consequence of the first of them, no matter how large one chose $s$. Thus, contrary to what was said above, one could never choose $s$ so large that equations (8) would entail equations (9), or, what comes to the same thing, if $s$ were large enough, not all the invariants of $s$ points could be expressed in terms of the invariants of pairs of points. Accordingly, we can conclude that equations (12) are independent of one another with respect to $x_3', y_3', z_3'$ and that the point $x_3, y_3, z_3$, after $x_1, y_1, z_1$ and $x_2, y_2, z_2$ have been kept fixed, can still assume only $\infty^1$ positions. In other words, the $\infty^1$ pseudospheres with centre $x_2, y_2, z_2$ must intersect the $\infty^1$ pseudospheres with centre $x_1, y_1, z_1$ in $\infty^2$ curves, which are determined by the two equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-13}{}
\begin{equation}\tag{13}
\left\{
\begin{aligned}
J(x_1, y_1, z_1;\; x, y, z) &= \mathrm{const.} \\
J(x_2, y_2, z_2;\; x, y, z) &= \mathrm{const.}
\end{aligned}
\right.
\end{equation}
or by the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-20-Eq-14}{}
\begin{equation}\tag{14}
\left\{
\begin{aligned}
\alpha(x_1, y_1, z_1;\; x, y, z)\, dx + \beta\, dy + \gamma\, dz &= 0 \\
\alpha(x_2, y_2, z_2;\; x, y, z)\, dx + \beta\, dy + \gamma\, dz &= 0
\end{aligned}
\right.
\end{equation}
. In particular it follows that the $\infty^1$ pseudospheres with centre $x_1, y_1, z_1$ cannot be independent of their centre, so that there are at least $\infty^2$ distinct pseudospheres.

Finally we suppose three distinct points $x_k, y_k, z_k$ $(k = 1, 2, 3)$ kept fixed. Then every fourth point $x_4, y_4, z_4$ can still assume all positions $x_4', y_4', z_4'$ in a certain neighbourhood of $x_4, y_4, z_4$ which satisfy the three equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-15}{}
\begin{equation}\tag{15}
\left\{
\begin{aligned}
J(x_1, y_1, z_1;\; x_4', y_4', z_4') &= J(x_1, y_1, z_1;\; x_4, y_4, z_4) \\
J(x_2, y_2, z_2;\; x_4', y_4', z_4') &= J(x_2, y_2, z_2;\; x_4, y_4, z_4) \\
J(x_3, y_3, z_3;\; x_4', y_4', z_4') &= J(x_3, y_3, z_3;\; x_4, y_4, z_4)
\end{aligned}
\right.
\end{equation}
. If now among these three equations only two were independent of one another with respect to $x_4', y_4', z_4'$, so that the third equation, say, were a consequence of the first two, then also among the $s - 1$ equations (8) the last $s - 3$ would always be a consequence of the first two. Hence (9) would never follow from (8), no matter how large one chose $s$. Accordingly equations (15) must already entail the following equations:
\[
x_4' = x_4,\quad y_4' = y_4,\quad z_4' = z_4
\]
that is, after keeping fixed three points in general
\Folio{404}{Chapter 20}{lie-III-later}{\PrintNumber{404}{404}}mutual position, absolutely all points of space must remain at rest\EDNote{fn62}{404}{*)}{From this it follows, among other things, that the equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-A}{}
\begin{equation}\tag{A}
J(x_k', y_k', z_k';\; x', y', z') = J(x_k, y_k, z_k;\; x, y, z) \range{k = 1, 2, 3}
\end{equation}
can be solved for $x', y', z'$. If one subjects the quantities $x_k',\allowbreak{} y_k',\allowbreak{} z_k',\allowbreak{} x_k,\allowbreak{} y_k,\allowbreak{} z_k$ to the equations:
\begin{gather*}
J(x_k', y_k', z_k';\; x_j', y_j', z_j') = J(x_k, y_k, z_k;\; x_j, y_j, z_j) \\
\range{k, j = 1, 2, 3;\; k < j}
\end{gather*}
and regards them as parameters, then, as one easily verifies, the solutions of equations (A) for $x', y', z'$ represent the most general group of the space $x, y, z$ for which the two points $x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2$ have the invariant $J(x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2)$. This group evidently embraces the group $X_1 f \ldots X_m f$, but it need not be continuous, since it can split into several disjoint continuous families of transformations (cf. Vol.~I, Chap.~18). We should also mention that one obtains from equations (A) the finite equations of the group $X_1 f \ldots X_m f$ by choosing the solution for $x', y', z'$ which for $x_k' = x_k$, $y_k' = y_k$, $z_k' = z_k$ $(k = 1, 2, 3)$ passes into the equations $x' = x$, $y' = y$, $z' = z$..}.

From this it follows in the first place that $m$ must be exactly equal to \textit{six}. Secondly, however, it follows that the $\infty^2$ curves (13) cannot all lie on the $\infty^1$ pseudospheres with centre $x_3, y_3, z_3$, but that every such curve in general has only one point in common with each such pseudosphere. Hence the simultaneous system (14) cannot be independent of $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. This proves that in $R_3$ there is no family of $\infty^2$ curves such that $\infty^1$ curves of the family lie on each pseudosphere. Now since every family of $\infty^2$ curves completely filling $R_3$ can be represented as the family of Monge characteristics of a linear partial differential equation:
\[
\lambda(x, y, z)\frac{\partial f}{\partial x} + \mu(x, y, z)\frac{\partial f}{\partial y} + \nu(x, y, z)\frac{\partial f}{\partial z} = 0,
\]
we may also say that the pseudospheres are not all integral surfaces of one and the same linear partial differential equation.

From the property of the pseudospheres just proved, a further important property of the groups sought can be deduced. One can in fact prove that in none of the groups sought do there occur two infinitesimal transformations having the same integral curves\deutsch{Bahncurven}.

Indeed, suppose that $X_1 f$ and $X_2 f$ are two independent infinitesimal transformations of the group $X_1 f \ldots X_6 f$ having exactly the same integral curves, so that there is an identity of the form:
\[
X_2 f \equiv \varphi(x, y, z)\, X_1 f,
\]
\Folio{405}{Chapter 20}{lie-III-later}{\PrintNumber{405}{405}}where $\varphi$ is not a mere constant. If we now form the six linear partial differential equations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-16}{}
\begin{equation}\tag{16}
X_k f + X_k^{(1)} f = 0 \range{k = 1 \ldots 6},
\end{equation}
one joint solution of which:
\[
J(x, y, z;\; x_1, y_1, z_1)
\]
when equated to an arbitrary constant determines the $\infty^1$ pseudospheres with centre $x_1, y_1, z_1$, we observe that these six equations include the two:
\begin{gather*}
X_1 f + X_1^{(1)} f = 0 \\
\varphi(x, y, z)\, X_1 f + \varphi(x_1, y_1, z_1)\, X_1^{(1)} f = 0
\end{gather*}
from which the equations:
\[
X_1 f = 0,\quad X_1^{(1)} f = 0
\]
follow at once. Now since the first of these two equations is independent of $x_1, y_1, z_1$, it follows that under the assumptions made, all the pseudospheres of space satisfy one and the same linear partial differential equation of the first order, which, as we showed earlier, cannot be the case.

Accordingly we can now state the proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{20}{1} \textit{If a finite continuous group of point transformations of $R_3$ is such that for it two points have one and only one invariant and $s > 2$ points have no essential invariant, then the group is transitive and six-term; further, it never contains two independent infinitesimal transformations whose integral curves coincide. Moreover, the family of pseudospheres belonging to the group consists of at least $\infty^2$ surfaces, and there is no doubly infinite family of curves in $R_3$ whose curves generate all the existing pseudospheres.}

Before proceeding further, we will put the condition that two points have one and only one invariant under a six-term transitive group $X_1 f \ldots X_6 f$ into a convenient form.

In the first place, the condition just mentioned amounts to saying that the six linear partial differential equations (16) may have one and only one joint solution, so that among these equations there must be exactly five independent of one another. Now the group $X_1 f \ldots X_6 f$ is transitive, hence, say, $X_1 f, X_2 f, X_3 f$ will not be linked by any linear homogeneous relation, whereas $X_4 f, X_5 f, X_6 f$ can be expressed linearly and homogeneously in terms of $X_1 f, X_2 f, X_3 f$:
\Folio{406}{Chapter 20}{lie-III-later}{\PrintNumber{406}{406}}
\hypertarget{lie-tg-III-en-Kap-20-Eq-17}{}
\begin{equation}\tag{17}
X_{3+k} f \equiv \sum_{1}^{3}{}^{j} \varphi_{kj}(x, y, z)\, X_j f \range{k = 1, 2, 3}.
\end{equation}
Taking these identities into account, we can evidently replace the six equations (16) by the following:
\hypertarget{lie-tg-III-en-Kap-20-Eq-18}{}
\begin{equation}\tag{18}
\begin{gathered}
\left\{\begin{gathered}
X_k f + X_k^{(1)} f = 0 \\
\sum_{1}^{3}{}^{j} \bigl\{\varphi_{kj}(x, y, z)\, X_j f + \varphi_{kj}(x_1, y_1, z_1)\, X_j^{(1)} f\bigr\} = 0
\end{gathered}\right. \\
{\scriptstyle (k = 1, 2, 3)}
\end{gathered}
\end{equation}
or also by the following:
\hypertarget{lie-tg-III-en-Kap-20-Eq-19}{}
\begin{equation}\tag{19}
\begin{gathered}
\left\{\begin{gathered}
X_k f + X_k^{(1)} f = 0 \\
\sum_{1}^{3}{}^{j} \bigl\{\varphi_{kj}(x, y, z) - \varphi_{kj}(x_1, y_1, z_1)\bigr\}\, X_j f = 0
\end{gathered}\right. \\
{\scriptstyle (k = 1, 2, 3)}
\end{gathered}
\end{equation}
\relax

Of the six equations (19), the first three can be solved for $p_1, q_1, r_1$ under the assumptions made, whereas the last three are entirely free of $p_1, q_1, r_1$. Thus for exactly five independent equations among (19), it is necessary and sufficient that the last three of them, which we can also write in the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-20}{}
\begin{equation}\tag{20}
X_{3+k} f - \sum_{1}^{3}{}^{j} \varphi_{kj}(x_1, y_1, z_1)\, X_j f = 0 \range{k = 1, 2.\, 3}
\end{equation}
should reduce to exactly two independent ones. Bearing in mind, therefore, that the three infinitesimal transformations:
\[
X_{3+k} f - \sum_{1}^{3}{}^{j} \varphi_{kj}(x_1, y_1, z_1)\, X_j f \range{k = 1, 2, 3}
\]
all leave the point $x_1, y, z_1$
invariant, and that if this point is a point in general position, all infinitesimal transformations of the group $X_1 f \ldots X_6 f$ keeping the point in question fixed can be deduced linearly from them (see Vol.~I, p.~203, Proposition 7), we obtain

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{20}{2} \textit{If $X_1 f \ldots X_6 f$ is a six-term transitive group of $R_3$, and if:}
\begin{gather*}
Y_k f = \alpha_k(x, y, z)\, p + \beta_k(x, y, z)\, q + \gamma_k(x, y, z)\, r \\
{\scriptstyle (k = 1, 2, 3)}
\end{gather*}
\textit{are any three independent infinitesimal transformations of the group leaving a point in general position invariant, then with respect to the group:}
\Folio{407}{Chapter 20}{lie-III-later}{\PrintNumber{407}{407}}\textit{$X_1 f \ldots X_6 f$ two points have one and only one invariant if and only if the determinant:}
\hypertarget{lie-tg-III-en-Kap-20-Eq-21}{}
\begin{equation}\tag{21}
\begin{vmatrix}
\alpha_1 & \beta_1 & \gamma_1 \\
\alpha_2 & \beta_2 & \gamma_2 \\
\alpha_3 & \beta_3 & \gamma_3
\end{vmatrix}
\end{equation}
\textit{vanishes identically without all its two-rowed minors vanishing.}

By using the criterion contained in this proposition, we can now deduce another important property of the groups sought. This property, admittedly, concerns only the imprimitive ones among them.

If a six-term group of the required nature is imprimitive, it may happen that it leaves invariant a family of $\infty^1$ surfaces $\omega(x,\allowbreak{} y,\allowbreak{} z) = \mathrm{const.}$. When this case occurs, we can always suppose the variables $x, y, z$ so chosen that the invariant family of surfaces is represented by the equation $x = \mathrm{const.}$; the group in question will then have the form:
\[
X_k f = \xi_k(x)\, p + \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r \range{k = 1 \ldots 6},
\]
where the $\xi_1 \ldots \xi_6$ in any case do not all vanish, since otherwise the group would be intransitive.

In themselves three cases are now conceivable. The group $X_1 f \ldots X_r f$
can, according to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, induce a one-, two- or three-term group on the surfaces $x = \mathrm{const.}$. We shall, however, show that only the third case can occur here.

If the surfaces $x = \mathrm{const.}$ were transformed by a one-term group only, then according to the theorem just cited one could choose the variable $x$ so that each $\xi_k(x)\, p$ would take the form $a_k p$. If, for instance, $a_1 \neq 0$, one could introduce the two independent solutions of the equation $X_1 f = 0$ as a new $y$ and a new $z$, and thereby bring the group into the form:
\begin{gather*}
X_1 f = p,\quad X_k f = \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r \\
{\scriptstyle (k = 2 \ldots 6)}
\end{gather*}
. But then the invariant of the two points $x, y, z$ and $x_1, y_1, z_1$ would necessarily have the form $x - x_1$, so the equations $x - x_1 = \mathrm{const.}$, or more simply $x = \mathrm{const.}$, would be the $\infty^1$ pseudospheres with centre $x_1, y_1, z_1$, that is, there would be only $\infty^1$ distinct pseudospheres altogether, which is excluded by the preceding results.

If, on the other hand, the surfaces $x = \mathrm{const.}$ were
\Folio{408}{Chapter 20}{lie-III-later}{\PrintNumber{408}{408}}transformed by a two-term group, then according to \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}, \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, by a suitable choice of $x$ we could bring the group $X_1 f \ldots X_6 f$ into the form:
\begin{gather*}
\begin{aligned}
X_1 f &= \phantom{x}p + \eta_1(x, y, z)\, q + \zeta_1(x, y, z)\, r \\
X_2 f &= xp + \eta_2(x, y, z)\, q + \zeta_2(x, y, z)\, r \\
X_k f &= \phantom{xp +{}} \eta_k(x, y, z)\, q + \zeta_k(x, y, z)\, r
\end{aligned} \\
{\scriptstyle (k = 3 \ldots 6)}
\end{gather*}
. Thus a point $x_1, y_1, z_1$ in general position would admit three independent infinitesimal transformations of the form:
\begin{align*}
Y_1 f &= (x - x_1)\, p + \bar{\eta}_1 q + \bar{\zeta}_1 r \\
Y_2 f &= \phantom{(x - x_1)\, p +{}} \bar{\eta}_2 q + \bar{\zeta}_2 r \\
Y_3 f &= \phantom{(x - x_1)\, p +{}} \bar{\eta}_3 q + \bar{\zeta}_3 r
\end{align*}
and the corresponding determinant:
\[
\begin{vmatrix}
x - x_1 & \bar{\eta}_1 & \bar{\zeta}_1 \\
0 & \bar{\eta}_2 & \bar{\zeta}_2 \\
0 & \bar{\eta}_3 & \bar{\zeta}_3
\end{vmatrix}
= (x - x_1)
\begin{vmatrix}
\bar{\eta}_2 & \bar{\zeta}_2 \\
\bar{\eta}_3 & \bar{\zeta}_3
\end{vmatrix}
\]
would have to vanish identically according to Proposition 2. But then the two independent infinitesimal transformations $Y_2 f$ and $Y_3 f$ would be linked by an identity of the form:
\[
Y_3 f \equiv \omega(x, y, z)\, Y_2 f
\]
and consequently would have their integral curves in common, which is excluded by Proposition 1.

This proves that the invariant family of surfaces $x = \mathrm{const.}$ must be transformed by a three-term group:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{20}{3} \textit{If for a six-term transitive group of $R_3$ two points have one and only one invariant and $s > 2$ points have no essential invariant, then the group induces a three-term group on every family of $\infty^1$ surfaces it may leave invariant.}

We will now determine all six-term transitive groups of $R_3$ which possess certain of the properties stated in Propositions 1 and 3. Thus, to express ourselves more precisely:

We now seek all six-term transitive groups $X_1 f \ldots X_6 f$ of $R_3$ for which:

\textbf{first}, \textit{two points have one and only one invariant}; \textbf{secondly}, \textit{two independent infinitesimal transformations never have their integral curves in common}; and \textbf{thirdly}, \textit{every family of $\infty^1$ surfaces which may remain invariant is transformed by a three-term group.}

\Folio{409}{Chapter 20}{lie-III-later}{\PrintNumber{409}{409}}
To solve completely the problem posed earlier on \mbox{\Go{lie-tg-III-en-S-399}{p.~399}}, we must finally ascertain in the case of each group obtained whether $s > 2$ points have an essential invariant or not, for only the groups for which they have no essential invariant are of use to us. The decision on this matter is, however, substantially facilitated by the following proposition:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{20}{4} \textit{If for a six-term transitive group $X_1 f \ldots X_6 f$ of $R_3$ two points $x, y, z$ and $x_1, y_1, z_1$ have one and only one invariant $J(x,\allowbreak{} y,\allowbreak{} z;\; x_1,\allowbreak{} y_1,\allowbreak{} z_1)$, then $s > 2$ points have no essential invariant if and only if, first, at least $\infty^2$ distinct pseudospheres belong to the group, and secondly, there exists no family of $\infty^2$ curves invariant under the group whose curves generate all the pseudospheres.}

One can convince oneself of the validity of this proposition without difficulty. Proposition 1, \mbox{\Go{lie-tg-III-en-S-405}{p.~405}}, shows at once that the conditions specified in Proposition 4 are necessary; that they are sufficient too is seen as follows:

Since two points are to have one and only one invariant and there are to be at least $\infty^2$ distinct pseudospheres, it is clear that two pseudospheres whose centres $x_1, y_1, z_1$ and $x_2, y_2, z_2$ are in general mutual position in general have only one curve in common, so that the two functions:
\[
J(x_1, y_1, z_1;\; x_3, y_3, z_3),\quad J(x_2, y_2, z_2;\; x_3, y_3, z_3),
\]
for which we will write briefly $J_{1,3}$ and $J_{2,3}$, are independent of one another with respect to $x_3, y_3, z_3$. From this it follows evidently that the three functions $J_{1,2},\allowbreak{} J_{1,3},\allowbreak{} J_{2,3}$ are mutually independent solutions of the equations:
\[
X_k^{(1)} f + X_k^{(2)} f + X_k^{(3)} f = 0 \range{k = 1 \ldots 6}
\]
. But under the assumptions made these equations can certainly be solved for six of the nine differential quotients $p_\nu, q_\nu, r_\nu$ ($\nu = 1, 2, 3$), and consequently have only three independent solutions in common. This proves that under the assumptions made, all the invariants of three points can be expressed in terms of those of pairs of points, so that three points have no essential invariant.

If, on the other hand, three pseudospheres whose centres $x_\nu, y_\nu, z_\nu$ ($\nu = 1, 2, 3$) are in general mutual position always had a whole curve in common rather than just a point, then the pseudospheres about any two of these points would determine a family of $\infty^2$ curves, such that on every
\Folio{410}{Chapter 20}{lie-III-later}{\PrintNumber{410}{410}}pseudosphere there would lie $\infty^1$ curves of the family. Now since this family of curves would evidently be independent of the position of those three points, it would, like the family of all the pseudospheres (cf. \mbox{\Go{lie-tg-III-en-S-402}{p.~402}}), remain invariant under the group $X_1 f \ldots X_6 f$, whereas in our proposition the occurrence of such an invariant family of curves is expressly excluded. This proves that three pseudospheres with three different centres in general have only one point in common. If, therefore, by $x_4, y_4, z_4$ we understand any fourth point in general position, the three functions $J_{1,4},\allowbreak{} J_{2,4},\allowbreak{} J_{3,4}$ are certainly independent of one another with respect to $x_4, y_4, z_4$. Bearing in mind, moreover, that four points have exactly six independent invariants under the group $X_1 f \ldots X_6 f$, and that $J_{1,2},\allowbreak{} J_{1,3},\allowbreak{} J_{2,3},\allowbreak{} J_{1,4},\allowbreak{} J_{2,4},\allowbreak{} J_{3,4}$ are six such invariants, it follows that under the assumptions made four points too have no essential invariant. Finally, it is now immediately clear as well that $s > 4$ points have no essential invariant. Accordingly our proposition has been completely proved.

We now determine first all the primitive groups possessing the properties given on \mbox{\Go{lie-tg-III-en-S-408}{p.~408}} and afterwards the imprimitive ones.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{86}

\begin{center}\emphasis{The Primitive Groups Among Those Sought.}\end{center}

Of six-term primitive groups there are altogether only two types in $R_3$ (see \mbox{\Go{lie-tg-III-en-Thm-9}{Theorem~9}}, \mbox{\Go{lie-tg-III-en-S-139}{p.~139}}), and these two are represented firstly by the group:
\hypertarget{lie-tg-III-en-Kap-20-Eq-22}{}
\begin{equation}\tag{22}
\boxed{p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr}
\end{equation}
of Euclidean movements and secondly by the six-term projective group:
\hypertarget{lie-tg-III-en-Kap-20-Eq-23}{}
\begin{equation}\tag{23}
\boxed{\begin{gathered}
p + xU,\; q + yU,\; r + zU \\
xq - yp,\; yr - zq,\; zp - xr
\end{gathered}}
\end{equation}
of the surface of second degree $x^2 + y^2 + z^2 + 1 = 0$, where as usual $U$ is written for $xp + yq + zr$.

Under the group (22) two points have, as is well known, one and only one invariant, namely their distance in the ordinary sense:
\[
(x_1 - x_2)^2 + (y_1 - y_2)^2 + (z_1 - z_2)^2.
\]
\Folio{411}{Chapter 20}{lie-III-later}{\PrintNumber{411}{411}}The same holds for the group (23), and the invariant in question reads:
\[
\frac{(x_1 - x_2)^2 + (y_1 - y_2)^2 + (z_1 - z_2)^2 + \{(x_1 y_2 - x_2 y_1)^2 + (y_1 z_2 - y_2 z_1)^2 + (z_1 x_2 - z_2 x_1)^2\}}{(1 + x_1 x_2 + y_1 y_2 + z_1 z_2)^2},
\]
This is, as is well known, the cross ratio between $x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2$ and the two points cut out by their joining line on the invariant surface of second degree. It has further long been known that in both groups the invariants of arbitrarily many points are expressible in terms of the invariants of pairs of points, so that $s > 2$ points have no essential invariant. If one did not already know this, one could deduce it immediately from Proposition 4, \mbox{\Go{lie-tg-III-en-S-409}{p.~409}}, for firstly, in each of the two groups two points have one and only one invariant, and secondly, both groups, since they are primitive, leave no family of $\infty^2$ curves invariant at all.

This settles the case of the primitive groups. We merely mention further that for each of the two groups found an equation of second degree:
\[
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\, dy + 2\alpha_{23} dy\, dz + 2\alpha_{31} dz\, dx = 0
\]
with nonvanishing determinant remains invariant and that the $\infty^2$ directions through every point in general position which is kept fixed are transformed by a three-term group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{87}

\begin{center}\emphasis{The Imprimitive Groups Among Those Sought.}\end{center}

All the groups in question are six-term and transitive. Now if for a six-term transitive group of $R_3$ a point in general position is kept fixed, the twice extended manifold of the $\infty^2$ line elements passing through it is transformed by a projective group which is at most three-term. On the other hand, we know from the enumeration of the projective groups of the plane (see \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} f.) that every projective group of the plane with no more than three parameters either leaves one point invariant or consists of the $\infty^3$ projective transformations leaving a nondegenerate conic section invariant. We can conclude therefore that for six-term transitive groups of $R_3$ only two cases are possible: either with each point in general position which is kept fixed there remains invariant also a line element passing through it, or a nondegenerate cone of second degree remains invariant and the $\infty^2$ line elements through the fixed point are transformed by a three-term group,

\Folio{412}{Chapter 20}{lie-III-later}{\PrintNumber{412}{412}}
The last-mentioned case cannot occur here, since otherwise the six-term group in question would be primitive (cf. \mbox{\Go{lie-tg-III-en-S-123}{p.~123}} f.). Accordingly every group of the nature required here must leave a simultaneous system:
\[
\frac{dx}{\alpha(x, y, z)} = \frac{dy}{\beta(x, y, z)} = \frac{dz}{\gamma(x, y, z)}
\]
or, what comes to the same thing, a family of $\infty^2$ curves:
\[
\varphi(x, y, z) = \mathrm{const.},\quad \psi(x, y, z) = \mathrm{const.}
\]
invariant. If, therefore, we choose the variables $x, y, z$ so that the invariant family of curves takes the form $x = \mathrm{const.},\; y = \mathrm{const.}$, all the groups sought take the form:
\begin{gather*}
X_k f = \xi_k(x, y) p + \eta_k(x, y) q + \zeta_k(x, y, z) r \\
{\scriptstyle (k = 1 \ldots 6).}
\end{gather*}

According to Volume I, p.~307, Proposition 4, the six reduced infinitesimal transformations:
\[
\overline{X}_k f = \xi_k(x, y) p + \eta_k(x, y) q \range{k = 1 \ldots 6}
\]
in the two variables $x, y$ generate a group isomorphic with the group $X_1 f \ldots X_6 f$. We will first consider this reduced group.

If the reduced group had fewer than five parameters, the group $X_1 f \ldots X_6 f$ would contain two independent infinitesimal transformations of the form:
\[
\omega_1(x, y, z) r,\quad \omega_2(x, y, z) r,
\]
thus two infinitesimal transformations with integral curves in common, which is inadmissible according to Proposition 1, \mbox{\Go{lie-tg-III-en-S-405}{p.~405}}. Consequently the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ must be either six-term or five-term. The only remaining question, therefore, is which different forms the reduced group can have.

If the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ in the two variables $x, y$ is primitive, then according to \mbox{\Go{lie-tg-III-en-S-71}{p.~71}} it can always, by a suitable choice of $x$ and $y$, take one of the two forms:
\hypertarget{lie-tg-III-en-Kap-20-Eq-24}{}
\begin{equation}\tag{24}
\left\{\begin{aligned}
&p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq \\
&p,\; q,\; xq,\; xp - yq,\; yp.
\end{aligned}\right.
\end{equation}
If, on the other hand, the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ is imprimitive, then, regarded as a group of the plane $x, y$, it leaves at least one family $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ of $\infty^1$ curves invariant. But then the equation $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ evidently represents, in the space $x, y, z$, a family of $\infty^1$ surfaces which remains invariant under the group $X_1 f \ldots X_6 f$. Now according to Proposition 3, \mbox{\Go{lie-tg-III-en-S-408}{p.~408}}, the group $X_1 f \ldots X_6 f$ must induce a three-term group on every family of
\Folio{413}{Chapter 20}{lie-III-later}{\PrintNumber{413}{413}}$\infty^1$ surfaces invariant under it, whence it follows that the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$, regarded as a group of the plane, must induce a three-term group on every family of $\infty^1$ curves invariant under it. Among the five-term and six-term imprimitive groups of the plane there are, as the table on \mbox{\Go{lie-tg-III-en-S-71}{p.~71}} ff. shows, comparatively few which fulfil this requirement, and the six-term groups can, by a suitable choice of $x$ and $y$, be brought into one of the three forms:
\hypertarget{lie-tg-III-en-Kap-20-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{aligned}
&q,\; xq,\; yq,\; p,\; xp,\; x^2 p + xyq \\
&q,\; xq,\; x^2 q,\; p,\; xp + yq,\; x^2 p + 2xyq \\
&q,\; yq,\; y^2 q,\; p,\; xp,\; x^2 p
\end{aligned}\right.
\end{equation}
and the five-term ones into the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-26}{}
\begin{equation}\tag{26}
q,\; xq,\; p,\; 2xp + yq,\; x^2 p + xyq.
\end{equation}

Thus all possible forms of the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ have been found, and for each of these reduced groups we merely have to determine the six-term groups $X_1 f \ldots X_6 f$ in $x, y, z$ to which it can belong as a reduced group. In doing so we must of course ensure that the group $X_1 f \ldots X_6 f$ contains no two infinitesimal transformations with the same integral curves. Once we have determined the various forms of the group $X_1 f \ldots X_6 f$ which satisfy this condition, we must finally investigate for each of the groups found whether two points have one and only one invariant and whether $s > 2$ points have perhaps an essential invariant.

First we assume that the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ is six-term, and then that it is five-term.

\begin{center}\emphasis{A) Determination of All Groups Whose Reduced Groups Are Six-Term.}\end{center}

If the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ is six-term, then, as we have seen, it can be brought into one of the following four forms:
\begin{align*}
(\mathrm{I}) &\quad p,\; q,\; xq,\; xp + yq,\; xp - yq,\; yp \\
(\mathrm{II}) &\quad p,\; q,\; xq,\; xp + yq,\; xp - yq,\; x^2 p + xyq \\
(\mathrm{III}) &\quad p,\; q,\; xq,\; xp + yq,\; x^2 q,\; x^2 p + 2xyq \\
(\mathrm{IV}) &\quad p,\; q,\; xp,\; yq,\; x^2 p,\; y^2 q.
\end{align*}
Thus we must go through these four cases one after the other.

\Folio{414}{Chapter 20}{lie-III-later}{\PrintNumber{414}{414}}
\begin{center}\emphasis{First Case.}\end{center}

We first seek all six-term groups in $x, y, z$ which fulfil our requirements on \mbox{\Go{lie-tg-III-en-S-408}{p.~408}} and whose reduced groups have form (I). Every such group has the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{gathered}
p + \varphi_1 r,\quad q + \varphi_2 r,\quad xq + \varphi_3 r,\quad xp + yq + \varphi_4 r \\
xp - yq + \varphi_5 r,\quad yp + \varphi_6 r,
\end{gathered}\right.
\end{equation}
where by $\varphi_1 \allowbreak{}\ldots \varphi_6$ functions of $x, y, z$ are understood. We must therefore now determine $\varphi_1 \allowbreak{}\ldots \varphi_6$ in the most general manner so that the infinitesimal transformations (27) generate a six-term group fulfilling our requirements on \mbox{\Go{lie-tg-III-en-S-408}{p.~408}}; in doing so, however, we may choose the variable $z$ suitably in order to simplify as far as possible the form of the functions $\varphi_1 \allowbreak{}\ldots \varphi_6$.

From the outset let us suppose that in place of $z$ a solution, not free of $z$, of the differential equation:
\[
\frac{\partial f}{\partial x} + \varphi_1(x, y, z) \frac{\partial f}{\partial z} = 0
\]
has been introduced as a new $z$; in this way the infinitesimal transformation $p + \varphi_1 r$ takes the simple form $p$, whereas the other transformations do not essentially alter their form. We can accordingly put $\varphi_1$ equal to zero straightaway.

Now by combination we obtain:
\[
(p,\; q + \varphi_2 r) = \frac{\partial \varphi_2}{\partial x}\, r,
\]
but since our group contains no infinitesimal transformation of the form $\psi(x, y, z) r$, the factor of $r$ here must vanish identically, that is, $\varphi_2$ must be free of $x$. If moreover we introduce $z_1 = \omega(y, z)$ as a new variable, $p$ retains its form, while:
\[
q + \varphi_2(y, z) r = q + \left(\frac{\partial \omega}{\partial y} + \varphi_2 \frac{\partial \omega}{\partial z}\right) \cdot r_1
\]
results. If, therefore, we choose $\omega$ so that it satisfies the equation $\omega_y + \varphi_2 \omega_z = 0$, the first two infinitesimal transformations of our group take the form:
\[
p,\; q.
\]

To determine $\varphi_3$, we form the equations:
\begin{align*}
(p,\; xq + \varphi_3 r) &= q + \frac{\partial \varphi_3}{\partial x}\, r \\
(q,\; xq + \varphi_3 r) &= \phantom{q +{}} \frac{\partial \varphi_3}{\partial y}\, r,
\end{align*}
\Folio{415}{Chapter 20}{lie-III-later}{\PrintNumber{415}{415}}which show that $\varphi_3$ depends only on $z$. On the other hand, $\varphi_3$ must not vanish either, as otherwise our group would contain two infinitesimal transformations $q$ and $xq$ with the same integral curves, and this case is excluded on \mbox{\Go{lie-tg-III-en-S-408}{p.~408}}. Accordingly we can introduce such a function of $z$ as a new $z$ that $\varphi_3 = 1$, and since this has no effect on $p$ and $q$, the first three infinitesimal transformations of our group now appear in the form:
\[
p,\; q,\; xq + r.
\]

By combining $xp + yq + \varphi_4 r$ with $p$ and $q$, we recognise, just as in the case of $\varphi_3$, that $\varphi_4$ depends only on $z$. On the other hand, however, we obtain:
\[
(xq + r,\; xp + yq + \varphi_4(z)\, r) = \varphi_4'(z)\, r,
\]
hence also $\varphi_4'(z) = 0$ and $\varphi_4(z) = c$, so that we get the infinitesimal transformation:
\[
xp + yq + cr
\]
\relax

Exactly as in the case of $\varphi_3$ and $\varphi_4$, it follows that $\varphi_5$ likewise depends only on $z$. Moreover we obtain:
\[
(xq + r,\; xp - yq + \varphi_5(z)\, r) = -2xq + \varphi_5'(z)\, r
\]
and thus $\varphi_5'(z) = -2$, that is, $\varphi_5(z) = -2z + \mathrm{const.}$, where, however, the integration constant can be made equal to zero by introducing a new $z$, without the form of the earlier infinitesimal transformations changing. Now we obtain also:
\[
(xp + yq + cr,\; xp - yq - 2zr) = -2cr,
\]
hence the constant $c$ must vanish.

Finally, to determine $\varphi_6$, which of course likewise depends only on $z$, we form the equations:
\begin{gather*}
(xq + r,\; yp + \varphi_6(z)\, r) = xp - yq + \varphi_6'(z)\, r \\
(xp - yq - 2zr,\; yp + \varphi_6(z)\, r) = -2yp - 2\{z\varphi_6'(z) - \varphi_6(z)\}\, r,
\end{gather*}
from which we obtain:
\[
\varphi_6'(z) = -2z,\quad z\varphi_6'(z) = 2\varphi_6(z) = -2z^2
\]
. Accordingly, we find that the infinitesimal transformations of our group can take the simple form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{gathered}
p,\; q,\; xq + r,\; yq + zr,\; xp - zr \\
yp - z^2 r
\end{gathered}\right.
\end{equation}
. As may be remarked in passing, this is the group that arises when one prolongs the general linear group:
\[
p,\; q,\; xq,\; yq,\; xp,\; yp
\]
\Folio{416}{Chapter 20}{lie-III-later}{\PrintNumber{416}{416}}of the plane by adding the differential quotient:
\[
\frac{dy}{dx} = z
\]
(cf. \mbox{\Go{lie-tg-III-en-S-165}{p.~165}}).

It still remains to investigate whether our group (28) fulfils the requirements on \mbox{\Go{lie-tg-III-en-S-399}{p.~399}}; above all, therefore, whether two points of the space $x, y, z$ have one and only one invariant with respect to the group.

Our group contains three infinitesimal transformations which in $x, y, z$ are of order zero and from which no transformation of first or higher order can be linearly deduced. They are:
\[
p,\; q,\; xq + r.
\]
From this it follows that the origin of coordinates $x = y = z = 0$ is a point in general position. This point remains at rest under the three infinitesimal transformations:
\[
yp - z^2 r,\; xp - yq - 2zr,\; xp + yq
\]
of our group. According to Proposition 2, \mbox{\Go{lie-tg-III-en-S-406}{p.~406}}, the question therefore first is whether the determinant:
\[
\begin{vmatrix}
y & 0 & -z^2 \\
x & -y & -2z \\
x & y & 0
\end{vmatrix} = 2y^2 z - 2xyz^2
\]
vanishes identically or not. Now since this determinant does not vanish identically, two points of $R_3$ certainly have no invariant with respect to the group (28). The group (28) is therefore unusable for our purpose.

\begin{center}\emphasis{Second Case.}\end{center}

Let the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ now have the form (II) on \mbox{\Go{lie-tg-III-en-S-413}{p.~413}}, and consequently the group $X_1 f \ldots X_6 f$ have the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-29}{}
\begin{equation}\tag{29}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xq + \varphi_3 r,\; xp + yq + \varphi_4 r \\
xp - yq + \varphi_5 r,\; x^2 p + xyq + \varphi_6 r,
\end{gathered}\right.
\end{equation}
where $\varphi_1 \allowbreak{}\ldots \varphi_6$ are functions of $x, y, z$.

The calculations carried out in the first case show immediately that the first five of the infinitesimal transformations (29) can take the form:
\[
p,\; q,\; xq + r,\; xp + yq,\; xp - yq - 2zr
\]
. Now since, on the other hand, the equations:
\Folio{417}{Chapter 20}{lie-III-later}{\PrintNumber{417}{417}}
\begin{align*}
(p,\; x^2 p + xyq + \varphi_6 r) &= 2xp + yq + \frac{\partial \varphi_6}{\partial x}\, r \\
(q,\; x^2 p + xyq + \varphi_6 r) &= xq + \frac{\partial \varphi_6}{\partial y}\, r \\
(xp + yq,\; x^2 p + xyq + \varphi_6 r) &= x^2 p + xyq + \left\{x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y}\right\} r
\end{align*}
immediately give:
\begin{gather*}
\frac{\partial \varphi_6}{\partial x} = -z,\quad \frac{\partial \varphi_6}{\partial y} = 1, \\
x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y} = \varphi_6 = y - xz,
\end{gather*}
we obtain the six infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
p,\; q,\; xq + r,\; xp + yq,\; xp - yq - 2zr \\
x^2 p + xyq + (y - xz) r.
\end{gathered}\right.
\end{equation}
These evidently generate a six-term group which arises through prolongation from the six-term projective group:
\[
p,\; q,\; xq,\; xp + yq,\; xp - yq,\; x^2 p + xyq
\]
of the plane $x, y$ in the same way as the group (28) from the general linear group of the plane.

But the group (30) too is unusable for our purpose. For the point $x = y = z = 0$, which again is a point in general position, remains invariant under the three infinitesimal transformations:
\[
xp + yq,\; xp - yq - 2zr,\; x^2 p + xyq + (y - xz) r
\]
of the group (30), but the corresponding determinant:
\[
\begin{vmatrix}
x & y & 0 \\
x & -y & -2z \\
x^2 & xy & y - xz
\end{vmatrix} = -2xy(y - xz)
\]
does not vanish identically; thus two points of $R_3$ have no invariant with respect to group (30) either.

\begin{center}\emphasis{Third Case.}\end{center}

The reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ here has form (III), \mbox{\Go{lie-tg-III-en-S-413}{p.~413}}, and therefore the group $X_1 f \ldots X_6 f$ has the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-31}{}
\begin{equation}\tag{31}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xq + \varphi_3 r,\; xp + yq + \varphi_4 r \\
x^2 q + \varphi_5 r,\; x^2 p + 2xyq + \varphi_6 r,
\end{gathered}\right.
\end{equation}
where by $\varphi_1 \allowbreak{}\ldots \varphi_6$ functions of $x, y, z$ are understood.

Exactly as in the first case, we recognise that the first four of the infinitesimal transformations (31) can be brought into the form:
\[
p,\; q,\; xq + r,\; xp + yq + cr
\]
\relax

\Folio{418}{Chapter 20}{lie-III-later}{\PrintNumber{418}{418}}
To determine $\varphi_5$, we form the equations:
\begin{align*}
(p,\; x^2 q + \varphi_5 r) &= 2xq + \frac{\partial \varphi_5}{\partial x}\, r \\
(q,\; x^2 q + \varphi_5 r) &= \phantom{2xq + {}} \frac{\partial \varphi_5}{\partial y}\, r \\
(xq + r,\; x^2 q + \varphi_5 r) &= \left(x \frac{\partial \varphi_5}{\partial y} + \frac{\partial \varphi_5}{\partial z}\right) r \\
(xp + yq + cr,\; x^2 q + \varphi_5 r) &= x^2 q + \left\{x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + c \frac{\partial \varphi_5}{\partial z}\right\} r,
\end{align*}
from which we obtain:
\begin{gather*}
\frac{\partial \varphi_5}{\partial x} = 2,\quad \frac{\partial \varphi_5}{\partial y} = \frac{\partial \varphi_5}{\partial z} = 0 \\
x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + c \frac{\partial \varphi_5}{\partial z} = \varphi_5 = 2x.
\end{gather*}
In the same way we obtain from the equations:
\begin{align*}
(p,\; x^2 p + 2xyq + \varphi_6 r) &= 2xp + 2yq + \frac{\partial \varphi_6}{\partial x}\, r \\
(q,\; x^2 p + 2xyq + \varphi_6 r) &= 2xq + \frac{\partial \varphi_6}{\partial y}\, r \\
(xq + r,\; x^2 p + 2xyq + \varphi_6 r) &= x^2 q + \left(x \frac{\partial \varphi_6}{\partial y} + \frac{\partial \varphi_6}{\partial z}\right) r \\
(xp + yq + cr,\; x^2 p + 2xyq + \varphi_6 r) &= x^2 p + 2xyq + {} \\
&\quad + \left\{x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y} + c \frac{\partial \varphi_6}{\partial z}\right\} r
\end{align*}
the only function $\varphi_6$ still unknown, namely:
\begin{gather*}
\frac{\partial \varphi_6}{\partial x} = 2c,\quad \frac{\partial \varphi_6}{\partial y} = 2,\quad \frac{\partial \varphi_6}{\partial z} = 0 \\
x \frac{\partial \varphi_6}{\partial x} + y \frac{\partial \varphi_6}{\partial y} + c \frac{\partial \varphi_6}{\partial z} = \varphi_6 = 2(y + cx).
\end{gather*}
Accordingly, our group (31) can take the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-32}{}
\begin{equation}\tag{32}
\boxed{\begin{gathered}
p,\; q,\; xq + r,\; xp + yq + cr \\
x^2 q + 2xr,\; x^2 p + 2xyq + 2(y + cx) r
\end{gathered}}\,.
\end{equation}

Here too $x = y = z = 0$ is a point in general position. This point remains invariant under the three infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-33}{}
\begin{equation}\tag{33}
\left\{\begin{gathered}
xp + (y - cx) q,\; x^2 q + 2xr \\
x^2 p + 2xyq + 2(y + cx) r
\end{gathered}\right.
\end{equation}
and the corresponding determinant:
\hypertarget{lie-tg-III-en-Kap-20-Eq-34}{}
\begin{equation}\tag{34}
\begin{vmatrix}
x & y - cx & 0 \\
0 & x^2 & 2x \\
x^2 & 2xy & 2(y + cx)
\end{vmatrix} = 2x^3(y + cx) - 4x^3 y + 2x^3(y - cx)
\end{equation}
\Folio{419}{Chapter 20}{lie-III-later}{\PrintNumber{419}{419}}vanishes identically without all its two-rowed minors vanishing. Accordingly (see Proposition 2, \mbox{\Go{lie-tg-III-en-S-406}{p.~406}}), two points $x_1, y_1, z_1$ and $x_2, y_2, z_2$ of $R_3$ have one and only one invariant with respect to the group (32), and calculation yields the following expression for this invariant:
\hypertarget{lie-tg-III-en-Kap-20-Eq-35}{}
\begin{equation}\tag{35}
z_1 + z_2 - c\, l(x_2 - x_1)^2 - 2\, \frac{y_2 - y_1}{x_2 - x_1}\,.
\end{equation}
All this holds whatever value the constant $c$ may have. Now since this constant evidently cannot be eliminated by the introduction of new variables $x, y, z$, it is an essential parameter, that is, the group (32) represents $\infty^1$ different group types.

It still remains to investigate whether the group (32) actually belongs to the groups we seek, that is, whether the invariants of any number of points are expressible in terms of the invariants of pairs of points. But since we already know that two points have one and only one invariant and, on the other hand, since the family of pseudospheres (cf. \mbox{\Go{lie-tg-III-en-S-402}{p.~402}}):
\hypertarget{lie-tg-III-en-Kap-20-Eq-36}{}
\begin{equation}\tag{36}
z + z_0 - c\, l(x - x_0)^2 - 2\, \frac{y - y_0}{x - x_0} = \mathrm{const.}
\end{equation}
consists not merely of $\infty^1$ but actually of $\infty^3$ distinct surfaces, according to Proposition 4, \mbox{\Go{lie-tg-III-en-S-409}{p.~409}}, we merely have to establish whether there exists a family of $\infty^2$ curves invariant under the group (32), whose curves generate all the pseudospheres.

Since the point $x = y = z = 0$ is a point in general position, when it is kept fixed the curve passing through it of any invariant family of $\infty^2$ curves must remain at rest. Now the point $x = y = z = 0$ admits the three independent infinitesimal transformations (33), which of course generate a three-term subgroup of (32). But if in determinant (34), which belongs to this subgroup, one sets all two-rowed determinants equal to zero, one finds that $x = y = 0$ is the only curve passing through the point $x = y = z = 0$ which remains invariant simultaneously with that point. Since the curve $x = y = 0$ assumes the $\infty^2$ positions $x = \mathrm{const.}$, $y = \mathrm{const.}$ under the group (32), this proves that $x = \mathrm{const.}$, $y = \mathrm{const.}$ is the only family of $\infty^2$ curves invariant under the group (32). Finally, since the pseudospheres (36) evidently are not generated by curves of the family $x = \mathrm{const.}$, $y = \mathrm{const.}$, it is evident that more than two points have no essential invariant with respect to the group (32).

We mention further that $x = 0$ is the only surface passing through the point:
\Folio{420}{Chapter 20}{lie-III-later}{\PrintNumber{420}{420}}$x = y = z = 0$ which remains invariant under the group (33), and that consequently the group (32) admits no family of $\infty^1$ surfaces other than the family $x = \mathrm{const.}$.

\begin{center}\emphasis{Fourth Case.}\end{center}

We now seek all six-term groups of the space $x, y, z$ which fulfil our requirements on \mbox{\Go{lie-tg-III-en-S-408}{p.~408}} and whose reduced groups have the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-IV}{}
\begin{equation}\tag{IV}
p,\; xp,\; x^2 p,\; q,\; yq,\; y^2 q
\end{equation}
. The infinitesimal transformations of these groups have the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-37}{}
\begin{equation}\tag{37}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xp + \varphi_3 r,\; yq + \varphi_4 r \\
x^2 p + \varphi_5 r,\; y^2 q + \varphi_6 r,
\end{gathered}\right.
\end{equation}
where $\varphi_1 \allowbreak{}\ldots \varphi_6$ are functions of $x, y, z$.

As in the first case, we recognise that $\varphi_1$ and $\varphi_2$ can be set equal to zero without restriction of generality. By combination with $p$ and $q$ it further follows that $\varphi_3$ is free of $x$ and $y$; since moreover $\varphi_3$ evidently must not vanish, we can make it equal to $1$ by introducing a new $z$, and now have the three infinitesimal transformations:
\[
p,\; q,\; xp + r.
\]

If we now combine $yq + \varphi_4 r$ with the transformations just mentioned, we find that $\varphi_4$ is free of $x, y, z$ and is therefore a mere constant. We may accordingly put $\varphi_4 = c$, where however the constant $c$ must not vanish.

To determine $\varphi_5$ as well, we form the equations:
\begin{align*}
(p,\; x^2 p + \varphi_5 r) &= 2xp + \frac{\partial \varphi_5}{\partial x}\, r \\
(q,\; x^2 p + \varphi_5 r) &= \phantom{2xp + {}} \frac{\partial \varphi_5}{\partial y}\, r \\
(yq + cr,\; x^2 p + \varphi_5 r) &= \left(y \frac{\partial \varphi_5}{\partial y} + c \frac{\partial \varphi_5}{\partial z}\right) r \\
(xp + r,\; x^2 p + \varphi_5 r) &= x^2 p + \left(x \frac{\partial \varphi_5}{\partial x} + \frac{\partial \varphi_5}{\partial z}\right) r.
\end{align*}
Of these, the first three show that:
\[
\frac{\partial \varphi_5}{\partial x} = 2,\quad \frac{\partial \varphi_5}{\partial y} = \frac{\partial \varphi_5}{\partial z} = 0
\]
whereas the last gives $\varphi_5 = 2x$.

By quite a similar calculation one finds $\varphi_6 = 2cy$, so one arrives at the group:
\Folio{421}{Chapter 20}{lie-III-later}{\PrintNumber{421}{421}}
\hypertarget{lie-tg-III-en-Kap-20-Eq-38}{}
\begin{equation}\tag{38}
\boxed{\begin{gathered}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \\
{\scriptstyle (c \neq 0)}
\end{gathered}}\,.
\end{equation}
The parameter $c$ is evidently essential here and cannot be eliminated.

The presence of the three infinitesimal transformations $p, q, xp + r$ shows that the origin of coordinates is a point in general position. This point remains at rest under the three infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-39}{}
\begin{equation}\tag{39}
yq - cxp,\; x^2 p + 2xr,\; y^2 q + 2cyr \range{c \neq 0}
\end{equation}
of the group (38). Now since the corresponding determinant:
\hypertarget{lie-tg-III-en-Kap-20-Eq-40}{}
\begin{equation}\tag{40}
\begin{vmatrix}
-cx & y & 0 \\
x^2 & 0 & 2x \\
0 & y^2 & 2cy
\end{vmatrix} = 2c x^2 y^2 - 2c x^2 y^2
\end{equation}
vanishes identically, whereas its two-rowed minors are not all zero, we can conclude that two arbitrary points of the space $x, y, z$ have one and only one invariant with respect to the group (38). Indeed, one verifies by an easy calculation that the expression:
\hypertarget{lie-tg-III-en-Kap-20-Eq-41}{}
\begin{equation}\tag{41}
z_1 + z_2 - l(x_2 - x_1)^2 - c \mathbin{.} l(y_2 - y_1)^2
\end{equation}
is an invariant, and in fact the sole invariant, of the two points $x_1, y_1, z_1$ and $x_2, y_2, z_2$.

The family of pseudospheres for our group (38) has the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-42}{}
\begin{equation}\tag{42}
z + z_0 - l(x - x_0)^2 - c \mathbin{.} l(y - y_0)^2 = \mathrm{const.}
\end{equation}
and therefore certainly consists of more than $\infty^1$ surfaces. On the other hand, as in the previous case, by setting the two-rowed determinants of (40) equal to zero one recognises that $x = y = 0$ is the only curve passing through the point $x = y = z = 0$ which remains at rest together with this point, so that $x = \mathrm{const.}$, $y = \mathrm{const.}$ is the only family of $\infty^2$ curves invariant under the group (38). Now since the pseudospheres (42) are evidently not generated by curves of this family, according to Proposition 4, \mbox{\Go{lie-tg-III-en-S-409}{p.~409}}, it is certain that more than two points have no essential invariant with respect to the group (38).

It should further be mentioned that, apart from the two families $x = \mathrm{const.}$ and $y = \mathrm{const.}$, there is no family of $\infty^1$ surfaces invariant under the group (38).

\Folio{422}{Chapter 20}{lie-III-later}{\PrintNumber{422}{422}}
\begin{center}\emphasis{B) Determination of All Groups Whose Reduced Groups Are Five-Term.}\end{center}

According to \mbox{\Go{lie-tg-III-en-S-412}{p.~412}} f., here the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ can be brought into one of the two forms:
\begin{align*}
(\mathrm{V}) &\quad p,\; q,\; xq,\; xp - yq,\; yp \\
(\mathrm{VI}) &\quad p,\; q,\; xq,\; 2xp + yq,\; x^2 p + xyq
\end{align*}
. Thus we still have to treat these two cases.

\begin{center}\emphasis{Fifth Case.}\end{center}

If the reduced group has the form (V), the group $X_1 f \ldots X_6 f$ has the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-43}{}
\begin{equation}\tag{43}
\left\{\begin{gathered}
\varphi r,\; p + \varphi_1 r,\; q + \varphi_2 r,\; xp - yq + \varphi_3 r \\
xq + \varphi_4 r,\; yp + \varphi_5 r,
\end{gathered}\right.
\end{equation}
where by $\varphi,\allowbreak{} \varphi_1 \allowbreak{}\ldots \varphi_5$ functions of $x, y, z$ are understood.

This case has already been settled on \mbox{\Go{lie-tg-III-en-S-157}{p.~157}} f. For it is shown there that by a suitable choice of $z$ the group (43) can be brought either into the form:
\[
r,\; p,\; q,\; xq,\; xp - yq,\; yp
\]
or into the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-44}{}
\begin{equation}\tag{44}
\left\{\begin{aligned}
&r,\; p,\; q + xr,\; xp - yq \\
&yp + \tfrac{1}{2} y^2 r,\; xq + \tfrac{1}{2} x^2 r
\end{aligned}\right.
\end{equation}
. The first of these groups does not come into consideration here, as $q$ and $xq$ have the same integral curves. We know the group (44) from Volume II (see there Theor.~66, p.~421). We know further that this group, if the expressions $x,\allowbreak{} \frac{1}{2} y,\allowbreak{} z - \frac{1}{2} xy$ are introduced as new variables in place of $x, y, z$, passes into the projective group:
\hypertarget{lie-tg-III-en-Kap-20-Eq-45}{}
\begin{equation}\tag{45}
\boxed{p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp}
\end{equation}
(loc. cit., pp.~445 f.). We will therefore take this projective form of the group as the basis of our investigation.

The occurrence of the three infinitesimal transformations $p - yr, q + xr, r$ shows that $x = y = z = 0$ is a point in general position. Now since this point remains invariant under the three infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-20-Eq-46}{}
\begin{equation}\tag{46}
xq,\; xp - yq,\; yp
\end{equation}
of the group (45), and since the corresponding determinant:
\Folio{423}{Chapter 20}{lie-III-later}{\PrintNumber{423}{423}}
\hypertarget{lie-tg-III-en-Kap-20-Eq-47}{}
\begin{equation}\tag{47}
\begin{vmatrix}
0 & x & 0 \\
x & -y & 0 \\
y & 0 & 0
\end{vmatrix}
\end{equation}
vanishes identically without all its two-rowed minors doing the same, then according to Proposition 2, \mbox{\Go{lie-tg-III-en-S-406}{p.~406}}, it is certain that two points $x_1, y_1, z_1$ and $x_2, y_2, z_2$ have one and only one invariant with respect to the group (45). One finds very easily the expression:
\hypertarget{lie-tg-III-en-Kap-20-Eq-48}{}
\begin{equation}\tag{48}
z_2 - z_1 + x_1 y_2 - x_2 y_1.
\end{equation}

The family of pseudospheres belonging to group (45):
\hypertarget{lie-tg-III-en-Kap-20-Eq-49}{}
\begin{equation}\tag{49}
z - z_0 + x_0 y - y_0 x = \mathrm{const.}
\end{equation}
contains $\infty^3$ distinct surfaces, consisting of all the planes of the space $x, y, z$. Since, moreover, the group (44), according to Vol.~II, Theor.~73, p.~445, leaves invariant no family of $\infty^2$ curves other than the family $x = \mathrm{const.},\; y = \mathrm{const.}$, evidently the same holds for the group (45); and since the $\infty^3$ pseudospheres (49) are not generated by curves of the family $x = \mathrm{const.},\; y = \mathrm{const.}$, it follows immediately from Proposition 4, \mbox{\Go{lie-tg-III-en-S-409}{p.~409}}, that more than two points have no essential invariant with respect to the group (44).

It should further be mentioned that the group (45) leaves no family of $\infty^1$ surfaces invariant at all (see Vol.~II, loc. cit.).

\begin{center}\emphasis{Sixth Case.}\end{center}

If the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ has form (VI), \mbox{\Go{lie-tg-III-en-S-422}{p.~422}}, then the group $X_1 f \ldots X_6 f$ necessarily has the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-50}{}
\begin{equation}\tag{50}
\left\{\begin{gathered}
\varphi r,\; p + \varphi_1 r,\; q + \varphi_2 r,\; 2xp + yq + \varphi_3 r \\
xq + \varphi_4 r,\; x^2 p + xyq + \varphi_5 r,
\end{gathered}\right.
\end{equation}
where $\varphi,\allowbreak{} \varphi_1 \allowbreak{}\ldots \varphi_5$ are functions of $x, y, z$.

Exactly as on \mbox{\Go{lie-tg-III-en-S-157}{p.~157}} f., we can arrange that $\varphi = 1$, $\varphi_1 = 0$, $\varphi_2 = Cx$; then at the same time $\varphi_3$, $\varphi_4$ and $\varphi_5$ are certainly free of $z$.

To determine $\varphi_3(x, y)$, we form the equations:
\begin{align*}
(p,\; 2xp + yq + \varphi_3 r) &= 2p + \frac{\partial \varphi_3}{\partial x}\, r \\
(q + Cxr,\; 2xp + yq + \varphi_3 r) &= q + \left(\frac{\partial \varphi_3}{\partial y} - 2Cx\right) r,
\end{align*}
which yield:
\[
\frac{\partial \varphi_3}{\partial x} = D,\quad \frac{\partial \varphi_3}{\partial y} = 3Cx + E,
\]
hence $C = 0$ and $\varphi_3 = Dx + Ey + H$, where, however, $H$ can be omitted straightaway, while $D$ and $E$ become zero
\Folio{424}{Chapter 20}{lie-III-later}{\PrintNumber{424}{424}}if one introduces $z - \frac{1}{2} Dx - Ey$ as a new $z$. Thus we now have the first four of the transformations (50) in the simple form:
\[
p,\; q,\; r,\; 2xp + yq.
\]

If we combine $xq + \varphi_4(x,\allowbreak{} y) r$ with $p$ and $q$, we recognise that $\varphi_4$ has the form $\varphi_4 = Lx + My$, where the superfluous integration constant has already been omitted. Further we obtain:
\[
(2xp + yq,\; xq + (Lx + My) r) = xq + (2Lx + My) r,
\]
so that $L$ must vanish, whereas $M$ of course must not vanish, for otherwise $q$ and $xq$ would have the same integral curves. By introducing $\frac{1}{M} z$ as a new $z$ we can therefore arrange that $M$ becomes equal to 1.

Finally we form the equations:
\begin{align*}
(p,\; x^2 p + xyq + \varphi_5 r) &= 2xp + yq + \frac{\partial \varphi_5}{\partial x}\, r \\
(q,\; x^2 p + xyq + \varphi_5 r) &= \phantom{2xp + {}}\; xq + \frac{\partial \varphi_5}{\partial y}\, r \\
(xq + yr,\; x^2 p + xyq + \varphi_5 r) &= \left(x \frac{\partial \varphi_5}{\partial y} - xy\right) r \\
(2xp + yq,\; x^2 p + xyq + \varphi_5 r) &= 2(x^2 p + xyq) + {} \\
&\qquad\qquad {} + \left(2x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y}\right) r
\end{align*}
and find from them:
\begin{gather*}
\frac{\partial \varphi_5}{\partial x} = c,\quad \frac{\partial \varphi_5}{\partial y} = y \\
2x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} = 2cx + y^2 = 2\varphi_5 + K,
\end{gather*}
where, however, we may put $K$ equal to zero. Thus we have arrived at the group:
\hypertarget{lie-tg-III-en-Kap-20-Eq-51}{}
\begin{equation}\tag{51}
\left\{\begin{gathered}
p,\; q,\; r,\; 2xp + yq,\; xq + yr \\
x^2 p + xyq + (\tfrac{1}{2} y^2 + cx) r.
\end{gathered}\right.
\end{equation}

Since $p, q, r$ occur, the point $x = y = z = 0$ is again a point in general position. The infinitesimal transformations of the group (51) which leave this point invariant read:
\[
2xp + yq,\; xq + yr,\; x^2 p + xyq + (\tfrac{1}{2} y^2 + cx) r
\]
and the corresponding determinant:
\[
\begin{vmatrix}
2x & y & 0 \\
0 & x & y \\
x^2 & xy & \tfrac{1}{2} y^2 + cx
\end{vmatrix}
\]
has the value:
\Folio{425}{Chapter 20}{lie-III-later}{\PrintNumber{425}{425}}\[
x^2 y^2 + 2cx^3 - 2x^2 y^2 + x^2 y^2 = 2cx^3,
\]
hence it vanishes identically only when the constant $c$ has the value zero, whereas not all its two-rowed minors vanish even for $c = 0$. Accordingly the group:
\hypertarget{lie-tg-III-en-Kap-20-Eq-52}{}
\begin{equation}\tag{52}
\boxed{\begin{gathered}
p,\; q,\; r,\; 2xp + yq,\; xq + yr \\
x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{gathered}}
\end{equation}
is the only one among all groups of the form (51) under which two points have one and only one invariant. By calculation one finds that this invariant has the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-53}{}
\begin{equation}\tag{53}
z_2 - z_1 - \frac{(y_2 - y_1)^2}{2(x_2 - x_1)}
\end{equation}
\relax

The family of pseudospheres:
\hypertarget{lie-tg-III-en-Kap-20-Eq-54}{}
\begin{equation}\tag{54}
z - z_0 - \frac{(y - y_0)^2}{2(x - x_0)} = \mathrm{const.},
\end{equation}
which belongs to our group (52) evidently consists of $\infty^3$ distinct surfaces. Further, one easily verifies that the infinitesimal transformations of the group (52) keeping fixed the point in general position $x = y = z = 0$ leave no other curve passing through this point at rest than the straight line $x = y = 0$. Accordingly $x = \mathrm{const.},\; y = \mathrm{const.}$ is the only family of $\infty^2$ curves which remains invariant under the group (52), and Proposition 4, \mbox{\Go{lie-tg-III-en-S-409}{p.~409}}, shows again that more than two points have no essential invariant with respect to the group (52).

In conclusion we remark further that the group (52) leaves only one family of $\infty^1$ surfaces invariant, namely the family $x = \mathrm{const.}$.

\textit{Thus all the imprimitive groups of $R_3$ which fulfil our requirements imposed on \mbox{\Go{lie-tg-III-en-S-399}{p.~399}} have now also been found.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{88}

According to the results of the last two paragraphs, the problem stated in the introduction to the chapter has the following solution:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{36} \gesperrt{\textit{If a finite continuous group of the space $x, y, z$ is such that two points of space under it have one and only one invariant, and that all the invariants of more than two points can be expressed in terms of the invariants of pairs of points, then the group is}}
\Folio{426}{Chapter 20}{lie-III-later}{\PrintNumber{426}{426}}\gesperrt{\textit{transitive and six-term, and indeed by a point transformation of the space $x, y, z$ it is similar either to the group of Euclidean movements or to the six-term projective group of a nondegenerate surface of second degree or to one of the following four groups:}}
\begin{equation}\tag*{[1]}
\boxed{\begin{gathered}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \\
{\scriptstyle (c \neq 0)}
\end{gathered}}
\end{equation}
\begin{equation}\tag*{[2]}
\boxed{\begin{gathered}
p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq + cr \\
x^2 p + 2xyq + 2(y + cx) r
\end{gathered}}
\end{equation}
\begin{equation}\tag*{[3]}
\boxed{p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp}
\end{equation}
\begin{equation}\tag*{[4]}
\boxed{\begin{gathered}
p,\; q,\; r,\; xq + yr,\; 2xp + yq \\
x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{gathered}}\,.
\end{equation}
\gesperrt{\textit{The parameter $c$ is essential here in both cases and cannot be eliminated.}}

As we showed in the preceding paragraph, each of the four groups [1] \ldots\ [4] leaves only one family of $\infty^2$ curves invariant, namely the family $x = \mathrm{const.},\; y = \mathrm{const.}$. We will now add that all four groups are \terminology{systatic}\deutsch{systatisch}.

Indeed, all the infinitesimal transformations of the four groups mentioned are interchangeable with the infinitesimal transformation $r$; according to Vol.~I, p.~510, Proposition 2, this proves that the groups are systatic. One can, however, also verify it directly, for in each of the groups [1] \ldots\ [4] all the infinitesimal transformations which keep fixed a point $x_0, y_0, z_0$ in general position at the same time leave every point of the straight line $x = x_0,\; y = y_0$ at rest.

Finally it should be mentioned that for the groups [1], [2], [3] the $\infty^2$ line elements through every fixed point in general position are transformed by a three-term group, whereas for the group [4] they are transformed by a two-term group only. That is, the group [4] contains, in the neighbourhood of each point $x_0, y_0, z_0$ in general position, an infinitesimal transformation of second order in $x - x_0,\; y - y_0,\; z - z_0$.

One could ask whether the groups [1], [2], [4], which have no projective form, can be transferred into projective groups by a suitable choice of $x, y, z$. For group [4] this question is certainly
\Folio{427}{Chapter 20}{lie-III-later}{\PrintNumber{427}{427}}to be answered in the negative, for if it could be transferred into a projective group, the infinitesimal transformation of second order which it contains in the neighbourhood of the point in general position $x = y = z = 0$ would have to possess the form:
\[
(\lambda x + \mu y + \nu z)(xp + yq + zr) + \cdots
\]
where the omitted terms in $x, y, z$ would be of third and higher order. Since this necessary condition is unfulfilled, the group [4] certainly cannot be similar to a projective group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{89}
\begin{center}\emphasis{Settlement of the Problem for Real Groups.}\end{center}

Hitherto we considered the variables $x, y, z$ as complex quantities. Now we will restrict them to the domain of real numbers, and will solve the problem posed in the introduction to the chapter under the assumption that the groups are real and that only real point transformations are admissible.

\textit{Thus we now ask for all \textup{real finite continuous} groups of $R_3$ under which two real points have one and only one invariant, whereas three or more real points possess no essential invariant.} Naturally we restrict ourselves to such real groups whose finite equations admit a certain number of differentiations with respect to the variables and the parameters (cf. \mbox{\Go{lie-tg-III-en-S-365}{p.~365}}).

It is clear from the outset that the groups sought are all transitive (cf. \mbox{\Go{lie-tg-III-en-S-400}{p.~400}}). According to \mbox{\Go{lie-tg-III-en-S-366}{p.~366}}, therefore, in each individual case we can suppose that by a real point transformation new variables $x, y, z$ have been introduced such that the group in question is represented by real equations in which the functions of the variables and of the parameters that occur are \textit{analytic} functions in Weierstrass's sense. Therefore we need only consider such $m$-term groups in whose infinitesimal transformations:
\begin{gather*}
X_k f = \xi_k(x, y, z) p + \eta_k(x, y, z) q + \zeta_k(x, y, z) r \\
{\scriptstyle (k = 1,\; 2 \ldots m)}
\end{gather*}
the $\xi_k$, $\eta_k$, $\zeta_k$ in the neighbourhood of an arbitrary real point $x_0, y_0, z_0$ in general position are ordinary power series of $x - x_0$, $y - y_0$, $z - z_0$, but of course power series with wholly real coefficients.

\Folio{428}{Chapter 20}{lie-III-later}{\PrintNumber{428}{428}}
Let $X_1 f \ldots X_m f$, or briefly $G_m$, be such an $m$-term real group which fulfils our requirements with respect to the invariants of two and of several points. Then the expression:
\[
e_1 X_1 f + \cdots + e_m X_m f,
\]
if in it we regard $x, y, z$ as complex variables and $e_1 \ldots e_m$ as complex parameters, represents the general infinitesimal transformation of a certain $m$-term group $G_m'$ of complex transformations (cf. \mbox{\Go{lie-tg-III-en-S-362}{p.~362}}). Now it is easy to see that this group $G_m'$ likewise fulfils our requirements with respect to the invariants of two and of several points, that is, for $G_m'$ two points have one and only one invariant, whereas more than two points have no essential invariant. Indeed, the invariants of $s$ points for $G_m$ as well as for $G_m'$ are simply the solutions of the complete system:
\[
X_k^{(1)} f + X_k^{(2)} f + \cdots + X_k^{(s)} f = 0 \range{k = 1 \ldots m},
\]
but whether one regards $x, y, z$ as real or as complex variables has no effect whatever on the number of mutually independent solutions of this complete system. Thus, if for real $x, y, z$ two points have one and only one invariant and all invariants of more than two points are expressible in terms of those of pairs of points, the same also holds for complex $x, y, z$, and conversely. Indeed, one can always even arrange that all invariants of $s$ points become real functions of the $3s$ variables $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} \ldots,\allowbreak{} x_s,\allowbreak{} y_s,\allowbreak{} z_s$.

This proves the following: \textit{If an $m$-term real group $X_1 f \ldots X_m f$ fulfils our requirements with respect to the invariants of several points, then as soon as one regards $x, y, z$ as complex variables, it yields a group possessing all the properties developed in \mbox{\Go{lie-tg-III-en-Par-85}{§~85}}. The group $X_1 f \ldots X_m f$ is therefore necessarily six-term and by a real or complex point transformation of the space $x, y, z$ is similar to one of the groups of \mbox{\Go{lie-tg-III-en-Thm-36}{Theorem~36}}, \mbox{\Go{lie-tg-III-en-S-425}{p.~425}}.}

The groups enumerated in \mbox{\Go{lie-tg-III-en-Thm-36}{Theorem~36}} fall into two classes. Each group of the first class leaves an equation of second degree:
\hypertarget{lie-tg-III-en-Kap-20-Eq-55}{}
\begin{equation}\tag{55}
\alpha_{11} dx^2 + \alpha_{22} dy^2 + \alpha_{33} dz^2 + 2\alpha_{12} dx\, dy + 2\alpha_{23} dy\, dz + 2\alpha_{31} dz\, dx = 0
\end{equation}
invariant, where the $\alpha$ are functions of $x, y, z$ and where the corresponding determinant does not vanish identically. Furthermore, these groups are such that the $\infty^2$ line elements through every fixed point in general position are transformed by a three-term group. The groups of the second class, the groups [1] \ldots\ [4], are distinguished
\Folio{429}{Chapter 20}{lie-III-later}{\PrintNumber{429}{429}}according to \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}, by the fact that each leaves the family of the $\infty^2$ straight lines $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant, and no other family of $\infty^2$ curves.

If a six-term real group of $R_3$ is to be similar to a group belonging to the first of our two classes, it must evidently leave an equation of form (55) invariant whose determinant does not vanish identically and in which the $\alpha$ are real functions of $x, y, z$. Moreover, the $\infty^2$ real line elements through every fixed real point in general position must be transformed by a three-term group. But every six-term real group of this kind, according to \mbox{\Go{lie-tg-III-en-Thm-35}{Theorem~35}}, \mbox{\Go{lie-tg-III-en-S-391}{p.~391}}, is, by a real point transformation, similar either to the group of Euclidean movements, or to the six-term real projective group which leaves invariant a real nondegenerate infinitely far conic section as well as volumes, or to the six-term projective group of a nondegenerate surface of second degree represented by a real equation between $x, y, z$. Three cases, however, are still to be distinguished here, for this surface of second degree can be imaginary, or real and nonruled, or real and ruled.

Now we seek all real six-term groups similar to one of the groups [1] $\ldots$ [4] on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}.

Since each of the groups [1] $\ldots$ [4] leaves only the family $x = \mathrm{const.}$, $y = \mathrm{const.}$ invariant, and no other family of $\infty^2$ curves, every real six-term group $X_1 f \ldots X_6 f$ similar to one of them must leave one and only one family of $\infty^2$ curves invariant. Moreover, this family must necessarily be real, for if it were imaginary, then the complex conjugate family of curves would likewise remain invariant under the group $X_1 f \ldots X_6 f$, which is real, so there would be two different invariant families, which cannot be the case. By a real point transformation we can now transfer this single existing invariant family of $\infty^2$ curves into the family $x = \mathrm{const.}$, $y = \mathrm{const.}$. We may consequently assume the real group $X_1 f \ldots X_6 f$ to be from the outset of the form:
\begin{gather*}
X_k f = \xi_k(x, y)p + \eta_k(x, y)q + \zeta_k(x, y, z)r \\[-2pt]
{\scriptstyle (k = 1, 2 \ldots 6)}
\end{gather*}
where naturally $\xi_k,\allowbreak{} \eta_k,\allowbreak{} \zeta_k$ are real functions of their arguments.

As earlier (see \mbox{\Go{lie-tg-III-en-S-412}{p.~412}}), so now too the six reduced infinitesimal transformations:
\Folio{430}{Chapter 20}{lie-III-later}{\PrintNumber{430}{430}}\[
\overline{X}_k f = \xi_k(x, y)p + \eta_k(x, y)q \range{k = 1 \ldots 6}
\]
generate an evidently real group in the two variables $x, y$, and it follows immediately from \mbox{\Go{lie-tg-III-en-S-412}{p.~412}} that this reduced group must be at least five-term, and that, regarded as a group of a plane, it must induce a three-term group on every real or imaginary family of $\infty^1$ curves that it leaves invariant.

If now the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ leaves no family of $\infty^1$ curves of the plane invariant at all, then according to \mbox{\Go{lie-tg-III-en-S-370}{p.~370}} f., by a real point transformation of the plane it is similar to one of the two groups (I), \mbox{\Go{lie-tg-III-en-S-413}{p.~413}}, and (V), \mbox{\Go{lie-tg-III-en-S-422}{p.~422}}. If, on the other hand, it leaves just one family of $\infty^1$ curves invariant, this family is necessarily real, and the group can therefore, on the basis of the developments on \mbox{\Go{lie-tg-III-en-S-378}{p.~378}} f., be brought by a real point transformation into one of the three forms (II), (III), \mbox{\Go{lie-tg-III-en-S-413}{p.~413}}, and (VI), \mbox{\Go{lie-tg-III-en-S-422}{p.~422}}. Finally, if the group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ leaves two different families of $\infty^1$ curves invariant, it can take the form (IV), \mbox{\Go{lie-tg-III-en-S-413}{p.~413}}, if these two families are real, whereas if they are complex conjugate it can take the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-VII}{}
\begin{equation}\tag{VII}
\left\{\begin{gathered}
p,\; q,\; xp + yq,\; yp - xq \\
(x^2 - y^2)p + 2xyq,\; 2xyp + (y^2 - x^2)q
\end{gathered}\right.
\end{equation}
(cf. \mbox{\Go{lie-tg-III-en-S-380}{p.~380}}), in both cases by real point transformations.

If the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ has one of the forms (I) $\ldots$ (VI), then exactly the same calculations as earlier (see \mbox{\Go{lie-tg-III-en-S-414}{p.~414}}--425) lead to the determination of all possible forms of the group $X_1 f \ldots X_6 f$, for in these calculations, as one easily verifies, only such transformations are applied under which the group $X_1 f \ldots X_6 f$, if it is real to begin with, remains real. We see from this that the forms (I) and (II) of the reduced group likewise yield no real groups of the nature required here and that every real group $X_1 f \ldots X_6 f$ which fulfils our requirements and whose reduced group possesses one of the forms (III) $\ldots$ (VI) is similar, by a real point transformation, to one of the groups [2], [1], [3], [4]. Naturally the parameter $c$ appearing in the two groups [1] and [2] must have a real value.

Finally, if the reduced group $\overline{X}_1 f \allowbreak{}\ldots \overline{X}_6 f$ has form (VII), then the group $X_1 f \ldots X_6 f$ must be similar by an imaginary transformation to a group of the form [1], for the group (IV), \mbox{\Go{lie-tg-III-en-S-413}{p.~413}}, arises from the group (VII) if one introduces $x + iy$ and $x - iy$ as new variables in place of $x$ and $y$
\Folio{431}{Chapter 20}{lie-III-later}{\PrintNumber{431}{431}}(see \mbox{\Go{lie-tg-III-en-S-336}{p.~336}}). We will, however, make no use of this circumstance, and prefer to determine directly all six-term real groups which fulfil our requirements and whose reduced groups have form (VII).

We now seek, therefore, all six-term real groups of the form:
\hypertarget{lie-tg-III-en-Kap-20-Eq-56}{}
\begin{equation}\tag{56}
\left\{\begin{gathered}
p + \varphi_1 r,\; q + \varphi_2 r,\; xp + yq + \varphi_3 r,\; yp - xq + \varphi_4 r \\
(x^2 - y^2)p + 2xyq + \varphi_5 r,\; 2xyp + (y^2 - x^2)q + \varphi_6 r,
\end{gathered}\right.
\end{equation}
under which two points have one and only one invariant and more than two points have no essential invariant. Here, of course, $\varphi_1 \allowbreak{}\ldots \varphi_6$ are real functions of $x, y, z$.

Exactly as on \mbox{\Go{lie-tg-III-en-S-414}{p.~414}} f., we see that the first three of the infinitesimal transformations (56) can be brought by a point transformation, and indeed by a real point transformation, into the form:
\[
p,\; q,\; xp + yq + ar
\]
where $a$ denotes a real constant.

If we combine $yp - xq + \varphi_4 r$ with $p$ and $q$, it follows that $\varphi_4$ is free of $x$ and $y$. Further, we get:
\[
(xp + yq + ar,\; yp - xq + \varphi_4(z)r) = a\varphi_4'(z)r,
\]
so if $a$ does not vanish, $\varphi_4$ is also free of $z$. If on the other hand $a = 0$ and $\varphi_4 \neq 0$, we introduce the real function
\[
\int \frac{dz}{\varphi_4(z)}
\]
as a new $z$ and thereby arrange that $\varphi_4 = 1$. We can accordingly include both cases by assuming the first four of the transformations (56) in the form:
\[
p,\; q,\; xp + yq + ar,\; yp - xq + br
\]
where $b$ likewise denotes a real constant.

We now form the equations:
\begin{align*}
(p,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= 2(xp + yq) + \frac{\partial \varphi_5}{\partial x} r \\
(q,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= -2(yp - xq) + \frac{\partial \varphi_5}{\partial y} r \\
(xp + yq + ar,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= (x^2 - y^2)p + 2xyq + {} \\
&\quad + \left\{ x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + a \frac{\partial \varphi_5}{\partial z} \right\} r \\
(yp - xq + br,\; (x^2 - y^2)p + 2xyq + \varphi_5 r) &= 2xyp + (y^2 - x^2)q + {} \\
&\quad + \left\{ y \frac{\partial \varphi_5}{\partial x} - x \frac{\partial \varphi_5}{\partial y} + b \frac{\partial \varphi_5}{\partial z} \right\} r
\end{align*}
\Folio{432}{Chapter 20}{lie-III-later}{\PrintNumber{432}{432}}
\begin{align*}
(yp - xq + br,\; 2xyp + (y^2 - x^2)q + \varphi_6 r) &= -(x^2 - y^2)p - 2xyq + {} \\
&\quad + \left\{ y \frac{\partial \varphi_6}{\partial x} - x \frac{\partial \varphi_6}{\partial y} + b \frac{\partial \varphi_6}{\partial z} \right\} r
\end{align*}
and obtain:
\hypertarget{lie-tg-III-en-Kap-20-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{gathered}
\frac{\partial \varphi_5}{\partial x} = 2a,\quad \frac{\partial \varphi_5}{\partial y} = -2b, \\
\begin{aligned}
x \frac{\partial \varphi_5}{\partial x} + y \frac{\partial \varphi_5}{\partial y} + a \frac{\partial \varphi_5}{\partial z} &= \varphi_5 \\
y \frac{\partial \varphi_5}{\partial x} - x \frac{\partial \varphi_5}{\partial y} + b \frac{\partial \varphi_5}{\partial z} &= \varphi_6 \\
y \frac{\partial \varphi_6}{\partial x} - x \frac{\partial \varphi_6}{\partial y} + b \frac{\partial \varphi_6}{\partial z} &= -\varphi_5.
\end{aligned}
\end{gathered}\right.
\end{equation}
From this follows first:
\[
\varphi_5 = 2(ax - by) + \omega(z),\quad a\omega'(z) = \omega(z) = a^2\omega''(z)
\]
and accordingly:
\[
\varphi_6 = 2(bx + ay) + b\omega'(z);
\]
but if we substitute this value of $\varphi_6$ into the last of the equations (57), we get:
\[
b^2\omega''(z) = -\omega(z) = -a^2\omega''(z),
\]
equations which, for real values of $a$ and $b$, can hold only if $\omega(z)$ vanishes.

Thus we have arrived at the group:
\hypertarget{lie-tg-III-en-Kap-20-Eq-58}{}
\begin{equation}\tag{58}
\boxed{\begin{gathered}
p,\; q,\; xp + yq + ar,\; yp - xq + br \\
(x^2 - y^2)p + 2xyq + 2(ax - by)r \\
2xyp + (y^2 - x^2)q + 2(bx + ay)r
\end{gathered}}\;.
\end{equation}
Here naturally $a$ and $b$ must not both vanish, since otherwise the group would be intransitive. If therefore $b = 0$, then by introducing a new $z$ we can always arrange that $a = 1$. On the other hand we can always make $b$, if it does not vanish, equal to 1.

Under group (58), as one easily finds, two points $x_1, y_1, z_1$ and $x_2, y_2, z_2$ have one and only one invariant, namely this:
\[
z_1 + z_2 - a \mathbin{.} l \{(x_2 - x_1)^2 + (y_2 - y_1)^2\} + 2b\,\operatorname{arctg} \frac{y_2 - y_1}{x_2 - x_1}.
\]
One could also easily verify in the earlier manner (cf. for example \mbox{\Go{lie-tg-III-en-S-419}{p.~419}}) that as soon as $a$ and $b$ do not both vanish, three and more points have no essential invariant. But we prefer to prove this by means of the imaginary point transformation
\Folio{433}{Chapter 20}{lie-III-later}{\PrintNumber{433}{433}}which transfers the group (58) into the group [1], \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}, for we already know of group [1] that it fulfils all our requirements.

If we introduce the new variables:
\[
x_1 = x + iy,\quad y_1 = x - iy,\quad z_1 = z
\]
into the group (58), there results the group:
\begin{gather*}
p_1 + q_1,\; i(p_1 - q_1),\; x_1 p_1 + y_1 q_1 + ar_1,\; i(y_1 q_1 - x_1 p_1) + br_1 \\
x_1^2 p_1 + y_1^2 q_1 + \{(a + ib)x_1 + (a - ib)y_1\}r_1 \\
i(y_1^2 q_1 - x_1^2 p_1) + i\{(a - ib)y_1 - (a + ib)x_1\}r_1.
\end{gather*}
Now since $a + ib \neq 0$, we can further introduce $\frac{2z_1}{a + ib}$ as a new $z_1$, and thus obtain a group having exactly the form [1]. Accordingly the group (58) is similar to the group [1] by means of the imaginary transformation:
\[
x_1 = x + iy,\quad y_1 = x - iy,\quad z_1 = \frac{2z}{a + ib}
\]
and to the parameters $a$ and $b$ of group (58) corresponds the value:
\hypertarget{lie-tg-III-en-Kap-20-Eq-59}{}
\begin{equation}\tag{59}
c = \frac{a - ib}{a + ib}
\end{equation}
of the parameter $c$ of group [1].

This proves that the real group (58) fulfils all our requirements, and now all real groups of $R_3$ which do so have been found:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{37} \gesperrt{\textit{If a real finite continuous group of the space $x, y, z$ is such that with respect to it two points have one and only one invariant and that the invariants of more than two points are all expressible in terms of those of pairs of points, then it is six-term and by a real point transformation of space is similar to one of the following groups:}}
\begin{gather*}
1 \quad \boxed{p,\; q,\; r,\; xq - yp,\; yr - zq,\; zp - xr} \\[4pt]
2 \quad \boxed{p,\; q,\; r,\; xq - yp,\; yr + zq,\; zp + xr} \\[4pt]
3 \quad \boxed{p + xU,\; q + yU,\; r + zU,\; xq - yp,\; yr - zq,\; zp - xr} \\[4pt]
4 \quad \boxed{p - xU,\; q - yU,\; r - zU,\; xq - yp,\; yr - zq,\; zp - xr} \\[4pt]
5 \quad \boxed{p - xU,\; q - yU,\; r + zU,\; xq - yp,\; yr + zq,\; zp + xr}
\end{gather*}
\Folio{434}{Chapter 20}{lie-III-later}{\PrintNumber{434}{434}}
\begin{gather*}
6 \quad \boxed{\begin{gathered}
p,\; q,\; xp + yq + cr,\; yp - xq + r \\
(x^2 - y^2)p + 2xyq + 2(cx - y)r,\; 2xyp + (y^2 - x^2)q + 2(x + cy)r
\end{gathered}} \\[4pt]
7 \quad \boxed{\begin{gathered}
p,\; q,\; xp + yq + r,\; yp - xq \\
(x^2 - y^2)p + 2xyq + 2xr,\; 2xyp + (y^2 - x^2)q + 2yr
\end{gathered}} \\[4pt]
8 \quad \boxed{\begin{gathered}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \\[-2pt]
{\scriptstyle (c \neq 0)}
\end{gathered}} \\[4pt]
9 \quad \boxed{\begin{gathered}
p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq + cr \\
x^2 p + 2xyq + 2(y + cx)r
\end{gathered}} \\[4pt]
10 \quad \boxed{p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp} \\[4pt]
11 \quad \boxed{\begin{gathered}
p,\; q,\; r,\; xq + yr,\; 2xp + yq \\
x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{gathered}}\;.
\end{gather*}
\gesperrt{\textit{The real parameter $c$ here is in each case essential and cannot be eliminated.}}

To facilitate understanding this table we remark further as follows:

For $xp + yq + zr$, the abbreviation $U$ is written in each instance.

The group 2 leaves invariant the conic section cut out by the real cone $x^2 + y^2 - z^2 = 0$ on the infinitely far plane. It arises from the group 1 of Euclidean movements if one introduces $iz$ as a new $z$.

The group 4 leaves invariant the real nonruled surface of second degree $x^2 + y^2 + z^2 = 1$, and the group 5 the real ruled surface $x^2 + y^2 - z^2 = 1$. These groups are obtained from the group 3 of the surface $x^2 + y^2 + z^2 + 1 = 0$ if one introduces either $ix, iy, iz$ or $ix, iy, z$ as new variables. The corresponding invariants of two points can therefore be given straightaway according to \mbox{\Go{lie-tg-III-en-S-410}{p.~410}} f.

In our table, instead of the group (58), stand the two groups 6 and 7, because according to \mbox{\Go{lie-tg-III-en-S-432}{p.~432}} one of the parameters $a$ and $b$ can always be made equal to 1. It should, however, be observed that in group 6 the parameter $c$ can be restricted to values which are $\geqq 0$, for the parameters $+c$ and $-c$ correspond to two conjugate groups, as one immediately verifies by interchanging $x$ and $y$ and replacing $z$ by $-z$.

\Folio{435}{Chapter 20}{lie-III-later}{\PrintNumber{435}{435}}
The groups $8 \ldots 11$ are the groups $[1] \ldots [4]$ on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}. In particular it should further be mentioned that in group 8 one need assign the parameter $c$ only values such that $c^2 \leqq 1$, for under the transformation:
\[
x_1 = y, \; y_1 = x, \; z_1 = \frac{z}{c}
\]
the group 8 passes into one of the same form whose parameter has the value $\frac{1}{c}$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{90}

In a few words we will further explain how the problem just settled for the thrice extended space can be solved in the plane.

If a finite continuous group of the plane is to be such that two points have one and only one invariant and more than two points have no essential invariant, one first recognises, just as in \mbox{\Go{lie-tg-III-en-Par-85}{§~85}}, that the group must be transitive and three-term, and that it must contain no two infinitesimal transformations which have their integral curves in common.

Conversely it is clear that for every three-term transitive group $G$ of the plane, two points always have one and only one invariant. If now $G$ furthermore contains no two infinitesimal transformations with integral curves in common, it can be shown that more than two points have no essential invariant.

Indeed, if we keep fixed a point $P_1$ in general position, there still remains a one-term subgroup of $G$ under which the other points of the plane move on $\infty^1$ curves, namely on the pseudo-circles belonging to $G$ with centre $P_1$. Now if there were only $\infty^1$ pseudo-circles, so that they did not depend on their centres, then the infinitesimal transformation of $G$ leaving the point $P_1$ invariant would have the same integral curves as the infinitesimal transformation independent of it that leaves any other point in general position invariant. Since this cannot occur, we can conclude that there are at least $\infty^2$ pseudo-circles. If, besides the point $P_1$, we now also keep fixed a second point $P_2$ in general position, the two pseudo-circles with centres $P_1$ and $P_2$ which pass through a third point $P_3$ in general position intersect, in addition to $P_3$, at most in isolated points. Accordingly, as soon as $P_1$ and $P_2$ are kept fixed, every point $P$ of the plane whatsoever remains at rest, by virtue of the two invariants belonging to the two pairs of
\Folio{436}{Chapter 20}{lie-III-later}{\PrintNumber{436}{436}}points $P_1, P$ and $P_2, P$. From this it follows that under the assumptions made all invariants of more than three points can be expressed in terms of those of pairs of points (cf. also \mbox{\Go{lie-tg-III-en-S-409}{p.~409}} f.).

If therefore we seek all groups of the plane which possess the known properties with respect to the invariants of several points, and if at first we take no account of reality conditions, then we merely need to seek out, among the three-term groups collected on \mbox{\Go{lie-tg-III-en-S-57}{p.~57}}, those which are transitive and for which two infinitesimal transformations never have the same integral curves. In this way we find only the following four groups:
\hypertarget{lie-tg-III-en-Kap-20-Eq-60}{}
\begin{equation}\tag{60}
\left\{\begin{gathered}
\boxed{\begin{array}{c} p,\; q,\; xp + cyq \\ {\scriptstyle (c \neq 0)} \end{array}} \\[4pt]
\boxed{p + x^2 p + xyq,\; q + xyp + y^2 q,\; yp - xq} \\[4pt]
\boxed{xq,\; xp - yq,\; yp} \\[4pt]
\boxed{p,\; q,\; xp + (x + y)q} \;.
\end{gathered}\right.
\end{equation}
Here the group:
\[
p,\; xp + yq,\; x^2 p + (2xy + y^2)q
\]
has been replaced by the projective group of the conic section $x^2 + y^2 + 1 = 0$ (cf. \mbox{\Go{lie-tg-III-en-S-70}{p.~70}}, 76 and 88). Likewise the group $p,\; 2xp + yq,\; x^2 p + xyq$ has been replaced by a projective group similar to it (cf. \mbox{\Go{lie-tg-III-en-S-95}{p.~95}}).

The invariants of the two points $x_1, y_1$ and $x_2, y_2$ with respect to the groups (60) read, in order:
\hypertarget{lie-tg-III-en-Kap-20-Eq-61}{}
\begin{equation}\tag{61}
\left\{\begin{gathered}
c\,l(x_2 - x_1)^2 - l(y_2 - y_1)^2, \quad \frac{(x_2 - x_1)^2 + (y_2 - y_1)^2 + (x_1 y_2 - x_2 y_1)^2}{(1 + x_1 x_2 + y_1 y_2)^2} \\[4pt]
x_1 y_2 - x_2 y_1, \quad (x_2 - x_1) e^{-\frac{y_2 - y_1}{x_2 - x_1}} .
\end{gathered}\right.
\end{equation}

If one wishes to have all real groups of the plane possessing the required properties, one must add the following two to groups (60) (cf. \mbox{\Go{lie-tg-III-en-S-370}{p.~370}} ff. and 428):
\hypertarget{lie-tg-III-en-Kap-20-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\boxed{p,\; q,\; yp - xq + c(xp + yq)} \\[4pt]
\boxed{p - x^2 p - xyq,\; q - xyp - y^2 q,\; yp - xq} \;.
\end{gathered}\right.
\end{equation}
\Folio{437}{Chapter 21}{lie-III-later}{\PrintNumber{437}{437}}Of these the first yields the invariant\EDNote{fn63}{437}{*)}{Mr~von \name{Helmholtz} was certainly occupied as early as 1868 with investigations whose aim can be designated in our present terminology as follows: such groups of the plane are to be determined for which two points have one and only one invariant and more than two points have no essential invariant. He already remarked at that time that a family of movements is conceivable in the plane under which two points possess the invariant (63).}:
\hypertarget{lie-tg-III-en-Kap-20-Eq-63}{}
\begin{equation}\tag{63}
\{(x_2 - x_1)^2 + (y_2 - y_1)^2\} e^{2c \operatorname{arctg} \frac{y_2 - y_1}{x_2 - x_1}} ;
\end{equation}
The second arises from the second of groups (60) if one introduces $ix, iy$ as new variables in place of $x, y$, hence the invariant belonging to it can be stated at once\EDNote{fn64}{437}{**)}{\name{Lie} had already determined the three-term groups of the plane in the period 1874---76, although without writing out all the calculations in detail (Gött. Nachr. of 1874; norwegisches Archiv 1878). In 1884 he then gave a detailed enumeration of the different normal forms into which all such groups can be brought. Later (1887) Mr~\name{Poincaré} occupied himself with the foundations of the geometry of the plane, and in his work on that subject (Bull. de la Soc. Math. Vol.~15) he also took into account the earlier group-theoretic investigations of \name{Lie}, whereas he did not know Lie's work of 1884 or Lie's first communication on the foundations of geometry (1886), nor indeed even Helmholtz's article of the year 1868. The interesting results at which Mr~\name{Poincaré} arrives really follow immediately from Lie's earlier investigations.}.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{21}{Critique of Helmholtz's Investigations}{Chapter 21. Critique of Helmholtz's Investigations}

Mr~von \name{Helmholtz} has given, in his work already cited on \mbox{\Go{lie-tg-III-en-S-396}{p.~396}}, a treatment of the Riemann-Helmholtz problem\deutsch{Riemann-Helmholtzsches Problem}, with which we wish to occupy ourselves more closely here.

We begin (in \mbox{\Go{lie-tg-III-en-Par-91}{§~91}}) by reproducing the wording of the axioms established by him. Then (in §\mbox{\Go{lie-tg-III-en-Par-92}{§~92}} and 93) we establish what formulation these axioms can take if one draws on the concepts and modes of expression of group theory. In \mbox{\Go{lie-tg-III-en-Par-94}{§~94}} we give a critique of the conclusions Mr~von Helmholtz draws from his axioms for the case of the thrice extended space, and show that he \textit{arrives at his final result by tacitly making a series of assumptions that are all incorrect.}

If one desires to remove this very essential defect of Helmholtz's
\Folio{438}{Chapter 21}{lie-III-later}{\PrintNumber{438}{438}}developments, two different ways present themselves: one can either leave Mr~von Helmholtz's axioms entirely aside and consider only his calculations, or one can set out from his axioms without taking his calculations into account.

We take the first course in \mbox{\Go{lie-tg-III-en-Par-95}{§~95}}, showing \textit{which axioms must be laid down in order to reach the goal by calculations related in their underlying ideas to those of Helmholtz.}

In \mbox{\Go{lie-tg-III-en-Par-96}{§~96}} we follow the second course and explain which conclusions group theory permits one to draw from Helmholtz's axioms. It follows that \textit{these axioms, if interpreted in an obvious manner, suffice} to characterise the Euclidean and non-Euclidean movements of space of three dimensions, but \textit{in any case one of his axioms, the monodromy axiom, is superfluous.}

The result thus obtained suggests the question whether other parts of Helmholtz's axioms cannot be dispensed with. The answer to this question is given in \mbox{\Go{lie-tg-III-en-Kap-23}{Chap.~23}}; it turns out that \textit{his remaining axioms also contain superfluous constituents.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{91}
\begin{center}
\emphasis{Helmholtz's Axioms.}
\end{center}

Mr~von Helmholtz takes as the basis of his investigation the following axioms, or, as he calls them, hypotheses\EDNote{fn65}{438}{*)}{Gött. Nachr. 1868, pp.~197 ff.}:

\begin{kleindruck}
“I. Space of $n$ dimensions is an $n$-times extended manifold, that is, the definite individual within it, the point, is determinable by measuring any quantities (coordinates), varying continuously and independently of one another, whose number is $n$. Every movement of a point is consequently accompanied by a continuous change of at least one of the coordinates. Should exceptions occur where either the change becomes discontinuous, or where in spite of the movement no change of any of the coordinates at all takes place, these exceptions are nevertheless restricted to certain loci bounded by one or more equations (thus points, lines, surfaces, etc.), which for the time being may remain excluded from the investigation.

“It should be noted that by the continuity of the change in the movement is intended not only that all intermediate values between the final values of the quantities which change are traversed, but also that differential quotients exist, that is, that the ratios of the corresponding changes of the coordinates, as
\Folio{439}{Chapter 21}{lie-III-later}{\PrintNumber{439}{439}}the magnitude of these changes is increasingly diminished, approach a fixed ratio.

“II. The existence of movable but intrinsically rigid bodies, or systems of points, is assumed, such as is required in order to undertake comparison of magnitudes in space by congruence. Since we cannot yet presuppose any special methods of measuring magnitudes in space, the definition of a rigid body at this point can only be the following: \emphasis{Between the $2n$ coordinates of every pair of points belonging to an intrinsically rigid body there exists an equation independent of the movement of the latter, which is the same for all congruent pairs of points.}

“Congruent pairs of points are such as can coincide, simultaneously or successively, with the same pair of points of space.

“III. \emphasis{Perfectly free mobility of rigid bodies is assumed}; that is, it is assumed that every point of such a body can pass continuously to the place of every other, insofar as it is not constrained by the equations existing between it and the other points of the rigid system to which it belongs.

“The first point of an intrinsically rigid system is therefore absolutely mobile. When it is fixed, one equation holds for the second point, and one of its coordinates becomes a function of the $(n - 1)$ remaining ones. After the second too is fixed, two equations hold for the third, and so forth. In all, therefore, $\frac{n(n + 1)}{1 \mathbin{.} 2}$ quantities are required to determine the position of an intrinsically rigid system.

“From this assumption and that laid down under II it follows \emphasis{that two intrinsically rigid point systems $A$ and $B$ which in a first position of $A$ could be brought into congruence of corresponding points must also, in every other position of $A$, be capable of being brought into congruence of all the same points which were previously congruent.} In other words, the congruence of two spatial figures is independent of their position, or all parts of space, if their boundaries are disregarded, are mutually congruent.

“IV. Finally we must attribute to space a property analogous to the \emphasis{monodromy} of functions of a complex variable, which expresses itself in the fact that two congruent bodies are still congruent after the one has undergone a revolution about some axis of rotation. \emphasis{Rotation} is characterised analytically by a certain number of points of the moving body retaining unchanged coordinates during movement, \emphasis{reversal} of the movement by the tracing in reverse of complexes of values of the coordinates, continuously passing into one another, which have previously been traversed. We can state the fact in question as follows: \emphasis{If a rigid body rotates about $n - 1$ of its points and these are chosen so that its position still depends on only one independent variable, the rotation, without reversal, finally leads back to the initial position from which it started.}”
\end{kleindruck}

\Folio{440}{Chapter 21}{lie-III-later}{\PrintNumber{440}{440}}
The axioms of Mr~von Helmholtz which have been communicated ascribe certain properties to the movements of the $n$-times extended space, and the task now is to determine all possible systems of movements for which the stated properties occur. To be able to apply our group theory to this problem, we must first and foremost show that we are dealing with a group-theoretic problem at all. This is to be done in the next paragraph.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{92}
\begin{center}
\emphasis{Consequences of Helmholtz's Axioms.}
\end{center}

Helmholtz's \textit{first} axiom merely asserts that continuous movements are possible, and determines what is to be understood by a continuous movement in the first place.

If we consider a movement in the $n$-times extended space, we most conveniently imagine two $n$-times extended spaces lying in one another, one of which is fixed, the other movable. The particular nature of the movement considered then determines the way in which the individual points of the movable space change their position within the fixed space. Now axiom I requires that every movement be accompanied by a continuous change of the coordinates of the points moved. If therefore we imagine any movement which begins at time $t = 0$ and is continued during a certain time $t$, and assume that any point of the movable space, referred to the fixed space, has at time $t = 0$ the coordinates $x_1 \ldots x_n$, and at time $t$ the coordinates $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$, then our movement is represented by equations of the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-1}{}
\begin{equation}\tag{1}
\mathfrak{x}_\nu = F_\nu(x_1 \ldots x_n, \; t) \range{\nu = 1 \ldots n}
\end{equation}
which for $t = 0$ pass into the equations $\mathfrak{x}_\nu = x_\nu$, where the $F_\nu$ are real functions of their arguments.

From this we see that every continuous movement of the $n$-times extended space yields a continuous family of $\infty^1$ real point transformations of this space, and indeed a family in which the identity transformation is contained.

As concerns the nature of the functions $F_\nu$, it should be observed that Mr~von Helmholtz in any case assumes the existence of first differential quotients with respect to the $x$ and to $t$. This follows already from axiom I, although it is not stated there with the desirable
\Folio{441}{Chapter 21}{lie-III-later}{\PrintNumber{441}{441}}definiteness; it becomes quite indubitable, however, if one considers the calculations on pp.~202---206 of his work. Mr~von Helmholtz moreover uses there the existence of certain \textit{differential quotients of the second order}; he differentiates namely first with respect to the $x$ and then with respect to the parameters which occur. This would correspond to the differential quotients of the $F_\nu$ with respect to the $x$ being themselves differentiable with respect to $t$.

It should further be observed that Mr~von Helmholtz excludes from consideration such points where continuity is interrupted. We can express this more precisely by stipulating, as is also customary otherwise, that throughout the whole investigation one should confine oneself to a bounded part of space within which all the functions occurring and their first differential quotients are continuous; this is exactly the same stipulation that we too have always made in all general investigations on continuous groups.

In his \textit{second} axiom Mr~von Helmholtz characterises more closely the movements of the $n$-times extended space, by stating how any two points of the movable space mentioned above behave with respect to one another under the various movements. Of course the requirements of axiom II, and likewise those of the subsequent axioms, refer only to points situated within that bounded part of the $n$-times extended space and remaining there also during the movement.

We consider our movable space in an arbitrary position within the fixed space and consider any two points of the movable space which, referred to the fixed space, have the coordinates $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$. The quantities $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ then possess definite numerical values, which we can however suppose chosen entirely arbitrarily. Further, let $x_1 \ldots x_n$, $y_1 \ldots y_n$ be the coordinates of the two points discussed in any other position of the movable space. The second Helmholtz axiom then requires that between the coordinates $x_1 \ldots x_n$, $y_1 \ldots y_n$ there exist an equation independent of all movements, thus an equation which is satisfied by the coordinates of the two points of our pair in every new position of that pair. In the axiom it is moreover expressly emphasised that between the $2n$ coordinates of \textit{every} pair of points belonging to an intrinsically rigid body such an equation should exist. This implies that the equation between $x_1 \ldots x_n$, $y_1 \ldots y_n$ should always be an actual equation
\Folio{442}{Chapter 21}{lie-III-later}{\PrintNumber{442}{442}}whatever the choice of the initial positions $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ of the two points.

In axiom II it is now required further that the equation discussed be the same for all congruent pairs of points, that is, for all pairs of points that can be transferred into one another by movements. It therefore depends, besides $x_1 \ldots x_n$, $y_1 \ldots y_n$, only on the coordinates of some arbitrarily selectable congruent pair of points, thus for example on $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$, and can accordingly be brought into the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-2}{}
\begin{equation}\tag{2}
\Phi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_n^0,\; x_1 \ldots x_n,\; y_1 \ldots y_n) = 0
\end{equation}
In particular this equation must still be satisfied if the pair of points $x_\nu$, $y_\nu$ coincides with the pair of points $x_\nu^0$, $y_\nu^0$. But since any arbitrary numerical values may be assigned to the quantities $x_\nu^0$, $y_\nu^0$, and in consequence no relation can hold between $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ alone, it follows that equation (2) under the substitution:
\[
x_\nu = x_\nu^0,\quad y_\nu = y_\nu^0 \range{\nu = 1 \ldots n}
\]
must pass into an identity. From this it follows at the same time that (2) cannot be free of all $2n$ quantities $x_\nu^0$, $y_\nu^0$.

Now we suppose the pair of points $x_\nu$, $y_\nu$ subjected to the continuous movement represented by equations (1); it passes thereby into a new pair of points whose points in the fixed space possess the coordinates:
\hypertarget{lie-tg-III-en-Kap-21-Eq-3}{}
\begin{equation}\tag{3}
\left\{\begin{gathered}
\begin{aligned}
\mathfrak{x}_\nu &= F_\nu(x_1 \ldots x_n,\; t) \\
\mathfrak{y}_\nu &= F_\nu(y_1 \ldots y_n,\; t)
\end{aligned} \\
{\scriptstyle (\nu = 1 \ldots n)}
\end{gathered}\right.
\end{equation}
. Since this new pair of points must fulfil the same equation as the pair $x_\nu$, $y_\nu$, it follows that the equation:
\hypertarget{lie-tg-III-en-Kap-21-Eq-2p}{}
\begin{equation}\tag{2'}
\Phi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_n^0,\; \mathfrak{x} \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n) = 0
\end{equation}
holds whatever value $t$ may have. If we make the substitution (3) in this equation, we obtain an equation between $x_1 \ldots x_n$, $y_1 \ldots y_n$ and $t$ that must be fulfilled for all values of $t$. Remembering then that $x_1 \ldots x_n$, $y_1 \ldots y_n$ are linked by the relation (2), and that this relation is to be independent of all movements, we recognise that equation $(2')$ under the substitution (3) must pass into an equation equivalent to (2). For if this were not the case, thus if $(2')$ under the substitution (3) did not pass into an equation that is a consequence of (2), then the equation (2) between the
\Folio{443}{Chapter 21}{lie-III-later}{\PrintNumber{443}{443}}coordinates of the moving pair of points would evidently be dependent on the movement and would change in the course of the movement.

Since equation (2) cannot be free of all the $2n$ quantities $x_\nu^0$, $y_\nu^0$, we may suppose it solved for one of these quantities, say for $y_n^0$:
\hypertarget{lie-tg-III-en-Kap-21-Eq-4}{}
\begin{equation}\tag{4}
y_n^0 = \varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; x_1 \ldots x_n,\; y_1 \ldots y_n).
\end{equation}
From what was said earlier it now follows that the equation:
\hypertarget{lie-tg-III-en-Kap-21-Eq-4p}{}
\begin{equation}\tag{4'}
y_n^0 = \varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; \mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n)
\end{equation}
under the substitution (3) passes into (4), and since we can assign to the quantities $x_\nu^0$, $y_\nu^0$ any arbitrary numerical values, this must hold whatever values the $x_\nu^0$, $y_\nu^0$ may have, that is, the equation:
\hypertarget{lie-tg-III-en-Kap-21-Eq-5}{}
\begin{equation}\tag{5}
\left\{\begin{aligned}
&\phantom{=}\;\varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; \mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n) = \\
&= \varphi(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_{n-1}^0,\; x_1 \ldots x_n,\; y_1 \ldots y_n)
\end{aligned}\right.
\end{equation}
must be transformed into an identity under the substitution (3).

All this remains true even if we assign to the quantities $x_1^0 \ldots x_n^0$, $y_1^0 \allowbreak{}\ldots y_{n-1}^0$ definite numerical values $\alpha_1 \allowbreak{}\ldots \alpha_n$, $\beta_1 \allowbreak{}\ldots \beta_{n-1}$. If therefore we put:
\[
\varphi(\alpha_1 \ldots \alpha_n,\; \beta_1 \ldots \beta_{n-1},\; x_1 \ldots x_n,\; y_1 \ldots y_n) = \Omega(x_1 \ldots x_n,\; y_1 \ldots y_n),
\]
then from (5) we obtain the equation:
\hypertarget{lie-tg-III-en-Kap-21-Eq-6}{}
\begin{equation}\tag{6}
\Omega(\mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{y}_1 \ldots \mathfrak{y}_n) = \Omega(x_1 \ldots x_n,\; y_1 \ldots y_n),
\end{equation}
which likewise passes into an identity under the substitution (3). Thus we find that the two points $x_1 \ldots x_n$, $y_1 \ldots y_n$ possess, with respect to the $\infty^1$ transformations (1), the invariant $\Omega(x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n)$. At the same time it follows that equation (2), or the equivalent equation (4), can be brought into the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-7}{}
\begin{equation}\tag{7}
\Omega(x_1 \ldots x_n,\; y_1 \ldots y_n) = \Omega(x_1^0 \ldots x_n^0,\; y_1^0 \ldots y_n^0)
\end{equation}
\relax

Equations (1) represented any one of the continuous movements assumed possible in the $n$-times extended space. Therefore the considerations just carried out show that the function $\Omega(x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n)$ of the coordinates of the pair of points $x_1 \ldots x_n$, $y_1 \ldots y_n$ retains its numerical value under all movements of which this pair of points is capable, so that taking the second Helmholtz axiom as a basis, every pair of points of the movable space mentioned earlier possesses an \textit{invariant} with respect to all movements. In other words:

\Folio{444}{Chapter 21}{lie-III-later}{\PrintNumber{444}{444}}
\textit{If}
\begin{equation}\tag{1}
\mathfrak{x}_\nu = F_\nu(x_1 \ldots x_n,\; t) \range{\nu = 1 \ldots n}
\end{equation}
\textit{is the family of $\infty^1$ transformations determined by an arbitrary continuous movement of the $n$-times extended space, then two points $x_1 \ldots x_n$, $y_1 \ldots y_n$ always possess with respect to the family} (1) \textit{an invariant:}
\[
\Omega(x_1 \ldots x,\; y_1 \ldots y_n)
\]
\textit{and indeed the two points have this invariant with respect to every family of $\infty^1$ transformations determined by one of the continuous movements of space assumed possible.}

It must, however, be emphasised that the existence of such an invariant is merely a consequence of the second Helmholtz axiom, \textit{whereas the requirement that such an invariant exist does not completely replace this axiom.}

Indeed, the second axiom requires, as we saw above, that between the coordinates of each two distinct points of our movable space an equation independent of the movement should exist, and indeed an actual equation, thus one which does not become meaningless for particular pairs of points. Now if two points $x_1 \ldots x_n$ and $y_1 \ldots y_n$ of the movable space have the invariant $\Omega(x, y)$ with respect to all movements, it does of course follow in general that between their $2n$ coordinates an equation independent of all movements exists, namely the equation:
\begin{equation}\tag{7}
\Omega(x_1 \ldots x_n;\; y_1 \ldots y_n) = \Omega(x_1^0 \ldots x_n^0;\; y_1^0 \ldots y_n^0),
\end{equation}
in which the two mutually distinct systems of values $x_1^0 \ldots x_n^0$ and $y_1^0 \ldots y_n^0$ denote the coordinates of the pair of points $x_1 \ldots x_n$, $y_1 \ldots y_n$ in some definite position of the movable space. In particular cases, however, it can happen that (7) represents no actual equation between $x_1 \ldots x_n$, $y_1 \ldots y_n$, for instance if the right-hand side of (7) takes the form zero divided by zero for certain systems of values $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$.

From this it follows that, in order to exhaust the content of the second Helmholtz axiom completely, we must demand the existence of an invariant for each pair of points and in addition add a second requirement, which can be expressed approximately as follows:

\textit{The invariant $\Omega(x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n)$ of the pair of points $x_1 \ldots x_n$, $y_1 \ldots y_n$ must be such that equation} (7) \textit{is always an actual equation between $x_1 \ldots x_n$ and $y_1 \ldots y_n$, whatever two}
\Folio{445}{Chapter 21}{lie-III-later}{\PrintNumber{445}{445}}\textit{mutually distinct systems of values one may substitute for $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$.}

Of course this requirement need only be fulfilled for all systems of values $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$ which belong to the bounded region of the $n$-times extended space mentioned earlier.

Before proceeding to consider the third Helmholtz axiom, we will first mention certain consequences which can be drawn from the existence of the invariant $\Omega(x, y)$.

Let the equations:
\hypertarget{lie-tg-III-en-Kap-21-Eq-8}{}
\begin{equation}\tag{8}
x_\nu' = F_\nu(x_1 \ldots x_n;\; t) \range{\nu = 1 \ldots n}
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-21-Eq-9}{}
\begin{equation}\tag{9}
x_\nu'' = \Phi_\nu(x_1' \ldots x_n';\; \tau) \range{\nu = 1 \ldots n}
\end{equation}
represent any two continuous movements of the $n$-times extended space. If we suppose first the movement (8) executed during the time $t$, and then the movement (9) during the time $\tau$, then the point $x_1 \ldots x_n$ will ultimately come into the position $x_1'' \ldots x_n''$ determined by the equations:
\hypertarget{lie-tg-III-en-Kap-21-Eq-10}{}
\begin{equation}\tag{10}
x_\nu'' = \Phi_\nu(F_1(x, t) \ldots F_n(x, t);\; \tau) \range{\nu = 1 \ldots n}
\end{equation}
. Now since equations (10) evidently represent a transformation, it follows that by executing two continuous movements one after the other we always obtain a certain transformation of space. The same holds of course of executing any number of such movements one after the other.

Recalling now that the two points $x_1 \ldots x_n$, $y_1 \ldots y_n$ have the invariant $\Omega(x, y)$ both with respect to the transformation (8) and with respect to the transformation (9), we see immediately that they possess this invariant also with respect to every transformation (10) and indeed with respect to every transformation obtained by executing several continuous movements one after the other. Thus:

\textit{If one executes one continuous movement, or several such movements one after the other, one always obtains a transformation under which any two points $x_\nu$ and $y_\nu$ have the invariant $\Omega(x, y)$.}

By the continuous movements assumed possible, therefore, a certain family of transformations of space is determined with respect to which two points $x_\nu$ and $y_\nu$ have the invariant $\Omega(x, y)$. Of what particular nature this family is we cannot yet say; only the third Helmholtz axiom gives information about it. Indeed, from the wording
\Folio{446}{Chapter 21}{lie-III-later}{\PrintNumber{446}{446}}of the second axiom one cannot even yet conclude whether two points are to have \textit{only} one invariant.

The \textit{third} axiom of Mr~von Helmholtz (see \mbox{\Go{lie-tg-III-en-S-439}{p.~439}}, lines 14---24 from top) consists of two parts.

The first part (lines 14---18) can be formulated, taking into account what was said earlier, as follows: every point of the movable space is to be able to pass continuously to the place of every other point of this space, insofar as it is not constrained by the fact that the invariants of all pairs of points of the movable space to which it belongs must retain their numerical values during the movement.

This implies that every invariant which an arbitrary point system $P_1, P_2, P_3 \ldots$ possesses with respect to all movements must be expressible in terms of the invariants of the pairs of points contained in the system. For if $J$ is any invariant which the point system $P_1,\allowbreak{} P_2,\allowbreak{} P_3,\allowbreak{} \ldots$ has with respect to all movements, then the function $J$ retains its numerical value under all movements. If now $J$ could not be expressed in terms of the invariants of the pairs of points $P_1,\allowbreak{} P_2;\; P_1,\allowbreak{} P_3;\; P_2,\allowbreak{} P_3;\; \ldots$, then the mobility of the point system $P_1, P_2, P_3 \ldots$ would be restricted not only by the fact that the invariants of those pairs of points must retain their numerical values during movement, but also by the independent condition that $J$ must always retain its numerical value. But that would contradict the axiom formulated above.

It follows accordingly from the first part of the third Helmholtz axiom that one point has no invariant at all with respect to all movements and that three or more points have with respect to all movements only such invariants as can be expressed in terms of the invariants of the pairs of points contained among them, in other words: \textit{a single point has no invariant at all, two points have in any case one invariant with respect to all possible movements, whereas three or more points have no} essential \textit{invariant.} However, since we do not yet know whether this property of the movements completely replaces the requirements stated in that first part, we must as before add the requirement \textit{that every point $P$ of the movable space be restricted in its movement only by the invariants that it has with the other points of the movable space.}

The second part of the third Helmholtz axiom remains to be discussed (see \mbox{\Go{lie-tg-III-en-S-439}{p.~439}}, lines 19---24 from top).

At first sight the second part of axiom III seems merely to contain
\Folio{447}{Chapter 21}{lie-III-later}{\PrintNumber{447}{447}}consequences of the first part, and Mr~von Helmholtz too evidently intended it so. The matter is otherwise, however. To be sure, lines 19---22 merely state facts which are an immediate consequence of the assumptions made earlier; in particular, the words “The first point \ldots{} mobile” are simply another expression for the fact that a single point possesses no invariant. But in lines 23 and 24 there lies a new assumption which does not follow from the earlier ones.

Mr~von Helmholtz, namely, imagines a number, say $m$, of points $P_1, P_2 \ldots P_m$ of the movable space kept fixed. According to axiom II, there then exist for the coordinates of every other point $P$ of the movable space certain equations stating that the invariants of the $m$ pairs of points $P,\allowbreak{} P_1;\; P,\allowbreak{} P_2;\; \ldots;\; P,\allowbreak{} P_m$ retain their numerical values during all the movements which are still possible. The earlier assumptions, however, say nothing about the number and nature of these equations. Information about this is given only by certain assumptions tacitly made in lines 23 and 24.

Mr~von Helmholtz there requires, as we can express it, the following: if the $m$ points $P_1, P_2, \ldots P_m$ are kept fixed, then between the $n$ coordinates of every other point $P$ exactly $m$ equations and no more are to exist and \textit{these equations are in general to be mutually independent}, that is, they are to be mutually independent as long as $P_1 \ldots P_m$ are points in general mutual position\EDNote{fn66}{447}{*)}{This is how the words on \mbox{\Go{lie-tg-III-en-S-439}{p.~439}}, lines 20---24 from top, have to be understood. To be sure, Mr~von Helmholtz does not state expressly here either that when the first point of an intrinsically rigid system is kept fixed, for every other point one and only one equation should exist. But since he adds “one of its coordinates becomes a function of the remaining ones”, it is clear that he excludes the existence of two equations for the second. Likewise it follows clearly from everything that after $m$ points have been kept fixed there should exist for every other point exactly $m$ equations which in general are mutually independent.}.

From this it follows first that after a point $P_1$ has been kept fixed, one and only one equation exists for every other point $P$. Since now a single point was to have no invariant, it follows \textit{that two points have one and only one invariant.}

Further, the Helmholtz requirements show that after $m$ points $P_1 \ldots P_m$ in general mutual position have been kept fixed, continuous movement is still possible as soon as $m$ has one of the values $1, 2, \ldots n - 1$, whereas in the case $m = n$ continuous movement is no longer possible, but rather after $n$ such points have been kept fixed, all points of space whatsoever
\Folio{448}{Chapter 21}{lie-III-later}{\PrintNumber{448}{448}}remain at rest. For if the $m$ points $P_1 \ldots P_m$ are kept fixed, there are between the $n$ coordinates of every other point $P$ in general position $m$ mutually independent equations. Since according to the preceding results these are the only conditions to which the mobility of $P$ under the assumptions made is subject, $P$ can still pass by continuous movement into every other point $P'$ whose coordinates satisfy those $m$ equations and which is connected to $P$ by a continuous succession of such points. If therefore $m$ in particular has the value $n$, then $P$ can execute no further continuous movement and must remain at rest.

We saw above that by executing any number of continuous movements one after the other one always obtains an entirely definite point transformation of $R_n$. We can now give more precise information about the family of transformations thus arising.

We consider our movable space in an arbitrary position within the fixed space. Let $P_1 \ldots P_n$ be $n$ points in general mutual position in the movable space, and $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ the points of the fixed space with which they just coincide. If then $P$ is any other point of the movable space, it too has an entirely definite position $\mathfrak{P}$ within the fixed space, for there is no continuous movement under which $P_1 \ldots P_n$ all retain their positions $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$.

Now we imagine the movable space subjected to any number of continuous movements. We shall see that the most general point transformation of $R_n$ which we obtain in this way depends on only a finite number of arbitrary parameters.

Indeed, by continuous movement we can first transfer the point $P_1$ from the position $\mathfrak{P}_1$ into every other point $\mathfrak{P}_1'$; the most general position of $\mathfrak{P}_1'$ therefore depends on $n$ arbitrary parameters. If $\mathfrak{P}_1'$ is chosen fixed, then $P_2$ can still pass into every point $\mathfrak{P}_2'$ satisfying a certain equation; thus, once $\mathfrak{P}_1'$ is chosen, $\mathfrak{P}_2'$ still depends on $n - 1$ parameters, and so forth. In short, by continuous movements we can arrange that $P_1 \ldots P_n$ take on the new positions $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$, where the point system $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ depends on:
\[
n + (n - 1) + (n - 2) + \cdots + 1 = \frac{n(n + 1)}{1 \mathbin{.} 2}
\]
parameters. But with this all possibilities are exhausted, for as soon as $P_1 \ldots P_n$ take on the new positions $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$,
\Folio{449}{Chapter 21}{lie-III-later}{\PrintNumber{449}{449}}every other point $P$ of the movable space simultaneously acquires the entirely definite new position $\mathfrak{P}'$, since there is no continuous movement under which $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ all remain at rest.

This implies that by the passage of the point system $P_1 \ldots P_n$ from the initial position $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ to the new position $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ an entirely definite point transformation is defined. However one may effect this passage by a succession of continuous movements, by executing these movements one after the other one always obtains the same point transformation. Since now in choosing the point system $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ one has exactly $\frac{1}{2} n(n + 1)$ arbitrary parameters at one's disposal, if one supposes the point system $P_1 \ldots P_n$ moved in all possible ways, it follows that the totality of all point transformations obtained by any number of continuous movements of the movable space from a definite initial position forms a family with exactly $\frac{1}{2} n(n + 1)$ essential parameters.

We remark further now that this family of point transformations is independent of the chosen initial position of the movable space; for however one may choose the initial position, there are always $n$ points $\overline{P}_1 \allowbreak{}\ldots \overline{P}_n$ of the movable space which coincide with the points $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ of the fixed space. \textit{This implies that the family of point transformations just defined forms a} \textbf{group.} For if by any transformation of our family we bring the movable space from position $R$ into position $R'$, and then by another transformation of our family from position $R'$ into position $R''$, then there is always an entirely definite transformation belonging to the family under which $R$ passes into $R''$.

The group thus found is certainly transitive, for it can transfer every point of space into every other. Further, it is easy to see that its transformations arrange themselves into inverse pairs. For if $S$ is the transformation of our group which transfers $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$ into $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$, it is always possible by a number of continuous movements to arrange that the points of the movable space which in some position of this space coincide with $\mathfrak{P}_1' \allowbreak{}\ldots \mathfrak{P}_n'$ finally arrive at the positions $\mathfrak{P}_1 \allowbreak{}\ldots \mathfrak{P}_n$. Thus with $S$, $S^{-1}$ always belongs to our group as well.

Finally, it can also be proved that our group, which we will call $g$ for short, is continuous. If it were not, then according to Vol.~I, Chap.~18 it would consist of a series of disjoint continuous families, each of which would contain $\frac{1}{2} n(n + 1)$ parameters, and among these families there would be a continuous one that would form a
\Folio{450}{Chapter 21}{lie-III-later}{\PrintNumber{450}{450}}$\frac{1}{2} n(n + 1)$-term group $\mathfrak{g}$ with transformations inverse by pairs. This group $\mathfrak{g}$ would be the only one among the continuous families in question to which the identity transformation would belong. Now, however, every continuous family of $\infty^1$ transformations which is determined by a continuous movement contains the identity transformation (see \mbox{\Go{lie-tg-III-en-S-440}{p.~440}}) and therefore belongs to the group $\mathfrak{g}$. Accordingly $\mathfrak{g}$ embraces also all transformations which arise by executing any number of continuous movements one after the other. From this it follows that $g$ is contained in $\mathfrak{g}$, and since $\mathfrak{g}$ was a subgroup of $g$, we can conclude that $g$ coincides with $\mathfrak{g}$, that is, that $g$ is actually continuous.

Under the assumptions made by Mr~von Helmholtz the following accordingly holds:

\textit{If one executes in succession any number of the continuous movements of space assumed possible, one obtains a finite continuous transitive group $g$ of real transformations containing exactly $\frac{1}{2} n(n + 1)$ parameters and whose transformations are pairwise inverse to one another.}

It goes without saying that for this group two points have one and only one invariant, and $s > 2$ points have no essential invariant. If, for instance, two points had more than one invariant with respect to the group, they would evidently have these invariants also under all continuous movements, whereas with respect to these they were to have only one invariant.

By the preceding it has been proved that we are dealing with a finite continuous group, and that under this group two points have one and only one invariant but $s > 2$ points have no essential invariant. But we treated groups of this kind in \mbox{\Go{lie-tg-III-en-Kap-20}{Chap.~20}}, and although we then restricted ourselves to the space of three dimensions, at least a part of the developments given there can be transferred directly to the case of the $n$-times extended space, namely the developments on \mbox{\Go{lie-tg-III-en-S-399}{p.~399}}---404. From this we recognise that every group of the nature just defined possesses the following properties: if a point in general position is kept fixed, every other point in general position can still assume $\infty^{n-1}$ different positions; if two points in general mutual position are kept fixed, every third point in general position can still assume $\infty^{n-2}$ different positions, and so forth. In short, we find that the finiteness of the group and the requirements made about the invariants of two and
\Folio{451}{Chapter 21}{lie-III-later}{\PrintNumber{451}{451}}several points entail the requirements of Mr~von Helmholtz given on \mbox{\Go{lie-tg-III-en-S-447}{p.~447}}, namely the requirements that after keeping fixed one point there should exist one and only one equation for every other point, etc. We need therefore no longer set out these requirements separately.

Finally it may be mentioned that the finite continuous group $g$ determined by the continuous movements of space stands in a simple relation to another group. We mean the group $g'$ of all point transformations with respect to which two arbitrary points $x_\nu, y_\nu$ have the invariant $\Omega(x, y)$.

That there exists such a group $g'$ is clear from the outset, for however we may choose the function $\Omega(x, y)$, there always exist transformations with respect to which two points have the invariant $\Omega(x, y)$, and the totality of these transformations always forms a certain group $g'$, which, however, may in some circumstances shrink down to the identity transformation.

In our case it is now easy to see that the most general transformation of $g'$ contains exactly $\frac{1}{2} n(n + 1)$ arbitrary parameters. This follows straightaway from the particular properties possessed by the invariant $\Omega(x, y)$ under the assumptions made here. Accordingly it is clear that $g$ is the largest continuous group contained in $g'$. If $g'$ itself should be continuous, then it would of course coincide with $g$.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{93}

\begin{center}\emphasis{Group-Theoretic Formulation of Helmholtz's Axioms.}\end{center}

We will now summarise the results of the previous paragraph. In order to be able to express ourselves more conveniently, however, we will designate the group $g$ defined on \mbox{\Go{lie-tg-III-en-S-449}{p.~449}} f. briefly as \terminology{a group of movements of $R_n$}. Correspondingly we call each transformation of this group briefly a movement, so that by a movement we always understand the transformation which transfers the movable space from one position into another. What we have hitherto called a continuous movement is then simply a continuous family of $\infty^1$ movements in which the identity transformation is contained.

This mode of expression evidently corresponds to that now generally
\Folio{452}{Chapter 21}{lie-III-later}{\PrintNumber{452}{452}}customary and also used earlier by us, where one speaks of the group of Euclidean movements and likewise by a movement understands in each instance a transformation of this group.

Now summarising the results of the previous paragraph, we can say that the first three Helmholtz axioms are equivalent to the following requirements:

A) \textit{Every point of the $n$-times extended space is determinable by $n$ coordinates $x_1 \ldots x_n$.}

B) \textit{By the continuous movements possible in space a finite continuous group:}
\hypertarget{lie-tg-III-en-Kap-21-Eq-11}{}
\begin{equation}
x_\nu' = f_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n} \tag{11}
\end{equation}
\textit{is determined which is real and transitive and which we designate as the group of movements. The number of terms $r$ of this group has the value $\frac{1}{2} n(n + 1)$ and the transformations of the group are inverse to one another by pairs. The functions $f_1 \ldots f_n$ are differentiable both with respect to the $x$ and with respect to the $a$, and the differential quotients with respect to the $x$ are in turn differentiable with respect to the $a$.}

C) \textit{With respect to the group} (11) \textit{two points have one and only one invariant, and $s > 2$ points have no essential invariant. If $J(x_1 \allowbreak{}\ldots x_n;\; y_1 \allowbreak{}\ldots y_n)$ is the invariant of the two points $x_\nu$ and $y_\nu$, then within the $n$-times extended space it must be possible to delimit a certain finite $n$-times extended region such that the relation:}
\hypertarget{lie-tg-III-en-Kap-21-Eq-12}{}
\begin{equation}
J(x_1 \ldots x_n;\; y_1 \ldots y_n) = J(x_1^0 \ldots x_n^0;\; y_1^0 \ldots y_n^0) \tag{12}
\end{equation}
\textit{always yields an actual equation between $x_1 \allowbreak{}\ldots x_n,\; y_1 \allowbreak{}\ldots y_n$, whatever distinct points of the region one may choose for $x_1^0 \ldots x_n^0$, $y_1^0 \ldots y_n^0$.}

D) \textit{Within the region defined earlier all points under the group} (11) \textit{are perfectly freely mobile insofar as they are not constrained by the invariants which the individual pairs of points have with respect to the group. Thus if, for example, $x_1^0 \allowbreak{}\ldots x_n^0;\; y_1^0 \allowbreak{}\ldots y_n^0$ are any two distinct points of that region, as soon as the first of them is kept fixed, the second is still to be able to assume all positions $y_1 \ldots y_n$ which satisfy the equation:}
\hypertarget{lie-tg-III-en-Kap-21-Eq-13}{}
\begin{equation}
J(x_1^0 \ldots x_n^0;\; y_1 \ldots y_n) = J(x_1^0 \ldots x_n^0;\; y_1^0 \ldots y_n^0) \tag{13}
\end{equation}
\textit{provided that a continuous passage from $y_1^0 \ldots y_n^0$ to $y_1 \ldots y_n$ is possible through entirely real systems of values fulfilling} (13).

To this we now add the fourth Helmholtz axiom, which we have so far not taken into account at all, the much-mentioned \terminology{monodromy axiom}\deutsch{Monodromieaxiom}. We can now give it the following formulation:

\Folio{453}{Chapter 21}{lie-III-later}{\PrintNumber{453}{453}}
E) \textit{If within the region discussed earlier one keeps fixed $n - 1$ points in general mutual position, thus $n - 1$ points so chosen that they remain at rest simultaneously only under a one-term group of movements, and if $Xf$ is the infinitesimal transformation of this one-term group, then the corresponding finite equations:}
\hypertarget{lie-tg-III-en-Kap-21-Eq-14}{}
\begin{equation}
x_\nu' = x_\nu + \frac{t}{1} X x_\nu + \frac{t^2}{1 \mathbin{.} 2} X X x_\nu + \cdots \range{\nu = 1 \ldots n} \tag{14}
\end{equation}
\textit{are to be such that for $t$ constantly increasing from zero, ultimately all the other points $x_1 \ldots x_n$ of the region return to their initial positions at the same time. In short, it is required that equations} (14) \textit{represent a movement with a real period.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{94}

\begin{center}\emphasis{Critique of the Conclusions Mr~von Helmholtz Draws From His Axioms.}\end{center}

In the preceding paragraph we have given the Helmholtz axioms such a formulation that the group-theoretic character of the whole problem emerges clearly. We now wish to examine critically the consequences Mr~von Helmholtz drew from his axioms. To do this as conveniently as possible, we first translate those consequences, insofar as that is possible, into the language of group theory. Since Mr~von Helmholtz restricted himself in his investigation to space of three dimensions, we naturally do the same.

In space of three dimensions every group of movements that satisfies Helmholtz's requirements is six-term. Mr~von Helmholtz now considers\EDNote{fn67}{453}{*)}{Gött. Nachr. 1868, pp.~202 ff. The way in which he constructs these movements is noteworthy. He selects a definite movement $S$ under which a definite point $P_1$ passes into the new position $P$. On the other hand, he supposes the most general movement $T$ contained in the group under which $P_1$ is likewise transferred to $P$ to have been set up. Under these assumptions $S^{-1} T$ is evidently the most general movement belonging to the group under which $P$ remains at rest. This proves not only that there are such movements, but also brings the equations of the movements in question into a form in which they are applicable to the points infinitely neighbouring the point $P$. Of course Mr~von Helmholtz does not calculate symbolically with transformations; even the concept of a \textit{family of transformations does not occur explicitly} in his work. In general we give Helmholtz's developments a more precise form by using the concepts and modes of expression of group theory.}, so we can express it, all
\Folio{454}{Chapter 21}{lie-III-later}{\PrintNumber{454}{454}}movements contained in the group which leave a definite point invariant. Since the group of movements is transitive, the totality of all movements leaving a definite point at rest forms a three-term group. If for the sake of simplicity we suppose the invariant point chosen as the origin of coordinates, the equations of this three-term group will have the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-15}{}
\begin{equation}
\left\{\begin{aligned}
x' &= \lambda_1 x + \lambda_2 y + \lambda_3 z + \cdots \\
y' &= \mu_1 x + \mu_2 y + \mu_3 z + \cdots \\
z' &= \nu_1 x + \nu_2 y + \nu_3 z + \cdots,
\end{aligned}\right. \tag{15}
\end{equation}
where the $\lambda, \mu, \nu$ and the omitted terms of higher order still depend on three arbitrary parameters, and where the determinant of the $\lambda, \mu, \nu$ certainly does not vanish identically.

But Mr~von Helmholtz does not consider the group (15) itself. He merely investigates how the points infinitely neighbouring the origin of coordinates are transformed under the group (15), in other words, he confines himself to considering the transformations:
\hypertarget{lie-tg-III-en-Kap-21-Eq-16}{}
\begin{equation}
\left\{\begin{aligned}
dx' &= \lambda_1 dx + \lambda_2 dy + \lambda_3 dz \\
dy' &= \mu_1 dx + \mu_2 dy + \mu_3 dz \\
dz' &= \nu_1 dx + \nu_2 dy + \nu_3 dz,
\end{aligned}\right. \tag{16}
\end{equation}
which one obtains when one differentiates equations (15) and afterwards puts $x = y = z = 0$. It is clear that these transformations form a group in the variables $dx, dy, dz$ and indeed this is simply the linear homogeneous group which the group of all movements associates to the origin of coordinates, and which indicates in particular how the line elements $dx : dy : dz$ through the origin of coordinates are transformed as soon as one keeps it fixed (see Vol.~I, Theor.~109, p.~603).

Thus far Mr~von Helmholtz's developments are unobjectionable. Now, however, he assumes tacitly and without a word of justification that all his axioms which he established for the movements still possible after a point is kept fixed remain applicable also to the points infinitely neighbouring the fixed point, so that from their being fulfilled for points finitely distant from one another it follows that they are fulfilled for infinitely neighbouring points. Expressed more precisely: he imagines the linear homogeneous group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-16p}{}
\begin{equation}
\left\{\begin{aligned}
x' &= \lambda_1 x + \lambda_2 y + \lambda_3 z \\
y' &= \mu_1 x + \mu_2 y + \mu_3 z \\
z' &= \nu_1 x + \nu_2 y + \nu_3 z
\end{aligned}\right. \tag{16'}
\end{equation}
\Folio{455}{Chapter 21}{lie-III-later}{\PrintNumber{455}{455}}as a group of movements that leaves the origin of coordinates invariant, and assumes that the group $(16')$ fulfils every one of his axioms whenever the group (15) does so. All his subsequent developments rest on this assumption.

We will show first that this assumption is equivalent to another one which can be stated more conveniently, and then \textit{we will make clear by a series of examples the inadmissibility of the whole assumption.}

The group (15) is generated by three independent infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-17}{}
\begin{equation}
\left\{\begin{gathered}
\begin{aligned}
&\phantom{{}+{}} (\alpha_{k1} x + \alpha_{k2} y + \alpha_{k3} z + \cdots) p + {} \\
&+ (\beta_{k1} x + \beta_{k2} y + \beta_{k3} z + \cdots) q + {} \\
&+ (\gamma_{k1} x + \gamma_{k2} y + \gamma_{k3} z + \cdots) r
\end{aligned} \\
\range{k = 1, 2, 3}
\end{gathered}\right. \tag{17}
\end{equation}
where the $\alpha,\allowbreak{} \beta,\allowbreak{} \gamma$ denote constants and where the omitted terms are of higher order in the $x, y, z$. The six-term group of all movements contains besides the infinitesimal transformations (17) three more of the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-18}{}
\begin{equation}
p + \cdots,\quad q + \cdots,\quad r + \cdots. \tag{18}
\end{equation}
The group $(16')$, on the other hand, is the reduced group belonging to the group (17), and its infinitesimal transformations\EDNote{fn68}{455}{*)}{We will not leave unmentioned that Mr~von Helmholtz operates with the infinitesimal transformations of the \textit{linear homogeneous} group $(16')$. It may even be said that he considers, albeit unconsciously, the one-term groups generated by certain of these infinitesimal transformations. The general concept of an infinitesimal transformation, however, does not occur in his work, let alone the general concept of a one-term group.}:
\hypertarget{lie-tg-III-en-Kap-21-Eq-19}{}
\begin{equation}
\left\{\begin{gathered}
L_k f = (\alpha_{k1} x + \alpha_{k2} y + \alpha_{k3} z) p + (\beta_{k1} x + \beta_{k2} y + \beta_{k3} z) q + {} \\
{} + (\gamma_{k1} x + \gamma_{k2} y + \gamma_{k3} z) r \\
\range{k = 1, 2, 3}
\end{gathered}\right. \tag{19}
\end{equation}
arise from (17) by omitting all terms of higher order. They do not, however, need to be independent of one another. We remark besides (cf. Vol.~I, p.~606) that under the assumptions made the infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-21-Eq-20}{}
\begin{equation}
p,\; q,\; r,\; L_1 f,\; L_2 f,\; L_3 f \tag{20}
\end{equation}
likewise generate a transitive group, which, however, need not be six-term. This group (20) is simply the reduced group belonging to the group (17), (18) of all movements.

\Folio{456}{Chapter 21}{lie-III-later}{\PrintNumber{456}{456}}
The assumption tacitly introduced by Mr~von Helmholtz now has simply the meaning that the group (19) fulfils every axiom made concerning the movements still possible after the origin of coordinates is kept fixed, whenever the group (17) fulfils this axiom. On the other hand, it is clear that the group (17), (18) of all movements fulfils all Helmholtz's axioms if and only if the group (17) satisfies the axioms remaining after the origin of coordinates is kept fixed. Finally it is evident that exactly the same relation exists between the two groups (20) and (19) as between the groups (17), (18) and (17). Accordingly the Helmholtz assumption amounts simply to the assumption \textit{that the reduced group} (20) \textit{fulfils every requirement established by him whenever the original group} (17), (18) \textit{does so.}

This assumption is made tacitly by Mr~von Helmholtz without the slightest indication of a proof, indeed without an indication that it requires proof at all. We will show by a series of examples\EDNote{fn69}{456}{*)}{\name{Lie} first communicated these examples in the Comptes Rendus of 1892 (Vol.~114, p.~463).} that this assumption is unjustified. We shall find that a six-term transitive group of $R_3$ can very well fulfil certain of Helmholtz's requirements while the corresponding reduced group does not. On the other hand, we shall see that to a six-term transitive group which does not fulfil certain of Helmholtz's requirements there can belong a reduced group that fulfils the requirements in question.

As we have seen, a part of Helmholtz's requirements amounts to the stipulation that two points have one and only one invariant with respect to the group of all movements. Now the two points $x_1, y_1, z_1$ and $x_2, y_2, z_2$ under the six-term transitive group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-21}{}
\begin{equation}
q,\; xq + r,\; x^2 q + 2xr,\; x^3 q + 3x^2 r,\; x^4 q + 4x^3 r,\; p \tag{21}
\end{equation}
have only the one invariant $x_2 - x_1$, whereas under the corresponding reduced group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-21p}{}
\begin{equation}
q,\; r,\; xr,\; p \tag{21'}
\end{equation}
they have the two invariants $x_2 - x_1$ and $y_2 - y_1$. On the other hand, under the six-term transitive group:
\Folio{457}{Chapter 21}{lie-III-later}{\PrintNumber{457}{457}}
\hypertarget{lie-tg-III-en-Kap-21-Eq-22}{}
\begin{equation}
q,\; xq + r,\; x^2 q + 2xr,\; x^3 q + 3x^2 r,\; p,\; xp - zr \tag{22}
\end{equation}
they have no invariant at all, whereas under the corresponding reduced group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-22p}{}
\begin{equation}
q,\; r,\; xr,\; p,\; xp - zr \tag{22'}
\end{equation}
they have the invariant $y_2 - y_1$.

From this it follows that the two groups (17), (18) and (20) in general do not fulfil the requirement assumed here simultaneously.

Consider further the group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-23}{}
\begin{equation}
\left\{\begin{gathered}
q,\; p,\; xq + r,\; x^2 q + 2xr,\; xp + yq + cr \\
x^2 p + 2xyq + 2(cx + y)r,
\end{gathered}\right. \tag{23}
\end{equation}
which we already encountered on \mbox{\Go{lie-tg-III-en-S-418}{p.~418}}. Under this group, according to \mbox{\Go{lie-tg-III-en-S-419}{p.~419}}, two points have one and only one invariant, and $s > 2$ points have no essential invariant. Thus it fulfils certain requirements which follow from Helmholtz's axioms (cf. \mbox{\Go{lie-tg-III-en-S-452}{p.~452}}). But the corresponding reduced group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-23p}{}
\begin{equation}
q,\; p,\; r,\; xr,\; xp + yq - cxq,\; yr \tag{23'}
\end{equation}
does not fulfil these requirements, for it actually contains three infinitesimal transformations, namely $r, xr, yr$, which have their integral curves in common, and according to Proposition 1, \mbox{\Go{lie-tg-III-en-S-405}{p.~405}}, this case must not occur if two points are to have one and only one invariant and $s > 2$ points no essential invariant.

Accordingly the requirement considered here too need not always be fulfilled by the group (20) when it is fulfilled by the group (17), (18).

Finally, the monodromy axiom too belongs to the requirements which may very well be fulfilled under the group (17), (18) without being so under the group (20).

The proof of this is furnished by the group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-24}{}
\begin{equation}
\left\{\begin{gathered}
p,\; q,\; xp + yq + r,\; yp - xq \\
(x^2 - y^2)p + 2xyq + 2xr \\
2xyp + (y^2 - x^2)q + 2yr,
\end{gathered}\right. \tag{24}
\end{equation}
which we found on \mbox{\Go{lie-tg-III-en-S-432}{p.~432}}. For this \textit{extremely remarkable} group fulfils all the requirements of Helmholtz's monodromy axiom, whereas the corresponding reduced group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-24p}{}
\begin{equation}
p,\; q,\; r,\; yp - xq,\; xr,\; yr \tag{24'}
\end{equation}
does not do so.

\Folio{458}{Chapter 21}{lie-III-later}{\PrintNumber{458}{458}}
That the group $(24')$ does not fulfil the monodromy axiom is easy to see. For if we keep fixed two points in general mutual position, say the origin of coordinates and the point $x_0, y_0, z_0$, where $x_0$ and $y_0$ do not both vanish, the movements still possible form a one-term group generated by the infinitesimal transformation $(x_0 y - y_0 x)r$, whose finite equations therefore have the form:
\[
x' = x,\quad y' = y,\quad z' = z + t(x_0 y - y_0 x).
\]
But evidently the point $x, y, z$ here never returns to its initial position if $t$ increases continually from zero.

To convince ourselves, on the other hand, that the group (24) fulfils the monodromy axiom, we must go somewhat more closely into the movements of this group.

If one keeps fixed a point $x_0, y_0, z_0$ under the group (24), then in general every other point $x, y, z$ moves quite freely on the pseudosphere passing through it:
\hypertarget{lie-tg-III-en-Kap-21-Eq-25}{}
\begin{equation}
\{(x - x_0)^2 + (y - y_0)^2\} e^{-z} = \mathrm{const.} \tag{25}
\end{equation}
with centre $x_0, y_0, z_0$. Only the points of the straight line $x = x_0$, $y = y_0$, which evidently is itself a pseudosphere, make an exception, since they all remain at rest. If therefore we wish to keep fixed two distinct points which remain at rest simultaneously only under a one-term subgroup of (24), we must choose these points so that their joining line is not parallel to the $z$-axis.

Two such points are the origin of coordinates and an arbitrary point $x_0, y_0, z_0$ for which $x_0$ and $y_0$ do not both vanish. The finite equations of the one-term group under which these two points remain invariant are determined from the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-21-Eq-26}{}
\begin{equation}
\left\{\begin{aligned}
\frac{dx'}{dt} &= \phantom{-{}} y' + \frac{y_0(x'^2 - y'^2)}{x_0^2 + y_0^2} - \frac{2 x_0 x' y'}{x_0^2 + y_0^2} \\
\frac{dy'}{dt} &= - x' + \frac{2 y_0 x' y'}{x_0^2 + y_0^2} + \frac{x_0(x'^2 - y'^2)}{x_0^2 + y_0^2} \\
\frac{dz'}{dt} &= \frac{2(y_0 x' - x_0 y')}{x_0^2 + y_0^2}
\end{aligned}\right. \tag{26}
\end{equation}
with the known initial conditions $[x']_{t=0} = x$ and so forth. From (26) one finds:
\[
\frac{d}{dt}(x' + i y') = - i \left\{x' + i y' - \frac{(x' + i y')^2}{x_0 + i y_0}\right\}
\]
and from this by integration:
\Folio{459}{Chapter 21}{lie-III-later}{\PrintNumber{459}{459}}
\hypertarget{lie-tg-III-en-Kap-21-Eq-27}{}
\begin{equation}\tag{27}
x' + i y' = \frac{(x_0 + i y_0)(x + i y)}{\{x - x_0 + i(y - y_0)\} e^{it} + x + i y} .
\end{equation}
On the other hand, one knows that the point $x, y, z$ moves on the pseudosphere passing through it which has the origin of coordinates as centre. Thus one obtains between $x, y, z$ and $x', y', z'$ the further equation:
\[
(x'^2 + y'^2) e^{-z'} = (x^2 + y^2) e^{-z},
\]
from which it follows at once:
\hypertarget{lie-tg-III-en-Kap-21-Eq-28}{}
\begin{equation}\tag{28}
z' = z + l \frac{x'^2 + y'^2}{x^2 + y^2} .
\end{equation}
With this the finite transformations of the one-term group in question are completely determined. It would also be easy to give them in real form, but this is not at all necessary for our purpose, for equations (27) and (28) already show that our group (24) fulfils the monodromy axiom. For if one subjects space to the continuous movement determined by equations (27), (28) and lets the variable $t$ traverse all real values between $0$ and $2\pi$, then for $t = 2\pi$ all points return simultaneously to their initial positions\EDNote{fn70}{459}{*)}{The $\infty^2$ integral curves which the points of space traverse in this process are the intersection curves of the two families of pseudospheres: \[(x^2 + y^2) e^{-z} = \mathrm{const.}, \quad \{(x - x_0)^2 + (y - y_0)^2\} e^{-z} = \mathrm{const.}\] Their projections on the $x, y$-plane are therefore in general circles, but in exceptional cases also straight lines.}.

From this we see that the group (24) indeed fulfils the monodromy axiom, whereas the corresponding reduced group $(24')$ does not fulfil it.

The group (24) is also especially noteworthy for the reason that it shows most strikingly how little one can conclude from the behaviour of points finitely distant from one another as to the behaviour of infinitely neighbouring points and how dangerous it is if, like Mr~von Helmholtz, one transfers to the latter the axioms established for the former.

For if one keeps fixed a point under group (24), say the origin of coordinates, then, as we saw above, every other point in general moves on one of the $\infty^1$ invariant surfaces:
\[
(x^2 + y^2) e^{-z} = \mathrm{const.}
\]
The points of each such surface are transformed by a three-term group which, as one easily verifies, is equally composed with the
\Folio{460}{Chapter 21}{lie-III-later}{\PrintNumber{460}{460}}\textit{group of Euclidean movements} of a plane and moreover is \textit{similar} to it by a real point transformation.

The points infinitely neighbouring the origin of coordinates behave quite differently. To form a picture of how these points are transformed when the origin of coordinates is kept fixed, one best considers the group by which the $\infty^2$ line elements through the origin of coordinates are transformed, for every point infinitely neighbouring the origin of coordinates determines such a line element. If by $x', y', z'$ one understands the homogeneous coordinates of a line element, then this group reads:
\[
y' p' - x' q', \quad x' r', \quad y' r'
\]
and one recognises immediately that under it the manifold of the $\infty^2$ line elements is transformed by a projective group \textit{dualistic to the group of Euclidean movements of a plane.}

From this one sees that \textit{at the passage from points at finite distance to infinitely neighbouring points a complete discontinuity can occur, and that the infinitely neighbouring points may under certain circumstances obey quite different laws from points finitely distant from one another.}

By means of the preceding examples it has been sufficiently demonstrated that the assumption described in greater detail on \mbox{\Go{lie-tg-III-en-S-455}{p.~455}} ff., which Mr~von Helmholtz tacitly introduced, is incorrect. Now since all his remaining considerations proceed from this assumption and have demonstrative force only on the basis of it, we arrive at the result that Mr~von Helmholtz has not proved the assertions which he makes at the conclusion of his work: he has not proved that his axioms suffice to characterise the Euclidean and non-Euclidean movements.

Having in this way convinced ourselves that the developments of Mr~von Helmholtz have no demonstrative force, in \mbox{\Go{lie-tg-III-en-Par-95}{§~95}} we will first take up the assumptions which Mr~von Helmholtz made in the course of his calculations.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{95}

\begin{center}\emphasis{Considerations Connected with Helmholtz's \textbf{Calculations}.}\end{center}

We saw in the previous paragraph that Mr~von Helmholtz applies his axioms straightaway to infinitely neighbouring points. In the incorrect assumption that this was permissible lay
\Folio{461}{Chapter 21}{lie-III-later}{\PrintNumber{461}{461}}the weakness of Helmholtz's developments; the introduction of this assumption deprived his considerations of their demonstrative force.

One can now avoid this mistake by reshaping Helmholtz's axioms from the outset so that they refer only to infinitely neighbouring points. One can always arrange matters so that Helmholtz's calculations, when the axioms formulated in this way are taken as a basis, actually lead to the goal. Since this is possible in various ways and since it is not worthwhile to discuss the various possibilities, we content ourselves with the following: we set up a system of axioms which refers to infinitely neighbouring points and which, even if it is not identical to the assumptions tacitly introduced by Mr~von Helmholtz in his calculations, is nevertheless closely related to them. Then we prove \textit{by calculations which in principle do not deviate from Helmholtz's} that this system of axioms suffices to characterise the Euclidean and non-Euclidean movements of ordinary space.

The axioms which we set up are as follows:

I) \textit{The thrice extended space is a number manifold.}

II) \textit{The movements of this space form a real continuous group of point transformations.}

III) \textit{If one keeps fixed a real point in general position, the linear homogeneous group determining the way in which the $\infty^2$ real line elements passing through the point are transformed has exactly three parameters.}

IV) \textit{Every real one-term subgroup of the linear homogeneous group just mentioned is such that under it all the real line elements which do not remain at rest describe real cones which they traverse continuously until, without reversing, they finally return simultaneously to their initial positions. Or, more precisely expressed: if}
\begin{align*}
x_1' &= \alpha_1(t) x' + \alpha_2(t) y' + \alpha_3(t) z' \\
y_1' &= \beta_1(t) x' + \beta_2(t) y' + \beta_3(t) z' \\
z_1' &= \gamma_1(t) x' + \gamma_2(t) y' + \gamma_3(t) z'
\end{align*}
\textit{are the finite equations of such a one-term group in their canonical form, then, when the real variable $t$ continually increases from $0$, for a finite positive value of $t$ eventually the case occurs in which the ratio $x_1' : y_1' : z_1'$ is the same as $x' : y' : z'$.}

We shall show that these axioms completely suffice to characterise the Euclidean and non-Euclidean movements.

\Folio{462}{Chapter 21}{lie-III-later}{\PrintNumber{462}{462}}
First we must determine the form possessed by the linear homogeneous group mentioned in the axioms.

Let $x_1', x_2', x_3'$ be the homogeneous coordinates of the line elements through a fixed real point in general position. Under the assumptions made, the linear homogeneous group $g$ associated to the point then contains three independent infinitesimal transformations of the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-29}{}
\begin{equation}\tag{29}
\sum_{\mu\nu}^{1, 2, 3} \alpha_{k\mu\nu} x_\mu' p_\nu' \range{k = 1, 2, 3}.
\end{equation}
Among these infinitesimal transformations there can be at most one which leaves each line element $x_1' : x_2' : x_3'$ in place. Accordingly it is certain that the twice extended manifold of the $\infty^2$ line elements $x_1' : x_2' : x_3'$ under $g$ is transformed by a projective group $\mathfrak{g}$ having either three or two parameters.

If we relate our $\infty^2$ line elements projectively to the real points of a plane, then $\mathfrak{g}$ appears as a real three-term or two-term projective group $\mathfrak{g}'$ of the plane. Every real one-term subgroup of $\mathfrak{g}'$ is then such that in the \textit{canonical} form:
\[
\mathfrak{x}' = \varphi(\mathfrak{x}, \mathfrak{y};\; t), \quad \mathfrak{y}' = \psi(\mathfrak{x}, \mathfrak{y};\; t)
\]
of its finite equations the quantities $\mathfrak{x}'$ and $\mathfrak{y}'$ are periodic functions of the real variable $t$. All real points which do not remain invariant under such a one-term group therefore move under it on real curves which they traverse continuously throughout their entire extent, and in such a way that without reversing they finally return simultaneously to their initial positions. If the infinitely far straight line should not remain invariant under the one-term group in question, then of course a point situated at finite distance may also pass through infinity during its movement.

We will now first seek all real one-term projective groups of the plane which are of the nature just described. Once we know them, it will not be difficult for us to find all two-term and three-term real projective groups of the plane which contain real one-term subgroups only of this nature. From this, finally, we will be able to conclude what form the linear homogeneous group (29) has.

According to \mbox{\Go{lie-tg-III-en-S-107}{p.~107}} and 384, every real one-term projective group of the plane can be brought, by a real projective transformation of this plane, into one of the seven forms:
\Folio{463}{Chapter 21}{lie-III-later}{\PrintNumber{463}{463}}
\hypertarget{lie-tg-III-en-Kap-21-Eq-30}{}
\begin{equation}\tag{30}
\left\{
\begin{gathered}
\mathfrak{p} + \mathfrak{y}\mathfrak{q}; \quad \mathfrak{p} + \mathfrak{x}\mathfrak{q}; \quad \mathfrak{y}\mathfrak{q}; \quad \mathfrak{q} \\
\mathfrak{x}\mathfrak{p} + \mathfrak{c}\mathfrak{y}\mathfrak{q} \; {\scriptstyle(\mathfrak{c} \neq 0, 1)}; \quad \mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q} + \mathfrak{c}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}) \range{\mathfrak{c} \neq 0} \\
\mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q}
\end{gathered}
\right.
\end{equation}
. Now which of these one-term groups have the nature which we require here?

The first five certainly do not have it. For in each of them at least one real straight line remains at rest whose points are transformed by a one-term group, and indeed in such a way that on this straight line either two separate or two coinciding \textit{real} points retain their position. From this it follows that a real point of such a straight line which does not remain at rest can indeed in general move freely on the straight line, but cannot traverse the straight line continuously in such a way that without reversing it returns finally to its initial position, for it cannot cross any of the invariant points of the straight line.

Nor does the one-term group:
\[
\mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q} + \mathfrak{c}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}) \range{\mathfrak{c} \neq 0}
\]
fulfil our requirement. For under it every noninvariant real point describes a logarithmic spiral; if it now traverses this spiral continuously without reversing, it evidently never returns to its initial position.

Accordingly the one-term group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-31}{}
\begin{equation}\tag{31}
\mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q},
\end{equation}
under which every real point describes a circle, is the only one among the groups (30) that fulfils our requirement.

If we now consider the different types of real two-term and three-term projective groups in the plane (see \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} f. and \mbox{\Go{lie-tg-III-en-S-384}{p.~384}}), we recognise immediately that almost every one of them contains a real one-term subgroup which possesses one of the first six among the forms (30), or at least can be brought into one of these forms by means of a real projective transformation. The only real projective group with two or three parameters which contains no such one-term group is the three-term real projective group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-32}{}
\begin{equation}\tag{32}
\mathfrak{p} + \mathfrak{x}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}), \quad \mathfrak{q} + \mathfrak{y}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q}), \quad \mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q}
\end{equation}
of the imaginary conic section $\mathfrak{x}^2 + \mathfrak{y}^2 + 1 = 0$.

It follows that the group $\mathfrak{g}$ defined on \mbox{\Go{lie-tg-III-en-S-462}{p.~462}} is always three-term under the assumptions made, and can be brought into the form (32) by means of a real projective transformation.
\Folio{464}{Chapter 21}{lie-III-later}{\PrintNumber{464}{464}}Returning therefore to the linear homogeneous group (29), we recognise immediately (cf. \mbox{\Go{lie-tg-III-en-S-110}{p.~110}}) that it takes on the form:
\[
x_\mu' p_\nu' - x_\nu' p_\mu' + \alpha_{\mu\nu} (x_1' p_1' + x_2' p_2' + x_3' p_3') \range{\mu, \nu = 1, 2, 3;\; \alpha_{\mu\nu} + \alpha_{\nu\mu} = 0}
\]
by a real linear homogeneous transformation. Finally, by combining these transformations in pairs it follows that all $\alpha_{\mu\nu}$ vanish.

Thus we have arrived at the result that under the assumptions made the real linear homogeneous group (29) can always be assumed in the form:
\[
x_1' p_2' - x_2' p_1', \quad x_2' p_3' - x_3' p_2', \quad x_3' p_1' - x_1' p_3'
\]
From this, however, it follows that every real group of transformations satisfying our axioms III and IV contains in the neighbourhood of every real point $x_1^0, x_2^0, x_3^0$ in general position three independent infinitesimal transformations of first order in the $x_\nu - x_\nu^0$ which one can imagine brought into the form:
\[
(x_\mu - x_\mu^0) p_\nu - (x_\nu - x_\nu^0) p_\mu + \cdots \range{\mu, \nu = 1, 2, 3;\; \mu < \nu}
\]
but that it contains no other infinitesimal transformation of first order, and in particular none of the form:
\[
(x_1 - x_1^0) p_1 + (x_2 - x_2^0) p_2 + (x_3 - x_3^0) p_3 + \cdots .
\]
But the determination of all these groups has thereby been reduced to the problem settled in \mbox{\Go{lie-tg-III-en-Par-84}{§~84}} (\mbox{\Go{lie-tg-III-en-S-365}{p.~365}} ff.). We can therefore conclude first that the groups in question are finite, and indeed six-term. Furthermore, however, it follows that by a real point transformation they are similar either to the group of Euclidean movements or to the real projective group of one of the two surfaces of second degree:
\[
x_1^2 + x_2^2 + x_3^2 + 1 = 0, \quad x_1^2 + x_2^2 + x_3^2 - 1 = 0 .
\]

Accordingly, every real group of thrice extended space satisfying our axioms III and IV can be transferred by a real point transformation either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements. In other words, our axioms I $\ldots$ IV actually suffice to characterise these three kinds of movements.

\par\Needspace{5\baselineskip}
\Folio{465}{Chapter 21}{lie-III-later}{\PrintNumber{465}{465}}
\LiePar{lie-tg-III-en}{96}

\begin{center}\emphasis{What Conclusions Can Be Drawn from Helmholtz's Axioms?}\end{center}

We will now entirely disregard the investigations undertaken by Mr~von Helmholtz himself on the basis of his axioms and, as already announced on \mbox{\Go{lie-tg-III-en-S-438}{p.~438}}, establish what conclusions can be drawn from the Helmholtz axioms in themselves. Here again we restrict ourselves to ordinary, thrice extended space.

In \mbox{\Go{lie-tg-III-en-Par-93}{§~93}} we indicated how Helmholtz's axioms can be formulated when one interprets them in the manner explained in \mbox{\Go{lie-tg-III-en-Par-92}{§~92}} and when one brings in the concepts and modes of expression of group theory. Let us now see which groups of the thrice extended space satisfy the requirements established in \mbox{\Go{lie-tg-III-en-Par-93}{§~93}}.

Each of the groups required is real, finite and continuous, under it two points have one and only one invariant, and more than two points have no essential invariant. But according to \mbox{\Go{lie-tg-III-en-Thm-37}{Theorem~37}}, \mbox{\Go{lie-tg-III-en-S-433}{p.~433}}, every such group is similar by a real point transformation to one of the groups collected on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} f. We therefore merely have to exclude, among the groups found there, all those which do not correspond to the remaining requirements of \mbox{\Go{lie-tg-III-en-Par-93}{§~93}}.

These remaining requirements all amount to our groups possessing certain properties within a certain finite region of thrice extended space. Since the origin of coordinates is a point in general position for all the groups on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} f., we can evidently assume that the region in question consists of all real points lying in a certain neighbourhood of the origin of coordinates. Accordingly we merely have to investigate which of the groups on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} f. possess the following properties:

\textit{Firstly}, the invariant $J(x_1,\allowbreak{} y_1,\allowbreak{} z_1;\; x_2,\allowbreak{} y_2,\allowbreak{} z_2)$ of two points must be such that the relation:
\hypertarget{lie-tg-III-en-Kap-21-Eq-33}{}
\begin{equation}\tag{33}
J(x_1, y_1, z_1;\; x_2, y_2, z_2) = J(x_1^0, y_1^0, z_1^0;\; x_2^0, y_2^0, z_2^0)
\end{equation}
for each pair of mutually distinct real systems of values $x_1^0, y_1^0, z_1^0$ and $x_2^0, y_2^0, z_2^0$ in a certain neighbourhood of the origin of coordinates yields an actual equation between $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$.

\Folio{466}{Chapter 21}{lie-III-later}{\PrintNumber{466}{466}}
\textit{Secondly}, when the origin of coordinates is kept fixed, every arbitrary point $x_0, y_0, z_0$ which lies in a certain neighbourhood of the origin must still be able to pass into all points $x, y, z$ of this neighbourhood which satisfy the equation:
\hypertarget{lie-tg-III-en-Kap-21-Eq-34}{}
\begin{equation}\tag{34}
J(x, y, z;\; 0, 0, 0) = J(x_0, y_0, z_0;\; 0, 0, 0)
\end{equation}
and to which a continuous passage through points of this kind is at all possible\EDNote{fn71}{466}{*)}{To be sure, somewhat more is actually required in \mbox{\Go{lie-tg-III-en-Par-93}{§~93}}, but we shall see that this requirement alone suffices completely.}.

\textit{Thirdly}, the monodromy axiom must be fulfilled.

We investigate first in the case of each of the groups on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} f. whether it fulfils the first of these requirements; if it does, we ask whether it fulfils the second. Only in the last instance do we consider the monodromy axiom. Since moreover the group of Euclidean movements and the two groups of non-Euclidean movements evidently fulfil all our requirements, we leave these aside from the outset.

That the two groups:
\hypertarget{lie-tg-III-en-Kap-21-Eq-35}{}
\begin{equation}\tag{35}
p,\; q,\; r,\; xq - yp,\; yr + zq,\; zp + xr
\end{equation}
and:
\[
p - xU,\; q - yU,\; r + zU,\; xq - yp,\; yr + zq,\; zp + xr
\]
fulfil our first requirement is obvious; for instance, for the first of them equation (33) reads:
\hypertarget{lie-tg-III-en-Kap-21-Eq-36}{}
\begin{equation}\tag{36}
\left\{\begin{gathered}
(x_2 - x_1)^2 + (y_2 - y_1)^2 - (z_2 - z_1)^2 = \\
= (x_2^0 - x_1^0)^2 + (y_2^0 - y_1^0)^2 - (z_2^0 - z_1^0)^2
\end{gathered}\right.
\end{equation}
and this is always an actual equation between $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. But they do not fulfil the second requirement. For in both groups the corresponding equation (34) has the form:
\hypertarget{lie-tg-III-en-Kap-21-Eq-37}{}
\begin{equation}\tag{37}
x^2 + y^2 - z^2 = x_0^2 + y_0^2 - z_0^2.
\end{equation}
Now, in general, the point $x_0, y_0, z_0$ can indeed, after keeping fixed the origin of coordinates, still pass into all real points satisfying equation (37), but this no longer holds for all points $x_0, y_0, z_0$ lying on the cone of second degree $x_0^2 + y_0^2 - z_0^2 = 0$. For these points the equation (37) takes the form:
\[
x^2 + y^2 - z^2 = 0
\]
and it is clear that each such point can pass into all points which satisfy this equation, except the origin of coordinates, for that remains at rest under the assumptions made.

\Folio{467}{Chapter 21}{lie-III-later}{\PrintNumber{467}{467}}
We see from this that groups (35) and (36) are to be excluded without even using the monodromy axiom.

For the group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-38}{}
\begin{equation}\tag{38}
p,\; q,\; xp + r,\; yq + cr,\; x^2 p + 2xr,\; y^2 q + 2cyr \range{c \neq 0}
\end{equation}
the corresponding equation (33) can be written in the form:
\[
\frac{(x_2 - x_1)(y_2 - y_1)^c}{e^{\frac{1}{2}(z_1 + z_2)}} = \frac{(x_2^0 - x_1^0)(y_2^0 - y_1^0)^c}{e^{\frac{1}{2}(z_1^0 + z_2^0)}}
\]
. If $c$ is negative, this equation becomes an identity as soon as one sets $x_2^0 = x_1^0$ and $y_2^0 = y_1^0$. If on the other hand $c$ is positive, it yields for every pair of mutually distinct systems of values $x_1^0, y_1^0, z_1^0$ and $x_2^0, y_2^0, z_2^0$ an actual equation between $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. The group (38) therefore fulfils our first requirement only when $c$ is positive.

But it does not fulfil the second requirement even in the case $c > 0$. For the equation (34) takes the form for our group:
\[
\frac{x \mathbin{.} y^c}{e^{\frac{1}{2} z}} = \frac{x_0 \mathbin{.} y_0^c}{e^{\frac{1}{2} z_0}},
\]
thus after the origin of coordinates is kept fixed the point $x_0, y_0, z_0$ would still have to be able to take on all positions $x, y, z$ in a certain neighbourhood of the origin of coordinates which satisfy this equation. For points $x_0, y_0, z_0$ in general position this is indeed the case. If, however, for example $x_0 = y_0 = 0$, then the point $x_0, y_0, z_0$ would still have to be able to pass into all points lying in a certain neighbourhood of the origin of coordinates which satisfy the equation $xy^c = 0$. But this is impossible, since when the origin of coordinates is kept fixed all points of the straight line $x = y = 0$ whatsoever remain at rest (see \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}).

Thus the group (38) too is to be excluded without our being obliged to invoke the monodromy axiom.

In the group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-39}{}
\begin{equation}\tag{39}
\left\{\begin{gathered}
p,\; q,\; xp + yq + ar,\; yp - xq + r \\
(x^2 - y^2)p + 2xyq + 2(ax - y)r \\
2xyp + (y^2 - x^2)q + 2(x + ay)r
\end{gathered}\right.
\end{equation}
even our first requirement is never fulfilled, for the corresponding equation (33) always yields, when $x_2^0 = x_1^0$, $y_2^0 = y_1^0$ are put, no actual equation between $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$.

\Folio{468}{Chapter 21}{lie-III-later}{\PrintNumber{468}{468}}
It is otherwise with the group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{gathered}
p,\; q,\; xp + yq + r,\; yp - xq \\
(x^2 - y^2)p + 2xyq + 2xr \\
2xyp + (y^2 - x^2)q + 2yr.
\end{gathered}\right.
\end{equation}
For it, namely, equation (33) reads:
\begin{gather*}
\{(x_2 - x_1)^2 + (y_2 - y_1)^2\} e^{-(z_1 + z_2)} = \\
= \{(x_2^0 - x_1^0)^2 + (y_2^0 - y_1^0)^2\} e^{-(z_1^0 + z_2^0)}
\end{gather*}
and this is always an actual equation between $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$. Our first requirement is therefore fulfilled, but the second is not.

Indeed, the equation (34) now reads:
\[
(x^2 + y^2) e^{-z} = (x_0^2 + y_0^2) e^{-z_0},
\]
if therefore our second requirement were to be fulfilled, then for example every point $x_0, y_0, z_0$ for which $x_0 = y_0 = 0$ would still have to be able to pass, after the origin of coordinates has been kept fixed, into all points $x, y, z$ which satisfy the equation $x^2 + y^2 = 0$, or, since real quantities are in question, the two equations $x = y = 0$. But this is impossible, because together with the origin of coordinates all points whatsoever of the straight line $x = y = 0$ remain at rest.

Accordingly groups (39) and (40) are of no account for our purpose either.

The two groups:
\hypertarget{lie-tg-III-en-Kap-21-Eq-41}{}
\begin{equation}\tag{41}
\left\{\begin{gathered}
p,\; q,\; xq + r,\; xp + yq + cr,\; x^2 q + 2xr, \\
x^2 p + 2xyq + 2(y + cx)r
\end{gathered}\right.
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-21-Eq-42}{}
\begin{equation}\tag{42}
p,\; q,\; r,\; 2xp + yq,\; xq + yr,\; x^2 p + xyq + \tfrac{1}{2} y^2 r
\end{equation}
do not even fulfil our first requirement, for the corresponding equation (33) in both cases yields no actual equation between $x_1,\allowbreak{} y_1,\allowbreak{} z_1,\allowbreak{} x_2,\allowbreak{} y_2,\allowbreak{} z_2$ as soon as one puts $x_2^0 = x_1^0$, $y_2^0 = y_1^0$.

The group:
\hypertarget{lie-tg-III-en-Kap-21-Eq-43}{}
\begin{equation}\tag{43}
r,\; p - yr,\; q + xr,\; xq,\; xp - yq,\; yp
\end{equation}
finally, does indeed fulfil our first requirement but not the second. For the corresponding equation (34) reads $z = z_0$. Thus, when the origin of coordinates is kept fixed, every other point $x_0, y_0, z_0$ would still have to be able to pass into all points $x, y, z$ lying on the plane $z = z_0$
\Folio{469}{Chapter 21}{lie-III-later}{\PrintNumber{469}{469}}. That this is not the case is shown by the points for which $x_0 = y_0 = 0$, for these all remain at rest when the origin of coordinates is kept fixed.

From the preceding it has been proved \textit{that the group of Euclidean movements and the two groups of non-Euclidean movements are the only groups that satisfy the requirements established in \mbox{\Go{lie-tg-III-en-Par-93}{§~93}}. They are the only groups of this kind even when one drops the monodromy axiom altogether.}

From this we see that Helmholtz's axioms suffice to characterise the Euclidean and non-Euclidean movements \textit{if one interprets them in the manner} in which this was done in §\mbox{\Go{lie-tg-III-en-Par-92}{§~92}} and 93, but at the same time we see that taking this interpretation as a basis, in any case the monodromy axiom is superfluous. But once one of Helmholtz's axioms has been shown to be dispensable, it is quite natural to ask whether other parts of these axioms cannot be dispensed with too. In \mbox{\Go{lie-tg-III-en-Kap-23}{Chapter~23}} we shall show that this question is to be answered in the affirmative.

But there is one more point deserving consideration. In §\mbox{\Go{lie-tg-III-en-Par-92}{§~92}} and 93 we interpreted Helmholtz's axioms in a certain manner. It is far from our intention to claim that our interpretation is the only possible one; rather, we admit frankly that the axioms in question admit different interpretations. That is in the nature of the matter. Mr~von Helmholtz, who did not have at his disposal the concepts and developed technical language of group theory, had to resort to lengthy circumlocutions by which nevertheless he could not do justice to all conceivable exceptions. It is consequently quite explicable that the more carefully one thinks through his axioms, the more ambiguous they appear. Now even if we do not claim to have given the only possible interpretation of Helmholtz's axioms, we yet believe that we have put upon them the most favourable interpretation that is compatible with their wording; to some readers it may even seem that we have read too much into them already.

We will not go more closely into the various interpretations possible in the case of Helmholtz's axioms; we wish merely to discuss one more matter briefly.

For however one interprets these axioms, in essence it will always depend on whether one reads them to mean that they are to hold without exception within a certain region, or whether one assumes that they are to hold only in general, thus only for points
\Folio{470}{Chapter 21}{lie-III-later}{\PrintNumber{470}{470}}in general mutual position. In §\mbox{\Go{lie-tg-III-en-Par-92}{§~92}} and 93 we decided upon the first interpretation, but the second too has a certain justification, at least for the third Helmholtz axiom, the axiom concerning free mobility. To show what influence this interpretation has on the scope of Helmholtz's axioms, finally we will investigate what results if Helmholtz's axioms are fulfilled only for points in general mutual position. We shall see that these axioms then do not suffice to characterise the Euclidean and non-Euclidean movements, even with the addition of the monodromy axiom.

If a real group is to fulfil Helmholtz's axioms only for points in general mutual position, then, if we first disregard the monodromy axiom, it must possess the following properties. If a point in general position is kept fixed, every other point in general position moves freely on a surface; if two points in general mutual position are kept fixed, every third point in general position moves freely on a curve; if three points in general mutual position are kept fixed, all points remain at rest. It is clear that the groups collected on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} f. fulfil all these requirements and that they are the only ones which do so.

If we now add the monodromy axiom, then a whole number of the groups in question are thereby excluded because they do not fulfil the monodromy axiom. But there remain not only the Euclidean and non-Euclidean movements, but in addition one other group, namely group 7 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}}. Of this group we showed on \mbox{\Go{lie-tg-III-en-S-457}{p.~457}} ff. that it completely satisfies Helmholtz's monodromy axiom. The monodromy axiom therefore does not suffice, under the assumptions made, to exclude this group as well.

All in all, we can state the results of our present paragraph briefly as follows:

\textit{The Euclidean and non-Euclidean movements are completely characterised by Helmholtz's axioms if one interprets these axioms to mean that within a certain region they are to be fulfilled for all points without exception. If however one interprets them thus, the monodromy axiom is superfluous. If, on the other hand, one requires only that Helmholtz's axioms be fulfilled for points in general mutual position, then they are insufficient to characterise the Euclidean and non-Euclidean movements,}
\Folio{471}{Chapter 22}{lie-III-later}{\PrintNumber{471}{471}}\textit{and then do not suffice even when the monodromy axiom is taken along with them.}

We have seen that Helmholtz's axioms do indeed suffice to characterise the Euclidean and non-Euclidean movements if one interprets them in a certain way, but that when one interprets them thus they contain superfluous constituents and consequently do not represent an actual solution of the Riemann-Helmholtz problem. We will now in the next two chapters treat the Riemann-Helmholtz problem afresh and solve it in two different manners, namely in \mbox{\Go{lie-tg-III-en-Kap-22}{Chap.~22}} by setting up certain axioms referring to infinitely neighbouring points and in \mbox{\Go{lie-tg-III-en-Kap-23}{Chap.~23}} by axioms concerning points finitely distant from one another.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{22}{First Solution of the Riemann-Helmholtz Problem}{Chapter 22. First Solution of the Riemann-Helmholtz Problem}

The Riemann-Helmholtz problem, as we formulated it on \mbox{\Go{lie-tg-III-en-S-397}{p.~397}}, requires the specification of such properties as are common to the family of Euclidean movements and the two families of non-Euclidean movements and distinguish these three families from all other possible families of movements.

In itself this problem is indefinite. We therefore determine it more closely from the outset by the requirement that the totality of properties to be stated is sufficient and necessary to characterise our three families, that is, that a part of the properties in question does not already completely characterise those three families of movements. But even in this more definite formulation the problem still admits very different solutions, since in the selection of the properties required one is otherwise subject to no further restriction.

Among the properties common to our three families of movements, the one that lies closest to hand is that each of the three families forms a real continuous group whose transformations are inverse by pairs. We therefore assume this property as something given from the outset\EDNote{fn72}{471}{*)}{We will not leave unmentioned that it is quite possible to set up other requirements from which the group property follows. But one may surely maintain that it is natural to establish the requirement of the group property from the outset. For it is in the concept of movement that one can execute two movements one after the other, and from this it follows immediately that the totality of the transformations which represent the changes of position possible by movement in space forms a group. We merely add the assumption that the group is continuous and consists of pairwise inverse transformations. Incidentally we did give in \mbox{\Go{lie-tg-III-en-Kap-21}{Chap.~21}} a solution which does not use the group property.} and need now merely
\Folio{472}{Chapter 22}{lie-III-later}{\PrintNumber{472}{472}}ask further: \textit{By which properties are the group of Euclidean movements and the two groups of non-Euclidean movements distinguished among all real continuous groups with transformations inverse by pairs?} For convenience we always omit in what follows the words “with transformations inverse by pairs”, so they are understood in every instance.%
In the present chapter we will answer this question by restricting ourselves to such properties of our three groups as concern infinitely neighbouring points. We will introduce a new concept, namely the concept of \terminology{free mobility in the infinitesimal}\deutsch{freie Beweglichkeit im Infinitesimalen}, and will show that every real continuous group of a space of more than two dimensions which possesses free mobility in the infinitesimal at a real point in general position is similar, by a real point transformation of this space, either to the group of Euclidean or to one of the two groups of non-Euclidean movements of the space in question. This then proves that the properties which we have embraced in the concept of free mobility in the infinitesimal are characteristic properties of the kind we seek\EDNote{fn73}{472}{*)}{What follows is a new revision of Lie's article on pp.~284---321 of the Leipziger Berichte of 1890.}.

In \mbox{\Go{lie-tg-III-en-Par-97}{§~97}} we first consider the plane, in which, to be sure, the concept of free mobility in the infinitesimal does not yet suffice to characterise Euclidean and non-Euclidean movements. In \mbox{\Go{lie-tg-III-en-Par-98}{§~98}} we treat ordinary thrice extended space, and in \mbox{\Go{lie-tg-III-en-Par-99}{§~99}} space of arbitrarily many dimensions. Finally in \mbox{\Go{lie-tg-III-en-Par-100}{§~100}} we go briefly into the relations existing between our developments and those of \name{Riemann}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{97}

Let $\mathfrak{G}$ be a real continuous group of any space and $F$ any figure in this space. If then $\mathfrak{G}$ contains a
\Folio{473}{Chapter 22}{lie-III-later}{\PrintNumber{473}{473}}real continuous subgroup with at least one parameter under which the figure $F$ remains invariant, we will say that for the group $\mathfrak{G}$ continuous movement is still possible after keeping fixed $F$. If on the other hand the largest continuous subgroup of $\mathfrak{G}$ leaving $F$ invariant consists only of the identity transformation, then we say that after keeping fixed $F$ continuous movement is no longer possible.

Using this mode of expression we now define what we understand by free mobility in the infinitesimal in the plane:

\textbf{Definition.} \textit{A real continuous group of the plane possesses free mobility in the infinitesimal at the real point $P$ if it fulfils the following requirements: after $P$ is kept fixed, continuous movement must still be possible, whereas continuous movement must no longer be possible as soon as one keeps fixed, besides $P$, an arbitrary real line element through $P$.}

We now seek all real continuous groups of the plane which possess free mobility in the infinitesimal at some real point \textit{in general position}.

Let $G$ be a group of the required nature, and let $P$ be the real point in general position at which $G$ possesses free mobility in the infinitesimal. If then $g$ is the largest continuous subgroup of $G$ under which $P$ remains at rest, under $g$ every real line element passing through $P$ must be able to rotate continuously about $P$. For if this were not the case, $g$ would leave at least one of these line elements at rest, and therefore $g$ would be the largest continuous subgroup of $G$ under which the point $P$ and the line element in question would remain invariant. It would accordingly have to shrink to the identity transformation, whereas we assume that after keeping fixed $P$ continuous movement is still possible.

It follows immediately that $G$ is not only transitive, but indeed real-primitive\EDNote{fn74}{473}{*)}{For brevity we designate as real-primitive every real group which is primitive when one restricts oneself to the real, even though it may be imprimitive in the complex domain (cf. \mbox{\Go{lie-tg-III-en-S-363}{p.~363}}).}. For if it were intransitive or real-imprimitive, it would leave a real family of curves $\varphi(x,\allowbreak{} y) = \mathrm{const.}$ invariant; thus simultaneously with each real point $x, y$ in general position the real line element $dx : dy$ passing through it would remain at rest, determined by
\Folio{474}{Chapter 22}{lie-III-later}{\PrintNumber{474}{474}}the equation $\varphi_x dx + \varphi_y dy = 0$. But since no real line element passing through the point $P$, which is likewise in general position, remains at rest when it is kept fixed, we would thereby arrive at a contradiction.

It is further easy to recognise that our group $G$ is three-term. Indeed, if one keeps fixed the point $P$ and an arbitrary real line element passing through it, then continuous movement is no longer possible, and thus no arbitrary parameter remains in the group. Since moreover $P$ as a point in general position can assume $\infty^2$ distinct positions owing to the transitivity of the group, and since after keeping fixed $P$ all the real line elements through $P$ can still rotate continuously about $P$, keeping fixed the point and the line element furnishes exactly \textit{three} conditions for the parameters of $G$. Consequently the number of these parameters is equal to \textit{three}. But we have already determined all three-term real real-primitive groups of the plane on \mbox{\Go{lie-tg-III-en-S-370}{p.~370}} ff., so we obtain

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{38} \gesperrt{\textit{If a real continuous group of the plane possesses free mobility in the infinitesimal at a real point in general position, then it is three-term and by a real point transformation of this plane is similar either to the three-term real continuous projective group of the conic section:}}
\[
x^2 + y^2 + 1 = 0
\]
\gesperrt{\textit{or to the real continuous projective group of the conic section:}}
\[
x^2 + y^2 - 1 = 0
\]
\gesperrt{\textit{or to a three-term projective group of the form:}}
\[
p,\; q,\; yp - xq + c(xp + yq),
\]
\gesperrt{\textit{where $c$ denotes a real constant.}}

What is noteworthy at first about the groups found here is that they all possess free mobility in the infinitesimal at all real points of a certain part of the plane, whereas we had only required that they possess this property at \textit{one} real point in general position. The reason for this phenomenon is that every group which possesses free mobility in the infinitesimal at one real point in general position possesses this property also at all real points lying in a certain neighbourhood of the point in question.

On the other hand, the groups found show that in the plane
\Folio{475}{Chapter 22}{lie-III-later}{\PrintNumber{475}{475}}free mobility in the infinitesimal does not yet suffice to characterise the group of Euclidean movements and the two groups of non-Euclidean movements, for in addition to these three groups every group of the form:
\[
p,\; q,\; yp - xq + c(xp + yq) \range{c \gtrless 0}
\]
also possesses free mobility in the infinitesimal at every real point not infinitely far away. If one wishes to exclude these groups and retain only the Euclidean and non-Euclidean movements, one must set up a special axiom. This observation, however, does not coincide with that of Mr~von Helmholtz, that in the plane the Euclidean and the two non-Euclidean groups are not the only ones under which two points have only one invariant and more than two points have no essential invariant.

We will now complete the results obtained by also seeking all real continuous \textit{projective} groups of the plane which possess free mobility in the infinitesimal at a real point in general position. Acquaintance with these groups will be of use to us afterwards in considering thrice extended space.

Exactly as above, we recognise first that every projective group of the plane satisfying our requirements is three-term and transitive. From our enumeration of the three-term projective groups of the plane (see \mbox{\Go{lie-tg-III-en-S-106}{p.~106}}) it follows further that each of the groups required leaves either a conic section or a point invariant.

If a conic section remains invariant, its equation must be real, for otherwise the complex conjugate conic section would also remain invariant and our group could therefore not be three-term. Now since every conic section whose equation is real can, by a real projective transformation, be brought into one of the two forms $x^2 + y^2 \pm 1 = 0$, this case is already settled.

If, on the other hand, a point remains invariant, it cannot be real, for otherwise, when a real point in general position was kept fixed, not every real line element passing through it could rotate about it; thus there would be no real point in general position at which the group possessed free mobility in the infinitesimal. The invariant point is therefore imaginary, and at the same time the complex conjugate imaginary point and the real line joining the two remain at rest. If therefore we transfer the two invariant
\Folio{476}{Chapter 22}{lie-III-later}{\PrintNumber{476}{476}}points by a real projective transformation to the two circular points at infinity, our group is transformed into a three-term subgroup of the four-term group:
\hypertarget{lie-tg-III-en-Kap-22-Eq-1}{}
\begin{equation}\tag{1}
p,\; q,\; yp - xq,\; xp + yq,
\end{equation}
hence we merely have to seek all three-term subgroups of this group which fulfil our requirement.

If a three-term real subgroup $G$ of (1) possesses free mobility in the infinitesimal at the real point $x_0, y_0$ in general position, then when one keeps fixed this point, the $\infty^1$ real line elements $dx : dy$ through it are transformed by a one-term group. If therefore we suppose the point $x_0, y_0$ transferred to the origin of coordinates by a real transformation of the two-term group $p, q$, then $G$ takes on a new form in which in any case it contains an infinitesimal transformation of the form:
\hypertarget{lie-tg-III-en-Kap-22-Eq-2}{}
\begin{equation}\tag{2}
yp - xq + c(xp + yq)
\end{equation}
for $xp + yq$ leaves every line element through the origin of coordinates at rest. Besides, $G$ as a transitive group contains two more infinitesimal transformations of the form:
\[
p + \alpha(xp + yq),\quad q + \beta(xp + yq).
\]
If now one combines these with (2), there results:
\[
-q + cp,\quad p + cq
\]
and since $c$ is real, but $G$ can contain only three independent infinitesimal transformations, one can conclude that $\alpha$ and $\beta$ both vanish, so that $G$ possesses the form:
\[
p,\; q,\; yp - xq + c(xp + yq)
\]
. Consequently we have

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{22}{1} \textit{If a real continuous projective group of the plane possesses free mobility in the infinitesimal at a real point in general position, then it is three-term and by a real projective transformation of the plane is similar to one of the projective groups given in \mbox{\Go{lie-tg-III-en-Thm-38}{Theorem~38}}.}

Among the projective groups collected in \mbox{\Go{lie-tg-III-en-Thm-38}{Theorem~38}} there are two which possess no free mobility in the infinitesimal at certain real points of the plane, namely firstly the group of the conic section $x^2 + y^2 - 1 = 0$, and secondly the group $p,\allowbreak{} q,\allowbreak{} yp - xq + c(xp + yq)$. For the first, no free mobility in the infinitesimal takes place at any real point of the conic section or at any real point lying outside the conic section, and for the second, at all real points of the infinitely far
\Folio{477}{Chapter 22}{lie-III-later}{\PrintNumber{477}{477}}straight line. In contrast, for the group of the conic section $x^2 + y^2 + 1 = 0$ there are no such exceptional points. Thus:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{39} \gesperrt{\textit{If a real continuous projective group possesses free mobility in the infinitesimal at all real points of the plane without exception, then it is three-term and transitive and can be transferred by a real projective transformation into the three-term real projective group of the conic section $x^2 + y^2 + 1 = 0$.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{98}

The investigations of the previous paragraph are now to be carried out for ordinary thrice extended space. We therefore define first what we understand here by free mobility in the infinitesimal:

\textbf{Definition.} \textit{A real continuous group of thrice extended space possesses free mobility in the infinitesimal at the real point $P$ if it fulfils the following requirements: if one keeps fixed the point $P$ and an arbitrary real line element passing through it, continuous movement must always still be possible. If, on the other hand, one keeps fixed, besides $P$ and that line element, an arbitrary real surface element which passes through both, then continuous movement must no longer be possible} (cf. \mbox{\Go{lie-tg-III-en-S-472}{p.~472}} f.).

We now seek all real continuous groups of $R_3$ which possess free mobility in the infinitesimal at a real point in general position.

Let $G$ be a group of the required nature and $P$ the real point in general position at which $G$ possesses free mobility in the infinitesimal. If one then keeps fixed $P$ and in addition an arbitrary real line element through it, every real surface element passing through both must still be able to rotate continuously about the line element in question, otherwise, contrary to our assumption, continuous movement would no longer be possible after the line element in question is kept fixed.

From this it can be concluded that $G$ is transitive. For if $\infty^1$ real surfaces $\varphi(x_1,\allowbreak{} x_2,\allowbreak{} x_3) = \mathrm{const.}$ remained invariant under $G$, then $P$ together with the tangent plane to the surface $\varphi = \mathrm{const.}$ passing through it would determine a real surface element which could not rotate about any of the line elements lying in it. If, on the other hand, $\infty^2$ real curves remained invariant, one could arrange them, in infinitely many ways, in families of $\infty^1$
\Folio{478}{Chapter 22}{lie-III-later}{\PrintNumber{478}{478}}invariant surfaces, and thus one would return to the case just proved impossible.

Through our point $P$ pass $\infty^2$ real line elements $dx_1 : dx_2 : dx_3$ which form a plane twice extended manifold. If we keep fixed $P$, this manifold is transformed by a real projective group $\mathfrak{g}$, evidently of such a nature that on keeping fixed an arbitrary real line element, every real surface element passing through it can rotate continuously about the line element, whereas no continuous movement at all is possible as soon as one keeps fixed an arbitrary real line element
and an arbitrary real surface element passing through it. But now if we relate the $\infty^2$ real line elements through $P$ projectively to the real points of a plane, the group $\mathfrak{g}$ is transformed into a holoedrically isomorphic real projective group $\mathfrak{g}'$ of this plane. At the same time, however, to the real surface elements through $P$ correspond the real line elements of this plane. We therefore recognise at once that the group $\mathfrak{g}'$ possesses free mobility in the infinitesimal at all points of its plane without exception. According to \mbox{\Go{lie-tg-III-en-Thm-39}{Theorem~39}} it follows that $\mathfrak{g}'$ is three-term and transitive and can be transferred by a real projective transformation of the plane into the group of the conic section $x^2 + y^2 + 1 = 0$. Accordingly the group $\mathfrak{g}'$ too is
transitive and three-term and leaves invariant an imaginary cone of line elements whose equation we can imagine brought, by a real linear homogeneous transformation of $dx_1, dx_2, dx_3$, into the form:
\hypertarget{lie-tg-III-en-Kap-22-Eq-3}{}
\begin{equation}\tag{3}
dx_1^2 + dx_2^2 + dx_3^2 = 0
\end{equation}
\relax

Applied to the group $G$, this implies first that $G$ is six-term. For if the point $P$, a real line element passing through it and an arbitrary real surface element passing through both are kept fixed, then the parameters of $G$ are thereby subjected to exactly $3 + 2 + 1 = 6$ conditions. This follows from the transitivity of $G$ and from the nature of $\mathfrak{g}$ described above. But since under the assumptions just made no further continuous movement at all is possible, the number of these parameters must be exactly six.

Further, it is clear that the six-term transitive group $G$, after keeping fixed $P$, induces a three-term group on the $\infty^2$ real line elements through $P$, and indeed so that an imaginary cone of second degree of line elements remains invariant. If therefore we imagine $P$ transferred by a real point transformation to
\Folio{479}{Chapter 22}{lie-III-later}{\PrintNumber{479}{479}}the origin of coordinates and then arrange by a real linear homogeneous transformation in $x_1, x_2, x_3$ that the cone of line elements associated to $P$ is represented by equation (3), then $G$ takes such a new form that in the neighbourhood of the origin of coordinates it contains six independent infinitesimal transformations of the form:
\begin{gather*}
p_1 + \cdots,\; p_2 + \cdots,\; p_3 + \cdots, \\
x_\mu p_\nu - x_\nu p_\mu + \alpha_{\mu\nu}(x_1 p_1 + x_2 p_2 + x_3 p_3) + \cdots \\
\range{\mu, \nu = 1, 2, 3;\; \mu < \nu}
\end{gather*}
. Owing to the six-term character of $G$, the real constants $\alpha_{\mu\nu}$ must all vanish here, as one easily verifies by combination.

The group $G$ accordingly belongs to the real groups determined by us on \mbox{\Go{lie-tg-III-en-S-385}{p.~385}} ff.; and since it is moreover six-term, we obtain

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{40} \gesperrt{\textit{If a real continuous group of thrice extended space possesses free mobility in the infinitesimal at a real point in general position, then it is six-term and transitive and by a real point transformation of this space is similar either to the group of Euclidean movements of this space or to one of the two groups of non-Euclidean movements of this space, thus in the second case either to the six-term real continuous projective group for which the imaginary surface $x_1^2 + x_2^2 + x_3^2 + 1 = 0$ remains invariant, or to the real continuous projective group of the real nonruled surface $x_1^2 + x_2^2 + x_3^2 - 1 = 0$.}}

From this we see that in thrice extended space free mobility in the infinitesimal suffices completely to characterise Euclidean and non-Euclidean movements, a new example of the fact that thrice extended space differs essentially from twice extended space.

We can now immediately specify also all real continuous projective groups of ordinary space which possess free mobility in the infinitesimal at a real point in general position.

For every projective group $\mathfrak{G}$ of this nature is similar by a real point transformation to one of the three groups of the theorem just proved. But according to Theor.~19, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, each of these three groups can only by a projective transformation
\Folio{480}{Chapter 22}{lie-III-later}{\PrintNumber{480}{480}}be transferred again into a projective group. Accordingly it follows that the point transformation by which $\mathfrak{G}$ is similar to one of our three groups is real and projective. If finally we also observe that one of the groups of \mbox{\Go{lie-tg-III-en-Thm-40}{Theorem~40}} possesses free mobility in the infinitesimal at every real point of space without exception, whereas this property belongs to the other two groups only in a part of space, we can state our result as follows:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{41} \gesperrt{\textit{If a real continuous projective group of ordinary thrice extended space possesses free mobility in the infinitesimal at all real points of this space without exception, then it is six-term and transitive and consists of all real projective transformations under which a nondegenerate imaginary surface of second degree, represented by a real equation, remains invariant.}}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{22}{2} \textit{If a real continuous projective group of ordinary thrice extended space possesses free mobility in the infinitesimal only at all real points of a certain region, and not at all real points of this space, then it is six-term and transitive, and indeed it is either the continuous real projective group of a nondegenerate real nonruled surface of second degree, or it is similar to the group of Euclidean movements by a real projective transformation.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{99}

Before proceeding to extend the propositions of the previous paragraph to spaces of arbitrarily many dimensions, we must explain in a few words certain modes of expression of which we will make use (cf. also \mbox{\Go{lie-tg-III-en-S-338}{p.~338}}, note).

Through every point of an $n$-times extended space $x_1 \ldots x_n$ pass $\infty^{n-1}$ line elements $dx_1 : \cdots : dx_n$, which form an $(n - 1)$-times extended projective manifold. Now in ordinary thrice extended space we designated every plane pencil of $\infty^1$ such line elements by the name surface element;
in $R_n$ we prefer to say for this: element of a manifold of two dimensions or, more briefly, \terminology{$M_2$-element}. Likewise every plane bundle of $\infty^2$ line elements is to be designated as an element of a manifold of three dimensions or, briefly, $M_3$-element, and so forth. Finally we reserve the right to apply to the line elements also the designation $M_1$-elements.

\Folio{481}{Chapter 22}{lie-III-later}{\PrintNumber{481}{481}}
We can now define what we understand by free mobility in the infinitesimal in $R_n$.

\textbf{Definition.} \textit{A real group of point transformations of $R_n$ possesses free mobility in the infinitesimal at the real point $P$ if it fulfils the following requirements: if the point $P$ is kept fixed, further an arbitrary real $M_1$-element passing through it, an arbitrary real $M_2$-element passing through both, an arbitrary real $M_3$-element passing through all three, and so forth, finally an arbitrary real $M_q$-element passing through each of the preceding elements, then continuous movement is to be possible if and only if $q < n - 1$.}

It is natural to conjecture that the propositions which we found in \mbox{\Go{lie-tg-III-en-Par-98}{§~98}} for the space of three dimensions can also be transferred to every space of $n > 3$ dimensions. In other words, it is natural to conjecture that the following propositions hold:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{42} \gesperrt{\textit{If a real continuous group of $R_n$ $(n \geqq 3)$ possesses free mobility in the infinitesimal at a real point in general position, then it is $\frac{1}{2} n(n + 1)$-term and transitive and
by a real point transformation of $R_n$ is similar either to the group of Euclidean movements of this space or to one of the two groups of non-Euclidean movements, thus in the second case either to the real continuous projective group of the manifold:}}
\[
x_1^2 + x_2^2 + \cdots + x_n^2 + 1 = 0
\]
\gesperrt{\textit{or to the real continuous projective group of the manifold:}}
\[
x_1^2 + x_2^2 + \cdots + x_n^2 - 1 = 0.
\]

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{43} \gesperrt{\textit{If a real continuous \textup{projective}
group of $R_n$ $(n \geqq 3)$ possesses free mobility in the infinitesimal at all real points of this space without exception, then it is $\frac{1}{2} n(n + 1)$-term and transitive and consists of all the real projective transformations under which a nondegenerate imaginary manifold of second degree remains invariant, represented by a real equation.}}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{22}{3} \textit{If a real continuous projective group of $R_n$ $(n \geqq 3)$ possesses free mobility in the infinitesimal only at all real points of a certain region, and not at all real points of this space, then it is $\frac{1}{2} n(n + 1)$-term and transitive, and indeed it is either the continuous real projective group of a nondegenerate}
\Folio{482}{Chapter 22}{lie-III-later}{\PrintNumber{482}{482}}\textit{real nonruled manifold of second degree or it is similar to the group of Euclidean movements of this space by a real projective transformation of $R_n$.}

We will now show that this is indeed the case. To this end we evidently need only show that from the validity of our propositions in a space of $n \geqq 3$ dimensions their validity in the space of $n + 1$ dimensions always follows; for since our propositions have already been recognised as correct for $n = 3$, their validity for every $n \geqq 3$ is thereby established.

Thus we assume that Theorems 42 and 43 and Proposition 3 are already proved for the space of $n \geqq 3$ dimensions. Under this assumption we seek first all real continuous groups of $R_{n+1}$ which possess free mobility in the infinitesimal at some real point in general position.

Let $G$ be a real continuous group of $R_{n+1}$ which possesses free mobility in the infinitesimal at the real point $P$ in general position. If then the point $P$ is kept fixed, further an arbitrary real $M_1$-element through it, an arbitrary real $M_2$-element passing through both, and so forth, finally an arbitrary real $M_{n-1}$-element passing through all previous elements, then every real $M_n$-element passing through the fixed $M_{n-1}$-element must still be able to rotate continuously about it; for if it could not do so, continuous movement would already be impossible after keeping fixed the $n - 1$ elements mentioned.

From this it follows that $G$ is transitive. For if it were intransitive, $R_{n+1}$ would decompose in one or even in infinitely many ways into $\infty^1$ invariant real $n$-times extended manifolds. Thus through the point $P$, which is in general position, there would pass at least one real $M_n$-element which would remain invariant together with $P$ and consequently could not rotate continuously about any of the real $M_{n-1}$-elements lying within it.

Further, we recall that the $\infty^n$ real $M_1$-elements through $P$ form a plane $n$-times extended manifold, which with $P$ kept fixed is transformed by a real projective group $\mathfrak{g}$. We suppose the $M_1$-elements of this manifold related projectively to the real points of a plane $n$-times extended space $R_n'$. In this way every $M_1$-element through $P$ is transformed into a point of $R_n'$, to each real $M_2$-element through $P$ there corresponds uniquely and conversely a real $M_1'$-element of $R_n'$, and in general to every real $M_q$-element through $P$ there corresponds uniquely and conversely a real $M_{q-1}'$-\Folio{483}{Chapter 22}{lie-III-later}{\PrintNumber{483}{483}}element of $R_n'$. Finally, to the group $\mathfrak{g}$ corresponds a holoedrically isomorphic real projective group $\mathfrak{g}'$ of $R_n'$. If now in $R_n'$ we keep fixed a point, further an arbitrary real $M_1'$-element passing through it, an arbitrary real $M_2'$-element passing through both, and so forth, finally an arbitrary real $M_{n-2}'$-element passing through all the previous elements, then every real $M_{n-1}'$-element passing through the point and through all these elements must still be able to rotate continuously about the $M_{n-2}'$-element. Otherwise in the case of our group $G$ the requirement of free mobility in the infinitesimal at the point $P$ would not be fulfilled. Accordingly the real projective group $\mathfrak{g}'$ of $R_n'$ possesses free mobility in the infinitesimal at every real point of $R_n'$ without exception.

But according to our assumption, in the $n$-times extended space $R_n'$ \mbox{\Go{lie-tg-III-en-Thm-43}{Theorem~43}} holds, so that the group $\mathfrak{g}'$ is $\frac{1}{2} n(n + 1)$-term and can be brought, by a real projective transformation of $R_n'$, into such a form that it leaves the imaginary manifold of second degree:
\[
x_1^{\prime 2} + x_2^{\prime 2} + \cdots + x_n^{\prime 2} + 1 = 0
\]
invariant. Accordingly the group $\mathfrak{g}$ is also $\frac{1}{2} n(n + 1)$-term and can, by a real linear homogeneous transformation of the differentials $dx_1 \ldots dx_{n+1}$, be brought into such a form that it leaves invariant the imaginary manifold of $M_1$-elements represented by the equation:
\hypertarget{lie-tg-III-en-Kap-22-Eq-4}{}
\begin{equation}
dx_1^2 + \cdots + dx_n^2 + dx_{n+1}^2 = 0 \tag{4}
\end{equation}
\relax

Returning now to the group $G$, we recognise that under this group after keeping fixed $P$, the $\infty^n$ real $M_1$-elements are transformed by a $\frac{1}{2} n(n + 1)$-term group, and indeed in such a way that a certain imaginary manifold of second degree of $M_1$-elements remains invariant. If in particular we suppose the point $P$ transferred to the origin of coordinates by a real point transformation, we can always arrange by means of a real linear homogeneous transformation in the variables $x_1 \ldots x_{n+1}$ that this imaginary manifold is represented by equation (4).

Finally it should be observed that $G$ is $\frac{1}{2}(n + 1)(n + 2)$-term. For if we keep fixed the point $P$, the parameters of $G$ are subjected to $n + 1$ conditions; if further we keep fixed all the $\infty^n$ real $M_1$-elements through $P$, the parameters of $G$ are subjected to $\frac{1}{2} n(n + 1)$ further conditions, since these $\infty^n$ $M_1$-elements, after $P$ is kept fixed, are indeed transformed by a group with exactly $\frac{1}{2} n(n + 1)$ terms.
\Folio{484}{Chapter 22}{lie-III-later}{\PrintNumber{484}{484}}Now since as soon as $P$ and all real $M_1$-elements passing through it are kept fixed, all the real $M_2$-, $M_3$-, $\ldots$ $M_n$-elements through $P$ remain at rest as well, and in consequence continuous movement is no longer possible at all, the number of parameters of $G$ must be exactly equal to:
\[
n + 1 + \frac{n(n + 1)}{1 \mathbin{.} 2} = \frac{(n + 1)(n + 2)}{1 \mathbin{.} 2}
\]
\relax

It is now easy to determine $G$.

For supposing the variables $x_1 \ldots x_{n+1}$ so chosen as above, and thus in particular so that $P$ becomes the origin of coordinates, $G$ evidently contains in the neighbourhood of the origin of coordinates $\frac{1}{2}(n + 1)(n + 2)$ independent infinitesimal transformations of the form:
\begin{gather*}
p_1 + \cdots, \quad \cdots, \quad p_{n+1} + \cdots, \quad x_\mu p_\nu - x_\nu p_\mu + \alpha_{\mu\nu} \sum_{1}^{n+1}{}^{\tau} x_\tau p_\tau + \cdots, \\
\range{\mu, \, \nu = 1 \ldots n + 1; \; \mu < \nu},
\end{gather*}
where the $\alpha_{\mu\nu}$ are real constants. Since $G$ is exactly $\frac{1}{2}(n + 1)(n + 2)$-term, it follows moreover immediately by combination that all the $\alpha_{\mu\nu}$ vanish. Accordingly $G$ belongs to the real groups determined by us on \mbox{\Go{lie-tg-III-en-S-385}{p.~385}} ff., and indeed it follows that $G$ can be transferred by a real point transformation of $R_{n+1}$ either into the group of Euclidean movements of this space or into the real continuous projective group of one of the two manifolds of second degree:
\[
x_1^2 + \cdots + x_{n+1}^2 \pm 1 = 0.
\]

\textit{This proves that as soon as \mbox{\Go{lie-tg-III-en-Thm-43}{Theorem~43}} holds in a space of $n \geqq 3$ dimensions, \mbox{\Go{lie-tg-III-en-Thm-42}{Theorem~42}} is always valid in the space of $n + 1$ dimensions.}

But if \mbox{\Go{lie-tg-III-en-Thm-42}{Theorem~42}} holds in the space of $n + 1$ dimensions, then in this space \mbox{\Go{lie-tg-III-en-Thm-43}{Theorem~43}} and Proposition 3 hold at the same time.

Indeed every real continuous projective group $\mathfrak{G}$ of $R_{n+1}$ which possesses free mobility in the infinitesimal at a real point in general position is under the assumption just made similar, by a real point transformation, either to the group of Euclidean movements of $R_{n+1}$, or to one of the two groups of non-Euclidean movements of this space. But according to \mbox{\Go{lie-tg-III-en-Thm-19}{Theorem~19}}, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, this real point transformation is necessarily projective. Accordingly, under the
\Folio{485}{Chapter 22}{lie-III-later}{\PrintNumber{485}{485}}assumption made we arrive straightaway at \mbox{\Go{lie-tg-III-en-Thm-43}{Theorem~43}} and Proposition 3.

\textit{This proves that as soon as Theorems 42 and 43 and Proposition 3 hold in a space of $n \geqq 3$ dimensions, they are also correct in the space of $n + 1$ dimensions. Now since we have already proved them in ordinary thrice extended space, they are universally valid.}

\medskip

\gesperrt{\textit{Thus if $n \geqq 3$, then the group of Euclidean movements and the two groups of non-Euclidean movements of $R_n$ are completely characterised by the requirement that they possess free mobility in the infinitesimal at a real point in general position.}}

We remark further that the preceding developments hold not only for such real groups whose finite transformations are represented by analytic equations, but also for those whose finite equations are nonanalytic, provided only that these equations admit a certain number of differentiations with respect to the variables and the parameters (see \mbox{\Go{lie-tg-III-en-S-365}{p.~365}} and 366).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{100}

\begin{center}\emphasis{On Riemann's Habilitation Lecture.}\end{center}

The investigations just carried out on free mobility in the infinitesimal are related to certain considerations which Riemann indicated in his habilitation lecture. We will therefore go somewhat more closely into the content of this lecture in general, the more so as it has many points of contact with all recent investigations on the foundations of geometry.

\name{Riemann} is never easy to read, but his famous lecture “Ueber die Hypothesen, welche der Geometrie zu Grunde liegen” (On the Hypotheses Underlying Geometry) offers difficulties of understanding of a very particular kind. Riemann had to give his lecture before a gathering consisting only in part of mathematicians; he therefore strove to be as generally comprehensible as possible. But the precision and definiteness of expression have suffered thereby in very many places, and the consequence is that now precisely the mathematician is often in doubt about what Riemann actually intended to say.

This deficiency in the exposition makes itself particularly felt where Riemann speaks of the mobility of figures of an $n$-times extended space. Riemann there resorts to expressions
\Folio{486}{Chapter 22}{lie-III-later}{\PrintNumber{486}{486}}which may indeed seem intuitive to the nonmathematician but whose true meaning the mathematician can only guess.

Unfortunately, up to now no one has investigated the content of Riemann's lecture from all sides as precisely as we did in \mbox{\Go{lie-tg-III-en-Kap-21}{Chap.~21}} with the content of Helmholtz's article “Ueber die Thatsachen, die der Geometrie zu Grunde liegen” (On the Facts Underlying Geometry). The theory of the Riemannian measure of curvature of an $R_n$ has indeed been restored according to Riemann's indications, and one has verified that as soon as the Riemannian measure of curvature is constant everywhere, the arc element can indeed be brought into the form given by Riemann. But precisely Riemann's considerations about the mobility of figures seem to have received little or no attention, although these very considerations are of quite particular importance for Riemann's conception of the question of the foundations of geometry. On the other hand, there is also a whole series of further passages in Riemann's lecture whose clarification is urgently to be desired.

It would be very meritorious if someone took the trouble to follow Riemann's train of thought step by step and to answer as far as possible the various questions which arise there. It is not, however, our intention to carry this out, but we content ourselves with a few indications which will hopefully contribute to stimulating such a thorough working through of Riemann's thoughts.

\medskip

As already mentioned earlier, Riemann first imagines the points of the $n$-times extended space determined by $n$ coordinates $x_1 \ldots x_n$. We said then (see \mbox{\Go{lie-tg-III-en-S-394}{p.~394}}) that Riemann endeavours to prove this. Perhaps, however, we have thereby done Riemann an injustice. One can also interpret it as meaning that Riemann regards the determinability of points by coordinates as \textit{self-evident}. Mr~von Helmholtz appears to assume that Riemann establishes the assumption in question as an axiom\EDNote{fn75}{486}{*)}{see Gött. Nachr. 1868, p.~198.}.

To be able to execute determinations of measure within the $n$-times extended space, Riemann establishes as the most obvious assumption that every line, thus every simply extended manifold, is measurable by every other\EDNote{fn76}{486}{**)}{see Riemann's ges. Werke, 1st ed., pp.~259 ff.}. To execute the measurement in actuality, it is then necessary to have an expression for the arc element
\Folio{487}{Chapter 22}{lie-III-later}{\PrintNumber{487}{487}}, thus an expression for the length of the infinitely small piece of line between two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$. He assumes that this arc element is a homogeneous function of the first degree of $dx_1 \ldots dx_n$ which remains unchanged as soon as all $dx_\nu$ change sign and which in addition still depends on $x_1 \ldots x_n$.

The task now is to determine more closely the form of the arc element. For this purpose Riemann assumes without a word of justification that any two points in $R_n$ that are not infinitely neighbouring also have a definite distance from one another. He simply presupposes the existence of a function:
\[
\Omega(x_1 \ldots x_n; \; x_1^0 \ldots x_n^0)
\]
which has the same value for all points $x_1 \ldots x_n$ which “are at equal distance” from the point $x_1^0 \ldots x_n^0$. It cannot be discerned whether Riemann wished thereby to make a new assumption or whether he means that from the existence of an arc element of the nature stated there follows the existence of such a function $\Omega$. The latter is in any case not immediately clear, for it is certain that the existence of such a function $\Omega$ follows from the existence of an arc element only if by the arc element a shortest line is at the same time determined between each two points. It would therefore first have to be proved that the existence of such shortest lines follows from the assumptions made earlier concerning the arc element.

\medskip

One can verify directly that the existence of an arc element:
\[
\omega(x_1 \ldots x_n; \; dx_1 \ldots dx_n),
\]
which is an \textit{arbitrary} homogeneous function of the first degree of $dx_1 \ldots dx_n$ does not always entail the existence of a distance function:
\[
\Omega(x_1 \ldots x_n; \; y_1 \ldots y_n)
\]
of two points finitely distant from one another.

Namely, let $\Gamma$ be the largest continuous group of real point transformations of $R_n$ under which the arc element $\omega(x, dx)$ remains invariant. Then we can evidently also express the existence of this arc element by saying that the two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ have with respect to $\Gamma$ the invariant $\omega(x, dx)$. At the same time the existence of a distance function $\Omega(x, y)$ would amount to saying that the two points $x_\nu$ and $y_\nu$ finitely distant from one another had with respect to the group $\Gamma$ the invariant $\Omega(x, y)$.

Now, however, for a group the two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ may very well have an invariant of the form $\omega(x, dx)$
\Folio{488}{Chapter 22}{lie-III-later}{\PrintNumber{488}{488}}without the two points $x_\nu$ and $y_\nu$ having an invariant. This is already shown by the group:
\[
q, \quad xq + r, \quad x^2 q + 2xr, \quad x^3 q + 3x^2 r, \quad p, \quad xp - zr
\]
of $R_3$ mentioned on \mbox{\Go{lie-tg-III-en-S-457}{p.~457}}. For under it the two infinitely neighbouring points $x, y, z$ and $x + dx,\allowbreak{} y + dy,\allowbreak{} z + dz$ have the invariant $dy - z\,dx$, whereas two points finitely distant from one another have no invariant.

\medskip

It is, to be sure, conceivable that matters stand differently if one adds with Riemann the assumption that the arc element $\omega(x, dx)$ does not change its value when all $dx_\nu$ change sign. In this case nothing can be concluded from the example just cited, since the invariant $dz - y\,dx$ does not fulfil Riemann's requirement. We will, however, leave aside the question thereby suggested.

\medskip

We continue our account of Riemann's train of thought.

Riemann assumes, therefore, that there is a function
\[
\Omega(x_1 \ldots x_n; \; x_1^0 \ldots x_n^0)
\]
which has the same value for all points at equal distance from $x_1^0 \ldots x_n^0$. As it seems, the general concept of a distance function in the $n$-times extended space appears here for the first time.

Of the function $\Omega$, Riemann assumes that as a function of $x_1 \ldots x_n$ in the neighbourhood of the system of values $x_1^0 \ldots x_n^0$ it increases in all directions and thus has a minimum for $x_\nu = x_\nu^0$. Further he assumes that its first and second differential quotients are all finite for $x_\nu = x^{\nu 0}$. Under these assumptions the first differential of $\Omega$ must vanish for $x_\nu = x_\nu^0$, and the second:
\[
d^2\Omega = \sum_{\mu\nu}^{1 \ldots n} \frac{\partial^2\Omega}{\partial x_\mu \partial x_\nu}\, dx_\mu\, dx_\nu
\]
must not become negative after the substitution $x_\nu = x_\nu^0$ for any system of values $dx_1 \ldots dx_n$.

Riemann restricts himself to considering the case where the differential $d^2\Omega$ for $x_\nu = x_\nu^0$ passes into a constantly positive quadratic form of $dx_1 \ldots dx_n$. The square of the arc element $ds$ belonging to the point $x_1^0 \ldots x_n^0$ can then differ from the expression
\[
\sum_{\mu\nu}^{1 \ldots n} \left[ \frac{\partial^2\Omega}{\partial x_\mu \partial x_\nu} \right]_{x=x^0} dx_\mu\, dx_\nu
\]
\Folio{489}{Chapter 22}{lie-III-later}{\PrintNumber{489}{489}}only by a constant factor depending on $x_1^0 \ldots x_n^0$, and accordingly the arc element at an arbitrary point $x_1 \ldots x_n$ is determined by an equation of the form:
\hypertarget{lie-tg-III-en-Kap-22-Eq-5}{}
\begin{equation}
ds^2 = \sum_{\mu\nu}^{1\ldots n} \alpha_{\mu\nu}(x_1 \ldots x_n)\, dx_\mu dx_\nu \tag{5}
\end{equation}
where the $\alpha_{\mu\nu}$ are real functions whose determinant does not vanish identically, and where the right-hand side for general values of $x_1 \ldots x_n$ is a constantly positive function of $dx_1 \ldots dx_n$.

We have reproduced this derivation of the expression for the arc element in such detail because it is of particular interest especially on account of the introduction of the distance function.

The expression found for the arc element permits the calculus of variations to be applied, and it follows that between each two points lying within a certain region one and only one shortest line is possible which belongs wholly to this region. Moreover it is clear that through each point $x_1 \ldots x_n$ there passes only one shortest line containing a given line element $dx_1 : \cdots : dx_n$ through the point.

Riemann now considers at an arbitrary point $x_1 \ldots x_n$ an arbitrary $M_2$-element passing through it, and supposes through each of the $\infty^1$ line elements of this $M_2$-element the shortest line passing through it drawn. The twice extended manifold thus arising is uniquely determined by the selected $M_2$-element and its Gaussian measure of curvature has at the point $x_1 \ldots x_n$ an entirely definite value. Riemann designates the value of this Gaussian measure of curvature, which depends only on the form (5) of the assumed arc element, as the measure of the curvature which the $n$-times extended space with the arc element (5) has at the point $x_1 \ldots x_n$ in the direction of the selected $M_2$-element. He asserts moreover that, conversely, the arc element (5) of an $n$-times extended space is in general completely determined as soon as the measure of curvature at every point in the directions of $\frac{1}{2} n(n - 1)$ $M_2$-elements in general mutual position is given.

Among the $n$-times extended manifolds which have an arc element of the above form (5), Riemann considers in particular all those for which the measure of curvature is constant everywhere, thus having the same value at all points in all $M_2$-elements passing through them. He says about them the following:

“The common character of these manifolds, whose
\Folio{490}{Chapter 22}{lie-III-later}{\PrintNumber{490}{490}}measure of curvature is constant, can also be expressed by saying that figures in them can be moved without stretching\EDNote{fn77}{490}{*)}{Here Riemann should really already have added the word “arbitrarily”.}. For evidently the figures in them could not be arbitrarily displaceable and rotatable if at each point in all directions the measure of curvature were not the same. On the other hand, however, by the measure of curvature the metric relations of the manifold are completely determined; therefore about one point in all directions the metric relations are exactly the same as about another, and thus from it the same constructions can be executed. Consequently in the manifolds with constant measure of curvature figures can be given any arbitrary position.”

In these words it is stated that the requirement that the measure of curvature be constant everywhere is equivalent to certain requirements concerning the mobility of figures. If we give precedence to the latter requirements, we can reproduce Riemann's train of thought somewhat more precisely, though not wholly precisely, as follows:

\textit{Among the manifolds whose arc element has form (5), Riemann seeks all those in which the figures can be given any arbitrary position, that is, in which the figures can be displaced and rotated arbitrarily without undergoing stretching. He arrives at the result that the manifolds whose measure of curvature is constant everywhere are the only ones in which the figures are movable in this manner.}

What then is to be understood by saying that the figures can be given every arbitrary position or that they are to be arbitrarily displaceable and rotatable without stretching?

First we wish to establish what it means that figures are to be movable at all without stretching.

When Riemann speaks of a movement of figures, he undoubtedly conceives this movement as continuous; this is shown in particular by the words “displaceable” and “rotatable” which he uses. But every continuous movement entails continuous changes of the coordinates of the points moved and therefore yields a continuous family of $\infty^1$ real transformations:
\hypertarget{lie-tg-III-en-Kap-22-Eq-6}{}
\begin{equation}
x'_\nu = f_\nu(x_1 \ldots x_n;\; t) \range{\nu = 1 \ldots n} \tag{6}
\end{equation}
\Folio{491}{Chapter 22}{lie-III-later}{\PrintNumber{491}{491}}of the manifold $x_1 \ldots x_n$, and indeed a family in which the identity transformation is contained (cf. \mbox{\Go{lie-tg-III-en-S-440}{p.~440}}). If the figures are not to undergo stretching during this movement, then the length of every line must remain unchanged, in other words, the $\infty^1$ transformations (6) must leave the arc element (5) invariant. Conversely it is evident that every family (6) of $\infty^1$ transformations leaving the arc element (5) invariant, and to which the identity transformation belongs, represents a continuous movement in which the figures undergo no stretching. Accordingly the requirement that movement of figures without stretching be possible at all amounts to requiring that there exist at least one continuous family (6) of $\infty^1$ transformations which leaves the arc element (5) invariant and contains the identity transformation.

Now the totality of all real transformations under which the arc element (5) remains invariant certainly forms a group $\mathfrak{G}$, and this group $\mathfrak{G}$ always contains a certain continuous subgroup $G$ which is contained in no larger continuous subgroup of $\mathfrak{G}$. If then (6) is any family of $\infty^1$ real transformations containing the identity transformation and belonging to the group $G$, then this family evidently determines a continuous movement in which no stretching of the figures occurs. If conversely (6) is a continuous movement during which no stretching occurs, then the family (6) evidently belongs to the group $G$. From this it follows that $G$ is completely determined by the totality of all movements in which the figures undergo no stretching. At the same time it is clear that the transformations of $G$ determine the totality of all positions which one can give the figures by continuous movements without stretching.

But what then does it mean when Riemann requires that the figures be \textit{arbitrarily displaceable and rotatable} without stretching?

Evidently the word “arbitrarily” is far too indefinite for one to draw any conclusions from it. One is thus dependent upon conjectures.

We believe that Riemann conceived the \textit{arbitrary displaceability} of figures in such a way that with the movements which a figure can execute without undergoing stretching, an arbitrarily selected point of the figure can pass into every other point of space. Under this interpretation the requirement of arbitrary displaceability evidently amounts to requiring that the group $G$ defined above be \textit{transitive}.

On the other hand, by rotations Riemann can in any case understand only such
\Folio{492}{Chapter 22}{lie-III-later}{\PrintNumber{492}{492}}movements as are still possible after an arbitrary point is kept fixed. We now understand the requirement of \textit{arbitrary rotatability} of the figures to mean that the most general movement without stretching still possible after keeping fixed the origin of coordinates should depend on as many parameters as \textit{is compatible with the invariance of the expression:}
\[
\sum_{\mu\nu}^{1\ldots n} \alpha_{\mu\nu}(0 \ldots 0)\, dx_\mu dx_\nu
\]
thus that the transitive group $G$ is to contain as many parameters as possible.

To account for the scope of this requirement, we must investigate what movements without stretching are still possible after keeping fixed a real point in general position.

For the sake of simplicity we assume that the origin of coordinates is a point in general position, and moreover we imagine the arc element brought by a real linear homogeneous transformation of the $x$ into such a form that for:
\[
x_1 = x_2 = \cdots = x_n = 0
\]
it takes the value:
\hypertarget{lie-tg-III-en-Kap-22-Eq-7}{}
\begin{equation}
dx_1^2 + dx_2^2 + \cdots + dx_n^2 \tag{7}
\end{equation}
. Every movement without stretching which might still be possible after the origin of coordinates is kept fixed is then represented by a transformation of the form:
\hypertarget{lie-tg-III-en-Kap-22-Eq-8}{}
\begin{equation}
x'_k = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu + \cdots \range{k = 1 \ldots n} \tag{8}
\end{equation}
under which the arc element (5) remains invariant. Here the determinant of the $\alpha_{k\nu}$ must not vanish, and the omitted terms are of second and higher order in the $x$.

Under the assumptions made it is clear that the reduced transformation belonging to (8):
\hypertarget{lie-tg-III-en-Kap-22-Eq-9}{}
\begin{equation}
x'_k = \sum_{1}^{n}{}^{\nu} \alpha_{k\nu} x_\nu \range{k = 1 \ldots n} \tag{9}
\end{equation}
must leave the differential expression (7) invariant. It is further easy to see that transformation (8) is completely determined as soon as one knows the corresponding reduced transformation (9). For the reduced transformation (9) indicates how the $\infty^{n-1}$ line elements through the origin of coordinates are transformed. Now
\Folio{493}{Chapter 22}{lie-III-later}{\PrintNumber{493}{493}}through each line element $dx_1 : \cdots : dx_n$ of the origin of coordinates there passes only one shortest line, and every point $x_1 \ldots x_n$ of this shortest line is completely determined when, besides the line element in question, one knows its distance $r$ from the origin of coordinates. If therefore one knows that under the transformation (8), leaving the arc element (5) invariant, the line element $dx_1 : \cdots : dx_n$ passes into the line element $dx_1' : \cdots : dx_n'$, then at the same time the new position $x_1' \ldots x_n'$ which the point $x_1 \ldots x_n$ takes under the transformation (8) is also determined. For $x_1' \ldots x_n'$ is evidently the point which lies on the shortest line through the line element $dx_1' : \cdots : dx_n'$ at the distance $r$ from the origin of coordinates.

From this we see that every movement without stretching still possible after the origin of coordinates is kept fixed is completely determined by the manner in which it moves the $\infty^{n-1}$ line elements through the origin of coordinates. If therefore we require that the most general movement without stretching still possible after keeping fixed the origin of coordinates depend on as many parameters as possible, this amounts to requiring that in the group $G$, after the origin of coordinates is kept fixed, the line elements through this point be transformed by a projective group with the greatest possible number of terms.

Summarising the results obtained, we can say: \textit{When Riemann requires the existence of a constantly positive arc element of form (5) and that the figures of the space $x_1 \ldots x_n$ be arbitrarily displaceable and rotatable without stretching, he is thereby requiring exactly the same thing as if one required that the arc element (5) remain invariant under a continuous group $G$ which is firstly transitive and secondly transforms in the most general manner possible the $\infty^{n-1}$ real line elements through every fixed real point in general position} (cf. \mbox{\Go{lie-tg-III-en-S-355}{p.~355}} f.).

If we now combine the developments on \mbox{\Go{lie-tg-III-en-S-353}{p.~353}} f. with those on \mbox{\Go{lie-tg-III-en-S-385}{p.~385}} ff., we immediately recognise that every real group $G$ of the nature required here can be transferred by a real point transformation either into the group of Euclidean movements of $R_n$ or into one of the two groups of non-Euclidean movements. The requirements Riemann poses concerning the mobility of figures, together with the requirement of an arc element, therefore suffice to characterise these three groups of movements.

We first interpose a few more remarks on the solution Riemann himself gives to his problem.

\Folio{494}{Chapter 22}{lie-III-later}{\PrintNumber{494}{494}}
Riemann says: “Evidently the figures could not be arbitrarily displaceable and rotatable if the measure of curvature were not the same at each point in all directions.” From the constancy of the measure of curvature he now concludes that the metric relations about every point in all directions are exactly the same as those about every other, and from this again it follows that the figures are arbitrarily displaceable and rotatable without stretching in the manner described above.

Now the requirement that the measure of curvature be constant at all points in all directions of the $M_2$-elements passing through them is evidently necessary if the group $G$ is to be transitive and if moreover it is to be such that after keeping fixed a real point in general position every real $M_2$-element through the point can still pass into every other. If conversely the group $G$ is such that after keeping fixed a real point in general position every real $M_2$-element can still pass into every other, it follows easily that the group is transitive and that the measure of curvature has the same value at all points in all $M_2$-elements passing through them. But from this according to Riemann it follows that the figures are arbitrarily displaceable and rotatable without stretching, and this in turn amounts to saying that under $G$, after keeping fixed a real point in general position, the line elements through the point are transformed in the most general manner possible.

From Riemann's developments, therefore, the proposition follows:

\textit{If $G$ is the largest real continuous group leaving invariant a constantly positive differential expression of form (5), and if this group is such that when a real point in general position is kept fixed, every real $M_2$-element through the point can pass into every other, then it transforms the $\infty^{n-1}$ line elements through this point in the most general manner possible.}

Riemann assumes that the square of the arc element is a constantly positive differential expression of second degree and adds the requirement that the figures be arbitrarily displaceable and rotatable without undergoing stretching. This latter requirement, if interpreted as we have done, is equivalent to requiring that the differential expression in question admit a continuous real group $G$ which is transitive and transforms in the most general manner possible the real line elements through every fixed real point in general position.

It is clear that under these assumptions the real group $G$
\Folio{495}{Chapter 22}{lie-III-later}{\PrintNumber{495}{495}}possesses free mobility in the infinitesimal at every real point in general position. On the other hand, we have proved in §\mbox{\Go{lie-tg-III-en-Par-97}{§~97}}---99 that every real group $\mathfrak{G}$ of $R_n (n > 2)$ which possesses free mobility in the infinitesimal at a real point in general position can be transferred by a real point transformation either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements. Accordingly Riemann's two requirements, existence of a quadratic constantly positive arc element and arbitrary displaceability and rotatability of figures, suffice to characterise Euclidean and non-Euclidean movements, provided one interprets arbitrary displaceability and rotatability in the manner done above. But we see at the same time \textit{that the requirement of free mobility in the infinitesimal together with the requirement that the movements form a group completely replaces these two apparently more extensive requirements of Riemann.}

We will now further show that one can conclude directly from the requirement of free mobility in the infinitesimal that there exists a constantly positive quadratic arc element, without relying on the developments of §\mbox{\Go{lie-tg-III-en-Par-97}{§~97}}---99.

First, one can show in an essentially simpler way than at that time that every real \textit{projective} group which possesses free mobility in the infinitesimal at all real points of space coincides with the real projective group of an imaginary surface of second degree whose equation is real.

We prove this for the plane as in \mbox{\Go{lie-tg-III-en-Par-97}{§~97}}. To prove it in general, we assume that it is proved in the space of $n - 1 \geqq 2$ dimensions
and then prove that the proposition is valid also in the space of $n$ dimensions.

For if the proposition is proved for the space of $n - 1$ dimensions, it follows at once that every real projective group $\gamma$ of $R_n$ which possesses free mobility in the infinitesimal in the neighbourhood of a point in general position has $\frac{1}{2} n(n + 1)$ parameters and can be brought by a real projective transformation into the form:
\begin{gather*}
p_\mu + \sum_{jk}^{1 \ldots n} \alpha_{\mu j k} x_j p_k + \sum_{\tau}^{1 \ldots n} \beta_{\mu\tau} x_\tau U \\
x_\mu p_\nu - x_\nu p_\mu + \sum_{\tau}^{1 \ldots n} \gamma_{\mu\nu\tau} x_\tau U \\
{\scriptstyle (\mu, \nu = 1 \ldots n;\; \gamma_{\mu\nu\tau} + \gamma_{\nu\mu\tau} = 0)}
\end{gather*}
. But from this it follows by calculations differing hardly at all from those on \mbox{\Go{lie-tg-III-en-S-290}{p.~290}} ff. that $\gamma$ can take by a real projective transformation the form:
\Folio{496}{Chapter 22}{lie-III-later}{\PrintNumber{496}{496}}\[
p_\mu + c x_\mu U, \quad x_\mu p_\nu - x_\nu p_\mu \range{\mu, \nu = 1 \ldots n}
\]
. Now if $\gamma$ in particular is to possess free mobility in the infinitesimal at all real points of space, then $c$ must be positive. Consequently $\gamma$ in this case, upon a suitable choice of the variables, consists of all real projective transformations which leave the manifold:
\[
x_1^2 + \cdots + x_n^2 + 1 = 0
\]
invariant.

This directly proves that our proposition holds for $R_n$ if it holds for $R_{n-1}$, and since it is correct in the plane, it is proved generally.

Let us now consider any group $G$ of $R_n$ which possesses free mobility in the infinitesimal in the neighbourhood of a real point in general position. Then it follows in the same manner as on \mbox{\Go{lie-tg-III-en-S-482}{p.~482}} ff. that $G$ is transitive and $\frac{1}{2} n(n + 1)$-term and that it can be brought by a real transformation into the form:
\[
p_\nu + \cdots, \quad x_\mu p_\nu - x_\nu p_\mu + \cdots \range{\mu, \nu = 1 \ldots n}
\]
\relax

From this it follows that when the origin of coordinates is kept fixed, the differentials $dx_1 \ldots dx_n$ are transformed in such a way that the differential expression:
\hypertarget{lie-tg-III-en-Kap-22-Eq-10}{}
\begin{equation}\tag{10}
dx_1^2 + \cdots + dx_n^2
\end{equation}
remains invariant. Now since the origin of coordinates is a point in general position and since our group is transitive, we thereby obtain for each point in general position such a differential expression associated to it, and indeed we find the differential expression belonging to the point $x_1^0 \ldots x_n^0$ if we execute on the expression (10) any transformation
\[
x_\nu' = f_\nu(x_1 \ldots x_n) \range{\nu = 1 \ldots n}
\]
which transfers the origin of coordinates into the point $x_1^0 \ldots x_n^0$, and if we afterwards make in the coefficients of the expression thus obtained the substitution $x_\nu' = x_\nu^0$.

The differential expressions associated in this manner to the points of space are interchanged with one another under the transformations of our group in exactly the same way as the points themselves, and from this it in turn follows that our group leaves invariant a certain differential expression of the form:
\[
\sum_{k\nu}^{1 \ldots n} \alpha_{k\nu}(x_1 \ldots x_n)\, dx_k\, dx_\nu
\]
which at the origin of coordinates takes the form (10) and therefore for real points $x_1 \ldots x_n$ in general position passes into a constantly positive quadratic form of $dx_1 \ldots dx_n$.

This proves without using \mbox{\Go{lie-tg-III-en-Thm-42}{Theorem~42}}, \mbox{\Go{lie-tg-III-en-S-481}{p.~481}}, that every real group which possesses free mobility in the infinitesimal at a real point in general position leaves invariant a constantly positive
\Folio{497}{Chapter 22}{lie-III-later}{\PrintNumber{497}{497}}differential expression of second degree. Thus it is shown that with the aid of the axiom of free mobility in the infinitesimal one can deduce Riemann's axiom concerning the arc element without actually setting up the groups that possess free mobility in the infinitesimal\EDNote{fn78}{497}{*)}{Lie had already pointed this out in 1890 in the Leipziger Berichten (see there p.~292, note).}.

Finally we wish to go in a few words into a passage of Riemann's trial lecture which appears unintelligible to us in its present formulation. We mean the passage on p.~265 of his collected works (1st ed.), where Riemann applies to space his investigations on the determination of the metric relations of an $n$-times extended magnitude.

The “firstly” in the words “They can firstly, etc.” is what first causes difficulties. This “firstly” points to a following “secondly”, which duly comes in the words “If however one assumes secondly, etc.” But this “secondly” does not correspond to the “firstly” at all. For whereas under “firstly” are given the conditions which are necessary and sufficient for determining the metric relations of (Euclidean) space when certain assumptions are made, under “secondly” Riemann does not give, as one should actually expect, a different formulation of these conditions, but introduces completely new assumptions. The words “If however one assumes secondly, etc.” accordingly correspond not to the “firstly” but to the words “if independence of the lines from position \ldots\ is presupposed”. From this one sees that the “firstly” has nothing at all to do with the “secondly”, and that at bottom it is entirely superfluous. Indeed, the whole passage becomes fairly clear\EDNote{fn79}{497}{**)}{Of course it would still remain to establish what the words “Finally one might thirdly, etc.” mean, and in this we have not succeeded. Incidentally there are also other passages in Riemann's lecture which appear at the least unintelligible to us.}, if one omits the firstly,
does not begin a new paragraph between the words “is presupposed” and “They can be so expressed, etc.”, and finally adds, as indicated above, the word “Euclidean”.

According to a communication for which we are indebted to the kindness of Mr~\name{H. Weber}, the editor of Riemann's works, there is no doubt that Riemann really wrote the “firstly”; the possibility of another reading is thus excluded. In consequence there will probably be nothing left but to assume that in any case a stylistic oversight of Riemann is present here.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{498}{Chapter 23}{lie-III-later}{\PrintNumber{498}{498}}
\LieKapitel{lie-tg-III-en}{23}{Second Solution of the Riemann-Helmholtz Problem}{Chapter 23. Second Solution of the Riemann-Helmholtz Problem}

We recall first of all the remarks made in the introduction to the previous chapter (see \mbox{\Go{lie-tg-III-en-S-471}{p.~471}} f.). We retain here too the standpoint adopted there; thus we again ask for properties common to the group of Euclidean movements and the two groups of non-Euclidean movements by which these three groups are distinguished among all continuous groups with transformations inverse by pairs. But whereas the characteristic properties considered in the previous chapter refer solely to infinitely neighbouring points, we will now use only properties concerning the mutual behaviour of points finitely distant from one another.

In Riemann the distinction between axioms referring to infinitely neighbouring points and those referring to points finitely distant from one another is not yet made. The axioms used by Riemann, which admittedly are not formulated explicitly by him, or in any case not precisely and clearly, refer in part to one and in part to the other kind of points. Riemann's requirement concerning the existence of an arc element refers to infinitely neighbouring points. But as we already emphasised on \mbox{\Go{lie-tg-III-en-S-487}{p.~487}} f., the existence of a distance function of two points finitely distant from one another does not yet follow from the existence of an arc element so long as one knows nothing more precise about the nature of the arc element. Nevertheless Riemann assumes also, without more precise justification, the existence of such a distance function, and this is an assumption which refers to points finitely distant from one another. Finally Riemann's requirements concerning the mobility of figures without stretching, admittedly expressed very indefinitely, evidently also refer to points finitely distant from one another. But owing to the particular nature of the arc element which Riemann derives from the distance function assumed by him, they are applicable straightaway to infinitely neighbouring points (cf. \mbox{\Go{lie-tg-III-en-S-490}{p.~490}} ff.).

The axioms of Mr~von Helmholtz refer in the formulation which he gave them at the beginning of his work to points finitely distant from one another. But he applies them not only to such points but also to infinitely neighbouring ones, a procedure whose inadmissibility we have sufficiently demonstrated in \mbox{\Go{lie-tg-III-en-Kap-21}{Chapter~21}}.

\Folio{499}{Chapter 23}{lie-III-later}{\PrintNumber{499}{499}}
The essential difference between the two kinds of axioms, those relating to points at finite distance and those relating to infinitely neighbouring points, comes to clear expression for the first time in our exposition. Riemann does indeed give indications which can lead to the supposition that he had similar thoughts, but his expressions\EDNote{fn80}{499}{*)}{See his collected works, 1st ed., p.~267.} are of much too general a nature for one to decide what he meant.

Our so-called \textit{first} solution of the Riemann-Helmholtz problem concerns only infinitely neighbouring points. Expressed more precisely, it settles the problem of determining all groups defined by certain properties in the infinitesimal. It must indeed be conceded that the requirement that the movements form a group refers to points finitely distant from one another, but such a requirement cannot be avoided at all, since in considering movements finite changes of position are necessarily in question.

Our \textit{second} solution treats a problem which refers only to points finitely distant from one another. The concept of infinitely neighbouring points enters only insofar as we require that separate points also remain separate, so that two points finitely distant from one another remain finitely distant from one another under all movements and never pass into infinitely neighbouring points\EDNote{fn81}{499}{**)}{The solution of the Riemann-Helmholtz problem which we gave in \mbox{\Go{lie-tg-III-en-Kap-21}{Chapter~21}} on the basis of Helmholtz's axioms has the same character.}.

If in the Riemann-Helmholtz problem one takes as a basis axioms referring to points finitely distant from one another, the solution is incomparably more difficult than when one uses axioms about infinitely neighbouring points. For this reason our \textit{first} solution (see \mbox{\Go{lie-tg-III-en-Kap-22}{Chap.~22}}) is definitively complete also for the space of $n$ dimensions, \textit{whereas our second solution}, which is explained in the present chapter, \textit{definitively settles, at least in a certain sense, only the admittedly most important case of space of three dimensions.} For the space of $n$ dimensions we merely show that it suffices to set up certain axioms referring to points \textit{finitely distant from one another} and that in any case require less than Helmholtz's. We do not, however, assert that
\Folio{500}{Chapter 23}{lie-III-later}{\PrintNumber{500}{500}}these axioms for $n > 3$ contain no superfluous elements; indeed we consider it probable that they do contain some.

In \mbox{\Go{lie-tg-III-en-Par-101}{§~101}} we first develop a general proposition concerning groups for which two points have an invariant. In \mbox{\Go{lie-tg-III-en-Par-102}{§~102}} we then treat the space of three dimensions, for which the proposition proved in \mbox{\Go{lie-tg-III-en-Par-101}{§~101}} will be of some use to us. Finally in \mbox{\Go{lie-tg-III-en-Par-103}{§~103}} we settle the case of a space of four dimensions and in conclusion indicate how one reaches the goal in spaces of more than four dimensions.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{101}

In discussing Helmholtz's work we already mentioned that one must be extremely cautious if one wishes to conclude, from the way in which points finitely distant from one another behave under a group, how infinitely neighbouring points behave. This does not mean, however, that one cannot draw any conclusions about the behaviour of the latter from that of the former. For in any case there holds

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{44} \gesperrt{\textit{If for a continuous group of $n$-times extended space generated by infinitesimal transformations two points $x_1 \ldots x_n$ and $y_1 \ldots y_n$ finitely distant from one another have an invariant, then two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ have \textup{at least one} invariant with respect to the group, or expressed more precisely: the group leaves at least one expression of the form:}}
\[
J(x_1 \ldots x_n,\; dx_1 \ldots dx_n)
\]
\gesperrt{\textit{invariant.}}

For simplicity we first prove this theorem for finite continuous groups.

Let
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
be an arbitrary $r$-term group and let
\[
Y_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(y_1 \ldots y_n) \frac{\partial f}{\partial y_\nu}
\]
be put. If then the two points $x_\nu$ and $y_\nu$ are to have an invariant $\Omega(x, y)$, it is necessary and sufficient that the $r$ equations:
\Folio{501}{Chapter 23}{lie-III-later}{\PrintNumber{501}{501}}
\hypertarget{lie-tg-III-en-Kap-23-Eq-1}{}
\begin{equation}
X_k f + Y_k f = 0 \range{k = 1 \ldots r} \tag{1}
\end{equation}
in the $2n$ variables $x_\nu$ and $y_\nu$ have a solution in common, or, what comes to the same thing, that all $2n$-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-23-Eq-2}{}
\begin{equation}
\begin{vmatrix}
\xi_{k1}(x) \ldots \xi_{kn}(x) \quad \xi_{k1}(y) \ldots \xi_{kn}(y) \\
{\scriptstyle (k = 1,\; 2 \ldots r)}
\end{vmatrix} \tag{2}
\end{equation}
vanish identically.

Now if this condition is fulfilled and we put $y_\nu = x_\nu + dx_\nu$, it follows at once that all $2n$-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-23-Eq-2p}{}
\begin{equation}
\begin{vmatrix}
\xi_{k1}(x) \ldots \xi_{kn}(x) \quad d\xi_{k1}(x) \ldots d\xi_{kn}(x) \\
{\scriptstyle (k = 1 \ldots r)}
\end{vmatrix} \tag{2'}
\end{equation}
likewise vanish identically. Accordingly the group arising from $X_1 f \ldots X_r f$ by prolongation (cf. Vol.~I, pp.~524 ff.):
\[
X_k f + \sum_{1}^{n}{}^{\nu} \left\{ \sum_{1}^{n}{}^{\tau} \frac{\partial \xi_{k\nu}(x)}{\partial x_\tau} x_\tau' \right\} \frac{\partial f}{\partial x_\nu'} \range{k = 1 \ldots r}
\]
in the $2n$ variables $x_\nu, x_\nu'$ is certainly intransitive and leaves at least one function $\omega(x_1 \allowbreak{}\ldots x_n,\; x_1' \allowbreak{}\ldots x_n')$ invariant. Moreover, it is easy to see that this function $\omega$ can always be chosen so that it is not free of all $x'$. For if the $r$ equations (1) have no joint solution free of $y_1 \ldots y_n$, then evidently also the equations:
\hypertarget{lie-tg-III-en-Kap-23-Eq-3}{}
\begin{equation}
X_k f + \sum_{1}^{n}{}^{\nu} \left\{ \sum_{1}^{n}{}^{\tau} \frac{\partial \xi_{k\nu}(x)}{\partial x_\tau} x_\tau' \right\} \frac{\partial f}{\partial x_\nu'} = 0 \range{k = 1 \ldots r} \tag{3}
\end{equation}
have no solution in common free of $x_1' \ldots x_n'$. If on the other hand equations (1) have the solution $\Omega(x_1 \allowbreak{}\ldots x_n)$ free of all $y$ in common, then they likewise have the solution $\Omega(y_1 \allowbreak{}\ldots y_n)$ free of all $x$, and then evidently the expression:
\[
\sum_{1}^{n}{}^{\tau} \frac{\partial \Omega(x_1 \ldots x_n)}{\partial x_\tau} x_\tau'
\]
is a joint solution of equations (3) not free of all $x'$.

From this it follows that the two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ always have an invariant with respect to the group $X_1 f \ldots X_r f$ as soon as the two points $x_\nu$ and $y_\nu$ have one, and thus the correctness of our \mbox{\Go{lie-tg-III-en-Thm-44}{Theorem~44}} is proved for all finite continuous groups.

\Folio{502}{Chapter 23}{lie-III-later}{\PrintNumber{502}{502}}
Hitherto we have restricted ourselves in the proof of \mbox{\Go{lie-tg-III-en-Thm-44}{Theorem~44}} to finite continuous groups, but it is not difficult to see that our proof is applicable in general to all finite or infinite continuous groups generated by infinitesimal transformations.

For if $Xf$ is the general infinitesimal transformation of a group and $Yf$ has the same meaning as above, then the two points $x_\nu$ and $y_\nu$ have an invariant with respect to this group if and only if the totality of all equations:
\[
Xf + Yf = 0
\]
contains no more than $2n - 1$ mutually independent equations. But if this condition is fulfilled, the totality of all equations:
\[
Xf + \sum_{1}^{n}{}^{\nu} \left\{ \sum_{1}^{n}{}^{\tau} \frac{\partial \xi_\nu(x)}{\partial x_\tau} x_\tau' \right\} \frac{\partial f}{\partial x_\nu'} = 0
\]
also contains at most $2n - 1$ mutually independent equations, and consequently the two points $x_\nu$ and $x_\nu + dx_\nu$ certainly have an invariant.

Thus our theorem is proved generally.

If one knows already that the two points $x_\nu$ and $y_\nu$ finitely distant from one another have the invariant $\Omega(x, y)$ under a given continuous group, the question arises whether one cannot deduce from $\Omega$ an invariant of the two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$, for it follows from \mbox{\Go{lie-tg-III-en-Thm-44}{Theorem~44}} that these two points have an invariant. We will not go further into answering this question and merely mention that one can always give the invariant sought of the points $x_\nu$ and $x_\nu + dx_\nu$ straightaway when the expression $\Omega(x, x + dx)$ can be expanded into an ordinary power series of $dx_1 \ldots dx_n$. For one then obtains the desired invariant by seeking the homogeneous polynomial of lowest degree of $dx_1 \ldots dx_n$ contained in the expansion of $\Omega(x, x + dx)$ in powers of $dx_1 \ldots dx_n$. If, on the other hand, $\Omega(x, x + dx)$ cannot be expanded into an ordinary power series of $dx_1 \ldots dx_n$, then the invariant of $x_\nu$ and $x_\nu + dx_\nu$ cannot be deduced immediately from the expression $\Omega(x, x + dx)$.

It is desirable to possess a simple criterion by which one can recognise whether two infinitely neighbouring points with respect to a
\Folio{503}{Chapter 23}{lie-III-later}{\PrintNumber{503}{503}}group have an invariant or not. For once one is convinced that they have no invariant, it is immediately clear on the basis of \mbox{\Go{lie-tg-III-en-Thm-44}{Theorem~44}} that two points finitely distant from one another too have no invariant. We will therefore show how one arrives at such a criterion.

We consider any finite or infinite continuous group $G$ generated by infinitesimal transformations. Among the infinitesimal transformations of $G$ leaving a point $x_1^0 \ldots x_n^0$ in general position invariant there are a certain number, say exactly $m \leqq n^2$, mutually independent transformations:
\hypertarget{lie-tg-III-en-Kap-23-Eq-4}{}
\begin{equation}
\sum_{\mu\nu}^{1 \ldots n} \alpha_{k\mu\nu} (x_\mu - x_\mu^0) \frac{\partial f}{\partial x_\nu} + \cdots \range{k = 1 \ldots m}, \tag{4}
\end{equation}
which are of first order in the $x_\mu - x_\mu^0$ and from which no transformation of second or higher order in the $x_\mu - x_\mu^0$ can be linearly deduced. The infinitesimal transformations (4) are then evidently of such a nature that the first-order terms in every infinitesimal transformation of $G$ keeping fixed the point $x_1^0 \ldots x_n^0$ can be linearly deduced from the first-order terms of the transformations (4).

It follows from this that the infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-23-Eq-5}{}
\begin{equation}
A_k f = \sum_{\mu\nu}^{1 \ldots n} \alpha_{k\mu\nu} x_\mu' \frac{\partial f}{\partial x_\nu'} \range{k = 1 \ldots m} \tag{5}
\end{equation}
in the variables $x_1' \ldots x_n'$ in turn generate an $m$-term linear homogeneous group which is completely determined by the group $G$ and the point $x_1^0 \ldots x_n^0$. This linear homogeneous group, whose existence in the case of a finite continuous group $G$ is already known to us from Vol.~I, pp.~599 ff., has a very simple meaning: it indicates namely the manner in which the points infinitely neighbouring the point $x_1^0 \ldots x_n^0$:
\[
x_\nu^0 + dx_\nu = x_\nu^0 + x_\nu' dt \range{\nu = 1 \ldots n}
\]
are transformed under the group $G$ as soon as one keeps the point $x_1^0 \ldots x_n^0$ fixed. One recognises this immediately if one reflects that the first-order terms in the infinitesimal transformations (4) are the only ones under which the points infinitely neighbouring $x_1^0 \ldots x_n^0$ are actually transformed\EDNote{fn82}{503}{*)}{Hitherto we have usually regarded $x_1' \ldots x_n'$ as homogeneous coordinates of the $\infty^{n-1}$ line elements through the point $x_1^0 \ldots x_n^0$, yet we have already mentioned the interpretation of group (5) given here (cf. \mbox{\Go{lie-tg-III-en-S-454}{p.~454}}).}.

\Folio{504}{Chapter 23}{lie-III-later}{\PrintNumber{504}{504}}
Now if the two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ under the group $G$ have the invariant $\omega(x_1 \allowbreak{}\ldots x_n,\; dx_1 \allowbreak{}\ldots dx_n)$, it is clear that after keeping fixed the point $x_\nu^0$, the infinitely neighbouring points $x_\nu^0 + dx_\nu$ are transformed in such a way that the expression $\omega(x_1^0 \allowbreak{}\ldots x_n^0,\; dx_1 \allowbreak{}\ldots dx_n)$ remains invariant. In this case, therefore, $\omega(x_1^0 \allowbreak{}\ldots x_n^0,\; x_1' \allowbreak{}\ldots x_n')$ is an invariant of group (5).

If, conversely, group (5) possesses an invariant $\varphi(x_1' \allowbreak{}\ldots x_n')$, it follows from this that two arbitrary infinitely neighbouring points have an invariant under $G$. For if $G$ is intransitive and $\chi(x_1 \ldots x_n)$ is any invariant of $G$, then the expression:
\[
\sum_{1}^{n}{}^{\nu} \frac{\partial \chi(x)}{\partial x_\nu} dx_\nu
\]
is evidently an invariant of the two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$. But if $G$ is transitive, let all the transformations of $G$ be executed on the expression:
\[
\varphi(dx_1 \ldots dx_n)
\]
. One then obtains an entirely definite expression of this kind associated to each point of space, and all these expressions are interchanged with one another under the transformations of $G$, which means simply that there exists an expression invariant under $G$:
\[
\omega(x_1 \ldots x_n,\; dx_1 \ldots dx_n),
\]
so that two arbitrary infinitely neighbouring points have an invariant under $G$ (cf. \mbox{\Go{lie-tg-III-en-S-496}{p.~496}}).

We see from this that two arbitrary infinitely neighbouring points have an invariant under $G$ if and only if the linear homogeneous group (5) defined earlier in the variables $x_1' \ldots x_n'$ possesses an invariant. We state this result as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{23}{1} \textit{If one wishes to decide whether two arbitrary infinitely neighbouring points have an invariant under a continuous group generated by infinitesimal transformations, one need not know the infinitesimal transformations of this group themselves; it suffices to know, of the infinitesimal transformations of the group leaving a point $x_1^0 \ldots x_n^0$ in general position invariant, the terms of first order in the $x_\nu - x_\nu^0$.}

It is particularly important to be able to decide whether two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ possess an invariant $\omega(x, dx)$ which is homogeneous of first order in the $dx_\nu$. If they have
\Folio{505}{Chapter 23}{lie-III-later}{\PrintNumber{505}{505}}namely such an invariant, one can regard it as the arc element of a curve and find by quadrature that every curve has a certain length.

It is not difficult to establish whether or not such an invariant exists. For this purpose one evidently need only establish whether the group (5) possesses an invariant which is homogeneous of first order in the $x_\nu'$. But this is very easy.

If from the infinitesimal transformations (5) the transformation:
\[
Uf = \sum_{1}^{n}{}^{\nu} x_\nu' \frac{\partial f}{\partial x_\nu'}
\]
can be linearly deduced, all possible invariants of (5) are homogeneous of order zero, and there is certainly none that would be homogeneous of first order. If, on the other hand, $Uf$ cannot be linearly deduced from the transformations (5) and the group (5) possesses any invariant at all, then it always has one that is homogeneous of first order; for under the assumptions made the equations:
\hypertarget{lie-tg-III-en-Kap-23-Eq-5p}{}
\begin{equation}
A_k f = \sum_{\mu\nu}^{1 \ldots n} \alpha_{k\mu\nu} x_\mu' \frac{\partial f}{\partial x_\nu'} = 0 \range{k = 1 \ldots m} \tag{5'}
\end{equation}
certainly have a solution in common. Now since the equation $Uf = 0$ is not a consequence of equations (5') and since the $m$ expressions $(A_k U)$ vanish identically, it is clear that the equations:
\[
A_1 f = 0,\; \ldots,\; A_m f = 0,\; Uf = f
\]
likewise have a solution in common.

From this one sees that one cannot conclude with certainty from the existence of an invariant of two points at finite distance that there exists an arc element, \textit{so that to two points finitely distant from one another a distance function may very well belong without the curves having a length.} For if two points finitely distant from one another have an invariant, then it does indeed follow from \mbox{\Go{lie-tg-III-en-Thm-44}{Theorem~44}} that two infinitely neighbouring points $x_\nu$ and $x_\nu + dx_\nu$ have at least one invariant, but the invariants in question can all be homogeneous of order zero in the $dx_\nu$, whereas the curves have a length only when there exists an invariant $\omega(x, dx)$ which is homogeneous of first order in the $dx_\nu$.

An example of this is furnished by the three-term group:
\[
p,\; q,\; xp + yq
\]
\Folio{506}{Chapter 23}{lie-III-later}{\PrintNumber{506}{506}}of the plane. Under it two points finitely distant from one another have one and only one invariant, namely:
\[
\frac{y_2 - y_1}{x_2 - x_1}
\]
and likewise two infinitely neighbouring points have one and only one invariant, namely:
\[
\frac{dy}{dx}.
\]
Thus, although to points finitely distant from one another there belongs a distance function, the curves have no length with respect to this group.

Conversely we saw earlier that from the existence of an invariant $\omega(x, dx)$ which is homogeneous of first order in the $dx$ there by no means follows the existence of a distance function of two points finitely distant from one another (see \mbox{\Go{lie-tg-III-en-S-487}{p.~487}} f.). We can now also express this as follows: \textit{Even if the curves have a length, it need not follow that to two points finitely distant from one another either a distance function or a shortest joining line belongs.}

The preceding considerations concerning the relationships between the invariants of points finitely distant from one another and those of infinitely neighbouring points can still be substantially completed. One can also generalise them by introducing three and more points, including the differentials of second and higher order of the $x_\nu$, and so forth. We reserve the right to go into these questions in detail on another occasion.

We now turn to the actual task of the present chapter, the solution of the Riemann-Helmholtz problem, and indeed, as announced above, we restrict ourselves at first to thrice extended space.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{102}

We assert that the Euclidean and non-Euclidean movements of $R_3$ are completely characterised if one establishes the following axioms:

I) \textit{The $R_3$ is a number manifold.}

II) \textit{The movements of $R_3$ form a real continuous group generated by infinitesimal transformations.}

III) \textit{If one keeps fixed an arbitrary real point $y_1^0, y_2^0, y_3^0$ in general position, then all real points $x_1, x_2, x_3$ into which}
\Folio{507}{Chapter 23}{lie-III-later}{\PrintNumber{507}{507}}\textit{another real point $x_1^0, x_2^0, x_3^0$ can then still pass satisfy a real equation of the form:}
\hypertarget{lie-tg-III-en-Kap-23-Eq-6}{}
\begin{equation}
W(y_1^0, y_2^0, y_3^0;\; x_1^0, x_2^0, x_3^0;\; x_1, x_2, x_3) = 0, \tag{6}
\end{equation}
\textit{which is not fulfilled for $x_1 = y_1^0,\; x_2 = y_2^0,\; x_3 = y_3^0$ and which (in general) represents a real surface passing through the point $x_1^0, x_2^0, x_3^0$.}

IV) \textit{About the point $y_1^0, y_2^0, y_3^0$ a finite thrice extended region can be bounded in such a way that after keeping fixed the point $y_1^0, y_2^0, y_3^0$ every other real point $x_1^0, x_2^0, x_3^0$ of the region can still pass continuously into every real point belonging to the region which satisfies equation} (6) \textit{and which is connected to the point $x_1^0, x_2^0, x_3^0$ by an irreducible continuous succession of points.}

If the words in parentheses are struck out, these axioms certainly suffice. This is shown by the following if everywhere one omits what is in parentheses. If one retains the words in parentheses in axiom III and in what follows, then what follows shows, if we are not mistaken, that the axioms still suffice even then.

By $G$ we will understand an arbitrary finite or infinite continuous group generated by infinitesimal transformations and fulfilling axioms III and IV.

Since equation (6) is fulfilled identically for $x_1 = x_1^0,\; x_2 = x_2^0,\; x_3 = x_3^0$, there always exists among the totality of real points $x_1, x_2, x_3$ which satisfy equation (6) a continuous, nondecomposing family in which the point $x_1^0, x_2^0, x_3^0$ is contained. According to axiom III this family of points (in general) forms a surface passing through the point $x_1^0, x_2^0, x_3^0$, (but it is also conceivable that it shrinks to a curve passing through this point or even to the point itself. Be that as it may,) we will designate it as a \terminology{pseudosphere} belonging to the group $G$, and indeed as a pseudosphere with centre $y_1^0, y_2^0, y_3^0$ (cf. \mbox{\Go{lie-tg-III-en-S-402}{p.~402}}).

Our axiom III now evidently states \textit{that a pseudosphere with centre $y_1^0, y_2^0, y_3^0$ never passes through its centre.} This implies that under all transformations of $G$ two separate points also remain separate, so that two points finitely distant from one another can never pass into two infinitely neighbouring ones (cf. \mbox{\Go{lie-tg-III-en-S-499}{p.~499}}).

But our axiom IV can now be stated thus: about the point $y_1^0, y_2^0, y_3^0$ a finite thrice
\Folio{508}{Chapter 23}{lie-III-later}{\PrintNumber{508}{508}}extended region can be bounded in such a manner that after keeping fixed the point $y_1^0, y_2^0, y_3^0$ every other real point of the region can move within the region quite freely on the pseudosphere passing through it with centre $y_1^0, y_2^0, y_3^0$.

Before proceeding to determine all groups $G$ fulfilling our axioms, we will compare our axioms with those of Helmholtz very briefly.

Mr~von Helmholtz actually requires more in his axioms than we do, even if his monodromy axiom is entirely disregarded. As was shown earlier, from his first three axioms it follows that the movements form a \textit{finite} continuous group generated by infinitesimal transformations. In our axiom II, however, we merely require that they form a continuous group generated by infinitesimal transformations, so we do not exclude from the outset the possibility that the group is \textit{infinite}. On the other hand our axioms III and IV require substantially less than the third Helmholtz axiom.

For whereas Mr~von Helmholtz requires that every point be perfectly freely mobile insofar as it is not constrained by the equations existing between it and the other points moved, we require merely that after keeping fixed \textit{one} point every other point be perfectly freely mobile insofar as it is not constrained by the equation existing between it and the fixed point. We do indeed add the apparently new requirement that a pseudosphere never pass through its centre, but this requirement is nothing more than a precise formulation of what Mr~von Helmholtz also requires implicitly. For he requires in particular that after keeping fixed the point $y_1^0, y_2^0, y_3^0$ every other point can move quite freely on the pseudosphere passing through it with centre $y_1^0, y_2^0, y_3^0$. If now one of the pseudospheres in question passed through its centre, after keeping fixed $y_1^0, y_2^0, y_3^0$ no point $P$ of this pseudosphere could move quite freely on its pseudosphere, for among the nondegenerate transformations of $G$ leaving the point $y_1^0, y_2^0, y_3^0$ at rest there is none which transfers the point $P$ into the invariant point $y_1^0, y_2^0, y_3^0$.

Now to the determination of all groups fulfilling our axioms.

We show first that every such group $G$ \textit{is transitive} and \textit{that two points finitely distant from one another have one and only one invariant under $G$.}

If $G$ were intransitive, it would certainly leave $\infty^1$ real surfaces invariant whose equations we could bring into the form $x_3 = \mathrm{const.}$ by a real point transformation. If now we kept fixed a real point $y_1^0, y_2^0, y_3^0$ in general position, evidently every other point $x_1^0, x_2^0, x_3^0$ could still assume only such positions
as satisfied the equation $x_3 = x_3^0$, and the equation (6) would therefore
\Folio{509}{Chapter 23}{lie-III-later}{\PrintNumber{509}{509}}necessarily have the form $x_3 = x_3^0$. Accordingly the pseudospheres with centre $y_1^0, y_2^0, y_3^0$ would be represented by the equation $x_3 = \mathrm{const.}$, and in consequence one of these pseudospheres would pass through its centre, which is excluded. Thus $G$ cannot be intransitive, but must be \textit{transitive}.

From axiom IV it follows further that after keeping fixed a real point in general position every other real point (in general) can still assume exactly $\infty^2$ distinct positions. It is therefore clear that under $G$ not every pair of points of $R_3$ can pass into every other, but rather a pair of points assumes under $G$ at most $\infty^5$ different positions. If then $Xf$ is an arbitrary infinitesimal transformation of $G$ and $Yf$ has the same meaning as on \mbox{\Go{lie-tg-III-en-S-500}{p.~500}}, among all the equations $Xf + Yf = 0$ there are certainly no more than five mutually independent ones. These equations therefore have at least one solution $\Omega(x_1,\allowbreak{} x_2,\allowbreak{} x_3;\; y_1,\allowbreak{} y_2,\allowbreak{} y_3)$ in common, that is, the two points $x_\nu$ and $y_\nu$ have in any case an invariant under $G$, namely the invariant $\Omega(x, y)$.

From the transitivity of $G$ it now follows immediately that the two points $x_\nu$ and $y_\nu$ have only one invariant under $G$. For if they had two or even three invariants, then every pair of points under $G$ would assume at most $\infty^4$ distinct positions; after keeping fixed one point in general position, therefore, every other point could move at most on a curve, which contradicts axiom IV.

Accordingly $G$ is actually transitive and two points $x_\nu$ and $y_\nu$ finitely distant from one another have under $G$ only the one invariant $\Omega(x, y)$. From this we can conclude that equation (6) can be brought into the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-6p}{}
\begin{equation}
\Omega(x_1, x_2, x_3;\; y_1^0, y_2^0, y_3^0) = \Omega(x_1^0, x_2^0, x_3^0;\; y_1^0, y_2^0, y_3^0) \tag{6'}
\end{equation}
\relax

We now show that our group $G$ is \textit{real-primitive}.

(Since the totality of all pseudospheres with centre $y_1^0, y_2^0, y_3^0$ is represented by \textit{one} equation and since among these pseudospheres there are $\infty^1$ real surfaces, it is clear that only a discrete number of pseudospheres with centre $y_1^0, y_2^0, y_3^0$ can shrink to curves or points.) Since (moreover) none of the pseudospheres with centre $y_1^0, y_2^0, y_3^0$ can pass through its centre, it is evident that when the point $y_1^0, y_2^0, y_3^0$ is kept fixed, no real curve or surface passing through this point can remain at rest, so that $G$ is really real-primitive.

\Folio{510}{Chapter 23}{lie-III-later}{\PrintNumber{510}{510}}
It is now also easy to prove that $G$ is finite, and indeed at most \textit{six-term}.

For first it is certain that to $G$ there belong at least $\infty^2$ distinct pseudospheres. If there were only $\infty^1$ pseudospheres, then through each point would pass only one pseudosphere, and every point would be the centre of the pseudosphere passing through it; but this must not be.

Let further $P_1, P_2, P_3$ and $P$ be any four real points in general mutual position. Since there are $\infty^2$ different pseudospheres, the two pseudospheres passing through $P$ with centres $P_1$ and $P_2$ necessarily intersect in a real curve $C$ through $P$. If now $C$ lay also on the pseudosphere passing through $P$ with centre $P_3$, then all pseudospheres passing through $P$ would intersect in the curve $C$. Thus if one kept fixed $P$, the curve $C$ through $P$ would necessarily remain at rest at the same time. But we have proved this just now to be impossible. It follows therefore that the three pseudospheres passing through $P$ with centres $P_1, P_2$ and $P_3$ have in common only the point $P$ and no real curve passing through this point. If now we keep fixed the three points $P_1, P_2$ and $P_3$, then $P$ can in any case move only on the intersection manifold of the three pseudospheres passing through $P$ with centres $P_1, P_2$ and $P_3$, and since this intersection manifold consists only of the point $P$, $P$ must
remain at rest. In other words, as soon as one keeps fixed three real points in general mutual position, absolutely all points of $R_3$ remain at rest. Since now $G$ is transitive and since after keeping fixed one point every other real point in general position can still describe a surface, keeping fixed three points amounts to at most six conditions. The group $G$ is accordingly finite, and indeed at most six-term.

If we keep fixed a real point $P$ in general position, the projective manifold of the $\infty^2$ real line elements through $P$ is transformed by a real projective group $g$, which evidently is at most three-term. But from our determination of all real projective groups of the plane (see \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} f. and 380 ff.) it follows that every real projective group of the plane having fewer than three parameters leaves at least one real point at rest. Accordingly if $g$ had fewer than three parameters, it would leave at least one real line element through $P$ at rest and it would follow from this that $G$ was real-imprimitive, whereas it must be real-primitive. Thus $g$ is exactly three-term and $G$ consequently is exactly six-term. Hence:

\Folio{511}{Chapter 23}{lie-III-later}{\PrintNumber{511}{511}}
\textit{If a real group $G$ fulfils our axioms III and IV, then it is six-term and real-primitive; further, two points finitely distant from one another have under it only one invariant, and in addition it is such that the $\infty^2$ real line elements through every fixed real point in general position are transformed by a three-term group.}

Before all else we must now establish what different forms the group $g$ defined above can have. We know that $g$ is three-term and that it leaves no real line element invariant. If therefore we relate the $\infty^2$ real line elements through $P$ projectively to the real points of a plane, $g$ is transformed into a three-term real projective group $\mathfrak{g}$ of this plane, and indeed into a group under which no real point remains invariant. But according to \mbox{\Go{lie-tg-III-en-S-106}{p.~106}} and 384, every such group $\mathfrak{g}$ is either the three-term real projective group of a nondegenerate conic section represented by a real equation, or it is similar by a real projective transformation of the plane to the group:
\[
\mathfrak{p},\; \mathfrak{q},\; \mathfrak{y}\mathfrak{p} - \mathfrak{x}\mathfrak{q} + \mathfrak{c}(\mathfrak{x}\mathfrak{p} + \mathfrak{y}\mathfrak{q})
\]
. Accordingly $g$ leaves invariant either a nondegenerate cone of second degree of line elements represented by a real equation, or it leaves invariant a real surface element and within it two complex conjugate line elements.

If the second case occurs, then under $G$ each real point in general position is invariantly linked to a real surface element passing through it, and thus $G$ leaves invariant a real Pfaffian equation, which of course cannot be integrable owing to the primitivity of $G$. If we imagine this equation brought by a real point transformation of $R_3$ into the form $dz - y\,dx = 0$, then $G$ is transformed into a six-term real group $G'$ under which the equation $dz - y\,dx = 0$ remains invariant. Moreover, by a real point transformation under which the Pfaffian equation mentioned remains invariant, we can arrange that the origin of coordinates $x = y = z = 0$ is a point in general position for $G'$ (see Vol.~II, pp.~402 f.).

If we keep fixed the origin of coordinates, the surface element $dz = 0$ remains invariant and in it two complex conjugate line elements, which we can always transfer, by a real transformation under which the origin of coordinates and the equation $dz - y\,dx = 0$ remain invariant, into the line elements:
\hypertarget{lie-tg-III-en-Kap-23-Eq-7}{}
\begin{equation}
dz = dx + i\,dy = 0, \quad dz = dx - i\,dy = 0 \tag{7}
\end{equation}
\Folio{512}{Chapter 23}{lie-III-later}{\PrintNumber{512}{512}}. Now since $G'$ is transitive and since when the origin of coordinates is kept fixed the line elements passing through it are transformed by a three-term group, $G'$ must contain in the neighbourhood of the origin of coordinates three independent infinitesimal transformations of first order in the $x, y, z$, and no transformation of second or higher order. On the other hand, however, we know all infinitesimal transformations that leave the equation $dz - y\,dx = 0$ invariant and that are of first order in the $x, y, z$ (see Volume II, p.~405), and we recognise at once that among these transformations there are just four under which the two line elements (7) remain invariant and from which no transformation of second or higher order can be linearly deduced, namely the four:
\[
yp - xq + \cdots, \quad xp + yq + 2zr + \cdots, \quad zp + \cdots, \quad zq + \cdots,
\]
where the omitted terms in $x, y, z$ are of second and higher order. Bearing in mind that our group $G'$ contains exactly three independent infinitesimal transformations of first order and that these are to leave no real line element through the origin of coordinates at rest, we easily find that the infinitesimal transformations of $G'$ which leave the origin of coordinates at rest have the form:
\[
yp - xq + c(xp + yq + 2zr) + \cdots, \quad zp + \cdots, \quad zq + \cdots.
\]
In addition $G'$ as a transitive group naturally still contains three infinitesimal transformations of order zero of the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-8}{}
\begin{equation}
p + \cdots, \quad q + \cdots, \quad r + \cdots. \tag{8}
\end{equation}

The linear homogeneous group which $G'$ associates to the origin of coordinates (cf. \mbox{\Go{lie-tg-III-en-S-503}{p.~503}}) evidently has the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-9}{}
\begin{equation}
y'p' - x'q' + c(x'p' + y'q' + 2z'r'), \quad z'p', \quad z'q'. \tag{9}
\end{equation}
But now for $G'$ two points finitely distant from one another are to have an invariant, so by \mbox{\Go{lie-tg-III-en-S-502}{p.~502}} ff. the linear homogeneous group (9) must possess an invariant, which evidently only happens when $c$ vanishes. It follows therefore that $G'$ contains besides the transformations (8) three more of the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-10}{}
\begin{equation}
yp - xq + \cdots, \quad zp + \cdots, \quad zq + \cdots \tag{10}
\end{equation}
and that from these six every infinitesimal transformation of $G'$ can be deduced linearly.

We now recall that the infinitesimal transformations of $G$
can also be regarded as infinitesimal contact transformations of the plane $x, z$, and that to each of these infinitesimal
\Folio{513}{Chapter 23}{lie-III-later}{\PrintNumber{513}{513}}contact transformations there belongs a characteristic function by which it is completely determined. In particular, the characteristic functions of the transformations (10) read as follows:
\[
x^2 + y^2 + \cdots,\quad yz + \beta_3(x, y) + \cdots,\quad xz + \alpha_3(x, y) + \cdots,
\]
where $\alpha_3$ and $\beta_3$ are certain homogeneous polynomials of third degree of $x$ and $y$ and where the omitted terms are in each instance of higher grade in $x, y, z$ than those written (see Vol.~II, pp.~526 and 532 f.). But now $G'$ must necessarily also contain the infinitesimal transformation whose characteristic function has the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-11}{}
\begin{equation}
\{yz + \beta_3 + \cdots,\; xz + \alpha_3 + \cdots\} = z^2 + \lambda_2(x, y)z + \lambda_4(x, y) + \cdots \tag{11}
\end{equation}
where by $\lambda_2$ and $\lambda_4$ are understood homogeneous polynomials of second and fourth degree of $x$ and $y$ (loc. cit., pp.~321 and 526 f.). But an infinitesimal transformation whose characteristic function has form (11) would be of second order in $x, y, z$, whereas $G'$ contains no infinitesimal transformations of second order at all. Accordingly we arrive at the result that there is no six-term group $G'$ at all of the nature considered here, so that the second of the two cases distinguished on \mbox{\Go{lie-tg-III-en-S-511}{p.~511}} cannot occur at all.

If one wishes to avoid calculation with characteristic functions, one can proceed also as follows: $G'$ leaves the Pfaffian equation $dz - y\,dx = 0$ invariant and when one keeps fixed a real point in general position, in the real surface element which the equation $dz - y\,dx = 0$ associates to the point, two complex conjugate line elements remain at rest. From this it follows that $G'$, regarded as a group of contact transformations of the plane $x, z$, leaves invariant two complex conjugate ordinary differential equations of the second order. By an (imaginary) contact transformation of the plane we can therefore arrange that the integral curves of one of these differential equations pass into points of the plane. Accordingly we can suppose the variables $x, y, z$ so chosen from the outset that $G'$, regarded as a group of contact transformations of the plane $x, z$, consists entirely of prolonged point transformations and in addition leaves invariant an ordinary differential equation of the second order. Now however we saw on \mbox{\Go{lie-tg-III-en-S-76}{p.~76}} that every finite continuous group of point transformations of the plane which leaves an ordinary differential equation of the second order invariant is similar by a point transformation to a projective group of the plane. Consequently we can assume that $G'$, if it exists at all, arose by prolongation of a six-term projective group of the plane. Naturally here we do not need to regard two projective groups that within the general projective group are conjugate to one another or dualistic to one another
\Folio{514}{Chapter 23}{lie-III-later}{\PrintNumber{514}{514}}as different from each other. We may therefore assume that $G'$ arose from the general linear group:
\[
p,\; r,\; xp,\; zp,\; xr,\; zr
\]
of the plane by prolongation and thus has in the chosen variables $x, y, z$ the form:
\[
p,\; r,\; xp - yq,\; zp - y^2 q,\; xr + q,\; zr + yq
\]
. But of this group we have already shown on \mbox{\Go{lie-tg-III-en-S-415}{p.~415}} f. that for it two points finitely distant from one another have no invariant. Thus it follows again that a group $G'$ of the nature required here does not exist at all.

\medskip

It remains to treat the first of the two cases distinguished on \mbox{\Go{lie-tg-III-en-S-511}{p.~511}}.

If this case occurs, then under $G$ the $\infty^2$ real line elements through every fixed real point in general position are transformed by a three-term group and indeed in such a way that a nondegenerate cone of second degree of line elements remains invariant. Accordingly $G$ leaves a real equation of the form:
\[
\sum_{\mu\nu}^{1, 2, 3} \alpha_{\mu\nu}(x_1, x_2, x_3)\, dx_\mu dx_\nu = 0
\]
invariant, whose determinant does not vanish. Now since our $G$ is six-term, it follows from \mbox{\Go{lie-tg-III-en-Thm-35}{Theorem~35}}, \mbox{\Go{lie-tg-III-en-S-391}{p.~391}}, that it can be transferred by a real point transformation of $R_3$ either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements or into one of the two groups:
\begin{gather*}
p_1,\; p_2,\; p_3,\quad x_1 p_2 - x_2 p_1,\quad x_2 p_3 + x_3 p_2,\quad x_3 p_1 + x_1 p_3; \\[4pt]
p_1 + x_1 U_1,\quad p_2 + x_2 U_2,\quad p_3 - x_3 U_3, \\
x_1 p_2 - x_2 p_1,\quad x_2 p_3 + x_3 p_2,\quad x_3 p_1 + x_1 p_3.
\end{gather*}
But the last two groups do not fulfil our axiom III, for in both of them the origin of coordinates is a point in general position, and one of the pseudospheres which have the origin of coordinates as centre is the cone:
\[
x_1^2 + x_2^2 - x_3^2 = 0;
\]
but this pseudosphere passes through its centre, and this is precisely what axiom III excludes.

\textit{This proves that the Euclidean and non-Euclidean movements are indeed completely characterised by the axioms set up on \mbox{\Go{lie-tg-III-en-S-506}{p.~506}} f.}

\par\Needspace{5\baselineskip}
\Folio{515}{Chapter 23}{lie-III-later}{\PrintNumber{515}{515}}
\LiePar{lie-tg-III-en}{103}

We will now show that the Euclidean and non-Euclidean movements of $R_4$ are completely characterised if one establishes the following axioms:

I) \textit{The $R_4$ is a number manifold.}

II) \textit{The movements of $R_4$ form a real continuous group generated by infinitesimal transformations.}

III) \textit{If one keeps fixed an arbitrary real point $y_1^0 \ldots y_4^0$ in general position, then all the real points $x_1 \ldots x_4$ into which another real point $x_1^0 \ldots x_4^0$ can then still pass satisfy a real equation of the form:}
\hypertarget{lie-tg-III-en-Kap-23-Eq-12}{}
\begin{equation}
W(y_1^0 \ldots y_4^0;\; x_1^0 \ldots x_4^0;\; x_1 \ldots x_4) = 0, \tag{12}
\end{equation}
\textit{which is not fulfilled for $x_1 = y_1^0,\allowbreak{} \ldots,\allowbreak{} x_4 = y_4^0$ and which in general represents a real thrice extended manifold passing through the point $x_1^0 \ldots x_4^0$.}

IV) \textit{About the point $y_1^0 \ldots y_4^0$ a finite four-times extended region can be bounded in such a manner that the following conditions are fulfilled: if one keeps fixed the point $y_1^0 \ldots y_4^0$, then every other real point $x_1^0 \ldots x_4^0$ of the region can still pass continuously into all real points $x_1 \ldots x_4$ satisfying equation} (12). \textit{If besides the point $y_1^0 \ldots y_4^0$ one also keeps fixed a second real point $z_1^0 \ldots z_4^0$ of the region, then every other real point $x_1^0 \ldots x_4^0$ of the region can still pass continuously into all real points $x_1 \ldots x_4$ of the region satisfying the two equations} (12) \textit{and:}
\hypertarget{lie-tg-III-en-Kap-23-Eq-13}{}
\begin{equation}
W(z_1^0 \ldots z_4^0;\; x_1^0 \ldots x_4^0;\; x_1 \ldots x_4) = 0 \tag{13}
\end{equation}
\textit{In each case it is assumed that the two points $x_1^0 \ldots x_4^0$ and $x_1 \ldots x_4$ are connected to one another by an irreducible continuous succession of points of the same kind.}

But we once again call express attention to the fact that these axioms possibly still contain certain superfluous constituents, although they require less than those of Helmholtz. For Mr~von Helmholtz requires in addition that when three points are kept fixed, every fourth point is still entirely freely movable as far as the equations linking it with the fixed points permit; to this there is even added his monodromy axiom.

\medskip

Let again $G$ be any group which fulfils our axioms. The real manifold passing through the point $x_1^0 \ldots x_4^0$ defined by equation (12) we naturally again call
\Folio{516}{Chapter 23}{lie-III-later}{\PrintNumber{516}{516}}a pseudosphere belonging to $G$ with centre $y_1^0 \ldots y_4^0$. Our axiom III then states that the pseudospheres are in general real thrice extended manifolds and that a pseudosphere never passes through its centre.

Exactly as in the previous paragraph it can now be proved that $G$ is transitive and that two points $x_1 \ldots x_4$ and $y_1 \ldots y_4$ finitely distant from one another have under $G$ one and only one invariant $\Omega(x, y)$. From this it then follows immediately that equation (12) can be brought into the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-14}{}
\begin{equation}
\Omega(x_1 \ldots x_4;\; y_1^0 \ldots y_4^0) = \Omega(x_1^0 \ldots x_4^0;\; y_1^0 \ldots y_4^0) \tag{14}
\end{equation}
. We probably need not dwell on this further.

The proof that $G$ is \textit{real-primitive} likewise takes shape almost exactly as in \mbox{\Go{lie-tg-III-en-Par-102}{§~102}}. Among the pseudospheres with centre $y_1^0 \ldots y_4^0$ there is only a discrete number of those which are not real manifolds of three dimensions but are only twice or simply extended or even shrink to a point. Since moreover no pseudosphere passes through its centre, certainly no real point manifold passing through the point $y_1^0 \ldots y_4^0$ can remain at rest when that point is kept fixed. Thus $G$ must be \textit{real-primitive}.

Finally, one can prove exactly as in \mbox{\Go{lie-tg-III-en-Par-102}{§~102}} that $G$ is finite, and indeed at most ten-term.

For if $P_1 \ldots P_4$ and $P$ are five points in general mutual position, the four pseudospheres passing through $P$ with centres $P_1 \ldots P_4$ can intersect only in $P$. For if they intersected in a real manifold $M$ passing through $P$ which did not consist merely of the point $P$, then absolutely all pseudospheres passing through $P$ would intersect in $M$ and consequently, when keeping fixed $P$, $M$ too would remain at rest, which is excluded. If now we keep fixed the four points $P_1 \ldots P_4$, then $P$ evidently can still move only on the intersection of the pseudospheres passing through $P$ with centres $P_1 \ldots P_4$, and since this intersection consists merely of the point $P$ itself, $P$ must remain at rest, and because $P$ is a point in general position, every point of space whatsoever at the same time. Keeping fixed $P_1 \ldots P_4$ requires under the assumptions made here at most $4 + 3 + 2 + 1 = 10$ conditions, so it follows that $G$ is finite, and indeed \textit{at most ten-term}.

\Folio{517}{Chapter 23}{lie-III-later}{\PrintNumber{517}{517}}
We now select among the pseudospheres with centre $P_1$ any one in general position and call it $K_1$. If $P_2$ is any point of $K_1$, then there are $\infty^1$ pseudospheres with centre $P_2$, none of which, however, coincides with $K_1$, for a pseudosphere never contains its own centre.

If we keep fixed $P_1$, then $P_2$ can move quite freely on the pseudosphere $K_1$, which under the assumptions made is certainly a thrice extended real manifold. If besides $P_1$ we also keep fixed $P_2$, then every other point $P_3$ of $K_1$ can move only on the manifold $M'$ in which $K_1$ is cut by the pseudosphere passing through $P_3$ with centre $P_2$; but according to axiom IV it can move quite freely on this manifold. We may add that $M'$ under the assumptions made is in general a twice extended real manifold.

If we determine the points of $K_1$ by three coordinates $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ and call the coordinates of $P_2$ $\mathfrak{y}_1^0,\allowbreak{} \mathfrak{y}_2^0,\allowbreak{} \mathfrak{y}_3^0$, and those of $P_3$ $\mathfrak{x}_1^0,\allowbreak{} \mathfrak{x}_2^0,\allowbreak{} \mathfrak{x}_3^0$, we can also express all this thus: if $P_1$ is kept fixed, the points $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ of the pseudosphere $K_1$ are transformed in such a way that after keeping fixed a real point $\mathfrak{y}_1^0,\allowbreak{} \mathfrak{y}_2^0,\allowbreak{} \mathfrak{y}_3^0$ of $K_1$, every other real point $\mathfrak{x}_1^0,\allowbreak{} \mathfrak{x}_2^0,\allowbreak{} \mathfrak{x}_3^0$ of $K_1$ can still pass into all real points $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ of $K_1$ which satisfy an equation of the form:
\[
\mathfrak{W}(\mathfrak{y}_1^0, \mathfrak{y}_2^0, \mathfrak{y}_3^0;\; \mathfrak{x}_1^0, \mathfrak{x}_2^0, \mathfrak{x}_3^0;\; \mathfrak{x}_1, \mathfrak{x}_2, \mathfrak{x}_3) = 0
\]
. This equation in general determines a twice extended real manifold lying on $K_1$. But now if one keeps fixed $P_1$, the points of the thrice extended manifold $K_1$ are evidently transformed by a group $G_1$; moreover, from what was just said it follows that this group fulfils all the axioms established in the preceding paragraph. Consequently we can conclude that $G_1$ is six-term and by a real point transformation in the variables $\mathfrak{x}_1,\allowbreak{} \mathfrak{x}_2,\allowbreak{} \mathfrak{x}_3$ can be transferred either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements of $R_3$. On the other hand we saw above that $G$ is transitive and at most ten-term; the subgroup of $G$ under which $P_1$ remains invariant thus certainly has no more than six parameters. Accordingly it follows that $G$ has exactly ten parameters and that when $P_1$ is kept fixed, the points of $R_4$ are transformed by a six-term group. At the same time the points of every pseudosphere in general position with centre
\Folio{518}{Chapter 23}{lie-III-later}{\PrintNumber{518}{518}}$P_1$ are transformed by a six-term holoedrically isomorphic group which, by a real point transformation of $R_3$, is similar either to the group of Euclidean movements or to one of the two groups of non-Euclidean movements.

If we keep fixed $P_1$ and $P_2$, then the points of $K_1$ are still transformed by a three-term group, and likewise the points of every other pseudosphere in general position with centre $P_1$. The corresponding three-term real groups are naturally holoedrically isomorphic to one another. But if a three-term real subgroup of the Euclidean or of the non-Euclidean movements of $R_3$ is holoedrically isomorphic to the three-term subgroup which leaves a real point invariant, then it is evidently itself the three-term subgroup under which a certain real point remains invariant (cf. \mbox{\Go{lie-tg-III-en-S-385}{p.~385}} and \mbox{\Go{lie-tg-III-en-Kap-10}{Chap.~10}}).
Accordingly, if $P_1$ and $P_2$ are kept fixed, on every pseudosphere whatsoever in general position with centre $P_1$ a real point must remain at rest. The points in question must evidently form a continuous curve passing through $P_2$. Symmetry shows that when $P_1$ and $P_2$ are kept fixed, a continuous curve passes also through $P_1$, all of whose points remain at rest.

Thus if we keep fixed $P_1$ and $P_2$, through $P_1$ and through $P_2$ there passes in each case a continuous real curve whose points remain at rest. It is conceivable that these two curves coincide, but it is also conceivable that they differ from one another. We wish to leave it undetermined whether the second case can actually occur. But to be able to express ourselves conveniently, we will designate the totality of the two curves as a \terminology{pseudo-straight line}\deutsch{Pseudogerade}. Then we can say: by each two points $P_1$ and $P_2$ of $R_4$ a pseudo-straight line is determined which passes through $P_1$ and $P_2$; if one keeps fixed $P_1$ and $P_2$, all the points of this pseudo-straight line remain at rest.

It is clear that each point of the pseudosphere $K_1$ determines a pseudo-straight line passing through $P_1$, and that the pseudo-straight lines thus determined are all the pseudo-straight lines passing through $P_1$. For if simultaneously with $P_1$ we keep fixed a point $P$ in general position not lying on $K_1$, then on $K_1$ too a point $P'$ remains at rest, and the pseudo-straight line determined by $P_1$ and $P$ therefore coincides with the one determined by $P_1$ and $P'$. Accordingly through the point $P_1$ in all exactly $\infty^3$ distinct pseudo-straight lines are determined. Since, however, each of these pseudo-straight lines possibly consists of two curves of which only one passes through $P_1$ itself, it is not certain from
\Folio{519}{Chapter 23}{lie-III-later}{\PrintNumber{519}{519}}the outset that the family of curves passing through $P_1$, determined by these $\infty^3$ pseudo-straight lines, consists of $\infty^3$ distinct curves.

Since through $P_1$ there are determined $\infty^3$ distinct pseudo-straight lines and, on the other hand, also $\infty^3$ distinct real line elements, among these line elements there will be a certain number, namely $\infty^m$ $(0 \leqq m \leqq 3)$, of distinct ones such that through each of them pass certain of those pseudo-straight lines, whereas through none of the remaining line elements does such a pseudo-straight line pass. We will show that the number $m$ in question equals three.

Indeed, when $P_1$ is kept fixed, the pseudo-straight lines determined by $P_1$ are interchanged with one another; thus the manifold of $\infty^m$ line elements defined earlier remains at rest. Since moreover to each point of the pseudosphere $K_1$ one of the pseudo-straight lines through $P_1$ is associated and since after keeping fixed $P_1$ each point of $K_1$ can still pass into every other, then after keeping fixed $P_1$ each of the pseudo-straight lines determined by $P_1$ must also be able to pass into every other, and accordingly each of those $\infty^m$ line elements too into every other. From this it follows that through each of these $\infty^m$ line elements there pass $\infty^{3-m}$ distinct pseudo-straight lines and that the pseudosphere $K_1$ decomposes into $\infty^m$ $(3 - m)$-times extended real manifolds in such a way that to each of our $\infty^m$ line elements one of these manifolds is associated. When $P_1$ is kept fixed, naturally these $\infty^m$ $(3 - m)$-times extended manifolds of $K_1$ are interchanged with one another. Now if $m = 1$ or $= 2$, then when $P_1$ is kept fixed the points of $K_1$ would be transformed real-imprimitively, which evidently is not the case. If, on the other hand, $m = 0$, then simultaneously with $P_1$ a discrete number of real line elements passing through it would remain at rest, and our ten-term group $G$ would thus be real-imprimitive, whereas it must be real-primitive.

Accordingly the number defined above is actually $m = 3$, and consequently in general through every real line element of $P_1$ a pseudo-straight line passes.

This proves that between the $\infty^3$ real line elements of $P_1$ and the $\infty^3$ real points of the pseudosphere $K_1$ a relation exists which is uniquely reversible, at least within certain regions, and which is preserved under all transformations of $G$ leaving the point $P_1$ invariant. If therefore we recall that when $P_1$ is kept fixed, the $\infty^3$ line elements passing through it are transformed by a real projective group $\mathfrak{g}$, we recognise immediately that this group $\mathfrak{g}$ is similar to the group $G_1$ by
\Folio{520}{Chapter 23}{lie-III-later}{\PrintNumber{520}{520}}which simultaneously the points of $K_1$ are transformed, and indeed similar by a real point transformation of $R_3$. But $G_1$ was itself similar by a real point transformation of $R_3$ either to the group of Euclidean movements or to one of the two groups of non-Euclidean movements of this space. Thus, taking Theor.~19, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, into account, it follows that $\mathfrak{g}$ is six-term and can be transferred by a real projective transformation of $R_3$ into one of the three named groups of movements.

\textit{Thus our ten-term group $G$ is such that when a real point in general position is kept fixed, the $\infty^3$ real line elements passing through it are transformed by a six-term group, and indeed either in a Euclidean or in a non-Euclidean manner.}

If the line elements in question are transformed in a Euclidean manner, then simultaneously with each real point in general position a real bundle of $\infty^2$ line elements passing through it remains invariant. So $G$ leaves a real Pfaffian equation:
\hypertarget{lie-tg-III-en-Kap-23-Eq-15}{}
\begin{equation}
\sum_{1}^{4}{}^{\nu} \alpha_\nu(x_1 \ldots x_4)\, dx_\nu = 0 \tag{15}
\end{equation}
invariant, which of course cannot be integrable, for otherwise $G$ would be real-imprimitive. But now it is known from the theory of Pfaff's problem that with every nonintegrable Pfaffian equation in four variables a simultaneous system is invariantly linked. This simultaneous system, which for the real equation (15) is likewise real, would naturally have to remain invariant under $G$. Thus also in this case $G$ would be real-imprimitive, so the case in which the $\infty^3$ line elements through a fixed real point are transformed in a Euclidean manner does not come into consideration at all.

If on the other hand the line elements in question are transformed in a non-Euclidean manner, then to every real point in general position an imaginary or real cone of second degree of line elements is linked which, upon suitable choice of the variables, takes either the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-16}{}
\begin{equation}
dx_1^2 + \cdots + dx_4^2 = 0 \tag{16}
\end{equation}
or the form:
\hypertarget{lie-tg-III-en-Kap-23-Eq-17}{}
\begin{equation}
dx_1^2 + dx_2^2 + dx_3^2 - dx_4^2 = 0 \tag{17}
\end{equation}
. Now since $G$ is ten-term and induces a six-term group on the line elements through each fixed real point, it follows from the developments on \mbox{\Go{lie-tg-III-en-S-385}{p.~385}} ff. that $G$ can be transferred by a real point transformation of $R_4$ either into the group of Euclidean movements or
\Folio{521}{Chapter 23}{lie-III-later}{\PrintNumber{521}{521}}into one of the two groups of non-Euclidean movements of $R_4$ (these cases are possible when form (16) occurs), or that it is similar by a real point transformation of $R_4$ either to the projective group of one of the two manifolds:
\[
x_1^2 + x_2^2 + x_3^2 - x_4^2 = \pm 1
\]
or to the group:
\[
p_1 \ldots p_4, \quad x_\mu p_\nu - x_\nu p_\mu, \quad x_\mu p_4 + x_4 p_\mu \range{\mu, \nu = 1, 2, 3}
\]
--- these cases correspond to form (17).

But the last three groups do not come into consideration here at all, for in each of them among the pseudospheres with given centre there is evidently always one which passes through its centre. \textit{Accordingly only the Euclidean and non-Euclidean
movements remain, and it is thus proved that these three families of movements of $R_4$ are completely characterised by the axioms given on \mbox{\Go{lie-tg-III-en-S-515}{p.~515}}.}

\medskip

Now we wish further to indicate how these considerations shape themselves for spaces of more than four dimensions.

In $R_n$ $(n > 2)$ we likewise require that space be a number manifold and that the movements form a continuous group generated by infinitesimal transformations. If a real point $y_1^0 \ldots y_n^0$ in general position is kept fixed, then every other real point $x_1^0 \ldots x_n^0$ is still to pass only into such real points $x_1 \ldots x_n$ as satisfy a certain equation:
\[
W(y_1^0 \ldots y_n^0;\; x_1^0 \ldots x_n^0;\; x_1 \ldots x_n) = 0
\]
Here we assume that this equation in general represents an $(n - 1)$-times extended real manifold and that it is not fulfilled for $x_1 = y_1^0,\allowbreak{} \ldots,\allowbreak{} x_n = y_n^0$.

The real manifold passing through the point $x_1^0 \ldots x_n^0$ determined by the equation $W = 0$ we of course designate as a pseudosphere with centre $y_1^0 \ldots y_n^0$. Our last requirement then evidently states that a pseudosphere must never pass through its centre.

Finally we require further that in $R_n$ a finite $n$-times extended region can be bounded within which the following requirements are fulfilled: if one keeps fixed a point $P_1$ of the region, every other point of the region is to be able to move within the region quite freely on the pseudosphere passing through it with
\Folio{522}{Chapter 23}{lie-III-later}{\PrintNumber{522}{522}}centre $P_1$. If one keeps fixed $q$ points $P_1 \ldots P_q$ of the region which are in general mutual position, then whenever $q < n - 1$, every other point $P$ belonging to the region in general position is always to be able to move quite freely on the manifold in which the $q$ pseudospheres passing through $P$ with centres $P_1 \ldots P_q$ intersect.

We assert that these requirements suffice to characterise the Euclidean and non-Euclidean movements. However, we wish only to indicate the proof of this assertion.

We assume that our assertion has already been proved for the space of $n - 1$ dimensions and show on the basis of this assumption that our assertion is also correct for the space of $n$ dimensions. Since we have already proved it in the cases $n = 3$ and $n = 4$, its general validity is thereby established.

But to prove that our assertion in $R_n$ is correct as soon as it is so in $R_{n-1}$, we proceed as in the case $n = 4$. We show that every group $G$ which fulfils our axioms is transitive and that under it two points finitely distant from one another have one and only one invariant, further that it is real-primitive and finite and contains at most $\frac{1}{2} n(n + 1)$ parameters. If now we keep fixed a real point $P_1$ in general position, it follows easily that the points of every pseudosphere in general position with centre $P_1$ are transformed by a group fulfilling all the axioms established for $R_{n-1}$, and which therefore, under the assumption made, can be transferred by a real point transformation of $R_{n-1}$ either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements of this space.

From this it follows first that $G$ contains exactly $\frac{1}{2} n(n + 1)$ parameters. Further, it can be proved exactly as in the case $n = 4$ that each two points of $R_n$ determine a pseudo-straight line. In this one must rely on the investigations of Mr~\name{Werner}, who at Lie's instigation determined the largest subgroups contained in the projective group of a nondegenerate manifold of second degree of space of $n > 5$ dimensions\EDNote{fn83}{522}{*)}{Math. Ann. Vol.~35, pp.~161 ff.}.

After the existence of pseudo-straight lines is recognised, one shows, again exactly as in the case $n = 4$, that under $G$ the $\infty^{n-1}$ real line elements through every fixed real point in general position are transformed either in a Euclidean or a non-Euclidean manner.
\Folio{523}{Chapter 23}{lie-III-later}{\PrintNumber{523}{523}}Finally one proves easily that they certainly cannot be transformed in a Euclidean manner, and by considering the remaining cases it follows that $G$ can be transferred by a real point transformation of $R_n$ either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements of $R_n$.

\medskip

We will conclude the present chapter by correcting a small oversight that has crept in on \mbox{\Go{lie-tg-III-en-S-446}{p.~446}} ff. For it is said there that the third axiom of Mr~von Helmholtz consists of two parts, the second of which contains certain requirements that do not follow from the requirements set up in the first part, although according to its formulation it seems to contain only consequences of the first part.

But in fact the matter stands somewhat differently after all. \textit{For if one understands what was then called the first part of Helmholtz's axiom in such a way} that when a point $P_1$ is kept fixed every other point is to be able to move quite freely on the pseudosphere passing through it with centre $P_1$, and if one draws from this the conclusion that a pseudosphere must never pass through its centre, then what we called the second part of the third Helmholtz axiom does indeed contain nothing which does not already follow from the first part. This is shown by considerations similar to those which we used in the present chapter, for example to prove in $R_3$ that three pseudospheres whose centres are in general mutual position in general intersect in only one point. Now since in the course of our investigation of Helmholtz's axioms we have always understood them to mean that a pseudosphere must not pass through its centre (cf. \mbox{\Go{lie-tg-III-en-S-465}{p.~465}} f.), our division of Helmholtz's third axiom into two parts on \mbox{\Go{lie-tg-III-en-S-446}{p.~446}} f. is incorrect. Of course the fact still remains that Mr~von Helmholtz presents the consequences which he draws from his third axiom without justifying them, although their justification is by no means so simple.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{524}{Chapter 24}{lie-III-later}{\PrintNumber{524}{524}}
\LieKapitel{lie-tg-III-en}{24}{Critique of Some Recent Investigations on the Foundations of Geometry}{Chapter 24. Critique of Some Recent Investigations on the Foundations of Geometry}

The investigations of Riemann and of Mr~von Helmholtz have been followed by a large number of works on the foundations of geometry, which have for the most part been prompted by those investigations. We can here take account only of a few of these, and naturally only of such as offer direct points of contact with group theory. Therefore we restrict ourselves to \textit{metric} geometry, leaving aside investigations on the foundations of \textit{projective} geometry\EDNote{fn84}{524}{*)}{That one must be able to obtain certain elucidations also concerning the foundations of projective geometry with the aid of group theory is obvious. We have already furnished an important contribution to this in \mbox{\Go{lie-tg-III-en-Kap-16}{Chap.~16}}. There we showed that the general projective group of $R_n$ and the groups similar to it are the only finite continuous groups of point transformations of $R_n$ in which it is only for $n + 3$ distinct points that an invariant exists. From this it follows that only one axiom is needed to build up the projective geometry of an $n$-times extended number manifold, namely this: there exists in the manifold in question a finite continuous group of point transformations for which $n + 2$ points have no invariant.}.

We turn first to the work of Mr~\name{de Tilly}: Sur les principes fondamentaux de la géométrie et de la mécanique\EDNote{fn85}{524}{**)}{Mémoires de la société des sciences phys. et nat. de Bordeaux, II. Série, Tome 3 (year 1878---79).}; then we go briefly into certain remarks made by Messrs \name{F. Klein} and \name{Lindemann}\EDNote{fn86}{524}{***)}{The following remarks about Messrs de Tilly, F. Klein and Lindemann are already to be found in part in a note by \name{Lie} (Leipziger Berichte 1892, pp.~106 ff.).}; finally we discuss two works by Mr~\name{Killing}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{104}

Mr~de Tilly makes an attempt to found the geometry of thrice extended space and to establish axioms leading either to Euclidean geometry or to one of the two non-Euclidean geometries.

He first defines the surface as the boundary of two parts of space, the curve as the boundary of two parts of a surface, and the point as the boundary of two parts of a curve.

\Folio{525}{Chapter 24}{lie-III-later}{\PrintNumber{525}{525}}
Then he introduces the concept of the distance of two points. For the time being he understands by it merely a quantity determined by the two points. To establish the concept more precisely, however, he supposes two points $A$ and $B$ joined by any curve and lets a point $P$ traverse this curve in the direction from $B$ to $A$. He requires \textit{that the distance $AP$ then change continuously, always remain positive and finally converge towards zero.}

Besides this assumption Mr~de Tilly makes only the following: \textit{If a system of arbitrarily many points $A, B, C, D\ldots$ is given and if the point $B'$ is such that the two distances $AB'$ and $AB$ are equal to one another, then there are always also to exist such points $C', D'\ldots$ that the equations:}
\begin{gather*}
AC = AC', \quad AD = AD', \ldots \\
BC = B'C', \quad BD = B'D', \ldots \\
CD = C'D', \ldots
\end{gather*}
\textit{are fulfilled.}

On the basis of these few assumptions, Mr~de Tilly believes he can prove that either Euclidean geometry or one of the two non-Euclidean geometries holds.

One can object immediately to de Tilly's assumptions that it makes no sense to speak of a \textit{continuous} change of distance as long as one does not yet know at all that the points of $R_3$ are determinable by coordinates. If one knew that, it would be immediately clear that the distance of two points $A$ and $B$ is a function of the coordinates of $A$ and $B$, and it would be quite justified to require that the distance $AP$ change continuously when $P$ traverses a curve imagined between $A$ and $B$. But as things stand, where one knows nothing at all about the determinability of points by coordinates, it is evidently inadmissible to speak of a continuous change of distance.

This objection does not become invalid either through Mr~de Tilly's proving, or rather attempting to prove, at another place without using the concept of distance that the points of $R_3$ are determinable by coordinates. For even if de Tilly's proof of this were unassailable, the necessity would still remain of emphasising expressly in the axiom concerning distance that the points are regarded as determined by coordinates, so even then the \textit{formulation} of de Tilly's axiom would still be insufficient.

\Folio{526}{Chapter 24}{lie-III-later}{\PrintNumber{526}{526}}
But Mr~de Tilly's proof of the determinability of points by coordinates is anything but unassailable. For this proof rests not only on the concept of a closed surface, which from de Tilly's standpoint is scarcely definable, but also on all sorts of other considerations of doubtful nature. In general it is quite hopeless from the outset to wish to prove that every point of $R_3$ is determinable by three coordinates, so long as one has only the concepts of surface, curve and point; the conception is now gaining ground ever more that the introduction of the concept of coordinates into geometry rests on a special axiom. How indeed this axiom is to be formulated is a matter on which different opinions may still be possible.

From this it follows that Mr~de Tilly's axiom concerning distance is completely suspended in the air and that as it stands it is altogether unsuitable to build conclusions upon. The considerations which Mr~de Tilly connects to his axiom can consequently also have no demonstrative force, although in various respects they are not devoid of interest.

It is otherwise if one completes Mr~de Tilly's assumptions by setting up from the outset the axiom: \textit{The $R_3$ is a number manifold.} If one does this, one can give a completely satisfactory formulation to the definition Mr~de Tilly gives of distance. If moreover one adds the assumption that the movements of $R_3$ form a continuous group whose equations possess certain differential quotients, it can even be shown that Mr~de Tilly's assumptions, when they are completed in this manner, suffice to characterise the Euclidean and non-Euclidean movements of $R_3$.

Indeed, under the assumptions made, de Tilly's assumptions show that after keeping fixed a real point $P$ of $R_3$, every other real point of this space can move quite freely on a real surface which never passes through $P$. But from this it follows immediately, according to the developments of the previous chapter, that the group of movements of $R_3$ can be transferred by a real point transformation either into the group of Euclidean movements or into one of the two groups of non-Euclidean movements.

We see from this that it is possible to complete the assumptions of
\Folio{527}{Chapter 24}{lie-III-later}{\PrintNumber{527}{527}}Mr~de Tilly so that they suffice to characterise the Euclidean and non-Euclidean movements of $R_3$. Therefore, however much we have to object to Mr~de Tilly's investigations as a whole, we readily believe that his work deserves attention.

Mr~Killing brings up de Tilly's work twice, first in his Braunsberg programme of 1884, “Erweiterung des Raumbegriffs”, and then in Vol.~35 of the Math. Annalen, on p.~430.

In the first passage Mr~Killing expresses himself very unclearly, so that we have not succeeded in understanding the true meaning of his critical remarks. In the second passage, however, he does Mr~de Tilly an injustice. For there he asserts that Mr~de Tilly's assumptions amounted to requiring that under the group of movements of $R_3$ two points have one and only one invariant, and more than two points have no essential invariant. This assertion is not correct. It indeed follows from Mr~de Tilly's assumptions, if they are completed in the manner given earlier, that the group of movements has the properties in question. But in addition Mr~de Tilly requires that after keeping fixed one point $P$, every other point move quite freely on a surface not passing through $P$, and precisely through this requirement those groups are excluded that cannot be transferred into the group of Euclidean movements or into one of the two groups of non-Euclidean movements.

Mr~\name{Veronese} too mentions Mr~de Tilly's work in his book \textit{Fondamenti di geometria}, but not quite accurately either. For he says among other things that Mr~de Tilly already asserted the superfluity of Helmholtz's monodromy axiom. Now Mr~de Tilly does indeed not use the monodromy axiom, for from the outset he does not even require that continuous movement still be possible after keeping fixed two points; rather he attempts to prove this on the basis of his assumptions, and moreover to show that after two points are kept fixed all other points describe closed integral curves and ultimately return simultaneously to their initial positions. Mr~de Tilly, on the other hand, by no means asserts that Helmholtz's monodromy axiom follows from the remaining axioms of Mr~von Helmholtz. Nor can his considerations, even if they were
\Folio{528}{Chapter 24}{lie-III-later}{\PrintNumber{528}{528}}conclusive, count as proof of such an assertion, for Mr~de Tilly makes assumptions concerning the distance function which do not occur in Mr~von Helmholtz's work. Indeed, \textit{he has replaced all Helmholtz's axioms by others.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{105}

In an article from the year 1890 in Vol.~37 of the Math. Ann. Mr~F. Klein also discusses Helmholtz's monodromy axiom (loc. cit., pp.~564 f.).

Mr~Klein there claims to have demonstrated the superfluity of a part of Helmholtz's monodromy axiom by a simple consideration without any calculation, whereas in his view Lie needs a detailed proof to arrive at the same result\EDNote{fn87}{528}{*)}{Mr~Klein here cites Lie's note: Bemerkungen zu v. Helmholtz's Arbeit über die Thatsachen, welche der Geometrie zu Grunde liegen (Leipz. Ber. 1886). In this note, however, Lie communicates only results without carrying out the proofs. Lie published the detailed proof of the superfluity of the \textit{actual} monodromy axiom only in 1890 in the Leipziger Berichten; but the article in question was not yet before Mr~Klein when he wrote his work.}. Mr~Veronese, who in his book already mentioned, Fondamenti di geometria, quite correctly reproduces the most important results which Lie arrived at in his investigations on the foundations of geometry, confirms this view of Klein and even asserts that Mr~Klein supplied a much simpler proof of the superfluity of the axiom in question in its entire extent.

If now we look more closely at Klein's considerations, we observe immediately,
that in reality Mr~Klein supplies no proof whatever for the result obtained by Lie, let alone one much simpler than Lie's. For Mr~Klein does not take up Helmholtz's standpoint at all, he does not proceed from the first three Helmholtz axioms and attempt to prove that from them a part of the monodromy axiom follows. Instead he applies considerations whose applicability would first have to be proved from Helmholtz's axioms, but which is not proved in his work by so much as a word.

Indeed, Mr~Klein speaks of rotations about an axis, and his procedure consists in supposing the axis to be rotated about a
\Folio{529}{Chapter 24}{lie-III-later}{\PrintNumber{529}{529}}point of its own until it coincides in the opposite direction with its original position. But if one assumes only Helmholtz's axioms, by rotations about an axis one can understand only the movements which are still possible after keeping fixed two points $P_1$ and $P_2$. Whether under these movements other points besides $P_1$ and $P_2$ still remain at rest is a matter about which one still knows nothing at all in the first instance. By the axis of the rotations in question one could therefore mean only the totality of the two points $P_1$ and $P_2$. But that Klein's considerations cannot be applied to such an axis is, as it seems to us, obvious.

It is quite certain in general that in order to prove that the monodromy axiom follows from the remaining axioms of Mr~von Helmholtz, one must use quite other means than those used by Messrs von Helmholtz and Klein. We have seen that group theory leads to a settlement of the question.

In his lectures\EDNote{fn88}{529}{*)}{See Vol.~II, Pt.~1, p.~546, note.} on geometry Mr~\name{Lindemann} likewise mentions Lie's note dating from the year 1886, but a series of misunderstandings have slipped in, not only with respect to Lie himself but also with respect to Mr~von Helmholtz.

When Mr~Lindemann states that Mr~von Helmholtz, like him, restricts himself to projective groups, he does Mr~von Helmholtz an injustice. In his article in the Göttinger Nachrichten of 1868, Mr~von Helmholtz does not think at all of requiring that under the movements every straight line pass again into a straight line. Neither the word straight line nor any concept of this kind occurs in his axioms. On the other hand, in his popular lectures Mr~von Helmholtz does indeed designate the shortest line between two points as a \gesperrt{\textit{straightest line}}\deutsch{Geradeste}\textit{, but he uses precisely this designation in contrast to the word straight line.}

Further, Mr~Lindemann is mistaken in asserting that under these circumstances Lie's objection that it is not permissible straightaway to represent infinitely small movements by linear functions becomes invalid. For even if Mr~von Helmholtz considered only projective transformations, which, as stated, he does not, even if this were the case, it would not be permissible from the outset to assume that among the infinitesimal transformations leaving the point $x = x_0$, $y = y_0$, $z = z_0$ invariant,
\Folio{530}{Chapter 24}{lie-III-later}{\PrintNumber{530}{530}}none occurs containing only terms of second order in $x - x_0$, $y - y_0$, $z - z_0$. It is a different matter that, as a consequence of the errors which Mr~von Helmholtz has made, his results are really proved only for \textit{linear} groups, thus not even for projective groups.

It is finally a misunderstanding when Mr~Lindemann states that Lie considers it likely that the requirement that the circle be a closed line follows as a consequence of the remaining Helmholtz axioms, and when he adds that this conjecture is incorrect for parabolic geometry. Lie has always emphasised that in the plane, when one considers it in and for itself, the requirement that the circle be a closed curve does not follow from the remaining Helmholtz axioms. But he has not merely asserted, but proved, that matters stand differently when one regards the plane as a part of thrice extended space. In this case the monodromy axiom is superfluous if one interprets Helmholtz's axiom of the free mobility of space in a suitable manner\EDNote{fn89}{530}{*)}{Incidentally, the preceding explanations have not yet exhausted the misunderstandings which Mr~Lindemann has committed in a few lines, but it is unnecessary to go further into them.}.

\begin{kleindruck}
We use this opportunity also to correct a passage in the first volume of Lindemann's work; we mean the passage on pp.~1023 ff., where Mr~Lindemann attempts to develop the theory of contact transformations created by Lie for the case where one takes Clebsch's connex coordinates as a basis. Although the solution of this problem can be read off immediately from the formulas for homogeneous contact transformations which Lie had given long before then, not only Lindemann's developments but also his criteria are incorrect.

We will content ourselves with deducing the correct criteria, and indeed from the outset for space of arbitrarily many dimensions.

Let $x_1 \ldots x_{n+1}$ be homogeneous point coordinates in space of $n$ dimensions, and let $u_1 \ldots u_{n+1}$ be homogeneous coordinates of the plane $(n - 1)$-times extended manifolds of this space. If then between the $x$ and the $u$ there exists the equation:
\hypertarget{lie-tg-III-en-Kap-24-Eq-1}{}
\begin{equation}
\sum_{1}^{n+1}{}^{\nu} u_\nu x_\nu = 0, \tag{1}
\end{equation}
then $x_1 \ldots x_{n+1}$, $u_1 \ldots u_{n+1}$ are the homogeneous coordinates of the $M_{n-1}$-elements or, as we said earlier, the elements of $R_n$ (see \mbox{\Go{lie-tg-III-en-S-480}{p.~480}} and Vol.~II, p.~103).

The contact transformations of $R_n$ can now, although this requires proof, be defined without essential restriction of generality as those transformations of the form:
\Folio{531}{Chapter 24}{lie-III-later}{\PrintNumber{531}{531}}
\hypertarget{lie-tg-III-en-Kap-24-Eq-2}{}
\begin{equation}\tag{2}
\left\{
\begin{gathered}
\begin{aligned}
x'_\nu &= F_\nu(x_1 \ldots x_{n+1},\quad u_1 \ldots u_{n+1}) \\
u'_\nu &= \Phi_\nu(x_1 \ldots x_{n+1},\quad u_1 \ldots u_{n+1})
\end{aligned} \\
{\scriptstyle (\nu = 1 \ldots n + 1)},
\end{gathered}
\right.
\end{equation}
which are such that the equations:
\hypertarget{lie-tg-III-en-Kap-24-Eq-3}{}
\begin{equation}\tag{3}
\left\{
\begin{aligned}
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu F_\nu &= \sum_{1}^{n+1}{}^{\nu} u_\nu x_\nu \\
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu d F_\nu &= \sum_{1}^{n+1}{}^{\nu} u_\nu d x_\nu \\
\sum_{1}^{n+1}{}^{\nu} F_\nu d \Phi_\nu &= \sum_{1}^{n+1}{}^{\nu} x_\nu d u_\nu
\end{aligned}
\right.
\end{equation}
are identically fulfilled. But the characteristic properties of these transformations can be stated forthwith on the basis of Vol.~II, pp.~135 ff.

Indeed, there it is shown that the equation:
\hypertarget{lie-tg-III-en-Kap-24-Eq-4}{}
\begin{equation}\tag{4}
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu d F_\nu = \sum_{1}^{n+1}{}^{\nu} u_\nu d x_\nu
\end{equation}
holds identically if and only if the $F_\nu$ are homogeneous of order zero and the $\Phi_\nu$ homogeneous of first order in the $u$, and if moreover the equations:
\hypertarget{lie-tg-III-en-Kap-24-Eq-5}{}
\begin{equation}\tag{5}
\left\{
\begin{gathered}
(F_\mu F_\nu)_{x,\, u} = (\Phi_\mu \Phi_\nu)_{x,\, u} = (\Phi_\mu F_\nu)_{x,\, u} = 0 \\
(\Phi_\mu F_\mu)_{x,\, u} = 1 \\
{\scriptstyle (\mu,\, \nu = 1 \ldots n + 1;\; \mu \neq \nu)}
\end{gathered}
\right.
\end{equation}
are fulfilled identically. At the same time it is proved that then the $2n + 2$ functions $F_1 \ldots F_{n+1}$, $\Phi_1 \allowbreak{}\ldots \Phi_{n+1}$ are always mutually independent. The expression $(F\Phi)_{x,\, u}$ has here the meaning:
\[
(F\Phi)_{x,\, u} = \sum_{1}^{n+1}{}^{\nu} \left\{\frac{\partial F}{\partial u_\nu} \frac{\partial \Phi}{\partial x_\nu} - \frac{\partial F}{\partial x_\nu} \frac{\partial \Phi}{\partial u_\nu}\right\}.
\]
If on the other hand the equation:
\hypertarget{lie-tg-III-en-Kap-24-Eq-4p}{}
\begin{equation}\tag{4'}
\sum_{1}^{n+1}{}^{\nu} F_\nu d \Phi_\nu = \sum_{1}^{n+1}{}^{\nu} x_\nu d u_\nu
\end{equation}
is to hold identically, then for the same reason it is evidently necessary and sufficient that the equations (5) be fulfilled and that the $F_\nu$ be homogeneous of first order and the $\Phi_\nu$ homogeneous of order zero in the $x$. Accordingly equations (5) and
\Folio{532}{Chapter 24}{lie-III-later}{\PrintNumber{532}{532}}
\hypertarget{lie-tg-III-en-Kap-24-Eq-6}{}
\begin{equation}\tag{6}
\left\{
\begin{gathered}
\begin{aligned}
\sum_{1}^{n+1}{}^{\tau} x_\tau \frac{\partial F_\nu}{\partial x_\tau} &= F_\nu, & \sum_{1}^{n+1}{}^{\tau} x_\tau \frac{\partial \Phi_\nu}{\partial x_\tau} &= 0 \\
\sum_{1}^{n+1}{}^{\tau} u_\tau \frac{\partial \Phi_\nu}{\partial u_\tau} &= \Phi_\nu, & \sum_{1}^{n+1}{}^{\tau} u_\tau \frac{\partial F_\nu}{\partial u_\tau} &= 0
\end{aligned} \\
{\scriptstyle (\nu = 1 \ldots n + 1)}
\end{gathered}
\right.
\end{equation}
together are the necessary and sufficient conditions for equations (4) and $(4')$ to hold identically.

But equations (5) and (6) are at the same time also the necessary and sufficient conditions for equations (3) to hold identically. For if equations (3) are to be fulfilled, it is in any case necessary that (4) and $(4')$ be satisfied identically. But this occurs, as we have just seen, if and only if the $F_\nu$ and $\Phi_\nu$ satisfy conditions (5) and (6). If this requirement is fulfilled, equations (4) and $(4')$ are identities, so that simultaneously an identity of the form:
\[
\sum_{1}^{n+1}{}^{\nu} \Phi_\nu F_\nu = \sum_{1}^{n+1}{}^{\nu} u_\nu x_\nu + C,
\]
also holds, but owing to the homogeneity conditions (6) this is possible if and only if $C$ vanishes. Under the assumptions made, therefore, all three equations (3) are fulfilled identically.

\textit{From this we see that the validity of equations \textup{(5)} and \textup{(6)} is necessary and sufficient for equations \textup{(2)} to represent a contact transformation of $R_n$.}

\end{kleindruck}
\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{106}

Mr~Killing has published a whole series of works on the foundations of geometry, of which however only two bear a group-theoretic character, namely the Braunsberg programme of 1884 already mentioned and an article appearing in Crelle's Journal in 1892 (Vol.~109, pp.~121---186).

We leave the programme of 1884 aside here, since the results deduced in it concerning the foundations of geometry are confined to the plane, but we will come back to this programme later for other reasons.

As regards now the article in Crelle's Journal, we cannot of course follow the whole long article from beginning to end; we must content ourselves with selecting some passages which particularly invite criticism.

After Mr~Killing has established certain axioms referring to points finitely distant from one another, he attempts in \mbox{\Go{lie-tg-III-en-Par-10}{§~10}} of his work (pp.~159 ff.) to prove the existence of a quadratic
\Folio{533}{Chapter 24}{lie-III-later}{\PrintNumber{533}{533}}arc element. In the process, however, he not only falls into the same error as Mr~von Helmholtz, but commits other essential errors as well.

The considerations on p.~161 appear unintelligible to us.

On p.~162 conclusions are drawn without further ado from the behaviour of infinitely neighbouring points as to that of points finitely distant from one another. Mr~Killing considers all transformations of a group which leave a definite point $P$ invariant, and assumes that the points $dx_1 \ldots dx_n$ infinitely neighbouring the point $P$ are transformed in such a way that a linear expression:
\[
c_1 dx_1 + \cdots + c_n dx_n
\]
remains invariant. From this he concludes that together with the point $P$ an $(n - 1)$-dimensional region through $P$ remains at rest. But this conclusion is evidently quite inadmissible, for under the assumptions made it is indeed certain that the group in question leaves a Pfaffian expression:
\[
\sum_{1}^{n}{}^{\nu} \alpha_\nu(x_1 \ldots x_n)\, dx_\nu
\]
invariant, but this expression determines an $(n - 1)$-times extended manifold through $P$ which remains at rest simultaneously with $P$ only if, when equated to zero, it yields an integrable Pfaffian equation.

On p.~163 operations are performed on the infinitesimal transformations of the linear homogeneous group considered there which are simply impermissible. It is no wonder, therefore, that Mr~Killing on p.~166 arrives at a wholly false proposition about linear homogeneous groups. That this proposition is false is shown already by the linear homogeneous group:
\begin{alignat*}{4}
  x_4 p_1 &{}+{}& 2 x_1 p_2 &{}+{}& 3 x_2 p_3 &      & \\
  x_1 p_1 &{}-{}&   x_2 p_2 &{}-{}& 3 x_3 p_3 &{}+{}& 3 x_4 p_4 \\
2 x_2 p_1 &{}+{}&   x_3 p_2 &     &           &{}+{}& 3 x_1 p_4
\end{alignat*}
in the four variables $x_1 \ldots x_4$ (cf. \mbox{\Go{lie-tg-III-en-S-187}{p.~187}} of this volume). For this group leaves no “plane figure” at rest; it is also not transitive, and yet it does not decompose space “into quadratic figures, each of which is moved into itself.”

In §\mbox{\Go{lie-tg-III-en-Par-11}{§~11}} and 12 of his work Mr~Killing proceeds from the assumption that the square of the arc element is a differential expression of the second degree whose determinant does not vanish, and asks---as we can express it---under what conditions this
\Folio{534}{Chapter 24}{lie-III-later}{\PrintNumber{534}{534}}arc element remains invariant under an $\frac{1}{2} n(n + 1)$-term group which induces a $\frac{1}{2} n(n - 1)$-term group on the line elements through every fixed real point in general position.

He gives three solutions to this problem. The first is based upon a combination of the investigations of Messrs \name{Christoffel} and \name{Lipschitz} with Lie's theory of the defining equations of a group. The third solution is merely a reshaping of the solution which Lie already published in 1885 in Vol.~X of his Norwegian archive (cf. \mbox{\Go{lie-tg-III-en-S-325}{p.~325}}), and yet this circumstance is not even mentioned. Finally, the second solution is based in part indeed on Killing's own investigations on the composition of groups, but to a still greater extent on Lie's theories\EDNote{fn90}{534}{*)}{It may be mentioned in passing that Mr~Killing confuses the concepts \textit{systatic} and \textit{imprimitive} as well as \textit{asystatic} and \textit{primitive}.}.

The preceding remarks, which could be considerably multiplied, show sufficiently that Killing's work marks no progress in the investigations on the foundations of geometry. This is the more to be wondered at since the whole theory of transformation groups was at Mr~Killing's disposal when preparing his work. That Mr~Killing did not consider it necessary to cite Lie's two large works on the foundations of geometry, which appeared as early as 1890, may be mentioned merely in passing.

\medskip

At this point Grassmann too may be recalled in a few words.

In an appendix to the reprint, published in 1878, of his Ausdehnungslehre of 1844, \name{Grassmann} speaks of the foundations of geometry and in doing so makes certain remarks directed against Riemann and Mr~von Helmholtz. These remarks, which incidentally were written during Grassmann's last illness and shortly before his death, show only that this outstanding geometer no longer came to study more closely the investigations of Riemann and Helmholtz and appreciate the achievements contained in them. It is especially noteworthy that Grassmann apparently overlooked in this connection that he himself had already pursued non-Euclidean geometry in a space of arbitrarily many dimensions in his Ausdehnungslehre of 1862. For the concept of the normal system, which Grassmann introduces on pp.~112 ff. of this Ausdehnungslehre, amounts simply to the fact that whenever in a space of $n$ dimensions Euclidean geometry
\Folio{535}{Chapter 24}{lie-III-later}{\PrintNumber{535}{535}}holds, in the bundle of the $\infty^{n-1}$ straight lines through a point of this space the \textit{non-Euclidean} geometry discovered by Riemann is valid.

Since Grassmann in 1862 could not yet know Riemann's trial lecture, this fact is indeed noteworthy, and since in any case it is not generally known, it is perhaps quite well to point it out for once.

\begin{center}\textbf{Concluding Remarks on Part V.}\end{center}

We will conclude this Part by giving ourselves a brief account of the scope of the investigations carried out in it.

The foundations of geometry are a domain whose treatment is difficult and, let us say so frankly, rather thankless. For among the many who have occupied themselves with it, there are only a few who have received recognition from all their successors, and none who has remained quite unchallenged.
If nevertheless Lie has not contented himself with reflecting on this subject (what mathematician would not do so at least occasionally?), if he has even published a whole series of larger and smaller works about it, he was prompted thereto by several reasons.

The original occasion was the fact that in Riemann's investigations on the foundations of geometry a definite mathematical problem occurs in whose treatment the \textit{whole of analysis} can be utilised. This Riemannian problem is the same one which we have hitherto usually designated as the Riemann-Helmholtz problem. In addition, however, there was the observation that all mathematicians who had hitherto treated this problem had fallen into a series of gross errors, which arose because the authors in question either possessed no group-theoretic concepts at all or only quite inadequate ones. It therefore appeared desirable to show, firstly, that a series of errors was present, and secondly, that group theory makes possible an unobjectionable treatment of the problem suggested by Riemann. In this manner it was also possible to make clear the effectiveness of group theory by an example of interest to everyone.

The task was therefore on the one hand to criticise previous works on the subject and on the other hand to furnish an actual settlement of that problem. The second part of this
\Folio{536}{Chapter 24}{lie-III-later}{\PrintNumber{536}{536}}task was essentially easier than the first. For since the authors of the works in question either possessed no group-theoretic knowledge at all or, if they possessed any, only very inadequate knowledge, their expositions are often unclear. Already in order to interpret their axioms and hypotheses one is often compelled oneself to make hypotheses and gradually to try different hypotheses. It is therefore no wonder if Lie in the course of time expressed different conceptions, particularly about Helmholtz's work. Even in the exposition given here it happens that the same conception has not been consistently carried through everywhere. Insofar as we have noticed that oversights have been caused thereby, we have already drawn attention to them.

But even if our expositions are not perfect in the respect just mentioned and probably in other respects as well, we yet believe that since Riemann's work they are the best that have been written on the problem suggested by Riemann.

\medskip

But what benefit does geometry now derive from our settlement of Riemann's problem? We wish to attempt to answer this question at least by way of indication.

Geometry should be founded in its various stages as far as possible in a purely geometrical way; that is a requirement which surely everyone will endorse.

For the first stage of geometry there are required firstly certain fundamental concepts, such as space, point, curve and surface, secondly, however, certain axioms, for example concerning the properties of the straight line, the existence of the sphere, and so forth. Every other conceivable stage is characterised by the introduction of particular axioms, one, for example, by the parallel axiom, another by Cantor's axiom. On this axiom the geometrical concepts of magnitude, such as area, arc length, etc., can be rationally founded, whereas Euclid in fact needs special axioms for this purpose.

The great question now is which axioms in each individual stage are not only sufficient but also necessary, in other words indispensable. By answering this question \textit{the whole problem of the foundations of geometry would be settled.} But there is scarcely a rigorous method for answering it.

Riemann has, \textit{even if probably unconsciously}, indicated a path on which one can at least achieve something. For Riemann restricts himself to considering a number manifold and
\Folio{537}{Chapter 24}{lie-III-later}{\PrintNumber{537}{537}}attempts to set up axioms which suffice for founding the geometry of this number manifold. From this it follows that in settling the problem concerning the foundations of geometry one can take the following path:

Let $Z$ be the axiom stating that $R_3$ is a number manifold. Further let $A$ be the axioms which, assuming axiom $Z$, are still necessary and sufficient for founding the geometry of $R_3$. Such a system $A$ of axioms, containing nothing superfluous, we have established in \mbox{\Go{lie-tg-III-en-Kap-23}{Chapter~23}}.

Since $Z$ and $A$ taken together contain no superfluous constituents, the axioms $A$ taken by themselves will certainly contain no dispensable constituents. One must therefore attempt, retaining axioms $A$, to add such further axioms, as simple as possible, that these together with axioms $A$ suffice for building up geometry.

In this consists the benefit which settling the problem set up by Riemann has for the foundations of geometry. In opening up the path that leads to this result consists at the same time in essence the service Riemann rendered to the foundations of geometry. Otherwise the value of Riemann's work lies more in the purely analytic domain.

\medskip

One would now have to take approximately the following path:

First one establishes certain \textit{fundamental concepts}, such as space, point, curve, surface, and in addition the concept of movement, which strictly speaking is indeed not necessary, but which, as Mr~de Tilly already rightly stressed, facilitates the language extraordinarily.

As the first \textit{axiom}, the following would be established: \textit{If a point $P$ is kept fixed, every other point can still describe a surface which does not pass through the fixed point $P$.} This implies that separate points remain separate under all movements.

One may surely assert that the concepts introduced here are irreducible, thus actual fundamental concepts, and likewise that the axiom established is irreducible.

As the next axiom one should probably set up: \textit{If two distinct points $P_1$ and $P_2$ are kept fixed, there are infinitely many points which remain at rest simultaneously, and these points form a single line passing through $P_1$ and $P_2$.}

These axioms certainly do not yet suffice, not even for the first stage of geometry, but we will not go into the matter further.

\Folio{538}{Chapter 24}{lie-III-later}{\PrintNumber{538}{538}}
Finally a brief indication of how one achieves in the simplest way from the group-theoretic standpoint the distinction between the Euclidean and the two non-Euclidean geometries of $R_n$. The group of Euclidean movements, by which we mean, of course, as invariably in the last chapters, the real group, contains a real invariant subgroup. Among the two groups of non-Euclidean movements there is none which contains a real invariant subgroup. As regards the distinction between the two groups of non-Euclidean movements, we restrict ourselves here to $R_3$. In this case the two groups have real four-term subgroups which, however, are integrable in the case of Lobachevskian geometry and nonintegrable in the case of Riemannian geometry.

\medskip

On \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} we already touched on the question whether the groups found there [1], [2], [4] can be transferred by point transformations of $R_3$ into projective groups of this space. At that time, however, we showed only that this question in any case for group [4] is to be answered in the negative. Now we wish to take up the question afresh and settle it completely.

If a group of point transformations of $R_3$ is to be similar to a projective group of this space, then according to \mbox{\Go{lie-tg-III-en-S-224}{p.~224}} f. it is necessary, but in general not yet sufficient, that it leave invariant a family of $\infty^4$ curves defined by two ordinary differential equations of the second order of the form:
\hypertarget{lie-tg-III-en-Kap-24-Eq-A}{}
\begin{equation}\tag{A}
\frac{d^2 y}{dx^2} = \varphi\!\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right), \qquad
\frac{d^2 z}{dx^2} = \chi\!\left(x, y, z, \frac{dy}{dx}, \frac{dz}{dx}\right)
\end{equation}
. We first set ourselves the more general problem of determining for each of the groups [1], [2], [4] all such families of curves as remain invariant under it. We regard here the quantities $x, y, z$ as \textit{complex} variables.

We premise the remark that for each of the groups [1], [2], [4] on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} the $\infty^2$ line elements through every fixed point in general position are transformed transitively.

Indeed, the origin of coordinates $x = y = z = 0$ is a point in general position in each of our three groups. If now we choose $x' : y' : z'$ as homogeneous coordinates of the $\infty^2$ line elements through the origin of coordinates, then the three linear homogeneous groups:
\hypertarget{lie-tg-III-en-Kap-24-Eq-B}{}
\begin{equation}\tag{B}
\left\{
\begin{gathered}
x' r',\; y' r,\; y' q' - c x' p' \\
x' r',\; y' r',\; x' p' + y' q' - c x' q' \\
x' q' + y' r',\; 2 x' p' + y' q'
\end{gathered}
\right.
\end{equation}
determine how these line elements are transformed under the groups [1], [2], [4] after keeping fixed the origin of coordinates (cf. Vol.~I, p.~603). But one easily verifies that each of the three groups (B) transforms the $\infty^2$ line elements $x' : y' : z'$ transitively. For if one adds the infinitesimal transformation $x' p' + y' q' + z' r'$ (see Vol.~I, p.~580), from each of the groups (B) one obtains a transitive group in the
\Folio{539}{Chapter 24}{lie-III-later}{\PrintNumber{539}{539}}variables $x', y', z'$. Accordingly none of the groups (B) possesses an invariant which would be homogeneous of order zero in $x', y', z'$.

We now wish to investigate which of the groups [1], [2], [4] on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} leave invariant a family of $\infty^4$ curves defined by two differential equations of form (A).

Let $G$ be any of our three groups and $S$ such a family of $\infty^4$ curves invariant under $G$. Through every point $P$ in general position there then pass $\infty^2$ distinct curves of the family $S$.
These $\infty^2$ curves are such that through each point $P'$ in general position in a certain neighbourhood of $P$ one and only one passes; likewise through each of the $\infty^2$ line elements of $P$ there passes in general one and only one. If, therefore, we keep fixed the point $P$ and an arbitrary line element $L$ in general position passing through it, the curve $C$ of the family $S$ determined by both remains at rest simultaneously. If on the other hand besides $P$ we also keep fixed an arbitrary point $P'$ in general position on the curve $C$ just defined, then $C$ likewise remains at rest.

Since under $G$ the $\infty^2$ line elements through the fixed point $P$ are transformed transitively and since $G$ itself is transitive, the largest subgroup $g$ of $G$ leaving $P$ and the line element $L$ at rest contains exactly one parameter. Since on the other hand after keeping fixed $P$, the point $P'$ can still assume $\infty^2$ distinct positions, the largest subgroup $g'$ of $G$ leaving the two points $P$ and $P'$ at rest likewise contains just one parameter. But now the one-term group $g$ is evidently at the same time the largest subgroup contained in $G$ under which the point $P$ and the curve $C$ remain at rest. If therefore we consider that for the one-term group $g'$ too the point $P$ and the curve $C$ retain their positions, we recognise that $g'$ coincides with $g$. This implies that under $g$ the point $P'$ also remains invariant, and since $P'$ was a point in general position on $C$, the same must hold for all points of the curve $C$.

\textit{If, therefore, one of the groups [1], [2], [4] leaves invariant a family $S$ of $\infty^4$ curves defined by two differential equations of form (A), then the group is such that whenever one keeps fixed a point $P$ in general position and a line element $L$ in general position passing through $P$, simultaneously all points on the curve of the family $S$ determined by $P$ and $L$ remain at rest.}

Now it is first easy to prove that the group [4], \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}, leaves no family of curves of the nature required here invariant.

Indeed, under group [4] the $\infty^2$ line elements through every fixed point $P$ in general position are transformed transitively, but by only a two-term group. If therefore besides $P$ one also keeps fixed a line element $L$ in general position passing through it, then every line element whatsoever passing through $P$ remains at rest. If now group [4] left invariant a family $S$ of the nature required here, then, when $P$ and $L$ are kept fixed, not only would each of the $\infty^2$ curves of $S$ passing through $P$ remain at rest, but according to the preceding, on each of these curves all points too would have to remain at rest. But since in general through every point of space there would pass one of these curves, from this it would follow that after keeping fixed $P$ and $L$, absolutely every
\Folio{540}{Chapter 24}{lie-III-later}{\PrintNumber{540}{540}}point of space would retain its position. This is a contradiction, for the group [4] contains a one-term subgroup under which $P$ and at the same time all the $\infty^2$ line elements through $P$ remain invariant, since it contains in the neighbourhood of every point $x_0, y_0, z_0$ in general position an infinitesimal transformation of second order in $x - x_0,\; y - y_0,\; z - z_0$ (see \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}).

But neither of the two groups [1] and [2] leaves invariant a family of curves of the nature required here either.

Let us first consider the group [1]. We keep fixed the origin of coordinates, which is indeed a point in general position, and besides it an arbitrary line element $x'_0 : y'_0 : z'_0$ in general position through the origin of coordinates. The transformations of [1] which then remain form a one-term group generated by the infinitesimal transformation:
\hypertarget{lie-tg-III-en-Kap-24-Eq-C}{}
\begin{equation}\tag{C}
c y'_0 x^2 p - x'_0 y^2 q + 2c (y'_0 x - x'_0 y) r \range{c \neq 0}
\end{equation}
. Now if a family $S$ of the required nature remained at rest under group [1], there would have to exist under the one-term group (C) an invariant curve passing through the origin of coordinates and through the line element $x'_0 : y'_0 : z'_0$, all of whose points remained at rest. But now all points invariant under the one-term group (C) are defined by the equations:
\[
c y'_0 x^2 = 0, \quad x'_0 y^2 = 0, \quad c (y'_0 x - x'_0 y) = 0
\]
(see Vol.~I, pp.~116 f.). However, these equations, as long as $x'_0 : y'_0 : z'_0$ is a line element in general position, are fulfilled only for the points of the straight line $x = y = 0$, and this straight line does not pass through the line element in question. Accordingly no family of curves $S$ of the required nature can remain invariant under [1].

In the case of group [2] the matter takes shape similarly. For here the origin of coordinates and the line element $x'_0 : y'_0 : z'_0$ remain invariant under the one-term group:
\hypertarget{lie-tg-III-en-Kap-24-Eq-D}{}
\begin{equation}\tag{D}
\left\{
\begin{aligned}
x'_0 x^2 p &+ \{ 2 x'_0 xy - (y'_0 + c x'_0) x^2 \} q +{} \\
           &+ 2 \{ x'_0 (y + cx) - (y'_0 + c x'_0) x \} r
\end{aligned}
\right.
\end{equation}
. But all points retaining their position under this one-term group are defined by the equations:
\begin{align*}
x'_0 x^2 = 0, \quad 2 x'_0 xy - (y'_0 + c x'_0) x^2 &= 0 \\
x'_0 (y + cx) - (y'_0 + c x'_0) x &= 0
\end{align*}
or, since $x'_0 : y'_0 : z'_0$ is to be a line element in general position, by the equations $x = y = 0$. Accordingly there is no curve passing through the origin of coordinates and through the line element $x'_0 : y'_0 : z'_0$, all of whose points remain at rest under one-term group (D), and from this it follows again that group [2] too leaves no
\Folio{541}{Chapter 24}{lie-III-later}{\PrintNumber{541}{541}}family of $\infty^4$ curves of the nature required here invariant\EDNote{fn91}{541}{*)}{It is of great interest to determine all continuous groups of $R_3$ which leave invariant a family of $\infty^4$ curves of the nature considered here. We mention here only that these groups, as one easily verifies, are all finite.}.

Thus the problem which we set ourselves on \mbox{\Go{lie-tg-III-en-S-538}{p.~538}} is settled. It has been proved that none of the groups [1], [2], [4] on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} leaves invariant a family of $\infty^4$ curves defined by two differential equations of form (A). From this it follows evidently at the same time that none of these groups can be transferred by a point transformation of $R_3$ into a projective group.

What we have found about the groups on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} transfers of course immediately to groups 6, 7, 8, 9, 11 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}}, which are indeed similar to the groups [1], [2], [4] on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}}. It therefore follows that none of the groups 6, 7, 8, 9, 11 leaves invariant a family of $\infty^4$ curves satisfying two differential equations of form (A), and that none of these groups is similar by a point transformation of $R_3$ to a projective group of this space. Now according to Theor.~19, \mbox{\Go{lie-tg-III-en-S-292}{p.~292}}, none of the projective groups 1 \ldots\ 5 on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} can be transferred again into a projective group by a nonprojective transformation. On the other hand, as one easily verifies, the same property belongs to the projective group 10 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}}. Accordingly there follows from \mbox{\Go{lie-tg-III-en-Thm-37}{Theorem~37}}, \mbox{\Go{lie-tg-III-en-S-433}{p.~433}}, the further proposition:

\textit{If a real projective group of space $x, y, z$ is such that with respect to it two points have one and only one invariant and more than two points have no essential invariant, then it is six-term and can be transferred by a real projective transformation of the space $x, y, z$ either into one of the groups 1 \ldots\ 5 on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} or into group 10 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}}.}

\medskip

We saw earlier that none of the groups 6, 7, 8, 9, 11 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}} leaves invariant a family of $\infty^4$ curves satisfying two differential equations of form (A). From this it follows according to \mbox{\Go{lie-tg-III-en-S-539}{p.~539}} that none of the groups named is such that when two arbitrary points $P_1$ and $P_2$ are kept fixed, all the points of a continuous curve between $P_1$ and $P_2$ remain at rest. One can also verify this directly. For if in one of the groups 6, 7, 8, 9, 11 one keeps fixed the origin of coordinates and in addition any point $x_0, y_0, z_0$ which with respect to the origin of coordinates is in general position, one finds in each case that simultaneously all points of the two straight lines $x = y = 0$ and $x = x_0,\; y = y_0$ remain at rest, and no other points. Thus there do indeed remain infinitely many fixed points, but these form no continuous curve between the origin of coordinates and the point $x_0, y_0, z_0$.

This implies that the groups 6, 7, 8, 9, 11 do not fulfil \gesperrt{\textit{Euclid's}} \textit{straight-line axiom}, for this axiom requires that between any two points $P_1$ and $P_2$ one and only one continuous curve exist all of whose points remain at rest when $P_1$ and $P_2$ are kept fixed.

\Folio{542}{Chapter 24}{lie-III-later}{\PrintNumber{542}{542}}
Finally one easily verifies that group 10 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}} does not fulfil the axiom of the straight line either. For if for this group one keeps fixed the origin of coordinates and any other point $x_0, y_0, z_0$ in general position, then absolutely all points of the plane $y_0 x - x_0 y = 0$ remain at rest. Thus here the requirement is not fulfilled that between the two fixed points there exist only \textit{one} curve all of whose points remain at rest.

From this one sees that groups 1 \ldots\ 5 on \mbox{\Go{lie-tg-III-en-S-433}{p.~433}} are the only real groups of $R_3$ under which two points have one and only one invariant and more than two points have no essential invariant, and for which moreover the straight-line axiom is fulfilled. \textit{Thus by the axiom of the straight line, among the groups of \mbox{\Go{lie-tg-III-en-Thm-37}{Theorem~37}}, all those to which a quadratic arc element belongs are distinguished.}

\medskip

Finally, two further remarks, of which one is to serve to correct, the other to complete what went before.

On \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} it is said that the parameter $c$ is essential in both cases and cannot be eliminated. But this assertion is correct only for group [1]; in group [2], on the other hand, the parameter $c$ can after all be eliminated.

Indeed, if $c \neq 0$, one can by the transformation:
\[
x_1 = cx, \quad y_1 = y, \quad z_1 = \frac{z}{c}
\]
always arrange that $c = 1$. In place of the single group [2] with the arbitrary parameter $c$, therefore, one must insert in the table on \mbox{\Go{lie-tg-III-en-S-426}{p.~426}} the two groups:
\begin{equation}\tag*{[2$'$]}
\boxed{p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq,\; x^2 p + 2xyq + 2yr}
\end{equation}
\begin{equation}\tag*{[2$''$]}
\boxed{\begin{gathered}
p,\; q,\; xq + r,\; x^2 q + 2xr,\; xp + yq + r \\
x^2 p + 2xyq + 2(x + y)r
\end{gathered}}
\end{equation}
neither of which contains a parameter any more. The same two groups are of course to be inserted in place of group 9 in the table on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}}\EDNote{fn92}{542}{*)}{This agrees with Lie's statements in his first short work on the subject (Leipz. Ber. 1886, p.~341).}.

\medskip

We mentioned on \mbox{\Go{lie-tg-III-en-S-460}{p.~460}} that group 7 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}} possesses a remarkable property. For if under this group one keeps fixed a point $P$, the $\infty^2$ real points of every pseudosphere with centre $P$ are transformed by a three-term real group similar to the group of Euclidean movements of the plane, whereas
\Folio{543}{Chapter 24}{lie-III-later}{\PrintNumber{543}{543}}the $\infty^2$ real line elements through $P$ are transformed by a projective group which is dualistic to the group of Euclidean movements of the plane.

We will now further add that groups 6, 8 and 9 on \mbox{\Go{lie-tg-III-en-S-434}{p.~434}} behave in exactly the same way: if under such a group one keeps fixed a point $P$, then the $\infty^2$ real points of every pseudosphere with centre $P$ are transformed by a three-term real group $g$, the $\infty^2$ real line elements through $P$ are transformed by a three-term real projective group $\mathfrak{g}$, and these two groups $g$ and $\mathfrak{g}$ are similar to one another by a real contact transformation of the plane, but not by a point transformation.

This remarkable property of the groups named has as its consequence that whenever one keeps fixed the point $P$ and in addition another point $P'$ in general position, simultaneously at each of the two points $P$ and $P'$ a surface element in general position remains at rest.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}
\Folio{544}{Chapter 24}{lie-III-later}{\PrintNumber{544}{544}}
\LieAbtheilung{lie-tg-III-en}{VI}{General Considerations on Finite Continuous Groups}{Part VI. General Considerations on Finite Continuous Groups}

The present Part forms the conclusion of the third Volume and thereby the conclusion of the entire work on \textit{finite} continuous transformation groups. It contains a series of general investigations which in character stand closest to those of the first Volume.

In Chapter 25 we occupy ourselves afresh with the propositions which form the basis of the whole of group theory. But now, when we are completely familiar with the concepts of infinitesimal transformation, one-term group, family of infinitesimal transformations, family of one-term groups and others, we can consider these propositions from a higher standpoint. We therefore now discuss at length the conceptual content of these propositions and in particular the conceptual content of the proofs which we gave for them earlier. By this we first obtain the right insight into the nature of the propositions in question and of their proofs, and at the same time noteworthy new results as well.

Incidentally we could go even further. For the concepts just mentioned: infinitesimal transformation, etc., which in what follows we presuppose as known, possess an altogether elementary character, whereas in Volume I we obtained them as outcomes of very general considerations. It would therefore be easy to develop these concepts themselves independently afresh too, and thus make the considerations of \mbox{\Go{lie-tg-III-en-Kap-25}{Chapter~25}} wholly independent of everything preceding. We consider it, however, superfluous to carry this out.

In Volume I we saw that every $r$-term group can be brought into a certain canonical form by introducing new parameters. When the finite equations of the group were given, the new parameters in question were defined by certain ordinary differential equations (see Vol.~I, Chap.~4 and p.~171). Now in Chapter 26 we show that these differential equations
\Folio{545}{Chapter 25}{lie-III-later}{\PrintNumber{545}{545}}can always be integrated and that, even in the most unfavourable case, their solution requires, besides differentiations and eliminations, only a certain number of mutually independent quadratures. We draw important conclusions from this.

\mbox{\Go{lie-tg-III-en-Kap-27}{Chapter~27}} gives the determination of all transitive $r$-term groups of given composition; it continues the developments of Chapter~22 of Vol. I.

In Vol. I we have already occupied ourselves in several chapters with the theory of the composition of finite continuous groups; we need mention only the chapters on the adjoint group, on composition and isomorphism, on the similarity of $r$-term groups and on the determination of all $r$-term groups of given composition (Vol. I, Chaps. 16, 17, 19 and 22). We now devote a new chapter, the twenty-eighth, to this extraordinarily important theory. Whereas in Vol. I we confined ourselves to the propositions on composition which are required for founding the general theory of finite continuous groups, in \mbox{\Go{lie-tg-III-en-Kap-28}{Chap.~28}} we treat the theory of composition more for its own sake. However, we restrict ourselves almost entirely to propositions which \emphasis{Lie} already possessed in the year 1884 and had published at that time. We shall speak only in the concluding chapter of the investigations which have been carried out by others on the subject since 1886.

Finally, in \mbox{\Go{lie-tg-III-en-Kap-29}{Chapter~29}} we give a brief critical survey of the more recent work in the field of finite continuous transformation groups.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{25}{The Fundamental Theorems of Group Theory.}{Chapter 25. The Fundamental Theorems of Group Theory.}

If one wishes to have a survey of the propositions upon which the whole theory of finite continuous groups is built, it is best to distinguish three propositions which may fittingly be designated as \textit{the three fundamental theorems of group theory}.

Each of these three fundamental theorems is a double proposition, that is, it actually consists of two propositions, one of which is in each case \textit{the converse of the other}.

The \textit{first fundamental theorem} asserts that every $r$-term group satisfies certain differential equations of a quite special nature,
\Folio{546}{Chapter 25}{lie-III-later}{\PrintNumber{546}{546}}namely the so-called fundamental differential equations, and that conversely every family of $\infty^r$ transformations which satisfies differential equations of this kind and also contains the identity transformation forms an $r$-term group.

The \textit{second fundamental theorem} asserts that every $r$-term group with transformations inverse by pairs is generated by $r$ independent infinitesimal transformations: $X_1 f \ldots X_r f$, which stand in pairwise relations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-A}{}
\begin{equation}\tag{A}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
and that conversely $r$ independent infinitesimal transformations which stand in these relations always generate an $r$-term group with transformations inverse by pairs.

Finally, the \textit{third fundamental theorem} asserts that the $r^3$ constants $c_{iks}$ which occur in equations (A) satisfy certain relations, and that conversely for every given system of $r^3$ constants $c_{iks}$ which satisfies the relations in question, $r$ independent infinitesimal transformations: $X_1 f \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} X_r f$ can be found which stand precisely in relations (A).

None of these three fundamental theorems can be dispensed with if one wishes to erect a complete edifice of group theory; if, on the other hand, one asks which of them is used most frequently, one must say that the second fundamental theorem finds incomparably the most frequent application in all investigations in group theory. Hence we also designate this second proposition as the \textit{main theorem} of the whole of group theory.

We shall now discuss the three \textit{fundamental theorems} in succession in somewhat more detail; our principal concern is to make the conceptual content of these propositions and of the proofs given earlier for them as transparent as possible. We remark at once, however, that in doing so we leave aside all questions concerning the regions within which the functions occurring are defined, and refer with respect to these questions to the developments in Vol. I.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{107}

Let the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-1}{}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
with the $r$ essential parameters: $a_1 \ldots a_r$ represent an arbitrary family of $\infty^r$ distinct transformations, and thus for the moment
\Folio{547}{Chapter 25}{lie-III-later}{\PrintNumber{547}{547}}not necessarily an $r$-term group; for brevity let the transformation (1) of this family be denoted by $S_{(a)}$.

Now if $S_{(a+\delta a)}$ is an arbitrary transformation contained in the family (1) which is infinitely close to the transformation $S_{(a)}$, one can compose $S_{(a+\delta a)}$ in two different ways from the transformation $S_{(a)}$ and an infinitesimal transformation, namely either by first executing the transformation $S_{(a)}$ and then the infinitesimal transformation: $S_{(a)}^{-1} S_{(a+\delta a)}$, or by first executing the infinitesimal transformation: $S_{(a+\delta a)} S_{(a)}^{-1}$ and then the transformation $S_{(a)}$.

\textit{By the two infinitely close transformations: $S_{(a)}$ and $S_{(a+\delta a)}$ of the family (1), therefore, two infinitesimal transformations are defined: $S_{(a)}^{-1} S_{(a+\delta a)}$ and $S_{(a+\delta a)} S_{(a)}^{-1}$.} The identity:
\[
S_{(a)}^{-1} \mathbin{.} S_{(a+\delta a)} S_{(a)}^{-1} \mathbin{.} S_{(a)} = S_{(a)}^{-1} S_{(a+\delta a)}
\]
shows, however, that these two infinitesimal transformations stand in a very simple relation to one another: \textit{the transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ is obtained by introducing new variables into the transformation $S_{(a+\delta a)} S_{(a)}^{-1}$ by virtue of the transformation $S_{(a)}$.}

If one supposes that by resolving equations (1) with respect to $x_1 \ldots x_n$ one obtains:
\hypertarget{lie-tg-III-en-Kap-25-Eq-1p}{}
\begin{equation}\tag{1'}
x_i = F_i(x_1' \ldots x_n';\; a_1 \ldots a_r) \range{i = 1 \ldots n},
\end{equation}
then one can in fact write down the infinitesimal transformations just discussed. One finds for the infinitesimal transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ the equations:
\[
x_i' = f_i\bigl(F_1(x, a) \ldots F_n(x, a);\; a_1 + \delta a_1, \ldots, a_r + \delta a_r\bigr),
\]
which, owing to the identities:
\[
f_i\bigl(F_1(x, a) \ldots F_n(x, a);\; a_1 \ldots a_r\bigr) \equiv x_i
\]
assume the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-2}{}
\begin{equation}\tag{2}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \range{i = 1 \, \ldotp\;\ldotp \, n}
\end{equation}
For the infinitesimal transformation $S_{(a+\delta a)} S_{(a)}^{-1}$, on the other hand, one likewise finds the equations:
\[
x_i' = F_i\bigl(f_1(x, a + \delta a) \ldots f_n(x, a + \delta a);\; a_1 \ldots a_r\bigr),
\]
from which, by expansion in the infinitely small quantities $\delta a_1 \allowbreak{}\ldots \delta a_r$, the equations:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{n}{}^{\nu} \frac{\partial f_\nu(x, a)}{\partial a_k} \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial \mathfrak{x}_\nu}\right]_{\mathfrak{x} = f(x, a)} \range{i = 1 \ldots n}
\]
\Folio{548}{Chapter 25}{lie-III-later}{\PrintNumber{548}{548}}result. These equations can, however, be considerably simplified. From the identity:
\[
F_i\bigl(f_1(x, a) \ldots f_n(x, a);\; a_1 \ldots a_r\bigr) \equiv x_i
\]
there follows, namely, by differentiation with respect to $a_k$:
\[
\sum_{1}^{n}{}^{\nu} \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial \mathfrak{x}_\nu}\right]_{\mathfrak{x} = f(x, a)} \frac{\partial f_\nu(x, a)}{\partial a_k} + \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = f(x, a)} \equiv 0,
\]
and so the infinitesimal transformation $S_{(a+\delta a)} S_{(a)}^{-1}$ receives the simple form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-3}{}
\begin{equation}\tag{3}
x_i' = x_i - \sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial F_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = f(x, a)} \range{i = 1 \ldots n}.
\end{equation}
One could have arrived at this form still more quickly if one had observed that
\[
S_{(a+\delta a)} S_{(a)}^{-1} = \Bigl(\bigl(S_{(a)}^{-1}\bigr)^{-1} S_{(a+\delta a)}^{-1}\Bigr)^{-1},
\]
an equation which, clothed in formulas, leads immediately to equations (3).

\medskip

If one assigns definite values to the $a$ but leaves the $\delta a$ arbitrary, equations (2) and (3) represent two families of infinitesimal transformations which are associated by equations (1) with the transformation $x_i' = f_i(x, a)$. It is easy to see that in general both families consist of $\infty^{r-1}$ distinct infinitesimal transformations each.

Indeed, the infinitesimal transformations (2) are all linearly deduced from the $r$ infinitesimal transformations:
\[
Z_k f = \sum_{1}^{n}{}^{i} \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \frac{\partial f}{\partial x_i}. \range{k = 1 \ldots r}
\]
Under the assumptions made, however, the $r$ parameters $a_1 \ldots a_r$ in equations (1) are essential, which, according to Vol. I, p. 13, occurs if and only if it is impossible to specify $r$ functions $\chi_1 \ldots \chi_r$ of the $a$ alone, not all vanishing, such that the $n$ equations:
\[
\sum_{1}^{r}{}^{k} \chi_k(a_1 \ldots a_r) \frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k} = 0 \range{i = 1 \ldots n}
\]
hold identically. Consequently the infinitesimal transformations $Z_1 f \ldots Z_r f$ likewise cannot satisfy a relation of the form:
\Folio{549}{Chapter 25}{lie-III-later}{\PrintNumber{549}{549}}\[
\sum_{1}^{r}{}^{k} \chi_k(a_1 \ldots a_r) Z_k f = 0
\]
without $\chi_1 \ldots \chi_r$ all vanishing. This implies that the $r$ infinitesimal transformations $Z_1 f \ldots Z_r f$ are independent of one another for general values of the $a$, and this in turn amounts to the family (2) consisting of $\infty^{r-1}$ distinct infinitesimal transformations for every system of values $a_1 \ldots a_r$ in general position. The same naturally holds for the family (3), for the family (2) is obtained from it by introducing new variables by virtue of the transformation $S_{(a)}$.

\textit{We thus see that the family of the $\infty^r$ transformations (1) associates with each of its transformations $S_{(a)}$ two families (2) and (3) of $\infty^{r-1}$ infinitesimal transformations each. These two families are so constituted that every transformation $S_{(a+\delta a)}$ of family (1) which is infinitely close to the transformation $S_{(a)}$ is obtained either by first executing $S_{(a)}$ and then a suitable infinitesimal transformation of family (2), or by first executing a suitable infinitesimal transformation of family (3) and then the transformation $S_{(a)}$.}

One circumstance in particular which follows from the considerations just made should also be mentioned: conversely, if family (2) contains, for general values of the $a$, $r$ independent infinitesimal transformations and thus consists of $\infty^{r-1}$ distinct infinitesimal transformations, then family (1) at the same time consists of $\infty^r$ distinct finite transformations. \textit{Consequently the requirement that family (2) should contain precisely $r$ independent infinitesimal transformations for general values of $a_1 \ldots a_r$ coincides with the requirement that the $r$ parameters $a_1 \ldots a_r$ in equations (1) should be essential.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{108}

Let us now suppose in particular that the $\infty^r$ transformations (1) form an $r$-term group, so that the equations which result from (1) and:
\hypertarget{lie-tg-III-en-Kap-25-Eq-4}{}
\begin{equation}\tag{4}
x_i'' = f_i(x_1' \ldots x_n';\; b_1 \ldots b_r) \range{i = 1 \ldots n}
\end{equation}
by elimination of the $x'$, namely the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-5}{}
\begin{equation}\tag{5}
x_i'' = f_i\bigl(f_1(x, a) \ldots f_n(x, a);\; b_1 \ldots b_r\bigr) \range{i = 1 \ldots n}
\end{equation}
can take the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-5p}{}
\begin{equation}\tag{5'}
x_i'' = f_i(x_1 \ldots x_n;\; c_1 \ldots c_r) \range{i = 1 \ldots n}
\end{equation}
\Folio{550}{Chapter 25}{lie-III-later}{\PrintNumber{550}{550}}where the $c$ are certain functions:
\hypertarget{lie-tg-III-en-Kap-25-Eq-6}{}
\begin{equation}\tag{6}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}
\end{equation}
of the $a$ and $b$ alone. This assumption can evidently be expressed more briefly by the symbolic equation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-7}{}
\begin{equation}\tag{7}
S_{(a)} S_{(b)} = S_{(c)}.
\end{equation}

If we assign fixed values to the $b$ while leaving the $a$ arbitrary, the left-hand side of equation (7) obviously determines a family of $\infty^r$ transformations; the same must hold for the right-hand side, and consequently the $c_k$ are independent functions of $a_1 \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} a_r$. In exactly the same way it follows that the $c_k$ are also independent functions of $b_1 \ldots b_r$: in short, equations (6) can be resolved both with respect to the $a$ and with respect to the $b$, a result which we derived in Vol. I (on pp. 17 f.) in a purely analytic but consequently rather cumbersome manner.

From equation (7) the following follows immediately:
\[
S_{(a+\delta a)} S_{(b+\delta b)} = S_{(c+\delta c)},
\]
where the $\delta c$ are found from equations (6) by differentiation. Since equations (6) can be resolved with respect to both $a_1 \ldots a_r$ and $b_1 \ldots b_r$, we can always determine the $\delta a$ and the $\delta b$ so that the $\delta c$ all vanish; the corresponding values of the $\delta a$ and $\delta b$ are then defined by the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-8}{}
\begin{equation}\tag{8}
\sum_{1}^{r}{}^{j} \left\{\frac{\partial \varphi_k(a, b)}{\partial a_j} \delta a_j + \frac{\partial \varphi_k(a, b)}{\partial b_j} \delta b_j\right\} = 0 \range{k = 1 \ldots r}
\end{equation}
and, as soon as these equations are satisfied, we have:
\hypertarget{lie-tg-III-en-Kap-25-Eq-9}{}
\begin{equation}\tag{9}
S_{(a+\delta a)} S_{(b+\delta b)} = S_{(c)} = S_{(a)} S_{(b)}.
\end{equation}
But according to \mbox{\Go{lie-tg-III-en-Par-107}{§~107}} we can obtain the transformation $S_{(a+\delta a)}$ by first executing the transformation $S_{(a)}$ and then the infinitesimal transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ belonging to family (2), and we can likewise obtain $S_{(b+\delta b)}$ if we first execute the infinitesimal transformation $S_{(b+\delta b)} S_{(b)}^{-1}$ and then the transformation $S_{(b)}$. Consequently we can also write equation (9):
\[
S_{(a)} \mathbin{.} S_{(a)}^{-1} S_{(a+\delta a)} \mathbin{.} S_{(b+\delta b)} S_{(b)}^{-1} \mathbin{.} S_b = S_{(a)} \mathbin{.} S_{(b)},
\]
and from this follows:
\[
S_{(a)}^{-1} S_{(a+\delta a)} \mathbin{.} S_{(b+\delta b)} S_{(b)}^{-1} = 1,
\]
that is, equal to the identity transformation. \textit{The two infinitesimal transformations $S_{(a)}^{-1} S_{(a+\delta a)}$ and $S_{(b+\delta b)} S_{(b)}^{-1}$ are thus, under}
\Folio{551}{Chapter 25}{lie-III-later}{\PrintNumber{551}{551}}\textit{the assumptions made, inverse to one another}; since moreover the transformation inverse to $S_{(b+\delta b)} S_{(b)}^{-1}$ evidently has the form $S_{(b-\delta b)} S_{(b)}^{-1}$, we finally obtain:
\hypertarget{lie-tg-III-en-Kap-25-Eq-10}{}
\begin{equation}\tag{10}
S_{(a)}^{-1} S_{(a+\delta a)} = S_{(b-\delta b)} S_{(b)}^{-1}.
\end{equation}

Equation (10) is a consequence of equation (7), but it no longer contains the quantities $c_1 \ldots c_r$. Now since the $a$ and $b$ in themselves are connected by no relation whatsoever, equation (10) must be valid, with $a_1 \ldots a_r$ and $b_1 \ldots b_r$ arbitrarily chosen, for all values of the $\delta a_k$ and $\delta b_k$ which satisfy equations (8). But equations (8) can be resolved with respect to the $\delta a_k$ as well as the $\delta b_k$ and hence can be written either in the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-8p}{}
\begin{equation}\tag{8'}
\delta b_j = \sum_{1}^{r}{}^{k} \Psi_{jk}(a_1 \ldots a_r;\; b_1 \ldots b_r)\, \delta a_k \range{j = 1 \ldots r}
\end{equation}
or in the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-8pp}{}
\begin{equation}\tag{8''}
\delta a_j = \sum_{1}^{r}{}^{k} A_{kj}(a_1 \ldots a_r;\; b_1 \ldots b_r)\, \delta b_k \range{j = 1 \ldots r}
\end{equation}
(cf. Vol. I, pp. 29 and 30); from them there consequently follows neither a relation between $\delta b_1 \allowbreak{}\ldots \delta b_r$ alone nor one between $\delta a_1 \allowbreak{}\ldots \delta a_r$ alone. If therefore we imagine two arbitrarily but fixedly chosen systems of values in general position substituted for $a_1 \ldots a_r$ and $b_1 \ldots b_r$ and the $\delta a$ and $\delta b$ subjected to equations (8) but otherwise quite arbitrary, the left-hand side of (10) represents the first of the two families of $\infty^{r-1}$ infinitesimal transformations each which according to \mbox{\Go{lie-tg-III-en-Par-107}{§~107}} are associated with the transformation $S_{(a)}$; the right-hand side of (10), on the other hand, represents the second of the two families of $\infty^{r-1}$ infinitesimal transformations each which are associated with the transformation $S_{(b)}$, for it is obvious that the family of the $\infty^{r-1}$ infinitesimal transformations $S_{(b-\delta b)} S_{(b)}^{-1}$ is identical with the family $S_{(b+\delta b)} S_{(b)}^{-1}$. Therefore equation (10) asserts that the first of the two families of $\infty^{r-1}$ infinitesimal transformations associated with $S_{(a)}$ coincides with the second of the two families associated with $S_{(b)}$.

If we now keep only $b_1 \ldots b_r$ fixed while allowing $a_1 \ldots a_r$ to vary, it follows from (10) that the family of the $\infty^{r-1}$ infinitesimal transformations $S_{(a)}^{-1} S_{(a+\delta a)}$ always remains the same, however $a_1 \ldots a_r$ may vary. In precisely the corresponding manner one recognizes that the family of the $\infty^{r-1}$ infinitesimal transformations $S_{(b-\delta b)} S_{(b)}^{-1}$ also does not vary with $b_1 \ldots b_r$. Now since by equation (10) the two families $S_{(a)}^{-1} S_{(a+\delta a)}$ and $S_{(b-\delta b)} S_{(b)}^{-1}$
\Folio{552}{Chapter 25}{lie-III-later}{\PrintNumber{552}{552}}coincide, this also implies that the two families of $\infty^{r-1}$ infinitesimal transformations represented by the two expressions $S_{(a)}^{-1} S_{(a+\delta a)}$ and $S_{(a+\delta a)} S_{(a)}^{-1}$ are identical with one another and neither varies with $a_1 \ldots a_r$\EDNote{fn93}{552}{*)}{Although even here we do not enter into the investigation of the regions within which the functions occurring are defined, we cannot suppress one remark. From the preceding considerations it follows that the assumptions made in Vol. I on pp. 15 f. can be replaced by more general ones. One need not require that within the regions $(x)$ and $(a)$ defined there, two smaller regions $((x))$ and $((a))$ exist, so constituted that whenever the $a$ and $b$ lie within $((a))$ and the $x$ within $((x))$, the $x'$ at the same time fall in the region $(x)$ and the $c$ in the region $(a)$; rather, it suffices to assume that in the region $(x)$ there exists a smaller region $((x))$ and in the region $(a)$ two smaller regions $((a))$ and $((b))$, so constituted that whenever the $x$ lie in $((x))$, the $a$ in $((a))$ and the $b$ in $((b))$, the $x'$ belong to the region $(x)$ and the $c$ to the region $(a)$.}.

We see from this that all the families of $\infty^{r-1}$ infinitesimal transformations which family (1) associates with the $\infty^r$ transformations belonging to it are identical with one another as soon as family (1) forms an $r$-term group. In other words:

\textit{To every $r$-term group (1) of $\infty^r$ point transformations belongs a \emphasis{quite} definite family of $\infty^{r-1}$ infinitesimal transformations. This family consists of all infinitesimal transformations which can be linearly deduced from $r$ certain mutually independent infinitesimal transformations, and it is so constituted that from every transformation $S_{(a)}$ of group (1) one can obtain every infinitely close transformation $S_{(a+\delta a)}$ of the group by either first executing the transformation $S_{(a)}$ followed by a suitable infinitesimal transformation of the family in question, or first executing a suitable infinitesimal transformation of this family followed by the transformation $S_{(a)}$.}

Let us now see what analytic results follow from the conceptual deliberations just undertaken.

According to p. 547, the infinitesimal transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ is represented by the equations:
\begin{equation}\tag{2}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \range{i = 1 \ldots n}
\end{equation}
and the infinitesimal transformation $S_{(b-\delta b)} S_{(b)}^{-1}$, according to p. 548, by the equations:
\Folio{553}{Chapter 25}{lie-III-later}{\PrintNumber{553}{553}}
\hypertarget{lie-tg-III-en-Kap-25-Eq-3p}{}
\begin{equation}\tag{3'}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta b_k \left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} \range{i = 1 \ldots n}.
\end{equation}
If one subjects the $\delta a$ and $\delta b$ in particular to equations (8), then equation (10) holds; by virtue of (8) we therefore have:
\[
\sum_{1}^{r}{}^{k} \delta a_k \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} = \sum_{1}^{r}{}^{k} \delta b_k \left(\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)}
\]
for all values of the $x$, $a$ and $b$. If therefore we express the $\delta b$ in terms of the $\delta a$ with the aid of equations $(8')$, which are equivalent to (8), and take into account that no relation exists between $\delta a_1 \allowbreak{}\ldots \delta a_r$ alone, we obtain:
\hypertarget{lie-tg-III-en-Kap-25-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
\left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} \equiv \sum_{1}^{r}{}^{j} \Psi_{jk}(a, b) \left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_j}\right]_{\mathfrak{x} = f(x, b)} \\
\range{i = 1 \ldots n;\; k = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}
In the same way, by making use of equations $(8'')$, we obtain the identities equivalent to (11):
\hypertarget{lie-tg-III-en-Kap-25-Eq-12}{}
\begin{equation}\tag{12}
\left\{
\begin{gathered}
\left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} \equiv \sum_{1}^{r}{}^{j} A_{kj}(a, b) \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_j}\right]_{\mathfrak{x} = F(x, a)} \\
\range{i = 1 \ldots n;\; k = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}
Here, as already indicated above, the $\Psi$ and the $A$ have the same meaning as on pp. 29 f. of Vol. I. On the other hand, according to the notation used on p. 28 there:
\hypertarget{lie-tg-III-en-Kap-25-Eq-13}{}
\begin{equation}\tag{13}
\left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} = \Phi_{ki}(x_1 \ldots x_n;\; b_1 \ldots b_r);
\end{equation}
To be sure, the $\Phi$ were then formed in another way, but one easily convinces oneself that the left-hand side of (13) agrees with the function $\Phi_{ki}(x, b)$ formed at that time.

Since identities (11) and (12) are valid for all values of the $x$, the $a$ and the $b$, they remain satisfied even if one substitutes for $b_1 \ldots b_r$ any fixed system of values $\omega_1 \allowbreak{}\ldots \omega_r$ in general position. If one does that and employs the same abbreviations as on p. 31 of Vol. I, one obtains from (11) and (12) the following new identities:
\hypertarget{lie-tg-III-en-Kap-25-Eq-11p}{}
\begin{align}
\left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_k}\right]_{\mathfrak{x} = F(x, a)} &\equiv \sum_{1}^{r}{}^{j} \psi_{jk}(a)\, \xi_{ji}(x) \tag{11'} \\
\xi_{ki}(x) &\equiv \sum_{1}^{r}{}^{j} \alpha_{kj}(a) \left[\frac{\partial f_i(\mathfrak{x}, a)}{\partial a_j}\right]_{\mathfrak{x} = F(x, a)}, \tag{12'}
\end{align}
\Folio{554}{Chapter 25}{lie-III-later}{\PrintNumber{554}{554}}which are naturally also equivalent to one another. Finally, from $(11')$ and (12) there follows the further identity:
\hypertarget{lie-tg-III-en-Kap-25-Eq-12pp}{}
\begin{equation}\tag{12''}
\left[\frac{\partial F_i(\mathfrak{x}, b)}{\partial b_k}\right]_{\mathfrak{x} = f(x, b)} = \sum_{1}^{r}{}^{\tau} \left\{\sum_{1}^{r}{}^{j} A_{kj}(a, b)\, \psi_{\tau j}(a)\right\} \xi_{\tau i}(x).
\end{equation}

With this, the result at which we arrived earlier through conceptual deliberations is expressed analytically. Since, under the assumptions made, the determinant of the $\psi_{jk}(a)$ has a finite value different from zero, the identities $(11')$ immediately show that the $\infty^{r-1}$ infinitesimal transformations $S_{(a)}^{-1} S_{(a+\delta a)}$ represented by equations (2) on p. 552 are linearly deduced from the $r$ infinitesimal transformations:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i}. \range{k = 1 \ldots r}
\]
The identities $(12'')$ similarly show that the same holds of the $\infty^{r-1}$ infinitesimal transformations $S_{(b+\delta b)} S_{(b)}^{-1}$. But this implies that the $r$ infinitesimal transformations $X_1 f \ldots X_r f$ are independent of one another and that the family of $\infty^{r-1}$ infinitesimal transformations represented by the expression:
\hypertarget{lie-tg-III-en-Kap-25-Eq-14}{}
\begin{equation}\tag{14}
\sum_{1}^{r}{}^{k} \lambda_k X_k f
\end{equation}
with the $r$ parameters $\lambda_1 \allowbreak{}\ldots \lambda_r$ is precisely the family of $\infty^{r-1}$ infinitesimal transformations that belongs to group (1) in the sense of p. 552.

If one makes the substitution $x = f(\mathfrak{x},\allowbreak{} a)$ in identities $(11')$ and $(12')$ and then writes $x'$ for $x$ and $x$ for $\mathfrak{x}$, one obtains new identities asserting that the two mutually equivalent systems of differential equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-15}{}
\begin{equation}\tag{15}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\, \xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-25-Eq-16}{}
\begin{equation}\tag{16}
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(a) \frac{\partial x_i'}{\partial a_j} \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
are identically satisfied upon the substitution $x_i' = f_i(x, a)$. We have thus arrived again at the fundamental differential equations of Theorem~3 on p. 33 of Vol. I. But these differential equations now appear to us in a different light. Since they
\Folio{555}{Chapter 25}{lie-III-later}{\PrintNumber{555}{555}}are equivalent to identities $(11')$, they express simply that from an arbitrarily chosen transformation $S_{(a)}$ of group (1) one can obtain every infinitely close transformation $S_{(a+\delta a)}$ of the group by first executing $S_{(a)}$ and then a suitable infinitesimal transformation of family (14). The infinitesimal transformation concerned can, moreover, easily be specified: it is represented by the expression $S_{(a)}^{-1} S_{(a+\delta\alpha)}$ and therefore possesses the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-17}{}
\begin{equation}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n}. \tag{17}
\end{equation}

Note, moreover, that the interpretation of the fundamental differential equations just given is not dependent on the fact that the family (1) which satisfies our differential equations forms a group. For if one has any family (1) of $\infty^r$ transformations which satisfies differential equations (15) or the equivalent (16), then identities $(11')$ hold for this family and therefore every transformation $S_{(a+\delta a)}$ of the family can be produced by first executing the transformation $S_{(a)}$ and then a suitable infinitesimal transformation of family (14).

We shall return to this in the next paragraph.

From identities $(12'')$ there results a system of differential equations which forms a counterpart to system (15). The derivation of this system is almost exactly the same as on pp. 40 f. of Vol. I. As there, one proves that the expression:
\[
\sum_{1}^{r}{}^{j} A_{kj}(a, b) \psi_{\tau j}(a)
\]
is free of $a_1 \ldots a_r$ and can be replaced by a function $\vartheta_{\tau k}(b)$ of the $b$ alone. One then easily finds that the differential equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-18}{}
\begin{equation}
\frac{\partial x_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \vartheta_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{18}
\end{equation}
are identically satisfied upon the substitution $x_i = F_i(x', a)$, so that $x_1 \ldots x_n$, if one considers them determined by the equations $x_i' = f_i(x, a)$ as functions of the $x'$ and the $a$, satisfy differential equations (18).

Since differential equations (18) are equivalent to identities $(12'')$, they evidently assert that every transformation $S_{(a+\delta a)}$ of group (1) can be obtained by
\Folio{556}{Chapter 25}{lie-III-later}{\PrintNumber{556}{556}}first executing a suitable infinitesimal transformation of family (14) and then the transformation $S_{(a)}$. The infinitesimal transformation concerned is represented by the expression $S_{(a+\delta a)} S_{(a)}^{-1}$ and therefore reads:
\hypertarget{lie-tg-III-en-Kap-25-Eq-19}{}
\begin{equation}
x_i' = x_i - \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{r}{}^{j} \vartheta_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n} \tag{19}
\end{equation}
(cf. pp. 548 and 554, eq. $(12'')$).

Here again it is to be noted that this interpretation of differential equations (18) does not depend on family (1) forming a group; for if differential equations (18) are satisfied for any family (1) of $\infty^r$ transformations, this always means that the transformation $S_{(\alpha+\delta a)}$ of family (1) can be obtained in the manner just described, whether family (1) forms a group or not.

We saw on p. 547 that the two infinitesimal transformations $S_{(a)}^{-1} S_{(a+\delta a)}$ and $S_{(a+\delta a)} S_{(a)}^{-1}$ stand in the simple relation:
\[
S_{(a)}^{-1} \mathbin{.} S_{(a+\delta a)} S_{(a)}^{-1} \mathbin{.} S_{(a)} = S_{(a)}^{-1} S_{(a+\delta a)},
\]
so that the first is obtained by introducing new variables into the second by virtue of the transformation $S_{(a)}$. If we assign fixed values to the $a$ while leaving the $\delta a$ arbitrary, the two expressions $S_{(a)}^{-1} S_{(a+\delta a)}$ and $S_{(a+\delta a)} S_{(a)}^{-1}$ represent two families of $\infty^{r-1}$ infinitesimal transformations each, and under the assumptions of the present paragraph these two families are identical with one another and with family (14) (see pp. 551 f. and p. 554). It follows, therefore, that \textit{the family of the $\infty^{r-1}$ infinitesimal transformations (14) remains invariant under every transformation $S_{(a)}$ of our group.}

To express this result analytically, we recall that the infinitesimal transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ is represented by equations (17) and the infinitesimal transformation $S_{(a+\delta a)} S_{(a)}^{-1}$ by equations (19). If therefore we put $\delta a_k = u_k \delta t$, where $u_1 \ldots u_r$ are finite quantities, the symbol of the infinitesimal transformation $S_{(a)}^{-1} S_{(a+\delta a)}$ will be:
\hypertarget{lie-tg-III-en-Kap-25-Eq-20}{}
\begin{equation}
\sum_{1}^{r}{}^{k} u_k \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j f \tag{20}
\end{equation}
and the symbol of $S_{(a+\delta a)} S_{(a)}^{-1}$:
\Folio{557}{Chapter 25}{lie-III-later}{\PrintNumber{557}{557}}
\hypertarget{lie-tg-III-en-Kap-25-Eq-21}{}
\begin{equation}
-\sum_{1}^{r}{}^{k} u_k \sum_{1}^{r}{}^{j} \vartheta_{jk}(a) X_j f. \tag{21}
\end{equation}
Owing to the relation between the two infinitesimal transformations described above, the expression (21) must now assume the form (20) under the transformation $S_{(a)}$, and this must hold for arbitrary values of $u_1 \ldots u_r$. Consequently, if we introduce the abbreviation:
\[
\sum_{1}^{n}{}^{i} \xi_{ki}(x_1' \ldots x_n') \frac{\partial f}{\partial x_i'} = X_k' f,
\]
it follows that by virtue of the equations:
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
of our group the relations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-22}{}
\begin{equation}
\sum_{1}^{r}{}^{j} \vartheta_{jk}(a) X_j f + \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j' f = 0 \range{k = 1 \ldots r} \tag{22}
\end{equation}
hold, where $f$ is understood to be an arbitrary function of $x_1 \ldots x_n$. These are the same equations that we derived in Vol. I on p. 44.

The validity of equations (22) is a consequence of differential equations (15) and (18) and, in addition, of the identity:
\[
S_{(a)}^{-1} \mathbin{.} S_{(a+\delta a)} S_{(a)}^{-1} \mathbin{.} S_{(a)} = S_{(a)}^{-1} S_{(a+\delta a)},
\]
which is valid for every family (1) of $\infty^r$ transformations. Accordingly, the validity of equations (22) is not tied to family (1) forming a group, but only to the satisfaction of differential equations (15) and (18) for this family. The simultaneous satisfaction of differential equations (15) and (18) asserts precisely that the family of the $\infty^{r-1}$ infinitesimal transformations (14) remains invariant under every transformation of family (1), whether the latter forms a group or not.

Through the foregoing, all the results of Chapter~2 of Vol. I have been regained, insofar as they do not pertain to the regions of validity of the functions occurring. That our present derivation of these results possesses greater transparency is obvious; but this advantage has been attained only by using a number of concepts from group theory which at that time we could not assume to be known.

\par\Needspace{5\baselineskip}
\Folio{558}{Chapter 25}{lie-III-later}{\PrintNumber{558}{558}}
\LiePar{lie-tg-III-en}{109}

As in Vol. I, Chap. 4, pp. 67 ff., let us now first consider an arbitrary family:
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
of $\infty^r$ transformations and assume only that this family satisfies differential equations of the form:
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(x'). \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{15}
\end{equation}

Under these assumptions, according to pp. 554 f., every transformation $S_{(a+\delta a)}$ of family (1) which is infinitely close to the transformation $S_{(a)}$ can be produced by first executing the transformation $S_{(a)}$ and then a suitable infinitesimal transformation of the family:
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
namely, the infinitesimal transformation:
\begin{equation}
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta a_k \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(x) \range{i = 1 \ldots n}. \tag{17}
\end{equation}
According to p. 549 this also implies that the $r$ infinitesimal transformations:
\[
\sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j f \range{k = 1 \ldots r}
\]
are mutually independent for general values of the $a$, so that, firstly, the determinant of the $\psi_{jk}(a)$ does not vanish identically, and secondly, $X_1 f \ldots X_r f$ are necessarily independent infinitesimal transformations. Consequently equations (15) can be resolved for general values of the $a$ and put into the form (16).

If we now imagine the transformation $S_{(a)}$ executed first and then infinitesimal transformation (14), we must obtain a transformation $S_{(a+\delta a)}$ infinitely close to $S_{(a)}$. This transformation $S_{(a+\delta a)}$ can easily be specified. Indeed, infinitesimal transformation (14) written out in full reads:
\hypertarget{lie-tg-III-en-Kap-25-Eq-14p}{}
\begin{equation}
x_i' = x_i + \delta t \sum_{1}^{r}{}^{j} \lambda_j \xi_{ji}(x) \range{i = 1 \ldots n} \tag{14'}
\end{equation}
and from it, by comparison with (17), owing to the independence of $X_1 f \ldots X_r f$, there result the equations:
\Folio{559}{Chapter 25}{lie-III-later}{\PrintNumber{559}{559}}
\hypertarget{lie-tg-III-en-Kap-25-Eq-23}{}
\begin{equation}
\sum_{1}^{r}{}^{k} \psi_{jk}(a) \delta a_k = \lambda_j \delta t \range{j = 1 \ldots r} \tag{23}
\end{equation}
for determining $\delta a_1 \allowbreak{}\ldots \delta a_r$. If therefore we assume that $a_1 \ldots a_r$ is a system of values in general position for which the determinant of the $\psi_{jk}(a)$ has a finite value different from zero, and take into account that equations (15) can receive the form (16) for general values of the $a$, we obtain for $\delta a_1 \allowbreak{}\ldots \delta a_r$ the expressions:
\hypertarget{lie-tg-III-en-Kap-25-Eq-24}{}
\begin{equation}
\delta a_k = \delta t \sum_{1}^{r}{}^{j} \lambda_j \alpha_{jk}(a) \range{k = 1 \ldots r}. \tag{24}
\end{equation}
If then we first execute the transformation $S_{(a)}$, in which $a_1 \ldots a_r$ signifies a system of values in general position, and then infinitesimal transformation (14), we obtain the transformation $S_{(a+\delta a)}$ infinitely close to $S_{(a)}$, in which $\delta a_1 \allowbreak{}\ldots \delta a_r$ are determined by equations (24).

Equations (24) can be regarded as a simultaneous system of ordinary differential equations which determines $a_1 \ldots a_r$ as functions of $t$. If we integrate this simultaneous system with the initial conditions $a_k = a_k^0$ for $t = 0$, where $a_1^0 \ldots a_r^0$ signifies a system of values in general position, we obtain:
\hypertarget{lie-tg-III-en-Kap-25-Eq-25}{}
\begin{equation}
a_k = a_k^0 + \frac{t}{1} \sum_{1}^{r}{}^{j} \lambda_j \alpha_{jk}(a^0) + \cdots \range{k = 1 \ldots r} \tag{25}
\end{equation}
or, since $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ occur on the right-hand sides only in the combinations $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$:
\hypertarget{lie-tg-III-en-Kap-25-Eq-25p}{}
\begin{equation}
a_k = \chi_k(\lambda_1 t, \ldots, \lambda_r t;\; a_1^0 \ldots a_r^0) \range{k = 1 \ldots r}. \tag{25'}
\end{equation}
If we imagine $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $a_1^0 \ldots a_r^0$ chosen fixed here, but $t$ as an arbitrary parameter, equations $(25')$ determine within family (1) a family of $\infty^1$ transformations, and this family is evidently so constituted that whenever one first executes the transformation with the parameter $t$ and then infinitesimal transformation (14), one obtains the transformation belonging to the family with the parameter $t + \delta t$.

Now the family of $\infty^1$ transformations determined by $(25')$ contains, in particular, the transformation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-26}{}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1^0 \ldots a_r^0) \range{i = 1 \ldots n}, \tag{26}
\end{equation}
namely for $t = 0$. If one therefore imagines first executing transformation (26) and then executing infinitesimal transformation $(14')$
\Folio{560}{Chapter 25}{lie-III-later}{\PrintNumber{560}{560}}infinitely often in succession, one always obtains one of the $\infty^1$ transformations of the family determined by $(25')$. But if one executes infinitesimal transformation $(14')$ infinitely often in succession, one always obtains a finite transformation of the one-term group generated by it; consequently it is to be supposed that also if one first executes transformation (26) and then any transformation of the one-term group generated by infinitesimal transformation (14), one always obtains a transformation of the family defined by $(25')$.

To give the considerations just carried out a more precise formulation, let us imagine executing first transformation (26) and then any transformation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-27}{}
\begin{equation}
x_i'' = V_i(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n} \tag{27}
\end{equation}
of the one-term group generated by (14). We shall show that the transformation thus arising:
\hypertarget{lie-tg-III-en-Kap-25-Eq-28}{}
\begin{equation}
x_i'' = V_i(f_1(x, a^0) \ldots f_n(x, a^0);\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n} \tag{28}
\end{equation}
coincides with the transformation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-29}{}
\begin{equation}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{29}
\end{equation}
provided that one thinks of $a_1 \ldots a_r$ as determined by equations $(25')$.

Indeed, the $x_i''$ in equations (28) are completely defined by the differential equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-30}{}
\begin{equation}
\frac{dx_i''}{dt} = \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x'') \range{i = 1 \ldots n} \tag{30}
\end{equation}
together with the initial conditions:
\hypertarget{lie-tg-III-en-Kap-25-Eq-31}{}
\begin{equation}
[x_i'']_{t=0} = f_i(x_1 \ldots x_n;\; a_1^0 \ldots a_r^0) \range{i = 1 \ldots n}. \tag{31}
\end{equation}
On the other hand, the $y_i$ in equations (29), considered as functions of $a_1 \ldots a_r$, satisfy the differential equations:
\[
\frac{\partial y_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a) \xi_{ji}(y) \range{k = 1 \ldots r;\; i = 1 \ldots n}
\]
and the initial conditions:
\[
[y_i]_{a=a^0} = f_i(x_1 \ldots x_n;\; a_1^0 \ldots a_r^0) \range{i = 1 \ldots n}.
\]
But if we express $a_1 \ldots a_r$ in terms of $t$ by virtue of $(25')$, the $y_i$ become functions of $t$ and as such satisfy the differential equations:
\[
\frac{dy_i}{dt} = \sum_{1}^{r}{}^{k} \frac{\partial y_i}{\partial a_k} \frac{da_k}{dt} = \sum_{kj}^{1 \ldots r} \psi_{jk}(a) \xi_{ji}(x') \frac{da_k}{dt},
\]
\Folio{561}{Chapter 25}{lie-III-later}{\PrintNumber{561}{561}}which, owing to (24) and to the relations between the $\psi$ and the $\alpha$, take the simple form:
\[
\frac{dy_i}{dt} = \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(y). \range{i = 1 \ldots n}
\]
If one considers moreover that for $t = 0$ one obtains $a_k = a_k^0$ and hence $y_i = f_i(x, a^0)$, one recognizes at once that $y_i = x_i''$, and that the two transformations (28) and (29) thus really coincide if one substitutes in (29) for $a_1 \ldots a_r$ the values following from $(25')$.

Above, we first executed transformation (26) of family (1) and then finite transformation (27) of the one-term group generated by infinitesimal transformation (14). We have seen that the transformation thus arising belongs again to family (1), and that its parameters $a_1 \ldots a_r$ are determined by equations $(25')$. If we now allow $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ to vary, the values of $a_1 \ldots a_r$ which result from equations $(25')$ also vary. One can even achieve through a suitable choice of $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ that $a_1 \ldots a_r$ becomes any system of values whatever which lies in a certain neighbourhood of $a_1^0 \ldots a_r^0$; for equations (25), which are equivalent to $(25')$, can, since the determinant of the $\alpha_{jk}(a^0)$ does not vanish under the assumptions made, be resolved with respect to $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ and yield for $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$ ordinary power series of $a_1 - a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r - a_r^0$, which in any event converge unconditionally in a certain neighbourhood of $a_1^0 \ldots a_r^0$. Thus we arrive at the proposition:

\textit{If a family (1) of $\infty^r$ distinct transformations satisfies differential equations of the form (15), it has the following property: if one first executes an arbitrary transformation (26) belonging to family (1), for whose parameters $a_1^0 \ldots a_r^0$ the determinant of the $\psi_{jk}(a)$ has a finite value different from zero, and then executes any finite transformation of the one-term group generated by an infinitesimal transformation of the form:}
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
\textit{then the resulting transformation always belongs again to family (1). In particular one can always choose the one-term group and its finite transformation in question in such a way that in the manner indicated one obtains any transformation of family (1) whose parameters $a_1 \ldots a_r$ lie in a certain neighbourhood of $a_1^0 \ldots a_r^0$.}

\Folio{562}{Chapter 25}{lie-III-later}{\PrintNumber{562}{562}}
In essentials the preceding proposition is identical with Theorem~9 on p. 72 of Vol. I, and its proof, too, differs hardly at all from our earlier proof of that theorem. Nevertheless, we have preferred to prove the proposition here once more, since our concern was precisely to show that the method of proof used in Vol. I only seemingly rests on an artifice (see Vol. I, p. 69). Indeed, with the presentation now given everything develops naturally, with no question of any artifice.

Remarkable consequences can be drawn from the proposition just proved.

First of all it is clear that the properties asserted in the proposition belong in particular to every such family (1) which forms an $r$-term group, for in this case, according to \mbox{\Go{lie-tg-III-en-Par-108}{§~108}}, differential equations of form (15) do hold.

But the proposition achieves still more; under certain circumstances it shows immediately that a family (1) which satisfies differential equations of form (15) forms an $r$-term group.

Indeed, let (1) be a family of $\infty^r$ transformations which satisfies differential equations of form (15), but let it be assumed in addition that family (1) contains the identity transformation, and let the parameters $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ of the identity transformation be such that the determinant of the $\psi_{jk}(a)$ possesses for $a = \bar{a}$ a finite value different from zero.

If we now apply the proposition proved above to the transformation $x_i' = f_i(x,\allowbreak{} \bar{a})$, which under the assumptions made coincides with the identity transformation, it follows immediately that the family of the $\infty^r$ transformations (1) coincides with the family of transformations formed by the $\infty^{r-1}$ one-term
groups with the infinitesimal transformations:
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f \tag{14}
\end{equation}
in any event the two families of transformations agree with one another in a certain neighbourhood of the identity transformation. If we now apply the proposition once again, this time to a transformation $x_i' = f_i(x, a)$ whose parameters $a_1 \ldots a_r$ lie in a certain neighbourhood of $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$, the following results when we take into account what has just been said: if one first executes the
\Folio{563}{Chapter 25}{lie-III-later}{\PrintNumber{563}{563}}transformation $x_i' = f_i(x, a)$ and then any other transformation $x_i' = f_i(x, b)$ of family (1), where the parameters $b_1 \ldots b_r$ likewise lie in a certain neighbourhood of $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$, one always obtains a transformation belonging to family (1). In other words, under the assumptions made family (1) forms an $r$-term group.

We can add that this group consists of transformations inverse by pairs. This follows immediately from the fact that, at least in a certain neighbourhood of the identity transformation, family (1) coincides with the family of the $\infty^{r-1}$ one-term groups (14), and that the transformations of each of these one-term groups are inverse to one another by pairs in every neighbourhood of the identity transformation.

Part of the results obtained in the previous and the present paragraphs constitutes the content of the proposition that we designate as the first fundamental theorem of group theory (see p. 545). In conclusion we want to formulate this proposition explicitly:

\par\medskip\noindent\satz*{First Fundamental Theorem.} \textit{If the family of the $\infty^r$ transformations:}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
\textit{forms an $r$-term group, then the $x_i'$, considered as functions of the $a$, satisfy certain differential equations of the form:}
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a_1 \ldots a_r)\,\xi_{ji}(x_1' \ldots x_n') \range{i = 1 \ldots n;\; k = 1 \ldots r}, \tag{15}
\end{equation}
\textit{where the determinant of the $\psi_{jk}$ does not vanish identically and where the $\xi_{ji}(x')$ are such functions of their arguments that the $r$ expressions:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{represent as many independent infinitesimal transformations.}

\textit{Conversely, if a family (1) of $\infty^r$ transformations satisfies differential equations of form (15) and contains the identity transformation, with the determinant of the $\psi_{jk}(a)$ possessing a finite value different from zero for the parameters of the identity transformation, then the family (1) in question forms an $r$-term group with transformations inverse by pairs and coincides with the totality of all transformations of the one-term groups which are generated by the $\infty^{r-1}$ infinitesimal transformations:}
\Folio{564}{Chapter 25}{lie-III-later}{\PrintNumber{564}{564}}
\begin{equation}
\sum_{1}^{r}{}^{k} \lambda_k X_k f. \tag{14}
\end{equation}
\textit{In other words, under these assumptions family (1) forms an $r$-term group generated by the $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$.}

In Vol. I only the first part of this proposition is explicitly enunciated, namely in Theorem 3 on pp. 33 f. The second part follows, to be sure, immediately as a consequence of the general Theorem~9 on p. 72, ibid., but it is derived from this theorem only in Chap.~9 on pp. 153 f., to serve for the proof of Theorem~23; for that reason it is not formulated there as a separate proposition either. In any event the developments of Chapter~9 would have gained in transparency if this second part had already been derived and formulated as a proposition in Chapter~4.

Mr Schur has given an analytically very elegant proof of the first fundamental theorem which avoids the introduction of the parameters $\lambda_1 \allowbreak{}\ldots \lambda_r$ (see mathematische Annalen Vol. 35, pp. 163---173 and Vol. 38, p. 265). But his proof requires greater resources than ours, for it rests not merely on the theory of integration of systems of differential equations of form (15), whereas we have no need of this theory of integration at all, but also makes explicit use of the concept of parameter group, which is not yet necessary here. Moreover, with us the whole first fundamental theorem emerges as a special case of much more comprehensive propositions.

We should also mention here at once that Mr Schur restricts himself from the outset to such $r$-term groups:
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
in which the identity transformation is contained, and indeed he assumes (explicitly) only that the functions $f_1 \ldots f_n$ behave regularly in the neighbourhood of the parameters of the identity transformation.

We do not deny that this standpoint adopted by Mr Schur offers a certain interest, but we do not regard it as the best one, for if one adopts a practical standpoint and assumes from the outset the presence of the identity transformation, one does best to assume at once also that the transformations of the group are inverse to one another by pairs. After all, in every application this assumption is satisfied. If, on the other hand, one wishes to adopt a philosophical standpoint, it seems to us more correct to take at once the most general standpoint and also dispense with the requirement that the identity transformation be present; in other words, to proceed as we have done in Vol. I and in the preceding discussion. For the assumption that the identity transformation is present entails comparatively few simplifications, and the difficulties are by no means greater if one dispenses with this assumption as well.

\Folio{565}{Chapter 25}{lie-III-later}{\PrintNumber{565}{565}}
Before going further let us add a couple of remarks which will be of use to us later.

Let (1) be a family of $\infty^r$ transformations which satisfies differential equations of form (15), and let $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ be any system of values in general position for which the determinant of the $\psi_{jk}(a)$ has a finite value different from zero. If we now denote transformation (1), as hitherto, by $S_{(a)}$, the expression $S_{(\bar{a})}^{-1} S_{(a)}$ evidently again represents a family of $\infty^r$ distinct transformations. Written out in detail, the equations of this new family read as follows:
\hypertarget{lie-tg-III-en-Kap-25-Eq-1pp}{}
\begin{equation}
x_i' = f_i\bigl(F_1(x, \bar{a}) \ldots F_n(x, \bar{a});\; a_1 \ldots a_r\bigr) \range{i = 1 \ldots n}. \tag{1''}
\end{equation}
As now the $x_i'$ in equations (1), considered as functions of the $a$, satisfy differential equations of form (15), it is clear that the $x_i'$ in equations $(1'')$, likewise regarded as functions of the $a$, satisfy these differential equations. If we consider, moreover, that the family of the $\infty^r$ transformations $(1'')$ contains the identity transformation, namely for $a = \bar{a}$, and that for these parameter values the determinant of the $\psi_{jk}(a)$ has a finite value different from zero, we recognize at once that to the family $(1'')$ the second part of the first fundamental theorem is applicable. We thus arrive at

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{25}{1} \textit{If a family:}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
\textit{or $S_{(a)}$ of $\infty^r$ transformations satisfies differential equations of the form:}
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{15}
\end{equation}
\textit{and $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ is a system of values for which the determinant of the $\psi_{jk}(a)$ possesses a finite value different from zero, then the family of the $\infty^r$ transformations $S_{(\bar{a})}^{-1} S_{(a)}$ forms an $r$-term group consisting of transformations inverse by pairs and generated by the $r$ independent infinitesimal transformations:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_i}. \range{k = 1 \ldots r}
\]

This proposition is of importance especially when a family (1) of $\infty^r$ transformations is presented which forms a group with transformations inverse by pairs. For every such family satisfies differential equations of form (15) and contains, in addition,
\Folio{566}{Chapter 25}{lie-III-later}{\PrintNumber{566}{566}}the identity transformation; but the determinant of the $\psi_{jk}(a)$ need not assume a finite value different from zero for the parameters of the identity transformation, so the first fundamental theorem is not immediately applicable to such a family. Proposition 1 now comes to our aid.

Indeed, since family (1) forms a group with transformations inverse by pairs, it also contains every transformation of the form $S_{(\bar{a})}^{-1} S_{(a)}$, by $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ being understood any definite system of values for which the determinant of the $\psi_{jk}(a)$ possesses a finite value different from zero. But the expression $S_{(\bar{a})}^{-1} S_{(a)}$ in turn represents a family of $\infty^r$ distinct transformations. This family is contained in group (1), so it is evidently identical with group (1). Taking Proposition 1 into account, therefore, we obtain

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{25}{2} \textit{Every $r$-term group:}
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}, \tag{1}
\end{equation}
\textit{whose transformations are inverse to one another by pairs is generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$, that is, it consists of the one-term groups which are generated by the $\infty^{r-1}$ infinitesimal transformations $\Sigma \lambda_k X_k f$. The infinitesimal transformations in question are found by setting up the differential equations:}
\begin{equation}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r} \tag{15}
\end{equation}
\textit{which group (1) satisfies according to the first fundamental theorem; then simply:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}.
\]

In this connection compare Vol. I, pp. 165 ff., where we derived the foregoing proposition in a direct way.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{110}

The considerations in §\mbox{\Go{lie-tg-III-en-Par-108}{§~108}} and 109 admit of a substantial generalization, which we shall now set out briefly.

We imagine two arbitrary families, of $\infty^r$ transformations each, to be given, say the family:
\begin{equation}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n} \tag{1}
\end{equation}
and the family:
\Folio{567}{Chapter 25}{lie-III-later}{\PrintNumber{567}{567}}
\hypertarget{lie-tg-III-en-Kap-25-Eq-32}{}
\begin{equation}\tag{32}
\mathfrak{x}_i' = \mathfrak{f}_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; b_1 \ldots b_r) \range{i = 1 \ldots n}.
\end{equation}
If we first execute transformation (1) and then transformation (32), we obtain a transformation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-33}{}
\begin{equation}\tag{33}
x_i'' = \mathfrak{f}_i\bigl(f_1(x, a) \ldots f_n(x, a);\; b_1 \ldots b_r\bigr) \range{i = 1 \ldots n}
\end{equation}
with formally $2r$ arbitrary parameters. Equations (33) therefore represent a family of at most $\infty^{2r}$ distinct transformations; on the other hand, it is clear that this family contains at least $\infty^r$ distinct transformations.

\textit{We now set ourselves the problem of deciding under what conditions family (33) likewise consists of only $\infty^r$ distinct transformations.}

If family (33) is to consist of only $\infty^r$ distinct transformations, it must be capable of being put in the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-34}{}
\begin{equation}\tag{34}
x_i'' = g_i(x_1 \ldots x_n;\; c_1 \ldots c_r) \range{i = 1 \ldots n}
\end{equation}
where $c_1 \ldots c_r$ are certain functions of the $a$ and the $b$ alone:
\hypertarget{lie-tg-III-en-Kap-25-Eq-35}{}
\begin{equation}\tag{35}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}.
\end{equation}
Just as on p. 550, one recognizes at the same time that these functions $\varphi_1 \allowbreak{}\ldots \varphi_r$ are independent of one another both with respect to $a_1 \ldots a_r$ and with respect to $b_1 \ldots b_r$.

In order now to be able to apply the considerations of \mbox{\Go{lie-tg-III-en-Par-108}{§~108}}, we introduce for the transformations (1), (32), (34), respectively, the abbreviations $S_{(a)},\allowbreak{} T_{(b)},\allowbreak{} U_{(c)}$, so that our requirement that family (33) should be capable of receiving form (34) is expressed by the symbolic equation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-36}{}
\begin{equation}\tag{36}
S_{(a)} T_{(b)} = U_{(c)}
\end{equation}
As on p. 550, we now choose the infinitely small quantities $\delta a_1 \allowbreak{}\ldots \delta a_r$ and $\delta b_1 \allowbreak{}\ldots \delta b_r$ so that from (35) there follows $\delta c_k = 0$; then from (36) we obtain:
\[
S_{(a + \delta a)} T_{(b + \delta b)} = U_{(c)} = S_{(a)} T_{(b)}
\]
or:
\hypertarget{lie-tg-III-en-Kap-25-Eq-37}{}
\begin{equation}\tag{37}
S_{(a)}^{-1} S_{(a + \delta a)} \mathbin{.} T_{(b + \delta b)} T_{(b)}^{-1} = 1,
\end{equation}
for which we can evidently also write:
\hypertarget{lie-tg-III-en-Kap-25-Eq-37p}{}
\begin{equation}\tag{37'}
S_{(a)}^{-1} S_{(a + \delta a)} = \left(T_{(b + \delta b)} T_{(b)}^{-1}\right)^{-1} = T_{(b - \delta b)} T_{(b)}^{-1}.
\end{equation}
Here the $\delta a$ and $\delta b$ are related by the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-38}{}
\begin{equation}\tag{38}
\sum_{1}^{r}{}^{j} \left(\frac{\partial \varphi_k}{\partial a_j} \delta a_j + \frac{\partial \varphi_k}{\partial b_j} \delta b_j\right) = 0 \range{k = 1 \ldots r}
\end{equation}
\Folio{568}{Chapter 25}{lie-III-later}{\PrintNumber{568}{568}}but are otherwise quite arbitrary; since moreover under the assumptions made equations (38) can be resolved both with respect to the $\delta a$ and with respect to the $\delta b$, in $(37')$ either the $\delta a$ or the $\delta b$ can be chosen arbitrarily at will.

According to pp. 548 f., for fixed $a$ and arbitrary $\delta a$ the expression $S_{(a)}^{-1} S_{(a + \delta a)}$ in general represents a family of $\infty^{r-1}$ distinct infinitesimal transformations which can all be linearly deduced from $r$ mutually independent ones among them. On the other hand, the corresponding assertion holds for the expression $T_{(b - \delta b)} T_{(b)}^{-1}$. Now since no relation exists between $a_1 \ldots a_r$ and $b_1 \ldots b_r$ alone, in $(37')$ we can substitute for the $a$ and the $b$ any two fixed systems of values in general position. If we then think of the $\delta a$ and $\delta b$ as quite arbitrary apart from their having to satisfy equations (38), each of the two expressions $S_{(a)}^{-1} S_{(a + \delta a)}$ and $T_{(b - \delta b)} T_{(b)}^{-1}$ in $(37')$ represents a family of $\infty^{r-1}$ infinitesimal transformations which has just the constitution described; equation $(37')$ itself, however, means simply that these two families of infinitesimal transformations coincide. If we consider further that the family of the $\infty^{r-1}$ infinitesimal transformations $S_{(a)}^{-1} S_{(a + \delta a)}$ is entirely independent of $b_1 \ldots b_r$, it follows that this family is always the same, whatever values $a_1 \ldots a_r$ may have. Finally, for the same reason the family of the $\infty^{r-1}$ infinitesimal transformations $T_{(b - \delta b)} T_{(b)}^{-1}$ is also always the same, whatever values $b_1 \ldots b_r$ may have.

Consequently equation $(37')$ asserts that all the infinitely many families of $\infty^{r-1}$ infinitesimal transformations each represented by the expressions $S_{(a)}^{-1} S_{(a + \delta a)}$ and $T_{(b - \delta b)} T_{(b)}^{-1}$ are identical with one another. We can thus express all these families in a simple way if we select any one of them, as on p. 553, for instance, by substituting in $T_{(b - \delta b)} T_{(b)}^{-1}$ for $b_1 \ldots b_r$ a definite system of values $\omega_1 \allowbreak{}\ldots \omega_r$ in general position.

Let us assume, as on p. 553, that the infinitesimal transformation $T_{(b - \delta b)} T_{(b)}^{-1}$ for $b_k = \omega_k$ takes the form:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta b_k\, \xi_{ki}(x_1 \ldots x_n) \range{i = 1 \ldots n}
\]
where the $r$ expressions:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\Folio{569}{Chapter 25}{lie-III-later}{\PrintNumber{569}{569}}certainly represent as many mutually independent infinitesimal transformations. Then the family of the $\infty^{r-1}$ infinitesimal transformations $S_{(a)}^{-1} S_{(a + \delta a)}$ for all values of $a_1 \ldots a_r$ coincides with the family:
\hypertarget{lie-tg-III-en-Kap-25-Eq-39}{}
\begin{equation}\tag{39}
\sum_{1}^{r}{}^{k} \lambda_k X_k f
\end{equation}
and the same holds of the family of the $\infty^{r-1}$ infinitesimal transformations $T_{(b + \delta b)} T_{(b)}^{-1}$ for all values of $b_1 \ldots b_r$; by $\lambda_1 \allowbreak{}\ldots \lambda_r$ we understand, as earlier, $r$ arbitrary parameters.

If we now recall the meaning of the infinitesimal transformations $S_{(a)}^{-1} S_{(a + \delta a)}$ and $T_{(b + \delta b)} T_{(b)}^{-1}$ developed on pp. 547 ff., the following results: \textit{If one first executes the transformation $S_{(a)}$ of family (1) and then any infinitesimal transformation of family (39), one always obtains a transformation of family (1) infinitely close to $S_{(a)}$, and in this way, through a suitable choice of the infinitesimal transformation (39), one can obtain every transformation of the form $S_{(a + \delta a)}$. If, on the other hand, one first executes an arbitrary infinitesimal transformation of family (39) and then the transformation $T_{(b)}$ of family (32), one always obtains a transformation of family (32) infinitely close to $T_{(b)}$, and in this way one can obtain every transformation of the form $T_{(b + \delta b)}$, if only one chooses the infinitesimal transformation (39) suitably.}

According to pp. 552 ff. this result can also be expressed analytically; it simply amounts to the $x_i'$ in equations (1), considered as functions of the $x$ and $a$, satisfying differential equations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-40}{}
\begin{equation}\tag{40}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{k = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
while in (32) the $\mathfrak{x}$, regarded as functions of the $\mathfrak{x}'$ and the $b$, satisfy differential equations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-41}{}
\begin{equation}\tag{41}
\frac{\partial \mathfrak{x}_i}{\partial b_k} = \sum_{1}^{r}{}^{j} \vartheta_{jk}(b)\,\xi_{ji}(\mathfrak{x}). \range{k = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}

Let $a_1^0 \ldots a_r^0$ now be any system of values in general position, hence one for which the determinant of the $\psi_{jk}(a)$, which certainly does not vanish identically, possesses a finite value different from zero. The expression $S_{(a^0)}^{-1} S_{(a)}$ then represents a family of $\infty^r$ transformations which according to Proposition 1, p. 565, forms an $r$-term group with transformations inverse by pairs, specifically a group
\Folio{570}{Chapter 25}{lie-III-later}{\PrintNumber{570}{570}}generated by the $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$.

It is hereby proved that the family of transformations (1) agrees in a certain neighbourhood of $a_1^0 \ldots a_r^0$ with the family of transformations obtained by first executing the transformation $S_{(a^0)}$ and then the general transformation of the $r$-term group generated by $X_1 f \ldots X_r f$. Similarly it follows that family (32), at least in a certain neighbourhood of $b_1^0 \ldots b_r^0$, coincides with the family of transformations which results when one first executes the general transformation of the group generated by $X_1 f \ldots X_r f$ and then the transformation $T_{(b^0)}$. We need not go into the proof of this in greater detail and mention only that it is very easily supplied by making use of differential equations (41): from the latter, namely, it follows at once that the $\infty^r$ transformations:
\[
\left(T_{(b_0)}^{-1}\right)^{-1} T_{(b)}^{-1} = \left(T_{(b)} T_{(b_0)}^{-1}\right)^{-1}
\]
form an $r$-term group with transformations inverse by pairs generated by $X_1 f \ldots X_r f$.

Through the foregoing it has been shown that two families (1) and (32) of $\infty^r$ transformations each which have the constitution required on p. 567 can take a very simple form. For if we denote the general transformation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-42}{}
\begin{equation}\tag{42}
x_i' = x_i + \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x) + \cdots \range{i = 1 \ldots n}
\end{equation}
of the group generated by $X_1 f \ldots X_r f$ by $E_{(\lambda)}$, then family (1) can take the form $S_{(a^0)} E_{(\lambda)}$ and family (32) the form $E_{(\mu)} T_{(b^0)}$.

But our considerations yield still more. For if $S$ and $T$ are any two arbitrary transformations and $E_{(\lambda)}$ is the general transformation of the group generated by $X_1 f \ldots X_r f$, the two families of $\infty^r$ transformations each represented by the expressions $S E_{(\lambda)}$ and $E_{(\mu)} T$ stand precisely in the relation required on p. 567. For if one first executes the transformation $S E_{(\lambda)}$ and then the transformation $E_{(\mu)} T$, one obtains the transformation:
\[
S E_{(\lambda)} \mathbin{.} E_{(\mu)} T,
\]
which in turn, however, depends on only $r$ essential parameters, since the transformation $E_{(\lambda)} E_{(\mu)}$ belongs to the group generated by $X_1 f \ldots X_r f$
\Folio{571}{Chapter 25}{lie-III-later}{\PrintNumber{571}{571}}and hence can be represented in the form $E_{(\nu)}$, where $\nu_1 \ldots \nu_r$ are functions of $\lambda_1 \allowbreak{}\ldots \lambda_r$, $\mu_1 \ldots \mu_r$ alone.

Accordingly we have

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{45} \emphasis{\textit{If two families:}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\emphasis{\textit{and:}}
\begin{equation}\tag{32}
\mathfrak{x}_i' = \mathfrak{f}_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; b_1 \ldots b_r) \range{i = 1 \ldots n}
\end{equation}
\emphasis{\textit{of $\infty^r$ transformations each are to be so constituted that if one first executes the general transformation of the first and then the general transformation of the second, one again obtains only a family of precisely $\infty^r$ transformations, then it is necessary and sufficient that there exist a certain $r$-term group with transformations inverse by pairs, generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ and standing in the following relation to the two families (1) and (32): If $S$ denotes an arbitrary transformation of family (1) but one in general position, and $T$ an arbitrary transformation of family (32) but one in general position, and finally by $E_{(\lambda)}$ one understands the general transformation of the $r$-term group in question, then the family of the $\infty^r$ transformations (1) can be represented in the form $S E_{(\lambda)}$ and the family of the $\infty^r$ transformations (32) in the form $E_{(\lambda)} T$.}}

Let us now assume in particular that family (32) coincides with family (1).
It then follows from our \mbox{\Go{lie-tg-III-en-Thm-45}{Theorem~45}} that family (1) can be represented both in the form $S E_{(\lambda)}$ and in the form $E_{(\lambda)} S$, by $S$ being understood an arbitrary transformation of family (1) but one in general position. Consequently for arbitrarily chosen $\lambda_1 \allowbreak{}\ldots \lambda_r$ it must always be possible to determine the $r$ parameters $\mu_1 \ldots \mu_r$ so that the equation:
\[
E_{(\lambda)} S = S E_{(\mu)}
\]
is satisfied. But this equation can be written in the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-43}{}
\begin{equation}\tag{43}
S^{-1} E_{(\lambda)} S = E_{(\mu)}
\end{equation}
and shows that the $r$-term group $E_{(\lambda)}$ remains invariant under the transformation $S$.

If now conversely $E_{(\lambda)}$ is an arbitrary $r$-term group generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$, and $S$ an arbitrary transformation under which the group
\Folio{572}{Chapter 25}{lie-III-later}{\PrintNumber{572}{572}}$E_{(\lambda)}$ remains invariant, then an equation of form (43) holds, in which $\mu_1 \ldots \mu_r$ are certain functions of $\lambda_1 \allowbreak{}\ldots \lambda_r$. Accordingly we have:
\begin{align*}
S E_{(\lambda)} S E_{(\nu)} &= S^2 \mathbin{.} S^{-1} E_{(\lambda)} S \mathbin{.} E_{(\nu)} \\
&= S^2 \mathbin{.} E_{(\mu)} E_{(\nu)} \\
&= S^2 \mathbin{.} E_{(\varrho)},
\end{align*}
where the $r$ parameters $\varrho_1 \allowbreak{}\ldots \varrho_r$ are certain functions of $\mu_1 \ldots \mu_r$ and $\nu_1 \ldots \nu_r$. Hence the family of the $\infty^r$ transformations $S E_{(\lambda)}$ has the property that the family $S E_{(\lambda)} \mathbin{.} S E_{(\nu)}$, which formally contains $2r$ parameters, again consists of only $\infty^r$ distinct transformations.

We have thus arrived at the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{46} \emphasis{\textit{If a family:}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \, \ldotp\;\ldotp \, n}
\end{equation}
\emphasis{\textit{of $\infty^r$ transformations is to be so constituted that the most general transformation obtained by executing two arbitrary transformations of the family in succession depends on only $r$ essential parameters, it is necessary and sufficient that there exist an $r$-term group with transformations inverse by pairs, generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ and standing in the following relation to family (1): If $S$ is an arbitrary transformation of family (1) but one in general position, and $E_{(\lambda)}$ is the general transformation of the $r$-term group in question, then the family of the $\infty^r$ transformations (1) can be represented in the form $S E_{(\lambda)}$, and in addition the group of the $\infty^r$ transformations $E_{(\lambda)}$ remains invariant under the transformation $S$.}}

The theorem just derived leads to the answer to a very general question, namely the question concerning the conditions under which a family:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
of $\infty^r$ transformations possesses the property that every $m$ transformations of the family executed in succession always yield a transformation belonging to the family again, whereas every $2$, or every $3, \ldots$ or every $m - 1$ transformations of the family executed in succession never yield a transformation belonging to the family.

If family (1) is to possess the property indicated, it must in any event be so constituted that the most general transformation
\Folio{573}{Chapter 25}{lie-III-later}{\PrintNumber{573}{573}}which one obtains by executing any two transformations of the family in succession depends on only $r$ essential parameters; for if this transformation depended on $r + 1$ or still more essential parameters, then the most general transformation which one would obtain by executing any $m$ transformations of family (1) in succession would depend on at least $r + 1$ essential parameters, and thus could not belong to family (1). Consequently family (1) is subject to \mbox{\Go{lie-tg-III-en-Thm-46}{Theorem~46}}, that is, it has the form $S E_{(\lambda)}$, where $S$ and $E_{(\lambda)}$ have the meaning indicated in the theorem, and hence in particular a relation of the form:
\[
S^{-1} E_{(\lambda)} S = E_{(\mu)}
\]
holds.

If we execute two arbitrary transformations $S E_{(\lambda)}$ and $S E_{(\nu)}$ of family (1) in succession, we obtain the transformation $S E_{(\lambda)} \mathbin{.} S E_{(\nu)}$, which according to p. 572 can take the form $S^2 E_{(\varrho)}$. Therefore if we execute $k$ arbitrary transformations of family (1) in succession, we obtain a transformation which can be put in the form:
\[
S^k E_{(\sigma)}.
\]
Now for $k = m$ this transformation is always to belong again to family (1), whereas it must not belong to family (1) if $k$ possesses one of the values $2, 3, \ldots, m - 1$. Consequently for $k = m$ an equation of the form:
\[
S^k E_{(\sigma)} = S E_{(\tau)}
\]
or, what comes to the same thing, an equation of the form:
\[
S^{k-1} = E_{(\tau)} E_{(\sigma)}^{-1} = E_{(\pi)}
\]
must hold, whereas for $k = 2,\allowbreak{} 3,\allowbreak{} \ldots,\allowbreak{} m - 1$ no equation of this form may hold. In other words, the transformation $S$ must possess, besides the property indicated in \mbox{\Go{lie-tg-III-en-Thm-46}{Theorem~46}}, also the property that $S^{m-1}$ belongs to the $r$-term group $E_{(\lambda)}$, whereas none of the transformations $S,\allowbreak{} S^2 \allowbreak{}\ldots S^{m-2}$ is contained in this group.

The condition just found for the transformation $S$ is necessary in order that our family (1) should possess the property required on p. 572, but it is evidently sufficient also, and so there follows

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{47} \emphasis{\textit{If a family:}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\emphasis{\textit{of $\infty^r$ transformations is to be so constituted that every $m$ transformations of the family executed in succession always yield a transformation of the family again, whereas}}
\Folio{574}{Chapter 25}{lie-III-later}{\PrintNumber{574}{574}}\emphasis{\textit{one obtains no transformation belonging to family (1) if one executes in succession any $2$, or any $3, \ldots$ or any $m - 1$ transformations of the family, then it is necessary and sufficient that there exist an $r$-term group with transformations inverse by pairs, generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ and standing in the following relation to family (1): If $S$ is an arbitrary transformation of family (1) but one in general position, and $E_{(\lambda)}$ is the general transformation of the $r$-term group in question, then firstly the family of the $\infty^r$ transformations (1) can be represented in the form $S E_{(\lambda)}$, secondly the transformation $S$ leaves the $r$-term group $E_{(\lambda)}$ invariant and thirdly the transformation $S^{m-1}$ belongs to the group $E_{(\lambda)}$, whereas this is not the case for the transformations $S^2,\allowbreak{} S^3,\allowbreak{} \allowbreak{}\ldots S^{m-1}$}}\EDNote{fn94}{574}{*)}{Dr \emphasis{Waelsch}, who in the winter semester 1892---93 attended \emphasis{Lie's} lectures on group theory, posed for $m > 2$ the question which has received its general settlement in \mbox{\Go{lie-tg-III-en-Thm-47}{Theorem~47}}. The remaining considerations developed in this chapter, on the other hand, date from a much earlier time.}.

If one chooses $m = 2$, this theorem evidently gives the necessary and sufficient conditions for family (1) to form an $r$-term group. In this case it follows that the transformation $S$, and hence every transformation whatsoever of family (1), is contained in the group generated by $X_1 f \ldots X_r f$. In other words: \textit{if a family (1) of $\infty^r$ distinct transformations forms a group, all its transformations belong to a certain $r$-term group generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ and consisting of transformations inverse to one another by pairs.}

Already in the first volume, on p. 163, we formulated a proposition which is almost identical with the one just found, even if it differs from it in formulation. The difference between the earlier considerations and the present ones consists in the fact that now we operate with the general concept of a \textit{family of transformations} and do not take account, as we did then, of the fact that in the equations:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
of a family of $\infty^r$ transformations, through the introduction of new parameters $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ in place of the $a$, certain transformations may be
\Folio{575}{Chapter 25}{lie-III-later}{\PrintNumber{575}{575}}lost. For if the transition from the $a$ to the $\bar{a}$ is determined by equations of the form:
\[
a_k = \Pi_k(\bar{a}_1 \ldots \bar{a}_r) \range{k = 1 \ldots r}
\]
then it is conceivable that $a_1 \ldots a_r$ always remain within certain natural bounds, whatever values $\bar{a}_1 \allowbreak{}\ldots \bar{a}_r$ may assume.

\mbox{\Go{lie-tg-III-en-Thm-46}{Theorem~46}} leads in particular in a very simple way to the greater part of the results of Chapter~18 of Vol. I. We shall, however, be content with a few indications.

If $m$ distinct families:
\hypertarget{lie-tg-III-en-Kap-25-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{array}{@{}cl@{}}
x_i' = f_i^{(k)}(x_1 \ldots x_n;\; a_1 \ldots a_r) & \range{i = 1 \ldots n} \\
{\scriptstyle (k = 1 \ldots m)} &
\end{array}
\right.
\end{equation}
of $\infty^r$ transformations each are together to form a group, each individual family must possess the properties indicated in \mbox{\Go{lie-tg-III-en-Thm-46}{Theorem~46}}; the $m$ families must therefore be representable in the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-45}{}
\begin{equation}\tag{45}
S_k E_{(\lambda)} \range{k = 1 \ldots m}
\end{equation}
where $E_{(\lambda)}$ means the general transformation of a certain group generated by $r$ independent infinitesimal transformations, whereas $S_1 \ldots S_m$ are quite definite transformations which all leave this $r$-term group invariant. But this is not yet sufficient; it is necessary, in addition, that each of the $m^2$ transformations $S_i S_k$ belong to one of the families (45), or, what comes to the same thing, that to each of the transformations $S_i S_k$ there can be specified such an $S_j$ ($j = 1 \ldots m$) that the transformation $S_i S_k S_j^{-1}$ belongs to the $r$-term group of the $E_{(\lambda)}$. Whenever these conditions are satisfied, but only then, the $m$ families (44) together form a group. This is in essentials the content of Theorem~59, p. 321 of Vol. I, except that we have now gone somewhat further than at that time, in that we have not assumed that the transformations of group (44) are inverse to one another by pairs.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{111}

We now turn to the discussion of the second fundamental theorem.

In the derivation of the first fundamental theorem we already encountered $r$-term groups generated by infinitesimal transformations; we even found that the investigation of every $r$-term group essentially amounts to investigating an $r$-term
\Folio{576}{Chapter 25}{lie-III-later}{\PrintNumber{576}{576}}group generated by $r$ independent infinitesimal transformations. Accordingly it is natural to ask now for the necessary and sufficient conditions for $r$ independent infinitesimal transformations to generate an $r$-term group. These conditions constitute the content of the second fundamental theorem.

One can arrive at the necessary conditions by different paths. The most obvious among them is probably the one taken by Lie in his very first investigations of complete systems and of groups. We shall therefore briefly reproduce the ideas by which Lie was guided at that time.

If a finite or infinite continuous group whose transformations are inverse by pairs contains the two infinitesimal transformations $X f$ and $Y f$, or written out in detail:
\hypertarget{lie-tg-III-en-Kap-25-Eq-46}{}
\begin{equation}\tag{46}
x_i' = x_i + \xi_i(x_1 \ldots x_n)\,\delta t \range{i = 1 \ldots n}
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-25-Eq-47}{}
\begin{equation}\tag{47}
x_i' = x_i + \eta_i(x_1 \ldots x_n)\,\delta\tau \range{i = 1 \ldots n},
\end{equation}
then it contains also the infinitesimal transformation which arises from executing these two in succession. On calculation one finds that this infinitesimal transformation has the form:
\[
x_i'' = x_i + \xi_i(x)\,\delta t + \eta_i(x)\,\delta\tau \range{i = 1 \ldots n}.
\]
Now since the ratio of the two infinitely small quantities $\delta t$ and $\delta\tau$ can assume every arbitrary value, this result can also be expressed as follows:

\textit{If a finite or infinite continuous group with transformations inverse by pairs contains the two infinitesimal transformations $X f$ and $Y f$, it also contains every infinitesimal transformation $a X f + b Y f$ linearly deducible from them.}

However, together with the two infinitesimal transformations $X f$ and $Y f$ the group at the same time contains the one-term groups generated by them, hence it contains, if one retains not merely the infinitely small quantities of the first but also those of the second order, the two transformations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-46p}{}
\begin{equation}\tag{46'}
x_i' = x_i + \xi_i(x)\,\delta t + X\xi_i\,\frac{\delta t^2}{1 \mathbin{.} 2} \range{i = 1 \ldots n}
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-25-Eq-47p}{}
\begin{equation}\tag{47'}
x_i' = x_i + \eta_i(x)\,\delta\tau + Y\eta_i\,\frac{\delta\tau^2}{1 \mathbin{.} 2} \range{i = 1 \ldots n},
\end{equation}
\Folio{577}{Chapter 25}{lie-III-later}{\PrintNumber{577}{577}}which we shall briefly call $S$ and $T$. It then also contains the transformation $S T$, which evidently has, to within infinitely small quantities of second order, precisely the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-48}{}
\begin{equation}\tag{48}
\left\{
\begin{aligned}
x_i' = x_i &+ \xi_i(x)\,\delta t + \eta_i(x)\,\delta\tau + {} \\
&+ X\xi_i\,\frac{\delta t^2}{1 \mathbin{.} 2} + X\eta_i\,\delta t\,\delta\tau + Y\eta_i\,\frac{\delta\tau^2}{1 \mathbin{.} 2}
\end{aligned}
\right.
\end{equation}
and likewise the transformation $T S$, which is represented by the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-49}{}
\begin{equation}\tag{49}
\left\{
\begin{aligned}
\bar{x}_i = x_i &+ \eta_i(x)\,\delta\tau + \xi_i(x)\,\delta t + {} \\
&+ Y\eta_i\,\frac{\delta\tau^2}{1 \mathbin{.} 2} + Y\xi_i\,\delta\tau\,\delta t + X\xi_i\,\frac{\delta t^2}{1 \mathbin{.} 2}
\end{aligned}
\right. .
\end{equation}

By comparison of (48) and (49) there immediately results the simple relation:
\hypertarget{lie-tg-III-en-Kap-25-Eq-50}{}
\begin{equation}\tag{50}
x_i' - \bar{x}_i = (X\eta_i - Y\xi_i)\,\delta t\,\delta\tau \range{i = 1 \ldots n},
\end{equation}
which is noteworthy in several respects. Firstly it shows that the two transformations $S$ and $T$, when all infinitely small quantities of third and higher order are neglected, are interchangeable if and only if the $n$ equations $X\eta_i - Y\xi_i = 0$ hold identically, hence if the expression $(X Y)$ vanishes. In this way, then, one arrives at once at the criterion for the interchangeability of the two infinitesimal transformations $X f$ and $Y f$ (see Vol. I, p. 259). Secondly, however, equation (50) shows that our group, together with $X f$ and $Y f$, always contains a certain third infinitesimal transformation also.

Indeed, the point $x_i'$ has arisen from the point $x_i$ by the transformation $S T$, and the point $\bar{x}_i$ from $x_i$ by the transformation $T S$; as a group with transformations inverse by pairs, our group must now also contain the transformation $(T S)^{-1} = S^{-1} T^{-1}$, which transfers the point $\bar{x}_i$ into the point $x_i$, and consequently also the transformation $S^{-1} T^{-1} S T$, which assigns to the point $\bar{x}_i$ the new position $x_i'$. But this transformation $S^{-1} T^{-1} S T$, as follows immediately from (50), is represented, neglecting all infinitely small quantities of third and higher order, by the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-51}{}
\begin{equation}\tag{51}
x_i' = x_i + (X\eta_i - Y\xi_i)\,\delta t\,\delta\tau \range{i = 1 \ldots n}
\end{equation}
and is therefore nothing other than the infinitesimal transformation with the symbol $(X Y)$. Thus:

\textit{If a finite or infinite continuous group with transformations inverse by pairs contains the two infinitesimal}
\Folio{578}{Chapter 25}{lie-III-later}{\PrintNumber{578}{578}}\textit{transformations $X f$ and $Y f$, it always also contains the infinitesimal transformation $(X Y)$.}

If we now restrict ourselves to finite continuous groups and assume that all infinitesimal transformations of such a group can be linearly deduced from the $r$ mutually independent ones $X_1 f \ldots X_r f$, it follows that all infinitesimal transformations $(X_i X_k)$ too can be linearly deduced from $X_1 f \ldots X_r f$; that is, relations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-52}{}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
must hold, where the $c_{iks}$ are constants.

Consequently the validity of relations (52) is in any case necessary if there is to be a finite continuous group to which the infinitesimal transformations $X_1 f \ldots X_r f$ belong and all of whose infinitesimal transformations are linearly deducible from $X_1 f \ldots X_r f$.

In this or at least in quite a similar manner Lie was led at that time to relations (52)\EDNote{fn95}{578}{*)}{Cf. the conclusion of \emphasis{Lie's} first paper on infinite continuous groups, Ges. d. W. zu Kristiania 1883.}. To be sure, the considerations just made cannot properly be counted as completed proofs; they would have to be supplemented in several respects to qualify as such; they are, however, in any event the natural path to relations (52) and lead necessarily to a closer investigation of the scope of these relations.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{112}

If one wishes to avoid infinitesimal considerations, it is best to start from the fundamental differential equations.

We know that every family:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
of $\infty^r$ transformations which forms a group satisfies differential equations of the form:
\begin{equation}\tag{15}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
where the determinant of the $\psi_{jk}(a)$ does not vanish identically and where the $r$ infinitesimal transformations:
\Folio{579}{Chapter 25}{lie-III-later}{\PrintNumber{579}{579}}\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
are independent of one another. We know further that under these assumptions the $r$ infinitesimal transformations $X_1 f \ldots X_r f$ generate an $r$-term group with transformations inverse by pairs which stands in a very close relation to group (1) and even coincides with it in certain circumstances.

It is thus quite natural to ask what conditions the infinitesimal transformations $X_1 f \ldots X_r f$ satisfy. The most readily available path to answering this question is to form the integrability conditions of differential equations (15)\EDNote{fn96}{579}{*)}{Lie took this path already in 1879 in Vol.~16 of Math.~Ann. (on pp.~461 f.).}. We shall now set up these integrability conditions, but first draw attention to the fact that of course they are independent of whether family (1) forms a group; they remain the same even if family (1), which satisfies differential equations (15), does not form a group. We shall therefore for the time being entirely disregard the requirement that family (1) form a group.

First we can replace the $n \mathbin{.} r$ equations (15) by just $r$ equations. For if $f(x_1' \allowbreak{}\ldots x_n') = f'$ is an arbitrary function of $x_1' \ldots x_n'$ alone and we put, in accordance with our usual notation:
\[
\sum_{1}^{n}{}^{i} \xi_{ki}(x_1' \ldots x_n') \frac{\partial f'}{\partial x_i'} = X_k' f',
\]
then from (15) the $n$ equations evidently follow:
\hypertarget{lie-tg-III-en-Kap-25-Eq-53}{}
\begin{equation}\tag{53}
\frac{\partial f'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j' f' \range{k = 1 \ldots r},
\end{equation}
which in turn, as long as $f'$ is an undetermined function of its arguments, completely replace equations (15).

Now the integrability conditions of equations (53) have the form:
\[
\frac{\partial}{\partial a_\tau} \sum_{1}^{r}{}^{j} \psi_{jk}(a) X_j' f' = \frac{\partial}{\partial a_k} \sum_{1}^{r}{}^{j} \psi_{j\tau}(a) X_j' f'.
\]
If we carry out the differentiations and take account of the fact that the
\Folio{580}{Chapter 25}{lie-III-later}{\PrintNumber{580}{580}}equations (53) are valid for every function $f'$, and hence also when one substitutes $X_\tau' f'$ in place of $f'$, we obtain:
\begin{align*}
\sum_{j}^{1 \ldots r} \left\{\frac{\partial \psi_{jk}(a)}{\partial a_\tau} - \frac{\partial \psi_{j\tau}(a)}{\partial a_k}\right\} X_j' f' &= \sum_{j\pi}^{1 \ldots r} \left\{\psi_{j\tau} \psi_{\pi k} X_\pi' X_j' f' - \psi_{jk} \psi_{\pi\tau} X_\pi' X_j' f'\right\} \\
&= \sum_{j\pi}^{1 \ldots r} \psi_{j\tau} \psi_{\pi k} (X_\pi' X_j' f' - X_j' X_\pi' f').
\end{align*}
On the right-hand side here the expression $X_\pi' X_j' f' - X_j' X_\pi' f'$ occurs twice, once multiplied by $\psi_{j\tau} \psi_{\pi k}$, the other time by the factor $-\psi_{\pi\tau} \psi_{jk}$; consequently we can also write the last equation thus:
\hypertarget{lie-tg-III-en-Kap-25-Eq-54}{}
\begin{equation}\tag{54}
\left\{\begin{gathered}
\sum_{1}^{r-1}{}^{j} \sum_{j+1}^{r}{}^{\pi} (\psi_{j\tau} \psi_{\pi k} - \psi_{\pi\tau} \psi_{jk})(X_\pi' X_j' f' - X_j' X_\pi' f') = \\
= \sum_{1}^{r}{}^{j} \left\{\frac{\partial \psi_{jk}}{\partial a_\tau} - \frac{\partial \psi_{j\tau}}{\partial a_k}\right\} X_j' f'.
\end{gathered}\right.
\end{equation}
As moreover the determinant of the $r^2$ functions $\psi_{jk}$ does not vanish, and hence the determinant of the expressions $\psi_{j\tau} \psi_{\pi k} - \psi_{\pi\tau} \psi_{jk}$ also has a value different from zero, we can resolve equations (54) and obtain:
\[
X_\pi' X_j' f' - X_j' X_\pi' f' = \sum_{1}^{r}{}^{s} \chi_{\pi js}(a_1 \ldots a_r) X_s' f'.
\]
Since between the $x'$ and the $a$ alone there is no relation, these equations must be identically satisfied for all values of the $x'$ and of the $a$, so their right-hand sides, like their left-hand sides, must be functions of $x_1' \ldots x_n'$ alone; but owing to the independence of the infinitesimal transformations $X_1' f' \allowbreak{}\ldots X_r' f'$ this is possible only when the $\chi_{\pi js}$ are mere constants. If finally we omit the primes and bear in mind that $X_\pi X_j f - X_j X_\pi f = (X_\pi X_j)$, we arrive again at the relations found above by another route:
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r},
\end{equation}
in which the $c_{iks}$ denote numerical constants.

\textit{Therefore if a family (1) of $\infty^r$ transformations satisfies differential equations of form (15), the $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ stand in pairwise relations of form (52).}

This is part of the content of Theorem~21 on p.~149
\Folio{581}{Chapter 25}{lie-III-later}{\PrintNumber{581}{581}}of Vol.~I. The method followed here does not lead directly to the remaining content of this theorem, but in return it supplies certain remarkable relations between the $\psi_{jk}$. Indeed, if one substitutes for $X_\pi' X_j' f' - X_j' X_\pi' f'$ in the first equations on p.~580 its value $\Sigma c_{\pi js} X_s' f'$, and if one also observes that $X_1' f' \allowbreak{}\ldots X_r' f'$ are independent infinitesimal transformations, one obtains the differential equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-55}{}
\begin{equation}\tag{55}
\left\{\begin{gathered}
\frac{\partial \psi_{sk}}{\partial a_\tau} - \frac{\partial \psi_{s\tau}}{\partial a_k} = \sum_{j\pi}^{1 \ldots r} c_{\pi js} \psi_{\pi k} \psi_{j\tau} \\
\range{s, k, \tau = 1 \ldots r},
\end{gathered}\right.
\end{equation}
which of course must be identically satisfied by the $\psi_{jk}$\EDNote{fn97}{581}{*)}{\emphasis{Lie} did not set up differential equations (55) as well in 1879, but they follow immediately from the relations which he derived at the time in Vol.~16 of Math.~Ann. They were first published by \emphasis{Maurer}, Ber. d. Münchner Akad.~1888, p.~117.}.

Particularly elegant is the method which we used in Vol.~I on pp.~146---149 in order to arrive at equations (52); over the one just developed it possesses moreover the advantage that it rests not on the theory of integration of systems of differential equations of form (15), but on the simpler theory of complete systems. Let us at least summarize once again its train of thought.

First, system (15) is replaced by the equivalent system:
\begin{equation}\tag{16}
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(a) \frac{\partial x_i'}{\partial a_j} \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
If, further, one imagines equations (1) resolved with respect to the $x$, giving $x_i = F_i(x', a)$, it immediately follows from (16) that $F_1 \ldots F_n$, considered as functions of the $x'$ and the $a$, are joint solutions of the $r$ linear partial differential equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-56}{}
\begin{equation}\tag{56}
X_k' F + A_k F = 0 \range{k = 1 \ldots r}
\end{equation}
where $X_k' F$ has the meaning indicated on p.~557, while:
\[
A_k F = \sum_{1}^{r}{}^{j} \alpha_{kj}(a_1 \ldots a_r) \frac{\partial F}{\partial a_j}. \range{k = 1 \ldots r}
\]
Since the determinant of the $\alpha_{kj}$ does not vanish, the $r$ equations (56) are independent of one another, and since in addition they contain precisely $n + r$ independent variables and have precisely $n$ independent
\Folio{582}{Chapter 25}{lie-III-later}{\PrintNumber{582}{582}}solutions in common, they form an $r$-term complete system. If one expresses this property of equations (56) analytically, one easily finds (see Vol.~I, pp.~148 f.) that not only do relations of the form:
\[
X_k' X_j' F - X_j' X_k' F = \sum_{1}^{r}{}^{s} c_{kjs} X_s' F
\]
hold, but also relations of the form:
\[
A_k A_j F - A_j A_k F = \sum_{1}^{r}{}^{s} c_{kjs} A_s F,
\]
where the $c_{kjs}$ are the same constants on both occasions.

\textit{If, therefore, a family (1) of $\infty^r$ transformations satisfies differential equations of form (15), or what amounts to the same thing, ones of form (16), then the $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ stand in pairwise relations of form (52), and at the same time the $r$ independent infinitesimal transformations:}
\[
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(a_1 \ldots a_r) \frac{\partial f}{\partial a_j} \range{k = 1 \ldots r}
\]
\textit{stand in pairwise relations of the form:}
\[
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r},
\]
\textit{where the $c_{iks}$ are the same constants as in (52).}

The developments so far held for every family (1) of $\infty^r$ transformations which satisfies differential equations of form (15). Let us now assume in particular that family (1) forms a group, and let us add the assumption that the transformations of this group are inverse to one another by pairs. According to p.~566 it is then certain that our group is generated by the infinitesimal transformations $X_1 f \ldots X_r f$. But on the other hand it follows from the considerations just carried out that these infinitesimal transformations stand in relations (52); thus we arrive at the important result:

\textit{Every $r$-term group (1) with transformations inverse by pairs contains $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$, standing in pairwise relations of the form:}
\Folio{583}{Chapter 25}{lie-III-later}{\PrintNumber{583}{583}}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{it is generated by these infinitesimal transformations, that is, it consists of the finite transformations of the $\infty^{r-1}$ one-term groups which are generated by the $\infty^{r-1}$ infinitesimal transformations $\lambda_1 X_1 f + \cdots + \lambda_r X_r f$.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{113}

We could now pass directly to the proof of the converse of the proposition just found and thus show that $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ which stand in relations of form (52) always generate, in the sense indicated, an $r$-term group with transformations inverse by pairs. However, we shall take a somewhat more general standpoint. Namely, let us suppose that in the $n$ variables $x_1 \ldots x_n$ some $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ are given, and establish under what conditions there exists an $r$-term continuous group to which these infinitesimal transformations and the one-term groups generated by them belong.

If there is to be an $r$-term continuous group $G_r$ to which the $r$ one-term groups:
\begin{gather*}
x_i' = x_i + \lambda_k \xi_{ki}(x) + \frac{{\lambda_k}^2}{1 \mathbin{.} 2} X_k \xi_{ki} + \cdots \range{i = 1 \ldots n} \\
\range{k = 1 \ldots r}
\end{gather*}
belong, this group must also contain the transformation which results when one first executes the general transformation of the one-term group $X_1 f$, then the general transformation of $X_2 f, \ldots,$ finally the general transformation of $X_r f$. Consequently $G_r$ certainly contains a transformation of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-57}{}
\begin{equation}\tag{57}
x_i' = x_i + \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x) + \cdots \range{i = 1 \ldots n},
\end{equation}
where $\lambda_1 \allowbreak{}\ldots \lambda_r$ denote arbitrary parameters and where the omitted terms are of second and higher order in $\lambda_1 \allowbreak{}\ldots \lambda_r$\EDNote{fn98}{583}{*)}{This result holds of course for every group whatsoever to which the one-term groups $X_1 f \ldots X_r f$ belong, thus in particular not merely for finite groups but also for infinite ones.}.

\Folio{584}{Chapter 25}{lie-III-later}{\PrintNumber{584}{584}}
Now, however, equations (57) with the $r$ arbitrary parameters $\lambda_1 \allowbreak{}\ldots \lambda_r$ represent a family of transformations which, owing to the independence of $X_1 f \ldots X_r f$, consists of precisely $\infty^r$ distinct transformations (see Vol.~I, p.~65, Proposition~4); on the other hand, our group $G_r$, if it exists at all, likewise contains only $\infty^r$ distinct transformations, so we can conclude that our group coincides with the family of the $\infty^r$ transformations (57).

Thus family (57) must form an $r$-term group, but as such it must satisfy differential equations of the form:
\[
\frac{\partial x_i'}{\partial \lambda_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(\lambda)\, \zeta_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r}
\]
where the determinant of the $\psi_{jk}(\lambda)$ does not vanish identically and where the $r$ independent infinitesimal transformations:
\[
Z_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
are independent of one another. If we consider, moreover, that for $\lambda_1 = \cdots = \lambda_r = 0$ one obtains $x_i' = x_i$ and that from (57) there follows:
\[
\left[\frac{\partial x_i'}{\partial \lambda_k}\right]_{\lambda = 0} = \xi_{ki}(x),
\]
we recognize at once that relations of the form:
\[
\sum_{1}^{r} \psi_{jk}(0)\, \zeta_{ji}(x) = \xi_{ki}(x) \range{k = 1 \ldots r;\; i = 1 \ldots n}
\]
hold. This, however, is evidently possible only if the determinant of the $\psi_{jk}(\lambda)$ for $\lambda = 0$ has a finite value different from zero and if the $r$ infinitesimal transformations $Z_1 f \ldots Z_r f$ can be linearly deduced from $X_1 f \ldots X_r f$. Finally if we combine with this the second part of the first fundamental theorem (see pp.~563 f.) and the results of the preceding paragraph, we can say:

\textit{If an $r$-term continuous group in the $n$ variables $x_1 \ldots x_n$ contains the $r$ independent infinitesimal transformations:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{and the one-term groups generated by these, then its transformations are inverse to one another by pairs and it consists of the transformations of the $\infty^{r-1}$ one-term groups which are generated by the $\infty^{r-1}$ infinitesimal transformations $\lambda_1 X_1 f + \cdots + \lambda_r X_r f$; the}
\Folio{585}{Chapter 25}{lie-III-later}{\PrintNumber{585}{585}}\textit{infinitesimal transformations $X_1 f \ldots X_r f$, however, for their part stand in pairwise relations of the form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}.
\end{equation}

But the question we set ourselves on p. 583 is thereby not yet fully settled. For we wished to establish under what conditions there exists an $r$-term continuous group which contains $r$ given independent infinitesimal transformations $X_1 f \ldots X_r f$ and the one-term groups generated by them. So far, however, we have found only necessary conditions for the existence of such a group: namely, we have seen that such a group can exist only if relations of form (52) hold, and that the group, if it exists, consists of the $\infty^{r-1}$ one-term groups whose infinitesimal transformations are represented by the expression $\Sigma \lambda_k X_k f$ with the arbitrary parameters $\lambda_1 \allowbreak{}\ldots \lambda_r$. Hence it remains to prove that these necessary conditions are also sufficient, that is, whenever $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ stand in relations of form (52), the finite transformations of the $\infty^{r-1}$ one-term groups $\Sigma \lambda_k X_k f$ form an $r$-term group.

The proof of this has already been given in Chap.~9 of Vol. I, but since the presentation given there of the entire investigation differs appreciably both in arrangement and in form from the one given here, we shall briefly expound once again the ideas underlying the proof.

It is to be proved that the finite transformations of the $\infty^{r-1}$ one-term groups $\Sigma \lambda_k X_k f$ taken together form an $r$-term group as soon as the $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ stand in relations of form (52). Now recalling the first fundamental theorem (p. 563), we recognize at once that this proof is achieved as soon as we succeed in specifying a family:
\hypertarget{lie-tg-III-en-Kap-25-Eq-58}{}
\begin{equation}\tag{58}
\mathfrak{x}_i = f_i(x_1 \ldots x_n,\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
of transformations possessing the following properties. Firstly, it must satisfy differential equations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-15p}{}
\begin{equation}\tag{15'}
\frac{\partial \mathfrak{x}_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\,\xi_{ji}(\mathfrak{x}) \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
\Folio{586}{Chapter 25}{lie-III-later}{\PrintNumber{586}{586}}in which the determinant of the $\psi_{jk}(a)$ does not vanish identically, and secondly it must contain the identity transformation, but in such a way that the determinant of the $\psi_{jk}(a)$ possesses a finite value different from zero for the parameters of the identity transformation. For if we succeed in specifying such a family (58), it is certain according to the first fundamental theorem that this family forms an $r$-term group with transformations inverse by pairs, specifically a group consisting of the $\infty^{r-1}$ one-term groups $\Sigma \lambda_k X_k f$. But this proves at the same time that the family of these one-term groups forms an $r$-term group with transformations inverse by pairs.

It is now only a matter, therefore, of finding a family (58) with the constitution just described.

Since the determinant of the $\psi_{jk}(a)$ must not vanish identically, equations (15') can be put in the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-16p}{}
\begin{equation}\tag{16'}
\xi_{ki}(\mathfrak{x}) = \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\,\frac{\partial \mathfrak{x}_i}{\partial a_j} \range{i = 1 \ldots n;\; k = 1 \ldots r}
\end{equation}
But according to p. 581 family (58) satisfies differential equations of this form if and only if in the resolution $x_i = F_i(\mathfrak{x},\allowbreak{} a)$ of equations (58) the $n$ functions $F_i(\mathfrak{x}, a)$ are joint solutions of the $r$ linear partial differential equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-59}{}
\begin{equation}\tag{59}
\sum_{1}^{n}{}^{\nu} \xi_{k\nu}(\mathfrak{x})\,\frac{\partial f}{\partial \mathfrak{x}_\nu} + \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\,\frac{\partial f}{\partial a_j} = 0 \range{k = 1 \ldots r}
\end{equation}
If we now succeed in specifying $r$ infinitesimal transformations:
\[
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\,\frac{\partial f}{\partial a_j} \range{k = 1 \ldots r}
\]
which stand in pairwise relations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-60}{}
\begin{equation}\tag{60}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r}
\end{equation}
and for which the determinant of the $\alpha_{kj}(a)$ does not vanish identically, this also proves the existence of a family (58) with the required constitution. For owing to relations (52) and (60), equations (59) then form an $r$-term complete system, which can be resolved with respect to the $r$ differential quotients of $f$ with respect to $a_1 \ldots a_r$. If $a_1^0 \ldots a_r^0$ is a system of values for which the determinant of the $\alpha_{kj}(a)$ possesses a finite value different from zero, then this complete system has $n$ general solutions
\Folio{587}{Chapter 25}{lie-III-later}{\PrintNumber{587}{587}}relative to $a_k = a_k^0$, that is, $n$ solutions $F_1(\mathfrak{x},\allowbreak{} a) \allowbreak{}\ldots F_n(\mathfrak{x},\allowbreak{} a)$ which for $a_k = a_k^0$ reduce respectively to $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ (see Vol. I, Theorem 12, p. 91). But from this it follows that equations $x_i = F_i(\mathfrak{x},\allowbreak{} a)$ can be resolved with respect to $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ and that the resolution in question $\mathfrak{x}_i = f_i(x,\allowbreak{} a)$ represents a family (58) with the required constitution; for this family satisfies differential equations of form (16'), hence also ones of form (15'), and in addition it contains the identity transformation and for the corresponding parameters $a_k = a_k^0$ the determinant of the $\psi_{jk}(a)$ possesses a finite value different from zero.

Only one thing is now lacking, namely the demonstration that there exist $r$ independent infinitesimal transformations $A_1 f \ldots A_r f$ with the constitution just assumed. This demonstration is to be carried out in exactly the same way as on pp. 156 f. of Vol. I; but we shall at least indicate it, because we wish to attach a remark to it.

One sets:
\[
\mathfrak{X}_k^{(\mu)} f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(\mathfrak{x}_1^{(\mu)} \ldots \mathfrak{x}_n^{(\mu)})\,\frac{\partial f}{\partial \mathfrak{x}_\nu^{(\mu)}} \range{k = 1 \ldots r}
\]
and forms the $r$ expressions:
\[
W_k f = \sum_{1}^{r}{}^{\mu} \mathfrak{X}_k^{(\mu)} f \range{k = 1 \ldots r},
\]
between which, according to Vol. I, p. 66, Proposition 5, there certainly exists no linear relation. The $W_k f$ are then evidently connected by relations of the form:
\[
(W_i W_k) = \sum_{1}^{r}{}^{s} c_{iks} W_s f \range{i, k = 1 \ldots r}
\]
the $r$ equations:
\[
W_1 f = 0, \ldots, W_r f = 0
\]
in the $n \mathbin{.} r$ variables $\mathfrak{x}_\nu^{(\mu)}$ therefore form an $r$-term complete system with $nr - r$ independent solutions $u_1 \allowbreak{}\ldots u_{nr - r}$. If one introduces these solutions together with $r$ suitable quantities $a_1 \ldots a_r$ as new variables, there results:
\[
W_k f = \sum_{1}^{r}{}^{j} \omega_{kj}(a_1 \ldots a_r;\; u_1 \ldots u_{nr - r})\,\frac{\partial f}{\partial a_j} \range{k = 1 \ldots r}.
\]
Finally, if one considers the $u$ in these expressions as constants and only the $a$ as variables, one has $r$ independent infinitesimal transformations which possess all the properties required above of $A_1 f \ldots A_r f$.

\Folio{588}{Chapter 25}{lie-III-later}{\PrintNumber{588}{588}}
The proof that the family of the $\infty^{r-1}$ one-term groups $\Sigma \lambda_k X_k f$ under the assumption made on p. 585 always forms a group is thus given in full. Even if this proof differs hardly at all in the ideas underlying it from the proof provided in Vol. I, we nevertheless believe that the foregoing developments are not superfluous, for they make the ideas underlying the proof emerge more clearly than was possible at our standpoint at that time.

Now for the remark announced above.

Above we thought of the functions $F_i(\mathfrak{x}, a)$ as determined as the general solutions of complete system (59); further, we formed $r$ infinitesimal transformations $A_1 f \ldots A_r f$ with the constitution required by starting from the expressions $W_k f$. These two steps can now be combined into one; namely, the $F_i(\mathfrak{x}, a)$ can be determined directly from the complete system:
\hypertarget{lie-tg-III-en-Kap-25-Eq-61}{}
\begin{equation}\tag{61}
\mathfrak{X}_k f + \sum_{1}^{r}{}^{\mu} \mathfrak{X}_k^{(\mu)} f = 0 \range{k = 1 \ldots r}
\end{equation}
where
\[
\sum_{1}^{n}{}^{\nu} \xi_{k\nu}(\mathfrak{x})\,\frac{\partial f}{\partial \mathfrak{x}_\nu} = \mathfrak{X}_k f
\]
is put. For this purpose one need only select from among the $nr$ variables $\mathfrak{x}_\nu^{(\mu)}$ $r$ such that equations (61) can be resolved with respect to the $r$ corresponding differential quotients of $f$. Let these $r$ selected variables be called $a_1 \ldots a_r$, the $nr - r$ remaining ones $v_1 \allowbreak{}\ldots v_{nr - r}$. If then $a_k^0$, $v_\tau^0$ is any system of values in general position, one determines the $n$ general solutions:
\[
\Omega_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; a_1 \ldots a_r;\; v_1 \ldots v_{nr - r}) \range{i = 1 \ldots n}
\]
of complete system (61), which for $a_k = a_k^0$ reduce respectively to $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$, and finally puts:
\[
x_i = \Omega_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; a_1 \ldots a_r;\; v_1^0 \ldots v_{nr - r}^0) \range{i = 1 \ldots n}.
\]
By resolving these equations with respect to $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$ one obtains the finite equations of the group generated by $X_1 f \ldots X_r f$.

What gives these considerations a certain interest is the circumstance that the $\Omega_i$ as solutions of the complete system (61) are at the same time invariants of the group generated by the infinitesimal transformations:
\[
\mathfrak{X}_k f + \sum_{1}^{r}{}^{\mu} \mathfrak{X}_k^{(\mu)} f \range{k = 1 \ldots r}
\]
\Folio{589}{Chapter 25}{lie-III-later}{\PrintNumber{589}{589}}From this it follows that the $\Omega_i$ are nothing other than invariants of the $r + 1$ points $\mathfrak{x}_\nu,\allowbreak{} \mathfrak{x}_\nu^{(1)} \allowbreak{}\ldots \mathfrak{x}_\nu^{(r)}$ with respect to the group $X_1 f \ldots X_r f$. Consequently our whole procedure simply amounts to expressing the finite equations of the group $X_1 f \ldots X_r f$ in terms of the invariants of these points. For if the function $\Omega_i$, written in the variables $\mathfrak{x}_\nu,\allowbreak{} \mathfrak{x}_\nu^{(1)} \allowbreak{}\ldots \mathfrak{x}_\nu^{(r)}$, reads as follows:
\[
\Psi_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n,\; \mathfrak{x}_1^{(1)} \ldots \mathfrak{x}_n^{(1)}, \ldots \mathfrak{x}_n^{(r)}),
\]
and if:
\begin{equation}\tag{58}
\mathfrak{x}_\nu = f_\nu(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{\nu = 1 \ldots n}
\end{equation}
are the finite equations of the group $X_1 f \ldots X_r f$, then by virtue of (58) and:
\hypertarget{lie-tg-III-en-Kap-25-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\mathfrak{x}_\nu^{(\mu)} = f_\nu(x_1^{(\mu)} \ldots x_n^{(\mu)};\; a_1 \ldots a_r) \range{\nu = 1 \, \ldotp\;\ldotp \, n} \\
{\scriptstyle(\mu = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
there hold $n$ relations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-63}{}
\begin{equation}\tag{63}
\left\{\begin{gathered}
\Psi_i(\mathfrak{x}_1 \ldots \mathfrak{x}_n;\; \mathfrak{x}_1^{(1)} \ldots \mathfrak{x}_n^{(r)}) = \Psi_i(x_1 \ldots x_n;\; x_1^{(1)} \ldots x_n^{(r)}) \\
{\scriptstyle(i = 1 \ldots n)}.
\end{gathered}\right.
\end{equation}
The finite equations of the group $X_1 f \ldots X_r f$ can therefore also be obtained by resolving equations (63) with respect to $\mathfrak{x}_1 \allowbreak{}\ldots \mathfrak{x}_n$; one must only choose among the various possible resolutions the one which for $\mathfrak{x}_\nu^{(\mu)} = x_\nu^{(\mu)}$ yields $\mathfrak{x}_\nu = x_\nu$ (cf. p. 404, note). What we did above is only a special case of this; namely we assigned to the $x_\nu^{(\mu)}$ fixed values $a_k^0, v_\tau^0$, and on the other hand replaced those among the $\mathfrak{x}_\nu^{(\mu)}$ which we had denoted by $v_1 \allowbreak{}\ldots v_{nr - r}$ by $v_1^0 \allowbreak{}\ldots v_{nr - r}^0$, but replaced the remaining $\mathfrak{x}_\nu^{(\mu)}$ by $a_1 \ldots a_r$.

All this is only a conceptual interpretation of certain considerations of Chapter~9 of Vol. I. That we could not give this interpretation explicitly at the time is obvious, for we introduced the concepts of invariant and invariant of several points only later. In fact, however, Chap.~9 of Vol. I already contains the determination of the finite equations of a finite continuous group by means of the invariants that $r + 1$ points possess with respect to the group. For that reason we cannot concede that Mr Killing, in pointing out the possibility of this determination (Math. Ann. Vol. 35, pp. 430 f.), achieved anything really new, particularly since he did not even notice that one must resolve the equations furnished by the invariants in a quite definite manner in order to arrive at the finite equations of the group $X_1 f \ldots X_r f$ (cf. also p. 296, note).

\Folio{590}{Chapter 25}{lie-III-later}{\PrintNumber{590}{590}}
It is now time to summarize the results of the preceding and the present paragraph. We thus obtain the second fundamental theorem:

\par\medskip\noindent\satz*{Second Fundamental Theorem.} \textit{Every $r$-term group:}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\textit{with transformations inverse by pairs contains $r$ independent infinitesimal transformations:}
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n)\,\frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r},
\]
\textit{which stand in pairwise relations of the form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{all the infinitesimal transformations of the group are linearly deducible from $X_1 f \ldots X_r f$ and the group itself consists of the $\infty^{r-1}$ one-term groups which are generated by the $\infty^{r-1}$ infinitesimal transformations $\Sigma \lambda_k X_k f$.}

\textit{Conversely, $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ standing in pairwise relations of form (52) always generate an $r$-term group with transformations inverse by pairs, that is, under the assumptions made the family of the $\infty^{r-1}$ one-term groups generated by the $\infty^{r-1}$ infinitesimal transformations $\Sigma \lambda_k X_k f$ forms an $r$-term group with transformations inverse by pairs.}

As was already mentioned on p. 546, this proposition is of the greatest practical importance among the three fundamental theorems of group theory, that is, the one applied most frequently. Hence we designate it outright as the \textit{main theorem} of group theory.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{114}

In view of the great significance which the second fundamental theorem possesses for the whole of group theory, it goes without saying that Lie has been engaged with the proof of this proposition in many ways, and has gradually established different proofs of it. Here it was less a question of the first part of the fundamental theorem than of the second, for that every $r$-term group with transformations inverse by pairs is generated by $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ which stand in relations of form (52) is evidently easier to prove than the converse proposition that $r$
\Folio{591}{Chapter 25}{lie-III-later}{\PrintNumber{591}{591}}independent infinitesimal transformations which stand in relations (52) always generate an $r$-term group.

The first proof published by Lie for this latter proposition dates from the year 1878\EDNote{fn99}{591}{*)}{Archiv for Math. og Naturv. Vol. III, pp. 94---100 (Kristiania).}. It is rigorous, even though its form still admits of improvement, and rests on setting up the infinitesimal transformations of the canonical parameter group which belongs to the group $X_1 f \ldots X_r f$; however, the concept of the canonical parameter group is not explicitly introduced. We shall make use of the deliberations employed in this proof in \mbox{\Go{lie-tg-III-en-Kap-27}{Chap.~27}}, where we go into the determination of all transitive groups of given composition anew.

The proof provided in Vol. I, which we have presented in the present chapter without changing the underlying ideas but in a somewhat changed form, leaves nothing to be desired in simplicity and rigour. Nevertheless we believe that we are doing nothing superfluous if we now communicate another proof which appears independent of the earlier developments of the present chapter, although a deeper examination shows that there is no essential difference between the two proofs. Our new proof is in the main simply a transparent conceptual formulation of our original proof\EDNote{fn100}{591}{**)}{Lie published this proof in 1890 in the paper: Neuer Beweis des zweiten Fundamentalsatzes u. s. w. (Leipz. Berichte 1890, pp. 453 ff., cf. especially pp. 472---476).}.

We begin with some general considerations. If:
\[
x_1^{(\mu)} \ldots x_n^{(\mu)} \range{\mu = 1 \ldots m}
\]
are the coordinates of $m$ distinct points $P_1 \ldots P_m$ of the space $x_1 \ldots x_n$, then we call the totality of these $m$ points briefly an \terminology{$m$-gon}\deutsch{Eck}, and if $P_1 \ldots P_m$ are points in general position relative to one another, we designate the $m$-gon as an \textit{$m$-gon in general position}.

Let us now imagine any family:
\hypertarget{lie-tg-III-en-Kap-25-Eq-64}{}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
of $\infty^r$ transformations to be given and the transformations of this family to be executed on an $m$-gon in general position. Our $m$-gon thereby assumes a certain number of new positions, which are given by the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-65}{}
\begin{equation}\tag{65}
\left\{\begin{gathered}
y_i^{(\mu)} = f_i(x_1^{(\mu)} \ldots x_n^{(\mu)};\; a_1 \ldots a_r) \range{i = 1 \ldots n} \\
{\scriptstyle(\mu = 1 \ldots m)}
\end{gathered}\right.
\end{equation}
\Folio{592}{Chapter 25}{lie-III-later}{\PrintNumber{592}{592}}The number of these new positions is evidently at most $\infty^r$ and at least $\infty^1$; we can therefore assume that it is precisely $\infty^{l_m}$, where the positive integer $l_m$ satisfies the condition $0 < l_m \leqq r$ and depends only on the value of $m$; for $l_m$ is obviously nothing other than the number of those of the $a$ with respect to which the $m \mathbin{.} n$ equations (65) can be resolved, and this number depends only on $m$ as long as $P_1 \ldots P_m$ are points in general position relative to one another.

Under the assumption made, the family of the $\infty^r$ transformations (64) is divided into $\infty^{l_m}$ subfamilies of $\infty^{r-l_m}$ each in such a way that on each occasion all the $\infty^{r-l_m}$ transformations of such a subfamily transfer the $m$-gon $P_1 \ldots P_m$ into the same new position $Q_1 \ldots Q_m$, whereas two transformations of family (64) belonging to two different subfamilies of this kind assign to the $m$-gon $P_1 \ldots P_m$ two different new positions.

Let us now add to our $m$-gon an $(m + 1)$-th point $x_1^{(m+1)} \allowbreak{}\ldots x_n^{(m+1)}$ or $P_{m+1}$ in general position, so that an $(m + 1)$-gon in general position arises. This $(m + 1)$-gon will then assume precisely $\infty^{l_{m+1}}$ distinct positions under the $\infty^r$ transformations (64). We shall investigate what value the number $l_{m+1}$ possesses.

Among the $\infty^r$ transformations (64) we consider all the $\infty^{r-l_m}$ under which the $m$-gon $P_1 \ldots P_m$ goes over into any one definite position among its $\infty^{l_m}$ new positions, say into the position $Q_1 \ldots Q_m$. If $r - l_m > 0$, then $P_{m+1}$, as a point in general position, assumes under these $\infty^{r-l_m}$ transformations at least $\infty^1$ distinct positions, hence the $(m + 1)$-gon $P_1 \ldots P_{m+1}$ also assumes under them at least $\infty^1$ distinct positions, all distinguished, however, by having the $m$-gon $Q_1 \ldots Q_m$ in common; now since the $m$-gon $P_1 \ldots P_m$ assumes precisely $\infty^{l_m}$ distinct positions under the $\infty^r$ transformations (64), it follows that the $(m + 1)$-gon $P_1 \ldots P_{m+1}$ under these $\infty^r$ transformations receives at least $\infty^{l_{m+1}}$
distinct positions, so that $l_{m+1} > l_m$. If, on the other hand, $r - l_m$ has the value zero, then the $m$-gon and the $(m + 1)$-gon both assume equally many positions under the $\infty^r$ transformations (64), namely $\infty^r$, hence the greatest possible number altogether; consequently $l_{m+1} = l_m$.

We see from this that whenever $l_m < r$, we have $l_{m+1} > l_m$, whereas in the case $l_m = r$ it is necessary that $l_{m+1},\allowbreak{} l_{m+2} \ldots$ also have the value $r$. Now since $l_1$ is at least equal to $1$, it follows that $l_m$ can be $< r$ only when $m < r$, and that even then $l_m$ has at least the value $m$. Thus we have

\par\Needspace{4\baselineskip}
\Folio{593}{Chapter 25}{lie-III-later}{\PrintNumber{593}{593}}
\LieSatz{lie-tg-III-en}{25}{3} \textit{Under a family:}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{of $\infty^r$ transformations every $r$-gon, $(r + 1)$-gon, $\ldots$ in general position receives precisely $\infty^r$ distinct positions; if $m < r$, then under it every $m$-gon in general position receives at least $\infty^m$ and at most $\infty^r$ distinct positions; an $m$-gon and an $(m + 1)$-gon, both in general position, receive under it equally many distinct positions if and only if both assume $\infty^r$ distinct positions.}

From this there also follows

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{25}{4} \textit{If a family:}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{of transformations contains $r$ arbitrary parameters and under this family some $m$-gon in general position $(m \leqq r)$ assumes only $\infty^{m-1}$ distinct positions, then the family consists of only $\infty^{m-1}$ distinct transformations, so among the $r$ parameters $a_1 \ldots a_r$ only $m - 1$ are essential.}

For if among the $r$ parameters $m$ or more were essential, so that family (64) consisted of at least $\infty^m$ distinct transformations, then according to the preceding proposition it would have to transfer every $m$-gon in general position into at least $\infty^m$ new positions, which is not the case; if, on the other hand, family (64) contained less than $\infty^{m-1}$ distinct transformations, say only $\infty^{m-2}$, it could transfer an $m$-gon in general position into only $\infty^{m-2}$ distinct positions, which likewise contradicts the assumption of the proposition.

The preceding proposition furnishes us with a new criterion for whether a given family (64) with $r$ parameters consists of $\infty^r$ distinct transformations, hence whether the $r$ parameters are all essential. For evidently family (64) consists of $\infty^r$ distinct transformations if and only if it transfers an arbitrarily chosen $r$-gon in general position into $\infty^r$ distinct positions. If one wishes to apply this criterion, one must choose $m = r$ in equations (65) and then examine whether these equations can be resolved with respect to $a_1 \ldots a_r$ or not; whenever they can, but only then, family (64) consists of $\infty^r$ distinct transformations. Admittedly this procedure amounts in essentials to the one we indicated in Vol. I on pp. 13 f.

Let us now assume that the family of our $\infty^r$ transformations (64) contains \textit{the identity transformation}. If we then denote,
\Folio{594}{Chapter 25}{lie-III-later}{\PrintNumber{594}{594}}as earlier, the general transformation (64) of our family by $S_{(a)}$, it is obvious that the family of the transformations $S_{(a)} S_{(b)}$ embraces the family of the $S_{(a)}$.

If family (64) is in particular to form an $r$-term group, it is necessary and sufficient that the family $S_{(a)} S_{(b)}$ coincide with the family $S_{(a)}$, which under the assumption made occurs if and only if the family $S_{(a)} S_{(b)}$ with the $2r$ parameters $a_1 \ldots a_r$, $b_1 \ldots b_r$ likewise consists of only $\infty^r$ transformations, hence (see Proposition 4) transfers every $(r + 1)$-gon in general position into only $\infty^r$ distinct positions. But since every $(r + 1)$-gon in general position already assumes $\infty^r$ distinct positions under the family $S_{(a)}$, this condition is certainly satisfied if and only if the family of the $\infty^r$ $(r + 1)$-gons into which an arbitrarily chosen $(r + 1)$-gon in general position goes over under the family $S_{(a)}$ remains invariant under every transformation $S_{(b)}$. In other words:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{25}{5} \textit{A family:}
\begin{equation}\tag{64}
y_i = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{of $\infty^r$ transformations to which the identity transformation belongs forms an $r$-term group if and only if the $(r + 1)$-gons of the space $x_1 \ldots x_n$ are arranged in families of $\infty^r$ each in such a way that each of these families remains invariant under all $\infty^r$ transformations (64).}

After these preparations let us imagine any $r$ independent infinitesimal transformations:
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
to be given and investigate under what conditions the $\infty^{r-1}$ one-term groups generated by the $\infty^{r-1}$ infinitesimal transformations $\Sigma \lambda_k X_k f$ together form an $r$-term group.

The finite transformations of our $\infty^{r-1}$ one-term groups are represented by the equations:
\[
y_i = x_i + t \sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}(x) + \frac{t^2}{1 \mathbin{.} 2} \sum_{kj}^{1 \ldots r} \lambda_k \lambda_j X_k \xi_{ji} + \cdots \range{i = 1 \ldots n}
\]
for which for brevity we shall write:
\hypertarget{lie-tg-III-en-Kap-25-Eq-66}{}
\begin{equation}\tag{66}
y_i = f_i(x_1 \ldots x_n;\; e_1 \ldots e_r) \range{i = 1 \ldots n},
\end{equation}
putting $\lambda_k t = e_k$. From Theorem~8 on p. 65 of Vol. I we then already know that family (66) consists of $\infty^r$ distinct
\Folio{595}{Chapter 25}{lie-III-later}{\PrintNumber{595}{595}}transformations. Moreover, family (66) contains the identity transformation; indeed its transformations are even inverse to one another by pairs. Nothing, then, stands in the way of applying Proposition 5.

Every $(r + 1)$-gon $x_1^{(\mu)} \allowbreak{}\ldots x_n^{(\mu)}$ $(\mu = 1 \ldots,\; r + 1)$ in general position assumes $\infty^r$ distinct positions under the $\infty^r$ transformations (66), determined by the equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-67}{}
\begin{equation}\tag{67}
\left\{\begin{gathered}
y_i^{(\mu)} = f_i(x_1^{(\mu)} \ldots x_n^{(\mu)};\; e_1 \ldots e_r) \range{i = 1 \ldots n} \\
{\scriptstyle(\mu = 1 \ldots,\; r + 1)}
\end{gathered}\right.
\end{equation}
These equations also represent the finite equations of the $\infty^{r-1}$ one-term groups generated by the $\infty^{r-1}$ infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-68}{}
\begin{equation}\tag{68}
\sum_{1}^{r}{}^{k} \lambda_k \sum_{1}^{r+1}{}^{\mu} X_k^{(\mu)} f = \sum_{1}^{r}{}^{k} \lambda_k W_k f
\end{equation}
in the $n(r + 1)$ variables $x_i^{(\mu)}$; as before, we understand by $X_k^{(\mu)} f$ the expression:
\[
X_k^{(\mu)} f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1^{(\mu)} \ldots x_n^{(\mu)}) \frac{\partial f}{\partial x_i^{(\mu)}}.
\]

If we interpret the $n(r + 1)$ variables $x_i^{(\mu)}$ as point coordinates in a space of $n(r + 1)$ dimensions, we can state Proposition 5 applied to our family (66) somewhat more intuitively as follows: the family of the $\infty^r$ transformations (66) forms an $r$-term group if and only if the family of transformations (67) decomposes the $n(r + 1)$-times extended space $x_i^{(\mu)}$ into entirely $r$-times extended manifolds in such a way that each of these manifolds remains invariant under family (67).

Every decomposition of the space $x_i^{(\mu)}$ into $r$-times extended manifolds is represented by $n(r + 1) - r$ mutually independent equations of the form:
\hypertarget{lie-tg-III-en-Kap-25-Eq-69}{}
\begin{equation}\tag{69}
\left\{\begin{gathered}
\Omega_\tau(x_1^{(1)} \ldots x_n^{(1)},\; x_1^{(2)} \mathinner{\ldotp\ldotp\ldotp\ldotp} x_n^{(r+1)}) = C_\tau \\
{\scriptstyle(\tau = 1,\; 2 \ldots,\; (r + 1)n - r)}
\end{gathered}\right.
\end{equation}
where the $C_\tau$ are arbitrary constants. Now if each of the $r$-times extended manifolds thus defined is to remain invariant under the $\infty^r$ transformations (67), it is necessary and sufficient that the $(r + 1)n - r$ functions $\Omega_\tau$ remain invariant under each of the $\infty^{r-1}$ one-term groups (68); but this occurs (cf. Vol. I, pp. 96 f.) if and only if the $\Omega_\tau$ are joint solutions of the $r$ linear partial differential equations:
\Folio{596}{Chapter 25}{lie-III-later}{\PrintNumber{596}{596}}
\hypertarget{lie-tg-III-en-Kap-25-Eq-70}{}
\begin{equation}\tag{70}
W_1 f = 0, \ldots, W_r f = 0.
\end{equation}

Accordingly our family (67) forms an $r$-term group if and only if the $r$ linear partial differential equations (70) have $(r + 1)n - r$ independent solutions in common. But according to Vol. I, p. 66, Proposition 5, equations (70) are certainly independent of one another; hence they have the required number of solutions in common only if they form an $r$-term complete system, that is, if identities of the form:
\[
(W_i W_k) \equiv \sum_{1}^{r}{}^{s} \omega_{iks}(x_1^{(1)} \ldots x_n^{(r+1)})\, W_s f \range{i, k = 1 \ldots r}
\]
hold (see Vol. I, p. 88, Proposition 8). Because of the constitution of the $W_k f$, these identities immediately decompose into the following:
\hypertarget{lie-tg-III-en-Kap-25-Eq-71}{}
\begin{equation}\tag{71}
(X_i^{(\mu)} X_k^{(\mu)}) \equiv \sum_{1}^{r}{}^{s} \omega_{iks} X_s^{(\mu)} f \range{i, k = 1 \ldots r},
\end{equation}
where $\mu$ can assume all values from $1$ to $r + 1$.

From Proposition 5 on p. 66 of Vol. I already employed, it now follows that those among equations (71) in which $\mu$ possesses one of the values $1, 2 \ldots r$ already determine the $\omega_{iks}$ completely, and indeed these equations, since they are free of the $x_i^{(r+1)}$, also provide for the $\omega_{iks}$ expressions which are free of the $x_i^{(r+1)}$. But in the same way it follows in general that the $\omega_{iks}$ are free of all $x_i^{(\mu)}$, hence they are mere constants.

We have thus arrived once more at the proposition:

\textit{If $X_1 f \ldots X_r f$ are independent infinitesimal transformations, the finite transformations of the $\infty^{r-1}$ one-term groups $\Sigma \lambda_k X_k f$ form an $r$-term group if and only if the $X_k f$ stand in pairwise relations of the form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{where the $c_{iks}$ denote constants.}

The considerations which have now led us to this proposition stand in a very close relation to those used in the second part of the preceding paragraph. We content ourselves, however, with pointing this out.

In conclusion we shall recall the remarkable Theorem~45 on p. 258 of Vol. I. This theorem asserts that
\Folio{597}{Chapter 25}{lie-III-later}{\PrintNumber{597}{597}}the family $S_{(e)}$ of the $\infty^r$ transformations (66) forms an $r$-term group whenever, and we may add: only when, every transformation of the form $S_{(\varepsilon)}^{-1} S_{(e)} S_{(\varepsilon)}$ also belongs to family (66). But it is easy to see that this condition amounts to the $r$ independent equations (70) forming an $r$-term complete system.

Indeed, if family (66) has the property in question, then the same holds of family (67), that is, if we denote transformation (67) by $T_{(e)}$, then every transformation of the form $T_{(\varepsilon)}^{-1} T_{(e)} T_{(\varepsilon)}$ also belongs to family (67). If we now recall that equations (67) represent the finite equations of the $\infty^{r-1}$ one-term groups $\Sigma \lambda_k W_k f$, it follows that every finite transformation of each one-term group $\Sigma \lambda_k W_k f$ transforms the space $x_i^{(\mu)}$ in such a way that the integral curves of the $\infty^{r-1}$ one-term groups $\Sigma \varrho_k W_k f$ are interchanged; but that is equivalent to the $r$ independent equations (70) forming an $r$-term complete system.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{115}

We come to the third fundamental theorem, which comprises Theorem~27 on p. 170 and Proposition 1 on p. 297 of Vol. I. Let us first state it:

\par\medskip\noindent\satz*{Third Fundamental Theorem.} \textit{If:}
\[
X_k f = \sum_{1}^{n}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r}
\]
\textit{are independent infinitesimal transformations of an $r$-term group in the variables $x_1 \ldots x_n$, so that relations of the form:}
\begin{equation}\tag{52}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r},
\end{equation}
\textit{hold, then the $r^3$ constants $c_{iks}$ which determine the composition of the group in question satisfy the equations:}
\hypertarget{lie-tg-III-en-Kap-25-Eq-72}{}
\begin{equation}\tag{72}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} \{ c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s} \} = 0 \\
\range{i, k, j, s = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}

\textit{If conversely one knows $r^3$ constants $c_{iks}$ which satisfy equations (72), then, if one chooses the number $n$ sufficiently large, there always exist in $n$ variables $x_1 \ldots x_n$ $r$ independent infinitesimal transformations:}
\Folio{598}{Chapter 25}{lie-III-later}{\PrintNumber{598}{598}}\textit{$X_1 f \ldots X_r f$ which stand precisely in relations (52) and hence generate an $r$-term group of the given composition $c_{iks}$.}

The first part of this proposition cannot be proved more simply than it was on p. 169 of Vol. I, namely by substituting the values:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f
\]
into the identities:
\begin{gather*}
(X_i X_k) + (X_k X_i) = 0 \\
((X_i X_k) X_j) + ((X_k X_j) X_i) + ((X_j X_i) X_k) = 0,
\end{gather*}
which both follow very easily from the definition:
\[
(X_i X_k) = X_i X_k f - X_k X_i f
\]
of the bracket expression\EDNote{fn101}{598}{*)}{The simple justification of the special \emphasis{Jacobi} identity given in Vol. I on p. 95 is due to \emphasis{Engel}.}.

We therefore turn at once to the second part of the third fundamental theorem, hence to the proposition that to every system of $r^3$ constants $c_{iks}$ which satisfies equations (72) there belong $r$-term groups of composition $c_{iks}$.

In the preparation of the first volume the proof which was to be given for this proposition was the one that \emphasis{Lie} had communicated in Vol. 25 of Math. Ann., on pp. 92 ff. During printing, however, it turned out that this proof was not applicable in all cases. For it rested on the formation of a linear homogeneous group of composition $c_{iks}$, but this linear homogeneous group\EDNote{fn102}{598}{**)}{The gap in the relevant discussion in Math. Ann. Vol. 25, pp. 92 ff., is due to the fact that an $r$-term group $X_1 f \ldots X_r f$ and its adjoint group $E_1 f \ldots E_r f$ are indeed always isomorphic, \textit{but not always holoedrically isomorphic}. It follows that the proof given there of the proposition \textit{that every $r$-term group is equally composed with a linear homogeneous group} is not valid in general. We by no means doubt, however, that the proposition just formulated is correct without exception, but we have not succeeded in finding a proof which embraces all possibilities. That in any event our proposition holds for all transformation groups in two variables follows at once. We believe it right to point out explicitly that a generally valid proof of this proposition, which has occasionally been used by others too, is still lacking. Even though we have succeeded in filling the gap here discussed in \emphasis{Lie's} earlier investigations by other resources, it is nevertheless desirable for many reasons that the question whether there exist linear homogeneous groups of all possible compositions should be definitively decided.} was under certain circumstances only meroedrically isomorphic with the $r$-term groups of composition $c_{iks}$. Since now at that time there had already been derived for
\Folio{599}{Chapter 25}{lie-III-later}{\PrintNumber{599}{599}}the second volume a far more general proposition which embraced the proposition under discussion here as a special case, it was preferred to communicate the proposition on the existence of groups of given composition in the first volume without proof (see there p. 297) and to provide the proof only in the second volume. There one finds that more general proposition in Chapter 13 and its application to the present special case in Chap.~17.

\emphasis{Lie} first published the general proposition of Chapter~13 of Vol. II and the proposition resulting from it which most nearly concerns us here in 1888 with the proof carried out\EDNote{fn103}{599}{*)}{Ges. d. Wiss. zu Kristiania 1888; these propositions are also communicated without proof in the Leipz. Ber. of 1888 (pp. 14 f.).}. Without knowing \emphasis{Lie's} proof of the latter proposition, Mr \emphasis{Schur} later showed by another route that for every system of $c_{iks}$ satisfying relations (72), $r$-term groups of composition $c_{iks}$ can be found; namely, he represented the infinitesimal transformations of such groups by ordinary power series\EDNote{fn104}{599}{**)}{Leipz. Ber. 1889, pp. 229 ff. and Math. Ann. Vol. 35, p. 179. Mr \emphasis{Schur} has meanwhile (Math. Ann. Vol. 41, p. 529, note) explicitly pointed out that \emphasis{Lie} has priority also with regard to the proof.}. This proof, which Mr \emphasis{Schur} has meanwhile simplified very considerably, is certainly of great interest, but on the other hand the one given by \emphasis{Lie} has the advantage that the determination of all groups of given composition is reduced directly to the integration of \textit{ordinary} differential equations, which does not happen in Mr \emphasis{Schur's} work; in addition, \emphasis{Lie's} method at the same time settles a much more comprehensive problem; \emphasis{Lie's} considerations, as we shall show later, establish exactly, among other things, the \textit{scope of the Jacobi identity}.

If we now go into the proof of the second part of our third fundamental theorem again, the reason is as follows. The proof given in Vol. II rests on the theory of function groups, and in particular on the determination of all function groups of given composition. This gives the impression that in order to understand the proof it is necessary to know the theory of function groups and of contact transformations. But this is not so; on the contrary, the proof can very well be carried out in such a way that nothing of these theories is used. We shall therefore at least indicate how this is to be done.

Let us thus imagine $r^3$ constants $c_{iks}$ to be given which satisfy the
\Folio{600}{Chapter 25}{lie-III-later}{\PrintNumber{600}{600}}conditions (72), and try to determine $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ which stand in relations (52).

We choose any $r$ quantities $H_1 \ldots H_r$ as independent variables and set:
\hypertarget{lie-tg-III-en-Kap-25-Eq-73}{}
\begin{equation}\tag{73}
\sum_{1}^{r}{}^{s} c_{iks} H_s = |H_i H_k| \range{i, k = 1 \ldots r}.
\end{equation}
Then owing to equations (72) there hold for the symbol $|H_i H_k|$ the identities:
\hypertarget{lie-tg-III-en-Kap-25-Eq-74}{}
\begin{equation}\tag{74}
\left\{
\begin{gathered}
|H_i H_k| + |H_k H_i| \equiv 0 \\
||H_i H_k| H_j| + ||H_k H_j| H_i| + ||H_j H_i| H_k| \equiv 0 \\
\range{i, k, j = 1 \ldots r}.
\end{gathered}
\right.
\end{equation}
If further $U$ and $V$ are any two arbitrary functions of $H_1 \ldots H_r$, we put:
\hypertarget{lie-tg-III-en-Kap-25-Eq-75}{}
\begin{equation}\tag{75}
\left\{
\begin{aligned}
|UV| &= \sum_{ik}^{1 \ldots r} |H_i H_k| \frac{\partial U}{\partial H_i} \frac{\partial V}{\partial H_k} \\
     &= \sum_{ik}^{1 \ldots r} \left\{ \sum_{1}^{r}{}^{s} c_{iks} H_s \right\} \frac{\partial U}{\partial H_i} \frac{\partial V}{\partial H_k}.
\end{aligned}
\right.
\end{equation}

The symbol $|UV|$ hereby defined satisfies firstly the identity:
\hypertarget{lie-tg-III-en-Kap-25-Eq-76}{}
\begin{equation}\tag{76}
|UV| + |VU| \equiv 0
\end{equation}
and secondly, if $W$ denotes any third function of $H_1 \ldots H_r$, the identity:
\hypertarget{lie-tg-III-en-Kap-25-Eq-77}{}
\begin{equation}\tag{77}
||UV| W| + ||VW| U| + ||WU| V| \equiv 0,
\end{equation}
which is analogous to the \emphasis{Jacobi} identity. The first is immediately clear and the second is proved in exactly the same way as on pp. 236 f. of Vol. II, namely by first showing that identity (77) holds for $U = H_i$, $V = H_k$ with arbitrary $W$, then that it holds for $U = H_i$ with arbitrary $V$ and $W$, and finally that it is satisfied for arbitrary $U$, $V$, $W$.

Taking (76) into account, identity (77) can also be written:
\hypertarget{lie-tg-III-en-Kap-25-Eq-78}{}
\begin{equation}\tag{78}
|U |VW|| - |V |UW|| \equiv ||UV| W|.
\end{equation}
If one therefore puts $U = H_i$, $V = H_k$ and $W = f$, there follows, owing to (73):
\hypertarget{lie-tg-III-en-Kap-25-Eq-79}{}
\begin{equation}\tag{79}
|H_i |H_k f|| - |H_k |H_i f|| \equiv \sum_{1}^{r}{}^{s} c_{iks} |H_s f|;
\end{equation}
\Folio{601}{Chapter 25}{lie-III-later}{\PrintNumber{601}{601}}the $r$ infinitesimal transformations:
\[
|H_k f| = A_k f \range{k = 1 \ldots r}
\]
in the $r$ variables $H_1 \ldots H_r$ thus stand in the relations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-80}{}
\begin{equation}\tag{80}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r}.
\end{equation}
If therefore $A_1 f \ldots A_r f$ were independent of one another, we should already have, without integration, an $r$-term group of the given composition.

To be sure, however, $A_1 f \ldots A_r f$ need not always be independent of one another; if they are not, they do indeed generate a group, but this group is only meroedrically isomorphic with the sought $r$-term group of composition $c_{iks}$. If this case arises, we must find other ways and means of settling our problem.

Moreover, the group $A_1 f \ldots A_r f$ is not unknown to us; it is the group dualistic to the adjoint group, which we investigated in detail in Chap.~19 of Vol. II.

In order now to be able in every case to specify an $r$-term group of composition $c_{iks}$, we first try to determine $r$ such mutually independent functions $U_1 \ldots U_r$ of $H_1 \ldots H_r$ that the expressions $|U_i U_k|$ become as simple as possible, thus either $= 0$ or $= 1$. We achieve this in precisely the same way as in Vol. II on pp. 238---240; hence we shall not repeat the developments there, which are quite independent of the theory of contact transformations, and shall communicate only their result: by integrating a series of systems of simultaneous ordinary differential equations\EDNote{fn105}{601}{*)}{of which in our case even the first is linear and homogeneous and has exclusively constant coefficients.}, one succeeds in determining $r = 2m + q$ independent functions $P_1 \ldots P_{m+q}$, $X_1 \ldots X_m$ of $H_1 \ldots H_r$, which stand in the relations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-81}{}
\begin{equation}\tag{81}
\left\{
\begin{gathered}
|P_\mu P_\tau| = |P_\mu X_\nu| = |X_\pi X_\nu| = 0 \quad {\scriptstyle(\mu \neq \nu)} \qquad |P_\nu X_\nu| = 1 \\
\range{\mu, \tau = 1 \ldots m + q;\; \nu, \pi = 1 \, \ldotp\;\ldotp \, m}
\end{gathered}
\right. .
\end{equation}

If conversely we now imagine $H_1 \ldots H_r$ expressed as functions of $P_1 \ldots P_{m+q}$, $X_1 \ldots X_m$:
\hypertarget{lie-tg-III-en-Kap-25-Eq-82}{}
\begin{equation}\tag{82}
H_k = \Omega_k(P_1 \ldots P_{m+q},\; X_1 \ldots X_m) \range{k = 1 \ldots r},
\end{equation}
there follows (cf. Vol. II, p. 241):
\Folio{602}{Chapter 25}{lie-III-later}{\PrintNumber{602}{602}}
\hypertarget{lie-tg-III-en-Kap-25-Eq-83}{}
\begin{equation}\tag{83}
\left\{
\begin{aligned}
|H_i H_k| = |\Omega_i \Omega_k| &= \sum_{1}^{m}{}^{\mu} \left( \frac{\partial \Omega_i}{\partial P_\mu} \frac{\partial \Omega_k}{\partial X_\mu} - \frac{\partial \Omega_i}{\partial X_\mu} \frac{\partial \Omega_k}{\partial P_\mu} \right) \\
&= \sum_{1}^{r}{}^{s} c_{iks} \Omega_s
\end{aligned}
\right.
\end{equation}
and in addition, if $f$ denotes an arbitrary function of $H_1 \ldots H_r$:
\[
|H_i f| = |\Omega_i f| = \sum_{1}^{m}{}^{\mu} \left( \frac{\partial \Omega_i}{\partial P_\mu} \frac{\partial f}{\partial X_\mu} - \frac{\partial \Omega_i}{\partial X_\mu} \frac{\partial f}{\partial P_\mu} \right) = \overline{B}_i f.
\]
Here the expression $\overline{B}_i f$ represents the infinitesimal transformation in the variables $X_1 \ldots X_m$, $P_1 \ldots P_{m+q}$ which arises from the infinitesimal transformation $|H_i f|$ when one introduces the new variables $X, P$ in place of the $H$ by virtue of (82). Taking (79) into account, it follows therefore that the $\overline{B}_i f$ stand in the relations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-84}{}
\begin{equation}\tag{84}
(\overline{B}_i \overline{B}_k) = \sum_{1}^{r}{}^{s} c_{iks} \overline{B}_s f. \range{i, k = 1 \ldots r}
\end{equation}

Admittedly, seemingly not much has yet been gained by this, for among the infinitesimal transformations $\overline{B}_1 f \allowbreak{}\ldots \overline{B}_r f$ there are evidently just as many mutually independent ones as among $|H_1 f| \ldots |H_r f|$, hence we still have no representation for an $r$-term group of composition $c_{iks}$ sufficient in all cases. But on the other hand it is now very easy to arrive at such a representation: we need only prolong the infinitesimal transformations $\overline{B}_i f$ by adding new variables in order to obtain $r$ independent infinitesimal transformations standing in the required relations (52).

In the infinitesimal transformations $\overline{B}_i f$, among the variables $X_1 \ldots X_m$, $P_1 \ldots P_{m+q}$, only $X_1 \ldots X_m$, $P_1 \ldots P_m$ are transformed. Now since a certain reciprocity between $P_1 \ldots P_m$ and $X_1 \ldots X_m$ is unmistakable in the law of formation of the $B_i f$, it is a very natural idea to add $q$ variables $X_{m+1} \allowbreak{}\ldots X_{m+q}$ which do not occur in $\Omega_1 \allowbreak{}\ldots \Omega_r$, and to let these variables correspond to the $P_{m+1} \allowbreak{}\ldots P_{m+q}$ in the same manner as $X_1 \ldots X_m$ correspond to the $P_1 \ldots P_m$. In other words, it is natural to form in the $2(m + q)$ variables $X_1 \ldots X_{m+q}$, $P_1 \ldots P_{m+q}$ the $r$ infinitesimal transformations:
\[
B_i f = \sum_{1}^{m+q}{}^{j} \left( \frac{\partial \Omega_i}{\partial P_j} \frac{\partial f}{\partial X_j} - \frac{\partial \Omega_i}{\partial X_j} \frac{\partial f}{\partial P_j} \right) \range{i = 1 \ldots r}
\]
\Folio{603}{Chapter 25}{lie-III-later}{\PrintNumber{603}{603}}and to investigate whether these stand perhaps in the relations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-85}{}
\begin{equation}\tag{85}
(B_i B_k) = \sum_{1}^{r}{}^{s} c_{iks} B_s f \range{i, k = 1 \ldots r}
\end{equation}
and are independent of one another. We shall see that with this we have hit upon the right thing.

Indeed, since $\Omega_1 \allowbreak{}\ldots \Omega_r$ are free of $X_{m+1} \allowbreak{}\ldots X_{m+q}$, the infinitesimal transformations $B_i f$ can also be written thus:
\[
B_i f = \overline{B}_i f + \sum_{1}^{q}{}^{\tau} \frac{\partial \Omega_i}{\partial P_{m+\tau}} \frac{\partial f}{\partial X_{m+\tau}}.
\]
Since $X_{m+1} \ldots X_r$ do not occur in the coefficients of $B_1 f \ldots B_r f$ and since $P_{m+1} \ldots P_r$ are not transformed at all by $B_1 f \ldots B_r f$, it follows that:
\[
(B_i B_k) = (\overline{B}_i \overline{B}_k) + \sum_{1}^{q}{}^{\tau} \left( \overline{B}_i \frac{\partial \Omega_k}{\partial P_{m+\tau}} - \overline{B}_k \frac{\partial \Omega_i}{\partial P_{m+\tau}} \right) \frac{\partial f}{\partial X_{m+\tau}}.
\]
Now, however, evidently:
\begin{align*}
\overline{B}_i \frac{\partial \Omega_k}{\partial P_{m+\tau}} - \overline{B}_k \frac{\partial \Omega_i}{\partial P_{m+\tau}} &= \frac{\partial}{\partial P_{m+\tau}} \sum_{1}^{m}{}^{\mu} \left( \frac{\partial \Omega_i}{\partial P_\mu} \frac{\partial \Omega_k}{\partial X_\mu} - \frac{\partial \Omega_i}{\partial X_\mu} \frac{\partial \Omega_k}{\partial P_\mu} \right) \\
&= \sum_{1}^{r}{}^{s} c_{iks} \frac{\partial \Omega_s}{\partial P_{m+\tau}},
\end{align*}
owing to (83); if one therefore takes equations (84) into account as well, one sees immediately that $B_1 f \ldots B_r f$ really stand in relations (85).

Finally it is also easy to show that $B_1 f \ldots B_r f$ are independent of one another. For if they were not, it would have to be possible to specify $r$ such nonvanishing constants $e_1 \ldots e_r$ that the expression:
\[
\sum_{1}^{r}{}^{i} e_i B_i f
\]
vanished identically for every function $f$ of the $2m + 2q$ variables $P_1 \ldots P_{m+q}$, $X_1 \ldots X_{m+q}$. If one therefore successively substituted for $f$ the values $P_1 \ldots P_{m+q}$, $X_1 \ldots X_{m+q}$, the $2m + 2q$ expressions:
\[
\sum_{1}^{r}{}^{i} e_i \frac{\partial \Omega_i}{\partial P_j}, \quad \sum_{1}^{r}{}^{i} e_i \frac{\partial \Omega_i}{\partial X_j} \range{j = 1 \ldots m + q}
\]
would all have to vanish identically, and so $\Sigma e_i \Omega_i$ would be a mere constant; but that is impossible, since $\Omega_1 \allowbreak{}\ldots \Omega_r$ are independent functions of the $2m + q = r$ variables $P_1 \ldots P_{m+q}$, $X_1 \ldots X_m$.

\Folio{604}{Chapter 25}{lie-III-later}{\PrintNumber{604}{604}}
Consequently $B_1 f \ldots B_r f$ are independent infinitesimal transformations which stand in relations (85) and thus generate an $r$-term group of the given composition $c_{iks}$. Our problem is therefore solved, and indeed without making use of the theory of contact transformations and of function groups. Admittedly it cannot be denied that the whole development becomes more transparent and more natural when these theories are used; on the other hand it does not become essentially shorter, for only the proof that $B_1 f \ldots B_r f$ generate an $r$-term group of composition $c_{iks}$ is here somewhat longer than in Vol. II, where we were able to make use of the general \emphasis{Jacobi} identity.

We shall also mention a remarkable form into which the group $B_1 f \ldots B_r f$ found can be put. For if in $B_1 f \ldots B_r f$ in place of $X_1 \ldots X_{m+q}$, $P_1 \ldots P_{m+q}$ one introduces the $r + q = 2m + 2q$ independent variables $H_1 \ldots H_r$, $X_{m+1} \allowbreak{}\ldots X_{m+q}$, there results:
\[
B_i f = \sum_{1}^{r}{}^{k} |H_i H_k| \frac{\partial f}{\partial H_k} + \sum_{1}^{q}{}^{\tau} \left[ \frac{\partial \Omega_i}{\partial P_{m+\tau}} \right] \frac{\partial f}{\partial X_{m+\tau}} \range{i = 1 \ldots r},
\]
where the square bracket is intended to indicate that $X_1 \ldots X_m$, $P_1 \ldots P_{m+q}$ are to be expressed in terms of $H_1 \ldots H_r$. This form of the group $B_1 f \ldots B_r f$ shows immediately that there exists in $r + q$ variables an $r$-term group of composition $c_{iks}$ in which the $r$ variables $H_1 \ldots H_r$ are transformed separately, namely by the linear homogeneous group:
\[
A_i f = \sum_{1}^{r}{}^{k} |H_i H_k| \frac{\partial f}{\partial H_k} \range{i = 1 \ldots r},
\]
which is dualistic to the adjoint group of the $r$-term groups of composition $c_{iks}$.

In conclusion, a few more words on the developments of Chapter~13 of Vol. II. Apart from their significance for the theory of groups of contact transformations and of point transformations, these developments are distinguished also by the fact that they shed light on the scope of the \emphasis{Jacobi} identity.

If $\varphi$, $\chi$ and $\psi$ are any three functions of the $2n$ variables $x_1 \ldots x_n$, $p_1 \ldots p_n$ and one sets:
\[
\sum_{1}^{n}{}^{\nu} \left( \frac{\partial \varphi}{\partial p_\nu} \frac{\partial \chi}{\partial x_\nu} - \frac{\partial \varphi}{\partial x_\nu} \frac{\partial \chi}{\partial p_\nu} \right) = (\varphi \chi),
\]
\Folio{605}{Chapter 25}{lie-III-later}{\PrintNumber{605}{605}}then for the symbol $(\quad)$ the identity:
\hypertarget{lie-tg-III-en-Kap-25-Eq-86}{}
\begin{equation}\tag{86}
(\varphi \chi) + (\chi \varphi) \equiv 0
\end{equation}
holds, and in addition the \emphasis{Jacobi} identity:
\hypertarget{lie-tg-III-en-Kap-25-Eq-87}{}
\begin{equation}\tag{87}
\bigl((\varphi \chi)\psi\bigr) + \bigl((\chi \psi)\varphi\bigr) + \bigl((\psi \varphi)\chi\bigr) \equiv 0
\end{equation}
(see Vol. II, p. 171, Proposition 1).

If one wishes to generalize the \emphasis{Jacobi} identity, that is, to establish as general an identity as possible of which the \emphasis{Jacobi} identity is a special case, it is most natural to start from the fact that the expression $(\varphi \chi)$ is linear and homogeneous both in the differential quotients of $\varphi$ and in those of $\chi$, and changes sign when $\varphi$ and $\chi$ are exchanged. One will therefore imagine forming from two functions $u$ and $v$ of the $r$ variables $z_1 \ldots z_r$ an expression:
\hypertarget{lie-tg-III-en-Kap-25-Eq-88}{}
\begin{equation}\tag{88}
|u v| = \sum_{ik}^{1 \ldots r} \omega_{ik} \frac{\partial u}{\partial z_i} \frac{\partial v}{\partial z_k}
\end{equation}
and then try to determine the $\omega_{ik}$ in the most general manner so that firstly:
\hypertarget{lie-tg-III-en-Kap-25-Eq-89}{}
\begin{equation}\tag{89}
|u v| + |v u| \equiv 0
\end{equation}
and secondly for any three functions $u$, $v$, $w$ of $z_1 \ldots z_r$ the identity:
\hypertarget{lie-tg-III-en-Kap-25-Eq-90}{}
\begin{equation}\tag{90}
||u v|\, w| + ||v w|\, u| + ||w u|\, v| \equiv 0
\end{equation}
holds.

The solution of this problem follows immediately from Chap.~13 of Vol. II.

For identity (89) evidently holds if and only if the $\omega_{ik}$ satisfy equations:
\hypertarget{lie-tg-III-en-Kap-25-Eq-91}{}
\begin{equation}\tag{91}
\omega_{ik} + \omega_{ki} = 0 \range{i, k = 1 \ldots r}
\end{equation}
On the other hand, identity (90) in any event holds for arbitrary functions $u$, $v$, $w$ only if it is satisfied for $u = z_i$, $v = z_k$, $w = z_j$, hence if the $\omega_{ik}$ satisfy the conditions:
\hypertarget{lie-tg-III-en-Kap-25-Eq-92}{}
\begin{equation}\tag{92}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{s} \left( \omega_{sj} \frac{\partial \omega_{ik}}{\partial z_s} + \omega_{si} \frac{\partial \omega_{kj}}{\partial z_s} + \omega_{sk} \frac{\partial \omega_{ji}}{\partial z_s} \right) = 0 \\
\range{i, k, j = 1 \ldots r}
\end{gathered}\right.
\end{equation}
But from p. 237, Proposition 2 of Vol. II, it follows that every time the $r^2$ functions $\omega_{ik}$ satisfy conditions (91) and (92), identity (90) holds between three arbitrary functions $u$, $v$, $w$ of $z_1 \ldots z_r$. Thus all that remains is to specify all systems
\Folio{606}{Chapter 25}{lie-III-later}{\PrintNumber{606}{606}}of $r^2$ functions $\omega_{ik}$ which satisfy equations (91) and (92).

To achieve this, we remark that according to Chap.~13 of Vol. II, to every system of $r^2$ functions $\omega_{ik}$ which satisfies equations (91) and (92) there belong $r$-term function groups which have precisely the composition determined by the $\omega_{ik}$, and that every such function group can be put by means of a contact transformation into the form $p_1 \ldots p_{m+q}$, $x_1 \ldots x_m$ ($2m + q = r$). From this it follows that all systems of functions $\omega_{ik}$ with the required constitution can be obtained as follows:

One chooses the two positive integers $m$ and $q$ in the most general way so that $2m + q = r$, without thereby excluding that either $m$ or $q$ vanishes. Then one chooses in the most general way $r$ independent functions $z_1 \ldots z_r$ of $p_1 \ldots p_{m+q}$, $x_1 \ldots x_m$ and calculates the functions:
\[
(z_i z_k)_{xp} = \omega_{ik}(z_1 \ldots z_r) \range{i, k = 1 \ldots r}.
\]
The functions $\omega_{ik}$ thus found are the most general ones of the required constitution. At the same time the most general symbol (88) is thereby also found that satisfies identity (89) and the generalized \emphasis{Jacobi} identity (90).

Moreover, the expressions of form (88) are not yet the most general ones which satisfy an identity analogous to the \emphasis{Jacobi} identity. One obtains still more general ones if one requires that $|u v|$ be homogeneous both in $u$ and its differential quotients and in $v$ and its differential quotients. An example of this is furnished by the symbol introduced in Vol. II on p. 320:
\begin{gather*}
\{U V\} = \sum_{1}^{n}{}^{\nu} \left( \frac{\partial U}{\partial p_\nu} \left( \frac{\partial V}{\partial x_\nu} + p_\nu \frac{\partial V}{\partial z} \right) - \frac{\partial V}{\partial p_\nu} \left( \frac{\partial U}{\partial x_\nu} + p_\nu \frac{\partial U}{\partial z} \right) \right) - {} \\
{} - \left( U \frac{\partial V}{\partial z} - V \frac{\partial U}{\partial z} \right),
\end{gather*}
for which an identity of form (90) likewise holds (loc. cit., p. 536). We shall, however, enter no further into this.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\Folio{607}{Chapter 26}{lie-III-later}{\PrintNumber{607}{607}}
\LieKapitel{lie-tg-III-en}{26}{The Transformation of the Finite Equations of an $r$-Term Group into Their Canonical Form.}{Chapter 26. The Transformation of the Finite Equations of an r-Term Group into Their Canonical Form.}

Let:
\hypertarget{lie-tg-III-en-Kap-26-Eq-1}{}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
be the finite equations of an $r$-term group generated by the $r$ independent infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-2}{}
\begin{equation}\tag{2}
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\end{equation}
These finite equations can receive an unlimited number of different forms, for not only can one introduce arbitrary new coordinates in place of $x_1 \ldots x_n$, but also, in place of the $a$, any $r$ mutually independent functions of them as new parameters.

Here we are concerned only with the different forms which the finite equations (1) of our group can receive through the introduction of new \textit{parameters}. For among these forms there is a specially distinguished one, the \terminology{canonical form}\deutsch{kanonische Form} (see Vol. I, p. 171), and this is what we shall now examine more closely.

One finds the \textit{canonical} form as follows: form the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-26-Eq-3}{}
\begin{equation}\tag{3}
\frac{dx_1'}{\displaystyle\sum_{k}^{1 \ldots r} \lambda_k \xi_{k1}'} = \cdots = \frac{dx_n'}{\displaystyle\sum_{k}^{1 \ldots r} \lambda_k \xi_{kn}'} = dt,
\end{equation}
where $\xi_{ki}'$ is written briefly for $\xi_{ki}(x_1' \allowbreak{}\ldots x_n')$, and integrate it with the initial conditions $x_1' = x_1,\allowbreak{} \ldots,\allowbreak{} x_n' = x_n$ for $t = 0$. The integral equations thus obtained:
\hypertarget{lie-tg-III-en-Kap-26-Eq-4}{}
\begin{equation}\tag{4}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n}
\end{equation}
are the desired canonical form. Since these integral equations contain the quantities $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ only in the combinations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-5}{}
\begin{equation}\tag{5}
\lambda_1 t = u_1, \ldots, \lambda_r t = u_r
\end{equation}
they can also be written:
\hypertarget{lie-tg-III-en-Kap-26-Eq-6}{}
\begin{equation}\tag{6}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; u_1 \ldots u_r) \range{i = 1 \ldots n}.
\end{equation}
Depending on need, one will prefer now one and now the other representation of the canonical form.

\Folio{608}{Chapter 26}{lie-III-later}{\PrintNumber{608}{608}}
What distinguishes the canonical form from the other forms of the finite equations of an $r$-term group is first of all the circumstance that in the canonical form the $\infty^{r-1}$ one-term groups of which the group consists emerge clearly; for if one assigns fixed values to the quantities $\lambda_1 \allowbreak{}\ldots \lambda_r$ in equations (4), while leaving $t$ arbitrary, one obtains the $\infty^1$ transformations of a one-term group, and if one lets $\lambda_1 \allowbreak{}\ldots \lambda_r$ assume in succession all possible values, one obtains all the one-term groups whatsoever which belong to the $r$-term group.

But among the possible forms of group (1) the canonical form is by no means the only one to which this property belongs, for if in (4) one introduces in place of the $\lambda$ new parameters $\nu_1 \ldots \nu_r$ determined by equations of the form:
\[
\nu_k = \lambda_k \mathbin{.} \Omega_k \left( \frac{\lambda_1}{\lambda_r},\; \cdot\;\cdot\;\cdot\;\cdot,\; \frac{\lambda_{r-1}}{\lambda_r} \right) \range{k = 1 \ldots r}
\]
one evidently again obtains a form of group (1) in which to every system of values $\nu_1 \ldots \nu_r$ there corresponds a one-term subgroup. Hence the canonical form is not yet characterized completely by the property discussed.

What is really characteristic of the canonical form, however, is the property that in canonical form (6) of group (1) every continuous subgroup of this group can be determined by linear homogeneous equations between $u_1 \ldots u_r$, and that if one expresses by virtue of these equations certain of the $u$ in terms of the remaining ones that stay arbitrary, one at the same time obtains the subgroup concerned in canonical form. This property of the canonical form, already known to us from Vol. I (see there Chap. 12 and Chap. 16, p. 279), has its reason in the fact that on the one hand every system of linear homogeneous equations between $u_1 \ldots u_r$ singles out from among the $\infty^{r-1}$ one-term groups of group (1) a plane bundle of one-term groups, that is, a family of one-term groups whose infinitesimal transformations form a plane bundle, while on the other hand the one-term groups of \textit{every} finite continuous group form a plane bundle.

When we say that the property just indicated is characteristic of the canonical form of group (1), we mean that every form of the group which possesses this property is a canonical form of the group. For in truth there are infinitely many distinct canonical forms of group (1), since one always obtains from canonical form (6) another canonical
\Folio{609}{Chapter 26}{lie-III-later}{\PrintNumber{609}{609}}form if in place of the $u$ one introduces $r$ new parameters by some linear homogeneous transformation, or, what comes to the same thing, if one replaces $X_1 f \ldots X_r f$ by any $r$ other independent infinitesimal transformations of the group. But canonical form (6) is so constituted that it goes over into a canonical form again \textit{only} under linear homogeneous transformation of the parameters, and is therefore \textit{uniquely determined} if one does not consider as essentially distinct such systems of parameters as arise from one another by linear homogeneous transformations.

We shall now investigate what operations, in particular what integrations, are required in order to set up the canonical form of an $r$-term group as soon as one knows any form of the finite equations of this group. We shall show that, in the most unfavourable case, all that is required in the way of integrations is a number of quadratures. We shall then use this important result in order to derive a series of other remarkable propositions.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{116}

Let us thus imagine the finite equations of an $r$-term group to be given in some form:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
Our problem is to introduce in place of $a_1 \ldots a_r$ such new parameters $u_1 \ldots u_r$ that equations (1) go over into the canonical equations of our group.

Our first step consists in setting up any $r$ independent infinitesimal transformations of our group. To this end we form, following Vol. I, pp. 27---32, by differentiations and eliminations, equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-7}{}
\begin{equation}\tag{7}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a_1 \ldots a_r) \xi_{ji}(x_1' \ldots x_n') \range{i = 1 \ldots n;\; k = 1 \ldots r},
\end{equation}
which are identically satisfied upon the substitution $x_1' = f_1,\allowbreak{} \ldots,\allowbreak{} x_n' = f_n$. Since the determinant of the $\psi_{jk}(a)$ does not vanish identically, as was shown at the time, equations (7) can be resolved with respect to the $\xi_{ji}(x')$:
\hypertarget{lie-tg-III-en-Kap-26-Eq-8}{}
\begin{equation}\tag{8}
\xi_{ji}(x_1' \ldots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \ldots a_r) \frac{\partial x_i'}{\partial a_k} \range{j = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
and we now have:
\Folio{610}{Chapter 26}{lie-III-later}{\PrintNumber{610}{610}}\[
X_j f = \sum_{1}^{n}{}^{i} \xi_{ji}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{j = 1 \ldots r}
\]
$r$ mutually independent infinitesimal transformations of the $r$-term group (1). At the same time:
\[
A_j f = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \ldots a_r) \frac{\partial f}{\partial a_k} \range{j = 1 \ldots r}
\]
are independent infinitesimal transformations of the corresponding parameter group (see Vol. I, pp. 401---406).

We recall that the parameter group is equally composed with group (1): if the composition of group (1) is determined by the relations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-9}{}
\begin{equation}\tag{9}
(X_i X_j) = \sum_{1}^{r}{}^{s} c_{ijs} X_s f \range{i, j = 1 \ldots r}
\end{equation}
then there hold between $A_1 f \ldots A_r f$ relations of the same form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-10}{}
\begin{equation}\tag{10}
(A_i A_j) = \sum_{1}^{r}{}^{s} c_{ijs} A_s f \range{i, j = 1 \ldots r}
\end{equation}
with the same coefficients $c_{ijs}$.

As was said on p. 607, the unknown canonical form (4) of group (1) can now be found by integrating the simultaneous system:
\begin{equation}\tag{3}
\frac{d x_1'}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{k1}'} = \cdots = \frac{d x_n'}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{kn}'} = dt
\end{equation}
with the initial conditions $x_i' = x_i$ for $t = 0$. However, we can immediately replace this problem of integration by another one which is easier to treat.

For the canonical form (4) of group (1) must also be obtainable from equations (1) by introducing suitable functions of $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ in place of $a_1 \ldots a_r$, and it is not difficult to set up a simultaneous system which is satisfied by these functions. We multiply (8) by $\lambda_j$ and sum with respect to $j$ from $1 \ldots r$; taking (3) into account we obtain in this way:
\[
\frac{d x_i'}{dt} = \sum_{kj}^{1 \ldots r} \lambda_j \alpha_{jk}(a_1 \ldots a_r) \frac{\partial x_i'}{\partial a_k},
\]
\Folio{611}{Chapter 26}{lie-III-later}{\PrintNumber{611}{611}}consequently $a_1 \ldots a_r$, considered as functions of $t$, satisfy the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-26-Eq-11}{}
\begin{equation}\tag{11}
\frac{d a_k}{dt} = \sum_{1}^{r}{}^{j} \lambda_j \alpha_{jk}(a \ldots a_r) \range{k = 1 \ldots r}.
\end{equation}
Now since $x_i'$ assumes the value $x_i$ for $t = 0$, $a_1 \ldots a_r$ must necessarily assume for $t = 0$ the values $a_1^0 \ldots a_r^0$ which, when substituted in (1), yield the identity transformation. But by these conditions $a_1 \ldots a_r$ are fully defined as functions of $\lambda_1 \allowbreak{}\ldots \lambda_r$; if one integrates simultaneous system (11) with the initial conditions $a_k = a_k^0$ for $t = 0$, one obtains for $a_1 \ldots a_r$ quite definite functions:
\hypertarget{lie-tg-III-en-Kap-26-Eq-12}{}
\begin{equation}\tag{12}
a_k = \mathfrak{A}_k(\lambda_1 t, \ldots, \lambda_r t) \range{k = 1 \ldots r},
\end{equation}
which, when substituted in equations (1), furnish the desired canonical form (4) of our group (1). Since moreover equations (12) contain $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ only in the combinations (5), they can also be written:
\hypertarget{lie-tg-III-en-Kap-26-Eq-13}{}
\begin{equation}\tag{13}
a_k = \mathfrak{A}_k(u_1 \ldots u_r) \range{k = 1 \ldots r}
\end{equation}
and consequently:
\hypertarget{lie-tg-III-en-Kap-26-Eq-14}{}
\begin{equation}\tag{14}
x_i' = f_i(x_1 \ldots x_n;\; \mathfrak{A}_1(u) \ldots \mathfrak{A}_r(u)) \range{i = 1 \ldots n}
\end{equation}
are the canonical equations of our group written in form (6).

\textit{If, therefore, we wish to put group (1) into its canonical form, we need only integrate simultaneous system (11) with the initial conditions $a_k = a_k^0$ for $t = 0$ as a basis.}

By making use of the symbols $A_1 f \ldots A_r f$ we can also express this problem of integration as follows:

\textit{In the variables $a_1 \ldots a_r, t$ a system of equations is to be determined which admits the infinitesimal transformation:}
\hypertarget{lie-tg-III-en-Kap-26-Eq-15}{}
\begin{equation}\tag{15}
Af = \lambda_1 A_1 f + \cdots + \lambda_r A_r f + \frac{\partial f}{\partial t}
\end{equation}
\textit{the system of equations in question must be resolvable with respect to $a_1 \ldots a_r$ and must moreover be identically satisfied by the system of values:}
\hypertarget{lie-tg-III-en-Kap-26-Eq-16}{}
\begin{equation}\tag{16}
a_1 = a_1^0, \ldots, a_r = a_r^0, \quad t = 0.
\end{equation}

In all these considerations it goes without saying that it is assumed that the $\psi_{jk}$ behave regularly for the parameters $a_1^0 \ldots a_r^0$ of the identity transformation of our group and that the determinant of the $\psi_{jk}(a)$ assumes a finite value different from zero for $a_\nu = a_\nu^0$; then evidently the $\alpha_{jk}(a)$ also behave regularly for $a_\nu = a_\nu^0$, and at the same time their determinant possesses a finite
\Folio{612}{Chapter 26}{lie-III-later}{\PrintNumber{612}{612}}value different from zero. Should these assumptions not be satisfied from the outset, we imagine group (1) put, in the manner described on pp. 565 f., into a form in which these assumptions are satisfied (cf. also Vol. I, pp. 165 ff.).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{117}

The integration of simultaneous system (11) takes a particularly simple form because from the outset one can set up certain integral equations of the system by executable operations. One arrives at these integral equations by considering the adjoint group of group (1).

If into the general infinitesimal transformation:
\[
\sum_{1}^{r}{}^{k} e_k \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} = \sum_{1}^{r}{}^{k} e_k X_k f
\]
of group (1) one introduces the new variables $x_1' \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} x_n'$ by virtue of the most general finite transformation (1) of this group,
there follows (see Vol. I, p. 81, Proposition 4) an equation of the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-17}{}
\begin{equation}\tag{17}
\sum_{1}^{r}{}^{k} e_k' X_k' f = \sum_{1}^{r}{}^{k} e_k X_k f,
\end{equation}
where the $e_k'$ are linear homogeneous functions of the $e_k$:
\hypertarget{lie-tg-III-en-Kap-26-Eq-18}{}
\begin{equation}\tag{18}
e_k' = \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(a_1 \ldots a_r) \mathbin{.} e_\pi \range{k = 1 \ldots r}.
\end{equation}
These equations (18), which under the assumptions made can be found without integration, represent the adjoint group of group (1) (loc. cit., pp. 270 ff.).

Now if the integral equations (12) of simultaneous system (11) were already known, we should immediately be able to write down the adjoint group in its canonical form; to this end we would need only to carry out in (18) the substitution:
\begin{equation}\tag{12}
a_k = \mathfrak{A}_k(\lambda_1 t, \ldots, \lambda_r t) \range{k = 1 \ldots r}
\end{equation}
the canonical form of the adjoint group would then be:
\hypertarget{lie-tg-III-en-Kap-26-Eq-18p}{}
\begin{equation}\tag{18'}
e_k' = \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(\mathfrak{A}_1(\lambda t) \ldots \mathfrak{A}_r(\lambda t)) e_\pi \range{k = 1 \ldots r}.
\end{equation}
But even now, when we do not yet know the integral equations (12), we are nevertheless able to specify the canonical form of the adjoint group.

\Folio{613}{Chapter 26}{lie-III-later}{\PrintNumber{613}{613}}
For the adjoint group is generated by the $r$ infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-19}{}
\begin{equation}\tag{19}
E_j f = \sum_{k\pi}^{1 \ldots r} c_{\pi j k} e_\pi \frac{\partial f}{\partial e_k} \range{j = 1 \ldots r}
\end{equation}
which stand in pairwise relations of the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-20}{}
\begin{equation}\tag{20}
(E_i E_j) = \sum_{1}^{r}{}^{s} c_{ijs} E_s f \range{i, j = 1 \ldots r}
\end{equation}
Its canonical equations are therefore obtained by integrating the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-26-Eq-21}{}
\begin{equation}\tag{21}
\frac{d e_1'}{\displaystyle\sum_{1}^{r}{}^{j} \lambda_j \mathfrak{e}_{j1}'} = \cdots = \frac{d e_r'}{\displaystyle\sum_{1}^{r}{}^{j} \lambda_j \mathfrak{e}_{jr}'} = dt
\end{equation}
with the initial conditions $e_k' = e_k$ for $t = 0$, where for abbreviation:
\hypertarget{lie-tg-III-en-Kap-26-Eq-22}{}
\begin{equation}\tag{22}
\sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \mathfrak{e}_{jk}' \range{j, k = 1 \ldots r}
\end{equation}
is put. If we imagine the integration of system (21) carried out, which requires only the solution of an algebraic equation, we find the canonical equations of the adjoint group in the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-23}{}
\begin{equation}\tag{23}
e_k' = \sum_{1}^{r}{}^{\pi} \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) e_\pi \range{k = 1 \ldots r},
\end{equation}
whose coefficients $\sigma_{k\pi}$ contain the quantities $\lambda_1 \allowbreak{}\ldots \lambda_r,\allowbreak{} t$ only in the combinations $\lambda_k t = u_k$.

The canonical form (23) of the adjoint group which we have just found must naturally be identical with the canonical form (18') derived above; since now we had formed equations (18') from the other form (18) of the adjoint group known to us, by the still unknown substitution (12), it follows that this unknown substitution must turn the $rr$ equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-24}{}
\begin{equation}\tag{24}
\varrho_{k\pi}(a_1 \ldots a_r) = \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) \range{k, \pi = 1 \ldots r}
\end{equation}
into so many identities.

We see, therefore, that equations (24) which we can set up by executable operations are integral equations of simultaneous system (11).

Since equations (24) are transformed into identities upon substitution (12), they are evidently identically satisfied by the system of values:
\Folio{614}{Chapter 26}{lie-III-later}{\PrintNumber{614}{614}}
\begin{equation}\tag{16}
a_1 = a_1^0, \ldots, a_r = a_r^0, \quad t = 0;
\end{equation}
at the same time it is clear that no relation free of $a_1 \ldots a_r$ can be derived from them. Equally little can a relation between $a_1 \ldots a_r$ alone be derived from (24), and this because equations (12) can be resolved with respect to $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$.

In one case our problem of integration is already completely settled by setting up equations (24), namely when group (1) contains no excellent infinitesimal transformation\deutsch{ausgezeichnete infinitesimale Transformation}. For in this case the adjoint group of group (1) is $r$-term (Vol. I, p. 277), and so among the $rr$ functions $\varrho_{k\pi}(a_1 \allowbreak{}\ldots a_r)$ there are precisely $r$ mutually independent ones; from this it follows that equations (24) can be resolved with respect to $a_1 \ldots a_r$; through the resolution in question we obtain without integration the desired integral equations (12) of simultaneous system (11), and thus can also specify the canonical form of group (1) without integration. Hence we have

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{48} \emphasis{\textit{If one knows any form:}}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\emphasis{\textit{of the finite equations of an $r$-term group which contains no excellent infinitesimal transformations, one can set up the canonical form of the finite equations of this group without integration; besides differentiations and eliminations, only the solution of an algebraic equation is necessary for this purpose.}}

The matter is different if group (1) contains excellent infinitesimal transformations; in this case our problem of integration cannot be settled without integration, but, as already announced on p. 609, the necessary integrations are restricted to quadratures. To demonstrate this, we first insert a paragraph in which we develop certain general properties of the adjoint group and of system of equations (24).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{118}

As we know, the equations:
\begin{equation}\tag{8}
\xi_{ji}(x_1' \ldots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \ldots a_r) \frac{\partial x_i'}{\partial a_k} \range{j = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
under the substitution:
\Folio{615}{Chapter 26}{lie-III-later}{\PrintNumber{615}{615}}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
go over into identities. This fact can evidently also be expressed as follows: system of equations (1) admits the $r$ infinitesimal transformations:
\[
X_j' f + A_j f \range{j = 1 \ldots r}
\]
in the variables $x_1' \ldots x_n'$, $a_1 \ldots a_r$; by $X_j' f$ we understand as usual the expression:
\[
X_j' f = \sum_{1}^{n}{}^{i} \xi_{ji}(x_1' \ldots x_n')\,\frac{\partial f}{\partial x_i'} = \sum_{1}^{n}{}^{i} \xi_{ji}'\,\frac{\partial f}{\partial x_i'}.
\]

Since we have assumed nothing more about group (1) than that it was to be $r$-term, the property of system of equations (1) indicated in the foregoing is obviously a generally valid relation between the finite equations of an $r$-term group, the infinitesimal transformations of this group and the infinitesimal transformations of the parameter group determined by the finite equations in question.

Now the equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-25}{}
\begin{equation}\tag{25}
\left\{\begin{gathered}
\begin{aligned}
x_i' &= f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \\
e_k' &= \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(a_1 \ldots a_r)\, e_\pi
\end{aligned} \\
{\scriptstyle (i = 1 \ldots n;\; k = 1 \ldots r),}
\end{gathered}\right.
\end{equation}
which originated by combining equations (1) and (18), evidently represent an $r$-term group in the $n + r$ variables $x_1 \ldots x_n$, $e_1 \ldots e_r$. This group (25) has precisely the same parameter group as group (1); moreover, it is generated by the $r$ independent infinitesimal transformations:
\[
X_j f + E_j f. \range{j = 1 \ldots r}
\]
It therefore follows immediately that system of equations (25) admits the $r$ infinitesimal transformations:
\[
X_j' f + E_j' f + A_j f \range{j = 1 \ldots r}
\]
in the variables $x_1' \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} x_n'$, $e_1' \ldots e_r'$, $a_1 \ldots a_r$. From this it follows in turn that the system of equations:
\begin{equation}\tag{18}
e_k' = \sum_{1}^{r}{}^{\pi} \varrho_{k\pi}(a_1 \ldots a_r)\, e_\pi \range{k = 1 \ldots r}
\end{equation}
taken by itself admits the $r$ infinitesimal transformations:
\[
E_j' f + A_j f \range{j = 1 \ldots r}
\]
\Folio{616}{Chapter 26}{lie-III-later}{\PrintNumber{616}{616}}in the $2r$ variables $e_1' \,\allowbreak{} \ldotp\;\ldotp\;\ldotp\;\ldotp \,\allowbreak{} e_r'$, $a_1 \ldots a_r$. In other words, by virtue of the finite equations (18) of the adjoint group the differential equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \sum_{1}^{r}{}^{\pi} \alpha_{j\pi}(a_1 \ldots a_r)\,\frac{\partial e_k'}{\partial a_\pi} \\
{\scriptstyle (j,\, k = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
hold identically\EDNote{fn106}{616}{*)}{This result is of course new only in the case where the adjoint group is not $r$-term; if it is $r$-term, it is self-evident and would have required no separate proof.}.

From the property found for system of equations (18) we can see how the functions $\varrho_{k\pi}(a)$ behave with respect to the infinitesimal transformations $A_j f$. For the equations:
\[
\sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \sum_{1}^{r}{}^{\pi} A_j \varrho_{k\pi} \mathbin{.} e_\pi
\]
must be identically satisfied if one expresses in them $e_1' \ldots e_r'$ in terms of $e_1 \ldots e_r$ and $a_1 \ldots a_r$ with the aid of (18). If we compare in these identities the coefficients of $e_1 \ldots e_r$ on both sides, we recognize that the $A_j \varrho_{k\pi}$ are expressed linearly and homogeneously with constant coefficients in terms of the $\varrho_{k\pi}$:
\hypertarget{lie-tg-III-en-Kap-26-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{gathered}
A_j \varrho_{k\pi} \equiv \sum_{1}^{r}{}^{s} c_{s j k} \varrho_{s\pi}(a_1 \ldots a_r) \\
{\scriptstyle (j,\, k,\, \pi = 1 \ldots r).}
\end{gathered}\right.
\end{equation}

Let us now consider the canonical form:
\begin{equation}\tag{23}
e_k' = \sum_{1}^{r}{}^{\pi} \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t)\, e_\pi \range{k = 1 \ldots r}
\end{equation}
of the adjoint group.

We have found equations (23) by integrating simultaneous system (21). From this it follows that system of equations (23) admits the infinitesimal transformation:
\[
\sum_{1}^{r}{}^{j} \lambda_j E_j' f + \frac{\partial f}{\partial t}.
\]
We make use of this circumstance in order to calculate the differential quotients of the $\sigma_{k\pi}$ with respect to $t$.

Owing to the property indicated for system of equations (23), the equations:
\Folio{617}{Chapter 26}{lie-III-later}{\PrintNumber{617}{617}}\[
\sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{\pi} c_{\pi j k} e_\pi' = \sum_{1}^{r}{}^{\pi} \frac{\partial \sigma_{k\pi}}{\partial t} \cdot e_\pi
\]
must become identities when one substitutes in them the values of $e_1' \ldots e_r'$ following from (23). But by comparing the coefficients of $e_1 \ldots e_r$ in the identities thus arising, there results:
\hypertarget{lie-tg-III-en-Kap-26-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{gathered}
\frac{\partial \sigma_{k\pi}}{\partial t} \equiv \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{s j k} \sigma_{s\pi}(\lambda_1 t, \ldots, \lambda_r t) \\
{\scriptstyle (k,\, \pi = 1 \ldots r).}
\end{gathered}\right.
\end{equation}

If one compares identities (28) with identities (27), one recognizes at once that:
\[
\sum_{1}^{r}{}^{j} \lambda_j \mathbin{.} A_j \varrho_{k\pi} = \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{s j k} \varrho_{s\pi}
\]
is expressed in precisely the same manner in terms of the $\varrho_{s\pi}$ as $\frac{\partial \sigma_{k\pi}}{\partial t}$ is in terms of the $\sigma_{s\pi}$. This implies that the expression:
\[
A(\varrho_{k\pi} - \sigma_{k\pi}) = \sum_{1}^{r}{}^{j} \lambda_j \mathbin{.} A_j \varrho_{k\pi} - \frac{\partial \sigma_{k\pi}}{\partial t}
\]
vanishes by virtue of the system of equations:
\begin{equation}\tag{24}
\varrho_{k\pi}(a_1 \ldots a_r) = \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) \range{k,\, \pi = 1 \ldots r}
\end{equation}
In short, \textit{system of equations (24) admits the infinitesimal transformation:}
\[
Af = \sum_{1}^{r}{}^{j} \lambda_j A_j f + \frac{\partial f}{\partial t}.
\]

This property of system of equations (24) is of the greatest importance for settling our problem of integration. For hitherto we knew only that equations (24) are integral equations of simultaneous system (11). Now we can add that they are integral equations of quite special constitution; for if one differentiates equations (24) with respect to $t$, regarding $a_1 \ldots a_r$ as functions of $t$, and eliminates from the equations obtained, with the aid of simultaneous system (11), the differential quotients of $a_1 \ldots a_r$ with respect to $t$, one obtains between $a_1 \ldots a_r$, $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $t$ only such relations as are already a consequence of (24).

If group (1) contains excellent infinitesimal transformations, system of equations (24) possesses still another property which will likewise be of use to us afterwards.

\Folio{618}{Chapter 26}{lie-III-later}{\PrintNumber{618}{618}}
If $\varepsilon_1 X_1 f + \cdots + \varepsilon_r X_r f$ is an excellent infinitesimal transformation of group (1), the infinitesimal transformation:
\[
\varepsilon_1 E_1' f + \cdots + \varepsilon_r E_r' f
\]
of the adjoint group vanishes identically. Now since system of equations (18) admits the infinitesimal transformation:
\[
\sum_{1}^{r}{}^{k} \varepsilon_k (E_k' f + A_k f)
\]
and this transformation under the assumption made reduces to:
\hypertarget{lie-tg-III-en-Kap-26-Eq-29}{}
\begin{equation}\tag{29}
\varepsilon_1 A_1 f + \cdots + \varepsilon_r A_r f
\end{equation}
it follows that the expressions:
\[
\varepsilon_1 A_1 \varrho_{k\pi} + \cdots + \varepsilon_r A_r \varrho_{k\pi} \range{k,\, \pi = 1 \ldots r}
\]
all vanish identically; but from this it follows that system of equations (24) admits infinitesimal transformation (29) as well.

We can express this result briefly as follows: \textit{system of equations (24) admits not only the infinitesimal transformation $Af$ but also each excellent infinitesimal transformation of the parameter group $A_1 f \ldots A_r f$.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{119}

Let us now assume that our group (1) contains a certain number, say precisely $r - m$, of independent excellent infinitesimal transformations, and imagine $X_1 f \ldots X_r f$ chosen from the outset so that $X_{m+1} f \allowbreak{}\ldots X_r f$ are such excellent transformations.

In order to put group (1) into its canonical form, according to p. 611 we have to set up a system of equations of the form:
\begin{equation}\tag{12}
a_k = \mathfrak{A}_k(\lambda_1 t, \ldots, \lambda_r t)
\end{equation}
which admits the infinitesimal transformation:
\[
Af = \lambda_1 A_1 f + \cdots + \lambda_r A_r f + \frac{\partial f}{\partial t}
\]
in the variables $a_1 \ldots a_r, t$ and which, moreover, is identically satisfied by the system of values:
\begin{equation}\tag{16}
a_1 = a_1^0, \ldots, a_r = a_r^0,\; t = 0.
\end{equation}

\Folio{619}{Chapter 26}{lie-III-later}{\PrintNumber{619}{619}}
We already know a system of equations which admits the infinitesimal transformation $Af$ and is satisfied by system of values (16), namely the system of equations:
\begin{equation}\tag{24}
\varrho_{k\pi}(a_1 \ldots a_r) = \sigma_{k\pi}(\lambda_1 t, \ldots, \lambda_r t) \range{k,\, \pi = 1 \ldots r}.
\end{equation}
We also know that equations (24) go over into identities under the still unknown substitution $a_1 = \mathfrak{A}_1,\allowbreak{} \ldots,\allowbreak{} a_r = \mathfrak{A}_r$, hence that the sought system of equations (12) embraces the known equations (24). Therefore in order to find the system of equations (12) we need only add certain suitable equations to equations (24).

Now under the assumption made at the beginning of the paragraph the adjoint group of group (1) is only $m$-term, hence among the functions $\varrho_{k\pi}(a)$ there are altogether only $m$ mutually independent ones; consequently system of equations (24) also contains only $m$ mutually independent equations. Accordingly we can state the problem to be solved more precisely as follows:

\textit{To equations (24) there are to be added $r - m$ such equations between $a_1 \ldots a_r$ and $t$ that a system of equations resolvable with respect to $a_1 \ldots a_r$ arises which admits the infinitesimal transformation $Af$ and is identically satisfied by system of values (16).}

We first reduce this problem to the integration of a certain linear partial differential equation.

To this end we resolve equations (24) with respect to $m$ of the quantities $a_1 \ldots a_r$, which is always possible, for we saw on p. 614 that no equation free of the $a$ can be derived from (24). For simplicity we shall imagine the naming of $a_1 \ldots a_r$ already so chosen that equations (24) can be resolved with respect to $a_1 \ldots a_m$. Let the resolutions concerned read:
\hypertarget{lie-tg-III-en-Kap-26-Eq-30}{}
\begin{equation}\tag{30}
a_\mu = \omega_\mu(a_{m+1} \ldots a_r;\; \lambda_1 t, \ldots, \lambda_r t) \range{u = 1 \ldots m};
\end{equation}
then naturally system of equations (30) too admits the infinitesimal transformation $Af$.

We now form from $Af$ a reduced infinitesimal transformation in the variables $t$, $a_{m+1} \ldots a_r$ by omitting the differential quotients:
\[
\frac{\partial f}{\partial a_1} \cdots \frac{\partial f}{\partial a_m}
\]
and substituting in the coefficients of the remaining differential quotients for $a_1 \ldots a_m$ their values following from (30). In this way we obtain a reduced infinitesimal transformation:
\Folio{620}{Chapter 26}{lie-III-later}{\PrintNumber{620}{620}}
\hypertarget{lie-tg-III-en-Kap-26-Eq-31}{}
\begin{equation}\tag{31}
\bar{A} f = \frac{\partial f}{\partial t} + \sum_{1}^{r}{}^{j} \lambda_j \bar{A}_j f,
\end{equation}
where $\bar{A}_j f$ is the reduced infinitesimal transformation belonging to $A_j f$ and possesses the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
\bar{A}_j f = \sum_{1}^{r-m}{}^{k} \bar{\alpha}_{j,\, m+k}(a_{m+1} \ldots a_r;\; \lambda_1 t, \ldots, \lambda_r t) \;\frac{\partial f}{\partial a_{m+k}} \\
{\scriptstyle (j = 1 \ldots r).}
\end{gathered}\right.
\end{equation}
In order to find system of equations (12), we need now only determine in the variables $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ a system of $r - m$ equations, resolvable with respect to $a_{m+1} \ldots a_r$, which admits the infinitesimal transformation $\bar{A} f$ and is identically satisfied by the system of values:
\hypertarget{lie-tg-III-en-Kap-26-Eq-33}{}
\begin{equation}\tag{33}
a_{m+1} = a_1^0, \ldots, a_r = a_r^0,\; t = 0
\end{equation}
(cf. Vol. I, pp. 126 f.). If we add these equations to (30), we obtain a system of equations resolvable with respect to $a_1 \ldots a_r$ of the required constitution.

The problem to which we have thus been led is settled if we succeed in finding any $r - m$ such independent solutions:
\[
\Omega_1(a_{m+1} \ldots a_r, t) \ldots \Omega_{r-m}(a_{m+1} \ldots a_r, t)
\]
of the linear partial differential equation:
\hypertarget{lie-tg-III-en-Kap-26-Eq-34}{}
\begin{equation}\tag{34}
\bar{A} f = 0
\end{equation}
which behave regularly in the neighbourhood of system of values (33).

For since equation (34) is given in resolved form, $\Omega_1 \allowbreak{}\ldots \Omega_{r-m}$ are independent functions of $a_{m+1} \ldots a_r$ (see Vol. I, Theorem 12, p. 91). If we now form the equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-35}{}
\begin{equation}\tag{35}
\Omega_\nu(a_{m+1} \ldots a_r, t) = \Omega_\nu(a_{m+1}^0 \ldots a_r^0,\; 0) \range{\nu = 1 \ldots r - m},
\end{equation}
then these are resolvable with respect to $a_{m+1} \ldots a_r$ and are identically satisfied by system of values (33); moreover, system of equations (35) admits the infinitesimal transformation $\bar{A} f$. Consequently equations (30) and (35) taken together form a system of equations resolvable with respect to $a_1 \ldots a_r$ which admits the infinitesimal transformation $Af$ and is satisfied by system of values (16), in short, a system of equations of the required constitution.

Moreover, it should not be left unmentioned that the system of equations (30), (35) is the only system of equations of the required constitution that exists. For if a system
\Folio{621}{Chapter 26}{lie-III-later}{\PrintNumber{621}{621}}of equations in the variables $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ is to admit the infinitesimal transformation $\bar{A} f$, then owing to the special form of $\bar{A} f$ it must be representable by relations between the solutions $\Omega_1 \allowbreak{}\ldots \Omega_{r-m}$ of equation (34) (see Vol. I, p. 117, Theorem 15); if it is to be resolvable in addition with respect to $a_{m+1} \ldots a_r$, it must necessarily have the form:
\[
\Omega_1 = \mathrm{const.},\; \ldots,\; \Omega_{r-m} = \mathrm{const.}
\]

It now only remains for us to show how the solutions of linear partial differential equation (34) can be found. We shall demonstrate that only quadratures are necessary for this.

We saw on p. 618 that system of equations (24) admits every excellent infinitesimal transformation of the group $A_1 f \ldots A_r f$. But under the assumptions made $A_{m+1} f \allowbreak{}\ldots A_r f$ are independent excellent infinitesimal transformations of this group; hence system of equations (24), and likewise the equivalent system of equations (30), must admit the infinitesimal transformations $A_{m+1} f \allowbreak{}\ldots A_r f$.

Now $A_{m+1} f \allowbreak{}\ldots A_r f$, as excellent infinitesimal transformations, are interchangeable with one another and at the same time with the infinitesimal transformation $A f$, and since $A f$ also leaves system of equations (30) invariant, it follows that the $r - m + 1$ pairwise interchangeable infinitesimal transformations:
\[
A f,\; A_{m+1} f \ldots A_r f
\]
generate a group under which system of equations (30) remains invariant. But from this it follows according to Vol. I, pp. 233 f., that the reduced infinitesimal transformations:
\[
\bar{A} f,\; \bar{A}_{m+1} f \ldots \bar{A}_r f
\]
in the variables $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ likewise generate a group and that they are interchangeable by pairs. In other words (loc. cit., pp. 140 ff.):

\textit{The linear partial differential equation $\bar{A} f = 0$ in the variables $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ admits the $r - m$ infinitesimal transformations $\bar{A}_{m+1} f \allowbreak{}\ldots \bar{A}_r f$ in these variables.}

In addition it is to be remarked that the determinant of order $(r - m)$ belonging to $\bar{A}_{m+1} f \allowbreak{}\ldots \bar{A}_r f$:
\hypertarget{lie-tg-III-en-Kap-26-Eq-36}{}
\begin{equation}\tag{36}
\begin{vmatrix}
\bar{\alpha}_{m+1,\, m+1} & \cdot & \bar{\alpha}_{m+1,\, r} \\
\cdot & \cdot & \cdot \\
\bar{\alpha}_{r,\, m+1} & \cdot & \bar{\alpha}_{r,\, r}
\end{vmatrix}
\end{equation}
\Folio{622}{Chapter 26}{lie-III-later}{\PrintNumber{622}{622}}does not vanish identically; indeed we shall demonstrate that this determinant assumes a finite value different from zero for system of values (33).

Indeed, according to p. 611 we assume that the $\alpha_{jk}(a)$ all behave regularly for $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ and that the determinant:
\[
\sum \pm \alpha_{11}(a) \ldots \alpha_{rr}(a)
\]
has a finite value different from zero for $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$; accordingly the determinants of order $(r - m)$ of the matrix:
\hypertarget{lie-tg-III-en-Kap-26-Eq-37}{}
\begin{equation}\tag{37}
\begin{vmatrix}
\alpha_{m+1,\, 1} & \cdot & \cdot & \alpha_{m+1,\, r} \\
\cdot & \cdot & \cdot & \cdot \\
\alpha_{r,\, 1} & \cdot & \cdot & \alpha_{rr}
\end{vmatrix}
\end{equation}
for $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ are all finite and not all equal to zero. Now system of equations (30) admits the infinitesimal transformations $A_{m+1} f \allowbreak{}\ldots A_r f$, so the equations:
\begin{gather*}
\alpha_{m+k,\, \mu}(a) = \sum_{1}^{r-m}{}^{\nu} \alpha_{m+k,\, m+\nu}(a) \cdot \frac{\partial \omega_\mu}{\partial a_{m+\nu}} \\
{\scriptstyle (k = 1 \ldots r - m;\; \mu = 1 \ldots m)}
\end{gather*}
are a consequence of equations (30) and like the latter are identically satisfied by the substitution:
\begin{equation}\tag{16}
a_1 = a_1^0,\; \ldots,\; a_r = a_r^0,\; t = 0
\end{equation}
From this it follows that among the determinants of order $(r - m)$ of matrix (37), at any rate the following:
\hypertarget{lie-tg-III-en-Kap-26-Eq-38}{}
\begin{equation}\tag{38}
\begin{vmatrix}
\alpha_{m+1,\, m+1} & \cdot & \alpha_{m+1,\, r} \\
\cdot & \cdot & \cdot \\
\alpha_{r,\, m+1} & \cdot & \alpha_{rr}
\end{vmatrix}
\end{equation}
assumes a finite value different from zero for $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$. Finally, since determinant (38) evidently assumes for $a_1 = a_1^0,\allowbreak{} \ldots,\allowbreak{} a_r = a_r^0$ the same value as determinant (36) for system of values (33), the promised demonstration is given.

In order now to find the solutions of the linear partial differential equation $\bar{A} f = 0$, we proceed as follows\EDNote{fn107}{622}{*)}{The problem of integration treated here is a special case of the problem formulated and solved by Lie of integrating a differential equation $A f = 0$ which admits known infinitesimal transformations.}:

\Folio{623}{Chapter 26}{lie-III-later}{\PrintNumber{623}{623}}
We set up the $r - m$ equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-39}{}
\begin{equation}\tag{39}
\left\{\begin{gathered}
\bar{A} f = 0,\quad \bar{A}_{m+1} f = 0,\; \ldots,\; \bar{A}_{m+k-1} f = 0, \\
\bar{A}_{m+k+1} f = 0,\; \ldots,\; \bar{A}_r f = 0,
\end{gathered}\right.
\end{equation}
understanding by $k$ one of the numbers $1, 2 \ldots r - m$. These $r - m$ equations are evidently independent of one another and form an $(r - m)$-term complete system in the $r - m + 1$ variables $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$; hence they have a solution $\Omega_k(a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t)$ in common and their most general joint solution is an arbitrary function of $\Omega_k$. On the other hand, it is clear that complete system (39) admits the infinitesimal transformation $\bar{A}_{m+k} f$, hence a relation of the form:
\[
\bar{A}_{m+k} \Omega_k = \chi(\Omega_k),
\]
holds, where the function $\chi$ in any case does not vanish identically, for $\Omega_k$ cannot also be a solution of $\bar{A}_{m+k} f = 0$. If one imagines in particular, in place of $\Omega_k$, the function:
\[
\int \frac{d\Omega_k}{\chi(\Omega_k)}
\]
introduced as the new $\Omega_k$, one has simply $\bar{A}_{m+k} \Omega_k = 1$.

The unknown solution $\Omega_k$ of the complete system therefore satisfies the equations:
\begin{gather*}
\bar{A} \Omega_k = 0,\quad \bar{A}_{m+1} \Omega_k = 0,\; \ldots,\; \bar{A}_{m+k-1} \Omega_k = 0 \\
\bar{A}_{m+k+1} \Omega_k = 0,\; \ldots,\; \bar{A}_r \Omega_k = 0,\quad \bar{A}_{m+k} \Omega_k = 1.
\end{gather*}
But these equations can be resolved with respect to the differential quotients:
\[
\frac{\partial \Omega_k}{a_{m+1}} \cdots \frac{\partial \Omega_k}{\partial a_r},\quad \frac{\partial \Omega_k}{\partial t}
\]
because, as we saw above, determinant (36) does not vanish identically; since moreover the determinant in question possesses a finite value different from zero for system of values (33), it is also certain that the resolutions concerned behave regularly in the neighbourhood of system of values (33). We can thus express all differential quotients of $\Omega_k$ as functions of $a_{m+1} \allowbreak{}\ldots a_r,\allowbreak{} t$ and find $\Omega_k$ itself by a quadrature; it goes without saying that $\Omega_k$ behaves regularly in the neighbourhood of system of values (33). Finally, if we assign to the integer $k$ in succession the values $1, 2 \ldots, r - m$, we find $r - m$ solutions $\Omega_1 \allowbreak{}\ldots \Omega_{r-m}$ of the linear partial differential equation:
\Folio{624}{Chapter 26}{lie-III-later}{\PrintNumber{624}{624}}$\bar{A} f = 0$, specifically $r - m$ independent solutions, as follows immediately from the validity of the equations:
\[
\bar{A}_{m+1} \Omega_1 = 1,\; \ldots,\; \bar{A}_{m+r-m} \Omega_m = 1.
\]

It is hereby proved that through $r - m$ quadratures one can find $r - m$ such independent solutions of the differential equation $\bar{A} f = 0$ which behave regularly in the neighbourhood of system of values (33); the quadratures concerned are independent of one another, that is, they can be executed in quite arbitrary order.

The problem which has occupied us in the present paragraph is now settled according to p. 620, and we have

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{49} \emphasis{\textit{If one knows any form:}}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\emphasis{\textit{of the finite equations of an $r$-term group which contains precisely $r - m$ independent excellent infinitesimal transformations, then setting up the finite equations of this group in canonical form requires, besides differentiations and eliminations, only $r - m$ mutually independent quadratures.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{120}

We shall now assemble a series of important applications of the two Theorems 48 and 49.

Let the finite equations of an $r$-term group again be given in some form:
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
If one has now determined through differentiations and eliminations any $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ of this group, then according to Vol. I, p. 210, Theorem 33, one can also find the infinitesimal transformations of every subgroup of group (1), and indeed through algebraic operations.

We shall show that one can also set up the finite equations of every subgroup of group (1).

Indeed, the general infinitesimal transformation:
\[
\lambda_1 X_1 f + \cdots + \lambda_r X_r f
\]
of an $m$-term subgroup of group (1) is represented by certain linear homogeneous relations of the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-40}{}
\begin{equation}\tag{40}
\lambda_k = l_{k1} v_1 + \cdots + l_{km} v_m \qquad{\scriptstyle(k =}
\end{equation}
\Folio{625}{Chapter 26}{lie-III-later}{\PrintNumber{625}{625}}in which the $l_{k\mu}$ denote constants, whereas the $v_\mu$ denote arbitrary parameters. If we now imagine the finite equations of group (1) set up in the manner described above in the canonical form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-41}{}
\begin{equation}\tag{41}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; \lambda_1 t,\; \ldots,\; \lambda_r t) \range{i = 1 \ldots n}
\end{equation}
for which in the most unfavourable case only certain quadratures are necessary, then we shall obtain the finite equations of our subgroup simply by substituting in (41) for $\lambda_1 \allowbreak{}\ldots \lambda_r$ their values following from (40). Of course in this way we obtain the finite equations of the subgroup in canonical form.

If one has determined the finite equations:
\[
x_i' = \chi_i(x_1 \ldots x_n;\; v_1 \ldots v_m) \range{i = 1 \ldots n}
\]
of an $m$-term subgroup of group (1), then according to Vol. I, p. 226, Theorem 37, one can find all the systems of equations invariant under this subgroup by mere eliminations. This result is particularly noteworthy in the case $m = 1$, for it shows that the integral curves of every infinitesimal transformation of group (1) can be set up:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{26}{1} \textit{If one knows any form:}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
\textit{of the finite equations of an $r$-term group, one can specify the integral curves of every infinitesimal transformation of this group; for this purpose, besides differentiations and eliminations, only quadratures are necessary in the most unfavourable case, namely precisely $r - m$ mutually independent quadratures, if group \textup{(1)} contains precisely $r - m$ independent excellent infinitesimal transformations.}

One can evidently also give this proposition the following form:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{26}{2} \textit{If the $r$ independent infinitesimal transformations:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{generate an $r$-term group in the variables $x_1 \ldots x_n$ and one knows any form:}
\[
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
\textit{of the finite equations of this group, then the integration of the simultaneous system:}
\Folio{626}{Chapter 26}{lie-III-later}{\PrintNumber{626}{626}}\[
\frac{dx_1}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{k1}(x)} = \cdots = \frac{dx_n}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{kn}(x)}
\]
\textit{can always be effected; it requires, besides differentiations and eliminations, only as many independent quadratures as the group $X_1 f \ldots X_r f$ contains independent excellent infinitesimal transformations.}

If one applies this proposition to the general projective group of the plane, one recognizes that the differential equation:
\begin{gather*}
(a_1 + b_1 x + b_2 y + c_1 x^2 + c_2 xy)\, dy - \\
- (a_2 + b_3 x + b_4 y + c_1 xy + c_2 y^2)\, dx = 0
\end{gather*}
requires for its integration, besides differentiations and eliminations, only algebraic operations; evidently it is a so-called Jacobi equation.

As a second, admittedly trivial, example may serve the general linear group:
\[
x_i' = \sum_{1}^{n}{}^{\nu} b_{i\nu} x_\nu + c_i \range{i = 1 \ldots n}
\]
in $n$ variables. Applied to this group our proposition shows that every simultaneous system of the form:
\[
\frac{dx_1}{\displaystyle\sum_{1}^{n}{}^{\nu} \beta_{1\nu} x_\nu + \gamma_1} = \cdots = \frac{dx_n}{\displaystyle\sum_{1}^{n}{}^{\nu} \beta_{n\nu} x_\nu + \gamma_n}
\]
can be integrated by algebraic operations, a fact first noticed by d'Alembert.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{121}

The propositions of the preceding paragraph can in certain cases also be extended to such groups of which the infinitesimal transformations alone, and no finite transformations, are given.

If the infinitesimal transformations $X_1 f \ldots X_r f$ of an $r$-term \textit{asystatic} group are given, then according to Vol. I, p. 518, Proposition 7, one can set up the finite equations of this group in canonical form by executable operations, that is, by solving an algebraic equation and by eliminations. Consequently we have

\par\Needspace{4\baselineskip}
\Folio{627}{Chapter 26}{lie-III-later}{\PrintNumber{627}{627}}
\LieSatz{lie-tg-III-en}{26}{3} \textit{If one knows $r$ independent infinitesimal transformations:}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{of an $r$-term asystatic group of the space $x_1 \ldots x_n$, one can find the integral curves of every infinitesimal transformation $\lambda_1 X_1 f + \cdots + \lambda_r X_r f$ of this group without integration, merely by algebraic operations and by eliminations.}

Secondly, let:
\hypertarget{lie-tg-III-en-Kap-26-Eq-42}{}
\begin{equation}\tag{42}
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\end{equation}
be an $r$-term \textit{systatic} group, but let us assume that each infinitesimal transformation interchangeable with $X_1 f \ldots X_r f$:
\[
Zf = \sum_{1}^{n}{}^{i} \zeta_i(x_1 \ldots x_n) \frac{\partial f}{\partial x_i}
\]
belongs to the group $X_1 f \ldots X_r f$ itself. In other words, the excellent infinitesimal transformations of group (42), of which there are to be exactly $l > 0$ independent ones, are to be the only infinitesimal transformations in the variables $x_1 \ldots x_n$ which are interchangeable with $X_1 f \ldots X_r f$. For simplicity let it further be assumed that $X_1 f \ldots X_l f$ are independent excellent transformations of our group.

From Vol. I, p.~377, Proposition 2, it follows first that the group $X_1 f \ldots X_r f$ is transitive, hence that the $r$ equations:
\[
X_1 f = 0, \ldots, X_r f = 0
\]
have no solution in common. Further, from Theorem~67, p.~376 loc.~cit., it follows that the infinitesimal transformations $X_1 f \ldots X_l f$ certainly satisfy no linear identity:
\hypertarget{lie-tg-III-en-Kap-26-Eq-43}{}
\begin{equation}\tag{43}
\sum_{1}^{l}{}^{\mu} \chi_\mu(x_1 \ldots x_n)\, X_\mu f \equiv 0
\end{equation}
We can accordingly assume that of the infinitesimal transformations $X_1 f \ldots X_r f$ the first $n$ are connected by no linear identity:
\[
\sum_{1}^{n}{}^{\nu} \chi_\nu(x_1 \ldots x_n)\, X_\nu f \equiv 0
\]
whereas $X_{n+1} f \allowbreak{}\ldots X_r f$ can be expressed linearly in terms of $X_1 f \ldots X_n f$:
\Folio{628}{Chapter 26}{lie-III-later}{\PrintNumber{628}{628}}
\hypertarget{lie-tg-III-en-Kap-26-Eq-44}{}
\begin{equation}\tag{44}
X_{n+k} f \equiv \sum_{1}^{n}{}^{\nu} \varphi_{k\nu}(x_1 \ldots x_n)\, X_\nu f \range{k = 1 \ldots r - n}.
\end{equation}
Among the $n(r - n)$ functions $\varphi_{k\nu}$ there are then precisely $n - l$ mutually independent ones and moreover all these functions $\varphi_{k\nu}$ are solutions of the $l$-term complete system:
\hypertarget{lie-tg-III-en-Kap-26-Eq-45}{}
\begin{equation}\tag{45}
X_1 f = 0, \ldots, X_l f = 0;
\end{equation}
the most general solution of this complete system is therefore an arbitrary function of the $\varphi_{k\nu}$.

If we now wish to find the finite equations of the group $X_1 f \ldots X_r f$ in canonical form, we must integrate the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-26-Eq-46}{}
\begin{equation}\tag{46}
\frac{dx_i'}{\displaystyle\sum_{1}^{r}{}^{k} \lambda_k \xi_{ki}'} = dt \range{i = 1 \ldots n}
\end{equation}
with the initial conditions $x_i' = x_i$ for $t = 0$. This problem amounts to determining $n$ independent solutions:
\[
\Omega_\nu(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) \range{\nu = 1 \ldots n}
\]
of the linear partial differential equation:
\hypertarget{lie-tg-III-en-Kap-26-Eq-47}{}
\begin{equation}\tag{47}
X' f = \sum_{1}^{r}{}^{k} \lambda_k X_k' f + \frac{\partial f}{\partial t} = 0
\end{equation}
For if one knows $n$ such solutions, the equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-48}{}
\begin{equation}\tag{48}
\left\{
\begin{gathered}
\Omega_\nu(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) = \Omega_\nu(x_1 \ldots x_n;\; 0 \ldots 0) \\
\range{\nu = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
are the required integral equations of simultaneous system (46). If one resolves (48) with respect to $x_1' \ldots x_n'$, the resulting equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-49}{}
\begin{equation}\tag{49}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n}
\end{equation}
are the finite equations of the group $X_1 f \ldots X_r f$ in canonical form.

We shall show that certain solutions of partial differential equation (47) can be specified without integration.

If one imagines the variables $x'$ introduced in place of the $x$ into the general infinitesimal transformation $e_1 X_1 f + \cdots + e_r X_r f$ of our group by virtue of the unknown equations (49), one obtains an equation of the form:
\Folio{629}{Chapter 26}{lie-III-later}{\PrintNumber{629}{629}}
\hypertarget{lie-tg-III-en-Kap-26-Eq-50}{}
\begin{equation}\tag{50}
\sum_{1}^{r}{}^{k} e_k' X_k' f = \sum_{1}^{r}{}^{k} e_k X_k f,
\end{equation}
where the $e'$ are connected with the $e$ by certain relations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-51}{}
\begin{equation}\tag{51}
e_k' = \sum_{1}^{r}{}^{j} \sigma_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, e_j \range{k = 1 \ldots r}
\end{equation}
These relations represent the finite equations of the adjoint group of our group $X_1 f \ldots X_r f$, and indeed in canonical form; they can therefore be found by solving an algebraic equation.

If one substitutes the values of the $e_k'$ from (51) into (50) and compares the coefficients of $e_1 \ldots e_r$ on both sides, one obtains the following equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-52}{}
\begin{equation}\tag{52}
\sum_{1}^{r}{}^{j} \sigma_{jk}(\lambda_1 t, \ldots, \lambda_r t)\, X_j' f = X_k f \range{k = 1 \ldots r},
\end{equation}
which of course hold identically by virtue of equations (49). In our case even something more precise about the form of equations (52) can be said. For since $X_1 f \ldots X_l f$ are excellent infinitesimal transformations of our $r$-term group, they must preserve their form under each finite transformation (49) of this group; hence by virtue of (49) $l$ relations of the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-53}{}
\begin{equation}\tag{53}
X_1' f = X_1 f, \ldots, X_l' f = X_l f
\end{equation}
must hold, that is, the $l$ first of equations (52) must have form (53).

For abbreviation we put:
\[
\sum_{1}^{r}{}^{j} \sigma_{jk}(\lambda_1 t, \ldots, \lambda_r t)\, X_j' f = \Xi_k' f \range{k = 1 \ldots r},
\]
then $\Xi_1' f \allowbreak{}\ldots \Xi_n' f$ are connected by no linear identity:
\[
\sum_{1}^{n}{}^{\nu} \chi_\nu(x_1' \ldots x_n')\, \Xi_\nu' f \equiv 0
\]
whereas $\Xi_{n+1}' f \allowbreak{}\ldots \Xi_r' f$ are expressed linearly in terms of $\Xi_1' f \allowbreak{}\ldots \Xi_n' f$:
\hypertarget{lie-tg-III-en-Kap-26-Eq-54}{}
\begin{equation}\tag{54}
\left\{
\begin{gathered}
\Xi_{n+k}' f \equiv \sum_{1}^{n}{}^{\nu} \Phi_{k\nu}(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t)\, \Xi_\nu' f \\
\range{k = 1 \ldots r - n}.
\end{gathered}
\right.
\end{equation}
\Folio{630}{Chapter 26}{lie-III-later}{\PrintNumber{630}{630}}It would even be easy actually to write down the functions $\Phi_{k\nu}$; for this purpose one need only take into account that between $X_1' f \ldots X_r' f$ there hold identities of the same form as identities (44) between $X_1 f \ldots X_r f$.

By making use of identities (44) and (54), equations (52) now receive the form:
\begin{gather*}
\Xi_1' f = X_1 f, \ldots, \Xi_n' f = X_n f \\
\sum_{1}^{n}{}^{\nu} \Phi_{k\nu}(x', \lambda t)\, \Xi_\nu' f = \sum_{1}^{n}{}^{\nu} \varphi_{k\nu}(x)\, X_\nu f \\
\range{k = 1 \ldots r - n},
\end{gather*}
hence there results:
\[
\sum_{1}^{n}{}^{\nu} \{\Phi_{k\nu}(x', \lambda t) - \varphi_{k\nu}(x)\}\, X_\nu f = 0 \range{k = 1 \ldots r - n}.
\]
These equations must become identities when one substitutes for $x_1' \ldots x_n'$ their values from (49); but since no linear identity exists between $X_1 f \ldots X_n f$, we can conclude that the $n(r - n)$ equations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-55}{}
\begin{equation}\tag{55}
\left\{
\begin{gathered}
\Phi_{k\nu}(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) = \varphi_{k\nu}(x_1 \ldots x_n) \\
\range{k = 1 \ldots r - n;\; \nu = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
go over into identities by virtue of the unknown equations (49).

If we now consider further that the quantities $x_1 \ldots x_n$ in equations (49) are nothing other than the $n$ arbitrary integration constants which arise upon integrating simultaneous system (46), we recognize immediately that every equation of the form:
\[
\Phi_{k\nu}(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) = \mathrm{const.}
\]
is an integral equation of simultaneous system (46), in other words: the $n(r - n)$ functions $\Phi_{k\nu}(x'; \lambda t)$ are solutions of linear partial differential equation (47).

Thus solutions of differential equation (47) have really been found without integration. It is at the same time clear that among the solutions concerned there are precisely $n - l$ mutually independent ones; for equations (55) show that among the $\Phi_{k\nu}(x'; \lambda t)$ there are just as many mutually independent ones as among the $\varphi_{k\nu}(x)$, but among the $\varphi_{k\nu}(x)$ there are according to p.~628 precisely $n - l$ mutually independent ones.

The $\Phi_{k\nu}(x'; \lambda t)$ possess still another property which will be of use to us afterwards. Namely, just as the $n(r - n)$ functions $\varphi_{k\nu}(x)$ are
\Folio{631}{Chapter 26}{lie-III-later}{\PrintNumber{631}{631}}solutions of the $l$-term complete system (45), so the $\Phi_{k\nu}(x',\allowbreak{} \lambda t)$ are evidently solutions of the $l$-term complete system:
\hypertarget{lie-tg-III-en-Kap-26-Eq-56}{}
\begin{equation}\tag{56}
X_1' f = 0, \ldots, X_l' f = 0.
\end{equation}
This circumstance is so important because the infinitesimal transformations $X_1' f \ldots X_l' f$, as excellent infinitesimal transformations of the group $X_1' f \ldots X_r' f$, are all interchangeable with the infinitesimal transformation:
\[
X' f = \sum_{1}^{r}{}^{k} \lambda_k X_k' f + \frac{\partial f}{\partial t}
\]
and because consequently the linear partial differential equation:
\begin{equation}\tag{47}
X' f = \sum_{1}^{r}{}^{k} \lambda_k X_k' f + \frac{\partial f}{\partial t} = 0
\end{equation}
admits the $l$ pairwise interchangeable infinitesimal transformations $X_1' f \ldots X_l' f$.

The determination of the still missing solutions of differential equation (47) now becomes extremely simple.

Let us assume that:
\[
\Phi_\mu(x_1' \ldots x_n';\; \lambda_1 t, \ldots, \lambda_r t) \range{\mu = 1 \ldots n - l}
\]
are any $n - l$ mutually independent ones among the $n(r - n)$ functions $\Phi_{k\nu}(x'; \lambda t)$, and let us further imagine the naming of the quantities $x_1' \ldots x_n'$ chosen so that $\Phi_1 \allowbreak{}\ldots \Phi_{n-l}$ are independent of one another precisely with respect to $x_{l+1}' \ldots x_n'$. If we then put:
\[
y_1' = \Phi_1, \ldots, y_{n-l}' = \Phi_{n-l},
\]
we can introduce $x_1' \allowbreak{}\ldots x_l',\,\allowbreak{} y_1' \allowbreak{}\ldots y_{n-l}',\,\allowbreak{} t$ in place of $x_1' \allowbreak{}\ldots x_n',\,\allowbreak{} t$ as new variables. Since $\Phi_1 \allowbreak{}\ldots \Phi_{n-l}$ are solutions of differential equation (47), the latter takes in the new variables the form:
\hypertarget{lie-tg-III-en-Kap-26-Eq-57}{}
\begin{equation}\tag{57}
\overline{X}' f = \sum_{1}^{l}{}^{\tau} \zeta_\tau(x_1' \ldots x_l',\, y_1' \ldots y_{n-l}',\, t) \frac{\partial f}{\partial x_\tau'} + \frac{\partial f}{\partial t} = 0.
\end{equation}
On the other hand, however, $\Phi_1 \allowbreak{}\ldots \Phi_{n-l}$ are also solutions of complete system (56); consequently $X_1' f \ldots X_l' f$ receive the form in the new variables:
\hypertarget{lie-tg-III-en-Kap-26-Eq-58}{}
\begin{equation}\tag{58}
X_\pi' f = \overline{X}_\pi' f = \sum_{1}^{l}{}^{\tau} \zeta_{\pi\tau}(x_1' \ldots x_l',\, y_1' \ldots y_{n-l}',\, t) \frac{\partial f}{\partial x_\tau'} \range{\pi = 1 \ldots l}.
\end{equation}

\Folio{632}{Chapter 26}{lie-III-later}{\PrintNumber{632}{632}}
Of course here differential equation (57) admits the $l$ infinitesimal transformations (58), and these in turn are interchangeable by pairs. Finally it is to be remarked that the determinant:
\[
\sum \pm \zeta_{11} \ldots \zeta_{ll}
\]
certainly does not vanish, for since $X_1' f \ldots X_l' f$ according to p.~627 are connected by no linear identity:
\[
\sum_{1}^{l}{}^{\tau} \chi_\tau(x_1' \ldots x_n')\, X_\tau' f = 0
\]
there likewise can hold between $\overline{X}_1' f \allowbreak{}\ldots \overline{X}_l' f$ no linear identity:
\hypertarget{lie-tg-III-en-Kap-26-Eq-59}{}
\begin{equation}\tag{59}
\sum_{1}^{l}{}^{\tau} \psi_\tau(x_1' \ldots x_l',\, y_1' \ldots y_{n-l}',\, t)\, \overline{X}_\tau' f \equiv 0.
\end{equation}

The determination of the still missing solutions of differential equation (47) is now reduced to the determination of $l$ independent solutions of differential equation (57) in the $l + 1$ variables $x_1' \allowbreak{}\ldots x_l',\,\allowbreak{} t$; moreover, it is known that differential equation (57) admits the $l$ pairwise interchangeable infinitesimal transformations (58), between which certainly no linear identity (59) holds. We therefore have here precisely the same case as on pp.~621~ff.; in exactly the same way as at that time it follows that the solutions of differential equation (57) can be found by $l$ independent quadratures.

Accordingly we obtain

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{50} \emphasis{\textit{If an $r$-term group whose infinitesimal transformations:}}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\emphasis{\textit{are given is so constituted that every infinitesimal transformation:}}
\[
Zf = \sum_{1}^{n}{}^{i} \zeta_i(x_1 \ldots x_n) \frac{\partial f}{\partial x_i},
\]
\emphasis{\textit{which is interchangeable with all the $X_k f$ belongs to the group $X_1 f \ldots X_r f$ itself, then setting up the finite equations of this group in canonical form requires, apart from algebraic operations and certain eliminations,}}
\Folio{633}{Chapter 26}{lie-III-later}{\PrintNumber{633}{633}}\emphasis{\textit{only quadratures, namely precisely $l$ independent quadratures if the group contains precisely $l$ independent excellent infinitesimal transformations.}}

We have already announced the proposition just proved in Vol. I on p.~518 at the conclusion of \S~125.

From Theorem 50 we shall now derive a further important result.

Let $r$ independent infinitesimal transformations:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
which generate an $r$-term group be given; in addition we assume that the most general infinitesimal transformation:
\[
Zf = \sum_{1}^{n}{}^{i} \zeta_i(x_1 \ldots x_n) \frac{\partial f}{\partial x_i},
\]
interchangeable with $X_1 f \ldots X_r f$ can be linearly deduced from a finite number, say from $m$ mutually independent infinitesimal transformations:
\[
Z_\mu f = \sum_{1}^{n}{}^{i} \zeta_{\mu i}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{u = 1 \ldots m}
\]
and that we know $m$ such infinitesimal transformations $Z_1 f \ldots Z_m f$.

The assumptions made, according to Vol. I, p.~377, Proposition~2, can occur only when the group $X_1 f \ldots X_r f$ is transitive. If they are satisfied, $Z_1 f \ldots Z_m f$ evidently generate an $m$-term group; since moreover all the $Z_\mu f$ are interchangeable with all the $X_k f$, the infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-26-Eq-60}{}
\begin{equation}\tag{60}
X_1 f \ldots X_r f,\; Z_1 f \ldots Z_m f
\end{equation}
also generate a group, namely an $(r + m - l)$-term one if the group $X_1 f \ldots X_r f$ contains precisely $l$ independent excellent infinitesimal transformations.

Now group (60) satisfies the requirements of \mbox{\Go{lie-tg-III-en-Thm-50}{Theorem~50}}, for every infinitesimal transformation which is interchangeable with all the infinitesimal transformations (60) evidently has the form:
\[
e_1 Z_1 f + \cdots + e_m Z_m f
\]
and therefore belongs to group (60). Consequently we can determine the finite equations of group (60) in canonical form by a number of mutually independent quadratures. From this
\Folio{634}{Chapter 26}{lie-III-later}{\PrintNumber{634}{634}}however, it follows according to pp.~624~f. that we can also find the finite equations of the group $X_1 f \ldots X_r f$, which is a subgroup of group (60), in canonical form by mere quadratures. The number of the necessary quadratures is equal to the number of the independent excellent infinitesimal transformations of group (60), so it is at least equal to $l$.

If for example:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
are $n$ independent infinitesimal transformations of an $n$-term simply transitive group of the $n$-times extended space $x_1 \ldots x_n$, then every infinitesimal transformation $Zf$ which is interchangeable with all the $X_k f$ can be linearly deduced from $n$ mutually independent infinitesimal transformations:
\[
Z_k f = \sum_{1}^{n}{}^{i} \zeta_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
and indeed $Z_1 f \ldots Z_n f$ generate likewise an $n$-term simply transitive group, namely the group reciprocal to the group $X_1 f \ldots X_n f$ (see Vol. I, Theorem 68, p.~380).

If in addition to the infinitesimal transformations $X_1 f \ldots X_n f$ one also knows $Z_1 f \ldots Z_n f$, then the assumptions made earlier are satisfied; consequently we obtain

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{51} \emphasis{\textit{If one knows $n$ independent infinitesimal transformations:}}
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
\emphasis{\textit{of an $n$-term simply transitive group in the $n$ variables $x_1 \ldots x_n$ and at the same time knows the infinitesimal transformations:}}
\[
Z_k f = \sum_{1}^{n}{}^{i} \zeta_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots n}
\]
\emphasis{\textit{of the corresponding reciprocal simply transitive group, then one can set up the finite equations of the group $X_1 f \ldots X_n f$ in canonical form, and for this purpose, besides algebraic operations, only certain eliminations and finally precisely $l$ mutually independent quadratures are}}
\Folio{635}{Chapter 27}{lie-III-later}{\PrintNumber{635}{635}}\emphasis{\textit{necessary when the group $X_1 f \ldots X_n f$ contains precisely $l$ independent excellent infinitesimal transformations. Operations of exactly the same constitution suffice if one wishes to set up the finite equations of the group $Z_1 f \ldots Z_n f$ and the finite equations of the $(2n - l)$-term group $X_1 f \ldots X_n f$, $Z_1 f \ldots Z_n f$ in canonical form.}}

This theorem will be of great use to us in the next chapter\EDNote{fn108}{635}{*)}{The fundamental theorem of this chapter, that it is always possible to find the canonical form of every group whose finite equations $x_i' = f_i(x, a)$ are given in some form, was used by \emphasis{Lie} on many occasions in his earlier investigations, without however formulating it explicitly, much less proving it. The theories of this chapter were set out in detail for the first time in his paper: Reduction einer Gruppe auf ihre kanonische Form, Leipziger Berichte 1889. In Vol.~25 of Math. Ann., \emphasis{Lie} used, \textit{without explicitly emphasizing it}, the following\par \par\medskip\noindent\satz*{Proposition.} \textit{If one knows the finite equations of a group:}
\[
x_i' = f_i(x_1 \ldots x_n,\; a_1 \ldots a_r) \range{i = 1 \ldots n},
\]
\textit{then it is always possible to find the invariants of each of its subgroups.}\par This proposition is evidently a simple consequence of the general developments of this chapter.}.

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{27}{The Determination of All Transitive $r$-Term Groups of Given Composition.}{Chapter 27. The Determination of All Transitive r-Term Groups of Given Composition.}

In Chap.~22 of Vol.~I we settled the problem designated in the heading under the assumption that the finite equations of some $r$-term group of the given composition were known. At that time we imagined the infinitesimal transformations of two reciprocal simply transitive groups of the given composition determined by differentiations and eliminations, and showed that settling the problem then required only algebraic operations and the integration of certain simultaneous systems of ordinary differential equations.

We now drop the assumption made then; we imagine only a composition given, hence a system of $r^3$ constants $c_{iks}$ which satisfies the equations:
\Folio{636}{Chapter 27}{lie-III-later}{\PrintNumber{636}{636}}
\hypertarget{lie-tg-III-en-Kap-27-Eq-1}{}
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} \{ c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s} \} = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
and seek all $r$-term transitive groups of composition $c_{iks}$. In other words, we seek in $n$ variables $x_1 \ldots x_n$ ($0 < n \leqq r$) all $r$-term groups:
\[
X_k f = \sum_{1}^{n}{}^{\tau} \xi_{k\nu}(x_1 \ldots x_n) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r},
\]
which are transitive and whose infinitesimal transformations $X_1 f \ldots X_r f$ stand precisely in the relations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-2}{}
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f. \range{i, k = 1 \ldots r}
\end{equation}

In Vol.~I we already mentioned this more general problem (pp.~433~f.), but settled it only partially, for although in certain cases we were able by executable operations to set up the finite equations of an $r$-term group of the given composition $c_{iks}$, in general this was not yet possible for us; indeed at that time we had not even proved the proposition that to every system of $r^3$ $c_{iks}$ which satisfies equations (1) there belong $r$-term groups of composition $c_{iks}$.

We have to be sure proved this proposition meanwhile in Chapter~17 of Vol.~II by showing that for every such system of $c_{iks}$ an $r$-term group of composition $c_{iks}$ can be found and that the determination of such a group can be effected by integrating simultaneous systems of ordinary differential equations (cf. also \mbox{\Go{lie-tg-III-en-Par-115}{\S~115}} in \mbox{\Go{lie-tg-III-en-Kap-25}{Chap.~25}} of the present volume); but practically not much is thereby gained for the settlement of our present problem, because the integrations in question are too difficult.

We shall therefore take a different path in order to reduce our present problem to the one settled in Chap.~22 of Vol.~I.
We shall show, namely, that whenever a system of $r^3$ constants $c_{iks}$ is given, one can set up the infinitesimal transformations of two $r$-term reciprocal simply transitive groups of composition $c_{iks}$, and that only the solution of an algebraic equation is necessary for this. Once we have supplied this demonstration, it is immediately clear from the developments
\Folio{637}{Chapter 27}{lie-III-later}{\PrintNumber{637}{637}}of Chap.~22 of Vol.~I that the determination of all transitive $r$-term groups of composition $c_{iks}$ requires, besides algebraic operations, only the integration of certain simultaneous systems of ordinary differential equations.

Remarkably enough, however, these differential equations can be integrated, one and all. For on the basis of the developments of the preceding chapter, we shall show that, \textit{as soon as the infinitesimal transformations of those two reciprocal simply transitive groups are found, besides algebraic operations only certain eliminations and, in the most unfavourable case, certain quadratures are required in order to write down the finite equations of all transitive groups of the given composition}\EDNote{fn109}{637}{*)}{After \emphasis{Lie} had recognized as early as 1874 (Math. Ann. 1880, Vol.~16, p.~528) that the complicated functional equations which determine all $r$-term groups in $n$ variables can be settled by integrating \textit{ordinary} differential equations, he noticed in Sept.~1884 (Ges. d. W. zu Christiania 1884, No.~9) that one can always set up \textit{without integrating} differential equations first a simply transitive group of given composition and then all equally composed groups. The same assertion was repeated, likewise without proof, in Math. Ann. Vol.~25, p.~135 below the text. The same problem was then discussed in the Leipz. Berichten of 13 Feb. 1888 as follows:\par ``The determination of all $r$-term groups of point transformations can in any case be effected by integrating ordinary differential equations. If one excludes all groups with excellent infinitesimal transformations, the differential equations concerned can easily be integrated. If, on the other hand, one drops the restriction just introduced, the integration of those differential equations becomes substantially more difficult. However, in this case too I have come to the result that the integration concerned can be carried out. This question is nevertheless so complicated that I must reserve a definitive decision on it for a later occasion.''\par Finally, \emphasis{Lie} published in the Leipz. Ber. of 1 Dec. 1890 the note: ``Bestimmung aller $r$-gliedrigen transitiven Gruppen durch ausführbare Operationen'', in which he proved the results indicated earlier by generally valid methods.}.

If one contents oneself with the \textit{infinitesimal} transformations of the groups sought, this result too is capable of a simplification which we shall discuss in \mbox{\Go{lie-tg-III-en-Kap-29}{Chap.~29}}.

The problem which will occupy us first is as follows: \textit{given $r^3$ constants $c_{iks}$ which satisfy equations} (1), \textit{the infinitesimal transformations of two $r$-term reciprocal simply transitive groups of composition $c_{iks}$ are sought.} We must,
\Folio{638}{Chapter 27}{lie-III-later}{\PrintNumber{638}{638}}however, in order to settle this problem, insert some preparatory considerations.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{122}

Let:
\hypertarget{lie-tg-III-en-Kap-27-Eq-3}{}
\begin{equation}\tag{3}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
be some $r$-term group which is generated by the $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ and possesses the composition $c_{iks}$. Although for the moment we do not yet know any such group, we do know that there exist such groups; how they are found does not yet come into consideration here.

Group (3) satisfies the known differential equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-4}{}
\begin{equation}\tag{4}
\frac{\partial x_i'}{\partial a_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(a)\, \xi_{ji}(x') \range{i = 1 \ldots n;\; k = 1 \ldots r},
\end{equation}
moreover, it consists of transformations inverse by pairs and contains the identity transformation. According to pp.~565~f. we can therefore assume that the $\psi_{jk}(a)$ behave regularly for the parameters $a_1^0 \ldots a_r^0$ of the identity transformation, and that their determinant possesses a finite value different from zero for $a = a^0$. Then in the resolutions:
\hypertarget{lie-tg-III-en-Kap-27-Eq-5}{}
\begin{equation}\tag{5}
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(a)\, \frac{\partial x_i'}{\partial a_j} \range{k = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
of equations (4) the $\alpha_{kj}(a)$ also are so constituted that they behave regularly for $a_k = a_k^0$ and that at the same time their determinant remains finite and different from zero.

Now according to Vol.~I, Chap.~21, there belongs to group (3) a simply transitive group equally composed with it, its parameter group.
To find this parameter group, one first executes a transformation of form (3) with the parameters $a_1 \ldots a_r$, then one with the parameters $b_1 \ldots b_r$; the resulting transformation again has form (3), and its parameters $c_1 \ldots c_r$ are expressed in terms of the $a$ and the $b$ in the known manner:
\hypertarget{lie-tg-III-en-Kap-27-Eq-6}{}
\begin{equation}\tag{6}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}.
\end{equation}
If one regards here the $a$ and the $c$ as variables but the $b$ as parameters, these equations represent the parameter group of group (3).

According to Vol.~I, pp.~428~f., equations (6) also represent yet another group; for if one regards in them the $b$ and the $c$ as variables and the $a$ as parameters, they represent the group
\Folio{639}{Chapter 27}{lie-III-later}{\PrintNumber{639}{639}}reciprocal to the parameter group. From now on we shall designate this latter group as the \terminology{second parameter group}\deutsch{zweite Parametergruppe}, whereas the group hitherto called the parameter group is to be called the \terminology{first parameter group}\deutsch{erste Parametergruppe}. However, we shall stipulate that whenever the parameter group simply is spoken of, the \textit{first} parameter group is to be understood by it.

We shall now form the infinitesimal transformations of the two parameter groups, first those of the \textit{first}.

Since transformation (3) goes over into the identity transformation for $a_k = a_k^0$, equations (6) must yield for $b_k = a_k^0$: $c_k = a_k$. We shall therefore in any case find certain infinitesimal transformations of the first parameter group if we assign to the $b_k$ in (6) such values $a_k^0 + \delta \omega_k$ as differ infinitely little from the $a_k^0$. The infinitesimal transformations of the first parameter group which we obtain in this manner have the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-7}{}
\begin{equation}\tag{7}
a_k' = a_k + \sum_{1}^{r}{}^{j} \left[\frac{\partial \varphi_k(a, b)}{\partial b_j}\right]_{b = a^0} \delta \omega_j \range{k = 1 \ldots r},
\end{equation}
where for easily understood reasons we have written $a_k'$ for $c_k$.

Now it can also easily be shown that equations (7) represent the general infinitesimal transformation of the first parameter group, that is, that among the infinitesimal transformations (7) $r$ independent ones are present. For according to Vol.~I, p.~405, the $\varphi_k(a, b)$ satisfy identities of the form:
\[
\frac{\partial \varphi_k(a, b)}{\partial b_j} \equiv \sum_{1}^{r}{}^{\tau} \psi_{\tau j}(b)\, \alpha_{\tau k}\bigl(\varphi_1(a, b) \ldots \varphi_r(a, b)\bigr)
\]
and upon the substitution $b_k = a_k^0$ these go over into:
\[
\left[\frac{\partial \varphi_k(a, b)}{\partial b_j}\right]_{b = a^0} \equiv \sum_{1}^{r}{}^{\tau} \psi_{\tau j}(a^0) \mathbin{.} \alpha_{\tau k}(a_1 \ldots a_r).
\]
Since now the determinant of the $\psi_{\tau j}(a^0)$ is finite and different from zero, and since the determinant of the $\alpha_{\tau k}(a)$ does not vanish identically, it evidently follows that the $r$ infinitesimal transformations:
\begin{gather*}
a_k' = a_k + \left[\frac{\partial \varphi_k(a, b)}{\partial b_j}\right]_{b = a^0} \delta \omega_j \range{k = 1 \ldots r} \\
{\scriptstyle (j = 1 \ldots r)}
\end{gather*}
are independent of one another.

\Folio{640}{Chapter 27}{lie-III-later}{\PrintNumber{640}{640}}
In quite a similar manner one arrives at the infinitesimal transformations of the \textit{second} parameter group.

If one makes in (6) the substitution $a_k = a_k^0$, there results $c_k = b_k$; one therefore obtains an infinitesimal transformation of the second parameter group if one replaces the $a_k$ by $a_k^0 + \delta \omega_k$. The infinitesimal transformation thus arising reads:
\hypertarget{lie-tg-III-en-Kap-27-Eq-8}{}
\begin{equation}\tag{8}
b_k' = b_k + \sum_{1}^{r}{}^{j} \left[\frac{\partial \varphi_k(a, b)}{\partial a_j}\right]_{a = a^0} \delta \omega_j \range{k = 1 \ldots r},
\end{equation}
where $b_k'$ is written in place of $c_k$. That it is the general infinitesimal transformation of the second parameter group could be recognized in a way analogous to the preceding, but this would be too cumbersome, since in Vol.~I we did not also specify the fundamental differential equations for the second parameter group. We therefore take another path which at the same time sheds light on the significance of the second parameter group.

If as usual we denote transformation (3) by $S_{(a)}$ and imagine the $a$, $b$ and $c$ subjected to equations (6), then $S_{(a)} S_{(b)} = S_{(c)}$, an equation which can evidently also be written:
\hypertarget{lie-tg-III-en-Kap-27-Eq-9}{}
\begin{equation}\tag{9}
S_{(b)}^{-1} S_{(a)}^{-1} = S_{(c)}^{-1}.
\end{equation}
Now in our case the family of the $\infty^r$ transformations $S_{(a)}^{-1}$ agrees with the family $S_{(a)}$, so $S_{(a)}^{-1}$ is only another form of the group $X_1 f \ldots X_r f$. But if we take this form of the group $X_1 f \ldots X_r f$ as the basis, it follows at once from equation (9) that the two parameter groups have exchanged their roles: what was hitherto the second is now the first, and conversely. In other words, \textit{the second parameter group of the group $S_{(a)}$ is at the same time the first parameter group of the group $S_{(a)}^{-1}$.}

If finally one considers that the group $X_1 f \ldots X_r f$ in the form $S_{(a)}^{-1}$ is represented by equations of the form:
\[
x_i = F_i(x_1' \ldots x_n';\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\]
and that here the $x_i$, considered as functions of the $a$, satisfy differential equations of the form:
\[
\frac{\partial x_i}{\partial a_k} = \sum_{1}^{r}{}^{j} \vartheta_{jk}(a)\, \xi_{ji}(x) \range{i = 1 \ldots n;\; k = 1 \ldots r}
\]
(see p.~555), and if one observes in addition that the determinant of the $\vartheta_{jk}$ possesses for $a = a^0$ a finite value different from zero, one sees at once that the considerations made in connection with the first parameter
\Folio{641}{Chapter 27}{lie-III-later}{\PrintNumber{641}{641}}group can be applied immediately to infinitesimal transformation (8), and that (8) actually represents the general infinitesimal transformation of the second parameter group.

The expressions found for the infinitesimal transformations of the two parameter groups have a conceptual meaning which we shall now develop also, since it is of significance for the practical calculation of these infinitesimal transformations.

The right-hand sides of equations (7) represent the parameters of a certain transformation of our group (3). It follows from the derivation of equations (7) that one obtains this transformation if one first executes transformation (3) and then the transformation $S_{(a^0 + \delta \omega)}$ likewise belonging to family (3), which evidently has the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-10}{}
\begin{equation}\tag{10}
x_i' = x_i + \sum_{1}^{r}{}^{k} \left[\frac{\partial f_i(x, a)}{\partial a_k}\right]_{a = a_0} \delta \omega_k \range{i = 1 \ldots n}
\end{equation}
Now equations (10), if one leaves $\delta \omega_1 \allowbreak{}\ldots \delta \omega_r$ arbitrary, represent the general infinitesimal transformation of group (3) (see Vol.~I, pp.~77~f.); on the other hand, equations (7) represent the general infinitesimal transformation of the first parameter group, so it follows that one can calculate this latter infinitesimal transformation as follows:

\textit{One first executes the general transformation $S_{(a)}$ of group (3), then its general infinitesimal transformation $\Sigma \lambda_k X_k f$, and calculates the transformation $S_{(a + \delta a)}$ infinitely close to transformation $S_{(a)}$ which arises in this manner. The expressions $\delta a_1 \allowbreak{}\ldots \delta a_r$ then represent the infinitely small increments which $a_1 \ldots a_r$ receive under the general infinitesimal transformation of the first parameter group.}

For the second parameter group the analogous rule follows:

\textit{One first executes the general infinitesimal transformation $\Sigma \lambda_k X_k f$ of group (3) and then the general finite transformation $S_{(a)}$ of this group and calculates the transformation $S_{(a + \delta a)}$ infinitely close to transformation $S_{(a)}$ which arises in this manner. The expressions $\delta a_1 \allowbreak{}\ldots \delta a_r$ are then the infinitely small increments which $a_1 \ldots a_r$ receive under the general infinitesimal transformation of the second parameter group.}

Of course all this is valid only under the assumption we made on p.~638, namely under the assumption
\Folio{642}{Chapter 27}{lie-III-later}{\PrintNumber{642}{642}}that the $\psi_{jk}(a)$ behave regularly in the neighbourhood of the parameters $a_1^0 \ldots a_r^0$ of the identity transformation, and that the determinant of the $\psi_{jk}(a^0)$ does not vanish. This assumption can, however, be replaced by another one much more convenient for practical applications. One need only require \textit{that the $f_i(x, a)$ behave regularly in the neighbourhood of $a_1^0 \ldots a_r^0$ and that equations (10), for arbitrary $\delta \omega_k$, represent a family of $\infty^{r-1}$ distinct infinitesimal transformations.}

Indeed, if the assumption repeated earlier is satisfied, then the requirements just indicated evidently are satisfied as well. Conversely, if these requirements are satisfied, then so is that assumption. For then by reason of differential equations (4) the identities:
\[
\left[\frac{\partial f_i(x, a)}{\partial a_k}\right]_{a = a^0} \equiv \sum_{1}^{r}{}^{j} \psi_{jk}(a^0)\, \xi_{ji}(x).
\]
hold. If one now substitutes in these for $x_1 \ldots x_n$ in succession $r$ distinct systems of values $x_1^{(\mu)} \allowbreak{}\ldots x_n^{(\mu)}$ ($\mu = 1 \ldots r$) in general position relative to one another, one obtains a system of equations which can be resolved with respect to the $\psi_{jk}(a^0)$ (see Vol.~I, p.~66, Proposition~5), and evidently finite values result for all $\psi_{jk}(a^0)$. That on the other hand the determinant of the $\psi_{jk}(a^0)$ does not vanish identically follows from the fact that among infinitesimal transformations (10) there are $r$ mutually independent ones.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{123}

We turn to the settlement of the problem posed on p.~637.

Since the $r^3$ constants $c_{iks}$ which are given to us satisfy equations (1), it is certain that in a suitable number of variables, say in the $n$ variables $x_1 \ldots x_n$, there exist $r$ independent infinitesimal transformations:
\[
X_k f = \sum_{1}^{n}{}^{i} \xi_{ki}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
which stand in pairwise relations of the form:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks}\, X_s f \range{i, k = 1 \ldots r}
\end{equation}
and thus generate an $r$-term group of composition $c_{iks}$. The finite equations of this group then read in canonical form:
\Folio{643}{Chapter 27}{lie-III-later}{\PrintNumber{643}{643}}
\hypertarget{lie-tg-III-en-Kap-27-Eq-11}{}
\begin{equation}\tag{11}
\left\{
\begin{gathered}
x_i' = x_i + \frac{t}{1} \sum_{k}^{1 \ldots r} \lambda_k \xi_{ki} + \frac{t^2}{1 \mathbin{.} 2} \sum_{kj}^{1 \ldots r} \lambda_k \lambda_j X_k \xi_{ji} + \cdots \\
{\scriptstyle (i = 1 \ldots n)}
\end{gathered}
\right.
\end{equation}
and according to Vol.~I, p.~255, we can use the expression:
\hypertarget{lie-tg-III-en-Kap-27-Eq-12}{}
\begin{equation}\tag{12}
t \sum_{1}^{r}{}^{k} \lambda_k X_k f = \sum_{1}^{r}{}^{k} e_k X_k f \qquad (\lambda_k t = e_k)
\end{equation}
outright as the symbol of the finite transformation represented by equations (11). However, in using this symbolism, to be consistent we must employ as the symbol of the general infinitesimal transformation of the group an expression of the form:
\[
\sum_{1}^{r}{}^{k} \delta \omega_k X_k f
\]
understanding by $\delta \omega_1 \allowbreak{}\ldots \delta \omega_r$ arbitrary infinitely small quantities.

Now although in truth we still know no infinitesimal transformations $X_1 f \ldots X_r f$ with the constitution assumed here, nevertheless with the aid of the rules given in the preceding paragraph we shall arrive at the calculation of the infinitesimal transformations of the two parameter groups which belong to group (11). With this the infinitesimal transformations of two $r$-term reciprocal simply transitive groups of composition $c_{iks}$ are found at the same time.

That the rules of the preceding paragraph are applicable to the present case is, according to p.~642, beyond doubt, for equations (11) behave regularly in the neighbourhood of the parameters $\lambda_1 = \cdots = \lambda_r = 0$ of the identity transformation, and in addition, when in (11) one chooses the parameters $\lambda_k$ infinitely small, say $= \delta \lambda_k$, one obtains a family:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} \delta \lambda_k\, \xi_{ki}(x_1 \ldots x_n) \range{i = 1 \ldots n}
\]
of infinitesimal transformations which, owing to the independence of $X_1 f \ldots X_r f$, consists of $\infty^{r-1}$ distinct transformations.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{124}

We seek first the infinitesimal transformations of the \textit{second} parameter group of group (11).

According to the rule given on p.~641 we find these infinitesimal
\Folio{644}{Chapter 27}{lie-III-later}{\PrintNumber{644}{644}}transformations as follows. We first execute the general infinitesimal transformation $\Sigma \delta \omega_k X_k f$ of group (11) and then its general finite transformation $\Sigma e_k X_k f$. By executing these two transformations in succession we must obtain a transformation of the form $\Sigma (e_k + \delta e_k) X_k f$, where $\delta e_1 \allowbreak{}\ldots \delta e_r$ are the infinitely small increments that $e_1 \ldots e_r$ receive under the general infinitesimal transformation of the second parameter group.

It is therefore a question of expressing $\delta e_1 \allowbreak{}\ldots \delta e_r$ in terms of $\delta \omega_1 \allowbreak{}\ldots \delta \omega_r$; but we succeed in this by a procedure which Lie already developed in 1878 in his Norwegian Archive.

We solve first the converse problem, that is, we express the $\delta \omega_k$ in terms of the $\delta e_k$. We put $e_k = \lambda_k t$ and define $\delta \lambda_k$ by the equation $t \delta \lambda_k = \delta e_k$; then this converse problem amounts to determining the infinitesimal transformation $\Sigma \delta \omega_k X_k f$ in such a way that by executing the two transformations $\Sigma \delta \omega_k X_k f$ and $t \Sigma \lambda_k X_k f$ in succession the transformation:
\[
t \Sigma (\lambda_k + \delta \lambda_k) X_k f
\]
arises.

To simplify the solution of this problem we introduce in place of the $x$ new variables $y_1 \ldots y_n$ which are so chosen that the expression $\Sigma \lambda_k X_k f$ receives the simple form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-13}{}
\begin{equation}\tag{13}
\sum \lambda_k X_k f = \frac{\partial f}{\partial y_n}
\end{equation}
This is always possible, and of course the new variables depend not only on the $x$ but also on $\lambda_1 \allowbreak{}\ldots \lambda_r$. We can therefore assume that $X_1 f \ldots X_r f$ take in the new variables the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-14}{}
\begin{equation}\tag{14}
X_k f = \sum_{1}^{n}{}^{i} \eta_{ki}(y_1 \ldots y_n) \frac{\partial f}{\partial y_i} \range{k = 1 \ldots r}
\end{equation}
where the $\eta_{ki}$ likewise depend on $\lambda_1 \allowbreak{}\ldots \lambda_r$.

In the new variables the transformation with the symbol $t \Sigma \lambda_k X_k f$ has the symbol:
\[
t \sum_{1}^{r}{}^{k} \lambda_k X_k f = t \frac{\partial f}{\partial y_n}
\]
(see Vol.~I, p.~255); its equations therefore read simply:
\hypertarget{lie-tg-III-en-Kap-27-Eq-15}{}
\begin{equation}\tag{15}
y_1' = y_1, \ldots, y_{n-1}' = y_{n-1},\quad y_n' = y_n + t.
\end{equation}
If we accordingly imagine first executing the infinitesimal transformation $\Sigma \delta \omega_k X_k f$ and then the finite transformation $t \Sigma \lambda_k X_k f$,
\Folio{645}{Chapter 27}{lie-III-later}{\PrintNumber{645}{645}}we find a transformation which written in the new variables has the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-16}{}
\begin{equation}\tag{16}
\left\{
\begin{gathered}
\begin{aligned}
y_n' &= y_n + t + \sum_{1}^{r}{}^{k} \delta \omega_k \eta_{kn}(y_1 \ldots y_{n-1},\, y_n) \\
y_i' &= y_i \phantom{{}+ t} + \sum_{1}^{r}{}^{k} \delta \omega_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n)
\end{aligned} \\
\range{i = 1 \ldots n - 1}
\end{gathered}
\right. .
\end{equation}

On the other hand, the transformation with the symbol:
\[
t \Sigma (\lambda_k + \delta \lambda_k) X_k f
\]
now receives the symbol:
\[
t \sum_{1}^{r}{}^{k} (\lambda_k + \delta \lambda_k) X_k f = t \frac{\partial f}{\partial y_n} + t \sum_{1}^{r}{}^{k} \delta \lambda_k X_k f,
\]
its equations are therefore determined by the simultaneous system:
\hypertarget{lie-tg-III-en-Kap-27-Eq-17}{}
\begin{equation}\tag{17}
\left\{
\begin{gathered}
\begin{aligned}
\frac{dy_n'}{dt} &= 1 + \sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{kn}(y_1' \ldots y_n') \\
\frac{dy_i'}{dt} &= \phantom{1 +{}} \sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1' \ldots y_n')
\end{aligned} \\
\range{i = 1 \ldots n - 1}
\end{gathered}
\right.
\end{equation}
with the initial conditions $y_\nu' = y_\nu$ for $t = 0$.

In integrating simultaneous system (17) we must take into account that $\delta \lambda_1 \allowbreak{}\ldots \delta \lambda_r$ are infinitely small quantities; hence we need take along merely the terms of first order in the $\delta \lambda$. If the $\delta \lambda$ were equal to zero, equations (15) would represent the integral equations of simultaneous system (17); if therefore we want the integral equations of this simultaneous system accurate through the terms of first order in the $\delta \lambda$, we must substitute on the right-hand sides of (17) for $y_1' \ldots y_n'$ the values (15) and then integrate from $0$ to $t$. The desired integral equations can in this way be represented in the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
\begin{aligned}
y_n' &= y_n + t + \sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{kn}(y_1 \ldots y_{n-1},\, y_n + t)\, dt \\
y_i' &= y_i \phantom{{}+ t} + \sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)\, dt
\end{aligned} \\
\range{i = 1 \ldots n - 1}
\end{gathered}
\right. .
\end{equation}

\Folio{646}{Chapter 27}{lie-III-later}{\PrintNumber{646}{646}}
The problem to be settled now amounts to demonstrating that the $\delta \omega_k$ can be determined as functions of $\delta \lambda_1 \allowbreak{}\ldots \delta \lambda_r$ and $t$ in such a way that the two transformations (16) and (18) coincide, hence that the equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-19}{}
\begin{equation}\tag{19}
\left\{
\begin{gathered}
\sum_{1}^{r}{}^{k} \delta \omega_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n) = \sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)\, dt \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
become identities. This demonstration is achieved quite easily, because in our case here it is possible to evaluate the integrals on the right-hand sides of (19).

To this end we try to find $r$ functions $\chi_1 \ldots \chi_r$ of $t$ and the $\delta \lambda$ which identically satisfy $n$ equations of the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-20}{}
\begin{equation}\tag{20}
\left\{
\begin{gathered}
\sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) = \sum_{1}^{r}{}^{k} \chi_k \eta_{ki}(y_1 \ldots y_n) \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
for once we have succeeded in this, we need only put:
\hypertarget{lie-tg-III-en-Kap-27-Eq-21}{}
\begin{equation}\tag{21}
\delta \omega_k = \int\limits_{0}^{t} \chi_k\, dt \range{k = 1 \ldots r}
\end{equation}
to satisfy equations (19) identically also.

Equations (20) evidently hold identically if and only if the $\chi_k$ satisfy equations:
\[
\sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1 \ldots y_n) = \sum_{1}^{r}{}^{k} \chi_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n - t)
\]
or, what comes to the same thing, the equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-22}{}
\begin{equation}\tag{22}
\frac{\partial}{\partial t} \sum_{1}^{r}{}^{k} \chi_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n - t) = 0 \range{i = 1 \ldots n}
\end{equation}
and the initial conditions $\chi_k = \delta \lambda_k$ for $t = 0$. Now, however, under the assumptions made:
\[
\left( \sum_{1}^{r}{}^{k} \lambda_k X_k f,\, X_j f \right) = \sum_{ks}^{1 \ldots r} \lambda_k c_{kjs} X_s f
\]
or owing to (13):
\[
\sum_{1}^{n}{}^{i} \frac{\partial \eta_{ji}(y_1 \ldots y_n)}{\partial y_n} \frac{\partial f}{\partial y_i} = \sum_{ks}^{1 \ldots r} \lambda_k c_{kjs} \sum_{1}^{n}{}^{i} \eta_{si}(y_1 \ldots y_n) \frac{\partial f}{\partial y_i},
\]
\Folio{647}{Chapter 27}{lie-III-later}{\PrintNumber{647}{647}}from which follows:
\hypertarget{lie-tg-III-en-Kap-27-Eq-23}{}
\begin{equation}\tag{23}
\left\{
\begin{gathered}
\frac{\partial \eta_{ji}(y_1 \ldots y_n)}{\partial y_n} = \sum_{ks}^{1 \ldots r} \lambda_k c_{kjs} \eta_{si}(y_1 \ldots y_n) \\
\range{j = 1 \ldots r;\; i = 1 \ldots n}.
\end{gathered}
\right.
\end{equation}
By virtue of these equations, (22) receives, upon carrying out the differentiation, the form:
\begin{gather*}
\sum_{1}^{r}{}^{k} \frac{\partial \chi_k}{\partial t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n - t) - \\
- \sum_{kjs}^{1 \ldots r} \chi_k \lambda_j c_{jks} \eta_{si}(y_1 \ldots y_{n-1},\, y_n - t) = 0
\end{gather*}
and finally these equations, owing to the independence of the infinitesimal transformations $X_1 f \ldots X_r f$, decompose into the following:
\hypertarget{lie-tg-III-en-Kap-27-Eq-24}{}
\begin{equation}\tag{24}
\frac{\partial \chi_k}{\partial t} = \sum_{1}^{r}{}^{j} \lambda_j \sum_{\mathrm{I}}^{r}{}^{s} c_{jsk} \chi_s \range{k = 1 \ldots r},
\end{equation}
which together with the initial conditions $\chi_k = \delta \lambda_k$ for $t = 0$ determine the functions $\chi_k$ completely.

The differential equations (24) are strongly reminiscent of the differential equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-25}{}
\begin{equation}\tag{25}
\frac{de_k'}{dt} + \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{jsk} e_s' = 0 \range{k = 1 \ldots r},
\end{equation}
which according to p.~273 of Vol.~I, together with the initial conditions $e_k' = e_k$ for $t = 0$, determine the finite equations of a certain linear homogeneous group, namely the finite equations of the adjoint group\EDNote{fn110}{647}{*)}{That the adjoint group appears here cannot be surprising; for if one introduces new variables into the general infinitesimal transformation $\Sigma e_k X_k f$ of the group $X_1 f \ldots X_r f$ by virtue of transformation (15) of this group, one necessarily obtains an infinitesimal transformation of the form $\Sigma e_k' X_k f$, where the relation between the $e_k'$ and the $e_k$ is determined by a transformation of the adjoint group (see Vol.~I, pp.~270 ff.).} which belongs to the $r$-term groups of composition $c_{iks}$. Indeed, differential equations (24) are transformed immediately into equations (25) if one replaces $t$ by $-t$ and $\chi_k$ by $e_k'$. Let us therefore assume that by integrating (25) we have found the finite equations of the adjoint group in the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-26}{}
\begin{equation}\tag{26}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, e_j \range{k = 1 \ldots r}
\end{equation}
\Folio{648}{Chapter 27}{lie-III-later}{\PrintNumber{648}{648}}--- this is, incidentally, the canonical form of these finite equations --- then the sought solutions of differential equations (24) read as follows:
\hypertarget{lie-tg-III-en-Kap-27-Eq-27}{}
\begin{equation}\tag{27}
\chi_k = \sum_{1}^{r}{}^{j} \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \delta \lambda_j \range{k = 1 \ldots r}.
\end{equation}
Upon substituting these values of $\chi_1 \ldots \chi_r$, equations (20) must turn into identities, so we have:
\hypertarget{lie-tg-III-en-Kap-27-Eq-20p}{}
\begin{equation}\tag{20'}
\left\{
\begin{gathered}
\begin{aligned}
&\sum_{1}^{r}{}^{k} \delta \lambda_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) \equiv \\
\equiv{}&\sum_{kj}^{1 \ldots r} \delta \lambda_j \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n)
\end{aligned} \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
for all values of the $\delta \lambda_k$, of the $y_i$ and of $t$. But on the other hand, according to (21) we obtain the equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-28}{}
\begin{equation}\tag{28}
\delta \omega_k = \sum_{1}^{r}{}^{j} \delta \lambda_j \int\limits_{0}^{t} \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, dt \range{k = 1 \ldots r}
\end{equation}
for determining the $\delta \omega_k$.

The functions $\varrho_{kj}(\lambda t)$ can be determined by executable operations. For since differential equations (25) are linear and homogeneous and have entirely constant coefficients, one can, as is well known, carry out their integration as soon as one has solved the algebraic equation:
\hypertarget{lie-tg-III-en-Kap-27-Eq-29}{}
\begin{equation}\tag{29}
\left|\,
\begin{gathered}
\varepsilon_{sk} \sigma + \sum_{1}^{r}{}^{j} c_{jsk} \lambda_j \\
{\scriptstyle (s,\, k = 1 \ldots r)}
\end{gathered}
\,\right| = 0
\end{equation}
where $\sigma$ is the unknown and where $\varepsilon_{sk}$ is, as usual, $= 0$ or $= 1$ according as $s$ and $k$ are unequal or equal. If we denote the mutually distinct roots of this equation by $\sigma_1 \allowbreak{}\ldots \sigma_m$, then as is well known the $\varrho_{kj}(\lambda t)$ become linear functions of the $m$ expressions:
\hypertarget{lie-tg-III-en-Kap-27-Eq-30}{}
\begin{equation}\tag{30}
e^{\sigma_1 t} \ldots e^{\sigma_m t}
\end{equation}
with coefficients which in turn are entire functions of $t$ and rational functions of the quantities $\lambda_1 \allowbreak{}\ldots \lambda_r$, $\sigma_1 \allowbreak{}\ldots \sigma_m$.

From this it follows further that the integrals in
\Folio{649}{Chapter 27}{lie-III-later}{\PrintNumber{649}{649}}equations (28) can also be evaluated. Indeed, evidently the integral:
\[
\int\limits_{0}^{t} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, dt
\]
becomes again a linear function of the $m$ expressions (30), with coefficients which are entire functions of $t$ and rational functions of $\lambda_1 \allowbreak{}\ldots \lambda_r$, $\sigma_1 \allowbreak{}\ldots \sigma_m$. If we consider further that this integral vanishes for $t = 0$ and that $\varrho_{kj}$ contains the quantities $t$ and $\lambda_1 \allowbreak{}\ldots \lambda_r$ only in the combinations $\lambda_1 t,\allowbreak{} \ldots,\allowbreak{} \lambda_r t$, we can write:
\hypertarget{lie-tg-III-en-Kap-27-Eq-31}{}
\begin{equation}\tag{31}
\int\limits_{0}^{t} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, dt = t \mathbin{.} \psi_{kj}(\lambda_1 t, \ldots, \lambda_r t),
\end{equation}
where the $\psi_{kj}(\lambda t)$ are functions of precisely the same constitution as the $\varrho_{kj}(\lambda t)$.

By using these formulas, there follow from identities (20') the following:
\hypertarget{lie-tg-III-en-Kap-27-Eq-20pp}{}
\begin{equation}\tag{20''}
\left\{
\begin{gathered}
\begin{aligned}
&\sum_{1}^{r}{}^{k} \delta \lambda_k \int\limits_{0}^{t} \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)\, dt \equiv \\
\equiv{}&\sum_{kj}^{1 \ldots r} t \delta \lambda_j \psi_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n)
\end{aligned} \\
\range{i = 1 \ldots n},
\end{gathered}
\right.
\end{equation}
which are likewise valid for all values of the $\delta \lambda_k$, of the $y_i$ and of $t$. But in addition, according to (28), we obtain:
\hypertarget{lie-tg-III-en-Kap-27-Eq-28p}{}
\begin{equation}\tag{28'}
\delta \omega_k = \sum_{1}^{r}{}^{j} t \delta \lambda_j \psi_{kj}(-\lambda_1 t, \ldots, -\lambda_r t) \range{k = 1 \ldots r}
\end{equation}
as the final representation of the $\delta \omega_k$.

Let us also mention at once here that $\varrho_{kj}(\lambda t)$ assumes for $t = 0$ the value $\varepsilon_{kj}$, which is immediately evident and from which it evidently follows that for $t = 0$ also $\psi_{kj}(\lambda t) = \varepsilon_{kj}$. This implies that the determinant of the $\psi_{kj}(\lambda t)$ does not vanish identically and possesses the value $1$ for $t = 0$.

Through the foregoing developments the following has been proved: if one first executes the infinitesimal transformation $\Sigma \delta \omega_k X_k f$, where the $\delta \omega_k$ are to be taken from (28'), and then finite transformation (15), there results transformation (18). If therefore we return to the original variables $x_1 \ldots x_n$
\Folio{650}{Chapter 27}{lie-III-later}{\PrintNumber{650}{650}}and set once again $\lambda_k t = e_k$ and $t \mathbin{.} \delta \lambda_k = \delta e_k$, we can also say:

\textit{If one first executes the infinitesimal transformation with the symbol:}
\[
\sum_{1}^{r}{}^{k} \delta \omega_k \mathbin{.} X_k f = \sum_{jk}^{1 \ldots r} \delta e_j \psi_{kj}(-e_1, \ldots, -e_r)\, X_k f
\]
\textit{and then the finite transformation with the symbol:}
\begin{equation}\tag{12}
\sum_{1}^{r}{}^{k} e_k X_k f,
\end{equation}
\textit{one obtains a transformation whose symbol has the form:}
\[
\sum_{1}^{r}{}^{k} (e_k + \delta e_k)\, X_k f.
\]

With regard to the form of the functions $\psi_{kj}$, the following is to be remarked. The quantities $\sigma_1 \allowbreak{}\ldots \sigma_m$ are algebraic functions of $\lambda_1 \allowbreak{}\ldots \lambda_r$, and indeed they are homogeneous of first order; accordingly $\sigma_1 t,\allowbreak{} \ldots,\allowbreak{} \sigma_m t$ contain the $\lambda$ and $t$ only in the combinations $\lambda_k t = e_k$ and become, if one expresses them in terms of $e_1 \ldots e_r$, the $m$ distinct roots of the equation:
\hypertarget{lie-tg-III-en-Kap-27-Eq-29p}{}
\begin{equation}\tag{29'}
\left|\,
\begin{gathered}
\varepsilon_{sk} \sigma' + \sum_{1}^{r}{}^{s} c_{jsk} e_j \\
{\scriptstyle (s,\, k = 1 \ldots r)}
\end{gathered}
\,\right| = 0.
\end{equation}
If therefore we put $\sigma_\mu t = \sigma_\mu'$, the $\psi_{kj}(e_1 \allowbreak{}\ldots e_r)$ become linear functions of the $m$ expressions:
\hypertarget{lie-tg-III-en-Kap-27-Eq-30p}{}
\begin{equation}\tag{30'}
e^{\sigma_1'} \ldots e^{\sigma_m'},
\end{equation}
with coefficients which in their turn are rational functions of $e_1 \ldots e_r$ and $\sigma_1' \allowbreak{}\ldots \sigma_m'$.

Now, however, we are also able to specify the infinitesimal transformations of the \textit{second} parameter group. For since the determinant of the $\psi_{kj}(\lambda t)$ does not vanish, the $r$ equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-28pp}{}
\begin{equation}\tag{28''}
\delta \omega_k = \sum_{1}^{r}{}^{j} \delta e_j \psi_{kj}(-e_1, \ldots, -e_r) \range{k = 1 \ldots r}
\end{equation}
can be resolved with respect to $\delta e_1 \allowbreak{}\ldots \delta e_r$. Thus for quite arbitrary $\delta \omega_k$ we can always calculate the transformation $\Sigma (e_k + \delta e_k) X_k f$ which arises from executing the two transformations $\Sigma \delta \omega_k X_k f$ and $\Sigma e_k X_k f$ in succession; the values of $\delta e_1 \allowbreak{}\ldots \delta e_r$ in question then represent, according to p.~644, the infinitely small increments which $e_1 \ldots e_r$
\Folio{651}{Chapter 27}{lie-III-later}{\PrintNumber{651}{651}}receive under the general infinitesimal transformation of the second parameter group.

In order to carry out the resolution of equations $(28'')$, we imagine $r^2$ functions $\alpha_{kj}(e_1 \allowbreak{}\ldots e_r)$ calculated from the $r^2$ equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-32}{}
\begin{equation}\tag{32}
\sum_{1}^{r}{}^{k} \alpha_{ks}(e_1 \ldots e_r) \psi_{kj}(e_1 \ldots e_r) = \varepsilon_{sj} \range{s,\, j = 1 \ldots r}
\end{equation}
In consequence of the constitution of the $\psi_{kj}$, these functions become rational functions of $e_1 \ldots e_r$, $\sigma_1' \allowbreak{}\ldots \sigma_m'$ and the quantities $(30')$; with their aid the resolutions of equations $(28'')$ can be represented in the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-33}{}
\begin{equation}\tag{33}
\delta e_s = \sum_{1}^{r}{}^{k} \delta\omega_k \alpha_{ks}(-e_1, \ldots, -e_r) \range{s = 1 \ldots r}
\end{equation}
and consequently:
\hypertarget{lie-tg-III-en-Kap-27-Eq-34}{}
\begin{equation}\tag{34}
B_k f = \sum_{1}^{r}{}^{s} \alpha_{ks}(-e_1, \ldots, -e_r) \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\end{equation}
are infinitesimal transformations of the \textit{second} parameter group. That these infinitesimal transformations are independent of one another is certain from the outset, but it follows also from the fact that the determinant of the $\psi_{kj}$, and hence also that of the $\alpha_{ks}$, does not vanish identically.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{125}

We shall now calculate the infinitesimal transformations of the \textit{first} parameter group of group (11). Here we can be somewhat briefer than with the \textit{second}.

We imagine the variables $y_1 \ldots y_n$ chosen as on p. 644, but now first execute the finite transformation:
\begin{equation}\tag{15}
y_1' = y_1, \ldots, y_{n-1}' = y_{n-1},\quad y_n' = y_n + t
\end{equation}
and then the infinitesimal one $\Sigma \delta\bar{\omega}_k X_k f$, so that we obtain the transformation:
\hypertarget{lie-tg-III-en-Kap-27-Eq-35}{}
\begin{equation}\tag{35}
\left\{
\begin{gathered}
\begin{aligned}
y_n' &= y_n + t + \sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \eta_{kn}(y_1 \ldots y_{n-1},\, y_n + t) \\
y_i' &= y_i \phantom{{} + t} + \sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t)
\end{aligned} \\
{\scriptstyle (i = 1 \ldots n - 1)}
\end{gathered}
\right.
\end{equation}
We shall try to choose the $\delta\bar{\omega}_k$ so that this transformation receives the symbol $t \Sigma (\lambda_k + \delta\lambda_k) X_k f$, hence form (18).

\Folio{652}{Chapter 27}{lie-III-later}{\PrintNumber{652}{652}}
To this end it is necessary to satisfy the equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-36}{}
\begin{equation}\tag{36}
\left\{
\begin{aligned}
&\sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) = {} \\
= {} &\sum_{1}^{r}{}^{k} \delta\lambda_k \int_{0}^{t} \eta_{ki}(y_1 \, \ldotp\;\ldotp \, y_{n-1},\, y_n + t)\, dt
\end{aligned}
\right.
\end{equation}
by suitably choosing the $\delta\bar{\omega}_k$.

To this end we recall identities $(20')$ and $(20'')$, by virtue of which equations (36) evidently receive the form:
\begin{align*}
&\sum_{kj}^{1 \ldots r} \delta\bar{\omega}_j \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n) = {} \\
= {} &\sum_{kj}^{1 \ldots r} t\, \delta\lambda_j \psi_{kj}(-\lambda_1 t_1, \ldots, -\lambda_r t)\, \eta_{ki}(y_1 \ldots y_n).
\end{align*}
Owing to the independence of the infinitesimal transformations $X_1 f \ldots X_r f$, there follows from this:
\hypertarget{lie-tg-III-en-Kap-27-Eq-37}{}
\begin{equation}\tag{37}
\left\{
\begin{gathered}
\sum_{1}^{r}{}^{j} \delta\bar{\omega}_j \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t) = \sum_{1}^{r}{}^{j} t\, \delta\lambda_j \psi_{kj}(-\lambda_1 t, \ldots -\lambda_r t) \\
{\scriptstyle (k = 1 \ldots r)}.
\end{gathered}
\right.
\end{equation}
In order to resolve these equations with respect to the $\delta\bar{\omega}_j$, we remark that by resolving equations (26) one obtains:
\hypertarget{lie-tg-III-en-Kap-27-Eq-26p}{}
\begin{equation}\tag{26'}
e_k = \sum_{1}^{r}{}^{j} \varrho_{kj}(-\lambda_1 t, \ldots, -\lambda_r t)\, e_j' \range{k = 1 \ldots r};
\end{equation}
from this we conclude that the resolutions of equations (37) can be represented in the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-37p}{}
\begin{equation}\tag{37'}
\left\{
\begin{gathered}
\delta\bar{\omega}_k = \sum_{j\tau}^{1 \ldots r} t\, \delta\lambda_j \psi_{\tau j}(-\lambda_1 t, \ldots, -\lambda_r t)\, \varrho_{k\tau}(\lambda_1 t, \ldots, \lambda_r t) \\
{\scriptstyle (k = 1 \ldots r)}
\end{gathered}
\right. .
\end{equation}

With this the $\delta\bar{\omega}_k$ would be found, but let us at once derive yet another representation for them.

We differentiate equations (36) with respect to $t$, considering the $\delta\bar{\omega}_k$ as functions of $t$ and the $\delta\lambda_k$ as constants:
\Folio{653}{Chapter 27}{lie-III-later}{\PrintNumber{653}{653}}
\begin{align*}
&\sum_{1}^{r}{}^{k} \frac{\partial \delta\bar{\omega}_k}{\partial t}\, \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) + {} \\
+ {} &\sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \frac{\partial}{\partial t}\, \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t) = {} \\
= {} &\sum_{1}^{r}{}^{k} \delta\lambda_k\, \eta_{ki}(y_1 \ldots y_{n-1},\, y_n + t).
\end{align*}
If one expresses here the differential quotient of $\eta_{ki}$ by virtue of (23), one obtains equations which immediately decompose into the following:
\hypertarget{lie-tg-III-en-Kap-27-Eq-38}{}
\begin{equation}\tag{38}
\frac{\partial \delta\bar{\omega}_k}{\partial t} = \delta\lambda_k - \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{jsk}\, \delta\bar{\omega}_s \range{k = 1 \ldots r}.
\end{equation}
The $\delta\bar{\omega}_k$ are evidently completely determined by these differential equations together with the initial conditions $\delta\bar{\omega}_k = 0$ for $t = 0$.

The integration of differential equations (38) is very easily carried out. For if one differentiates with respect to $t$, there comes:
\[
\frac{\partial}{\partial t} \frac{\partial \delta\bar{\omega}_k}{\partial t} + \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{s} c_{jsk} \frac{\partial \delta\bar{\omega}_s}{\partial t} = 0 \range{k = 1 \, \ldotp\;\ldotp \, r},
\]
which are precisely differential equations (25); now since it follows from (38) that:
\[
\left[\frac{\partial \delta\omega_k}{\partial t}\right]_{t=0} = \delta\lambda_k,
\]
one has simply:
\[
\frac{\partial \delta\bar{\omega}_k}{\partial t} = \sum_{1}^{r}{}^{j} \varrho_{kj}(\lambda_1 t, \ldots, \lambda_r t)\, \delta\lambda_j
\]
and using (31):
\hypertarget{lie-tg-III-en-Kap-27-Eq-37pp}{}
\begin{equation}\tag{37''}
\delta\bar{\omega}_k = \sum_{1}^{r}{}^{j} t\, \delta\lambda_j \psi_{kj}(\lambda_1 t, \ldots, \lambda_r t),
\end{equation}
equations which correspond exactly to equations $(28')$ found earlier for the $\delta\omega_k$.

If we now return to the original variables $x_1 \ldots x_n$ and put once again $\lambda_k t = e_k$ and $t \delta\lambda_k = \delta e_k$, we can express all this thus:

\textit{If one first executes the finite transformation with the symbol:}
\Folio{654}{Chapter 27}{lie-III-later}{\PrintNumber{654}{654}}
\begin{equation}\tag{12}
\sum_{1}^{r}{}^{k} e_k X_k f
\end{equation}
\textit{and then the infinitesimal transformation with the symbol:}
\[
\sum_{1}^{r}{}^{k} \delta\bar{\omega}_k X_k f = \sum_{jk}^{1 \ldots r} \delta e_j \psi_{kj}(e_1 \ldots e_r)\, X_k f,
\]
\textit{one obtains a transformation which possesses the symbol:}
\[
\sum_{1}^{r}{}^{k} (e_k + \delta e_k)\, X_k f.
\]

According to p. 641, therefore, we obtain the infinitesimal transformations of the \textit{first} parameter group if we regard $\delta\bar{\omega}_1 \allowbreak{}\ldots \delta\bar{\omega}_r$ here as arbitrary infinitely small quantities
and express $\delta e_1 \allowbreak{}\ldots \delta e_r$ in terms of them. But that is easily done. For the resolutions of the equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-39}{}
\begin{equation}\tag{39}
\delta\bar{\omega}_k = \sum_{1}^{r}{}^{j} \delta e_j \psi_{kj}(e_1 \ldots e_r) \range{k = 1 \ldots r}
\end{equation}
evidently read:
\hypertarget{lie-tg-III-en-Kap-27-Eq-39p}{}
\begin{equation}\tag{39'}
\delta e_j = \sum_{1}^{r}{}^{k} \delta\bar{\omega}_k \alpha_{kj}(e_1 \ldots e_r) \range{j = 1 \ldots r}
\end{equation}
and consequently:
\hypertarget{lie-tg-III-en-Kap-27-Eq-40}{}
\begin{equation}\tag{40}
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \ldots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\end{equation}
are $r$ independent infinitesimal transformations of the \textit{first} parameter group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{126}

The desired infinitesimal transformations of the two parameter groups of group (11) have now been found. Now to be sure it is certain from the outset that both these parameter groups possess composition $c_{iks}$; it is, however, advisable to make that visible by determining how the $(A_i A_k)$ are composed linearly from the $A_s f$ and the $(B_i B_k)$ from the $B_s f$. That can be achieved as follows:

If we denote the general transformation $\Sigma e_k X_k f$ of group (11) by $S_{(e)}$, then as was shown above we can obtain every transformation $S_{(e + \delta e)}$ infinitely close to $S_{(e)}$ by first executing $S_{(e)}$ and then the infinitesimal transformation:
\Folio{655}{Chapter 27}{lie-III-later}{\PrintNumber{655}{655}}\[
\sum_{jk}^{1 \ldots r} \delta e_j \psi_{kj}(e)\, X_k f.
\]
According to pp. 554 f. this amounts to the $x_i'$ in the equations:
\[
x_i' = x_i + \sum_{1}^{r}{}^{k} e_k \xi_{ki}(x) + \cdots \range{i = 1 \ldots n}
\]
of the transformation $S_{(e)}$ satisfying the differential equations:
\[
\frac{\partial x_i'}{\partial e_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(e)\, \xi_{ji}(x').
\]
But owing to (32) these differential equations can also be written thus:
\[
\xi_{ki}(x') = \sum_{1}^{r}{}^{j} \alpha_{kj}(e) \frac{\partial x_i'}{\partial e_j};
\]
now since $X_1 f \ldots X_r f$, according to our assumption, stand in the relations:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks}\, X_s f
\]
it follows from this according to p. 582 that $A_1 f \ldots A_r f$ satisfy equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-41}{}
\begin{equation}\tag{41}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks}\, A_s f \range{i,\, k = 1 \ldots r}
\end{equation}
identically.

If one adds to this the immediately evident fact that as soon as one introduces $-e_1, \ldots, -e_r$ in place of $e_1 \ldots e_r$ as new variables, $A_k f$ is transformed into $-B_k f$, one recognizes that $B_1 f \ldots B_r f$, in their turn, stand in the relations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-42}{}
\begin{equation}\tag{42}
(B_i B_k) = \sum_{1}^{r}{}^{s} c_{kis}\, B_s f.
\end{equation}

Finally, let us recall once more that our two parameter groups are reciprocal simply transitive groups, and hence that equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-43}{}
\begin{equation}\tag{43}
(A_i B_k) = 0 \range{i,\, k = 1 \ldots r}
\end{equation}
hold identically. At the same time it may be mentioned that we have found their infinitesimal transformations precisely in the form that on p. 379 of Vol. I we assumed for the infinitesimal transformations of any two arbitrary reciprocal simply transitive groups.

\par\Needspace{5\baselineskip}
\Folio{656}{Chapter 27}{lie-III-later}{\PrintNumber{656}{656}}
\LiePar{lie-tg-III-en}{127}

We now know, therefore, the infinitesimal transformations of the two parameter groups which belong to group (11) on p. 643. In determining these infinitesimal transformations we assumed only that the infinitesimal transformations $X_1 f \ldots X_r f$ of group (11) stand in the relations:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks}\, X_s f \range{i,\, k = 1 \ldots r}
\end{equation}
and that group (11) possesses the canonical form. On the other hand, we by no means assumed that $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ with that constitution were given to us, but rested only on the proposition proved earlier that whenever the $c_{iks}$ satisfy equations (1), there exist $r$ such infinitesimal transformations $X_1 f \ldots X_r f$.

Now the expressions we have found for the infinitesimal transformations of our two parameter groups are evidently entirely independent of the particular form of the infinitesimal transformations $X_1 f \ldots X_r f$, for they are completely determined by the values of the constants $c_{iks}$. Consequently we see that in general every $r$-term group of form (11), whose infinitesimal transformations $X_1 f \ldots X_r f$ stand in relations (2), has the groups we found as parameter groups. This implies that our present developments at the same time contain a new proof of Proposition 1 on pp. 414 f. of Vol. I; only they naturally accomplish much more, since in addition they teach one how to find the infinitesimal transformations both of the \textit{first} parameter group mentioned in this proposition and of the \textit{second}.

Since the two parameter groups found by us belong to an $r$-term group which possesses the canonical form, we shall designate them as \terminology{canonical parameter groups}\deutsch{kanonische Parametergruppen}. In this sense, admittedly, to every $r$-term group there belong infinitely many pairs of canonical parameter groups, namely as many as the group possesses canonical forms. But since from one canonical form of an $r$-term group each other is obtained by a linear homogeneous transformation of the parameters of the group (see pp. 608 f.), it is clear that from a given pair of canonical parameter groups of an $r$-term group every other pair can be derived by subjecting in the two given parameter groups
\Folio{657}{Chapter 27}{lie-III-later}{\PrintNumber{657}{657}}the variables $e_1 \ldots e_r$ to a linear homogeneous transformation.

Now from what was said above it follows that every pair of canonical parameter groups of an $r$-term group is at the same time a pair of canonical parameter groups for every other $r$-term group of the composition concerned. This implies that the canonical parameter groups of every $r$-term group have an existence entirely independent of the particular form of this group and that they depend only on the composition of the group concerned. We can therefore also say:

\textit{To every composition which an $r$-term group can have belong infinitely many pairs of canonical parameter groups. If one knows such a pair, one finds all others by transforming the variables of the two known canonical parameter groups linearly and homogeneously in the most general manner.}

The infinitely many pairs of canonical parameter groups which appear here correspond to the infinitely many distinct analytic representations which exist for the composition of every $r$-term group. For according to Vol. I, pp. 289 f., the composition of an $r$-term group is determined by the constants $c_{iks}$ in relations (2), but in general there exist infinitely many distinct systems of $c_{iks}$ which determine the same composition. Our developments above now show that each of these systems of $c_{iks}$ furnishes a quite definite pair of canonical parameter groups. Moreover, evidently one obtains all pairs of canonical parameter groups which belong to a definite composition if one imagines the corresponding pair of canonical parameter groups set up for each individual system of $c_{iks}$ which represents the composition concerned.

We now summarize the results of the last paragraphs in

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{52} \emphasis{\textit{If one knows a system of $r^3$ constants $c_{iks}$ which satisfies the equations:}}
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} \{ c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s} \} = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
\emphasis{\textit{and hence according to the third fundamental theorem}} (see p. 597) \emphasis{\textit{represents the composition of certain $r$-term groups,}}
\Folio{658}{Chapter 27}{lie-III-later}{\PrintNumber{658}{658}}\emphasis{\textit{then one need only solve an algebraic equation in order to be able to set up the infinitesimal transformations of two $r$-term reciprocal simply transitive groups of composition $c_{iks}$. If one chooses $r$ quantities $e_1 \ldots e_r$ as variables, the equation to be solved is obtained by setting the determinant}}
\[
\left|\,\begin{gathered}
\varepsilon_{ks} \sigma' + \sum_{j}^{1 \ldots r} c_{jks} e_j \\
{\scriptstyle (k, s = 1 \ldots r)}
\end{gathered}\,\right|
\]
\emphasis{\textit{equal to zero, where $\varepsilon_{ks}$ as usual is equal to 0 or 1 according as $k$ and $s$ are different from one another or equal. If one now denotes the mutually distinct roots of this equation by $\sigma_1' \allowbreak{}\ldots \sigma_m'$, the infinitesimal transformations of the first of the two desired simply transitive groups have the form:}}
\begin{equation}\tag{40}
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \ldots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r},
\end{equation}
\emphasis{\textit{where the $\alpha_{kj}(e)$ are certain rational functions of $e_1 \ldots e_r$, of $\sigma_1' \allowbreak{}\ldots \sigma_m'$ and of:}}
\[
e^{\sigma_1'} \ldots e^{\sigma_m'}
\]
\emphasis{\textit{on the other hand, the infinitesimal transformations of the reciprocal simply transitive group have the form:}}
\begin{equation}\tag{34}
B_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(-e_1, \ldots, -e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}.
\end{equation}
\emphasis{\textit{The two groups $A_1 f \ldots A_r f$ and $B_1 f \ldots B_r f$ are completely determined by the given system of $c_{iks}$ and form one of the pairs of canonical parameter groups belonging to composition $c_{iks}$.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{128}

Before applying our results to the determination of the transitive $r$-term groups of given composition, let us insert a further paragraph.

We already mentioned on p. 591 the first proof published by Lie for the second part of the second fundamental theorem, and remarked that this proof rested on certain considerations which were to be employed in the present chapter. What we had in mind were the considerations of \mbox{\Go{lie-tg-III-en-Par-124}{§~124}}, which --- according to our present
\Folio{659}{Chapter 27}{lie-III-later}{\PrintNumber{659}{659}}manner of expression --- lead to the determination of the infinitesimal transformations of the second parameter group. Even though these considerations are developed here in the first instance for other purposes than to form the basis for another proof of the second half of the second fundamental theorem, it can only be useful if we show that they are also very well suited to this purpose. We shall therefore briefly reproduce the train of thought of that oldest proof which Lie gave for the proposition mentioned\EDNote{fn111}{659}{*)}{The following developments will show that Lie's proof, as we asserted on p. 591, is rigorous. It is to be remarked, however, that in the form Lie gave it at the time, it presents some difficulties for understanding, because the notation leaves something to be desired in transparency. A small oversight also occurs: namely at one place (Archiv for Math. og Naturv. Vol. III, p. 98) the order of two transformations executed in succession is exchanged, but this oversight has no influence whatsoever on the rigour of the proof itself.}.

Let us imagine in $n$ variables $x_1 \ldots x_n$ any $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ to be given which stand in the relations:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
To prove now that under this assumption the family of transformations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-44}{}
\begin{equation}\tag{44}
\left\{
\begin{gathered}
x_i' = x_i + \sum_{k}^{1 \ldots r} c_k \xi_{ki}(x) + \genfrac{}{}{0pt}{}{1}{1 \mathbin{.} 2} \sum_{kj}^{1 \ldots r} e_k e_j X_k \xi_{ji} + \cdots \\
\range{i = 1 \ldots n}
\end{gathered}
\right.
\end{equation}
forms a group, we proceed as follows\EDNote{fn112}{659}{**)}{Of course we apply here throughout the notation with which we are now familiar, and in particular therefore use the expression $\Sigma e_k X_k f$ as symbol for transformation (44), for this symbol evidently remains applicable in the case where the family of transformations (44) does not form a group.}:

We first show that if one executes first the infinitesimal transformation $\Sigma \delta \omega_k X_k f$ and then the transformation $\Sigma e_k X_k f$, one obtains a transformation with the symbol $\Sigma (e_k + \delta e_k) X_k f$, where the $\delta e_k$ can be calculated. The proof of this takes exactly the same shape as in \mbox{\Go{lie-tg-III-en-Par-124}{§~124}}, for although we assumed then that it was known that family (44) forms a group, in \mbox{\Go{lie-tg-III-en-Par-124}{§~124}} we made no use whatsoever of this knowledge of ours.

If we allow ourselves to calculate with the symbols $\Sigma e_k X_k f$ etc. in the same way
\Folio{660}{Chapter 27}{lie-III-later}{\PrintNumber{660}{660}}as the theory of substitutions calculates with the symbols $S, T \ldots$ of individual substitutions, we can express our result by the symbolic equation:
\hypertarget{lie-tg-III-en-Kap-27-Eq-45}{}
\begin{equation}\tag{45}
\sum \delta \omega_k X_k f \mathbin{.} \sum e_k X_k f = \sum (e_k + \delta e_k) X_k f
\end{equation}
where the $\delta e_k$ are to be calculated from the $\delta \omega_k$ with the aid of the equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-46}{}
\begin{equation}\tag{46}
\delta e_j = \sum_{1}^{r}{}^{k} \delta \omega_k \alpha_{kj}(-e_1, \ldots, -e_r) \range{j = 1 \ldots r}
\end{equation}
(see p. 651).

If we put $\delta \omega_k = -\lambda_k \delta t$, where the $\lambda_k$ are finite quantities, and consider that the two infinitesimal transformations $\Sigma \delta \omega_k X_k f$ and $-\Sigma \delta \omega_k X_k f$ are inverse to one another, it follows that equation (45) can be put in the form:
\hypertarget{lie-tg-III-en-Kap-27-Eq-45p}{}
\begin{equation}\tag{45'}
\sum \lambda_k \delta t\, X_k f \mathbin{.} \sum (e_k + \delta e_k) X_k f = \sum e_k X_k f
\end{equation}
where the relation between the $\delta e_k$ and the $\lambda_k \delta t$ is determined by equations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-46p}{}
\begin{equation}\tag{46'}
\delta e_j = -\delta t \sum_{1}^{r}{}^{k} \lambda_k \alpha_{kj}(-e_1, \ldots, -e_r) \range{j = 1 \ldots r}
\end{equation}
If finally we recall that the family of the $\infty^1$ transformations $\Sigma \lambda_k t X_k f$ with the arbitrary parameter $t$ forms a one-term group, so that the equation:
\[
\sum \lambda_k t X_k f \mathbin{.} \sum \lambda_k \delta t\, X_k f = \sum \lambda_k (t + \delta t) X_k f
\]
holds, we recognize that from $(45')$ the equation:
\hypertarget{lie-tg-III-en-Kap-27-Eq-47}{}
\begin{equation}\tag{47}
\sum \lambda_k (t + \delta t) X_k f \mathbin{.} \sum (e_k + \delta e_k) X_k f = \sum \lambda_k t X_k f \mathbin{.} \sum e_k X_k f
\end{equation}
follows.

We now regard equations $(46')$ as a simultaneous system and imagine $e_1 \ldots e_r$ determined from them as functions of $t$, say with the aid of the initial conditions $e_k = e_k^0$ for $t = 0$; let the result be:
\hypertarget{lie-tg-III-en-Kap-27-Eq-48}{}
\begin{equation}\tag{48}
e_k = \vartheta_k(\lambda_1 t, \ldots, \lambda_r t;\; e_1^0 \ldots e_r^0) \range{k = 1 \ldots r}.
\end{equation}
If we substitute these values of the $e_k$ into the transformation:
\hypertarget{lie-tg-III-en-Kap-27-Eq-49}{}
\begin{equation}\tag{49}
\sum \lambda_k t X_k f \mathbin{.} \sum e_k X_k f
\end{equation}
the latter, as equation (47) shows, becomes independent of $t$; we can therefore, without changing transformation (49), assign to $t$ the value zero, and thus obtain the equation:
\Folio{661}{Chapter 27}{lie-III-later}{\PrintNumber{661}{661}}
\hypertarget{lie-tg-III-en-Kap-27-Eq-50}{}
\begin{equation}\tag{50}
\sum \lambda_k t X_k f \mathbin{.} \sum e_k X_k f = \sum e_k^0 X_k f,
\end{equation}
for the transformation $\Sigma \lambda_k t X_k f$ coincides for $t = 0$ with the identity transformation.

Equation (50) is identically satisfied by substitution (48). But now equations (48) can also be resolved with respect to $e_1^0 \ldots e_r^0$, and indeed their resolutions read simply:
\hypertarget{lie-tg-III-en-Kap-27-Eq-48p}{}
\begin{equation}\tag{48'}
e_k^0 = \vartheta_k(-\lambda_1 t, \ldots, -\lambda_r t;\; e_1, \ldots, e_r) \range{k = 1 \ldots r}
\end{equation}
(see Vol. I, pp. 82 f.); accordingly equation (50) also becomes an identity when one substitutes on the right for $e_1^0 \ldots e_r^0$ their values following from $(48')$. Since all this holds for quite arbitrary choices of the $\lambda_k t$ and of the $e_k$, it is hereby proved that two arbitrary transformations of family (44) executed in succession always yield a transformation belonging to this family again, hence that family (44) forms a group under the assumptions made.

The preceding proof of the second part of the fundamental theorem dates, as has been said, from the year 1878. It is distinguished by operating only with the canonical form of the group $X_1 f \ldots X_r f$. However different it may appear from the proof provided in Vol. I, it is nevertheless easy to see that at bottom the two proofs are quite closely related. For the proof in Vol. I rests --- so we can express it now --- on the formation of $r$ independent infinitesimal transformations which generate a simply transitive group of composition $c_{iks}$, but our present proof likewise rests on the formation of $r$ such infinitesimal transformations, only here they are infinitesimal transformations of a quite special constitution, namely those of the second canonical parameter group of group (44).

Finally, we shall also mention that our present proof is immediately applicable to the case where the $r$ infinitesimal transformations $X_1 f \ldots X_r f$, which stand in the relations:
\begin{equation}\tag{2}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
are not independent of one another. For the considerations of \mbox{\Go{lie-tg-III-en-Par-124}{§~124}} remain valid in all essential respects for this case too, and only very few changes of form are required. From this it follows that one can also use the proof just given
\Folio{662}{Chapter 27}{lie-III-later}{\PrintNumber{662}{662}}to justify in a new manner the agreement between the two definitions of meroedric isomorphism of finite continuous groups (see Vol. I, Chaps. 17 and 21).

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{129}

We now turn to the settlement of the actual problem of our chapter. Thus let us imagine $r^3$ constants $c_{iks}$ to be given which satisfy the equations:
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau j s} + c_{kj\tau} c_{\tau i s} + c_{ji\tau} c_{\tau k s}) = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
and seek all $r$-term transitive groups of composition $c_{iks}$.

Following §\mbox{\Go{lie-tg-III-en-Par-124}{§~124}} and 125, we first determine the infinitesimal transformations of two $r$-term reciprocal simply transitive groups of composition $c_{iks}$. For this, as we know, only the solution of an algebraic equation is necessary; we can therefore assume the infinitesimal transformations of these two groups as known and assume that those of the first have the form:
\begin{equation}\tag{40}
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \ldots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\end{equation}
while those of the second possess the form:
\begin{equation}\tag{34}
B_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(-e_1, \ldots, -e_r) \frac{\partial f}{\partial e_j}. \range{k = 1 \ldots r}
\end{equation}

Now if we wish to have a representative for every type of $r$-term transitive groups of composition $c_{iks}$, then as follows from Chap.~22 of Vol. I it is only necessary that we can solve the following problem: \textit{given $m$ independent infinitesimal transformations:}
\[
C_\mu f = \sum_{1}^{r}{}^{k} h_{\mu k} B_k f \range{\mu = 1 \ldots m}
\]
\textit{of any $m$-term subgroup of the group $B_1 f \ldots B_r f$, the invariants of this subgroup are sought, hence in other words any $r - m$ independent solutions of the $m$-term complete system:}
\hypertarget{lie-tg-III-en-Kap-27-Eq-51}{}
\begin{equation}\tag{51}
C_1 f = 0, \ldots, C_m f = 0.
\end{equation}

\Folio{663}{Chapter 27}{lie-III-later}{\PrintNumber{663}{663}}
For if $u_1(e) \allowbreak{}\ldots u_{r-m}(e)$ are any $r - m$ independent solutions of this complete system, the $r(r - m)$ expressions $A_k u_\nu$ are functions of $u_1 \ldots u_{r-m}$ alone, and the $r$ infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-27-Eq-52}{}
\begin{equation}\tag{52}
\left\{
\begin{gathered}
\sum_{1}^{r-m}{}^{\nu} A_k u_\nu \frac{\partial f}{\partial u_\nu} = \sum_{1}^{r-m}{}^{\nu} \omega_{k\nu}(u_1 \ldots u_{r-m}) \frac{\partial f}{\partial u_\nu} = U_k f \\
\range{k = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
generate in the $r - m$ variables $u_1 \ldots u_{r-m}$ a transitive group which, if it is $r$-term, possesses the given composition $c_{iks}$ (see Vol. I, Theorem 78, p. 439). In addition (loc. cit., Theorem 79, p. 443), through suitable choice of the subgroup $C_1 f \ldots C_m f$ one can always achieve that group (52) becomes similar to any arbitrary $r$-term transitive group of composition $c_{iks}$. Since now determining the infinitesimal transformations of all subgroups of the group $B_1 f \ldots B_r f$ requires only algebraic operations (loc. cit., Theorem~33, p. 210), it is clear that we can immediately specify the infinitesimal transformations of every $r$-term transitive group of composition $c_{iks}$ as soon as we succeed in solving the problem stated above for every arbitrary subgroup $C_1 f \ldots C_m f$ of group (34).

The solution of the problem in question is extremely simple.

For since the infinitesimal transformations (40) and (34), which are known to us, generate two reciprocal simply transitive groups, according to \mbox{\Go{lie-tg-III-en-Thm-51}{Theorem~51}}, p. 634, it is possible to set up the finite equations of each of these two groups in canonical form; for this purpose, besides algebraic operations and eliminations, only as many mutually independent quadratures are necessary as group (40) contains independent excellent infinitesimal transformations. We can therefore assume that the finite equations of each of the two groups (40) and (34) are known to us, and indeed in canonical form.

Then, however, according to pp. 624 f., we are immediately able to set up the finite equations of the subgroup $C_1 f \ldots C_m f$ of group (34), indeed likewise in canonical form; the invariants $u_1 \ldots u_{r-m}$ of this subgroup we then find in the known way by elimination. Finally, once these invariants have been found, we obtain the infinitesimal transformations of group (52) again by elimination.

But we need not content ourselves with the infinitesimal
\Folio{664}{Chapter 27}{lie-III-later}{\PrintNumber{664}{664}}transformations of this group; we can also specify its finite transformations.

Indeed, if:
\hypertarget{lie-tg-III-en-Kap-27-Eq-53}{}
\begin{equation}\tag{53}
e_k' = \mathfrak{A}_k(e_1 \mathinner{\ldotp\ldotp} e_r;\; \lambda_1 \ldots \lambda_r) \range{k = 1 \ldots r}
\end{equation}
are the finite equations of group (40), which according to the above we can assume to be known, then the $r - m$ expressions:
\[
u_1(e_1' \ldots e_r') \ldots u_{r-m}(e_1' \ldots e_r')
\]
must receive upon substitution (53) such a form that they can be expressed in terms of $u_1(e) \allowbreak{}\ldots u_{r-m}(e)$ and $\lambda_1 \allowbreak{}\ldots \lambda_r$ alone; hence by virtue of (53) relations of the form:
\[
u_\nu(e') = \Omega_\nu(u_1(e) \ldots u_{r-m}(e);\; \lambda_1 \ldots \lambda_r) \range{\nu = 1 \ldots r - m}
\]
must hold. If one imagines these relations set up, which in turn requires only eliminations, then evidently:
\hypertarget{lie-tg-III-en-Kap-27-Eq-54}{}
\begin{equation}\tag{54}
u_\nu' = \Omega_\nu(u_1 \ldots u_{r-m};\; \lambda_1 \ldots \lambda_r) \range{\nu = 1 \ldots r - m}
\end{equation}
are the finite equations of group (52), and indeed likewise in canonical form.

We can therefore now, taking into account the results of Chap.~22 of Vol. I, state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{53} \emphasis{\textit{If one knows a system of $r^3$ constants $c_{iks}$ which satisfies the equations:}}
\begin{equation}\tag{1}
\left\{
\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0 \\
\range{i, k, j, s = 1 \ldots r}
\end{gathered}
\right.
\end{equation}
\emphasis{\textit{and hence represents a possible composition of an $r$-term group, one can always set up by so-called executable operations the infinitesimal transformations and also the finite equations of all $r$-term transitive groups of composition $c_{iks}$; the executable operations necessary for this are firstly certain algebraic operations, secondly certain eliminations and thirdly as many mutually independent quadratures as an $r$-term group of composition $c_{iks}$ contains independent excellent infinitesimal transformations. In particular, one can always arrange to obtain for each type of $r$-term groups of composition $c_{iks}$ one and only one group as representative}}
\Folio{665}{Chapter 28}{lie-III-later}{\PrintNumber{665}{665}}\emphasis{\textit{and to obtain the finite equations of each such representative in canonical form.}}

In \mbox{\Go{lie-tg-III-en-Kap-29}{Chapter~29}} we shall see that the quadratures mentioned in \mbox{\Go{lie-tg-III-en-Thm-53}{Theorem~53}} can be dispensed with as soon as one is content with setting up the infinitesimal transformations of the groups sought.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{28}{General Considerations on the Composition of $r$-Term Groups.}{Chapter 28. General Considerations on the Composition of r-Term Groups.}

The starting point of \emphasis{Lie's} general investigations of finite continuous groups was the problem of integrating a linear homogeneous partial differential equation of the first order which admits known infinitesimal transformations. \emphasis{Lie} reduced this problem to the special case where there hold between the known infinitesimal transformations relations of the form:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f. \range{i, k = 1 \ldots r}
\]
The concept of the finite continuous group was thus given, and it was now a matter in particular of establishing how the knowledge of such infinitesimal transformations as leave a given linear partial differential equation invariant and at the same time generate a finite continuous group can be made use of for the integration of this differential equation. It emerged that the investigation of the applicability of the known infinitesimal transformations was a purely algebraic problem, and that accordingly the difficulty of the integrations still necessary could be determined by mere algebraic operations. Since the algebraic operations concerned depend only on the constants $c_{iks}$ in the relations $(X_i X_k) = \sum c_{iks} X_s f$, the concept of the composition of a finite continuous group was given thereby also.

Indeed, every problem of integration in which a finite continuous group occurs could be reduced to the integration of a series of auxiliary equations whose orders depended only on the composition of the group concerned. \emphasis{Lie} was therefore necessarily led to consider finite continuous
\Folio{666}{Chapter 28}{lie-III-later}{\PrintNumber{666}{666}}groups detached from their particular form, investigating only their composition, hence adopting the standpoint that equally composed groups are not regarded as essentially different. On the other hand, however, he also treated very early the problem of determining all groups of given composition, and settled this problem as early as 1876 for the groups of contact transformations\EDNote{fn113}{666}{*)}{Norwegisches Archiv Vol.~I in the 2nd paper on transformation groups. One sees from this that \emphasis{Lie} was already at that time concerned with both problems, that of determining all compositions of $r$-term groups and that of determining all $r$-term groups of given composition. Only later did \emphasis{Cayley} point out the corresponding problems in the theory of substitution groups; it seems to us, however, that with much more right one can designate \emphasis{Galois} and \emphasis{C. Jordan} as the originators of these problems of the theory of substitutions.}.

In \emphasis{Lie's} earliest investigations of the transformation groups of the plane and of space, too, the concept of composition and the concept of the adjoint group derived from it played a very great role. When in the year 1874 \emphasis{Lie} first determined all finite groups of point transformations and of contact transformations of a plane, he reached the goal mainly by constantly applying a series of propositions on the composition of groups and on the adjoint group, and thus rising step by step from the two-, three- and four-term groups to groups with more and more parameters. Since, however, operating with the adjoint group presents considerable difficulties for exposition, inasmuch as it necessitates a constant alternation between different spaces, \emphasis{Lie} in his papers gradually relegated this method more and more to the background, which was made possible for him particularly by the introduction of calculation with the series expansions of the infinitesimal transformations. Thus it comes about that in Vol.~III of the Norwegian Archive, in the determination of the finite continuous groups of the plane, only more or less distinct traces of that earlier method are found, and that in Vol.~16 of Math. Annalen even these traces have almost completely vanished. Nevertheless, \emphasis{Lie} still used that earlier method in many cases afterwards too, only it emerged very little in his publications.

It is not our intention to go into this method, but we shall communicate in the present chapter some of the propositions on composition which \emphasis{Lie} constantly used in his earliest investigations of group theory, and indeed in
\Folio{667}{Chapter 28}{lie-III-later}{\PrintNumber{667}{667}}connection with certain fundamental propositions on composition which date from the year 1882.

With a single exception indicated later, the present chapter contains only such propositions on composition as \emphasis{Lie} found already in 1883 or still earlier. The more recent investigations of composition undertaken by others are not taken into account here; we shall report on them in \mbox{\Go{lie-tg-III-en-Kap-29}{Chapter~29}}.

As regards the arrangement of the present chapter, the following is to be remarked. In §\mbox{\Go{lie-tg-III-en-Par-130}{§~130}} and 131 we recall briefly the adjoint group and the investigations in Vol. I of certain groups which we shall now call integrable groups. In §~132 we determine the compositions of all $r$-term simple groups whose largest subgroups have either $r - 1$, or $r - 2$, or $r - 3$ parameters. In §\mbox{\Go{lie-tg-III-en-Par-133}{§~133}} and 134 we develop some general propositions on subgroups of arbitrary groups. In \mbox{\Go{lie-tg-III-en-Par-135}{§~135}} we show that to every arbitrary group there belongs a series of compositions of simple groups, and in connection with this prove a general proposition which is of the most far-reaching significance for the theory of integration. Unfortunately we can enter only briefly into the so important relations between group theory and the integration of differential equations.

We then follow these general investigations by some of a more special character. Namely, in §\mbox{\Go{lie-tg-III-en-Par-136}{§~136}} and 137 we determine the compositions of all two-, three-, and four-term groups, and in \mbox{\Go{lie-tg-III-en-Par-138}{§~138}} the compositions of all nonintegrable five- and six-term groups.

After some remarks of varied content in \mbox{\Go{lie-tg-III-en-Par-139}{§~139}}, in \mbox{\Go{lie-tg-III-en-Par-140}{§~140}} we briefly discuss also the connection between higher complex numbers and group theory.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{130}

We defined and examined more closely the adjoint group of an $r$-term group in Chap.~16 of Vol. I. Let us now, however, come back to it once more and supplement the earlier considerations somewhat.

Let:
\hypertarget{lie-tg-III-en-Kap-28-Eq-1}{}
\begin{equation}\tag{1}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
be any form of the finite equations of an $r$-term group which consists of transformations inverse by pairs and is generated by the $r$
\Folio{668}{Chapter 28}{lie-III-later}{\PrintNumber{668}{668}}independent infinitesimal transformations $X_1 f \ldots X_r f$. By $S_{(a)}$ we understand, as usual, the general finite transformation of this group.

We imagine executing any transformation $S_{(\mathfrak{a})}$ of our group on the general transformation $S_{(a)}$ of the group. The transformation we receive in this way reads $S_{(\mathfrak{a})}^{-1} S_{(a)} S_{(\mathfrak{a})}$ and, under the assumptions made, again belongs to group (1); it can therefore take the form $S_{(a')}$, where the parameters $a_1' \ldots a_r'$ are certain functions:
\hypertarget{lie-tg-III-en-Kap-28-Eq-2}{}
\begin{equation}\tag{2}
a_k' = \omega_k(a_1 \ldots a_r;\; \mathfrak{a}_1 \ldots \mathfrak{a}_r) \range{k = 1 \ldots r}
\end{equation}
of the $a$ and the $\mathfrak{a}$. If we further execute on the transformation $S_{(a')}$ the transformation $S_{(\mathfrak{b})}$, we obtain the transformation $S_{(\mathfrak{b})}^{-1} S_{(a')} S_{(\mathfrak{b})}$, which can be put in the form $S_{(a'')}$, where the $a''$ evidently are determined by the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-3}{}
\begin{equation}\tag{3}
a_k'' = \omega_k(a_1' \ldots a_r';\; \mathfrak{b}_1 \ldots \mathfrak{b}_r) \range{k = 1 \ldots r}
\end{equation}
Now, however:
\begin{align*}
S_{(a'')} &= S_{(\mathfrak{b})}^{-1} S_{(a')} S_{(\mathfrak{b})} = S_{(\mathfrak{b})}^{-1} S_{(\mathfrak{a})}^{-1} S_{(a)} S_{(\mathfrak{a})} S_{(\mathfrak{b})} \\
          &= (S_{(\mathfrak{a})} S_{(\mathfrak{b})})^{-1} (S_{(a)} S_{(\mathfrak{a})} S_{(\mathfrak{b})})
\end{align*}
and on the other hand there holds an equation of the form $S_{(\mathfrak{a})} S_{(\mathfrak{b})} = S_{(\mathfrak{c})}$, in which the $\mathfrak{c}_k$ are expressed in the known manner:
\hypertarget{lie-tg-III-en-Kap-28-Eq-4}{}
\begin{equation}\tag{4}
\mathfrak{c}_k = \varphi_k(\mathfrak{a}_1 \ldots \mathfrak{a}_r;\; \mathfrak{b}_1 \ldots \mathfrak{b}_r) \range{k = 1 \ldots r}
\end{equation}
in terms of the $\mathfrak{a}$ and the $\mathfrak{b}$, consequently also:
\[
S_{(a'')} = S_{(\mathfrak{c})}^{-1} S_{(a)} S_{(\mathfrak{c})},
\]
hence it follows that between the $a_k$ and the $a_k''$ the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-5}{}
\begin{equation}\tag{5}
a_k'' = \omega_k(a_1 \ldots a_r;\; \mathfrak{c}_1 \ldots \mathfrak{c}_r) \range{k = 1 \ldots r}
\end{equation}
hold. Equations (5) are therefore a consequence of equations (2), (3) and (4).

From what has been said it follows that equations (2) with the $r$ parameters $\mathfrak{a}_1 \allowbreak{}\ldots \mathfrak{a}_r$ represent a group in the $r$ variables $a_1 \ldots a_r$. This group is evidently isomorphic with group (1); it indicates how the $\infty^r$ transformations of group (1) are interchanged with one another when one executes the general transformation of group (1) on the family of these $\infty^r$ transformations.

Since equations (1) of the group $X_1 f \ldots X_r f$ can receive an unlimited number of distinct forms (cf. p. 607), it is clear that there belong to the group $X_1 f \ldots X_r f$ an unlimited number of distinct groups (2). But all the groups (2) which one can form for the group $X_1 f \ldots X_r f$
\Folio{669}{Chapter 28}{lie-III-later}{\PrintNumber{669}{669}}are similar to one another, for one obtains from form (1) every other form of the finite equations of the group $X_1 f \ldots X_r f$ by introducing new parameters in place of the $a$, and group (1) is thereby turned into a group similar to it.

Among the groups (2) which belong to the $r$-term group $X_1 f \ldots X_r f$, one is specially distinguished, namely that which one obtains when one takes as a basis the finite equations of the group $X_1 f \ldots X_r f$ in their canonical form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-1p}{}
\begin{equation}\tag{1'}
x_i' = \mathfrak{f}_i(x_1 \ldots x_n;\; e_1 \ldots e_r) \range{i = 1 \ldots n}
\end{equation}
If the transition from the parameters $a_1 \ldots a_r$ to the canonical parameters $e_1 \ldots e_r$ is mediated by the equations:
\[
a_k = \mathfrak{A}_k(e_1 \ldots e_r) \range{k = 1 \ldots r}
\]
hence if:
\[
f_i\bigl(x_1 \ldots x_n;\; \mathfrak{A}_1(e) \ldots \mathfrak{A}_r(e)\bigr) \equiv \mathfrak{f}_i(x_1 \ldots x_n;\; e_1 \ldots e_r)
\]
(cf. pp. 610 f.), then group (2), which belongs to form $(1')$ of the finite equations of the group $X_1 f \ldots X_r f$, is represented by the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-2p}{}
\begin{equation}\tag{2'}
\mathfrak{A}_k(e_1' \ldots e_r') = \omega_k\bigl(\mathfrak{A}_1(e) \ldots \mathfrak{A}_r(e);\; \mathfrak{A}_1(\mathfrak{e}) \ldots \mathfrak{A}_r(\mathfrak{e})\bigr) \range{k = 1 \ldots r}
\end{equation}
understanding by the $\mathfrak{e}$ parameters.

Group $(2')$ is nothing other than the adjoint group of the group $X_1 f \ldots X_r f$, and indeed the adjoint group in canonical form.

Indeed, we arrived at the adjoint group of the group $X_1 f \ldots X_r f$ on pp. 270 ff. of Vol. I by introducing into the general infinitesimal transformation $\Sigma e_k X_k f$, by virtue of (1), the new variables $x_1' \ldots x_n'$. From the equation:
\hypertarget{lie-tg-III-en-Kap-28-Eq-6}{}
\begin{equation}\tag{6}
\sum_{1}^{r}{}^{k} e_k X_k f = \sum_{1}^{r}{}^{k} e_k' X_k' f,
\end{equation}
which we thus obtained, there followed certain relations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-7}{}
\begin{equation}\tag{7}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}(a_1 \ldots a_r)\, e_j \range{k = 1 \ldots r},
\end{equation}
which represented a group, precisely the adjoint group. Now since we can regard the expression $\Sigma e_k X_k f$ outright as the symbol of the finite transformation $(1')$ (loc. cit., p. 255), it is clear that the adjoint group (7) specifies how the family of the $\infty^{r}$ transformations $(1')$ is transformed when one executes transformation (1) upon it. But from this it evidently follows that the equations:
\Folio{670}{Chapter 28}{lie-III-later}{\PrintNumber{670}{670}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-7p}{}
\begin{equation}\tag{7'}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}\bigl(\mathfrak{A}_1(\mathfrak{e}) \ldots \mathfrak{A}_r(\mathfrak{e})\bigr)\, e_j \range{k = 1 \ldots r}
\end{equation}
represent group (2), which belongs to form $(1')$ of the finite equations of the group $X_1 f \ldots X_r f$, hence that equations $(2')$ can take form $(7')$. Finally, it is clear from the outset that $(7')$ represents the canonical form of the finite equations of the adjoint group; our assertion made above is thus fully proved.

We see, therefore, \textit{that to each form (1) of the finite equations of an $r$-term group there belongs a quite definite isomorphic group (2); all these groups (2) are similar to one another and among them the adjoint group of the group $X_1 f \ldots X_r f$ is contained.}

This introduction of the adjoint group has over the one chosen in Vol. I the advantage that it does not make the adjoint group appear as something entirely unique, but as a member, admittedly a specially distinguished one, of a chain of mutually similar groups. The adjoint group evidently plays precisely the same role among these groups as the two canonical parameter groups among all the pairs of parameter groups that belong to an $r$-term group (cf. pp. 656 f. and Vol. I, Chap. 21).

We shall now briefly expound once again the most important among the considerations which we connected with the adjoint group in Chap.~16 of Vol. I, in order to facilitate as much as possible the understanding of the subsequent paragraphs of the present chapter.

If the composition of the $r$-term group $X_1 f \ldots X_r f$ is determined by the relations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-8}{}
\begin{equation}\tag{8}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i,\, k = 1 \ldots r}
\end{equation}
then the adjoint group is generated by the infinitesimal transformations:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
which in turn stand in the relations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-9}{}
\begin{equation}\tag{9}
(E_i E_k) = \sum_{1}{}^{s} c_{iks} E_s f \range{i\;\; k = 1 \ldots r}
\end{equation}
\Folio{671}{Chapter 28}{lie-III-later}{\PrintNumber{671}{671}}If the group $X_1 f \ldots X_r f$ contains precisely $l$ independent excellent infinitesimal transformations, among the infinitesimal transformations $E_k f$ there are precisely $r - l$ mutually independent ones and the adjoint group is precisely $(r - l)$-term.

That the infinitesimal transformations $E_k f$ stand in relations (9) follows, as was already remarked in Vol. I on p. 295, from the fact that the $c_{iks}$ satisfy the known equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-10}{}
\begin{equation}\tag{10}
\left\{\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0 \\
{\scriptstyle (i,\, k,\, j,\, s = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
On the other hand, we now know that whenever the $r^3$ constants $c_{iks}$ satisfy equations (10), there exist $r$-term groups of composition $c_{iks}$. Consequently we can also disregard the group $X_1 f \ldots X_r f$ entirely and need only imagine any $r^3$ constants $c_{iks}$ to be given which satisfy (10); then the group $E_1 f \ldots E_r f$ is the adjoint group of every group of composition $c_{iks}$ and can therefore fittingly be designated as \textit{the adjoint group belonging to composition $c_{iks}$.}

One will always take this standpoint when it is a matter of investigating a group with regard to its composition alone, thus of determining its subgroups or solving similar problems. For if this investigation has been carried out for one group, it has at the same time been carried out for every equally composed group; one will therefore do well not to give preference to a single group, but to embrace all equally composed groups at once by making use of the concept of composition $c_{iks}$. To facilitate the presentation one will of course then too always speak of an $r$-term group $X_1 f \ldots X_r f$ whose infinitesimal transformations stand in relations (8), only by this group $X_1 f \ldots X_r f$ one must imagine no definite group in a definite space, but simply the $r$-term group of composition $c_{iks}$ insofar as this group possesses properties independent of its analytic representation as a transformation group in a definite space; in a word, by the group $X_1 f \ldots X_r f$ one must imagine the $r$-term group of operations\deutsch{Gruppe von Operationen} whose composition is determined by the given system of the $c_{iks}$.

Although the adjoint group which belongs to a given composition $c_{iks}$ of $r$-term groups is not always $r$-term,
\Folio{672}{Chapter 28}{lie-III-later}{\PrintNumber{672}{672}}its investigation nevertheless gives a complete picture of all essential properties of the composition in question. This rests on the fact that one can regard the infinitesimal transformations of the $r$-term group of composition $c_{iks}$ as individuals which are interchanged with one another by the adjoint group. We must now dwell somewhat on this conception, with which we already became acquainted on p. 287 of Vol. I, because at that time it was actually mentioned only in passing.

In the general infinitesimal transformation:
\[
e_1 X_1 f + \cdots + e_r X_r f
\]
of the $r$-term group $X_1 f \ldots X_r f$ of composition $c_{iks}$, we interpret the quantities $e_1 \ldots e_r$ as homogeneous point coordinates of an $(r - 1)$-times extended plane space $R_{r-1}$. Every infinitesimal transformation $\Sigma \lambda_k X_k f$ of our group is then represented in the $R_{r-1}$ by a quite definite point; conversely, every point of the $R_{r-1}$ is the image of a quite definite infinitesimal transformation of the group $X_1 f \ldots X_r f$, and two distinct points of the $R_{r-1}$ are the images of two independent infinitesimal transformations of the group.

But through the mapping just described we also obtain a mapping of the infinitesimal transformations of the adjoint group $E_1 f \ldots E_r f$ which belongs to composition $c_{iks}$. For every point $\lambda_1 : \cdots : \lambda_r$ of the $R_{r-1}$ represents at the same time the infinitesimal transformation $\Sigma \lambda_k X_k f$ of the $r$-term group $X_1 f \ldots X_r f$ and the infinitesimal transformation $\Sigma \lambda_k E_k f$ of the adjoint group, only two independent infinitesimal transformations of the adjoint group need not always correspond to two distinct points of the $R_{r-1}$.

In our mapping, the infinitesimal transformations of every $m$-term subgroup of the group $X_1 f \ldots X_r f$ are represented by an $(m - 1)$-times extended plane manifold $\mathsf{E}_{m-1}$ of the $R_{r-1}$; we can therefore regard $\mathsf{E}_{m-1}$ outright as the image of the $m$-term subgroup concerned. The $\mathsf{E}_{m-1}$ is then evidently at the same time the image of a certain subgroup of the adjoint group, only this subgroup need not also be $m$-term.

If we now imagine the space $R_{r-1}$ transformed by the finite transformations of the adjoint group $E_1 f \ldots E_r f$, then its points are interchanged with one another in precisely the same fashion as the $\infty^{r-1}$ infinitesimal transformations $\Sigma \lambda_k X_k f$ are interchanged with one another when one executes upon them the finite transformations
\Folio{673}{Chapter 28}{lie-III-later}{\PrintNumber{673}{673}}of the group $X_1 f \ldots X_r f$. From this several important conclusions can be drawn, whose justification we presumably need not carry out. They are the following.

A plane $(m - 1)$-times extended manifold $\mathsf{E}_{m-1}$ of the $R_{r-1}$ represents an $m$-term subgroup of the group $X_1 f \ldots X_r f$ if and only if it remains invariant under all the infinitesimal transformations of the adjoint group of which its points are the images. It follows in particular that every point of the $R_{r-1}$ remains invariant under the infinitesimal transformation of the adjoint group of which it is the image, a result which can also easily be proved analytically. Indeed, the expression:
\[
\sum_{k}^{1 \ldots r} e_k E_k f = \sum_{s}^{1 \, \ldotp\,\ldotp \; r} \left\{ \sum_{kj}^{1 \ldots r} c_{jks} e_j e_k \right\} \frac{\partial f}{\partial e_s}
\]
vanishes identically owing to the relations $c_{kjs} + c_{jks} = 0$\EDNote{fn114}{673}{*)}{Incidentally it follows from this that the adjoint group $E_1 f \ldots E_r f$, considered as a group of the $r$-times extended space $e_1 \ldots e_r$, is always intransitive.}; so the point $\lambda_1 : \cdots : \lambda_r$ really remains invariant under the infinitesimal transformation $\Sigma \lambda_k E_k f$.

If an $(m - 1)$-times extended plane manifold $\mathsf{E}_{m-1}$ is the image of an $m$-term subgroup $g_m$ of the $r$-term group $X_1 f \ldots X_r f$, then the $(m - 1)$-times extended plane manifolds into which $\mathsf{E}_{m-1}$ goes over under the finite transformations of the adjoint group represent all the $m$-term subgroups conjugate to $g_m$ within the group $X_1 f \ldots X_r f$. Taking into account what was said earlier, it follows therefore that an $(m - 1)$-times extended plane manifold of the $R_{r-1}$ represents an $m$-term invariant subgroup of the group $X_1 f \ldots X_r f$ whenever, but only when, it remains invariant under the adjoint group.

Since every infinitesimal transformation $\Sigma e_k X_k f$ is represented in the $R_{r-1}$ by a point, it is convenient to speak briefly of the point $\Sigma e_k X_k f$ and hence to regard the expression $\Sigma e_k X_k f$ according to need as the symbol of an infinitesimal transformation or as the symbol of the point $e_1 : \cdots : e_r$. If we now imagine executing on the point $\Sigma e_k X_k f$ the infinitesimal transformation $\Sigma \lambda_k E_k f$ of the adjoint group, it goes over into the infinitely close point:
\[
\sum_{k}^{1 \ldots r} e_k X_k f + \delta t \sum_{kjs}^{1 \ldots r} c_{kjs} e_k \lambda_j X_s f
\]
\Folio{674}{Chapter 28}{lie-III-later}{\PrintNumber{674}{674}}or in other words into the point:
\[
\sum_{1}^{r}{}^{k} e_k X_k f + \delta t \biggl( \sum_{1}^{r}{}^{k} e_k X_k f,\;\; \sum_{1}^{r}{}^{j} \lambda_j X_j f \biggr)
\]
(cf. Vol. I, p. 288). Let us make a further application of this remark.

Let:
\[
Y_\mu f = \sum_{1}^{r}{}^{k} h_{\mu k} X_k f \range{\mu = 1 \ldots m}
\]
or briefly $g_m$ be an $m$-term subgroup of the group $X_1 f : \ldotp\ldotp X_r f$
and let $\mathsf{E}_{m-1}$ be the image of $g_m$. Now if $g_m$ is to be contained in an $(m + 1)$-term subgroup of $X_1 f \ldots X_r f$, it is in any case necessary that under the subgroup of the adjoint group whose image is $\mathsf{E}_{m-1}$, an $m$-times extended plane manifold $\mathsf{E}_m$ passing through $\mathsf{E}_{m-1}$ remain invariant. But this necessary condition is also sufficient.

Indeed, let there exist a manifold $\mathsf{E}_m$ of that constitution and let $\Sigma \lambda_k X_k f = Zf$ be a point of $\mathsf{E}_m$ not lying on $\mathsf{E}_{m-1}$. Then the point:
\[
Zf + \delta t(ZY_\mu),
\]
into which the point $Zf$ goes over under the infinitesimal transformation $\Sigma h_{\mu j} E_j f$ of the adjoint group, likewise lies on $\mathsf{E}_m$, so there hold $m$ relations of the form:
\[
(ZY_\mu) = a_\mu Zf + \sum_{1}^{m}{}^{\nu} b_{\mu\nu} Y_\nu f \range{\mu = 1 \ldots m},
\]
where the $a$ and $b$ are constants, but this means that $Y_1 f \allowbreak{}\ldots Y_m f,\,\allowbreak{} Zf$ generate an $(m + 1)$-term subgroup of the group $X_1 f \ldots X_r f$. We therefore have

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{1} \textit{If $g_m$ is an $m$-term subgroup of the $r$-term group $X_1 f \ldots X_r f$ and $\mathsf{E}_{m-1}$ is the $(m - 1)$-times extended plane manifold by which $g_m$ is represented in the $(r - 1)$-times extended space of the $\infty^{r-1}$ infinitesimal transformations $\Sigma e_k X_k f$, then $g_m$ is contained in an $(m + 1)$-term subgroup of the group $X_1 f \ldots X_r f$ if and only if the subgroup of the adjoint group $E_1 f \ldots E_r f$ which is represented by $\mathsf{E}_{m-1}$ leaves invariant an $m$-times extended plane manifold passing through $\mathsf{E}_{m-1}$.}

We saw above that every plane manifold of the $R_{r-1}$ which remains invariant under the adjoint group represents an invariant subgroup
\Folio{675}{Chapter 28}{lie-III-later}{\PrintNumber{675}{675}}of the group $X_1 f \ldots X_r f$. But the curved manifolds which remain invariant under the adjoint group also have a conceptual significance. For every \textit{smallest} invariant manifold under the adjoint group is the image of a type of one-term subgroups or, what comes to the same thing, the image of a type of infinitesimal transformations of the group $X_1 f \ldots X_r f$ (cf. Vol.~I, pp.~282~ff.). By a \terminology{smallest invariant manifold}\deutsch{kleinste invariante Mannigfaltigkeit} we understand here (loc. cit., pp.~224~f.)
such an invariant manifold as is for each of its points in general position the smallest invariant manifold to which the point concerned belongs. We can therefore also define a smallest invariant manifold as such an invariant manifold whose points are transformed transitively by the adjoint group.

Especially important among the smallest invariant manifolds under the adjoint group are all those which lie isolated, hence which do not belong to any continuous family of invariant manifolds.

If $M$ is a smallest invariant manifold under the adjoint group, then on $M$ there may still lie invariant manifolds of lower dimension; this then means that the type of one-term groups represented by $M$ can degenerate. The simplest types of one-term groups are therefore those represented by such smallest invariant manifolds on which no invariant manifold of lower dimension lies. Among these types, however, those whose image manifolds lie isolated are evidently in turn the most important.

One sees from this that among all invariant manifolds under the adjoint group those that lie isolated and contain no invariant manifolds of lower dimension deserve attention in the first place. Indeed, we have already drawn benefit on various occasions from the consideration of manifolds of this kind. We recall in particular the determination of the largest projective groups in the plane, where the manifold of all infinitesimal projective transformations which are conjugate to the infinitesimal translations plays a very great role (see pp.~89~ff.). In Chap.~26 of Vol.~I too, almost everything rests on the consideration of this manifold\EDNote{fn115}{675}{*)}{In his publications of the year 1884, Lie used on many occasions the invariant manifolds under the adjoint group and repeatedly drew strong attention to them.}.

\Folio{676}{Chapter 28}{lie-III-later}{\PrintNumber{676}{676}}
The problem of finding all manifolds of the $R_{r-1}$ invariant under the adjoint group amounts to determining in the variables $e_1 \ldots e_r$ all systems of equations which remain invariant under the group $E_1 f \ldots E_r f$, $Ef$, understanding by $Ef$ the infinitesimal transformation:
\[
Ef = \sum_{1}^{r}{}^{k} e_k \frac{\partial f}{\partial e_k}.
\]
The solution of this problem in any event requires only executable operations, namely the solution of an algebraic equation and in addition certain eliminations (see Vol.~I, pp.~282~ff.). Of course it is of great interest to know methods which simplify the solution of this problem in each individual case, but we cannot enter into this point here, and confine ourselves to communicating a beautiful proposition which, admittedly, finds no application in what follows. We emphasize, however, that a series of analogous propositions can be set up.

We consider the case where the adjoint group transforms the space $R_{r-1}$ transitively. This case evidently occurs if and only if the group $E_1 f \ldots E_r f$, $Ef$ is transitive in the $r$ variables $e_1 \ldots e_r$, hence if in the matrix:
\hypertarget{lie-tg-III-en-Kap-28-Eq-11}{}
\begin{equation}\tag{11}
\begin{vmatrix}
\mathfrak{e}_{11} & \cdot & \mathfrak{e}_{1r} \\
\cdot & \cdot & \cdot \\
\mathfrak{e}_{r1} & \cdot & \mathfrak{e}_{rr} \\
e_1 & \cdot & e_r
\end{vmatrix}
\end{equation}
in which $\mathfrak{e}_{ks}$ denotes the expression:
\hypertarget{lie-tg-III-en-Kap-28-Eq-12}{}
\begin{equation}\tag{12}
\mathfrak{e}_{ks} = \sum_{1}^{r}{}^{j} c_{jks} e_j \range{k, s = 1 \ldots r}
\end{equation}
the determinants of order $r$ do not all vanish.

It is easy to write the determinants of order $r$ of matrix (11) in a simple form; namely, if we put:
\[
\Delta = \Sigma \pm \mathfrak{e}_{11} \ldots \mathfrak{e}_{rr},
\]
we obtain besides $\Delta$ itself only the $r$ determinants:
\hypertarget{lie-tg-III-en-Kap-28-Eq-13}{}
\begin{equation}\tag{13}
\Delta_k = \sum_{1}^{r}{}^{s} e_s \frac{\partial \Delta}{\partial \mathfrak{e}_{ks}} \range{k = 1 \ldots r}.
\end{equation}
Now since according to p.~673 the expression $\Sigma e_k E_k f$ vanishes identically, and consequently the same holds of $\Delta$, under the assumptions made $\Delta_1 \allowbreak{}\ldots \Delta_r$ must not all vanish; hence:
\hypertarget{lie-tg-III-en-Kap-28-Eq-14}{}
\begin{equation}\tag{14}
\Delta_1 = 0, \ldots, \Delta_r = 0
\end{equation}
\Folio{677}{Chapter 28}{lie-III-later}{\PrintNumber{677}{677}}is a system of equations invariant under the group $E_1 f \ldots E_r f$, $Ef$ or, what comes to the same thing, a manifold of the space $R_{r-1}$ invariant under the adjoint group.

From (13) there results by multiplication by $\mathfrak{e}_{k\mu}$ and summation with respect to $k$:
\begin{align*}
\sum_{1}^{r}{}^{k} \mathfrak{e}_{k\mu} \Delta_k &= \sum_{1}^{r}{}^{s} e_s \sum_{1}^{r}{}^{k} \mathfrak{e}_{k\mu} \frac{\partial \Delta}{\partial \mathfrak{e}_{ks}} \\
&= e_\mu \Delta = 0,
\end{align*}
but on the other hand there is also:
\[
\sum_{1}^{r}{}^{k} \mathfrak{e}_{k\mu} e_k = 0
\]
and since under the assumptions made the minors of order $(r - 1)$ of $\Delta$ cannot all vanish, there follows:
\[
\Delta_1 : \Delta_2 : \cdots : \Delta_r = e_1 : e_2 : \cdots : e_r.
\]
Consequently each $\Delta_k$ is divisible by $e_k$ and we have:
\[
\Delta_k = e_k \mathbin{.} g(e_1 \ldots e_r) \range{k = 1 \ldots r},
\]
where $g$ is an entire function of the $(r - 1)$-th degree in $e_1 \ldots e_r$ independent of $k$.

Since the vanishing of all the $e$ has no geometrical meaning, the invariant system of equations (14) reduces simply to $g = 0$, so this equation represents a manifold of the $R_{r-1}$ invariant under the adjoint group. We can add that every other manifold of the $R_{r-1}$ invariant under the adjoint group necessarily lies wholly on the manifold $g = 0$.

Since the equation $g = 0$ remains invariant under the group $E_1 f \ldots E_r f$, $Ef$, and since the infinitesimal transformations $E_k f$ are linear and homogeneous, $r$ identities of the form:
\[
E_k g \equiv c_k \mathbin{.} g \range{k = 1 \ldots r}
\]
must hold, where the $c_k$ are constants. But from this it follows:
\[
\sum_{1}^{r}{}^{k} e_k E_k g \equiv 0 \equiv g \sum_{1}^{r}{}^{k} c_k c_k,
\]
which is possible only if all the $c_k$ vanish. Consequently it also follows that $g$ is an invariant of the adjoint group $E_1 f \ldots E_r f$. Since the $r$ equations $E_k f = 0$ have in our case only one solution in common, every other invariant of the adjoint group is evidently a function of $g$ alone. We thus have

\par\Needspace{4\baselineskip}
\Folio{678}{Chapter 28}{lie-III-later}{\PrintNumber{678}{678}}
\LieSatz{lie-tg-III-en}{28}{2}\EDNote{fn116}{678}{*)}{This proposition, due to Lie, is of more recent date, for it dates from the winter of 1892. Engel gave the proof of the invariance of $g$ its present simple form.} \textit{Let:}
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} = \sum_{s}^{1 \ldots r} \mathfrak{e}_{ks} \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
\textit{be the adjoint group of an $r$-term group of composition $c_{iks}$, further let:}
\[
Ef = \sum_{s}^{1 \ldots r} e_s \frac{\partial f}{\partial e_s},
\]
\textit{and finally let one set the determinant:}
\[
\Sigma \pm \mathfrak{e}_{11} \ldots \mathfrak{e}_{rr},
\]
\textit{which always vanishes identically, equal to $\Delta$. If then the $r$ remaining determinants of order $r$:}
\[
\Delta_k = \sum_{1}^{r}{}^{s} e_s \frac{\partial \Delta}{\partial \mathfrak{e}_{ks}} \range{k = 1 \ldots r}
\]
\textit{of the matrix:}
\begin{equation}\tag{11}
\begin{vmatrix}
\mathfrak{e}_{11} & \cdot & \mathfrak{e}_{1r} \\
\cdot & \cdot & \cdot \\
\mathfrak{e}_{r1} & \cdot & \mathfrak{e}_{rr} \\
e_1 & \cdot & e_r
\end{vmatrix}
\end{equation}
\textit{do not all vanish identically, then:}
\[
\frac{\Delta_1}{e_1} \equiv \frac{\Delta_2}{e_2} \equiv \cdots \equiv \frac{\Delta_r}{e_r}
\]
\textit{is equal to an entire function $g(e_1 \ldots e_r)$ of degree $(r - 1)$ in the $e$.
The equation $g = 0$ in this case is the only equation invariant under the group $E_1 f \ldots E_r f$, $Ef$; moreover the entire function $g$ is an invariant of the adjoint group $E_1 f \ldots E_r f$ and every other invariant of this group can be expressed in terms of $g$ alone.}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{131}

If $X_1 f \ldots X_r f$ or briefly $G_r$ is an $r$-term group, then all the $(X_i X_k)$ generate an invariant subgroup of the $G_r$ (see Vol.~I, p.~261, Proposition~6). We shall designate this invariant subgroup as the \terminology{derived group}\deutsch{derivirte oder abgeleitete Gruppe} of the $G_r$ or also briefly as its \textit{derivative}. Incidentally, we already used the expression derived group occasionally on p.~597 of Vol.~I.

\Folio{679}{Chapter 28}{lie-III-later}{\PrintNumber{679}{679}}
The derived group of the $G_r$ has in turn a derived group, which we designate as the \textit{second derived or deduced group} of the $G_r$. In contrast to this we also call the derived group of the $G_r$ its \textit{first} derived group. What is to be understood by the $m$-th derived group of a group is immediately clear after this.

Using the terminology introduced, Proposition~7 on p.~262 of Vol.~I can be stated briefly as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{3} \textit{The derived group of an invariant subgroup of an $r$-term group is always invariant in the $r$-term group.}

It is thus clear that all the derived groups of the $G_r$ $X_1 f \,\allowbreak{} \ldotp\;\ldotp \,\allowbreak{} X_r f$ are invariant in the $G_r$.

If the first derived group of an $r$-term group $G_r$ coincides with the $G_r$ itself, that is, as we wish to express it, if \textit{the $G_r$ is its own derived group}, then all the subsequent derived groups of the $G_r$ also coincide with it. One could transfer the expression perfect, used by Mr G.~Cantor in his theory of sets of points, to group theory and call such groups \textit{perfect}; we believe, however, that it is better to wait to see whether a more distinctive expression may be found.

If an $r$-term group $G_r$ is not its own derived group, let one imagine setting up in succession its first, its second, \ldots\ derived group. Since the number of terms of the $m$-th derived group is never greater than that of the $(m - 1)$-th, the case must occur at some point, say for the first time with the $q$-th derived group, that the $(q + 1)$-th derived group coincides with the $q$-th, and hence that the $q$-th derived group is its own derived group. But here two possibilities are still conceivable: namely, either the $q$-th derived group consists only of the identity transformation, so that the infinitesimal transformations of the $(q - 1)$-th derived group are interchangeable by pairs, or the $q$-th derived group still has a number of terms different from zero.

\textit{We shall}, for reasons to be discussed later, \textit{designate every $r$-term group whose derived group of some order consists solely of the identity transformation as integrable \deutsch{integrabel}, whereas every $r$-term group none of whose derived groups consists solely of the identity transformation we shall designate as nonintegrable}\EDNote{fn117}{679}{*)}{Lie introduced the \textit{concept} of integrable group in the Verh. d. Ges. d. W. zu Christiania 1874. He first made use of the concept of derived group in Vol.~8 of his Norwegian Archiv for Math., Christiania 1883.}. Then the following propositions hold:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{4} \textit{Every subgroup of an integrable group is likewise integrable.}

\par\Needspace{4\baselineskip}
\Folio{680}{Chapter 28}{lie-III-later}{\PrintNumber{680}{680}}
\LieSatz{lie-tg-III-en}{28}{5} \textit{If an $(r - m)$-term group is meroedrically isomorphic with an $r$-term integrable group, then it is itself integrable.}

The first of these two propositions requires no proof, and the proof of the second is obvious. For if $X_1 f \ldots X_r f$ is the $r$-term integrable group and:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
are the equations which determine its composition, then in the $(r - m)$-term meroedrically isomorphic group $r$ infinitesimal transformations $Y_1 f \ldots Y_r f$ can be chosen in such a way that among them there are precisely $r - m$ independent ones and that the relations:
\[
(Y_i Y_k) = \sum_{1}^{r}{}^{s} c_{iks} Y_s f \range{i, k = 1 \ldots r}
\]
hold. Since now the derived group of a certain order, say the $q$-th of the group $X_1 f \ldots X_r f$, consists solely of the identity transformation, evidently the $q$-th derived group of the group $Y_1 f \ldots Y_r f$ can also consist only of the identity transformation.

The name integrable group is indeed new, but the concept has already occurred to us earlier. In fact, we considered on pp.~265~ff. of Vol.~I a class of groups which coincides with the class of integrable groups. By applying our present terminology we can therefore state Proposition~12, p.~270 loc. cit., somewhat more briefly as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{6} \textit{The $r$-term group $X_1 f \ldots X_r f$ is integrable whenever, but only when, $r$ independent infinitesimal transformations $Y_1 f \ldots Y_r f$ can be chosen in it so that relations of the form:}
\hypertarget{lie-tg-III-en-Kap-28-Eq-15}{}
\begin{equation}\tag{15}
(Y_i Y_{i+k}) = \sum_{1}^{i+k-1}{}^{s} c_{i,\, i+k,\, s} Y_s f \range{i = 1 \ldots r - 1;\; k = 1 \ldots r - i}
\end{equation}
\textit{hold, so that $Y_1 f \ldots Y_i f$ in each case generate an $i$-term subgroup which is invariant in the $(i + 1)$-term group $Y_1 f \allowbreak{}\ldots Y_{i+1} f$.}

However, in Chap.~27 of Vol.~I we set up several other propositions concerning the groups of composition (15), which can now be stated much more conveniently. We mean Proposition~4 on p.~589 and Theorems~107 and 108 on pp.~595 and 597. It is worth formulating these propositions anew:

\par\Needspace{4\baselineskip}
\Folio{681}{Chapter 28}{lie-III-later}{\PrintNumber{681}{681}}
\LieSatz{lie-tg-III-en}{28}{7} \textit{Every integrable projective group of the $n$-times extended space leaves at rest at least one point, further a straight line passing through this point, a twice extended plane manifold passing through the straight line, \ldots finally an $(n - 1)$-times extended plane manifold passing through all these manifolds.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{8} \textit{Every $(r - m)$-term integrable subgroup of an $r$-term group is contained in at least one $(r - m + 1)$-term subgroup of the $r$-term group.}

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{9} \textit{An $r$-term group $X_1 f \ldots X_r f$ is integrable if and only if one can choose in it $r$ independent infinitesimal transformations $Y_1 f \ldots Y_r f$ so that relations of the form:}
\hypertarget{lie-tg-III-en-Kap-28-Eq-16}{}
\begin{equation}\tag{16}
(Y_i Y_{i+k}) = \sum_{1}^{i}{}^{s} c_{i,\, i+k,\, s} Y_s f \range{i = 1 \ldots r - 1;\; k = 1 \ldots r - i}
\end{equation}
\textit{hold, so that $Y_1 f \ldots Y_i f$ in each case generate an $i$-term subgroup which is invariant in the $r$-term group.}

Of course we have no intention of proving all these propositions once more; only to the proof of the second among them shall we devote a few words, in order to elucidate thereby the application of the adjoint group.

Let $X_1 f \allowbreak{}\ldots X_{r-m} f$ be the $(r - m)$-term integrable subgroup of the $G_r$ $X_1 f \ldots X_r f$ and let $\mathsf{E}_{r-m-1}$ be the $(r - m - 1)$-times extended plane manifold by which the group $X_1 f \allowbreak{}\ldots X_{r-m} f$ is represented in the $R_{r-1}$ of the $\infty^{r-1}$ infinitesimal transformations $\Sigma e_k X_k f$. Then the subgroup $E_1 f \allowbreak{}\ldots E_{r-m} f$ of the adjoint group of the $G_r$ leaves the manifold $\mathsf{E}_{r-m-1}$ invariant (cf. p. 673) and transforms the plane bundle of the $\infty^{m-1}$ $(r - m)$-times extended plane manifolds of the $R_{r-1}$ which pass through it by an isomorphic projective group $g$. Now the group $X_1 f \allowbreak{}\ldots X_{r-m} f$ is integrable, the group $E_1 f \allowbreak{}\ldots E_{r-m} f$ isomorphic with it is likewise integrable according to Proposition 5, so $g$ too is integrable and according to Proposition 7 leaves at rest at least one $(r - m)$-times extended plane manifold through $\mathsf{E}_{r-m-1}$. But from this it follows according to Proposition 1, p. 674, that the group $X_1 f \allowbreak{}\ldots X_{r-m} f$ is really contained in an $(r - m + 1)$-term subgroup of the $G_r$. Proposition 8 is thus proved.

We mention further that Proposition 8 comprises Theorem 106 on p. 593 of Vol. I as a special case, for all one-term and also all two-term groups are evidently integrable.

Finally, let us set up another proposition which in Vol. I
\Folio{682}{Chapter 28}{lie-III-later}{\PrintNumber{682}{682}}was not formulated separately, although it follows immediately from the developments of Chap.~27 there. It reads thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{10} \textit{Every invariant $(r - m)$-term subgroup of an $r$-term integrable group is contained in at least one $(r - m + 1)$-term invariant subgroup of the $r$-term group.}

The proof is very simple. For if $\mathsf{E}_{r-m-1}$ has the same meaning as above, then $\mathsf{E}_{r-m-1}$ remains invariant under the adjoint group $E_1 f \ldots E_r f$ of the $r$-term group (see p. 673), and the $\infty^{m-1}$ $(r - m)$-times extended plane manifolds passing through $\mathsf{E}_{r-m-1}$ are transformed under the adjoint group by an isomorphic projective group, which is evidently integrable and hence leaves at least one of them invariant; each such invariant manifold then represents an $(r - m + 1)$-term invariant subgroup of the $r$-term group.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{132}

In the course of our investigations we have encountered groups several times which turned out to be simple (see Vol. I, p. 560, Theorem 97; Vol. II, pp. 521 f.; Vol. III, p. 357, Theorem 29). We shall now assemble the different classes of simple groups to which we have been led in this way\EDNote{fn118}{682}{*)}{Lie has long since drawn attention to the existence of these four classes of simple groups (see Math. Ann. Vol. 25, p. 130 (1885); Norw. Archiv Vol. X, p. 413 (1885); Leipz. Ber. 1889, p. 325.}.

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{54} \emphasis{\textit{The simple groups that have occurred to us hitherto fall into four classes; each of these four classes embraces infinitely many distinct compositions of simple groups, and indeed the manifold of the distinct compositions contained in such a class is of the same cardinality as the manifold of the positive integers.}}

\emphasis{\textit{Every simple group belonging to the}} \textbf{first} \emphasis{\textit{class is equally composed with the general projective group of a definite space; if this space is $n$-times extended, the group is $n(n + 2)$-term, where $n$ can be any positive integer.}}

\emphasis{\textit{To the}} \textbf{second} \emphasis{\textit{class belongs every group which is equally composed with the largest continuous projective group of a nondegenerate linear complex in a space of odd}}
\Folio{683}{Chapter 28}{lie-III-later}{\PrintNumber{683}{683}}\emphasis{\textit{dimension. If this space is $(2n - 1)$-times extended, the group in question has $n(2n + 1)$ parameters, where $n$ can likewise be any positive integer.}}

\emphasis{\textit{If a simple group belongs to the}} \textbf{third} \emphasis{\textit{class, it is equally composed with the largest continuous projective group which leaves invariant a nondegenerate manifold of second degree in a space of odd dimension. If this space is $(2n - 1)$-times extended, the number of terms of the group has the value $n(2n - 1)$, where $n$ can be any positive integer, excluding}}\EDNote{fn119}{683}{*)}{The value $n = 1$ need not be excluded, for according to our definition of simple groups (see Vol. I, p. 264) we must also designate every one-term group as simple. Admittedly the one-term group occupies a special position among the simple groups insofar as it contains an excellent infinitesimal transformation. One should, therefore, when setting up general propositions on simple groups, always explicitly emphasize whether or not they hold also for the one-term groups.} \emphasis{\textit{the value $n = 2$.}}

\emphasis{\textit{Finally, every simple group belonging to the}} \textbf{fourth} \emphasis{\textit{class is equally composed with the largest projective group which leaves invariant a nondegenerate manifold of second degree in a space of even dimension. If this space is $2n$-times extended, the group has $n(2n + 1)$ parameters, and here $n$ can again be any positive integer.}}

Among the groups enumerated in \mbox{\Go{lie-tg-III-en-Thm-54}{Theorem~54}} there are admittedly some which belong to two or even three of our four classes. For the first, second and fourth classes furnish for $n = 1$ three equally composed groups; likewise, the first and third classes furnish for $n = 3$ two groups of the same composition, and finally for $n = 2$ in the second and fourth classes one obtains two equally composed groups. But with this, as can be shown, all cases are exhausted in which a group can belong to two distinct ones of our four classes; one thus obtains nothing but different compositions of simple groups if one excludes from the second class the case $n = 1$, from the third the case $n = 3$ and from the fourth the cases $n = 1$ and $n = 2$.

Whether besides these four classes still other classes of simple groups exist, or whether there are any other simple groups at all, is a question we leave untouched at this point.
\Folio{684}{Chapter 28}{lie-III-later}{\PrintNumber{684}{684}}We shall content ourselves with assembling some propositions on those $r$-term simple groups whose largest subgroups contain either $r - 1$ or $r - 2$ or $r - 3$ parameters.

All these propositions are based on the following general

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{11} \textit{If an $r$-term simple group $G_r$ contains a subgroup with $r - q$ parameters, but none with more than $r - q$ parameters, then in a space of fewer than $q$ dimensions there is never an $r$-term group of point transformations equally composed with $G_r$. In a space of $q$ dimensions, however, there are always such groups, and all these groups are primitive.}

This proposition is really only a combination of earlier results. For if in a space of $m < q$ dimensions there were an $r$-term group of point transformations equally composed with $G_r$, then by Vol.~I, p.~206, Proposition 3, $G_r$ would have to contain a subgroup with at least $r - m$ parameters, which would contradict our assumption. That, on the other hand, there are in a space of $q$ dimensions $r$-term groups of point transformations equally composed with $G_r$ follows from Theorem 81 on pp.~446 f. of Vol.~I: since $G_r$ is simple, the $(r - q)$-term subgroup of $G_r$ can neither be invariant in $G_r$ itself nor contain a subgroup which is invariant in $G_r$. Finally, one can see that a group of point transformations equally composed with $G_r$ in $q$-times extended space cannot be imprimitive as follows. If it were imprimitive, the space in question would decompose into $\infty^{q-m}$ $m$-times extended manifolds $(0 < m < q)$ which would either all remain individually invariant or be permuted among themselves by a group equally composed with $G_r$. The second case is ruled out by the foregoing. In the first case, according to Vol.~I, p.~310, Proposition 8, the $\infty^{m}$ points of each invariant $m$-times extended manifold would be transformed by a group equally composed with $G_r$, so this case cannot occur either.

If, incidentally, one wishes to set up a group of point transformations equally composed with $G_r$ in a space of $q$ dimensions, one can proceed as follows. The $(r - q)$-term subgroup of $G_r$ is represented in the $R_{r-1}$ of the $\infty^{r-1}$ infinitesimal transformations of $G_r$ by a $(r - q - 1)$-times extended plane manifold $\mathsf{E}_{r-q-1}$. Since the subgroup is invariant in no larger subgroup of $G_r$ and since the adjoint
\Folio{685}{Chapter 28}{lie-III-later}{\PrintNumber{685}{685}}group of $G_r$ is an $r$-term group, $\mathsf{E}_{r-q-1}$ remains invariant only under the $(r - q)$-term subgroup of the adjoint group whose image it is. Accordingly, under the $\infty^{r}$ finite transformations of the adjoint group, $\mathsf{E}_{r-q-1}$ assumes precisely $\infty^{q}$ distinct positions (see Vol.~I, p.~482, Proposition 10), which are permuted among themselves by a group equally composed with $G_r$. If one introduces these $\infty^{q}$ positions as points in a $q$-times extended space, one obtains in this space the required group of point transformations equally composed with $G_r$. This method does indeed fail for $r = 1$.

If one knows all finite continuous primitive groups of point transformations in a space of $q$ dimensions, one can immediately give, by Proposition 11, the compositions of all $r$-term simple groups containing a subgroup with $r - q$ parameters but none with more. All that is needed is to select from the primitive groups in question those which are simple. Now we have determined all primitive groups on the straight line, in the plane and in ordinary space (see \mbox{\Go{lie-tg-III-en-S-6}{p.~6}}, \mbox{\Go{lie-tg-III-en-Thm-1}{Theorem~1}}; \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}, \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, and \mbox{\Go{lie-tg-III-en-S-139}{p.~139}}, \mbox{\Go{lie-tg-III-en-Thm-9}{Theorem~9}}), and among them only the following are simple: on the straight line, the one-term group of translations and the three-term general projective group; in the plane, the eight-term general projective group; and finally, in ordinary space, the fifteen-term general projective group, together with the conformal group and the projective group of a linear complex, which are both ten-term and, moreover, equally composed (see \mbox{\Go{lie-tg-III-en-S-140}{p.~140}}, \mbox{\Go{lie-tg-III-en-Thm-10}{Theorem~10}}).

On account of their great importance, we shall express these results in three different theorems\EDNote{fn120}{685}{*)}{Lie, Ges. d. Wiss. zu Christiania 1883; Math. Ann., Vol.~25, pp.~132--134 (1885).}:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{55} \gesperrt{\textit{If an $r$-term simple group contains a subgroup with $r - 1$ parameters, it is either one-term or three-term and equally composed with the general projective group on the straight line.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{56} \gesperrt{\textit{If an $r$-term simple group contains an $(r - 2)$-term subgroup but no $(r - 1)$-term subgroup, it is eight-term and equally composed with the general projective group of the plane.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{57} \gesperrt{\textit{If an $r$-term simple group contains a}}
\Folio{686}{Chapter 28}{lie-III-later}{\PrintNumber{686}{686}}\gesperrt{\textit{subgroup with $r - 3$ parameters but none with more than $r - 3$, it is either fifteen-term or ten-term; in the first case, it is equally composed with the general projective group of ordinary space and, in the second, with the conformal group of this space or, what amounts to the same thing, with the projective group of a nondegenerate linear complex in this space.}}

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{133}

The propositions developed in the preceding paragraph concerning $r$-term simple groups whose largest subgroups contain either $r - 1$ or $r - 2$ or $r - 3$ parameters are particular cases of certain propositions concerning arbitrary $r$-term groups of this nature. In deriving these general propositions, however, we must treat separately the case in which the largest subgroups of an $r$-term group are $(r - 1)$-term.

Let $G_r$ be an $r$-term group containing a non-invariant $(r - 1)$-term subgroup $G_{r-1}$; let $\mathsf{E}_{r-2}$ be the $(r - 2)$-times extended plane manifold by which $G_{r-1}$ is represented in the $R_{r-1}$ of the $\infty^{r-1}$ infinitesimal transformations of $G_r$. Under these assumptions $\mathsf{E}_{r-2}$ remains invariant only under those infinitesimal transformations of the adjoint group of $G_r$ which are represented by the points of $\mathsf{E}_{r-2}$; hence it assumes $\infty^{1}$ distinct positions under the adjoint group, and these $\infty^{1}$ positions are permuted among themselves by the adjoint group through a group $\gamma$ isomorphic to $G_r$.

As a group of a singly extended manifold, $\gamma$ can be at most three-term; consequently $G_r$ contains an $(r - q)$-term invariant subgroup $G_{r-q}$, where $q$ has one of the values $1, 2, 3$. If $\mathsf{E}_{r-q-1}$ is the image of this invariant $G_{r-q}$, all the infinitesimal transformations of the adjoint group which are represented by points of $\mathsf{E}_{r-q-1}$ leave every single one of the $\infty^{1}$ positions of $\mathsf{E}_{r-2}$ invariant. Thus $\mathsf{E}_{r-q-1}$ is contained in $\mathsf{E}_{r-2}$ and likewise in every one of the $\infty^{1}$ positions of $\mathsf{E}_{r-2}$; that is to say, the invariant subgroup $G_{r-q}$ of $G_r$ is the intersection of the $\infty^{1}$ $(r - 1)$-term subgroups of $G_r$ which are conjugate to $G_{r-1}$ within $G_r$.

Since $G_{r-1}$ was assumed not to be an invariant subgroup of $G_r$, it follows first that $q$ can never have the value $1$. If now $q = 2$, the invariant subgroup $G_{r-q}$ is represented in $R_{r-1}$ by
\Folio{687}{Chapter 28}{lie-III-later}{\PrintNumber{687}{687}}an $(r - 3)$-times extended plane manifold $\mathsf{E}_{r-3}$. Through $\mathsf{E}_{r-3}$ within $R_{r-1}$ there pass precisely $\infty^1$ $(r - 2)$-times extended plane manifolds which form a plane pencil and among which, of course, all the $\infty^1$ positions of $\mathsf{E}_{r-2}$ are contained. Since in our case precisely a two-term group transforms these $\infty^1$ positions under the adjoint group, the plane pencil of the $\infty^1$ $(r - 2)$-times extended manifolds passing through $\mathsf{E}_{r-3}$ is transformed by a two-term projective group. Hence (see \mbox{\Go{lie-tg-III-en-Thm-2}{Theorem~2}}, \mbox{\Go{lie-tg-III-en-S-17}{p.~17}}) one and only one manifold of the pencil remains at rest; in other words, the invariant subgroup $G_{r-2}$ of $G_r$ is contained in one and only one invariant $(r - 1)$-term subgroup of $G_r$. This invariant $(r - 1)$-term subgroup constitutes a limiting case of the $\infty^1$ subgroups conjugate to $G_{r-1}$.

We see from this that in the case $q = 2$ the composition of our $G_r$ is represented by equations of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-17}{}
\begin{equation}\tag{17}
\left\{\begin{gathered}
\begin{aligned}
(X_k Y_1) &= \sum_{1}^{r-2}{}^{s} a_{ks} X_s f \\
(X_k Y_2) &= \sum_{1}^{r-2}{}^{s} b_{ks} X_s f \\
(X_k X_j) &= \sum_{1}^{r-2}{}^{s} c_{kjs} X_s f \\
(Y_1 Y_2) &= \omega Y_2 f + \sum_{1}^{r-2}{}^{s} c_s X_s f
\end{aligned} \\
\range{k, j = 1 \ldots r - 2}
\end{gathered}\right.
\end{equation}
where $\omega$ is different from zero and can therefore be made $= 1$. The $\infty^1$ subgroups of $G_r$ conjugate to $G_{r-1}$ have the form: $X_1 f \allowbreak{}\ldots X_{r-2} f$, $Y_1 f + \lambda Y_2 f$, where $\lambda$ denotes a parameter; the $(r - 2)$-term invariant subgroup of $G_r$ is generated by $X_1 f \allowbreak{}\ldots X_{r-2} f$ and the $(r - 1)$-term invariant subgroup by: $X_1 f \allowbreak{}\ldots X_{r-2} f$, $Y_2 f$.

If, on the other hand, $q = 3$, the $\infty^1$ positions of $\mathsf{E}_{r-2}$ are transformed under the adjoint group by a three-term group equally composed with the general projective group on the straight line and isomorphic to $G_r$. Hence the composition of $G_r$, as one easily sees, is as follows:
\Folio{688}{Chapter 28}{lie-III-later}{\PrintNumber{688}{688}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-18}{}
\begin{equation}\tag{18}
\left\{\begin{gathered}
\begin{aligned}
(X_k Y_\mu) &= \sum_{1}^{r-3}{}^{s} a_{k\mu s} X_s f \\
(X_k X_j) &= \sum_{1}^{r-3}{}^{s} b_{kjs} X_s f \\
(Y_1 Y_2) &= Y_1 f + \sum_{1}^{r-3}{}^{s} a_s X_s f \\
(Y_1 Y_3) &= 2 Y_2 f + \sum_{1}^{r-3}{}^{s} b_s X_s f \\
(Y_2 Y_3) &= Y_3 f + \sum_{1}^{r}{}^{s} c_s X_s f
\end{aligned} \\
\range{k, j = 1 \ldots r - 3;\; \mu = 1, 2, 3}.
\end{gathered}\right.
\end{equation}

We now sum up all this in

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{58}\EDNote{fn121}{688}{*)}{Lie, Math. Ann., Vol.~25, p.~133, Proposition 18.} \gesperrt{\textit{If an $r$-term group $G_r$ contains a non-invariant $(r - 1)$-term subgroup $G_{r-1}$, then it contains $\infty^1$ subgroups conjugate to $G_{r-1}$, which under the adjoint group of $G_r$ are permuted among themselves either by a two-term or by a three-term group isomorphic to $G_r$. If the first of these two cases occurs, $G_{r-1}$ contains an $(r - 2)$-term invariant subgroup $G_{r-2}$, which is at the same time invariant in $G_r$ and is moreover contained in an invariant $(r - 1)$-term subgroup of $G_r$; the composition of $G_r$ is in this case represented by equations of the form (17), where one can put $\omega = 1$. If the second case occurs, $G_{r-1}$ contains an $(r - 3)$-term invariant subgroup $G_{r-3}$, which is at the same time invariant in $G_r$; the composition of $G_r$ is then represented by equations of the form (18).}}

We turn now to the investigation of $r$-term groups whose largest subgroups contain fewer than $r - 1$ parameters. In treating these groups we shall rely on the following general theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{59} \gesperrt{\textit{If an $r$-term group $G_r$ contains an $(r - m)$-term subgroup $G_{r-m}$ but no subgroup with}}
\Folio{689}{Chapter 28}{lie-III-later}{\PrintNumber{689}{689}}\gesperrt{\textit{more than $r - m$ parameters, and if $m > 1$, then there are in $G_r$ precisely $\infty^m$ distinct $(r - m)$-term subgroups which are conjugate to $G_{r-m}$ within $G_r$ and which under the adjoint group of $G_r$ are permuted among themselves by a group $\gamma$ isomorphic to $G_r$. If this group $\gamma$ is $q$-term, then $q > m$ and there is in $G_r$ an $(r - q)$-term invariant subgroup contained in $G_{r-m}$ and all the subgroups of $G_r$ conjugate to it. Moreover, it should be observed that $\gamma$ does indeed contain $(q - m)$-term subgroups, but none with more than $q - m$ parameters, from which it follows in particular that $\gamma$ transforms the $\infty^m$ subgroups of $G_r$ conjugate to $G_{r-m}$ primitively.}}

We prove this theorem as follows.

Under the assumptions made, $G_{r-m}$ is contained in no larger subgroup of $G_r$ and therefore cannot be invariant in any larger subgroup of $G_r$. Nor is $G_{r-m}$ invariant in $G_r$ itself, since then obviously every infinitesimal transformation of $G_r$ not contained in $G_{r-m}$ would, together with the infinitesimal transformations of $G_{r-m}$, generate an $(r - m + 1)$-term subgroup of $G_r$.

If now $\mathsf{E}_{r-m-1}$ is the $(r - m - 1)$-times extended plane manifold by which $G_{r-m}$ is represented in the $R_{r-1}$ of the $\infty^{r-1}$ infinitesimal transformations of $G_r$, then, owing to the nature of $G_{r-m}$, $\mathsf{E}_{r-m-1}$ remains invariant only under those infinitesimal transformations of the adjoint group of $G_r$ which correspond to the points of $\mathsf{E}_{r-m-1}$. Hence the adjoint group of $G_r$ contains precisely $m$ independent infinitesimal transformations which do not leave $\mathsf{E}_{r-m-1}$ invariant and from which no infinitesimal transformation can be linearly deduced that leaves $\mathsf{E}_{r-m-1}$ invariant. Accordingly (see Vol.~I, p.~482, Proposition 10) $\mathsf{E}_{r-m-1}$ assumes precisely $\infty^m$ distinct positions under the adjoint group of $G_r$. This means nothing other than that in $G_r$ there are precisely $\infty^m$ distinct $(r - m)$-term subgroups which are conjugate to $G_{r-m}$ within $G_r$.

The $\infty^m$ positions of $\mathsf{E}_{r-m-1}$, or, what amounts to the same thing, the $\infty^m$ subgroups of $G_r$ conjugate to $G_{r-m}$, are transformed under the adjoint group of $G_r$ by a group $\gamma$ isomorphic to $G_r$, whose number of terms may be $q$. Then there is necessarily in $G_r$ an $(r - q)$-term invariant subgroup $G_{r-q}$, to all of whose transformations the identity transformation corresponds as soon as $G_r$ and $\gamma$ are placed in
\Folio{690}{Chapter 28}{lie-III-later}{\PrintNumber{690}{690}}isomorphic correspondence (see Vol.~I, pp.~300 ff.). Hence if $\mathsf{E}_{r-q-1}$ is the image of $G_{r-q}$ in $R_{r-1}$, then every infinitesimal transformation of the adjoint group which is represented in $R_{r-1}$ by a point of $\mathsf{E}_{r-q-1}$ leaves every single one of the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ invariant. But from this, by the properties of $\mathsf{E}_{r-m-1}$ given above, it follows that $\mathsf{E}_{r-q-1}$ lies on $\mathsf{E}_{r-m-1}$; hence the invariant subgroup $G_{r-q}$ of $G_r$ is contained in $G_{r-m}$ and naturally also in every subgroup of $G_r$ conjugate to $G_{r-m}$. Moreover, since $G_{r-m}$ is not an invariant subgroup of $G_r$, we must have $r - q < r - m$, thus $q > m$.

That $\gamma$ contains $(q - m)$-term subgroups is manifest, for $\mathsf{E}_{r-m-1}$ remains invariant under the $(r - m)$-term subgroup $G_{r-m}$ of $G_r$, and to the subgroup $G_{r-m}$ there corresponds within $\gamma$ an $(q - m)$-term group isomorphic to $G_{r-m}$, since $G_{r-m}$ contains the invariant $(r - q)$-term subgroup $G_{r-q}$ which corresponds to the identity transformation when $G_r$ and $\gamma$ are placed in isomorphic correspondence (loc. cit., pp.~302 f.). From the developments in the place cited, it follows further that $\gamma$ cannot contain any subgroup with more than $q - m$ parameters, for if such a subgroup occurred one could immediately give a subgroup of $G_r$ containing more than $r - m$ parameters, which would be contrary to our assumption. Finally, it is now clear also that $\gamma$ permutes the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ primitively among themselves, for if it transformed the family of these $\infty^m$ positions imprimitively, it would certainly contain a subgroup with more than $q - m$ parameters.

\mbox{\Go{lie-tg-III-en-Thm-59}{Theorem~59}} is thereby proved completely.

If one wishes to determine the compositions of all $r$-term groups $G_r$ which contain an $(r - m)$-term subgroup $G_{r-m}$ but no subgroup with $r - m + 1$ or still more parameters $(m > 1)$, it is necessary, or at least advantageous, to know all finite continuous primitive groups of point transformations in $m$ variables whose largest subgroups contain precisely $m$ parameters fewer than the groups themselves. According to \mbox{\Go{lie-tg-III-en-Thm-59}{Theorem~59}}, the group $\gamma$ defined there is indeed always a primitive group of $m$-times extended space which has the very nature described above.

For the two cases $m = 2$ and $m = 3$ we are now in a position to know all primitive groups of the nature described. In the plane there is only one $r$-term primitive group which contains no $(r - 1)$-term subgroup, namely the
\Folio{691}{Chapter 28}{lie-III-later}{\PrintNumber{691}{691}}eight-term general projective group, while the six-term general linear group contains certain five-term subgroups and the five-term special linear group certain four-term subgroups (see \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}, \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, and \mbox{\Go{lie-tg-III-en-Kap-5}{Chap.~5}}). On the other hand, in ordinary triply extended space there are only three $r$-term primitive groups which contain no subgroups with more than $r - 3$ parameters, namely the fifteen-term general projective group, the ten-term conformal group and finally the projective group of a nondegenerate linear complex, equally composed with the latter (see \mbox{\Go{lie-tg-III-en-S-139}{p.~139}}, \mbox{\Go{lie-tg-III-en-Thm-9}{Theorem~9}}, Vol.~I, p.~569, and Vol.~II, p.~455). Accordingly, from Theorem 59 we immediately obtain the following two theorems\EDNote{fn122}{691}{*)}{\gesperrt{Lie}, Math. Ann., Vol.~25, p.~134, Theorems VI and VII.}:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{60} \gesperrt{\textit{If an $r$-term group $G_r$ contains an $(r - 2)$-term subgroup $G_{r-2}$ but no $(r - 1)$-term subgroup, then $r \geqq 8$, and there is in $G_{r-2}$ an $(r - 8)$-term subgroup which is invariant in $G_r$. The composition of $G_r$ is determined by relations of the form:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-19}{}
\begin{equation}\tag{19}
\left\{\begin{gathered}
\begin{aligned}
(Y_\mu Y_\nu) &= \sum_{1}^{r-8}{}^{\tau} a_{\mu\nu\tau} X_\tau f + \sum_{1}^{8}{}^{s} c_{\mu\nu s} Y_s f \\
(Y_\mu X_k) &= \sum_{1}^{r-8}{}^{\tau} b_{\mu k\tau} X_\tau f \\
(X_k X_j) &= \sum_{1}^{r-8}{}^{\tau} h_{kj\tau} X_\tau f
\end{aligned} \\
\range{\mu, \nu = 1 \ldots 8;\; k, j = 1 \ldots r - 8}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{where the $c_{\mu\nu s}$ are such that the equations:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-20}{}
\begin{equation}\tag{20}
(\mathfrak{Y}_\mu \mathfrak{Y}_\nu) = \sum_{1}^{8}{}^{s} c_{\mu\nu\tau} \mathfrak{Y}_\tau f \range{\mu, \nu = 1 \ldots 8}
\end{equation}
\gesperrt{\textit{represent the composition of the eight-term general projective group of the plane.}}

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{61} \gesperrt{\textit{If an $r$-term group $G_r$ contains an $(r - 3)$-term subgroup $G_{r-3}$ but no subgroup with more than $r - 3$ parameters, then $r$ is at least equal to $10$. But two cases may occur. Either $G_{r-3}$ contains an $(r - 10)$-term subgroup which in $G_r$ is}}
\Folio{692}{Chapter 28}{lie-III-later}{\PrintNumber{692}{692}}\gesperrt{\textit{invariant, or it contains an $(r - 15)$-term subgroup which is invariant in $G_r$. The second case can occur only if $r \geqq 15$ holds. In both cases the composition of $G_r$ is determined by relations of the form:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-21}{}
\begin{equation}\tag{21}
\left\{\begin{gathered}
\begin{aligned}
(Y_\mu Y_\nu) &= \sum_{1}^{r-n}{}^{\tau} a_{\mu\nu\tau} X_\tau f + \sum_{1}^{n}{}^{s} c_{\mu\nu s} Y_s f \\
(Y_\mu X_k) &= \sum_{1}^{r-n}{}^{\tau} b_{\mu k\tau} X_\tau f \\
(X_k X_j) &= \sum_{1}^{r-n}{}^{\tau} h_{kj\tau} X_\tau f
\end{aligned} \\
\range{\mu, \nu = 1 \ldots n;\; k, j = 1 \ldots r - n}
\end{gathered}\right.
\end{equation}
\gesperrt{\textit{and in the first case $n = 10$ and the equations:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-22}{}
\begin{equation}\tag{22}
(\mathfrak{Y}_\mu \mathfrak{Y}_\nu) = \sum_{1}^{n}{}^{s} c_{\mu\nu s} \mathfrak{Y}_s f \range{\mu, \nu = 1 \ldots n}
\end{equation}
\gesperrt{\textit{represent the composition of the ten-term projective group of a nondegenerate linear complex in ordinary space, whereas in the second case $n = 15$ and equations (22) represent the composition of the fifteen-term general projective group of ordinary space.}}

We shall insert here one more proposition which, although it has no direct connection with the propositions of this paragraph, has something in common with them insofar as it concerns an invariant subgroup of an $r$-term group. The proposition is as follows\EDNote{fn123}{692}{*)}{\gesperrt{Lie} first published it in Vol.~X of his Norwegian journal, on pp.~86 ff. The method of proof used here was indicated by \gesperrt{Lie} in the Jahrbuche über die Fortschr. d. Math. (1884, p.~325).}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{12} \textit{If $X_1 f \ldots X_r f$ is an $r$-term group of the composition:}
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
\textit{and if the $r$ expressions:}
\Folio{693}{Chapter 28}{lie-III-later}{\PrintNumber{693}{693}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-23}{}
\begin{equation}\tag{23}
\sum_{1}^{r}{}^{s} c_{kss} \range{k = 1 \ldots r}
\end{equation}
\textit{do not all vanish, then the $\infty^{r-2}$ infinitesimal transformations $\Sigma e_k X_k f$ which satisfy the condition:}
\hypertarget{lie-tg-III-en-Kap-28-Eq-24}{}
\begin{equation}\tag{24}
\sum_{1}^{r}{}^{k} e_k \sum_{1}^{r}{}^{s} c_{kss} = 0
\end{equation}
\textit{generate an invariant $(r - 1)$-term subgroup of the group: $X_1 f \ldots X_r f$.}

To prove this proposition, we consider the adjoint group:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
of the group $X_1 f \ldots X_r f$. The infinitesimal transformations of this adjoint group are linear and homogeneous; those among them which belong to the special linear homogeneous group of the space $e_1 \ldots e_r$ therefore generate an invariant subgroup of the adjoint group (see Vol.~I, pp.~574 f.). Now the infinitesimal transformations $\Sigma u_k E_k f$ of the adjoint group that belong to the special linear homogeneous group are obviously determined by the equation:
\[
\sum_{1}^{r}{}^{s} \sum_{1}^{r}{}^{k} c_{sks} u_k = 0
\]
Since, on the other hand, these infinitesimal transformations generate an invariant subgroup of the adjoint group, it is clear that the equation:
\[
\sum_{1}^{r}{}^{s} \sum_{1}^{r}{}^{k} c_{sks} e_k = 0,
\]
which is only another form of equation (24), remains invariant under the adjoint group. Finally, it follows from this that equation (24) represents an invariant $(r - 1)$-term subgroup of the group $X_1 f \;.\;.\; X_r f$, unless it reduces to $0 = 0$, which evidently only happens when the $r$ expressions (23) all vanish.

We will further mention that for an $r$-term group which contains no invariant $(r - 1)$-term subgroup the $r$ expressions (23) must of course all vanish. From this it follows at the same time \textit{that an $r$-term group can be its own derived group only if expressions (23) are all equal to zero.}

\par\Needspace{5\baselineskip}
\Folio{694}{Chapter 28}{lie-III-later}{\PrintNumber{694}{694}}
\LiePar{lie-tg-III-en}{134}

In the preceding paragraph we considered the case of an $r$-term group whose largest subgroups are $(r - m)$-term and showed that in this case every such $(r - m)$-term subgroup contains a smaller subgroup which is invariant in the entire $r$-term group. We shall now make the somewhat more general assumption that our $r$-term group contains an $(r - m)$-term subgroup which is contained in no larger subgroup of the $r$-term group. We shall show that, under certain assumptions to be specified later, the $(r - m)$-term subgroup in question again contains an invariant subgroup. The conditions under which the invariant subgroup of the $(r - m)$-term group is at the same time invariant in the $r$-term group, however, remain undecided.

We again treat the case $m = 1$ first, namely because it can be settled by quite elementary means. In the case $m = 1$, we can get by with forming Jacobi identities, whereas for $m > 1$ we must take a different path.

For $m = 1$ the proposition to be proved reads as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{13} \textit{If an $r$-term group $G_r$ contains a non-invariant $(r - 1)$-term subgroup $G_{r-1}$, then $G_{r-1}$ always contains an invariant $(r - 2)$-term subgroup. The same holds for each $(r - 1)$-term subgroup of $G_r$ which is conjugate to $G_{r-1}$ within $G_r$.}

Indeed, let $X_1 f \allowbreak{}\ldots X_{r-1} f$, $Y f$ be independent infinitesimal transformations of $G_r$ and let $X_1 f \allowbreak{}\ldots X_{r-1} f$ be the non-invariant $G_{r-1}$. Then relations of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-25}{}
\begin{equation}\tag{25}
(X_i X_k) = \sum_{1}^{r-1}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r - 1}
\end{equation}
hold, and moreover the $r - 1$ expressions $(X_i Y)$ are not all free of $Y f$. Hence we can always suppose $X_1 f \allowbreak{}\ldots X_{r-1} f$ to have been chosen so that $(X_1 Y) \ldots (X_{r-2} Y)$ are free of $Y f$:
\hypertarget{lie-tg-III-en-Kap-28-Eq-25p}{}
\begin{equation}\tag{25$'$}
(X_\mu Y) = \sum_{1}^{r-1}{}^{s} a_{\mu s} X_s f \range{\mu = 1 \ldots r - 2},
\end{equation}
while $(X_{r-1} Y)$ contains $Y f$:
\hypertarget{lie-tg-III-en-Kap-28-Eq-25pp}{}
\begin{equation}\tag{25$''$}
(X_{r-1} Y) = Y f + \sum_{1}^{r-1}{}^{s} b_s X_s f.
\end{equation}
\Folio{695}{Chapter 28}{lie-III-later}{\PrintNumber{695}{695}}That the factor of $Y f$ on the right-hand side can here be set equal to $1$, as we have done, is manifest, since one can multiply $X_{r-1} f$ by any arbitrary finite factor.

We now form the identity between $X_\mu f$, $X_\nu f$ and $Y f$ for $\mu,\allowbreak{} \nu = 1 \allowbreak{}\ldots r - 2$:
\[
\bigl((X_\mu X_\nu) Y\bigr) + \bigl((X_\nu Y) X_\mu\bigr) + \bigl((Y X_\mu) X_\nu\bigr) \equiv 0,
\]
but take into account only the term with $Y f$, and thus find:
\[
c_{\mu,\,\nu,\,r-1} = 0 \range{\mu, \nu = 1 \ldots r - 2}.
\]
Accordingly $X_1 f \allowbreak{}\ldots X_{r-2} f$ generate an $(r - 2)$-term group. In order now to show further that this $(r - 2)$-term group is invariant in $G_{r-1}$: $X_1 f \allowbreak{}\ldots X_{r-2} f$, $X_{r-1} f$, we form for $\mu = 1 \ldots r - 2$ the identity:
\[
\bigl((X_\mu X_{r-1}) Y\bigr) + \bigl((X_{r-1} Y) X_\mu\bigr) + \bigl((Y X_\mu) X_{r-1}\bigr) \equiv 0.
\]
Here the factor of $Y f$ immediately yields $c_{\mu,\,r-1,\,r-1} = 0$ for $\mu = 1 \ldots r - 2$, so the group $X_1 f \allowbreak{}\ldots X_{r-2} f$ really is invariant in $G_{r-1}$. But from this it follows that every subgroup conjugate to $G_{r-1}$ within $G_r$ likewise contains an invariant $(r - 2)$-term subgroup; our proposition is thus proved.

We now consider the general case. Let $G_r$ be an $r$-term group with an $(r - m)$-term subgroup $G_{r-m}$ which is contained in no larger subgroup of $G_r$. In order to include the case $m = 1$, we must add the requirement that for $m = 1$, $G_{r-m}$ should not be invariant in $G_r$. For $m > 1$ this is superfluous, since then it follows in just the same way as on \mbox{\Go{lie-tg-III-en-S-689}{p.~689}} that $G_{r-m}$ cannot be invariant in a larger subgroup of $G_r$ or in $G_r$ itself.

Since $G_{r-m}$ is not invariant in any larger subgroup of $G_r$ nor in $G_r$ itself, the $(r - m - 1)$-times extended manifold $\mathsf{E}_{r-m-1}$ by which $G_{r-m}$ is represented in the $R_{r-1}$ of the $\infty^{r-1}$ infinitesimal transformations of $G_r$ assumes precisely $\infty^m$ distinct positions under the adjoint group of $G_r$ (cf. \mbox{\Go{lie-tg-III-en-S-689}{p.~689}}); there are thus within $G_r$ precisely $\infty^m$ distinct subgroups conjugate to $G_{r-m}$. Here, however, two distinct cases are conceivable. Either the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ fill the whole $R_{r-1}$ in such a way that through every point in general position in $R_{r-1}$ there passes a discrete number of the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$, or they do not fill $R_{r-1}$ and all lie, therefore, on a manifold of at most $r - 2$ dimensions.
\Folio{696}{Chapter 28}{lie-III-later}{\PrintNumber{696}{696}}It should be noted, however, that here for $m = 1$ the second case cannot occur at all.

If first $m = 1$, any two infinitely neighbouring among the $\infty^1$ positions of $\mathsf{E}_{r-2}$ intersect in an $(r - 3)$-times extended plane manifold; the $\infty^1$ positions of $\mathsf{E}_{r-2}$ therefore possess an enveloping figure which each of the $\infty^1$ positions of $\mathsf{E}_{r-2}$ touches in an $(r - 3)$-times extended plane manifold. Since the totality of the $\infty^1$ positions of $\mathsf{E}_{r-2}$ remains invariant under the adjoint group of $G_r$, this enveloping figure must also remain invariant under the adjoint group. Let us now consider in particular that subgroup of the adjoint group which is represented by $\mathsf{E}_{r-2}$. This subgroup leaves $\mathsf{E}_{r-2}$ and at the same time the enveloping figure just discussed at rest; consequently it also leaves at rest the $(r - 3)$-times extended plane manifold $\mathsf{E}_{r-3}$ along which $\mathsf{E}_{r-2}$ touches the enveloping figure. But from this it follows immediately that $\mathsf{E}_{r-3}$ represents an invariant $(r - 2)$-term subgroup of $G_{r-1}$. Likewise, of course, there is in each of the $\infty^1$ subgroups of $G_r$ which is conjugate to $G_{r-1}$ within $G_r$ an invariant $(r - 2)$-term subgroup.

Thus we have again arrived at Proposition 13, \mbox{\Go{lie-tg-III-en-S-694}{p.~694}}, but have now derived it in a new way, a way which is also applicable for $m > 1$.

Indeed, if we succeed in showing for $m > 1$ as well that the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ possess an enveloping figure, we can apply the very same considerations as for $m = 1$. For this enveloping figure remains invariant under the adjoint group and has in common with each of the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ a curved or plane manifold consisting of at least one point and on the other hand at most $(r - m - 2)$-times extended. If this manifold is plane, the result, as above, is that each of the $\infty^m$ subgroups of $G_r$ which are conjugate to $G_{r-m}$ within $G_r$ contains an invariant subgroup which is at most $(r - m - 1)$-term but does not, on the other hand, consist simply of the identity transformation.

The only remaining question is under what conditions the $\infty^m$ positions of our $\mathsf{E}_{r-m-1}$ possess such an enveloping figure. We shall show afterwards that they at least always possess one whenever the first of the two cases distinguished above occurs, that is, when the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ fill the whole $R_{r-1}$. We shall therefore state at once the theorem that follows from this in conjunction with the preceding considerations:

\par\Needspace{4\baselineskip}
\Folio{697}{Chapter 28}{lie-III-later}{\PrintNumber{697}{697}}
\LieTheorem{lie-tg-III-en}{62}\EDNote{fn124}{697}{*)}{For $m = 1$ this theorem reduces to Proposition 13 on \mbox{\Go{lie-tg-III-en-S-694}{p.~694}}, except that it does not establish the existence of an invariant subgroup of $G_{r-1}$ as unconditionally as that proposition. The reason why we have not included in the theorem the assumption that $G_{r-m}$ should for $m = 1$ not be invariant in $G_r$ is that this assumption is completely replaced by the assumptions made later in the theorem.} \gesperrt{\textit{If an $r$-term group $G_r$ contains an $(r - m)$-term subgroup $G_{r-m}$ which is contained in no larger subgroup of $G_r$, and if, moreover, this subgroup is such that every infinitesimal transformation in general position of $G_r$ belongs to at least one $(r - m)$-term subgroup of $G_r$ conjugate to $G_{r-m}$ within $G_r$, then $G_r$ contains a family of infinitesimal transformations which remains invariant under the adjoint group of $G_r$ and has in common with $G_{r-m}$ at least one and at most $\infty^{r-m-2}$ infinitesimal transformations. If the infinitesimal transformations that $G_{r-m}$ has in common with this family form a plane manifold, they generate an invariant subgroup of $G_{r-m}$. The corresponding statement holds for every subgroup conjugate to $G_{r-m}$ within $G_r$.}}

We must still show that the $\infty^m$ positions of $\mathsf{E}_{r-m-1}$ really do always possess an enveloping figure under the assumption made above. We do so by proving the following general proposition, which in and of itself is of great interest and which in this generality is probably new\EDNote{fn125}{697}{**)}{This proposition is a generalization of the long-known proposition that in ordinary triply extended space every family of $\infty^2$ straight lines which fills the whole space has a focal figure, that is, either a focal surface, a focal curve or a focal point.}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{14} \textit{If in an $(n + 1)$-times extended space $R_{n+1}$ one has a family of $\infty^{m+1}$ $(n - m)$-times extended plane manifolds, and if this family is so constituted that it fills the whole space, so that a discrete number of manifolds pass through each point in general position, then this family always possesses an enveloping figure which has a curved or plane manifold $M'$ in common with every manifold $M$ of the family and which in each case is touched in a certain sense by $M$ along the manifold $M'$.}

In order to prove this proposition, we choose $z, x_1 \ldots x_n$ as rectangular coordinates of the points of $R_{n+1}$ and do so in such a way, which is always
\Folio{698}{Chapter 28}{lie-III-later}{\PrintNumber{698}{698}}possible, that not all manifolds of our family are parallel to the $z$-axis. Thus the family is represented by equations of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-26}{}
\begin{equation}\tag{26}
\left\{\begin{gathered}
\begin{aligned}
z &= \sum_{1}^{n-m}{}^{k} a_{m+k} x_{m+k} + c, \\
x_\mu &= \sum_{1}^{n-m}{}^{k} b_{\mu k} x_{m+k} + a_\mu
\end{aligned} \\
\range{\mu = 1 \ldots m}
\end{gathered}\right.
\end{equation}
where the $a$ and $b$ are certain functions of $m + 1$ parameters $u_1 \ldots u_{m+1}$ and remain finite for general values of these parameters.

Our procedure consists in regarding the family of $(n - m)$-times extended point manifolds (26) as a family of element manifolds of $R_{n+1}$ and, by a contact transformation of $R_{n+1}$, transferring it into a family of element manifolds which consists exclusively of $n$-times extended point manifolds.

Regarded as an element manifold of $R_{n+1}$, the point manifold (26) is represented by the $n + 1$ equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-27}{}
\begin{equation}\tag{27}
\left\{\begin{gathered}
\begin{aligned}
z &= \sum_{1}^{n-m}{}^{k} a_{m+k} x_{m+k} + c \\
x_\mu &= \sum_{1}^{n-m}{}^{k} b_{\mu k} x_{m+k} + a_\mu \\
p_{m+j} &= a_{m+j} - \sum_{1}^{m}{}^{\nu} b_{\nu j} p_\nu
\end{aligned} \\
\range{\mu = 1 \ldots m;\; j = 1 \ldots n - m}
\end{gathered}\right.
\end{equation}
(see Vol.~II, pp.~103 ff.). If we execute the contact transformation:
\hypertarget{lie-tg-III-en-Kap-28-Eq-28}{}
\begin{equation}\tag{28}
\left\{\begin{gathered}
z' = z - \sum_{1}^{m}{}^{\mu} x_\mu p_\mu \\
x'_\nu = - p_\nu, \quad p'_\nu = x_\nu \\
x'_{m+k} = x_{m+k}, \quad p'_{m+k} = p_{m+k} \\
\range{\nu = 1 \ldots m;\; k = 1 \ldots n - m}
\end{gathered}\right.
\end{equation}
on this element manifold (loc. cit., pp.~115 f.), we obtain an element manifold which as a point manifold is $n$-times extended and is represented by the equation:
\Folio{699}{Chapter 28}{lie-III-later}{\PrintNumber{699}{699}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-29}{}
\begin{equation}\tag{29}
z' = \sum_{1}^{m}{}^{\mu} \sum_{1}^{n-m}{}^{k} b_{\mu k} x'_\mu x'_{m+k} + \sum_{1}^{n}{}^{\tau} a_\tau x'_\tau + c
\end{equation}
Thus our contact transformation (28) transfers the $\infty^{m+1}$ $(n - m)$-times extended plane manifolds (26) into $\infty^{m+1}$ $n$-times extended manifolds of the second degree.

It can now be shown that the family (29) in general possesses an enveloping manifold situated at finite distance. Indeed, the enveloping manifold of the family (29) is obtained by eliminating $u_1 \ldots u_{m+1}$ from (29) with the aid of the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-30}{}
\begin{equation}\tag{30}
\left\{\begin{gathered}
\sum_{1}^{m}{}^{\mu} \sum_{1}^{n-m}{}^{k} \frac{\partial b_{\mu k}}{\partial u_i} x'_\mu x'_{m+k} + \sum_{1}^{n}{}^{\tau} \frac{\partial a_\tau}{\partial u_i} x'_\tau + \frac{\partial c}{\partial u_i} = 0 \\
\range{i = 1 \ldots m + 1}
\end{gathered}\right.
\end{equation}
If, therefore, there is to be an enveloping manifold situated at finite distance, it is necessary and sufficient that the $m + 1$ manifolds of the second degree (30) intersect, for general values of the $u$, in a manifold situated at finite distance. But this occurs if and only if, in the plane bundle of $\infty^m$ manifolds of the second degree determined by the $m + 1$ manifolds (30), the infinitely far $n$-times extended plane of $R_{n+1}$ does not occur counted twice, that is, if not all the $(m + 1)$-rowed determinants of the matrix:
\hypertarget{lie-tg-III-en-Kap-28-Eq-31}{}
\begin{equation}\tag{31}
\left|\,\begin{gathered}
\begin{matrix}
\dfrac{\partial b_{\mu k}}{\partial u_1} & \cdots & \dfrac{\partial b_{\mu k}}{\partial u_{m+1}} \\[10pt]
\dfrac{\partial a_\tau}{\partial u_1} & \cdots & \dfrac{\partial a_\tau}{\partial u_{m+1}}
\end{matrix} \\[6pt]
{\scriptstyle (k = 1 \, \ldotp\;\ldotp \, n - m;\; \mu = 1 \ldots m;\; \tau = 1 \ldots n)}
\end{gathered}\,\right|
\end{equation}
vanish identically.

If therefore we assume that not all the $(m + 1)$-rowed determinants of this matrix vanish identically, it is certain that the $\infty^{m+1}$ manifolds (29) possess an enveloping manifold situated at finite distance. It is at the same time clear that this enveloping manifold does not consist exclusively of parallels to the $z$-axis, so that, regarded as an element manifold, it can be represented by the element coordinates $z',\,\allowbreak{} x'_1 \allowbreak{}\ldots x'_n,\,\allowbreak{} p'_1 \allowbreak{}\ldots p'_n$. If finally we execute the contact transformation (28) in reverse on this enveloping manifold, we obtain a manifold situated at finite distance which is enveloped by all the $\infty^{m+1}$ plane manifolds (26).

\Folio{700}{Chapter 28}{lie-III-later}{\PrintNumber{700}{700}}
There now remains the case in which all the $(m + 1)$-rowed determinants of matrix (31) vanish identically. If this case occurs, the $m + 1$ parameters $u_1 \ldots u_{m+1}$ are evidently not essential in the coefficients:
\[
a_\tau,\; b_{\mu k} \range{\tau = 1 \ldots n;\; \mu = 1 \ldots m;\; k = 1 \ldots n - m}
\]
therefore the family of $\infty^{m+1}$ plane manifolds (26) cuts out on the infinitely far $n$-times extended plane of $R_{n+1}$ a family of at most $\infty^m$ plane manifolds instead of a family of $\infty^{m+1}$. Hence this infinitely far plane has no general position with respect to the family (26). If, therefore, one transfers the infinitely far $n$-times extended plane of $R_{n+1}$ to finite distance by a suitable projective transformation, the particular case considered here can always be reduced to the general case where not all the $(m + 1)$-rowed determinants of matrix (31) vanish identically.

The $\infty^{m+1}$ plane manifolds (26) therefore always possess an enveloping figure. Every manifold $M$ of the family (26) has a curved or plane manifold $M'$ in common with this enveloping figure. If one now regards $M$ and the enveloping figure as element manifolds of $R_{n+1}$, then $M$ touches the enveloping figure along the manifold $M'$; that is to say, the two element manifolds $M$ and the enveloping figure have in common, at every point of $M'$, at least one element of $R_{n+1}$. On the other hand, it is unnecessary that $M$ should be a tangent plane to the enveloping figure in the traditional sense.

Our proposition is thus proved. We mention also that the method used here remains applicable when one has in $R_{n+1}$ a family of $\infty^{m+1}$ $(n - m)$-times extended algebraic manifolds which fills the whole space. But whereas an enveloping manifold always exists when this family consists of plane manifolds, when the family consists of arbitrary algebraic manifolds one can only show that in general an enveloping manifold is present\EDNote{fn126}{700}{*)}{In this connection cf. the paper by \gesperrt{Lie} on partial differential equations of the first order in Vol.~9 of the Math. Ann. There \gesperrt{Lie} develops on pp.~264--268 general propositions on the existence of enveloping figures of a family of element manifolds of $(n + 1)$-times extended space. Our Proposition 14 goes further only insofar as it states that under the assumptions made there an enveloping figure always occurs, whereas the developments in Vol.~9 of the Ann. yield only that under the assumptions of our proposition such an enveloping figure is in general present.}.

\par\Needspace{5\baselineskip}
\Folio{701}{Chapter 28}{lie-III-later}{\PrintNumber{701}{701}}
\LiePar{lie-tg-III-en}{135}

On pp.~300--305 of Vol.~I we investigated what different compositions a group can have which is meroedrically isomorphic to an $r$-term group $G_r$ of known composition\EDNote{fn127}{701}{*)}{If the two groups $A$ and $B$ are isomorphic, and if the two groups $B$ and $C$ are likewise isomorphic, it by no means follows that $A$ and $C$ are also isomorphic groups; such an inference would be permissible only if the isomorphism were holoedric on both occasions. One sees from this that the general concept of isomorphism is not a concept of equality, for it lacks the essential feature of such a concept, namely the possibility, when comparing isomorphic groups, of replacing isomorphic groups by isomorphic groups. To do justice to this property of the concept of isomorphism one must exercise particular care in one's wording; \textit{thus when speaking of two meroedrically isomorphic groups, one may only say that the smaller of these two groups is meroedrically isomorphic to the larger, and may not say that the larger is meroedrically isomorphic to the smaller.} If one does so, misunderstandings are excluded. Unfortunately, in introducing the concept of isomorphism (see Vol.~I, pp.~292 f.), we omitted to point this out. We believe, however, that in all the particular cases in which isomorphic groups occur, we have expressed ourselves in the right way.}. We found that there are as many compositions of this kind as $G_r$ contains invariant subgroups, and that the composition of every $m$-term group meroedrically isomorphic to $G_r$ is obtained by making the identity transformation correspond to all the transformations of a quite definite invariant $(r - m)$-term subgroup of $G_r$.

If:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\]
were the equations for the composition of $G_r$ and if:
\[
\sum_{1}^{r}{}^{k} h_{\mu k} X_k f \range{\mu = 1 \ldots r - m}
\]
were independent infinitesimal transformations of an invariant $(r - m)$-term subgroup of $G_r$, one found the composition, determined by this invariant subgroup, of $m$-term groups meroedrically isomorphic to $G_r$ as follows. By virtue of the equations:
\[
\sum_{1}^{r}{}^{k} h_{\mu k} \mathfrak{X}_k f = 0 \range{\mu = 1 \ldots r - m}
\]
one expressed $r - m$ of the infinitesimal transformations $\mathfrak{X}_1 f \,\allowbreak{} \ldotp\;\ldotp \,\allowbreak{} \mathfrak{X}_r f$ by means of
\Folio{702}{Chapter 28}{lie-III-later}{\PrintNumber{702}{702}}the remaining $m$ and substituted the values found into the equations:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \mathfrak{X}_s f \range{i, k = 1 \ldots r}
\]
The relations thus arising among those $m$ of the infinitesimal transformations $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ represented the desired composition.

If the $r$-term group $G_r$ is simple, there is only one group meroedrically isomorphic to it, namely the one which consists merely of the identity transformation. If, on the other hand, $G_r$ is \textit{not simple}\EDNote{fn128}{702}{*)}{Following the example of the theory of substitutions, we did indeed introduce the designation “compound” for the non-simple groups on p.~264 of Vol.~I. It would probably be best, however, to make no use of this designation but to apply to continuous as well as discontinuous groups the more expressive and, moreover, shorter designation “not simple”.}, then there are also groups which are meroedrically isomorphic to it without shrinking to the identity transformation. It is natural to ask whether such a group meroedrically isomorphic to $G_r$ can be simple and under what conditions it is so.

To answer this question, for simplicity we shall consider the infinitesimal transformations of our $G_r$ to have been selected so that $X_{m+1} f \allowbreak{}\ldots X_r f$ generate an invariant $(r - m)$-term subgroup. The equations for the composition of $G_r$ then have the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-32}{}
\begin{equation}\tag{32}
\left\{\begin{gathered}
\begin{alignedat}{2}
(X_\mu X_\nu) &= \sum_{1}^{m}{}^{s} c_{\mu\nu s} X_s f + {} &&\sum_{1}^{r-m}{}^{\tau} c_{\mu\nu,\, m+\tau} X_{m+\tau} f \\
(X_\mu X_{m+k}) &= &&\sum_{1}^{r-m}{}^{\tau} c_{\mu,\, m+k,\, m+\tau} X_{m+\tau} f \\
(X_{m+k} X_{m+j}) &= &&\sum_{1}^{r-m}{}^{\tau} c_{m+k,\, m+j,\, m+\tau} X_{m+\tau} f
\end{alignedat} \\
\range{\mu, \nu = 1 \ldots m;\; k, j = 1 \ldots, r - m}
\end{gathered}\right.
\end{equation}
and the $m$-term groups meroedrically isomorphic to $G_r$ which are determined by our invariant subgroup have the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-33}{}
\begin{equation}\tag{33}
(\mathfrak{X}_\mu \mathfrak{X}_\nu) = \sum_{1}^{m}{}^{s} c_{\mu\nu s} \mathfrak{X}_s f \range{\mu, \nu = 1 \ldots m}.
\end{equation}
\Folio{703}{Chapter 28}{lie-III-later}{\PrintNumber{703}{703}}If now the groups of composition (33) are not simple, they contain invariant subgroups which do not consist merely of the identity transformation, and we can suppose that $\mathfrak{X}_{l+1} f \allowbreak{}\ldots \mathfrak{X}_m f$ $(0 < l < m)$ generate such an invariant subgroup. But then $X_{l+1} f \allowbreak{}\ldots X_m f$, $X_{m+1} f \allowbreak{}\ldots X_r f$ evidently generate an invariant $(r - l)$-term subgroup of $G_r$, and the invariant $(r - m)$-term subgroup $X_{m+1} f \allowbreak{}\ldots X_r f$ of $G_r$ is contained in this $(r - l)$-term subgroup. If, on the other hand, the invariant subgroup $X_{m+1} f \allowbreak{}\ldots X_r f$ of $G_r$ is contained in a larger invariant subgroup of $G_r$, say the $(r - h)$-term subgroup $X_{h+1} f \allowbreak{}\ldots X_r f$ $(0 < h < m)$, then $\mathfrak{X}_{h+1} f \allowbreak{}\ldots \mathfrak{X}_m f$ obviously generate an invariant $(m - h)$-term subgroup of every group of composition (33), and these groups are therefore certainly not simple. From this it follows that our answer to the question posed above can receive the following formulation:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{15} \textit{An $m$-term group $G_m$ which is meroedrically isomorphic to a given $r$-term group $G_r$ $(r > m)$ is always simple if and only if its composition is obtained from the composition of $G_r$ by making the identity transformation correspond to an invariant $(r - m)$-term subgroup of $G_r$ which is contained in no larger invariant subgroup of $G_r$.}

The proposition just found enables us to derive the compositions of a series of simple groups from the composition of every $r$-term group.

Indeed, if $G$ is an $r$-term group, we can think of a sequence of subgroups $\mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2,\allowbreak{} \mathfrak{G}_3 \ldots$ of the group $G$ selected such that $\mathfrak{G}_1$ is invariant in $G$ but is contained in no larger invariant subgroup of $G$ and that each $\mathfrak{G}_{k+1}$ is invariant in $\mathfrak{G}_k$ but is contained in no larger invariant subgroup of $\mathfrak{G}_k$. Then $\mathfrak{G}_1$ yields the composition of a simple group isomorphic to $G$; further, $\mathfrak{G}_2$ determines the composition of a simple group isomorphic to $\mathfrak{G}_1$, and so on. In short, we really obtain the compositions of a sequence of simple groups; if the numbers of terms of the groups $\mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ are in succession equal to $\mathfrak{r}_1,\allowbreak{} \mathfrak{r}_2 \ldots$, then the numbers of terms of these simple groups have in succession the values $r - \mathfrak{r}_1,\allowbreak{} \mathfrak{r}_1 - \mathfrak{r}_2,\allowbreak{} \mathfrak{r}_2 - \mathfrak{r}_3,\allowbreak{} \ldots$.

Since the number $r$ is finite and since each of the numbers $r,\allowbreak{} \mathfrak{r}_1,\allowbreak{} \mathfrak{r}_2 \ldots$ is smaller than the preceding one, the sequence of groups $\mathfrak{G}_k$ must terminate at some point, and the last of them, say $\mathfrak{G}_m$, must consist merely of the
\Folio{704}{Chapter 28}{lie-III-later}{\PrintNumber{704}{704}}identity transformation, whereas the penultimate, $\mathfrak{G}_{m-1}$, is simple. Hence the sequence of simple groups just defined must also terminate at some point. One obtains in all $m$ such simple groups, whose numbers of terms taken together are equal to the number of terms $r$ of $G$; the last of these groups is evidently equally composed with $\mathfrak{G}_{m-1}$. If $G$ itself is already simple, then $m$ of course has the value 1.

We shall call the sequence of groups $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ a \textit{normal series of subgroups} \deutsch{Normalreihe von Untergruppen} \textit{of the group $G$}. In general there are several such normal series, for $\mathfrak{G}_1$ need not be the only invariant subgroup of $G$ contained in no larger invariant subgroup of $G$; the corresponding statement holds for $\mathfrak{G}_2$ with respect to $\mathfrak{G}_1$, for $\mathfrak{G}_3$ with respect to $\mathfrak{G}_2$, and so on. One sees, therefore, that in general one can construct several different normal series of subgroups of the group $G$.

Now however different all these normal series may be from one another, one can nevertheless give certain properties common to all normal series of subgroups of the group $G$. One of these properties constitutes the content of the following theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{63}\EDNote{fn129}{704}{*)}{In the theory of substitutions the corresponding theorem has long been known (see \gesperrt{Camille Jordan}, traité des substitutions, Paris 1870), and it was precisely the proposition of \gesperrt{Jordan} in question that led \gesperrt{Lie} to \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}}. Incidentally, this is the only case in which \gesperrt{Lie} found a proposition on finite continuous groups by \textit{direct} transference from the theory of substitutions.\par \gesperrt{Lie} published the content of \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}} without proof in August 1888 in the Abhandl. der Leipz. Ges. d. Wiss. (Vol.~14, p.~562). A detailed proof of the theorem was first given, at \gesperrt{Lie}'s direct suggestion, by \gesperrt{Vessiot} in his Thèse (see Ann. de l'Ecole Normale, 1892, pp.~203--206).} \gesperrt{\textit{Let $G$ be an $r$-term group and let $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ be a normal series of subgroups of $G$. Moreover, let $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2,\allowbreak{} \mathfrak{l}_3 \ldots$ denote certain positive integers belonging to this normal series which are defined as follows: $\mathfrak{l}_1$ is the difference between the number of terms of $G$ and the number of terms of a subgroup as large as possible contained in $G$ which contains $\mathfrak{G}_1$; $\mathfrak{l}_2$ is the difference between the number of terms of $\mathfrak{G}_1$ and the number of terms of a subgroup as large as possible contained in $\mathfrak{G}_1$ which contains $\mathfrak{G}_2$, and so on. Under these assumptions the numbers $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$, apart from their order, are entirely independent of the choice of the normal series:}}
\Folio{705}{Chapter 28}{lie-III-later}{\PrintNumber{705}{705}}\gesperrt{\textit{$G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$; in other words, if $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2,\allowbreak{} \ldots$ is any other normal series of subgroups of $G$, and if $\lambda_1,\allowbreak{} \lambda_2 \ldots$ are the integers belonging to this normal series defined in the same way as $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ above, then every number of the series $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ also occurs in the series $\lambda_1,\allowbreak{} \lambda_2 \ldots$, and with the same multiplicity in both series.}}

Our theorem is proved as soon as we succeed in demonstrating its validity for two arbitrary normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$. In doing so we can obviously assume that the two subgroups $\mathfrak{G}_1$ and $\Gamma_1$ differ from one another.

We first wish to settle the particular case in which $\mathfrak{G}_1$ and $\Gamma_1$ have no infinitesimal transformation in common.

If this case occurs and $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{\mathfrak{r}_1} f$ are the infinitesimal transformations of $\mathfrak{G}_1$ and $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_{\varrho_1} f$ those of $\Gamma_1$, then by Vol.~I, p.~264, Proposition 11, all the expressions $(\mathfrak{Y}_i \Upsilon_j)$ vanish identically; the $\mathfrak{r}_1 + \varrho_1$ independent infinitesimal transformations:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1} f,\quad \Upsilon_1 f \ldots \Upsilon_{\varrho_1} f
\]
thus generate an $(\mathfrak{r}_1 + \varrho_1)$-term subgroup of $G$ which evidently is invariant in $G$ and contains both $\mathfrak{G}_1$ and $\Gamma_1$. Since now neither $\mathfrak{G}_1$ nor $\Gamma_1$ is contained in a larger invariant subgroup of $G$, this group must coincide with $G$; hence we must have $\mathfrak{r}_1 + \varrho_1 = r$. It also follows that $\mathfrak{G}_1$ and $\Gamma_1$ are simple. For if, for example, $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_h f$ $(0 < h < \varrho_1)$ were an invariant subgroup of $\Gamma_1$, then:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1} f,\quad \Upsilon_1 f \ldots \Upsilon_h f
\]
would be, contrary to our assumptions, an invariant subgroup of $G$ which contained $\mathfrak{G}_1$. Hence in our case $\mathfrak{G}_2$ and $\Gamma_2$ consist merely of the identity transformation, and each of the two sequences of numbers $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ and $\lambda_1,\allowbreak{} \lambda_2 \ldots$ contains only two numbers. We can even conclude that in our case the two series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2$ are the only normal series of subgroups of $G$, for $\mathfrak{G}_1$ and $\Gamma_1$ are evidently the only invariant subgroups of $G$ which do not consist merely of the identity transformation.

If now $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_\varkappa f$ $(\varkappa < \varrho_1)$ is a subgroup of $\Gamma_1$ with as many parameters as possible and $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_\mathfrak{k} f$ $(\mathfrak{k} < \mathfrak{r}_1)$ a subgroup of $\mathfrak{G}_1$ with as many parameters as possible, then evidently:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1} f,\quad \Upsilon_1 f \ldots \Upsilon_\varkappa f
\]
\Folio{706}{Chapter 28}{lie-III-later}{\PrintNumber{706}{706}}is a subgroup of $G$ as large as possible which contains $\mathfrak{G}_1$, and:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1} f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_\mathfrak{k} f
\]
is a subgroup of $G$ as large as possible which contains $\Gamma_1$. We find therefore:
\[
\mathfrak{l}_1 = r - (\mathfrak{r}_1 + \varkappa) = \varrho_1 - \varkappa,\quad \mathfrak{l}_2 = \mathfrak{r}_1 - \mathfrak{k}
\]
and:
\[
\lambda_1 = r - (\varrho_1 + \mathfrak{k}) = \mathfrak{r}_1 - \mathfrak{k},\quad \lambda_2 = \varrho_1 - \varkappa,
\]
Thus the validity of our theorem for the particular case considered is evidently established.

Now we shall assume that $\mathfrak{G}_1$ and $\Gamma_1$ have a certain number, say precisely $h$ independent infinitesimal transformations, in common, so that $\mathfrak{G}_1$ can be brought to the form:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f,\quad Z_1 f \ldots Z_h f
\]
and $\Gamma_1$ to the form:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad Z_1 f \ldots Z_h f,
\]
where the $\mathfrak{Y}f$ and $\Upsilon f$ are independent of one another. Under these assumptions $Z_1 f \ldots Z_h f$ generate an invariant subgroup $H$ of $G$ (see Vol.~I, p.~264, Proposition 10). Moreover, all $(\mathfrak{Y}_i \Upsilon_j)$ can be linearly deduced from $Z_1 f \ldots Z_h f$ alone, so that the $\mathfrak{r}_1 + \varrho_1 - h$ independent infinitesimal transformations:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f,\quad \Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad Z_1 f \ldots Z_h f
\]
generate a subgroup of $G$ which is evidently invariant in $G$ and thus must coincide with $G$; accordingly $r = \mathfrak{r}_1 + \varrho_1 - h$. Finally, it should still be noted that $H$, which is of course invariant both in $\mathfrak{G}_1$ and in $\Gamma_1$, cannot be contained in a larger invariant subgroup of $\mathfrak{G}_1$ or in a larger invariant subgroup of $\Gamma_1$. For if, say:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_d f,\quad Z_1 f \ldots Z_h f \range{0 < d < \mathfrak{r}_1 - h}
\]
were an invariant subgroup of $\mathfrak{G}_1$ which contained $H$, then:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_d f,\quad Z_1 f \ldots Z_h f
\]
would be an invariant subgroup of $G$ which contained $\Gamma_1$.

If now $H,\allowbreak{} H_1,\allowbreak{} H_2 \allowbreak{}\ldots H_q$ is a normal series of subgroups of $H$, then evidently $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \allowbreak{}\ldots H_q$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} H_1 \allowbreak{}\ldots H_q$
are two new normal series of subgroups of $G$. We shall show that our theorem is valid for these two normal series.

Indeed, if:
\[
Z_1 f \ldots Z_h f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_\mathfrak{k} f \range{\mathfrak{k} < \mathfrak{r}_1 - h}
\]
\Folio{707}{Chapter 28}{lie-III-later}{\PrintNumber{707}{707}}is a subgroup of $\mathfrak{G}_1$ as large as possible which contains $H$, and if:
\[
Z_1 f \ldots Z_h f,\quad \Upsilon_1 f \ldots \Upsilon_\varkappa f \range{\varkappa < \varrho_1 - h}
\]
is a subgroup of $\Gamma_1$ as large as possible which contains $H$, then:
\[
\Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f,\quad Z_1 f \ldots Z_h f,\quad \mathfrak{Y}_1 f \ldots \mathfrak{Y}_\mathfrak{k} f
\]
is a subgroup of $G$ containing $\Gamma_1$ with as many parameters as possible, and:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f,\quad Z_1 f \ldots Z_h f,\quad \Upsilon_1 f \ldots \Upsilon_\varkappa f
\]
is a subgroup of $G$ containing $\mathfrak{G}_1$ with as many parameters as possible. Therefore, if $\mathfrak{h}_1,\allowbreak{} \mathfrak{h}_2 \allowbreak{}\ldots \mathfrak{h}_q$ is the sequence of integers which in the sense of our theorem belongs to the normal series $H,\allowbreak{} H_1,\allowbreak{} H_2 \allowbreak{}\ldots H_q$, the sequence of numbers belonging to the normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \allowbreak{}\ldots H_q$ is as follows:
\[
r - (\mathfrak{r}_1 + \varkappa) = \varrho_1 - (h + \varkappa),\quad \mathfrak{r}_1 - (h + \mathfrak{k}),\quad \mathfrak{h}_1, \mathfrak{h}_2 \ldots \mathfrak{h}_q,
\]
while the sequence of numbers belonging to $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \allowbreak{}\ldots H_q$ is this:
\[
r - (\varrho_1 + \mathfrak{k}) = \mathfrak{r}_1 - (h + \mathfrak{k}),\quad \varrho_1 - (h + \varkappa),\quad \mathfrak{h}_1, \mathfrak{h}_2 \ldots \mathfrak{h}_q.
\]
Since evidently exactly the same integers occur on both occasions, our theorem is proved for the two normal series considered here.

To bring the proof of our theorem to a conclusion, we need now show only that the theorem holds both for the two normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ and $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ and for the two normal series $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$. But this evidently amounts to proving the validity of our theorem for the two groups $\mathfrak{G}_1$ and $\Gamma_1$. If now one treats each of these two groups in precisely the same way as we have treated $G$ and repeats this procedure sufficiently often, one eventually always arrives either at a group which has only a single normal series of subgroups or at a group in which the particular case settled above occurs. Our theorem is thus proved generally.

Although we cannot here enter more closely into the theory of integration, we shall nevertheless try to convey to the reader an idea of the significance of the theorem just proved for the theory of integration.

On \mbox{\Go{lie-tg-III-en-S-665}{p.~665}} we have already mentioned the general problem which formed the starting point of Lie's investigations on the theory of integration and on group theory, namely the problem of \textit{deriving from given infinitesimal transformations which leave a given linear partial}
\Folio{708}{Chapter 28}{lie-III-later}{\PrintNumber{708}{708}}\textit{differential equation of the first order invariant as much benefit as possible for the integration of this differential equation.} As Lie has shown, this general problem can be reduced to the following normal problem:

\textit{A given linear differential equation:}
\hypertarget{lie-tg-III-en-Kap-28-Eq-34}{}
\begin{equation}\tag{34}
Af = \sum_{1}^{r+1}{}^{\nu} \alpha_\nu(x_1 \ldots x_{r+1}) \frac{\partial f}{\partial x_\nu} = 0
\end{equation}
\textit{in the $r + 1$ variables $x_1 \ldots x_{r+1}$ admits $r$ known independent infinitesimal transformations:}
\[
X_k f = \sum_{1}^{r+1}{}^{\nu} \xi_{k\nu}(x_1 \ldots x_{r+1}) \frac{\partial f}{\partial x_\nu} \range{k = 1 \ldots r},
\]
\textit{which stand in the relations:}
\hypertarget{lie-tg-III-en-Kap-28-Eq-35}{}
\begin{equation}\tag{35}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\textit{and therefore generate an $r$-term group. Moreover, between $Af$ and the $X_k f$ there is no linear identity of the form:}
\hypertarget{lie-tg-III-en-Kap-28-Eq-36}{}
\begin{equation}\tag{36}
\varphi(x) Af + \sum_{1}^{r}{}^{k} \varphi_k(x) X_k f \equiv 0,
\end{equation}
\textit{in which the functions $\varphi,\allowbreak{} \varphi_1 \allowbreak{}\ldots \varphi_r$ do not all vanish. The known infinitesimal transformations $X_1 f \ldots X_r f$ are to be utilized as much as possible for the integration of equation \textup{(34)}.}

For the sake of simplicity, we shall first assume that the group $X_1 f \ldots X_r f$ is integrable and that its infinitesimal transformations have already been chosen so that $X_1 f \ldots X_i f$ for every value of $i$ generate an $i$-term group which is invariant in the $(i + 1)$-term group $X_1 f \allowbreak{}\ldots X_{i+1} f$ (see \mbox{\Go{lie-tg-III-en-Par-131}{\S~131}} and Vol.~I, \S~75). Then the $r$ equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-37}{}
\begin{equation}\tag{37}
Af = 0,\quad X_1 f = 0, \ldots, X_{r-1} f = 0
\end{equation}
evidently form an $r$-term complete system which admits the infinitesimal transformation $X_r f$. Therefore, if $v$ is the unknown solution of the complete system (37), then $X_r v = \omega(v)$, where the function $\omega(v)$ certainly does not vanish, since otherwise, contrary to our assumption, an identity of the form (36) would exist. If one now imagines a suitable function of $v$ introduced as the new $v$, one can arrange that $X_r v = 1$ holds, and therefore obtains for $v$ the equations:
\Folio{709}{Chapter 28}{lie-III-later}{\PrintNumber{709}{709}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-38}{}
\begin{equation}\tag{38}
Av = 0,\quad X_1 v = 0, \ldots, X_{r-1} v = 0,\quad X_r v = 1,
\end{equation}
from which one can calculate the $r + 1$ differential quotients of $v$ as functions of $x_1 \ldots x_{r+1}$; $v$ itself is thus found by one quadrature.

If one now introduces $v$ together with $r$ of the $x$, say $x_1 \ldots x_r$, as new variables in place of $x_1 \ldots x_{r+1}$, then $Af$ and $X_1 f \allowbreak{}\ldots X_{r-1} f$ become free of $v$ and in the $r$ variables $x_1 \ldots x_r$ one obtains the linear partial differential equation $Af = 0$ which remains invariant under the integrable $(r - 1)$-term group $X_1 f \allowbreak{}\ldots X_{r-1} f$. Moreover, there is certainly no linear identity between $Af$ and $X_1 f \allowbreak{}\ldots X_{r-1} f$. Thus one can reapply the procedure just used. In this way it finally follows that one can determine $r$ independent solutions of the given equation (34) by $r$ quadratures. Herein also lies the justification for the name \textit{integrable group} \deutsch{integrable Gruppe}.

In the case just settled, we reached our goal by reducing the integration of equation (34) to the integration of a series of complete systems. We now proceed in exactly the same way when the group $X_1 f \ldots X_r f$ has arbitrary composition, i.e. is not necessarily integrable.

We select from the subgroups of the group $X_1 f \ldots X_r f$ one with as many parameters as possible, say the $m$-term subgroup $X_1 f \ldots X_m f$, and set up the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-39}{}
\begin{equation}\tag{39}
Af = 0,\quad X_1 f = 0, \ldots, X_m f = 0
\end{equation}
which evidently form an $(m + 1)$-term complete system. This complete system admits at any rate the $m$ infinitesimal transformations $X_1 f \ldots X_m f$ from the group $X_1 f \ldots X_r f$, the knowledge of which is, however, evidently of no use for integrating our complete system. If the complete system is to admit other infinitesimal transformations of $G_r$: $X_1 f \ldots X_r f$ besides $X_1 f \ldots X_m f$, then the subgroup $X_1 f \ldots X_m f$ must evidently be invariant in a larger subgroup of $G_r$. But since $X_1 f \ldots X_m f$ was to be a subgroup with as many parameters as possible, this case can occur only if $m = r - 1$ and if the group $X_1 f \allowbreak{}\ldots X_{r-1} f$ is invariant in $G_r$.

If $m = r - 1$ and the group $X_1 f \allowbreak{}\ldots X_{r-1} f$ is invariant in $G_r$, the integration of the complete system (39) can be carried out by a quadrature, as above. In all other cases, however, a single quadrature will certainly not suffice,
\Folio{710}{Chapter 28}{lie-III-later}{\PrintNumber{710}{710}}because there one knows no infinitesimal transformations which leave the complete system (39) invariant and can be utilized for the integration of this system. It is indeed possible to simplify the integration of the complete system in these cases also, since one can use the knowledge of the infinitesimal transformations $X_{m+1} f \allowbreak{}\ldots X_r f$ to reduce the complete system (39) to another which has a certain canonical form, but we cannot enter into this point\unclear{.}

We now imagine the complete system (39) integrated, that is, $r - m$ independent solutions of it determined, say the solutions $u_1 \ldots u_{r-m}$. Since our complete system is $(m + 1)$-term and contains $r + 1$ variables, this integration operation is equivalent to the integration of an ordinary differential equation of order $(r - m)$ between two variables; we therefore designate it briefly as an \textit{integration operation} of order $r - m$.

Since $u_1 \ldots u_{r-m}$ are solutions of the differential equation $Af = 0$ and since this differential equation admits the infinitesimal transformations $X_{m+1} f \allowbreak{}\ldots X_r f$, the expressions:
\hypertarget{lie-tg-III-en-Kap-28-Eq-40}{}
\begin{equation}\tag{40}
\left\{\begin{array}{rcl}
X_{m+k} u_1, & \ldots, & X_{m+k} u_{r-m} \\
X_{m+k} X_{m+j} u_1, & \ldots, & X_{m+k} X_{m+j} u_{r-m} \\
\multicolumn{1}{c}{.} & \ldots & \multicolumn{1}{c}{.}
\end{array}\right.
\end{equation}
are also solutions of $Af = 0$. If now the subgroup $X_1 f \ldots X_m f$ is not invariant in $G_r$, as is certainly the case for $m < r - 1$, then by forming the expressions (40) one necessarily obtains new solutions of $Af = 0$ independent of $u_1 \ldots u_{r-m}$, and it can be shown that one obtains in this way all the solutions of the $(l + 1)$-term complete system:
\hypertarget{lie-tg-III-en-Kap-28-Eq-41}{}
\begin{equation}\tag{41}
Af = 0,\quad X_1 f = 0, \ldots, X_l f = 0
\end{equation}
where $X_1 f \ldots X_l f$ denotes the largest group contained in the subgroup $X_1 f \ldots X_m f$ which is invariant in $G_r$. If, therefore, $G_r$ were simple, integration of the complete system (39) would at the same time complete the integration of $Af = 0$.

If the group $G_r$: $X_1 f \ldots X_r f$ is not simple, then, as can be shown, we always have $0 < l < m$ and we now know $r - l$ independent solutions $u_1 \ldots u_{r-l}$ of (41). We introduce these solutions together with $l + 1$ of certain of the $x$, say together with $x_1 \ldots x_{l+1}$, as new variables. Then:
\[
Af = \overline{A}f,\quad X_1 f = \overline{X}_1 f, \ldots, X_l f = \overline{X}_l f,
\]
\Folio{711}{Chapter 28}{lie-III-later}{\PrintNumber{711}{711}}where $\overline{A}f$, $\overline{X}_1f \allowbreak{}\ldots \overline{X}_lf$ are free of $u_1 \ldots u_{r-l}$ and contain only $x_1 \ldots x_{l+1}$. Our integration problem has therefore been reduced to the problem of integrating the linear partial differential equation $\overline{A}f = 0$ in the $l + 1$ variables $x_1 \ldots x_{l+1}$ which remains invariant under the $l$-term group $\overline{X}_1f \allowbreak{}\ldots \overline{X}_lf$ in these variables, and moreover it is certain that there is no linear identity between $\overline{A}f$ and $\overline{X}_1f \allowbreak{}\ldots \overline{X}_lf$. In addition, we do indeed know in the $r + 1$ variables $x_1 \ldots x_{l+1}$, $u_1 \ldots u_{r-l}$ the $r - l$ infinitesimal transformations $X_{l+1}f \ldots X_rf$, which likewise leave the equation $\overline{A}f = 0$ invariant, but, as can be shown, no further benefit for the integration of $\overline{A}f = 0$ can now be derived from these infinitesimal transformations.

Our original integration problem has therefore been reduced to an integration problem of exactly the same nature, but in fewer variables. We can now treat this new integration problem in exactly the same way as the original one, and we can repeat this procedure as often as necessary. We see from this that under the assumptions made, the integration of equation $Af = 0$ can be performed by integrating in turn a certain number of auxiliary equations of various orders.

Now one can evidently carry out the reduction of the entire integration problem in very different ways, for one has complete freedom already in the choice of the subgroup $X_1f \ldots X_mf$, with the sole condition that it is to be a subgroup with as many parameters as possible. However one carries out the reduction, the orders of the integration operations required will always be just the integers which, in the sense of \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}}, \mbox{\Go{lie-tg-III-en-S-704}{p.~704}}, belong to a certain normal series of subgroups of the group $X_1f \ldots X_rf$. Now since for any two such normal series the corresponding integers are always the same, only occurring in a different order, it is clear \textit{that the orders of the integration operations required always remain the same, however one may carry out the reduction of the entire integration problem. By carrying out the reduction in a different way one can only change the order in which the auxiliary equations of various orders occur; one cannot arrange to get by with auxiliary equations of lower orders on one occasion than on another.}

Finally, it can also be shown that the reduction of our integration problem to a series of auxiliary equations given here can be simplified no further so long as the
\Folio{712}{Chapter 28}{lie-III-later}{\PrintNumber{712}{712}}variables $x_1 \ldots x_n$ are chosen quite generally, that is, so long as one disregards simplifications which may follow from the special form of equation $Af = 0$. If one knows nothing more about equation $Af = 0$ than that it admits the $r$-term group $X_1f \ldots X_rf$ and that there is no linear identity between $Af$ and $X_1f \ldots X_rf$, then the integration of $Af = 0$ certainly cannot be reduced to the integration of auxiliary equations whose orders are lower than those of the auxiliary equations required above.

It is manifest that the integration problem discussed is completely analogous to the problem of solving an algebraic equation whose coefficients belong to a given domain of rationality and whose Galois group is known. The reduction of both problems to auxiliary equations of the lowest possible order proceeds quite analogously.

In the foregoing we have used several propositions without communicating their proofs. We do not wish to enter more closely into these proofs, but merely observe the following.

The first proposition given without proof was to the effect that, as soon as all the solutions of the complete system (39) on \mbox{\Go{lie-tg-III-en-S-709}{p.~709}} have been found, by forming the expressions:
\[
X_{m+k}\omega_\nu,\quad X_{m+k}X_{m+j}\omega_\nu \ldots,
\]
and thus by mere differentiation one can find all the solutions of a certain smaller complete system, system (41). The proof of this proposition is extremely simple and rests solely on the concept of conjugate subgroups. The reader will find a less short proof, which is, however, purely analytic and of a more elementary character, in Vol.~25 of the Math. Ann., on pp.~83--89.

Further, we stated without proof that the \textit{orders} of the auxiliary equations required cannot be lowered. The proof of this assertion lies deeper. It rests on the invariant theory of the infinite group of all point transformations and on the application of this theory to finite continuous groups, in which the theory of similarity plays an especially important role.

In a separate work, which will be devoted to differential invariants and the theory of integration, we intend to enter more closely into all these and certain other points.

In mathematics, insofar as it deals with differential equations, two directions can be distinguished. The one aims
\Folio{713}{Chapter 28}{lie-III-later}{\PrintNumber{713}{713}}at introducing new functions and seeks criteria for whether given differential equations can be integrated by known classes of functions. The other direction asks for criteria of the equivalence of differential equations, in particular for criteria of whether given differential equations can be brought into a form \textit{which is integrable}. The criteria in question are supplied to it by the theory of differential invariants, and the reduction of the given differential equations to the integrable forms, when it is possible at all, requires the integration of certain complete systems which admit known groups.

The second of the two directions discussed falls completely within the theory of transformation groups. Recent investigations have shown that the first direction too, insofar as it has hitherto been developed, stands in close relation to the theory of transformation groups; we shall briefly return to these investigations in the concluding chapter.

With this paragraph, the general investigations on composition that we wished to give in the present chapter are concluded. We turn now to investigations of a more particular nature, namely, as already announced on \mbox{\Go{lie-tg-III-en-S-667}{p.~667}}, to investigations of the composition of groups with at most six parameters.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{136}

Here we seek all possible compositions of \textit{two-} and \textit{three-}term groups.

The infinitesimal transformations of a \textit{two-}term group are either interchangeable or they are not; there are therefore only two different compositions of two-term groups, namely:
\hypertarget{lie-tg-III-en-Kap-28-Eq-42}{}
\begin{equation}\tag{42}
\boxed{(X_1 X_2) = 0} \qquad \boxed{(X_1 X_2) = X_1 f}
\end{equation}
(cf. Vol.~I, pp.~591 f.). Every two-term group is therefore integrable, a fact we already mentioned on \mbox{\Go{lie-tg-III-en-S-681}{p.~681}}.

If a \textit{three-}term group $X_1f$, $X_2f$, $X_3f$ is not its own derived group, then it is certainly integrable, for its first derived group is then at most two-term, its second consequently at most
\Folio{714}{Chapter 28}{lie-III-later}{\PrintNumber{714}{714}}one-term and its third certainly zero-term. Every non-integrable three-term group is therefore necessarily its own derived group. But according to Vol.~I, p.~263, Proposition 8, a three-term group which is its own derived group never contains an invariant two-term subgroup. On the other hand, it certainly contains non-invariant two-term subgroups; it consequently has, by \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}} of the present volume, the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-43}{}
\begin{equation}\tag{43}
(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f.
\end{equation}
Thus every non-integrable three-term group is equally composed with the general projective group on the straight line.

Let now $X_1 f$, $X_2 f$, $X_3 f$ be an integrable three-term group, but one which contains a non-invariant two-term subgroup, say the subgroup $X_2 f$, $X_3 f$. Then by \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}, the group $X_2 f$, $X_3 f$ contains a one-term subgroup, say $X_2 f$, which is invariant in the entire three-term group and is contained in an invariant two-term subgroup of the three-term group, say in the subgroup $X_1 f$, $X_2 f$. Thus the composition of our three-term group is represented by relations of the form:
\[
(X_2 X_3) = \alpha X_2 f,\quad (X_1 X_2) = \beta X_2 f,\quad (X_1 X_3) = X_1 f + \gamma X_2 f
\]
By forming the identity between $X_1 f$, $X_2 f$, $X_3 f$ one obtains immediately $\beta = 0$. If one sets further:
\[
\overline{X}_1 f = X_1 f + \lambda X_2 f,
\]
one obtains:
\[
(\overline{X}_1 X_3) = \overline{X}_1 f + \{(\alpha - 1)\lambda + \gamma\} X_2 f,\quad (\overline{X}_1 X_2) = 0,
\]
As soon as $\alpha \neq 1$, therefore, one can make the coefficient $\gamma$ equal to zero if it does not vanish of itself. But if $\alpha = 1$ and $\gamma \neq 0$, one introduces $\gamma X_2 f$ as the new $X_2 f$ and thereby arranges that $\gamma = 1$. One thus obtains the two compositions:
\hypertarget{lie-tg-III-en-Kap-28-Eq-44}{}
\begin{equation}\tag{44}
(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = c X_2 f
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-28-Eq-45}{}
\begin{equation}\tag{45}
(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = X_1 f + X_2 f,
\end{equation}
where in the first $c$ is an essential parameter which cannot be eliminated.

Thus the compositions of all integrable three-term groups which contain a non-invariant two-term subgroup have been found.

Every remaining integrable three-term group $G_3$ contains only
\Folio{715}{Chapter 28}{lie-III-later}{\PrintNumber{715}{715}}invariant two-term subgroups. If now all one-term subgroups too were invariant in the three-term group, then evidently all the infinitesimal transformations of the group would be interchangeable by pairs and we would have the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-46}{}
\begin{equation}\tag{46}
(X_1 X_2) = 0,\quad (X_2 X_3) = 0,\quad (X_3 X_1) = 0.
\end{equation}
We can therefore assume that our $G_3$ does not contain exclusively invariant one-term subgroups, and thus that the adjoint group of $G_3$ actually permutes the infinitesimal transformations of $G_3$ among themselves.

If now we represent the $\infty^2$ infinitesimal transformations of our $G_3$ by points of a plane, every two-term subgroup of $G_3$ is represented by a straight line, and this straight line remains at rest under the adjoint group of $G_3$, for the subgroup is invariant in $G_3$. Since now every infinitesimal transformation of $G_3$ belongs to a two-term subgroup, there must be a continuous family of such straight lines which remain invariant under the adjoint group. On the other hand, the adjoint group actually transforms the points of the plane, so it cannot leave all straight lines invariant. Accordingly, that family of invariant straight lines must form a plane pencil whose vertex evidently represents an invariant one-term subgroup of $G_3$.

We can assume that $X_1 f$ is the invariant one-term subgroup just discussed and that $X_1 f$, $\lambda X_2 f + \mu X_3 f$ are the $\infty^1$ invariant two-term subgroups to which $X_1 f$ belongs. Then relations of the form:
\[
(X_1 X_2) = \alpha X_1 f,\quad (X_1 X_3) = \beta X_1 f,\quad (X_2 X_3) = \gamma X_1 f.
\]
hold. If $\alpha$ and $\beta$ were not both zero here, one could choose:
\[
\overline{X}_2 f = X_2 f + \nu X_1 f,\quad \overline{X}_3 f = X_3 f + \varrho X_1 f
\]
in such a way that $(\overline{X}_2 \overline{X}_3) = 0$, and then $\overline{X}_2 f$, $\overline{X}_3 f$ would be a non-invariant two-term subgroup of our three-term group. Accordingly $\alpha = \beta = 0$, and $\gamma$, which of course cannot also vanish, can be made equal to $1$. Thus we obtain only the one composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-47}{}
\begin{equation}\tag{47}
(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f.
\end{equation}

Since all possible compositions of three-term groups have now been found, we can state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{64} \gesperrt{\textit{If a three-term group is not integrable, it is simple and has the composition:}}
\Folio{716}{Chapter 28}{lie-III-later}{\PrintNumber{716}{716}}
\begin{equation}\tag{43}
\boxed{(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f}
\end{equation}
\gesperrt{\textit{it is thus equally composed with the general projective group on the straight line. If a three-term group is integrable and contains non-invariant two-term subgroups, then it has one of the two compositions:}}
\begin{equation}\tag{44}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = c X_2 f}
\end{equation}
\gesperrt{\textit{and:}}
\begin{equation}\tag{45}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = X_1 f + X_2 f}
\end{equation}
\gesperrt{\textit{if finally it contains no non-invariant two-term subgroup, then it either has the composition:}}
\begin{equation}\tag{47}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f}
\end{equation}
\gesperrt{\textit{or its infinitesimal transformations are interchangeable by pairs; it thus has the composition:}}
\begin{equation}\tag{46}
\boxed{(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = 0}\,.
\end{equation}
\gesperrt{\textit{The parameter $c$ in composition (44) is essential and cannot be eliminated.}}

There are thus five types in all of compositions of three-term groups, but among these types one, namely type (44), contains an arbitrary parameter. Among the $\infty^1$ types represented by composition (44), however, there are two which differ quite essentially from the remaining $\infty^1$; these are the two which belong to the values $c = 1$ and $c = 0$. For $c = 1$ it is the case that any two independent infinitesimal transformations of the group $X_1 f$, $X_2 f$, $X_3 f$ generate a two-term subgroup, and for $c = 0$ the group $X_1 f$, $X_2 f$, $X_3 f$ contains not merely the one invariant two-term subgroup $X_1 f$, $X_2 f$ but $\infty^1$ such invariant subgroups, namely $X_1 f$, $\lambda X_2 f + \mu X_3 f$.

\medskip

If one has in some way found the composition:
\[
(Y_i Y_k) = \sum_{1}^{3}{}^{s} c_{iks} Y_s f \range{i, k = 1, 2, 3}
\]
\Folio{717}{Chapter 28}{lie-III-later}{\PrintNumber{717}{717}}of a three-term group $Y_1 f$, $Y_2 f$, $Y_3 f$, it is desirable to be able to establish as quickly as possible to which of the types given in \mbox{\Go{lie-tg-III-en-Thm-64}{Theorem~64}} this composition belongs. We shall briefly explain how one can do this.

If $G_3$: $Y_1 f$, $Y_2 f$, $Y_3 f$ is its own derived group, so that the determinant:
\hypertarget{lie-tg-III-en-Kap-28-Eq-48}{}
\begin{equation}\tag{48}
\begin{vmatrix}
c_{121} & c_{122} & c_{123} \\
c_{231} & c_{232} & c_{233} \\
c_{311} & c_{312} & c_{313}
\end{vmatrix}
\end{equation}
does not vanish, $G_3$ necessarily has composition (43). To bring its composition into this normal form, set $X_2 f$ equal to any infinitesimal transformation $e_1 Y_1 f + e_2 Y_2 f + e_3 Y_3 f$ in general position and then determine an infinitesimal transformation $\Sigma \varepsilon_k Y_k f$ so that:
\[
(X_2,\; \Sigma \varepsilon_k Y_k) = \omega \mathbin{.} \Sigma \varepsilon_k Y_k f
\]
holds. For $\omega$ one obtains (see Vol.~I, p.~590) a quadratic equation with two non-vanishing roots $\omega_1$ and $-\omega_1$; one can therefore choose $X_1 f$ and $X_3 f$ so that:
\[
(X_2 X_3) = \omega_1 X_3 f,\quad (X_2 X_1) = -\omega_1 X_1 f
\]
holds. Finally, if one puts $\omega_1 X_2 f$ for $X_2 f$, one obtains:
\[
(X_1 X_2) = X_1 f,\quad (X_2 X_3) = X_3 f
\]
and from the identity between $X_1 f$, $X_2 f$, $X_3 f$ follows $(X_1 X_3) = \lambda X_2 f$, where $\lambda \neq 0$ and can, by a suitable choice of $X_1 f$, be made equal to $2$.

If the first derived group of $G_3$ is only two-term, if therefore determinant (48) is zero without all its two-rowed minors vanishing, then $G_3$ has one of the two compositions (44) and (45), but in the first case $c \neq 0$. Which of the two cases occurs depends on whether $G_3$ contains two distinct invariant one-term subgroups or not, and this can be decided by rational operations.

Finally, if the derived group of $G_3$ is only one-term, then $G_3$ has either composition (44) for $c = 0$ or composition (47); which of the two depends once again on whether there are in $G_3$ two invariant one-term subgroups or only one.

A very graphic picture of the individual compositions is obtained if one interprets the $\infty^2$ infinitesimal transformations of the group $X_1 f$, $X_2 f$, $X_3 f$ as points of a plane, and now
\Folio{718}{Chapter 28}{lie-III-later}{\PrintNumber{718}{718}}for each of the compositions found one draws the figures formed by its two-term subgroups and its invariant subgroups. For composition (43) one then obtains as images of the two-term subgroups the $\infty^1$ tangents of a nondegenerate conic section which remains invariant under the adjoint group (see \mbox{\Go{lie-tg-III-en-S-13}{p.~13}} ff.). In the other cases, the two-term subgroups are represented either by two pencils of straight lines (in case (44) for $c \neq 1$), or by one pencil of straight lines (in case (45) and in case (47)), or finally every straight line of the plane is the image of a two-term subgroup (in cases (44) for $c = 1$ and (47)). We leave further details to the reader.

\medskip

We shall now give a second method which leads to the determination of all possible compositions of a three-term group.

If:
\hypertarget{lie-tg-III-en-Kap-28-Eq-49}{}
\begin{equation}\tag{49}
(\Xi_i \Xi_k) = \sum_{1}^{3}{}^{s} c_{iks} \Xi_s f \range{i, k = 1, 2, 3;\; k \equiv i + 1 \;\mathrm{mod.}\; 3}
\end{equation}
is the composition of a three-term group $G_3$ and we put:
\[
\sum x_i \Xi_i f = Xf,\quad \sum y_k \Xi_k f = Yf,
\]
where the $x$ and $y$ are understood to be parameters, then $(XY)$ takes the form $\Sigma z_s \Xi_s f$, where:
\hypertarget{lie-tg-III-en-Kap-28-Eq-50}{}
\begin{equation}\tag{50}
z_s = \begin{vmatrix}
c_{12s} & c_{23s} & c_{31s} \\
x_3 & x_1 & x_2 \\
y_3 & y_1 & y_2
\end{vmatrix}
\range{s = 1, 2, 3}
\end{equation}
holds. If therefore we interpret the $x$, $y$, $z$ as homogeneous point coordinates of a plane, it is clear that the composition of our $G_3$ determines a certain reciprocity in this plane, for by (50), to every straight line having the line coordinates $u_1 : u_2 : u_3$ the point:
\hypertarget{lie-tg-III-en-Kap-28-Eq-50p}{}
\begin{equation}\tag{50$'$}
z_s = c_{12s} u_3 + c_{23s} u_1 + c_{31s} u_2 \range{s = 1, 2, 3}
\end{equation}
is associated.

We can also represent our reciprocity by a single equation:
\hypertarget{lie-tg-III-en-Kap-28-Eq-50pp}{}
\begin{equation}\tag{50$''$}
\sum_{1}^{3}{}^{s} (c_{12s} u_3 + c_{23s} u_1 + c_{31s} u_2) v_s = 0
\end{equation}
between line coordinates; but this equation can be brought in a familiar way into the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-50ppp}{}
\begin{equation}\tag{50$'''$}
P + G = 0,
\end{equation}
\Folio{719}{Chapter 28}{lie-III-later}{\PrintNumber{719}{719}}where $P = 0$ represents a polar system and $G$ the reciprocity determined by a certain straight line. Indeed, one obtains:
\hypertarget{lie-tg-III-en-Kap-28-Eq-51}{}
\begin{equation}\tag{51}
P = \sum \bigl\{ c_{ikj} u_j v_j + \tfrac{1}{2}(c_{kjk} + c_{jii})(u_i v_k + u_k v_i) \bigr\},
\end{equation}
where $i$, $k$, $j$ is any cyclic permutation of the numbers $1$, $2$, $3$. On the other hand, one obtains:
\hypertarget{lie-tg-III-en-Kap-28-Eq-52}{}
\begin{equation}\tag{52}
G = \frac{1}{2} \begin{vmatrix}
c_{122} + c_{133} & c_{233} + c_{211} & c_{311} + c_{322} \\
v_1 & v_2 & v_3 \\
u_1 & u_2 & u_3
\end{vmatrix}.
\end{equation}
We still have to establish what particular properties our reciprocity possesses.

The Jacobi identity yields three relations between the $c_{iks}$ which can be written as follows:
\hypertarget{lie-tg-III-en-Kap-28-Eq-53}{}
\begin{equation}\tag{53}
\left\{\begin{gathered}
c_{12s}(c_{311} + c_{322}) + c_{23s}(c_{122} + c_{133}) + c_{31s}(c_{233} + c_{211}) = 0 \\
\range{s = 1, 2, 3}.
\end{gathered}\right.
\end{equation}
Now if first determinant (48) is not equal to zero, then these equations are equivalent to the three relations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-54}{}
\begin{equation}\tag{54}
c_{311} + c_{322} = c_{122} + c_{133} = c_{233} + c_{211} = 0
\end{equation}
the reciprocity $(50''')$ therefore reduces to the polar system $P = 0$, which on account of (54) has precisely determinant (48) as its determinant and is hence certainly the polar system of a nondegenerate curve of the second class. If we bring the curve of the second class in question to the form $u_1 u_3 - u_2^2 = 0$ by a linear homogeneous transformation of the line coordinates, our reciprocity takes the form:
\[
u_1 v_3 + u_3 v_1 - 2 u_2 v_2 = 0,
\]
whence by comparison with $(50'')$ it follows that equations (49) take the familiar form:
\[
(\Xi_1 \Xi_2) = \Xi_1 f,\quad (\Xi_1 \Xi_3) = 2 \Xi_2 f,\quad (\Xi_2 \Xi_3) = \Xi_3 f
\]

If now secondly determinant (48) is equal to zero, then $P = 0$ is always the polar system of a degenerate curve of the second class. For if equations (54) are satisfied, (48) is precisely the determinant of the polar system, so the polar system is certainly degenerate. If, on the other hand, equations (54) are not satisfied, then the straight line:
\hypertarget{lie-tg-III-en-Kap-28-Eq-55}{}
\begin{equation}\tag{55}
u_1 : u_2 : u_3 = c_{122} + c_{133} : c_{233} + c_{211} : c_{311} + c_{322}
\end{equation}
does not vanish identically. But from (53) it follows that an identically vanishing point corresponds to this straight line under the reciprocity $(50'')$.
\Folio{720}{Chapter 28}{lie-III-later}{\PrintNumber{720}{720}}Now since the straight line (55) makes $G$ identically equal to zero, it is clear that an identically vanishing point corresponds to it also in the polar system $P = 0$, and thus that this polar system is degenerate.

The degenerate polar system $P = 0$ can be brought by a linear homogeneous transformation of the line coordinates either to the form $u_1 v_2 + u_2 v_1 = 0$ or to the form $u_1 v_1 = 0$, if it does not vanish identically altogether. If the straight line (55) does not vanish identically, then in the first case it necessarily satisfies the equations $u_1 = u_2 = 0$, in the second the equation $u_1 = 0$, while in the third case it remains arbitrary. In every case, however, we can choose the line coordinates so that our straight line (55) satisfies the equations $u_1 = u_2 = 0$. It follows that our reciprocity $(50'')$ can always be brought into one of the four forms:
\hypertarget{lie-tg-III-en-Kap-28-Eq-56}{}
\begin{equation}\tag{56}
\left\{\begin{aligned}
u_1 v_2 + u_2 v_1 + c(u_1 v_2 - u_2 v_1) &= 0 \\
u_1 v_1 + c'(u_1 v_2 - u_2 v_1) &= 0 \\
u_1 v_2 - u_2 v_1 &= 0 \\
0 &= 0
\end{aligned}\right.
\end{equation}
Here the parameter $c$ is essential, whereas $c'$, if it does not vanish, can be made equal to 1 by a suitable choice of line coordinates.

By comparing (56) with $(50'')$ one now immediately obtains the remaining compositions of three-term groups, and indeed essentially in the form of \mbox{\Go{lie-tg-III-en-Thm-64}{Theorem~64}}.

Finally we shall briefly discuss a third method, which is admittedly less elementary but all the more far-reaching.

Every three-term group of point transformations or of contact transformations can be written as a group of homogeneous contact transformations. Its infinitesimal transformations are then determined by their characteristic functions:
\[
H_k(x_1, x_2 \ldots,\; p_1, p_2 \ldots) \range{k = 1, 2, 3}
\]
where the $H_k$ are homogeneous of the first order in the $p$ and the relations:
\[
(H_i H_k) = \sum_{1}^{3}{}^{s} c_{iks} H_s \range{i, k = 1, 2, 3}
\]
determine the composition of the group (see Vol.~II, Chap.~18).

The three functions $H_1, H_2, H_3$ now determine a homogeneous function group (loc. cit., p.~213) which is evidently at most three-term and whose functions are not all homogeneous of order zero
\Folio{721}{Chapter 28}{lie-III-later}{\PrintNumber{721}{721}}in the $p$. This function group cannot be one-term, for otherwise it could not contain three homogeneous functions of the first order $H_1, H_2, H_3$ between which there is no linear relation $\Sigma c_k H_k = 0$ with constant coefficients. If it is two-term, then, if one chooses the variables appropriately by means of a homogeneous contact transformation, it can be brought to one of the two canonical forms $p_1, x_1$ and $p_1, x_2$. Thus the characteristic functions $H_1, H_2, H_3$ of our group of homogeneous contact transformations in the new variables assume either the form:
\[
H_k = \varphi_k(x_1) p_1 \range{k = 1, 2, 3}
\]
or the form:
\[
H_k = \varphi_k(x_2) p_1 \range{k = 1, 2, 3},
\]
but these are evidently groups of point transformations, the first on the straight line and the second in the plane.

If $H_1, H_2, H_3$ determine a three-term homogeneous function group, it can be given one of the three canonical forms:
\[
p_1, x_1, p_2;\quad p_1, x_1, x_2;\quad p_1, x_2, x_3
\]
In the first case, $H_1, H_2, H_3$ is a three-term group of homogeneous contact transformations of the plane, but by Vol.~II, p.~410, Theorem 65, this group is reducible and can therefore be transferred by a homogeneous contact transformation into a group of point transformations of the plane. In the second case, $H_1, H_2, H_3$ is already itself a group of point transformations of the plane. In the third case, finally, all $(H_i H_k) = 0$.

We have therefore

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{16} \textit{Every three-term group of homogeneous contact transformations whose infinitesimal transformations are not interchangeable by pairs can be transferred by a homogeneous contact transformation either into a group of point transformations on the straight line or into a group of point transformations of the plane.}

Since we now know all three-term groups of point transformations on the straight line and in the plane (see \mbox{\Go{lie-tg-III-en-S-6}{p.~6}} and \mbox{\Go{lie-tg-III-en-S-57}{p.~57}}), we can immediately write down all the compositions which occur in three-term groups. Naturally, we find in this way the same compositions as before.

Incidentally, the foregoing developments accomplish still more, for they show that the following proposition holds:

\par\Needspace{4\baselineskip}
\Folio{722}{Chapter 28}{lie-III-later}{\PrintNumber{722}{722}}
\LieSatz{lie-tg-III-en}{28}{17} \textit{If $H_1 \ldots H_r$ is an $r$-term group of homogeneous contact transformations whose infinitesimal transformations are not interchangeable by pairs, and if the number of terms of the homogeneous function group determined by $H_1 \ldots H_r$ is smaller than four, then the group $H_1 \ldots H_r$ can be transferred by a homogeneous contact transformation into a group of homogeneous contact transformations of a straight line or of a plane.}

Since we have earlier determined all groups of homogeneous contact transformations on the straight line and in the plane, we can immediately give all the compositions which an $r$-term group of the nature discussed here can have.

In general, the theory of homogeneous function groups is a powerful means of deriving such general propositions, but we shall content ourselves with those communicated.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{137}

We now turn to the determination of all the compositions which a four-term group $G_4$ can have.

Our $G_4$ certainly contains three-term subgroups. If it contains in particular a non-invariant $G_3$: $X_1 f, X_2 f, X_3 f$, then by \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}, it either has the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{gathered}
\begin{aligned}
(X_1 X_2) &= X_1 f + \alpha X_4 f \\
(X_1 X_3) &= 2 X_2 f + \beta X_4 f \\
(X_2 X_3) &= X_3 f + \gamma X_4 f \\
(X_i X_4) &= \lambda_i X_4 f
\end{aligned} \\
\range{i = 1, 2, 3}
\end{gathered}\right.
\end{equation}
or $G_3$ contains an invariant two-term subgroup contained in an invariant three-term subgroup $\Gamma_3$ of $G_4$. In the second case $G_4$ is certainly integrable, for the invariant three-term subgroup $\Gamma_3$ contains an invariant two-term subgroup and is therefore certainly integrable, hence so is $G_4$ (cf. \mbox{\Go{lie-tg-III-en-S-680}{p.~680}}, Proposition 6). In the first case we begin by introducing $X_2 f + \frac{1}{2} \beta X_4 f$ as the new $X_2 f$ and thereby obtain $\beta = 0$. Then we form the identity between $X_1 f, X_3 f, X_4 f$ and obtain $\lambda_2 = 0$. The identities between $X_1 f, X_2 f, X_4 f$ and between $X_2 f, X_3 f, X_4 f$ now immediately yield $\lambda_1 = \lambda_3 = 0$. Finally we introduce $X_1 f + \alpha X_4 f$ as the new $X_1 f$ and $X_3 f + \gamma X_4 f$ as the new $X_3 f$, upon which we obtain the composition:
\Folio{723}{Chapter 28}{lie-III-later}{\PrintNumber{723}{723}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-58}{}
\begin{equation}\tag{58}
\left\{\begin{gathered}
(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f \\
(X_1 X_4) = (X_2 X_4) = (X_3 X_4) = 0.
\end{gathered}\right.
\end{equation}
Evidently this is a non-integrable four-term group.

We now know that every $G_4$ containing a non-invariant $G_3$ is either integrable or has composition (58). On the other hand, it can easily be shown that every $G_4$ containing only invariant $G_3$ is integrable. Indeed, by Vol.~I, p.~593, Theorem 106, every one-term subgroup of $G_4$ belongs to at least one three-term subgroup of $G_4$. Thus $G_4$ certainly contains two distinct three-term subgroups $G_3$ and $\Gamma_3$. In our case these two subgroups are invariant in $G_4$; the two-term subgroup they have in common (loc. cit., p.~211, Proposition 7 and p.~264, Proposition 10) is therefore also invariant in $G_4$. But from this it follows that the two invariant subgroups $G_3$ and $\Gamma_3$ of $G_4$ are integrable, and hence $G_4$ is itself integrable. Accordingly we have

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{18} \textit{Every non-integrable four-term group has composition (58).}

Since the derived group of an integrable $G_4$ is at most three-term and since, on the other hand, the derived group of a $G_4$ of composition (58) is precisely three-term, we have at the same time

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{19} \textit{The first derived group of a four-term group is at most three-term.}

Before proceeding to the integrable four-term groups, we wish to interpose some considerations. We wish, namely, to determine directly the compositions of all four-term groups which contain a three-term simple group. These groups are naturally not integrable, so we find no new groups by this route; the method of which we make use, however, is extremely fruitful and can also be of great service in treating the non-integrable five- and six-term groups.

Let $G_4$ be a four-term group which contains a three-term simple group $G_3$. Then we can assume that this $G_3$ is generated by $X_1 f, X_2 f, X_3 f$ and that the relations:
\[
(X_1 X_2) = X_1 f,\quad (X_1 X_3) = 2 X_2 f,\quad (X_2 X_3) = X_3 f
\]
hold. Now if $G_3$ were not invariant in $G_4$, then (cf. \mbox{\Go{lie-tg-III-en-S-694}{p.~694}}, Proposition 13, and \mbox{\Go{lie-tg-III-en-S-696}{p.~696}}) it would have to contain an invariant two-term subgroup, which is not the case. Thus $G_3$ is invariant in $G_4$. If therefore we represent the $\infty^3$ infinitesimal transformations $\Sigma e_k X_k f$ by points in an ordinary triply extended space, the plane $e_4 = 0$ which is the image of $G_3$ remains invariant under the adjoint group $E_1 f \ldots E_4 f$ of $G_4$.

\Folio{724}{Chapter 28}{lie-III-later}{\PrintNumber{724}{724}}
\begin{kleindruck}
Now the group $E_1 f, E_2 f, E_3 f$ transforms the points of the plane $e_4 = 0$ by a three-term projective group which obviously coincides with the adjoint group of $G_3$; in this plane it therefore leaves an isolated nondegenerate conic section invariant (see \mbox{\Go{lie-tg-III-en-S-13}{p.~13}} ff.). On the other hand, the group $E_1 f, E_2 f, E_3 f$ is invariant in the adjoint group of $G_4$, and hence the conic section discussed must remain invariant under the whole adjoint group of $G_4$ and therefore under $E_4 f$ also (see Vol.~I, pp.~586 f.). But since a nondegenerate conic section does not admit more than three independent infinitesimal projective transformations of its plane (see \mbox{\Go{lie-tg-III-en-S-88}{p.~88}}, Proposition 2), there must be among the $\infty^3$ infinitesimal transformations $\Sigma \lambda_k E_k f$ at least one which leaves all the points of the plane $e_4 = 0$ at rest. If finally one takes account of the fact that $E_1 f, E_2 f, E_3 f$ transform the points of the plane $e_4 = 0$ by a three-term group, one recognizes that $X_4 f$ can be so chosen that $E_4 f$ leaves every point of the plane $e_4 = 0$ at rest.

If $X_4 f$ has been chosen in the manner indicated, then $E_4 f$, which also leaves the point $e_1 = e_2 = e_3 = 0$ invariant (see \mbox{\Go{lie-tg-III-en-S-673}{p.~673}}), evidently has the form:
\[
E_4 f = \varrho \left( e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3} \right),
\]
and thus three relations of the form:
\[
(X_i X_4) = \varrho X_i f \range{i = 1, 2, 3}.
\]
hold. But the identity between $X_1 f, X_2 f, X_4 f$ immediately yields $\varrho = 0$, hence it follows that every four-term group which contains a three-term simple group has composition (58).

To find all non-integrable four-term groups one would now still have to seek those among them which do not contain a three-term simple group. Naturally one would find that there are no groups of this kind, but the necessary considerations would amount to a repetition of what was said on \mbox{\Go{lie-tg-III-en-S-722}{p.~722}}, so we do not enter into them.
\end{kleindruck}

We now still have to determine the compositions of all four-term integrable groups. In doing so it is advantageous at first to exclude all the groups containing a three-term subgroup with infinitesimal transformations interchangeable by pairs, and afterwards to treat these groups separately.

\textit{Let $G_4$ be a four-term integrable group which contains no three-term subgroup with infinitesimal transformations interchangeable by pairs.} The first derived group of $G_4$ is then also integrable, and indeed can evidently be only three-, two- or one-term. We must therefore treat these three cases in turn.

If the first derived group of $G_4$ is \textit{three-term}, we can assume that it is generated by $X_1 f, X_2 f, X_3 f$ and that its composition possesses one of the normal forms (44), (45) and (47) of Theorem
\Folio{725}{Chapter 28}{lie-III-later}{\PrintNumber{725}{725}}64, \mbox{\Go{lie-tg-III-en-S-715}{p.~715}} f. Of these three cases, however, as can be shown, only the third can occur.

Indeed, if one of the first two cases occurs, then the group $X_1 f, X_2 f, X_3 f$ has a composition of the form:
\[
(X_1 X_2) = 0,\quad (X_1 X_3) = X_1 f,\quad (X_2 X_3) = c \varepsilon X_1 f + c X_2 f,
\]
where $\varepsilon$ always vanishes for $c \neq 1$ and for $c = 1$ is either $= 0$ or $= 1$. For $c \neq 0$ the group $X_1 f, X_2 f$ is here the second derived group of $G_4$ and as such is invariant in $G_4$. On the other hand, for $c = 0$, $X_1 f$ and $X_2 f$ are evidently the only two invariant one-term subgroups of the first derived group of $G_4$. Thus even then the group $X_1 f, X_2 f$ is invariant in $G_4$. Hence under all circumstances relations of the form:
\[
(X_1 X_4) = \lambda X_1 f + \mu X_2 f,\quad (X_2 X_4) = \nu X_1 f + \varrho X_2 f
\]
hold. But since the first derived group of $G_4$ is supposed to be three-term, $(X_3 X_4)$ cannot be free of $X_3 f$, and we can therefore assume that it has the form:
\[
(X_3 X_4) = X_3 f + \alpha X_1 f + \beta X_2 f
\]
If we now form the identities between $X_1 f, X_3 f, X_4 f$ and between $X_2 f, X_3 f, X_4 f$ and on the one occasion take into account only the factor of $X_1 f$ and on the other only that of $X_2 f$, we obtain:
\[
- 1 - \mu c \varepsilon = 0,\quad c \varepsilon \mu - c = 0,
\]
two equations which on account of the relation between $\varepsilon$ and $c$ are incompatible with one another. Accordingly, the occurrence of either of the first two cases is indeed excluded.

In the third case the group $X_1 f, X_2 f, X_3 f$ has the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-59}{}
\begin{equation}\tag{59}
(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f,
\end{equation}
hence $X_1 f$ is the second derived group of $G_4$ and as such is invariant in $G_4$, that is:
\hypertarget{lie-tg-III-en-Kap-28-Eq-60}{}
\begin{equation}\tag{60}
(X_1 X_4) = c X_1 f.
\end{equation}
Further, the $\infty^1$ two-term groups $X_1 f,\allowbreak{} a X_2 f + b X_3 f$ are all invariant in the group $X_1 f, X_2 f, X_3 f$, and are therefore transformed under the adjoint group of $G_4$ by at most a one-term group. Since, moreover, in the plane space of the $\infty^3$ infinitesimal transformations of $G_4$ they are represented by a plane pencil of straight lines, it is clear that at least one among them is invariant also in $G_4$. We can now, without altering relations (59), imagine $X_2 f$ and $X_3 f$ to be selected so that precisely $X_1 f, X_2 f$ becomes an invariant subgroup of $G_4$, and we now have
\Folio{726}{Chapter 28}{lie-III-later}{\PrintNumber{726}{726}}for the determination of the composition of our $G_4$ two further relations of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-61}{}
\begin{equation}\tag{61}
\left\{\begin{aligned}
(X_2 X_4) &= \alpha X_1 f + \beta X_2 f \\
(X_3 X_4) &= \gamma X_1 f + \delta X_2 f + \varepsilon X_3 f.
\end{aligned}\right.
\end{equation}
Here neither $\beta$ nor $\varepsilon$ can vanish, since otherwise the first derived group of our $G_4$ would not be three-term.

Since $\beta \neq 0$, we can make it equal to $1$. Once this is done, we introduce $X_4 f - \alpha X_3 f + \gamma X_2 f$ as the new $X_4 f$ and thereby arrange that $\alpha = \gamma = 0$. If we then form the identity between $X_2 f, X_3 f, X_4 f$, it being the only one not already satisfied of itself, we obtain $c - \varepsilon - 1 = 0$. Hence $c \neq 1$ must hold, and our relations (61) now have the form:
\[
(X_2 X_4) = X_2 f,\quad (X_3 X_4) = \delta X_2 f + (c - 1) X_3 f \range{c \neq 1}.
\]
If finally we introduce $X_3 f + \lambda X_2 f$ here as the new $X_3 f$, then as soon as $c \neq 2$ we can ensure by a suitable choice of $\lambda$ that $\delta$ becomes zero. But if $c = 2$ and $\delta \neq 0$, we introduce $\delta X_2 f$ as the new $X_2 f$ and $\delta X_1 f$ as the new $X_1 f$, whereby $\delta = 1$.

Accordingly we find only the two compositions:
\hypertarget{lie-tg-III-en-Kap-28-Eq-62}{}
\begin{equation}\tag{62}
\left\{\begin{gathered}
\begin{aligned}
&(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f \\
&(X_1 X_4) = c X_1 f,\quad (X_2 X_4) = X_2 f,\quad (X_3 X_4) = (c - 1) X_3 f
\end{aligned} \\
\range{c \neq 1}
\end{gathered}\right.
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-28-Eq-63}{}
\begin{equation}\tag{63}
\left\{\begin{aligned}
&(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = X_1 f \\
&(X_1 X_4) = 2 X_1 f,\quad (X_2 X_4) = X_2 f,\quad (X_3 X_4) = X_2 f + X_3 f.
\end{aligned}\right.
\end{equation}

If the first derived group of our $G_4$ is \textit{two-term}, we can assume that it is generated by $X_1 f$ and $X_2 f$. If $X_1 f$ and $X_2 f$ are not interchangeable, then the first derived group of the group $X_1 f, X_2 f$ is necessarily invariant in $G_4$. If, on the other hand, $(X_1 X_2) = 0$, then the family of the $\infty^1$ one-term groups $a X_1 f + b X_2 f$ is transformed under the adjoint group of $G_4$ by at most a two-term group and hence at least one of them remains invariant. We can therefore assume under all circumstances that $X_1 f$ is invariant in $G_4$, so that relations of the form:
\begin{gather*}
(X_1 X_2) = \varepsilon X_1 f,\quad (X_1 X_3) = \alpha X_1 f,\quad (X_1 X_4) = \beta X_1 f \\
(X_2 X_3) = \lambda X_1 f + \mu X_2 f,\quad (X_2 X_4) = \lambda' X_1 f + \mu' X_2 f \\
(X_3 X_4) = \nu X_1 f + \varrho X_2 f
\end{gather*}
hold.

Now if $\varepsilon \neq 0$, the Jacobi identities between $X_1 f, X_2 f, X_3 f$, between $X_1 f, X_2 f, X_4 f$ and between
\Folio{727}{Chapter 28}{lie-III-later}{\PrintNumber{727}{727}}$X_1 f, X_3 f, X_4 f$ would yield immediately $\mu = \mu' = \varrho = 0$. Hence, contrary to our assumption, the first derived group of our $G_4$ would be only one-term. Accordingly $\varepsilon = 0$. Further, one of the infinitesimal transformations $a X_3 f + b X_4 f$ is certainly interchangeable with $X_1 f$, so we can put, say, $\alpha = 0$.

If $\lambda$ and $\mu$ both vanished, then $X_1 f, X_2 f, X_3 f$ would be a three-term subgroup of our $G_4$ whose infinitesimal transformations would be interchangeable by pairs. But we have excluded this case for the time being; hence $\lambda$ and $\mu$ are not both equal to zero, so by a suitable choice of $X_2 f$ and $X_3 f$ we can arrange that $(X_2 X_3)$ becomes either $= X_2 f$ or $= X_1 f$.

In the first case we introduce further $X_4 f - \mu' X_3 f + \varrho X_2 f$ as the new $X_4 f$ and thus obtain the relations:
\begin{align*}
(X_1 X_2) &= 0, & (X_1 X_3) &= 0, & (X_2 X_3) &= X_2 f \\
(X_1 X_4) &= \beta X_1 f, & (X_2 X_4) &= \lambda' X_1 f, & (X_3 X_4) &= \nu X_1 f.
\end{align*}
The identity between $X_2 f, X_3 f, X_4 f$, the only one not yet satisfied of itself, now yields $\lambda' = 0$. Consequently $\beta$ cannot vanish, for otherwise $X_1 f, X_2 f$ and $X_4 f$ would be interchangeable by pairs. We of course make $\beta = 1$, and, finally introducing $X_3 f - \nu X_1 f$ as the new $X_3 f$, we find the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-64}{}
\begin{equation}\tag{64}
\left\{\begin{aligned}
(X_1 X_2) &= 0,\quad & (X_1 X_3) &= 0,\quad & (X_2 X_3) &= X_2 f \\
(X_1 X_4) &= X_1 f,\quad & (X_2 X_4) &= 0,\quad & (X_3 X_4) &= 0.
\end{aligned}\right.
\end{equation}

In the second case we introduce $X_4 f - \lambda' X_3 f + \nu X_2 f$ as the new $X_4 f$ and obtain the relations:
\begin{align*}
(X_1 X_2) &= 0, & (X_1 X_3) &= 0, & (X_2 X_3) &= X_1 f \\
(X_1 X_4) &= \beta X_1 f, & (X_2 X_4) &= \mu' X_2 f, & (X_3 X_4) &= \varrho X_2 f.
\end{align*}
The identity between $X_2 f, X_3 f, X_4 f$ yields here $\mu' = \beta$. Naturally $\beta$ cannot vanish, since otherwise $X_1 f, X_2 f, X_4 f$ would be interchangeable by pairs; it can thus be made equal to $1$. If finally we introduce $X_3 f - \varrho X_2 f$ as the new $X_3 f$, we arrive at the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-65}{}
\begin{equation}\tag{65}
\left\{\begin{aligned}
(X_1 X_2) &= 0,\quad & (X_1 X_3) &= 0,\quad & (X_2 X_3) &= X_1 f \\
(X_1 X_4) &= X_1 f,\quad & (X_2 X_4) &= X_2 f,\quad & (X_3 X_4) &= 0.
\end{aligned}\right.
\end{equation}

If the first derived group of our $G_4$ is \textit{one-term}, we can assume that it is generated by $X_1 f$. Then all six expressions $(X_i X_k)$ depend solely on $X_1 f$, so we can choose $X_2 f$ and $X_3 f$ so that:
\[
(X_1 X_2) = 0,\quad (X_1 X_3) = 0
\]
\Folio{728}{Chapter 28}{lie-III-later}{\PrintNumber{728}{728}}holds. Evidently $(X_2 X_3)$ must now not vanish, since otherwise $X_1 f, X_2 f, X_3 f$ would be interchangeable by pairs, so we can put $(X_2 X_3) = X_1 f$, while:
\[
(X_1 X_4) = \alpha X_1 f,\quad (X_2 X_4) = \beta X_1 f,\quad (X_3 X_4) = \gamma X_1 f
\]
holds. The identity between $X_2 f, X_3 f, X_4 f$ now yields the equation $\alpha = 0$, and moreover we can also make $\beta = \gamma = 0$ by introducing $X_4 f - \beta X_3 f + \gamma X_2 f$ as the new $X_4 f$. Accordingly our $G_4$ would contain the three infinitesimal transformations $X_1 f, X_2 f, X_4 f$ interchangeable by pairs, which cannot be the case. We see from this that under the assumption made the first derived group of our $G_4$ cannot be one-term.

Having determined the compositions of all integrable $G_4$ which contain no three-term subgroup with infinitesimal transformations interchangeable by pairs, we need only seek the compositions of all $G_4$ which contain such a subgroup.

Before determining these groups, we shall prove a general proposition which can be applied to them immediately. The proposition reads:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{20} \textit{If an $r$-term group whose infinitesimal transformations are not all interchangeable by pairs contains an $(r - 1)$-term subgroup with infinitesimal transformations interchangeable by pairs, then it always contains also an invariant $(r - 1)$-term subgroup with infinitesimal transformations interchangeable by pairs; moreover, it is integrable.}

Indeed, let $X_1 f \ldots X_r f$ or $G_r$ be the $r$-term group in question, and let $X_1 f \allowbreak{}\ldots X_{r-1} f$ or $G_{r-1}$ be the $(r - 1)$-term subgroup whose infinitesimal transformations are interchangeable by pairs; thus let:
\[
(X_i X_k) = 0 \range{i, k = 1 \ldots r - 1}.
\]
If $G_{r-1}$ is not itself already invariant in $G_r$, then there are in $G_r$ $\infty^1$ subgroups conjugate to $G_{r-1}$ which are transformed by the adjoint group of $G_r$ either by a two-term or by a three-term group (see \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}). Here, however, only the first of these two cases can occur, since the three-term general projective group of a singly extended manifold evidently is not isomorphic to our $G_r$. Accordingly, by the theorem cited, the $\infty^1$ subgroups of $G_r$ conjugate to $G_{r-1}$ have in common an $(r - 2)$-term subgroup invariant in $G_r$, say $X_1 f$
\Folio{729}{Chapter 28}{lie-III-later}{\PrintNumber{729}{729}}$\ldots X_{r-2} f$, which is itself contained in an invariant $(r - 1)$-term subgroup of $G_r$, say in $X_1 f \allowbreak{}\ldots X_{r-2} f,\allowbreak{} X_r f$. But then (see \mbox{\Go{lie-tg-III-en-S-687}{p.~687}}) the $\infty^1$ subgroups of $G_r$ conjugate to $G_{r-1}$ can be represented in the form $X_1 f \allowbreak{}\ldots X_{r-2} f,\allowbreak{} X_{r-1} f + \lambda X_r f$, and since they are all equally composed with $G_{r-1}$ we necessarily have:
\[
(X_1 X_r) = (X_2 X_r) = \cdots = (X_{r-2} X_r) = 0,
\]
that is, $G_r$ contains an invariant $(r - 1)$-term subgroup $X_1 f \allowbreak{}\ldots X_{r-2} f,\allowbreak{} X_r f$ whose infinitesimal transformations are interchangeable by pairs.

The first part of Proposition 20 is thus proved. But the second part, namely that $G_r$ is integrable, follows simply from the fact that the infinitesimal transformations of the first derived group of $G_r$ are necessarily interchangeable by pairs.

We now return once again to the particular case $r = 4$. On the basis of Proposition 20 we are certain that every $G_4$ of the required nature possesses a composition of the following form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-66}{}
\begin{equation}\tag{66}
\left\{\begin{gathered}
\begin{aligned}
&(X_1 X_2) = 0,\quad (X_1 X_3) = 0,\quad (X_2 X_3) = 0 \\
&(X_i X_4) = c_{i1} X_1 f + c_{i2} X_2 f + c_{i3} X_3 f
\end{aligned} \\
\range{i = 1, 2, 3}.
\end{gathered}\right.
\end{equation}
If we now interpret the $\infty^3$ infinitesimal transformations $\Sigma e_k X_k f$ of our $G_4$ as points in a plane $R_3$ and imagine this $R_3$ transformed by the adjoint group $E_1 f \ldots E_4 f$ of $G_4$, it is clear that the plane $e_4 = 0$ remains invariant. Indeed, $E_1 f, E_2 f, E_3 f$ leave all the points of this plane at rest, and at most:
\[
E_4 f = \sum_{js}^{1, 2, 3} c_{js} e_j \frac{\partial f}{\partial e_s}
\]
actually transforms the points of the plane in question.

To bring composition (66) into the simplest possible normal forms, it is necessary only to introduce as the new $X_1 f, X_2 f, X_3 f$ three independent infinitesimal transformations linearly deduced from $X_1 f, X_2 f, X_3 f$ such that the expressions $(X_i X_4)$ become as simple as possible. But this amounts simply to simplifying the form of $E_4 f$ as much as possible by a linear homogeneous transformation of $e_1, e_2, e_3$, since from the coefficients of $E_4 f$ one can at any time read off the form of the expressions $(X_i X_4)$. The reduction of $E_4 f$ to its simplest normal forms, however, we have
\Folio{730}{Chapter 28}{lie-III-later}{\PrintNumber{730}{730}}already performed earlier when we determined all the types of linear homogeneous groups in three variables. We therefore only need to take from the table on \mbox{\Go{lie-tg-III-en-S-116}{p.~116}} ff. all the types of one-term groups contained in it, and we can then immediately give all the types of $G_4$ of composition (66).

As normal forms of $E_4 f$ we obtain in this way the following six:
\begin{align*}
&e_1 \frac{\partial f}{\partial e_1} + a e_2 \frac{\partial f}{\partial e_2} + c e_3 \frac{\partial f}{\partial e_3}, \\
&e_3 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + c \left(e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3}\right) \\
&e_3 \frac{\partial f}{\partial e_1} + e_1 \frac{\partial f}{\partial e_2} \\
&e_3 \frac{\partial f}{\partial e_1} + e_1 \frac{\partial f}{\partial e_2} + e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3} \\
&e_3 \frac{\partial f}{\partial e_2}, \quad e_3 \frac{\partial f}{\partial e_2} + e_1 \frac{\partial f}{\partial e_1} + e_2 \frac{\partial f}{\partial e_2} + e_3 \frac{\partial f}{\partial e_3},
\end{align*}
where, in order not to have to distinguish too many cases, in the first normal form we have combined into one three which are listed separately on \mbox{\Go{lie-tg-III-en-S-119}{p.~119}}. In addition, the case in which $E_4 f$ vanishes identically must still be taken into account. Corresponding to these normal forms of $E_4 f$, we now obtain the following normal forms of composition (66):
\hypertarget{lie-tg-III-en-Kap-28-Eq-67}{}
\begin{equation}\tag{67}
\boxed{\begin{gathered}
(X_1 X_4) = X_1 f,\quad (X_2 X_4) = a X_2 f,\quad (X_3 X_4) = c X_3 f,\quad (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-en-Kap-28-Eq-68}{}
\begin{equation}\tag{68}
\boxed{\begin{gathered}
(X_1 X_4) = c X_1 f,\; (X_2 X_4) = (1 + c) X_2 f,\; (X_3 X_4) = X_1 f + c X_3 f,\; (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-en-Kap-28-Eq-69}{}
\begin{equation}\tag{69}
\boxed{\begin{gathered}
(X_1 X_4) = X_2 f,\quad (X_2 X_4) = 0,\quad (X_3 X_4) = X_1 f,\quad (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-en-Kap-28-Eq-70}{}
\begin{equation}\tag{70}
\boxed{\begin{gathered}
(X_1 X_4) = X_1 f + X_2 f,\; (X_2 X_4) = X_2 f,\; (X_3 X_4) = X_1 f + X_3 f,\; (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-en-Kap-28-Eq-71}{}
\begin{equation}\tag{71}
\boxed{(X_1 X_4) = 0,\; (X_2 X_4) = 0,\; (X_3 X_4) = X_2 f,\; (X_i X_k) = 0 \range{i,\, k = 1,\, 2,\, 3}}
\end{equation}
\hypertarget{lie-tg-III-en-Kap-28-Eq-72}{}
\begin{equation}\tag{72}
\boxed{\begin{gathered}
(X_1 X_4) = X_1 f,\; (X_2 X_4) = X_2 f,\; (X_3 X_4) = X_2 f + X_3 f,\; (X_i X_k) = 0 \\
{\scriptstyle (i,\, k = 1,\, 2,\, 3)}
\end{gathered}}
\end{equation}
\hypertarget{lie-tg-III-en-Kap-28-Eq-73}{}
\begin{equation}\tag{73}
\boxed{(X_1 X_4) = 0,\; (X_2 X_4) = 0,\; (X_3 X_4) = 0,\; (X_i X_k) = 0 \range{i,\, k = 1,\, 2,\, 3}}\,.
\end{equation}

\Folio{731}{Chapter 28}{lie-III-later}{\PrintNumber{731}{731}}
Finally, one would have to investigate whether one of these seven compositions is perhaps superfluous. But one can easily convince oneself that none is superfluous. Indeed, a $G_4$ could obviously belong to two distinct ones of our seven classes only if it contained two distinct invariant three-term subgroups with infinitesimal transformations interchangeable by pairs, say the two $X_1 f, X_2 f, X_3 f$ and $X_1 f, X_2 f, X_4 f$. In this case, apart from $(X_3 X_4)$ all the bracket expressions would evidently be zero and $(X_3 X_4)$ would be linearly deducible from $X_1 f$ and $X_2 f$, and thus could, if it were not equal to zero, be brought to the form $(X_3 X_4) = X_2 f$. The case assumed can therefore, as soon as $X_1 f \ldots X_4 f$ are not all interchangeable by pairs, occur only when $E_4 f$ can take the penultimate of the normal forms given on \mbox{\Go{lie-tg-III-en-S-730}{p.~730}}; that is, the groups (71) and (73) are the only ones among the groups (67) $\ldots$ (73) which contain two distinct invariant $G_3$ with transformations interchangeable by pairs.

The seven groups enumerated above thus represent seven distinct types of compositions. Two of these types, however, contain arbitrary parameters, and here it should indeed be noted that at least relations (67) do not represent as many distinct compositions as there are distinct systems of values $a, c$. One recognizes this at once if one, for example, interchanges $a$ and $c$. But we need not enter into this point more closely. It suffices to mention that it is in any case impossible to remove from (67) either of the two parameters $a$ and $c$. As to composition (68), on the other hand, the situation is such that to two distinct values of $c$ there always correspond two distinct compositions.

If one determines the number of terms of the first derived group for each of the groups (67)$\ldots$(73), the following results. The first derived group is three-term in case (67) when neither $a$ nor $c$ vanishes, in case (68) for $c \neq 0$ and $\neq -1$, and in cases (70) and (72). It is two-term in case (67) for $c = 0$, $a \neq 0$\EDNote{fn130}{731}{*)}{The case $a = 0$, $c \neq 0$ obviously need not be mentioned separately.}, in case (68) for $c = 0$ and $= -1$, and finally in case (69). The first derived group of group (67) is one-term when $a = c = 0$, as is the first derived group of group (71).

Among the groups (67), therefore, those in which $a$ and $c$ are not both different from zero occupy a distinguished position. Among them there are, however, others which in a certain respect
\Folio{732}{Chapter 28}{lie-III-later}{\PrintNumber{732}{732}}are distinguished. Indeed, if the three numbers $1, a, c$ are all different from one another, then a group of composition (67) contains only three invariant one-term subgroups, namely $X_1 f, X_2 f$ and $X_3 f$. If, on the other hand, two and only two of the numbers $1, a, c$ are equal (in this case one can obviously assume either that $a = 1$ and $c \neq 1$ or that $a = c = 0$), the group contains, besides the invariant one-term subgroup $X_1 f$, $\infty^1$ distinct subgroups of this kind. If finally $a = c = 1$, every one-term subgroup $e_1 X_1 f + e_2 X_2 f + e_3 X_3 f$ is invariant in $G_4$, and moreover every linear manifold of infinitesimal transformations of $G_4$ generates a subgroup of $G_4$.

We now assemble our results on the four-term groups:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{65} \gesperrt{\textit{If a four-term group is not integrable, it contains an invariant three-term simple group and has composition (58) on \mbox{\Go{lie-tg-III-en-S-723}{p.~723}}. If it is integrable but contains no three-term subgroup with infinitesimal transformations interchangeable by pairs, then it has one of the compositions (62), (63), (64), (65) on \mbox{\Go{lie-tg-III-en-S-726}{p.~726}} and \mbox{\Go{lie-tg-III-en-S-727}{p.~727}}. If finally it is integrable and contains a three-term subgroup with infinitesimal transformations interchangeable by pairs, then it has one of the compositions (67)$\ldots$(73) on \mbox{\Go{lie-tg-III-en-S-730}{p.~730}}.}}

Since composition (65) is obviously obtained from composition (62) if one gives the parameter $c$ the value $c = 1$ excluded there, we can say that in all there are eleven different types of compositions of four-term groups. One of these types, however, contains two essential parameters, and two types each contain one essential parameter. To obtain a graphic idea of these types, one does well to determine for each individual type the invariant three-, two- and one-term subgroups which occur and to draw in the plane a projection of the figure formed by these subgroups in the $R_3$ of the $\infty^3$ infinitesimal transformations of the group in question. If one can also indicate the non-invariant three- and two-term subgroups without making the figure confusing, so much the better. For the compositions containing essential parameters one must, incidentally, draw separate figures for certain special values of these parameters.

\par\Needspace{5\baselineskip}
\Folio{733}{Chapter 28}{lie-III-later}{\PrintNumber{733}{733}}
\LiePar{lie-tg-III-en}{138}

In this paragraph we seek all the compositions which a non-integrable $G_5$ or $G_6$ can have.

If a $G_5$ contains a simple three-term subgroup $G_3$ of composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-74}{}
\begin{equation}\tag{74}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f,
\end{equation}
it is certainly not integrable. We first consider the case where $G_5$ contains such a $G_3$.

Either $G_3$ is contained in no four-term subgroup of $G_5$ or it is contained in one. In the first case $G_3$ is invariant neither in a four-term subgroup of $G_5$ nor in $G_5$ itself. Thus there are in $G_5$ $\infty^2$ subgroups conjugate to $G_3$ which are permuted among themselves by the adjoint group of $G_5$ through a transitive group $\gamma$ isomorphic to $G_5$. Since $G_3$ is simple and is contained in no larger subgroup of $G_5$, it follows at once that this group $\gamma$ is holoedrically isomorphic to $G_5$, hence five-term, and that it transforms the doubly extended manifold of the $\infty^2$ subgroups conjugate to $G_3$ primitively (see Vol.~I, p.~483, Theorem 85 and p.~521, Theorem 91). Accordingly, our $G_5$ is equally composed with a five-term primitive group of the plane, hence by \mbox{\Go{lie-tg-III-en-S-35}{p.~35}}, \mbox{\Go{lie-tg-III-en-Thm-5}{Theorem~5}}, with the special linear group $p,\allowbreak{} q,\allowbreak{} xq,\allowbreak{} xp - yq,\allowbreak{} yp$.

If, on the other hand, $G_3$ is contained in a $G_4$, we can assume that $X_1 f \ldots X_4 f$ is this $G_4$ and, moreover, by \mbox{\Go{lie-tg-III-en-S-722}{p.~722}}, that the equations:
\[
(X_1 X_4) = 0, \quad (X_2 X_4) = 0, \quad (X_3 X_4) = 0
\]
hold. Now if $G_4$ is invariant in $G_5$, the first derived group of $G_4$, thus precisely $G_3$, is invariant also in $G_4$.
If, however, $G_4$ is not invariant in $G_5$, then by \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}, \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, it contains either a two- or a three-term invariant subgroup which is also invariant in $G_5$. But by \mbox{\Go{lie-tg-III-en-S-26}{p.~26}}, \mbox{\Go{lie-tg-III-en-Thm-3}{Theorem~3}}, $G_4$ contains no invariant two-term subgroup at all and only one invariant three-term subgroup, namely $G_3$. Hence also here it follows that $G_3$ is invariant in $G_5$.

From what has been said it follows that under the assumption made, $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_5 f$ too is a four-term subgroup of $G_5$; we can therefore assume that also:
\[
(X_1 X_5) = 0, \quad (X_2 X_5) = 0, \quad (X_3 X_5) = 0
\]
\Folio{734}{Chapter 28}{lie-III-later}{\PrintNumber{734}{734}}holds. If we now form the identities between $X_4 f, X_5 f$ and one each of the transformations $X_1 f, X_2 f, X_3 f$, it follows that:
\[
\bigl((X_4 X_5) X_1\bigr) = \bigl((X_4 X_5) X_2\bigr) = \bigl((X_4 X_5) X_3\bigr) = 0,
\]
consequently $(X_4 X_5)$ must be free of $X_1 f, X_2 f, X_3 f$. If therefore $(X_4 X_5) \neq 0$, we can ensure by a suitable choice of $X_4 f$ and $X_5 f$ that $(X_4 X_5) = X_4 f$.

We can express this result briefly as follows. If a $G_5$ contains a three-term simple group which is contained in a four-term subgroup of $G_5$, it is equally composed either with the five-term group:
\[
p,\; xp,\; x^2 p,\; q,\; yq
\]
of the plane or with the five-term group:
\[
p,\; xp,\; x^2 p,\; q,\; r
\]
of space.

\medskip

We now seek all non-integrable $G_5$ which contain no three-term simple subgroup. It will however transpire that there are no such groups at all.

If a non-integrable $G_5$ contains no $G_3$ of composition (74), then each of its three-term subgroups is integrable and thus by \mbox{\Go{lie-tg-III-en-S-681}{p.~681}}, Proposition 8, is contained in at least one four-term subgroup of $G_5$. Of course, the four-term subgroups of $G_5$ do not contain a subgroup of composition (74) either and hence by \mbox{\Go{lie-tg-III-en-S-723}{p.~723}} are also integrable. But among these four-term subgroups of $G_5$ none can be invariant in $G_5$, since otherwise $G_5$ would itself be integrable. Accordingly from \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}, it follows that $G_5$ has the following composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-75}{}
\begin{equation}\tag{75}
\begin{gathered}
\left\{\begin{aligned}
(X_1 X_2) &= \phantom{2} X_1 f + \alpha_1 X_4 f + \alpha_2 X_5 f \\
(X_1 X_3) &= 2 X_2 f + \beta_1 X_4 f + \beta_2 X_5 f \\
(X_2 X_3) &= \phantom{2} X_3 f + \gamma_1 X_4 f + \gamma_2 X_5 f \\
(X_i X_{3+\mu}) &= \varrho_{i\mu} X_4 f + \sigma_{i\mu} X_5 f \\
(X_4 X_5) &= a X_4 f + b X_5 f
\end{aligned}\right. \\
{\scriptstyle (i = 1,\, 2,\, 3;\; \mu = 1,\, 2)\,.}
\end{gathered}
\end{equation}

If $a$ and $b$ are not both zero, we can assume that $(X_4 X_5) = X_4 f$; then $X_4 f$ itself, as the first derived group of the invariant subgroup $X_4 f, X_5 f$ of our $G_5$, is invariant in $G_5$, and thus the expressions $(X_i X_4)$ depend solely on $X_4 f$. If we put $X_4 f = 0$, we obtain from (75) the composition of a group isomorphic to $G_5$, a
\Folio{735}{Chapter 28}{lie-III-later}{\PrintNumber{735}{735}}$G_4$. This $G_4$ certainly contains by \mbox{\Go{lie-tg-III-en-S-722}{p.~722}} a $G_3$ of composition (74). Thus we can conclude that it is possible to introduce into relations (75) such expressions $X_i f + \lambda_i X_5 f$ that $\alpha_2 = \beta_2 = \gamma_2 = 0$, while the expressions $(X_i X_4)$ still depend subsequently only on $X_4 f$. When this has been done, $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_4 f$ evidently generate a four-term group which by \mbox{\Go{lie-tg-III-en-S-722}{p.~722}} contains a $G_3$ of composition (74), so our $G_5$ also contains such a $G_3$. We thus arrive at a contradiction.

If $a$ and $b$ are both zero, the invariant two-term subgroup $X_4 f, X_5 f$ is represented in the $R_4$ of the $\infty^4$ infinitesimal transformations of our $G_5$ by a straight line which remains invariant under the adjoint group $E_1 f \ldots E_5 f$ of $G_5$. But since $E_4 f$ and $E_5 f$ evidently leave all points of this straight line at rest, it is clear that the $\infty^1$ points of the straight line are transformed by the adjoint group of $G_5$ through a projective group $\gamma$ which is isomorphic to the $G_3$ of composition (74). Because of the simplicity of this $G_3$, $\gamma$, if it is not the general projective group of the straight line, can therefore only be zero-term.

If $\gamma$ is zero-term, then each of the $\infty^1$ one-term groups $\lambda X_4 f + \mu X_5 f$ is invariant in $G_5$. It therefore follows in exactly the same way as above when $(X_4 X_5) = X_4 f$ that $G_5$ contains a three-term group of composition (74). Since this will not do, this case does not arise at all.

Now if, on the other hand, $\gamma$ is the general projective group of the straight line, then $E_1 f, E_2 f, E_3 f$ must transform the points of the straight line $e_1 = e_2 = e_3 = 0$ by a three-term projective group of composition (74). Accordingly, the reduced infinitesimal transformations $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$ which indicate how $E_1 f, E_2 f, E_3 f$ transform the points $e_4 : e_5$ of this straight line must generate a three-term linear homogeneous group in the variables $e_4, e_5$ which possesses composition (74). We can therefore imagine $X_4 f$ and $X_5 f$ to be chosen so that:
\[
\overline{E}_1 f = e_5 \frac{\partial f}{\partial e_4}, \quad \overline{E}_2 f = \frac{1}{2}\left(e_4 \frac{\partial f}{\partial e_4} - e_5 \frac{\partial f}{\partial e_5}\right), \quad \overline{E}_3 f = - e_4 \frac{\partial f}{\partial e_5}
\]
Now $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$ are evidently completely determined by the coefficients $\varrho_{i\mu},\allowbreak{} \sigma_{i\mu}$ in equations (75), and these coefficients conversely by $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$. Thus it follows that the penultimate row of equations (75) now has the form:
\Folio{736}{Chapter 28}{lie-III-later}{\PrintNumber{736}{736}}
\begin{align*}
(X_1 X_4) &= 0, & (X_2 X_4) &= -\tfrac{1}{2} X_4 f, & (X_3 X_4) &= X_5 f, \\
(X_1 X_5) &= - X_4 f, & (X_2 X_5) &= \phantom{-}\tfrac{1}{2} X_5 f, & (X_3 X_5) &= 0,
\end{align*}
while of course $(X_4 X_5) = 0$.

If we now put:
\begin{align*}
\overline{X}_1 f &= X_1 f + \lambda_1 X_4 f + \lambda_2 X_5 f \\
\overline{X}_3 f &= X_3 f + \mu_1 X_4 f + \mu_2 X_5 f,
\end{align*}
then it follows from (75) that:
\begin{align*}
(X_1 X_2) &= \overline{X}_1 f + (\alpha_1 - \tfrac{1}{2}\lambda_1) X_4 f + (\alpha_2 - \tfrac{3}{2}\lambda_2) X_5 f \\
(X_2 X_3) &= \overline{X}_3 f + (\beta_1 - \tfrac{3}{2}\mu_1) X_4 f + (\beta_2 - \tfrac{1}{2}\mu_2) X_5 f,
\end{align*}
thus we can choose the $\lambda$ and $\mu$ so that:
\[
(X_1 X_2) = \overline{X}_1 f, \quad (X_2 X_3) = \overline{X}_3 f
\]
holds. The identity between $X_1 f,\allowbreak{} X_2 f,\allowbreak{} \overline{X}_3 f$ finally yields:
\[
\bigl((X_1 X_3) X_2\bigr) = 0,
\]
which evidently is possible only if $(\overline{X}_1 \overline{X}_3) = 2 X_2 f$. Thus also in the present case our $G_5$ contains a $G_3$ of composition (74).

Thus it is proved that there are no non-integrable five-term groups of the nature assumed here at all. Hence we have

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{66} \gesperrt{\textit{Every non-integrable five-term group $G_5$ contains a simple three-term subgroup $G_3$. If this $G_3$ is contained in no larger subgroup of $G_5$, then $G_5$ is equally composed with the special linear group:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-76}{}
\begin{equation}\tag{76}
\boxed{p,\; q,\; xq,\; xp - yq,\; yp}
\end{equation}
\gesperrt{\textit{of a plane. In the opposite case, the simple $G_3$ is invariant in $G_5$, and $G_5$ is equally composed either with the group:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-77}{}
\begin{equation}\tag{77}
\boxed{p,\; xp,\; x^2 p,\; q,\; yq}
\end{equation}
\gesperrt{\textit{of the plane $x, y$, or with the group:}}
\hypertarget{lie-tg-III-en-Kap-28-Eq-78}{}
\begin{equation}\tag{78}
\boxed{p,\; xp,\; x^2 p,\; q,\; r}
\end{equation}
\gesperrt{\textit{of the space $x, y, z$.}}

If a $G_5$ is integrable, then its first derived group is at most four-term and naturally also integrable. In order to find all the compositions of the
\Folio{737}{Chapter 28}{lie-III-later}{\PrintNumber{737}{737}}integrable five-term groups, one would therefore have to go through the integrable groups with at most four parameters individually and see of which five-term groups they can be the first derived groups. But carrying out this idea would cause considerable trouble, so we omit it, especially as in the next chapter we shall become acquainted with a proposition enabling us to judge in advance whether a given integrable group can be the first derived group of another integrable group and which consequently very much reduces the number of cases to be considered. We turn now instead to the determination of all compositions which a six-term non-integrable group can have.

\medskip

If a \textit{six-term} group $G_6$ contains a three-term simple group $G_3$, it is certainly not integrable. We therefore first wish to determine the compositions of all $G_6$ which contain such a simple $G_3$.

The simple $G_3$ contained in $G_6$, which of course possesses the composition:
\begin{equation}\tag{74}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\end{equation}
is either invariant in $G_6$ or it is not invariant.

In the first case $X_1 f, X_2 f, X_3 f$ together with each of the three infinitesimal transformations $X_4 f, X_5 f, X_6 f$ generate a four-term group which naturally has composition (58) on \mbox{\Go{lie-tg-III-en-S-723}{p.~723}}. We can therefore imagine $X_4 f, X_5 f, X_6 f$ to be chosen so that all three yield zero on combination with $X_1 f, X_2 f, X_3 f$. By forming the identities between one each of the transformations $X_1 f, X_2 f, X_3 f$ and two each of the transformations $X_4 f, X_5 f, X_6 f$, we recognize further that the bracket expressions $(X_4 X_5),\allowbreak{} (X_4 X_6),\allowbreak{} (X_5 X_6)$ are all free of $X_1 f, X_2 f, X_3 f$, so that $X_4 f, X_5 f, X_6 f$ generate a three-term group. Since we know all compositions of three-term groups, it is now very easy to indicate what compositions $G_6$ can have in our case.

If secondly $G_3$ is not invariant in $G_6$, three cases are to be distinguished: either $G_3$ is contained in no larger subgroup of $G_6$, or it is contained in a $G_4$ which is contained in no $G_5$, or it is contained in a $G_5$.

I) \textit{The non-invariant simple $G_3$ is contained in no larger subgroup of $G_6$.} In this case $G_6$ is necessarily equally composed with a six-term primitive group of triply
\Folio{738}{Chapter 28}{lie-III-later}{\PrintNumber{738}{738}}extended space (see Vol.~I, Theorem 81, p.~446 and Theorem 91, p.~521), thus either with the projective group of a nondegenerate surface of the second degree or with the group of Euclidean movements of this space (see \mbox{\Go{lie-tg-III-en-S-139}{p.~139}}, \mbox{\Go{lie-tg-III-en-Thm-9}{Theorem~9}}). In the first case $G_6$ is naturally also equally composed with the group $p,\allowbreak{} xp,\allowbreak{} x^2 p,\allowbreak{} q,\allowbreak{} yq,\allowbreak{} y^2 q$ of the plane (see \mbox{\Go{lie-tg-III-en-S-199}{p.~199}}); thus it contains two invariant simple $G_3$, and accordingly the composition in question must already be contained among those discussed above. In the second case $G_6$ certainly contains no invariant simple $G_3$; incidentally, in this case too it is equally composed with a certain group of the plane, namely with the group:
\[
q,\; xq,\; x^2 q,\; p,\; xp + yq,\; x^2 p + 2xyq.
\]

II) \textit{The non-invariant simple $G_3$ is contained in a $G_4$ which in turn is contained in no $G_5$.} The $G_4$ in question then necessarily has the composition:
\hypertarget{lie-tg-III-en-Kap-28-Eq-79}{}
\begin{equation}\tag{79}
\left\{\begin{aligned}
(X_1 X_2) &= X_1 f, & (X_1 X_3) &= 2 X_2 f, & (X_2 X_3) &= X_3 f \\
(X_1 X_4) &= 0, & (X_2 X_4) &= 0, & (X_3 X_4) &= 0.
\end{aligned}\right.
\end{equation}
Since $G_3$ is the first derived group of this $G_4$, $G_4$ cannot be invariant in $G_6$. Since, on the other hand, $G_4$ contains only two invariant subgroups, namely $G_3$ which by assumption is not invariant in $G_6$ and the invariant one-term subgroup $X_4 f$, only two cases are possible: either $G_4$ does not contain any subgroup which is invariant in $G_6$ or the one-term subgroup $X_4 f$ is invariant in $G_6$. In the first case $G_6$ is equally composed with a six-term primitive group of the plane, and thus with the general linear group:
\[
p,\; q,\; xq,\; xp - yq,\; yp,\; xp + yq.
\]
In the second case, the invariant one-term subgroup $X_4 f$ yields the composition of a non-integrable group $\Gamma_5$ isomorphic to $G_6$. This $\Gamma_5$ contains a simple $\Gamma_3$ of composition (74) which is contained in no four-term subgroup of $\Gamma_5$, since otherwise $G_4$: $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_4 f$ would be contained in a five-term subgroup of $G_6$. Accordingly (see \mbox{\Go{lie-tg-III-en-Thm-66}{Theorem~66}}, \mbox{\Go{lie-tg-III-en-S-736}{p.~736}}), $\Gamma_5$ necessarily has the same composition as the group:
\[
xq,\; \tfrac{1}{2}(yq - xp),\; -yp,\; p,\; q
\]
and consequently the composition of our $G_6$ is determined, besides equations (79), by certain equations of the form:
\Folio{739}{Chapter 28}{lie-III-later}{\PrintNumber{739}{739}}\[
\begin{gathered}
\begin{alignedat}{4}
(X_1 X_5) &= - X_6 f &&+ \alpha_1 X_4 f, &\qquad (X_1 X_6) &= && \phantom{+}\beta_1 X_4 f \\
(X_2 X_5) &= \phantom{-}\tfrac{1}{2} X_5 f &&+ \alpha_2 X_4 f, &\qquad (X_2 X_6) &= -\tfrac{1}{2} X_6 f &&+ \beta_2 X_4 f \\
(X_3 X_5) &= && \phantom{+}\alpha_3 X_4 f, &\qquad (X_3 X_6) &= \phantom{-\tfrac{1}{2}} X_5 f &&+ \beta_3 X_4 f \\
(X_4 X_5) &= && \phantom{+}\lambda X_4 f, &\qquad (X_4 X_6) &= && \phantom{+}\mu X_4 f
\end{alignedat} \\
(X_5 X_6) = \nu X_4 f
\end{gathered}
\]
Now the identities between $X_1 f, X_4 f, X_5 f$ and between $X_3 f, X_4 f, X_6 f$ immediately yield $\mu = \lambda = 0$. If further we introduce $X_5 f + 2 \alpha_2 X_4 f$ as the new $X_5 f$ and $X_6 f - 2 \beta_2 X_4 f$ as the new $X_6 f$, then $\alpha_2$ and $\beta_2 = 0$. Finally, the identities between two each of the transformations $X_1 f, X_2 f, X_3 f$ and one each of the transformations $X_5 f, X_6 f$ yield $\alpha_1 = \beta_1 = \alpha_3 = \beta_3 = 0$. All identities are now satisfied of themselves; if therefore $\nu \neq 0$, we can make it equal to $2$. The two compositions that we obtain in this way are represented by the two six-term groups:
\[
p,\; q,\; r,\; xq,\; xp - yq,\; yp
\]
and:
\[
p - yr,\; q + xr,\; r,\; xq,\; xp - yq,\; yp
\]
of ordinary space. Of these the second is a subgroup of the projective group of the linear complex $dz + x\,dy - y\,dx = 0$. It can moreover be brought into such a form that it can be regarded as an irreducible contact transformation group of the plane (see Vol.~II, pp.~445 f.).

III) \textit{The non-invariant simple $G_3$ is contained in a $G_5$.} If this $G_5$ were not invariant in $G_6$, then by \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}, it would contain an invariant three- or four-term subgroup which would at the same time be invariant in $G_6$. It would therefore follow from \mbox{\Go{lie-tg-III-en-Thm-66}{Theorem~66}}, \mbox{\Go{lie-tg-III-en-S-736}{p.~736}}, that $G_5$ must have either composition (77) or composition (78). But in both cases the simple $G_3$ would evidently be invariant in $G_6$, which cannot be the case. Accordingly $G_5$ must be invariant in $G_6$.

Since $G_5$ is to be invariant in $G_6$ whereas the simple $G_3$ contained in it is not to be so, $G_5$ must be equally composed with group (76) on \mbox{\Go{lie-tg-III-en-S-736}{p.~736}}. Accordingly we can assume that $X_1 f, X_2 f, X_3 f$ is the simple $G_3$, that $X_1 f \ldots X_5 f$ stand in the same relations as the five infinitesimal transformations:
\[
xq,\; \tfrac{1}{2}(yq - xp),\; -yp,\; p,\; q,
\]
and that $(X_1 X_6) \ldots (X_5 X_6)$ are free of $X_6 f$. Since, incidentally, the only invariant subgroup of $G_5$, namely the group $X_4 f, X_5 f$
\Folio{740}{Chapter 28}{lie-III-later}{\PrintNumber{740}{740}}is naturally also invariant in $G_6$, we can add that $(X_4 X_6)$ and $(X_5 X_6)$ are also free of $X_1 f, X_2 f, X_3 f$ and of $X_6 f$.

The invariant two-term subgroup $X_4 f, X_5 f$ yields the composition of a $\Gamma_4$ which is meroedrically isomorphic to $G_6$ and contains a simple $\Gamma_3$. This $\Gamma_4$ necessarily has composition (58) on \mbox{\Go{lie-tg-III-en-S-723}{p.~723}}; accordingly we can always choose $X_6 f$ so that $(X_1 X_6),\allowbreak{} (X_2 X_6),\allowbreak{} (X_3 X_6)$ too depend only on $X_4 f$ and $X_5 f$.

Now $X_4 f, X_5 f, X_6 f$ generate an invariant three-term subgroup of our $G_6$. This subgroup is represented in the plane $R_5$ of the $\infty^5$ infinitesimal transformations $\Sigma e_k X_k f$ by a doubly extended plane manifold $\mathsf{E}_2$ which naturally remains invariant under the three-term subgroup $E_1 f, E_2 f, E_3 f$ of the adjoint group of $G_6$. Since now the group $E_1 f, E_2 f, E_3 f$ leaves invariant in the plane $\mathsf{E}_2$ the straight line which corresponds to the invariant subgroup $X_4 f, X_5 f$ of $G_6$, and since it transforms the points of this straight line by a three-term simple projective group, it must transform the points of $\mathsf{E}_2$ also by a three-term simple projective group. Hence, as the table of three-term projective groups of the plane shows (see \mbox{\Go{lie-tg-III-en-S-106}{p.~106}}), it must also leave invariant on $\mathsf{E}_2$ a point outside the mentioned straight line. If we choose $X_6 f$ so that it is represented by this invariant point, then the expressions $(X_1 X_6),\allowbreak{} (X_2 X_6),\allowbreak{} (X_3 X_6)$, which according to the foregoing depend only on $X_4 f$ and $X_5 f$, all become zero. Thus $X_1 f,\allowbreak{} X_2 f,\allowbreak{} X_3 f,\allowbreak{} X_6 f$ generate a four-term subgroup of our $G_6$. The composition of the five-term group $X_1 f \ldots X_5 f$ finally shows that this four-term group is contained in no five-term subgroup of $G_6$. Accordingly we return to case II and obtain no new composition here.

\medskip

Having determined all the compositions of those $G_6$ containing a simple $G_3$, we must still find the compositions of all non-integrable $G_6$ which contain no such $G_3$.

If a $G_6$ contains no simple $G_3$, then all its three-term subgroups, of which it always contains some, are integrable. It follows that every three-term subgroup of $G_6$ is contained in a four-term subgroup. Of course, a four-term subgroup of $G_6$ cannot contain a simple $G_3$ either, and thus by \mbox{\Go{lie-tg-III-en-Thm-65}{Theorem~65}}, \mbox{\Go{lie-tg-III-en-S-732}{p.~732}}, it is certainly integrable and consequently is contained in at least one five-term subgroup. By \mbox{\Go{lie-tg-III-en-Thm-66}{Theorem~66}}, \mbox{\Go{lie-tg-III-en-S-736}{p.~736}},
\Folio{741}{Chapter 28}{lie-III-later}{\PrintNumber{741}{741}}now the five-term subgroups of $G_6$ are also all integrable. Thus our $G_6$ contains only integrable subgroups.

If now $G_6$ is not to be integrable, among its five-term subgroups there can be none invariant in $G_6$. We can therefore apply \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}} on \mbox{\Go{lie-tg-III-en-S-688}{p.~688}} and conclude that the composition of $G_6$ is represented by relations of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-80}{}
\begin{equation}\tag{80}
\left\{\begin{gathered}
\begin{aligned}
(X_1 X_2) &= \phantom{2} X_1 f + a_4 X_4 f + a_5 X_5 f + a_6 X_6 f \\
(X_1 X_3) &= 2 X_2 f + b_4 X_4 f + b_5 X_5 f + b_6 X_6 f \\
(X_2 X_3) &= \phantom{2} X_3 f + c_4 X_4 f + c_5 X_5 f + c_6 X_6 f
\end{aligned} \\
(X_k X_{3+j}) = \sum_{1}^{3}{}^{s} a_{kjs} X_{3+s} f, \quad (X_{3+k} X_{3+j}) = \sum_{1}^{3}{}^{s} b_{kjs} X_{3+s} f \\
\range{k, j = 1, 2, 3}
\end{gathered}\right.
\end{equation}
It is manifest that our $G_6$, if it possesses this composition, is not integrable, for none of its derived groups consists merely of the identity. Thus it remains to be determined whether our $G_6$ can have this composition without containing a simple $G_3$.

The infinitesimal transformations $X_4 f, X_5 f, X_6 f$ generate an invariant three-term subgroup of our $G_6$. This subgroup is represented in the plane $R_5$ of the $\infty^5$ infinitesimal transformations of our $G_6$ by a doubly extended plane manifold $\mathsf{E}_2$ which remains invariant under the adjoint group of $G_6$. Since now the adjoint group of $G_6$ is at most six-term, it transforms the points of $\mathsf{E}_2$ by a projective group with at most six parameters and consequently (see \mbox{\Go{lie-tg-III-en-S-94}{p.~94}}, \mbox{\Go{lie-tg-III-en-Thm-7}{Theorem~7}}) leaves at rest on $\mathsf{E}_2$ either a point or a straight line or a nondegenerate conic section.

If a point of $\mathsf{E}_2$ remains at rest, we can assume that it is the image of the transformation $X_6 f$. Then $X_6 f$ is an invariant one-term subgroup of our $G_6$ and determines the composition of a five-term group isomorphic to $G_6$. This five-term group is evidently not integrable and hence, by \mbox{\Go{lie-tg-III-en-Thm-66}{Theorem~66}}, \mbox{\Go{lie-tg-III-en-S-736}{p.~736}}, certainly contains a simple $G_3$. But to this simple $G_3$ there corresponds a four-term non-integrable subgroup of our $G_6$, so we come to a contradiction, for we saw above that all subgroups of $G_6$ must be integrable.

If a straight line of $\mathsf{E}_2$ remains at rest, then it represents an invariant two-term subgroup of our $G_6$, and we can assume that $X_5 f, X_6 f$ is this invariant subgroup. The group
\Folio{742}{Chapter 28}{lie-III-later}{\PrintNumber{742}{742}}$X_5 f, X_6 f$ then determines the composition of a four-term group isomorphic to $G_6$ which evidently is not integrable and hence by \mbox{\Go{lie-tg-III-en-Thm-65}{Theorem~65}}, \mbox{\Go{lie-tg-III-en-S-732}{p.~732}}, certainly contains a simple $G_3$. But to this simple $G_3$ there corresponds in $G_6$ a five-term non-integrable subgroup of $G_6$, and we thus again arrive at a contradiction.

If under the adjoint group of $G_6$ neither a point nor a straight line remains at rest on $\mathsf{E}_2$, then the adjoint group of $G_6$ transforms the points of $\mathsf{E}_2$ by the three-term projective group of a nondegenerate conic section; moreover, $X_4 f, X_5 f$ and $X_6 f$ are interchangeable by pairs. The first statement follows immediately from \mbox{\Go{lie-tg-III-en-Thm-7}{Theorem~7}} on \mbox{\Go{lie-tg-III-en-S-94}{p.~94}}. The second rests on the fact that, by \mbox{\Go{lie-tg-III-en-S-679}{p.~679}}, Proposition 3, the first derived group of the invariant subgroup $X_4 f, X_5 f, X_6 f$ of $G_6$ must itself be invariant in $G_6$. For the group $X_4 f, X_5 f, X_6 f$ is necessarily integrable, and its first derived group therefore at most two-term. Hence if this first derived group were not zero-term, the adjoint group of $G_6$ would leave invariant on $\mathsf{E}_2$ either a straight line or a point.

Since $X_4 f, X_5 f, X_6 f$ are interchangeable by pairs, $E_4 f, E_5 f, E_6 f$ leave all the points of $\mathsf{E}_2$ at rest, and only $E_1 f, E_2 f, E_3 f$ actually transform these points. The reduced group $\overline{E}_1 f,\allowbreak{} \overline{E}_2 f,\allowbreak{} \overline{E}_3 f$ in the variables $e_4, e_5, e_6$ which indicates how $E_1 f, E_2 f, E_3 f$ transform the points of $\mathsf{E}_2$ can, as one easily convinces oneself (cf. \mbox{\Go{lie-tg-III-en-S-13}{p.~13}} and the table on \mbox{\Go{lie-tg-III-en-S-116}{p.~116}} f.), be brought by a linear homogeneous transformation of the variables $e_4, e_5, e_6$ into the form:
\begin{gather*}
\overline{E}_1 f = - e_5 \frac{\partial f}{\partial e_4} - 2 e_6 \frac{\partial f}{\partial e_5}, \quad \overline{E}_3 f = 2 e_4 \frac{\partial f}{\partial e_5} + e_5 \frac{\partial f}{\partial e_6} \\
\overline{E}_2 f = e_4 \frac{\partial f}{\partial e_4} - e_6 \frac{\partial f}{\partial e_6}
\end{gather*}
Accordingly $X_4 f, X_5 f, X_6 f$ can always be so chosen that the expressions $(X_k X_{3+j})$ ${\scriptstyle (k,\allowbreak{} j = 1,\allowbreak{} 2,\allowbreak{} 3)}$ take the following form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-81}{}
\begin{equation}\tag{81}
\left\{\begin{alignedat}{3}
(X_1 X_4) &= 0, & \qquad (X_1 X_5) &= X_4 f, & \qquad (X_1 X_6) &= 2 X_5 f \\
(X_2 X_4) &= - X_4 f, & (X_2 X_5) &= 0, & (X_2 X_6) &= X_6 f \\
(X_3 X_4) &= - 2 X_5 f, & (X_3 X_5) &= - X_6 f, & (X_3 X_6) &= 0.
\end{alignedat}\right.
\end{equation}
If now we introduce three expressions of the form:
\[
X_i f + \lambda_i X_4 f + \mu_i X_5 f + \nu_i X_6 f \range{i = 1, 2, 3}
\]
as the new $X_1 f, X_2 f, X_3 f$, then by a calculation similar to that on \mbox{\Go{lie-tg-III-en-S-736}{p.~736}} we can arrange that:
\Folio{743}{Chapter 28}{lie-III-later}{\PrintNumber{743}{743}}\[
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\]
holds. Thus here too we arrive at a contradiction, for our $G_6$ was supposed to contain no simple $G_3$.

By the foregoing it is proved that a $G_6$ which is not integrable always contains a simple $G_3$. Since we have determined above all the compositions which a $G_6$ with a simple $G_3$ can have, we now know the compositions of all non-integrable $G_6$ whatsoever, and so can state the theorem:

\par\Needspace{4\baselineskip}
\LieTheorem{lie-tg-III-en}{67} \gesperrt{\textit{If a six-term group $G_6$ is not integrable, then it always contains a three-term simple subgroup $G_3$ which is equally composed with the general projective group on the straight line. If this $G_3$ is invariant in $G_6$, then $G_6$ is equally composed with one of the following groups:}}
\begin{gather*}
[1] \quad \boxed{p,\; xp,\; x^2p,\; q,\; yq,\; y^2q} \qquad
[2] \quad \boxed{p,\; xp,\; x^2p,\; q,\; r,\; yq + czr} \\[4pt]
[3] \quad \boxed{p,\; xp,\; x^2p,\; q,\; r,\; yq + (y + z)r} \qquad
[4] \quad \boxed{p,\; xp,\; x^2p,\; q,\; r,\; yr} \\[4pt]
[5] \quad \boxed{p,\; xp,\; x^2p,\; r,\; yr,\; y^2r}\;.
\end{gather*}
\gesperrt{\textit{If $G_3$ is not invariant in $G_6$, two cases are to be distinguished: either $G_3$ is contained in no larger subgroup of $G_6$ whatsoever, or it is contained in a four-term subgroup which in turn is contained in no larger subgroup of $G_6$. In the first case $G_6$ is equally composed either with the continuous projective group of a nondegenerate surface of the second degree in ordinary space or with the group of Euclidean movements of this space, that is, it is equally composed either with group}} [1] \gesperrt{\textit{or with the group:}}
\[
[6] \quad \boxed{p,\; xp + yq,\; x^2p + 2xyq,\; q,\; xq,\; x^2q}
\]
\gesperrt{\textit{of the plane. In the second case $G_6$ is equally composed either with the general linear group:}}
\[
[7] \quad \boxed{xq,\; xp - yq,\; yp,\; xp + yq,\; p,\; q}
\]
\gesperrt{\textit{of the plane or with the six-term subgroup:}}
\Folio{744}{Chapter 28}{lie-III-later}{\PrintNumber{744}{744}}\[
[8] \quad \boxed{xq,\; xp - yq,\; yp,\; p - yr,\; q + xr,\; r}
\]
\gesperrt{\textit{of the projective group of a certain linear complex in ordinary space or finally with the group:}}
\[
[9] \quad \boxed{xq,\; xp - yq,\; yp,\; p,\; q,\; r}
\]
\gesperrt{\textit{of ordinary space}}\EDNote{fn131}{744}{*)}{Lie carried out the determination of \textit{all} compositions of groups with fewer than seven parameters completely as early as 1874. He simplified the methods used here, which were in part cumbersome, in the years 1883 and 84. On this subject cf. Math. Ann., Vol.~XI, pp.~518 f.; Ges. d. Wiss. zu Kristiania 1882--84; Archiv for Math. 1883--84.}\gesperrt{\textit{.}}

It will have been noticed that in determining the compositions of all the non-integrable five- and six-term subgroups, it is precisely the case which cannot occur at all that causes the most trouble, namely the case in which the non-integrable groups sought contain no three-term simple subgroups. In the next chapter we shall become acquainted with a proposition which makes clear in advance that this case cannot occur and which consequently simplifies this entire investigation.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{139}

We wish to insert here a few remarks which have been developed too little to be accommodated in one of the earlier paragraphs.

First some further matters relating to the adjoint group.

It is easy to see that the adjoint group $E_1 f \ldots E_r f$ of an $r$-term group of composition $c_{iks}$ never contains the infinitesimal transformation:
\[
E f = \sum_{1}^{r}{}^{k} e_k \frac{\partial f}{\partial e_k}
\]
that is, that there is never an identity of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-82}{}
\begin{equation}\tag{82}
E f \equiv \sum_{1}^{r}{}^{j} c_j E_j f
\end{equation}
in which the $c_j$ denote constants. Indeed, identity (82) would have to hold also for $e_k = c_k$, but since $\Sigma e_j E_j f \equiv 0$ (see \mbox{\Go{lie-tg-III-en-S-673}{p.~673}}), it would follow that $E f \equiv 0$, which is meaningless.

But it can also be shown that an identity of the form (82) cannot hold even when the $c_j$ are functions of $e_1 \ldots e_r$. Since by \mbox{\Go{lie-tg-III-en-S-673}{p.~673}} the adjoint group $E_1 f \ldots E_r f$ possesses at least one invariant
\Folio{745}{Chapter 28}{lie-III-later}{\PrintNumber{745}{745}}and since on the other hand the infinitesimal transformations $E_1 f \ldots E_r f$ are all interchangeable with $E f$, the following results at once:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{21} \textit{The invariants of the adjoint group $E_1 f \ldots E_r f$ of an $r$-term group $X_1 f \ldots X_r f$ are not all homogeneous of order zero in the $e$; in particular, the adjoint group always possesses at least one invariant which is homogeneous of the first order in the $e$.}

The proof of the impossibility of an identity (82) in which the $c_j$ are functions of $e_1 \ldots e_r$ admittedly offers no particular difficulties, but it is quite long if one uses solely the aids developed here. We therefore suppress it, especially as in the next chapter we shall become acquainted with means which shorten the proof. We therefore content ourselves with communicating a few consequences that can be drawn from Proposition 21.

The adjoint group $E_1 f \ldots E_r f$ transforms the $R_r$ of the $\infty^r$ finite transformations $\Sigma e_k X_k f$ of the group $X_1 f \ldots X_r f$ in such a way that the origin of coordinates $e_1 = \cdots = e_r = 0$, that is, the identity transformation, remains at rest (see Vol.~I, pp.~278 ff.). Now since by Proposition 21 the adjoint group possesses at least one invariant homogeneous of the first degree, it is clear that under every infinitesimal transformation of the adjoint group which leaves at rest an arbitrarily chosen straight line in general position through the origin of coordinates, all the points of the straight line in question remain at rest. But a straight line through the origin of coordinates represents a one-term subgroup of the group $X_1 f \ldots X_r f$. Consequently this result can also be stated as follows (cf. Vol.~I, p.~259):

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{22} \textit{If $Y f$ is an infinitesimal transformation in general position in an $r$-term group, and if $Y f$ is invariant in a two-term subgroup of the $r$-term group, then this two-term subgroup consists of transformations interchangeable by pairs.}

From this proposition the following results at once:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{28}{23} \textit{If $Y f$ is an infinitesimal transformation in general position in an $r$-term group, the finite transformations of the one-term group generated by $Y f$ are not conjugate to one another within the $r$-term group.}

\medskip

Just as we speak of a first, second, \ldots{} derived group of an $r$-term group $G_r$, so too we can speak of a first, second, \ldots{} adjoint group of $G_r$; here by the first adjoint group we of course mean the adjoint group of $G_r$, by the second adjoint group the adjoint group of the first, and so on.

The various adjoint groups of $G_r$ form a sequence of groups which has a similar significance for the composition of $G_r$ to that of the various derived groups of $G_r$. If the first adjoint group of $G_r$ is $r$-term and is hence its own first adjoint group, then all subsequent adjoint groups of $G_r$ too are $r$-term and coincide with the first adjoint group. If, on the other hand, the first adjoint group of $G_r$ is not $r$-term, then at any rate one of the subsequent adjoint groups of $G_r$, say the
\Folio{746}{Chapter 28}{lie-III-later}{\PrintNumber{746}{746}}$q$-th, must be its own adjoint group and coincide with the adjoint groups which follow it. Especially noteworthy is the case in which some adjoint group of $G_r$ consists merely of the identity transformation. The $r$-term groups in which this case occurs evidently form a counterpart to integrable groups.

By forming adjoint and derived groups one obtains a whole series of further numbers, all characteristic of the composition of $G_r$ and which can serve for the classification of the various compositions. As such numbers we mention the numbers of mutually independent invariants of the various adjoint groups, the number of invariants of the $m$-th adjoint group belonging to the $q$-th derived group, the number of terms of the $m$-th adjoint group of the $q$-th derived group, and so on.

\medskip

On \mbox{\Go{lie-tg-III-en-S-296}{p.~296}} we mentioned that the designation $m$-fold transitive has something awkward about it. This awkwardness consisted in the fact that the designation was not applicable to certain groups. One can avoid this drawback if, to characterize the transitivity of an $r$-term group of $R_n$, one applies fractional numbers as well as integers. We shall briefly indicate how this is to be done.

If one has an $r$-term group $G_r$ of $R_n$, then in any event the following holds. The $R_n$ is transformed intransitively only when precisely $m \geqq 0$ points in mutually general position are kept fixed, and after fixing $m$ such points $P_1 \ldots P_m$, the $R_n$ decomposes into $\infty^{n-n_1}$ $n_1$-times extended invariant manifolds, on each of which the points are transformed transitively. As a first measure of the transitivity of $G_r$ one could then use the number:
\[
m + \frac{n_1}{n}
\]
Having kept $P_1 \ldots P_m$ fixed, one will have to keep precisely $m_1$ further points $Q_1 \ldots Q_{m_1}$ in general and mutually general position fixed in order that $R_n$ decompose into invariant manifolds no longer of $n_1$ dimensions, but of $n_2$ dimensions, where $n_2$ is as large as possible but less than $n_1$. In a similar way one will define the numbers $m_2$ and $n_3$, $m_3$ and $n_4$, \ldots{} and as a measure of the transitivity of $G_r$ will obtain the sequence of numbers:
\[
m + \frac{n_1}{n}, \quad m_1 + \frac{n_2}{n}, \quad m_2 + \frac{n_3}{n}, \cdots
\]
which naturally, since $r$ is finite, eventually terminates. For example, for the general projective group of $R_n$ this sequence consists of just one number, for $n_1, m_1, n_2 \ldots$ all become zero and $m = n + 2$. For the conformal group of $R_3$ one obtains the numbers:
\[
3 + \frac{1}{3},\; 1,
\]
whereas the sequence of numbers:
\[
1 + \frac{2}{3},\; 1 + \frac{1}{3},\; 1
\]
\Folio{747}{Chapter 28}{lie-III-later}{\PrintNumber{747}{747}}represents the measure of the transitivity of the group of Euclidean movements in $R_3$.

The integers $m,\allowbreak{} n_1,\allowbreak{} m_1,\allowbreak{} n_2 \ldots$ just defined stand in a simple relationship to certain numbers with which we have already become acquainted on pp.~218 ff. of Vol.~I. We content ourselves, however, with pointing this out.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{140}

Finally, we wish here to enter briefly into the connection of the theory of higher complex numbers with group theory.

By a higher complex number \deutsch{höhere complexe Zahl} we understand with \gesperrt{Hamilton} (1843), \gesperrt{Grassmann} (1844) and their successors an expression of the form:
\[
u = x_1 e_1 + \cdots + x_n e_n,
\]
where $x_1 \ldots x_n$ denote ordinary complex numbers of the form $\alpha + \beta i$\EDNote{fn132}{747}{*)}{One can of course understand by $x_1 \ldots x_n$ real numbers also.}, whereas $e_1 \ldots e_n$ are not numbers of this kind but units whose particular properties must be fixed by convention.

We stipulate first that two complex numbers $u = \Sigma x_\nu e_\nu$ and $v = \Sigma y_\nu e_\nu$ shall be equal to one another if and only if the $n$ equations $y_\nu = x_\nu$ are satisfied. In this case we say that $e_1 \ldots e_n$ form an irreducible system of units. Further, we determine that addition and subtraction shall be performed according to the ordinary rules, thus:
\[
u \pm v = \sum_{1}^{n}{}^{\nu} x_\nu e_\nu \pm \sum_{1}^{n}{}^{\nu} y_\nu e_\nu = \sum_{1}^{n}{}^{\nu} (x_\nu \pm y_\nu) e_\nu.
\]

As regards multiplication, we define the product of the ordinary complex number $z$ and the higher complex number $u$ by the equation:
\[
z \mathbin{.} u = \sum_{1}^{n}{}^{\nu} z x_\nu \mathbin{.} e_\nu = u \mathbin{.} z,
\]
whereas in forming the product of the two higher complex numbers $u$ and $v$ we assume the distributive law to hold; that is to say, we put:
\[
u v = \sum_{\mu \nu}^{1 \ldots n} x_\mu y_\nu \mathbin{.} e_\mu e_\nu, \quad v u = \sum_{\mu \nu}^{1 \ldots n} x_\mu y_\nu \mathbin{.} e_\nu e_\mu,
\]
\Folio{748}{Chapter 28}{lie-III-later}{\PrintNumber{748}{748}}so that $u v$ and $v u$ are in general different from one another. We define in a corresponding way the product of three or more higher complex numbers.

The concept of a system of higher complex numbers, \textit{insofar as it is defined by this}, was probably first established in full generality by \gesperrt{Grassmann} (1844). But the stipulations thus far are still much too general; one must make further determinations such that the manifold of numbers which can be deduced from numbers of the form $\Sigma x_\nu e_\nu$ by multiplication is somehow limited.

\gesperrt{Grassmann} himself indicated a route to this, but this route leads only to certain, admittedly very interesting, systems of complex numbers which admit very beautiful applications to projective and metric geometry. On the other hand, \gesperrt{Grassmann} curiously overlooked another route leading to systems of complex numbers at least equally interesting and, moreover, far more varied. If \gesperrt{Grassmann} asserts that he has exhausted all kinds of multiplication, or at least all the interesting kinds, this rests on a self-deception which is admittedly pardonable.

The second route consists in introducing the concept of a closed number system, a system whose numbers, when multiplied by one another, always yield numbers of the system again. Here we can evidently assume, without restricting the generality of the investigation, that the system of numbers $\Sigma x_\nu e_\nu$ itself is already closed, which again evidently occurs if and only if relations of the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-83}{}
\begin{equation}\tag{83}
e_\mu e_\nu = \sum_{1}^{n}{}^{s} \gamma_{\mu \nu s} e_s \range{\mu, \nu = 1 \ldots n}
\end{equation}
hold, where the $\gamma_{\mu \nu s}$ are understood to be ordinary complex numbers.

But the concept of a closed number system also requires a further restriction if it is to be applicable in practice. One can require, for example, that at least in general division should be executable, that is, that for given $u$ and $v$ both the equation $w u = v$ and equation $u w = v$ should in general be resolvable with respect to $w$. This requirement leads to the condition that neither of the two determinants:
\hypertarget{lie-tg-III-en-Kap-28-Eq-84}{}
\begin{equation}\tag{84}
\left| \sum_{\mu} \gamma_{\mu \nu s} x_\mu \right| \qquad \left| \sum_{\nu} \gamma_{\mu \nu s} x_\nu \right|
\end{equation}
may vanish identically for all values of $x_1 \ldots x_n$.

\Folio{749}{Chapter 28}{lie-III-later}{\PrintNumber{749}{749}}
One can further require that the associative principle should hold for multiplication, that is, that for any three numbers $u, v, w$ there should always hold:
\hypertarget{lie-tg-III-en-Kap-28-Eq-85}{}
\begin{equation}\tag{85}
(u v) w = u (v w)
\end{equation}
The coefficients $\gamma_{\mu \nu s}$ must then satisfy the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-86}{}
\begin{equation}\tag{86}
\left\{\begin{gathered}
\sum_{1}^{n}{}^{s} \gamma_{\mu \nu s} \gamma_{s \pi \tau} = \sum_{1}^{n}{}^{s} \gamma_{\nu \pi s} \gamma_{\mu s \tau} \\
{\scriptstyle (\mu, \nu, \pi, \tau = 1 \ldots n)}
\end{gathered}\right.
\end{equation}
This concept of a higher system of complex numbers certainly occurs implicitly already in \gesperrt{Hamilton}\EDNote{fn133}{749}{*)}{Incidentally, \gesperrt{Gauss} too evidently already had the general concept of such a system in 1831.}, who in the quaternions also established the number system which, besides the ordinary complex numbers, is by far the most beautiful. To be sure, the general concept was probably first established explicitly by \gesperrt{Cayley} and particularly by \gesperrt{Hankel}.

Finally, one can also assume now that the commutative principle holds, that is, stipulate that:
\hypertarget{lie-tg-III-en-Kap-28-Eq-87}{}
\begin{equation}\tag{87}
u v = v u
\end{equation}
is to hold.

But one can also dispense with the possibility of division. Here an extremely important kind of number systems is obtained if one requires the validity for arbitrary numbers of the equations:
\hypertarget{lie-tg-III-en-Kap-28-Eq-88}{}
\begin{equation}\tag{88}
u v + v u = 0, \quad (u v) w + (v w) u + (w u) v = 0
\end{equation}
The $\gamma_{\mu \nu s}$ then evidently determine the composition of an $n$-term group and the infinitesimal transformations of this group appear as the complex numbers of the system. Accordingly, the problem of determining all the compositions of $r$-term groups can also be expressed thus: \textit{one is to determine all closed systems of complex numbers with $r$ irreducible units in which equations (88) are identically satisfied for arbitrary numbers of the system.}

Here we already have a connection between higher complex numbers and group theory. A connection of another kind exists between group theory and number systems in which the associative principle holds and in which division is moreover in general possible. The latter connection was first observed by Mr.~\gesperrt{Poincaré} (1884, C. R., Vol.~99, pp.~740 ff.), though without stressing that it holds \textit{only} for number systems which obey the associative principle.

\Folio{750}{Chapter 28}{lie-III-later}{\PrintNumber{750}{750}}
In order to make this connection clear, we interpret the coefficients $x_\nu$ of a number of the form $\Sigma x_\nu e_\nu$ as point coordinates in a plane $R_n$, so that every complex number of our system represents a point of this $R_n$. The equation $u' = u v$ then asserts that to every point $u$ there is associated a definite point $u'$, which depends on the value of the number $v$. Written in full, this relationship between the points $u$ and $u'$ reads:
\hypertarget{lie-tg-III-en-Kap-28-Eq-89}{}
\begin{equation}\tag{89}
x_s' = \sum_{1}^{n}{}^{\mu} \left( \sum_{1}^{n}{}^{\nu} \gamma_{\mu \nu s} y_\nu \right) x_\mu \range{s = 1 \ldots n}.
\end{equation}
Since division is now supposed to be possible in general and hence determinants (84) both do not vanish identically, these equations are resolvable with respect to the $x$ as well as to the $y$. They therefore represent in the variables $x$ a linear homogeneous transformation which contains $n$ essential parameters $y_1 \ldots y_n$. Accordingly, we can regard the product equation $u' = u v$ as the symbolic expression of a linear homogeneous transformation with $n$ parameters, an interpretation which has already for quite some time been applied by various mathematicians.

If we now execute first the transformation $u' = u v$ and then the transformation $u'' = u' w$, we obtain a transformation represented symbolically by the equation:
\[
u'' = (u v) w
\]
Since this equation, owing to the validity of the associative principle, can be written in the form:
\[
u'' = u (v w)
\]
and since $(v w)$ is a number of our system, the transformation in question belongs to the family (89); consequently this family forms a group.

Group (89) is $n$-term and since its equations are resolvable with respect to the $n$ parameters $y_1 \ldots y_n$, it is simply transitive. Furthermore, one can prove in exactly the same way as on pp.~20 f. of Vol.~I that it contains the identity transformation and that all its transformations are inverse by pairs; it is even certain that the parameters $y_1 \ldots y_n$ have finite values for the identity transformation.

To our number system $\Sigma x_\nu e_\nu$ there thus belongs a simply transitive linear homogeneous group in whose finite equations (89) the parameters occur only linearly. This group is already found in Mr.~\gesperrt{Poincaré}, only Mr.~\gesperrt{Poincaré} does not mention that it is
\Folio{751}{Chapter 28}{lie-III-later}{\PrintNumber{751}{751}}simply transitive. Moreover, \gesperrt{Poincaré} asserted without proof that conversely to every linear homogeneous group of the form (89) there belongs a number system with $n$ units. In the next chapter we shall become acquainted with a proof of the validity of this assertion; here we content ourselves with some group-theoretic remarks.

The linear homogeneous group (89) belonging to our number system is evidently its own parameter group. Thus if one writes equations (89) in the form:
\hypertarget{lie-tg-III-en-Kap-28-Eq-90}{}
\begin{equation}\tag{90}
y_s' = \sum_{1}^{n}{}^{\nu} \left( \sum_{1}^{n}{}^{\mu} \gamma_{\mu \nu s} x_\mu \right) y_\nu \range{s = 1 \ldots n}
\end{equation}
and now regards the $x$ as parameters, one obtains a new simply transitive linear homogeneous group, namely the simply transitive group reciprocal to group (89) (see Vol.~I, p.~428). Thus to every number system with $n$ irreducible units there belong two reciprocal simply transitive linear homogeneous groups.

What has just been said is an immediate consequence of the theory of the parameter group. Another important conclusion can be drawn from the special form of group (89). For if $y_1^0 \ldots y_n^0$ are the parameters belonging to the identity transformation, one obtains the general infinitesimal transformation of group (89) by replacing $y_\nu$ by $y_\nu^0 + \delta y_\nu$; hence the equations of this general infinitesimal transformation read simply:
\hypertarget{lie-tg-III-en-Kap-28-Eq-91}{}
\begin{equation}\tag{91}
x_s' = x_s + \sum_{1}^{n}{}^{\mu} \left( \sum_{1}^{n}{}^{\nu} \gamma_{\mu \nu s} \delta y_\nu \right) x_\mu \range{s = 1 \;\; \ldotp\,\ldotp \, n}.
\end{equation}
One sees from this that the finite equations of group (89) can be read off from the infinitesimal transformations of the group.

Finally, one more point. If one puts:
\[
X_\nu f = \sum_{\mu s}^{1 \ldots n} \gamma_{\mu \nu s} x_\mu \frac{\partial f}{\partial x_s} \range{\nu = 1 \ldots n},
\]
then $X_1 f \ldots X_n f$ are $n$ independent infinitesimal transformations of the $n$-term group (89); there therefore hold relations of the form:
\[
(X_\mu X_\nu) = \sum_{1}^{n}{}^{s} c_{\mu \nu s} X_s f \range{\mu, \nu = 1 \ldots n}.
\]
Here the $c_{\mu \nu s}$ are expressed in a very simple way in terms of the $\gamma_{\mu \nu s}$. Namely, if one calculates the $(X_\mu X_\nu)$ and uses the relations
\Folio{752}{Chapter 28}{lie-III-later}{\PrintNumber{752}{752}}(86) which, in consequence of the associative principle, hold between the $\gamma_{\mu \nu s}$, one obtains:
\[
c_{\mu \nu s} = \gamma_{\mu \nu s} - \gamma_{\nu \mu s}.
\]

Let this suffice, for in the next chapter we shall return once more to the connection between the number systems discussed here and group theory. In any case, however, it is apparent from what has been said that the theory of higher complex numbers acquires a wholly new content through its connection with group theory, and that it leads to a remarkable class of projective groups.

\gesperrt{Grassmann}'s complex numbers, too, stand in a very close relationship to certain groups, but the relationship is of a wholly different kind. It is true that every multiplication of \gesperrt{Grassmann}'s numbers by one of them can also be regarded as an operation which transforms a certain domain, namely the domain consisting of all the plane manifolds of a certain space; this operation, however, is not a transformation in the strict sense of the word.

In conclusion, we wish to mention a certain generalization that can be made of the concept of systems of complex numbers.

Every bilinear symbol (cf. \mbox{\Go{lie-tg-III-en-S-604}{p.~604}} ff.):
\[
\sum_{i k}^{1 \ldots r} \omega_{i k}(z_1 \ldots z_r) \frac{\partial U}{\partial z_i} \frac{\partial V}{\partial z_k} = |U V|,
\]
for which the identities:
\[
|U V| + |V U| \equiv 0, \quad ||U V|\, W| + ||V W|\, U| + ||W U|\, V| \equiv 0
\]
hold, can be regarded as a multiplication operation, namely if one considers the functions of the variables $z_1 \ldots z_r$ to be the quantities multiplied by one another. The determination of all such multiplications is effected by the theory of function groups (see loc. cit.). To such a multiplication, admittedly, there belongs no addition.

If in particular:
\[
\omega_{i k}(z_1 \ldots z_r) = \sum_{1}^{r}{}^{s} c_{i k s} z_s
\]
\Folio{753}{Chapter 29}{lie-III-later}{\PrintNumber{753}{753}}and if one restricts oneself to the multiplication of linear homogeneous functions of the variables, one comes back to closed systems of complex numbers; these are the ones discussed on \mbox{\Go{lie-tg-III-en-S-749}{p.~749}}, whose theory is equivalent to the determination of all possible compositions of $r$-term groups.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\par\Needspace{10\baselineskip}
\LieKapitel{lie-tg-III-en}{29}{The Group-Theoretic Work of Others}{Chapter 29. The Group-Theoretic Work of Others}

\gesperrt{Lie}'s group-theoretic investigations, as presented in this work, had already been brought to a conclusion in all essential respects in 1884, and thus before contributions to the theory were made by others\EDNote{fn134}{753}{*)}{It is true that as early as 1883 \gesperrt{Picard} published in the Comptes Rendus (Vol.~96, p.~1131) an extremely important paper in which he utilized \gesperrt{Lie}'s theories, but this work cannot be taken into account here because it deals with the theory of integration rather than group theory itself. We intend to discuss it more closely in the work on the theory of integration.}. Since now these investigations stand entirely on their own and form in themselves a complete whole, we have so far had no occasion to take account of the group-theoretic work of others. Since, however, the number of these works is already quite considerable, and since in them the development of the theory has been advanced in various directions, we wish now to give a brief report on these works. The reader will thereby acquire at least a survey of all that has been accomplished for group theory apart from \gesperrt{Lie}'s investigations.

But in doing so we must impose on ourselves some restrictions. For since in the present three volumes we have treated only the theory of \textit{finite} continuous groups, while we touched upon the theory of infinite groups, the general theory of differential invariants and the theory of integration only occasionally, here too we shall take into account only such works as relate to the theory of finite continuous groups. On the other hand, we shall at most mention works on infinite continuous groups, on differential invariants and the theory of integration, without entering into their contents.

\Folio{754}{Chapter 29}{lie-III-later}{\PrintNumber{754}{754}}
We discuss in turn the investigations of \gesperrt{Engel}, \gesperrt{Killing}, \gesperrt{Study}, \gesperrt{Schur} and \gesperrt{Maurer}; in discussing \gesperrt{Study}'s, insofar as they relate to higher complex numbers, we shall also take account of those of \gesperrt{Scheffers}. We then discuss a number of works by various authors, which mostly appeared as Leipzig dissertations. Finally, we shall mention the most important other works connected with the theory of continuous groups, which we cannot discuss here because their contents go beyond the scope of this work.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{141}

\begin{center}
\gesperrt{Engel.}
\end{center}

\gesperrt{Engel}'s first group-theoretic work is his habilitation thesis of 1885\EDNote{fn135}{754}{*)}{Ueber die Definitionsgleichungen der continuirlichen Transformationsgruppen, Math. Ann., Vol.~27, pp.~1--57.}. In it \gesperrt{Engel} develops a general method for setting up the defining equations (see Vol.~I, Chapter 11) of arbitrarily many continuous groups. But this method rests on the consideration of certain infinite continuous groups, so it cannot be discussed here. Let only two points be noted. Firstly, \gesperrt{Engel} reduces the setting up of the defining equations of certain infinite continuous groups to the determination of the infinitesimal transformations of certain finite continuous groups, and in this way establishes a remarkable connection between infinite and finite continuous groups. Secondly, \gesperrt{Lie} has recognized that \gesperrt{Engel}'s method leads to the defining equations of all finite and infinite continuous groups and can be derived in a very simple way from the general theory of differential invariants. In the work announced on \mbox{\Go{lie-tg-III-en-S-712}{p.~712}}, which, besides differential invariants and the theory of integration, is also to treat the theory of infinite groups, there will be an opportunity to return to this subject.

In a paper from the year 1886 (Leipz. Ber. 1886, pp.~83--94), \gesperrt{Engel} deals with the composition of groups. On the basis of the ideas developed by \gesperrt{Lie}, namely, the representation of the infinitesimal transformations of a group by the points of a space, the interpretation of the bracket operation as a multiplication of two infinitesimal
\Folio{755}{Chapter 29}{lie-III-later}{\PrintNumber{755}{755}}transformations, and so on, he formulates the problem of determining all compositions of $r$-term groups in the terms of invariant theory. He reduces it to the invariant-theoretic investigation of a trilinear form:
\[
F = \sum_{i k s}^{1 \ldots r} c_{i k s} x_i y_k u_s,
\]
which contains two series $x_1 \ldots x_r$ and $y_1 \ldots y_r$ of point coordinates and one series $u_1 \ldots u_r$ of plane coordinates, and of which two covariants, namely:
\[
\Phi = \sum_{i k s}^{1 \ldots r} (c_{i k s} + c_{k i s})\, x_i y_k u_s
\]
and:
\[
\Psi = \sum_{i k j s}^{1 \ldots r} C_{i k j s} x_i y_k z_j u_s
\]
vanish identically. Here $C_{i k j s}$ denotes the left-hand side of the well-known equation of \gesperrt{Lie}:
\[
C_{i k j s} = \sum_{1}^{r}{}^{\tau} (c_{i k \tau} c_{\tau j s} + c_{k j \tau} c_{\tau i s} + c_{j i \tau} c_{\tau k s}) = 0,
\]
which is satisfied by every composition $c_{i k s}$ of an $r$-term group.

Consideration of the form $F$ leads in the simplest way to the adjoint group and so on. For example:
\[
x_i' = x_i + \frac{\partial F}{\partial u_i}\,\delta t \range{i = 1 \ldots r},
\]
if one regards the $y$ as parameters, is the general infinitesimal transformation of the adjoint group of composition $c_{i k s}$, and:
\[
u_i' = u_i - \frac{\partial F}{\partial x_i}\,\delta t \range{i = 1 \ldots r}
\]
is the general transformation of the group dual to the adjoint group. The identical vanishing of the covariants $\Phi$ and $\Psi$ asserts that the adjoint group leaves the form $F$ invariant.

The linear form:
\[
\sum_{1}^{r}{}^{k} \frac{\partial^2 F}{\partial x_k \partial u_k} = \sum_{1}^{r}{}^{i} x_i \sum_{1}^{r}{}^{k} c_{i k k}
\]
\Folio{756}{Chapter 29}{lie-III-later}{\PrintNumber{756}{756}}is a covariant of $F$. Set equal to zero, it therefore represents in the $R_{r-1}$ with homogeneous point coordinates $x_1 \ldots x_r$ a plane manifold which remains invariant under the adjoint group and which consequently, if it does not vanish identically, represents an invariant $(r - 1)$-term subgroup of the $r$-term group of composition $c_{i k s}$. On the other hand, the equations:
\[
\sum_{1}^{r}{}^{s} C_{i k s s} = \sum_{1}^{r}{}^{\tau} c_{i k \tau} \sum_{1}^{r}{}^{s} c_{\tau s s} = 0,
\]
show that this linear form need not vanish identically only when all the $r$-rowed determinants of the matrix:
\[
\left|\begin{array}{c}
c_{i k 1} \cdots c_{i k r} \\[2pt]
{\scriptstyle (i,\, k = 1 \, \ldotp\;\ldotp \, r)}
\end{array}\right|
\]
vanish, that is, when the $r$-term group of composition $c_{i k s}$ is not its own derived group. This is a new derivation of \gesperrt{Lie}'s propositions on \mbox{\Go{lie-tg-III-en-S-692}{p.~692}} f. (cf. also Vol.~I, pp.~576 f.).

Because of the identical vanishing of the covariant $\Phi$, $F$ can also be regarded as a form with a series of line coordinates and a series of plane coordinates. Equation $F = 0$ then associates a point to each straight line of $R_{r-1}$. If this point lies on the straight line or becomes indeterminate, the straight line is the image of a two-term subgroup of the $r$-term group of composition $c_{i k s}$; if, in particular, the point becomes indeterminate, this subgroup consists of interchangeable transformations. Since now the point becoming indeterminate represents $r$ conditions, and since there are in $R_{r-1}$ $\infty^{2r-4}$ straight lines, one obtains:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{1} \textit{Every $r$-term group contains at least $\infty^{r-4}$ two-term subgroups with infinitesimal transformations interchangeable by pairs; in particular, every four-term group contains at least one.}

\gesperrt{Engel} uses this proposition, which \gesperrt{Killing} had already published previously, but without proof (Braunsberg programme of 1884), to prove that every group with more than four parameters contains four-term subgroups. The proof in question, whose procedure is patterned after that of \gesperrt{Lie}'s proof for the existence of three-term subgroups, can now be given briefly as follows. Every $G_r$ with more than four parameters contains a $G_2$ with transformations interchangeable by pairs. By Vol.~I, p.~593, Theorem 106, this $G_2$ is contained in a $G_3$ which is evidently integrable (see \mbox{\Go{lie-tg-III-en-S-715}{p.~715}}, \mbox{\Go{lie-tg-III-en-Thm-64}{Theorem~64}}) and which consequently is contained in at least one $G_4$ (the present volume, \mbox{\Go{lie-tg-III-en-S-681}{p.~681}}, Proposition 8).

\Folio{757}{Chapter 29}{lie-III-later}{\PrintNumber{757}{757}}
In a series of “Kleinere Beiträge zur Gruppentheorie” \gesperrt{Engel} has further published investigations concerning various parts of group theory\EDNote{fn136}{757}{*)}{I and II, Leipz. Ber. 1887, pp.~89 ff.; III, ibid. 1891, pp.~47 ff.; IV, ibid. 1891, pp.~308 ff.; V, ibid. 1891, pp.~585 ff.; VI, ibid. 1892, pp.~43 ff.; VII, ibid. 1892, pp.~292 ff.; VIII, ibid. 1893, pp.~360 ff.}.

In No.~I of these contributions he discusses the meaning of the special \gesperrt{Jacobi} identity, that is, the identity between three arbitrary infinitesimal point transformations. He shows that this identity is nothing other than the substitution identity:
\[
(U^{-1} T U)^{-1}\, U^{-1} S U (U^{-1} T U) \equiv U^{-1} T^{-1} S T U
\]
in the case where the three substitutions $S, T, U$ become infinitesimal. \gesperrt{Engel} was stimulated to this by the interpretation \gesperrt{Lie} had found for the general \gesperrt{Jacobi} identity (see Vol.~II, pp.~278 ff.).

In No.~II \gesperrt{Engel} establishes an important proposition which we can now express as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{2} \textit{An $r$-term group $G_r$ is always integrable if and only if it contains no simple three-term subgroup.}

To be sure, \gesperrt{Engel}'s proof contains a gap in that it assumes without further argument that the three-term simple group cannot be meroedrically isomorphic to a $G_r$ containing no three-term simple subgroup. \gesperrt{Engel} noticed this gap later and drew attention to it in the Jahrb. über die Fortschr. der Math., Vol.~19, p.~356. \gesperrt{Killing} then derived \gesperrt{Engel}'s proposition from his general theories on composition, but since the proposition did not appear to be proved rigorously in \gesperrt{Killing} either, \gesperrt{Engel} was induced to fill the gap in his original proof in No.~VIII of his contributions.

We can only indicate the proof here.

If a $G_r$ contains no simple $G_3$, hence no $G_3$ of the composition:
\hypertarget{lie-tg-III-en-Kap-29-Eq-1}{}
\begin{equation}\tag{1}
(X_1 X_2) = X_1 f, \quad (X_1 X_3) = 2 X_2 f, \quad (X_2 X_3) = X_3 f
\end{equation}
and if the $G_3$ of this composition is not meroedrically isomorphic to $G_r$ either, then by \mbox{\Go{lie-tg-III-en-Thm-58}{Theorem~58}}, \mbox{\Go{lie-tg-III-en-S-688}{p.~688}}, the following holds first. If $G_r$ contains a $G_{r-1}$ then it also contains an invariant $G_{r-1}$. Now $G_r$ certainly contains three-term subgroups. These are not simple, they are thus integrable and are each contained in a four-term
\Folio{758}{Chapter 29}{lie-III-later}{\PrintNumber{758}{758}}subgroup of $G_r$ (see \mbox{\Go{lie-tg-III-en-S-681}{p.~681}}, Proposition 8). These four-term subgroups are of the same nature as $G_r$, thus each contains an invariant three-term subgroup which is naturally integrable; consequently they are integrable too (see \mbox{\Go{lie-tg-III-en-S-680}{p.~680}}, Proposition 6) and each is contained in a five-term subgroup of $G_r$. If one continues in this way, one recognizes that $G_r$ contains an invariant $G_{r-1}$ which is integrable, and hence that $G_r$ itself is integrable.

It remains to show that there is no $G_{r+3}$ containing no $G_3$ of composition (1) and to which the $G_3$ of composition (1) is also not meroedrically isomorphic. If there were such a $G_{r+3}$, it would contain an invariant $G_r$. We can evidently assume that the $G_3$ of composition (1) is not isomorphic to this $G_r$, so that $G_r$ is integrable. This case in turn can be reduced by simple considerations to that in which $G_r$ consists of infinitesimal transformations interchangeable by pairs and contains no subgroup invariant in $G_{r+3}$. If $G_r$ is so constituted, the adjoint group of $G_{r+3}$ transforms the invariant plane $R_{r-1}$ of the $\infty^{r-1}$ infinitesimal transformations of $G_r$ by a three-term projective group $\gamma$ which leaves no plane manifold of $R_{r-1}$ fixed. Hence it follows that $\gamma$ is the three-term projective group of a rational curve as curved as possible of order $(r - 1)$ in $R_{r-1}$\EDNote{fn137}{758}{*)}{A three-term projective group of $R_{r-1}$ which leaves no plane manifold of this space at rest is necessarily simple. On the other hand, it contains an integrable $G_2$ which leaves a point at rest; hence it leaves a curve at rest which of course is as curved as possible. The rest follows from Proposition 2 on \mbox{\Go{lie-tg-III-en-S-187}{p.~187}}.}, and that the composition of $G_{r+3}$ can receive the following form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-2}{}
\begin{equation}\tag{2}
\left\{
\begin{gathered}
(Y_1 Y_2) = Y_1 f + \sum_{1}^{r}{}^{k} a_k X_k f, \quad (Y_2 Y_3) = Y_3 f + \sum_{1}^{r}{}^{k} c_k X_k f \\
(Y_1 Y_3) = 2 Y_2 f + \sum_{1}^{r}{}^{k} b_k X_k f \\
(Y_1 X_\mu) = \mu X_{\mu+1} f, \quad (Y_3 X_\mu) = - (r - \mu + 1) X_{\mu-1} f \\
(Y_2 X_\mu) = \frac{r - 2\mu + 1}{2}\, X_\mu f \\
(X_j X_\mu) = 0 \range{j,\, \mu = 1 \ldots r},
\end{gathered}
\right.
\end{equation}
where of course $X_{r+1} f$ and $X_0 f$ are to be set equal to zero. By a calculation similar to that on \mbox{\Go{lie-tg-III-en-S-736}{p.~736}}, one can now show that the $a, b, c$ vanish for a suitable choice of $Y_1 f, Y_2 f, Y_3 f$, and
\Folio{759}{Chapter 29}{lie-III-later}{\PrintNumber{759}{759}}hence that $G_{r+3}$ contains a $G_3$ of composition (1). Thus one comes to a contradiction, and Proposition 2 is thereby completely proved.

It is manifest that this proposition essentially simplifies the determination of all compositions of non-integrable groups with 4, 5 and 6 parameters (cf. \mbox{\Go{lie-tg-III-en-S-744}{p.~744}}).

In No.~III of his contributions Engel gives a very simple derivation of Lie's propositions on infinitesimal contact transformations (see Vol.~II, Chap.~15). He starts from a finite contact transformation $S$ by virtue of which the equation:
\hypertarget{lie-tg-III-en-Kap-29-Eq-3}{}
\begin{equation}\tag{3}
dz' - \sum_{1}^{n}{}^{i} p_{i}' dx_{i}' = \varrho(z, x, p)\left(dz - \sum_{1}^{n}{}^{i} p_{i} dx_{i}\right)
\end{equation}
holds, and from an infinitesimal contact transformation:
\[
Af = \zeta \frac{\partial f}{\partial z} + \sum_{1}^{n}{}^{i} \left(\xi_i \frac{\partial f}{\partial x_i} + \pi_i \frac{\partial f}{\partial p_i}\right).
\]
In (3) one can now set the $dz$ and $dx_i$ equal to the increments which $z$ and the $x_i$ receive under the infinitesimal transformation $Af$, and the $dz', dx_i'$ then evidently are the increments which $z'$ and the $x_i'$ receive under the infinitesimal contact transformation that arises if one introduces in $Af$ by virtue of $S$ the new variables $z', x', p'$. From this it follows immediately how the characteristic function:
\[
U = \sum_{1}^{n}{}^{i} p_i \xi_i - \zeta
\]
of $Af$ changes under the finite contact transformation $S$. If one lets the contact transformation $S$ become infinitesimal $= Bf$ and lets $V$ be its characteristic function, then $Af$ under execution of $S$ passes into the infinitesimal transformation $Af + \delta t (AB)$, whose characteristic function one can calculate. Thus one also finds the characteristic function of $(AB)$ expressed in terms of $U$ and $V$.

These considerations are especially important because they can be transferred to the transformations which leave an arbitrary Pfaffian equation in $n$ variables invariant.

In Nos.~IV and V of his contributions Engel concerns himself with deriving the results found by Schur as simply as possible and
\Folio{760}{Chapter 29}{lie-III-later}{\PrintNumber{760}{760}}with bringing them into connection with those of Lie. We therefore prefer to utilize the content of these papers in presenting Schur's investigations.

In No.~VI Engel, taking up Schur's results, establishes a remarkable proposition on the canonical parameter group. Schur had shown, namely, that the infinitesimal transformations of the (first) canonical parameter group belonging to a given composition $c_{iks}$ of $r$-term groups are representable as quotients of everywhere convergent power series which all have the same denominator. Engel now determines the zeros of this denominator. We content ourselves with communicating the relevant formulae.

If one puts:
\hypertarget{lie-tg-III-en-Kap-29-Eq-4}{}
\begin{equation}\tag{4}
\left\{\begin{gathered}
E_{sk}^{(0)} = \varepsilon_{sk}, \quad E_{sk}^{(1)} = \sum_{\tau}^{1 \ldots r} c_{k\tau s} e_\tau \\[4pt]
E_{sk}^{(n+1)} = \sum_{\tau_1 \ldots \tau_n}^{1 \ldots r} E_{s\tau_1}^{(1)} E_{\tau_1\tau_2}^{(1)} \cdots E_{\tau_{n-1}\tau_n}^{(1)} E_{\tau_n k}^{(1)} \\[2pt]
{\scriptstyle (s,\; k = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-29-Eq-5}{}
\begin{equation}\tag{5}
\psi_{sk} = \sum_{0}^{\infty}{}^{\nu} \frac{1}{(\nu + 1)!} E_{sk}^{(\nu)},
\end{equation}
where the $\psi_{sk}$ are everywhere convergent power series, the denominator in question is simply the determinant of the $\psi_{sk}$. By using the relations noticed by Schur:
\hypertarget{lie-tg-III-en-Kap-29-Eq-6}{}
\begin{equation}\tag{6}
\sum_{1}^{r}{}^{j} E_{sj}^{(u)} E_{jk}^{(\nu)} = E_{sk}^{(\mu + \nu)} \range{\mu, \nu = 0, 1, 2 \ldots}
\end{equation}
and the theorem on multiplication of determinants, Engel now succeeds in decomposing the determinant of the $\psi_{sk}$ into an everywhere convergent infinite product of entire rational functions, namely it becomes equal to:
\hypertarget{lie-tg-III-en-Kap-29-Eq-7}{}
\begin{equation}\tag{7}
e^{\frac{1}{2} \sum\limits_{\tau}^{1 \ldots r} E_{\tau\tau}^{(1)}} \cdot \prod_{1}^{\infty}{}^{\nu} \left|\varepsilon_{sk} + \frac{1}{2\nu\pi i} E_{sk}^{(1)}\right| \cdot \left|\varepsilon_{sk} - \frac{1}{2\nu\pi i} E_{sk}^{(1)}\right|.
\end{equation}
Thereby all the zeros of this denominator can at the same time be specified.

In No.~VII of his contributions Engel treats the real contact transformation groups which are irreducible, that is, which cannot by
\Folio{761}{Chapter 29}{lie-III-later}{\PrintNumber{761}{761}}real contact transformations be transferred into groups of point transformations. The propositions established in this paper, insofar as they concern the plane, have already been communicated on \mbox{\Go{lie-tg-III-en-S-384}{p.~384}} f. We therefore content ourselves with the statement that the general projective group of the plane is transformed by an imaginary contact transformation into a real irreducible contact transformation group whose infinitesimal transformations possess the characteristic functions:
\hypertarget{lie-tg-III-en-Kap-29-Eq-8}{}
\begin{equation}\tag{8}
\boxed{\begin{gathered}
1,\; x,\; y,\; x^2 + y^2,\; z - \frac{1}{2} xy \\[4pt]
x(x^2 + y^2) - 4y\left(z - \frac{1}{2} xy\right),\; y(x^2 + y^2) + 4x\left(z - \frac{1}{2} xy\right) \\[4pt]
(x^2 + y^2)^2 + 16\left(z - \frac{1}{2} xy\right)^2
\end{gathered}}
\end{equation}
The corresponding result holds for the general projective group of each arbitrary space $R_n$\unclear{,} and remarkably enough all the plane manifolds of $R_n$ are changed by the imaginary contact transformation in question into $(n - 1)$-times extended imaginary manifolds of the second degree exclusively.

The two papers by Engel on the invariant theory of systems of Pfaffian equations\EDNote{fn138}{761}{*)}{Leipz. Ber. 1889, pp.~157 ff., and 1890, pp.~192 ff.} deal almost exclusively with subjects which cannot be taken into account here; only one proposition contained therein must not go unmentioned, and it is this:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{3} \textit{If a transformation leaves the system of linear partial differential equations:}
\hypertarget{lie-tg-III-en-Kap-29-Eq-9}{}
\begin{equation}\tag{9}
X_1 f = 0, \ldots, X_m f = 0
\end{equation}
\textit{invariant, it also leaves the system:}
\hypertarget{lie-tg-III-en-Kap-29-Eq-10}{}
\begin{equation}\tag{10}
X_\mu f = 0, \quad (X_\mu X_\nu) = 0 \range{\mu, \nu = 1 \ldots m}
\end{equation}
\textit{invariant.}

The proof of this proposition is obtained at once from the considerations on p.~84 of Vol.~I. The proposition is of great use in investigating groups of point transformations which leave a non-integrable system of Pfaffian equations invariant. If, for example, a group $G$ of $R_4$ leaves invariant a system of two Pfaffian equations which is not unrestrictedly integrable, it also leaves invariant the corresponding system $X_1 f = 0, X_2 f = 0$ of two
\Folio{762}{Chapter 29}{lie-III-later}{\PrintNumber{762}{762}}linear partial differential equations (cf. Vol.~I, pp.~102 ff.). But these two equations do not form a two-term complete system, so $G$ leaves invariant also the system of the three equations $X_1 f = 0,\allowbreak{} X_2 f = 0,\allowbreak{} (X_1 X_2) = 0$ and the Pfaffian equation corresponding to this system. If now this Pfaffian equation is integrable, $G$ is imprimitive. If it is not integrable, then, as is known from the theory of Pfaff's problem, there is a simultaneous system of ordinary differential equations invariantly linked to it which naturally also remains invariant under $G$; hence $G$ is imprimitive in this case too. We thus have:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{4} \textit{Every group of point transformations of $R_4$ which leaves invariant a system of two Pfaffian equations which is not unrestrictedly integrable is imprimitive.}

Another paper of Engel's deals with the generation of the finite transformations of a projective group by the infinitesimal transformations of the group\EDNote{fn139}{762}{*)}{Leipz. Ber. 1892, pp.~279 ff. (First communication.)}. It was occasioned by the observation that not every finite transformation of the special linear homogeneous group:
\hypertarget{lie-tg-III-en-Kap-29-Eq-11}{}
\begin{equation}\tag{11}
x' = a_1 x + a_2 y, \quad y' = a_3 x + a_4 y \quad (a_1 a_4 - a_2 a_3 = 1)
\end{equation}
is generated by an infinitesimal transformation:
\[
e_1 xq + e_2(xp - yq) + e_3 yp
\]
of the group. It was therefore quite natural to investigate for which projective groups \textit{every} finite transformation of the group is generated by an infinitesimal transformation of the group.
Engel shows in his paper that at any rate the general projective group of every space possesses this property. The method he follows also suffices to prove the same thing for the projective group of the linear complex and for the continuous projective group of a nondegenerate manifold of the second degree, but the proof for these two groups has not yet been published. Moreover, it should still be noted that Study already possessed previously a proof of the property discussed of the general projective group. Engel will communicate this proof by Study in the continuation of his paper.

The fact that not every finite transformation of group (11) is generated by an infinitesimal transformation of the group
\Folio{763}{Chapter 29}{lie-III-later}{\PrintNumber{763}{763}}is particularly important because it shows that group (11) and the general projective group on the straight line are holoedrically isomorphic in the sense of the theory of substitutions only in a certain neighbourhood of the identity transformation, rather than in their entire extent. The considerations of Chapter~21 of Vol.~I in fact prove only that both groups are holoedrically isomorphic in the sense of the theory of substitutions in a certain neighbourhood of the identity transformation, for in these considerations, as everywhere else in the first volume, it is assumed that one restricts oneself to certain domains.

Through communications by letter from Killing, Engel had learnt that there was a fourteen-term simple group which could not exist as a group of point transformations in any space of fewer than five dimensions. Since Killing had not yet established any group of this kind, Engel attempted to determine one and found one which can also be regarded as an irreducible contact transformation group of ordinary space. He communicated this result to Killing as early as 1888 and later continued his investigations of the group, though without publishing anything about it. Only in 1893 did he publish a part of his results\EDNote{fn140}{763}{*)}{C. R. 1893, Vol.~116, pp.~786 ff.}, at the same time as Cartan, who for his part had found a portion of Engel's results about this group.

The mentioned fourteen-term group of contact transformations has the characteristic functions:
\hypertarget{lie-tg-III-en-Kap-29-Eq-12}{}
\begin{equation}\tag{12}
\boxed{\begin{gathered}
1,\; x_1,\; y_1,\; x_2,\; y_2,\; Z,\; S_1,\; S_2,\; S_3 \\[4pt]
x_1 Z + \frac{x_1}{6} S_2 + \frac{y_2}{3\sqrt{3}} S_3, \quad x_2 Z - \frac{x_2}{6} S_2 + \frac{y_2}{3} S_1 \\[4pt]
y_1 Z - \frac{y_1}{6} S_2 - \frac{x_2}{3\sqrt{3}} S_1, \quad y_2 Z + \frac{y_2}{6} S_2 - \frac{x_2}{3} S_3 \\[4pt]
Z^2 - \frac{1}{36} S_2^2 + \frac{1}{9} S_1 S_3
\end{gathered}}
\end{equation}
where for brevity one has put:
\begin{gather*}
x_2^2 + \sqrt{3}\, y_1 y_2 = S_1, \quad x_2 y_2 - 3 x_1 y_1 = S_2, \quad y_2^2 + \sqrt{3}\, x_1 x_2 = S_3 \\
z - \frac{1}{2}(x_1 y_1 + x_2 y_2) = Z.
\end{gather*}
\Folio{764}{Chapter 29}{lie-III-later}{\PrintNumber{764}{764}}As a group of point transformations of $R_5$ it is similar to a group $G_{14}$ which leaves the system of equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-13}{}
\begin{equation}\tag{13}
\left\{\begin{gathered}
dz + x_1 dy_1 - y_1 dx_1 + x_2 dy_2 - y_2 dx_2 = 0 \\
dx_2^2 + \sqrt{3}\, dy_1 dy_2 = 0, \quad dy_2^2 + \sqrt{3}\, dx_1 dx_2 = 0 \\
dx_2 dy_2 - 3 dx_1 dy_1 = 0
\end{gathered}\right.
\end{equation}
invariant. This group $G_{14}$ leaves invariant further a family of $\infty^5$ straight lines which satisfies (13) and which is represented by the equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-14}{}
\begin{equation}\tag{14}
\left\{\begin{aligned}
y_2 &= - x_1 \sqrt{3}\, \mathfrak{x}_1 + \frac{1}{2}\sqrt{3}\, \mathfrak{x}_2 \\
x_2 &= y_2 \mathfrak{x}_1 - \frac{1}{2}\sqrt{3}\, \mathfrak{x}_3 \\
y_1 &= - \frac{x_2}{\sqrt{3}} \mathfrak{x}_1 + \mathfrak{x}_4 \\
z   &= \frac{y_2}{\sqrt{3}} \mathfrak{x}_3 + \frac{x_2}{2\sqrt{3}} \mathfrak{x}_2 + x_1 \mathfrak{x}_4 + \mathfrak{x}_5
\end{aligned}\right.
\end{equation}
where the $\mathfrak{x}$ are understood to be parameters\EDNote{fn141}{764}{*)}{These are all the straight lines of a certain linear complex which meet a certain cone of the third order.}. If one regards equations (14) as the determining equations of a contact transformation of $R_5$ and executes the contact transformation in question on $G_{14}$, one obtains a new group $G_{14}'$ of point transformations which leaves the system of the three Pfaffian equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-15}{}
\begin{equation}\tag{15}
\left\{\begin{aligned}
\Delta_3 &= d\mathfrak{x}_3 + \mathfrak{x}_1 d\mathfrak{x}_2 - \mathfrak{x}_2 d\mathfrak{x}_1 = 0 \\
\Delta_4 &= d\mathfrak{x}_4 + \frac{1}{2}(\mathfrak{x}_3 d\mathfrak{x}_1 - \mathfrak{x}_1 d\mathfrak{x}_3) = 0 \\
\Delta_5 &= d\mathfrak{x}_5 + \frac{1}{2}(\mathfrak{x}_2 d\mathfrak{x}_3 - \mathfrak{x}_3 d\mathfrak{x}_2) = 0
\end{aligned}\right.
\end{equation}
invariant. This system (15) is satisfied by the $\infty^5$ straight lines represented by (14) if one regards the $z, x, y$ as parameters. Besides this, however, $G_{14}'$ leaves invariant also the system of the two Pfaffian equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-16}{}
\begin{equation}\tag{16}
2\Delta_5 + \mathfrak{x}_2 \Delta_3 = 0, \quad 2\Delta_4 - \mathfrak{x}_1 \Delta_3 = 0
\end{equation}
and the equation:
\hypertarget{lie-tg-III-en-Kap-29-Eq-17}{}
\begin{equation}\tag{17}
d\mathfrak{x}_3 \Delta_3 + 2 d\mathfrak{x}_2 \Delta_4 + 2 d\mathfrak{x}_1 \Delta_5 = d\mathfrak{x}_3^2 + 2 d\mathfrak{x}_2 d\mathfrak{x}_4 + 2 d\mathfrak{x}_1 d\mathfrak{x}_5 = 0
\end{equation}
one can therefore transfer $G_{14}'$ into a subgroup of the conformal group of $R_5$.

\Folio{765}{Chapter 29}{lie-III-later}{\PrintNumber{765}{765}}
The contact transformation determined by (14) is very remarkable because it exhibits certain analogies with the contact transformation discovered by \gesperrt{Lie} under which the straight lines of $R_3$ pass into the spheres.

\gesperrt{Cartan} too has established in $R_5$ two distinct fourteen-term simple groups of point transformations, but it escaped him that they are similar by a contact transformation. However, he further observed that one of them, regarded as a group of contact transformations of $R_3$, leaves invariant a partial differential equation of the second order and a system of two such equations.

The latest paper by \gesperrt{Engel} on differential quotients of higher order\EDNote{fn142}{765}{*)}{Leipz. Ber. 1893, pp.~468 ff.} deserves to be mentioned here because in it he shows that the determination of the differential invariants of order $n$ of every projective group can be reduced to the determination of the ordinary invariants of an equally composed projective group in a higher space.

We insert here a few further considerations due to \gesperrt{Engel} which follow upon the developments of \mbox{\Go{lie-tg-III-en-Par-135}{\S~135}} and complete them.

In \mbox{\Go{lie-tg-III-en-Par-135}{\S~135}} we have not yet dealt more closely at all with the various series of simple groups which according to \mbox{\Go{lie-tg-III-en-S-703}{p.~703}} f. are determined by the various normal series of subgroups of an $r$-term group $G$. We shall now prove concerning these simple groups a proposition of which \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}} on \mbox{\Go{lie-tg-III-en-S-704}{p.~704}} is an immediate consequence. This proposition reads as follows:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{5}\EDNote{fn143}{765}{**)}{The corresponding proposition of the theory of substitutions was first established and proved by \gesperrt{Hölder} (see Math. Ann., Vol.~34, pp.~30--39, 1889).} \textit{Let $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ be a normal series of subgroups of the $r$-term group $G$, and let $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$ be the compositions of simple groups which are determined by this normal series; thus let $\mathfrak{E}_k$ be the composition of a simple group meroedrically isomorphic to $\mathfrak{G}_{k-1}$ which is obtained by setting equal to zero in the relations for the composition of $\mathfrak{G}_{k-1}$ all the infinitesimal transformations of the invariant subgroup $\mathfrak{G}_k$ of $\mathfrak{G}_{k-1}$, understanding by $\mathfrak{G}_0$ the group $G$ itself. Under these assumptions, the series of compositions $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$, apart from the order}
\Folio{766}{Chapter 29}{lie-III-later}{\PrintNumber{766}{766}}\textit{of its terms, is entirely independent of the choice of the normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$; in other words, if $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ is any other normal series of subgroups of $G$ and if $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \ldots$ are the compositions of simple groups which are determined by this normal series, then every composition from the series $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$ also occurs in the series $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \ldots$, and with the same multiplicity in both series.}

To prove this proposition now, we assume as on \mbox{\Go{lie-tg-III-en-S-705}{p.~705}} that $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ are two distinct normal series of subgroups of $G$ and that $\mathfrak{G}_1$ and $\Gamma_1$ do not coincide. We assume further that $\mathfrak{G}_1$ and $\Gamma_1$ have precisely $h$ independent infinitesimal transformations in common, so that $\mathfrak{G}_1$ can be brought to the form $\mathfrak{Y}_1 f \allowbreak{}\ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f$, $Z_1 f \ldots Z_h f$ and $\Gamma_1$ to the form $\Upsilon_1 f \allowbreak{}\ldots \Upsilon_{\varrho_1 - h} f$, $Z_1 f \ldots Z_h f$.

Under these assumptions the group $G$ itself has, as we saw on \mbox{\Go{lie-tg-III-en-S-706}{p.~706}}, the form:
\[
\mathfrak{Y}_1 f \ldots \mathfrak{Y}_{\mathfrak{r}_1 - h} f, \quad \Upsilon_1 f \ldots \Upsilon_{\varrho_1 - h} f, \quad Z_1 f \ldots Z_h f,
\]
Its composition is therefore determined by equations of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-18}{}
\begin{equation}\tag{18}
\left\{
\begin{gathered}
\begin{aligned}
(\mathfrak{Y}_i \mathfrak{Y}_j) &= \sum_{1}^{\mathfrak{r}_1 - h}{}^{s} \mathfrak{a}_{i j s} \mathfrak{Y}_s f + \sum_{1}^{h}{}^{\tau} \mathfrak{b}_{i j \tau} Z_\tau f \\
(\Upsilon_\mu \Upsilon_\nu) &= \sum_{1}^{\varrho_1 - h}{}^{s} \alpha_{\mu \nu s} \Upsilon_s f + \sum_{1}^{h}{}^{\tau} \beta_{\mu \nu \tau} Z_\tau f \\
(\mathfrak{Y}_i Z_\pi) &= \sum_{1}^{h}{}^{\tau} \lambda_{i \pi \tau} Z_\tau f, \quad (\Upsilon_\mu Z_\pi) = \sum_{1}^{h}{}^{\tau} \varrho_{\mu \pi \tau} Z_\tau f \\
(\mathfrak{Y}_i \Upsilon_\mu) &= \sum_{1}^{h}{}^{\tau} \gamma_{i \mu \tau} Z_\tau f, \quad (Z_\pi Z_\sigma) = \sum_{1}^{h}{}^{\tau} c_{\pi \sigma \tau} Z_\tau f
\end{aligned} \\
\range{i, j = 1 \ldots \mathfrak{r}_1 - h;\; \mu, \nu = 1 \ldots \varrho_1 - h;\; \pi, \sigma = 1 \ldots h}
\end{gathered}
\right.
\end{equation}

According to \mbox{\Go{lie-tg-III-en-S-706}{p.~706}}, $Z_1 f \ldots Z_h f$ generate an invariant $h$-term subgroup $H$ of $G$, $\mathfrak{G}_1$ and $\Gamma_1$, which is not contained in any larger invariant subgroup of $\mathfrak{G}_1$ or in any such subgroup of $\Gamma_1$. If therefore $H, H_1, H_2 \ldots$ is a normal series of subgroups of $H$, then at the same time $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ are two new normal series of subgroups of $G$. We shall show that our proposition is correct for these two new normal series.

For this purpose we evidently need only show that the two compositions of simple groups determined by the series of groups $G, \mathfrak{G}_1, H$ coincide with the two
\Folio{767}{Chapter 29}{lie-III-later}{\PrintNumber{767}{767}}compositions of simple groups which are determined by $G, \Gamma_1, H$. But this is very easy.

Indeed, the invariant subgroup $\mathfrak{G}_1$ of $G$ yields the composition of a simple group isomorphic to $G$ if we set all the infinitesimal transformations of $\mathfrak{G}_1$ equal to zero in (18). The composition of this simple group is therefore determined by the equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-19}{}
\begin{equation}\tag{19}
(\overline{\Upsilon}_\mu \overline{\Upsilon}_\nu) = \sum_{1}^{\varrho_1 - h}{}^{s} \alpha_{\mu \nu s} \overline{\Upsilon}_s f \range{\mu, \nu = 1 \ldots \varrho_1 - h}
\end{equation}
Further, $H$ yields the composition of a group isomorphic to $\mathfrak{G}_1$, and indeed the composition in question evidently is determined by the equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-20}{}
\begin{equation}\tag{20}
(\overline{\mathfrak{Y}}_i \overline{\mathfrak{Y}}_j) = \sum_{1}^{\mathfrak{r}_1 - h}{}^{s} \mathfrak{a}_{i j s} \overline{\mathfrak{Y}}_s f \range{i, j = 1 \ldots \mathfrak{r}_1 - h}
\end{equation}

On the other hand, the composition of the simple group isomorphic to $G$ which $\Gamma_1$ yields is evidently represented by relations (20), and the composition of the simple group isomorphic to $\Gamma_1$ which $H$ yields by equations (19). Accordingly it is manifest that the two normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ and $G,\allowbreak{} \Gamma_1 H,\allowbreak{} H_1 \ldots$
yield the same series of compositions of simple groups.

It now remains only to show that the two normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ and $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$ yield the same series of simple groups and that the same holds of the two normal series $G,\allowbreak{} \Gamma_1,\allowbreak{} \Gamma_2 \ldots$ and $G,\allowbreak{} \Gamma_1,\allowbreak{} H,\allowbreak{} H_1 \ldots$. But this evidently amounts to proving our proposition for the two groups $\mathfrak{G}_1$ and $\Gamma_1$. It is clear that for this only a sufficiently often repeated application of the considerations just carried out is required.

Finally, that \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}}, \mbox{\Go{lie-tg-III-en-S-704}{p.~704}}, is an immediate consequence of our proposition is manifest. For the integers $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2,\allowbreak{} \ldots$ which in the sense of \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}} belong to the normal series $G,\allowbreak{} \mathfrak{G}_1,\allowbreak{} \mathfrak{G}_2 \ldots$ can obviously also be defined as follows: $\mathfrak{l}_k$ is in each case the difference between the number of terms of a simple group of composition $\mathfrak{E}_k$ and the number of terms of the largest subgroups contained in it. Since now the two series of compositions $\mathfrak{E}_1,\allowbreak{} \mathfrak{E}_2 \ldots$ and $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \ldots$ agree with one another, the same must hold of the two series $\mathfrak{l}_1,\allowbreak{} \mathfrak{l}_2 \ldots$ and $\lambda_1,\allowbreak{} \lambda_2 \,\allowbreak{} \ldotp\;\ldotp$ of integers.

\Folio{768}{Chapter 29}{lie-III-later}{\PrintNumber{768}{768}}
For the purposes of the theory of integration, Proposition 5 possesses certain advantages over \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}}, but we will not enter into these here.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{142}
\begin{center}\gesperrt{Killing.}\end{center}

Since July 1884 \gesperrt{Killing} has published a considerable number of works on finite continuous groups\EDNote{fn144}{768}{*)}{These are the following: three Braunsberg programmes: Erweiterung des Raumbegriffs (1884); Zur Theorie der \gesperrt{Lie}schen Transformationsgruppen (1886); Ueber eine gewisse Determinante (1889). Further, in the Math. Ann.: four papers on the composition of continuous finite transformation groups: Vol.~31, pp.~252--290; Vol.~33, pp.~1--48; Vol.~34, pp.~57--122; Vol.~36, pp.~161--189; one paper each on the extension of the concept of invariants and on the largest subgroups of finite groups: Vol.~35, pp.~423--432 and Vol.~36, pp.~239--254. Finally, the paper on the foundations of geometry, Crelle, Vol.~109.}. Some of these works are of very subordinate value, but most have even considerable value. What all have in common, however, is that the presentation leaves very much to be desired. The proofs are partly not in order, and the formulation of the propositions is not infrequently unclear or incorrect. In general \gesperrt{Killing} only too often evades real difficulties, helping himself with many of his assertions by declaring: “I believe I should not enter into the proof”.

When he wrote his “Erweiterung des Raumbegriffs”, \gesperrt{Killing} did not yet know \gesperrt{Lie}'s group-theoretic investigations; he does not even use the word group, but says “form of space” instead. In \S\S~3 and 4 of this work, naturally using other expressions, he derives the two propositions that $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ of an $r$-term group always stand in relations of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-21}{}
\begin{equation}\tag{21}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{i k s} X_s f \range{i, k = 1 \ldots r}
\end{equation}
and that here the constants $c_{iks}$ satisfy the well-known equations $c_{iks} + c_{kis} = 0$ and so on. In both cases, however, he omits to enter into the incomparably more difficult converses of these propositions. In his later works, too, he nowhere mentions that one has first to prove that to every system of $c_{iks}$ which satisfies the mentioned equations there belong $r$-term groups of composition $c_{iks}$.

\Folio{769}{Chapter 29}{lie-III-later}{\PrintNumber{769}{769}}
In \S~3 he gives further an admittedly insufficient proof of the proposition that the finite transformations of two one-term groups $Xf$ and $Yf$ are interchangeable with one another if and only if $(XY) \equiv 0$. To this he adds two propositions which are both false. The first asserts that every $n$-term group of $R_n$ which consists of transformations interchangeable by pairs and in which no two infinitesimal transformations have the integral curves in common is similar to the group of translations. This proposition is incorrect for $n > 2$, as is already shown by the group:
\[
p_1,\; p_2,\; x_3 p_1 + x_3^2 p_2
\]
The second proposition asserts that for $r > n$ every $r$-term group of interchangeable transformations of $R_n$ contains at least two independent infinitesimal transformations with integral curves in common. This proposition too is false for $n > 2$, as one recognizes immediately from the group:
\[
p_1,\; p_2,\; x_3 p_1 + x_3^2 p_2,\; x_3^3 p_1 + x_3 p_2
\]
Finally, \gesperrt{Killing} in \S~3 communicates a further proposition which is indeed new and correct, but he gives no proof of it. We mean the proposition that every group with more than three parameters always contains independent infinitesimal transformations which are interchangeable with one another (cf. \mbox{\Go{lie-tg-III-en-S-756}{p.~756}}).

In \S\S~5 and 6 there follow some considerations on two- and three-term groups, but they contain nothing new worth mentioning. In \S~7 finally there is a proposition that hangs entirely in the air:

“Two forms of space for which the constants $a$\EDNote{fn145}{769}{*)}{These are the $c_{iks}$ in equations (21).} occurring in equations (6) have the same value can be continuously mapped onto each other in such a way that this relationship persists under every movement of the one form of space, if at the same time the other is moved in a corresponding way.”

There is evidently no point in wishing to fathom the meaning of these words.

In his 1886 programme \gesperrt{Killing} acknowledged that “the entire content of \S\S~3 and 4 of his earlier work had previously been found and published by Mr.~\gesperrt{Lie}”; later, however (see Math. Ann., Vol.~34, p.~58, note), he thought he had to restrict this concession again, stressing that some of the minor details contained in these paragraphs had first been given by him. In truth the matter stands thus: \textit{with the exception of the unproved}
\Folio{770}{Chapter 29}{lie-III-later}{\PrintNumber{770}{770}}\textit{proposition that every group with more than three parameters contains interchangeable infinitesimal transformations, the correct propositions among the propositions of those paragraphs belong to Lie, the false ones belong to Killing.}

In the just mentioned programme of 1886, \gesperrt{Killing} establishes without proof in \S~2 a noteworthy proposition which we can express thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{6} \textit{If $S$ and $T$ are two finite transformations of the $r$-term group $X_1 f \ldots X_r f$, then the transformation $S T S^{-1} T^{-1}$ always belongs to the first derived group of the group $X_1 f \ldots X_r f$.}

In \S~3 he derives from the relations between the $c_{iks}$ other relations which he uses in \S~5 to investigate the invariants of the group dual to the adjoint group. The resulting propositions are unfortunately formulated very unclearly. In \S~6 he proves the proposition that in every $r$-term group $X_1 f \ldots X_r f$ containing an invariant three-term subgroup $X_1 f, X_2 f, X_3 f$ without interchangeable infinitesimal transformations, $X_4 f \ldots X_r f$ are so selectable that they become interchangeable with $X_1 f, X_2 f, X_3 f$ (cf. \mbox{\Go{lie-tg-III-en-S-737}{p.~737}} f.). The remaining propositions of \S~6 are in part incorrectly formulated.

The paper on the extension of the concept of invariants we have already mentioned on \mbox{\Go{lie-tg-III-en-S-296}{p.~296}}; it does not contain a single result which is at once new and correct.

\gesperrt{Killing}'s investigations into the foundations of geometry formed the starting point for his group-theoretic works; it was principally in the interest of these investigations that he concerned himself with group theory. It is all the more remarkable that he makes \textit{hardly any} use of his really valuable group-theoretic works, namely those on composition, in his investigations into the foundations of geometry, and that his latest extensive treatise on the foundations of geometry is rather misguided. We have already spoken of this latter paper on \mbox{\Go{lie-tg-III-en-S-532}{p.~532}} ff., so we now content ourselves with a brief remark.

\gesperrt{Killing} repeats without essential alteration \gesperrt{Lie}'s original justification of \gesperrt{Riemann}'s principal result, namely that as soon as a quadratic arc element and, in addition, free mobility in the infinitesimal are present, only Euclidean and non-Euclidean movements are possible. He then praises the simplicity of his justification and says that from \gesperrt{Lie}'s theory of transformation groups he used only a couple of propositions. He entirely forgets that he has relied not only on \gesperrt{Lie}'s theory of
\Folio{771}{Chapter 29}{lie-III-later}{\PrintNumber{771}{771}}similarity but also on the difficult Theorem 110, p.~614 of Vol.~I.

\gesperrt{Lie}'s justification of \gesperrt{Riemann}'s results is certainly not simple. On the route taken by \gesperrt{Lipschitz}, these results can be derived in a much more elementary way; but the interest of \gesperrt{Lie}'s justification lies in quite different domains.

The works of \gesperrt{Killing} discussed so far do not contain too many results which are correct and new. There are far fewer still which are \textit{proved correct} and \textit{new}. We therefore consider it unnecessary to demonstrate in detail that \gesperrt{Killing} in many instances incorrectly presents the relations of his investigations to those of \gesperrt{Lie}.

\medskip
We come now to by far the most important among \gesperrt{Killing}'s works, his general investigations into the composition of finite continuous groups. Unfortunately, in these works too the presentation is unsatisfactory, and the proofs as well as the propositions are in part unreliable. It was therefore absolutely necessary to undertake a re-examination of \gesperrt{Killing}'s results. \gesperrt{Engel} had already supplied a few contributions to such a re-examination, but more recently \gesperrt{Cartan}\EDNote{fn146}{771}{*)}{C. R. 1893, Vol.~116, pp.~784 and 962; Leipz. Ber. 1893.} has undertaken this problem, apparently with great success, and has found the validity of the most important results to which \gesperrt{Killing} had arrived confirmed.

By the relations:
\begin{equation}\tag{21}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f,
\end{equation}
which hold between the $r$ independent infinitesimal transformations of an $r$-term group, \gesperrt{Lie} had been led to the concept of the composition of an $r$-term group. The constants $c_{iks}$ which determined the composition satisfied, on the one hand, the relations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-22}{}
\begin{equation}\tag{22}
c_{iks} + c_{kis} = 0 \range{i, k, s = 1 \ldots r}
\end{equation}
and, on the other, the relations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-23}{}
\begin{equation}\tag{23}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0 \\
{\scriptstyle (i,\, k,\, j,\, s = 1 \ldots r)}.
\end{gathered}\right.
\end{equation}
Conversely, it could be shown that $r^3$ constants $c_{iks}$ satisfying equations (22) and (23) always determine the composition of an
\Folio{772}{Chapter 29}{lie-III-later}{\PrintNumber{772}{772}}$r$-term group. Accordingly the problem of finding all compositions of $r$-term groups was thereby reduced to an \textit{algebraic} problem, namely the problem of finding all systems of $r^3$ constants $c_{iks}$ satisfying equations (22) and (23) and of bringing these systems to normal forms as simple as possible (cf. Vol.~I, pp.~289 ff. and pp.~297 ff.).

\gesperrt{Lie} himself treated and settled this algebraic problem only for small values of $r$ (for $r < 7$); he found his general propositions on composition by other routes (cf. \mbox{\Go{lie-tg-III-en-Kap-28}{Chap.~28}}). Only \gesperrt{Killing} undertook the entire problem in full generality and opened new avenues for its treatment. If we now turn to discussing these investigations of \gesperrt{Killing}, we must indeed restrict ourselves considerably; space alone does not permit us to offer more than a brief survey of their most important results.

\gesperrt{Killing} starts from the problem which \gesperrt{Lie} had already treated and settled in 1876 in Vol.~I of his Norwegian journal, namely the problem of finding a two-term subgroup of an $r$-term group to which a given one-term group $\Sigma e_k X_k f$ belongs (cf. Vol.~I, pp.~590 f.). If one assumes that the one-term group $\Sigma e_k X_k f$ is not the first derived group of the two-term group in question, as indeed it will not be in general, then this problem amounts to determining $\lambda_1 \allowbreak{}\ldots \lambda_r$ and $\omega$ in such a way that the equation:
\hypertarget{lie-tg-III-en-Kap-29-Eq-24}{}
\begin{equation}\tag{24}
\left(\sum_{1}^{r}{}^{k} e_k X_k f,\quad \sum_{1}^{r}{}^{j} \lambda_j X_j f\right) = \omega \sum_{1}^{r}{}^{s} \lambda_s X_s f
\end{equation}
holds without the $\lambda_k$ being proportional to the $e_k$. Now equation (24) decomposes into the following:
\hypertarget{lie-tg-III-en-Kap-29-Eq-25}{}
\begin{equation}\tag{25}
\sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{k} c_{kjs} e_k = \omega \lambda_s \range{s = 1 \ldots r},
\end{equation}
which can hold only if $\omega$ is a root of the equation of degree $r$:
\hypertarget{lie-tg-III-en-Kap-29-Eq-26}{}
\begin{equation}\tag{26}
\Delta = \left|\,\begin{gathered}
\varepsilon_{js} \omega - \sum_{k}^{1 \ldots r} c_{kjs} e_k \\
{\scriptstyle (j,\, s = 1 \ldots r)}
\end{gathered}\,\right| = 0
\end{equation}
If this equation\EDNote{fn147}{772}{*)}{\gesperrt{Killing} calls it the characteristic equation of the group $X_1 f \ldots X_r f$; in doing so he imagines the $e$ to be entirely arbitrary. If, however, the $e_k$ have definite values, that is, if one is dealing with a definite transformation $\Sigma e_k X_k f$, one will best say: the characteristic equation belonging to transformation $\Sigma e_k X_k f$.} has a root different from zero, then
\Folio{773}{Chapter 29}{lie-III-later}{\PrintNumber{773}{773}}one can always satisfy equations (25) by a suitable choice of the $\lambda$ without the $\lambda_k$ being proportional to the $e_k$.

It follows from what was said on \mbox{\Go{lie-tg-III-en-S-673}{p.~673}} that $\omega = 0$ is always a root of equation (26), so the determinant $\Delta$ possesses the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-27}{}
\begin{equation}\tag{27}
\Delta = \omega^r - \psi_1(e)\omega^{r-1} + \psi_2(e)\omega^{r-2} - \cdots + (-1)^{r-1}\psi_{r-1}(e)\omega
\end{equation}
where $\psi_k$ is an entire homogeneous function of order $k$ of the $e$. Now \gesperrt{Killing} proves that the functions $\psi_k(e)$ are all invariants\EDNote{fn148}{773}{*)}{In his programme paper of 1889 cited on \mbox{\Go{lie-tg-III-en-S-768}{p.~768}}, note, \gesperrt{Killing} communicates certain more simply formed invariants of the adjoint group which can be expressed entirely and rationally in terms of the $\psi_k$ and in terms of which conversely the $\psi_k$ can be expressed entirely and rationally.} of the adjoint group:
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s} \range{k = 1 \ldots r}
\]
of the group $X_1 f \ldots X_r f$. He uses for this certain relations which he derives from equations (22) and (23) for the $c_{iks}$, but the proof takes a somewhat simpler shape if, with \gesperrt{Engel}, one starts from form (26) of the determinant $\Delta$. For then it can be shown directly (cf. Math. Ann., Vol.~31, p.~262, note), by using equations (22) and (23), that $E_k \Delta \equiv 0$. Incidentally, it is also clear in advance that the $\omega$ in equation (24) is an irrational invariant of the adjoint group and that consequently the coefficients of equation (27) are rational invariants.

On the invariants $\psi_1(e) \allowbreak{}\ldots \psi_{r-1}(e)$ \gesperrt{Killing} bases a noteworthy classification of $r$-term groups.
For he says that the group $X_1 f \ldots X_r f$ has \textit{rank} $l$ if among the $r - 1$ functions $\psi_1 \allowbreak{}\ldots \psi_{r-1}$ there are precisely $l$ independent ones\EDNote{fn149}{773}{**)}{For example, the general projective group of $R_l$ has precisely rank $l$; \gesperrt{Killing} gives very simple expressions for $l$ independent invariants of the adjoint group of this group and likewise for the invariants of the adjoint groups of certain other groups.}. If therefore the $\psi_k$ vanish identically for all values of the $e$, one is dealing with a group of rank zero. Such a group evidently contains only two-term subgroups with interchangeable transformations. Naturally the rank of a group is at most as large as the number of mutually independent
\Folio{774}{Chapter 29}{lie-III-later}{\PrintNumber{774}{774}}invariants of the adjoint group; if therefore in the determinant $\Delta$ for $\omega = 0$ all the $(m + 1)$-rowed determinants vanish but not all the $m$-rowed ones, then $l \leqq r - m$. From this it follows that $l$ is never larger than the number of vanishing roots of equation (26).

The property of the functions $\psi_k(e)$ of being invariants leads to a simple proof of Proposition 21, \mbox{\Go{lie-tg-III-en-S-745}{p.~745}}, which we then communicated without proof. For if not all $\psi_k(e)$ are identically zero, the adjoint group evidently has at least one invariant which is a homogeneous function, but not of order zero; if, on the other hand, all the $\psi_k$ vanish identically, then the group $X_1 f \ldots X_r f$ contains only two-term subgroups with interchangeable transformations, hence the invariants of its adjoint group likewise cannot all be homogeneous of order zero.

\gesperrt{Killing} has, incidentally, proved a proposition which encompasses the one just discussed; it reads as follows\EDNote{fn150}{774}{*)}{Another proof of this proposition due to \gesperrt{Engel} was communicated by \gesperrt{Umlauf} in his dissertation (Ueber die Zusammensetzung der Gruppen, insbesondre der vom Range Null, Leipzig 1891) (pp.~19 ff.). It is shown there directly that in a \textit{finite} continuous group an infinitesimal transformation $Xf$ can never belong to two two-term subgroups $Xf, Yf$ and $Xf, Zf$ in such a way that simultaneously $(XY) = Yf$ and $(XZ) = Xf$ hold.}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{7} \textit{If between two mutually independent infinitesimal transformations $\Sigma e_k X_k f$ and $\Sigma \lambda_j X_j f$ of an $r$-term group there holds a relation of the form:}
\[
\left(\sum_{1}^{r}{}^{k} e_k X_k f,\quad \sum_{1}^{r}{}^{j} \lambda_j X_j f\right) = \varrho \sum_{1}^{r}{}^{k} e_k X_k f,
\]
\textit{where $\varrho \neq 0$, then all roots of the characteristic equation belonging to transformation $\Sigma e_k X_k f$ vanish.}

\gesperrt{Killing} has established a number of propositions on groups of rank zero, some of which, however, are in need of correction. We mention only the following. Every $G_r$ of rank zero is integrable, it contains at least one excellent infinitesimal transformation, and its first derived group is at most $(r - 2)$-term. Integrability follows immediately from the fact that every two-term subgroup of $G_r$ consists of transformations interchangeable by pairs and that $G_r$ consequently cannot contain a three-term simple group (see Proposition 2, \mbox{\Go{lie-tg-III-en-S-757}{p.~757}}). From integrability it follows that $G_r$ contains at least one invariant one-term subgroup, and the infinitesimal transformation of this subgroup evidently is excellent in
\Folio{775}{Chapter 29}{lie-III-later}{\PrintNumber{775}{775}}$G_r$. For the proof that the first derived group of $G_r$ is $(r - 2)$-term, one may consult the dissertation of \gesperrt{Umlauf} cited above, in which the compositions of all groups of rank zero with fewer than ten parameters are established according to a method indicated by \gesperrt{Engel}.

\gesperrt{Killing} has further investigated those groups for which the characteristic equation (26) possesses only one vanishing root; these are evidently groups of rank 1. Under the assumption that the groups in question are their own first derived groups and that the characteristic equation possesses no multiple roots, he proves that the number of terms $r$ is odd and determines the possible compositions. We can express his result thus: for $r > 3$, every group of the nature discussed is equally composed with the $(2n + 3)$-term projective group of a certain $R_{2n}$ under which the infinitely far $(2n - 1)$-times extended plane $E_{2n-1}$ of $R_{2n}$, further the volumes and finally a rational curve as curved as possible of order $(2n - 1)$ on $E_{2n-1}$ remain invariant. \gesperrt{Killing} treated the case of multiple roots also, but there are some gaps in his developments there, so we do not enter into it.

We now come to the general investigations which led \gesperrt{Killing} to the determination of all compositions of simple groups. Unfortunately, we must refrain from discussing these investigations more closely and can only single out some main points.

\gesperrt{Killing} proves first the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{8} \textit{If the characteristic equation (26) of the group $X_1 f \ldots X_r f$ has precisely $m$ vanishing roots for arbitrary values of the $e$, then every infinitesimal transformation $\Sigma e_k X_k f$ in general position belongs to an $m$-term subgroup of rank zero. If one puts $\Sigma e_k X_k f = Y_r f$, the group can be given such a form $Y_1 f \ldots Y_r f$ that $Y_r f,\allowbreak{} Y_{r-1} f \allowbreak{}\ldots Y_{r-m+1} f$ is this $m$-term subgroup of rank zero and that relations of the form:}
\hypertarget{lie-tg-III-en-Kap-29-Eq-28}{}
\begin{equation}\tag{28}
(Y_{r-k} Y_\mu) = \sum_{1}^{r-m}{}^{\nu} c_{k\mu\nu} Y_\nu f \range{k = 0, 1 \ldots m - 1;\; \mu = 1 \ldots r - m}
\end{equation}
\textit{hold, where the determinant of the $(r - m)^2$ constants $c_{0\mu\nu}$ does not vanish.}

\gesperrt{Killing} also asserts that the $m$-term subgroup of rank zero mentioned here always consists of transformations interchangeable by pairs when the $r$-term group contains no
\Folio{776}{Chapter 29}{lie-III-later}{\PrintNumber{776}{776}}excellent infinitesimal transformation. In the case where all non-vanishing roots of the characteristic equation belonging to $\Sigma e_k X_k f$ are different from one another, this is very easy to prove; but whether \gesperrt{Killing} has really proved it also for the case of multiple roots, we dare not decide.

Starting from the normal form of the group $X_1 f \ldots X_r f$ given in Proposition 8, \gesperrt{Killing} now investigates the relations between the roots of the characteristic equation belonging to an arbitrary transformation of the $m$-term subgroup of rank zero $Y_r f \mathinner{\ldotp\ldotp\ldotp\ldotp} Y_{r-m+1} f$.
Under the assumptions that the non-vanishing roots of the characteristic equation belonging to $Y_r f$ are all different from one another, further that the group $X_1 f \ldots X_r f$ is its own first derived group\EDNote{fn151}{776}{*)}{\gesperrt{Killing} says for this: it is its own principal subgroup.} and moreover that it contains no excellent infinitesimal transformations, the most remarkable relations between these roots arise. In particular it is surprising that between the $r - m$ non-vanishing roots there exist $m$ linear homogeneous equations with integer coefficients which can be resolved with respect to $m$ of the roots. Moreover, it turns out that $m$ is the rank of the group $X_1 f \ldots X_r f$.

The relations found between the roots now enable \gesperrt{Killing} to undertake successfully the determination of all compositions of simple groups. He relies in particular on criteria first established by \gesperrt{Lipschitz} for the periodicity of a linear homogeneous substitution with integer coefficients and thus makes these algebraic investigations useful for the theory of continuous transformation groups. His results, confirmed by \gesperrt{Cartan}, amount to the fact that besides the four great classes of simple groups indicated by \gesperrt{Lie} (see \mbox{\Go{lie-tg-III-en-S-682}{p.~682}}) there is only a finite number of further compositions of simple groups, namely five more with the numbers of terms 14, 52, 78, 133, 248\EDNote{fn152}{776}{**)}{\gesperrt{Killing} states that there are two distinct groups with 52 parameters each; however, \gesperrt{Cartan} has observed that these two groups are equally composed.}. In general for each value of the number $l$ there are precisely four simple groups of rank $l$, namely the four groups belonging to \gesperrt{Lie}'s four classes, but for individual values of $l$ the matter stands differently. For $l = 1$ one of the four classes contains no group at all and the other three contain three
\Folio{777}{Chapter 29}{lie-III-later}{\PrintNumber{777}{777}}equally composed groups. For $l = 2$ one of the four classes contains no simple group and the other three yield three groups of which two are equally composed; in addition, however, there is a fourteen-term simple group of rank 2. For $l > 3$ the four classes always yield wholly distinct simple groups, but for $l = 4, 6, 7, 8$ a singular simple group is added in each case with respectively 52, 78, 133, 248 parameters.

The five simple groups which stand on their own and belong to no class of infinitely many simple groups naturally have particular interest. \gesperrt{Killing} calculated the composition of the fourteen-term simple group completely and the compositions of the others at least partly, but he himself established no group of such composition. For the fourteen-term simple group, \gesperrt{Cartan} and \gesperrt{Engel} first published simultaneously two representatives in $R_5$ (cf. \mbox{\Go{lie-tg-III-en-S-763}{p.~763}}). \gesperrt{Cartan} has further, as he communicates in a forthcoming paper\EDNote{fn153}{777}{*)}{Leipz. Ber. 1893, pp.~395--420.}, also found representatives for the remaining four compositions, which still await publication.

\gesperrt{Killing} did not content himself with the determination of all compositions of simple groups, but also established extremely important propositions on the composition of arbitrary groups. Although the proofs of these propositions are not conducted with the necessary rigour in \gesperrt{Killing}, the propositions themselves are fortunately correct according to \gesperrt{Cartan}'s statement. We content ourselves with communicating the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{9} \textit{If the first derived group of an $r$-term group contains no three-term simple subgroup, then it has rank zero\EDNote{fn154}{777}{**)}{Here a proposition also deserves to be mentioned which \gesperrt{Cartan} admittedly published without proof. This proposition asserts that the $r$-term group $X_1 f \ldots X_r f$ is integrable if and only if the function $\psi_2(e)$ vanishes for all transformations $\Sigma e_k X_k f$ of the first derived group of the group.}.}

From this it follows that the first derived group of an integrable group always has rank zero. It is clear that thereby the determination of all $r$-term integrable groups is reduced to the determination of all groups of rank zero with fewer than $r$ parameters. Already for the determination of all integrable groups with four parameters this is of essential use, how much more so when one seeks integrable groups with five and more parameters (cf. \mbox{\Go{lie-tg-III-en-S-737}{p.~737}}).

\par\Needspace{4\baselineskip}
\Folio{778}{Chapter 29}{lie-III-later}{\PrintNumber{778}{778}}
\LieSatz{lie-tg-III-en}{29}{10} \textit{Every finite continuous group $G$ can be brought to the form:}
\[
J, \mathsf{E}_1 \ldots \mathsf{E}_m
\]
\textit{where $J,\allowbreak{} \mathsf{E}_1 \allowbreak{}\ldots \mathsf{E}_m$ are subgroups of which no two have an infinitesimal transformation in common and whose numbers of terms together equal the number of terms of $G$. One can arrange that $J$ is the largest invariant integrable group contained in $G$, that every one of the groups $\mathsf{E}_1 \allowbreak{}\ldots \mathsf{E}_m$ is simple and at least three-term, and that whenever $i \neq k$ the infinitesimal transformations of $\mathsf{E}_i$ are interchangeable with those of $\mathsf{E}_k$.}

This proposition, which goes essentially further than \mbox{\Go{lie-tg-III-en-Thm-63}{Theorem~63}}, \mbox{\Go{lie-tg-III-en-S-704}{p.~704}}, and Proposition 5, \mbox{\Go{lie-tg-III-en-S-765}{p.~765}}, is also of very great importance for the theory of integration.

Finally, \gesperrt{Killing} also undertook investigations of the largest subgroups which can be contained in a simple group. In doing so he not only confirmed the results of \gesperrt{Werner}, to be mentioned later, concerning the largest subgroups of the projective group of an $(n - 1)$-times extended manifold of the second degree in $R_n$, but also determined the largest subgroups of the projective group of the linear complex in $R_{2n-1}$, which \gesperrt{Lie} had hitherto carried out only for $R_3$.

However brief our report on these works of \gesperrt{Killing} may be, the reader will nevertheless be able to recognize from it that the results of these works are extremely important. Even though \gesperrt{Killing}'s presentation and proofs suffer from many defects, no one can deny that \gesperrt{Killing} has created new and fruitful methods which have extraordinarily advanced the settlement of the general problem of determining all possible compositions.

\par\Needspace{11\baselineskip}
\LiePar{lie-tg-III-en}{143}
\begin{center}\gesperrt{Study.}\end{center}

\gesperrt{Study} is the first to have completely clarified and exhaustively presented the connection between higher complex numbers and transformation groups\EDNote{fn155}{778}{*)}{In the work: Complexe Zahlen und Transformationsgruppen, Leipz. Ber. 1889, pp.~177--228, reprinted in the Wiener Monatsheften 1890, pp.~312 ff.}.

If $x_1 e_1 + \cdots + x_n e_n$ is a closed system of complex numbers with the $n$ units $e_1 \ldots e_n$ which obeys the associative law and for which the multiplication rules:
\Folio{779}{Chapter 29}{lie-III-later}{\PrintNumber{779}{779}}
\hypertarget{lie-tg-III-en-Kap-29-Eq-29}{}
\begin{equation}\tag{29}
e_i e_k = \sum_{1}^{n}{}^{s} \gamma_{iks} e_s \range{i, k = 1 \ldots n}
\end{equation}
hold, then, as we saw on \mbox{\Go{lie-tg-III-en-S-750}{p.~750}}, the transformations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-30}{}
\begin{equation}\tag{30}
x_s' = \sum_{1}^{n}{}^{i} \left\{ \sum_{1}^{n}{}^{k} \gamma_{iks} y_k \right\} x_i \range{s = 1 \ldots n}
\end{equation}
with the $n$ parameters $y_1 \ldots y_n$ form a simply transitive linear homogeneous group with the identity transformation and with transformations inverse by pairs. This group is its own parameter group; its second parameter group therefore has the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-31}{}
\begin{equation}\tag{31}
y_s' = \sum_{1}^{n}{}^{k} \left\{ \sum_{1}^{n}{}^{i} \gamma_{iks} x_i \right\} y_k \range{s = 1 \ldots n},
\end{equation}
where the $x$ are to be regarded as parameters. Accordingly, to every such system of $n$ units there belong two reciprocal simply transitive linear homogeneous groups, both of which contain the parameters in their finite equations only linearly and homogeneously. So far everything followed of itself when one added the older theory of \textit{parameter groups} to the observation made by \gesperrt{Poincaré}.

\gesperrt{Study} has now shown that conversely to every pair of reciprocal simply transitive linear homogeneous groups in $n$ variables there belongs a closed number system with $n$ units which obeys the associative principle. He first proved the following proposition, noteworthy in itself:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{11}\EDNote{fn156}{779}{*)}{This proposition can of course immediately be transferred to the projective groups of $R_{n-1}$; in particular, it is important that it gives information on the form of the reciprocal simply transitive projective groups of $R_{n-1}$. In \gesperrt{Study} one finds this developed in more detail.} \textit{If $X_1 f \ldots X_r f$ is an $r$-term linear homogeneous group in the variables $x_1 \ldots x_n$ and if there are in $x_1 \ldots x_n$ precisely $m$ independent linear homogeneous infinitesimal transformations $Y_1 f \ldots Y_m f$ which are interchangeable with all the $X_k f$, then $Y_1 f \ldots Y_m f$ generate an $m$-term linear homogeneous group whose finite equations can be brought to a form:}
\hypertarget{lie-tg-III-en-Kap-29-Eq-32}{}
\begin{equation}\tag{32}
x_i' = \sum_{1}^{n}{}^{k} \left\{ \sum_{1}^{m}{}^{\mu} \varrho_{i\mu k} a_\mu \right\} x_k \range{i = 1 \ldots n}
\end{equation}
\textit{such that the $m$ parameters $a_1 \ldots a_m$ of the group occur only linearly and homogeneously.}

\Folio{780}{Chapter 29}{lie-III-later}{\PrintNumber{780}{780}}
The proof of this proposition is very simple. The totality of all linear homogeneous transformations which are interchangeable with all transformations of the group $X_1 f \ldots X_r f$ evidently forms a group. Now all linear homogeneous transformations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-33}{}
\begin{equation}\tag{33}
x_i' = \sum_{1}^{n}{}^{k} \alpha_{ik} x_k \range{i = 1 \ldots n},
\end{equation}
which are interchangeable with a given linear homogeneous transformation:
\[
x_i' = \sum_{1}^{n}{}^{k} c_{ik} x_k \range{i = 1 \ldots n}
\]
are determined by the linear homogeneous equations:
\[
\sum_{1}^{n}{}^{i} c_{\nu i} \alpha_{ik} = \sum_{1}^{n}{}^{i} \alpha_{\nu i} c_{ik} \range{\nu, k = 1 \ldots n}
\]
between the $\alpha_{ik}$; consequently, also all linear homogeneous transformations (33) which are interchangeable with all transformations of the linear homogeneous group $X_1 f \ldots X_r f$ are determined by linear homogeneous equations between the $\alpha_{ik}$. Accordingly the group formed by these transformations is continuous and is represented by equations of the form (32) in which the parameters $a_1 \ldots a_m$ of the group occur only linearly and homogeneously. Finally, that this group is generated by the infinitesimal transformations $Y_1 f \ldots Y_m f$ defined in Proposition 11 is immediately clear.

From this proposition of \gesperrt{Study}'s it follows at once that every simply transitive linear homogeneous group in $x_1 \ldots x_n$ whose reciprocal simply transitive group is likewise linear and homogeneous can receive the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-34}{}
\begin{equation}\tag{34}
x_i' = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} h_{iks} u_k \right\} x_s \range{i = 1 \ldots n}
\end{equation}
where the $h_{iks}$ are definite numbers and the $u_k$ arbitrary parameters. The associated reciprocal simply transitive group can of course be brought to a corresponding form. We shall now show that to these two reciprocal simply transitive groups there belongs a quite definite closed number system with $n$ units which obeys the associative principle.

We can first choose the parameters $u_k$ of group (34) so that this group becomes its own parameter group. Indeed, the parameter group of group (34) is determined by the equations:
\Folio{781}{Chapter 29}{lie-III-later}{\PrintNumber{781}{781}}
\hypertarget{lie-tg-III-en-Kap-29-Eq-35}{}
\begin{equation}\tag{35}
\sum_{1}^{n}{}^{i} h_{\mu i s} u_i' = \sum_{\nu i k}^{1 \ldots n} h_{\mu \nu i} h_{iks} v_\nu u_k \range{\mu, s = 1 \ldots n}
\end{equation}
which naturally are resolvable with respect to the $u_k'$ and yield no relation free of the $u_k'$; it can therefore be brought to the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-35p}{}
\begin{equation}\tag{35'}
\mathfrak{u}_i' = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} l_{iks} \mathfrak{v}_k \right\} \mathfrak{u}_s \range{i = 1 \ldots n}
\end{equation}
where, in order to avoid confusion, instead of $u$ and $v$ we have written $\mathfrak{u}$ and $\mathfrak{v}$. Now this parameter group $(35')$ is simply transitive and equally composed with group (34); hence it is also similar to it (see Vol.~I, pp.~407 and 340). Furthermore, both groups are evidently placed in holoedric isomorphism if one associates to every transformation (34) with the parameters $u_k$ the transformation $(35')$ with the parameters $\mathfrak{v}_k = u_k$. By Vol.~I, pp.~425--428, we can therefore very easily find a transformation by virtue of which both groups are similar. Namely, we need only select in the space of group (34) a point $x_1^0 \ldots x_n^0$ in general position and in the space of the group $(35')$ a point $\mathfrak{u}_1^0 \allowbreak{}\ldots \mathfrak{u}_n^0$ in general position; a transformation of the required nature is then that under which every point:
\hypertarget{lie-tg-III-en-Kap-29-Eq-36}{}
\begin{equation}\tag{36}
x_i = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} h_{iks} u_k \right\} x_s^0 \range{i = 1 \ldots n}
\end{equation}
passes into the point:
\hypertarget{lie-tg-III-en-Kap-29-Eq-37}{}
\begin{equation}\tag{37}
\mathfrak{u}_i = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} l_{iks} u_k \right\} \mathfrak{u}_s^0 \range{i = 1 \ldots n}
\end{equation}
The equations of this transformation are therefore obtained by eliminating $u_1 \ldots u_n$ from (36) and (37), so the transformation has the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-38}{}
\begin{equation}\tag{38}
\mathfrak{u}_i = \sum_{1}^{n}{}^{s} \alpha_{is} x_s \range{i = 1 \ldots n},
\end{equation}
that is, it is linear and homogeneous. If now in the group $(35')$ we introduce in place of the $\mathfrak{u}_i$ and $\mathfrak{u}_i'$ by virtue of (38) the new variables $x_i$ and $x_i'$ and if we introduce in addition by virtue of:
\[
\mathfrak{v}_i = \sum_{1}^{n}{}^{s} \alpha_{is} w_s \range{i = 1 \ldots n}
\]
the new parameters $w_1 \ldots w_n$, then we obtain a linear homogeneous group which is its own parameter group (cf. Vol.~I,
\Folio{782}{Chapter 29}{lie-III-later}{\PrintNumber{782}{782}}p.~411). But this group evidently is none other than group (34), only the new parameters $w_1 \ldots w_n$ have taken the place of the parameters $u_1 \ldots u_n$, and are naturally certain linear homogeneous functions of $u_1 \ldots u_n$.

\textit{Thus we can always imagine the parameters $u_1 \ldots u_n$ of group (34) to have been chosen so that this group is its own parameter group.} If we do so, then equations (35) are evidently satisfied identically under the substitution:
\[
u_i' = \sum_{1}^{n}{}^{s} \left\{ \sum_{1}^{n}{}^{k} h_{iks} v_k \right\} u_s \range{i = 1 \ldots n}
\]
hence between the $h_{iks}$ there hold the equations:
\[
\sum_{1}^{n}{}^{i} h_{i\nu k} h_{\mu i s} = \sum_{1}^{n}{}^{i} h_{\mu \nu i} h_{iks} \range{\mu, \nu, k, s = 1 \ldots n},
\]
but these assert that the system of $n$ units $e_1 \ldots e_n$ for which the multiplication rules:
\[
e_i e_k = \sum_{1}^{n}{}^{s} h_{ski} e_s \range{i, k = 1 \ldots n}
\]
hold obeys the associative principle. One sees this most quickly by comparing the linear homogeneous group which according to \mbox{\Go{lie-tg-III-en-S-750}{p.~750}} belongs to the number system with the multiplication rules:
\[
e_i e_k = \sum_{1}^{n}{}^{s} \gamma_{iks} e_s
\]
with group (34); the two groups coincide, namely, if one puts $h_{iks} = \gamma_{ski}$. Thus the following important proposition is now proved, the second half of which belongs entirely to \gesperrt{Study}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{12} \textit{Between closed number systems with $n$ units which obey the associative law and pairs of reciprocal simply transitive linear homogeneous groups in $n$ variables there is a one-to-one reversible correspondence: to every such system of units there belongs a quite definite pair of such groups and conversely to every pair of such groups there belongs a quite definite such system of units.}

Quite rightly, \gesperrt{Study} sees if not the sole, then at least the principal utility of higher complex numbers in the fact that they can be used to investigate certain projective groups. These are the simply transitive projective groups
\Folio{783}{Chapter 29}{lie-III-later}{\PrintNumber{783}{783}}which, with a suitable choice of the parameters, become their own parameter groups. For by determining all systems of complex numbers with $n$ units one finds not only all such projective groups of $R_{n-1}$ in an especially simple manner, but one obtains at the same time for each of these groups and for certain projective groups connected with it an analytic representation which leaves nothing to be desired in simplicity\EDNote{fn157}{783}{*)}{\gesperrt{Study} has also shown how one can utilize the symbolism of complex numbers to derive and represent \gesperrt{Lie}'s propositions concerning reciprocal simply transitive groups in an especially simple way (see Leipz. Ber. 1889, pp.~177--184).}. The systems of complex numbers offer a similar, if less considerable, advantage in treating arbitrary groups both of whose parameter groups become projective upon a suitable choice of parameters.

In this connection we shall also mention the remarkable parameter representation which \gesperrt{Study} has given for the group of Euclidean movements of ordinary space. The parameters of this group cannot be chosen so that both parameter groups become projective. But, as \gesperrt{Study} has shown, by introducing eight homogeneous parameters between which there exists a quadratic relation, one can give the group a form such that the parameters of the movement $ST$, which arises from carrying out the two movements $S$ and $T$ one after the other, become bilinear functions of the parameters of $S$ and $T$, and indeed this is possible essentially in only one way\EDNote{fn158}{783}{**)}{Leipz. Ber. 1890, pp.~341 ff.; Math. Ann., Vol.~39, pp.~515 ff.}.

\medskip
The other investigations of \gesperrt{Study} on higher complex numbers cannot be discussed here, since they are not group-theoretic in character. On the other hand, we shall enter briefly into those by \gesperrt{Scheffers}, insofar as they are connected with group theory.

\gesperrt{Scheffers} has published a series of works on higher complex numbers\EDNote{fn159}{783}{***)}{Leipz. Ber. 1889, pp.~290 ff., and 1890, pp.~400 ff.; Math. Ann., Vol.~39, pp.~293 ff.; C. R. 1893, Vol.~116, pp.~1114 and 1242.}. Of these we leave out of account here the two last in the Comptes Rendus and merely mention that in them an interesting generalization of the theory of functions of ordinary complex numbers is developed.

In his first work on complex numbers \gesperrt{Scheffers}, at the suggestion of \gesperrt{Lie}, determined the number systems with three units
\Folio{784}{Chapter 29}{lie-III-later}{\PrintNumber{784}{784}}by relying on \gesperrt{Lie}'s determination of all projective groups of the plane. Far more important are the second and third works, in which group theory, however, recedes much further into the background. Apart from the general propositions on the connection of systems of complex numbers with certain groups, what is actually used from group theory is only the division of groups into integrable and non-integrable groups due to \gesperrt{Lie}, in conjunction with \gesperrt{Engel}'s proposition on non-integrable groups (see \mbox{\Go{lie-tg-III-en-S-757}{p.~757}}). \gesperrt{Scheffers} thereby immediately obtains a division of systems of complex numbers into so-called quaternion systems and non-quaternion systems, according as the associated groups are non-integrable or integrable. He proves that every quaternion system with not more than eight units contains the system of \gesperrt{Hamilton}'s quaternions. By his methods \gesperrt{Scheffers} arrives in an extremely simple manner at the construction of all number systems in three, four and five units, whereas the method given by \gesperrt{Study} still yielded the systems of four units conveniently, but for those with five required very lengthy calculations. We cannot enter into further details here.

Nor can we discuss here the extensive paper\EDNote{fn160}{784}{*)}{Math. Ann., Vol.~41, pp.~83 ff.}
by \gesperrt{Molien} on higher complex numbers. We wish to mention only one proposition which \gesperrt{Molien} proves. The $n$-term group $G_n$ which belongs to a number system with $n$ units always contains, as follows easily from the developments on \mbox{\Go{lie-tg-III-en-S-750}{p.~750}} f., the infinitesimal transformation:
\[
\sum_{1}^{n}{}^{\nu} x_\nu \frac{\partial f}{\partial x_\nu}
\]
and consequently always contains at the same time an invariant $(n - 1)$-term subgroup $G_{n-1}$ which belongs to the special linear homogeneous group. Now, as \gesperrt{Lie} has already emphasized (Leipz. Ber. 1889, p.~326), it is of particular interest to know all number systems for which this group $G_{n-1}$ is simple. This question, the answer to which for $n < 9$ follows immediately from \gesperrt{Lie}'s propositions about simple groups, was answered generally by \gesperrt{Molien}, who showed that every number system with $n$ units in which the associated group $G_{n-1}$ is simple contains precisely $n = m^2$ units and can be given such a form that the associated group $G_n$ becomes the parameter group of the general linear homogeneous group of $R_m$.

\Folio{785}{Chapter 29}{lie-III-later}{\PrintNumber{785}{785}}
\gesperrt{Lie} had pointed out as early as 1879 in Vol.~16 of the Math. Ann. that certain relations exist between ordinary invariant theory and his group theory; in 1884, in Vol.~24 of the Ann., on pp.~545 f., he gave some further indications of the connection between the two domains. \gesperrt{Study} very soon emphasized this connection most strongly in his publications, because he recognized how much more simply the concepts of invariant theory can be defined if one makes use of the concepts developed in group theory. He has developed this thought more fully in particular in his book on ternary forms (Leipzig 1889, Teubner). But we shall not enter into this more closely here, turning instead to discuss certain investigations which \gesperrt{Study} has undertaken on projective groups, but which unfortunately he has hitherto published nowhere apart from some indications on p.~113 of his book. We make use here of a manuscript placed at our disposal by \gesperrt{Study}.

\gesperrt{Lie} has long since determined all projective groups of $R_n$ which are equally composed with the general projective group on the straight line and leave no plane point manifold of $R_n$ at rest. These are, as follows from the foregoing (see \mbox{\Go{lie-tg-III-en-S-187}{p.~187}}, Proposition 2, and \mbox{\Go{lie-tg-III-en-S-758}{p.~758}}), none other than the three-term projective groups of rational curves as curved as possible of order $n$. \gesperrt{Study} set himself the problem of setting up all projective groups of $R_n$ without exception which are equally composed with the general projective group of the straight line, and found the beautiful proposition that under every such group certain mutually skew plane manifolds $\mathsf{E}_1,\allowbreak{} \mathsf{E}_2 \allowbreak{}\ldots \mathsf{E}_q$ in $R_n$ remain invariant, such that in none of them does a plane manifold of a lower number of dimensions remain at rest and such that the sum of their grade numbers is precisely equal to the grade number $n + 1$ of $R_n$. This proposition allows all such groups to be written down; there are evidently as many of them as there are possibilities of representing the number $n + 1$ as a sum of positive integers $\geqq 0$.
To be sure, \gesperrt{Study} has not completely proved the proposition; however, \gesperrt{Engel} has convinced himself of the validity of the proposition by calculations similar to those indicated on \mbox{\Go{lie-tg-III-en-S-758}{p.~758}} f. But we refrain from communicating this proof, partly because it is too long and partly because we hope that a substantially simpler proof will be found.

\gesperrt{Study}, however, has not stopped here; he has also occupied himself with the projective groups which are equally composed with the general
\Folio{786}{Chapter 29}{lie-III-later}{\PrintNumber{786}{786}}projective group of an arbitrary space. For these groups a proposition similar to the one established above undoubtedly holds, hence it will be important above all to set up all those among them which transform their space such that no plane manifold remains at rest. In the above-mentioned manuscript \gesperrt{Study} treats the projective groups which are equally composed with the general projective group of the plane and of space and with certain other projective groups.

\medskip
If an eight-term projective group $G_8$ of $R_{N-1}$ is equally composed with the general projective group $g_8$ of the plane and leaves no plane manifold of $R_{N-1}$ at rest, then the smallest curved manifold remaining invariant under it is either doubly or triply extended. Indeed, $G_8$ contains a five-term integrable subgroup $G_5$ which corresponds to the five-term projective group of a certain line element of the plane. According to \mbox{\Go{lie-tg-III-en-S-681}{p.~681}}, Proposition 7, this $G_5$ certainly leaves a point of $R_{N-1}$ at rest, and this point evidently assumes under $G_8$ either $\infty^2$ or $\infty^3$ distinct positions which form a curved manifold invariant under $G_8$.

\gesperrt{Study} now settles completely the case in which $G_8$ is defined by the smallest curved manifold invariant under it. We take from his manuscript the following propositions concerning it:

If a projective group $G_8$ of $R_{N-1}$ is equally composed with the general projective group $g_8$ of the plane and leaves invariant a doubly extended curved manifold $M_2$ by which it is defined, then the integer $N$ has the form $\frac{1}{2} (n + 1)(n + 2)$, where $n$ can be any positive integer $> 0$. The manifold $M_2$ is the intersection of certain $(N - 2)$-times extended manifolds of the second degree; it can be represented on the plane in a uniquely reversible manner and is a rational so-called \textit{normal surface} of order $n^2$. For $n = 2$, for example, one obtains in $R_5$ a surface of the fourth order of which \gesperrt{Steiner}'s surface is a projection. The $G_8$ itself can be defined as the projective group by which the $\infty^{N-1}$ curves of order $n$ in the plane are transformed under the general projective group of the plane.

If a projective $G_8$ of $R_{N-1}$ is equally composed with the general projective group of the plane and leaves invariant no doubly extended manifold but does leave invariant a curved
\Folio{787}{Chapter 29}{lie-III-later}{\PrintNumber{787}{787}}triply extended manifold $M_3$ by which it is defined, then $N$ has the value:
\[
\frac{1}{2} (m + 1)(n + 1)(m + n + 2) ,
\]
where $m$ and $n$ are understood to be non-zero positive integers. The $\infty^3$ points of $M_3$ can be mapped onto the $\infty^3$ line elements of the plane in a uniquely reversible manner; furthermore $M_3$ is of order $3 m n (m + n)$; $M_3$ is the intersection of certain manifolds of the second degree and contains two invariant families each of $\infty^2$ curves, one of which consists of rational normal curves of order $n$, the other of normal curves of order $m$. The $G_8$ itself can be defined as the projective group by which a certain plane manifold of $\infty^{N-1}$ connexes of the plane is transformed under the general projective group of the plane.

In his manuscript \gesperrt{Study} has carried out the proofs of these propositions almost completely, but here we must dispense with reproducing his proofs. On the other hand, we wish to communicate a few further propositions which \gesperrt{Study} has established and which can be proved in the same way as the first ones.

If a projective group $G_{15}$ of $R_{N-1}$ is equally composed with the general projective group $g_{15}$ of $R_3$ and is defined by the smallest manifold $M_k$ invariant under it, the following possibilities exist. 1) The number $k$ has the value 3, and the points of $M_3$ can be mapped onto the points of $R_3$ in a uniquely reversible manner (rational normal spaces). 2) $k = 4$, and the points of $M_4$ correspond in a uniquely reversible manner to the straight lines of $R_3$. 3) $k = 5$, and the points of $M_5$ correspond in a uniquely reversible manner either to the surface elements or to the line elements of $R_3$. 4) $k = 6$, and the points of $M_6$ correspond in a uniquely reversible manner to the figures of $R_3$ consisting of a point, a straight line through it and a plane through both.

If a projective group $G_6$ of $R_{N-1}$ is equally composed with the projective group $g_6$ of a surface of the second degree $F_2$ in $R_3$ and leaves invariant a doubly extended curved manifold $M_2$ by which it is defined, then $N$ has the value $(m + 1)(n + 1)$. The $M_2$ can be mapped onto $F_2$ in a uniquely reversible manner and coincides with the surface arising from the theory of certain double binary forms; it contains two invariant families each of $\infty^1$ rational curves, of orders $m$ and $n$ respectively.

If finally one seeks all projective $G_6$ of $R_{N-1}$ equally composed with the general linear group $g_6$ of the plane
\Folio{788}{Chapter 29}{lie-III-later}{\PrintNumber{788}{788}}and which leave invariant an $M_2$ by which they are defined, one reaches the goal as follows. Consider the projective group $g_6$ of a point $P$ of the plane and execute this group on the family of all plane curves of order $n$ which have at $P$ a point of multiplicity $k$ ($k = 1,\allowbreak{} 2 \allowbreak{}\ldots n - 1$); in this way arise all groups $G_6$ of the required nature. The $M_2$ lies in a space whose grade number is $N = k (2n - k + 3)$, and it possesses order $n^2 - k^2$; it is only “in general” placed in uniquely reversible correspondence with the plane, since the point $P$ is an exceptional point.

It is clear that all these considerations can be generalized in several directions. Hopefully \gesperrt{Study} will soon come to publish them in full.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{144}
\begin{center}\gesperrt{Schur.}\end{center}

\gesperrt{Schur}'s group-theoretic works\EDNote{fn161}{788}{*)}{Zur Theorie der aus $n$ Haupteinheiten gebildeten complexen Zahlen, Math. Ann., Vol.~33, pp.~49 ff. Ueber die kanonische Form der Parametergruppe, Leipz. Ber. 1889, pp.~229 ff. Neue Begründung u. s. w., Ann., Vol.~35, pp.~161 ff. Die Darstellbarkeit der inf. Trff. transitiver Gruppen durch Quotienten beständig convergenter Potenzreihen, Leipz. Ber. 1890, pp.~1 ff. Zur Theorie der endlichen Transformationsgruppen, Ann., Vol.~38, pp.~263 ff. Functionentheoretisches bei Transformationsgruppen, Ann., Vol.~41, pp.~509 ff.}
are concerned in the main with the foundations of the theory and with the problem of determining all transitive groups of given composition. In particular, in treating the latter problem \gesperrt{Schur} has arrived at beautiful results which have an interest not merely in group theory but also in function theory and which will certainly lead to further important results. It is to be regretted that \gesperrt{Schur} systematically avoids using \gesperrt{Lie}'s symbol for infinitesimal transformations and that he does not adhere more closely to the notations used in this work.

In his first paper \gesperrt{Schur} treats complex numbers formed from $n$ units. He regards the addition and multiplication of such numbers as transformations of an $n$-times extended space and requires that addition obey the associative and commutative principles, and multiplication the distributive and associative principles. The group-theoretic part of this paper already contains certain developments which \gesperrt{Schur} has carried considerably further in the paper “Neue Begründung u. s. w.”

\Folio{789}{Chapter 29}{lie-III-later}{\PrintNumber{789}{789}}
We already mentioned this latter paper on \mbox{\Go{lie-tg-III-en-S-564}{p.~564}}. We emphasized already then that we do not consider the assumptions from which \gesperrt{Schur} starts expedient, since the mere assumption that an $r$-term group contains the identity transformation does not yet amount to sufficient simplification. Indeed, \gesperrt{Schur} implicitly makes an assumption at the beginning of his developments which, as he later emphasizes (Ann., Vol.~41, p.~523, note), can always be satisfied by introducing new parameters and new variables, but whose elimination nevertheless detracts from the simplicity of his justification.

The principal results of this paper are the following: \gesperrt{Schur} shows that the infinitesimal transformations of the canonical parameter group of an $r$-term group of composition $c_{iks}$ are representable by certain power series with a finite region of convergence; these power series are formed quite simply and are completely determined by the $c_{iks}$\EDNote{fn162}{789}{*)}{\gesperrt{Schur} had already communicated this result earlier in the Leipz. Ber. of 1889. At the same time it contains a new proof of the proposition previously established and proved by \gesperrt{Lie}, that every system of $r^3$ constants $c_{iks}$ which satisfies the well-known relations represents the composition of certain $r$-term groups (cf. \mbox{\Go{lie-tg-III-en-S-599}{p.~599}}).}. Similarly, every $r$-term transitive group whatsoever of composition $c_{iks}$ can by introducing new variables be brought to such a form that its infinitesimal transformations become certain power series whose coefficients depend only on the $c_{iks}$; to be sure, these power series are quite substantially more complicated. Finally, \gesperrt{Schur} concerns himself further with the $r$-term groups which do not contain the identity transformation. Here, however, we must refrain from communicating more details of these considerations of his, which are decidedly noteworthy.

\gesperrt{Scheibner} had pointed out to \gesperrt{Schur} that certain numerical coefficients appearing in his series expansions for the infinitesimal transformations of the canonical parameter group stand in close connection with the \gesperrt{Bernoulli} numbers. This observation led him to the remarkable proposition that the infinitesimal transformations of the canonical parameter group are representable as quotients of everywhere convergent power series, and on the basis of this proposition he could now show that every $r$-term transitive group, with a suitable choice of variables, receives a form such that its infinitesimal transformations become quotients of everywhere convergent power series. These
\Folio{790}{Chapter 29}{lie-III-later}{\PrintNumber{790}{790}}results, which \gesperrt{Schur} first published in the Leipz. Ber. of 1890, he still substantially completed in his paper in Vol.~38 of the Ann. For he showed that if one knows the infinitesimal transformations of two $r$-term reciprocal simply transitive groups of composition $c_{iks}$, one can solve without integration the problem of setting up, for each type (see Vol.~I, p.~434) of transitive groups of composition $c_{iks}$, a representative, that is, of specifying the infinitesimal transformations of such a representative. \gesperrt{Lie} had already solved this problem previously, but for it, when the $r$-term groups in question contained excellent infinitesimal transformations, he required certain quadratures which admittedly also enabled him to set up the finite equations of the individual representatives (see \mbox{\Go{lie-tg-III-en-S-664}{p.~664}} f.).

Our earlier developments enable us to derive these propositions of \gesperrt{Schur} considerably more briefly than is possible on the route followed by \gesperrt{Schur} himself. Given the importance of these propositions, we shall indeed communicate their derivation afterwards. But now we shall briefly discuss the remaining contents of his works.

In the paper of which we just spoke an analytically very elegant proof, which \gesperrt{Schur} gives for the second part of the first fundamental theorem, is especially noteworthy. This proof, which we mentioned already on \mbox{\Go{lie-tg-III-en-S-564}{p.~564}}, rests on the following considerations:

If the $\infty^r$ transformations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-39}{}
\begin{equation}\tag{39}
x_i' = f_i(x_1 \ldots x_n;\; a_1 \ldots a_r) \range{i = 1 \ldots n}
\end{equation}
form an $r$-term group, that is, if from (39) and $x_i'' = f_i(x', b)$ there follow the equations $x_i'' = f_i(x, c)$ where the $c_k$ are expressed in the familiar way:
\hypertarget{lie-tg-III-en-Kap-29-Eq-40}{}
\begin{equation}\tag{40}
c_k = \varphi_k(a_1 \ldots a_r;\; b_1 \ldots b_r) \range{k = 1 \ldots r}
\end{equation}
in terms of the $a$ and $b$, then the $x_i'$, regarded as functions of the $a$, satisfy differential equations of the familiar form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-41}{}
\begin{equation}\tag{41}
\xi_{ji}(x_1' \cdots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(a_1 \cdots a_r) \frac{\partial x_i'}{\partial a_k} \range{j = 1 \ldots r;\; i = 1 \ldots n}
\end{equation}
and the $c_k$, regarded as functions of the $a$, satisfy differential equations of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-42}{}
\begin{equation}\tag{42}
\alpha_{j\mu}(c_1 \cdots c_r) = \sum_{1}^{r}{}^{k} \alpha_{jk}(b_1 \cdots b_r) \frac{\partial c_\mu}{\partial b_k} \range{j, \mu = 1 \ldots r},
\end{equation}
\Folio{791}{Chapter 29}{lie-III-later}{\PrintNumber{791}{791}}where the determinant of the $\alpha_{jk}$ does not vanish identically and where the $r$ expressions:
\[
\sum_{1}^{n}{}^{i} \xi_{ji}(x_1 \ldots x_n) \frac{\partial f}{\partial x_i} \range{j = 1 \ldots r}
\]
represent just as many independent infinitesimal transformations (see Vol.~I, p.~33, Theorem 3 and pp.~404 f.).

If now conversely one has a system of differential equations (41) in which the $\xi_{ji}$ and the $\alpha_{jk}$ possess the nature just indicated, and if one knows that this system is unrestrictedly integrable, then from (41) one can determine the $x_i'$ as functions of the $a$ and the $x$ in such a way that for $a_k = a_k^0$ one obtains $x_i' = x_i$, where $a_1^0 \ldots a_r^0$ is understood to be a system of values in general position; and this is possible in only one way. We can therefore assume that the solutions in question possess form (39). Further, under the assumptions made, equations (42) are evidently unrestrictedly integrable as well, and together with the initial conditions $c_k = a_k$ for $b_k = a_k^0$ they determine the $c_k$ completely. We assume that the solutions in question have form (40).

If now we put:
\[
x_i'' = f_i(x_1 \ldots x_n;\; c_1 \ldots c_r) \range{i = 1 \ldots n},
\]
then:
\[
\xi_{ji}(x_1'' \cdots x_n'') = \sum_{1}^{r}{}^{k} \alpha_{jk}(c_1 \cdots c_r) \frac{\partial x_i''}{\partial c_k},
\]
hence on account of (42):
\begin{align*}
\xi_{ji}(x_1'' \cdots x_n'') &= \sum_{k \mu}^{1 \ldots r} \alpha_{j\mu}(b_1 \cdots b_r) \frac{\partial c_k}{\partial b_\mu} \frac{\partial x_i''}{\partial c_k} \\
&= \sum_{1}^{r}{}^{\mu} \alpha_{j\mu}(b_1 \cdots b_r) \frac{\partial x_i''}{\partial b_\mu}.
\end{align*}
Since now for $b_k = a_k^0$, $x_i''$ takes the form $f_i(x, a)$, it follows from this that:
\[
x_i'' = f_i(f_1(x, a) \ldots f_n(x, a);\; b_1 \ldots b_r),
\]
thereby proving that equations (39) under the assumptions made represent a group.

The foregoing proof is decidedly very simple and clear, but has the disadvantage that it relies on the theory of integration of differential equations of the form (41) and moreover makes use of the fundamental differential equations for the parameter group, while our proof of the second part of the first
\Folio{792}{Chapter 29}{lie-III-later}{\PrintNumber{792}{792}}fundamental theorem rests on essentially more elementary means. Moreover, it should be observed that strictly speaking what is proved by \gesperrt{Schur}'s considerations is not the second part of the first fundamental theorem, but another proposition which admittedly stands very close to it.

In his most recent group-theoretic paper (Ann., Vol.~41), \gesperrt{Schur} concerns himself with the problem of establishing to what extent the fundamental theorems of group theory hold also for groups whose finite equations are not represented by analytic functions. In particular his aim is to prove the proposition stated without proof by \gesperrt{Lie}, namely, that every transitive real group whose equations admit a certain number of differentiations is similar to a group representable by analytic equations\EDNote{fn163}{792}{*)}{Leipz. Ber. 1888, p.~17 and 1890, p.~312.}. Since we ourselves have meanwhile entered into this question, though only briefly (see \mbox{\Go{lie-tg-III-en-S-360}{p.~360}} ff.), let it suffice to report here that \gesperrt{Schur} proves that the $r$-term transitive real group $x_i' = f_i(x, a)$ can always be transferred into a group representable by analytic equations, at any rate whenever the following assumptions are fulfilled: the $f_i(x, a)$ possess all first- and second-order differential quotients with respect to the $a$, and the $\varphi_k(a, b)$ possess all first- and second-order differential quotients with respect to the $b$; finally, the expressions:
\[
\left[\frac{\partial f_i(x, a)}{\partial a_k}\right]_{a = a^0},
\]
in which $a_1^0 \ldots a_r^0$ denotes a system of values in general position, are each differentiable once with respect to $x_1 \ldots x_n$. For the reader, \gesperrt{Schur}'s paper offers a valuable supplement to our somewhat concise discussions in Chapter 19.

We now wish to fulfil the promise given above, namely to justify briefly the propositions of \gesperrt{Schur} which we have hitherto communicated without proof and thereby to connect them with our other developments. We follow in part the path indicated by \gesperrt{Engel}\EDNote{fn164}{792}{**)}{Leipz. Ber. 1891, pp.~308 ff. and 585 ff.}.

If $X_1 f \ldots X_r f$ are $r$ independent infinitesimal transformations which stand in the familiar relations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-43}{}
\begin{equation}\tag{43}
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f \range{i, k = 1 \ldots r}
\end{equation}
\Folio{793}{Chapter 29}{lie-III-later}{\PrintNumber{793}{793}}and if one puts $\Sigma e_k X_k f = X f$, then:
\hypertarget{lie-tg-III-en-Kap-29-Eq-44}{}
\begin{equation}\tag{44}
\left\{\begin{gathered}
x_i' = x_i + X x_i + \frac{1}{1 \mathbin{.} 2} X X x_i + \cdots = f_i(x_1 \cdots x_n;\; e_1 \cdots e_r) \\
\range{i = 1 \ldots n}
\end{gathered}\right.
\end{equation}
is the canonical form of the finite equations of the group generated by $X_1 f \ldots X_r f$; by the first fundamental theorem there therefore hold by virtue of (44) differential equations of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-45}{}
\begin{equation}\tag{45}
\frac{\partial x_i'}{\partial e_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(e_1 \cdots e_r) \xi_{ji}(x_1' \cdots x_n').
\end{equation}
If one resolves these equations with respect to the $\xi_{ji}$, which is always possible:
\[
\xi_{ji}(x_1' \cdots x_n') = \sum_{1}^{r}{}^{k} \alpha_{jk}(e_1 \cdots e_r) \frac{\partial x_i'}{\partial e_k},
\]
then:
\[
A_k f = \sum_{1}^{r}{}^{j} \alpha_{kj}(e_1 \cdots e_r) \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}
\]
are $r$ independent infinitesimal transformations of the first canonical parameter group. Thus in order to find these infinitesimal transformations one needs only determine the functions $\psi_{jk}$ in equations (45).

For this purpose we put $e_k = \lambda_k t$ so that (44) takes the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-44p}{}
\begin{equation}\tag{44'}
x_i' = f_i(x_1 \ldots x_n;\; \lambda_1 t, \ldots, \lambda_r t) \range{i = 1 \ldots n}.
\end{equation}
Then the $x_i'$, regarded as functions of the $\lambda$, satisfy the differential equations:
\[
\frac{\partial x_i'}{\partial \lambda_k} = \sum_{1}^{r}{}^{j} \Psi_{jk}(\lambda_1 \cdots \lambda_r,\; t) \xi_{ji}(x_1' \cdots x_n'),
\]
where evidently:
\hypertarget{lie-tg-III-en-Kap-29-Eq-46}{}
\begin{equation}\tag{46}
\Psi_{jk} = t \psi_{jk}(\lambda_1 t, \ldots, \lambda_r t)
\end{equation}
and as functions of $t$ they satisfy the differential equations:
\[
\frac{\partial x_i'}{\partial t} = \sum_{1}^{r}{}^{j} \lambda_j \xi_{ji}(x').
\]
If therefore we understand by $F$ an arbitrary function of $x_1 \ldots x_n$ and put $F(x_1' \allowbreak{}\ldots x_n') = F'$, then:
\hypertarget{lie-tg-III-en-Kap-29-Eq-47}{}
\begin{equation}\tag{47}
\frac{\partial F'}{\partial \lambda_k} = \sum_{1}^{r}{}^{j} \Psi_{jk} X_j' F' \range{k = 1 \ldots r}
\end{equation}
and:
\hypertarget{lie-tg-III-en-Kap-29-Eq-48}{}
\begin{equation}\tag{48}
\frac{\partial F'}{\partial t} = \sum_{1}^{r}{}^{j} \lambda_j X_j' F'.
\end{equation}
\Folio{794}{Chapter 29}{lie-III-later}{\PrintNumber{794}{794}}If we now differentiate (47) with respect to $t$ and (48) with respect to $\lambda_k$ and compare the resulting expressions, it follows:\EDNote{fn165}{794}{*)}{This procedure is at bottom only an analytic formulation of the considerations presented in a more conceptual form in \mbox{\Go{lie-tg-III-en-Par-125}{\S~125}}; for one can reshape the considerations there in such a way that the reduction of the expression $\Sigma \lambda_k X_k f$ to a canonical form is avoided.}
\[
X_k' F' + \sum_{j \mu}^{1 \ldots r} \lambda_j \Psi_{\mu k}(X_\mu' X_j' F' - X_j' X_\mu' F') = \sum_{1}^{r}{}^{j} \frac{\partial \Psi_{jk}}{\partial t} X_j' F',
\]
an equation which on account of (43) and the independence of the infinitesimal transformations $X_1 f \ldots X_r f$ decomposes into the following:
\hypertarget{lie-tg-III-en-Kap-29-Eq-49}{}
\begin{equation}\tag{49}
\frac{\partial \Psi_{sk}}{\partial t} = \varepsilon_{sk} + \sum_{1}^{r}{}^{j} \lambda_j \sum_{1}^{r}{}^{\mu} c_{\mu j s} \Psi_{\mu k} \range{s, k = 1 \ldots r}.
\end{equation}
By these differential equations and by the initial conditions following from (46):
\hypertarget{lie-tg-III-en-Kap-29-Eq-50}{}
\begin{equation}\tag{50}
[\Psi_{sk}]_{t = 0} = 0 \range{s, k = 1 \ldots r}
\end{equation}
the $\Psi_{sk}$ are completely determined. One can therefore also calculate the $\Psi_{sk}$ forthwith and can either, after solving an algebraic equation, express them in terms of exponential functions, thus finding the representation due to \gesperrt{Lie} (see \mbox{\Go{lie-tg-III-en-Par-125}{\S~125}}), or represent them by everywhere convergent power series and so arrive at the series established by \gesperrt{Schur}\EDNote{fn166}{794}{**)}{The identity between \gesperrt{Schur}'s power series and the finite expressions given by \gesperrt{Lie} was first observed by \gesperrt{Engel}.}.

If one uses the abbreviations introduced on \mbox{\Go{lie-tg-III-en-S-760}{p.~760}}, one obtains for $\psi_{sk}$ the following everywhere convergent power series:
\hypertarget{lie-tg-III-en-Kap-29-Eq-51}{}
\begin{equation}\tag{51}
\psi_{sk} = \sum_{0}^{\infty}{}^{\nu} \frac{1}{(\nu + 1)!} E_{sk}^{(\nu)} \range{s, k = 1 \ldots r}
\end{equation}
and since the $\alpha_{kj}$ are connected with the $\psi_{sk}$ by equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-52}{}
\begin{equation}\tag{52}
\sum_{1}^{r}{}^{s} \psi_{sk} \alpha_{sj} = \varepsilon_{kj} \range{k, j = 1 \ldots r}
\end{equation}
the $\alpha_{sj}$ become quotients of everywhere convergent power series. If one sets the determinant of the $\psi_{sk}$ equal to $\Delta$, one obtains:
\hypertarget{lie-tg-III-en-Kap-29-Eq-53}{}
\begin{equation}\tag{53}
A_k f = \sum_{1}^{r}{}^{j} \frac{1}{\Delta} \frac{\partial \Delta}{\partial \psi_{kj}} \frac{\partial f}{\partial e_j} \range{k = 1 \ldots r}.
\end{equation}
Finally, with \gesperrt{Schur} one can derive from these quotients of everywhere convergent power series, for the $A_k f$, power series with a limited
\Folio{795}{Chapter 29}{lie-III-later}{\PrintNumber{795}{795}}region of convergence. For if one observes that the numerical coefficients in the series for $\psi_{sk}$ are precisely the coefficients of the series expansion of:
\[
\frac{e^x - 1}{x}
\]
and that:
\[
\frac{x}{e^x - 1} = 1 - \frac{x}{2} + \frac{B_1}{2!} x^2 - \frac{B_3}{4!} x^4 + \frac{B_5}{6!} x^6 - \cdots
\]
where $B_1, B_3, B_5 \ldots$ are the \gesperrt{Bernoulli} numbers, and if finally one takes account of equations (6) on \mbox{\Go{lie-tg-III-en-S-760}{p.~760}}, given by \gesperrt{Schur}, which hold for the $E_{sk}^{(\nu)}$, one obtains for $\alpha_{kf}$ the series expansion:
\hypertarget{lie-tg-III-en-Kap-29-Eq-54}{}
\begin{equation}\tag{54}
\alpha_{kj} = \sum_{0}^{\infty}{}^{\nu} \lambda_\nu E_{jk}^{(\nu)} \range{k, j = 1 \ldots r},
\end{equation}
in which the $\lambda_\nu$ are defined by equations:
\[
\lambda_0 = 1,\quad \lambda_1 = -\frac{1}{2},\quad \lambda_{2\nu} = (-1)^{\nu+1} \frac{B_{2\nu-1}}{(2\nu)!},\quad \lambda_{2\nu+1} = 0
\]

Hitherto we assumed that we had $r$ independent infinitesimal transformations $X_1 f \ldots X_r f$ standing in relations (43). Now we shall make the more general assumption that only $r^3$ constants $c_{iks}$ are given which satisfy the familiar equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-55}{}
\begin{equation}\tag{55}
\left\{\begin{gathered}
c_{iks} + c_{kis} = 0 \\
\sum_{1}^{r}{}^{\tau} (c_{ik\tau} c_{\tau js} + c_{kj\tau} c_{\tau is} + c_{ji\tau} c_{\tau ks}) = 0
\end{gathered}\right.
\end{equation}
and shall show that under this assumption the $r$ infinitesimal transformations (53), which evidently are mutually independent, stand in the relations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-56}{}
\begin{equation}\tag{56}
(A_i A_k) = \sum_{1}^{r}{}^{s} c_{iks} A_s f \range{i, k = 1 \ldots r}
\end{equation}
and thus generate an $r$-term simply transitive group of composition $c_{iks}$.

We consider first the $\Psi_{sk}$ determined from the differential equations (49) and the initial conditions (50). These functions then also satisfy certain other differential equations, namely the integrability conditions which result from (47) on taking
\Folio{796}{Chapter 29}{lie-III-later}{\PrintNumber{796}{796}}account of (43). Indeed, these integrability conditions read\EDNote{fn167}{796}{*)}{These are the differential equations first indicated by \gesperrt{Maurer} (cf. \mbox{\Go{lie-tg-III-en-S-581}{p.~581}}).}:
\hypertarget{lie-tg-III-en-Kap-29-Eq-57}{}
\begin{equation}\tag{57}
\left\{\begin{gathered}
\frac{\partial \Psi_{sk}}{\partial \lambda_\mu} - \frac{\partial \Psi_{s\mu}}{\partial \lambda_k} - \sum_{j\tau}^{1 \ldots r} c_{j\tau s} \Psi_{jk} \Psi_{\tau\mu} = 0 \\
{\scriptstyle (s, k, \mu = 1 \ldots r)}.
\end{gathered}\right.
\end{equation}
If now one puts the left-hand sides of these equations $= V_{sk\mu}$ and takes account of the fact that the $\Psi_{sk}$ satisfy the differential equations (49) and that the $c_{iks}$ stand in relations (55), one finds by a simple calculation that:
\[
\frac{\partial V_{sk\mu}}{\partial t} \equiv \sum_{\tau j}^{1 \ldots r} \lambda_\tau c_{j\tau s} V_{jk\mu} \range{s, k, \mu = 1 \ldots r}
\]
holds. But these identities can be regarded as differential equations for the $V_{sk\mu}$, and since for $t = 0$ evidently $V_{sk\mu} = 0$, they show that $V_{sk\mu}$ vanishes identically. \textit{If therefore the $\Psi_{sk}$ satisfy differential equations (49) and initial conditions (50) and if equations (55) hold, then the $\Psi_{sk}$ also satisfy equations (57) identically.}

If therefore equations (55) are satisfied, the functions $\psi_{sk}$ defined by (51) satisfy the differential equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-57p}{}
\begin{equation}\tag{57'}
\frac{\partial \psi_{sk}}{\partial e_\mu} - \frac{\partial \psi_{s\mu}}{\partial e_k} = \sum_{j\tau}^{1 \ldots r} c_{j\tau s} \psi_{jk} \psi_{\tau\mu}.
\end{equation}
Since now the determinant of the $\psi_{sk}$ does not vanish identically, equations (52) determine $r^2$ functions $\alpha_{kj}$ which moreover also satisfy the equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-58}{}
\begin{equation}\tag{58}
\sum_{1}^{r}{}^{s} \psi_{ks} \alpha_{js} = \varepsilon_{kj} \range{k, j = 1 \ldots r}
\end{equation}
If one differentiates equations (52) and (58) and combines them with (57'), one can show by a simple calculation, following \gesperrt{Maurer}\EDNote{fn168}{796}{**)}{Münchn. Ber. 1888, p.~118.}, that the $\alpha_{kj}$ satisfy equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-59}{}
\begin{equation}\tag{59}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{j} \left(\alpha_{ij} \frac{\partial \alpha_{k\mu}}{\partial e_j} - \alpha_{kj} \frac{\partial \alpha_{i\mu}}{\partial e_j}\right) = \sum_{1}^{r}{}^{s} c_{iks} \alpha_{s\mu} \\
{\scriptstyle (i, k, \mu = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
\Folio{797}{Chapter 29}{lie-III-later}{\PrintNumber{797}{797}}so that the infinitesimal transformations (53) really stand in relations (56).

Thus it is proved that the expressions (53) given by \gesperrt{Schur} really represent the infinitesimal transformations of an $r$-term simply transitive group of composition $c_{iks}$, and in doing so we made use only of the circumstance that the $c_{iks}$ satisfy equations (55). Here we have, therefore, a new proof of the second half of the third fundamental theorem.

One small remark in this connection. From the differential equations (49) follows:
\[
\frac{\partial}{\partial t} \sum_{1}^{r}{}^{k} \lambda_k \Psi_{sk} = \lambda_s + \sum_{j\mu}^{1 \ldots r} \lambda_j c_{\mu j s} \sum_{1}^{r}{}^{k} \lambda_k \Psi_{\mu k},
\]
from which, on account of the initial conditions (50), $\Sigma \lambda_k \Psi_{sk} = \lambda_s t$ follows immediately. Accordingly:
\hypertarget{lie-tg-III-en-Kap-29-Eq-60}{}
\begin{equation}\tag{60}
\sum_{1}^{r}{}^{k} e_k \psi_{sk} = e_s \range{s = 1 \ldots r}
\end{equation}
and on account of (52) we obtain at the same time:
\hypertarget{lie-tg-III-en-Kap-29-Eq-61}{}
\begin{equation}\tag{61}
\sum_{1}^{r}{}^{s} e_s \alpha_{sj} = e_j \range{j = 1 \ldots r}.
\end{equation}
It was relations (61) which in his time led \gesperrt{Schur} to the construction of the power series (54). For \gesperrt{Schur} recognized that the functions $\alpha_{js}$ are completely determined by the differential equations (59), by relations (61) and by the initial conditions $\alpha_{sj} = \varepsilon_{sj}$ for $e_1 = \ldots = e_r = 0$.

\medskip
We come now to the derivation of the most important of \gesperrt{Schur}'s results, namely:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{13} \textit{If one knows in $r$ variables $x_1 \ldots x_r$ any two reciprocal simply transitive groups:}
\[
X_k f = \sum_{1}^{r}{}^{i} \xi_{ki}(x_1 \ldots x_r) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{and:}
\[
Z_k f = \sum_{1}^{r}{}^{i} \zeta_{ki}(x_1 \ldots x_r) \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r}
\]
\textit{of composition $c_{iks}$, then without integration, merely by algebraic operations, one can find a representative for every type of $r$-term transitive groups of composition $c_{iks}$, that is,}
\Folio{798}{Chapter 29}{lie-III-later}{\PrintNumber{798}{798}}\textit{one can specify the infinitesimal transformations of an $r$-term transitive group belonging to the type in question.}

\gesperrt{Schur} found this proposition, so to speak, by chance. For he recognized at first that it holds when $X_1 f \ldots X_r f$ and $Z_1 f \ldots Z_r f$ are the two canonical parameter groups belonging to the composition $c_{iks}$; only later did he observe that his formulae remained applicable when he used any two reciprocal simply transitive groups. \gesperrt{Engel} then showed that the proposition can be derived directly from the developments of Chap.~22 of Vol.~I by showing that the integrations required there can be dispensed with if one uses the theory of general solutions of a complete system; he was thereby led directly to the formulae found by \gesperrt{Schur} in a wholly different way (Leipz. Ber. 1891, pp.~585 ff.). Here we wish to communicate another, much simpler proof of the proposition, which is due to \gesperrt{Lie} and rests on a method which \gesperrt{Lie} had already indicated in 1874 and given in the Math. Ann. in 1884 (Vol.~25, pp.~81 f.).

Let:
\[
Y_\mu f = \sum_{1}^{r}{}^{k} \lambda_{\mu k} Z_k f \range{\mu = 1 \ldots r - m}
\]
be any $(r - m)$-term subgroup of the group $Z_1 f \ldots Z_r f$ and let $u_1(x) \ldots u_m(x)$ be $m$ independent invariants of this subgroup. From what was said on \mbox{\Go{lie-tg-III-en-S-662}{p.~662}} f. it then follows that our proposition is proved if we succeed, without integration, in giving $r$ infinitesimal transformations in $m$ variables under which the $\infty^m$ points of $R_m$ are permuted among themselves in exactly the same way as the unknown $\infty^m$ $(r - m)$-times extended manifolds:
\hypertarget{lie-tg-III-en-Kap-29-Eq-62}{}
\begin{equation}\tag{62}
u_1(x_1 \ldots x_r) = \mathrm{const.}, \ldots, \quad u_m(x_1 \ldots x_r) = \mathrm{const.}
\end{equation}
of $R_r$ are permuted among themselves under the infinitesimal transformations $X_1 f \ldots X_r f$. In order to find $r$ such infinitesimal transformations we proceed as follows.

The $(r - m)$-term complete system:
\hypertarget{lie-tg-III-en-Kap-29-Eq-63}{}
\begin{equation}\tag{63}
Y_1 f = 0, \ldots, \quad Y_{r-m} f = 0
\end{equation}
with the $m$ independent solutions $u_1 \ldots u_m$ admits the $r$ infinitesimal transformations $X_1 f \ldots X_r f$. It therefore also admits (cf. Vol.~I, p.~140, Theorem 20) every infinitesimal transformation of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-64}{}
\begin{equation}\tag{64}
X_k f + \sum_{1}^{r-m}{}^{\mu} \chi_{k\mu}(x_1 \ldots x_r) Y_\mu f \range{k = 1 \ldots r},
\end{equation}
\Folio{799}{Chapter 29}{lie-III-later}{\PrintNumber{799}{799}}whatever functions of the $x$ the $\chi_{k\mu}$ may be. Since moreover every infinitesimal transformation of the form $\Sigma \chi_\mu(x) Y_\mu f$ leaves all the $\infty^m$ manifolds (62) at rest, it is clear that the $r$ infinitesimal transformations (64) transform these manifolds in just the same way as $X_1 f \ldots X_r f$. Now we can always determine the $\chi_{k\mu}$ so that $r - m$ of the differential quotients of $f$ disappear from (64). For if we assume that the $r - m$ independent equations (63) are resolvable precisely with respect to the differential quotients of $f$ with respect to $x_{m+1} \ldots x_r$, we can determine $(r - m)^2$ functions $\varrho_{\mu\nu}$ so that:
\hypertarget{lie-tg-III-en-Kap-29-Eq-65}{}
\begin{equation}\tag{65}
\sum_{1}^{r-m}{}^{\nu} \varrho_{\mu\nu}(x) Y_\nu f \equiv \frac{\partial f}{\partial x_{m+\mu}} + \sum_{1}^{m}{}^{\tau} \eta_{\mu\tau}(x_1 \ldots x_r) \frac{\partial f}{\partial x_\tau} \range{\mu = 1 \ldots r - m}
\end{equation}
holds; then the $r$ infinitesimal transformations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-66}{}
\begin{equation}\tag{66}
\left\{\begin{gathered}
\begin{aligned}
\mathfrak{X}_k f &= X_k f - \sum_{\mu\nu}^{1 \ldots r - m} \xi_{k, m+\mu} \varrho_{\mu\nu} Y_\nu f \\
                 &= \sum_{1}^{m}{}^{\tau} \left\{\xi_{k\tau} - \sum_{1}^{r-m}{}^{\mu} \xi_{k, m+\mu} \eta_{\mu\tau}\right\} \frac{\partial f}{\partial x_\tau}
\end{aligned} \\
{\scriptstyle (k = 1 \ldots r)}
\end{gathered}\right.
\end{equation}
contain only the differential quotients of $f$ with respect to $x_1 \ldots x_m$.

The $r$ infinitesimal transformations $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ permute the $\infty^m$ manifolds (62) in exactly the same way as $X_1 f \ldots X_r f$; but in addition they generate a group. Indeed:
\[
(X_i X_k) = \sum_{1}^{r}{}^{s} c_{iks} X_s f,
\]
hence since all $(X_i Y_\mu)$ vanish identically, it follows that relations of the form:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \mathfrak{X}_s f + \sum_{1}^{r-m}{}^{\mu} \chi_{ik\mu}(x) Y_\mu f
\]
hold. Now here the left-hand sides are free of the differential quotients of $f$ with respect to $x_{m+1} \ldots x_r$, so the right-hand sides must be free of them too. Consequently all the $\chi_{ik\mu}$ must vanish identically. Accordingly we obtain the relations:
\[
(\mathfrak{X}_i \mathfrak{X}_k) = \sum_{1}^{r}{}^{s} c_{iks} \mathfrak{X}_s f,
\]
which show that $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ generate a group.

\Folio{800}{Chapter 29}{lie-III-later}{\PrintNumber{800}{800}}
The group $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ transforms the $\infty^m$ manifolds (62) exactly as the group $X_1 f \ldots X_r f$ does, but on the other hand does not transform the variables $x_{m+1} \ldots x_r$ at all. If therefore we give to the variables $x_{m+1} \ldots x_r$ in $\mathfrak{X}_1 f \allowbreak{}\ldots \mathfrak{X}_r f$ any numerical values in general position, then in the $m$ variables $x_1 \ldots x_m$ we obtain a group which transforms the $\infty^m$ points of $R_m$ in exactly the same way as the $\infty^m$ manifolds (62) are transformed under the group $X_1 f \ldots X_r f$. Since we have found this group without integration, our proposition is thus proved.

If one applies this proposition to the particular case in which the two groups $X_k f$ and $Z_k f$ are the two canonical parameter groups belonging to composition $c_{iks}$ and recalls the representation for these two parameter groups derived on \mbox{\Go{lie-tg-III-en-S-794}{p.~794}} and \mbox{\Go{lie-tg-III-en-S-658}{p.~658}}, then one immediately obtains the following, first established and proved by \gesperrt{Schur}:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{14} \textit{Every $r$-term transitive group can be brought, by a suitable choice of the variables, to such a form that its infinitesimal transformations become quotients of everywhere convergent power series.}

For every simply transitive group there is one distinguished form of this kind, namely its associated canonical parameter group, which is uniquely determined up to linear homogeneous transformations of the variables (see \mbox{\Go{lie-tg-III-en-S-657}{p.~657}}). For $r$-term transitive groups in fewer than $r$ variables, on the other hand, one in general obtains several different forms. Another representation of these groups follows from \mbox{\Go{lie-tg-III-en-Thm-52}{Theorem~52}}, \mbox{\Go{lie-tg-III-en-S-657}{p.~657}}.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{145}
\begin{center}\gesperrt{Maurer.}\end{center}

In three papers\EDNote{fn169}{800}{*)}{Münch. Ber. 1888, pp.~103--150; Crelle, Vol.~107, pp.~89--116 (1890); Math. Ann., Vol.~39, pp.~409--440 (1891).} \gesperrt{Maurer} has treated group-theoretic questions. Unfortunately, the understanding of these papers is quite complicated by the fact that \gesperrt{Maurer} introduces completely new notations; everything would have become substantially shorter and more readily comprehensible if \gesperrt{Maurer} had adopted the very well-considered system of notation introduced in this work. As it is, however, one must first laboriously learn new notations and is compelled to study long preparatory developments containing nothing essentially new before one can even
\Folio{801}{Chapter 29}{lie-III-later}{\PrintNumber{801}{801}}understand what is really new. Incidentally, this criticism is directed only against \gesperrt{Maurer}'s last two works; the first was written before the appearance of the first volume of the Theorie der Transformationsgruppen, and moreover \gesperrt{Maurer} was not yet closely acquainted at that time with the works of \gesperrt{Lie}.

The first of \gesperrt{Maurer}'s three papers contains the following new group-theoretic results of a more general nature. Firstly, the establishment of the differential equations mentioned on \mbox{\Go{lie-tg-III-en-S-581}{p.~581}} for the $\psi_{kj}$; secondly, the passage from these differential equations, mentioned on \mbox{\Go{lie-tg-III-en-S-796}{p.~796}}, to equations (59) there for the infinitesimal transformations of the parameter group; and thirdly, a noteworthy, though quite natural, re-formulation of the fundamental differential equations:
\[
\frac{\partial a_i'}{\partial b_k} = \sum_{1}^{r}{}^{j} \psi_{jk}(b) \alpha_{ji}(a') \range{i, k = 1 \ldots r}
\]
of the parameter group (see Vol.~I, pp.~404 f.). For on account of the identities:
\[
\sum_{1}^{r}{}^{i} \alpha_{ji}(a) \psi_{si}(a) \equiv \varepsilon_{js}
\]
these differential equations can be replaced by the system of Pfaffian equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-67}{}
\begin{equation}\tag{67}
\left\{\begin{gathered}
\sum_{1}^{r}{}^{i} \psi_{si}(a_1' \ldots a_r') \, da_i' = \sum_{1}^{r}{}^{i} \psi_{si}(b_1 \ldots b_r) \, db_i \\
{\scriptstyle (s = 1 \ldots r)}
\end{gathered}\right.
\end{equation}

The main purpose of the entire paper, however, is to establish the conditions under which all invariants of an $r$-term linear homogeneous group in $n$ variables are representable as functions of rational invariants. Here \gesperrt{Maurer} relies on a proposition which he proved in his dissertation\EDNote{fn170}{801}{*)}{Ueber lineare Substitutionen, Strassburg 1887.} and which can be expressed thus:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{15} \textit{If the parameter of the one-term linear homogeneous group generated by the infinitesimal linear homogeneous transformation:}
\[
Xf = \sum_{i\nu}^{1 \ldots n} a_{i\nu} x_\nu \frac{\partial f}{\partial x_i}
\]
\textit{is to be selectable so that the coefficients in the finite equations of the group become rational functions of this parameter,}
\Folio{802}{Chapter 29}{lie-III-later}{\PrintNumber{802}{802}}\textit{then it is necessary and sufficient either that all roots of the equation of degree $n$:}
\hypertarget{lie-tg-III-en-Kap-29-Eq-68}{}
\begin{equation}\tag{68}
\Delta = |a_{i\nu} - \varepsilon_{i\nu}\omega| = 0
\end{equation}
\textit{vanish, or that for every $m$-fold root of this equation all the $(n - m + 1)$-rowed minors of the determinant $\Delta$ also become equal to zero and that moreover the quotients of the roots of equation $\Delta = 0$ are rational numbers.}

Relying on this proposition, \gesperrt{Maurer} proves the following:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{16} \textit{If a rational homogeneous function $F(x_1 \ldots x_n)$ of the variables $x_1 \ldots x_n$ admits precisely $r$ and no more independent infinitesimal linear homogeneous transformations:}
\[
X_k f = \sum_{i\nu}^{1 \ldots n} a_{ki\nu} x_\nu \frac{\partial f}{\partial x_i} \range{k = 1 \ldots r},
\]
\textit{one can always linearly deduce from these $r$ infinitesimal transformations $r$ mutually independent ones all of which generate one-term groups of the nature discussed in the preceding proposition.}

Under the assumptions of this proposition, $X_1 f \ldots X_r f$ naturally generate an $r$-term linear homogeneous group. This group contains $r$ one-term groups whose infinitesimal transformations are mutually independent and whose parameters can be chosen so that the coefficients of their finite equations become rational functions of one parameter each. From this it follows\EDNote{fn171}{802}{*)}{\gesperrt{Maurer} proves directly that the most general transformation of the $r$-term linear homogeneous group is obtained when one executes these $r$ one-term subgroups one after the other. But this can be proved much more briefly, and indeed for arbitrary groups, if one relies on Vol.~I, p.~65, Proposition 4 and proceeds in the manner indicated there on p.~76.} that the finite equations of the $r$-term group in question are representable in such a form that their coefficients become rational functions of the $r$ parameters of the group. Accordingly, the $r$-term group $X_1 f \ldots X_r f$ evidently has as many independent rational invariants as it has independent invariants at all. The proposition due to \gesperrt{Maurer}, which has thereby been proved, can be given the following formulation:

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{17} \textit{If an $r$-term intransitive linear homogeneous group in $n$ variables is to have as many independent rational invariants as it has independent invariants at all, it is necessary and sufficient that it contain $r$ independent infinitesimal transformations which generate one-term groups of the}
\Folio{803}{Chapter 29}{lie-III-later}{\PrintNumber{803}{803}}\textit{nature discussed in Proposition 15; the coefficients of the finite equations of the group can then be represented as rational functions of $r$ parameters.}

We now proceed directly to the third paper of \gesperrt{Maurer}, because it stands in very close connection with the one just discussed. In it \gesperrt{Maurer} seeks to establish what conditions a given composition $c_{iks}$ must satisfy in order that there be $r$-term groups of composition $c_{iks}$ whose finite equations are algebraic in the variables as well as in the parameters. He has, however, only succeeded in finding the necessary conditions; his proof that the necessary conditions found are also sufficient is inadequate.

After some introductory considerations, \gesperrt{Maurer} proves the proposition that every $r$-term group $G_r$ can be obtained by executing $r$ suitable one-term subgroups one after the other. This proposition in itself is not especially remarkable and its proof can be given much more briefly and simply (cf. the note on \mbox{\Go{lie-tg-III-en-S-802}{p.~802}}), but the procedure used by \gesperrt{Maurer} in proving this proposition to calculate the infinitesimal transformations of the second parameter group of the group $G_r$ is very ingenious. We shall briefly explain his procedure, naturally using our customary notation.

Let $X_1 f \ldots X_r f$ in $R_n$ be an $r$-term group of composition $c_{iks}$ and let:
\hypertarget{lie-tg-III-en-Kap-29-Eq-69}{}
\begin{equation}\tag{69}
x_i^{(\mu)} = f_i^{(\mu)}(x_1^{(\mu-1)} \ldots x_n^{(\mu-1)}; \, u_\mu) \range{i = 1 \ldots n}
\end{equation}
be the canonical finite equations of the one-term group generated by $X_\mu f$; further let:
\hypertarget{lie-tg-III-en-Kap-29-Eq-70}{}
\begin{equation}\tag{70}
e_k^{(\mu)} = \sum_{1}^{r}{}^{j} \varrho_{kj}^{(\mu)}(u_\mu) e_j^{(\mu-1)} \range{k = 1 \ldots r}
\end{equation}
be the canonical finite equations of the one-term subgroup $E_\mu f$ of the adjoint group. Then by virtue of (69) there hold relations of the form:
\[
X_j^{(\mu-1)} f = \sum_{1}^{r}{}^{k} \varrho_{kj}^{(\mu)}(u_\mu) X_k^{(\mu)} f \range{j = 1 \ldots r},
\]
where as usual:
\[
X_j^{(\mu)} f = \sum_{1}^{n}{}^{i} \xi_{ji}(x_1^{(\mu)} \ldots x_n^{(\mu)}) \frac{\partial f}{\partial x_i^{(\mu)}}
\]
has been put.

We resolve the last equations with respect to the $X_k^{(\mu)} f$:
\Folio{804}{Chapter 29}{lie-III-later}{\PrintNumber{804}{804}}
\hypertarget{lie-tg-III-en-Kap-29-Eq-71}{}
\begin{equation}\tag{71}
X_k^{(\mu)} f = \sum_{1}^{r}{}^{j} \varrho_{jk}^{(\mu)}(- u_\mu) X_j^{(\mu-1)} f \range{k = 1 \ldots r},
\end{equation}
put $\mu$ in turn equal to $1, 2 \ldots \mu$, and eliminate $X_j^{(1)} f \allowbreak{}\ldots X_j^{(\mu-1)} f$; thereby we obtain equations of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-72}{}
\begin{equation}\tag{72}
X_k^{(\mu)} f = \sum_{1}^{r}{}^{j} \Theta_{jk}^{(\mu)}(u_1 \ldots u_\mu) X_j f \range{k = 1 \ldots r}
\end{equation}
where for $x_i^{(0)}$ we have written briefly $x_i$ and where the $\Theta$ are composed very simply from the $\varrho_{jk}$\EDNote{fn172}{804}{*)}{One sees this best if one regards equations (71) for $\mu = 1, 2 \ldots$ simply as linear homogeneous substitutions which are executed one after the other.}.

Equations (72) are a consequence of the equations obtained from (69) when one puts $\mu$ in turn $= 1, 2 \ldots \mu$ and then eliminates the $x_i^{(1)} \allowbreak{}\ldots x_i^{(\mu-1)}$. But for $\mu = r$ one obtains in this way from (69) precisely the general transformation:
\hypertarget{lie-tg-III-en-Kap-29-Eq-73}{}
\begin{equation}\tag{73}
x_i^{(r)} = f_i(x_1 \ldots x_n; \, u_1 \ldots u_r) \range{i = 1 \ldots n}
\end{equation}
of the $r$-term group $X_1 f \ldots X_r f$, hence equations (72) for $\mu = r$ are a consequence of equations (73). Now, however, as the origin of equations (73) shows:
\[
\frac{\partial x_i^{(r)}}{\partial u_\mu} = \sum_{1}^{n}{}^{\tau} \frac{\partial x_i^{(r)}}{\partial x_\tau^{(\mu)}} \frac{\partial x_\tau^{(\mu)}}{\partial u_\mu},
\]
hence since (69) is the canonical form of the one-term group $X_\mu f$:
\hypertarget{lie-tg-III-en-Kap-29-Eq-74}{}
\begin{equation}\tag{74}
\frac{\partial x_i^{(r)}}{\partial u_\mu} = \sum_{1}^{n}{}^{\tau} \frac{\partial x_i^{(r)}}{\partial x_\tau^{(\mu)}} \xi_{\mu\tau}(x^{(\mu)}),
\end{equation}
On the other hand, equations (72) can be decomposed into the following:
\hypertarget{lie-tg-III-en-Kap-29-Eq-72p}{}
\begin{equation}\tag{72'}
\xi_{k\tau}(x^{(\mu)}) = \sum_{1}^{r}{}^{j} \sum_{1}^{n}{}^{\nu} \Theta_{jk}^{(\mu)}(u_1 \ldots u_\mu) \frac{\partial x_\tau^{(\mu)}}{\partial x_\nu} \xi_{j\nu}(x),
\end{equation}
so it follows from (74) that:
\hypertarget{lie-tg-III-en-Kap-29-Eq-75}{}
\begin{equation}\tag{75}
\left\{\begin{gathered}
\frac{\partial x_i^{(r)}}{\partial u_\mu} = \sum_{1}^{r}{}^{j} \sum_{1}^{n}{}^{\nu} \Theta_{j\mu}^{(\mu)}(u_1 \ldots u_\mu) \frac{\partial x_i^{(r)}}{\partial x_\nu} \xi_{j\nu}(x) \\
{\scriptstyle (i = 1 \ldots n; \; \mu = 1 \ldots r)},
\end{gathered}\right.
\end{equation}
that is to say, the $x_i^{(r)}$ in equations (73), regarded as functions of the $x$ and of the $u$, satisfy the differential equations (75).

It is easy to bring equations (75) to a form familiar to us; for they show that in (73) the $x$, regarded as functions of the $u$, satisfy the differential equations:
\Folio{805}{Chapter 29}{lie-III-later}{\PrintNumber{805}{805}}\[
\frac{\partial x_\nu}{\partial u_\mu} = - \sum_{1}^{r}{}^{j} \Theta_{j\mu}^{(\mu)}(u_1 \ldots u_\mu) \xi_{j\nu}(x)
\]
and these are, if one puts $\Theta_{j\mu}^{(\mu)} = - \vartheta_{j\mu}$, exactly the differential equations of Theorem~4 on p.~43 of Vol.~I. The procedure just expounded therefore yields in a very simple manner the functions $\vartheta_{jk}$ belonging to form (73) of the finite equations of the group $X_1 f \ldots X_r f$, expressed in terms of the coefficients in the one-term subgroups (70) of the adjoint group $E_1 f \ldots E_r f$. Finally, it should be observed that from the $\vartheta_{j\mu}$ one can immediately calculate the infinitesimal transformations:
\[
B_k f = \sum_{1}^{r}{}^{j} \beta_{kj}(u_1 \ldots u_r) \frac{\partial f}{\partial u_j} \range{k = 1 \ldots r}
\]
of the second parameter group of group (73), for we have:
\[
\sum_{1}^{r}{}^{j} \vartheta_{kj} \beta_{sj} = \varepsilon_{ks} \range{k = 1 \ldots r},
\]
from which one obtains the $\beta_{js}$ by resolution. We leave the proof of this to the reader; it results without difficulty from the developments in \S\S~108 and 122.

This representation, due to \gesperrt{Maurer}, of the infinitesimal transformations of the second parameter group\EDNote{fn173}{805}{*)}{\gesperrt{Maurer} says that \gesperrt{Lie} calls this group the parameter group of group (73), but this rests on a confusion; the group occurring in \gesperrt{Maurer} is namely not the group designated in Vol.~I as the parameter group, but the one now called the \textit{second} parameter group.} of an $r$-term group formed by executing $r$ of its one-term subgroups one after the other is of no little interest. It forms a counterpart to the representation given in \S\S~124 and 125 of the infinitesimal transformations of the two canonical parameter groups. Incidentally, it is clear that one can also form in a similar manner the infinitesimal transformations of the first parameter group of group (73).

\medskip
Now to \gesperrt{Maurer}'s investigations into algebraic groups.

Let the $r$-term group $x_i' = f_i(x, a)$ be algebraic, let the $f_i$ therefore be algebraic functions of both the $x$ and the $a$. Then evidently the infinitesimal transformations of the group are also algebraic. If therefore, following the directions in Vol.~I, pp.~270 f., we form the finite equations:
\Folio{806}{Chapter 29}{lie-III-later}{\PrintNumber{806}{806}}
\hypertarget{lie-tg-III-en-Kap-29-Eq-76}{}
\begin{equation}\tag{76}
e_k' = \sum_{1}^{r}{}^{j} \varrho_{kj}(a_1 \ldots a_r) e_j \range{k = 1 \ldots r}
\end{equation}
of the adjoint group belonging to our group, the $\varrho_{kj}(a)$ too become algebraic functions of their arguments. Accordingly, there can be algebraic groups of a given composition $c_{iks}$ only if the finite equations of the adjoint group belonging to composition $c_{iks}$ (cf. \mbox{\Go{lie-tg-III-en-S-671}{p.~671}}):
\[
E_k f = \sum_{js}^{1 \ldots r} c_{jks} e_j \frac{\partial f}{\partial e_s}
\]
can receive such a form (76) that the $\varrho_{kj}$ become algebraic functions of their arguments.

\gesperrt{Maurer} gives this necessary condition yet another form. For since the adjoint group $E_1 f \ldots E_r f$ is always intransitive (see \mbox{\Go{lie-tg-III-en-S-673}{p.~673}}), he readily succeeds on the basis of his Proposition 17, \mbox{\Go{lie-tg-III-en-S-802}{p.~802}}, in demonstrating that the finite equations of the adjoint group can receive the required form only if its number of terms is exactly as great as the number of independent infinitesimal transformations contained in it which satisfy the conditions of Proposition 15, \mbox{\Go{lie-tg-III-en-S-801}{p.~801}}. Accordingly the adjoint group can in this case even be brought to such a form that the $\varrho_{kj}$ become rational functions of their arguments.

But now is this necessary condition also sufficient? Are there really always, when the adjoint group $E_1 f \ldots E_r f$ possesses the nature indicated, $r$-term algebraic groups of composition $c_{iks}$? \gesperrt{Maurer} answers this question affirmatively, but his proof of it is not cogent.

For in his proof he uses, as we can express it\EDNote{fn174}{806}{*)}{\gesperrt{Schur} drew attention to this circumstance at the time by letter.}, the proposition that every $r$-term group containing precisely $m$ independent excellent infinitesimal transformations can receive such a form $X_1 f \ldots X_r f$ that $X_1 f \ldots X_m f$ are excellent infinitesimal transformations, while $X_{m+1} f \allowbreak{}\ldots X_r f$ generate an $(r - m)$-term subgroup. But this proposition is incorrect, as the three-term group on p.~295 of Vol.~I already shows.

In fact the considerations leading \gesperrt{Maurer} to this proposition also contain an error. On p.~433 of his paper he says immediately that $\overline{P}_{\lambda}{}^{\mu}$ is always $= \varepsilon_{\lambda\mu}$ if
\Folio{807}{Chapter 29}{lie-III-later}{\PrintNumber{807}{807}}one of the two numbers $\lambda$ and $\mu \leqq m - m_1$, whereas he has proved only that for $\mu \leqq m - m_1$ it is always $= \varepsilon_{\lambda\mu}$. The three-term group just mentioned also really shows immediately that $\overline{P}_{\lambda}{}^{\mu}$ for $\lambda \leqq m - m_1$ need not be $= \varepsilon_{\lambda\mu}$. The conclusions which \gesperrt{Maurer} draws on p.~438 of his paper accordingly fall away.

\medskip
We cannot discuss here \gesperrt{Maurer}'s paper published in Crelle's journal, since that would lead us too far. However, the fact alone that we have entered into the other two papers in such detail will show that we value his work.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{146}
\begin{center}\gesperrt{Miscellaneous.}\end{center}

Here we first have to discuss a few dissertations which originated in Leipzig and have pupils of \gesperrt{Lie} as their authors. They treat problems which \gesperrt{Lie} had set and by whose solution various important questions were to be answered.

In order to determine what $r$-term simple groups there are which contain subgroups with $r - 4$ but none with more parameters, it was necessary (cf. \mbox{\Go{lie-tg-III-en-S-684}{p.~684}} f.) to determine all finite continuous \textit{primitive} groups of $R_4$. This problem was set for \gesperrt{Page}; its solution had been prepared firstly by the determination of two classes of primitive groups of $R_n$ carried out by \gesperrt{Lie} (see Vol.~I, Chap.~29 and III, Chap.~17) and secondly by the determination of all projective groups of $R_3$. For if $G_r$ is a primitive group of $R_4$ and one keeps a point $P$ in general position fixed, the plane $R_3$ of the $\infty^3$ line elements through $P$ is transformed by a projective group; but this projective group must in any case leave no line element at rest and, as follows from the theory of Pfaff's problem, no plane bundle of $\infty^2$ line elements at rest either. Hence from the outset only the projective groups of $R_3$ which leave neither a point nor a plane of $R_3$ at rest come into consideration (see \mbox{\Go{lie-tg-III-en-Kap-13}{Chap.~13}}). Accordingly for all still possibly existing primitive groups of $R_4$ one could at once write down the terms of the first order in the series expansions of the infinitesimal transformations which leave a point in general position invariant, and it was only a matter of determining each time the initial terms of the infinitesimal transformations of higher order and ascertaining the composition of the group. For then it must either turn out that one was not dealing with
\Folio{808}{Chapter 29}{lie-III-later}{\PrintNumber{808}{808}}a primitive group or one could, if the group really was primitive, bring it to a normal form on the basis of the propositions developed in Chap.~28 of Vol.~I.

\gesperrt{Page}\EDNote{fn175}{808}{*)}{Leipzig dissertation, Amer. Journal, Vol.~10 (1888).} carried out the necessary calculations skilfully and it turned out that in $R_4$ there are no other finite continuous primitive groups apart from the eleven primitive groups whose existence was certain in advance. Since among these eleven groups there was only one simple group which does not exist as a group of point transformations in any space of fewer than four dimensions, \gesperrt{Lie} could now add this one to his earlier propositions on simple groups (see \mbox{\Go{lie-tg-III-en-S-685}{p.~685}} f.; cf. Leipz. Ber. 1888, p.~18):

\par\Needspace{4\baselineskip}
\LieSatz{lie-tg-III-en}{29}{18} \textit{If an $r$-term simple group contains subgroups with $r - 4$ parameters but none with more than $r - 4$, it is equally composed with the general projective group of $R_4$.}

To the theorems on \mbox{\Go{lie-tg-III-en-S-691}{p.~691}} too a new one could be added, which we probably need not formulate here.

As so often when it is a matter of demonstrating that something does not exist, so here too the most difficult thing for \gesperrt{Page} was to show that in $R_4$ there are no primitive groups in which, with each fixed point in general position, there remains at rest at the same time a plane pencil of $\infty^1$ line elements through the point. The lengthy calculations required for settling this case \gesperrt{Page} published only in part; they have meanwhile become dispensable by the proposition established by \gesperrt{Engel} (see \mbox{\Go{lie-tg-III-en-S-761}{p.~761}} f.), for this proposition shows immediately that a group of $R_4$ of the nature considered here can never be primitive. The number of cases to be considered is thereby substantially reduced, for among the projective groups of $R_3$ which by \mbox{\Go{lie-tg-III-en-S-807}{p.~807}} come into question, all those which leave a straight line invariant must be excluded too; thus only four cases remain (see \mbox{\Go{lie-tg-III-en-S-226}{p.~226}}, \mbox{\Go{lie-tg-III-en-Thm-11}{Theorem~11}} and \mbox{\Go{lie-tg-III-en-S-236}{p.~236}}, Proposition 2), of which two had already been settled by \gesperrt{Lie}.

\medskip
In the Math. Ann., Vol.~25, p.~135, \gesperrt{Lie} had put forward the conjecture that whenever a simple $G_r$ contains a $G_{r-m}$ but no subgroup with more than $r - m$ parameters, there exists in $R_m$ a projective group equally composed with $G_r$. In 1886, however, he declared (Ges. d. Wiss. zu Kristiania) that this conjecture
\Folio{809}{Chapter 29}{lie-III-later}{\PrintNumber{809}{809}}was not correct, since for $n > 5$ it appeared to be incorrect for the projective group of a manifold of the second degree in $R_n$. In order to decide this question, important especially for integral calculus, he set \gesperrt{Werner} the problem of determining the largest subgroups of the group named\EDNote{fn176}{809}{*)}{For $n \leqq 5$, incidentally, these largest subgroups had already long since been determined by \gesperrt{Lie}.}, and with \gesperrt{Lie}'s assistance \gesperrt{Werner} has completely settled this by no means entirely simple problem\EDNote{fn177}{809}{**)}{Leipzig dissertation 1889, see Math. Ann., Vol.~35, pp.~113--160.}. His results, shortly afterwards confirmed by \gesperrt{Killing}, amount to the following.

The continuous projective group $G_N$ of a nondegenerate manifold of the second degree in $R_n$ contains, when $n = 4$ or $> 5$, no subgroups with more than $N - (n - 1)$ parameters, and in general all subgroups of $G_N$ with precisely $N - (n - 1)$ parameters are conjugate to one another within $G_N$ and characterized by the fact that under each of them a certain point of the manifold remains at rest. Only in cases $n = 4$ and $n = 7$ is there still a second type of $(N - n + 1)$-term subgroups of $G_N$; this second type is characterized by the fact that under every subgroup belonging to it a largest plane manifold on the manifold of the second degree remains at rest. If, on the other hand, $n = 3$ or $= 5$, then $G_N$ also contains subgroups with $N - (n - 2)$ parameters; these are all conjugate to one another within $G_N$, and under each of them a largest plane manifold on the manifold of the second degree retains its position.

We pass over the corresponding propositions concerning the largest subgroups of the conformal group of $R_{n-1}$ (cf. \mbox{\Go{lie-tg-III-en-S-357}{p.~357}}).

\medskip
In the plane there are only three types of irreducible contact transformation groups, but in $R_3$ the number of these groups is considerably greater. \gesperrt{Lie} had already determined a very important class of such groups (see Vol.~II, Chap.~25). To advance the settlement of the problem, he set \gesperrt{Scheffers} the problem of determining in $R_3$ all irreducible groups of contact transformations under which a family of $\infty^1$ partial differential equations of the first order:
\[
\Phi\left(x, y, z, \frac{\partial z}{\partial x}, \frac{\partial z}{\partial y}\right) = \mathrm{const.}
\]
remains invariant. \gesperrt{Scheffers} has solved this problem by a method indicated by \gesperrt{Lie}
\Folio{810}{Chapter 29}{lie-III-later}{\PrintNumber{810}{810}}\EDNote{fn178}{810}{*)}{Leipzig dissertation 1890, see Acta math., Vol.~14, pp.~111--178.}, but the whole subject lies so far from the essential content of this work that we cannot enter more closely here into the valuable work of \gesperrt{Scheffers}.

\medskip
Of Leipzig dissertations we mention further the beautiful work of \gesperrt{Żorawski} on bending invariants (1891, see Acta. math., Vol.~16), which admittedly belongs entirely to the domain of differential invariants and therefore can only be touched on briefly. \gesperrt{Lie} had shown that the theory of the development of surfaces of \gesperrt{Gauss and Minding} can be regarded as the invariant theory of an infinite group, and now prompted \gesperrt{Żorawski} to determine the number of mutually independent differential invariants of the various orders. The quite extensive calculations necessary for this \gesperrt{Żorawski} has carried out with great skill. In the work on differential invariants we shall return to the work of \gesperrt{Żorawski} when discussing the well-known investigations of \gesperrt{Lamé} and in particular of \gesperrt{Beltrami}.

Finally we mention the Leipzig dissertations of \gesperrt{Umlauf} and \gesperrt{Knothe}. The first, suggested by \gesperrt{Engel}, we have already cited in discussing the works of \gesperrt{Killing}. The second has already been discussed on \mbox{\Go{lie-tg-III-en-S-258}{p.~258}}, note.

\medskip
The beautiful thesis of \gesperrt{de Tannenberg}: “Sur les équations aux dérivées partielles du premier ordre à deux variables indépendantes, qui admettent un groupe continu de transformations” we already mentioned on \mbox{\Go{lie-tg-III-en-S-128}{p.~128}}; it too settles a problem that \gesperrt{Lie} had set the author.

Further, \gesperrt{Tresse} has very skilfully solved the problem set him by \gesperrt{Lie} of calculating all differential invariants of the conformal group of $R_3$\EDNote{fn179}{810}{**)}{C. R. 1892, Vol.~114, p.~948.}. On the other hand, the remaining investigations of \gesperrt{Tresse} cannot be discussed here because they relate to infinite groups; moreover, hitherto they have been published only in a very brief extract.

We have already spoken of \gesperrt{Cartan}'s valuable contributions to \gesperrt{Killing}'s work on composition. Hopefully \gesperrt{Cartan} will soon publish a complete account of his investigations.

\medskip
In the second volume of his lectures on geometry, \gesperrt{Lindemann} too uses group-theoretic considerations, but his
\Folio{811}{Chapter 29}{lie-III-later}{\PrintNumber{811}{811}}considerations are by no means unobjectionable. For after introducing space as a number manifold, he defines the movements as a certain group of projective transformations. He determines this group further by the requirement that the subgroup which leaves a straight line at rest transforms the points of the straight line in each case by a one-term group. It follows that on every straight line kept fixed either two distinct or two coinciding points remain at rest. \gesperrt{Lindemann} designates these points as the infinitely far points of the straight line in question, but he tacitly assumes that a point which in this sense is an infinitely far point on a straight line is also infinitely far on every other straight line passing through it.

\medskip
The question under what conditions the differential equations for the geodesic lines of two surfaces can be transferred into one another had been settled by \gesperrt{Tissot} with essential restrictions of reality, but by \gesperrt{Lie} \textit{quite} generally (Math. Ann., Vol.~20). \gesperrt{Lie} had also already repeatedly pointed out the connection of this problem with mechanics. More recently \gesperrt{Painlevé}, \gesperrt{Staude} and \gesperrt{Stäckel} have published investigations which take up this subject and which aim directly at applying group theory to mechanics. This is certainly a very promising domain of research which we naturally cannot enter here.

\medskip
Finally, since 1885 special examples of \gesperrt{Lie}'s general theory of differential invariants have been developed in numerous English works, but nothing really new is contained in these works, insofar as we know them.

\par\Needspace{5\baselineskip}
\LiePar{lie-tg-III-en}{147}

A particularly outstanding position is occupied by the application of group theory which \gesperrt{Picard} has made to the theory of integration of linear differential equations and which has afterwards been carried further by \gesperrt{Vessiot}. Naturally, however, we cannot enter into this theory here, but must reserve it for the work on differential invariants and the theory of integration. How extraordinarily important these investigations are, however, is already clear from the fact \textit{that through them the theory of integration of linear differential equations becomes in every respect analogous to the Galois theory of algebraic equations.}

\Folio{812}{Chapter 29}{lie-III-later}{\PrintNumber{812}{812}}
Nor can we enter here into certain investigations by \gesperrt{Picard} which are connected with the theory of infinite groups. We only remark this much here: \gesperrt{Picard}\EDNote{fn180}{812}{*)}{C. R., Vol.~\textbf{112}, pp.~1399 ff. (1891) and Vol.~114, pp.~805 ff. A particular class of the infinite groups occurring here is considered by \gesperrt{Scheffers} in the investigations mentioned on \mbox{\Go{lie-tg-III-en-S-783}{p.~783}}.}
generalizes the partial differential equations which occur in the theory of a function $u + iv$ of the complex variable $x + iy$. He shows how one can set up the most general system of partial differential equations possessing the same characteristic properties and thus in effect arrives at determining an extensive class of infinite groups. It is particularly surprising that here, similarly as in \gesperrt{Engel} (see \mbox{\Go{lie-tg-III-en-S-754}{p.~754}}), the determination of these infinite groups is reduced to the determination of certain finite continuous groups.

\gesperrt{Picard} is also the first to have undertaken more general investigations of algebraic groups. In a prize paper\EDNote{fn181}{812}{**)}{Sur la théorie des fonctions algébriques de deux variables, Journal de math. 1889.} he determines two-term groups of birational transformations in three variables under which an algebraic surface is transferred into itself. The points of the surface in question are then transformed by an algebraic group whose infinitesimal transformations naturally are likewise algebraic.

Without going into \gesperrt{Picard}'s beautiful investigations, which of course can also be generalized, we wish here to discuss briefly a general problem whose detailed treatment we must designate as extremely desirable. It is the following:

\textit{Given are the infinitesimal transformations $X_1 f \ldots X_r f$ of an entirely arbitrary group in $n$ variables; one seeks all the groups similar to this group whose infinitesimal transformations:}
\[
Z_k f = \sum_{1}^{n}{}^{i} \xi_{k i}(z_1 \ldots z_n) \frac{\partial f}{\partial z_i} \range{k = 1 \ldots r}
\]
\textit{are algebraic.}

We content ourselves with considering two examples\EDNote{fn182}{812}{***)}{The following considerations are due to \gesperrt{Lie}, but \gesperrt{Lie} has hitherto published very little about them.}.

\Folio{813}{Chapter 29}{lie-III-later}{\PrintNumber{813}{813}}
\textit{First example.} Let the group $X_1 f \ldots X_r f$ be the group of all transformations of $R_n$, thus:
\[
X_i f = \frac{\partial f}{\partial x_i} \range{i = 1 \ldots n}.
\]
It is now to become, by virtue of a transformation $x_i = \omega_i(z_1 \allowbreak{}\ldots z_n)$:
\hypertarget{lie-tg-III-en-Kap-29-Eq-77}{}
\begin{equation}\tag{77}
\sum_{1}^{n}{}^{\nu} \xi_{i\nu}(z_1 \ldots z_n) \frac{\partial f}{\partial z_\nu} = \frac{\partial f}{\partial x_i} \range{i = 1 \ldots n},
\end{equation}
where the $\xi_{i\nu}$ are algebraic functions of their arguments. From this it follows:
\[
\sum_{1}^{n}{}^{\nu} \xi_{i\nu}(z_1 \ldots z_n) \frac{\partial x_\tau}{\partial z_\nu} = \varepsilon_{i\tau} \range{i, \tau = 1 \ldots n},
\]
hence, since the determinant of the $\xi_{i\nu}$ naturally must not vanish:
\hypertarget{lie-tg-III-en-Kap-29-Eq-78}{}
\begin{equation}\tag{78}
\frac{\partial x_\tau}{\partial z_\nu} = \alpha_{\tau\nu}(z_1 \ldots z_n) \range{\tau, \nu = 1 \ldots n},
\end{equation}
where the $\alpha_{\tau\nu}$ are likewise algebraic and must satisfy the familiar integrability conditions. Accordingly:
\hypertarget{lie-tg-III-en-Kap-29-Eq-79}{}
\begin{equation}\tag{79}
x_\tau = \int \sum_{1}^{n}{}^{\nu} \alpha_{\tau\nu}(z_1 \ldots z_n) dz_\nu \range{\tau = 1 \ldots n}.
\end{equation}
One therefore obtains the most general solution of the problem by selecting $n$ arbitrary integrals\EDNote{fn183}{813}{*)}{Integrals of this kind were first considered by \gesperrt{Picard}.} over algebraic total differential expressions and setting these in turn equal to $x_1 \ldots x_n$; only the integrals in question must of course be mutually independent in such a way that equations (79) can be resolved with respect to $z_1 \ldots z_n$.

\textit{Second example.} Let:
\hypertarget{lie-tg-III-en-Kap-29-Eq-80}{}
\begin{equation}\tag{80}
X_k f = x_0^k \frac{\partial f}{\partial x_0} + x_1^k \frac{\partial f}{\partial x_1} + x_2^k \frac{\partial f}{\partial x_2} \range{k = 0, 1, 2},
\end{equation}
It is to become:
\[
\sum_{0}^{2}{}^{i} x_i^k \frac{\partial f}{\partial x_i} = \sum_{0}^{2}{}^{i} \zeta_{ki}(z_0, z_1, z_2) \frac{\partial f}{\partial z_i} \range{k = 0, 1, 2},
\]
where the $\zeta_{ki}$ are algebraic functions whose determinant naturally must not vanish. From this it follows that $x_0, x_1, x_2$ satisfy a total \gesperrt{Riccati} differential equation:
\hypertarget{lie-tg-III-en-Kap-29-Eq-81}{}
\begin{equation}\tag{81}
dx = \sum_{ik}^{0, 1, 2} \alpha_{ik}(z_0, z_1, z_2) x^i dz_k
\end{equation}
\Folio{814}{Chapter 29}{lie-III-later}{\PrintNumber{814}{814}}where the $\alpha_{ik}$ are algebraic functions whose determinant does not vanish.

If conversely one now has an arbitrary \textit{unrestrictedly integrable} total \gesperrt{Riccati} equation (81) of the nature just discussed, and if:
\hypertarget{lie-tg-III-en-Kap-29-Eq-82}{}
\begin{equation}\tag{82}
x_i = \omega_i(z_0, z_1, z_2) \range{i = 0, 1, 2}
\end{equation}
are any three different particular solutions of this equation, then there can be no relation between $x_0, x_1, x_2$ which is free of the $z$. For we could imagine such a relation resolved with respect to, say, $x_0$ and thus brought to the form:
\[
x_0 = F(x_1, x_2)
\]
It would now be satisfied identically under substitution (82), and thus the same would have to hold for equations:
\[
\frac{\partial x_0}{\partial z_k} = \frac{\partial F_1}{\partial x_1} \frac{\partial x_1}{\partial z_k} + \frac{\partial F}{\partial x_2} \frac{\partial x_2}{\partial z_k} \range{k = 0, 1, 2}
\]
But these equations, by the use of (81), would receive the form:
\[
\sum_{0}^{2}{}^{i} \alpha_{ik} x_0^i = \sum_{0}^{2}{}^{i} \left\{\frac{\partial F}{\partial x_1} x_1^i + \frac{\partial F}{\partial x_2} x_2^i\right\} \alpha_{ik} \range{k = 0, 1, 2}
\]
whence, on account of the nature of the $\alpha_{ik}$, the equations:
\[
x_0^i = x_1^i \frac{\partial F}{\partial x_1} + x_2^i \frac{\partial F}{\partial x_2} \range{i = 0, 1, 2}
\]
would follow, equations which on account of the distinctness of $x_0, x_1, x_2$ cannot hold at all.

Accordingly equations (82) under the assumption previously made always represent a transformation under which group (80) passes again into a group with algebraic infinitesimal transformations. The most general solution of our problem is therefore obtained by setting up the most general unrestrictedly integrable equation (81) of the nature indicated above.

It is clear that such considerations can also be carried out for arbitrarily many other groups.

Hitherto we have required only that the \textit{infinitesimal} transformations of the group $Z_1 f \ldots Z_r f$ be algebraic. Equally interesting, though admittedly more difficult, is the question under what conditions the finite transformations of this group too are algebraic.

In our first example, \gesperrt{Abel}'s theorem immediately yields such groups. For if $\varphi_1(x) \allowbreak{}\ldots \varphi_p(x)$ are $p$ independent
\Folio{815}{Chapter 29}{lie-III-later}{\PrintNumber{815}{815}}\gesperrt{Abelian} integrals of the first kind and of genus $p$, then the equations:
\hypertarget{lie-tg-III-en-Kap-29-Eq-83}{}
\begin{equation}\tag{83}
\sum_{1}^{p}{}^{\nu} \varphi_\mu(x_\nu') = \sum_{1}^{p}{}^{\nu} \{\varphi_\mu(x_\nu) + \varphi_\mu(a_\nu)\} \range{\mu = 1 \ldots p}
\end{equation}
evidently determine a $p$-term group which is similar to the group of translations of $R_p$. By \gesperrt{Abel}'s theorem the $x'$ here become algebraic functions both of the $x$ and of the parameters $a$. The transference of this group into the group of translations amounts to a \gesperrt{Jacobi} inversion problem\EDNote{fn184}{815}{*)}{See the note by \gesperrt{Lie}, C. R., Vol.~114, p.~334 (15 Feb. 1892). Here we may also mention a dissertation by \gesperrt{Bohlmann}: Ueber eine gewisse Klasse continuirlicher Gruppen und ihren Zusammenhang mit den Additionstheoremen (Halle 1892). \gesperrt{Bohlmann} came independently upon the groups considered here, which admittedly had already been indicated by \gesperrt{Lie}.}.

While these groups follow directly from \gesperrt{Abel}'s theorem, \gesperrt{Picard} has discovered another entirely new class of such groups. In his prize paper cited above he proves that under certain circumstances equations of the form:
\hypertarget{lie-tg-III-en-Kap-29-Eq-84}{}
\begin{equation}\tag{84}
\left\{
\begin{aligned}
\int\limits_{a_0 b_0}^{x' y'} \{P_1(x, y) dx + Q_1(x, y) dy\} &= \int\limits_{a b}^{x y} (P_1 dx + Q_1 dy) \\
\int\limits_{a_0 b_0}^{x' y'} \{P_2(x, y) dx + Q_2(x, y) dy\} &= \int\limits_{a b}^{x y} (P_2 dx + Q_2 dy),
\end{aligned}
\right.
\end{equation}
can also determine an algebraic group. Here the $P$ and $Q$ are algebraic functions which satisfy the integrability conditions, $a_0$ and $b_0$ are definite numbers, and $a$ and $b$ are parameters. Such a group is naturally similar to the group of translations in the plane; its transference into the group of translations amounts to a generalized inversion problem.

\begin{center}
\rule{3cm}{0.4pt}
\end{center}

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-en-S-816}]{Subject index}

\begingroup\small\raggedright
\Folio{816}{Subject index}{lie-III-later}{\PrintNumber{816}{816}}
\begin{center}
{\Large Subject Index}\\[6pt]
{\large to Volumes I, II and III.}\\[6pt]
\rule{1.2cm}{0.4pt}
\end{center}

\noindent \gesperrt{\textbf{R}epresentation}, see finite transformations, infinitesimal transformations and adjoint group, characteristics.

\noindent \gesperrt{Derived (deduced)}, see linearly deduced and derived group.

\noindent \gesperrt{Absolute invariants}, see invariant.

\noindent \gesperrt{Distance function}, connection between distance function and arc element III, \Go{lie-tg-III-en-S-487}{487} f., \Go{lie-tg-III-en-S-505}{505}. The distance function for the group of non-Euclidean movements in $R_3$ III, \Go{lie-tg-III-en-S-411}{411}. Distance function for other six-term groups of $R_3$: \Go{lie-tg-III-en-S-419}{419}, \Go{lie-tg-III-en-S-421}{421}, \Go{lie-tg-III-en-S-423}{423}, \Go{lie-tg-III-en-S-425}{425}, \Go{lie-tg-III-en-S-432}{432}, for certain three-term groups of the plane \Go{lie-tg-III-en-S-436}{436} f.

\noindent \gesperrt{Adjoint group} of an $r$-term group $G$, its definition: I, 270 ff., III, \Go{lie-tg-III-en-S-667}{667}--\Go{lie-tg-III-en-S-670}{670}; its infinitesimal transformations: I, 275, represented by the differential quotients of a trilinear form: III, \Go{lie-tg-III-en-S-755}{755}; its number of terms: I, 277, when $G$ is asystatic: I, 510; its canonical form III, \Go{lie-tg-III-en-S-612}{612}; its fundamental differential equations III, \Go{lie-tg-III-en-S-616}{616}. The adjoint group transforms the $R_r$ of the finite transformations of $G$: I, 278 ff., likewise the $R_{r-1}$ of the infinitesimal transformations of $G$: I, 287, III, \Go{lie-tg-III-en-S-672}{672} ff.; the points of $R_{r-1}$ represent infinitesimal transformations of the adjoint group: III, \Go{lie-tg-III-en-S-672}{672}; it transforms $R_r$ intransitively III, \Go{lie-tg-III-en-S-673}{673}. Construction of the group from the integral curves of its infinitesimal transformations in $R_{r-1}$ I, 288; invariant manifolds in $R_{r-1}$ III, \Go{lie-tg-III-en-S-675}{675} f. The adjoint group has a homogeneous invariant of the first order III, \Go{lie-tg-III-en-S-745}{745}, \Go{lie-tg-III-en-S-774}{774}; under certain circumstances an invariant of degree $(r - 1)$ III, \Go{lie-tg-III-en-S-678}{678}. The adjoint group belonging to a composition III, \Go{lie-tg-III-en-S-671}{671}; the $q$-th adjoint group III, \Go{lie-tg-III-en-S-745}{745} (see dualistic, infinitesimal transformations, finite transformations; characteristic equation).

\noindent \gesperrt{Similarity} of groups, definition: I, 24. When are two $r$-term groups of $R_n$ similar: I, Chap.~19. Consideration of the infinitesimal transformations suffices: I, 328 f. Derivation of the necessary conditions I, 330--333. The conditions are sufficient I, 353. The transference requires integration of complete systems I, 354 f., especially simple case I, 338. The transformation by which two groups are similar determines a holoedrically isomorphic correspondence between them I, 330. Properties of the correspondence I, 355 ff. New formulation of the necessary and sufficient conditions for similarity I, 359; similarity when groups do not contain equal numbers of variables I, 362. Simple criterion for similarity of transitive groups I, 425. Determination of the transformation which effects similarity: I, 427 f. When are the two groups similar which transform the positions that two manifolds $M$ and $M'$ assume under a group I, 489 f. Similarity of groups of homogeneous contact transformations by contact transformations II, 308--312, by point transformations II, 314 ff., when the groups do not contain equal numbers of variables II, 313 f.; similarity of groups of contact transformations in $z, x, p$ II, 323, of groups that leave the expression $dz - \Sigma p dx$ invariant II, 325. Similarity of real groups by real transformations III, \Go{lie-tg-III-en-S-364}{364} f.

\noindent \gesperrt{Similitudes}, the group of movements and similitudes in $R_3$: III, Chap.~\Go{lie-tg-III-en-Kap-11}{11}, table of its subgroups III, \Go{lie-tg-III-en-S-214}{214} ff. The group in $R_4$ is equally composed with the projective group of a straight line in $R_3$ III, \Go{lie-tg-III-en-S-247}{247}--\Go{lie-tg-III-en-S-249}{249}. Subgroups of the group III, \Go{lie-tg-III-en-S-251}{251}--\Go{lie-tg-III-en-S-258}{258}. The group in $R_n$ III, \Go{lie-tg-III-en-S-292}{292}, \Go{lie-tg-III-en-S-334}{334}. Its invariant subgroup III, \Go{lie-tg-III-en-S-357}{357}.

\noindent \gesperrt{Equivalent} systems of equations II, 36.

\noindent \gesperrt{Algebraic groups}. Groups with algebraic infinitesimal transformations III, \Go{lie-tg-III-en-S-812}{812}, with algebraic finite transformations III, \Go{lie-tg-III-en-S-814}{814}, \Go{lie-tg-III-en-S-805}{805}. Necessary condition for the composition of a group with algebraic finite transformations III, \Go{lie-tg-III-en-S-806}{806}. Algebraic linear homogeneous groups III, \Go{lie-tg-III-en-S-801}{801} f.

\noindent \gesperrt{General} infinitesimal transformation of an $r$-term group I, 77; it preserves its form under the finite transformations of the group I, 81. General position, see point.

\noindent \gesperrt{Associative law}, the transformations of $R_n$ satisfy the associative law I, 402; the associative law for higher complex numbers III, \Go{lie-tg-III-en-S-749}{749} ff.

\noindent \gesperrt{Asystatic and systatic} groups I, 501, their characteristic marks I, 502, 510, 519 f.; whether a group is systatic or not is recognized from the defining equations I, 508 or the series expansions of the infinitesimal transformations at a point in general position I, 509. Construction of the finite transformations which are interchangeable with the transformations of a systatic group I, 510 ff. If two asystatic groups are similar, one can transfer them into one another without integration I, 516. The largest group in which an asystatic group is invariant is finite I, 517. Determination of the canonical form of the finite equations of an asystatic group without integration when the infinitesimal transformations of the group are given: I, 517 f.; determination of the integral curves of its infinitesimal transformations III, \Go{lie-tg-III-en-S-627}{627}. Determination of all transitive asystatic groups of given composition I, 520.

\Folio{817}{Subject index}{lie-III-later}{\PrintNumber{817}{817}}
\noindent \gesperrt{Excellent} infinitesimal transformations of an $r$-term group I, 276; they determine the number of terms of the adjoint group 276 f. Every group with excellent infinitesimal transformations is systatic I, 510.

\noindent \gesperrt{Excellent functions} of an $r$-term function group II, 187; they are the common functions of the function group and its polar group II, 189, their significance II, 260 f. Determination of their number II, 189--191. Excellent functions of a homogeneous function group II, 218. Number of excellent functions and of excellent functions of order zero II, 218 f. Determination of the numbers when one does not yet know $r$ independent functions of the group II, 219 f. (see function group).

\noindent \gesperrt{Axioms}, Helmholtz's III, \Go{lie-tg-III-en-S-438}{438} f. Consequences \Go{lie-tg-III-en-S-440}{440}--\Go{lie-tg-III-en-S-451}{451}, their group-theoretic formulation \Go{lie-tg-III-en-S-451}{451}--\Go{lie-tg-III-en-S-453}{453}. Critique of Helmholtz's conclusions and calculations \Go{lie-tg-III-en-S-453}{453}--\Go{lie-tg-III-en-S-460}{460}. Setting up axioms for which Helmholtz's calculations suffice \Go{lie-tg-III-en-S-460}{460}--\Go{lie-tg-III-en-S-464}{464}. Which groups satisfy the original Helmholtz axioms \Go{lie-tg-III-en-S-465}{465}--\Go{lie-tg-III-en-S-471}{471} (see monodromy axiom). Doubts regarding the interpretation of Helmholtz's axioms \Go{lie-tg-III-en-S-469}{469} f. New axioms which suffice for characterization of the Euclidean and non-Euclidean movements 1) see free mobility in the infinitesimal, 2) in $R_3$ \Go{lie-tg-III-en-S-506}{506} f., in $R_4$ \Go{lie-tg-III-en-S-515}{515}, in $R_n$ ($n > 2$) \Go{lie-tg-III-en-S-521}{521} f.

\noindent \gesperrt{\textbf{I}ntegral curves} of an infinitesimal transformation and of a one-term group I, 59 f. Every integral curve of a one-term group remains invariant under the group 106. If one knows the finite equations of an $r$-term group, one finds the integral curves of its one-term subgroups by quadratures III, \Go{lie-tg-III-en-S-625}{625}.

\noindent \gesperrt{Regions} in which the functions $x_i' = f_i(x, a)$ and $c_k = \varphi_k(a,\allowbreak{} b)$ (see I, 17) are defined. The regions $(x)$ and $(a)$: I, 14; $x' = f((x)(a))$: I, 15; $((x))$ and $((a))$ I, 16 f. Removal of certain restrictions on the regions III, \Go{lie-tg-III-en-S-552}{552} note.

\noindent \gesperrt{Contact transformations} 1) \textit{in the plane} II, Chap.~1; they are special line-element transformations II, 5 f., other definition 17, their determination 6--10. Every family of $\infty^2$ curves determines a contact transformation 19. Execution of a contact transformation on curves and points 22--25; all contact transformations which transfer each line element into a parallel one 30; the contact transformations of the plane as point transformations of $R_3$: II, 394. 2) \textit{in $R_3$} II, Chap.~3. Definition II, 48, 62. Determination 49--54. Execution of a contact transformation 62--70. Contact transformations which transfer asymptotic curves into asymptotic curves or into lines of curvature 76 f., which transfer straight lines into spheres III, \Go{lie-tg-III-en-S-138}{138}. 3) \textit{in $R_{n+1}$}. Contact transformations in $z, x, p$: II, 114, 158; the contact transformations of $R_{n+1}$ form an infinite group 117 f. The contact transformations of $R_{n+1}$ as point transformations of $R_{2n+1}$ II, 466. Characteristic properties of contact transformations 122, 145. Contact transformations in $x, p$ 125--132. Contact transformations which leave the expression $dz - \Sigma p dx$ and the bracket expression $(uv)$ invariant 131 f.; homogeneous contact transformations 135--139, 216, 283. Derivation of the contact transformations of $R_{n+1}$ from homogeneous contact transformations in $2n + 2$ variables 139--143. The contact transformations of $R_n$ in connex coordinates III, \Go{lie-tg-III-en-S-530}{530}--\Go{lie-tg-III-en-S-532}{532}. Determination of all contact transformations without integration: a) homogeneous contact transformations II, 147--153; b) contact transformations in $z, x, p$ II, 153--156. Execution of a contact transformation on the point manifolds of $R_{n+1}$ 159 ff., 168. The $n$-times extended point manifolds whose dimension is preserved 161 ff. When does a family of $\infty^{n+1}$ point manifolds of $R_{n+1}$ determine a contact transformation 166 ff. (cf. finite continuous groups, function group, composition).

\noindent \gesperrt{Mobility}, see free.

\noindent \gesperrt{Arc element}, the arc element under the projective group of a manifold of the second degree in $R_n$ II, 354, the arc element of a similar subgroup of the conformal group 355. \gesperrt{Riemann}'s considerations for deriving an always positive quadratic arc element 486--489. Direct derivation of the arc element from free mobility in the infinitesimal 495 ff. (cf. distance function).

\noindent \gesperrt{\textbf{C}ayley's ruled surface} of the third order, its projective group III, \Go{lie-tg-III-en-S-193}{193}--\Go{lie-tg-III-en-S-196}{196}.

\noindent \gesperrt{Characteristics} of a linear partial differential equation of the first order I, 100; representation of the characteristics of a nonlinear partial differential equation of the first order in $R_3$ by the line elements of the plane III, \Go{lie-tg-III-en-S-126}{126} f. Representation of the characteristics of a nonlinear partial differential equation of the first order in $R_n$ by the $M_{n-2}$-elements of $R_{n-1}$ III, \Go{lie-tg-III-en-S-340}{340}--\Go{lie-tg-III-en-S-343}{343}.

\noindent \gesperrt{Characteristic function} of an infinitesimal contact transformation in $z, x, p$ II, 252 f., its utility 254. Characteristic function of an infinitesimal contact transformation in the $x, p$ 261, of an infinitesimal homogeneous contact transformation 263. Behaviour of the characteristic function of an infinitesimal contact transformation under finite contact transformations: 1) homogeneous contact transformations 267, 2) under contact transformations which leave the expression $dz - \Sigma p dx$ invariant 271, 3) under contact transformations in $z, x, p$ II, 276; III, \Go{lie-tg-III-en-S-759}{759}. The characteristic function goes into a characteristic function under a contact transformation II, 528. Characteristic functions of the infinitesimal transformations of an $r$-term group of contact transformations II, Chap.~18. Characteristic functions of the groups of contact transformations of $R_{n+1}$ which as groups of point transformations of $R_{2n+1}$ are transitive II, 540. The characteristic function $Z = z - \frac{1}{2} \Sigma x y + \ldots$ II, 545 f. Groups of contact transformations containing a characteristic function of form $Z$ 549, 554 (cf. infinitesimal contact transformations and series expansions).

\noindent \gesperrt{Characteristic equation} of an $r$-term group III, \Go{lie-tg-III-en-S-772}{772}, the characteristic equation belonging to an infinitesimal transformation of the group \Go{lie-tg-III-en-S-773}{773}, the coefficients of the characteristic equation are invariants of the adjoint group \Go{lie-tg-III-en-S-773}{773}. Form of a group whose characteristic equation has $m$ vanishing roots \Go{lie-tg-III-en-S-775}{775}.

\noindent \gesperrt{Characteristic manifolds} of a complete system I, 101.

\noindent \gesperrt{Combination} of two infinitesimal transformations by the bracket operation I, 94, of two characteristic functions II, 463.

\noindent \gesperrt{Complex numbers}, higher. Concept III, \Go{lie-tg-III-en-S-747}{747} f., when division is to be possible
\Folio{818}{Subject index}{lie-III-later}{\PrintNumber{818}{818}}\noindent \Go{lie-tg-III-en-S-748}{748}, when the associative law holds \Go{lie-tg-III-en-S-749}{749}, resulting connection with certain linear homogeneous groups \Go{lie-tg-III-en-S-750}{750}--\Go{lie-tg-III-en-S-752}{752}. Reversibility of the connection \Go{lie-tg-III-en-S-780}{780}--\Go{lie-tg-III-en-S-782}{782}. System of complex numbers to which a simple group belongs \Go{lie-tg-III-en-S-784}{784}.

\noindent \gesperrt{Conformal group} or group of reciprocal radii in $R_3$ II, 459 f., see linear complex; in $R_4$ equally composed with the general projective group of $R_3$ III, \Go{lie-tg-III-en-S-281}{281}. Conformal group of $R_n$ III, \Go{lie-tg-III-en-S-334}{334}, \Go{lie-tg-III-en-S-347}{347}--\Go{lie-tg-III-en-S-351}{351}; it is equally composed with the projective group of a manifold of the second degree in $R_{n+1}$ \Go{lie-tg-III-en-S-357}{357}; it cannot be transferred into a projective group by point transformations \Go{lie-tg-III-en-S-352}{352}; it is simple for $n \neq 3$ III, \Go{lie-tg-III-en-S-357}{357}, \Go{lie-tg-III-en-S-683}{683}. Its largest subgroups, cf. projective groups.

\noindent \gesperrt{Connex coordinates}, the contact transformations of $R_n$ in connex coordinates III, \Go{lie-tg-III-en-S-530}{530}--\Go{lie-tg-III-en-S-532}{532}.

\noindent \gesperrt{Continuous} groups, general concept I, 3.

\noindent \gesperrt{Cremona} transformations, groups of Cremona transformations contain the identity transformation and transformations inverse by pairs I, 20 f.

\noindent \gesperrt{Curves} of the plane which admit infinitesimal projective transformations III, \Go{lie-tg-III-en-S-86}{86}--\Go{lie-tg-III-en-S-89}{89}, of $R_3$ which admit infinitesimal projective transformations \Go{lie-tg-III-en-S-180}{180}--\Go{lie-tg-III-en-S-190}{190} (see rational curves).

\noindent \gesperrt{\textbf{D}efining equations} (differential equations) for the finite transformations of a continuous group I, 5--6. Groups which cannot be defined by differential equations I, 6. Defining equations for the infinitesimal transformations of an $r$-term group 185. Which systems of linear homogeneous differential equations are defining equations 187, Th.~28. The defining equations determine the initial terms in the series expansions for the infinitesimal transformations of a group in the neighbourhood of a point 190 ff.; they enable one to recognize whether a group is transitive or intransitive, asystatic or systatic 217, 508. The defining equations of finite continuous groups on the straight line III, \Go{lie-tg-III-en-S-7}{7}--\Go{lie-tg-III-en-S-11}{11}.

\noindent \gesperrt{Derived group} of an $r$-term group III, \Go{lie-tg-III-en-S-678}{678}, the $q$-th derived group \Go{lie-tg-III-en-S-679}{679}. Proposition on finite transformations of an $r$-term group which belong to the first derived group \Go{lie-tg-III-en-S-770}{770}. If the first derived group of a group is integrable, it has rank zero \Go{lie-tg-III-en-S-777}{777} (see invariant subgroups).

\noindent \gesperrt{Differentials}: homogeneous equations of the second degree in $dx, dy, dz$ and their connection with a non-integrable Pfaffian equation in $x, y, z$ III, \Go{lie-tg-III-en-S-126}{126} f. Groups which leave invariant a homogeneous equation of the second degree in $dx_1 \ldots dx_n$ ($n > 2$) and transform the directions through every fixed point as generally as possible III, Chap.~\Go{lie-tg-III-en-Kap-17}{17}. Initial terms of the series expansions of their infinitesimal transformations \Go{lie-tg-III-en-S-320}{320} f.; there are only \Go{lie-tg-III-en-S-4}{4} such groups \Go{lie-tg-III-en-S-334}{334}. The corresponding finite continuous groups of the plane \Go{lie-tg-III-en-S-335}{335} f. Groups which leave invariant a homogeneous non-linear equation in $dx_1 \ldots dx_n$ are in general finite \Go{lie-tg-III-en-S-337}{337}--\Go{lie-tg-III-en-S-346}{346}. Groups of $R_n$ ($n > 2$) which leave a \textit{differential expression} of the second degree invariant and transform the directions through every fixed point as generally as possible \Go{lie-tg-III-en-S-353}{353}. The real groups of this nature \Go{lie-tg-III-en-S-385}{385}--\Go{lie-tg-III-en-S-392}{392}.

\noindent \gesperrt{Differential equations}, fundamental, see fundamental. --- Linear partial differential equations of the first order: one such and its connection with a simultaneous system I, 82 f. Seeking the joint solutions of several reduces to integration of a complete system (see that entry) 83 f. Arbitrary systems of linear partial differential equations of the first order and their connection with systems of total differential equations (see that entry) 101--105. To every system of linear partial differential equations of the first order there is invariantly linked another such system III, \Go{lie-tg-III-en-S-761}{761}. $q$ independent linear partial differential equations in $n$ variables having $n - q$ independent solutions in common form a $q$-term complete system I, 88. Systems of partial differential equations of arbitrary order whose general solution contains only a finite number of arbitrary constants I, Chap.~10. New formulation of the problem of integrating an ordinary differential equation of the first order in $x, y$, a partial differential equation of the first order in $R_3$, and a partial differential equation of the first order in $R_{n+1}$ II, 31 f., 71--74, 86 f., 110 f. Solutions of such an equation in $R_{n+1}$ II, 101; reduction to an equation free of $z$ 111 f. Integration of an equation of form $u(x, p) = a$: II, 174 f. Systems of differential equations which admit a group of point transformations I, 549 f., admit a group of contact transformations II, 388. Differential equations of lowest order which remain invariant under the irreducible groups of contact transformations of the plane II, 439, 452. Every ordinary differential equation of the second order in $x, y$ can be transferred into any other by contact transformations II, 33 f. (cf. admit, defining equations).

\noindent \gesperrt{Differential invariants} I, 548. Every finite continuous group of point transformations and of contact transformations has differential invariants I, 549, II, 388.

\noindent \gesperrt{Discontinuous} groups I, 3.

\noindent \gesperrt{Dualistic}. Dualistic transformations II, 268, in the plane III, \Go{lie-tg-III-en-S-80}{80}, \Go{lie-tg-III-en-S-105}{105}, in $R_3$ III, \Go{lie-tg-III-en-S-205}{205}, \Go{lie-tg-III-en-S-250}{250}; the dual of an infinitesimal projective transformation II, 268; the dual of a linear homogeneous group I, 492 ff., of a projective group II, 307. The dualistic group of the adjoint group I, 493, II, Chap.~19. Its direct definition II, 328 f., its infinitesimal transformations and the number of its terms 333, the systems of equations which remain invariant under this group 338 ff. Every homogeneous system of equations of this kind which entails no linear homogeneous relation determines $r$-term groups of homogeneous contact transformations of composition $c_{iks}$ which are similar to one another 343. When do two distinct systems of equations of this kind yield two similar groups of homogeneous contact transformations? 355--362. Significance of arbitrary systems of equations which admit the dual of the adjoint group 366 f.

\noindent \gesperrt{\textbf{P}lane}. 1) \textit{The general linear homogeneous group} of the plane and its subgroups III, \Go{lie-tg-III-en-S-18}{18}--\Go{lie-tg-III-en-S-28}{28}, the real subgroups III, \Go{lie-tg-III-en-S-370}{370}.

2) \textit{The finite continuous groups of point transformations} of the plane: a) primitive III, \Go{lie-tg-III-en-S-34}{34} f.; b) imprimitive III, \Go{lie-tg-III-en-S-36}{36}--\Go{lie-tg-III-en-S-57}{57}. Classification of the imprimitive groups III, \Go{lie-tg-III-en-S-61}{61}. Determination of the families of $\infty^1$ curves (ordinary differential equations of the first order) which remain invariant under a finite continuous group of the plane III, \Go{lie-tg-III-en-S-61}{61}--\Go{lie-tg-III-en-S-65}{65}, especially for the
\Folio{819}{Subject index}{lie-III-later}{\PrintNumber{819}{819}}normal forms found \Go{lie-tg-III-en-S-65}{65}--\Go{lie-tg-III-en-S-71}{71}. The invariant differential equations of the third order under the groups with $r > 5$ parameters \Go{lie-tg-III-en-S-129}{129}--\Go{lie-tg-III-en-S-134}{134}. Table of all two-, three- and four-term groups of point transformations of the plane \Go{lie-tg-III-en-S-57}{57} f., of all finite continuous groups of point transformations of the plane \Go{lie-tg-III-en-S-71}{71}--\Go{lie-tg-III-en-S-73}{73}, of all groups of point transformations which leave an ordinary differential equation of the second order invariant \Go{lie-tg-III-en-S-76}{76} f., the real finite continuous groups of point transformations III, \Go{lie-tg-III-en-S-370}{370}--\Go{lie-tg-III-en-S-380}{380}.

\textbf{3)} \textit{The finite continuous groups of contact transformations} of the plane. \textbf{a)} irreducible, see irreducible. \textbf{b)} reducible III, \Go{lie-tg-III-en-S-74}{74} ff. The real ones III, \Go{lie-tg-III-en-S-384}{384} f.

\textbf{4)} \textit{The projective groups of the plane.} Types of one-term projective groups III, \Go{lie-tg-III-en-S-81}{81}--\Go{lie-tg-III-en-S-85}{85}, the largest projective groups \Go{lie-tg-III-en-S-91}{91} ff. General proposition on projective groups \Go{lie-tg-III-en-S-94}{94}. Determination of all projective groups \Go{lie-tg-III-en-S-94}{94}--\Go{lie-tg-III-en-S-103}{103}. Finding the different types \Go{lie-tg-III-en-S-103}{103}--\Go{lie-tg-III-en-S-105}{105}. Table of projective groups of the plane \Go{lie-tg-III-en-S-106}{106} f., the largest projective group in which a given projective group of the plane is invariant \Go{lie-tg-III-en-S-108}{108} f. The infinitesimal projective transformations of the plane written homogeneously \Go{lie-tg-III-en-S-110}{110}. The real projective groups of the plane \Go{lie-tg-III-en-S-380}{380}--\Go{lie-tg-III-en-S-384}{384}.

\noindent \gesperrt{Proper} contact transformations II, 25, 163.

\noindent \gesperrt{Simple} groups. Their definition I, 264, for real groups III, \Go{lie-tg-III-en-S-363}{363}. Non-simple $=$ compound. For a simple group there is only one meroedrically isomorphic group I, 305. Simple $r$-term groups whose largest subgroups have $r - 1$, $r - 2$, $r - 3$ or $r - 4$ parameters III, \Go{lie-tg-III-en-S-685}{685}, \Go{lie-tg-III-en-S-808}{808}. When is there a simple group meroedrically isomorphic to a given $r$-term group III, \Go{lie-tg-III-en-S-703}{703}. To each $r$-term group there belongs a quite definite series of compositions of simple groups \Go{lie-tg-III-en-S-703}{703}, \Go{lie-tg-III-en-S-765}{765}. The \Go{lie-tg-III-en-S-4}{4} great classes of simple groups \Go{lie-tg-III-en-S-682}{682} f.; besides these there are only \Go{lie-tg-III-en-S-5}{5} further compositions of simple groups \Go{lie-tg-III-en-S-776}{776}. The 14-term simple group in $R_5$ \Go{lie-tg-III-en-S-763}{763} f. (cf. complex numbers).

\noindent \gesperrt{Simply transitive} groups I, 212. Equally composed simply transitive groups are similar I, 340. To every simply transitive group there belongs a reciprocal (see that entry) simply transitive group, consisting of all transformations which are interchangeable with the transformations of the group, and equally composed with it 378, 380. Determination of all decompositions of $R_n$ which remain invariant under a simply transitive group of $R_n$ 383--387. Extension of the theory to certain groups which are not simply transitive 400. Manifolds which remain invariant under a subgroup of a simply transitive group 390. From the finite equations of a simply transitive group one can find those of the reciprocal simply transitive group without integration 394. Determination of a simply transitive group of given composition \textbf{1)} when the finite equations of a group of this composition are given 430 f., 490, \textbf{2)} when only the infinitesimal transformations of such a group are given 431 f. \textbf{3)} when only the composition is given \textbf{a)} under certain restrictions 433; \textbf{b)} generally, by integration of certain differential equations II, 296 f., III, \Go{lie-tg-III-en-S-599}{599}--\Go{lie-tg-III-en-S-604}{604}, by solving an algebraic equation and by exponential functions III, \Go{lie-tg-III-en-S-642}{642} ff., by certain power series III, \Go{lie-tg-III-en-S-795}{795}, by quotients of everywhere convergent power series III, \Go{lie-tg-III-en-S-794}{794}. For a case in which one can find the finite equations of a simply transitive group from the infinitesimal transformations by quadratures, see reciprocal simply transitive group.

\noindent \gesperrt{One-term groups}. I, Chap.~3. Every one-term group consists of interchangeable transformations and is similar to a group of translations I, 49. General (canonical) form of a one-term group with the identity transformation and with transformations inverse by pairs 51. To each one-term group belongs a quite definite infinitesimal transformation which generates it under certain conditions 55, Th.~7. Every one-term group represents a stationary movement of a compressible fluid 59. Image of a one-term subgroup in the $R_r$ of the $\infty^r$ transformations of an $r$-term group 279. One-term groups of contact transformations II, 255. Finite transformations of a one-term subgroup in general position in an $r$-term group are not conjugate to one another in the $r$-term group III, \Go{lie-tg-III-en-S-745}{745}, \Go{lie-tg-III-en-S-774}{774}.

\noindent \gesperrt{Element} of $R_{n+1}$ II, 103 f., the element of $R_{n+1}$ as a point of an $R_{2n+1}$ II, 465 f.
The elements of a point manifold of $R_{n+1}$ II, 104--106. Every element can be transferred by a contact transformation into an element of coordinates $0, 0 \ldots 0$, in the plane II, 402 f., in $R_{n+1}$ II, 462. Every element of $R_n$ defines a certain infinitesimal projective transformation of $R_n$ I, 577. $M_{n-1}$-element of $R_n$ III, \Go{lie-tg-III-en-S-338}{338}. $M_k$-element of $R_n$ III, \Go{lie-tg-III-en-S-480}{480} (cf. line element and surface element).

\noindent \gesperrt{Element coordinates} in $R_{n+1}$, non-homogeneous II, 104, homogeneous 109 f. Connex coordinates III, \Go{lie-tg-III-en-S-530}{530}.

\noindent \gesperrt{Element manifold} (union) \textbf{1)} in the plane (element-$M_1$) II, 14, 22, regarded as a curve of $R_3$ 393 f. \textbf{2)} Element manifolds in $R_3$ II, 55, 66, their determination 55--60. \textbf{3)} in $R_{n+1}$. Every element-$M_n$ of $R_{n+1}$ is represented by an $(n + 1)$-term system of equations between $z,\allowbreak{} x_1 \allowbreak{}\ldots x_n,\allowbreak{} p_1 \allowbreak{}\ldots p_n$ which satisfies equation $dz - \Sigma p\,dx = 0$ (see Pfaffian equation) II, 106; every element-$M_n$ of $R_{n+1}$ consists of the elements of a point manifold of $R_{n+1}$ 104--106. When does an element-$M_n$ of $R_{n+1}$ admit an infinitesimal contact transformation? II, 258.

\noindent \gesperrt{Element strip} in $R_3$ II, 59.

\noindent \gesperrt{Finite continuous} groups. General concept I, 3, $r$-term I, 15, introduction of new parameters and new variables into an $r$-term group 23--25. Interpretation of the group as a group of operations 25--27. To every $r$-term group belong $r$ independent infinitesimal transformations I, 67, III, \Go{lie-tg-III-en-S-552}{552}; properties of the family of $\infty^{r-1}$ infinitesimal transformations determined by these infinitesimal transformations III, \Go{lie-tg-III-en-S-556}{556} f. Every $r$-term group with the identity transformation consists of $\infty^{r-1}$ one-term groups and contains precisely $r$ independent infinitesimal transformations by which
\Folio{820}{Subject index}{lie-III-later}{\PrintNumber{820}{820}}it is generated I, 74 f. If it contains $m$ independent infinitesimal transformations, it contains also each one linearly deduced from them I, 77. Its general infinitesimal transformation ibid. Its general finite transformation is obtained when one executes $r$ suitable one-term subgroups one after the other III, \Go{lie-tg-III-en-S-803}{803}; every $r$-term group with transformations infinitesimal by pairs is generated by infinitesimal transformations I, 169, III, \Go{lie-tg-III-en-S-566}{566}, \Go{lie-tg-III-en-S-582}{582} (see infinitesimal transformations). --- Finite continuous groups of point transformations in as few variables as possible which are equally composed \textbf{1)} with the group of the linear complex in $R_3$ II, 460, \textbf{2)} with the general projective group, the general linear group and the special linear group of $R_n$ III, \Go{lie-tg-III-en-S-266}{266}, \Go{lie-tg-III-en-S-269}{269}, \Go{lie-tg-III-en-S-271}{271}. The groups in $n + 1$ variables equally composed with the general projective group of $R_n$ III, \Go{lie-tg-III-en-S-282}{282}. --- Finite continuous groups of contact transformations \textbf{1)} of homogeneous contact transformations II, 300 f. \textbf{2)} of contact transformations in $z, x, p$ II, 321. \textbf{3)} of transformations which leave the expression $dz - \Sigma p\,dx$ invariant II, 324. --- Groups with infinitesimal transformations of form $(\varphi f)_{xp}$ II, 327. Determination of the infinitesimal transformations of \textit{one} group of homogeneous contact transformations with given composition, by integrating certain differential equations II, 298. Determination of all $r$-term groups of homogeneous contact transformations with given composition by integration of certain differential equations II, 345 (cf. function group). Determination of all groups of contact transformations which leave the expression $dz - \Sigma p\,dx$ invariant and have given composition II, 365--368. $r$-term groups whose largest subgroups have $r - 1$, $r - 2$, $r - 3$ or $r - 4$ parameters III, \Go{lie-tg-III-en-S-686}{686}--\Go{lie-tg-III-en-S-692}{692}, \Go{lie-tg-III-en-S-808}{808} (see identity transformation, infinitesimal transformations, finite equations, transitive, types, composition, straight line, plane, space).

\noindent \gesperrt{Finite equations} of an $r$-term group (see canonical form, integral curves, asystatic). Certain $r$-term groups whose finite equations one can form from their infinitesimal transformations by quadratures III, \Go{lie-tg-III-en-S-632}{632} f. Representation of the finite equations of an $r$-term group by the invariants of several points III, \Go{lie-tg-III-en-S-588}{588} f.

\noindent \gesperrt{Finite transformations} of an $r$-term group, symbol for them I, 255; representation of the finite transformations of an $r$-term group by the points of an $R_r$ I, 279 (cf. family).

\noindent \gesperrt{Prolonged} point transformations as special contact transformations in the plane II, 7, in $R_3$ II, 54, in $R_{n+1}$ II, 161. Prolonged infinitesimal point transformations as infinitesimal homogeneous contact transformations II, 265.

\noindent \gesperrt{Prolongation} of a transformation by adding differential quotients I, 523. Prolongation of a finite transformation, an infinitesimal transformation and an $r$-term group \textbf{1)} in $R_3$ up to differential quotients of the second order I, 531--540. \textbf{2)} in $R_n$ when the independent variable is not transformed at all I, 524--528. \textbf{3)} generally: 541--548. Prolongation of a contact transformation II, 378--383, of a group of contact transformations II, 383--387.

\noindent \gesperrt{Euclidean} movements, the real groups of Euclidean movements in $R_3$: III, \Go{lie-tg-III-en-S-385}{385}. All curves of $R_3$ which under the group of Euclidean movements assume exactly $\infty^4$ positions III, \Go{lie-tg-III-en-S-222}{222} ff. The group of Euclidean movements in $R_n$ III, \Go{lie-tg-III-en-S-292}{292}, \Go{lie-tg-III-en-S-334}{334}, \Go{lie-tg-III-en-S-353}{353}, its invariant subgroups III, \Go{lie-tg-III-en-S-357}{357}. The real Euclidean and non-Euclidean movements of $R_n$ ($n > 2$) are characterized by free mobility in the infinitesimal III, \Go{lie-tg-III-en-S-479}{479}, \Go{lie-tg-III-en-S-481}{481}, \Go{lie-tg-III-en-S-485}{485} (see axioms and free mobility).

\noindent \gesperrt{\textbf{Figure}}, I, 487.

\noindent \gesperrt{Surfaces} of $R_3$ which admit infinitesimal projective transformations III, \Go{lie-tg-III-en-S-190}{190}--\Go{lie-tg-III-en-S-198}{198}.

\noindent \gesperrt{Surface element} or element in $R_3$ II, 47, the surface elements of a surface, a curve and a point II, 56, 59, 60.

\noindent \gesperrt{Direction of progress}, see direction.

\noindent \gesperrt{Free mobility} in the finite according to \gesperrt{Helmholtz} III, \Go{lie-tg-III-en-S-452}{452}. Inadmissibility of the transference to infinitely neighbouring points III, \Go{lie-tg-III-en-S-454}{454}--\Go{lie-tg-III-en-S-460}{460}. Free mobility in the infinitesimal III, \Go{lie-tg-III-en-S-472}{472}; real groups having free mobility in the infinitesimal: 1) in the plane III, \Go{lie-tg-III-en-S-476}{476} f., in $R_3$: \Go{lie-tg-III-en-S-477}{477}, in $R_n$: \Go{lie-tg-III-en-S-481}{481}, projective groups of this nature III, \Go{lie-tg-III-en-S-476}{476} f., \Go{lie-tg-III-en-S-480}{480}, \Go{lie-tg-III-en-S-481}{481}. Free mobility of the figures in \gesperrt{Riemann} III, \Go{lie-tg-III-en-S-490}{490}--\Go{lie-tg-III-en-S-493}{493}. Free mobility and the group property replace \gesperrt{Riemann}'s requirements III, \Go{lie-tg-III-en-S-495}{495} (see axioms and arc element).

\noindent \gesperrt{Functions}, the functions occurring are analytic I, 1; their domain of validity I, 14--17; a function admits a transformation I, 95, a contact transformation II, 283 (see admit, real groups).

\noindent \gesperrt{Function groups}. Concept and form of a function group II, 180. Transference of a function group into another 182. Every $r$-term function group determines an $r$-term complete system 183, a reciprocal function group (polar group) 184 f. (cf. excellent functions) and an infinite group of contact transformations in $x, p$ 289. If a function group is defined by a complete system, one can find without integration the complete system which defines the polar group 192 f. Invariant property of a function group with respect to contact transformations in $x, p$ 204. When does a function group remain invariant under a contact transformation in $x, p$? 283; when under an infinitesimal contact transformation (one-term group) with the characteristic function $\varepsilon z + \omega(x,\allowbreak{} p)$ 284. --- \textit{Homogeneous} function groups. Concept II, 213, analytic characteristic marks and determination of r independent functions of the group 214 f.; the polar group of a homogeneous function group is homogeneous 217. Invariant property of a homogeneous function group with respect to homogeneous contact transformations 227, the homogeneous function group determined by an $r$-term group of homogeneous contact transformations 303. Determination of the excellent function group of this function group by executable operations 347--352. Generalization of the theory of homogeneous function groups 285 ff. Application of function groups to the theory of composition III, \Go{lie-tg-III-en-S-720}{720} ff.

\noindent \gesperrt{Fundamental theorems} of group theory III, \Go{lie-tg-III-en-S-545}{545} f., \Go{lie-tg-III-en-S-563}{563}, \Go{lie-tg-III-en-S-590}{590}, \Go{lie-tg-III-en-S-597}{597}.

\noindent \gesperrt{\textbf{K}ind} of types of transitive groups I, 448, intransitive groups 457.

\Folio{821}{Subject index}{lie-III-later}{\PrintNumber{821}{821}}
\noindent \gesperrt{Straight line}, the finite continuous groups on it III, Chap.~\Go{lie-tg-III-en-Kap-1}{1}. The general projective group on the straight line and its subgroups III, \Go{lie-tg-III-en-S-12}{12}--\Go{lie-tg-III-en-S-17}{17}. Proposition on the groups equally composed with it III, \Go{lie-tg-III-en-S-18}{18}; determination of all transitive groups of point transformations equally composed with it I, 491 f., all groups of homogeneous contact transformations equally composed with it II, 353 ff., the real and the real projective groups on the straight line III, \Go{lie-tg-III-en-S-369}{369} (cf. space).

\noindent \gesperrt{Admit} (allow, remain invariant). A function admits a transformation or a group I, 95 f., an infinitesimal transformation (one-term group) 96. A system of equations (manifold) admits a transformation 98, 105, an infinitesimal transformation (one-term group) I, 108, 135; II, 37 f.; I, 112 and 114 Proposition 3. Conceptual interpretation I, 135. A complete system admits a transformation I, 137, an infinitesimal transformation (one-term group) 139 ff., conceptual interpretation 143. A (linear) family of infinitesimal transformations admits an infinitesimal transformation (one-term group) I, 249--252. A family of manifolds admits a transformation or a group I, 459, criterion for this 464; it admits an infinitesimal transformation (one-term group) 466--468. How many infinitesimal transformations of a given group does a given family of manifolds admit 474. A system of Pfaffian equations or a Pfaffian expression admits an infinitesimal transformation (one-term group) 530--531. A system of differential equations admits a group I, 549 f.; an arbitrary system of linear partial differential equations admits an infinitesimal transformation (one-term group) I, 550 f. If a function, system of equations, manifold, complete system, family of infinitesimal transformations or of manifolds, system of Pfaffian equations and so on admits the infinitesimal transformations $Xf$ and $Yf$, it also admits the infinitesimal transformations $aXf + bYf$ and $(XY)$: 97, 118, 144, 253, 469, 531.

\noindent \gesperrt{Conjugate} subgroups of an $r$-term group I, 280; the common transformations of all conjugate subgroups form an invariant subgroup 281, conjugate subgroups represented in the $R_r$ of the finite transformations I, 280, in the $R_{r-1}$ of the infinitesimal transformations III, \Go{lie-tg-III-en-S-673}{673}.

\noindent \gesperrt{Systems of equations}, $q$-term II, 35. Assumptions regarding their form I, 108; II, 35. Determination of all systems of equations admitting an infinitesimal transformation I, 115--117, admitting $q$ given infinitesimal transformations I, 118--133. Classification of these systems of equations I, 120 and 123. Determination of all systems of equations which admit an $r$-term group I, Chap.~14, without integration if the finite equations of the group are known I, 226. If only the infinitesimal transformations are known, one finds certain invariant systems of equations by forming determinants I, 228, 239 f., 241 ff. Classification of all invariant systems of equations 230. Determination of the others by integration of complete systems 237. Difference between the determination of all systems of equations which admit an $r$-term group and all systems of equations which admit $r$ given infinitesimal transformations 243 ff. (see also Pfaffian equations).

\noindent \gesperrt{Equally composed} $=$ holoedrically isomorphic I, 291, 293, for groups of contact transformations II, 302, 322, for real groups III, \Go{lie-tg-III-en-S-364}{364}. Two equally composed groups can always be given such a form that they have the parameter group in common I, 414. Different definitions of being equally composed I, 293, agreement of both definitions I, 418--420, III, \Go{lie-tg-III-en-S-763}{763}.

\noindent \gesperrt{Number of terms} of a finite continuous group I, 15, of a complete system I, 85, of a system of equations II, 35, of a function group II, 180.

\noindent \gesperrt{Fundamental} differential equations for an $r$-term continuous group $x'_i = f_i(x, a)$: I, Chap.~2, for the $x'$ as functions of the $a$ I, 33, for the $x$ as functions of the $a$ I, 43, differential equations between the $x$ and $x'$ I, 44 f., new derivation of the differential equations III, \Go{lie-tg-III-en-S-552}{552}--\Go{lie-tg-III-en-S-557}{557}, their conceptual interpretation III, \Go{lie-tg-III-en-S-554}{554} ff. Domain of validity of the fundamental differential equations I, 40, 43, 45. Properties of the functions $\xi_{ji}(x)$, $\psi_{jk}(a)$, $a_{jk}(a)$, $\vartheta_{jk}(a)$ I, 32, 34, 41; III, \Go{lie-tg-III-en-S-581}{581}. Regions where these functions are defined I, 35, 39, 40, 42. Integration of the fundamental differential equations I, 67--72, III, \Go{lie-tg-III-en-S-558}{558}--\Go{lie-tg-III-en-S-561}{561}. Property of a family of $\infty^r$ transformations satisfying the fundamental differential equations I, 72 Th.~9, 160, sufficient condition for such a family to form an $r$-term group III, \Go{lie-tg-III-en-S-562}{562} and \Go{lie-tg-III-en-S-791}{791} (see adjoint group and parameter group).

\noindent \gesperrt{Group} of transformations, general concept (continuous, discontinuous, finite continuous, infinite continuous) I, 3--6. Groups consisting of discrete families of transformations I, Chap.~18, III, \Go{lie-tg-III-en-S-575}{575}. The totality of all transformations which leave invariant a system of equations (manifold) or a family of manifolds forms a group I, 208, 465 (cf. finite continuous groups).

\noindent \gesperrt{\textbf{G}eneral solutions} of a linear partial differential equation I, 83, of a complete system I, 90.

\noindent \gesperrt{Fundamental theorem} of group theory III, \Go{lie-tg-III-en-S-546}{546}, \Go{lie-tg-III-en-S-590}{590}.

\noindent \gesperrt{Helmholtz's} axioms, see axioms.

\noindent \gesperrt{Holoedric} isomorphism, see equally composed.

\noindent \gesperrt{Homogeneous} is what a function of $x_1 \allowbreak{}\ldots x_n,\allowbreak{} p_1 \allowbreak{}\ldots p_n$ is called when it is homogeneous in the $p$ II, 213 (cf. contact transformations and function groups).

\noindent \gesperrt{\textbf{I}dentity transformation}, its existence in a group is not certain in advance I, 22. Every $r$-term group can be derived from a group with the identity transformation I, 163, III, \Go{lie-tg-III-en-S-574}{574}. A group without the identity transformation I, 163 f.

\noindent \gesperrt{Identity}, see Jacobi identity. General identity between bilinear symbols $|uv|$ II, 237; the identity for the symbol $\{uv\}$ for characteristic functions II, 536. The general homogeneous bilinear symbol satisfying such an identity III, \Go{lie-tg-III-en-S-604}{604}--\Go{lie-tg-III-en-S-606}{606}.

\noindent \gesperrt{Imprimitive}, see primitive.

\noindent \gesperrt{Imprimitivity decomposition}, see decomposition.

\noindent \gesperrt{Increment}, see increase.

\noindent \gesperrt{Infinitesimal transformation}, concept and form I, 53, symbol for an infinitesimal transformation (determined only up to a constant factor) I, 54. Independence of the symbol from the choice of variables 56 f. Every infinitesimal transformation generates a one-term group 55, they associate to each point an infinitely
\Folio{822}{Subject index}{lie-III-later}{\PrintNumber{822}{822}}small segment and a direction 58, hydrodynamic interpretation 59 f. Independent infinitesimal transformations 61. $r$ independent infinitesimal transformations determine a family of $\infty^r$ finite transformations 65. Execution of a one-term group on an infinitesimal transformation 141. Relations between the infinitesimal transformations of an $r$-term group 150, the existence of the relations is necessary and sufficient for $r$ independent infinitesimal transformations to generate an $r$-term group I, 158, III, \Go{lie-tg-III-en-S-583}{583}--\Go{lie-tg-III-en-S-588}{588}, \Go{lie-tg-III-en-S-590}{590}--\Go{lie-tg-III-en-S-597}{597}, \Go{lie-tg-III-en-S-658}{658}--\Go{lie-tg-III-en-S-661}{661}, the constants $c_{iks}$ in these relations I, 170, III, \Go{lie-tg-III-en-S-598}{598} (see composition). If an $r$-term group contains the infinitesimal transformations $Xf$ and $Yf$, it also contains $aXf + bYf$ and $(XY)$: I, 77, 151, III, \Go{lie-tg-III-en-S-576}{576} ff. New derivation of the conditions for the infinitesimal transformations of an $r$-term group from the fundamental differential equations III, \Go{lie-tg-III-en-S-578}{578}--\Go{lie-tg-III-en-S-581}{581}. When are $r$ given independent infinitesimal transformations contained in an $r$-term group III, \Go{lie-tg-III-en-S-583}{583}--\Go{lie-tg-III-en-S-588}{588}. Infinitesimal transformations of various orders, see order. Families of infinitesimal transformations, see family. Representation of the infinitesimal transformations of an $r$-term group by the points of a plane $R_{r-1}$ I, 287, III, \Go{lie-tg-III-en-S-672}{672} f. \textit{Infinitesimal projective transformations} I, 554 f.; in homogeneous form I, 579; the figures invariant under them I, 580 ff., 585. Reduction to a simple form I, 584. \textit{Infinitesimal contact transformations}. Determination of all infinitesimal contact transformations of $R_{n+1}$ II, 250--252 (see characteristic function), form of their symbol II, 252, independent infinitesimal contact transformations II, 255. The infinitesimal contact transformation with characteristic function $W$ leaves the equation $W = 0$ invariant 256. Infinitesimal contact transformations in the $x, p$ 261, infinitesimal contact transformations which leave the expression $dz - \Sigma p\,dx$ invariant 258 ff., infinitesimal homogeneous contact transformations 262 f., independent infinitesimal homogeneous contact transformations 264. If $Af$ and $Bf$ are infinitesimal contact transformations with given characteristic functions, the characteristic function of $(AB)$ is to be determined \textbf{1)} for homogeneous infinitesimal contact transformations 266. \textbf{2)} for infinitesimal transformations which leave the expression $dz - \Sigma p\,dx$ invariant 270. \textbf{3)} for infinitesimal contact transformations in $z, x, p$ II, 275, III, \Go{lie-tg-III-en-S-759}{759}. \textbf{4)} for infinitesimal transformations of the form $(\varphi f)_{xp}$ II, 270. Passage from the infinitesimal contact transformations in $z, x, p$ to the infinitesimal homogeneous contact transformations and conversely II, 273, infinitesimal point transformations as infinitesimal homogeneous contact transformations II, 265 (cf. characteristic function, finite continuous groups).

\noindent \gesperrt{Integrable} groups. Definition III, \Go{lie-tg-III-en-S-679}{679}, justification of the name III, \Go{lie-tg-III-en-S-709}{709}. Criteria for integrability III, \Go{lie-tg-III-en-S-680}{680} f. Properties of the integrable groups I, 265--270. Integrable projective groups III, \Go{lie-tg-III-en-S-681}{681}, I, 589 Th.~105. On the determination of all integrable projective groups of $R_n$ III, \Go{lie-tg-III-en-S-262}{262}. Characteristic property of non-integrable groups III, \Go{lie-tg-III-en-S-757}{757} (cf. subgroups).

\noindent \gesperrt{Integral conoid} of a partial differential equation of the first order III, \Go{lie-tg-III-en-S-341}{341}.

\noindent \gesperrt{Integral curves} of a simultaneous system I, 99.

\noindent \gesperrt{Integral functions} of a simultaneous system I, 83, of a system of total differential equations 92.

\noindent \gesperrt{Integral equations}, complete integral equations of a simultaneous system I, 82, of an unrestrictedly integrable system of total differential equations 93.

\noindent \gesperrt{Problems of integration} III, \Go{lie-tg-III-en-S-665}{665}, of a linear partial differential equation of the first order which admits a group \Go{lie-tg-III-en-S-708}{708}. Reduction to the simplest auxiliary equations \Go{lie-tg-III-en-S-708}{708}--\Go{lie-tg-III-en-S-712}{712}.

\noindent \gesperrt{Intransitive}, see transitive. Every intransitive group of $R_n$ decomposes $R_n$ into invariant manifolds I, 215 f. An intransitive group of $R_n$ under certain circumstances transforms the individual invariant manifolds of $R_n$ by a holoedrically isomorphic group I, 310.

\noindent \gesperrt{Invariant}, see function, system of equations, complete system, Pfaffian equations. Determination of all transformations leaving an $r$-term group invariant I, 360 f. --- Remaining invariant, see admit. --- \textit{Invariant subgroups} of an $r$-term group I, 260 f., 280. Examples of invariant subgroups: the derived groups III, \Go{lie-tg-III-en-S-679}{679}, I, 261, Proposition 6. The derived group of an invariant subgroup I, 262, Proposition 7, III, \Go{lie-tg-III-en-S-679}{679}, other examples I, 264 f., 307, 309 (see also conjugate and integrable). Relations between two invariant subgroups of an $r$-term group I, 264. When is there an invariant $(r - 1)$-term subgroup I, 263, 577, III, \Go{lie-tg-III-en-S-692}{692}, \Go{lie-tg-III-en-S-756}{756}. Image of an invariant subgroup in the $R_r$ of finite transformations I, 280, in the $R_{r-1}$ of infinitesimal transformations III, \Go{lie-tg-III-en-S-673}{673}. Invariant subgroups yield the compositions of all groups meroedrically isomorphic to the $r$-term group I, 300--305. Behaviour of a figure which remains invariant under an invariant subgroup with respect to the $r$-term group I, 586, III, \Go{lie-tg-III-en-S-108}{108}. General propositions on the existence of invariant subgroups III, \Go{lie-tg-III-en-S-688}{688}, \Go{lie-tg-III-en-S-691}{691}, \Go{lie-tg-III-en-S-694}{694}, \Go{lie-tg-III-en-S-697}{697}.

\noindent \gesperrt{Invariant} (absolute) of a transformation and a group I, 95 f., invariants of a one-term group I, 97. The invariants of an $r$-term group 215, their determination without integration if the finite equations of the group are given 218. Invariants of a system of functions with respect to contact transformations II, 178. Invariants of several points, see point.

\noindent \gesperrt{Invariant theory} of contact transformations II, 176 ff.

\noindent \gesperrt{Inverse}, the inverse transformation of a transformation I, 2. The transformations inverse to the transformations of a group form a group I, 19. The existence of transformations inverse by pairs in a group not certain in advance 22. The transformations inverse to the transformations of a one-term group in canonical form 52 f. (see finite continuous groups).

\noindent \gesperrt{Involution}, being in involution and system in involution II, 97. Property of an $(n + 1)$-term system in involution in $z, x, p$ II, 97 f., every such system in involution determines a contact transformation 124. Every $m$-term system in involution in $x, p$ determines an $m$-term complete system 174. A system in involution in $2n$ variables $x, p$ is at most $n$-term 176.

\noindent \gesperrt{Irreducible and reducible} groups of contact transformations II, 369. Criteria for reducibility \textbf{1)} for groups of homogeneous contact transformations II, 371--376. \textbf{2)} for groups of contact transformations in $z, x, p$ 376 f. \textbf{3)} for groups which leave the expression $dz - \Sigma p\,dx$ invariant 377. \textbf{4)} for groups of real contact transformations III, \Go{lie-tg-III-en-S-384}{384}. --- Criteria for the irreducibility of a group of contact transformations of the plane II, 390--393, irreducible groups of contact transformations of the plane as groups of point transformations of $R_3$ 394 f., the infinitesimal transformations of the first order contained in such a group 410 f. There are only 3 such groups 433 Th.~69 (see differential equations). New form of the groups (groups of contact transformations which transfer circles into circles) 440--442. As groups of
\Folio{823}{Subject index}{lie-III-later}{\PrintNumber{823}{823}}point transformations of $R_3$ only one of them is primitive 445, the ten-term one is simple 437. Their transference into projective groups of $R_3$ 445 (see linear complex). Certain irreducible groups of contact transformations of $R_{n+1}$ II, Chap.~25, their definition II, 470 f., their infinitesimal transformations of the first order 475, their characteristic functions 479 f., 483. There are only three: 513, the systems of differential equations of lower order invariant under them 516. New form of the groups 517, invariant families of element-$M_n$ under these new groups 518 f. Only one of the groups found is simple and as a group of point transformations of $R_{2n+1}$ primitive 521, 501, 505, 513. The groups can be transferred into projective groups of $R_{2n+1}$ II, 522 (see linear complex). --- The general projective group of the plane is similar by an imaginary contact transformation to a real irreducible group of contact transformations of the plane III, \Go{lie-tg-III-en-S-384}{384} f., \Go{lie-tg-III-en-S-761}{761}. A fourteen-term irreducible group of contact transformations of $R_3$ III, \Go{lie-tg-III-en-S-763}{763}.

\noindent \gesperrt{Isolated} point figures III, \Go{lie-tg-III-en-S-108}{108}.

\noindent \gesperrt{Isomorphic}, see isomorphism and equally composed. Two groups are placed in isomorphic correspondence I, 293. To every group there is an isomorphic linear homogeneous group I, 294 (cf. invariant subgroup, primitive, manifold, family).

\noindent \gesperrt{Isomorphism} \textbf{1)} holoedric, see equally composed. 2) meroedric I, 292 f. and III, \Go{lie-tg-III-en-S-701}{701} note. Different definitions of meroedric isomorphism I, 293. Agreement of both definitions I, 420--424, III, \Go{lie-tg-III-en-S-661}{661} f. Determination of all compositions which a group meroedrically isomorphic to a given $r$-term group can have I, 300--305. If one places an $(r - q)$-term group in isomorphic correspondence with an $r$-term group, then to a certain invariant subgroup of the $r$-term group corresponds the identity transformation I, 303, to every (invariant) subgroup of the $r$-term group there corresponds an (invariant) subgroup of the $(r - q)$-term group I, 302 f.

\noindent \gesperrt{\textbf{J}acobi identity}, \textbf{1)} the special one between infinitesimal point transformations I, 94, its conceptual interpretation III, \Go{lie-tg-III-en-S-757}{757}. \textbf{2)} the general one between functions of the $x, p$ II, 171 ff., its origin in the theory of infinitesimal contact transformations II, 270, its conceptual interpretation II, 278--280. Scope of the Jacobi identity III, \Go{lie-tg-III-en-S-604}{604}--\Go{lie-tg-III-en-S-606}{606} (cf. identity).

\noindent \gesperrt{\textbf{C}anonical} form of the finite equations of an $r$-term group I, 171, it is uniquely determined III, \Go{lie-tg-III-en-S-609}{609}. Reduction of the finite equations of an $r$-term group to canonical form III, Chap.~\Go{lie-tg-III-en-Kap-26}{26}. The problem amounts to the integration of a simultaneous system III, \Go{lie-tg-III-en-S-611}{611} of which one knows certain integral equations \Go{lie-tg-III-en-S-612}{612} f. When the problem is solvable without integration \Go{lie-tg-III-en-S-614}{614}. Properties of the known integral equations \Go{lie-tg-III-en-S-614}{614}--\Go{lie-tg-III-en-S-618}{618}, reduction to quadratures \Go{lie-tg-III-en-S-618}{618}--\Go{lie-tg-III-en-S-624}{624} (cf. asystatic; adjoint group; parameter group). Canonical form of a function group II, 194. Reduction of the function group to canonical form II, 194--197. Canonical form of a homogeneous function group II, 220, reduction to canonical form 221--224.

\noindent \gesperrt{Canonical} (homogeneous) function groups II, 198, 224. Every $r$-term canonical (homogeneous) function group in $2n$ variables $x, p$ belongs to a $2n$-term canonical (homogeneous) function group II, 203, 225 f.

\noindent \gesperrt{Canonical} parameter group, see parameter group.

\noindent \gesperrt{Bracket symbol, operation, expression} for infinitesimal point transformations I, 94. Independence of the bracket expression of the choice of variables I, 84, the square bracket $[uv]$ II, 88, the general bracket symbol $(uv)_{xp}$ II, 100. Behaviour of $[uv]_{zxp}$ under contact transformations in $z, x, p$ II, 123. Behaviour of $(uv)_{xp}$ under contact transformations in $x, p$ II, 131. Passage from $(\ )$ to $[\ ]$ II, 143 f. The symbols $\{uv\}$ II, 320, the symbols $|uv|$ II, 235, 335. Bracket symbol as multiplication operation III, \Go{lie-tg-III-en-S-749}{749}, \Go{lie-tg-III-en-S-752}{752}.

\noindent \gesperrt{Smallest} invariant manifold under a group to which a point belongs I, 224 f.

\noindent \gesperrt{Measure of curvature}, see Riemannian.

\noindent \gesperrt{\textbf{P}ositions} which a manifold assumes under an $r$-term group I, 480 f., transformations of the group which transfer one of these positions into another 481. Number of positions I, 482. The totality of the positions is transformed by an isomorphic group whose number of terms is to be determined I, 483.

\noindent \gesperrt{Linearly deduced}, an infinitesimal transformation is linearly deduced from others I, 61.

\noindent \gesperrt{Linear group}, the general linear, the special linear, the general linear homogeneous, the special linear homogeneous I, 556 f., invariant subgroups of the groups I, 560--562. Determination of the linear groups in $R_n$ I, 570 f., the linear groups of $R_n$ which transform the infinitely far plane just as the general linear group does I, 574, certain subgroups of the general linear and the special linear group of $R_n$ III, \Go{lie-tg-III-en-S-269}{269}, \Go{lie-tg-III-en-S-271}{271}. Determination of the linear homogeneous groups of $R_n$ I, 574 ff. Every $r$-term group of $R_n$ associates to every point a certain linear homogeneous group I, 603, behaviour of this group upon introduction of new variables 602. Linear homogeneous infinitesimal transformations I, 580 f., reduction to a normal form 584 f., linear homogeneous groups having as many independent algebraic invariants as they have independent invariants III, \Go{lie-tg-III-en-S-802}{802} (cf. plane, space, algebraic).

\noindent \gesperrt{Linear complex}, the projective group of a linear complex in $R_3$ II, 446 ff., its largest subgroups II, 455, method for determining all its subgroups III, \Go{lie-tg-III-en-S-258}{258}--\Go{lie-tg-III-en-S-262}{262}. Determination of all its subgroups III, \Go{lie-tg-III-en-S-810}{810}. All groups of point transformations in as few variables as possible which are equally composed with it (see conformal group) II, 460, the projective group of a straight line in $R_3$ as degeneration of the group of the linear complex III, \Go{lie-tg-III-en-S-247}{247}. The projective group of the linear complex in $R_{2n+1}$ II, 522, III, \Go{lie-tg-III-en-S-295}{295}, its largest subgroups III, \Go{lie-tg-III-en-S-778}{778}.

\noindent \gesperrt{Line element} $=$ point with associated direction I, 525. How the line elements of $R_n$ are transformed under a group of $R_n$ I, 525, how the line elements of a fixed point are transformed I, 601. --- Line elements in the plane II, 4, the line elements of a
\Folio{824}{Subject index}{lie-III-later}{\PrintNumber{824}{824}}point or of a curve in the plane II, 12. The line elements of the plane as points in $R_3$ II, 393 f. Every line element of the plane determines a certain infinitesimal projective transformation III, \Go{lie-tg-III-en-S-89}{89} ff.

\noindent \gesperrt{\textbf{M}anifolds} which admit infinitesimal transformations I, 133--136 (cf. systems of equations). If a manifold admits an $r$-term group, its points are transformed by an isomorphic group, the finite and infinitesimal transformations of the group I, 233 f., 308 (cf. position and family). Manifold of the second degree, see projective groups.

\noindent \gesperrt{Meroedric}, see isomorphism.

\noindent \gesperrt{Monodromy axiom}, Helmholtz's III, \Go{lie-tg-III-en-S-439}{439}. A group of $R_3$ which satisfies the monodromy axiom but not the other Helmholtz axioms III, \Go{lie-tg-III-en-S-457}{457} to \Go{lie-tg-III-en-S-460}{460}, \Go{lie-tg-III-en-S-468}{468}. The monodromy axiom is superfluous \Go{lie-tg-III-en-S-469}{469} f. Klein's proof of this is incorrect \Go{lie-tg-III-en-S-528}{528} f.

\noindent \gesperrt{\textbf{N}on-analytic} groups, see real groups.

\noindent \gesperrt{Non-Euclidean} movements, see Euclidean. All groups of non-Euclidean movements in $R_3$ III, Chap.~\Go{lie-tg-III-en-Kap-10}{10}. Group-theoretic characterization of the two kinds of non-Euclidean movements in $R_3$ III, \Go{lie-tg-III-en-S-538}{538}.

\noindent \gesperrt{Normal series} of subgroups of an $r$-term group III, \Go{lie-tg-III-en-S-704}{704}, propositions about them \Go{lie-tg-III-en-S-704}{704}, \Go{lie-tg-III-en-S-765}{765}.

\noindent \gesperrt{Normalization} of infinitesimal transformations of order $k$ of a finite continuous group I, 610, of the characteristic functions of a group of contact transformations II, 547.

\noindent \gesperrt{\textbf{O}perations}, group of operations I, 26, III, \Go{lie-tg-III-en-S-671}{671}.

\noindent \gesperrt{Order} of an infinitesimal transformation in the neighbourhood of a point I, 191. Maximum order in a finite continuous group I, 191, 606. How many independent infinitesimal transformations of the first and higher orders does a finite continuous group contain in the neighbourhood of a point 199 f. The infinitesimal transformations of order $k$ and of higher order generate a subgroup 205, 263 f.; the infinitesimal transformations of the first order determine how the line elements through a fixed point are transformed 601.

\noindent \gesperrt{\textbf{P}arameters}, introduction of new parameters into an $r$-term group I, 23.

\noindent \gesperrt{Parameter group}, the first parameter group of an $r$-term group I, 402--404, III, \Go{lie-tg-III-en-S-638}{638} f. Its fundamental differential equations and its infinitesimal transformations I, 405 f.; it is equally composed with the $r$-term group 407. Determination of the finite equations of the parameter group from its infinitesimal transformations 411. How the parameter group changes upon introduction of new parameters 411 f. Two groups having the parameter group in common can by introduction of new parameters be simultaneously brought to canonical form and are therefore equally composed 417. The reciprocal group of the first parameter group is the second parameter group I, 428, III, \Go{lie-tg-III-en-S-638}{638} f. Formation of the infinitesimal transformations of both parameter groups from the finite equations of an $r$-term group III, \Go{lie-tg-III-en-S-639}{639}--\Go{lie-tg-III-en-S-642}{642}. The parameter groups belonging to the canonical form of the finite equations of an $r$-term group are called canonical parameter groups III, \Go{lie-tg-III-en-S-656}{656} f. Calculation of the infinitesimal transformations of the two canonical parameter groups; they are determined by the composition of the group in question III, \Go{lie-tg-III-en-S-642}{642}--\Go{lie-tg-III-en-S-655}{655}, form of the infinitesimal transformations \Go{lie-tg-III-en-S-651}{651}, \Go{lie-tg-III-en-S-654}{654}, certain power series for the infinitesimal transformations of the canonical parameter groups III, \Go{lie-tg-III-en-S-795}{795} f., quotients of everywhere convergent power series III, \Go{lie-tg-III-en-S-794}{794} f., the zeros of the common denominator of these quotients III, \Go{lie-tg-III-en-S-760}{760}. Other method for calculating the infinitesimal transformations of a parameter group belonging to an $r$-term group of given composition III, \Go{lie-tg-III-en-S-803}{803} ff.

\noindent \gesperrt{Pfaffian} equations and expressions I, 529 (see admit). A system of equations satisfies a Pfaffian equation II, 12 f., 40--44. The systems of equations satisfying the Pfaffian equation $dz - \Sigma p\,dx = 0$ II, 78--83, which satisfy equation $\Sigma p\,dx = 0$ II, 83 f. Connection between the two and conceptual interpretation of the connection 85 f. Properties of the $(n + 1)$-term systems of equations in $z, x, p$ satisfying equation $dz - \Sigma p\,dx = 0$ (element-$M_n$ of $R_{n+1}$) 88--96, properties of the $n$-term systems of equations satisfying equation $\Sigma p\,dx = 0$ 101. There is only 1 Pfaffian equation which all element-$M_1$ of the plane satisfy II, 15, correspondingly in $R_3$ and in $R_{n+1}$ 61, 157. Infinitesimal transformations leaving invariant the equation $dz - \Sigma p\,dx = 0$, the expression $dz - \Sigma p\,dx$ and the expression $\Sigma p\,dx$, see infinitesimal contact transformations. Geometric interpretation of equation $dz - y\,dx = 0$ in $R_3$: II, 394, of equation $dz - \Sigma y\,dx = 0$ in $R_{2n+1}$: 466. System of 2 Pfaffian equations in $R_4$ III, \Go{lie-tg-III-en-S-761}{761} f.

\noindent \gesperrt{Poisson's} theorem II, 173, generalization 281 f.

\noindent \gesperrt{Polar group}, see reciprocal function group.

\noindent \gesperrt{Primitive and imprimitive}, every imprimitive group of $R_n$ determines an invariant decomposition of $R_n$: I, 220 f. To every imprimitive group belongs an isomorphic (reduced) group I, 222, 307. Determination of all invariant decompositions under a transitive group, determination of all primitive groups of given composition 522. Primitivity for groups of homogeneous contact transformations II, 305 f., for groups of contact transformations in $z, x, p$ II, 322. Criteria for primitivity of a group of point transformations of the plane III, \Go{lie-tg-III-en-S-30}{30}--\Go{lie-tg-III-en-S-34}{34}. Upper bound for the number of terms of finite continuous primitive groups of $R_n$ III, \Go{lie-tg-III-en-S-313}{313}. Primitive and imprimitive \textit{real} groups III, \Go{lie-tg-III-en-S-363}{363}, really primitive groups III, \Go{lie-tg-III-en-S-473}{473}. Proposition concerning imprimitivity of certain groups of $R_4$ III, \Go{lie-tg-III-en-S-762}{762}.

\noindent \gesperrt{Projective} groups, the general one of $R_n$ I, 554, its infinitesimal transformations and its composition 555, it can be placed in holoedric isomorphic correspondence with itself 555, 569, it is simple 560. Its largest subgroups I, 569, III, \Go{lie-tg-III-en-S-279}{279}, Th.~16. Representation of projective groups of $R_n$ in homogeneous coordinates I, 578 ff. How does one decide whether a projective group can pass into a projective group by non-projective transformations? III, \Go{lie-tg-III-en-S-284}{284}, application to the general projective group of $R_n$ III, \Go{lie-tg-III-en-S-285}{285}--\Go{lie-tg-III-en-S-288}{288}. The projective group of a manifold of the second degree in $R_n$ (cf. conformal group) III, \Go{lie-tg-III-en-S-292}{292}, \Go{lie-tg-III-en-S-334}{334}, \Go{lie-tg-III-en-S-353}{353} f., when it is simple \Go{lie-tg-III-en-S-357}{357}, its largest subgroups III, \Go{lie-tg-III-en-S-809}{809}; it is contained in no larger continuous subgroup of the general projective group \Go{lie-tg-III-en-S-357}{357} f.; it is contained in only \Go{lie-tg-III-en-S-2}{2} finite continuous groups of $R_n$, in the general projective group and in one which
\Folio{825}{Subject index}{lie-III-later}{\PrintNumber{825}{825}}\noindent is similar to the conformal group III, \Go{lie-tg-III-en-S-354}{354}, \Go{lie-tg-III-en-S-359}{359} (cf. free mobility, plane and space). Projective groups in which every finite transformation is generated by an infinitesimal transformation of the group \Go{lie-tg-III-en-S-762}{762}. Groups consisting of all projective transformations interchangeable with the transformations of a projective group \Go{lie-tg-III-en-S-779}{779} (see also straight line, plane, space). Projective groups of given composition III, \Go{lie-tg-III-en-S-785}{785}--\Go{lie-tg-III-en-S-788}{788}.

\noindent \gesperrt{Pseudo-straight lines} for certain groups of $R_4$ III, \Go{lie-tg-III-en-S-518}{518}, of $R_n$ \Go{lie-tg-III-en-S-522}{522}.

\noindent \gesperrt{Pseudospheres} for certain groups of $R_3$ III, \Go{lie-tg-III-en-S-402}{402}, \Go{lie-tg-III-en-S-507}{507}, of $R_4$ and $R_n$ \Go{lie-tg-III-en-S-516}{516}, \Go{lie-tg-III-en-S-521}{521}. Relation between the points of a pseudosphere and the line elements through its centre \Go{lie-tg-III-en-S-459}{459} f., \Go{lie-tg-III-en-S-542}{542} f.

\noindent \gesperrt{Point}, only such points are considered at which all infinitesimal transformations of the $r$-term group behave regularly I, 171, whereas the coefficients in the resolved defining equations need not behave regularly 189, 198. Points in general position with respect to an $r$-term group 203, 498. Determination of all infinitesimal transformations of an $r$-term group which leave a point invariant 201--203. These infinitesimal transformations generate a subgroup 205, Proposition 2. Invariants of a point and of several points with respect to an $r$-term group 216, 218--220 (see essential). Under an $r$-term group of point transformations of $R_n$, $n + 3$ points always have an invariant III, \Go{lie-tg-III-en-S-301}{301} (cf. transitive), but all invariants of arbitrarily many points can be expressed in terms of the invariants of systems of $r$ points each III, \Go{lie-tg-III-en-S-297}{297}. Groups of point transformations of $R_3$ under which \Go{lie-tg-III-en-S-2}{2} points have only \Go{lie-tg-III-en-S-1}{1} invariant and more than \Go{lie-tg-III-en-S-2}{2} points have no essential invariant III, Chap.~\Go{lie-tg-III-en-Kap-20}{20}, the pseudospheres of such a group III, \Go{lie-tg-III-en-S-402}{402}. Representation of the finite equations of such a group by the invariants of pairs of points \Go{lie-tg-III-en-S-404}{404}. Characteristic properties of the groups \Go{lie-tg-III-en-S-405}{405}, \Go{lie-tg-III-en-S-408}{408}, \Go{lie-tg-III-en-S-409}{409}. When do \Go{lie-tg-III-en-S-2}{2} points under a six-term group of $R_3$ have \Go{lie-tg-III-en-S-1}{1} and only \Go{lie-tg-III-en-S-1}{1} invariant \Go{lie-tg-III-en-S-406}{406}. The primitive ones among the groups sought \Go{lie-tg-III-en-S-410}{410} f. Classification of the imprimitive ones \Go{lie-tg-III-en-S-411}{411}--\Go{lie-tg-III-en-S-413}{413}, their determination \Go{lie-tg-III-en-S-414}{414}--\Go{lie-tg-III-en-S-425}{425}. Table of all these groups \Go{lie-tg-III-en-S-426}{426}. Settlement of the problem for real groups of $R_3$ \Go{lie-tg-III-en-S-427}{427}--\Go{lie-tg-III-en-S-433}{433}. Table of the real groups \Go{lie-tg-III-en-S-433}{433} f. Which of the groups can be transferred into projective groups \Go{lie-tg-III-en-S-426}{426} f., \Go{lie-tg-III-en-S-538}{538}--\Go{lie-tg-III-en-S-542}{542}, the corresponding groups in the plane \Go{lie-tg-III-en-S-435}{435}--\Go{lie-tg-III-en-S-437}{437}. --- If \Go{lie-tg-III-en-S-2}{2} points at finite distance have an invariant under a group of point transformations, so also do \Go{lie-tg-III-en-S-2}{2} infinitely neighbouring ones \Go{lie-tg-III-en-S-500}{500}, criterion for the existence of an invariant of \Go{lie-tg-III-en-S-2}{2} infinitely neighbouring points \Go{lie-tg-III-en-S-503}{503} f., when a homogeneous invariant of the first order is to exist \Go{lie-tg-III-en-S-504}{504} f. (cf. arc element).

\noindent \gesperrt{\textbf{R}ank} of an $r$-term group III, \Go{lie-tg-III-en-S-773}{773}, the groups of rank zero \Go{lie-tg-III-en-S-774}{774} f.

\noindent \gesperrt{Rational space curves} of the third order in $R_3$. Their projective group as a subgroup of the group of the linear complex II, 451, III, \Go{lie-tg-III-en-S-259}{259}. Properties of their projective group III, \Go{lie-tg-III-en-S-187}{187}--\Go{lie-tg-III-en-S-190}{190}. The projective group of a rational curve of order $n$ in $R_n$ III, \Go{lie-tg-III-en-S-187}{187}.

\noindent \gesperrt{Space}, ordinary. 1) \textit{All linear homogeneous groups of $R_3$} III, Chap.~\Go{lie-tg-III-en-Kap-6}{6}, table III, \Go{lie-tg-III-en-S-116}{116}--\Go{lie-tg-III-en-S-119}{119}. 2) \textit{Finite continuous groups of point transformations} of $R_3$. a) The primitive ones, possible cases III, \Go{lie-tg-III-en-S-123}{123} f., their determination \Go{lie-tg-III-en-S-124}{124}--\Go{lie-tg-III-en-S-137}{137}, summary \Go{lie-tg-III-en-S-139}{139} f., the simple ones among them \Go{lie-tg-III-en-S-140}{140}. b) Imprimitive. $\alpha$) Groups with an invariant family of $\infty^1$ surfaces which cannot be decomposed into an invariant family of $\infty^2$ curves \Go{lie-tg-III-en-S-142}{142}--\Go{lie-tg-III-en-S-154}{154}. $\beta$) Groups with an invariant family of $\infty^2$ curves which cannot be arranged into an invariant family of $\infty^1$ surfaces \Go{lie-tg-III-en-S-154}{154}--\Go{lie-tg-III-en-S-170}{170}. $\gamma$) The others \Go{lie-tg-III-en-S-170}{170}--\Go{lie-tg-III-en-S-178}{178} (cf. point). 3) \textit{The projective groups of $R_3$} a) Those which leave a curve or surface invariant and are thereby defined III, Chap.~\Go{lie-tg-III-en-Kap-9}{9}. b) The projective group of a surface of the second degree (group of non-Euclidean movements) III, Chap.~\Go{lie-tg-III-en-Kap-10}{10}, table of its subgroups \Go{lie-tg-III-en-S-203}{203} f., families of $\infty^4$ curves invariant under it \Go{lie-tg-III-en-S-206}{206} f., the subgroups of a seven-term homogeneous group of $R_4$ connected with it \Go{lie-tg-III-en-S-207}{207} ff. c) The group of Euclidean movements and similitudes III, Chap.~\Go{lie-tg-III-en-Kap-11}{11}, table of its subgroups \Go{lie-tg-III-en-S-214}{214}--\Go{lie-tg-III-en-S-217}{217}, curves and surfaces which under it assume precisely $\infty^4$ positions \Go{lie-tg-III-en-S-220}{220} ff. Curves which under the group of Euclidean movements assume exactly $\infty^4$ positions \Go{lie-tg-III-en-S-223}{223}. d) Determination of the primitive projective groups of $R_3$ III, \Go{lie-tg-III-en-S-224}{224}--\Go{lie-tg-III-en-S-232}{232}, summary \Go{lie-tg-III-en-S-226}{226} f., general proposition on the projective groups of $R_3$ \Go{lie-tg-III-en-S-235}{235}. e) The imprimitive projective groups of $R_3$, general properties \Go{lie-tg-III-en-S-232}{232}--\Go{lie-tg-III-en-S-234}{234}, all those which leave no plane manifold invariant \Go{lie-tg-III-en-S-236}{236}, which leave a plane or straight line invariant \Go{lie-tg-III-en-S-237}{237}--\Go{lie-tg-III-en-S-246}{246}, \Go{lie-tg-III-en-S-247}{247}--\Go{lie-tg-III-en-S-258}{258}.

\noindent \gesperrt{Space} of $n$ \gesperrt{dimensions}. On the determination of all projective groups of $R_n$ leaving a plane manifold invariant 262 (cf. projective groups, similitudes, transitive).

\noindent \gesperrt{Reciprocal} function group (polar group) II, 184 f., for a homogeneous function group 217. Conceptual interpretation of the polar group 260.

\noindent \gesperrt{Reciprocal} simply transitive groups. If one knows the infinitesimal transformations of two such groups, one can by quadratures find the finite equations of both groups in canonical form III, \Go{lie-tg-III-en-S-634}{634}, reciprocal simply transitive linear homogeneous and projective groups III, \Go{lie-tg-III-en-S-779}{779} f. (cf. simply transitive). \textit{Reciprocal function group} (polar group) II, 184 f., for a homogeneous function group II, 217. Conceptual interpretation of the polar group II, 260 (see function groups).

\noindent \gesperrt{Reciprocal radii}, the group of reciprocal radii, see conformal group.

\noindent \gesperrt{Reducible.} See irreducible.

\noindent \gesperrt{Real} groups. 1) Analytic III, \Go{lie-tg-III-en-S-360}{360}--\Go{lie-tg-III-en-S-365}{365}. 2) Non-analytic III, \Go{lie-tg-III-en-S-365}{365}--\Go{lie-tg-III-en-S-368}{368}. Under certain conditions every transitive real non-analytic group is similar to a real analytic one \Go{lie-tg-III-en-S-366}{366}, \Go{lie-tg-III-en-S-792}{792} (cf. straight line, plane, space, projective groups, primitive, irreducible).

\noindent \gesperrt{Series expansions} for the infinitesimal transformations of a group I, 189 f. (see order). Calculation with the series expansions: the terms of lower order in $(XY)$ are determined by the terms of lower order in $Xf$ and $Yf$ I, 193. Behaviour of terms of lower order on introduction of new variables 196 f.

\Folio{826}{Subject index}{lie-III-later}{\PrintNumber{826}{826}}
\noindent \gesperrt{Series expansions} for the characteristic functions of infinitesimal contact transformations in the neighbourhood of $z = x_\nu = y_\nu = 0$ II, 524 ff., in the neighbourhood of an arbitrary system of values II, 535. The terms of lower grade in the characteristic function $\{uv\}$ are determined by the terms of lower grade in $u$, $v$ II, 527. Behaviour of the terms of lower grade upon executing a finite contact transformation II, 527--531.

\noindent \gesperrt{Representative} of a type of groups or subgroups I, 435, 281.

\noindent \gesperrt{Direction} which a simple transformation or a linear partial differential equation associates to a point I, 58, 101. Independent directions at a point 102, 106. $q$ independent linear partial differential equations determine at every point a plane bundle of $\infty^{q-1}$ directions 102 f. How many independent directions does an $r$-term group associate to a point 200 ff. The number of these independent directions at a point in general position decides on transitivity and intransitivity 217.

\noindent \gesperrt{Riemann's} or \gesperrt{Riemann-Helmholtz problem} III, \Go{lie-tg-III-en-S-397}{397}, \Go{lie-tg-III-en-S-535}{535}. Solution of the problem by axioms in the infinitesimal III, Chap.~\Go{lie-tg-III-en-Kap-22}{22}, by axioms in the finite III, Chap.~\Go{lie-tg-III-en-Kap-23}{23} (see axioms and free mobility). Utility of settling the problem III, \Go{lie-tg-III-en-S-536}{536} f. \gesperrt{Riemannian measure of curvature} of an $R_n$ with an everywhere positive quadratic arc element III, \Go{lie-tg-III-en-S-486}{486}, \Go{lie-tg-III-en-S-489}{489}. Spaces with constant Riemannian measure of curvature III, \Go{lie-tg-III-en-S-489}{489} f.

\noindent \gesperrt{\textbf{F}amily} 1) (linear) \textit{Family of infinitesimal transformations:} Criterion for invariance of the family $\Sigma e_k X_k f$ under a transformation I, 246, under a one-term group 249--252, under an infinitesimal transformation 250. Determination of the one-term groups by which $e_1 \ldots e_r$ are transformed 253. At the same time the family of one-term groups $\Sigma e_k X_k f$ also remains invariant 255. When does the family of finite transformations $\Sigma e_k X_k f$ remain invariant under each transformation belonging to it? 256, the family then forms a group 257 f. 2) \textit{Family of manifolds} which remains invariant under a one-term group I, 143 (see admit and essential). If a family of manifolds admits a group, the manifolds of the family are permuted by an isomorphic group 472, Proposition 5. How many infinitesimal transformations of the group does a manifold in general position of the family admit? 475--479. Determination of all families of manifolds which remain invariant under an $r$-term group 484 f. Family of plane manifolds, see enveloping figure. 3) \textit{Family of $\infty^r$ finite transformations} I, 11--14. Relation between 2 infinitely neighbouring transformations of the family and certain infinitesimal transformations III, \Go{lie-tg-III-en-S-547}{547} f. Every family of $\infty^r$ finite transformations associates to each of its transformations \Go{lie-tg-III-en-S-2}{2} (linear) families each of $\infty^{r-1}$ infinitesimal transformations III, \Go{lie-tg-III-en-S-549}{549}. If the family is an $r$-term group, all the families of infinitesimal transformations coincide III, \Go{lie-tg-III-en-S-549}{549}--\Go{lie-tg-III-en-S-552}{552}. From every family of $\infty^r$ transformations satisfying the fundamental differential equations one can construct $r$-term groups with transformations inverse by pairs \Go{lie-tg-III-en-S-565}{565}. Two families each of $\infty^r$ transformations which when executed one after the other yield again a family of $\infty^r$ transformations III, \Go{lie-tg-III-en-S-566}{566}--\Go{lie-tg-III-en-S-571}{571}. The two families coincide \Go{lie-tg-III-en-S-571}{571} f. A family of $\infty^r$ transformations such that $m$ transformations of the family executed one after the other yield again a transformation of the family \Go{lie-tg-III-en-S-572}{572}--\Go{lie-tg-III-en-S-574}{574}.

\noindent \gesperrt{Simultaneous systems} of ordinary differential equations, their connection with linear partial differential equations of the first order I, 82 f.

\noindent \gesperrt{Special}, see linear.

\noindent \gesperrt{Grade} of an entire function of $z, x_\nu, y_\nu$ II, 525, grade of a characteristic function II, 526. Properties and significance of the characteristic functions of the second grade in a finite continuous group of contact transformations 532--535, 542. Relation between the grade of a characteristic function and the order of its associated infinitesimal contact transformation 532 f.

\noindent \gesperrt{Symbol}, see infinitesimal transformations, finite transformations, bracket symbol.

\noindent \gesperrt{Systatic}, see asystatic.

\noindent \gesperrt{\textbf{T}otal} differential equations, see Pfaffian equation, unrestrictedly integrable and complete system.

\noindent \gesperrt{Transformation}, concept of transformation I, 1.

\noindent \gesperrt{Transformation problems} (see also similarity). When can $r$ given infinitesimal transformations be transferred into $r$ others I, 366. General transformation problems in the theory of contact transformations II, 176 f. When can $r$ given functions $U_1 \ldots U_r$ of the $x, p$ by a (homogeneous) contact transformation in $x, p$ be transferred into $r$ others? 1) if $U_1 \ldots U_r$ determine an $r$-term (homogeneous) function group II, 209, 229; 2) generally II, 209--212, 230--232. When can $r$ functions of $z, x, p$ be transferred by a contact transformation in $z, x, p$ into $r$ others II, 232 f.

\noindent \gesperrt{Transitive} and \gesperrt{intransitive.} Concept I, 212. Criterion for the infinitesimal transformations of the group 215--217; the defining equations suffice to decide, even the series expansions of the infinitesimal transformations in the neighbourhood of a point of general position suffice 217. Transitivity and intransitivity for groups of homogeneous contact transformations II, 305, for groups of contact transformations in $z, x, p$ II, 322. Transitivity and intransitivity for real groups III, \Go{lie-tg-III-en-S-362}{362} (cf. real groups). Rational numbers as measure of the transitivity of an $r$-term group III, \Go{lie-tg-III-en-S-746}{746} f. Determination of all transitive groups of given composition by integration of certain differential equations when a group of this composition is known I, Chap.~22 and pp.~487 ff. Enumeration of the different types of transitive groups of given composition by algebraic operations I, 446, Th.~81. Determination of all $r$-term intransitive groups I, 455--458, of all intransitive groups of given composition I, 458. Determination of all transitive groups of given composition when only the composition is given, namely the finite equations and the infinitesimal transformations by quadratures III, \Go{lie-tg-III-en-S-662}{662}--\Go{lie-tg-III-en-S-665}{665}, the infinitesimal transformations universally by executable operations III, \Go{lie-tg-III-en-S-797}{797} ff. Every $r$-term transitive group can receive such a form that its infinitesimal transformations are quotients of everywhere convergent power series
\Folio{827}{Subject index}{lie-III-later}{\PrintNumber{827}{827}}\noindent III, \Go{lie-tg-III-en-S-800}{800}. When is a transitive group asystatic? I, 520, when primitive I, 521. Classification of the transitive groups of $R_n$ I, 604 f. Determination of all transitive groups for which one knows the initial terms in the series expansions of their infinitesimal transformations in the neighbourhood of a point in general position I, 609--614. Transitive groups with an infinitesimal transformation of the first order of form $\Sigma x_\nu p_\nu + \cdots$ I, 618. Determination of all finite continuous groups of $R_n$ which in the infinitesimal are as transitive as possible I, Chap.~29, $m$-fold transitive: I, 631, III, \Go{lie-tg-III-en-S-296}{296}, \Go{lie-tg-III-en-S-746}{746}. A finite continuous group of $R_n$ is at most $(n + 2)$-fold transitive I, 632, III, Chap.~\Go{lie-tg-III-en-Kap-16}{16}, p.~\Go{lie-tg-III-en-S-301}{301}. Every $(n + 2)$-fold transitive group of $R_n$ is similar to the general projective group III, \Go{lie-tg-III-en-S-308}{308}.

\noindent \gesperrt{Translations.} The largest group of point transformations in which the group of translations is invariant III, \Go{lie-tg-III-en-S-301}{301}. Image of a group of translations of $\mathrm{R}_n$ on the infinitely far plane I, 559. Two $m$-term groups of translations of $R_n$ are always conjugate within the general linear (indeed already within the special linear) group of $R_n$ I, 558. The infinitesimal projective transformations which are conjugate to the infinitesimal translations I, 577, in particular in the plane III, \Go{lie-tg-III-en-S-89}{89}--\Go{lie-tg-III-en-S-91}{91}, the equations of the manifold formed by these infinitesimal transformations III, \Go{lie-tg-III-en-S-91}{91}.

\noindent \gesperrt{Types} of finite transformations and subgroups of an $r$-term group I, 281. Determination of all types of finite transformations I, 282, of all types of one-term subgroups and infinitesimal transformations 282 ff. Connection between the two problems I, 284--287. Image of a type of infinitesimal transformations in the $R_{r-1}$ of infinitesimal transformations III, \Go{lie-tg-III-en-S-675}{675}. Determination of all types of subgroups of an $r$-term group I, 494--496. Types of transitive and intransitive groups I, 434, 455. Kind of types, see kind. Types of real groups III, \Go{lie-tg-III-en-S-364}{364}. Types of groups of homogeneous contact transformations II, 362. Enumeration of all such types of given composition ibid. Types of function groups II, 205, of homogeneous function groups II, 227. Types of compositions of $r$-term groups III, \Go{lie-tg-III-en-S-716}{716}, cf. I, 297 ff.

\noindent \gesperrt{\textbf{E}nveloping figure} of a family of plane manifolds of $R_{n+1}$ III, \Go{lie-tg-III-en-S-697}{697}--\Go{lie-tg-III-en-S-700}{700}.

\noindent \gesperrt{Independent} infinitesimal transformations I, 61. If $X_1 f \ldots X_r f$ are independent infinitesimal transformations, the $\infty^{r-1}$ infinitesimal transformations $\Sigma \lambda_k X_k f$ generate a family of $\infty^r$ finite transformations I, 65. From $r$ independent infinitesimal transformations in $n$ variables one can form $r$ infinitesimal transformations $W_1 f \ldots W_r f$ in $rn$ variables such that the $r$ equations $W_k f = 0$ are independent of one another I, 66. Independent directions I, 102 (see direction).

\noindent \gesperrt{Unrestrictedly integrable} systems of total differential equations I, 93, form of the solutions of such a system 94.

\noindent \gesperrt{Infinite} continuous groups, general concept I, 5 f.

\noindent \gesperrt{Subgroup} of an $r$-term group I, 204. Propositions on the existence of subgroups I, 205--207, 473. The infinitesimal transformations of an $r$-term group which leave a system of equations invariant generate a subgroup I, 207 f. The determination of all continuous subgroups of an $r$-term group is an algebraic problem 210. The infinitesimal transformations of every subgroup can be defined by linear homogeneous equations 211. The common infinitesimal transformations of two subgroups generate a subgroup 211. Subgroups for an imprimitive group 222, invariant subgroups, see invariant. --- Image of a subgroup in $R_r$ of the $\infty^r$ finite transformations I, 279, in $R_{r-1}$ of infinitesimal transformations III, \Go{lie-tg-III-en-S-673}{673}. Subgroups of a group containing no infinitesimal transformation of definite form I, 562. Determination of all two-term subgroups to which a one-term subgroup belongs I, 590, cf. III, \Go{lie-tg-III-en-S-772}{772} f. Existence of three- and four-term subgroups I, 593, III, \Go{lie-tg-III-en-S-756}{756}. When is an $m$-term subgroup contained in an $(m + 1)$-term one III, \Go{lie-tg-III-en-S-674}{674}. Every $m$-term integrable subgroup is contained in an $(m + 1)$-term one III, \Go{lie-tg-III-en-S-681}{681}. Subgroups of an $r$-term group which are contained in no larger subgroup III, \Go{lie-tg-III-en-S-694}{694}--\Go{lie-tg-III-en-S-697}{697}. Proposition on $(r - 1)$-term subgroups of an $r$-term group III, \Go{lie-tg-III-en-S-694}{694}, \Go{lie-tg-III-en-S-696}{696} (see finite continuous groups). If one knows the finite equations of an $r$-term group, one can by quadratures construct the finite equations of every subgroup in canonical form III, \Go{lie-tg-III-en-S-625}{625}.

\noindent \gesperrt{Subgroup} of a function group II, 181, form to which a function group with a known subgroup can be brought II, 201, 207.

\noindent \gesperrt{Incomplete} contact transformations, which are valid only for certain elements of $R_{n+1}$ II, 153.

\noindent \gesperrt{\textbf{U}nion} of elements, see element manifold.

\noindent \gesperrt{Infinitely neighbouring elements lying in united position}, line elements in the plane II, 21, surface elements in $R_3$ II, 65, elements of $R_{n+1}$ II, 107 f. When does an element of $R_{n+1}$ under an infinitesimal contact transformation of $R_{n+1}$ pass into an infinitely neighbouring element that lies in united position with it? II, 256.

\noindent \gesperrt{Interchangeable} finite transformations I, 2 f.; the transformations of the one-term groups $Xf$ and $Yf$ are interchangeable if and only if $(XY) = 0$ (interchangeable infinitesimal transformations) I, 259. If the two infinitesimal transformations $Yf$ and $Zf$ are interchangeable with $Xf$, so is $(YZ)$ I, 369. The transformations of an $r$-term group are interchangeable I, 260. For $r > 3$, every $r$-term group contains two-term subgroups of interchangeable transformations III, \Go{lie-tg-III-en-S-756}{756}. In the singly extended manifold there are no independent interchangeable infinitesimal transformations III, \Go{lie-tg-III-en-S-6}{6}. Another proposition on subgroups with interchangeable transformations I, 264, Proposition 9. Groups of interchangeable transformations which are similar to groups of translations I, 339, Proposition 1. Determination of all infinitesimal transformations which are interchangeable with the transformations of an $r$-term group I, Chap.~20, it requires the integration of complete systems 369--377. Construction of finite transformations which are interchangeable with all transformations of an $r$-term group I, 510--514 (cf. simply transitive groups). \textit{Interchangeable infinitesimal homogeneous contact transformations} II,
\Folio{828}{Subject index}{lie-III-later}{\PrintNumber{828}{828}}\noindent 267. Groups of interchangeable homogeneous contact transformations II, 267 f. Determination of all homogeneous contact transformations which are interchangeable with all transformations of a group of homogeneous contact transformations II, 318 f.

\noindent \gesperrt{Complete solution} of a partial differential equation of the first order II, 101, 111.

\noindent \gesperrt{Complete systems}, concept of the $q$-term complete system I, 85, the system in resolved form 86, reduction to integration of a series of linear partial differential equations of the first order 87--89. Nature of the solutions (general solutions) 90 f. Connection with unrestrictedly integrable systems of total differential equations 91--94. The common equations of two complete systems form a complete system invariantly linked to both 144, as do the linear partial differential equations which the common solutions of both satisfy 145. Determination of all complete systems admitting all infinitesimal contact transformations under which the expression $dz - \Sigma p dx$ and the function $u(x, p)$ remain invariant II, 291 f.

\noindent \gesperrt{\textbf{E}ssential invariant} of several points under an $r$-term group I, 219, III, \Go{lie-tg-III-en-S-399}{399} (cf. points).

\noindent \gesperrt{Essential parameters} of a family of finite transformations I, 12, criteria for essentiality 13. Sufficient condition for the $r$ parameters $e_1 \ldots e_r$ to be essential in a family of transformations of form $x_i' = x_i + \Sigma e_k \xi_{ki}(x) + \cdots$ 65. New methods for determining the number of essential parameters of a family of transformations III, \Go{lie-tg-III-en-S-593}{593}, I, 183. Number of essential parameters of a family of manifolds I, 460--463, number of essential parameters of the family of manifolds arising from a family of manifolds by execution of an $r$-term group I, 484--487.

\noindent \gesperrt{\textbf{N}umber manifold}, space as a number manifold III, \Go{lie-tg-III-en-S-394}{394}.

\noindent \gesperrt{Decomposition} of $R_n$. Every complete system determines a decomposition of $R_n$ and every decomposition can be defined by a complete system I, 101. Every intransitive group determines a decomposition of $R_n$ exclusively into invariant manifolds I, 215 f. A decomposition which remains invariant under a one-term group I, 143. Every imprimitive group determines an invariant decomposition of $R_n$ I, 220 f.

\noindent \gesperrt{Allow}, see admit.

\noindent \gesperrt{Compound} groups $=$ non-simple groups, see simple.

\noindent \gesperrt{Composition} of an $r$-term group, the composition is determined by the $c_{iks}$ I, 289. The relations which these $c_{iks}$ satisfy I, 170. When do 2 distinct systems of $c_{iks}$ represent the same composition I, 290 f. To every system of $r^3 c_{iks}$ satisfying those relations belongs a linear homogeneous group which under certain conditions is $r$-term and has composition $c_{iks}$ I, 296, II, 334. Further, to every such system of $c_{iks}$ always belong $r$-term groups of composition $c_{iks}$ I, 297, proof for this II, 294--296, independently of the theory of function groups III, \Go{lie-tg-III-en-S-599}{599}--\Go{lie-tg-III-en-S-604}{604}, still another proof III, \Go{lie-tg-III-en-S-795}{795} ff. If one regards an $r$-term group merely with respect to its composition, it appears as a group of operations III, \Go{lie-tg-III-en-S-671}{671}. The determination of all possible compositions of $r$-term groups requires merely algebraic operations I, 300. Invariant-theoretic formulation of the problem III, \Go{lie-tg-III-en-S-755}{755}. The problem of determining all compositions as a problem from the theory of higher complex numbers III, \Go{lie-tg-III-en-S-749}{749}. Investigations concerning the composition of $r$-term groups III, Chap.~\Go{lie-tg-III-en-Kap-28}{28}. All compositions of two-term groups III, \Go{lie-tg-III-en-S-713}{713}, of three-term groups III, \Go{lie-tg-III-en-S-713}{713}--\Go{lie-tg-III-en-S-722}{722}, table \Go{lie-tg-III-en-S-716}{716}, of four-term groups \Go{lie-tg-III-en-S-722}{722}--\Go{lie-tg-III-en-S-733}{733}, summary \Go{lie-tg-III-en-S-732}{732}, compositions of the non-integrable five- and six-term groups \Go{lie-tg-III-en-S-733}{733}--\Go{lie-tg-III-en-S-737}{737}, \Go{lie-tg-III-en-S-737}{737}--\Go{lie-tg-III-en-S-744}{744}. General form for the composition of a finite continuous group III, \Go{lie-tg-III-en-S-778}{778} (cf. simple, finite continuous groups, integrable groups, adjoint group, transitive, primitive, asystatic).

\noindent \gesperrt{Composition} of an $r$-term function group II, Preface. Characteristic properties of the composition II, 234. $r^2$ functions $\omega_{ik}(\varphi_1 \allowbreak{}\ldots \varphi_r)$ satisfying certain conditions always represent the composition of an $r$-term function group II, 241, Th.~37. Determination of such a function group II, 238--241, another way 243 f., determination of the number of excellent functions of the function group without integration 242 f. If the $\omega_{ik}$ are homogeneous of the first order in the $\varphi$, then there are always $r$ independent homogeneous functions of the first order which determine an $r$-term homogeneous function group of this composition 244--248. Determination of the number of excellent functions and of excellent functions of order zero without integration 249.

\noindent \gesperrt{Increase} (increment) of a variable and a function under an infinitesimal transformation I, 53.

\linestop

\par\endgroup

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-en-S-829}]{Index of names}

\begingroup\small\raggedright
\Folio{829}{Index of names}{lie-III-later}{\PrintNumber{829}{829}}
\begin{center}
{\Large Index of Names}\\[4pt]
to Volumes I, II and III.\\[6pt]
\rule{1.5cm}{0.4pt}
\end{center}

\noindent \gesperrt{\textbf{A}bel}: III, \Go{lie-tg-III-en-S-III}{Dedication}.

\noindent \gesperrt{Ampère}: II, 114 f., III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Appell}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Aronhold}: I, Preface.

\noindent \gesperrt{\textbf{B}eltrami}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Bernoulli}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Bohlmann}: III, \Go{lie-tg-III-en-S-815}{815}.

\noindent \gesperrt{Bolyay}: III, \Go{lie-tg-III-en-S-393}{393} f.

\noindent \gesperrt{Boole}: I, 91.

\noindent \gesperrt{Bouquet}: I, 91.

\noindent \gesperrt{Bour}: II, 129.

\noindent \gesperrt{Briot}: I, 91.

\noindent G. \gesperrt{\textbf{C}antor}: III, \Go{lie-tg-III-en-S-395}{395}, \Go{lie-tg-III-en-S-679}{679}.

\noindent \gesperrt{Cartan}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-763}{763}, \Go{lie-tg-III-en-S-765}{765}, \Go{lie-tg-III-en-S-771}{771}, \Go{lie-tg-III-en-S-776}{776} f., \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Cartesius}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Cauchy}: I, Preface, 1, 91, 585; II, 89; III., \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Cayley}: I, Preface, 552; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-666}{666}, \Go{lie-tg-III-en-S-749}{749}.

\noindent \gesperrt{Chasles}: II, 447.

\noindent \gesperrt{Christoffel}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-355}{355}, \Go{lie-tg-III-en-S-395}{395}.

\noindent \gesperrt{Clebsch}, I, Preface, 82, 85, 86; II, 34 f., 99, 148; III, \Go{lie-tg-III-en-S-530}{530}.

\noindent \gesperrt{\textbf{D}arboux}: I, Preface, 91; II, 144; III, \Go{lie-tg-III-en-S-III}{Dedication}, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-139}{139}, \Go{lie-tg-III-en-S-351}{351}.

\noindent \gesperrt{\textbf{E}ngel}: I, Preface and p.~X, 165, 429, 501; II, Preface, 106, 526, 528; III, \Go{lie-tg-III-en-S-III}{Dedication}, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-325}{325}, \Go{lie-tg-III-en-S-384}{384}, \Go{lie-tg-III-en-S-598}{598}, \Go{lie-tg-III-en-S-754}{754}--\Go{lie-tg-III-en-S-768}{768}, \Go{lie-tg-III-en-S-771}{771}, \Go{lie-tg-III-en-S-774}{774} f., \Go{lie-tg-III-en-S-777}{777}, \Go{lie-tg-III-en-S-785}{785}, \Go{lie-tg-III-en-S-792}{792}, \Go{lie-tg-III-en-S-794}{794}, \Go{lie-tg-III-en-S-798}{798}, \Go{lie-tg-III-en-S-808}{808}.

\noindent \gesperrt{Euclid}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-393}{393}.

\noindent \gesperrt{Euler}, II, 114 f.; III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{\textbf{G}alois}: I, Preface; III, \Go{lie-tg-III-en-S-III}{Dedication}, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-666}{666}, \Go{lie-tg-III-en-S-811}{811}.

\noindent \gesperrt{Gauss}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-394}{394}, \Go{lie-tg-III-en-S-489}{489}, \Go{lie-tg-III-en-S-749}{749}, \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Gergonne}, III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Gordan}: I, Preface.

\noindent \gesperrt{Grassmann}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-534}{534} f., \Go{lie-tg-III-en-S-748}{748}, \Go{lie-tg-III-en-S-752}{752}.

\noindent \gesperrt{\textbf{H}alphen}: I, 553; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-55}{55}.

\noindent \gesperrt{Hamilton}: III, \Go{lie-tg-III-en-S-749}{749}.

\noindent \gesperrt{Hankel}: III, \Go{lie-tg-III-en-S-749}{749}.

\noindent v. \gesperrt{Helmholtz}: I, Preface; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-396}{396}--\Go{lie-tg-III-en-S-398}{398}, \Go{lie-tg-III-en-S-437}{437}--\Go{lie-tg-III-en-S-471}{471}, \Go{lie-tg-III-en-S-475}{475}, \Go{lie-tg-III-en-S-486}{486}, \Go{lie-tg-III-en-S-498}{498} f., \Go{lie-tg-III-en-S-508}{508}, \Go{lie-tg-III-en-S-523}{523}, \Go{lie-tg-III-en-S-527}{527} ff.

\noindent \gesperrt{Hermite}: I, Preface.

\noindent \gesperrt{Hesse}, III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Hindenburg}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Hölder}, III, \Go{lie-tg-III-en-S-765}{765}.

\noindent \gesperrt{\textbf{J}acobi}: I, Preface, 82; II, 92, 97, 113 f., 129, 148, 171, 173, 175; III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent C. \gesperrt{Jordan}: I, Preface, 81, 293; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-385}{385}, \Go{lie-tg-III-en-S-666}{666}, \Go{lie-tg-III-en-S-704}{704}.

\noindent \gesperrt{\textbf{K}illing}: I, 261; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-296}{296} f., \Go{lie-tg-III-en-S-325}{325}, \Go{lie-tg-III-en-S-524}{524}, \Go{lie-tg-III-en-S-527}{527}, \Go{lie-tg-III-en-S-532}{532}--\Go{lie-tg-III-en-S-534}{534}, \Go{lie-tg-III-en-S-754}{754}, \Go{lie-tg-III-en-S-756}{756} f., \Go{lie-tg-III-en-S-763}{763}, \Go{lie-tg-III-en-S-768}{768}--\Go{lie-tg-III-en-S-778}{778}, \Go{lie-tg-III-en-S-809}{809}.

\noindent F. \gesperrt{Klein}: I, Preface, 3, 212; II, 451; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-86}{86}, \Go{lie-tg-III-en-S-139}{139}, \Go{lie-tg-III-en-S-185}{185}, \Go{lie-tg-III-en-S-357}{357}, \Go{lie-tg-III-en-S-397}{397}, \Go{lie-tg-III-en-S-524}{524}, \Go{lie-tg-III-en-S-528}{528} f.

\noindent \gesperrt{Knothe}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-258}{258}, \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Korkine}: II, 187.

\noindent \gesperrt{Kowalewsky}: I, 91.

\noindent \gesperrt{\textbf{L}agrange}: I, Preface; II, 18, 129; III, \Go{lie-tg-III-en-S-133}{133}.

\noindent \gesperrt{Laguerre}: III, \Go{lie-tg-III-en-S-V}{Preface}; \Go{lie-tg-III-en-S-55}{55}.

\noindent \gesperrt{Lambert}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Lamé}, III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Legendre}: II, 69; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-393}{393}.

\noindent \gesperrt{Lindemann}: II, 34; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-524}{524}, \Go{lie-tg-III-en-S-529}{529} f., \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Liouville}: III, \Go{lie-tg-III-en-S-137}{137}, \Go{lie-tg-III-en-S-351}{351}.

\noindent \gesperrt{Lipschitz}: III, \Go{lie-tg-III-en-S-V}{Preface}; \Go{lie-tg-III-en-S-325}{325}, \Go{lie-tg-III-en-S-355}{355}, \Go{lie-tg-III-en-S-395}{395}, \Go{lie-tg-III-en-S-534}{534}, \Go{lie-tg-III-en-S-771}{771}, \Go{lie-tg-III-en-S-776}{776}.

\noindent \gesperrt{Lobatschewski}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-393}{393} f.

\noindent \gesperrt{Loria}: III, \Go{lie-tg-III-en-S-139}{139}.

\noindent \gesperrt{\textbf{M}aurer}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-581}{581}, \Go{lie-tg-III-en-S-754}{754}, \Go{lie-tg-III-en-S-796}{796}, \Go{lie-tg-III-en-S-800}{800} ff.

\noindent A. \gesperrt{Mayer}: I, Preface, 86, 91; II, Preface, 99, 122.

\Folio{830}{Index of names}{lie-III-later}{\PrintNumber{830}{830}}
\noindent \gesperrt{Minding}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{Möbius}: II, 447.

\noindent \gesperrt{Molien}, III, \Go{lie-tg-III-en-S-784}{784}.

\noindent \gesperrt{Monge}: I, 100; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-126}{126}.

\noindent \gesperrt{\textbf{N}oether}: III, \Go{lie-tg-III-en-S-138}{138} f.

\noindent \gesperrt{\textbf{P}age}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-807}{807} f.

\noindent \gesperrt{Painlevé}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-811}{811}.

\noindent \gesperrt{Pfaff}: I, Preface; II, 89, 148.

\noindent \gesperrt{Picard}: I, Preface; III, \Go{lie-tg-III-en-S-III}{Dedication}, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-753}{753}, \Go{lie-tg-III-en-S-811}{811} f., \Go{lie-tg-III-en-S-815}{815}.

\noindent \gesperrt{Plücker}: II, 17 f., 447; III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Poincaré}: I, Preface; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-437}{437}, \Go{lie-tg-III-en-S-750}{750} f., \Go{lie-tg-III-en-S-779}{779}.

\noindent \gesperrt{Poisson}: I, Preface, 545; II, 129, 171, 173.

\noindent \gesperrt{Poncelet}: II, 69; III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{\textbf{R}eye}: III, \Go{lie-tg-III-en-S-139}{139}.

\noindent \gesperrt{Riemann}, I, Preface; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-355}{355}, \Go{lie-tg-III-en-S-394}{394}--\Go{lie-tg-III-en-S-397}{397}, \Go{lie-tg-III-en-S-472}{472}, \Go{lie-tg-III-en-S-485}{485}--\Go{lie-tg-III-en-S-499}{499}, \Go{lie-tg-III-en-S-535}{535} f., \Go{lie-tg-III-en-S-770}{770}.

\noindent \gesperrt{\textbf{S}accheri}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent \gesperrt{Scheffers}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-754}{754}, \Go{lie-tg-III-en-S-783}{783} f., \Go{lie-tg-III-en-S-809}{809} f. \Go{lie-tg-III-en-S-812}{812}.

\noindent \gesperrt{Scheibner}: III, \Go{lie-tg-III-en-S-789}{789}.

\noindent \gesperrt{Schur}: II, Preface; III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-564}{564}, \Go{lie-tg-III-en-S-599}{599}, \Go{lie-tg-III-en-S-754}{754}, \Go{lie-tg-III-en-S-759}{759} f., \Go{lie-tg-III-en-S-788}{788} ff., \Go{lie-tg-III-en-S-806}{806}.

\noindent \gesperrt{Schwarz}: I, 552 f.; III, \Go{lie-tg-III-en-S-133}{133}.

\noindent \gesperrt{Stäckel}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-811}{811}.

\noindent \gesperrt{Staude}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-811}{811}.

\noindent \gesperrt{Stephanos}: III, \Go{lie-tg-III-en-S-12}{12}.

\noindent \gesperrt{Study}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-754}{754}, \Go{lie-tg-III-en-S-762}{762}, \Go{lie-tg-III-en-S-778}{778} ff.

\noindent \gesperrt{Sylvester}: I, Preface, 553; III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent de \gesperrt{\textbf{T}annenberg}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-128}{128}, \Go{lie-tg-III-en-S-810}{810}.

\noindent J. \gesperrt{Tannery}: III, \Go{lie-tg-III-en-S-III}{Dedication}.

\noindent W. \gesperrt{Thomson}: III, \Go{lie-tg-III-en-S-V}{Preface}.

\noindent de \gesperrt{Tilly}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-524}{524}--\Go{lie-tg-III-en-S-528}{528}.

\noindent \gesperrt{Tissot}: III, \Go{lie-tg-III-en-S-811}{811}.

\noindent \gesperrt{Tresse}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{\textbf{U}mlauf}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-774}{774} f., \Go{lie-tg-III-en-S-810}{810}.

\noindent \gesperrt{\textbf{V}eronese}: III, \Go{lie-tg-III-en-S-528}{528}.

\noindent \gesperrt{Vessiot}: III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-704}{704}, \Go{lie-tg-III-en-S-811}{811}.

\noindent \gesperrt{\textbf{W}aelsch}: III, \Go{lie-tg-III-en-S-574}{574}.

\noindent H. \gesperrt{Weber}: III, \Go{lie-tg-III-en-S-497}{497}.

\noindent \gesperrt{Weierstrass}: I, Preface, 1, 91.

\noindent \gesperrt{Werner}, III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-522}{522}, \Go{lie-tg-III-en-S-778}{778}, \Go{lie-tg-III-en-S-809}{809}.

\noindent \gesperrt{\textbf{\.{Z}}orawski}, III, \Go{lie-tg-III-en-S-V}{Preface}, \Go{lie-tg-III-en-S-810}{810}.

\linestop

\par\endgroup

\par\Needspace{14\baselineskip}\bigskip

\bookmark[level=1,dest={Lie-III-bilingual-lie-tg-III-en-S-[831]}]{Printed corrections}

\Folio{[831]}{Corrections}{lie-III-later}{\PrintNumber{[831]}{[831]}}
\begin{center}
{\large\gesperrt{Corrections.}}
\end{center}

\begin{center}
\gesperrt{To Volume I.}
\end{center}

\noindent P.~53, line 6 from the top, read: to apply (anzuwenden).

\noindent P.~125, line 3 from the top, read: $X_j X_k W_\lambda = 0,\allowbreak{} \ldots$

\noindent P.~143, line 5 from the top, read: group $Yf$.

\noindent P.~145, line 1 from the bottom, read: er (he) instead of es (it).

\noindent P.~195, line 9 from the top, instead of $p_1$ read: $\dfrac{\partial f}{\partial x_1}$.

\noindent P.~245, line 2 from the bottom, read: behave regularly on $M$.

\noindent P.~292, cf. Vol.~III, p.~701, note.

\noindent P.~408, line 9 from the top, instead of $F_n$ read $\overline{F}_n$.

\noindent P.~436, line 11 from the bottom, instead of $u^\nu$ read: $u_\nu$.

\noindent P.~442, line 16 from the bottom, instead of $Z_1 f \ldots Z_r f$ read: $Y_1 f \ldots Y_r f$.

\noindent P.~483, line 12 from the bottom, instead of $m = r$ read: $m = 0$.

\noindent P.~484, line 3 from the bottom, instead of $a^r$ read: $a_r$.

\begin{center}
\gesperrt{To Volume II.}
\end{center}

\noindent P.~58, line 12 from the bottom, instead of $\Delta$ read: $D$.

\noindent P.~240 in Eq.~(20), instead of $|P_i P_\varkappa|,\quad |X_i X_\varkappa|$ and\quad {\footnotesize $i,\allowbreak{} \varkappa = 1 \allowbreak{}\ldots r$}\\
\phantom{P.~240 in Eq.~(20), instead of }read: $|P_i P_j|,\quad |X_\pi X_\varkappa|$ and\quad {\footnotesize $i,\allowbreak{} j = 1 \allowbreak{}\ldots m + q;\; \pi,\allowbreak{} \varkappa = 1 \allowbreak{}\ldots m$}

\noindent P.~433, line 17 from the bottom, read: terms of the first order.

\noindent P.~440, line 6 from the bottom, instead of $\mathfrak{z}\sqrt{\mathfrak{y}}$ read: $\mathfrak{x}\sqrt{\mathfrak{y}}$.

\noindent P.~535, line 7 from the bottom, read: $+ V \dfrac{\partial U}{\partial z}$.

\begin{center}
\gesperrt{To Volume III.}
\end{center}

\noindent P.~\Go{lie-tg-III-en-S-29}{29}, line 2 from the bottom, instead of 1885 read: 1884.

\noindent P.~\Go{lie-tg-III-en-S-52}{52}, lines 13 f. from the bottom, instead of $x_1 = x$, $y_1 = y$ read: $x_1 = y$, $y_1 = x$.

\noindent P.~\Go{lie-tg-III-en-S-81}{81}, line 11 from the top, instead of 1885 read: 1884.

\noindent P.~\Go{lie-tg-III-en-S-110}{110}, line 13 from the top, instead of $zr$ read: $yr$.

\noindent P.~\Go{lie-tg-III-en-S-118}{118}, under VI in the first row the 2nd group is to be deleted and to the 1st and 3rd is to be added: $c \neq 0$.

\noindent P.~\Go{lie-tg-III-en-S-127}{127}, lines 13 and 14 from the bottom, $x, y, z$ are to be interchanged with $\mathfrak{x},\allowbreak{} \mathfrak{y},\allowbreak{} \mathfrak{z}$.

\noindent P.~\Go{lie-tg-III-en-S-154}{154}, line 6 from the top, instead of $rzr$ read: $r, zr$.

\noindent P.~\Go{lie-tg-III-en-S-179}{179}, line 18 from the bottom, read: movements and of the similitudes.

\noindent P.~\Go{lie-tg-III-en-S-184}{184}, line 14 from the bottom, instead of $b_2$ read: $b_3$.

\noindent P.~\Go{lie-tg-III-en-S-212}{212}, under (2) $xp + yq + zr$ is to be deleted.

\noindent P.~\Go{lie-tg-III-en-S-340}{340}, line 2 from the bottom, read: however, on another occasion once more \ldots

\noindent P.~\Go{lie-tg-III-en-S-426}{426}, cf. p.~542.

\begin{center}
\rule{2.5cm}{0.4pt}
\end{center}

\ReadEnd
\begingroup\selectlanguage{english}\raggedbottom
\makeatletter
\def\ps@apparatus{\def\@oddhead{\normalfont\sffamily\small\color{Ink}%
 \Go{\FrontKey}{\BookName}\quad\Go{\GuideOne}{Contents}\quad\Go{\NotesKey}{Notation}\quad\Go{\GlossKey}{Glossary}\quad\Go{lie-III-sources}{Sources}\hfil\thepage}%
 \let\@evenhead\@oddhead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\makeatother
\newgeometry{left=23mm,right=23mm,top=25mm,bottom=21mm,headheight=16pt,headsep=11pt}
\pagestyle{apparatus}
\setlength{\parindent}{0pt}\setlength{\parskip}{1.2pt}\clubpenalty=8000\widowpenalty=8000

\clearpage\Book{lie-III-notation}{0}{Notation and conventions}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME III}{Notation and conventions}
The symbols follow the printed edition. Their meaning can change with the argument. Each entry gives examples in this volume, with the printed page numbers as links. Comparisons with later conventions are editorial.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-1}{}{\sffamily\bfseries\color{Ink}Rho and kappa}\hfill\mbox{\small \Go{lie-tg-III-de-S-705}{DE~705}\enspace \Go{lie-tg-III-en-S-705}{EN~705}\quad \Go{lie-tg-III-de-S-759}{DE~759}\enspace \Go{lie-tg-III-en-S-759}{EN~759}}\par\nobreak\smallskip\noindent $\varrho,\ \varkappa$\enspace The historical forms of rho and kappa are retained. They may denote ordinary indices or counts, as $\varkappa$ and $\varrho_1$ do in the normal series argument on p.~705. On p.~759 $\varrho$ is a scalar factor of a contact differential. The modern forms $\rho,\kappa$ are used in J. Merker, English Vol.~I, arXiv:1003.3202, TeX lines 10018 and 1209--1212.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-2}{}{\sffamily\bfseries\color{Ink}Latin and Greek indices}\hfill\mbox{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}\quad \Go{lie-tg-III-de-S-705}{DE~705}\enspace \Go{lie-tg-III-en-S-705}{EN~705}}\par\nobreak\smallskip\noindent $k,\ \varkappa$\enspace The italic Latin $k$ of the composition constants $c_{iks}$ on p.~2 and the cursive Greek $\varkappa$ used for a subgroup index on p.~705 are distinct printed letters.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-3}{}{\sffamily\bfseries\color{Ink}Phi and epsilon}\hfill\mbox{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}\quad \Go{lie-tg-III-de-S-94}{DE~94}\enspace \Go{lie-tg-III-en-S-94}{EN~94}}\par\nobreak\smallskip\noindent $\varphi,\ \varepsilon$\enspace The looped phi and rounded epsilon are retained. The former labels the function defining an invariant family of curves on p.~30. The latter is a coefficient in a commutator on p.~94.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-4}{}{\sffamily\bfseries\color{Ink}Theta}\hfill\mbox{\small \Go{lie-tg-III-de-S-555}{DE~555}\enspace \Go{lie-tg-III-en-S-555}{EN~555}\quad \Go{lie-tg-III-de-S-556}{DE~556}\enspace \Go{lie-tg-III-en-S-556}{EN~556}}\par\nobreak\smallskip\noindent $\vartheta_{jk}$\enspace The curled form of theta is retained in the functions of the group parameters, such as $\vartheta_{jk}(a)$ in the fundamental differential equations of the group on pp.~555--556.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-5}{}{\sffamily\bfseries\color{Ink}Pi and sigma}\hfill\mbox{\small \Go{lie-tg-III-de-S-459}{DE~459}\enspace \Go{lie-tg-III-en-S-459}{EN~459}\quad \Go{lie-tg-III-de-S-573}{DE~573}\enspace \Go{lie-tg-III-en-S-573}{EN~573}}\par\nobreak\smallskip\noindent $\pi,\ \sigma$\enspace The Greek letters can serve as indices of finite transformations, as on p.~573. The same form of pi denotes the numerical circular constant in $2\pi$ on p.~459.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-6}{}{\sffamily\bfseries\color{Ink}Greek capitals}\hfill\mbox{\small \Go{lie-tg-III-de-S-705}{DE~705}\enspace \Go{lie-tg-III-en-S-705}{EN~705}}\par\nobreak\smallskip\noindent $\Gamma,\ \Upsilon$\enspace Greek capitals keep their usual mathematical forms. In the argument about normal series on p.~705, the Greek capital $\Gamma$ labels a subgroup in one series and Fraktur $\mathfrak G$ a subgroup in another.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-7}{}{\sffamily\bfseries\color{Ink}Sans-serif capitals}\hfill\mbox{\small \Go{lie-tg-III-de-S-114}{DE~114}\enspace \Go{lie-tg-III-en-S-114}{EN~114}\quad \Go{lie-tg-III-de-S-299}{DE~299}\enspace \Go{lie-tg-III-en-S-299}{EN~299}}\par\nobreak\smallskip\noindent $\mathsf A,\ \mathsf M$\enspace The sans-serif $\mathsf A_i f$ denote induced infinitesimal transformations in parameter variables on p.~114. A sans-serif $\mathsf M_{n+1-m}$ denotes a point manifold on p.~299. Letter styles retain these distinctions.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-8}{}{\sffamily\bfseries\color{Ink}Infinitesimal commutator}\hfill\mbox{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}\quad \Go{lie-tg-III-de-S-759}{DE~759}\enspace \Go{lie-tg-III-en-S-759}{EN~759}}\par\nobreak\smallskip\noindent $(X_i X_k)$\enspace The parentheses denote the commutator of two infinitesimal transformations, $X_iX_k f-X_kX_i f$. The coefficients $c_{iks}$ express it as a linear combination of infinitesimal generators. In modern operator notation one writes $[X_i,X_k]$ (see J. Merker, English Vol.~I, arXiv:1003.3202, TeX line~9785, with $X,Y$).\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-9}{}{\sffamily\bfseries\color{Ink}Poisson function bracket}\hfill\mbox{\small \Go{lie-tg-III-de-S-604}{DE~604}\enspace \Go{lie-tg-III-en-S-604}{EN~604}\quad \Go{lie-tg-III-de-S-605}{DE~605}\enspace \Go{lie-tg-III-en-S-605}{EN~605}}\par\nobreak\smallskip\noindent $(\varphi\chi)_{xp}$\enspace The Poisson bracket with the historical sign convention is the sum of $\varphi_{p_i}\chi_{x_i}-\varphi_{x_i}\chi_{p_i}$ over $i$. Its antisymmetry and the Jacobi identity are written explicitly. This is the bracket defined in Vol.~II, p.~100.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-10}{}{\sffamily\bfseries\color{Ink}Square brackets}\hfill\mbox{\small \Go{lie-tg-III-de-S-604}{DE~604}\enspace \Go{lie-tg-III-en-S-604}{EN~604}\quad \Go{lie-tg-III-de-S-606}{DE~606}\enspace \Go{lie-tg-III-en-S-606}{EN~606}}\par\nobreak\smallskip\noindent $[UV],\quad [\partial\Omega_i/\partial P_j]$\enspace Vol.~II, p.~88 uses the square function bracket for the bilinear differential expression in $z,x,p$ underlying the contact characteristic bracket. Square brackets have another explicit use on p.~604 of this volume, where they signify substitution for the original variables in terms of the $H_i$.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-11}{}{\sffamily\bfseries\color{Ink}Vertical-bar function bracket}\hfill\mbox{\small \Go{lie-tg-III-de-S-605}{DE~605}\enspace \Go{lie-tg-III-en-S-605}{EN~605}\quad \Go{lie-tg-III-de-S-606}{DE~606}\enspace \Go{lie-tg-III-en-S-606}{EN~606}}\par\nobreak\smallskip\noindent $|uv|$\enspace Here the bars designate the bilinear differential expression with coefficients $\omega_{ik}$ defined in equation~(88). The following equations give the skew-symmetry and Jacobi identity conditions for those coefficients. It generalises the function brackets treated in Vol.~II.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-12}{}{\sffamily\bfseries\color{Ink}Determinant bars}\hfill\mbox{\small \Go{lie-tg-III-de-S-760}{DE~760}\enspace \Go{lie-tg-III-en-S-760}{EN~760}}\par\nobreak\smallskip\noindent $\lvert E_{sk}\rvert$\enspace Vertical bars surrounding the entries of a matrix can also denote its determinant. Equation~(7) on p.~760 gives a product of two such determinants for each positive index $\nu$.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-13}{}{\sffamily\bfseries\color{Ink}Contact characteristic bracket}\hfill\mbox{\small \Go{lie-tg-III-de-S-606}{DE~606}\enspace \Go{lie-tg-III-en-S-606}{EN~606}\quad \Go{lie-tg-III-de-S-759}{DE~759}\enspace \Go{lie-tg-III-en-S-759}{EN~759}}\par\nobreak\smallskip\noindent $\{UV\}$\enspace The braces denote the characteristic function of the commutator of contact transformations. In this expression the bracket in $z,x,p$ from Vol.~II is supplemented by the terms $-UV_z+VU_z$. The full formula is recalled on p.~606.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-14}{}{\sffamily\bfseries\color{Ink}Lists of variables}\hfill\mbox{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}\quad \Go{lie-tg-III-de-S-705}{DE~705}\enspace \Go{lie-tg-III-en-S-705}{EN~705}}\par\nobreak\smallskip\noindent $a_1\ldots a_r,\ X_1f\ldots X_rf$\enspace Volume III commonly prints a low ellipsis in ordinary lists, with separators only where the original uses them. Volume II commonly uses centred dots in the comparable lists.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-15}{}{\sffamily\bfseries\color{Ink}Chains, ratios and determinants}\hfill\mbox{\small \Go{lie-tg-III-de-S-44}{DE~44}\enspace \Go{lie-tg-III-en-S-44}{EN~44}\quad \Go{lie-tg-III-de-S-314}{DE~314}\enspace \Go{lie-tg-III-en-S-314}{EN~314}}\par\nobreak\smallskip\noindent $+\cdots+,$ $:\cdots:,$ $\sum \pm a_{11}\ldots a_{nn}$\enspace Centred dots continue a sequence of operators. A chain of colons denotes proportional quantities, as for the projective directions on p.~314. The sum of signed diagonal products is the historical determinant notation. In Volume III its ellipsis can be low, as on p.~314.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-16}{}{\sffamily\bfseries\color{Ink}Index ranges}\hfill\mbox{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}\quad \Go{lie-tg-III-de-S-605}{DE~605}\enspace \Go{lie-tg-III-en-S-605}{EN~605}}\par\nobreak\smallskip\noindent $(i,k=1\ldots r)$\enspace A small parenthesised range beside or below an equation specifies the values for which it is to hold. Each listed index ranges independently over the indicated integers unless further conditions are specified. A low ellipsis is common in these range indications in Volume III.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-17}{}{\sffamily\bfseries\color{Ink}Inequalities}\hfill\mbox{\small \Go{lie-tg-III-de-S-44}{DE~44}\enspace \Go{lie-tg-III-en-S-44}{EN~44}\quad \Go{lie-tg-III-de-S-161}{DE~161}\enspace \Go{lie-tg-III-en-S-161}{EN~161}}\par\nobreak\smallskip\noindent $\leqq,\ \geqq$\enspace The original double-bar inequality symbols are retained. Their printed order of strokes can vary. A modern alternative is $\leqslant,\geqslant$ (see J. Merker, English Vol.~I, arXiv:1003.3202, TeX lines 8588 and 11823).\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-18}{}{\sffamily\bfseries\color{Ink}Non-equality}\hfill\mbox{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}\par\nobreak\smallskip\noindent $\neq$\enspace The print sometimes uses an equals sign crossed by a nearly vertical stroke. It signifies ordinary non-equality and is represented by $\neq$.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-19}{}{\sffamily\bfseries\color{Ink}Side-indexed sums}\hfill\mbox{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}\quad \Go{lie-tg-III-de-S-7}{DE~7}\enspace \Go{lie-tg-III-en-S-7}{EN~7}}\par\nobreak\smallskip\noindent $\sum_1^r{}^s,\quad\sum_{i,k}^{0\ldots r-1}$\enspace An index beside the sum sign runs from the lower to the upper bound. In a multiple sum each listed index runs over the specified range. In modern notation the first would be $\sum_{s=1}^{r}$ (see J. Merker, English Vol.~I, arXiv:1003.3202, TeX line~8646 for this form with index $i$).\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-20}{}{\sffamily\bfseries\color{Ink}Side-indexed products}\hfill\mbox{\small \Go{lie-tg-III-de-S-760}{DE~760}\enspace \Go{lie-tg-III-en-S-760}{EN~760}}\par\nobreak\smallskip\noindent $\prod_1^\infty{}^\nu$\enspace The index beside the product sign runs from one through all positive integers. Equation~(7) on p.~760 uses an infinite product of pairs of determinants to express the common denominator of the canonical parameter group, which is the determinant of the $\psi_{sk}$.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-21}{}{\sffamily\bfseries\color{Ink}Multiplication dots}\hfill\mbox{\small \Go{lie-tg-III-de-S-18}{DE~18}\enspace \Go{lie-tg-III-en-S-18}{EN~18}\quad \Go{lie-tg-III-de-S-573}{DE~573}\enspace \Go{lie-tg-III-en-S-573}{EN~573}}\par\nobreak\smallskip\noindent $\varrho\mathbin{.}Y_1f,\quad a\cdot b$\enspace A baseline dot, a centred dot and juxtaposition can all express ordinary multiplication. On p.~18 the baseline and centred dots occur in formulas for the same infinitesimal transformation. The baseline dot also denotes successive application of finite transformations on p.~573.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-22}{}{\sffamily\bfseries\color{Ink}Constants in formulas}\hfill\mbox{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}\quad \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}\par\nobreak\smallskip\noindent $\mathrm{Const.},\quad\mathrm{const.}$\enspace The two upright abbreviations designate constants. For example, an additive integration constant occurs on p.~4 and a constant value selecting a curve on p.~30. Both capitalisations occur in the print.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-23}{}{\sffamily\bfseries\color{Ink}Fraktur and families}\hfill\mbox{\small \Go{lie-tg-III-de-S-18}{DE~18}\enspace \Go{lie-tg-III-en-S-18}{EN~18}\quad \Go{lie-tg-III-de-S-114}{DE~114}\enspace \Go{lie-tg-III-en-S-114}{EN~114}}\par\nobreak\smallskip\noindent $\mathfrak G,\ \mathfrak X,\ \infty^r$\enspace Fraktur distinguishes symbols such as the transformation $\mathfrak X_i f$ from the ordinary italic symbols of other groups. The sign $\infty^r$ denotes a family depending on $r$ independent parameters, for instance the $\infty^2$ projective choices of infinitesimal transformations on p.~18.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-24}{}{\sffamily\bfseries\color{Ink}Derivatives and auxiliary letters}\hfill\mbox{\small \Go{lie-tg-III-de-S-12}{DE~12}\enspace \Go{lie-tg-III-en-S-12}{EN~12}\quad \Go{lie-tg-III-de-S-759}{DE~759}\enspace \Go{lie-tg-III-en-S-759}{EN~759}}\par\nobreak\smallskip\noindent $\frac{\partial f}{\partial x},\ p,\ q$\enspace Derivatives are written as fractions. The notation $p=\partial f/\partial x$, $q=\partial f/\partial y$ abbreviates derivatives appearing in infinitesimal operations. In contact transformations the $p_i$ are independent element coordinates. The punctuation introducing displayed equations follows the text.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-25}{}{\sffamily\bfseries\color{Ink}Equation labels}\hfill\mbox{\small \Go{lie-tg-III-de-S-7}{DE~7}\enspace \Go{lie-tg-III-en-S-7}{EN~7}}\par\nobreak\smallskip\noindent $(6),\ (6\mathord{\prime})$\enspace Primed and unprimed equation numbers designate different formulas, as in the differential equation and its compatibility condition on p.~7. Original numbers and primes are retained.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-26}{}{\sffamily\bfseries\color{Ink}Printed folios}\hfill\mbox{\small \Go{lie-tg-III-de-S-7}{DE~7}\enspace \Go{lie-tg-III-en-S-7}{EN~7}\quad \Go{lie-tg-III-de-S-573}{DE~573}\enspace \Go{lie-tg-III-en-S-573}{EN~573}}\par\nobreak\smallskip\noindent Vol.~III, p.~573\enspace Page references to the original volumes identify their printed folios. The folio signs and links in the reader locate the passages irrespective of reflowed pagination.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-27}{}{\sffamily\bfseries\color{Ink}Divisions and statements}\hfill\mbox{\small \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}\quad \Go{lie-tg-III-de-S-12}{DE~12}\enspace \Go{lie-tg-III-en-S-12}{EN~12}}\par\nobreak\smallskip\noindent Chapter~2, \S~4. Theorem~1. Proposition~1.\enspace Chapter, section and statement numbers follow the original. Numbered Theorems and numbered Propositions preserve the distinction made by the original headings \textit{Theorem} and \textit{Satz}.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-28}{}{\sffamily\bfseries\color{Ink}Emphasis and German words}\hfill\mbox{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}\quad \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}}\par\nobreak\smallskip\noindent \textit{italic text}\enspace Italics and the original letterspaced emphasis distinguish definitions, important statements and names. Selected English technical terms are also accompanied by their original German wording, as with defining equations on p.~2.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-29}{}{\sffamily\bfseries\color{Ink}Authorial notes}\hfill\mbox{\small \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}\quad \Go{lie-tg-III-de-S-749}{DE~749}\enspace \Go{lie-tg-III-en-S-749}{EN~749}}\par\nobreak\smallskip\noindent \textup{*)}\enspace Historical notes are attached to the text by reference symbols such as the asterisk. They furnish bibliographical and other information, for example Lie's earlier publications on p.~6 and the historical remark about Gauss on p.~749.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-30}{}{\sffamily\bfseries\color{Ink}English typography}\hfill\mbox{\small \Go{lie-tg-III-de-S-160}{DE~160}\enspace \Go{lie-tg-III-en-S-160}{EN~160}\quad \Go{lie-tg-III-de-S-459}{DE~459}\enspace \Go{lie-tg-III-en-S-459}{EN~459}}\par\nobreak\smallskip\noindent \textit{centre, behaviour}\enspace English prose uses Oxford spelling. A spaced long dash sets off parenthetic interruptions, as on p.~160.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-31}{}{\sffamily\bfseries\color{Ink}Grade of characteristic functions}\hfill\mbox{\small \Go{lie-tg-III-de-S-513}{DE~513}\enspace \Go{lie-tg-III-en-S-513}{EN~513}}\par\nobreak\smallskip\noindent $z^2,\ \lambda_2(x,y)z,\ \lambda_4(x,y)$\enspace The calculation on p.~513 uses the grade defined in Vol.~II, pp.~525--526. Each $x,y$ contributes weight one and $z$ weight two. The three terms shown have grade four, while $z^2$ has ordinary degree two. The grade of a series is that of its lowest nonzero part.\par
\par\addvspace{9pt}\Needspace{5\baselineskip}\noindent\hypertarget{lie-III-sign-32}{}{\sffamily\bfseries\color{Ink}Products of complex quantities}\hfill\mbox{\small \Go{lie-tg-III-de-S-749}{DE~749}\enspace \Go{lie-tg-III-en-S-749}{EN~749}}\par\nobreak\smallskip\noindent $(uv)w,\quad u(vw)$\enspace In the discussion of systems of complex quantities, juxtaposition denotes their bilinear multiplication. Parentheses then specify its order of application. Equations~(87) and (88) distinguish the commutative law from the two identities defining compositions of infinitesimal groups.\par
\par\Needspace{14\baselineskip}\bigskip\Book{lie-III-terms}{0}{German--English glossary}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME III}{German--English glossary}
The German terms follow Lie's spelling. The English column gives the translation in this volume, allowing for inflection and local usage. Page links lead to the relevant printed folio. A reference introduced by \emph{Compare} illustrates the meaning or construction. The choice of English words in such cases is editorial. See \Go{lie-III-sources}{Sources and readings} for the editions cited.\par\medskip
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-A}{1}{A}{\large\bfseries\color{Ochre}A}\par\nobreak
\TermLine{lie-III-term-333}{Abbildung (abbilden)}{mapping; representation (map; represent)}{\small \Go{lie-tg-III-de-S-139}{DE~139}\enspace \Go{lie-tg-III-en-S-139}{EN~139}}{Mapping is used for the operation assigning corresponding points. Representation is also used for a geometric model of the object.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{} 60, p. 242. Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-166}{Abschnitt}{volume}{\small \Go{lie-tg-III-de-S-I}{DE~I}\enspace \Go{lie-tg-III-en-S-I}{EN~I}}{Here an Abschnitt is one of the work's three volumes; an Abtheilung is a subdivision within a volume.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}81.}}
\TermLine{lie-III-term-222}{Abstandsfunction}{distance function}{\small \Go{lie-tg-III-de-S-487}{DE~487}\enspace \Go{lie-tg-III-en-S-487}{EN~487}}{A function of two finitely separated points representing distance; in Lie's setting a two-point invariant where such a function exists.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}47, p. 192.}}
\TermLine{lie-III-term-235}{Abtheilung}{Part}{\small \Go{lie-tg-III-de-S-V}{DE~V}\enspace \Go{lie-tg-III-en-S-V}{EN~V}}{The principal subdivisions within each volume are called Parts.\enspace {\color{Ink}\itshape Forsyth, Part IV, title page.}}
\TermLine{lie-III-term-313}{abwickelbare Fläche}{developable surface}{\small \Go{lie-tg-III-de-S-191}{DE~191}\enspace \Go{lie-tg-III-en-S-191}{EN~191}}{{\color{Ink}\itshape Forsyth, vol. V, \S{} 93, p. 227.}}
\TermLine{lie-III-term-126}{adjungirte Gruppe}{adjoint group}{\small \Go{lie-tg-III-de-S-13}{DE~13}\enspace \Go{lie-tg-III-en-S-13}{EN~13}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, introduction.}}
\TermLine{lie-III-term-139}{Aehnlichkeit}{similarity}{\small \Go{lie-tg-III-de-S-XIX}{DE~XIX}\enspace \Go{lie-tg-III-en-S-XIX}{EN~XIX}}{The relation between groups arising from a change of variables. Distinct from the geometric similitude.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 19, introduction.}}
\TermLine{lie-III-term-93}{Aehnlichkeitstransformation}{similitude}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{A geometric similarity transformation. Distinct from the similarity of transformation groups.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}136.}}
\TermLine{lie-III-term-138}{ähnlich (von Gruppen)}{similar}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{Groups related by a change of variables, in the sense specified for the relevant class of transformations.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 19, introduction.}}
\TermLine{lie-III-term-265}{algebraische Operationen}{algebraic operations}{\small \Go{lie-tg-III-de-S-624}{DE~624}\enspace \Go{lie-tg-III-en-S-624}{EN~624}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{} 56.}}
\TermLine{lie-III-term-160}{allgemeine lineare Gruppe}{general linear group}{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}}{In Lie's terminology the full affine group, including translations. The general linear homogeneous group is what is now called GL(n).\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}135.}}
\TermLine{lie-III-term-271}{allgemeine Lösung; allgemeinste Lösung}{general solution; most general solution}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{Distinct from the specially normalized fundamental solutions described as Hauptlösungen.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 10, \S{} 48.}}
\TermLine{lie-III-term-157}{allgemeine projective Gruppe}{general projective group}{\small \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}}{The full group of projective transformations in the specified dimension.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 12, \S{}55.}}
\TermLine{lie-III-term-29}{analytisch}{analytic}{\small \Go{lie-tg-III-de-S-IX}{DE~IX}\enspace \Go{lie-tg-III-en-S-IX}{EN~IX}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-379}{Anfangsbedingungen}{initial conditions}{\small \Go{lie-tg-III-de-S-350}{DE~350}\enspace \Go{lie-tg-III-en-S-350}{EN~350}}{{\color{Ink}\itshape Eisenhart, \S{} 8.}}
\TermLine{lie-III-term-245}{Anfangsglieder (einer Reihenentwickelung)}{initial terms}{\small \Go{lie-tg-III-de-S-807}{DE~807}\enspace \Go{lie-tg-III-en-S-807}{EN~807}}{{\color{Ink}\itshape Merker, vol. I, ch. 24, \S{}123.}}
\TermLine{lie-III-term-359}{Anfangslage}{initial position}{\small \Go{lie-tg-III-de-S-462}{DE~462}\enspace \Go{lie-tg-III-en-S-462}{EN~462}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 7, \S{} 36.}}
\TermLine{lie-III-term-374}{äquivalent}{equivalent}{\small \Go{lie-tg-III-de-S-229}{DE~229}\enspace \Go{lie-tg-III-en-S-229}{EN~229}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22.}}
\TermLine{lie-III-term-144}{associatives Gesetz}{associative law}{\small \Go{lie-tg-III-de-S-778}{DE~778}\enspace \Go{lie-tg-III-en-S-778}{EN~778}}{The associativity of the multiplication of a number system or the composition of transformations.\enspace {\color{Ink}\itshape Eisenhart, \S{}4, pp. 14--15. Merker, vol. I, ch. 21, introduction.}}
\TermLine{lie-III-term-156}{asystatisch}{asystatic}{\small \Go{lie-tg-III-de-S-626}{DE~626}\enspace \Go{lie-tg-III-en-S-626}{EN~626}}{A group whose transformations fixing a point in general position do not collectively fix such a manifold through it.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 24, \S{}121.}}
\TermLine{lie-III-term-372}{Aufgabe}{problem}{\small \Go{lie-tg-III-de-S-29}{DE~29}\enspace \Go{lie-tg-III-en-S-29}{EN~29}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22.}}
\TermLine{lie-III-term-260}{Auflösung (auflösen nach)}{resolution; solve for (resolve with respect to)}{\small \Go{lie-tg-III-de-S-79}{DE~79}\enspace \Go{lie-tg-III-en-S-79}{EN~79}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 45.}}
\TermLine{lie-III-term-402}{Aufzählung}{enumeration}{\small \Go{lie-tg-III-de-S-308}{DE~308}\enspace \Go{lie-tg-III-en-S-308}{EN~308}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, \S{} 79.}}
\TermLine{lie-III-term-257}{augenscheinlich}{visibly; evidently}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22.}}
\TermLine{lie-III-term-371}{Ausdruck}{expression}{\small \Go{lie-tg-III-de-S-44}{DE~44}\enspace \Go{lie-tg-III-en-S-44}{EN~44}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22.}}
\TermLine{lie-III-term-264}{ausführbare Operationen}{executable operations}{\small \Go{lie-tg-III-de-S-115}{DE~115}\enspace \Go{lie-tg-III-en-S-115}{EN~115}}{Operations such as algebraic operations and differentiation, as distinguished from solving differential equations by integration.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 22, introduction.}}
\TermLine{lie-III-term-287}{ausgeartet (nicht ausgeartet)}{degenerate; nondegenerate}{\small \Go{lie-tg-III-de-S-21}{DE~21}\enspace \Go{lie-tg-III-en-S-21}{EN~21}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{} 55.}}
\TermLine{lie-III-term-185}{ausgezeichnete Functionen (einer Functionengruppe)}{excellent functions}{\small \Go{lie-tg-III-de-S-817}{DE~817}\enspace \Go{lie-tg-III-en-S-817}{EN~817}}{Functions in involution with every member of their function group, also called singular or distinguished functions in the literature.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}69. Merker, vol. I, ch. 16, \S{}77.}}
\TermLine{lie-III-term-123}{ausgezeichnete infinitesimale Transformation}{excellent infinitesimal transformation}{\small \Go{lie-tg-III-de-S-13}{DE~13}\enspace \Go{lie-tg-III-en-S-13}{EN~13}}{An infinitesimal transformation which commutes with every infinitesimal transformation of the group, that is, a central element of its Lie algebra.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}77.}}
\TermLine{lie-III-term-352}{Axiom (Helmholtzsche Axiome)}{axiom (Helmholtz's axioms)}{\small \Go{lie-tg-III-de-S-XXII}{DE~XXII}\enspace \Go{lie-tg-III-en-S-XXII}{EN~XXII}}{{\color{Ink}\itshape Merker, vol. I, Introduction and ch. 1.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-B}{1}{B}{\large\bfseries\color{Ochre}B}\par\nobreak
\TermLine{lie-III-term-79}{Bahncurve}{integral curve (path-curve)}{\small \Go{lie-tg-III-de-S-86}{DE~86}\enspace \Go{lie-tg-III-en-S-86}{EN~86}}{An orbit curve of a one-term group; also called a path-curve.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29. Cohen, \S{}4.}}
\TermLine{lie-III-term-255}{Bedingung}{condition}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 27.}}
\TermLine{lie-III-term-252}{Begriff}{concept; notion}{\small \Go{lie-tg-III-de-S-89}{DE~89}\enspace \Go{lie-tg-III-en-S-89}{EN~89}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, introduction.}}
\TermLine{lie-III-term-30}{Bereich}{region}{\small \Go{lie-tg-III-de-S-341}{DE~341}\enspace \Go{lie-tg-III-en-S-341}{EN~341}}{A region of the variables or geometric objects under consideration; compare Gebiet.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 21, \S{}104.}}
\TermLine{lie-III-term-119}{berühren}{come into contact / touch}{\small \Go{lie-tg-III-de-S-24}{DE~24}\enspace \Go{lie-tg-III-en-S-24}{EN~24}}{In the geometric sense of sharing a tangent direction or an appropriate contact element.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}28.}}
\TermLine{lie-III-term-118}{Berührungstransformation}{contact transformation}{\small \Go{lie-tg-III-de-S-XV}{DE~XV}\enspace \Go{lie-tg-III-en-S-XV}{EN~XV}}{{\color{Ink}\itshape Merker, vol. I, ch. 23, \S{}119.}}
\TermLine{lie-III-term-256}{Beschaffenheit}{constitution; nature}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{The word concerns the properties or character required of the mathematical object.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 44.}}
\TermLine{lie-III-term-360}{beweglicher Raum; fester Raum}{movable space; fixed space}{\small \Go{lie-tg-III-de-S-448}{DE~448}\enspace \Go{lie-tg-III-en-S-448}{EN~448}}{{\color{Ink}\itshape Compare Campbell, \S{} 26, p. 20.}}
\TermLine{lie-III-term-92}{Bewegung}{movement}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{Used for motions in the relevant geometry, in particular Euclidean movements.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 1.}}
\TermLine{lie-III-term-332}{Bildmannigfaltigkeit; Bildebene}{image manifold; image plane}{\small \Go{lie-tg-III-de-S-25}{DE~25}\enspace \Go{lie-tg-III-en-S-25}{EN~25}}{Image manifold and image plane are the corresponding image objects in their respective geometrical realizations.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 16, \S{} 78. ch. 6, \S{} 29.}}
\TermLine{lie-III-term-99}{Bildpunkt}{image-point}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{A point representing a transformation or an infinitesimal transformation in the relevant parameter space.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}78.}}
\TermLine{lie-III-term-223}{Bogenelement}{arc element (element of arc)}{\small \Go{lie-tg-III-de-S-395}{DE~395}\enspace \Go{lie-tg-III-en-S-395}{EN~395}}{Also called element of arc or line element, denoted ds.\enspace {\color{Ink}\itshape Compare Campbell, \S{}249. Forsyth, vol. V, p. 246.}}
\TermLine{lie-III-term-321}{Brennfläche; Brennfigur}{focal surface; focal figure}{\small \Go{lie-tg-III-de-S-697}{DE~697}\enspace \Go{lie-tg-III-en-S-697}{EN~697}}{The focal locus of a family of lines may consist of a surface, a curve, or a point.\enspace {\color{Ink}\itshape Compare Cayley, Collected Papers, vol. XIII, no. 928, p. 228.}}
\TermLine{lie-III-term-88}{Bündel}{bundle}{\small \Go{lie-tg-III-de-S-191}{DE~191}\enspace \Go{lie-tg-III-en-S-191}{EN~191}}{A family of lines or planes incident with a common point, which may be at infinity.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}140.}}
\TermLine{lie-III-term-317}{Büschel; Ebenenbüschel; ebenes Büschel}{pencil; pencil of planes; plane pencil}{\small \Go{lie-tg-III-de-S-124}{DE~124}\enspace \Go{lie-tg-III-en-S-124}{EN~124}}{Büschel is generally a one-parameter family, whereas Bündel can be two-parameter.\enspace {\color{Ink}\itshape Compare Campbell, \S{} 257, p. 330.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-C}{1}{C}{\large\bfseries\color{Ochre}C}\par\nobreak
\TermLine{lie-III-term-230}{Cayleysche Linienfläche dritter Ordnung}{Cayley's ruled surface of the third order}{\small \Go{lie-tg-III-de-S-196}{DE~196}\enspace \Go{lie-tg-III-en-S-196}{EN~196}}{Cayley's ruled cubic surface.\enspace {\color{Ink}\itshape Eisenhart, \S{}25, Example 5 (p. 85).}}
\TermLine{lie-III-term-66}{Charakteristik (einer linearen partiellen Differentialgleichung)}{characteristic}{\small \Go{lie-tg-III-de-S-817}{DE~817}\enspace \Go{lie-tg-III-en-S-817}{EN~817}}{For a linear first-order partial differential equation, an integral curve of the associated differential operator.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-195}{Charakteristiken (einer nicht linearen partiellen Differentialgleichung erster Ordnung)}{characteristics}{\small \Go{lie-tg-III-de-S-126}{DE~126}\enspace \Go{lie-tg-III-en-S-126}{EN~126}}{The characteristic curves or manifolds associated with a first-order partial differential equation.\enspace {\color{Ink}\itshape Forsyth, vol. V, p. 230. Campbell, \S{}222.}}
\TermLine{lie-III-term-182}{charakteristische Function (einer infinitesimalen Berührungstransformation)}{characteristic function}{\small \Go{lie-tg-III-de-S-80}{DE~80}\enspace \Go{lie-tg-III-en-S-80}{EN~80}}{Function determining an infinitesimal contact transformation; homogeneous versions use a function homogeneous of degree one in the p variables.\enspace {\color{Ink}\itshape Eisenhart, \S{}62.}}
\TermLine{lie-III-term-211}{charakteristische Gleichung (einer r-gliedrigen Gruppe)}{characteristic equation}{\small \Go{lie-tg-III-de-S-772}{DE~772}\enspace \Go{lie-tg-III-en-S-772}{EN~772}}{{\color{Ink}\itshape Eisenhart, \S{}40.}}
\TermLine{lie-III-term-67}{charakteristische Mannigfaltigkeit}{characteristic manifold}{\small \Go{lie-tg-III-de-S-817}{DE~817}\enspace \Go{lie-tg-III-en-S-817}{EN~817}}{The manifolds tangent to the directions of the operators of a complete system.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-24}{Classe / Klasse}{class}{\small \Go{lie-tg-III-de-S-39}{DE~39}\enspace \Go{lie-tg-III-en-S-39}{EN~39}}{Classe is the historical alternative spelling in volume I.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}32.}}
\TermLine{lie-III-term-293}{Classification / Klassification}{classification}{\small \Go{lie-tg-III-de-S-58}{DE~58}\enspace \Go{lie-tg-III-en-S-58}{EN~58}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{} 32.}}
\TermLine{lie-III-term-248}{Coefficient}{coefficient}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 24.}}
\TermLine{lie-III-term-89}{Collineation}{collineation}{\small \Go{lie-tg-III-de-S-129}{DE~129}\enspace \Go{lie-tg-III-en-S-129}{EN~129}}{A projective transformation carrying straight lines to straight lines.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, introduction.}}
\TermLine{lie-III-term-54}{Combination}{combination}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{For infinitesimal transformations, combination can mean forming their bracket.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}26 and ch. 10, \S{}48.}}
\TermLine{lie-III-term-344}{complex (complexe Zahlen, complexe Veränderliche)}{complex}{\small \Go{lie-tg-III-de-S-XXII}{DE~XXII}\enspace \Go{lie-tg-III-en-S-XXII}{EN~XXII}}{{\color{Ink}\itshape Campbell, \S{} 312, pp. 406--407.}}
\TermLine{lie-III-term-227}{conforme Gruppe; Gruppe der reciproken Radien}{conformal group / group of reciprocal radii}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{Reciprocal radii refers to inversion in spheres. The corresponding transformation group is conformal.\enspace {\color{Ink}\itshape Compare Campbell, ch. II, pp. 31--32. \S{}305.}}
\TermLine{lie-III-term-350}{Congruenz; congruent}{congruence; congruent}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Merker, vol. I, ch. 1.}}
\TermLine{lie-III-term-345}{conjugirt (conjugirt imaginär)}{complex conjugate}{\small \Go{lie-tg-III-de-S-381}{DE~381}\enspace \Go{lie-tg-III-en-S-381}{EN~381}}{Complex conjugation is distinct from conjugacy of subgroups.\enspace {\color{Ink}\itshape Cohen, \S{} 25, p. 79.}}
\TermLine{lie-III-term-232}{Connexcoordinaten}{connex coordinates}{\small \Go{lie-tg-III-de-S-530}{DE~530}\enspace \Go{lie-tg-III-en-S-530}{EN~530}}{Coordinates for Clebsch's connex construction.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 6 introduction.}}
\TermLine{lie-III-term-247}{Constante}{constant}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-361}{continuirliche Bewegung}{continuous movement}{\small \Go{lie-tg-III-de-S-448}{DE~448}\enspace \Go{lie-tg-III-en-S-448}{EN~448}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 1.}}
\TermLine{lie-III-term-391}{convergent (convergente Potenzreihe)}{convergent (convergent power series)}{\small \Go{lie-tg-III-de-S-794}{DE~794}\enspace \Go{lie-tg-III-en-S-794}{EN~794}}{{\color{Ink}\itshape Merker, vol. I, ch. 1.}}
\TermLine{lie-III-term-74}{Coordinatenanfang}{origin of coordinates}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}79.}}
\TermLine{lie-III-term-291}{Coordinatensystem}{system of coordinates; coordinate system}{\small \Go{lie-tg-III-de-S-21}{DE~21}\enspace \Go{lie-tg-III-en-S-21}{EN~21}}{{\color{Ink}\itshape Merker, vol. I, ch. 21, \S{} 104.}}
\TermLine{lie-III-term-324}{Coordinatentetraeder; Tetraeder}{coordinate tetrahedron; tetrahedron}{\small \Go{lie-tg-III-de-S-184}{DE~184}\enspace \Go{lie-tg-III-en-S-184}{EN~184}}{The four coordinate planes in projective three-space define its faces.\enspace {\color{Ink}\itshape Compare Campbell, \S{}\S{} 211--212, pp. 268--269.}}
\TermLine{lie-III-term-341}{Covariante}{covariant}{\small \Go{lie-tg-III-de-S-755}{DE~755}\enspace \Go{lie-tg-III-en-S-755}{EN~755}}{{\color{Ink}\itshape Campbell, \S{} 98, p. 119.}}
\TermLine{lie-III-term-297}{Curve}{curve}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{{\color{Ink}\itshape Merker, vol. I, ch. 14, \S{} 65.}}
\TermLine{lie-III-term-319}{Curvenschaar; Flächenschaar}{family of curves; family of surfaces}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{{\color{Ink}\itshape Campbell, \S{} 239, p. 302 and \S{} 106, p. 134.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-D}{1}{D}{\large\bfseries\color{Ochre}D}\par\nobreak
\TermLine{lie-III-term-383}{darstellen (Darstellung)}{represent (representation)}{\small \Go{lie-tg-III-de-S-15}{DE~15}\enspace \Go{lie-tg-III-en-S-15}{EN~15}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-147}{Definitionsgleichungen}{defining equations}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 11, \S{}49.}}
\TermLine{lie-III-term-349}{Dehnung (ohne Dehnung bewegen)}{stretching (move without stretching)}{\small \Go{lie-tg-III-de-S-355}{DE~355}\enspace \Go{lie-tg-III-en-S-355}{EN~355}}{{\color{Ink}\itshape Compare Campbell, \S{} 255, pp. 326--327.}}
\TermLine{lie-III-term-208}{derivirte Gruppe (abgeleitete Gruppe)}{derived group}{\small \Go{lie-tg-III-de-S-678}{DE~678}\enspace \Go{lie-tg-III-en-S-678}{EN~678}}{Lie's derived group corresponds infinitesimally to the derived Lie algebra.\enspace {\color{Ink}\itshape Eisenhart, \S{}35.}}
\TermLine{lie-III-term-43}{Determinante}{determinant}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-273}{Differentialausdruck}{differential expression}{\small \Go{lie-tg-III-de-S-314}{DE~314}\enspace \Go{lie-tg-III-en-S-314}{EN~314}}{{\color{Ink}\itshape Merker, vol. I, ch. 25, \S{} 128.}}
\TermLine{lie-III-term-111}{Differentialinvariante}{differential invariant}{\small \Go{lie-tg-III-de-S-XVII}{DE~XVII}\enspace \Go{lie-tg-III-en-S-XVII}{EN~XVII}}{{\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}131.}}
\TermLine{lie-III-term-45}{Differentialquotient}{differential quotient}{\small \Go{lie-tg-III-de-S-IX}{DE~IX}\enspace \Go{lie-tg-III-en-S-IX}{EN~IX}}{A derivative, ordinary or partial as specified.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-375}{Dimension; Dimensionenzahl}{dimension; number of dimensions}{\small \Go{lie-tg-III-de-S-785}{DE~785}\enspace \Go{lie-tg-III-en-S-785}{EN~785}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{} 36.}}
\TermLine{lie-III-term-8}{discontinuirliche Gruppe}{discontinuous group}{\small \Go{lie-tg-III-de-S-III}{DE~III}\enspace \Go{lie-tg-III-en-S-III}{EN~III}}{The historical counterpart of discrete groups.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 18, \S{}86.}}
\TermLine{lie-III-term-288}{discret}{discrete}{\small \Go{lie-tg-III-de-S-115}{DE~115}\enspace \Go{lie-tg-III-en-S-115}{EN~115}}{{\color{Ink}\itshape Merker, vol. I, ch. 14, \S{} 63.}}
\TermLine{lie-III-term-393}{doppeltzählend}{counted twice (double)}{\small \Go{lie-tg-III-de-S-68}{DE~68}\enspace \Go{lie-tg-III-en-S-68}{EN~68}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 23, \S{} 118.}}
\TermLine{lie-III-term-95}{dualistisch}{dualistic}{\small \Go{lie-tg-III-de-S-77}{DE~77}\enspace \Go{lie-tg-III-en-S-77}{EN~77}}{Of a group or transformation obtained by projective duality.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 23, \S{}119.}}
\TermLine{lie-III-term-94}{Dualität}{duality}{\small \Go{lie-tg-III-de-S-XV}{DE~XV}\enspace \Go{lie-tg-III-en-S-XV}{EN~XV}}{{\color{Ink}\itshape Merker, vol. I, ch. 23, \S{}119.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-E}{1}{E}{\large\bfseries\color{Ochre}E}\par\nobreak
\TermLine{lie-III-term-295}{Ebene}{plane}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{} 55.}}
\TermLine{lie-III-term-82}{ebene Mannigfaltigkeit}{plane manifold}{\small \Go{lie-tg-III-de-S-251}{DE~251}\enspace \Go{lie-tg-III-en-S-251}{EN~251}}{A linear or affine plane of the indicated dimension.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 27, \S{}145.}}
\TermLine{lie-III-term-307}{Ebenencoordinaten; Liniencoordinaten}{plane coordinates; line coordinates}{\small \Go{lie-tg-III-de-S-718}{DE~718}\enspace \Go{lie-tg-III-en-S-718}{EN~718}}{{\color{Ink}\itshape Campbell, \S{} 152, p. 194 and \S{} 204, p. 263.}}
\TermLine{lie-III-term-34}{eindeutig}{unique(ly); uniquely invertible / reversible}{\small \Go{lie-tg-III-de-S-145}{DE~145}\enspace \Go{lie-tg-III-en-S-145}{EN~145}}{Uniquely determined in the context of equations; eindeutig umkehrbar is translated uniquely invertible or uniquely reversible. When used of functions, the related sense is single-valued.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}129. ch. 21, \S{}103. ch. 3.}}
\TermLine{lie-III-term-395}{eindeutig bestimmt}{uniquely determined}{\small \Go{lie-tg-III-de-S-296}{DE~296}\enspace \Go{lie-tg-III-en-S-296}{EN~296}}{Used for quantities determined in exactly one way. Single-valuedness is a separate sense of eindeutig.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25.}}
\TermLine{lie-III-term-124}{einfache Gruppe}{simple group}{\small \Go{lie-tg-III-de-S-363}{DE~363}\enspace \Go{lie-tg-III-en-S-363}{EN~363}}{A group with no proper nontrivial invariant subgroup in the sense used here. The real case is interpreted in the real category.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}74.}}
\TermLine{lie-III-term-151}{einfach transitiv}{simply transitive}{\small \Go{lie-tg-III-de-S-233}{DE~233}\enspace \Go{lie-tg-III-en-S-233}{EN~233}}{A transitive action in which one transformation carries a given point to another, within the setting considered by the author.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}58.}}
\TermLine{lie-III-term-377}{Einführung neuer Veränderlicher}{introduction of new variables}{\small \Go{lie-tg-III-de-S-419}{DE~419}\enspace \Go{lie-tg-III-en-S-419}{EN~419}}{{\color{Ink}\itshape Campbell, \S{} 70, p. 85.}}
\TermLine{lie-III-term-10}{eingliedrige Gruppe}{one-term group}{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}}{A one-parameter group.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-102}{Eintheilung}{division}{\small \Go{lie-tg-III-de-S-58}{DE~58}\enspace \Go{lie-tg-III-en-S-58}{EN~58}}{Classification into categories when their grouping is at issue.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}59.}}
\TermLine{lie-III-term-172}{Elementcoordinaten (homogene Elementcoordinaten)}{element coordinates (homogeneous element coordinates)}{\small \Go{lie-tg-III-de-S-699}{DE~699}\enspace \Go{lie-tg-III-en-S-699}{EN~699}}{Coordinates determining a contact element, with homogeneous coordinates used where appropriate.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 6 introduction and ch. 25, \S{}127.}}
\TermLine{lie-III-term-171}{Element (des $R_{n+1}$, des Raumes)}{element}{\small \Go{lie-tg-III-de-S-338}{DE~338}\enspace \Go{lie-tg-III-en-S-338}{EN~338}}{In the context of contact transformations, a point and an incident hyperplane; in the plane the hyperplane is a line.\enspace {\color{Ink}\itshape Campbell, \S{}152.}}
\TermLine{lie-III-term-173}{Elementmannigfaltigkeit (Element-$M_q$)}{element manifold (element-$M_q$)}{\small \Go{lie-tg-III-de-S-92}{DE~92}\enspace \Go{lie-tg-III-en-S-92}{EN~92}}{A manifold of contact elements satisfying the appropriate contact condition. Lie also writes Element-$M_q$ for a q-dimensional element manifold.\enspace {\color{Ink}\itshape Campbell, \S{}193.}}
\TermLine{lie-III-term-175}{Elementstreifen}{element strip}{\small \Go{lie-tg-III-de-S-819}{DE~819}\enspace \Go{lie-tg-III-en-S-819}{EN~819}}{A one-dimensional manifold of elements joined by the contact condition. These references use related constructions.\enspace {\color{Ink}\itshape Compare Cohen, \S{}48. Campbell, \S{}222.}}
\TermLine{lie-III-term-261}{Elimination}{elimination}{\small \Go{lie-tg-III-de-S-545}{DE~545}\enspace \Go{lie-tg-III-en-S-545}{EN~545}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22.}}
\TermLine{lie-III-term-6}{endliche continuirliche Gruppe}{finite continuous group}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{Finite refers to a finite number of essential parameters.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}39.}}
\TermLine{lie-III-term-16}{endliche Gleichungen (einer Gruppe)}{finite equations (of a group)}{\small \Go{lie-tg-III-de-S-5}{DE~5}\enspace \Go{lie-tg-III-en-S-5}{EN~5}}{The equations giving transformations with finite parameter values.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}43.}}
\TermLine{lie-III-term-15}{endliche Transformation}{finite transformation}{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-351}{Entfernung; endlich entfernte Punkte}{distance; points at finite distance}{\small \Go{lie-tg-III-de-S-410}{DE~410}\enspace \Go{lie-tg-III-en-S-410}{EN~410}}{{\color{Ink}\itshape Eisenhart, \S{} 47.}}
\TermLine{lie-III-term-376}{Entwickelungen}{developments}{\small \Go{lie-tg-III-de-S-17}{DE~17}\enspace \Go{lie-tg-III-en-S-17}{EN~17}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, introductory paragraph.}}
\TermLine{lie-III-term-259}{Erledigung (erledigen)}{settlement; settle}{\small \Go{lie-tg-III-de-S-29}{DE~29}\enspace \Go{lie-tg-III-en-S-29}{EN~29}}{Of a mathematical question or problem.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 7, \S{} 31.}}
\TermLine{lie-III-term-396}{erweitern}{prolong}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{{\color{Ink}\itshape Merker, vol. I, ch. 25, introductory paragraphs.}}
\TermLine{lie-III-term-201}{erweiterte Punkttransformation}{prolonged point transformation}{\small \Go{lie-tg-III-de-S-513}{DE~513}\enspace \Go{lie-tg-III-en-S-513}{EN~513}}{The transformation induced on contact elements by a transformation of points.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 25, \S{}127. Campbell, \S{}233.}}
\TermLine{lie-III-term-113}{erweiterte Transformation / erweiterte Gruppe}{prolonged transformation / prolonged group}{\small \Go{lie-tg-III-de-S-31}{DE~31}\enspace \Go{lie-tg-III-en-S-31}{EN~31}}{The induced transformations or group acting on the extended space of elements or derivatives.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}127.}}
\TermLine{lie-III-term-112}{Erweiterung}{prolongation}{\small \Go{lie-tg-III-de-S-62}{DE~62}\enspace \Go{lie-tg-III-en-S-62}{EN~62}}{The induced transformation of elements or derivative coordinates associated with the original transformation.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, introduction.}}
\TermLine{lie-III-term-263}{erzeugen}{generate}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 40.}}
\TermLine{lie-III-term-87}{Erzeugende}{generatrix (pl. generatrices)}{\small \Go{lie-tg-III-de-S-23}{DE~23}\enspace \Go{lie-tg-III-en-S-23}{EN~23}}{{\color{Ink}\itshape Merker, vol. I, ch. 14, \S{}65.}}
\TermLine{lie-III-term-226}{Euklidische Bewegungen / nichteuklidische Bewegungen}{Euclidean movements / non-Euclidean movements}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{Also called Euclidean and non-Euclidean motions.\enspace {\color{Ink}\itshape Campbell, \S{}\S{}255, 305.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-F}{1}{F}{\large\bfseries\color{Ochre}F}\par\nobreak
\TermLine{lie-III-term-286}{festhalten; festgehaltener Punkt}{keep fixed; fix; fixed point}{\small \Go{lie-tg-III-de-S-135}{DE~135}\enspace \Go{lie-tg-III-en-S-135}{EN~135}}{{\color{Ink}\itshape Merker, vol. I, ch. 22, \S{} 107.}}
\TermLine{lie-III-term-234}{Festhaltung (eines Punktes)}{fixing (of a point)}{\small \Go{lie-tg-III-de-S-746}{DE~746}\enspace \Go{lie-tg-III-en-S-746}{EN~746}}{Restricting to transformations that leave the specified point fixed.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 20, \S{}98.}}
\TermLine{lie-III-term-80}{Figur}{figure}{\small \Go{lie-tg-III-de-S-85}{DE~85}\enspace \Go{lie-tg-III-en-S-85}{EN~85}}{A geometric configuration of points or other manifolds.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 23, \S{}115.}}
\TermLine{lie-III-term-298}{Fläche}{surface}{\small \Go{lie-tg-III-de-S-20}{DE~20}\enspace \Go{lie-tg-III-en-S-20}{EN~20}}{{\color{Ink}\itshape Merker, vol. I, ch. 14, \S{} 65.}}
\TermLine{lie-III-term-115}{Flächenelement}{surface element}{\small \Go{lie-tg-III-de-S-126}{DE~126}\enspace \Go{lie-tg-III-en-S-126}{EN~126}}{A point of space together with a plane through it.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}129.}}
\TermLine{lie-III-term-86}{Fläche zweiten Grades}{surface of second degree}{\small \Go{lie-tg-III-de-S-XII}{DE~XII}\enspace \Go{lie-tg-III-en-S-XII}{EN~XII}}{A quadric surface.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 14, \S{}65.}}
\TermLine{lie-III-term-373}{Forderung}{requirement}{\small \Go{lie-tg-III-de-S-35}{DE~35}\enspace \Go{lie-tg-III-en-S-35}{EN~35}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{} 30.}}
\TermLine{lie-III-term-262}{Fortschaffung / Wegschaffung (fortschaffen)}{removal; remove; elimination}{\small \Go{lie-tg-III-de-S-46}{DE~46}\enspace \Go{lie-tg-III-en-S-46}{EN~46}}{Lie also uses Elimination in the same mathematical sense.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 10, \S{} 47.}}
\TermLine{lie-III-term-78}{Fortschreitungsrichtung}{direction of progress}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{The direction assigned to a point by the infinitesimal transformation or differential system.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}28.}}
\TermLine{lie-III-term-217}{freie Beweglichkeit}{free mobility}{\small \Go{lie-tg-III-de-S-439}{DE~439}\enspace \Go{lie-tg-III-en-S-439}{EN~439}}{Freedom of rigid movement under the stated geometric assumptions.\enspace {\color{Ink}\itshape Compare Campbell, \S{}\S{}247--249.}}
\TermLine{lie-III-term-249}{Function}{function}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-184}{Functionengruppe}{function group}{\small \Go{lie-tg-III-de-S-599}{DE~599}\enspace \Go{lie-tg-III-en-S-599}{EN~599}}{A family of functions closed under the appropriate Poisson bracket.\enspace {\color{Ink}\itshape Eisenhart, \S{}69.}}
\TermLine{lie-III-term-329}{Functionensystem}{system of functions (function system)}{\small \Go{lie-tg-III-de-S-606}{DE~606}\enspace \Go{lie-tg-III-en-S-606}{EN~606}}{{\color{Ink}\itshape Campbell, \S{} 153, p. 198.}}
\TermLine{lie-III-term-168}{Fundamentalsatz / Hauptsatz}{fundamental theorem / main theorem}{\small \Go{lie-tg-III-de-S-546}{DE~546}\enspace \Go{lie-tg-III-en-S-546}{EN~546}}{Fundamentalsatz is fundamental theorem. Hauptsatz is main theorem, especially Lie's second fundamental theorem.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}81.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-G}{1}{G}{\large\bfseries\color{Ochre}G}\par\nobreak
\TermLine{lie-III-term-41}{ganze rationale Function}{entire rational function (polynomial)}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{A polynomial, as distinguished from a rational function with a nontrivial denominator.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 11, \S{}52.}}
\TermLine{lie-III-term-136}{Gattung}{kind}{\small \Go{lie-tg-III-de-S-749}{DE~749}\enspace \Go{lie-tg-III-en-S-749}{EN~749}}{A class of mathematical objects, sometimes a family of number systems.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 22, \S{}107.}}
\TermLine{lie-III-term-31}{Gebiet}{domain}{\small \Go{lie-tg-III-de-S-263}{DE~263}\enspace \Go{lie-tg-III-en-S-263}{EN~263}}{Theilgebiet is translated subdomain. In a subject-area sense Gebiet is translated field; in some geometric contexts it is region.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}58.}}
\TermLine{lie-III-term-270}{gemeinsame Lösung}{joint solution; common solution}{\small \Go{lie-tg-III-de-S-63}{DE~63}\enspace \Go{lie-tg-III-en-S-63}{EN~63}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22 and ch. 13, \S{} 58.}}
\TermLine{lie-III-term-296}{Gerade (gerade Linie)}{straight line}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, \S{} 78.}}
\TermLine{lie-III-term-318}{Geradenbündel; Geradenschaar}{bundle of straight lines; family of straight lines}{\small \Go{lie-tg-III-de-S-191}{DE~191}\enspace \Go{lie-tg-III-en-S-191}{EN~191}}{A bundle can be the set of lines through one point, including a point at infinity.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 26, \S{} 140 and ch. 8, \S{} 37.}}
\TermLine{lie-III-term-370}{Gestalt / Form (die Form erhalten)}{form (receive the form)}{\small \Go{lie-tg-III-de-S-XI}{DE~XI}\enspace \Go{lie-tg-III-en-S-XI}{EN~XI}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-104}{gestatten}{admit}{\small \Go{lie-tg-III-de-S-V}{DE~V}\enspace \Go{lie-tg-III-en-S-V}{EN~V}}{An equation or manifold admits a transformation if it is invariant under it. The verb may also bear its ordinary English senses.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-272}{gewöhnliche Differentialgleichung}{ordinary differential equation}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, introduction.}}
\TermLine{lie-III-term-314}{gewundene Curve (Raumcurve)}{twisted curve; space curve}{\small \Go{lie-tg-III-de-S-180}{DE~180}\enspace \Go{lie-tg-III-en-S-180}{EN~180}}{A twisted curve is a nonplanar curve. A Raumcurve is a space curve.\enspace {\color{Ink}\itshape Cayley, Collected Papers, vol. XI, no. 785, p. 490. Campbell, \S{} 212, p. 270.}}
\TermLine{lie-III-term-122}{gleichberechtigt}{conjugate / on an equal footing}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{Conjugate when groups or transformations are related by a transformation of the given group. In other contexts the ordinary phrase on an equal footing is used.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}78.}}
\TermLine{lie-III-term-369}{Gleichung}{equation}{\small \Go{lie-tg-III-de-S-XVI}{DE~XVI}\enspace \Go{lie-tg-III-en-S-XVI}{EN~XVI}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-52}{Gleichungensystem}{system of equations}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-128}{gleichzusammengesetzt}{equally composed}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{Groups with the same composition; for infinitesimal groups this means isomorphic Lie algebras.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}80.}}
\TermLine{lie-III-term-243}{Glied (einer Reihe, einer Gruppe von Gliedern)}{term}{\small \Go{lie-tg-III-de-S-35}{DE~35}\enspace \Go{lie-tg-III-en-S-35}{EN~35}}{The term of a series expansion or, in a different compound usage, a group parameter.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 8, \S{}37.}}
\TermLine{lie-III-term-11}{Gliederzahl}{number of terms}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{The number of independent members, whether parameters, functions or equations, according to context.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}75.}}
\TermLine{lie-III-term-246}{Grösse}{quantity}{\small \Go{lie-tg-III-de-S-291}{DE~291}\enspace \Go{lie-tg-III-en-S-291}{EN~291}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}23.}}
\TermLine{lie-III-term-364}{Grössenbegriff; mehrfach ausgedehnte Grösse}{concept of magnitude; multiply extended magnitude}{\small \Go{lie-tg-III-de-S-X}{DE~X}\enspace \Go{lie-tg-III-en-S-X}{EN~X}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 3. Eisenhart, \S{} 47.}}
\TermLine{lie-III-term-280}{grösste Untergruppe}{largest subgroup}{\small \Go{lie-tg-III-de-S-93}{DE~93}\enspace \Go{lie-tg-III-en-S-93}{EN~93}}{The subgroup is largest subject to the particular requirement stated.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 20, \S{} 96.}}
\TermLine{lie-III-term-354}{Grundlagen der Geometrie}{foundations of geometry}{\small \Go{lie-tg-III-de-S-XII}{DE~XII}\enspace \Go{lie-tg-III-en-S-XII}{EN~XII}}{{\color{Ink}\itshape Compare Merker, vol. I, Introduction. Eisenhart, \S{} 47.}}
\TermLine{lie-III-term-4}{Gruppe}{group}{\small \Go{lie-tg-III-de-S-III}{DE~III}\enspace \Go{lie-tg-III-en-S-III}{EN~III}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-340}{Gruppenbegriff}{concept of group}{\small \Go{lie-tg-III-de-S-XIX}{DE~XIX}\enspace \Go{lie-tg-III-en-S-XIX}{EN~XIX}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 3, Concept of Local Transformation Group.}}
\TermLine{lie-III-term-5}{Gruppeneigenschaft}{group property}{\small \Go{lie-tg-III-de-S-362}{DE~362}\enspace \Go{lie-tg-III-en-S-362}{EN~362}}{The property that the transformations form a group under composition.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 18, \S{}87.}}
\TermLine{lie-III-term-339}{gruppentheoretisch}{group-theoretic}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Merker, vol. I, ch. 3.}}
\TermLine{lie-III-term-214}{Gruppentheorie}{group theory (theory of groups)}{\small \Go{lie-tg-III-de-S-VII}{DE~VII}\enspace \Go{lie-tg-III-en-S-VII}{EN~VII}}{{\color{Ink}\itshape Merker, vol. I, ch. 1.}}
\TermLine{lie-III-term-282}{Gruppentypus (Gruppentypen)}{group type; type of groups}{\small \Go{lie-tg-III-de-S-36}{DE~36}\enspace \Go{lie-tg-III-en-S-36}{EN~36}}{{\color{Ink}\itshape Merker, vol. I, ch. 22, \S{} 107.}}
\TermLine{lie-III-term-207}{Gruppe von Berührungstransformationen / Berührungstransformationsgruppe}{group of contact transformations / contact transformation group}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Eisenhart, \S{}62. Cohen, \S{}50.}}
\TermLine{lie-III-term-25}{Gruppe von Operationen / Operationsgruppe}{group of operations}{\small \Go{lie-tg-III-de-S-671}{DE~671}\enspace \Go{lie-tg-III-en-S-671}{EN~671}}{A group considered through its law of composition, independently of a particular geometric representation.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 3, Changes of Coordinates and of Parameters.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-H}{1}{H}{\large\bfseries\color{Ochre}H}\par\nobreak
\TermLine{lie-III-term-59}{Hauptlösungen}{general solutions (relative to a prescribed initial locus)}{\small \Go{lie-tg-III-de-S-586}{DE~586}\enspace \Go{lie-tg-III-en-S-586}{EN~586}}{Solutions normalized by prescribed initial values on a specified coordinate locus. Here general solutions has this specialized historical sense.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-202}{Haupttangentencurven}{asymptotic curves}{\small \Go{lie-tg-III-de-S-192}{DE~192}\enspace \Go{lie-tg-III-en-S-192}{EN~192}}{Also called asymptotic lines or principal tangent curves.\enspace {\color{Ink}\itshape Compare Forsyth, vol. V, \S{}100, p. 244.}}
\TermLine{lie-III-term-213}{höhere complexe Zahlen}{higher complex numbers}{\small \Go{lie-tg-III-de-S-747}{DE~747}\enspace \Go{lie-tg-III-en-S-747}{EN~747}}{Also called hypercomplex numbers in this historical algebraic sense.\enspace {\color{Ink}\itshape Campbell, ch. XXV.}}
\TermLine{lie-III-term-131}{holoedrisch isomorph}{holoedrically isomorphic}{\small \Go{lie-tg-III-de-S-110}{DE~110}\enspace \Go{lie-tg-III-en-S-110}{EN~110}}{A bijective correspondence of groups preserving their composition.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}80.}}
\TermLine{lie-III-term-289}{homogen}{homogeneous}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Merker, vol. I, ch. 11, \S{} 49.}}
\TermLine{lie-III-term-180}{homogene Berührungstransformation}{homogeneous contact transformation}{\small \Go{lie-tg-III-de-S-79}{DE~79}\enspace \Go{lie-tg-III-en-S-79}{EN~79}}{In homogeneous coordinates the homogeneous contact transformation preserves the canonical differential form.\enspace {\color{Ink}\itshape Eisenhart, \S{}59.}}
\TermLine{lie-III-term-290}{homogene Coordinaten}{homogeneous coordinates}{\small \Go{lie-tg-III-de-S-12}{DE~12}\enspace \Go{lie-tg-III-en-S-12}{EN~12}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, \S{} 79.}}
\TermLine{lie-III-term-187}{homogene Functionengruppe}{homogeneous function group}{\small \Go{lie-tg-III-de-S-720}{DE~720}\enspace \Go{lie-tg-III-en-S-720}{EN~720}}{{\color{Ink}\itshape Eisenhart, \S{}70.}}
\TermLine{lie-III-term-275}{Hülfsveränderliche}{auxiliary variable}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{{\color{Ink}\itshape Merker, vol. I, ch. 25, introduction.}}
\TermLine{lie-III-term-355}{Hypothesen (Riemanns)}{hypotheses}{\small \Go{lie-tg-III-de-S-XI}{DE~XI}\enspace \Go{lie-tg-III-en-S-XI}{EN~XI}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 40.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-I}{1}{I}{\large\bfseries\color{Ochre}I}\par\nobreak
\TermLine{lie-III-term-17}{identische Transformation}{identity transformation}{\small \Go{lie-tg-III-de-S-37}{DE~37}\enspace \Go{lie-tg-III-en-S-37}{EN~37}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}39.}}
\TermLine{lie-III-term-241}{identisch (verschwinden)}{identically (vanish)}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}\S{}21--23.}}
\TermLine{lie-III-term-242}{Identität}{identity}{\small \Go{lie-tg-III-de-S-41}{DE~41}\enspace \Go{lie-tg-III-en-S-41}{EN~41}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}23.}}
\TermLine{lie-III-term-343}{imaginär}{imaginary}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Cohen, \S{} 1, p. 5.}}
\TermLine{lie-III-term-154}{imprimitiv}{imprimitive}{\small \Go{lie-tg-III-de-S-363}{DE~363}\enspace \Go{lie-tg-III-en-S-363}{EN~363}}{The action admits a nontrivial invariant decomposition of its space.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}60.}}
\TermLine{lie-III-term-22}{Inbegriff}{totality}{\small \Go{lie-tg-III-de-S-32}{DE~32}\enspace \Go{lie-tg-III-en-S-32}{EN~32}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-28}{Individuum (pl. Individuen)}{individual}{\small \Go{lie-tg-III-de-S-672}{DE~672}\enspace \Go{lie-tg-III-en-S-672}{EN~672}}{A single member of the family under consideration.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}78.}}
\TermLine{lie-III-term-181}{infinitesimale Berührungstransformation}{infinitesimal contact transformation}{\small \Go{lie-tg-III-de-S-XVI}{DE~XVI}\enspace \Go{lie-tg-III-en-S-XVI}{EN~XVI}}{{\color{Ink}\itshape Cohen, \S{}50.}}
\TermLine{lie-III-term-14}{infinitesimale Transformation}{infinitesimal transformation}{\small \Go{lie-tg-III-de-S-XII}{DE~XII}\enspace \Go{lie-tg-III-en-S-XII}{EN~XII}}{The operator Xf is the symbol of the infinitesimal transformation, represented by a vector field in modern notation.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-292}{infinitesimale Translation}{infinitesimal translation}{\small \Go{lie-tg-III-de-S-82}{DE~82}\enspace \Go{lie-tg-III-en-S-82}{EN~82}}{{\color{Ink}\itshape Merker, vol. I, ch. 26, \S{} 135.}}
\TermLine{lie-III-term-279}{in sich überführen}{transfer into itself}{\small \Go{lie-tg-III-de-S-192}{DE~192}\enspace \Go{lie-tg-III-en-S-192}{EN~192}}{A set or structure is preserved under the transformation.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 22, \S{} 108.}}
\TermLine{lie-III-term-274}{Integrabilitätsbedingungen}{integrability conditions}{\small \Go{lie-tg-III-de-S-579}{DE~579}\enspace \Go{lie-tg-III-en-S-579}{EN~579}}{Conditions under which a system of differential equations admits the required integrals.\enspace {\color{Ink}\itshape Forsyth, vol. V, \S{}\S{} 160--161, p. 413.}}
\TermLine{lie-III-term-209}{integrable Gruppe}{integrable group}{\small \Go{lie-tg-III-de-S-679}{DE~679}\enspace \Go{lie-tg-III-en-S-679}{EN~679}}{In this group-theoretic sense the modern term is solvable group.\enspace {\color{Ink}\itshape Eisenhart, \S{}\S{}36, 42.}}
\TermLine{lie-III-term-196}{Integralconoid}{integral conoid}{\small \Go{lie-tg-III-de-S-341}{DE~341}\enspace \Go{lie-tg-III-en-S-341}{EN~341}}{A conoidal integral manifold constructed from a family of characteristics. The elementary integral cone is a related infinitesimal object.\enspace {\color{Ink}\itshape Compare Campbell, \S{}224.}}
\TermLine{lie-III-term-64}{Integralcurve}{integral curve}{\small \Go{lie-tg-III-de-S-133}{DE~133}\enspace \Go{lie-tg-III-en-S-133}{EN~133}}{An integral curve of a differential equation or differential system.\enspace {\color{Ink}\itshape Cohen, \S{}4. Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-388}{Integral (einer Differentialgleichung)}{integral (first integral)}{\small \Go{lie-tg-III-de-S-44}{DE~44}\enspace \Go{lie-tg-III-en-S-44}{EN~44}}{An integral may be a solution or, in the context of a system of differential equations, a first integral.\enspace {\color{Ink}\itshape Eisenhart, \S{} 1.}}
\TermLine{lie-III-term-308}{Integralfläche}{integral surface}{\small \Go{lie-tg-III-de-S-230}{DE~230}\enspace \Go{lie-tg-III-en-S-230}{EN~230}}{{\color{Ink}\itshape Forsyth, vol. V, \S{} 91, p. 222.}}
\TermLine{lie-III-term-65}{Integralfunction}{integral function}{\small \Go{lie-tg-III-de-S-822}{DE~822}\enspace \Go{lie-tg-III-en-S-822}{EN~822}}{A solution constant along the integral curves of the simultaneous system, also called a first integral.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-63}{Integralgleichungen}{integral equations}{\small \Go{lie-tg-III-de-S-607}{DE~607}\enspace \Go{lie-tg-III-en-S-607}{EN~607}}{The integrated equations of a differential system, in the historical sense.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-267}{Integrationsconstante}{integration constant}{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-268}{Integrationsproblem}{problem of integration}{\small \Go{lie-tg-III-de-S-610}{DE~610}\enspace \Go{lie-tg-III-en-S-610}{EN~610}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 23.}}
\TermLine{lie-III-term-269}{Integrationstheorie; Integrationsmethode}{theory of integration; method of integration}{\small \Go{lie-tg-III-de-S-7}{DE~7}\enspace \Go{lie-tg-III-en-S-7}{EN~7}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 28. Forsyth, vol. V, \S{} 44, p. 95.}}
\TermLine{lie-III-term-150}{intransitiv}{intransitive}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{A group whose action is not transitive.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}58.}}
\TermLine{lie-III-term-106}{invariant bleiben}{remain invariant}{\small \Go{lie-tg-III-de-S-IX}{DE~IX}\enspace \Go{lie-tg-III-en-S-IX}{EN~IX}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-107}{Invariante}{invariant}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-110}{invariante Gleichungen / invariantes Gleichungensystem}{invariant equation / invariant system of equations}{\small \Go{lie-tg-III-de-S-63}{DE~63}\enspace \Go{lie-tg-III-en-S-63}{EN~63}}{The equation or its solution set, or the system of equations collectively, is invariant under the group in question.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 12, \S{}55.}}
\TermLine{lie-III-term-108}{Invariante mehrerer Punkte}{invariant of several points}{\small \Go{lie-tg-III-de-S-296}{DE~296}\enspace \Go{lie-tg-III-en-S-296}{EN~296}}{An invariant of the simultaneous action of the group on the indicated points.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 13, \S{}59.}}
\TermLine{lie-III-term-198}{Invariantentheorie (der Berührungstransformationen)}{invariant theory (of contact transformations)}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 25, \S{}133 and ch. 23, \S{}119.}}
\TermLine{lie-III-term-121}{invariante Untergruppe}{invariant subgroup}{\small \Go{lie-tg-III-de-S-19}{DE~19}\enspace \Go{lie-tg-III-en-S-19}{EN~19}}{A normal subgroup, invariant under conjugation by the containing group.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}74.}}
\TermLine{lie-III-term-101}{invariante Zerlegung}{invariant decomposition}{\small \Go{lie-tg-III-de-S-363}{DE~363}\enspace \Go{lie-tg-III-en-S-363}{EN~363}}{A decomposition into manifolds which the group permutes. The English may put the invariance after decomposition.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}60.}}
\TermLine{lie-III-term-394}{invariant verknüpft}{invariantly linked (linked invariantly)}{\small \Go{lie-tg-III-de-S-124}{DE~124}\enspace \Go{lie-tg-III-en-S-124}{EN~124}}{The link signifies that the paired data share the invariant transformation condition in question.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 6, \S{} 28.}}
\TermLine{lie-III-term-385}{Invarianz}{invariance}{\small \Go{lie-tg-III-de-S-335}{DE~335}\enspace \Go{lie-tg-III-en-S-335}{EN~335}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 27.}}
\TermLine{lie-III-term-18}{inverse Transformation}{inverse transformation}{\small \Go{lie-tg-III-de-S-361}{DE~361}\enspace \Go{lie-tg-III-en-S-361}{EN~361}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}44.}}
\TermLine{lie-III-term-189}{Involution; in Involution liegen}{involution; be in involution}{\small \Go{lie-tg-III-de-S-822}{DE~822}\enspace \Go{lie-tg-III-en-S-822}{EN~822}}{Their Poisson bracket vanishes identically.\enspace {\color{Ink}\itshape Eisenhart, \S{}61.}}
\TermLine{lie-III-term-190}{Involutionssystem}{system in involution / involution system}{\small \Go{lie-tg-III-de-S-822}{DE~822}\enspace \Go{lie-tg-III-en-S-822}{EN~822}}{A system of independent functions in pairwise involution.\enspace {\color{Ink}\itshape Campbell, \S{}188.}}
\TermLine{lie-III-term-130}{isomorph}{isomorphic}{\small \Go{lie-tg-III-de-S-27}{DE~27}\enspace \Go{lie-tg-III-en-S-27}{EN~27}}{{\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}80.}}
\TermLine{lie-III-term-129}{Isomorphismus}{isomorphism}{\small \Go{lie-tg-III-de-S-19}{DE~19}\enspace \Go{lie-tg-III-en-S-19}{EN~19}}{{\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}80.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-J}{1}{J}{\large\bfseries\color{Ochre}J}\par\nobreak
\TermLine{lie-III-term-170}{Jacobische Identität}{Jacobi identity}{\small \Go{lie-tg-III-de-S-5}{DE~5}\enspace \Go{lie-tg-III-en-S-5}{EN~5}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}26.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-K}{1}{K}{\large\bfseries\color{Ochre}K}\par\nobreak
\TermLine{lie-III-term-145}{kanonische Form}{canonical form}{\small \Go{lie-tg-III-de-S-XIII}{DE~XIII}\enspace \Go{lie-tg-III-en-S-XIII}{EN~XIII}}{A chosen form for the equations or the generators, adapted to the relations specified in the text.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}46.}}
\TermLine{lie-III-term-163}{Kapitel}{chapter}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}23.}}
\TermLine{lie-III-term-23}{Kategorie}{category}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{Used in the ordinary classificatory sense.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}75.}}
\TermLine{lie-III-term-316}{Kegel; Kegelspitze}{cone; vertex of the cone}{\small \Go{lie-tg-III-de-S-20}{DE~20}\enspace \Go{lie-tg-III-en-S-20}{EN~20}}{{\color{Ink}\itshape Campbell, \S{} 204, p. 263.}}
\TermLine{lie-III-term-85}{Kegelschnitt}{conic section}{\small \Go{lie-tg-III-de-S-15}{DE~15}\enspace \Go{lie-tg-III-en-S-15}{EN~15}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{}55.}}
\TermLine{lie-III-term-191}{Klammerausdruck (Poissonscher), (u v); [u v]; {u v}}{bracket expression (Poisson's), (uv), [uv], {uv}}{\small \Go{lie-tg-III-de-S-598}{DE~598}\enspace \Go{lie-tg-III-en-S-598}{EN~598}}{Lie distinguishes bracket expressions written with parentheses, square brackets and braces. Their notation is retained.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}\S{}1, 61. Merker, vol. I, ch. 26, \S{}142.}}
\TermLine{lie-III-term-169}{Klammeroperation}{bracket operation}{\small \Go{lie-tg-III-de-S-137}{DE~137}\enspace \Go{lie-tg-III-en-S-137}{EN~137}}{Forming Lie's bracket of two infinitesimal transformations or functions.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}142.}}
\TermLine{lie-III-term-328}{Klammersymbol}{bracket symbol}{\small \Go{lie-tg-III-de-S-823}{DE~823}\enspace \Go{lie-tg-III-en-S-823}{EN~823}}{The bracket notation for the operation on infinitesimal transformations or their characteristic functions is preserved as printed.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 26, \S{} 142.}}
\TermLine{lie-III-term-103}{kleinste invariante Mannigfaltigkeit}{smallest invariant manifold}{\small \Go{lie-tg-III-de-S-13}{DE~13}\enspace \Go{lie-tg-III-en-S-13}{EN~13}}{The invariant manifold through a given point that is minimal under inclusion in the author's local setting.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 14, \S{}61.}}
\TermLine{lie-III-term-300}{Kreis}{circle}{\small \Go{lie-tg-III-de-S-459}{DE~459}\enspace \Go{lie-tg-III-en-S-459}{EN~459}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 44.}}
\TermLine{lie-III-term-323}{Kreispunkte (imaginäre)}{circular points; imaginary circular points}{\small \Go{lie-tg-III-de-S-382}{DE~382}\enspace \Go{lie-tg-III-en-S-382}{EN~382}}{The two complex points at infinity shared by Euclidean circles.\enspace {\color{Ink}\itshape Cayley, Collected Papers, vol. VI, no. 414, p. 470.}}
\TermLine{lie-III-term-380}{Kriterium}{criterion}{\small \Go{lie-tg-III-de-S-XXI}{DE~XXI}\enspace \Go{lie-tg-III-en-S-XXI}{EN~XXI}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 27.}}
\TermLine{lie-III-term-357}{Kritik}{critique}{\small \Go{lie-tg-III-de-S-437}{DE~437}\enspace \Go{lie-tg-III-en-S-437}{EN~437}}{{\color{Ink}\itshape Compare Campbell, Preface.}}
\TermLine{lie-III-term-315}{krumme Curve; krumme Fläche}{curved line; curved surface}{\small \Go{lie-tg-III-de-S-180}{DE~180}\enspace \Go{lie-tg-III-en-S-180}{EN~180}}{The qualifier excludes a straight line or plane in the relevant context.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 14, \S{} 65.}}
\TermLine{lie-III-term-203}{Krümmungslinien}{lines of curvature}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{{\color{Ink}\itshape Campbell, \S{}207.}}
\TermLine{lie-III-term-224}{Krümmungsmass (Riemannsches)}{(Riemannian) measure of curvature}{\small \Go{lie-tg-III-de-S-XII}{DE~XII}\enspace \Go{lie-tg-III-en-S-XII}{EN~XII}}{{\color{Ink}\itshape Campbell, \S{}245.}}
\TermLine{lie-III-term-299}{Kugel}{sphere}{\small \Go{lie-tg-III-de-S-21}{DE~21}\enspace \Go{lie-tg-III-en-S-21}{EN~21}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{} 55.}}
\TermLine{lie-III-term-229}{Kugelkreis}{spherical circle}{\small \Go{lie-tg-III-de-S-21}{DE~21}\enspace \Go{lie-tg-III-en-S-21}{EN~21}}{The imaginary circle at infinity in the associated projective model.\enspace {\color{Ink}\itshape Compare Campbell, \S{}\S{}33, 201.}}
\TermLine{lie-III-term-358}{kürzeste Linie}{shortest line}{\small \Go{lie-tg-III-de-S-489}{DE~489}\enspace \Go{lie-tg-III-en-S-489}{EN~489}}{{\color{Ink}\itshape Compare Eisenhart, \S{} 47.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-L}{1}{L}{\large\bfseries\color{Ochre}L}\par\nobreak
\TermLine{lie-III-term-76}{Lage}{position}{\small \Go{lie-tg-III-de-S-296}{DE~296}\enspace \Go{lie-tg-III-en-S-296}{EN~296}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}36.}}
\TermLine{lie-III-term-51}{linear abgeleitet}{linearly deduced}{\small \Go{lie-tg-III-de-S-35}{DE~35}\enspace \Go{lie-tg-III-en-S-35}{EN~35}}{Expressed as a linear combination of specified infinitesimal transformations with constant coefficients.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 11, \S{}51.}}
\TermLine{lie-III-term-159}{lineare homogene Gruppe}{linear homogeneous group}{\small \Go{lie-tg-III-de-S-XVIII}{DE~XVIII}\enspace \Go{lie-tg-III-en-S-XVIII}{EN~XVIII}}{A group of linear transformations of the vector coordinates without translation terms.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}75.}}
\TermLine{lie-III-term-55}{lineare partielle Differentialgleichung}{linear partial differential equation}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-228}{linearer Complex; Complexgerade}{linear complex / line of the complex}{\small \Go{lie-tg-III-de-S-125}{DE~125}\enspace \Go{lie-tg-III-en-S-125}{EN~125}}{A linear complex of projective lines and its member lines.\enspace {\color{Ink}\itshape Campbell, \S{}\S{}198--201. Eisenhart, \S{}46.}}
\TermLine{lie-III-term-320}{Liniencomplex}{line complex}{\small \Go{lie-tg-III-de-S-128}{DE~128}\enspace \Go{lie-tg-III-en-S-128}{EN~128}}{A linear line complex is the special case defined by a linear relation in line coordinates.\enspace {\color{Ink}\itshape Campbell, \S{} 198, pp. 255--256.}}
\TermLine{lie-III-term-114}{Linienelement}{line element}{\small \Go{lie-tg-III-de-S-31}{DE~31}\enspace \Go{lie-tg-III-en-S-31}{EN~31}}{A point of the plane together with a straight line through it.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}127.}}
\TermLine{lie-III-term-389}{Linienfläche}{ruled surface}{\small \Go{lie-tg-III-de-S-233}{DE~233}\enspace \Go{lie-tg-III-en-S-233}{EN~233}}{{\color{Ink}\itshape Eisenhart, p. 85, exercise 5 (referring back to p. 67).}}
\TermLine{lie-III-term-365}{Lobatschewskische Geometrie}{Lobachevskian geometry}{\small \Go{lie-tg-III-de-S-538}{DE~538}\enspace \Go{lie-tg-III-en-S-538}{EN~538}}{{\color{Ink}\itshape Compare Campbell, \S{} 255, pp. 326--327.}}
\TermLine{lie-III-term-68}{Lösung}{solution}{\small \Go{lie-tg-III-de-S-586}{DE~586}\enspace \Go{lie-tg-III-en-S-586}{EN~586}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-M}{1}{M}{\large\bfseries\color{Ochre}M}\par\nobreak
\TermLine{lie-III-term-70}{Mannigfaltigkeit}{manifold}{\small \Go{lie-tg-III-de-S-20}{DE~20}\enspace \Go{lie-tg-III-en-S-20}{EN~20}}{A locus of the dimension indicated in the text, frequently specified by equations.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-356}{Massverhältnisse}{metric relations}{\small \Go{lie-tg-III-de-S-494}{DE~494}\enspace \Go{lie-tg-III-en-S-494}{EN~494}}{{\color{Ink}\itshape Compare Eisenhart, \S{} 47, p. 186.}}
\TermLine{lie-III-term-44}{Matrix}{matrix}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-132}{meroedrisch isomorph}{meroedrically isomorphic}{\small \Go{lie-tg-III-de-S-27}{DE~27}\enspace \Go{lie-tg-III-en-S-27}{EN~27}}{A correspondence respecting the bracket of infinitesimal transformations with a nonzero kernel on the side of the group with more terms.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 17, \S{}80.}}
\TermLine{lie-III-term-152}{m-fach transitiv}{m-fold transitive}{\small \Go{lie-tg-III-de-S-296}{DE~296}\enspace \Go{lie-tg-III-en-S-296}{EN~296}}{The action is transitive on ordered systems of m points in general position, in the sense of the author's definition. The three-point case is triply transitive.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 29, \S{}154.}}
\TermLine{lie-III-term-326}{Mittelpunkt}{centre}{\small \Go{lie-tg-III-de-S-21}{DE~21}\enspace \Go{lie-tg-III-en-S-21}{EN~21}}{{\color{Ink}\itshape Campbell, \S{} 209, p. 268.}}
\TermLine{lie-III-term-216}{möglichst transitiv}{as transitive as possible}{\small \Go{lie-tg-III-de-S-296}{DE~296}\enspace \Go{lie-tg-III-en-S-296}{EN~296}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 29, Theorem 112 and following discussion.}}
\TermLine{lie-III-term-218}{Monodromieaxiom}{monodromy axiom}{\small \Go{lie-tg-III-de-S-452}{DE~452}\enspace \Go{lie-tg-III-en-S-452}{EN~452}}{Helmholtz requires periodic motion after the indicated points have been fixed.\enspace {\color{Ink}\itshape Freudenthal, \S{} 2.4, p. 149.}}
\TermLine{lie-III-term-363}{Multiplicationsregeln}{multiplication rules}{\small \Go{lie-tg-III-de-S-778}{DE~778}\enspace \Go{lie-tg-III-en-S-778}{EN~778}}{{\color{Ink}\itshape Compare Campbell, \S{} 312, pp. 407--408.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-N}{1}{N}{\large\bfseries\color{Ochre}N}\par\nobreak
\TermLine{lie-III-term-278}{Nacheinanderausführung; nach einander ausführen}{execution one after the other; execute successively}{\small \Go{lie-tg-III-de-S-472}{DE~472}\enspace \Go{lie-tg-III-en-S-472}{EN~472}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 40.}}
\TermLine{lie-III-term-71}{n-fach ausgedehnt}{n-times extended}{\small \Go{lie-tg-III-de-S-12}{DE~12}\enspace \Go{lie-tg-III-en-S-12}{EN~12}}{Of n dimensions.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}58.}}
\TermLine{lie-III-term-392}{nichtprojectiv}{non-projective}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Campbell, p. 19.}}
\TermLine{lie-III-term-146}{Normalform}{normal form}{\small \Go{lie-tg-III-de-S-38}{DE~38}\enspace \Go{lie-tg-III-en-S-38}{EN~38}}{A simplified representative of a class under the prescribed changes of variables.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 27, \S{}145.}}
\TermLine{lie-III-term-212}{Normalreihe (von Untergruppen)}{normal series}{\small \Go{lie-tg-III-de-S-704}{DE~704}\enspace \Go{lie-tg-III-en-S-704}{EN~704}}{A series of successive invariant subgroups; Lie's normal series in the stated maximal case is a composition series.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}33.}}
\TermLine{lie-III-term-386}{Normirung (normiren)}{normalization (normalize)}{\small \Go{lie-tg-III-de-S-328}{DE~328}\enspace \Go{lie-tg-III-en-S-328}{EN~328}}{{\color{Ink}\itshape Merker, vol. I, ch. 28, \S{} 150.}}
\TermLine{lie-III-term-338}{nullgliedrig}{zero-term}{\small \Go{lie-tg-III-de-S-143}{DE~143}\enspace \Go{lie-tg-III-en-S-143}{EN~143}}{A zero-term subgroup consists of the identity transformation.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 6, \S{} 27.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-O}{1}{O}{\large\bfseries\color{Ochre}O}\par\nobreak
\TermLine{lie-III-term-342}{obere Gränze}{upper bound}{\small \Go{lie-tg-III-de-S-298}{DE~298}\enspace \Go{lie-tg-III-en-S-298}{EN~298}}{{\color{Ink}\itshape Merker, vol. I, ch. 2.}}
\TermLine{lie-III-term-266}{ohne Integration}{without integration}{\small \Go{lie-tg-III-de-S-601}{DE~601}\enspace \Go{lie-tg-III-en-S-601}{EN~601}}{{\color{Ink}\itshape Merker, vol. I, ch. 14, \S{} 61.}}
\TermLine{lie-III-term-148}{Ordnung (einer infinitesimalen Transformation)}{order}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{For an infinitesimal transformation, the lowest degree occurring in its expansion about the chosen reference point.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 11, \S{}51.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-P}{1}{P}{\large\bfseries\color{Ochre}P}\par\nobreak
\TermLine{lie-III-term-19}{paarweise invers}{inverse by pairs}{\small \Go{lie-tg-III-de-S-361}{DE~361}\enspace \Go{lie-tg-III-en-S-361}{EN~361}}{Each transformation in the group has its inverse in the group.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}45.}}
\TermLine{lie-III-term-167}{Paragraph}{paragraph (\S{})}{\small \Go{lie-tg-III-de-S-10}{DE~10}\enspace \Go{lie-tg-III-en-S-10}{EN~10}}{A numbered subdivision marked \S{}.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-353}{Parallelenaxiom}{parallel axiom}{\small \Go{lie-tg-III-de-S-X}{DE~X}\enspace \Go{lie-tg-III-en-S-X}{EN~X}}{{\color{Ink}\itshape Stony Brook, Course Notes on Geometry, pp. 4--5, \S{} 2.3.}}
\TermLine{lie-III-term-12}{Parameter}{parameter}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}30.}}
\TermLine{lie-III-term-143}{Parametergruppe}{parameter group}{\small \Go{lie-tg-III-de-S-368}{DE~368}\enspace \Go{lie-tg-III-en-S-368}{EN~368}}{{\color{Ink}\itshape Merker, vol. I, ch. 21, \S{}100.}}
\TermLine{lie-III-term-56}{partielle Differentialgleichung erster Ordnung}{partial differential equation of the first order}{\small \Go{lie-tg-III-de-S-126}{DE~126}\enspace \Go{lie-tg-III-en-S-126}{EN~126}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-116}{Pfaffsche Gleichung}{Pfaffian equation}{\small \Go{lie-tg-III-de-S-124}{DE~124}\enspace \Go{lie-tg-III-en-S-124}{EN~124}}{An equation obtained by equating a linear expression in the differentials to zero.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}128.}}
\TermLine{lie-III-term-206}{Pfaffsches Problem}{Pfaff's problem}{\small \Go{lie-tg-III-de-S-520}{DE~520}\enspace \Go{lie-tg-III-en-S-520}{EN~520}}{Reduction of a Pfaffian differential expression to a suitable normal form.\enspace {\color{Ink}\itshape Campbell, \S{}234. Forsyth, vol. V, p. 54.}}
\TermLine{lie-III-term-322}{Polare; Polarebene; Polarsystem; reciproke Polaren}{polar; polar plane; polar system; reciprocal polars}{\small \Go{lie-tg-III-de-S-16}{DE~16}\enspace \Go{lie-tg-III-en-S-16}{EN~16}}{For conics, quadrics, or complexes, the associated projective polarity, distinct from the polar group of a function group.\enspace {\color{Ink}\itshape Campbell, \S{} 211, p. 269. Cohen, \S{} 49, p. 180.}}
\TermLine{lie-III-term-40}{Potenzreihe}{power series}{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-153}{primitiv}{primitive}{\small \Go{lie-tg-III-de-S-363}{DE~363}\enspace \Go{lie-tg-III-en-S-363}{EN~363}}{The action admits no nontrivial invariant decomposition of its space in the category under discussion.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}60.}}
\TermLine{lie-III-term-384}{Princip}{principle}{\small \Go{lie-tg-III-de-S-XXII}{DE~XXII}\enspace \Go{lie-tg-III-en-S-XXII}{EN~XXII}}{{\color{Ink}\itshape Merker, vol. I, ch. 21, \S{} 103.}}
\TermLine{lie-III-term-346}{Projection}{projection}{\small \Go{lie-tg-III-de-S-XV}{DE~XV}\enspace \Go{lie-tg-III-en-S-XV}{EN~XV}}{{\color{Ink}\itshape Eisenhart, \S{} 37.}}
\TermLine{lie-III-term-158}{projective Gruppe}{projective group}{\small \Go{lie-tg-III-de-S-V}{DE~V}\enspace \Go{lie-tg-III-en-S-V}{EN~V}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{}55.}}
\TermLine{lie-III-term-221}{Pseudogerade}{pseudo-straight line}{\small \Go{lie-tg-III-de-S-518}{DE~518}\enspace \Go{lie-tg-III-en-S-518}{EN~518}}{Lie names the two possibly coincident curves of points fixed by the subgroup that fixes the specified pair.\enspace {\color{Ink}\itshape Compare Freudenthal, \S{} 1.1, p. 145. MathWorld, Fixed Point.}}
\TermLine{lie-III-term-327}{Pseudokreis}{pseudo-circle}{\small \Go{lie-tg-III-de-S-435}{DE~435}\enspace \Go{lie-tg-III-en-S-435}{EN~435}}{In Lie's plane-group discussion this is an orbit of the one-parameter subgroup fixing its centre.\enspace {\color{Ink}\itshape Compare Freudenthal, \S{} 1.1, p. 145. MathWorld, Group Action.}}
\TermLine{lie-III-term-220}{Pseudokugel}{pseudosphere}{\small \Go{lie-tg-III-de-S-402}{DE~402}\enspace \Go{lie-tg-III-en-S-402}{EN~402}}{In Chapter 20 Lie means the locus with a fixed two-point invariant relative to a centre. This is different from the familiar surface of constant negative curvature.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}47.}}
\TermLine{lie-III-term-301}{Punkt}{point}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 29.}}
\TermLine{lie-III-term-73}{Punktcoordinaten}{point coordinates}{\small \Go{lie-tg-III-de-S-13}{DE~13}\enspace \Go{lie-tg-III-en-S-13}{EN~13}}{Coordinates of a point.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, introduction.}}
\TermLine{lie-III-term-285}{Punktepaar}{pair of points}{\small \Go{lie-tg-III-de-S-398}{DE~398}\enspace \Go{lie-tg-III-en-S-398}{EN~398}}{{\color{Ink}\itshape Merker, vol. I, ch. 24, \S{} 124.}}
\TermLine{lie-III-term-81}{Punktfigur}{point figure}{\small \Go{lie-tg-III-de-S-15}{DE~15}\enspace \Go{lie-tg-III-en-S-15}{EN~15}}{A geometric figure considered as a locus of points, rather than as an element manifold.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 27, \S{}146.}}
\TermLine{lie-III-term-177}{Punktmannigfaltigkeit}{point manifold}{\small \Go{lie-tg-III-de-S-341}{DE~341}\enspace \Go{lie-tg-III-en-S-341}{EN~341}}{The locus of points, distinguished from the associated family of contact elements.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 6, \S{}29. Campbell, \S{}193.}}
\TermLine{lie-III-term-306}{Punktraum}{point space}{\small \Go{lie-tg-III-de-S-139}{DE~139}\enspace \Go{lie-tg-III-en-S-139}{EN~139}}{Distinguishes the space of points from the associated space of contact elements.\enspace {\color{Ink}\itshape Compare Campbell, \S{} 152, p. 194.}}
\TermLine{lie-III-term-2}{Punkttransformation}{point transformation}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Merker, vol. I, ch. 12, \S{}55.}}
\TermLine{lie-III-term-75}{Punkt von allgemeiner Lage}{point in general position}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{A point in the generic position relevant to the argument.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-Q}{1}{Q}{\large\bfseries\color{Ochre}Q}\par\nobreak
\TermLine{lie-III-term-58}{q-gliedriges vollständiges System}{q-term complete system}{\small \Go{lie-tg-III-de-S-586}{DE~586}\enspace \Go{lie-tg-III-en-S-586}{EN~586}}{A complete system with q independent equations; the letter marking their number varies.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-390}{quadratische Form}{quadratic form}{\small \Go{lie-tg-III-de-S-XI}{DE~XI}\enspace \Go{lie-tg-III-en-S-XI}{EN~XI}}{{\color{Ink}\itshape Eisenhart, \S{} 47, p. 186, (47.1).}}
\TermLine{lie-III-term-46}{Quadratur}{quadrature}{\small \Go{lie-tg-III-de-S-505}{DE~505}\enspace \Go{lie-tg-III-en-S-505}{EN~505}}{Integration of a known function.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}133.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-R}{1}{R}{\large\bfseries\color{Ochre}R}\par\nobreak
\TermLine{lie-III-term-210}{Rang (einer r-gliedrigen Gruppe); Gruppe vom Range Null}{rank; group of rank zero}{\small \Go{lie-tg-III-de-S-773}{DE~773}\enspace \Go{lie-tg-III-en-S-773}{EN~773}}{Killing's rank from the characteristic equation of the adjoint operator.\enspace {\color{Ink}\itshape Eisenhart, \S{}40.}}
\TermLine{lie-III-term-231}{rationale Raumcurve dritter Ordnung}{rational space curve of the third order}{\small \Go{lie-tg-III-de-S-185}{DE~185}\enspace \Go{lie-tg-III-en-S-185}{EN~185}}{In this context a rational twisted cubic space curve.\enspace {\color{Ink}\itshape Compare Campbell, \S{}212.}}
\TermLine{lie-III-term-294}{rational (ganze rationale Function)}{rational; entire rational function}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{An entire rational function is a polynomial.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 11, \S{}\S{} 51--52.}}
\TermLine{lie-III-term-72}{Raum}{space}{\small \Go{lie-tg-III-de-S-VI}{DE~VI}\enspace \Go{lie-tg-III-en-S-VI}{EN~VI}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}36.}}
\TermLine{lie-III-term-186}{reciproke Functionengruppe / Polargruppe}{reciprocal function group / polar group}{\small \Go{lie-tg-III-de-S-825}{DE~825}\enspace \Go{lie-tg-III-en-S-825}{EN~825}}{The other function group whose members are in involution with the first group's members. Lie also calls it the polar group.\enspace {\color{Ink}\itshape Eisenhart, \S{}69. Forsyth, \S{}\S{}138--139.}}
\TermLine{lie-III-term-142}{reciprok (reciproke Gruppen)}{reciprocal group}{\small \Go{lie-tg-III-de-S-782}{DE~782}\enspace \Go{lie-tg-III-en-S-782}{EN~782}}{For transformation groups, the paired actions commute and in the simply transitive case they are mutual reciprocals. For function groups, the reciprocal group consists of functions in involution with the first group.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 20, \S{}96.}}
\TermLine{lie-III-term-199}{reducibel / irreducibel (Gruppe von Berührungstransformationen)}{reducible / irreducible}{\small \Go{lie-tg-III-de-S-74}{DE~74}\enspace \Go{lie-tg-III-en-S-74}{EN~74}}{A reducible contact group is equivalent by a contact transformation to a prolonged group of point transformations.\enspace {\color{Ink}\itshape Campbell, \S{}233.}}
\TermLine{lie-III-term-133}{reducirte / verkürzte Gruppe}{reduced group}{\small \Go{lie-tg-III-de-S-154}{DE~154}\enspace \Go{lie-tg-III-en-S-154}{EN~154}}{For an imprimitive group this is the group acting on the quotient by its invariant decomposition. In Volume II, reduced also describes groups of contact transformations formed by retaining prescribed terms.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}60 and ch. 17, \S{}83.}}
\TermLine{lie-III-term-215}{reell (reelle Gruppe)}{real (real group)}{\small \Go{lie-tg-III-de-S-IX}{DE~IX}\enspace \Go{lie-tg-III-en-S-IX}{EN~IX}}{{\color{Ink}\itshape Compare Merker, vol. I, ch. 24, \S{}121.}}
\TermLine{lie-III-term-39}{Reihenentwickelung}{series expansion}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{{\color{Ink}\itshape Merker, vol. I, ch. 11, \S{}51.}}
\TermLine{lie-III-term-407}{Reihenfolge}{order}{\small \Go{lie-tg-III-de-S-84}{DE~84}\enspace \Go{lie-tg-III-en-S-84}{EN~84}}{Order or sequence of operations, distinct from the order of a differential equation.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 1.}}
\TermLine{lie-III-term-240}{Relation}{relation}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-135}{Repräsentant}{representative}{\small \Go{lie-tg-III-de-S-15}{DE~15}\enspace \Go{lie-tg-III-en-S-15}{EN~15}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}79.}}
\TermLine{lie-III-term-9}{r-gliedrige Gruppe}{r-term group}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{The r counts independent infinitesimal generators or essential parameters in a finite continuous transformation group.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-77}{Richtung}{direction}{\small \Go{lie-tg-III-de-S-123}{DE~123}\enspace \Go{lie-tg-III-en-S-123}{EN~123}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}28.}}
\TermLine{lie-III-term-219}{Riemann-Helmholtzsches Problem}{Riemann-Helmholtz problem}{\small \Go{lie-tg-III-de-S-397}{DE~397}\enspace \Go{lie-tg-III-en-S-397}{EN~397}}{{\color{Ink}\itshape Merker, vol. I, Preface.}}
\TermLine{lie-III-term-347}{Rotation / Drehung}{rotation}{\small \Go{lie-tg-III-de-S-223}{DE~223}\enspace \Go{lie-tg-III-en-S-223}{EN~223}}{{\color{Ink}\itshape Campbell, \S{} 26, p. 20.}}
\TermLine{lie-III-term-277}{r-reihige Determinante}{determinant of order r; r-row determinant}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{The number of rows is the order of the square determinant.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 6, \S{} 29.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-S}{1}{S}{\large\bfseries\color{Ochre}S}\par\nobreak
\TermLine{lie-III-term-164}{Satz}{proposition}{\small \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}}{Lie's separately numbered Satz. The term Theorem is reserved for Theorem.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}23.}}
\TermLine{lie-III-term-21}{Schaar}{family}{\small \Go{lie-tg-III-de-S-20}{DE~20}\enspace \Go{lie-tg-III-en-S-20}{EN~20}}{{\color{Ink}\itshape Merker, vol. I, ch. 8, \S{}37.}}
\TermLine{lie-III-term-367}{Schlussbemerkungen}{concluding remarks}{\small \Go{lie-tg-III-de-S-535}{DE~535}\enspace \Go{lie-tg-III-en-S-535}{EN~535}}{{\color{Ink}\itshape Merker, vol. I, ch. 27, \S{} 148.}}
\TermLine{lie-III-term-311}{Schmiegungsebene}{osculating plane}{\small \Go{lie-tg-III-de-S-183}{DE~183}\enspace \Go{lie-tg-III-en-S-183}{EN~183}}{The plane spanned by the tangent and acceleration directions of a regular space curve when these directions are independent.\enspace {\color{Ink}\itshape Cayley, Collected Papers, vol. XI, no. 785, p. 490.}}
\TermLine{lie-III-term-405}{schneiden}{intersect (cut)}{\small \Go{lie-tg-III-de-S-25}{DE~25}\enspace \Go{lie-tg-III-en-S-25}{EN~25}}{In geometrical intersections, especially curves and surfaces, intersect is the ordinary English verb.\enspace {\color{Ink}\itshape Eisenhart, \S{} 67, p. 275. Merker, vol. I, ch. 23, \S{} 118.}}
\TermLine{lie-III-term-97}{Schnittmannigfaltigkeiten}{intersection manifold}{\small \Go{lie-tg-III-de-S-510}{DE~510}\enspace \Go{lie-tg-III-en-S-510}{EN~510}}{The manifold cut out by intersecting the indicated manifolds. Merker uses manifold sections for the same construction.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 24, \S{}124.}}
\TermLine{lie-III-term-33}{sich regulär verhalten}{behave regularly}{\small \Go{lie-tg-III-de-S-564}{DE~564}\enspace \Go{lie-tg-III-en-S-564}{EN~564}}{Regularity refers to local analytic behaviour, with convergent power-series expansions.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-62}{simultanes System}{simultaneous system}{\small \Go{lie-tg-III-de-S-124}{DE~124}\enspace \Go{lie-tg-III-en-S-124}{EN~124}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-161}{specielle lineare Gruppe}{special linear group}{\small \Go{lie-tg-III-de-S-12}{DE~12}\enspace \Go{lie-tg-III-en-S-12}{EN~12}}{In Lie's terminology the affine group with determinant of the linear part equal to one. The special linear homogeneous group is SL(n).\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}135.}}
\TermLine{lie-III-term-281}{stecken (in einer Gruppe)}{be contained in (a group)}{\small \Go{lie-tg-III-de-S-260}{DE~260}\enspace \Go{lie-tg-III-en-S-260}{EN~260}}{{\color{Ink}\itshape Merker, vol. I, ch. 20, \S{} 96.}}
\TermLine{lie-III-term-36}{Stelle}{point (place)}{\small \Go{lie-tg-III-de-S-731}{DE~731}\enspace \Go{lie-tg-III-en-S-731}{EN~731}}{At the point for a coordinate location; place or position according to the surrounding sense.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}43.}}
\TermLine{lie-III-term-183}{Stufe (einer ganzen Function, eines Gliedes)}{grade}{\small \Go{lie-tg-III-de-S-513}{DE~513}\enspace \Go{lie-tg-III-en-S-513}{EN~513}}{The grade is a weighted degree. The variables x and y have weight one and z has weight two.\enspace {\color{Ink}\itshape Compare Banagl, Definition 2.22, p. 130.}}
\TermLine{lie-III-term-336}{Stufenzahl}{grade number}{\small \Go{lie-tg-III-de-S-785}{DE~785}\enspace \Go{lie-tg-III-en-S-785}{EN~785}}{In vol. II the grade is weighted, with differentiation in the z-variable diminishing it by two and in the x- or y-variables by one. The term also occurs in the later dimension and grade counts of vol. III.\enspace {\color{Ink}\itshape Compare Forsyth, Part IV, vol. VI, p. 161.}}
\TermLine{lie-III-term-20}{Symbol (einer infinitesimalen Transformation)}{symbol}{\small \Go{lie-tg-III-de-S-556}{DE~556}\enspace \Go{lie-tg-III-en-S-556}{EN~556}}{Here the differential operator representing an infinitesimal transformation.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}30.}}
\TermLine{lie-III-term-155}{systatisch}{systatic}{\small \Go{lie-tg-III-de-S-426}{DE~426}\enspace \Go{lie-tg-III-en-S-426}{EN~426}}{All transformations fixing a point in general position also fix a positive-dimensional manifold through it.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 24, \S{}121.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-T}{1}{T}{\large\bfseries\color{Ochre}T}\par\nobreak
\TermLine{lie-III-term-366}{Tabelle}{table}{\small \Go{lie-tg-III-de-S-74}{DE~74}\enspace \Go{lie-tg-III-en-S-74}{EN~74}}{{\color{Ink}\itshape Merker, vol. I, ch. 27, \S{} 144.}}
\TermLine{lie-III-term-310}{Tangente}{tangent; tangent line}{\small \Go{lie-tg-III-de-S-17}{DE~17}\enspace \Go{lie-tg-III-en-S-17}{EN~17}}{{\color{Ink}\itshape Campbell, \S{} 33, p. 28.}}
\TermLine{lie-III-term-309}{Tangentialebene}{tangent plane}{\small \Go{lie-tg-III-de-S-24}{DE~24}\enspace \Go{lie-tg-III-en-S-24}{EN~24}}{{\color{Ink}\itshape Campbell, \S{} 33, p. 28.}}
\TermLine{lie-III-term-302}{Theil}{part}{\small \Go{lie-tg-III-de-S-52}{DE~52}\enspace \Go{lie-tg-III-en-S-52}{EN~52}}{{\color{Ink}\itshape Merker, vol. I, ch. 8, \S{} 38.}}
\TermLine{lie-III-term-165}{Theorem}{theorem}{\small \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}}{{\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}30.}}
\TermLine{lie-III-term-26}{Theorie der Substitutionen / Substitutionentheorie}{theory of substitutions}{\small \Go{lie-tg-III-de-S-296}{DE~296}\enspace \Go{lie-tg-III-en-S-296}{EN~296}}{The historical theory of permutation groups.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}59.}}
\TermLine{lie-III-term-1}{Transformation}{transformation}{\small \Go{lie-tg-III-de-S-IX}{DE~IX}\enspace \Go{lie-tg-III-en-S-IX}{EN~IX}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-387}{Transformationsgleichungen}{transformation equations}{\small \Go{lie-tg-III-de-S-365}{DE~365}\enspace \Go{lie-tg-III-en-S-365}{EN~365}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 43.}}
\TermLine{lie-III-term-3}{Transformationsgruppe}{transformation group}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}40.}}
\TermLine{lie-III-term-197}{Transformationsproblem}{transformation problem}{\small \Go{lie-tg-III-de-S-826}{DE~826}\enspace \Go{lie-tg-III-en-S-826}{EN~826}}{Here the problem of transforming one given family of functions into another by a contact transformation.\enspace {\color{Ink}\itshape Compare Campbell, \S{}\S{}231--233.}}
\TermLine{lie-III-term-149}{transitiv}{transitive}{\small \Go{lie-tg-III-de-S-13}{DE~13}\enspace \Go{lie-tg-III-en-S-13}{EN~13}}{The group can take any object in general position within the domain to any other. Volume II specifies whether the objects are homogeneous coordinates or contact elements.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{}58.}}
\TermLine{lie-III-term-284}{Transitivität}{transitivity}{\small \Go{lie-tg-III-de-S-233}{DE~233}\enspace \Go{lie-tg-III-en-S-233}{EN~233}}{{\color{Ink}\itshape Merker, vol. I, ch. 13, \S{} 58.}}
\TermLine{lie-III-term-91}{Translation}{translation}{\small \Go{lie-tg-III-de-S-4}{DE~4}\enspace \Go{lie-tg-III-en-S-4}{EN~4}}{{\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}135.}}
\TermLine{lie-III-term-137}{Typengattung}{kind of types}{\small \Go{lie-tg-III-de-S-243}{DE~243}\enspace \Go{lie-tg-III-en-S-243}{EN~243}}{A family of types sharing an analytic form, potentially depending on essential parameters.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 22, \S{}109.}}
\TermLine{lie-III-term-134}{Typus (pl. Typen)}{type}{\small \Go{lie-tg-III-de-S-14}{DE~14}\enspace \Go{lie-tg-III-en-S-14}{EN~14}}{{\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}79.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-U}{1}{U}{\large\bfseries\color{Ochre}U}\par\nobreak
\TermLine{lie-III-term-140}{überführen}{transfer / convert}{\small \Go{lie-tg-III-de-S-IX}{DE~IX}\enspace \Go{lie-tg-III-en-S-IX}{EN~IX}}{Used for the passage of an object to its counterpart under a transformation.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}29.}}
\TermLine{lie-III-term-53}{umfassen}{embrace}{\small \Go{lie-tg-III-de-S-619}{DE~619}\enspace \Go{lie-tg-III-en-S-619}{EN~619}}{The inclusive language for systems, conditions and classes.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 7, \S{}31.}}
\TermLine{lie-III-term-32}{Umgebung}{neighbourhood}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{The English edition uses the British spelling.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-233}{Umhüllungsfigur / Umhüllungsgebilde}{envelope / enveloping figure}{\small \Go{lie-tg-III-de-S-233}{DE~233}\enspace \Go{lie-tg-III-en-S-233}{EN~233}}{An envelope of a family of curves, surfaces or other geometric objects. Both envelope and enveloping figure are used in this translation.\enspace {\color{Ink}\itshape Compare Campbell, \S{}192. Merker, vol. I, ch. 23, \S{}115.}}
\TermLine{lie-III-term-337}{Umhüllungsmannigfaltigkeit}{enveloping manifold}{\small \Go{lie-tg-III-de-S-699}{DE~699}\enspace \Go{lie-tg-III-en-S-699}{EN~699}}{{\color{Ink}\itshape Compare Campbell, \S{} 206. Merker, vol. I, ch. 6, \S{} 29.}}
\TermLine{lie-III-term-50}{unabhängig}{independent}{\small \Go{lie-tg-III-de-S-2}{DE~2}\enspace \Go{lie-tg-III-en-S-2}{EN~2}}{Independence is functional or linear according to the objects under discussion.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-60}{unbeschränkt integrabel}{unrestrictedly integrable}{\small \Go{lie-tg-III-de-S-346}{DE~346}\enspace \Go{lie-tg-III-en-S-346}{EN~346}}{The historical term for a system satisfying its full integrability conditions.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}25.}}
\TermLine{lie-III-term-84}{unendlich benachbart}{infinitely close / infinitely neighbouring}{\small \Go{lie-tg-III-de-S-60}{DE~60}\enspace \Go{lie-tg-III-en-S-60}{EN~60}}{Used for elements belonging to an infinitesimal neighbourhood.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 24, \S{}\S{}115, 121.}}
\TermLine{lie-III-term-7}{unendliche continuirliche Gruppe}{infinite continuous group}{\small \Go{lie-tg-III-de-S-XIV}{DE~XIV}\enspace \Go{lie-tg-III-en-S-XIV}{EN~XIV}}{An infinite continuous group may depend on arbitrary functions, as in the modern notion of a Lie pseudogroup.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 25, \S{}133.}}
\TermLine{lie-III-term-83}{unendlich ferne Ebene}{infinitely far plane / infinitely distant plane}{\small \Go{lie-tg-III-de-S-21}{DE~21}\enspace \Go{lie-tg-III-en-S-21}{EN~21}}{The plane at infinity. Both English forms designate the same projective plane.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 26, \S{}135.}}
\TermLine{lie-III-term-276}{Unterdeterminante}{minor}{\small \Go{lie-tg-III-de-S-188}{DE~188}\enspace \Go{lie-tg-III-en-S-188}{EN~188}}{{\color{Ink}\itshape Merker, vol. I, ch. 14, \S{} 64.}}
\TermLine{lie-III-term-120}{Untergruppe}{subgroup}{\small \Go{lie-tg-III-de-S-V}{DE~V}\enspace \Go{lie-tg-III-en-S-V}{EN~V}}{Used for transformation groups and also for function groups in their respective senses.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 12, \S{}54.}}
\TermLine{lie-III-term-254}{Untersuchung}{investigation; study}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 22.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-V}{1}{V}{\large\bfseries\color{Ochre}V}\par\nobreak
\TermLine{lie-III-term-381}{Verallgemeinerung}{generalization}{\small \Go{lie-tg-III-de-S-VIII}{DE~VIII}\enspace \Go{lie-tg-III-en-S-VIII}{EN~VIII}}{{\color{Ink}\itshape Merker, vol. I, ch. 15, \S{} 74.}}
\TermLine{lie-III-term-239}{Veränderliche (pl. Veränderlichen)}{variable}{\small \Go{lie-tg-III-de-S-V}{DE~V}\enspace \Go{lie-tg-III-en-S-V}{EN~V}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-325}{Verbindungslinie}{joining line; line joining two points}{\small \Go{lie-tg-III-de-S-16}{DE~16}\enspace \Go{lie-tg-III-en-S-16}{EN~16}}{{\color{Ink}\itshape Campbell, \S{} 195, p. 252.}}
\TermLine{lie-III-term-176}{vereinigt liegen / vereinigte Lage (unendlich benachbarter Elemente)}{lie in united position / united position}{\small \Go{lie-tg-III-de-S-342}{DE~342}\enspace \Go{lie-tg-III-en-S-342}{EN~342}}{Two infinitely neighbouring elements in united position satisfy the incidence condition between point and hyperplane to first order.\enspace {\color{Ink}\itshape Compare Campbell, \S{}152.}}
\TermLine{lie-III-term-397}{verkürzte infinitesimale Transformation}{reduced infinitesimal transformation}{\small \Go{lie-tg-III-de-S-36}{DE~36}\enspace \Go{lie-tg-III-en-S-36}{EN~36}}{An infinitesimal transformation induced on a reduced collection of variables.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 13, \S{} 60.}}
\TermLine{lie-III-term-258}{vermöge}{by virtue of; by means of}{\small \Go{lie-tg-III-de-S-7}{DE~7}\enspace \Go{lie-tg-III-en-S-7}{EN~7}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-348}{Verschiebbarkeit; Drehbarkeit}{displaceability; rotatability}{\small \Go{lie-tg-III-de-S-495}{DE~495}\enspace \Go{lie-tg-III-en-S-495}{EN~495}}{The historical terms denote the freedom to displace and rotate figures.\enspace {\color{Ink}\itshape Compare Campbell, \S{} 26, p. 20.}}
\TermLine{lie-III-term-141}{vertauschbar}{interchangeable}{\small \Go{lie-tg-III-de-S-6}{DE~6}\enspace \Go{lie-tg-III-en-S-6}{EN~6}}{Commuting under composition; for infinitesimal transformations this requires a vanishing commutator.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}73.}}
\TermLine{lie-III-term-403}{vertauschen}{exchange; permute}{\small \Go{lie-tg-III-de-S-27}{DE~27}\enspace \Go{lie-tg-III-en-S-27}{EN~27}}{For transformations of points or elements, exchange or permute. When applied to operations that commute, vertauschbar means interchangeable.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 29.}}
\TermLine{lie-III-term-27}{Vertauschung}{permutation / interchange}{\small \Go{lie-tg-III-de-S-200}{DE~200}\enspace \Go{lie-tg-III-en-S-200}{EN~200}}{Interchange is also used where two indices or variables are exchanged.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 16, \S{}78. Campbell, \S{}61, p. 70.}}
\TermLine{lie-III-term-194}{vollständige Lösung (einer partiellen Differentialgleichung erster Ordnung)}{complete solution}{\small \Go{lie-tg-III-de-S-828}{DE~828}\enspace \Go{lie-tg-III-en-S-828}{EN~828}}{Usually called a complete integral in English accounts; it depends on the requisite number of independent arbitrary constants.\enspace {\color{Ink}\itshape Compare Campbell, \S{}157. Forsyth, vol. V, \S{}73.}}
\TermLine{lie-III-term-57}{vollständiges System}{complete system}{\small \Go{lie-tg-III-de-S-586}{DE~586}\enspace \Go{lie-tg-III-en-S-586}{EN~586}}{A system of independent homogeneous linear first-order partial differential equations. The brackets of its associated operators lie in their span over functions.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}22.}}
\TermLine{lie-III-term-253}{Voraussetzung}{assumption}{\small \Go{lie-tg-III-de-S-16}{DE~16}\enspace \Go{lie-tg-III-en-S-16}{EN~16}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-368}{Vorlesungen}{lectures}{\small \Go{lie-tg-III-de-S-XXIV}{DE~XXIV}\enspace \Go{lie-tg-III-en-S-XXIV}{EN~XXIV}}{{\color{Ink}\itshape Campbell, Preface.}}
\TermLine{lie-III-term-237}{Vorrede; Einleitung; Sachregister; Namenregister}{Preface; Introduction; Subject index; Index of names}{\small \Go{lie-tg-III-de-S-XV}{DE~XV}\enspace \Go{lie-tg-III-en-S-XV}{EN~XV}}{{\color{Ink}\itshape Compare Merker, vol. I, Preface. Campbell, Contents and Index.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-W}{1}{W}{\large\bfseries\color{Ochre}W}\par\nobreak
\TermLine{lie-III-term-244}{weggelassene Glieder}{omitted terms / terms left out}{\small \Go{lie-tg-III-de-S-9}{DE~9}\enspace \Go{lie-tg-III-en-S-9}{EN~9}}{{\color{Ink}\itshape Merker, vol. I, ch. 8, \S{}37. Forsyth, vol. VI, p. 533.}}
\TermLine{lie-III-term-250}{Werth}{value}{\small \Go{lie-tg-III-de-S-3}{DE~3}\enspace \Go{lie-tg-III-en-S-3}{EN~3}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-35}{Werthsystem}{system of values}{\small \Go{lie-tg-III-de-S-337}{DE~337}\enspace \Go{lie-tg-III-en-S-337}{EN~337}}{A tuple of values of the quantities in question.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 5, \S{}21.}}
\TermLine{lie-III-term-304}{Werthsystem von allgemeiner Lage}{system of values in general position}{\small \Go{lie-tg-III-de-S-360}{DE~360}\enspace \Go{lie-tg-III-en-S-360}{EN~360}}{{\color{Ink}\itshape Merker, vol. I, ch. 9, \S{} 45.}}
\TermLine{lie-III-term-109}{wesentliche Invariante}{essential invariant}{\small \Go{lie-tg-III-de-S-399}{DE~399}\enspace \Go{lie-tg-III-en-S-399}{EN~399}}{An invariant of several points that cannot be expressed in terms of invariants of fewer points.\enspace {\color{Ink}\itshape Compare Merker, vol. I, ch. 13, \S{}59.}}
\TermLine{lie-III-term-13}{wesentliche Parameter}{essential parameters}{\small \Go{lie-tg-III-de-S-27}{DE~27}\enspace \Go{lie-tg-III-en-S-27}{EN~27}}{A parameter essential to the family under consideration.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 9, \S{}45.}}
\TermLine{lie-III-term-251}{willkürlich}{arbitrary}{\small \Go{lie-tg-III-de-S-1}{DE~1}\enspace \Go{lie-tg-III-en-S-1}{EN~1}}{{\color{Ink}\itshape Merker, vol. I, ch. 5, \S{} 21.}}
\TermLine{lie-III-term-378}{Wurzeln (einer Gleichung)}{roots}{\small \Go{lie-tg-III-de-S-15}{DE~15}\enspace \Go{lie-tg-III-en-S-15}{EN~15}}{{\color{Ink}\itshape Merker, vol. I, ch. 27, \S{} 145.}}
\par\addvspace{8pt}\Needspace{7\baselineskip}\noindent\Book{lie-III-letter-Z}{1}{Z}{\large\bfseries\color{Ochre}Z}\par\nobreak
\TermLine{lie-III-term-225}{Zahlenmannigfaltigkeit}{number manifold}{\small \Go{lie-tg-III-de-S-X}{DE~X}\enspace \Go{lie-tg-III-en-S-X}{EN~X}}{A manifold represented by systems of numbers serving as coordinates, a formulation used in discussing the foundations of geometry.\enspace {\color{Ink}\itshape Compare Eisenhart, \S{}47. Merker, vol. I, ch. 6 introduction.}}
\TermLine{lie-III-term-362}{Zahlensystem; Einheiten}{number system; units}{\small \Go{lie-tg-III-de-S-XXII}{DE~XXII}\enspace \Go{lie-tg-III-en-S-XXII}{EN~XXII}}{The units here are the chosen fundamental elements of a system of higher complex numbers.\enspace {\color{Ink}\itshape Compare Campbell, \S{} 312, pp. 406--408.}}
\TermLine{lie-III-term-404}{zerlegen}{decompose}{\small \Go{lie-tg-III-de-S-30}{DE~30}\enspace \Go{lie-tg-III-en-S-30}{EN~30}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 28.}}
\TermLine{lie-III-term-100}{Zerlegung}{decomposition}{\small \Go{lie-tg-III-de-S-595}{DE~595}\enspace \Go{lie-tg-III-en-S-595}{EN~595}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}28.}}
\TermLine{lie-III-term-105}{zulassen}{allow / admit}{\small \Go{lie-tg-III-de-S-86}{DE~86}\enspace \Go{lie-tg-III-en-S-86}{EN~86}}{Synonymous with admit in the invariance context. The English uses both forms.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 6, \S{}27.}}
\TermLine{lie-III-term-382}{zuordnen; zugeordnet}{associate (to); associated}{\small \Go{lie-tg-III-de-S-127}{DE~127}\enspace \Go{lie-tg-III-en-S-127}{EN~127}}{{\color{Ink}\itshape Merker, vol. I, ch. 6, \S{} 29.}}
\TermLine{lie-III-term-125}{zusammengesetzte Gruppe}{compound group}{\small \Go{lie-tg-III-de-S-363}{DE~363}\enspace \Go{lie-tg-III-en-S-363}{EN~363}}{The author's term for a group possessing a proper nontrivial invariant subgroup.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 15, \S{}74.}}
\TermLine{lie-III-term-127}{Zusammensetzung}{composition}{\small \Go{lie-tg-III-de-S-XIV}{DE~XIV}\enspace \Go{lie-tg-III-en-S-XIV}{EN~XIV}}{For a transformation group this refers to the structure encoded by its infinitesimal structure constants. For a function group it refers to its bracket relations.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 17, introduction.}}
\TermLine{lie-III-term-38}{Zuwachs / Increment}{increment / increase}{\small \Go{lie-tg-III-de-S-313}{DE~313}\enspace \Go{lie-tg-III-en-S-313}{EN~313}}{Both German names can denote the infinitesimal increment of a variable.\enspace {\color{Ink}\itshape Merker, vol. I, ch. 4, Straightening of Flows and the Exponential Formula. ch. 6, \S{}27.}}
\par\Needspace{14\baselineskip}\bigskip\Book{lie-III-sources}{0}{Sources and readings}
\Banner{EDITORIAL APPENDIX \enspace / \enspace VOLUME III}{Sources and readings}
Sophus Lie, with the collaboration of Friedrich Engel. \emph{Theorie der Transformationsgruppen}, vol.~III. Leipzig, B.\,G. Teubner, 1893. \href{https://archive.org/details/theotransformation03liesrich}{\color{Sea}Printed edition}.\par\medskip
The text follows the original numbering. The corrections printed at the end of the volume are retained there. A reference to a line of print refers to the printed page even when the text here has run on. Brackets in the margin indicate supplied page numbers. Blank pages are recorded alongside the preceding folio.\par\medskip
The indexes keep the order of the German entries and include references to all three volumes. Links within this book lead to volume III.\par\medskip
\par\Needspace{7\baselineskip}Gemini 4 Neon (extra-high effort) transcribed the German. GPT-6.2 Sol (ultra) translated it into English. GPT-6.2 Sol compared both languages and checked selected readings against the print. GPT-6.3 Astra (maximum effort) edited and typeset the text. Both OpenAI models prepared the glossary and notation guide. \textcolor{Reading}{Russet type} indicates an uncertain reading.\par
\par\smallskip\noindent\small The historical text is in the public domain in the European Union and the United States. Any rights we hold in the AI-produced material are dedicated to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\color{Sea}CC0 1.0}. This edition is for education and non-profit use. We claim no rights in material belonging to others.\par
\EDOpening{English references}
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Markus Banagl. \emph{Intersection Spaces, Spatial Homology Truncation, and String Theory}. Lecture Notes in Mathematics 1997. Springer, 2010. \href{https://www.maths.ed.ac.uk/~v1ranick/papers/banagl1.pdf\#page=147}{\color{Sea}Definition 2.22}.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent John Edward Campbell. \emph{Introductory Treatise on Lie's Theory of Finite Continuous Transformation Groups}. Clarendon Press, 1903.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Arthur Cayley. \emph{The Collected Mathematical Papers of Arthur Cayley}. Cambridge University Press. The entries give the volume, paper number and page.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Abraham Cohen. \emph{An Introduction to the Lie Theory of One-Parameter Groups, with Applications to the Solution of Differential Equations}. D.\,C. Heath, 1911.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Luther Pfahler Eisenhart. \emph{Continuous Groups of Transformations}. Princeton University Press, 1933.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Andrew Russell Forsyth. \emph{Theory of Differential Equations}, part IV, \emph{Partial Differential Equations}, vol.~VI. Cambridge University Press, 1906.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Hans Freudenthal. \href{https://www.maths.ed.ac.uk/~v1ranick/papers/freude2.pdf}{\color{Sea}\emph{Lie Groups in the Foundations of Geometry}}. Advances in Mathematics 1, no.~2, pp.~145--190.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Wolfram MathWorld. \href{https://mathworld.wolfram.com/GroupAction.html}{\color{Sea}Group Action} and \href{https://mathworld.wolfram.com/FixedPoint.html}{\color{Sea}Fixed Point}.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Joël Merker. \emph{Theory of Transformation Groups by Sophus Lie and Friedrich Engel, Vol.~I. Modern Presentation and English Translation}. \href{https://arxiv.org/abs/1003.3202}{\color{Sea}arXiv:1003.3202}. The chapter and section numbers refer to the English text.\par
\par\addvspace{2.8pt}\Needspace{1.8\baselineskip}\noindent Stony Brook Mathematics Department. \href{https://www.math.stonybrook.edu/~scott/mat200.spr10/Geometry.pdf}{\color{Sea}\emph{Course Notes on Geometry}}, MAT 200, 2006.\par
\par\clearpage\restoregeometry\endgroup

\end{document}